\documentclass[11pt,oneside,openany]{book}
\usepackage[paperwidth=7in,paperheight=10in,margin=.75in,headheight=20pt]{geometry}
\usepackage[X2,LGR,T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{textcomp}
\usepackage[latin,french,ngerman,english]{babel}
\usepackage{textalpha}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{graphicx}
\usepackage{microtype}
\usepackage{fancyhdr}
\usepackage{needspace}
\usepackage{tikz}
\usepackage{longtable}
\usepackage{pdflscape}
\usepackage{xcolor}
\usepackage[unicode,colorlinks=true,linkcolor={blue!50!black},urlcolor={blue!50!black},bookmarksnumbered=false,bookmarksopen=true,bookmarksopenlevel=-1,pdfpagemode=UseOutlines,hypertexnames=false,hyperfootnotes=false]{hyperref}
\usepackage[user,abspage]{zref}
\newcommand{\DepositEntry}[3]{\par\noindent\ifnum#1<0 \medskip\textbf{\hyperlink{#3}{#2}}\else\hspace*{1.6em}\hyperlink{#3}{#2}\fi\dotfill\zref[abspage]{#3}\par}
\hypersetup{pdftitle={Carl Friedrich Gauss, Collected Works (Werke), Volume VII (1906): Theoretical Astronomy, original Latin, German and French text with English and modern German translations},pdfauthor={Carl Friedrich Gauss}}
\newcommand{\EdPrefix}{}
\makeatletter\NewCommandCopy\Gauss@pdfbookmark*{\pdfbookmark}[3][0]{\begingroup\def\ {-}\def~{-}\let\protect\@empty\edef\x{\endgroup\noexpand\Gauss@pdfbookmark[#1]{\unexpanded{#2}}{#3}}\x}\makeatother
\makeatletter\newcommand{\GaussNewcommand}{\@ifstar{\Gauss@nc{*}}{\Gauss@nc{}}}\def\Gauss@nc#1#2{\let#2\@undefined\newcommand#1{#2}}\makeatother

\makeatletter\@ifpackageloaded{graphicx}{}{\usepackage{graphicx}}\@ifpackageloaded{microtype}{}{\usepackage{microtype}}\@ifpackageloaded{adjustbox}{}{\usepackage{adjustbox}}\makeatother
\providecommand{\addfontfeatures}[1]{\lsstyle}\providecommand{\addfontfeature}[1]{\lsstyle}
\DeclareFontFamily{U}{wasy}{}
\DeclareFontShape{U}{wasy}{m}{n}{<-5.5> wasy5 <5.5-6.5> wasy6 <6.5-7.5> wasy7 <7.5-8.5> wasy8 <8.5-9.5> wasy9 <9.5-> wasy10}{}
\DeclareFontShape{U}{wasy}{b}{n}{<-> ssub * wasy/m/n}{}
\DeclareFontShape{U}{wasy}{bx}{n}{<-> ssub * wasy/m/n}{}
\newcommand{\GaussWasy}[1]{\ifmmode\text{\usefont{U}{wasy}{m}{n}\char#1\relax}\else{\usefont{U}{wasy}{m}{n}\char#1\relax}\fi}
\input{glyphtounicode}
\pdfglyphtounicode{tfm:wasy5/ascnode}{260A}
\pdfglyphtounicode{tfm:wasy5/descnode}{260B}
\pdfglyphtounicode{tfm:wasy5/opposition}{260D}
\pdfglyphtounicode{tfm:wasy5/jupiter}{2643}
\pdfglyphtounicode{tfm:wasy5/earth}{2641}
\pdfglyphtounicode{tfm:wasy5/mercury}{263F}
\pdfglyphtounicode{tfm:wasy5/taurus}{2649}
\pdfglyphtounicode{tfm:wasy5/virgo}{264D}
\pdfglyphtounicode{tfm:wasy5/aquarius}{2652}
\pdfglyphtounicode{tfm:wasy5/rightmoon}{263D}
\pdfglyphtounicode{tfm:wasy5/saturn}{2644}
\pdfglyphtounicode{tfm:wasy5/leftmoon}{263E}
\pdfglyphtounicode{tfm:wasy5/conjunction}{260C}
\pdfglyphtounicode{tfm:wasy5/female}{2640}
\pdfglyphtounicode{tfm:wasy5/male}{2642}
\pdfglyphtounicode{tfm:wasy6/ascnode}{260A}
\pdfglyphtounicode{tfm:wasy6/descnode}{260B}
\pdfglyphtounicode{tfm:wasy6/opposition}{260D}
\pdfglyphtounicode{tfm:wasy6/jupiter}{2643}
\pdfglyphtounicode{tfm:wasy6/earth}{2641}
\pdfglyphtounicode{tfm:wasy6/mercury}{263F}
\pdfglyphtounicode{tfm:wasy6/taurus}{2649}
\pdfglyphtounicode{tfm:wasy6/virgo}{264D}
\pdfglyphtounicode{tfm:wasy6/aquarius}{2652}
\pdfglyphtounicode{tfm:wasy6/rightmoon}{263D}
\pdfglyphtounicode{tfm:wasy6/saturn}{2644}
\pdfglyphtounicode{tfm:wasy6/leftmoon}{263E}
\pdfglyphtounicode{tfm:wasy6/conjunction}{260C}
\pdfglyphtounicode{tfm:wasy6/female}{2640}
\pdfglyphtounicode{tfm:wasy6/male}{2642}
\pdfglyphtounicode{tfm:wasy7/ascnode}{260A}
\pdfglyphtounicode{tfm:wasy7/descnode}{260B}
\pdfglyphtounicode{tfm:wasy7/opposition}{260D}
\pdfglyphtounicode{tfm:wasy7/jupiter}{2643}
\pdfglyphtounicode{tfm:wasy7/earth}{2641}
\pdfglyphtounicode{tfm:wasy7/mercury}{263F}
\pdfglyphtounicode{tfm:wasy7/taurus}{2649}
\pdfglyphtounicode{tfm:wasy7/virgo}{264D}
\pdfglyphtounicode{tfm:wasy7/aquarius}{2652}
\pdfglyphtounicode{tfm:wasy7/rightmoon}{263D}
\pdfglyphtounicode{tfm:wasy7/saturn}{2644}
\pdfglyphtounicode{tfm:wasy7/leftmoon}{263E}
\pdfglyphtounicode{tfm:wasy7/conjunction}{260C}
\pdfglyphtounicode{tfm:wasy7/female}{2640}
\pdfglyphtounicode{tfm:wasy7/male}{2642}
\pdfglyphtounicode{tfm:wasy8/ascnode}{260A}
\pdfglyphtounicode{tfm:wasy8/descnode}{260B}
\pdfglyphtounicode{tfm:wasy8/opposition}{260D}
\pdfglyphtounicode{tfm:wasy8/jupiter}{2643}
\pdfglyphtounicode{tfm:wasy8/earth}{2641}
\pdfglyphtounicode{tfm:wasy8/mercury}{263F}
\pdfglyphtounicode{tfm:wasy8/taurus}{2649}
\pdfglyphtounicode{tfm:wasy8/virgo}{264D}
\pdfglyphtounicode{tfm:wasy8/aquarius}{2652}
\pdfglyphtounicode{tfm:wasy8/rightmoon}{263D}
\pdfglyphtounicode{tfm:wasy8/saturn}{2644}
\pdfglyphtounicode{tfm:wasy8/leftmoon}{263E}
\pdfglyphtounicode{tfm:wasy8/conjunction}{260C}
\pdfglyphtounicode{tfm:wasy8/female}{2640}
\pdfglyphtounicode{tfm:wasy8/male}{2642}
\pdfglyphtounicode{tfm:wasy9/ascnode}{260A}
\pdfglyphtounicode{tfm:wasy9/descnode}{260B}
\pdfglyphtounicode{tfm:wasy9/opposition}{260D}
\pdfglyphtounicode{tfm:wasy9/jupiter}{2643}
\pdfglyphtounicode{tfm:wasy9/earth}{2641}
\pdfglyphtounicode{tfm:wasy9/mercury}{263F}
\pdfglyphtounicode{tfm:wasy9/taurus}{2649}
\pdfglyphtounicode{tfm:wasy9/virgo}{264D}
\pdfglyphtounicode{tfm:wasy9/aquarius}{2652}
\pdfglyphtounicode{tfm:wasy9/rightmoon}{263D}
\pdfglyphtounicode{tfm:wasy9/saturn}{2644}
\pdfglyphtounicode{tfm:wasy9/leftmoon}{263E}
\pdfglyphtounicode{tfm:wasy9/conjunction}{260C}
\pdfglyphtounicode{tfm:wasy9/female}{2640}
\pdfglyphtounicode{tfm:wasy9/male}{2642}
\pdfglyphtounicode{tfm:wasy10/ascnode}{260A}
\pdfglyphtounicode{tfm:wasy10/descnode}{260B}
\pdfglyphtounicode{tfm:wasy10/opposition}{260D}
\pdfglyphtounicode{tfm:wasy10/jupiter}{2643}
\pdfglyphtounicode{tfm:wasy10/earth}{2641}
\pdfglyphtounicode{tfm:wasy10/mercury}{263F}
\pdfglyphtounicode{tfm:wasy10/taurus}{2649}
\pdfglyphtounicode{tfm:wasy10/virgo}{264D}
\pdfglyphtounicode{tfm:wasy10/aquarius}{2652}
\pdfglyphtounicode{tfm:wasy10/rightmoon}{263D}
\pdfglyphtounicode{tfm:wasy10/saturn}{2644}
\pdfglyphtounicode{tfm:wasy10/leftmoon}{263E}
\pdfglyphtounicode{tfm:wasy10/conjunction}{260C}
\pdfglyphtounicode{tfm:wasy10/female}{2640}
\pdfglyphtounicode{tfm:wasy10/male}{2642}
\pdfglyphtounicode{tfm:wasyb10/ascnode}{260A}
\pdfglyphtounicode{tfm:wasyb10/descnode}{260B}
\pdfglyphtounicode{tfm:wasyb10/opposition}{260D}
\pdfglyphtounicode{tfm:wasyb10/jupiter}{2643}
\pdfglyphtounicode{tfm:wasyb10/earth}{2641}
\pdfglyphtounicode{tfm:wasyb10/mercury}{263F}
\pdfglyphtounicode{tfm:wasyb10/taurus}{2649}
\pdfglyphtounicode{tfm:wasyb10/virgo}{264D}
\pdfglyphtounicode{tfm:wasyb10/aquarius}{2652}
\pdfglyphtounicode{tfm:wasyb10/rightmoon}{263D}
\pdfglyphtounicode{tfm:wasyb10/saturn}{2644}
\pdfglyphtounicode{tfm:wasyb10/leftmoon}{263E}
\pdfglyphtounicode{tfm:wasyb10/conjunction}{260C}
\pdfglyphtounicode{tfm:wasyb10/female}{2640}
\pdfglyphtounicode{tfm:wasyb10/male}{2642}
\newcommand{\GaussGlyph}[2]{\leavevmode\pdfliteral page{/Span<</ActualText<FEFF#1>>>BDC}%
\raisebox{-0.1255em}{\includegraphics[height=0.8569em]{#2}}\pdfliteral page{EMC}}
\newcommand{\GaussActual}[2]{\leavevmode\pdfliteral page{/Span<</ActualText<FEFF#1>>>BDC}#2\pdfliteral page{EMC}}
\DeclareUnicodeCharacter{2212}{\ensuremath{-}}
\DeclareUnicodeCharacter{2032}{\ensuremath{\prime}}
\DeclareUnicodeCharacter{2033}{\ensuremath{\prime\prime}}
\DeclareUnicodeCharacter{260A}{\GaussWasy{19}}
\DeclareUnicodeCharacter{260B}{\GaussWasy{20}}
\DeclareUnicodeCharacter{260D}{\GaussWasy{87}}
\DeclareUnicodeCharacter{2643}{\GaussWasy{88}}
\DeclareUnicodeCharacter{2641}{\GaussWasy{38}}
\DeclareUnicodeCharacter{263F}{\GaussWasy{39}}
\DeclareUnicodeCharacter{2649}{\GaussWasy{93}}
\DeclareUnicodeCharacter{264D}{\GaussWasy{96}}
\DeclareUnicodeCharacter{2652}{\GaussWasy{101}}
\DeclareUnicodeCharacter{263D}{\GaussWasy{37}}
\DeclareUnicodeCharacter{26B3}{\GaussGlyph{26B3}{GaussCeres.pdf}}
\DeclareUnicodeCharacter{26B4}{\GaussGlyph{26B4}{GaussPallas.pdf}}
\DeclareUnicodeCharacter{26B5}{\GaussGlyph{26B5}{GaussJuno.pdf}}
\DeclareUnicodeCharacter{2644}{\GaussWasy{89}}
\DeclareUnicodeCharacter{263E}{\GaussWasy{36}}
\DeclareUnicodeCharacter{260C}{\GaussWasy{86}}
\DeclareUnicodeCharacter{2640}{\raisebox{0.2ex}{\GaussWasy{25}}}
\DeclareUnicodeCharacter{2642}{\raisebox{-0.2ex}{\GaussWasy{26}}}
\DeclareUnicodeCharacter{2609}{\GaussActual{2609}{\ensuremath{\odot}}}
\DeclareSymbolFont{GaussBoldLetters}{OML}{lmm}{b}{it}
\SetSymbolFont{GaussBoldLetters}{bold}{OML}{lmm}{b}{it}
\DeclareMathSymbol{A}{\mathalpha}{GaussBoldLetters}{`A}
\DeclareMathSymbol{B}{\mathalpha}{GaussBoldLetters}{`B}
\DeclareMathSymbol{C}{\mathalpha}{GaussBoldLetters}{`C}
\DeclareMathSymbol{D}{\mathalpha}{GaussBoldLetters}{`D}
\DeclareMathSymbol{E}{\mathalpha}{GaussBoldLetters}{`E}
\DeclareMathSymbol{F}{\mathalpha}{GaussBoldLetters}{`F}
\DeclareMathSymbol{G}{\mathalpha}{GaussBoldLetters}{`G}
\DeclareMathSymbol{H}{\mathalpha}{GaussBoldLetters}{`H}
\DeclareMathSymbol{I}{\mathalpha}{GaussBoldLetters}{`I}
\DeclareMathSymbol{J}{\mathalpha}{GaussBoldLetters}{`J}
\DeclareMathSymbol{K}{\mathalpha}{GaussBoldLetters}{`K}
\DeclareMathSymbol{L}{\mathalpha}{GaussBoldLetters}{`L}
\DeclareMathSymbol{M}{\mathalpha}{GaussBoldLetters}{`M}
\DeclareMathSymbol{N}{\mathalpha}{GaussBoldLetters}{`N}
\DeclareMathSymbol{O}{\mathalpha}{GaussBoldLetters}{`O}
\DeclareMathSymbol{P}{\mathalpha}{GaussBoldLetters}{`P}
\DeclareMathSymbol{Q}{\mathalpha}{GaussBoldLetters}{`Q}
\DeclareMathSymbol{R}{\mathalpha}{GaussBoldLetters}{`R}
\DeclareMathSymbol{S}{\mathalpha}{GaussBoldLetters}{`S}
\DeclareMathSymbol{T}{\mathalpha}{GaussBoldLetters}{`T}
\DeclareMathSymbol{U}{\mathalpha}{GaussBoldLetters}{`U}
\DeclareMathSymbol{V}{\mathalpha}{GaussBoldLetters}{`V}
\DeclareMathSymbol{W}{\mathalpha}{GaussBoldLetters}{`W}
\DeclareMathSymbol{X}{\mathalpha}{GaussBoldLetters}{`X}
\DeclareMathSymbol{Y}{\mathalpha}{GaussBoldLetters}{`Y}
\DeclareMathSymbol{Z}{\mathalpha}{GaussBoldLetters}{`Z}
\makeatletter
\gdef \LT@i {\LT@entry 
    {1}{25.00002pt}\LT@entry 
    {1}{38.00002pt}\LT@entry 
    {1}{44.00002pt}\LT@entry 
    {1}{134.00002pt}\LT@entry 
    {1}{134.00002pt}\LT@entry 
    {1}{93.00002pt}}
\gdef \LT@ii {\LT@entry 
    {1}{25.00002pt}\LT@entry 
    {1}{38.00002pt}\LT@entry 
    {1}{44.00002pt}\LT@entry 
    {1}{134.00002pt}\LT@entry 
    {1}{134.00002pt}\LT@entry 
    {1}{93.00002pt}}
\gdef \LT@iii {\LT@entry 
    {1}{25.00002pt}\LT@entry 
    {1}{38.00002pt}\LT@entry 
    {1}{44.00002pt}\LT@entry 
    {1}{134.00002pt}\LT@entry 
    {1}{134.00002pt}\LT@entry 
    {1}{93.00002pt}}
\gdef \LT@iv {\LT@entry 
    {1}{25.00002pt}\LT@entry 
    {1}{38.00002pt}\LT@entry 
    {1}{44.00002pt}\LT@entry 
    {1}{134.00002pt}\LT@entry 
    {1}{134.00002pt}\LT@entry 
    {1}{93.00002pt}}
\gdef \LT@v {\LT@entry 
    {1}{25.00002pt}\LT@entry 
    {1}{38.00002pt}\LT@entry 
    {1}{44.00002pt}\LT@entry 
    {1}{134.00002pt}\LT@entry 
    {1}{134.00002pt}\LT@entry 
    {1}{93.00002pt}}
\gdef \LT@vi {\LT@entry 
    {1}{25.00002pt}\LT@entry 
    {1}{38.00002pt}\LT@entry 
    {1}{44.00002pt}\LT@entry 
    {1}{134.00002pt}\LT@entry 
    {1}{134.00002pt}\LT@entry 
    {1}{93.00002pt}}
\gdef \LT@vii {\LT@entry 
    {2}{15.60419pt}\LT@entry 
    {1}{24.1055pt}\LT@entry 
    {2}{36.06169pt}\LT@entry 
    {1}{40.19846pt}\LT@entry 
    {1}{40.19846pt}\LT@entry 
    {1}{40.19846pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{42.06651pt}}
\gdef \LT@viii {\LT@entry 
    {2}{15.60419pt}\LT@entry 
    {1}{24.1055pt}\LT@entry 
    {2}{37.98727pt}\LT@entry 
    {1}{40.19846pt}\LT@entry 
    {1}{40.19846pt}\LT@entry 
    {1}{40.19846pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{42.06651pt}}
\gdef \LT@ix {\LT@entry 
    {2}{15.60419pt}\LT@entry 
    {1}{24.1055pt}\LT@entry 
    {2}{36.06178pt}\LT@entry 
    {1}{40.19846pt}\LT@entry 
    {1}{40.19846pt}\LT@entry 
    {2}{40.42975pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{42.06651pt}}
\gdef \LT@x {\LT@entry 
    {2}{65.89273pt}\LT@entry 
    {1}{35.8304pt}\LT@entry 
    {1}{40.19846pt}\LT@entry 
    {1}{40.19846pt}\LT@entry 
    {1}{40.19846pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{42.06651pt}}
\gdef \LT@xi {\LT@entry 
    {2}{65.89273pt}\LT@entry 
    {2}{36.06169pt}\LT@entry 
    {1}{40.19846pt}\LT@entry 
    {1}{40.19846pt}\LT@entry 
    {1}{40.19846pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{42.06651pt}}
\gdef \LT@xii {\LT@entry 
    {2}{64.95442pt}\LT@entry 
    {2}{36.06178pt}\LT@entry 
    {1}{40.19846pt}\LT@entry 
    {1}{40.19846pt}\LT@entry 
    {1}{40.19846pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{42.06651pt}}
\gdef \LT@xiii {\LT@entry 
    {2}{65.89273pt}\LT@entry 
    {2}{36.06178pt}\LT@entry 
    {1}{40.19846pt}\LT@entry 
    {1}{40.19846pt}\LT@entry 
    {1}{40.19846pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{42.06651pt}}
\gdef \LT@xiv {\LT@entry 
    {1}{23.65361pt}\LT@entry 
    {1}{180.77304pt}}
\gdef \LT@xv {\LT@entry 
    {1}{27.78928pt}\LT@entry 
    {1}{180.77284pt}}
\gdef \LT@xvi {\LT@entry 
    {1}{97.68471pt}\LT@entry 
    {1}{167.72243pt}}
\gdef \LT@xvii {\LT@entry 
    {1}{39.42635pt}\LT@entry 
    {1}{158.72226pt}}
\gdef \LT@xviii {\LT@entry 
    {1}{39.68098pt}\LT@entry 
    {1}{153.72244pt}}
\gdef \LT@xix {\LT@entry 
    {1}{43.32521pt}\LT@entry 
    {1}{170.57213pt}}
\gdef \LT@xx {\LT@entry 
    {1}{166.50023pt}}
\gdef \LT@xxi {\LT@entry 
    {1}{15.35422pt}\LT@entry 
    {2}{12.73613pt}\LT@entry 
    {2}{35.06169pt}\LT@entry 
    {1}{39.19846pt}\LT@entry 
    {1}{39.19846pt}\LT@entry 
    {1}{39.19846pt}\LT@entry 
    {1}{39.19846pt}\LT@entry 
    {1}{39.19846pt}\LT@entry 
    {1}{39.19846pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{41.56651pt}}
\gdef \LT@xxii {\LT@entry 
    {1}{15.35422pt}\LT@entry 
    {2}{12.73613pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{41.56651pt}}
\gdef \LT@xxiii {\LT@entry 
    {1}{15.35422pt}\LT@entry 
    {2}{12.73613pt}\LT@entry 
    {2}{36.98727pt}\LT@entry 
    {1}{39.19846pt}\LT@entry 
    {1}{39.19846pt}\LT@entry 
    {1}{39.19846pt}\LT@entry 
    {1}{39.19846pt}\LT@entry 
    {1}{39.19846pt}\LT@entry 
    {1}{39.19846pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{41.56651pt}}
\gdef \LT@xxiv {\LT@entry 
    {1}{15.35422pt}\LT@entry 
    {2}{12.73613pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{41.56651pt}}
\gdef \LT@xxv {\LT@entry 
    {1}{15.35422pt}\LT@entry 
    {2}{12.73613pt}\LT@entry 
    {2}{35.06178pt}\LT@entry 
    {1}{39.19846pt}\LT@entry 
    {1}{39.19846pt}\LT@entry 
    {1}{39.19846pt}\LT@entry 
    {1}{39.19846pt}\LT@entry 
    {1}{39.19846pt}\LT@entry 
    {2}{39.42975pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{41.56651pt}}
\gdef \LT@xxvi {\LT@entry 
    {1}{15.35422pt}\LT@entry 
    {2}{12.73613pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{41.56651pt}}
\gdef \LT@xxvii {\LT@entry 
    {2}{65.39273pt}\LT@entry 
    {1}{34.8304pt}\LT@entry 
    {1}{39.19846pt}\LT@entry 
    {1}{39.19846pt}\LT@entry 
    {1}{39.19846pt}\LT@entry 
    {1}{39.19846pt}\LT@entry 
    {1}{39.19846pt}\LT@entry 
    {1}{39.19846pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{41.56651pt}}
\gdef \LT@xxviii {\LT@entry 
    {2}{65.39273pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{41.56651pt}}
\gdef \LT@xxix {\LT@entry 
    {2}{65.39273pt}\LT@entry 
    {2}{35.06178pt}\LT@entry 
    {1}{39.19846pt}\LT@entry 
    {1}{39.19846pt}\LT@entry 
    {1}{39.19846pt}\LT@entry 
    {1}{39.19846pt}\LT@entry 
    {1}{39.19846pt}\LT@entry 
    {1}{39.19846pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{41.56651pt}}
\gdef \LT@xxx {\LT@entry 
    {2}{65.39273pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{41.56651pt}}
\gdef \LT@xxxi {\LT@entry 
    {2}{65.39273pt}\LT@entry 
    {2}{36.98737pt}\LT@entry 
    {1}{39.19846pt}\LT@entry 
    {1}{39.19846pt}\LT@entry 
    {1}{39.19846pt}\LT@entry 
    {1}{39.19846pt}\LT@entry 
    {1}{39.19846pt}\LT@entry 
    {1}{39.19846pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{41.56651pt}}
\gdef \LT@xxxii {\LT@entry 
    {2}{65.39273pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{41.56651pt}}
\gdef \LT@xxxiii {\LT@entry 
    {1}{156.12572pt}}
\gdef \LT@xxxiv {\LT@entry 
    {1}{156.12572pt}}
\gdef \LT@xxxv {\LT@entry 
    {1}{161.12572pt}}
\gdef \LT@xxxvi {\LT@entry 
    {1}{156.12572pt}}
\gdef \LT@xxxvii {\LT@entry 
    {1}{161.12572pt}}
\gdef \LT@xxxviii {\LT@entry 
    {1}{161.12572pt}}
\gdef \LT@xxxix {\LT@entry 
    {1}{156.12572pt}}
\gdef \LT@xl {\LT@entry 
    {1}{161.12572pt}}
\gdef \LT@xli {\LT@entry 
    {1}{112.55336pt}\LT@entry 
    {1}{38.34758pt}\LT@entry 
    {1}{38.38911pt}}
\gdef \LT@xlii {\LT@entry 
    {1}{117.55336pt}\LT@entry 
    {1}{39.778pt}\LT@entry 
    {1}{37.65843pt}}
\gdef \LT@xliii {\LT@entry 
    {1}{117.55354pt}\LT@entry 
    {1}{39.778pt}\LT@entry 
    {1}{46.5556pt}}
\gdef \LT@xliv {\LT@entry 
    {1}{127.55336pt}\LT@entry 
    {1}{38.34758pt}\LT@entry 
    {1}{41.55579pt}}
\gdef \LT@xlv {\LT@entry 
    {1}{127.55336pt}\LT@entry 
    {1}{38.34758pt}\LT@entry 
    {1}{37.65843pt}}
\gdef \LT@xlvi {\LT@entry 
    {1}{122.55336pt}\LT@entry 
    {1}{38.34758pt}\LT@entry 
    {1}{37.65843pt}}
\gdef \LT@xlvii {\LT@entry 
    {1}{156.12572pt}}
\gdef \LT@xlviii {\LT@entry 
    {1}{156.12572pt}}
\gdef \LT@xlix {\LT@entry 
    {1}{156.12572pt}}
\gdef \LT@l {\LT@entry 
    {1}{157.24986pt}}
\gdef \LT@li {\LT@entry 
    {1}{180.05627pt}}
\gdef \LT@lii {\LT@entry 
    {1}{161.12572pt}}
\gdef \LT@liii {\LT@entry 
    {1}{166.12572pt}}
\gdef \LT@liv {\LT@entry 
    {1}{161.12572pt}}
\gdef \LT@lv {\LT@entry 
    {1}{42.70131pt}\LT@entry 
    {1}{227.93158pt}\LT@entry 
    {1}{48.55579pt}\LT@entry 
    {1}{125.34692pt}\LT@entry 
    {1}{41.55579pt}}
\gdef \LT@lvi {\LT@entry 
    {1}{67.48607pt}\LT@entry 
    {1}{227.93158pt}\LT@entry 
    {1}{45.38911pt}\LT@entry 
    {1}{125.34692pt}\LT@entry 
    {1}{38.38911pt}}
\gdef \LT@lvii {\LT@entry 
    {1}{25.00002pt}\LT@entry 
    {1}{38.00002pt}\LT@entry 
    {1}{44.00002pt}\LT@entry 
    {1}{134.00002pt}\LT@entry 
    {1}{134.00002pt}\LT@entry 
    {1}{93.00002pt}}
\gdef \LT@lviii {\LT@entry 
    {1}{25.00002pt}\LT@entry 
    {1}{38.00002pt}\LT@entry 
    {1}{44.00002pt}\LT@entry 
    {1}{134.00002pt}\LT@entry 
    {1}{134.00002pt}\LT@entry 
    {1}{93.00002pt}}
\gdef \LT@lix {\LT@entry 
    {1}{25.00002pt}\LT@entry 
    {1}{38.00002pt}\LT@entry 
    {1}{44.00002pt}\LT@entry 
    {1}{134.00002pt}\LT@entry 
    {1}{134.00002pt}\LT@entry 
    {1}{93.00002pt}}
\gdef \LT@lx {\LT@entry 
    {1}{25.00002pt}\LT@entry 
    {1}{38.00002pt}\LT@entry 
    {1}{44.00002pt}\LT@entry 
    {1}{134.00002pt}\LT@entry 
    {1}{134.00002pt}\LT@entry 
    {1}{93.00002pt}}
\gdef \LT@lxi {\LT@entry 
    {1}{25.00002pt}\LT@entry 
    {1}{38.00002pt}\LT@entry 
    {1}{44.00002pt}\LT@entry 
    {1}{134.00002pt}\LT@entry 
    {1}{134.00002pt}\LT@entry 
    {1}{93.00002pt}}
\gdef \LT@lxii {\LT@entry 
    {1}{25.00002pt}\LT@entry 
    {1}{38.00002pt}\LT@entry 
    {1}{44.00002pt}\LT@entry 
    {1}{134.00002pt}\LT@entry 
    {1}{134.00002pt}\LT@entry 
    {1}{93.00002pt}}
\gdef \LT@lxiii {\LT@entry 
    {2}{15.60419pt}\LT@entry 
    {1}{24.1055pt}\LT@entry 
    {2}{36.06169pt}\LT@entry 
    {1}{40.19846pt}\LT@entry 
    {1}{40.19846pt}\LT@entry 
    {1}{40.19846pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{42.06651pt}}
\gdef \LT@lxiv {\LT@entry 
    {2}{15.60419pt}\LT@entry 
    {1}{24.1055pt}\LT@entry 
    {2}{37.98727pt}\LT@entry 
    {1}{40.19846pt}\LT@entry 
    {1}{40.19846pt}\LT@entry 
    {1}{40.19846pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{42.06651pt}}
\gdef \LT@lxv {\LT@entry 
    {2}{15.60419pt}\LT@entry 
    {1}{24.1055pt}\LT@entry 
    {2}{36.06178pt}\LT@entry 
    {1}{40.19846pt}\LT@entry 
    {1}{40.19846pt}\LT@entry 
    {2}{40.42975pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{42.06651pt}}
\gdef \LT@lxvi {\LT@entry 
    {2}{65.89273pt}\LT@entry 
    {1}{35.8304pt}\LT@entry 
    {1}{40.19846pt}\LT@entry 
    {1}{40.19846pt}\LT@entry 
    {1}{40.19846pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{42.06651pt}}
\gdef \LT@lxvii {\LT@entry 
    {2}{65.89273pt}\LT@entry 
    {2}{36.06169pt}\LT@entry 
    {1}{40.19846pt}\LT@entry 
    {1}{40.19846pt}\LT@entry 
    {1}{40.19846pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{42.06651pt}}
\gdef \LT@lxviii {\LT@entry 
    {2}{64.95442pt}\LT@entry 
    {2}{36.06178pt}\LT@entry 
    {1}{40.19846pt}\LT@entry 
    {1}{40.19846pt}\LT@entry 
    {1}{40.19846pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{42.06651pt}}
\gdef \LT@lxix {\LT@entry 
    {2}{65.89273pt}\LT@entry 
    {2}{36.06178pt}\LT@entry 
    {1}{40.19846pt}\LT@entry 
    {1}{40.19846pt}\LT@entry 
    {1}{40.19846pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{42.06651pt}}
\gdef \LT@lxx {\LT@entry 
    {1}{23.65361pt}\LT@entry 
    {1}{180.77304pt}}
\gdef \LT@lxxi {\LT@entry 
    {1}{27.78928pt}\LT@entry 
    {1}{180.77284pt}}
\gdef \LT@lxxii {\LT@entry 
    {1}{97.68471pt}\LT@entry 
    {1}{167.72243pt}}
\gdef \LT@lxxiii {\LT@entry 
    {1}{39.42635pt}\LT@entry 
    {1}{158.72226pt}}
\gdef \LT@lxxiv {\LT@entry 
    {1}{39.68098pt}\LT@entry 
    {1}{153.72244pt}}
\gdef \LT@lxxv {\LT@entry 
    {1}{43.32521pt}\LT@entry 
    {1}{170.57213pt}}
\gdef \LT@lxxvi {\LT@entry 
    {1}{166.50023pt}}
\gdef \LT@lxxvii {\LT@entry 
    {1}{15.35422pt}\LT@entry 
    {2}{12.73613pt}\LT@entry 
    {2}{35.06169pt}\LT@entry 
    {1}{39.19846pt}\LT@entry 
    {1}{39.19846pt}\LT@entry 
    {1}{39.19846pt}\LT@entry 
    {1}{39.19846pt}\LT@entry 
    {1}{39.19846pt}\LT@entry 
    {1}{39.19846pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{41.56651pt}}
\gdef \LT@lxxviii {\LT@entry 
    {1}{15.35422pt}\LT@entry 
    {2}{12.73613pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{41.56651pt}}
\gdef \LT@lxxix {\LT@entry 
    {1}{15.35422pt}\LT@entry 
    {2}{12.73613pt}\LT@entry 
    {2}{36.98727pt}\LT@entry 
    {1}{39.19846pt}\LT@entry 
    {1}{39.19846pt}\LT@entry 
    {1}{39.19846pt}\LT@entry 
    {1}{39.19846pt}\LT@entry 
    {1}{39.19846pt}\LT@entry 
    {1}{39.19846pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{41.56651pt}}
\gdef \LT@lxxx {\LT@entry 
    {1}{15.35422pt}\LT@entry 
    {2}{12.73613pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{41.56651pt}}
\gdef \LT@lxxxi {\LT@entry 
    {1}{15.35422pt}\LT@entry 
    {2}{12.73613pt}\LT@entry 
    {2}{35.06178pt}\LT@entry 
    {1}{39.19846pt}\LT@entry 
    {1}{39.19846pt}\LT@entry 
    {1}{39.19846pt}\LT@entry 
    {1}{39.19846pt}\LT@entry 
    {1}{39.19846pt}\LT@entry 
    {2}{39.42975pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{41.56651pt}}
\gdef \LT@lxxxii {\LT@entry 
    {1}{15.35422pt}\LT@entry 
    {2}{12.73613pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{41.56651pt}}
\gdef \LT@lxxxiii {\LT@entry 
    {2}{65.39273pt}\LT@entry 
    {1}{34.8304pt}\LT@entry 
    {1}{39.19846pt}\LT@entry 
    {1}{39.19846pt}\LT@entry 
    {1}{39.19846pt}\LT@entry 
    {1}{39.19846pt}\LT@entry 
    {1}{39.19846pt}\LT@entry 
    {1}{39.19846pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{41.56651pt}}
\gdef \LT@lxxxiv {\LT@entry 
    {2}{65.39273pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{41.56651pt}}
\gdef \LT@lxxxv {\LT@entry 
    {2}{65.39273pt}\LT@entry 
    {2}{35.06178pt}\LT@entry 
    {1}{39.19846pt}\LT@entry 
    {1}{39.19846pt}\LT@entry 
    {1}{39.19846pt}\LT@entry 
    {1}{39.19846pt}\LT@entry 
    {1}{39.19846pt}\LT@entry 
    {1}{39.19846pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{41.56651pt}}
\gdef \LT@lxxxvi {\LT@entry 
    {2}{65.39273pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{41.56651pt}}
\gdef \LT@lxxxvii {\LT@entry 
    {2}{65.39273pt}\LT@entry 
    {2}{36.98737pt}\LT@entry 
    {1}{39.19846pt}\LT@entry 
    {1}{39.19846pt}\LT@entry 
    {1}{39.19846pt}\LT@entry 
    {1}{39.19846pt}\LT@entry 
    {1}{39.19846pt}\LT@entry 
    {1}{39.19846pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{41.56651pt}}
\gdef \LT@lxxxviii {\LT@entry 
    {2}{65.39273pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{41.56651pt}}
\gdef \LT@lxxxix {\LT@entry 
    {1}{156.12572pt}}
\gdef \LT@xc {\LT@entry 
    {1}{156.12572pt}}
\gdef \LT@xci {\LT@entry 
    {1}{161.12572pt}}
\gdef \LT@xcii {\LT@entry 
    {1}{156.12572pt}}
\gdef \LT@xciii {\LT@entry 
    {1}{161.12572pt}}
\gdef \LT@xciv {\LT@entry 
    {1}{161.12572pt}}
\gdef \LT@xcv {\LT@entry 
    {1}{156.12572pt}}
\gdef \LT@xcvi {\LT@entry 
    {1}{161.12572pt}}
\gdef \LT@xcvii {\LT@entry 
    {1}{112.55336pt}\LT@entry 
    {1}{38.34758pt}\LT@entry 
    {1}{38.38911pt}}
\gdef \LT@xcviii {\LT@entry 
    {1}{117.55336pt}\LT@entry 
    {1}{39.778pt}\LT@entry 
    {1}{37.65843pt}}
\gdef \LT@xcix {\LT@entry 
    {1}{117.55354pt}\LT@entry 
    {1}{39.778pt}\LT@entry 
    {1}{46.5556pt}}
\gdef \LT@c {\LT@entry 
    {1}{127.55336pt}\LT@entry 
    {1}{38.34758pt}\LT@entry 
    {1}{41.55579pt}}
\gdef \LT@ci {\LT@entry 
    {1}{127.55336pt}\LT@entry 
    {1}{38.34758pt}\LT@entry 
    {1}{37.65843pt}}
\gdef \LT@cii {\LT@entry 
    {1}{122.55336pt}\LT@entry 
    {1}{38.34758pt}\LT@entry 
    {1}{37.65843pt}}
\gdef \LT@ciii {\LT@entry 
    {1}{156.12572pt}}
\gdef \LT@civ {\LT@entry 
    {1}{156.12572pt}}
\gdef \LT@cv {\LT@entry 
    {1}{156.12572pt}}
\gdef \LT@cvi {\LT@entry 
    {1}{161.66667pt}}
\gdef \LT@cvii {\LT@entry 
    {1}{180.05627pt}}
\gdef \LT@cviii {\LT@entry 
    {1}{161.12572pt}}
\gdef \LT@cix {\LT@entry 
    {1}{166.12572pt}}
\gdef \LT@cx {\LT@entry 
    {1}{161.66667pt}}
\gdef \LT@cxi {\LT@entry 
    {1}{42.70131pt}\LT@entry 
    {1}{227.93158pt}\LT@entry 
    {1}{48.55579pt}\LT@entry 
    {1}{125.34692pt}\LT@entry 
    {1}{41.55579pt}}
\gdef \LT@cxii {\LT@entry 
    {1}{67.48607pt}\LT@entry 
    {1}{227.93158pt}\LT@entry 
    {1}{45.38911pt}\LT@entry 
    {1}{125.34692pt}\LT@entry 
    {1}{38.38911pt}}
\gdef \LT@cxiii {\LT@entry 
    {1}{25.00002pt}\LT@entry 
    {1}{38.00002pt}\LT@entry 
    {1}{44.00002pt}\LT@entry 
    {1}{134.00002pt}\LT@entry 
    {1}{134.00002pt}\LT@entry 
    {1}{93.00002pt}}
\gdef \LT@cxiv {\LT@entry 
    {1}{25.00002pt}\LT@entry 
    {1}{38.00002pt}\LT@entry 
    {1}{44.00002pt}\LT@entry 
    {1}{134.00002pt}\LT@entry 
    {1}{134.00002pt}\LT@entry 
    {1}{93.00002pt}}
\gdef \LT@cxv {\LT@entry 
    {1}{25.00002pt}\LT@entry 
    {1}{38.00002pt}\LT@entry 
    {1}{44.00002pt}\LT@entry 
    {1}{134.00002pt}\LT@entry 
    {1}{134.00002pt}\LT@entry 
    {1}{93.00002pt}}
\gdef \LT@cxvi {\LT@entry 
    {1}{25.00002pt}\LT@entry 
    {1}{38.00002pt}\LT@entry 
    {1}{44.00002pt}\LT@entry 
    {1}{134.00002pt}\LT@entry 
    {1}{134.00002pt}\LT@entry 
    {1}{93.00002pt}}
\gdef \LT@cxvii {\LT@entry 
    {1}{25.00002pt}\LT@entry 
    {1}{38.00002pt}\LT@entry 
    {1}{44.00002pt}\LT@entry 
    {1}{134.00002pt}\LT@entry 
    {1}{134.00002pt}\LT@entry 
    {1}{93.00002pt}}
\gdef \LT@cxviii {\LT@entry 
    {1}{25.00002pt}\LT@entry 
    {1}{38.00002pt}\LT@entry 
    {1}{44.00002pt}\LT@entry 
    {1}{134.00002pt}\LT@entry 
    {1}{134.00002pt}\LT@entry 
    {1}{93.00002pt}}
\gdef \LT@cxix {\LT@entry 
    {2}{15.60419pt}\LT@entry 
    {1}{24.1055pt}\LT@entry 
    {2}{36.06169pt}\LT@entry 
    {1}{40.19846pt}\LT@entry 
    {1}{40.19846pt}\LT@entry 
    {1}{40.19846pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{42.06651pt}}
\gdef \LT@cxx {\LT@entry 
    {2}{15.60419pt}\LT@entry 
    {1}{24.1055pt}\LT@entry 
    {2}{37.98727pt}\LT@entry 
    {1}{40.19846pt}\LT@entry 
    {1}{40.19846pt}\LT@entry 
    {1}{40.19846pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{42.06651pt}}
\gdef \LT@cxxi {\LT@entry 
    {2}{15.60419pt}\LT@entry 
    {1}{24.1055pt}\LT@entry 
    {2}{36.06178pt}\LT@entry 
    {1}{40.19846pt}\LT@entry 
    {1}{40.19846pt}\LT@entry 
    {2}{40.42975pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{42.06651pt}}
\gdef \LT@cxxii {\LT@entry 
    {2}{65.89273pt}\LT@entry 
    {1}{35.8304pt}\LT@entry 
    {1}{40.19846pt}\LT@entry 
    {1}{40.19846pt}\LT@entry 
    {1}{40.19846pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{42.06651pt}}
\gdef \LT@cxxiii {\LT@entry 
    {2}{65.89273pt}\LT@entry 
    {2}{36.06169pt}\LT@entry 
    {1}{40.19846pt}\LT@entry 
    {1}{40.19846pt}\LT@entry 
    {1}{40.19846pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{42.06651pt}}
\gdef \LT@cxxiv {\LT@entry 
    {2}{64.95442pt}\LT@entry 
    {2}{36.06178pt}\LT@entry 
    {1}{40.19846pt}\LT@entry 
    {1}{40.19846pt}\LT@entry 
    {1}{40.19846pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{42.06651pt}}
\gdef \LT@cxxv {\LT@entry 
    {2}{65.89273pt}\LT@entry 
    {2}{36.06178pt}\LT@entry 
    {1}{40.19846pt}\LT@entry 
    {1}{40.19846pt}\LT@entry 
    {1}{40.19846pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{44.56651pt}\LT@entry 
    {1}{42.06651pt}}
\gdef \LT@cxxvi {\LT@entry 
    {1}{23.65361pt}\LT@entry 
    {1}{180.77304pt}}
\gdef \LT@cxxvii {\LT@entry 
    {1}{27.78928pt}\LT@entry 
    {1}{180.77284pt}}
\gdef \LT@cxxviii {\LT@entry 
    {1}{97.68471pt}\LT@entry 
    {1}{167.72243pt}}
\gdef \LT@cxxix {\LT@entry 
    {1}{39.42635pt}\LT@entry 
    {1}{158.72226pt}}
\gdef \LT@cxxx {\LT@entry 
    {1}{39.68098pt}\LT@entry 
    {1}{153.72244pt}}
\gdef \LT@cxxxi {\LT@entry 
    {1}{43.32521pt}\LT@entry 
    {1}{170.57213pt}}
\gdef \LT@cxxxii {\LT@entry 
    {1}{166.50023pt}}
\gdef \LT@cxxxiii {\LT@entry 
    {1}{15.35422pt}\LT@entry 
    {2}{12.73613pt}\LT@entry 
    {2}{35.06169pt}\LT@entry 
    {1}{39.19846pt}\LT@entry 
    {1}{39.19846pt}\LT@entry 
    {1}{39.19846pt}\LT@entry 
    {1}{39.19846pt}\LT@entry 
    {1}{39.19846pt}\LT@entry 
    {1}{39.19846pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{41.56651pt}}
\gdef \LT@cxxxiv {\LT@entry 
    {1}{15.35422pt}\LT@entry 
    {2}{12.73613pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{41.56651pt}}
\gdef \LT@cxxxv {\LT@entry 
    {1}{15.35422pt}\LT@entry 
    {2}{12.73613pt}\LT@entry 
    {2}{36.98727pt}\LT@entry 
    {1}{39.19846pt}\LT@entry 
    {1}{39.19846pt}\LT@entry 
    {1}{39.19846pt}\LT@entry 
    {1}{39.19846pt}\LT@entry 
    {1}{39.19846pt}\LT@entry 
    {1}{39.19846pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{41.56651pt}}
\gdef \LT@cxxxvi {\LT@entry 
    {1}{15.35422pt}\LT@entry 
    {2}{12.73613pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{41.56651pt}}
\gdef \LT@cxxxvii {\LT@entry 
    {1}{15.35422pt}\LT@entry 
    {2}{12.73613pt}\LT@entry 
    {2}{35.06178pt}\LT@entry 
    {1}{39.19846pt}\LT@entry 
    {1}{39.19846pt}\LT@entry 
    {1}{39.19846pt}\LT@entry 
    {1}{39.19846pt}\LT@entry 
    {1}{39.19846pt}\LT@entry 
    {2}{39.42975pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{41.56651pt}}
\gdef \LT@cxxxviii {\LT@entry 
    {1}{15.35422pt}\LT@entry 
    {2}{12.73613pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{41.56651pt}}
\gdef \LT@cxxxix {\LT@entry 
    {2}{65.39273pt}\LT@entry 
    {1}{34.8304pt}\LT@entry 
    {1}{39.19846pt}\LT@entry 
    {1}{39.19846pt}\LT@entry 
    {1}{39.19846pt}\LT@entry 
    {1}{39.19846pt}\LT@entry 
    {1}{39.19846pt}\LT@entry 
    {1}{39.19846pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{41.56651pt}}
\gdef \LT@cxl {\LT@entry 
    {2}{65.39273pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{41.56651pt}}
\gdef \LT@cxli {\LT@entry 
    {2}{65.39273pt}\LT@entry 
    {2}{35.06178pt}\LT@entry 
    {1}{39.19846pt}\LT@entry 
    {1}{39.19846pt}\LT@entry 
    {1}{39.19846pt}\LT@entry 
    {1}{39.19846pt}\LT@entry 
    {1}{39.19846pt}\LT@entry 
    {1}{39.19846pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{41.56651pt}}
\gdef \LT@cxlii {\LT@entry 
    {2}{65.39273pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{41.56651pt}}
\gdef \LT@cxliii {\LT@entry 
    {2}{65.39273pt}\LT@entry 
    {2}{36.98737pt}\LT@entry 
    {1}{39.19846pt}\LT@entry 
    {1}{39.19846pt}\LT@entry 
    {1}{39.19846pt}\LT@entry 
    {1}{39.19846pt}\LT@entry 
    {1}{39.19846pt}\LT@entry 
    {1}{39.19846pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{41.56651pt}}
\gdef \LT@cxliv {\LT@entry 
    {2}{65.39273pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{43.56651pt}\LT@entry 
    {1}{41.56651pt}}
\gdef \LT@cxlv {\LT@entry 
    {1}{156.12572pt}}
\gdef \LT@cxlvi {\LT@entry 
    {1}{156.12572pt}}
\gdef \LT@cxlvii {\LT@entry 
    {1}{161.12572pt}}
\gdef \LT@cxlviii {\LT@entry 
    {1}{156.12572pt}}
\gdef \LT@cxlix {\LT@entry 
    {1}{161.12572pt}}
\gdef \LT@cl {\LT@entry 
    {1}{161.12572pt}}
\gdef \LT@cli {\LT@entry 
    {1}{156.12572pt}}
\gdef \LT@clii {\LT@entry 
    {1}{161.12572pt}}
\gdef \LT@cliii {\LT@entry 
    {1}{112.55336pt}\LT@entry 
    {1}{38.34758pt}\LT@entry 
    {1}{38.38911pt}}
\gdef \LT@cliv {\LT@entry 
    {1}{117.55336pt}\LT@entry 
    {1}{39.778pt}\LT@entry 
    {1}{37.65843pt}}
\gdef \LT@clv {\LT@entry 
    {1}{117.55354pt}\LT@entry 
    {1}{39.778pt}\LT@entry 
    {1}{46.5556pt}}
\gdef \LT@clvi {\LT@entry 
    {1}{127.55336pt}\LT@entry 
    {1}{38.34758pt}\LT@entry 
    {1}{41.55579pt}}
\gdef \LT@clvii {\LT@entry 
    {1}{127.55336pt}\LT@entry 
    {1}{38.34758pt}\LT@entry 
    {1}{37.65843pt}}
\gdef \LT@clviii {\LT@entry 
    {1}{122.55336pt}\LT@entry 
    {1}{38.34758pt}\LT@entry 
    {1}{37.65843pt}}
\gdef \LT@clix {\LT@entry 
    {1}{156.12572pt}}
\gdef \LT@clx {\LT@entry 
    {1}{156.12572pt}}
\gdef \LT@clxi {\LT@entry 
    {1}{156.12572pt}}
\gdef \LT@clxii {\LT@entry 
    {1}{157.24986pt}}
\gdef \LT@clxiii {\LT@entry 
    {1}{180.05627pt}}
\gdef \LT@clxiv {\LT@entry 
    {1}{161.12572pt}}
\gdef \LT@clxv {\LT@entry 
    {1}{166.12572pt}}
\gdef \LT@clxvi {\LT@entry 
    {1}{161.12572pt}}
\gdef \LT@clxvii {\LT@entry 
    {1}{42.70131pt}\LT@entry 
    {1}{227.93158pt}\LT@entry 
    {1}{48.55579pt}\LT@entry 
    {1}{125.34692pt}\LT@entry 
    {1}{41.55579pt}}
\gdef \LT@clxviii {\LT@entry 
    {1}{67.48607pt}\LT@entry 
    {1}{227.93158pt}\LT@entry 
    {1}{45.38911pt}\LT@entry 
    {1}{125.34692pt}\LT@entry 
    {1}{38.38911pt}}
\makeatother

\begin{document}
\frontmatter
\pdfbookmark[-1]{About this deposit}{deposit-about}
\begin{titlepage}
\centering
\vspace*{2.2cm}
{\Large Carl Friedrich Gauss\par}
\vspace{1.2em}
{\Huge Collected Works\par}
\vspace{0.4em}
{\large (Werke)\par}
\vspace{1.4em}
{\LARGE Volume VII\par}
\vspace{0.6em}
{\large G\"ottingen, 1906\par}
\vspace{2em}
{\large Theoretical astronomy: the \emph{Theoria motus corporum coelestium},\\ parabolic motion, the perturbations of Ceres and Pallas,\\ the theory of the Moon, with the editor's remarks\par}
\vspace{2.5em}
{\large \hyperlink{part-orig}{Part I. Original text (Latin, German and French)}\par\medskip \hyperlink{part-en}{Part II. English translation}\par\medskip \hyperlink{part-de}{Part III. Modern German translation}\par}
\vfill
{\small \textbf{AI-transcribed original; AI-translated English and modern German, under the coordination of Floris Alderliefste.}\par\medskip
Original transcription and editable drawings: OpenAI GPT-6 Astra, reasoning effort max; printed pages 561--564: Claude Opus 5.5 (Anthropic), effort xhigh. Translations: GPT-6.1 Sol, OpenAI Codex, reasoning effort max. Comparison of the added pages, the letter forms and this one-document form: Claude Opus 5.5 (Anthropic), effort max.\par\medskip
Gauss's text and the editorial matter of the 1906 edition are in the public domain. Where any rights exist in the AI-produced transcription, translations, corrections and typesetting, they are dedicated to the public domain under CC0~1.0.\par}
\end{titlepage}

\chapter*{Contents}
\markboth{Contents}{Contents}
\noindent\emph{Page numbers here count the pages of this PDF; each part keeps its own page numbers inside.}\par\medskip
\DepositEntry{0}{About this deposit}{deposit-about}
\DepositEntry{-1}{Theorie der Bewegung des Mondes}{part-orig}
\DepositEntry{0}{Werke. Siebenter Band}{orig-werke-cover}
\DepositEntry{0}{Theoria motus corporum coelestium}{orig-theoria-title}
\DepositEntry{0}{Praefatio.}{orig-praefatio}
\DepositEntry{0}{Contenta.}{orig-contenta}
\DepositEntry{0}{Liber primus.}{orig-liber-primus}
\DepositEntry{0}{Liber secundus.}{orig-liber-secundus}
\DepositEntry{0}{Tabulae}{orig-tabulae}
\DepositEntry{0}{Bemerkungen}{orig-bemerkungen}
\DepositEntry{0}{Zusätze zur Theoria motus}{orig-zusaetze-title}
\DepositEntry{0}{Nachlass und Veröffentlichungen}{orig-nachlass-veroeffentlichungen}
\DepositEntry{0}{Zur parabolischen Bewegung}{orig-parabolische-bewegung}
\DepositEntry{0}{Störungen der Ceres}{orig-ceres}
\DepositEntry{0}{Störungen der Pallas}{orig-pallas}
\DepositEntry{0}{Theorie der Bewegung des Mondes}{orig-div-617-0}
\DepositEntry{0}{Modern edition: authorship and sources}{orig-modern-edition-notice}
\DepositEntry{-1}{Theory of the Motion of the Moon}{part-en}
\DepositEntry{0}{Works. Volume VII}{en-werke-cover}
\DepositEntry{0}{Theory of the Motion of Celestial Bodies}{en-theoria-title}
\DepositEntry{0}{Edition and sources}{en-translation-sources}
\DepositEntry{0}{Preface.}{en-praefatio}
\DepositEntry{0}{Contents.}{en-contenta}
\DepositEntry{0}{Book One.}{en-liber-primus}
\DepositEntry{0}{Book Two.}{en-liber-secundus}
\DepositEntry{0}{Tables}{en-tabulae}
\DepositEntry{0}{Remarks}{en-bemerkungen}
\DepositEntry{0}{Additions to the Theoria motus}{en-zusaetze-title}
\DepositEntry{0}{Posthumous papers and publications}{en-nachlass-veroeffentlichungen}
\DepositEntry{0}{On Parabolic Motion}{en-parabolische-bewegung}
\DepositEntry{0}{Perturbations of Ceres}{en-ceres}
\DepositEntry{0}{Perturbations of Pallas}{en-pallas}
\DepositEntry{0}{Theory of the Motion of the Moon}{en-div-617-0}
\DepositEntry{-1}{Theorie der Bewegung des Mondes}{part-de}
\DepositEntry{0}{Werke. Siebenter Band}{de-werke-cover}
\DepositEntry{0}{Theorie der Bewegung der Himmelskörper}{de-theoria-title}
\DepositEntry{0}{Ausgabe und Quellen}{de-translation-sources}
\DepositEntry{0}{Vorwort.}{de-praefatio}
\DepositEntry{0}{Inhalt.}{de-contenta}
\DepositEntry{0}{Erstes Buch.}{de-liber-primus}
\DepositEntry{0}{Zweites Buch.}{de-liber-secundus}
\DepositEntry{0}{Tafeln}{de-tabulae}
\DepositEntry{0}{Bemerkungen}{de-bemerkungen}
\DepositEntry{0}{Zusätze zur Theoria motus}{de-zusaetze-title}
\DepositEntry{0}{Nachlass und Veröffentlichungen}{de-nachlass-veroeffentlichungen}
\DepositEntry{0}{Zur parabolischen Bewegung}{de-parabolische-bewegung}
\DepositEntry{0}{Störungen der Ceres}{de-ceres}
\DepositEntry{0}{Störungen der Pallas}{de-pallas}
\DepositEntry{0}{Theorie der Bewegung des Mondes}{de-div-617-0}

\chapter*{About this deposit}\hypertarget{deposit-about}{}\zlabel{deposit-about}
\markboth{About this deposit}{About this deposit}

\section*{This volume}
Volume~VII of Gauss's collected works (\emph{Carl Friedrich Gauss Werke, Band~VII}, K\"onigliche Gesellschaft der Wissenschaften zu G\"ottingen, 1906; prepared and edited by Brendel in G\"ottingen, as F.~Klein's remarks on the volume say) holds Gauss's theoretical astronomy: the new printing of the \emph{Theoria motus corporum coelestium in sectionibus conicis solem ambientium} (Hamburg, 1809) with its tables and figures and the editor's remarks; the additions to the \emph{Theoria motus} and other supplements on elliptic motion, among them the zodiacs of the heavenly bodies; Gauss's Nachlass and letters on parabolic motion, with the \emph{Tabula nova motus parabolici}; the perturbations of Ceres, by two methods, with the letters and tables; the perturbations of Pallas: the correspondence, the \emph{Exposition d'une nouvelle m\'ethode de calculer les perturbations plan\'etaires}, the special and general perturbations by Jupiter in the calculations of the Nachlass with the tables for them, the perturbations by Saturn computed by Nicolai, and the perturbations by Mars; and the theory of the motion of the Moon in five sections; with the editor's remarks after each division, the corrections and additions, F.~Klein's remarks on the volume, the contents and the publisher's catalogue. This deposit gives the volume three times, in this order:
\begin{itemize}
\item Part I, the original text, Latin, German and French, transcribed from the scan;
\item Part II, an English translation;
\item Part III, a modern German translation.
\end{itemize}
Each part keeps its own title pages and page numbers. The contents page links to each part and its sections, and the PDF opens with its bookmarks, which lead to the same places. Marks of the form \emph{native-NNN} in the source files record where a page of the scan begins.

\section*{Source}
The text follows the copy of the 1906 volume at the G\"ottinger Digitalisierungszentrum, PPN236008730 (\url{https://gdz.sub.uni-goettingen.de/id/PPN236008730}). Where that copy is cut off or unclear, the University of Toronto copy digitized by the Internet Archive (\url{https://archive.org/details/werkehrsgvonderg07gausuoft}) was compared, as the edition notice of Part~I records place by place.

\section*{Who made it}
The transcription, the translations, the corrections and the typesetting are AI-produced:
\begin{itemize}
\item the original-language transcription, its source comparisons and its editable drawings: OpenAI GPT-6 Astra at reasoning effort max;
\item the English and modern German translations: OpenAI Codex, GPT-6.1 Sol at reasoning effort max (October--November 2026), as the series' translation rules record for Volumes I--IX and the repository's translation guide names the model; the readers' own notes say ``AI translation'';
\item printed pages 562--564, which the edition lacked (the second fragment~[11] of the Pallas Nachlass~VI): transcribed by Claude Opus~5.5 (Anthropic) at effort xhigh (Message Batches API), 8~December 2026; the same run transcribed printed pages 173--183 and 384--394, which served in the comparison below;
\item on 9~December 2026: the rest of printed page 561 transcribed; the added pages, and printed pages 173--183 and 384--394, which the edition already held, compared line by line with the G\"ottingen scan and the Toronto copy, and the corrections this found; three letter forms set as printed throughout the volume (the round epsilon, the bold italic capitals of the formulas and the bold article numbers of the \emph{Theoria motus} and the \emph{Exposition}); the same corrections in both translations; and the English and modern German translation of the second fragment~[11]: Claude Opus~5.5 (Anthropic) at effort max;
\item this one-document form for Hexagon, which accepts pdfLaTeX sources only: Claude Opus~5.5 (Anthropic) at effort max, 9~December 2026. The three editions were typeset as separate books; here they are set with pdfLaTeX in Latin Modern, on one page size, with the editions' words unchanged. Nine of the thirteen astronomical signs are set in the wasy fonts, the Sun as the mathematical sign of a dotted circle (as the wasysym package sets it), and the signs of Ceres, Pallas and Juno, which no font of Hexagon's \TeX{} has, come from small PDFs that carry each as text (in DejaVu Sans: DejaVu-LICENSE.txt among the sources); all of them copy as their Unicode characters. The editions on GitHub set them in fonts.
\end{itemize}

\section*{How the editions were made}
\emph{Transcription.} The edition notice of Part~I records, part by part, the readings that the scan does not settle, the comparison witnesses used, and the marks of the copy that were not taken for print. Historical wording, spellings, numerical irregularities and printed references keep the source's sequence; the historical corrections stay separate from the passages they correct.

\emph{Translations.} They were made from Gauss's original-language text, which remains the mathematical source. Passages that Gauss or his editors wrote in German appear in modern German in the German translation, with the historical originals in Part~I; historical editorial contributions keep their authorship and signatures.

\section*{Check state}
The edition notice of Part~I records the comparisons made during the transcription. On 9~December 2026 the added pages (printed pages 561--564) were compared line by line with the G\"ottingen scan and the Toronto copy, and their tables were checked by arithmetic; printed pages 173--183 and 384--394 were compared line by line in the same way; the letter forms were checked on a spread of 43 pages across the volume; and the translation of the second fragment~[11] was read again against its source, sentence by sentence. There has been no complete second pass of the whole volume. Where the binding hides figures and row labels (printed pages 562 and 563), the text gives what is printed and the notes say what is lost; nothing is supplied. Corrections are welcome.

\section*{Human work used}
The translations of the series credit H.~Maser; James Caddall Morehead and Adam Miller Hiltebeitel; and Paul Taylor and Bernard Leak, with the other terminology references below, for their stated roles. Our translations are not attributed to them.

\section*{Rights}
Gauss's text and the editorial matter of the 1906 edition are in the public domain. The AI-produced transcription, translations, corrections and typesetting are dedicated to the public domain under CC0~1.0 (\url{https://creativecommons.org/publicdomain/zero/1.0/}).

\section*{The XeLaTeX editions}
The three editions as separate books with their PDFs, together with the other volumes, are at \url{https://github.com/KokunoYumeto/gauss-collected-works}.

{\raggedright

\selectlanguage{english}
\section*{Translation sources and terminology}
These English and German texts are translated from Gauss's original-language editions. Earlier translations are consulted to standardize mathematical terminology and usage; they are not reproduced as this edition's running text. The original mathematical formulations remain those of Gauss's source.
\begin{itemize}
\item H. Maser, German editor and translator, \emph{Carl Friedrich Gauss' Untersuchungen über höhere Arithmetik}, Berlin: Julius Springer, 1889. Reference for German arithmetical terminology and corresponding passages. \url{https://archive.org/details/carlfriedrichga00gausgoog}
\item James Caddall Morehead and Adam Miller Hiltebeitel, translators, \emph{General Investigations of Curved Surfaces of 1827 and 1825}, Princeton University Library, 1902; Project Gutenberg 36856. Reference for English mathematical terminology and usage. \url{https://www.gutenberg.org/ebooks/36856}
\item Paul Taylor with Bernard Leak, English translation of Gauss's second proof of the fundamental theorem of algebra, 1983. Reference for English mathematical terminology and usage. \url{https://www.paultaylor.eu/misc/gauss.html}
\item Ulrich Görtz, \emph{Algebra}, Wintersemester 2021/22, Section 3.1; \emph{Lineare Algebra II}, Sommersemester 2021, Section 18.4. References for contemporary German terminology. \url{https://math.ug/a-ws2122/sect0006.html} and \url{https://math.ug/la2-ss21/sec-quotient-ring.html}
\item Nikolay Moshchevitin, \emph{Eine Bemerkung über positiv definite quadratische Formen und rationale Punkte}, arXiv:1510.06214v3. Reference for German quadratic-form terminology. \url{https://arxiv.org/abs/1510.06214v3}
\end{itemize}
The geometrical and algebraic references are used for language in their respective subjects. They do not supply replacement text or proofs for these arithmetic papers.
\selectlanguage{ngerman}
\section*{Quellen und Terminologie der Übersetzungen}
Die englischen und deutschen Texte sind aus Gauss' originalsprachlichen Ausgaben übersetzt. Frühere Übersetzungen dienen dem Abgleich der mathematischen Terminologie und des Sprachgebrauchs; ihr Wortlaut wird nicht als fortlaufender Text dieser Ausgabe übernommen. Die mathematischen Formulierungen bleiben die der Originalvorlage. Die oben genannten Übersetzer und Autoren werden für diese terminologische Nutzung gewürdigt.

}

\clearpage
\markboth{}{}
\pagenumbering{arabic}
\renewcommand{\EdPrefix}{orig-}
\pdfbookmark[-1]{Part I. Original text}{orig-edition}
\hypertarget{part-orig}{}\zlabel{part-orig}
\begingroup
\setlength{\parindent}{1.2em}\setlength{\parskip}{0pt plus .3pt}
\setlength{\emergencystretch}{1.4em}
\pagestyle{fancy}\fancyhf{}
\fancyhead[L]{\small THEORIA MOTUS CORPORUM COELESTIUM}
\fancyfoot[C]{\thepage}\GaussNewcommand{\headrulewidth}{.25pt}
\GaussNewcommand{\SourceLeaf}[1]{\hypertarget{native-#1}{}\label{native-#1}}
\GaussNewcommand{\VIIInlineSourceHead}[3]{%
  \par\Needspace{4\baselineskip}\smallskip
  \hbox to\linewidth{%
    \makebox[.125\linewidth][l]{\small #1}%
    \parbox[c]{.75\linewidth}{\centering\small #2}%
    \makebox[.125\linewidth][r]{\small #3}%
  }\nopagebreak[4]\smallskip
}
\GaussNewcommand{\thefootnote}{*)}
\widowpenalty=10000\clubpenalty=10000\displaywidowpenalty=10000
\raggedbottom
\GaussNewcommand{\BareRoot}[2][]{\mathord{{}^{#1}\!\surd}#2}
\makeatletter
\GaussNewcommand{\HistoricalNoteEight}[1]{\begingroup
\GaussNewcommand{\thefootnote}{[*)]}
\long\def\@makefntext##1{\noindent [*)\ ##1}
\footnote{#1}\endgroup}
\makeatother
\makeatletter
\GaussNewcommand{\HistoricalDisplayNoteMark}{\begingroup\GaussNewcommand{\thefootnote}{[*)]}\footnotemark\endgroup}\GaussNewcommand{\HistoricalDisplayNoteText}[1]{\begingroup\GaussNewcommand{\thefootnote}{[*)]}\long\def\@makefntext##1{\noindent [*)\ ##1}\footnotetext{#1}\endgroup\ignorespaces}
\makeatother
\providecommand{\AstroSymbols}{}
\GaussNewcommand{\AscendingNode}{\text{\mdseries\GaussWasy{19}}}
\makeatletter
\GaussNewcommand{\HistoricalNoteDouble}[1]{\begingroup
\GaussNewcommand{\thefootnote}{[**)]}
\long\def\@makefntext##1{\noindent [**)\ ##1}
\footnote{#1}\endgroup}
\makeatother
\GaussNewcommand{\HistoricalNoteDoubleUnbracketed}[1]{\begingroup\GaussNewcommand{\thefootnote}{**)}\footnote{#1}\endgroup}
\makeatletter
\GaussNewcommand{\HistoricalUnmarkedNote}[1]{\begingroup
\GaussNewcommand{\thefootnote}{}
\long\def\@makefntext##1{\noindent ##1}
\footnote{#1}\endgroup\ignorespaces}
\makeatother
\GaussNewcommand{\GaussCurrentLastArticle}{192}
\GaussNewcommand{\GaussCurrentLastTable}{III}
\GaussNewcommand{\GaussCurrentFigureCount}{4}
\GaussNewcommand{\GaussCurrentBemerkungenScope}{the complete Bemerkungen, including both correction lists and Brendel’s closing remarks (through printed page 288)}
\GaussNewcommand{\GaussCurrentLastZusatz}{18}
\GaussNewcommand{\GaussCurrentZusatzRemarksScope}{and their complete editorial Bemerkungen (printed page 322)}
\GaussNewcommand{\GaussCurrentLastParabolicNote}{9}
\GaussNewcommand{\GaussCurrentLastTabulaNovaArticle}{5}
\GaussNewcommand{\GaussCurrentTabulaNovaTableScope}{its complete first numerical part, covering the printed argument values 0–40000, and its complete second numerical part, covering the printed logarithmic argument values 4,600–8,200, and its complete third numerical part, covering the printed descending argument values 40000–0}
\GaussNewcommand{\GaussCurrentPostTabulaNovaScope}{Section [3], Gauss’s letter to Encke of 1815 on the calculation of the table and his letter to Olbers of 16 February 1816, including the printed worked examples and historical notes, and section [4], his letter of 1 April 1843 on calculating large parabolic anomalies, followed by the complete editorial Bemerkungen through printed page 374}
\GaussNewcommand{\GaussCurrentCeresScope}{The part-title Störungen der Ceres, Briefwechsel und Nachlass, first-method heading and complete section [1], containing the letters to Olbers of 12 and 26 October 1802 and to Gerling of 28 December 1815, with the printed numerical comparison table, and complete section [2], Die Störungen der Planeten, with its differential equations and integral expressions for the perturbations, and complete section [3], developing the disturbing function and its coefficients, and complete section [4], calculating the coefficients with the printed numerical example, and complete section [5], integrating the perturbation expressions and their exceptional cases, and complete section [6], deriving the secular variations, and complete section [7], the complete first perturbation method, and all six letters in section [II], tables for the perturbations of Ceres, through printed page 400, followed by the complete letter of 10 May 1805 in section [III. Zweite Methode.], [1], ending on printed page 402, and complete section [2], the reference-plane and latitude-perturbation expressions, and complete section [3], the interpolation formulas and decomposition of a perturbation term, and complete section [4], the numerical calculation and interpolation tables for this term, and complete section [5], integration of the perturbation terms and the printed numerical example, and complete section [6], the letter to Olbers of 2 July 1805 with its perturbation formulas and numerical comparison, through printed page 409, followed by Brendel’s complete editorial Bemerkungen on the unfoliated leaf after page 409}
\GaussNewcommand{\GaussCurrentPallasScope}{The part-title Störungen der Pallas, the heading [I. Briefwechsel.] and all thirty-seven letters of that correspondence section, by Gauss, Olbers, Schumacher, Bessel, Encke, Gerling and Hansen, through Gauss’s letter to Bessel of 21 March 1843, with their historical notes, formulas and numerical comparison tables, followed by the Nachlass heading, title, both English epigraphs and complete introduction to [II.] Exposition d’une nouvelle méthode de calculer les perturbations planétaires, together with Section première, its Milton epigraph and complete Articles 1–6 comprising the complete first section, followed by Section deuxième and complete Articles 7–16 comprising the complete second section, followed by Section troisième, its subtitle and complete Articles 17–20 comprising the complete third section, through printed page 464, followed by the heading and subtitle of Quatrième Section. [Erster Entwurf.] and complete Articles [21.]–[25.] comprising the complete printed first draft of that fourth section, through printed page 469, followed by the heading and subtitle of Quatrième Section. [Zweiter Entwurf.] and complete Articles 21–22 comprising the complete printed second draft of that fourth section, through printed page 472, completing the printed Exposition with both fourth-section drafts, followed by the title and date of Nachlass [III. Specielle Störungen der Pallas durch Jupiter. Erste Rechnung.] and complete historical fragments [1]–[4], with the definitions, perturbation formulas, Pallas elements, two Jupiter element systems, numerical perturbation tables, six opposition comparisons and determination of the normal elements, through printed page 482, followed by the title and date of Nachlass [IV. Specielle Störungen der Pallas durch Jupiter. Zweite Rechnung.] and complete historical fragment [1], with the eight reference epochs, both opening element tables, the complete numerical perturbation tables and seventh-opposition observation, ending on printed page 486 before [2], including its continued table on printed page 487, followed by complete fragment [2], with the seven-opposition comparison, determination of the normal elements and final latitude residuals, through printed page 488, followed by the title, date and complete fragment [1] of Nachlass [V. Allgemeine Störungen der Pallas durch Jupiter. Erste Rechnung.], with the definitions and full perturbation equations, through printed page 491 before [2], followed by complete fragment [2], with the trigonometric coefficient formulas and their successive transformations, through printed page 495, followed by complete fragment [3], with the explicit coefficient formulas for the three cases of twelve, twenty-four and forty-eight divisions, through printed page 500 before [4], followed by complete fragment [4], the numerical determination of the coefficients of a periodic function from forty-eight values, with all intermediate calculations and the complete sine and cosine series, through printed page 504 before [5], followed by complete fragment [5], the trigonometric development of a function of two arguments, with both sampling grids, the coefficient calculations and all final coefficient relations, through printed page 507 before [6], followed by complete fragment [6], the numerical calculation of T, V and W with the orbital elements, all three value tables, all three trigonometric coefficient tables and the closing discussion, through printed page 513 before [7], followed by complete fragment [7], the perturbations of the inclination and longitude of the node, with both expansions of W, the integration formulas, worked logarithmic example, both complete periodic series and secular variations, through printed page 519 before [8], followed by complete fragment [8], the perturbations of the perihelion, with the integration formulas, worked logarithmic example, all eighty-four periodic terms and both pairs of secular values, through printed page 521 before [9], followed by complete fragment [9], the perturbations of the logarithm of the half parameter, with the integration equation, worked logarithmic example, all seventy periodic terms and the closing discussion of the eccentricity, through printed page 522 before [10], followed by complete fragment [10], the perturbations of the half major axis, with the differential relation, worked logarithmic example and all fifty-nine periodic terms, through printed page 524 before [11], followed by complete fragment [11], the first part of the perturbations of the epoch, with the longitude relation, logarithmic example and all fifty-nine periodic terms, through printed page 525 before [12], followed by complete fragment [12], the second part of the perturbations of the epoch, with both equations, the logarithmic example, all sixty-eight periodic terms and the secular values, through printed page 526 before [13], followed by complete fragment [13], the derivation of the mean elements with the osculating-elements table, anomaly rows, logarithmic series and final eccentricity expressions, through printed page 528, completing Erste Rechnung, followed by the title and complete fragment [1] of Nachlass [VI. Allgemeine Störungen der Pallas durch Jupiter. Zweite Rechnung.], with the orbital elements, all twelve halves of the value and trigonometric coefficient tables, and six closing perturbation equations, through printed page 542, followed by complete fragment [2], the calculation of the node and inclination perturbations with both 104-term sine series and secular values, through printed page 545, followed by complete fragment [3], the perihelion perturbations with its integration calculation, 160-term sine series and secular values, through printed page 547, followed by complete fragment [4], the eccentricity perturbations with its integration calculation, 123-term sine series and secular values, through printed page 549, followed by complete fragment [5], the semimajor-axis integration calculation and its two perturbation examples, through printed page 550, followed by complete fragment [6], the first epoch-part integration and its 145-row perturbation table, through printed page 552, followed by complete fragment [7], the second epoch-part integration, its 146-term sine series and secular values, through printed page 554, followed by complete fragment [8], the combined epoch perturbations and their 160-term sine series with secular values, through printed page 556, followed by complete fragment [9], the secular terms of the argument 18 Jupiter minus 7 Pallas, with its differential and integrated expressions, secular values and historical note, through printed page 557, followed by complete fragment [10], strict integration and the oscillation period, through printed page 559, followed by the complete first fragment [11], comparison with eight oppositions, through printed page 561, followed by the second fragment [11], the calculation of the Pallas elements from the first nine oppositions with the general Jupiter perturbations, the improved Jupiter mass and the correction of the inclination and node, printed pages 561–564, followed by the title and date of Nachlass [VII. Tafeln für die Störungen der Pallas durch Jupiter.] and the complete letter [1] to Encke of 5 August 1816, from the unfoliated opening at page 565 position through printed page 567 before [2], followed by complete fragment [2], grouping the perturbation equations and constructing the tables, through printed page 568 before [3], followed by both letters to Encke in [3], dated 7 November 1816 and 3 March 1817, through printed page 571 before [4], followed by complete fragment [4], the fourteen tables A0–A13, through printed page 577 before Nachlass VIII, followed by complete Nachlass VIII [1], the historical introduction to the Saturn perturbations, through printed page 579 before [2], followed by complete Nachlass VIII [2], Nicolai's letter of 19 March 1814, through printed page 581 before [3], followed by complete Nachlass VIII [3], Nicolai's letter of Good Friday 1814, through printed page 582, followed by complete Nachlass VIII [4], Nicolai's letter of 22 April 1814, through printed page 584 before [5], followed by complete Nachlass VIII [5]-[6], Nicolai's three letters of 6 August 1814, 18 March and 17 July 1815, through printed page 586, completing VIII, followed by complete Nachlass IX [1]–[7], the introduction, perturbation tables, interpolation series and coefficient tables for Mars, through printed page 600 before the Bemerkungen, followed by the complete general introduction to the Bemerkungen on the Pallas perturbations, including both Manipel tables, printed pages 601–603, followed by the complete individual notes on [I.]–[V.] on printed pages 603–604 before [VI.], followed by complete notes [VI.]–[IX.] and Brendel’s conclusion, printed pages 604–610, completing the Bemerkungen on the Pallas perturbations, followed by the Moon-theory part title, the complete five printed sections and Brendel’s complete historical editorial remarks through printed page 641, followed by the complete Berichtigungen und Zusätze and F. Klein’s Bemerkungen zum siebenten Bande, both on unnumbered leaves, followed by the complete historical contents and printer imprint, printed pages 644–650, followed by the intervening blank leaf and complete historical publisher catalogue with printer imprint on the final unnumbered leaf}
\GaussNewcommand{\SourceLeaf}[1]{\hypertarget{\EdPrefix native-#1}{}}


\clearpage
\SourceLeaf{002}\pdfbookmark[0]{Werke. Siebenter Band}{orig-werke-cover}\hypertarget{orig-werke-cover}{}\zlabel{orig-werke-cover}
\thispagestyle{empty}
\begin{center}
\vspace*{.8in}
{\Large CARL FRIEDRICH GAUSS}\par\bigskip
{\Huge WERKE}\par\bigskip
{\large SIEBENTER BAND}\par\vspace{.6in}
HERAUSGEGEBEN\par\medskip
VON DER\par\bigskip
{\small KÖNIGLICHEN GESELLSCHAFT DER WISSENSCHAFTEN}\par\medskip
ZU\par\bigskip
{\large GÖTTINGEN}\par\vfill
{\small IN COMMISSION BEI B. G. TEUBNER IN LEIPZIG}\par\medskip
1906.
\end{center}
\clearpage
\SourceLeaf{004}\pdfbookmark[1]{Werke. Band VII.}{orig-half-title}
\thispagestyle{empty}
\begin{center}\vspace*{2.3in}
{\Large CARL FRIEDRICH GAUSS WERKE}\par\bigskip
{\large BAND VII.}
\end{center}
\clearpage
\SourceLeaf{006}\pdfbookmark[1]{Werke. Siebenter Band.}{orig-werke-title}
\thispagestyle{empty}
\begin{center}
{\Large CARL FRIEDRICH GAUSS}\par\bigskip
{\Huge WERKE}\par\bigskip
{\large SIEBENTER BAND.}\par\medskip
\includegraphics[height=2.05in]{orig_gauss_portrait.png}\par\medskip
HERAUSGEGEBEN\par\smallskip
VON DER\par\medskip
{\small KÖNIGLICHEN GESELLSCHAFT DER WISSENSCHAFTEN}\par\smallskip
ZU\par\medskip
{\large GÖTTINGEN.}\par\vfill
{\small IN COMMISSION BEI B. G. TEUBNER IN LEIPZIG.}\par\medskip
1906.
\end{center}
\clearpage
\SourceLeaf{007}
\thispagestyle{empty}
\null
\clearpage
\SourceLeaf{008}\pdfbookmark[0]{Theoria motus corporum coelestium}{orig-theoria-title}\hypertarget{orig-theoria-title}{}\zlabel{orig-theoria-title}
\thispagestyle{empty}
\begin{center}
\vspace*{.3in}
{\LARGE THEORIA}\par\bigskip
{\Large MOTUS CORPORUM}\par\bigskip
{\Large COELESTIUM}\par\bigskip
IN\par\bigskip
{\small SECTIONIBUS CONICIS SOLEM AMBIENTIUM}\par\bigskip
AUCTORE\par\bigskip
{\large CAROLO FRIDERICO GAUSS}\par\bigskip
\rule{.6\linewidth}{.3pt}\par\bigskip
{\small HAMBURGI SUMTIBUS FRID. PERTHES ET I. H. BESSER}\par\medskip
1809.\par\medskip
\rule{.3\linewidth}{.3pt}\par\bigskip
Venditur
\end{center}
{\footnotesize\noindent
\begin{tabular*}{\linewidth}{@{}l@{\extracolsep{\fill}}l@{}}
\textsc{Parisiis} ap. Treuttel \& Würtz. & \textsc{Londini} ap. R. H. Evans.\\
\textsc{Stockholmiae} ap. A. Wiborg. & \textsc{Petropoli} ap. Klostermann.\\
\textsc{Madriti} ap. Sancha. & \textsc{Florentiae} ap. Molini, Landi \& C\raisebox{.2ex}{\scriptsize o}.\\
\end{tabular*}\par\smallskip\noindent
\textsc{Amstelodami} in libraria: Kunst- und Industrie-Comptoir, dicta.\par}

\clearpage
\pdfbookmark[0]{Praefatio.}{orig-praefatio}\hypertarget{orig-praefatio}{}\zlabel{orig-praefatio}
\begin{center}\Large PRAEFATIO.\end{center}
\medskip
\SourceLeaf{010}Detectis legibus motus planetarum \textsc{Kepler}i ingenio non defuerunt subsidia ad singulorum planetarum elementa ex observationibus eruenda. \textsc{Tycho Brahe}, a quo astronomia practica ad fastigium antea ignotum evecta erat, cunctos planetas per longam annorum seriem summa cura tantaque perseverantia observaverat, ut \textsc{Kepler}o talis thesauri dignissimo heredi seligendi tantummodo cura restaret, quae ad scopum quemvis propositum facere viderentur. Nec mediocriter sublevabant hunc laborem motus planetarum medii summa iamdudum praecisione per observationes antiquissimas determinati.

Astronomi, qui post \textsc{Kepler}um conati sunt planetarum orbitas adiumento observationum recentiorum vel perfectiorum adhuc accuratius dimetiri, iisdem vel adhuc maioribus subsidiis adiuti sunt. Neque enim amplius de elementis plane incognitis eliciendis agebatur, sed nota leviter tantum corrigenda arctioribusque limitibus circumscribenda erant.

Principium gravitationis universalis a summo \textsc{Newton} detectum campum plane novum aperuit, legibusque iisdem, quibus quinque planetas regi \textsc{Kepler} expertus fuerat, levi tantum mutatione facta \emph{omnia} corpora coelestia necessario
\SourceLeaf{011}obsequi debere edocuit, quorum quidem motus a vi Solis tantum moderentur. Scilicet observationum testimonio fretus \textsc{Kepler} cuiusvis planetae orbitam ellipsem esse pronunciaverat, in qua areae circa Solem, focum alterum ellipsis occupantem, uniformiter describantur, et quidem ita, ut tempora revolutionum in ellipsibus diversis sint in ratione sesquialtera semiaxium maiorum. Contra \textsc{Newton}, principio gravitationis universalis posito, a priori demonstravit, corpora omnia a Solis vi attractiva gubernata in sectionibus conicis moveri debere, quarum quidem speciem unam, ellipses puta, planetae nobis exhibeant, dum species reliquae, parabolae et hyperbolae, pro aeque possibilibus haberi debeant, modo adsint corpora Solis vi velocitate debita occurrentia; Solem semper focum alterum sectionis conicae tenere; areas, quas corpus idem temporibus diversis circa Solem describat, his temporibus proportionales, areas denique a corporibus diversis, temporibus aequalibus, circa Solem descriptas, esse in ratione subduplicata semiparametrorum orbitarum: postrema harum legum, in motu elliptico cum ultima \textsc{Kepler}i lege identica, ad motum parabolicum hyperbolicumque patet, ad quos haecce applicari nequit, revolutionibus deficientibus. Iam filum repertum, quo ducente labyrinthum motuum cometarum antea inaccessum ingredi licuit. Quod tam feliciter successit, ut omnium cometarum motibus, qui quidem accurate observati essent, explicandis sufficeret unica hypothesis, orbitas parabolas esse. Ita systema gravitationis universalis novos analysi triumphos eosque splendidissimos paraverat; cometaeque usque ad illum diem semper indomiti, vel si devicti videbantur mox seditiosi et rebelles, frena sibi iniici passi, atque ex hostibus hospites redditi, iter suum in tramitibus a calculo delineatis prosequuti sunt, iisdem quibus planetae legibus aeternis religiose obtemperantes.

Iam in determinandis cometarum orbitis parabolicis ex observationibus difficultates suboriebantur longe maiores, quam in determinandis orbitis ellipticis planetarum, inde potissimum, quod cometae per brevius temporis 
\SourceLeaf{012}intervallum visi delectum observationum ad haec vel illa imprimis commodarum non concedebant, sed iis uti geometram cogebant, quas fors obtulerat, ita ut methodos speciales in calculis planetarum adhibitis vix unquam in usum vocare licuerit. Magnus ipse \textsc{Newton}, primus saeculi sui geometra, problematis difficultatem haud dissimulavit, attamen, ceu exspectari poterat, ex hoc quoque certamine victor evasit. Multi post \textsc{Newton}um geometrae eidem problemati operam suam navaverunt, varia utique fortuna, ita tamen, ut nostris temporibus parum desiderandum relictum sit.

Verum enim vero non est praetermittendum, in hoc quoque problemate peropportune difficultatem diminui per cognitionem unius elementi sectionis conicae, quum, per ipsam suppositionem orbitae parabolicae, axis maior infinite magnus statuatur. Quippe omnes parabolae, siquidem situs negligatur, per solam maiorem minoremve distantiam verticis a foco inter se differunt, dum sectiones conicae generaliter spectatae varietatem infinities maiorem admittant. Haud equidem aderat ratio sufficiens, cur cometarum traiectoriae absoluta praecisione parabolicae praesumerentur: quin potius infinite parum probabile censeri debet, rerum naturam unquam tali suppositioni annuisse. Attamen quum constaret, phaenomena corporis coelestis in ellipsi vel hyperbola incedentis, cuius axis maior permagnus sit ratione parametri, prope perihelium perparum discrepare a motu in parabola, cui eadem verticis a foco distantia, differentiamque eo leviorem evadere, quo maior fuerit illa ratio axis ad parametrum; porro quum experientia docuisset, inter motum observatum motumque in orbita parabolica computatum vix unquam maiores differentias remanere, quam quae ipsis observationum erroribus (hic plerumque satis notabilibus) tuto tribui poterant: astronomi apud parabolam subsistendum esse rati sunt. Recte sane, quum omnino deessent subsidia, e quibus, num ullae quantaeve differentiae a parabola adsint, satis certo colligi potuisset. Excipere oportet cometam celebrem \textsc{Halley}anum, qui ellipsem valde oblongam describens in
\SourceLeaf{013}reditu ad perihelium pluries observatus tempus periodicum nobis patefecit: tunc autem axi maiori inde cognito computus reliquorum elementorum vix pro difficiliori habendus est, quam determinatio orbitae parabolicae. Silentio quidem praeterire non possumus, astronomos etiam in nonnullis aliis cometis per tempus aliquanto longius observatis determinationem aberrationis a parabola tentavisse: attamen omnes methodi ad hunc finem propositae vel adhibitae innituntur suppositioni, discrepantiam a parabola haud considerabilem esse, quo pacto in illis tentaminibus ipsa parabola antea iam computata cognitionem approximatam singulorum elementorum (praeter axem maiorem vel tempus revolutionis inde pendens) iam subministravit, levibus tantum mutationibus corrigendam. Praeterea fatendum est, omnia ista tentamina vix unquam aliquid certi decidere valuisse, si forte cometam anni 1770 excipias.

Quamprimum motum planetae novi anno 1781 detecti cum hypothesi parabolica conciliari non posse cognitum est, astronomi orbitam circularem illi adaptare inchoaverunt, quod negotium per calculum perfacilem ac simplicem absolvitur. Fausta quadam fortuna orbita huius planetae mediocriter tantum excentrica erat, quo pacto elementa ·per suppositionem illam eruta saltem approximationem qualemcunque suppeditabant, cui dein determinationem elementorum ellipticorum superstruere licuit. Accedebant plura alia peropportuna. Quippe tardus planetae motus perparvaque orbitae ad planum eclipticae inclinatio non solum calculos longe simpliciores reddebant, methodosque speciales aliis casibus haud accommodandas in usum vocare concedebant, sed metum quoque dissipabant, ne planeta radiis Solis immersus postea quaeritantium curas eluderet (qui metus alias, praesertim si insuper lumen minus vividum fuisset, utique animos turbare potuisset), quo pacto accuratior orbitae determinatio tuto differri poterat, donec ex observationibus frequentioribus magisque remotis eligere liceret, quae ad propositum maxime commodae viderentur.

\SourceLeaf{014}In omnibus itaque casibus, ubi corporum coelestium orbitas ex observationibus deducere oportuit, commoda aderant quaedam haud spernenda methodorum specialium applicationem suadentia vel saltem permittentia, quorum commodorum potissimum id erat, quod per suppositiones hypotheticas cognitionem approximatam quorundam elementorum iamiam acquirere licuerat, antequam calculus elementorum ellipticorum susciperetur. Nihilominus satis mirum videtur, problema generale

\begin{quote}\itshape
Determinare orbitam corporis coelestis, absque omni suppositione hypothetica, ex observationibus tempus haud magnum complectentibus neque adeo delectum, pro applicatione methodorum specialium, patientibus
\end{quote}
\noindent usque ad initium huius saeculi penitus propemodum neglectum esse, vel saltem a nemine serio ac digne tractatum, quum certe theoreticis propter difficultatem atque elegantiam sese commendare potuisset, etiamsi apud practicos de summa eius utilitate nondum constaret. Scilicet invaluerat apud omnes opinio, \emph{impossibilem} esse talem determinationem completam ex observationibus breviori temporis intervallo inclusis, male sane fundata, quum nunc quidem certissimo iam evictum sit, orbitam corporis coelestis ex observationibus bonis paucos tantummodo dies complectentibus, absque ulla suppositione hypothetica, satis approximate iam determinari posse.

Incideram in quasdam ideas, quae ad solutionem problematis magni de quo dixi facere videbantur, mense Septembri a.\ 1801, tunc in labore plane diverso occupatus. Haud raro in tali casu, ne nimis a grata investigatione distrahamur, neglectas interire sinimus idearum associationes, quae attentius examinatae uberrimos fructus ferre potuissent. Forsan et illis ideolis eadem fortuna instabat, nisi peropportune incidissent in tempus, quo nullum sane faustius ad illas conservandas atque fovendas eligi potuisset. Scilicet eodem circiter tempore rumor de planeta novo Ian.\ 1 istius anni in specula Panormitana detecto per omnium ora volitabat, moxque ipsae observationes inde ab
\SourceLeaf{015}epocha illa usque ad 11 Febr. ab astronomo praestantissimo \textsc{Piazzi} institutae ad notitiam publicam pervenerunt. Nullibi sane in annalibus astronomiae occasionem tam gravem reperimus, vixque gravior excogitari posset, ad dignitatem istius problematis luculentissime ostendendam, quam tunc in tanto discrimine urgenteque necessitate, ubi omnis spes, atomum planetariam post annum fere elapsum in coelis inter innumeras stellulas reinveniendi, unice pendebat ab orbitae cognitione satis approximata, solis illis pauculis observationibus superstruenda. Unquamne opportunius experiri potuissem, ecquid valeant ideolae meae ad usum practicum, quam si tunc istis ad determinationem orbitae Cereris uterer, qui planeta inter 41 illos dies geocentrice arcum trium tantummodo graduum descripserat, et post annum elapsum in coeli plaga longissime illinc remota indagari debebat? Prima haecce methodi applicatio facta est mense Oct. 1801, primaque nox serena, ubi planeta ad normam numerorum inde deductorum quaesitus est\footnote{Dec. 7, 1801 a clar. de \textsc{Zach}.}, transfugam observationibus reddidit. Tres alii planetae novi inde ab illo tempore detecti occasiones novas suppeditaverunt methodi efficaciam ac generalitatem examinandi et comprobandi.

Optabant plures astronomi, statim post reinventionem Cereris, ut methodos ad istos calculos adhibitas publici iuris facerem; verum obstabant plura, quominus amicis hisce sollicitationibus tunc morem gererem: negotia alia, desiderium rem aliquando copiosius pertractandi, imprimisque expectatio, continuatam in hac disquisitione occupationem varias solutionis partes ad maius generalitatis, simplicitatis et elegantiae fastigium evecturam esse. Quae spes quum me haud fefellerit, non esse arbitror, cur me huius morae poeniteat. Methodi enim ab initio adhibitae identidem tot tantasque mutationes passae sunt, ut inter modum, quo olim orbita Cereris calculata est, institutionemque
\SourceLeaf{016}in hoc opere traditam vix ullum similitudinis vestigium remanserit. Quamquam vero a proposito meo alienum esset, de cunctis his disquisitionibus paullatim magis magisque perfectis narrationem completam perscribere, tamen in pluribus occasionibus, praesertim quoties de problemate quodam graviori agebatur, methodos anteriores quoque haud omnino supprimendas esse censui. Quin potius praeter problematum principalium solutiones plurima, quae in occupatione satis longa circa motus corporum coelestium in sectionibus conicis vel propter elegantiam analyticam vel imprimis propter usum practicum attentione digniora se mihi obtulerunt, in hoc opere exsequutus sum. Semper tamen vel rebus vel methodis mihi propriis maiorem curam dicavi, nota leviter tantum, quatenusque rerum nexus postulare videbatur, attingens.

Totum itaque opus in duas partes dividitur. In Libro primo evolvuntur relationes inter quantitates, a quibus motus corporum coelestium circa Solem secundum \textsc{Kepler}i leges pendet, et quidem in duabus primis Sectionibus relationes eae, ubi unicus tantum locus per se consideratur, in Sectione tertia et quarta vero eae, ubi plures loci inter se conferuntur. Illae continent expositionem methodorum tum vulgo usitatarum, tum potissimum aliarum illis ni fallor ad usum practicum longe praeferendarum, per quas ab elementis cognitis ad phaenomena descenditur; hae problemata multa gravissima tractant, quae viam ad operationes inversas sternunt. Scilicet quum ipsa phaenomena ex artificiosa intricataque quadam complicatione elementorum componantur, hanc texturae rationem penitius perspexisse oportet, antequam filorum explicationem operisque in elementa sua resolutionem cum spe successus suscipere liceat. Comparantur itaque in Libro primo instrumenta atque subsidia, per quae dein in Libro altero arduum hoc negotium ipsum perficitur: maxima laboris pars tunc iam in eo consistit, ut illa subsidia rite colligantur, ordine apto disponantur et in scopum propositum dirigantur.

Problemata graviora ad maximam partem per exempla idonea illustrata
\SourceLeaf{017}sunt, semper quoties quidem licuit ab observationibus non fictis desumta. Ita non solum methodorum efficaciae maior fiducia conciliabitur, ususque clarius ob oculos ponetur, sed id quoque cautum iri spero, ut nec minus exercitati a studio harum rerum deterreantur, quae procul dubio partem foecundissimam et pulcherrimam astronomiae theoricae constituunt.

Scripsi Gottingae d. 28 Martii 1809.

\clearpage
\SourceLeaf{018}\pdfbookmark[0]{Contenta.}{orig-contenta}\hypertarget{orig-contenta}{}\zlabel{orig-contenta}
\begin{center}
{\Large CONTENTA.}\par\bigskip
{\large LIBER PRIMUS.}\par\medskip
Relationes generales inter quantitates, per quas corporum coelestium motus circa Solem definiuntur.
\end{center}
\noindent\begin{tabular}{@{}p{.18\linewidth}p{.78\linewidth}@{}}
Sectio I. & \emph{Relationes ad locum simplicem in orbita spectantes.}\\[.4em]
Sectio II. & \emph{Relationes ad locum simplicem in spatio spectantes.}\\[.4em]
Sectio III. & \emph{Relationes inter locos plures in orbita.}\\[.4em]
Sectio IV. & \emph{Relationes inter locos plures in spatio.}
\end{tabular}
\begin{center}\bigskip
{\large LIBER SECUNDUS.}\par\medskip
Investigatio orbitarum corporum coelestium ex observationibus geocentricis.
\end{center}
\noindent\begin{tabular}{@{}p{.18\linewidth}p{.78\linewidth}@{}}
Sectio I. & \emph{Determinatio orbitae e tribus observationibus completis.}\\[.4em]
Sectio II. & \emph{Determinatio orbitae e quatuor observationibus, quarum duae tantum completae sunt.}\\[.4em]
Sectio III. & \emph{Determinatio orbitae observationibus quotcunque quam proxime satisfacientis.}\\[.4em]
Sectio IV. & \emph{De determinatione orbitarum, habita ratione perturbationum.}
\end{tabular}
\par\bigskip\noindent\textsc{Tabulae.}

\clearpage
\SourceLeaf{019}\pdfbookmark[0]{Liber primus.}{orig-liber-primus}\hypertarget{orig-liber-primus}{}\zlabel{orig-liber-primus}
\begin{center}
{\Large LIBER PRIMUS.}\par\bigskip
{\large RELATIONES GENERALES INTER QUANTITATES PER QUAS CORPORUM COELESTIUM MOTUS CIRCA SOLEM DEFINIUNTUR.}\par\bigskip
\pdfbookmark[1]{Sectio prima.}{orig-sectio-prima}
{\large SECTIO PRIMA.}\par\medskip
\emph{Relationes ad locum simplicem in orbita spectantes.}\par\bigskip
\pdfbookmark[2]{1.}{orig-article-001}\textbf{1.}
\end{center}
Corporum coelestium motus in hoc opere eatenus tantum considerabimus, quatenus a Solis vi attractiva gubernantur. Excluduntur itaque ab instituto nostro omnes planetae secundarii, excluduntur perturbationes, quas primarii in se invicem exercent, excluditur omnis motus rotatorius. Corpora mota ipsa ut puncta mathematica spectamus, motusque omnes ad normam legum sequentium fieri supponimus, quae igitur pro basi omnium disquisitionum in hoc opere sunt habendae.

I. Motus cuiusvis corporis coelestis perpetuo fit in eodem plano, in quo simul centrum Solis est situm.

II. Traiectoria a corpore descripta est sectio conica focum in centro Solis habens.

III. Motus in ista traiectoria fit ita, ut areae spatiorum in diversis
\SourceLeaf{020}temporum intervallis circa Solem descriptorum hisce intervallis ipsis sint proportionales. Temporibus igitur et spatiis per numeros expressis, spatium quodvis per tempus intra quod describitur divisum quotientem invariabilem suppeditat.

IV. Pro corporibus diversis circa Solem se moventibus horum quotientium quadrata sunt in ratione composita parametrorum orbitis respondentium, atque aggregatorum massae Solis cum massis corporum motorum.

Designando itaque per $2p$ parametrum orbitae, in qua corpus incedit, per $\mu$ quantitatem materiae huius corporis (posita massa Solis $=1$), per $\frac{1}{2}g$ aream quam tempore $t$ circa Solem describit, erit $\frac{g}{t\BareRoot{p}\cdot\BareRoot{(1+\mu)}}$ numerus pro omnibus corporibus coelestibus constans. Quum igitur nihil intersit, quonam corpore ad valorem huius numeri determinandum utamur, e motu terrae eum depromemus, cuius distantiam mediam a Sole pro unitate distantiarum adoptabimus: unitas temporum semper nobis erit dies medius solaris. Denotando porro per $\pi$ rationem circumferentiae circuli ad diametrum, area ellipsis integrae a terra descriptae manifesto erit $\pi\BareRoot{p}$, quae igitur poni debet $=\frac{1}{2}g$, si pro $t$ accipitur annus sideralis, quo pacto constans nostra fit $=\frac{2\pi}{t\BareRoot{(1+\mu)}}$. Ad valorem numericum huius constantis, in sequentibus per $k$ denotandae, explorandum, statuemus, secundum novissimam determinationem, annum sideralem sive $t=365{,}2563835$, massam terrae sive $\mu=\frac{1}{354710}=0{,}000\,0028\,192$, unde prodit

\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[15em][l]{$\log 2\pi$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $0{,}798\,1798\,684$\\[.3em]
\makebox[15em][l]{Compl. $\log t$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $7{,}437\,4021\,852$\\[.3em]
\makebox[15em][l]{Compl. $\log\BareRoot{(1+\mu)}$\hfill .\,.\,.\,.\,.} & $9{,}999\,9993\,878$\\[.3em]
\hline
\makebox[15em][l]{$\log k$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $8{,}235\,5814\,414$\\[.3em]
\multicolumn{1}{c}{$k=$} & $0{,}017\,2020\,9895$
\end{tabular}
\end{center}

\clearpage
\SourceLeaf{020b}
\begin{center}
\pdfbookmark[2]{2.}{orig-article-002}\textbf{2.}
\end{center}
Leges modo expositae ab iis, quas \textsc{Kepler}us noster detexit, aliter non differunt, nisi quod in forma ad omnia sectionum conicarum genera patente exhibitae sunt, actionisque corporis moti in Solem, a qua pendet factor $\BareRoot{(1+\mu)}$, ratio est habita. Si has leges tamquam phaenomena ex innumeris atque indubiis observationibus depromta consideramus, geometria docebit, qualis actio
\SourceLeaf{021}in corpora circa Solem mota ab hoc exerceri debeat, ut ista phaenomena perpetuo producantur. Hoc modo invenitur, Solis actionem in corpora ambientia perinde se exercere, ac si vis attractiva, cuius intensitas quadrato distantiae reciproce proportionalis esset, corpora versus centrum Solis propelleret. Quodsi vero vice versa a suppositione talis vis attractivae tamquam principio proficiscimur, phaenomena illa ut consequentiae necessariae inde derivantur. Hic leges tantum enarravisse sufficiat, quarum nexui cum principio gravitationis hoc loco eo minus opus erit immorari, quum post summum \textsc{Newton} auctores plures hoc argumentum tractaverint, interque eos ill. \textsc{Laplace} in opere perfectissimo, Mécanique Céleste, tali modo, ut nihil amplius desiderandum reliquerit.

\begin{center}
\pdfbookmark[2]{3.}{orig-article-003}\textbf{3.}
\end{center}

Disquisitiones circa motus corporum coelestium, quatenus fiunt in sectionibus conicis, theoriam completam huius curvarum generis neutiquam postulant: quin adeo unica aequatio generalis nobis sufficiet, cui omnia superstruantur. Et quidem maxime e re esse videtur, eam ipsam eligere, ad quam tamquam aequationem characteristicam deferimur, dum curvam secundum attractionis legem descriptam investigamus. Determinando scilicet quemvis corporis locum in orbita sua per distantias $x, y$ a duabus rectis in plano orbitae ductis atque in centro Solis i.\,e. in altero curvae foco sub angulis rectis se secantibus, et denotando insuper corporis distantiam a Sole (positive semper accipiendam) per $r$, habebimus inter $r, x, y$ aequationem linearem $r+\alpha x+\beta y=\gamma$, in qua $\alpha, \beta, \gamma$ quantitates constantes exprimunt, et quidem $\gamma$ quantitatem natura sua semper positivam. Mutando rectarum, ad quas distantiae $x, y$ referuntur, situm per se arbitrarium, si modo sub angulis rectis se intersecare perseverent, manifesto forma aequationis valorque ipsius $\gamma$ non mutabuntur, $\alpha$ et $\beta$ autem alios aliosque valores nanciscentur, patetque, situm illum ita determinari posse, ut $\beta$ evadat $=0$, $\alpha$ autem saltem non negativa. Hoc modo scribendo pro $\alpha, \gamma$ resp. $e, p$, aequatio nostra induit formam $r+ex=p$. Recta, ad quam tunc distantiae $y$ referuntur, \emph{linea apsidum} vocatur, $p$ \emph{semiparameter}, $e$ \emph{excentricitas}; sectio conica denique \emph{ellipsis}, \emph{parabolae} vel \emph{hyperbolae} nomine distinguitur, prout $e$ unitate minor, unitati aequalis, vel unitate maior est.

\SourceLeaf{022}Ceterum facile intelligitur, situm lineae apsidum per conditiones traditas plene determinatum esse, unico casu excepto, ubi tum $\alpha$ tum $\beta$ iam per se erant $=0$; in hoc casu semper fit $r=p$, ad quascunque rectas distantiae $x, y$ referantur. Quoniam itaque habetur $e=0$, curva (quae erit circulus) secundum definitionem nostram ellipsium generi annumeranda est, id vero singulare habet, quod apsidum positio prorsus arbitraria manet, siquidem istam notionem ad hunc quoque casum extendere placet.

\begin{center}
\SourceLeaf{022b}\pdfbookmark[2]{4.}{orig-article-004}\textbf{4.}
\end{center}
Pro distantia $x$ iam angulum $v$ introducamus, qui inter lineam apsidum et rectam a Sole ad corporis locum ductam (\emph{radium vectorem}) continetur, et quidem hic angulus ab ea lineae apsidum parte ubi distantiae $x$ sunt positivae incipiat, versusque eam regionem, quorsum motus corporis dirigitur, crescere supponatur. Hoc modo fit $x=r\cos v$, adeoque formula nostra $r=\frac{p}{1+e\cos v}$, unde protinus derivantur conclusiones sequentes:

I. Pro $v=0$ valor radii vectoris $r$ fit minimum, puta $=\frac{p}{1+e}$: hoc punctum \emph{perihelium} dicitur.

II. Valoribus oppositis ipsius $v$ respondent valores aequales ipsius $r$; quocirca linea apsidum sectionem conicam in duas partes aequales dirimit.

III. In \emph{ellipsi} $r$ inde a $v=0$ continuo crescit, donec valorem maximum $\frac{p}{1-e}$ assequatur in \emph{aphelio} pro $v=180^{0}$; post aphelium eodem modo rursus decrescit, quo ante increverat, donec pro $v=360^{0}$ perihelium denuo attigerit. Lineae apsidum pars perihelio hinc aphelio illinc terminata \emph{axis maior} dicitur; hinc semiaxis maior, qui etiam \emph{distantia media} vocatur, fit $=\frac{p}{1-ee}$; distantia puncti in medio axe iacentis (\emph{centri ellipsis}) a foco erit $\frac{ep}{1-ee}=ea$, denotando per $a$ semiaxem maiorem.

IV. Contra in \emph{parabola} proprie non datur aphelium, sed $r$ ultra omnes limites augetur, quo propius $v$ ad $+180^{0}$ vel $-180^{0}$ accedit. Pro $v=\pm180^{0}$ valor ipsius $r$ fit infinitus, quod indicat, curvam a linea apsidum a parte perihelio opposita non secari. Quare proprie quidem loquendo de axi maiore vel centro curvae sermo esse nequit, sed secundum analyseos usum consuetum per ampliationem formularum in ellipsi inventarum axi maiori valor infinitus tribuitur, centrumque curvae in distantia infinita a foco collocatur.

\SourceLeaf{023}V. In \emph{hyperbola} denique $v$ inter limites adhuc arctiores coërcetur, scilicet inter $v = -(180^0-\psi)$ et $v = +(180^0-\psi)$, denotando per $\psi$ angulum, cuius cosinus $= \frac{1}{e}\cdot$ Dum enim $v$ ad hosce limites appropinquat, $r$ in infinitum crescit; si vero pro $v$ alter horum limitum ipse acciperetur, valor ipsius $r$ infinitus prodiret, quod indicat, hyperbolam a recta ad lineam apsidum angulo $180^0-\psi$ supra vel infra inclinata omnino non secari. Pro valoribus hoc modo exclusis, puta a $180^0-\psi$ usque ad $180^0+\psi$, formula nostra ipsi $r$ valorem negativum assignat; recta scilicet sub tali angulo contra lineam apsidum inclinata ipsa quidem hyperbolam non secat, si vero retro producitur, in alteram hyperbolae partem incidit, quam a prima parte omnino separatam versusque eum focum quem Sol occupat convexam esse constat. Sed in disquisitione nostra, quae ut iam monuimus suppositioni innititur, $r$ sumi positive, ad hanc alteram hyperbolae partem non respiciemus, in qua corpus coeleste tale tantummodo incedere posset, in quod Sol vim non attractivam sed secundum easdem leges repulsivam exerceret. — Proprie itaque loquendo etiam in hyperbola non datur aphelium; pro aphelii analogo id partis aversae punctum, quod in linea apsidum iacet et quod respondet valoribus $v = 180^0$, $r = -\frac{p}{e-1}$, haberi poterit. Quodsi ad instar ellipsis valorem expressionis $\frac{p}{1-ee}$ etiam hic, ubi negativus evadit, semiaxem maiorem hyperbolae dicere lubet, duplum huius quantitatis puncti modo commemorati distantiam a perihelio simulque situm, ei qui in ellipsi locum habet oppositum, indicat. Perinde $\frac{ep}{1-ee}$, i. e. distantia puncti inter haec duo puncta medii (centri hyperbolae) a foco, hic obtinet valorem negativum propter situm oppositum.

\begin{center}
\SourceLeaf{023b}\pdfbookmark[2]{5.}{orig-article-005}\textbf{5.}
\end{center}
Angulum $v$, qui pro parabola intra terminos $-180^0$ et $+180^0$, pro hyperbola intra
$-(180^0-\psi)$ et $+(180^0-\psi)$ coërcetur, pro ellipsi vero circulum integrum periodis
perpetuo renovatis percurrit, corporis moti \emph{anomaliam veram} nuncupamus. Hactenus
quidem omnes fere astronomi anomaliam veram in ellipsi non a perihelio sed ab aphelio
inchoare solebant, contra analogiam parabolae et hyperbolae, ubi aphelium non datur
adeoque a perihelio incipere oportuit: nos analogiam inter omnia sectionum conicarum
genera restituere
\SourceLeaf{024}eo minus dubitavimus, quod astronomi gallici recentissimi exemplo suo iam praeiverunt.

Ceterum expressionis $r = \frac{p}{1+e\cos v}$ formam saepius aliquantulum mutare
convenit; imprimis notentur formae sequentes:
\[
r = \frac{p}{1+e-2e\sin\frac{1}{2}v^2} = \frac{p}{1-e+2e\cos\frac{1}{2}v^2}
\]
\[
r = \frac{p}{(1+e)\cos\frac{1}{2}v^2+(1-e)\sin\frac{1}{2}v^2}\cdot
\]

In parabola itaque habemus $r = \frac{p}{2\cos\frac{1}{2}v^2}$; in hyperbola expressio
sequens imprimis est commoda $r = \frac{p\cos\psi}{2\cos\frac{1}{2}(v+\psi)\cos\frac{1}{2}(v-\psi)}\cdot$

\begin{center}
\SourceLeaf{024b}\pdfbookmark[2]{6.}{orig-article-006}\textbf{6.}
\end{center}
Progredimur iam ad comparationem motus cum \emph{tempore}. Statuendo ut in art. 1
spatium tempore $t$ circa Solem descriptum $= \frac{1}{2}g$, massam corporis moti $= \mu$,
posita massa Solis $= 1$, habemus $g = kt\BareRoot{p}.\BareRoot{(1+\mu)}$. Differentiale
spatii autem fit $= \frac{1}{2}rr\,\mathrm{d}v$, unde prodit $kt\BareRoot{p}.\BareRoot{(1+\mu)}
= \int rr\,\mathrm{d}v$, hoc integrali ita sumto, ut pro $t=0$ evanescat. Haec integratio
pro diversis sectionum conicarum generibus diverso modo tractari debet, quamobrem
singula iam seorsim considerabimus, initiumque ab ELLIPSI faciemus.

Quum $r$ ex $v$ per fractionem determinetur, cuius denominator e duabus partibus
constat, ante omnia hoc incommodum per introductionem quantitatis novae pro $v$
auferemus. Ad hunc finem statuemus $\operatorname{tang}\frac{1}{2}v\BareRoot{\frac{1-e}{1+e}}
= \operatorname{tang}\frac{1}{2}E$, quo pacto formula ultima art. praec. pro $r$ praebet
\[
r = \frac{p\cos\frac{1}{2}E^2}{(1+e)\cos\frac{1}{2}v^2} = p\left(\frac{\cos\frac{1}{2}E^2}{1+e}+\frac{\sin\frac{1}{2}E^2}{1-e}\right) = \frac{p}{1-ee}(1-e\cos E).
\]
Porro fit $\frac{\mathrm{d}E}{\cos\frac{1}{2}E^2} = \frac{\mathrm{d}v}{\cos\frac{1}{2}v^2}\BareRoot{\frac{1-e}{1+e}}$,
adeoque $\mathrm{d}v = \frac{p\,\mathrm{d}E}{r\BareRoot{(1-ee)}}$; hinc
\[
rr\,\mathrm{d}v = \frac{r\,\grave{p}\,\mathrm{d}E}{\BareRoot{(1-ee)}} = \frac{pp}{(1-ee)^{\frac{3}{2}}}(1-e\cos E)\,\mathrm{d}E,
\]
atque integrando
\[
kt\BareRoot{p}.\BareRoot{(1+\mu)} = \frac{pp}{(1-ee)^{\frac{3}{2}}}(E-e\sin E)+\mathrm{Const.}
\]
Quodsi itaque tempus a transitu per perihelium inchoamus, ubi $v=0$, $E=0$
\SourceLeaf{025}adeoque Const. $= 0$, habebimus, propter $\frac{p}{1-ee}=a$,
\[
E-e\sin E = \frac{kt\BareRoot{(1+\mu)}}{a^{\frac{3}{2}}}\cdot
\]

In hac aequatione angulus auxiliaris $E$, qui \emph{anomalia excentrica} dicitur, in
partibus radii exprimi debet. Manifesto autem hunc angulum in gradibus etc. retinere
licet, si modo etiam $e\sin E$ atque $\frac{kt\BareRoot{(1+\mu)}}{a^{\frac{3}{2}}}$ eodem modo
exprimantur; in minutis secundis hae quantitates exprimentur, si per numerum
$206264{,}806$ multiplicantur. Multiplicatione quantitatis posterioris supersedere
possumus, si statim quantitatem $k$ in secundis expressam adhibemus, adeoque, loco
valoris supra dati, statuimus $k = 3548^{\prime\prime}{,}18761$, cuius logarithmus $= 3{,}550\,0065\,746$. —
Hoc modo expressa quantitas $\frac{kt\BareRoot{(1+\mu)}}{a^{\frac{3}{2}}}$ \emph{anomalia
media} vocatur, quae igitur in ratione temporis crescit, et quidem quotidie augmento
$\frac{k\BareRoot{(1+\mu)}}{a^{\frac{3}{2}}}$, quod \emph{motus medius diurnus} dicitur.
Anomaliam mediam per $M$ denotabimus.

\begin{center}
\SourceLeaf{025b}\pdfbookmark[2]{7.}{orig-article-007}\textbf{7.}
\end{center}
In perihelio itaque anomalia vera, anomalia excentrica et anomalia media sunt $= 0$;
crescente dein vera, etiam excentrica et media augentur, ita tamen, ut excentrica minor
maneat quam vera, mediaque minor quam excentrica, usque ad aphelium, ubi omnes tres
simul fiunt $= 180^0$; hinc vero usque ad perihelium excentrica perpetuo est maior quam
vera, mediaque maior quam excentrica, donec in perihelio omnes tres fiant $= 360^0$, sive,
quod eodem redit, omnes iterum $= 0$. Generaliter vero patet, si anomaliae verae $v$
respondeat excentrica $E$ mediaque $M$, verae $360^0-v$ respondere excentricam $360^0-E$
atque mediam $360^0-M$. Differentia inter anomaliam veram et mediam $v-M$ \emph{aequatio
centri} appellatur, quae itaque a perihelio ad aphelium positiva, ab aphelio ad
perihelium negativa est, in perihelio ipso autem et aphelio evanescit. Quum igitur $v$ et
$M$ circulum integrum a $0$ usque ad $360^0$ eodem tempore percurrant, tempus revolutionis
unius, quod et \emph{tempus periodicum} dicitur, in diebus expressum invenitur, dividendo
$360^0$ per motum diurnum $\frac{k\BareRoot{(1+\mu)}}{a^{\frac{3}{2}}}$, unde patet, pro
corporibus diversis circa Solem revolventibus quadrata temporum periodicorum cubis
distantiarum mediarum proportionalia esse, quatenus ipsorum massas, aut potius massarum
inaequalitatem, negligere liceat.

\begin{center}
\SourceLeaf{026}\pdfbookmark[2]{8.}{orig-article-008}\textbf{8.}
\end{center}
Eas iam inter anomalias atque radium vectorem relationes, quae imprimis attentione dignae sunt, colligamus, quarum deductio nemini in analysi trigonometrica vel mediocriter versato difficultates obiicere poterit. Pluribus harum formularum concinnitas maior conciliatur, introducto pro $e$ angulo cuius sinus est $=e$. Quo per $\varphi$ designato, habemus $\BareRoot{(1-ee)}=\cos\varphi$, $\BareRoot{(1+e)}=\cos(45^0-\frac{1}{2}\varphi)\BareRoot{2}$, $\BareRoot{(1-e)}=\cos(45^0+\frac{1}{2}\varphi)\BareRoot{2}$, $\BareRoot{\frac{1-e}{1+e}}=\operatorname{tang}(45^0-\frac{1}{2}\varphi)$, $\BareRoot{(1+e)}+\BareRoot{(1-e)}=2\cos\frac{1}{2}\varphi$, $\BareRoot{(1+e)}-\BareRoot{(1-e)}=2\sin\frac{1}{2}\varphi$. Ecce iam relationes praecipuas inter $a$, $p$, $r$, $e$, $\varphi$, $v$, $E$, $M$.\HistoricalNoteEight{Handschriftliche Bemerkung:]
\[
\begin{gathered}
1=\cos v\cos E+\frac{\sin v\sin E}{\cos\varphi},\\
\cos\varphi=\frac{\sin v\sin E}{1-\cos v\cos E},\\
\sin\varphi=\frac{\cos E-\cos v}{1-\cos v\cos E}\cdot
\end{gathered}
\]
}
\[
\mathrm{I.}\quad p=a\cos\varphi^2
\]
\[
\mathrm{II.}\quad r=\frac{p}{1+e\cos v}
\]
\[
\mathrm{III.}\quad r=a(1-e\cos E)
\]
\[
\mathrm{IV.}\quad \cos E=\frac{\cos v+e}{1+e\cos v},\quad\mathrm{sive}\quad\cos v=\frac{\cos E-e}{1-e\cos E}
\]
\[
\begin{aligned}
\mathrm{V.}\quad\sin\frac{1}{2}E&=\BareRoot{\frac{1}{2}(1-\cos E)}\\
&=\sin\frac{1}{2}v\BareRoot{\frac{1-e}{1+e\cos v}}=\sin\frac{1}{2}v\BareRoot{\frac{r(1-e)}{p}}\\
&=\sin\frac{1}{2}v\BareRoot{\frac{r}{a(1+e)}}
\end{aligned}
\]
\[
\begin{aligned}
\mathrm{VI.}\quad\cos\frac{1}{2}E&=\BareRoot{\frac{1}{2}(1+\cos E)}\\
&=\cos\frac{1}{2}v\BareRoot{\frac{1+e}{1+e\cos v}}=\cos\frac{1}{2}v\BareRoot{\frac{r(1+e)}{p}}\\
&=\cos\frac{1}{2}v\BareRoot{\frac{r}{a(1-e)}}
\end{aligned}
\]
\[
\mathrm{VII.}\quad\operatorname{tang}\frac{1}{2}E=\operatorname{tang}\frac{1}{2}v\operatorname{tang}(45^0-\frac{1}{2}\varphi)
\]
\[
\mathrm{VIII.}\quad\sin E=\frac{r\sin v\cos\varphi}{p}=\frac{r\sin v}{a\cos\varphi}
\]
\[
\begin{aligned}
\mathrm{IX.}\quad r\cos v&=a(\cos E-e)\\
&=2a\cos(\frac{1}{2}E+\frac{1}{2}\varphi+45^0)\cos(\frac{1}{2}E-\frac{1}{2}\varphi-45^0)
\end{aligned}
\]
\[
\begin{aligned}
\mathrm{X.}\quad\sin\frac{1}{2}(v-E)&=\sin\frac{1}{2}\varphi\sin v\BareRoot{\frac{r}{p}}\\
&=\sin\frac{1}{2}\varphi\sin E\BareRoot{\frac{a}{r}}
\end{aligned}
\]
\SourceLeaf{027}
\[
\begin{aligned}
\mathrm{XI.}\quad\sin\frac{1}{2}(v+E)&=\cos\frac{1}{2}\varphi\sin v\BareRoot{\frac{r}{p}}\\
&=\cos\frac{1}{2}\varphi\sin E\BareRoot{\frac{a}{r}}
\end{aligned}
\]
\[
\mathrm{XII.}\quad M=E-e\sin E.
\]

\begin{center}
\SourceLeaf{027b}\pdfbookmark[2]{9.}{orig-article-009}\textbf{9.}
\end{center}
Si perpendiculum e puncto quocunque ellipsis in lineam apsidum demissum retro producitur, usquedum circulo e centro ellipsis radio $a$ descripto occurrat, inclinatio eius radii, qui puncto intersectionis respondet, contra lineam apsidum (simili modo intellecta ut supra pro anomalia vera) anomaliae excentricae aequalis erit, ut nullo negotio ex aequ. IX art. praec. deducitur. Porro patet, $r\sin v$ esse distantiam cuiusque puncti ellipsis a linea apsidum; quae quum per aequ. VIII fiat $= a\cos\varphi\sin E$, maxima erit pro $E = 90^0$, i. e. in centro ellipsis. Haecce distantia maxima, quae fit $= a\cos\varphi = \frac{p}{\cos\varphi} = \BareRoot{ap}$, \emph{semiaxis minor} appellatur. In foco ellipsis, i. e. pro $v = 90^0$, distantia ista manifesto fit $= p$, sive semiparametro aequalis.

\begin{center}
\SourceLeaf{027c}\pdfbookmark[2]{10.}{orig-article-010}\textbf{10.}
\end{center}
Aequationes art. 8 omnia continent, quae ad computum anomaliae excentricae et mediae e vera, vel excentricae et verae e media requiruntur. Pro deducenda excentrica e vera vulgo formula VII adhibetur; plerumque tamen praestat ad hunc finem aequ. X uti, praesertim quoties excentricitas non nimis magna est, in quo casu $E$ per X maiori praecisione computari potest, quam per VII. Praeterea adhibita aequatione X, logarithmus sinus $E$, qui in XII requiritur, protinus per aequationem VIII habetur, quem adhibita VII e tabulis arcessere oporteret; si igitur in illa methodo hic logarithmus etiam e tabulis desumitur, simul calculi recte instituti confirmatio hinc obtinetur. Huiusmodi calculi examina et comprobationes magni semper sunt aestimanda, quibus igitur consulere in omnibus methodis in hoc opere tradendis, ubi quidem commode fieri potest, assiduae nobis ubique curae erit. — Ad maiorem illustrationem exemplum complete calculatum adiungimus.

Data sint $v = 310^0\,55^{\prime}\,29^{\prime\prime}{,}64$, $\varphi = 14^0\,12^{\prime}\,1^{\prime\prime}{,}87$, $\log r = 0{,}3307640$; quaeruntur $p$, $a$, $E$ et $M$.

\SourceLeaf{028}
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[16em][l]{$\log\sin\varphi$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $9{,}389\,7262$\\[.3em]
\makebox[16em][l]{$\log\cos v$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $9{,}816\,2872$\\[.3em]
\hline
 & $9{,}206\,0134$\\[.3em]
\multicolumn{2}{r}{unde $e\cos v=0{,}1606991$}\\[.3em]
\hline
\makebox[16em][l]{$\log(1+e\cos v)$\hfill .\,.\,.\,.\,.\,.} & $0{,}064\,7197$\\[.3em]
\makebox[16em][l]{$\log r$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $0{,}330\,7640$\\[.3em]
\hline
\makebox[16em][l]{$\log p$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $0{,}395\,4837$\\[.3em]
\makebox[16em][l]{$\log\cos\varphi^2$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.} & $9{,}973\,0448$\\[.3em]
\hline
\makebox[16em][l]{$\log a$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $0{,}422\,4389$\\[.3em]
\hline
\makebox[16em][l]{$\log\sin v$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $9{,}878\,2740_n$\footnotemark\\[.3em]
\makebox[16em][l]{$\log\BareRoot{\frac{p}{r}}$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $0{,}032\,3598.5$\\[.3em]
\hline
 & $9{,}845\,9141.5_n$\\[.3em]
\makebox[16em][l]{$\log\sin\frac{1}{2}\varphi$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.} & $9{,}092\,0395$\\[.3em]
\hline
\noalign{\vskip2pt}
\makebox[16em][l]{$\log\sin\frac{1}{2}(v-E)$\hfill .\,.\,.\,.\,.} & $8{,}937\,9536.5_n$\\[.3em]
\end{tabular}
\end{center}
\footnotetext{Litera $n$ logarithmo affixa indicat, numerum cui respondet negativum esse.}

\noindent hinc
\[
\begin{gathered}
\frac{1}{2}(v-E)=-4^0\,58^{\prime}\,22^{\prime\prime}{,}94;\quad v-E=-9^0\,56^{\prime}\,45^{\prime\prime}{,}88;\\
E=320^0\,52^{\prime}\,15^{\prime\prime}{,}52.
\end{gathered}
\]
\noindent Porro fit
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[16em][l]{$\log e$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.} & $9{,}389\,7262$\\[.3em]
\makebox[16em][l]{$\log206264{,}8$\hfill .\,.\,.} & $5{,}314\,4251$\\[.3em]
\hline
\makebox[16em][l]{$\log e$ in sec:\hfill .\,.\,.} & $4{,}704\,1513$\\[.3em]
\makebox[16em][l]{$\log\sin E$\hfill .\,.\,.\,.\,.\,.} & $9{,}800\,0767_n$\\[.3em]
\hline
 & $4{,}504\,2280_n$\\[.3em]
\end{tabular}
\end{center}

\begin{center}
Calculus pro $\log\sin E$ per formulam VIII.
\end{center}
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[16em][l]{$\log\frac{r}{p}\sin v$\hfill .\,.\,.\,.\,.} & $9{,}813\,5543_n$\\[.3em]
\makebox[16em][l]{$\log\cos\varphi$\hfill .\,.\,.\,.\,.\,.} & $9{,}986\,5224$\\[.3em]
\hline
\makebox[16em][l]{$\log\sin E$\hfill .\,.\,.\,.\,.\,.} & $9{,}800\,0767_n$\\[.3em]
\hline
\end{tabular}
\end{center}

\noindent hinc
\[
\begin{gathered}
e\sin E\ \mathrm{in\ secundis}=-31932^{\prime\prime}{,}14=-8^0\,52^{\prime}\,12^{\prime\prime}{,}14\\
\mathrm{atque}\quad M=329^0\,44^{\prime}\,27^{\prime\prime}{,}66.
\end{gathered}
\]
\noindent Per formulam VII calculus pro $E$ ita se haberet:
\begin{center}
\begin{tabular}{@{}ll@{}}
\multicolumn{2}{l}{$\frac{1}{2}v=155^0\,27^{\prime}\,44^{\prime\prime}{,}82$}\\[.3em]
\makebox[16em][l]{$\log\operatorname{tang}\frac{1}{2}v$\hfill .\,.\,.\,.\,.\,.\,.\,.} & $9{,}659\,4579_n$\\[.3em]
\multicolumn{2}{l}{$45^0-\frac{1}{2}\varphi=37^0\,53^{\prime}\,59^{\prime\prime}{,}065$}\\[.3em]
\makebox[16em][l]{$\log\operatorname{tang}(45^0-\frac{1}{2}\varphi)$\hfill .\,.\,.} & $9{,}891\,2427$\\[.3em]
\hline
\noalign{\vskip2pt}
\makebox[16em][l]{$\log\operatorname{tang}\frac{1}{2}E$\hfill .\,.\,.\,.\,.\,.\,.} & $9{,}550\,7006_n$\\[.3em]
\end{tabular}
\end{center}
unde $\frac{1}{2}E=160^0\,26^{\prime}\,7^{\prime\prime}{,}76$ atque $E=320^0\,52^{\prime}\,15^{\prime\prime}{,}52$ ut supra.

\begin{center}
\SourceLeaf{029}\pdfbookmark[2]{11.}{orig-article-011}\textbf{11.}
\end{center}
Problema inversum, celebre sub nomine \emph{problematis} \textsc{Kepler}\emph{i}, scilicet ex anomalia media invenire veram atque radium vectorem, longe frequentioris usus est. Astronomi aequationem centri per seriem infinitam secundum sinus angulorum $M$, $2M$, $3M$ etc. progredientem exhibere solent, quorum sinuum coëfficientes singuli et ipsi sunt series secundum potestates excentricitatis in infinitum excurrentes. Huic formulae pro aequatione centri, quam plures auctores evolverunt, hic immorari eo minus necessarium duximus, quod, nostro quidem iudicio, ad usum practicum, praesertim si excentricitas perparva non fuerit, longe minus idonea est, quam methodus indirecta, quam itaque in ea forma, quae maxime commoda nobis videtur, aliquanto fusius explicabimus.

Aequatio XII, $E = M + e\sin E$, quae ad transcendentium genus referenda est solutionemque per operationes finitas directas non admittit, tentando solvenda est, incipiendo a valore quodam approximato ipsius $E$, qui per methodos idoneas toties repetitas corrigitur, usque dum illi aequationi exacte satisfaciat, i.\,e. vel omni quam tabulae sinuum permittunt praecisione, vel ea saltem, quae ad scopum propositum sufficit. Quodsi hae correctiones haud temere sed per normam tutam atque certam instituuntur, vix ullum discrimen essentiale inter methodum talem indirectam atque solutionem per series adest, nisi quod in illa valor primus incognitae aliquatenus est arbitrarius, quod potius pro lucro habendum, quum valor apte electus correctiones insigniter accelerare permittat. Supponamus, $\varepsilon$ esse valorem approximatum ipsius $E$, atque $x$ correctionem illi adhuc adiiciendam (in secundis expressam), ita ut valor $E = \varepsilon + x$ aequationi nostrae exacte satisfaciat. Computetur $e\sin\varepsilon$ in secundis per logarithmos, quod dum perficitur, simul e tabulis notetur variatio ipsius $\log\sin\varepsilon$ pro $1^{\prime\prime}$ variatione ipsius $\varepsilon$, atque variatio $\log e\sin\varepsilon$ pro variatione unius unitatis in numero $e\sin\varepsilon$; sint hae variationes sine respectu signorum resp. $\lambda$, $\mu$, ubi vix opus est monere, utrumque logarithmum per aeque multas figuras decimales expressum supponi. Quodsi iam $\varepsilon$ ad verum ipsius $E$ valorem tam prope iam accedit, ut variationes logarithmi sinus ab $\varepsilon$ usque ad $\varepsilon+x$, variationesque logarithmi numeri ab $e\sin\varepsilon$ usque ad $e\sin(\varepsilon+x)$ pro uniformibus habere liceat, manifesto statui poterit $e\sin(\varepsilon+x) = e\sin\varepsilon \pm \frac{\lambda x}{\mu}$, signo \SourceLeaf{030}superiori pro quadrante primo et quarto, inferiori pro secundo et tertio valente. Quare quum sit $\varepsilon+x = M+e\sin(\varepsilon+x)$, fit $x = \frac{\mu}{\mu\mp\lambda}(M+e\sin\varepsilon-\varepsilon)$, valorque verus ipsius $E$ sive $\varepsilon+x = M+e\sin\varepsilon \pm \frac{\lambda}{\mu\mp\lambda}(M+e\sin\varepsilon-\varepsilon)$, signis ea qua diximus ratione determinatis. Ceterum facile perspicitur, esse sine respectu signi $\mu:\lambda = 1:e\cos\varepsilon$, adeoque semper $\mu > \lambda$, unde concluditur, in quadrante primo et ultimo $M+e\sin\varepsilon$ iacere inter $\varepsilon$ atque $\varepsilon+x$, in secundo ac tertio vero $\varepsilon+x$ inter $\varepsilon$ atque $M+e\sin\varepsilon$, quae regula attentionem ad signa sublevare potest. Si valor suppositus $\varepsilon$ nimis adhuc a vero aberraverat, quam ut suppositionem supra traditam pro satis exacta habere liceret, certe per hanc methodum invenietur valor multo propior, quo eadem operatio iterum adhuc, pluriesve si opus videtur, repetenda erit. Nullo vero negotio patet, si differentia valoris primi $\varepsilon$ a vero tamquam quantitas ordinis primi spectetur, errorem valoris novi ad ordinem secundum referendum fore, et per operationem iteratam ad ordinem quartum, octavum etc. deprimi. Quo minor insuper fuerit excentricitas, eo velocius correctiones successivae convergent.

\begin{center}
\SourceLeaf{030b}\pdfbookmark[2]{12.}{orig-article-012}\textbf{12.}
\end{center}
Valor approximatus ipsius $E$, a quo calculus incipi possit, plerumque satis obvius erit, praesertim ubi problema pro pluribus valoribus ipsius $M$ solvendum est, e quibus quidam iam absoluti sunt. Deficientibus omnibus aliis subsidiis id saltem constat, quod $E$ inter limites $M$ et $M \pm e$ iacere debet (excentricitate $e$ in secundis expressa, signoque superiori in quadrante primo et secundo, inferiori in tertio et quarto accepto); quocirca pro valore initiali ipsius $E$ vel $M$ vel valor secundum aestimationem qualemcunque auctus seu deminutus adoptari poterit. Vix opus est monere, calculum primum, quoties a valore parum accurato inchoetur, anxia praecisione haud indigere, tabulasque minores quales cel. \textsc{Lalande} curavit, abunde sufficere. Praeterea, ut calculi commoditati consulatur, tales semper valores pro $\varepsilon$ eligentur, quorum sinus e tabulis ipsis absque interpolatione excerpere licet; puta in minutis seu secundorum denariis completis, prout tabulae per singula minuta seu per singulos secundorum denarios progredientes adhibentur. Ceterum modificationes, quas haec praecepta patiuntur, si anguli secundum divisionem novam decimalem exprimantur, quisque sponte evolvere poterit.

\begin{center}
\SourceLeaf{031}\pdfbookmark[2]{13.}{orig-article-013}\textbf{13.}
\end{center}
\emph{Exemplum.} Sit excentricitas eadem quae in exemplo art. 10,
\[
M = 332^0\,28^{\prime}\,54^{\prime\prime}{,}76.
\]
Hic igitur est $\log e$ in secundis $4{,}704\,1513$, adeoque $e=50600^{\prime\prime}=14^0\,3^{\prime}\,20^{\prime\prime}$. Quare quum hic $E$ minor esse debeat quam $M$, statuemus ad calculum primum $\varepsilon=326^0$, unde per tabulas minores fit
\begin{center}
\small
\begin{tabular}{@{}llp{13em}@{}}
\makebox[7em][l]{$\log\sin\varepsilon$\hfill .\,.\,.\,.\,.} & $9{,}74756_n,$ & mutatio pro $1^{\prime}$ .\,.\,.\,.\,. $19$, unde $\lambda=0{,}32$\\[.3em]
\makebox[7em][l]{$\log e$ in sec\hfill .\,.\,.} & $4{,}70415$ & \\
\cline{1-2}
 & $4{,}45171_n$ &
\end{tabular}
\end{center}
\begin{center}
\small
\begin{tabular}{@{}llp{12em}@{}}
\multicolumn{2}{@{}l}{hinc $e\sin\varepsilon=-28295^{\prime\prime}=-7^0\,51^{\prime}\,35^{\prime\prime}$.} & Mutatio logarithmi pro unitate tabulae, quae hic $10$\\
$M+e\sin\varepsilon=$ & $324\ \ 37\ \ 20$ & secundis aequivalet, .\,.\,.\,.\,. $16$; unde $\mu=1{,}6$\\[.3em]
Differt ab $\varepsilon$ .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & $1\ \ 22\ \ 40=4960^{\prime\prime}$. &
\end{tabular}
\end{center}
\noindent Hinc $\frac{0{,}32}{1{,}28}\times4960^{\prime\prime}=1240^{\prime\prime}=20^{\prime}\,40^{\prime\prime}$. Quare valor correctus ipsius $E$ fit $=324^0\,37^{\prime}\,20^{\prime\prime}-20^{\prime}\,40^{\prime\prime}=324^0\,16^{\prime}\,40^{\prime\prime}$, cum quo calculum secundum tabulas maiores repetemus.
\begin{center}
\begin{tabular}{@{}lll@{}}
\makebox[9em][l]{$\log\sin\varepsilon$\hfill .\,.\,.\,.\,.\,.} & $9{,}766\,3058_n$ & $\lambda=29{,}25$\\[.3em]
\makebox[9em][l]{$\log e$\hfill .\,.\,.\,.\,.\,.\,.\,.} & $4{,}704\,1513$ & \\
\cline{1-2}
 & $4{,}470\,4571_n$ & $\mu=147$
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{@{}ll@{}}
\multicolumn{2}{l}{$e\sin\varepsilon=-29543^{\prime\prime}{,}17=-8^0\,12^{\prime}\,23^{\prime\prime}{,}17$}\\[.3em]
$M+e\sin\varepsilon=$ & $324\ \ 16\ \ 31{,}59$\\[.3em]
Differt ab $\varepsilon$ .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & $8{,}41$.
\end{tabular}
\end{center}
\noindent Multiplicata hac differentia per $\frac{\lambda}{\mu-\lambda}=\frac{29{,}25}{117{,}75}$, prodit $2^{\prime\prime}{,}09$, unde valor denuo correctus ipsius $E=324^0\,16^{\prime}\,31^{\prime\prime}{,}59-2^{\prime\prime}{,}09=324^0\,16^{\prime}\,29^{\prime\prime}{,}50$, intra $0^{\prime\prime}{,}01$ exactus.

\begin{center}
\SourceLeaf{031b}\pdfbookmark[2]{14.}{orig-article-014}\textbf{14.}
\end{center}
Pro derivatione anomaliae verae radiique vectoris ex anomalia excentrica aequationes art. 8 plures methodos suppeditant, e quibus praestantissimas explicabimus.

\SourceLeaf{032}I. Secundum methodum vulgarem $v$ per aequationem VII, atque tunc $r$ per aequationem II determinantur; hoc modo exemplum art. praec. ita se habet, retinendo pro $p$ valorem in art. 10 traditum:
\begin{center}
\begin{tabular}{@{}ll@{}}
\multicolumn{2}{l}{$\frac{1}{2}E=162^0\,8^{\prime}\,14^{\prime\prime}{,}75$}\\[.3em]
\makebox[16em][l]{$\log\operatorname{tang}\frac{1}{2}E$\hfill .\,.\,.\,.\,.\,.} & $9{,}508\,2198_n$\\[.3em]
\makebox[16em][l]{$\log\operatorname{tang}(45^0-\frac{1}{2}\varphi)$\hfill .\,.} & $9{,}891\,2427$\\[.3em]
\hline\noalign{\vskip2pt}
\makebox[16em][l]{$\log\operatorname{tang}\frac{1}{2}v$\hfill .\,.\,.\,.\,.\,.\,.} & $9{,}616\,9771_n$\\[.3em]
\multicolumn{2}{l}{$\frac{1}{2}v=157^0\,30^{\prime}\,41^{\prime\prime}{,}50$}\\[.3em]
\multicolumn{2}{l}{$v=315\ \ 1\ \ 23{,}00$}\\[.3em]
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[16em][l]{$\log e$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $9{,}389\,7262$\\[.3em]
\makebox[16em][l]{$\log\cos v$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $9{,}849\,6597$\\[.3em]
\hline
 & $9{,}239\,3859$\\[.3em]
$e\cos v=$ & $0{,}173\,5345$\\[.3em]
\hline
\makebox[16em][l]{$\log p$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $0{,}395\,4837$\\[.3em]
\makebox[16em][l]{$\log(1+e\cos v)$\hfill .\,.\,.\,.\,.} & $0{,}069\,4959$\\[.3em]
\hline
\makebox[16em][l]{$\log r$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $0{,}325\,9878$\\[.3em]
\end{tabular}
\end{center}

II. Brevior est methodus sequens, siquidem plures loci calculandi sunt, pro quibus logarithmos constantes quantitatum $\BareRoot{(a(1+e))}$, $\BareRoot{(a(1-e))}$ semel tantum computare oportet. Ex aequationibus V et VI habetur
\[
\begin{gathered}
\sin\frac{1}{2}v\cdot\BareRoot{r}=\sin\frac{1}{2}E\BareRoot{(a(1+e))}\\[.5em]
\cos\frac{1}{2}v\cdot\BareRoot{r}=\cos\frac{1}{2}E\BareRoot{(a(1-e))},
\end{gathered}
\]
unde $\frac{1}{2}v$ atque $\log\BareRoot{r}$ expedite determinantur. Generaliter nimirum, quoties habetur $P\sin Q=A$, $P\cos Q=B$, invenitur $Q$ per formulam $\operatorname{tang}Q=\frac{A}{B}$, atque tunc $P$ per hanc $P=\frac{A}{\sin Q}$, vel per $P=\frac{B}{\cos Q}$: priorem adhibere praestat, quando $\sin Q$ est maior quam $\cos Q$; posteriorem, quando $\cos Q$ maior est quam $\sin Q$. Plerumque problemata, in quibus ad tales aequationes pervenitur (qualia in hoc opere frequentissime occurrent), conditionem implicant, quod $P$ esse debet quantitas positiva; tunc dubium, utrum $Q$ inter $0$ et $180^0$ an inter $180^0$ et $360^0$ accipere oporteat, sponte hinc tollitur. Si vero talis conditio non adest, haec determinatio arbitrio nostro relinquitur.

In exemplo nostro habemus $e=0{,}245\,3162$
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[16em][l]{$\log\sin\frac{1}{2}E$\hfill .\,.\,.\,.\,.\,.} & $9{,}486\,7632$\\[.3em]
\makebox[16em][l]{$\log\BareRoot{(a(1+e))}$\hfill .\,.\,.} & $0{,}258\,8593$\\[.3em]
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[16em][l]{$\log\cos\frac{1}{2}E$\hfill .\,.\,.\,.\,.\,.} & $9{,}978\,5434_n$\\[.3em]
\makebox[16em][l]{$\log\BareRoot{(a(1-e))}$\hfill .\,.\,.} & $0{,}150\,1020$\\[.3em]
\end{tabular}%
\end{center}

III. His methodis tertiam adiicimus, quae aeque fere expedita est ac secunda, sed praecisione, si ultima desideretur, isti plerumque praeferenda. Scilicet primo determinatur $r$ per aequationem III, ac dein $v$ per X. Ecce exemplum nostrum hoc modo tractatum:
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[16em][l]{$\log e$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $9{,}389\,7262$\\[.3em]
\makebox[16em][l]{$\log\cos E$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.} & $9{,}909\,4637$\\[.3em]
\hline
 & $9{,}299\,1899$\\[.3em]
$e\cos E=$ & $0{,}199\,1544$\\[.3em]
\hline
\makebox[16em][l]{$\log a$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $0{,}422\,4389$\\[.3em]
\makebox[16em][l]{$\log(1-e\cos E)$\hfill .\,.\,.\,.} & $9{,}903\,5488$\\[.3em]
\hline
\makebox[16em][l]{$\log r$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $0{,}325\,9877$\\[.3em]
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[16em][l]{$\log\sin E$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.} & $9{,}766\,3366_n$\\[.3em]
\makebox[16em][l]{$\log\BareRoot{(1-e\cos E)}$\hfill .\,.\,.} & $9{,}951\,7744$\\[.3em]
\hline
 & $9{,}814\,5622_n$\\[.3em]
\makebox[16em][l]{$\log\sin\frac{1}{2}\varphi$\hfill .\,.\,.\,.\,.\,.\,.\,.} & $9{,}092\,0395$\\[.3em]
\hline\noalign{\vskip2pt}
\makebox[16em][l]{$\log\sin\frac{1}{2}(v-E)$\hfill .\,.\,.\,.} & $8{,}906\,6017_n$\\[.3em]
\multicolumn{2}{l}{$\frac{1}{2}(v-E)=-4^0\,37^{\prime}\,33^{\prime\prime}{,}24$}\\[.3em]
\multicolumn{2}{l}{$v-E=-9\ \ 15\ \ 6{,}48$}\\[.3em]
\multicolumn{2}{l}{$v=315\ \ 1\ \ 23{,}02$}\\[.3em]
\end{tabular}
\end{center}

Ad calculum confirmandum formula VIII vel XI percommoda est, praesertim, si $v$ et $r$ per methodum tertiam determinatae sunt. Ecce calculum:
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[16em][l]{$\log\frac{a}{r}\sin E$\hfill .\,.\,.\,.\,.} & $9{,}862\,7878_n$\\[.3em]
\makebox[16em][l]{$\log\cos\varphi$\hfill .\,.\,.\,.\,.\,.\,.} & $9{,}986\,5224$\\[.3em]
\hline
 & $9{,}849\,3102_n$\\[.3em]
\makebox[16em][l]{$\log\sin v$\hfill .\,.\,.\,.\,.\,.\,.} & $9{,}849\,31\overset{\scriptscriptstyle\text{‘}}{0}2_n$\\[.3em]
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[16em][l]{$\log\sin E\BareRoot{\frac{a}{r}}$\hfill .\,.\,.\,.\,.} & $9{,}814\,5622_n$\\[.3em]
\makebox[16em][l]{$\log\cos\frac{1}{2}\varphi$\hfill .\,.\,.\,.\,.\,.} & $9{,}996\,6567$\\[.3em]
\hline
 & $9{,}811\,2189_n$\\[.3em]
\makebox[16em][l]{$\log\sin\frac{1}{2}(v+E)$\hfill .\,.\,.} & $9{,}811\,2189_n$\\[.3em]
\end{tabular}
\end{center}

\begin{center}
\hypertarget{orig-native-033-article015}{}\pdfbookmark[2]{15.}{orig-article-015}\textbf{15.}
\end{center}
Quum anomalia media $M$, ut vidimus, per $v$ et $\varphi$ complete determinata sit, sicuti $v$ per $M$ et $\varphi$, patet, si omnes tres quantitates simul ut variabiles spectentur, inter ipsarum variationes differentiales aequationem conditionalem locum habere debere, cuius investigatio haud superflua erit. Differentiando \SourceLeaf{034}primo aequationem VII art. 8, prodit $\frac{\mathrm{d}E}{\sin E}=\frac{\mathrm{d}v}{\sin v}-\frac{\mathrm{d}\varphi}{\cos\varphi}$; differentiando perinde aequationem XII, fit $\mathrm{d}M=(1-e\cos E)\mathrm{d}E-\sin E\cos\varphi\,\mathrm{d}\varphi$. Eliminando ex his aequationibus differentialibus $\mathrm{d}E$, obtinemus
\[
\mathrm{d}M=\frac{\sin E(1-e\cos E)}{\sin v}\,\mathrm{d}v-\left(\sin E\cos\varphi+\frac{\sin E(1-e\cos E)}{\cos\varphi}\right)\mathrm{d}\varphi
\]
sive substituendo pro $\sin E$, $1-e\cos E$ valores suos ex aequatt. VIII, III
\[
\mathrm{d}M=\frac{r r}{a a\cos\varphi}\,\mathrm{d}v-\frac{r(r+p)\sin v}{a a\cos\varphi^2}\,\mathrm{d}\varphi
\]
sive denique, exprimendo utrumque coëfficientem per $v$ et $\varphi$ tantum,
\[
\mathrm{d}M=\frac{\cos\varphi^3}{(1+e\cos v)^2}\,\mathrm{d}v-\frac{(2+e\cos v)\sin v\cos\varphi^2}{(1+e\cos v)^2}\,\mathrm{d}\varphi.
\]
Vice versa considerando $v$ tamquam functionem quantitatum $M$, $\varphi$, aequatio hancce formam obtinet:
\[
\mathrm{d}v=\frac{a a\cos\varphi}{r r}\,\mathrm{d}M+\frac{(2+e\cos v)\sin v}{\cos\varphi}\,\mathrm{d}\varphi
\]
sive introducendo $E$ pro $v$\,\raisebox{-.35ex}{.}
\[
\mathrm{d}v=\frac{a a\cos\varphi}{r r}\,\mathrm{d}M+\frac{a a}{r r}(2-e\cos E-e e)\sin E\,\mathrm{d}\varphi.
\]

\begin{center}
\hypertarget{orig-native-034-article016}{}\pdfbookmark[2]{16.}{orig-article-016}\textbf{16.}
\end{center}
Radius vector $r$ per $v$ et $\varphi$ vel per $M$ et $\varphi$ plene nondum determinatus est, sed insuper a $p$ vel $a$ pendet; constabit igitur eius differentiale tribus membris. Per differentiationem aequationis II art. 8 nanciscimur
\[
\frac{\mathrm{d}r}{r}=\frac{\mathrm{d}p}{p}+\frac{e\sin v}{1+e\cos v}\,\mathrm{d}v-\frac{\cos\varphi\cos v}{1+e\cos v}\,\mathrm{d}\varphi.
\]
Statuendo hic $\frac{\mathrm{d}p}{p}=\frac{\mathrm{d}a}{a}-2\operatorname{tang}\varphi\,\mathrm{d}\varphi$ (quod sequitur e differentiatione aequ. I), exprimendoque secundum art. praec. $\mathrm{d}v$ per $\mathrm{d}M$ et $\mathrm{d}\varphi$, prodit post debitas reductiones
\[
\frac{\mathrm{d}r}{r}=\frac{\mathrm{d}a}{a}+\frac{a}{r}\operatorname{tang}\varphi\sin v\,\mathrm{d}M-\frac{a}{r}\cos\varphi\cos v\,\mathrm{d}\varphi
\]
sive
\[
\mathrm{d}r=\frac{r}{a}\,\mathrm{d}a+a\operatorname{tang}\varphi\sin v\,\mathrm{d}M-a\cos\varphi\cos v\,\mathrm{d}\varphi.
\]

Ceterum hae formulae, sicut eae quas in art. praec. evolvimus, suppositioni innituntur, $v$, $\varphi$ et $M$ sive potius $\mathrm{d}v$, $\mathrm{d}\varphi$ et $\mathrm{d}M$ in partibus radii \SourceLeaf{035}exprimi. Quodsi igitur variationes angulorum $v$, $\varphi$, $M$ in secundis exprimere placet: vel eas formularum partes quae $\mathrm{d}v$, $\mathrm{d}\varphi$ aut $\mathrm{d}M$ implicant, per $206264{,}8$ dividere oportet, vel eas, quae continent $\mathrm{d}r$, $\mathrm{d}p$ aut $\mathrm{d}a$, per eundem numerum multiplicare. Formulae igitur art. praec., quae hoc respectu sunt homogeneae, mutatione opus non habebunt.

\begin{center}
\hypertarget{orig-native-035-article017}{}\pdfbookmark[2]{17.}{orig-article-017}\textbf{17.}
\end{center}
De indagatione \emph{aequationis centri maximae} pauca adiecisse haud poenitebit. Primo sponte obvium est, differentiam inter anomaliam excentricam et mediam maximum esse pro $E=90^0$, ubi fit $=e$ (in gradibus etc. exprimenda); radius vector in hoc puncto est $=a$, unde $v=90^0+\varphi$, adeoque aequatio centri tota $=\varphi+e$, quae tamen hic non est maximum, quoniam differentia inter $v$ et $E$ adhuc ultra $\varphi$ crescere potest. \emph{Haecce} differentia fit maximum pro $\mathrm{d}(v-E)=0$ sive pro $\mathrm{d}v=\mathrm{d}E$, ubi excentricitas manifesto ut constans spectanda est. Qua suppositione quum generaliter fiat $\frac{\mathrm{d}v}{\sin v}=\frac{\mathrm{d}E}{\sin E}$, patet, in eo puncto, ubi differentia inter $v$ et $E$ maximum est, esse debere $\sin v=\sin E$; unde erit, per aequatt. VIII, III,
\[
r=a\cos\varphi
\]
\[
e\cos E=1-\cos\varphi
\]
sive
\[
\cos E=+\operatorname{tang}\frac{1}{2}\varphi.
\]
Perinde invenitur $\cos v=-\operatorname{tang}\frac{1}{2}\varphi$, quapropter erit\footnote{Ad ea maxima, quae inter aphelium et perihelium iacent, non opus est respicere, quum manifesto ab iis, quae inter perihelium et aphelium sita sunt, in signis tantum differant.}
\[
v=90^0+\operatorname{arc.}\sin\operatorname{tang}\frac{1}{2}\varphi
\]
\[
E=90^0-\operatorname{arc.}\sin\operatorname{tang}\frac{1}{2}\varphi;
\]
hinc porro $\sin E=\BareRoot{(1-\operatorname{tang}\frac{1}{2}\varphi^2)}=\frac{\BareRoot{\cos\varphi}}{\cos\frac{1}{2}\varphi}$, ita ut aequatio centri tota in hoc puncto fiat
\[
=2\operatorname{arc.}\sin\operatorname{tang}\frac{1}{2}\varphi+2\sin\frac{1}{2}\varphi\cdot\BareRoot{\cos\varphi}
\]
parte secunda in gradibus etc. expressa.

In eo denique puncto, ubi tota aequatio centri ipsa maximum est, fieri debet $\mathrm{d}v=\mathrm{d}M$, adeoque, secundum art. 15, $r=a\BareRoot{\cos\varphi}$; hinc fit
\SourceLeaf{036}
\[
\cos v=-\frac{1-\cos\varphi^{\frac{3}{2}}}{e}
\]
\[
\cos E=\frac{1-\BareRoot{\cos\varphi}}{e}=\frac{1-\cos\varphi}{e(1+\BareRoot{\cos\varphi})}=\frac{\operatorname{tang}\frac{1}{2}\varphi}{1+\BareRoot{\cos\varphi}},
\]
per quam formulam $E$ ultima praecisione determinare licet. Inventa $E$, erit per aequ. X, XII aequatio centri $=2\operatorname{arc.}\sin\frac{\sin\frac{1}{2}\varphi\sin E}{\BareRoot[4]{\cos\varphi}}+e\sin E$\HistoricalNoteEight{Handschriftliche Bemerkung:] $\sin E=\BareRoot{\frac{\cos\varphi+2\BareRoot{\cos\varphi}+\cos\varphi^{\frac{3}{2}}}{(1+\BareRoot{\cos\varphi})(1+\cos\varphi)}},$ Aequatio centri $=2\operatorname{arc.}\sin\BareRoot{\left(\frac{1}{1+\cos\varphi}-\frac{\BareRoot[4]{(1-e e)}}{2}\right)}+e\sin E=\operatorname{arc.}\cos\frac{-1+\BareRoot{\cos\varphi}+\cos\varphi+\cos\varphi^{\frac{3}{2}}}{1+\cos\varphi}+e\sin E=\operatorname{arc.}\sin(\operatorname{tg}\frac{1}{2}\varphi^2\operatorname{tg}E)+e\sin E.$}. Expressioni aequationis centri maximae per seriem secundum potestates excentricitatis progredientem, quam plures auctores tradiderunt, hic non immoramur. Ut exemplum habeatur, conspectum trium maximorum, quae hic contemplati sumus, pro Iunone adiungimus, ubi excentricitas secundum elementa novissima $=0{,}255\,4996$ supposita est.
\begin{center}
\footnotesize
\setlength{\tabcolsep}{3pt}
\GaussNewcommand{\arraystretch}{1.3}
\begin{tabular}{|c|c|c|c|c|}
\hline
Maximum & $E\quad\text{·}$ & $E-M$ & $v-E$ & $v-M$\\
\hline
$E-M$ & $90^0\ 0^{\prime}\ 0^{\prime\prime}$ & $14^0\,38^{\prime}\,20^{\prime\prime}{,}57$ & $14^0\,48^{\prime}\,11^{\prime\prime}{,}48$ & $29^0\,26^{\prime}\,32^{\prime\prime}{,}05$\\
$v-E$ & $82\ \ 32\ \ 9$ & $14\ \ 30\ \ 54{,}01$ & $14\ \ 55\ \ 41{,}79$ & $29\ \ 26\ \ 35{,}80$\\
$v-M$ & $86\ \ 14\ \ 40$ & $14\ \ 36\ \ 27{,}39$ & $14\ \ 53\ \ 49{,}57$ & $29\ \ 30\ \ 16{,}96$\\
\hline
\end{tabular}
\end{center}

\begin{center}
\hypertarget{orig-native-036-article018}{}\pdfbookmark[2]{18.}{orig-article-018}\textbf{18.}
\end{center}
In PARABOLA anomalia excentrica, anomalia media atque motus medius fierent $=0$; hic igitur istae notiones comparationi motus cum tempore inservire nequeunt. Attamen in parabola angulo auxiliari ad integrandum $r r\,\mathrm{d}v$ omnino opus non habemus; fit enim
\[
\begin{aligned}
r r\,\mathrm{d}v&=\frac{p p\,\mathrm{d}v}{4\cos\frac{1}{2}v^4}=\frac{p p\,\mathrm{d}\operatorname{tang}\frac{1}{2}v}{2\cos\frac{1}{2}v^2}\\
&=\frac{1}{2}p p(1+\operatorname{tang}\frac{1}{2}v^2)\,\mathrm{d}\operatorname{tang}\frac{1}{2}v
\end{aligned}
\]
adeoque $\int r r\,\mathrm{d}v=\frac{1}{2}p p(\operatorname{tang}\frac{1}{2}v+\frac{1}{3}\operatorname{tang}\frac{1}{2}v^3)+\mathrm{Const.}$ Si tempus a transitu per perihelium incipere supponitur, Constans fit $=0$; habetur itaque
\[
\operatorname{tang}\frac{1}{2}v+\frac{1}{3}\operatorname{tang}\frac{1}{2}v^3=\frac{2t k\BareRoot{(1+\mu)}}{p^{\frac{3}{2}}},
\]
\SourceLeaf{037}per quam formulam $t$ ex $v$, atque $v$ ex $t$ derivare licet, simulac $p$ et $\mu$ sunt cognitae. Pro $p$ inter elementa parabolica radius vector in perihelio qui est $\frac{1}{2}p$ exhiberi, massaque $\mu$ omnino negligi solet. Vix certe unquam possibile erit, massam corporis talis, cuius orbita tamquam parabola computatur, determinare, reveraque omnes cometae per optimas recentissimasque observationes densitatem atque massam tam exiguam habere videntur, ut haec insensibilis censeri tutoque negligi possit.

\begin{center}
\hypertarget{orig-native-037-article019}{}\pdfbookmark[2]{19.}{orig-article-019}\textbf{19.}
\end{center}
Solutio problematis, ex anomalia vera deducere tempus, multoque adhuc magis solutio problematis inversi, magnopere abbreviari potest per tabulam auxiliarem, qualis in pluribus libris astronomicis reperitur. Longe vero commodissima est tabula \textsc{Barker}iana, quae etiam operi egregio cel. \textsc{Olbers} (\emph{Abhandlung über die leichteste und bequemste Methode die Bahn eines Cometen zu berechnen}, Weimar 1797.) annexa est. Continet ea pro omnibus anomaliis veris a 0 usque ad $180^0$ per singula 5 minuta valorem expressionis $75\operatorname{tang}\frac{1}{2}v+25\operatorname{tang}\frac{1}{2}v^3$ sub nomine \emph{motus medii}. Si itaque tempus desideratur anomaliae verae $v$ respondens, dividere oportebit motum medium e tabula argumento $v$ excerptum per $\frac{150k}{p^{\frac{3}{2}}}$, quae quantitas \emph{motus medius diurnus} dicitur; contra si e tempore anomalia vera computanda est, illud in diebus expressum per $\frac{150k}{p^{\frac{3}{2}}}$ multiplicabitur, ut motus medius prodeat, quo anomaliam respondentem e tabula sumere licebit. Ceterum manifesto valori negativo ipsius $v$ motus medius tempusque idem sed negative sumtum respondet: eadem igitur tabula anomaliis negativis et positivis perinde inservit. Si pro $p$ distantia in perihelio $\frac{1}{2}p=q$ uti malumus, motus medius diurnus exprimitur per $\frac{k\BareRoot{2812{,}5}}{q^{\frac{3}{2}}}$, ubi factor constans $k\BareRoot{2812{,}5}$ fit $=0{,}912\,2790\,61$, ipsiusque logarithmus $9{,}960\,1277\,069$. — Inventa anomalia $v$ radius vector determinabitur per formulam iam supra traditam $r=\frac{q}{\cos\frac{1}{2}v^2}\cdot$

\begin{center}
\hypertarget{orig-native-037-article020}{}\pdfbookmark[2]{20.}{orig-article-020}\textbf{20.}
\end{center}
Per differentiationem aequationis $\operatorname{tang}\frac{1}{2}v+\frac{1}{3}\operatorname{tang}\frac{1}{2}v^3=2t k p^{-\frac{3}{2}}$, si omnes quantitates $v,t,p$ ceu variabiles tractantur, prodit
\[
\frac{\mathrm{d}v}{2\cos\frac{1}{2}v^4}=2k p^{-\frac{3}{2}}\,\mathrm{d}t-3t k p^{-\frac{5}{2}}\,\mathrm{d}p
\]
sive
\[
\mathrm{d}v=\frac{k\BareRoot{p}}{r r}\,\mathrm{d}t-\frac{3t k}{2r r\BareRoot{p}}\,\mathrm{d}p.
\]
\SourceLeaf{038}Si variationes anomaliae $v$ in secundis expressae desiderantur, etiam ambae partes ipsius $\mathrm{d}v$ hoc modo exprimendae sunt, i. e. pro $k$ valorem in art. 6 traditum $3548^{\prime\prime}{,}188$ accipere oportet. Quodsi insuper pro $p$ introducatur $\frac{1}{2}p=q$, formula ita se habebit
\[
\mathrm{d}v=\frac{k\BareRoot{2q}}{r r}\,\mathrm{d}t-\frac{3k t}{r r\BareRoot{2q}}\,\mathrm{d}q,
\]
ubi logarithmi constantes adhibendi sunt $\log k\BareRoot{2}=3{,}700\,5215\,724$,\\ $\log 3k\BareRoot{\frac{1}{2}}=3{,}876\,6128\,315$.

Porro differentiatio aequationis $r=\frac{p}{2\cos\frac{1}{2}v^2}$ suppeditat
\[
\frac{\mathrm{d}r}{r}=\frac{\mathrm{d}p}{p}+\operatorname{tang}\frac{1}{2}v\,\mathrm{d}v
\]
sive exprimendo $\mathrm{d}v$ per $\mathrm{d}t$ et $\mathrm{d}p$
\[
\frac{\mathrm{d}r}{r}=\left(\frac{1}{p}-\frac{3k t\operatorname{tang}\frac{1}{2}v}{2r r\BareRoot{p}}\right)\mathrm{d}p+\frac{k\BareRoot{p}\operatorname{tang}\frac{1}{2}v}{r r}\,\mathrm{d}t.
\]
Coëfficiens ipsius $\mathrm{d}p$, substituendo pro $t$ valorem suum per $v$, transit in
\[
\begin{aligned}
&\frac{1}{p}-\frac{3p\operatorname{tang}\frac{1}{2}v^2}{4r r}-\frac{p\operatorname{tang}\frac{1}{2}v^4}{4r r}\\
&\quad=\frac{1}{r}\left(\frac{1}{2}+\frac{1}{2}\operatorname{tang}\frac{1}{2}v^2-\frac{3}{2}\sin\frac{1}{2}v^2-\frac{1}{2}\sin\frac{1}{2}v^2\operatorname{tang}\frac{1}{2}v^2\right)\\
&\quad=\frac{\cos v}{2r};
\end{aligned}
\]
coëfficiens ipsius $\mathrm{d}t$ autem fit $=\frac{k\sin v}{r\BareRoot{p}}\cdot$ Hinc prodit $\mathrm{d}r=\frac{1}{2}\cos v\,\mathrm{d}p+\frac{k\sin v}{\BareRoot{p}}\,\mathrm{d}t$ sive, introducendo $q$ pro $p$,
\[
\mathrm{d}r=\cos v\,\mathrm{d}q+\frac{k\sin v}{\BareRoot{2q}}\,\mathrm{d}t.
\]
Logarithmus constans hic adhibendus est $\log k\BareRoot{\frac{1}{2}}=8{,}085\,0664\,436$.

\begin{center}
\hypertarget{orig-native-038-article021}{}\pdfbookmark[2]{21.}{orig-article-021}\textbf{21.}
\end{center}
In HYPERBOLA $\varphi$ atque $E$ quantitates imaginariae fierent, quales si aversamur, illarum loco aliae quantitates auxiliares sunt introducendae. Angulum cuius cosinus $=\frac{1}{e}$ iam supra per $\psi$ designavimus, radiumque vectorem
\[
=\frac{p}{2e\cos\frac{1}{2}(v-\psi)\cos\frac{1}{2}(v+\psi)}
\]
invenimus. Factores in denominatore huius fractionis, $\cos\frac{1}{2}(v-\psi)$ et $\cos\frac{1}{2}(v+\psi)$, aequales fiunt pro $v=0$, secundus evanescit pro valore maximo positivo ipsius $v$, primus vero pro valore maximo negativo. Statuendo igitur $\frac{\cos\frac{1}{2}(v-\psi)}{\cos\frac{1}{2}(v+\psi)}=u$, erit $u=1$ in perihelio; crescet in infinitum, dum $v$ ad limitem suum $180^0-\psi$ appropinquat; contra decrescet in infinitum, dum $v$ ad limitem \SourceLeaf{039}alterum $-(180^0-\psi)$ regredi supponitur: quod fiet ita, ut valoribus oppositis ipsius $v$ valores reciproci ipsius $u$, vel quod idem est valores tales, quorum logarithmi oppositi sunt, respondeant.

Hic quotiens $u$ percommode in hyperbola ut quantitas auxiliaris adhibetur; aequali fere concinnitate istius vice fungi potest angulus cuius tangens $=\operatorname{tang}\frac{1}{2}v\, .\,\BareRoot{\frac{e-1}{e+1}}$, quem ut analogiam cum ellipsi sequamur, per $\frac{1}{2}F$ denotabimus. Hoc modo facile sequentes relationes inter quantitates $v$, $r$, $u$, $F$ colliguntur, ubi $a=-b$ statuimus, ita ut $b$ evadat quantitas positiva.
\[
\mathrm{I.}\quad b=p\operatorname{cotang}\psi^2
\]
\[
\mathrm{II.}\quad r=\frac{p}{1+e\cos v}=\frac{p\cos\psi}{2\cos\frac{1}{2}(v-\psi)\cos\frac{1}{2}(v+\psi)}
\]
\[
\begin{aligned}
\mathrm{III.}\quad\operatorname{tang}\frac{1}{2}F&=\operatorname{tang}\frac{1}{2}v\, .\,\BareRoot{\frac{e-1}{e+1}}\\
&=\operatorname{tang}\frac{1}{2}v\operatorname{tang}\frac{1}{2}\psi=\frac{u-1}{u+1}
\end{aligned}
\]
\[
\begin{aligned}
\mathrm{IV.}\quad u&=\frac{\cos\frac{1}{2}(v-\psi)}{\cos\frac{1}{2}(v+\psi)}=\frac{1+\operatorname{tang}\frac{1}{2}F}{1-\operatorname{tang}\frac{1}{2}F}\\
&=\operatorname{tang}(45^0+\frac{1}{2}F)
\end{aligned}
\]
\[
\begin{aligned}
\mathrm{V.}\quad\frac{1}{\cos F}&=\frac{1}{2}\left(u+\frac{1}{u}\right)\\
&=\frac{1+\cos\psi\cos v}{2\cos\frac{1}{2}(v-\psi)\cos\frac{1}{2}(v+\psi)}=\frac{e+\cos v}{1+e\cos v}\cdot
\end{aligned}
\]

Subtrahendo ab aeq. V utrimque $1$, prodit
\[
\begin{aligned}
\mathrm{VI.}\quad\sin\frac{1}{2}v\, .\,\BareRoot{r}&=\sin\frac{1}{2}F\, .\,\BareRoot{\frac{p}{(e-1)\cos F}}\\
&=\sin\frac{1}{2}F\, .\,\BareRoot{\frac{(e+1)b}{\cos F}}\\
&=\frac{1}{2}(u-1)\BareRoot{\frac{p}{(e-1)u}}=\frac{1}{2}(u-1)\BareRoot{\frac{(e+1)b}{u}}\cdot
\end{aligned}
\]

Simili modo addendo utrimque $1$ fit
\[
\begin{aligned}
\mathrm{VII.}\quad\cos\frac{1}{2}v\, .\,\BareRoot{r}&=\cos\frac{1}{2}F\, .\,\BareRoot{\frac{p}{(e+1)\cos F}}\\
&=\cos\frac{1}{2}F\, .\,\BareRoot{\frac{(e-1)b}{\cos F}}\\
&=\frac{1}{2}(u+1)\BareRoot{\frac{p}{(e+1)u}}=\frac{1}{2}(u+1)\BareRoot{\frac{(e-1)b}{u}}\cdot
\end{aligned}
\]

Dividendo VI per VII ad III reveniremus; multiplicatio producit
\[
\begin{aligned}
\mathrm{VIII.}\quad r\sin v&=p\operatorname{cotang}\psi\operatorname{tang}F=b\operatorname{tang}\psi\operatorname{tang}F\\
&=\frac{1}{2}p\operatorname{cotang}\psi\, .\,\left(u-\frac{1}{u}\right)=\frac{1}{2}b\operatorname{tang}\psi\, .\,\left(u-\frac{1}{u}\right).
\end{aligned}
\]

E combinatione aequatt. II, V porro facile deducitur
\[
\mathrm{IX.}\quad r\cos v=b\left(e-\frac{1}{\cos F}\right)=\frac{1}{2}b\left(2e-u-\frac{1}{u}\right)
\]
\[
\mathrm{X.}\quad r=b\left(\frac{e}{\cos F}-1\right)=\frac{1}{2}b\left\{e\left(u+\frac{1}{u}\right)-2\right\}.
\]

\begin{center}
\SourceLeaf{040}\pdfbookmark[2]{22.}{orig-article-022}\textbf{22.}
\end{center}
Per differentiationem formulae IV prodit (spectando $\psi$ ut quantitatem constantem)
\[
\begin{aligned}
\frac{\mathrm{d}u}{u}&=\frac{1}{2}\left(\operatorname{tang}\frac{1}{2}(v+\psi)-\operatorname{tang}\frac{1}{2}(v-\psi)\right)\mathrm{d}v\\
&=\frac{r\operatorname{tang}\psi}{p}\,\mathrm{d}v;
\end{aligned}
\]
hinc
\[
r r\,\mathrm{d}v=\frac{p r}{u\operatorname{tang}\psi}\,\mathrm{d}u
\]
sive, substituendo pro $r$ valorem ex X,
\[
r r\,\mathrm{d}v=b b\operatorname{tang}\psi\left\{\frac{1}{2}e\left(1+\frac{1}{u u}\right)-\frac{1}{u}\right\}\mathrm{d}u.
\]
Integrando deinde ita, ut integrale in perihelio evanescat, fit
\[
\begin{aligned}
\int r r\,\mathrm{d}v&=b b\operatorname{tang}\psi\left\{\frac{1}{2}e\left(u-\frac{1}{u}\right)-\log u\right\}\\
&=k t\BareRoot{p}\, .\,\BareRoot{(1+\mu)}=k t\operatorname{tang}\psi\, .\,\BareRoot{b}\, .\,\BareRoot{(1+\mu)}.
\end{aligned}
\]
Logarithmus hic est hyperbolicus; quodsi logarithmos e systemate \textsc{Brigg}ico vel generaliter e systemate cuius modulus $=\lambda$ adhibere placet, massaque $\mu$ (quam pro corpore in hyperbola incedente haud determinabilem esse supponere possumus) negligitur, aequatio hancce formam induit:
\[
\mathrm{XI.}\quad\begin{gathered}
\frac{1}{2}\lambda e\frac{u u-1}{u}-\log u=\frac{\lambda k t}{b^{\frac{3}{2}}},\\
\text{sive introducendo }F\\
\lambda e\operatorname{tang}F-\log\operatorname{tang}(45^0+\frac{1}{2}F)=\frac{\lambda k t}{b^{\frac{3}{2}}}\cdot
\end{gathered}
\]
Si logarithmos \textsc{Brigg}icos adhiberi supponimus, habemus \\
$\log\lambda=9{,}637\,7843\,113$, $\log\lambda k=7{,}873\,3657\,527$, sed praecisionem aliquantulum maiorem attingere licet, si logarithmi hyperbolici immediate applicantur. Tangentium logarithmi hyperbolici in pluribus tabularum collectionibus reperiuntur, e.\ g. in iis quas \textsc{Schulze} curavit, maiorique adhuc extensione in \textsc{Beni. Ursin}i Magno Canone Triangulorum Logarithmico, Colon. 1624, ubi per singula $10^{\prime\prime}$ progrediuntur. — Ceterum formula XI ostendit, valoribus reciprocis ipsius $u$, sive valoribus oppositis ipsius $F$ et $v$, respondere valores oppositos ipsius $t$, quapropter partes hyperbolae aequales a perihelioque utrimque aequidistantes temporibus aequalibus describentur.

\begin{center}
\SourceLeaf{041}\pdfbookmark[2]{23.}{orig-article-023}\textbf{23.}
\end{center}
Si pro inveniendo tempore ex anomalia vera quantitate auxiliari $u$ uti placuerit, huius valor commodissime per aequ. IV determinatur; formula dein II absque novo calculo statim dat $p$ per $r$, vel $r$ per $p$. Inventa $u$ formula XI dabit quantitatem $\frac{\lambda k t}{b^{\frac{3}{2}}}$, quae analoga est anomaliae mediae in ellipsi et per $N$ denotabitur, unde demanabit tempus post transitum per perihelium elapsum. Quum pars prior ipsius $N$ puta $\frac{\lambda e(u u-1)}{2u}$ per formulam VIII fiat $=\frac{\lambda r\sin v}{b\sin\psi}$, calculus duplex huius quantitatis ipsius praecisioni examinandae inservire, aut si mavis, $N$ absque $u$ ita exhiberi potest
\[
\mathrm{XII.}\quad N=\frac{\lambda\operatorname{tang}\psi\sin v}{2\cos\frac{1}{2}(v+\psi)\cos\frac{1}{2}(v-\psi)}-\log\frac{\cos\frac{1}{2}(v-\psi)}{\cos\frac{1}{2}(v+\psi)}\cdot
\]

Exemplum. Sit $e=1{,}261\,8820$ sive $\psi=37^0\,35^{\prime}\,0^{\prime\prime}$, $v=18^0\,51^{\prime}\,0^{\prime\prime}$, $\log r=0{,}033\,3585$. Tum calculus pro $u$, $p$, $b$, $N$, $t$ ita se habet:
\begin{center}
\footnotesize

\end{tabular}
\end{center}

\begin{center}
\SourceLeaf{042}\pdfbookmark[2]{24.}{orig-article-024}\textbf{24.}
\end{center}
Si calculum per logarithmos hyperbolicos exsequi constitutum est, quantitate auxiliari $F$ uti praestat, quae per aequ. III determinabitur, atque inde $N$ per XI; semiparameter e radio vectore, vel vicissim hic ex illo, per formulam VIII computabitur; pars secunda ipsius $N$ duplici si lubet modo erui potest, scilicet per formulam $\log\operatorname{hyp}\operatorname{tang}(45^0+\frac{1}{2}F)$, et per hanc $\log\operatorname{hyp}\cos\frac{1}{2}(v-\psi)-\log\operatorname{hyp}\cos\frac{1}{2}(v+\psi)$. Ceterum patet, quantitatem $N$ hic ubi $\lambda=1$ in ratione $1:\lambda$ maiorem evadere, quam si logarithmi \textsc{Brigg}ici adhibeantur. Ecce exemplum nostrum hoc modo tractatum:
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[18em][l]{$\log\operatorname{tang}\frac{1}{2}\psi$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.} & $9{,}531\,8179$\\[.3em]
\makebox[18em][l]{$\log\operatorname{tang}\frac{1}{2}v$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.} & $9{,}220\,1009$\\[.3em]
\hline
\makebox[18em][l]{$\log\operatorname{tang}\frac{1}{2}F$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.} & $8{,}751\,9188$\\[.3em]
\hline
\makebox[18em][l]{$\log e$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $0{,}101\,0188$\\[.3em]
\makebox[18em][l]{$\log\operatorname{tang}F$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $9{,}054\,3366$\\[.3em]
\hline
 & $9{,}155\,3554$\\[.3em]
$e\operatorname{tang}F=$ & $0{,}143\,0063\,8$\\[.3em]
$\log\operatorname{hyp}\operatorname{tang}(45^0+\frac{1}{2}F)=$ & $0{,}113\,0866\,6$\\[.3em]
\hline
$N=$ & $0{,}029\,9197\,2$
\end{tabular}
\end{center}
\begin{center}
$\frac{1}{2}F=3^0\,13^{\prime}\,58^{\prime\prime}{,}12$
\end{center}
\begin{center}
\begin{tabular}{@{}ll@{}}
C. $\log\operatorname{hyp}\cos\frac{1}{2}(v-\psi)=$ & $0{,}013\,4226\,6$\\[.3em]
C. $\log\operatorname{hyp}\cos\frac{1}{2}(v+\psi)=$ & $0{,}126\,5093\,0$\\[.3em]
\hline
Differ. $=$ & $0{,}113\,0866\,4$\\[.7em]
\hline
\makebox[18em][l]{$\log N$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $8{,}475\,9575$
\end{tabular}
\end{center}
\begin{center}
\footnotesize
\begin{tabular}{@{}ll@{}}
$\left.\begin{array}{ll}
\log k\quad .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. &8{,}235\,5814\\[.3em]
\frac{3}{2}\log b\quad .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. &0{,}903\,0900
\end{array}\right\}$ & \begin{tabular}{@{}ll@{}}
Differ. .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & $7{,}332\,4914$\\[.3em]
\hline
$\log t$ .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & $1{,}143\,4661$\\[.3em]
$t=$ & $13{,}91445$
\end{tabular}
\end{tabular}
\end{center}

\begin{center}
\hypertarget{orig-native-042-article025}{}\pdfbookmark[2]{25.}{orig-article-025}\textbf{25.}
\end{center}
Ad solutionem problematis inversi, e tempore anomaliam veram radiumque vectorem determinare, primo ex $N=\lambda kb^{-\frac{3}{2}}t$ per aequationem XI elicienda est quantitas auxiliaris $u$ vel $F$. Solutio huius aequationis transcendentis tentando perficienda erit, et per artificia iis quae in art. 11 exposuimus analoga abbreviari poterit. Haec autem fusius explicare supersedemus: neque enim operae pretium esse videtur, praecepta pro motu hyperbolico in coelis vix unquam fortasse se oblaturo aeque anxie expolire ac pro motu elliptico, \SourceLeaf{043}praetereaque omnes casus qui forte occurrere possent per methodum aliam infra tradendam absolvere licebit. Postquam $F$ vel $u$ inventa erit, $v$ inde per formulam III, ac dein $r$ vel per II vel per VIII determinabitur; commodius adhuc per formulas VI et VII $v$ et $r$ simul eruentur; e formulis reliquis una alterave pro confirmatione calculi, si lubet, in usum vocari poterit.

\begin{center}
\hypertarget{orig-native-043-article026}{}\pdfbookmark[2]{26.}{orig-article-026}\textbf{26.}
\end{center}
Exemplum. Manentibus $e$ et $b$ ut in exemplo praecedente, sit $t=65{,}41236$: quaeruntur $v$ et $r$. Utendo logarithmis \textsc{Brigg}icis habemus
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[18em][l]{$\log t$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $1{,}815\,6598$\\[.3em]
\makebox[18em][l]{$\log\lambda kb^{-\frac{3}{2}}$\hfill .\,.\,.\,.\,.\,.\,.\,.} & $6{,}970\,2758$\\[.3em]
\hline
\makebox[18em][l]{$\log N$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $8{,}785\,9356$,
\end{tabular}\\[.25em]
unde $N=0{,}061\,0851\,4$.
\end{center}
Hinc aequationi $N=\lambda e\operatorname{tang}F-\log\operatorname{tang}(45^0+\frac{1}{2}F)$ satisfieri invenitur per
\[
F=25^0\,24^{\prime}\,27^{\prime\prime}{,}66,
\]
unde fit per formulam III
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[18em][l]{$\log\operatorname{tang}\frac{1}{2}F$\hfill .\,.\,.\,.\,.\,.\,.} & $9{,}353\,0120$\\[.3em]
\makebox[18em][l]{$\log\operatorname{tang}\frac{1}{2}\psi$\hfill .\,.\,.\,.\,.\,.\,.} & $9{,}531\,8179$\\[.3em]
\hline
\makebox[18em][l]{$\log\operatorname{tang}\frac{1}{2}v$\hfill .\,.\,.\,.\,.\,.\,.} & $9{,}821\,1941$
\end{tabular}
\end{center}
adeoque $\frac{1}{2}v=33^0\,31^{\prime}\,29^{\prime\prime}{,}89$ atque $v=67^0\,2^{\prime}\,59^{\prime\prime}{,}78$. Hinc porro habetur
\begin{center}
\footnotesize
\begin{tabular}{@{}ll@{}}
$\left.\begin{array}{ll}
\text{C.}\log\cos\frac{1}{2}(v+\psi)\quad .\,.\,. &0{,}213\,7476\\[.3em]
\text{C.}\log\cos\frac{1}{2}(v-\psi)\quad .\,.\,. &0{,}014\,5197
\end{array}\right\}$ & \begin{tabular}{@{}ll@{}}
differentia .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & $0{,}199\,2279$\\[.3em]
$\log\operatorname{tang}(45^0+\frac{1}{2}F)$ .\,.\,. & $0{,}199\,2280$
\end{tabular}
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[18em][l]{$\log\frac{p}{2e}$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $9{,}972\,5868$\\[.3em]
\hline
\makebox[18em][l]{$\log r$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $0{,}200\,8541$
\end{tabular}
\end{center}

\begin{center}
\hypertarget{orig-native-043-article027}{}\pdfbookmark[2]{27.}{orig-article-027}\textbf{27.}
\end{center}
Si aequatio IV ita differentiatur, ut $u$, $v$, $\psi$ simul ut variabiles tractentur, prodit
\[
\begin{aligned}
\frac{\mathrm{d}u}{u}&=\frac{\sin\psi\,\mathrm{d}v+\sin v\,\mathrm{d}\psi}{2\cos\frac{1}{2}(v-\psi)\cos\frac{1}{2}(v+\psi)}\\
&=\frac{r\operatorname{tang}\psi}{p}\,\mathrm{d}v+\frac{r\sin v}{p\cos\psi}\,\mathrm{d}\psi.
\end{aligned}
\]

Differentiando perinde aequationem XI, inter variationes differentiales quantitatum $u$, $\psi$, $N$ emergit relatio
\SourceLeaf{044}
\[
\frac{\mathrm{d}N}{\lambda}=\left\{\frac{1}{2}e\left(1+\frac{1}{uu}\right)-\frac{1}{u}\right\}\mathrm{d}u+\frac{(uu-1)\sin\psi}{2u\cos\psi^2}\,\mathrm{d}\psi
\]
sive
\[
\frac{\mathrm{d}N}{\lambda}=\frac{r}{bu}\,\mathrm{d}u+\frac{r\sin v}{b\cos\psi}\,\mathrm{d}\psi.
\]
Hinc eliminando $\mathrm{d}u$ adiumento aequationis praecedentis obtinemus
\[
\frac{\mathrm{d}N}{\lambda}=\frac{rr}{bb\operatorname{tang}\psi}\,\mathrm{d}v+\left(1+\frac{r}{p}\right)\frac{r\sin v}{b\cos\psi}\,\mathrm{d}\psi
\]
sive
\[
\begin{aligned}
\mathrm{d}v&=\frac{bb\operatorname{tang}\psi}{\lambda rr}\,\mathrm{d}N-\left(\frac{b}{r}+\frac{b}{p}\right)\frac{\sin v\operatorname{tang}\psi}{\cos\psi}\raisebox{-.6ex}{.}\,\mathrm{d}\psi\\
&=\frac{bb\operatorname{tang}\psi}{\lambda rr}\,\mathrm{d}N-\left(1+\frac{p}{r}\right)\frac{\sin v}{\sin\psi}\,\mathrm{d}\psi.
\end{aligned}
\]

\begin{center}
\hypertarget{orig-native-044-article028}{}\pdfbookmark[2]{28.}{orig-article-028}\textbf{28.}
\end{center}
Differentiando aequationem X, omnibus $r$, $b$, $e$, $u$ pro variabilibus habitis, substituendo $\mathrm{d}e=\frac{\sin\psi}{\cos\psi^2}\,\mathrm{d}\psi$, eliminandoque $\mathrm{d}u$ adiumento aequationis inter $\mathrm{d}N$, $\mathrm{d}u$, $\mathrm{d}\psi$ in art. praec. traditae, prodit
\[
\begin{aligned}
\mathrm{d}r&=\frac{r}{b}\,\mathrm{d}b+\frac{bbe(uu-1)}{2\lambda ur}\,\mathrm{d}N\\
&\quad+\frac{b}{2\cos\psi^2}\left\{\left(u+\frac{1}{u}\right)\sin\psi-\left(u-\frac{1}{u}\right)\sin v\right\}\mathrm{d}\psi.
\end{aligned}
\]
Coëfficiens ipsius $\mathrm{d}N$ per aequ. VIII transit in $\frac{b\sin v}{\lambda\sin\psi}$; coëfficiens ipsius $\mathrm{d}\psi$ autem, substituendo, per aequ. IV, $u(\sin\psi-\sin v)=\sin(\psi-v)$, $\frac{1}{u}(\sin\psi+\sin v)=\sin(\psi+v)$, mutatur in $\frac{b\sin\psi\cos v}{\cos\psi^2}=\frac{p\cos v}{\sin\psi}$, ita ut habeatur
\[
\mathrm{d}r=\frac{r}{b}\,\mathrm{d}b+\frac{b\sin v}{\lambda\sin\psi}\,\mathrm{d}N+\frac{p\cos v}{\sin\psi}\,\mathrm{d}\psi.
\]
Quatenus porro $N$ ut functio ipsarum $b$ et $t$ spectatur, fit $\mathrm{d}N=\frac{N}{t}\,\mathrm{d}t-\frac{3}{2}\cdot\frac{N}{b}\,\mathrm{d}b$, quo valore substituto, $\mathrm{d}r$, ac perinde in art. praec. $\mathrm{d}v$, per $\mathrm{d}t$, $\mathrm{d}b$, $\mathrm{d}\psi$ expressae habebuntur. Ceterum quod supra monuimus etiam hic repetendum est, scilicet si angulorum $v$ et $\psi$ variationes non in partibus radii sed in secundis expressae concipiantur, vel omnes terminos qui $\mathrm{d}v$, $\mathrm{d}\psi$ continent per $206264{,}8$ dividi, vel omnes reliquos per hunc numerum multiplicari debere.

\begin{center}
\SourceLeaf{045}\pdfbookmark[2]{29.}{orig-article-029}\textbf{29.}
\end{center}
Quum quantitates auxiliares in ellipsi adhibitae $\varphi$, $E$, $M$ in hyperbola valores imaginarios obtineant, haud abs re erit, horum nexum cum quantitatibus realibus, quibus hic usi sumus, investigare: apponimus itaque relationes praecipuas, ubi quantitatem imaginarium $\BareRoot{-1}$ per $i$ denotamus.
\[
\sin\varphi=e=\frac{1}{\cos\psi}
\]
\[
\operatorname{tang}(45^0-\frac{1}{2}\varphi)=\BareRoot{\frac{1-e}{1+e}}=i\BareRoot{\frac{e-1}{e+1}}=i\operatorname{tang}\frac{1}{2}\psi
\]
\[
\operatorname{tang}\varphi=\frac{1}{2}\operatorname{cotang}(45^0-\frac{1}{2}\varphi)-\frac{1}{2}\operatorname{tang}(45^0-\frac{1}{2}\varphi)=-\frac{i}{\sin\psi}
\]
\[
\cos\varphi=i\operatorname{tang}\psi
\]
\[
\varphi=90^0+i\log(\sin\varphi+i\cos\varphi)=90^0-i\log\operatorname{tang}(45^0+\frac{1}{2}\psi)
\]
\[
\operatorname{tang}\frac{1}{2}E=i\operatorname{tang}\frac{1}{2}F=\frac{i(u-1)}{u+1}
\]
\[
\frac{1}{\sin E}=\frac{1}{2}\operatorname{cotang}\frac{1}{2}E+\frac{1}{2}\operatorname{tang}\frac{1}{2}E=-i\operatorname{cotang}F
\]
sive
\[
\sin E=i\operatorname{tang}F=\frac{i(uu-1)}{2u}
\]
\[
\operatorname{cotang}E=\frac{1}{2}\operatorname{cotang}\frac{1}{2}E-\frac{1}{2}\operatorname{tang}\frac{1}{2}E=-\frac{i}{\sin F}
\]
sive
\[
\operatorname{tang}E=i\sin F=\frac{i(uu-1)}{uu+1}
\]
\[
\cos E=\frac{1}{\cos F}=\frac{uu+1}{2u}
\]
\[
iE=\log(\cos E+i\sin E)=\log\frac{1}{u}
\]
sive
\[
E=i\log u=i\log\operatorname{tang}(45^0+\frac{1}{2}F)
\]
\[
M=E-e\sin E=i\log u-\frac{ie(uu-1)}{2u}=-\frac{iN}{\lambda}\raisebox{.45ex}{.}
\]
Logarithmi in his formulis sunt hyperbolici.

\begin{center}
\SourceLeaf{046}\pdfbookmark[2]{30.}{orig-article-030}\textbf{30.}
\end{center}
Quum omnes quos e tabulis logarithmicis et trigonometricis depromimus numeri praecisionem absolutam non admittant, sed ad certum tantummodo gradum sint approximati, ex omnibus calculis illarum adiumento perfectis proxime tantum vera resultare possunt. In plerisque quidem casibus tabulae vulgares ad septimam figuram decimalem usque exactae, i. e. ultra dimidiam unitatem in figura septima excessu seu defectu nunquam aberrantes a vero, praecisionem plus quam sufficientem suppeditant, ita ut errores inevitabiles nullius plane sint momenti: nihilominus utique fieri \`{p}otest, ut errores tabularum in casibus specialibus effectum suum exserant augmentatione tanta, ut methodum alias optimam plane abdicare aliamque ei substituere cogamur. Huiusmodi casus in iis quoque calculis, quos hactenus explicavimus, occurrere potest; quamobrem ab instituto nostro haud alienum erit, disquisitiones quasdam circa gradum praecisionis, quam tabulae vulgares in illis permittunt, hic instituere. Etsi vero ad hoc argumentum calculatori practico gravissimum exhauriendum hic non sit locus, investigationem eo perducemus, ut ad propositum nostrum sufficiat, et a quolibet, cuius interest, ulterius expoliri et ad quasvis alias operationes extendi possit.

\begin{center}
\hypertarget{orig-native-046-article031}{}\pdfbookmark[2]{31.}{orig-article-031}\textbf{31.}
\end{center}
Quilibet logarithmus, sinus, tangens etc. (aut generaliter quaelibet quantitas irrationalis e tabulis excerpta) errori obnoxius est, qui ad dimidiam unitatem in figura ultima ascendere potest: designabimus hunc erroris limitem per $\omega$, qui itaque in tabulis vulgaribus fit $=0{,}000\,0000\,5$. Quodsi logarithmus etc. e tabulis immediate desumi non potuit, sed per interpolationem erui debuit, error duplici caussa aliquantulum adhuc maior esse potest. \emph{Primo} enim pro parte proportionali, quoties (figuram ultimam tamquam unitatem spectando) non est integer, adoptari solet integer proxime maior vel minor: hac ratione errorem tantum non usque ad duplum augeri posse facile perspicitur. Ad hanc vero erroris augmentationem omnino hic non respicimus, quum nihil obstet, quominus unam alteramve figuram decimalem parti illi proportionali \SourceLeaf{047}affigamus, nulloque negotio pateat, logarithmum interpolatum, si pars proportionalis absolute exacta esset, errori maiori obnoxium non esse quam logarithmos in tabulis immediate expressos, quatenus quidem horum variationes tamquam uniformes considerare liceat. Erroris augmentatio \emph{altera} inde nascitur, quod suppositio ista omni rigore non est vera: sed hanc quoque negligimus, quoniam effectus differentiarum secundarum altiorumque in omnibus propemodum casibus nullius plane momenti est (praesertim si pro quantitatibus trigonometricis tabulae excellentissimae quas \textsc{Taylor} curavit adhibentur), facilique negotio ipsius ratio haberi possit, ubi forte paullo maior evaderet. Statuemus itaque pro omnibus casibus tabularum errorem maximum inevitabilem $=\omega$, siquidem argumentum (i. e. numerus cuius logarithmus, seu angulus cuius sinus etc. quaeritur) praecisione absoluta habetur. Si vero argumentum ipsum proxime tantum innotuit, errorique maximo, cui obnoxium esse potest, respondere supponitur logarithmi etc. variatio $\omega'$ (quam per rationem differentialium definire licet), error maximus logarithmi per tabulas computati usque ad $\omega+\omega'$ ascendere potest.

Vice versa, si adiumento tabularum argumentum logarithmo dato respondens computatur, error maximus ei eius variationi aequalis est, quae respondet variationi $\omega$ in logarithmo, si hic exacte datur, vel quae respondet variationi logarithmi $\omega+\omega'$, si logarithmus ipse usque ad $\omega'$ erroneus esse potest. Vix opus erit monere, $\omega$ et $\omega'$ eodem signo affici debere.

Si plures quantitates intra certos tantum limites exactae adduntur, aggregati error maximus aequalis erit aggregato singulorum errorum maximorum, iisdem signis affectorum; quare etiam in subtractione quantitatum proxime exactarum differentiae error maximus summae errorum singulorum maximorum aequalis erit. In multiplicatione vel divisione quantitatis non absolute exactae error maximus in eadem ratione augetur vel diminuitur ut quantitas ipsa.

\begin{center}
\hypertarget{orig-native-047-article032}{}\pdfbookmark[2]{32.}{orig-article-032}\textbf{32.}
\end{center}
Progredimur iam ad applicationem horum principiorum ad utilissimas operationum supra explicatarum.

I. Adhibendo ad computum anomaliae verae ex anomalia excentrica in motu elliptico formulam VII art. 8, si $\varphi$ et $E$ exacte haberi supponuntur, in \SourceLeaf{048}$\log\operatorname{tang}(45^0-\frac{1}{2}\varphi)$ et $\log\operatorname{tang}\frac{1}{2}E$ committi potest error $\omega$, adeoque in differentia $=\log\operatorname{tang}\frac{1}{2}v$ error $2\omega$; error maximus itaque in determinatione anguli $\frac{1}{2}v$ erit $\frac{3\omega\,\mathrm{d}\frac{1}{2}v}{\mathrm{d}\log\operatorname{tang}\frac{1}{2}v}=\frac{3\omega\sin v}{2\lambda}$, designante $\lambda$ modulum logarithmorum ad hunc calculum adhibitorum. Error itaque, cui anomalia vera $v$ obnoxia est, in secundis expressus fit $=\frac{3\omega\sin v}{\lambda}206265^{\prime\prime}=0^{\prime\prime}{,}0712\sin v$, si logarithmi \textsc{Brigg}ici ad septem figuras decimales adhibentur, ita ut semper intra $0^{\prime\prime}{,}07$ de valore ipsius $v$ certi esse possimus: si tabulae minores ad quinque tantum figuras adhibentur, error usque ad $7^{\prime\prime}{,}12$ ascendere posset.

II. Si $e\cos E$ adiumento logarithmorum computatur, error committi potest usque ad $\frac{3\omega e\cos E}{\lambda}$; eidem itaque errori obnoxia erit quantitas $1-e\cos E$ sive $\frac{r}{a}$. In computando ergo logarithmo huius quantitatis error usque ad $(1+\delta)\omega$ ascendere potest, designando per $\delta$ quantitatem $\frac{3e\cos E}{1-e\cos E}$ positive sumtam: ad eundem limitem $(1+\delta)\omega$ ascendit error in $\log r$ possibilis, siquidem $\log a$ exacte datus supponitur. Quoties excentricitas parva est, quantitas $\delta$ arctis semper limitibus coërcetur: quando vero $e$ parum differt ab 1, $1-e\cos E$ perparva manet, quamdiu $E$ parva est; tunc igitur $\delta$ ad magnitudinem haud contemnendam increscere potest, quocirca in hoc casu formula III art. 8 minus idonea esset. Quantitas $\delta$ ita etiam exprimi potest $\frac{3(a-r)}{r}=\frac{3e(\cos v+e)}{1-ee}$, quae formula adhuc clarius ostendit, quando errorem $(1+\delta)\omega$ contemnere liceat.

III. Adhibendo formulam X art. 8 ad computum anomaliae verae ex excentrica, $\log\BareRoot{\frac{a}{r}}$ obnoxius erit errori $(\frac{1}{2}+\frac{1}{2}\delta)\omega$, adeoque $\log\sin\frac{1}{2}\varphi\sin E\BareRoot{\frac{a}{r}}$ huic $(\frac{5}{2}+\frac{1}{2}\delta)\omega$; hinc error maximus in determinatione anguli $v-E$ vel $v$ possibilis eruitur $=\frac{\omega}{\lambda}(7+\delta)\operatorname{tang}\frac{1}{2}(v-E)$, sive in secundis expressus, si septem figurae decimales adhibentur, $=(0^{\prime\prime}{,}166+0^{\prime\prime}{,}024\,\delta)\operatorname{tang}\frac{1}{2}(v-E)$. Quoties excentricitas modica est, $\delta$ et $\operatorname{tang}\frac{1}{2}(v-E)$ quantitates parvae erunt, quapropter haec methodus praecisionem maiorem permittet, quam ea quam in I contemplati sumus: haecce contra methodus tunc praeferenda erit, quando excentricitas valde magna est propeque ad unitatem accedit, ubi $\delta$ et $\operatorname{tang}\frac{1}{2}(v-E)$ valores valde considerabiles nancisci possunt. Per formulas nostras, utra methodus alteri praeferenda sit, facile semper decidi poterit.

IV. In determinatione anomaliae mediae ex excentrica per formulam XII art. 8 error quantitatis $e\sin E$, adiumento logarithmorum computatae, adeoque etiam ipsius anomaliae $M$, usque ad $\frac{3\omega e\sin E}{\lambda}$ ascendere potest, qui erroris limes
\SourceLeaf{049}si in secundis expressus desideratur per $206265^{\prime\prime}$ est multiplicandus. Hinc facile concluditur, in problemate inverso, ubi $E$ ex $M$ tentando determinatur, $E$ quantitate $\frac{3\omega e\sin E}{\lambda}\cdot\frac{\mathrm{d}E}{\mathrm{d}M}\cdot206265^{\prime\prime}=\frac{3\omega ea\sin E}{\lambda r}\cdot206265^{\prime\prime}$ erroneam esse posse, etsi aequationi $E-e\sin E=M$ omni quam tabulae permittunt praecisione satisfactum fuerit.

Anomalia vera itaque e media computata duabus rationibus erronea esse potest, siquidem mediam tamquam exacte datam consideramus, primo propter errorem in computo ipsius $v$ ex $E$ commissum, qui ut vidimus levis semper momenti est, secundo ideo quod valor anomaliae excentricae ipse iam erroneus esse potuit. Effectus rationis posterioris definietur per productum erroris in $E$ commissi per $\frac{\mathrm{d}v}{\mathrm{d}E}$, quod productum fit $=\frac{3\omega e\sin E}{\lambda}\cdot\frac{\mathrm{d}v}{\mathrm{d}M}\cdot206265^{\prime\prime}=\frac{3\omega ea\sin v}{\lambda r}\cdot206265^{\prime\prime}=\left(\frac{e\sin v+\frac{1}{2}ee\sin 2v}{1-ee}\right)0^{\prime\prime}{,}0712$, si septem figurae adhibentur. Hic error, pro valoribus parvis ipsius $e$ semper modicus, permagnus evadere potest, quoties $e$ ab unitate parum differt, uti tabella sequens ostendit, quae pro quibusdam valoribus ipsius $e$ valorem maximum illius expressionis exhibet.

\begin{center}
\begin{tabular}{c|c||c|c||c|c}
$e$ & error maximus & $e$ & error maximus & $e$ & error maximus \\
0,90 & $0^{\prime\prime}{,}42$ & 0,94 & $0^{\prime\prime}{,}73$ & 0,98 & $2^{\prime\prime}{,}28$ \\
0,91 & $0{,}48$ & 0,95 & $0{,}89$ & 0,99 & $4{,}59$ \\
0,92 & $0{,}54$ & 0,96 & $1{,}12$ & 0,999 & $46{,}23$ \\
0,93 & $0{,}62$ & 0,97 & $1{,}50$ & & \\
\end{tabular}
\end{center}

V. In motu hyperbolico, si $v$ per formulam III art. 21 ex $F$ et $\psi$ exacte notis determinatur, error usque ad $\frac{3\omega\sin v}{\lambda}\cdot206265^{\prime\prime}$ ascendere potest; si vero per formulam $\operatorname{tang}\frac{1}{2}v=\frac{(u-1)\operatorname{cotang}\frac{1}{2}\psi}{u+1}$ computatur, $u$ et $\psi$ exacte notis, erroris limes triente maior erit, puta $=\frac{4\omega\sin v}{\lambda}\cdot206265^{\prime\prime}=0^{\prime\prime}{,}09\sin v$ pro septem figuris.

VI. Si per formulam XI art. 22 quantitas $\frac{\lambda kt}{b^{\frac{3}{2}}}=N$ adiumento logarithmorum \textsc{Brigg}icorum computatur, $e$ et $u$ vel $e$ et $F$ tamquam exacte notas supponendo, pars prima obnoxia erit errori $\frac{5(uu-1)e\omega}{2u}$, si computata est in forma $\frac{\lambda e(u-1)(u+1)}{2u}$, vel errori $\frac{3(uu+1)e\omega}{2u}$, si computata est in forma $\frac{1}{2}\lambda eu-\frac{\lambda e}{2u}$, vel errori $3e\omega\operatorname{tang}F$, si computata est in forma $\lambda e\operatorname{tang}F$, siquidem errorem in $\log\lambda$ vel $\log\frac{1}{2}\lambda$ commissum contemnimus. In casu primo error etiam per
\SourceLeaf{050}$5e\omega\operatorname{tang}F$, in secundo per $\frac{3e\omega}{\cos F}$ exprimi potest, unde patet, in casu tertio errorem omnium semper minimum esse, in primo autem vel secundo maior erit, prout $u$ aut $\frac{1}{u}>2$ vel $<2$, sive prout $\pm F>36^0 52^{\prime}$ vel $<36^0 52^{\prime}$. — Pars secunda ipsius $N$ autem semper obnoxia erit errori $\omega$.

VII. Vice versa patet, si $u$ vel $F$ ex $N$ tentando eruatur, $u$ obnoxiam fore errori $(1\pm5e\operatorname{tang}F)\omega\frac{\mathrm{d}u}{\mathrm{d}N}$, vel huic $\left(1+\frac{3e}{\cos F}\right)\omega\frac{\mathrm{d}u}{\mathrm{d}N}$, prout membrum primum in valore ipsius $N$ vel in factores vel in partes resolutum adhibeatur; $F$ autem errori huic $(1\pm3e\operatorname{tang}F)\omega\frac{\mathrm{d}F}{\mathrm{d}N}$. Signa superiora post perihelium, inferiora ante perihelium valent. Quodsi hic pro $\frac{\mathrm{d}u}{\mathrm{d}N}$ vel pro $\frac{\mathrm{d}F}{\mathrm{d}N}$ substituitur $\frac{\mathrm{d}v}{\mathrm{d}N}$, emerget effectus huius erroris in determinationem ipsius $v$, qui igitur erit $\frac{bb\operatorname{tang}\psi(1\pm5e\operatorname{tang}F)\omega}{\lambda rr}$ aut $\frac{bb\operatorname{tang}\psi(1+3e\operatorname{sec} F)\omega}{\lambda rr}$, si quantitas auxiliaris $u$ adhibita est; contra, si adhibita est $F$, ille effectus fit
\[
\begin{aligned}
&=\frac{bb\operatorname{tang}\psi(1\pm3e\operatorname{tang}F)\omega}{\lambda rr}\\
&=\frac{\omega}{\lambda}\left\{\frac{(1+e\cos v)^2}{\operatorname{tang}\psi^3}\pm\frac{3e\sin v(1+e\cos v)}{\operatorname{tang}\psi^2}\right\}\raisebox{.45ex}{.}
\end{aligned}
\]
Adiicere oportet factorem $206265^{\prime\prime}$, si error in secundis exprimendus est. Manifesto hic error tunc tantum considerabilis evadere potest, quando $\psi$ est angulus parvus, sive $e$ paullo maior quam 1; ecce valores maximos huius tertiae expressionis pro quibusdam valoribus ipsius $e$, si septem figurae decimales adhibentur:

\begin{center}
\begin{tabular}{c|c}
$e$ & error maximus \\
1,3 & $0^{\prime\prime}{,}34$ \\
1,2 & $0{,}54$ \\
1,1 & $1{,}31$ \\
1,05 & $3{,}36$ \\
1,01 & $34{,}41$ \\
1,001 & $1064{,}65$ \\
\end{tabular}
\end{center}
\noindent Huic errori ex erroneo valore ipsius $F$ vel $u$ orto adiicere oportet errorem in V determinatum, ut incertitudo totalis ipsius $v$ habeatur.

VIII. Si aequatio XI art. 22 adiumento logarithmorum hyperbolicorum solvitur, $F$ pro quantitate auxiliari adhibita, effectus erroris in hac operatione possibilis in determinationem ipsius $v$ per similia ratiocinia invenitur
\SourceLeaf{051}
\[
= \frac{(1+e\cos v)^2\,\omega'}{\mathrm{tang}\,\psi^3} \pm \frac{3e\sin v(1+e\cos v)\,\omega}{\lambda\,\mathrm{tang}\,\psi^2},
\]
ubi per $\omega'$ incertitudinem maximam in tabulis logarithmorum hyperbolicorum designamus. Pars secunda huius expressionis identica est cum parte secunda expressionis in VII traditae, prima vero in ratione $\lambda\omega' : \omega$ minor quam prima in illa expressione, i.\,e. in ratione $1:23$, si tabulam \textsc{Ursin}i ad octo ubique figuras exactam sive $\omega' = 0{,}000\,0000\,05$ supponere liceret.

\begin{center}
\hypertarget{orig-native-051-article033}{}\pdfbookmark[2]{33.}{orig-article-033}\textbf{33.}
\end{center}
In iis igitur sectionibus conicis, quarum excentricitas ab unitate parum differt, i. e. in ellipsibus et hyperbolis, quae ad parabolam proxime accedunt, methodi supra expositae tum pro determinatione anomaliae verae e tempore, tum pro determinatione temporis ex anomalia vera\footnote{Quoniam tempus implicat factorem $a^{\frac{3}{2}}$ vel $b^{\frac{3}{2}}$, error in $M$ vel $N$ commissus eo magis augetur, quo maior fuerit $a=\frac{p}{1-ee}$, vel $b=\frac{p}{ee-1}$\raisebox{.45ex}{.}}, omnem quae desiderari posset praecisionem non patiuntur: quin adeo errores inevitabiles, crescentes dum orbita magis ad parabolae similitudinem vergit, tandem omnes limites egrederentur. Tabulae maiores ad plures quam septem figuras constructae hanc incertitudinem diminuerent quidem, sed non tollerent, nec impedirent, quominus omnes limites superaret, simulac orbita ad parabolam nimis prope accederet. Praeterea methodi supra traditae in hocce casu satis molestae fiunt, quoniam pars earum indirecta tentamina saepius repetita requirit: cuius incommodi taedium vel gravius est, si tabulis maioribus operamur. Haud sane igitur superfluum erit, methodum peculiarem excolere, per quam in hoc casu incertitudinem illam evitare, soloque tabularum vulgarium adminiculo praecisionem sufficientem assequi liceat.

\begin{center}
\hypertarget{orig-native-051-article034}{}\pdfbookmark[2]{34.}{orig-article-034}\textbf{34.}
\end{center}
Methodus vulgaris, per quam istis incommodis remedium afferri solet, sequentibus principiis innititur. Respondeat in ellipsi vel hyperbola, cuius excentricitas $e$, semiparameter $p$ adeoque distantia in perihelio $=\frac{p}{1+e}=q$, \SourceLeaf{052}tempori post perihelium $t$ anomalia vera $v$; respondeat porro eidem tempori in parabola, cuius semiparameter $=2q$, sive distantia in perihelio $=q$, anomalia vera $w$, massa $\mu$ vel utrimque neglecta vel utrimque aequali supposita. Tunc patet haberi
\[
\int\frac{pp\,\mathrm{d}v}{(1+e\cos v)^2}:\int\frac{4qq\,\mathrm{d}w}{(1+\cos w)^2}=\BareRoot{p}:\BareRoot{2q}
\]
integralibus a $v=0$ et $w=0$ incipientibus, sive
\[
\int\frac{(1+e)^{\frac{3}{2}}\mathrm{d}v}{(1+e\cos v)^2\BareRoot{2}}=\int\frac{2\mathrm{d}w}{(1+\cos w)^2}\raisebox{.45ex}{.}
\]
Designando $\frac{1-e}{1+e}$ per $\alpha$, $\operatorname{tang}\frac{1}{2}v$ per $\theta$, integrale prius invenitur
\[
\begin{aligned}
={}&\BareRoot{(1+\alpha)}\cdot\{\theta+\tfrac{1}{3}\theta^3(1-2\alpha)-\tfrac{1}{5}\theta^5(2\alpha-3\alpha\alpha)\\
&\qquad+\tfrac{1}{7}\theta^7(3\alpha\alpha-4\alpha^3)-\text{etc.}\},
\end{aligned}
\]
posterius $=\operatorname{tang}\frac{1}{2}w+\frac{1}{3}\operatorname{tang}\frac{1}{2}w^3$. Ex hac aequatione facile est determinare $w$ per $\alpha$ et $v$, atque $v$ per $\alpha$ et $w$, adiumento serierum infinitarum: pro $\alpha$ si magis placet introduci potest $1-e=\frac{2\alpha}{1+\alpha}=\delta$. Quum manifesto pro $\alpha=0$ vel $\delta=0$ fiat $v=w$, hae series sequentem formam habebunt:
\[
\begin{aligned}
w&=v+\delta v^{\prime}+\delta\delta v^{\prime\prime}+\delta^3v^{\prime\prime\prime}+\text{etc.}\\
v&=w+\delta w^{\prime}+\delta\delta w^{\prime\prime}+\delta^3w^{\prime\prime\prime}+\text{etc.},
\end{aligned}
\]
ubi $v^{\prime}$, $v^{\prime\prime}$, $v^{\prime\prime\prime}$ etc. erunt functiones ipsius $v$, atque $w^{\prime}$, $w^{\prime\prime}$, $w^{\prime\prime\prime}$ etc. functiones ipsius $w$. Quoties $\delta$ est quantitas perparva, hae series celeriter convergent, paucique termini sufficient ad determinandum $w$ ex $v$, vel $v$ ex $w$. Ex $w$ invenitur $t$, vel $w$ ex $t$ eo quem supra pro motu parabolico explicavimus modo.

\begin{center}
\hypertarget{orig-native-052-article035}{}\pdfbookmark[2]{35.}{orig-article-035}\textbf{35.}
\end{center}
Expressiones analyticas trium coëfficientium primorum seriei secundae $w^{\prime}$, $w^{\prime\prime}$, $w^{\prime\prime\prime}$ \textsc{Bessel} noster evolvit, simulque pro valoribus numericis duorum primorum $w^{\prime}$, $w^{\prime\prime}$ tabulam ad singulos argumenti $w$ gradus constructam addidit (\textsc{von Zach} Monatliche Correspondenz, vol. XII. p. 197). Pro coëfficiente primo $w^{\prime}$ tabula iam ante habebatur a \textsc{Simpson} computata, quae operi clar. \textsc{Olbers} supra laudato annexa est. In plerisque casibus hacce methodo adiumento tabulae \textsc{Bessel}ianae anomaliam veram e tempore praecisione sufficiente \SourceLeaf{053}determinare licet: quod adhuc desiderandum relinquitur, ad haecce fere momenta reducitur:

I. In problemate inverso, temporis puta ex anomalia vera determinatione, ad methodum quasi indirectam confugere atque $w$ ex $v$ tentando derivare oportet. Cui incommodo ut obveniretur, series prior eodem modo tractata esse deberet ac secunda: et quum facile perspiciatur, $-v^{\prime}$ esse eandem functionem ipsius $v$, qualis $w^{\prime}$ est ipsius $w$, ita ut tabula pro $w^{\prime}$ signo tantum mutato pro $v^{\prime}$ inservire possit, nihil tam requireretur nisi tabula pro $v^{\prime\prime}$, quo utrumque problema aequali praecisione solvere liceat.

II. Interdum utique occurrere possunt casus, ubi excentricitas ab unitate parum quidem differt, ita ut methodi generales supra expositae praecisionem haud sufficientem dare videantur, nimis tamen etiamnum, quam ut in methodo peculiari modo adumbrata effectum potestatis tertiae ipsius $\delta$ altiorumque tuto contemnere liceat. In motu imprimis hyperbolico eiusmodi casus sunt possibiles, ubi, sive illas methodos adoptes sive hanc, errorem plurium secundorum evitare non possis, siquidem tabulis vulgaribus tantum ad septem figuras constructis utaris. Etiamsi vero huiusmodi casus in praxi raro occurrant, aliquid certe deesse videri posset, si in \emph{omnibus} casibus anomaliam veram intra $0^{\prime\prime}{,}1$ aut saltem $0^{\prime\prime}{,}2$ determinare non liceret, nisi tabulae maiores consulerentur, quas tamen ad libros rariores referendas esse constat. Haud igitur prorsus superfluam visum iri speramus expositionem methodi peculiaris, qua iamdudum usi sumus, quaeque eo etiam nomine se commendabit, quod ad excentricitates ab unitate parum diversas haud limitata est, sed hocce saltem respectu applicationem generalem patitur.

\begin{center}
\hypertarget{orig-native-053-article036}{}\pdfbookmark[2]{36.}{orig-article-036}\textbf{36.}
\end{center}
Antequam hanc methodum exponere aggrediamur, observare conveniet, incertitudinem methodorum generalium supra traditarum in orbitis ad parabolae similitudinem vergentibus sponte desinere, simulac $E$ vel $F$ ad magnitudinem considerabilem increverint, quod quidem in magnis demum a Sole distantiis fiet. Quod ut ostendámus, errorem maximum in ellipsi possibilem, quem in art. 32, IV invenimus $\frac{3\omega ea\sin v}{\lambda r}\cdot206265^{\prime\prime}$ ita exhibemus
\[
\frac{3\omega e\BareRoot{(1-ee)}.\sin E}{\lambda(1-e\cos E)^2}\cdot206265^{\prime\prime},
\]
\SourceLeaf{054}unde sponte patet, errorem arctis semper limitibus circumscriptum esse, simulac $E$ valorem considerabilem acquisiverit, sive simulac $\cos E$ ab unitate magis recesserit quantumvis magna sit excentricitas. Quod adhuc luculentius apparebit per tabulam sequentem, in qua valorem numericum maximum istius formulae pro quibusdam valoribus determinatis computavimus (pro septem figuris decimalibus):
\begin{center}
\begin{tabular}{r|lr}
$E=10^0$ & error maximus $=$ & $3^{\prime\prime}{,}04$\\
$20$ & & $0{,}76$\\
$30$ & & $0{,}34$\\
$40$ & & $0{,}19$\\
$50$ & & $0{,}12$\\
$60$ & & $0{,}08$
\end{tabular}
\end{center}
\noindent Simili modo res se habet in hyperbola, ut statim apparet, si expressio in art. 32, VII eruta sub hanc formam ponitur $\frac{\omega\cos F.(\cos F+3e\sin F)\BareRoot{(ee-1)}}{\lambda(e-\cos F)^2}206265^{\prime\prime}$. Valores maximos huius expressionis pro quibusdam valoribus determinatis ipsius $F$ tabula sequens exhibet:
\begin{center}
\begin{tabular}{r|r|r|r}
\hline
$F$ & \multicolumn{2}{c|}{$u$} & error maximus\\
\hline
$10^0$ & $1{,}192$ & $0{,}839$ & $8^{\prime\prime}{,}66$\\
$20$ & $1{,}428$ & $0{,}700$ & $1{,}38$\\
$30$ & $1{,}732$ & $0{,}577$ & $0{,}47$\\
$40$ & $2{,}144$ & $0{,}466$ & $0{,}22$\\
$50$ & $2{,}747$ & $0{,}364$ & $0{,}11$\\
$60$ & $3{,}732$ & $0{,}268$ & $0{,}06$\\
$70$ & $5{,}671$ & $0{,}176$ & $0{,}03$
\end{tabular}
\end{center}
\noindent Quoties itaque $E$ vel $F$ ultra $40^0$ vel $50^0$ egreditur (qui tamen casus in orbitis a parabola parum discrepantibus haud facile occurret, quum corpora coelestia in talibus orbitis incedentia in tantis a Sole distantiis oculis nostris plerumque se subducant), nulla aderit ratio, cur methodum generalem deseramus. Ceterum in tali casu etiam series de quibus in art. 34 egimus nimis lente convergerent: neutiquam igitur pro defectu methodi nunc explicandae haberi potest, quod iis imprimis casibus adaptata est, ubi $E$ vel $F$ ultra valores modicos nondum excrevit.

\begin{center}
\SourceLeaf{055}\pdfbookmark[2]{37.}{orig-article-037}\textbf{37.}
\end{center}
Resumamus in motu elliptico aequationem inter anomaliam excentricam et tempus
\[
E-e\sin E=\frac{kt\BareRoot{(1+\mu)}}{a^{\frac{3}{2}}},
\]
ubi $E$ in partibus radii expressam supponimus. Factorem $\BareRoot{(1+\mu)}$ abhinc omittemus; si unquam casus occurreret, ubi eius rationem habere in potestate operaeque pretium esset, signum $t$ non tempus ipsum post perihelium, sed hoc tempus per $\BareRoot{(1+\mu)}$ multiplicatum exprimere deberet. Designamus porro per $q$ distantiam in perihelio, et pro $E$ et $\sin E$ introducimus quantitates $E-\sin E$ et $E-\tfrac{1}{10}(E-\sin E)=\tfrac{9}{10}E+\tfrac{1}{10}\sin E$: rationem cur has potissimum eligamus lector attentus ex sequentibus sponte deprehendet. Hoc modo aequatio nostra formam sequentem induit:
\[
(1-e)(\tfrac{9}{10}E+\tfrac{1}{10}\sin E)+(\tfrac{1}{10}+\tfrac{9}{10}e)(E-\sin E)=kt\left(\frac{1-e}{q}\right)^{\frac{3}{2}}.
\]
Quatenus $E$ ut quantitas parva ordinis primi spectatur, erit $\tfrac{9}{10}E+\tfrac{1}{10}\sin E=E-\tfrac{1}{60}E^3+\tfrac{1}{1200}E^5-\text{etc.}$ quantitas ordinis primi, contra $E-\sin E=\tfrac{1}{6} E^3-\tfrac{1}{120}E^5+\tfrac{1}{5040}E^7-\text{etc.}$ quantitas ordinis tertii. Statuendo itaque
\[
\frac{6(E-\sin E)}{\frac{9}{10}E+\frac{1}{10}\sin E}=4A,\qquad
\frac{\frac{9}{10}E+\frac{1}{10}\sin E}{2\BareRoot{A}}=B,
\]
erit $4A=E^2-\tfrac{1}{30}E^4-\tfrac{1}{5040}E^6-\text{etc.}$ quantitas ordinis secundi, atque $B=1+\tfrac{3}{2800}E^4-\text{etc.}$ ab unitate quantitate quarti ordinis diversa. Aequatio nostra autem hinc fit
\[
\text{1)}\qquad B\left\{2(1-e)A^{\frac{1}{2}}+\tfrac{2}{15}(1+9e)A^{\frac{3}{2}}\right\}=kt\left(\frac{1-e}{q}\right)^{\frac{3}{2}}.
\]

Per tabulas vulgares trigonometricas $\tfrac{9}{10}E+\tfrac{1}{10}\sin E$ quidem praecisione sufficiente calculari potest, non tamen $E-\sin E$, quoties $E$ est angulus parvus: hacce igitur via quantitates $A$ et $B$ satis exacte determinare non liceret. Huic autem difficultati remedium afferret tabula peculiaris, ex qua cum argumento $E$ aut ipsum $B$ aut logarithmum ipsius $B$ excerpere possemus: subsidia ad constructionem talis tabulae necessaria cuique in analysi vel mediocriter versato facile se offerent. Adiumento aequationis
\[
\frac{9E+\sin E}{20B}=\BareRoot{A}
\]
\SourceLeaf{056}etiam $\BareRoot{A}$, atque hinc $t$ per formulam 1), omni quae desiderari potest praecisione determinare liceret.

Ecce specimen talis tabulae, quod saltem léntam augmentationem ipsius $\log B$ manifestabit: superfluum esset, hanc tabulam maiori extensione elaborare, infra enim tabulas formae multo commodioris descripturi sumus:
\begin{center}
\begin{tabular}{|r|r||r|r||r|r|}
\hline
$E$ & $\log B$ & $E$ & $\log B$ & $E$ & $\log B$\\
\hline
$0^0$ & $0{,}000\,0000$ & $25^0$ & $0{,}000\,0168$ & $50^0$ & $0{,}000\,2675$\\
$5$ & $00$ & $30$ & $0349$ & $55$ & $3910$\\
$10$ & $04$ & $35$ & $0645$ & $60$ & $5526$\\
$15$ & $22$ & $40$ & $1099$ & & \\
$20$ & $69$ & $45$ & $1758$ & & \\
\hline
\end{tabular}
\end{center}

\begin{center}
\hypertarget{orig-native-056-article038}{}\pdfbookmark[2]{38.}{orig-article-038}\textbf{38.}
\end{center}
Haud inutile erit, ea quae in art. praec. sunt tradita exemplo illustrare. Proposita sit anomalia vera $=100^0$, excentricitas $=0{,}967\,6456\,7$, $\log q=9{,}765\,6500$. Ecce iam calculum pro $E$, $B$, $A$ et $t$:
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[18em][l]{$\log\operatorname{tang}\tfrac{1}{2}v$\hfill .\,.\,.\,.} & $0{,}076\,1865$\\[.3em]
\makebox[18em][l]{$\log\BareRoot{\dfrac{1-e}{1+e}}$\hfill .\,.\,.\,.\,.} & $9{,}107\,9927$\\[.4em]
\hline
\makebox[18em][l]{$\log\operatorname{tang}\tfrac{1}{2}E$\hfill .\,.\,.} & $9{,}184\,1792$,
\end{tabular}
\end{center}
\noindent unde $\tfrac{1}{2}E=8^0\,41^{\prime}\,19^{\prime\prime}{,}32$, atque $E=17^0\,22^{\prime}\,38^{\prime\prime}{,}64$. Huic valori ipsius $E$ respondet $\log B=0{,}000\,0040$; porro invenitur in partibus radii $E=0{,}303\,2928$, $\sin E=0{,}298\,6643$, unde $\tfrac{9}{20}E+\tfrac{1}{20}\sin E=0{,}151\,4150$, cuius logarithmus $=9{,}180\,1689$, adeoque $\log A^{\frac{1}{2}}=9{,}180\,1649$. Hinc deducitur per formulam 1) art. praec.
\begin{center}
\begin{tabular}{@{}lrl l@{}}
\multicolumn{3}{@{}l}{\makebox[22em][l]{$\log\dfrac{2Bq^{\frac{3}{2}}}{k\BareRoot{(1-e)}}$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.}} & $2{,}458\,9614$\\[.4em]
\multicolumn{3}{@{}l}{\makebox[22em][l]{$\log A^{\frac{1}{2}}$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}} & $9{,}180\,1649$\\[.3em]
\hline
$\log$ & $43{,}56386$ & $=$ & $1{,}639\,1263$\\[.3em]
 & $19{,}98014$ & & \\
\cline{2-2}
 & $63{,}54400$ & $=t$ &
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[22em][l]{$\log\dfrac{2B(1+9e)}{15k}\left(\dfrac{q}{1-e}\right)^{\frac{3}{2}}$\hfill .\,.\,.} & $3{,}760\,1038$\\[.4em]
\makebox[22em][l]{$\log A^{\frac{3}{2}}$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $7{,}540\,4947$\\[.3em]
\hline
$\log 19{,}98014$\hfill $=$ & $1{,}300\,5985$
\end{tabular}
\end{center}
\noindent Tractando idem exemplum secundum methodum vulgarem, invenitur $e\sin E$ in \SourceLeaf{057}secundis $=59610^{\prime\prime}{,}79=16^0\,33^{\prime}\,30^{\prime\prime}{,}79$, unde anomalia media $=49^{\prime}\,7^{\prime\prime}{,}85=2947^{\prime\prime}{,}85$. Hinc et ex $\log k\left(\dfrac{1-e}{q}\right)^{\frac{3}{2}}=1{,}666\,4302$ derivatur $t=63{,}54410$. Differentia, quae hic tantum est $10\,000^{\mathrm{ma}}$ pars unius diei, conspirantibus erroribus facile triplo vel quadruplo maior evadere potuisset.

Ceterum patet, solo adiumento talis tabulae pro $\log B$ etiam problema inversum omni praecisione solvi posse, determinando $E$ per tentamina repetita, ita ut valor ipsius $t$ inde calculatus cum proposito congruat. Sed haec operatio satis molesta foret: quamobrem iam ostendemus, quomodo tabulam auxiliarem multo commodius adornare, tentamina vaga omnino evitare, totumque calculum ad algorithmum maxime concinnum atque expeditum reducere liceat, qui nihil desiderandum relinquere videtur.

\begin{center}
\hypertarget{orig-native-057-article039}{}\pdfbookmark[2]{39.}{orig-article-039}\textbf{39.}
\end{center}
Dimidiam fere partem laboris quem illa tentamina requirerent abscindi posse statim obvium est, si tabula ita adornata habeatur, ex qua $\log B$ immediate argumento $A$ desumere liceat. Tres tunc superessent operationes; prima indirecta, puta determinatio ipsius $A$, ut aequationi 1) art. 37 satisfiat; secunda, determinatio ipsius $E$ ex $A$ et $B$, quae fit directe vel per aequationem $E=2B(A^{\frac{1}{2}}+\tfrac{1}{15}A^{\frac{3}{2}})$, vel per hanc $\sin E=2B(A^{\frac{1}{2}}-\tfrac{3}{5}A^{\frac{3}{2}})$; tertia, determinatio ipsius $v$ ex $E$ per aequ. VII art. 8. Operationem primam ad algorithmum expeditum et a tentaminibus vagis liberum reducemus; secundam et tertiam vero in unicam contrahemus, tabulae nostrae quantitatem novam $C$ inserendo, quo pacto ipsa $E$ omnino opus non habebimus, simulque pro radio vectore formulam elegantem et commodam nanciscemur. Quae singula ordine suo iam persequemur.

Primo aequationem 1) ita transformabimus, ut tabulam \textsc{Barker}ianam ad eius solutionem adhibere liceat. Statuemus ad hunc finem $A^{\frac{1}{2}}=\operatorname{tang}\tfrac{1}{2}w\,\mathord{.}\,\BareRoot{\frac{5-5e}{1+9e}}$, unde fit
\[
75\operatorname{tang}\tfrac{1}{2}w+25\operatorname{tang}\tfrac{1}{2}w^3=\frac{75kt\BareRoot{(\tfrac{1}{5}+\tfrac{9}{5}e)}}{2Bq^{\frac{3}{2}}}=\frac{\alpha t}{B},
\]
designando constantem $\frac{75k\BareRoot{(\tfrac{1}{5}+\tfrac{9}{5}e)}}{2q^{\frac{3}{2}}}$ per $\alpha$\HistoricalNoteEight{Handschriftliche Bemerkung:] Wenn man \textsc{Burckhardts} Tafel [Connaissance des Temps 1818; s. auch Bd. VI. S. 596] braucht, $\frac{\BareRoot{(\tfrac{1}{10}+\tfrac{9}{10}e)}}{q^{\frac{3}{2}}}=\alpha$.}. Si itaque $B$ esset cognita, $w$ illico \SourceLeaf{058}e tabula \textsc{Barker}iana desumi posset, ubi est anomalia vera, cui respondet motus medius $\frac{\alpha t}{B}$; ex $w$ derivabitur $A$ per formulam $A=\beta\operatorname{tang}\tfrac{1}{2}w^2$, designando constantem $\frac{5-5e}{1+9e}$ per $\beta$. Iam etsi $B$ demum ex $A$ per tabulam nostram auxiliarem innotescat, tamen propter perparvam ipsius ab unitate differentiam praevidere licet, $w$ et $A$ levi tantum errore affectas provenire posse, si ab initio divisor $B$ omnino negligatur. Determinabimus itaque primo, levi tantum calamo, $w$ et $A$, statuendo $B=1$; cum valore approximato ipsius $A$ e tabula nostra auxiliari inveniemus ipsam $B$, cum qua eundem calculum exactius repetemus; plerumque respondebit valori sic correcto ipsius $A$ prorsus idem valor ipsius $B$, qui ex approximato inventus erat, ita ut nova operationis repetitio superflua sit, talibus casibus exceptis, ubi valor ipsius $E$ iam valde considerabilis fuerit. Ceterum vix opus erit monere, si forte iam ab initio valor ipsius $B$ quomodocunque approximatus aliunde innotuerit (quod semper fiet, quoties e pluribus locis, haud multum ab invicem distantibus, computandis unus aut alter iam sunt absoluti), praestare, hoc statim in prima approximatione uti: hoc modo calculator scitus saepissime ne una quidem calculi repetitione opus habebit. Hanc celerrimam approximationem inde assecuti sumus, quod $B$ ab $1$ differentia ordinis quarti tantum distat, in coëfficientem perparvum numericum insuper multiplicata, quod commodum praeparatum esse iam perspicietur per introductionem quantitatum $E-\sin E$, $\tfrac{9}{10}E+\tfrac{1}{10}\sin E$ loco ipsarum $E$, $\sin E$.

\begin{center}
\hypertarget{orig-native-058-article040}{}\pdfbookmark[2]{40.}{orig-article-040}\textbf{40.}
\end{center}
Quum ad operationem tertiam, puta determinationem anomaliae verae, angulus $E$ ipse non requiratur, sed tantum $\operatorname{tang}\tfrac{1}{2}E$ sive potius $\log\operatorname{tang}\tfrac{1}{2}E$, operatio illa cum secunda commode iungi posset, si tabula nostra immediate suppeditaret logarithmum quantitatis $\frac{\operatorname{tang}\tfrac{1}{2}E}{\BareRoot{A}}$, quae ab $1$ quantitate ordinis secundi differt. Maluimus tamen tabulam nostram modo aliquantulum diverso adornare, quo extensione minuta nihilominus interpolationem multo commodiorem assecuti sumus. Scribendo brevitatis gratia $T$ pro $\operatorname{tang}\tfrac{1}{2}E^2$, valor ipsius $A$ in art. 37 traditus $\frac{15(E-\sin E)}{9E+\sin E}$ facile transmutatur in
\[
A=\frac{T-\tfrac{6}{5}T^2+\tfrac{9}{7}T^3-\tfrac{12}{9}T^4+\tfrac{15}{11}T^5-\text{etc.}}{1-\tfrac{6}{15}T+\tfrac{7}{25}T^2-\tfrac{8}{35}T^3+\tfrac{9}{45}T^4-\text{etc.}},
\]
\SourceLeaf{059}ubi lex progressionis obvia est. Hinc deducitur per conversionem serierum
\[
\begin{aligned}
\frac{A}{T}&=1-\frac{4}{5}A+\frac{8}{175}A^2+\frac{8}{525}A^3\\
&\quad+\frac{1896}{336875}A^4+\frac{28744}{13138125}A^5+\text{etc.}\mbox{\HistoricalDisplayNoteMark}
\end{aligned}
\]
\noindent\HistoricalDisplayNoteText{Handschriftliche Bemerkung:]
\[
\begin{aligned}
\log\operatorname{hyp}\frac{A}{T}&=-\frac{4}{5}A-\frac{48}{175}A^2-\frac{104}{875}A^3-\cdot\cdot\cdot\\
&=-\frac{4}{5}T+\frac{64}{175}T^2-\frac{8}{35}T^3+\cdot\cdot\cdot
\end{aligned}
\]
\[
\log\frac{A}{T}=-2Am=-2Tm'
\]
\begin{center}
\begin{tabular}{c|c|c@{\hspace{2em}}c|c}
$A$ & $\log m$ & $\log n$ & $T$ & $\log m'$ \\
$0.000$ & $9.23984$ & $9.63778$ & $0.000$ & $9.23984$ \\
$0.010$ & $9.24134$ & $9.63909$ & $0.010$ & $9.23787$ \\
$0.020$ & $9.24284$ & $9.64041$ & $0.020$ & $9.23591$ \\
$0.030$ & $9.24435$ & $9.64172$ & &
\end{tabular}
\end{center}
\[
\begin{gathered}
\operatorname{tang}\tfrac{1}{2}v=M\gamma\operatorname{tang}\tfrac{1}{2}w,\qquad r=\frac{q\sec\tfrac{1}{2}v^2}{N},\\
\log M=Am,\qquad \log N=An.
\end{gathered}
\]
}
Statuendo igitur $\frac{A}{T}=1-\frac{4}{5}A+C$, erit $C$ quantitas ordinis quarti, qua in tabulam nostram recepta, ab $A$ protinus transire possumus ad $v$ per formulam
\[
\operatorname{tang}\tfrac{1}{2}v=\BareRoot{\frac{1+e}{1-e}}\,\mathord{.}\,\BareRoot{\frac{A}{1-\frac{4}{5}A+C}}=\frac{\gamma\operatorname{tang}\tfrac{1}{2}w}{\BareRoot{(1-\frac{4}{5}A+C)}},
\]
designando per $\gamma$ constantem $\BareRoot{\frac{5+5e}{1+9e}}\cdot$ Hoc modo simul lucramur calculum percommodum pro radio vectore. Fit enim (art. 8, VI)
\[
\begin{aligned}
r&=\frac{q\cos\tfrac{1}{2}E^2}{\cos\tfrac{1}{2}v^2}=\frac{q}{(1+T)\cos\tfrac{1}{2}v^2}\\
&=\frac{(1-\frac{4}{5}A+C)q}{(1+\frac{1}{5}A+C)\cos\tfrac{1}{2}v^2}\cdot
\end{aligned}
\]

\begin{center}
\hypertarget{orig-native-059-article041}{}\pdfbookmark[2]{41.}{orig-article-041}\textbf{41.}
\end{center}
Nihil iam superest, nisi ut etiam problema inversum, puta determinationem temporis ex anomalia vera, ad algorithmum expeditiorem reducamus: ad hunc finem tabulae nostrae columnam novam pro $T$ adiecimus. Computabitur itaque primo $T$ ex $v$ per formulam $T=\frac{1-e}{1+e}\operatorname{tang}\tfrac{1}{2}v^2$; dein ex tabula nostra argumento $T$ desumetur $A$ et $\log B$, sive (quod exactius, imo etiam commodius est) $C$ et $\log B$, atque hinc $A$ per formulam $A=\frac{(1+C)T}{1+\frac{4}{5}T}$; tandem ex $A$ et $B$ eruetur $t$ per formulam 1) art. 37. Quodsi hic quoque tabulam \textsc{Barker}ianam in usum vocare placet, quod tamen in hoc problemate inverso calculum minus sublevat, non opus est ad $A$ respicere, sed statim habetur
\[
\operatorname{tang}\tfrac{1}{2}w=\operatorname{tang}\tfrac{1}{2}v\,\mathord{.}\,\BareRoot{\frac{1+C}{\gamma\gamma(1+\frac{4}{5}T)}},
\]
atque hinc tempus $t$, multiplicando motum medium anomaliae verae $w$ in tabula \textsc{Barker}iana respondentem per $\frac{B}{\alpha}\cdot$

\SourceLeaf{060}
\begin{center}
\pdfbookmark[2]{42.}{orig-article-042}\textbf{42.}
\end{center}
Tabulam, qualem hactenus descripsimus, extensione idonea construximus, operique huic adiecimus (Tab. I.). Ad ellipsin sola pars prior spectat; partem alteram, quae motum hyperbolicum complectitur, infra explicabimus. Argumentum tabulae, quod est quantitas $A$, per singulas partes millesimas a $0$ usque ad $0{,}300$ progreditur; sequuntur $\log B$ et $C$, quas quantitates in partibus $10\,000\,000^{\mathrm{mis}}$, sive ad septem figuras decimales expressas subintelligere oportet; cifrae enim primae, figuris significativis praeeuntes, suppressae sunt; columna denique quarta exhibet quantitatem $T$ primo ad 5 dein ad 6 figuras computatam, quae praecisio abunde sufficit, quum haec columna ad eum tantummodo usum requiratur, ut argumento $T$ valores respondentes ipsius $\log B$ et $C$ habeantur, quoties ad normam art. praec. $t$ ex $v$ determinare lubet. Quum problema inversum, quod longe frequentioris usus est, puta determinatio ipsius $v$ et $r$ ex $t$, omnino absque quantitatis $T$ subsidio absolvatur, quantitatem $A$ pro argumento tabulae nostrae eligere maluimus quam $T$, quae alioquin argumentum aeque fere idoneum fuisset, imo tabulae constructionem aliquantulum facilitavisset. Haud superfluum erit monere, omnes tabulae numeros ad decem figuras ab origine calculatos fuisse, septemque adeo figuris, quas hic damus, ubique tuto confidere licere; methodis autem analyticis ad hunc laborem in usum vocatis hoc loco immorari non possumus, quarum explicatione copiosa nimium ab instituto nostro distraheremur. Ceterum tabulae extensio omnibus casibus, ubi methodum hactenus expositam sequi prodest, abunde sufficit, quum ultra limitem $A=0{,}3$, cui respondet $T=0{,}392374$ sive $E=64^0\,8'$, methodis artificialibus commode ut supra ostensum est abstinere liceat.

\begin{center}
\hypertarget{orig-native-060-article043}{}\pdfbookmark[2]{43.}{orig-article-043}\textbf{43.}
\end{center}
Ad maiorem disquisitionum praecedentium illustrationem exemplum calculi completi pro anomalia vera et radio vectore ex tempore adiicimus, ad quem finem numeros art. 38 resumemus. Statuimus itaque $e=0{,}967\,6456\,7$, $\log q=9{,}765\,6500$, $t=63{,}54400$, unde primo deducimus constantes $\log\alpha=0{,}305\,2357$, $\log\beta=8{,}221\,7364$, $\log\gamma=0{,}002\,8755$.

\SourceLeaf{061}Hinc fit $\log\alpha t=2{,}108\,3102$, cui respondet in tabula \textsc{Barker}i valor approximatus ipsius $w=99^0\,6^{\prime}$, unde derivatur $A=0{,}02292$, et ex tabula nostra $\log B=0{,}000\,0040$. Hinc argumentum correctum quo tabulam \textsc{Barker}i intrare oportet fit $=\log\dfrac{\alpha t}{B}=2{,}108\,3062$, cui respondet $w=99^0\,6^{\prime}\,13^{\prime\prime}{,}18$; dein calculus ulterior ita se habet:
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[18em][l]{$\log\operatorname{tang}\tfrac{1}{2}w^2$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.} & $0{,}138\,5934$\\[.3em]
\makebox[18em][l]{$\log\beta$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $8{,}221\,7364$\\[.3em]
\hline
\makebox[18em][l]{$\log A$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $8{,}360\,3298$\\[.3em]
$A$\hfill $=$ & $0{,}022\,9260\,8$\\[.3em]
\multicolumn{2}{@{}l@{}}{hinc $\log B$ perinde ut ante;}\\[.3em]
$C$\hfill $=$ & $0{,}000\,0242$\\[.3em]
$1-\tfrac{4}{5}A+C$\hfill $=$ & $0{,}981\,6833$\\[.3em]
$1+\tfrac{1}{5}A+C$\hfill $=$ & $1{,}004\,6094$
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[20em][l]{$\log\operatorname{tang}\tfrac{1}{2}w$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $0{,}069\,2967$\\[.3em]
\makebox[20em][l]{$\log\gamma$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $0{,}002\,8755$\\[.3em]
\makebox[20em][l]{$\tfrac{1}{2}\operatorname{Comp.}\log(1-\tfrac{4}{5}A+C)$\hfill .} & $0{,}004\,0143$\\[.3em]
\hline
\makebox[20em][l]{$\log\operatorname{tang}\tfrac{1}{2}v$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $0{,}076\,1865$\\[.3em]
$\tfrac{1}{2}v$\hfill $=$ & $50^0\quad0^{\prime}\quad0^{\prime\prime}$\\[.3em]
$v$\hfill $=$ & $100\quad0\quad0$\\[.3em]
\makebox[20em][l]{$\log q$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $9{,}765\,6500$\\[.3em]
\makebox[20em][l]{$2\operatorname{Comp.}\log\cos\tfrac{1}{2}v$\hfill .\,.\,.\,.\,.\,.} & $0{,}383\,8650$\\[.3em]
\makebox[20em][l]{$\log(1-\tfrac{4}{5}A+C)$\hfill .\,.\,.\,.\,.\,.\,.} & $9{,}991\,9714$\\[.3em]
\makebox[20em][l]{$\mathrm{C.}\log(1+\tfrac{1}{5}A+C)$\hfill .\,.\,.\,.\,.} & $9{,}998\,0028$\\[.3em]
\hline
\makebox[20em][l]{$\log r$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $0{,}139\,4892$
\end{tabular}
\end{center}
\noindent Si in hoc calculo factor $B$ omnino esset neglectus, anomalia vera errorusculo $1^{\prime\prime}$ tantum (in excessu) prodiisset affecta.

\begin{center}
\hypertarget{orig-native-061-article044}{}\pdfbookmark[2]{44.}{orig-article-044}\textbf{44.}
\end{center}
Motum \emph{hyperbolicum} eo brevius absolvere licebit, quoniam methodo ei quam hactenus pro motu elliptico exposuimus prorsus analoga tractandus est. Aequationem inter tempus $t$ atque quantitatem auxiliarem $u$ forma sequente exhibemus:
\[
\begin{aligned}
&(e-1)\left\{\tfrac{1}{20}\left(u-\frac{1}{u}\right)+\tfrac{9}{10}\log u\right\}\\
&\quad+\left(\tfrac{1}{10}+\tfrac{9}{10}e\right)\left\{\tfrac{1}{2}\left(u-\frac{1}{u}\right)-\log u\right\}=kt\left(\frac{e-1}{q}\right)^{\frac{3}{2}},
\end{aligned}
\]
\noindent ubi logarithmi sunt hyperbolici, atque $\tfrac{1}{20}\left(u-\dfrac{1}{u}\right)+\tfrac{9}{10}\log u$ quantitas ordinis primi, $\tfrac{1}{2}\left(u-\dfrac{1}{u}\right)-\log u$ quantitas ordinis tertii, simulac $\log u$ tamquam quantitas parva ordinis primi spectatur. Statuendo itaque
\[
\begin{aligned}
\frac{6\left\{\tfrac{1}{2}\left(u-\frac{1}{u}\right)-\log u\right\}}{\tfrac{1}{20}\left(u-\frac{1}{u}\right)+\tfrac{9}{10}\log u}&=4A,\\[.7em]
\frac{\tfrac{1}{20}\left(u-\frac{1}{u}\right)+\tfrac{9}{10}\log u}{2\BareRoot{A}}&=B,
\end{aligned}
\]
\noindent\SourceLeaf{062}erit $A$ quantitas ordinis secundi, $B$ autem ab unitate differentia ordinis quarti discrepabit. Aequatio nostra tunc formam sequentem induet:
\[
\text{2)}\qquad B\left\{2(e-1)A^{\frac{1}{2}}+\tfrac{2}{15}(1+9e)A^{\frac{3}{2}}\right\}=kt\left(\frac{e-1}{q}\right)^{\frac{3}{2}},
\]
\noindent quae aequationi 1) art. 37 prorsus analoga est. Statuendo porro $\left(\dfrac{u-1}{u+1}\right)^2=T$, erit $T$ ordinis secundi, et per methodum serierum infinitarum invenietur
\[
\begin{aligned}
\frac{A}{T}&=1+\tfrac{4}{5}A+\tfrac{8}{175}A^2-\tfrac{8}{525}A^3\\
&\quad+\tfrac{1896}{336875}A^4-\tfrac{28744}{13138125}A^5+\text{etc.}
\end{aligned}
\]
\noindent Quamobrem ponendo $\dfrac{A}{T}=1+\tfrac{4}{5}A+C$, erit $C$ quantitas ordinis quarti, atque $A=\dfrac{(1+C)T}{1-\tfrac{4}{5}T}\mathord{\raisebox{.35ex}{.}}$ Denique pro radio vectore ex aequ. VII art. 21 facile sequitur
\[
r=\frac{q}{(1-T)\cos\tfrac{1}{2}v^2}=\frac{(1+\tfrac{4}{5}A+C)q}{(1-\tfrac{1}{5}A+C)\cos\tfrac{1}{2}v^2}\mathord{\raisebox{.35ex}{.}}
\]

\begin{center}
\hypertarget{orig-native-062-article045}{}\pdfbookmark[2]{45.}{orig-article-045}\textbf{45.}
\end{center}
Pars posterior tabulae primae operi huic annexae ad motum hyperbolicum spectat, ut iam supra monuimus, et pro argumento $A$ (utrique tabulae parti communi) logarithmum ipsius $B$ atque quantitatem $C$ ad septem figuras decimales (cifris praecedentibus omissis), quantitatem $T$ vero ad quinque dein ad sex figuras sistit. Extensa est haec pars, perinde ut prior, usque ad $A=0{,}300$, cui respondet $T=0{,}241207$, $u=2{,}930$ vel $=0{,}341$, $F=\pm52^0\,19'$; ulterior extensio superflua fuisset (art. 36).

Ecce iam ordinem calculi tum pro determinatione temporis ex anomalia vera tum pro determinatione anomaliae verae ex tempore. In problemate priori habebitur $T$ per formulam $T=\frac{e-1}{e+1}\operatorname{tang}\tfrac{1}{2}v^2$; ex $T$ tabula nostra dabit $\log B$ et $C$, unde erit $A=\frac{(1+C)T}{1-\tfrac{4}{5}T}$; hinc tandem per formulam 2) art. praec. invenietur $t$. In problemate posteriori computabuntur primo logarithmi constantium
\[
\begin{aligned}
\alpha&=\frac{75k\BareRoot{(\tfrac{1}{5}+\tfrac{9}{5}e)}}{2q^{\frac{3}{2}}}\mbox{\HistoricalDisplayNoteMark}\\[.7em]
\beta&=\frac{5e-5}{1+9e}\\[.7em]
\gamma&=\BareRoot{\frac{5e+5}{1+9e}}\mathord{\raisebox{.35ex}{.}}
\end{aligned}
\]
\noindent\HistoricalDisplayNoteText{Handschriftliche Bemerkung, welche sich auf eine von \textsc{Gauss} zu seinem eignen Gebrauch im Jahr 1816 berechnete noch nicht gedruckte Tafel bezieht, auf die in diesem Bande zurückgekommen werden wird:] in tabula nostra $\alpha=\frac{k\BareRoot{(\tfrac{1}{5}+\tfrac{9}{5}e)}}{q^{\frac{3}{2}}}\mathord{\raisebox{.35ex}{.}}$}
\SourceLeaf{063}Tunc determinabitur $A$ ex $t$ prorsus eodem modo ut in motu elliptico, ita scilicet ut motui medio $\frac{\alpha t}{B}$ in tabula \textsc{Barker}i respondeat anomalia vera $w$ atque fiat $A=\beta\operatorname{tang}\tfrac{1}{2}w^2$; eruetur scilicet primo valor approximatus ipsius $A$ neglecto vel si subsidia adsunt aestimato factore $B$; hinc tabula nostra suppeditabit valorem approximatum ipsius $B$, cum quo operatio repetetur; valor novus ipsius $B$ hoc modo prodiens vix unquam correctionem sensibilem passus, neque adeo nova calculi iteratio necessaria erit. Correcto valore ipsius $A$ e tabula desumetur $C$, quo facto habebitur
\[
\begin{aligned}
\operatorname{tang}\tfrac{1}{2}v&=\frac{\gamma\operatorname{tang}\tfrac{1}{2}w}{\BareRoot{(1+\tfrac{4}{5}A+C)}},\\[.7em]
r&=\frac{(1+\tfrac{4}{5}A+C)q}{(1-\tfrac{1}{5}A+C)\cos\tfrac{1}{2}v^2}\mathord{\raisebox{.35ex}{.}}
\end{aligned}
\]
Patet hinc, inter formulas pro motu elliptico et hyperbolico nullam omnino differentiam reperiri, si modo $\beta$, $A$ et $T$ in motu hyperbolico tamquam quantitates negativas tractemus.

\begin{center}
\hypertarget{orig-native-063-article046}{}\pdfbookmark[2]{46.}{orig-article-046}\textbf{46.}
\end{center}
Motum hyperbolicum quoque aliquot exemplis illustravisse haud inutile erit, ad quem finem numeros artt. 23, 26 resumemus.

I. Data sunt $e=1{,}261\,8820$, $\log q=0{,}020\,1657$, $v=18^0\,51^{\prime}\,0^{\prime\prime}$: quaeritur $t$. Habemus
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[20em][l]{$2\log\operatorname{tang}\tfrac{1}{2}v$\hfill .\,.\,.\,.\,.\,.\,.\,.} & $8{,}440\,2018$\\[.3em]
\makebox[20em][l]{$\log\dfrac{e-1}{e+1}$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $9{,}063\,6357$\\[.4em]
\hline
\makebox[20em][l]{$\log T$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $7{,}503\,8375$\\[.3em]
$T$\hfill $=$ & $0{,}003\,1903\,4$\\[.3em]
$\log B$\hfill $=$ & $0{,}000\,0001$\\[.3em]
$C$\hfill $=$ & $0{,}000\,0005$
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{@{}lrl l@{}}
\multicolumn{3}{@{}l}{\makebox[22em][l]{$\log\dfrac{2Bq^{\frac{3}{2}}}{k\BareRoot{(e-1)}}$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.}} & $2{,}386\,6444$\\[.4em]
\multicolumn{3}{@{}l}{\makebox[22em][l]{$\log A^{\frac{1}{2}}$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}} & $8{,}752\,4738$\\[.3em]
\hline
$\log$ & $13{,}77584$ & $=$ & $1{,}139\,1182$\\[.3em]
 & $0{,}13861$ & & \\
\cline{2-2}
 & $13{,}91445$ & $=t$ &
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[22em][l]{$\log T$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $7{,}503\,8375$\\[.3em]
\makebox[22em][l]{$\log(1+C)$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $0{,}000\,0002$\\[.3em]
\makebox[22em][l]{$\mathrm{C.}\log(1-\tfrac{4}{5}T)$\hfill .\,.\,.\,.\,.\,.} & $0{,}001\,1099$\\[.3em]
\hline
\makebox[22em][l]{$\log A$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $7{,}504\,9476$
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[22em][l]{$\log\dfrac{2B(1+9e)}{15k}\left(\dfrac{q}{e-1}\right)^{\frac{3}{2}}$\hfill .\,.\,.} & $2{,}884\,3582$\\[.4em]
\makebox[22em][l]{$\log A^{\frac{3}{2}}$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $6{,}257\,4214$\\[.3em]
\hline
$\log 0{,}138605$\hfill $=$ & $9{,}141\,7796$
\end{tabular}
\end{center}

\SourceLeaf{064}II. Manentibus $e$ et $q$ ut ante, datur $t=65{,}41236$, quaeruntur $v$ et $r$. Invenimus logarithmos constantium
\begin{center}
\begin{tabular}{@{}ll@{}}
$\log\alpha=$ & $9{,}975\,8345$\\[.3em]
$\log\beta=$ & $9{,}025\,1649$\\[.3em]
$\log\gamma=$ & $9{,}980\,7646$.
\end{tabular}
\end{center}
\noindent Porro prodit $\log\alpha t=1{,}791\,4943$, unde per tabulam \textsc{Barker}i valor approximatus ipsius $w=70^0\,31^{\prime}\,44^{\prime\prime}$, atque hinc $A=0{,}052983$. Huic $A$ in tabula nostra respondet $\log B=0{,}000\,0207$; unde $\log\dfrac{\alpha t}{B}=1{,}791\,4736$, valor correctus ipsius $w=70^0\,31^{\prime}\,36^{\prime\prime}{,}86$. Calculi operationes reliquae ita se habent:
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[22em][l]{$2\log\operatorname{tang}\tfrac{1}{2}w$\hfill .\,.\,.\,.\,.\,.} & $9{,}698\,9398$\\[.3em]
\makebox[22em][l]{$\log\beta$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $9{,}025\,1649$\\[.3em]
\hline
\makebox[22em][l]{$\log A$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $8{,}724\,1047$\\[.3em]
$A$\hfill $=$ & $0{,}052\,9791\,1$\\[.3em]
\multicolumn{2}{@{}l@{}}{$\log B$ ut ante}\\[.3em]
$C$\hfill $=$ & $0{,}000\,1261$\\[.3em]
$1+\tfrac{4}{5}A+C$\hfill $=$ & $1{,}042\,5094$\\[.3em]
$1-\tfrac{1}{5}A+C$\hfill $=$ & $0{,}989\,5303$
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[22em][l]{$\log\operatorname{tang}\tfrac{1}{2}w$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.} & $9{,}849\,4699$\\[.3em]
\makebox[22em][l]{$\log\gamma$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $9{,}980\,7646$\\[.3em]
\makebox[22em][l]{$\tfrac{1}{2}\mathrm{C.}\log(1+\tfrac{4}{5}A+C)$\hfill .\,.} & $9{,}990\,9600$\\[.3em]
\hline
\noalign{\vskip .3em}
\makebox[22em][l]{$\log\operatorname{tang}\tfrac{1}{2}v$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.} & $9{,}821\,1945$\\[.3em]
$\tfrac{1}{2}v$\hfill $=$ & $33^0\,31^{\prime}\,29^{\prime\prime}{,}98$\\[.3em]
$v$\hfill $=$ & $67\quad2\quad59{,}96$\\[.7em]
\makebox[22em][l]{$\log q$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $0{,}020\,1657$\\[.3em]
\makebox[22em][l]{$2\,\mathrm{C.}\log\cos\tfrac{1}{2}v$\hfill .\,.\,.\,.\,.\,.\,.} & $0{,}158\,0378$\\[.3em]
\makebox[22em][l]{$\log(1+\tfrac{4}{5}A+C)$\hfill .\,.\,.\,.\,.} & $0{,}018\,0800$\\[.3em]
\makebox[22em][l]{$\mathrm{C.}\log(1-\tfrac{1}{5}A+C)$\hfill .\,.\,.} & $0{,}004\,5709$\\[.3em]
\hline
\makebox[22em][l]{$\log r$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $0{,}200\,8544$
\end{tabular}
\end{center}
\noindent Quae supra (art. 26) inveneramus $v=67^0\,2^{\prime}\,59^{\prime\prime}{,}78$, $\log r=0{,}200\,8541$, minus exacta sunt, proprieque evadere debuisset $v=67^0\,3^{\prime}\,0^{\prime\prime}{,}00$, quo valore supposito valor ipsius $t$ per tabulas maiores fuerat computatus.
\begin{center}
\rule{7em}{.4pt}
\end{center}

\clearpage
\SourceLeaf{065}\pdfbookmark[1]{Sectio secunda.}{orig-sectio-secunda}
\begin{center}
{\large SECTIO SECUNDA.}\par\medskip
\emph{Relationes ad locum simplicem in spatio spectantes.}\par\bigskip
\hypertarget{orig-native-065-article047}{}\pdfbookmark[2]{47.}{orig-article-047}\textbf{47.}
\end{center}
In Sectione prima de motu corporum coelestium in orbitis suis actum est, nulla situs, quem hae orbitae in spatio occupant, ratione habita. Ad hunc situm determinandum, quo relationem locorum corporis coelestis ad quaevis alia spatii puncta assignare liceat, manifesto requiritur tum situs plani in quo orbita iacet respectu cuiusdam plani cogniti (e. g. plani orbitae telluris, \emph{eclipticae}), tum situs apsidum in illo plano. Quae quum commodissime ad trigonometriam sphaericam referantur, superficiem sphaericam radio arbitrario circa Solem ut centrum descriptam fingimus, in qua quodvis planum per Solem transiens circulum maximum, quaevis autem recta e Sole ducta punctum depinget. Planis aut rectis per Solem ipsum non transeuntibus plana rectasque parallelas per Solem ducimus, circulosque maximos et puncta in sphaerae superficie his respondentia etiam illa repraesentare concipimus: potest quoque sphaera radio ut vocant infinito magno descripta supponi, in qua plana rectaeque parallelae perinde repraesentantur.

Nisi itaque planum orbitae cum plano eclipticae coincidit, circuli maximi illis planis respondentes (quos etiam simpliciter orbitam et eclipticam vocabimus) duobus punctis se intersecant, quae \emph{nodi} dicuntur; in nodorum altero corpus e Sole visum e regione australi per eclipticam in borealem transibit, in altero ex hac in illam revertet; nodus prior \emph{ascendens}, posterior \emph{descendens} appellatur. Nodorum situs in ecliptica per eorum distantiam ab aequinoctio
\SourceLeaf{066}vernali medio (\emph{longitudinem}) secundum ordinem signorum numeratam assignamus. Sit, in Fig. 1, $\AscendingNode$ nodus ascendens, $A\AscendingNode B$ pars eclipticae, $C\AscendingNode D$ pars orbitae; motus terrae et corporis coelestis fiant in directionibus ab $A$ versus $B$ et a $C$ versus $D$, patetque angulum sphaericum, quem $\AscendingNode D$ facit cum $\AscendingNode B$, a $0$ usque ad $180^0$ crescere posse, neque tamen ultra, quin $\AscendingNode$ nodus ascendens esse desinat: hunc angulum \emph{inclinationem orbitae} ad eclipticam dicimus. Situ plani orbitae per longitudinem nodi atque inclinationem orbitae determinato, nihil aliud iam requiritur, nisi distantia perihelii a nodo ascendente, quam secundum ipsam directionem motus numeramus, adeoque negativam sive inter $180^0$ et $360^0$ assumimus, quoties perihelium ab ecliptica ad austrum situm est. Notentur adhuc expressiones sequentes. Longitudo cuiusvis puncti in circulo orbitae numeratur ab eo puncto, quod retrorsum a nodo ascendente in orbita tantundem distat, quantum aequinoctium vernale ab eodem puncto retrorsum in ecliptica: hinc \emph{longitudo perihelii} erit summa longitudinis nodi et distantiae perihelii a nodo; \emph{longitudo vera} corporis \emph{in orbita} autem summa anomaliae verae et longitudinis perihelii. Denique \emph{longitudo media} vocatur summa anomaliae mediae et longitudinis perihelii: haec postrema expressio manifesto in orbitis ellipticis tantum locum habere potest.

\begin{center}
\hypertarget{orig-native-066-article048}{}\pdfbookmark[2]{48.}{orig-article-048}\textbf{48.}
\end{center}
Ut igitur corporis coelestis locum in spatio pro quovis temporis momento assignare liceat, sequentia in orbita elliptica nota esse oportebit.

I. Longitudo media pro quodam temporis momento arbitrario, quod \emph{epocha} vocatur: eodem nomine interdum ipsa quoque longitudo designatur. Plerumque pro epocha eligitur initium alicuius anni, scilicet meridies 1. Ianuarii in anno bissextili, sive meridies 31. Decembris anno communi praecedentis.

II. Motus medius inter certum temporis intervallum, e. g. in uno die solari medio, sive in diebus $365$, $365\tfrac{1}{4}$ aut $36525$.

III. Semiaxis maior, qui quidem omitti posset, quoties corporis massa aut nota est aut negligi potest, quum per motum medium iam detur (art. 7): commoditatis tamen gratia uterque semper proferri solet.

IV. Excentricitas.

V. Longitudo perihelii.

\SourceLeaf{067}VI. Longitudo nodi ascendentis.

VII. Inclinatio orbitae.

Haec septem momenta vocantur \emph{elementa} motus corporis.

In parabola et hyperbola tempus transitus per perihelium elementi primi vice fungetur; pro II tradentur quae in his sectionum conicarum generibus motui medio diurno analoga sunt (v. art. 19; in motu hyperbolico quantitas $\lambda k b^{-\frac{3}{2}}$ art. 23). In hyperbola elementa reliqua. perinde retineri poterunt, in parabola vero, ubi axis maior infinitus atque excentricitas $=1$, loco elementi III et IV sola distantia in perihelio proferetur.

\begin{center}
\hypertarget{orig-native-067-article049}{}\pdfbookmark[2]{49.}{orig-article-049}\textbf{49.}
\end{center}
Secundum vulgarem loquendi morem inclinatio orbitae, quam nos a $0$ usque ad $180^0$ numeramus, ad $90^0$ tantum extenditur, atque si angulus orbitae cum arcu $\AscendingNode B$ (Fig. 1) angulum rectum egreditur, angulus orbitae cum arcu $\AscendingNode A$ (qui est illius complementum ad $180^0$) tamquam inclinatio orbitae spectatur; in tali tunc casu addere oportebit, motum esse \emph{retrogradum} (veluti si in figura nostra $E\AscendingNode F$ partem orbitae repraesentat), ut a casu altero ubi motus \emph{directus} dicitur distinguatur. Longitudo in orbita tunc ita numerari solet, ut in $\AscendingNode$ cum longitudine huius puncti in ecliptica conveniat, in directione $\AscendingNode F$ autem \emph{decrescat}; punctum initiale itaque a quo longitudines contra ordinem motus numerantur in directione $\AscendingNode F$ tantundem a $\AscendingNode$ distat, quantum aequinoctium vernale ab eodem $\AscendingNode$ in directione $\AscendingNode A$. Quare in hoc casu longitudo perihelii erit longitudo nodi deminuta distantia perihelii a nodo\raisebox{.4ex}{.} Hoc modo alteruter loquendi usus facile in alterum convertitur, nostrum autem ideo praetulimus, ut distinctione inter motum directum et retrogradum supersedere, et pro utroque semper formulas easdem adhibere possemus, quum usus vulgaris saepenumero praecepta duplicia requirat.

\par\medskip
\hypertarget{orig-native-067-article050}{}\pdfbookmark[2]{50.}{orig-article-050}
\begin{center}\textbf{50.}\end{center}
Ratio simplicissima, puncti cuiusvis in superficie sphaerae coelestis situm respectu eclipticae determinandi, fit per ipsius distantiam ab ecliptica (\emph{latitudinem}), atque distantiam puncti, ubi ecliptica a perpendiculo demisso secatur, ab aequinoctio (\emph{longitudinem}). Latitudo, ab utraque eclipticae parte usque ad
\SourceLeaf{068}$90^0$ numerata, in regione boreali ut positiva, in australi ut negativa spectatur. Respondeant corporis coelestis loco heliocentrico, i. e. proiectioni rectae a Sole ad corpus ductae in sphaeram coelestem, longitudo $\lambda$, latitudo $\beta$; sit porro $u$ distantia loci heliocentrici a nodo ascendente (quae \emph{argumentum latitudinis} dicitur), $i$ inclinatio orbitae, $\AscendingNode$ longitudo nodi ascendentis, habebunturque inter $i$, $u$, $\beta$, $\lambda-\AscendingNode$, quae quantitates erunt partes trianguli sphaerici rectanguli, relationes sequentes, quas sine ulla restrictione valere facile evincitur:
\[
\begin{array}{rl}
\mathrm{I.}&\operatorname{tang}(\lambda-\AscendingNode)=\cos i\operatorname{tang}u\\[4pt]
\mathrm{II.}&\operatorname{tang}\beta=\operatorname{tang}i\sin(\lambda-\AscendingNode)\\[4pt]
\mathrm{III.}&\sin\beta=\sin i\sin u\\[4pt]
\mathrm{IV.}&\cos u=\cos\beta\cos(\lambda-\AscendingNode).
\end{array}
\]
Quando $i$ et $u$ sunt quantitates datae, $\lambda-\AscendingNode$ inde per aequ. I determinabitur, ac dein $\beta$ per II vel per III, siquidem $\beta$ non nimis ad $\pm90^0$ appropinquat; formula IV si placet ad calculi confirmationem adhiberi potest. Ceterum formulae I et IV docent, $\lambda-\AscendingNode$ et $u$ semper in eodem quadrante iacere, quoties $i$ est inter $0$ et $90^0$; contra $\lambda-\AscendingNode$ et $360^0-u$ ad eundem quadrantem pertinebunt, quoties $i$ est inter $90^0$ et $180^0$, sive, secundum usum vulgarem, quoties motus est retrogradus; hinc ambiguitas, quam determinatio ipsius $\lambda-\AscendingNode$ per tangentem secundum formulam I relinquit, sponte tollitur.

Formulae sequentes e praecedentium combinatione facile derivantur:
\[
\begin{array}{rl}
\mathrm{V.}&\sin(u-\lambda+\AscendingNode)=2\sin\tfrac{1}{2}i^2\sin u\cos(\lambda-\AscendingNode)\\[4pt]
\mathrm{VI.}&\sin(u-\lambda+\AscendingNode)=\operatorname{tang}\tfrac{1}{2}i\sin\beta\cos(\lambda-\AscendingNode)\\[4pt]
\mathrm{VII.}&\sin(u-\lambda+\AscendingNode)=\operatorname{tang}\tfrac{1}{2}i\operatorname{tang}\beta\cos u\\[4pt]
\mathrm{VIII.}&\sin(u+\lambda-\AscendingNode)=2\cos\tfrac{1}{2}i^2\sin u\cos(\lambda-\AscendingNode)\\[4pt]
\mathrm{IX.}&\sin(u+\lambda-\AscendingNode)=\operatorname{cotang}\tfrac{1}{2}i\sin\beta\cos(\lambda-\AscendingNode)\\[4pt]
\mathrm{X.}&\sin(u+\lambda-\AscendingNode)=\operatorname{cotang}\tfrac{1}{2}i\operatorname{tang}\beta\cos u.
\end{array}
\]
Angulus $u-\lambda+\AscendingNode$, quoties $i$ est infra $90^0$, aut $u+\lambda-\AscendingNode$, quoties $i$ est ultra $90^0$, secundum usum vulgarem \emph{reductio ad eclipticam} dicitur, est scilicet differentia inter longitudinem heliocentricam $\lambda$ atque longitudinem in orbita quae secundum illum usum est $\AscendingNode\pm u$ (secundum nostrum $\AscendingNode+u$). Quoties
\SourceLeaf{069}inclinatio vel parva est vel a $180^0$ parum diversa, ista reductio tamquam quantitas secundi ordinis spectari potest, et in hoc quidem casu praestabit, $\beta$ primo per formulam III ac dein $\lambda$ per VII aut X computare, quo pacto praecisionem maiorem quam per formulam I assequi licebit.

Demisso perpendiculo a loco corporis coelestis in spatio ad planum eclipticae, distantia puncti intersectionis a Sole \emph{distantia curtata} appellatur. Quam per $r'$, radium vectorem autem per $r$ designando, habebimus
\[
\begin{array}{rl}
\mathrm{XI.}&r'=r\cos\beta.
\end{array}
\]

\par\medskip
\hypertarget{orig-native-069-article051}{}\pdfbookmark[2]{51.}{orig-article-051}
\begin{center}\textbf{51.}\end{center}
Exempli caussa calculum in artt. 13, 14 inchoatum, cuius numeros planeta Iunonis suppeditaverat, ulterius continuabimus. Supra inveneramus anomaliam veram $315^0\,1^{\prime}\,23^{\prime\prime}{,}02$, logarithmum radii vectoris $0{,}325\,9877$: sit iam $i=13^0\,6^{\prime}\,44^{\prime\prime}{,}10$, distantia perihelii a nodo $=241^0\,10^{\prime}\,20^{\prime\prime}{,}57$, adeoque $u=196^0\,11^{\prime}\,43^{\prime\prime}{,}59$; denique sit $\AscendingNode=171^0\,7^{\prime}\,48^{\prime\prime}{,}73$. Hinc habemus:
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[18em][l]{$\log\operatorname{tang}u$\hfill .\,.\,.\,.\,.\,.\,.} & $9{,}463\,0573$\\[.3em]
\makebox[18em][l]{$\log\cos i$\hfill .\,.\,.\,.\,.\,.\,.\,.} & $9{,}988\,5266$\\[.3em]
\hline
\makebox[18em][l]{$\log\operatorname{tang}(\lambda-\AscendingNode)$\hfill .\,.} & $9{,}451\,5839$\\[.3em]
$\lambda-\AscendingNode$\hfill $=$ & $195^0\,47^{\prime}\,40^{\prime\prime}{,}25$\\[.3em]
$\lambda=$ & $6\quad55\quad28{,}98$\\[.8em]
\makebox[18em][l]{$\log r$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $0{,}325\,9877$\\[.3em]
\makebox[18em][l]{$\log\cos\beta$\hfill .\,.\,.\,.\,.\,.\,.\,.} & $9{,}999\,1289$\\[.3em]
\hline
\makebox[18em][l]{$\log r^{\prime}$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $0{,}325\,1166$
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[18em][l]{$\log\sin(\lambda-\AscendingNode)$\hfill .\,.\,.\,.} & $9{,}434\,8692_n$\\[.3em]
\makebox[18em][l]{$\log\operatorname{tang}i$\hfill .\,.\,.\,.\,.\,.\,.\,.} & $9{,}367\,2304$\\[.3em]
\hline
\makebox[18em][l]{$\log\operatorname{tang}\beta$\hfill .\,.\,.\,.\,.\,.\,.} & $8{,}802\,0996_n$\\[.3em]
$\beta$\hfill $=$ & $-3^0\,37^{\prime}\,40^{\prime\prime}{,}02$\\[.3em]
\makebox[18em][l]{$\log\cos\beta$\hfill .\,.\,.\,.\,.\,.\,.\,.} & $9{,}999\,1289$\\[.3em]
\makebox[18em][l]{$\log\cos(\lambda-\AscendingNode)$\hfill .\,.\,.} & $9{,}983\,2852_n$\\[.3em]
\hline
 & $9{,}982\,4141_n$\\[.3em]
\makebox[18em][l]{$\log\cos u$\hfill .\,.\,.\,.\,.\,.\,.\,.} & $9{,}982\,4141_n$
\end{tabular}
\end{center}
\noindent Calculus secundum formulas III, VII ita se haberet:
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[18em][l]{$\log\sin u$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $9{,}445\,4714_n$\\[.3em]
\makebox[18em][l]{$\log\sin i$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $9{,}355\,7570$\\[.3em]
\hline
\makebox[18em][l]{$\log\sin\beta$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $8{,}801\,2284_n$\\[.3em]
$\beta=$ & $-3^0\,37^{\prime}\,40^{\prime\prime}{,}02$
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[18em][l]{$\log\operatorname{tang}\tfrac{1}{2}i$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.} & $9{,}060\,4258$\\[.3em]
\makebox[18em][l]{$\log\operatorname{tang}\beta$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $8{,}802\,0996_n$\\[.3em]
\makebox[18em][l]{$\log\cos u$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $9{,}982\,4141_n$\\[.3em]
\hline
\makebox[18em][l]{$\log\sin(u-\lambda+\AscendingNode)$\hfill .\,.\,.} & $7{,}844\,9395$\\[.3em]
$u-\lambda+\AscendingNode=$ & $0^0\,24^{\prime}\,3^{\prime\prime}{,}34$\\[.3em]
$\lambda-\AscendingNode=$ & $195\quad47\quad40{,}25$
\end{tabular}
\end{center}

\SourceLeaf{070}\hypertarget{orig-native-070-article052}{}\pdfbookmark[2]{52.}{orig-article-052}
\begin{center}\textbf{52.}\end{center}
Spectando $i$ et $u$ tamquam quantitates variabiles, differentiatio aequationis III art. 50 suggerit:
\[
\operatorname{cotang}\beta\,\mathrm{d}\beta=\operatorname{cotang}i\,\mathrm{d}i+\operatorname{cotang}u\,\mathrm{d}u
\]
sive
\[
\mathrm{XII.}\quad\mathrm{d}\beta=\sin(\lambda-\AscendingNode)\,\mathrm{d}i+\sin i\cos(\lambda-\AscendingNode)\,\mathrm{d}u.
\]
Perinde per differentiationem aequationis I obtinemus
\[
\mathrm{XIII.}\quad\mathrm{d}(\lambda-\AscendingNode)=-\operatorname{tang}\beta\cos(\lambda-\AscendingNode)\,\mathrm{d}i+\frac{\cos i}{\cos\beta^2}\,\mathrm{d}u.
\]
Denique e differentiatione aequationis XI prodit
\[
\mathrm{d}r^{\prime}=\cos\beta\,\mathrm{d}r-r\sin\beta\,\mathrm{d}\beta
\]
sive
\[
\begin{aligned}
\mathrm{XIV.}\quad\mathrm{d}r^{\prime}={}&\cos\beta\,\mathrm{d}r-r\sin\beta\sin(\lambda-\AscendingNode)\,\mathrm{d}i\\
&{}-r\sin\beta\sin i\cos(\lambda-\AscendingNode)\,\mathrm{d}u.
\end{aligned}
\]
In hac ultima aequatione vel partes quae continent $\mathrm{d}i$ et $\mathrm{d}u$ per $206265^{\prime\prime}$ sunt dividendae, vel reliquae per hunc numerum multiplicandae, si mutationes ipsarum $i$ et $u$ in minutis secundis expressae supponuntur.

\par\medskip
\hypertarget{orig-native-070-article053}{}\pdfbookmark[2]{53.}{orig-article-053}
\begin{center}\textbf{53.}\end{center}
Situs puncti cuiuscunque in spatio commodissime per distantias a tribus planis sub angulis rectis se secantibus determinatur. Assumendo pro planorum uno planum eclipticae, designandoque per $z$ distantiam corporis coelestis ab hoc plano a parte boreali positive, ab australi negative sumendam, manifesto habebimus
\[
z=r'\operatorname{tang}\beta=r\sin\beta=r\sin i\sin u.
\]
Plana duo reliqua, quae per Solem quoque ducta supponemus, in sphaera coelesti circulos maximos proiicient, qui eclipticam sub angulis rectis secabunt, quorumque adeo poli in ipsa ecliptica iacebunt et $90^0$ ab invicem distabunt. Utriusque plani polum istum, a cuius parte distantiae positivae censentur, \textit{polum positivum} appellamus. Sint itaque $N$ et $N+90^0$ longitudines polorum positivorum, designenturque distantiae a planis quibus respondent respective per $x$, $y$. \SourceLeaf{071}Tunc facile perspicietur haberi
\[
\begin{aligned}
x&=r'\cos(\lambda-N)\\
&=r\cos\beta\cos(\lambda-\AscendingNode)\cos(N-\AscendingNode)\\
&\quad+r\cos\beta\sin(\lambda-\AscendingNode)\sin(N-\AscendingNode)\\[.4em]
y&=r'\sin(\lambda-N)\\
&=r\cos\beta\sin(\lambda-\AscendingNode)\cos(N-\AscendingNode)\\
&\quad-r\cos\beta\cos(\lambda-\AscendingNode)\sin(N-\AscendingNode),
\end{aligned}
\]
qui valores transeunt in
\[
\begin{aligned}
x&=r\cos(N-\AscendingNode)\cos u+r\cos i\sin(N-\AscendingNode)\sin u\\
y&=r\cos i\cos(N-\AscendingNode)\sin u-r\sin(N-\AscendingNode)\cos u.
\end{aligned}
\]
Quodsi itaque polus positivus plani ipsarum $x$ in ipso nodo ascendente collocatur, ut sit $N=\AscendingNode$, habebimus coordinatarum $x$, $y$, $z$ expressiones simplicissimas
\[
\begin{aligned}
x&=r\cos u\\
y&=r\cos i\sin u\\
z&=r\sin i\sin u.
\end{aligned}
\]
Si vero haec suppositio locum non habet, tamen formulae supra datae formam aeque fere commodam nanciscuntur per introductionem quatuor quantitatum auxiliarium $a$, $b$, $A$, $B$ ita determinatarum ut habeatur\HistoricalNoteEight{Handschriftliche Bemerkung, wozu vgl. Seite 69 Zeile 7:]
\[
\begin{aligned}
-\cos\AscendingNode'&=a\sin A\\
\cos i'\sin\AscendingNode'&=a\cos A\\
-\sin\AscendingNode'&=b\sin B\\
-\cos i'\cos\AscendingNode'&=b\cos B.
\end{aligned}
\]
}
\[
\begin{aligned}
\cos(N-\AscendingNode)&=a\sin A\\
\cos i\sin(N-\AscendingNode)&=a\cos A\\
-\sin(N-\AscendingNode)&=b\sin B\\
\cos i\cos(N-\AscendingNode)&=b\cos B
\end{aligned}
\]
(vid. art. 14, II). Manifesto tunc erit
\[
\begin{aligned}
x&=ra\sin(u+A)\\
y&=rb\sin(u+B)\\
z&=r\sin i\sin u.
\end{aligned}
\]

\par\medskip
\SourceLeaf{072}\pdfbookmark[2]{54.}{orig-article-054}
\begin{center}\textbf{54.}\end{center}
Relationes motus ad eclipticam in praecc. explicatae manifesto perinde valebunt, etiamsi pro ecliptica quodvis aliud planum substituatur, si modo situs plani orbitae ad hoc planum innotuerit; expressiones longitudo et latitudo autem tunc supprimendae erunt. Offert itaque se problema: \textit{e situ cognito plani orbitae aliusque plani novi ad eclipticam derivare situm plani orbitae ad hoc novum planum.} Sint $n\AscendingNode$, $\AscendingNode\AscendingNode'$, $n\AscendingNode'$ partes circulorum maximorum, quos planum eclipticae, planum orbitae planumque novum in sphaera coelesti proiiciunt (Fig. 2). Ut inclinatio circuli secundi ad tertium locusque nodi ascendentis absque ambiguitate assignari possit, in circulo tertio alterutra directio eligi debebit tamquam ei analoga, quae in ecliptica est secundum ordinem signorum; sit haec in fig. nostra directio ab $n$ versus $\AscendingNode'$. Praeterea duorum hemisphaeriorum, quae circulus $n\AscendingNode'$ separat, alterum censere oportebit analogum haemisphaerio boreali, alterum australi: haec vero hemisphaeria sponte iam sunt distincta, quatenus id semper quasi boreale spectatur, quod in circulo secundum ordinem signorum progredienti\footnote{Puta in \textit{interiori} sphaerae superficie, quam figura nostra repraesentat.} a dextra est. In figura igitur nostra sunt $\AscendingNode$, $n$, $\AscendingNode'$ nodi ascendentes circuli secundi in primo, tertii in primo, secundi in tertio; $180^0-n\AscendingNode\AscendingNode'$, $\AscendingNode n\AscendingNode'$, $n\AscendingNode'\AscendingNode$ inclinationes secundi ad primum, tertii ad primum, secundi ad tertium. Pendet itaque problema nostrum a solutione trianguli sphaerici, ubi e latere uno angulisque adiacentibus reliqua sunt deducenda. Praecepta vulgaria, quae in trigonometria sphaerica pro hoc casu traduntur, tamquam abunde nota supprimimus: commodius autem methodus alia in usum vocatur ex aequationibus quibusdam petita, quae in libris nostris trigonometricis frustra quaeruntur. Ecce has aequationes, quibus in sequentibus frequenter utemur: designant $a$, $b$, $c$ latera trianguli sphaerici atque $A$, $B$, $C$ angulos illis resp. oppositos:\HistoricalNoteDouble{Handschriftliche Bemerkung:] Si duo triangula communia habent duo latera $b$, $c$, erit
\[
\begin{aligned}
\mathrm{I.}\quad&\frac{\sin\frac{1}{2}(a'-a)}{\sin\frac{1}{2}(A'-A)}=\frac{\sin b\sin\frac{1}{2}(C'+C)}{\cos\frac{1}{2}(B'-B)}=\frac{\sin c\sin\frac{1}{2}(B'+B)}{\cos\frac{1}{2}(C'-C)}\\[.5em]
\mathrm{II.}\quad&-\frac{\sin\frac{1}{2}(a'+a)}{\sin\frac{1}{2}(A'-A)}=\frac{\sin b\cos\frac{1}{2}(C'+C)}{\sin\frac{1}{2}(B'-B)}=\frac{\sin c\cos\frac{1}{2}(B'+B)}{\sin\frac{1}{2}(C'-C)}\\[.5em]
\mathrm{III.}\quad&-\frac{\sin\frac{1}{2}(a'-a)}{\sin\frac{1}{2}(A'+A)}=\frac{\sin b\sin\frac{1}{2}(C'-C)}{\cos\frac{1}{2}(B'+B)}=\frac{\sin c\sin\frac{1}{2}(B'-B)}{\cos\frac{1}{2}(C'+C)}\\[.5em]
\mathrm{IV.}\quad&\frac{\sin\frac{1}{2}(a'+a)}{\sin\frac{1}{2}(A'+A)}=\frac{\sin b\cos\frac{1}{2}(C'-C)}{\sin\frac{1}{2}(B'+B)}=\frac{\sin c\cos\frac{1}{2}(B'-B)}{\sin\frac{1}{2}(C'+C)}\cdot
\end{aligned}
\]
}
\SourceLeaf{073}
\[
\mathrm{I.}\quad\frac{\sin\frac{1}{2}(b-c)}{\sin\frac{1}{2}a{,}}=\frac{\sin\frac{1}{2}(B-C)}{\cos\frac{1}{2}A}
\]
\[
\mathrm{II.}\quad\frac{\sin\frac{1}{2}(b+c)}{\sin\frac{1}{2}a}=\frac{\cos\frac{1}{2}(B-C)}{\sin\frac{1}{2}A}
\]
\[
\mathrm{III.}\quad\frac{\cos\frac{1}{2}(b-c)}{\cos\frac{1}{2}a}=\frac{\sin\frac{1}{2}(B+C)}{\cos\frac{1}{2}A}
\]
\[
\mathrm{IV.}\quad\frac{\cos\frac{1}{2}(b+c)}{\cos\frac{1}{2}a}=\frac{\cos\frac{1}{2}(B+C)}{\sin\frac{1}{2}A}\cdot
\]
Quamquam demonstrationem harum propositionum brevitatis caussa hic praeterire oporteat, quisque tamen earum veritatem in triangulis, quorum nec latera nec anguli $180^0$ excedunt, haud difficile confirmare poterit. Quodsi quidem idea trianguli sphaerici in maxima generalitate concipitur, ut nec latera nec anguli ullis limitibus restringantur (quod plurima commoda insignia praestat, attamen quibusdam dilucidationibus praeliminaribus indiget), casus existere possunt, ubi in cunctis aequationibus praecedentibus signum mutare oporteat; quoniam vero signa priora manifesto restituuntur, simulac unus angulorum vel unum laterum $360^0$ augetur vel diminuitur, signa, qualia tradidimus, semper tuto retinere licebit, sive e latere angulisque adiacentibus reliqua determinanda sint, sive ex angulo lateribusque adiacentibus; semper enim vel quaesitorum valores ipsi vel $360^0$ a veris diversi hisque adeo aequivalentes per formulas nostras elicientur. Dilucidationem copiosiorem huius argumenti ad aliam occasionem nobis reservamus: quod vero praecepta, quae tum pro solutione problematis nostri tum in aliis occasionibus formulis istis superstruemus, in omnibus casibus generaliter valent, tantisper adiumento inductionis rigorosae, i. e. completae omnium casuum enumerationis, haud difficile comprobari poterit.

\par\medskip
\hypertarget{orig-native-073-article055}{}\pdfbookmark[2]{55.}{orig-article-055}
\begin{center}\textbf{55.}\end{center}
Designando ut supra longitudinem nodi ascendentis orbitae in ecliptica per $\AscendingNode$, inclinationem per $i$; porro longitudinem nodi ascendentis plani novi in ecliptica per $n$, inclinationem per $\varepsilon$; distantiam nodi ascendentis orbitae in plano novo a nodo ascendente plani novi in ecliptica (arcum $n\AscendingNode'$ in Fig. 2) per $\AscendingNode'$, inclinationem orbitae ad planum novum per $i'$; denique arcum ab $\AscendingNode$ ad $\AscendingNode'$ secundum directionem motus per $\Delta$: erunt trianguli sphaerici nostri latera $\AscendingNode-n$, $\AscendingNode'$, $\Delta$, angulique oppositi $i'$, $180^0-i$, $\varepsilon$. Hinc erit secundum formulas art. praec.
\SourceLeaf{074}
\[
\sin\tfrac{1}{2}i'\sin\tfrac{1}{2}(\AscendingNode'+\Delta) = \sin\tfrac{1}{2}(\AscendingNode-n)\sin\tfrac{1}{2}(i+\varepsilon)
\]
\[
\sin\tfrac{1}{2}i'\cos\tfrac{1}{2}(\AscendingNode'+\Delta) = \cos\tfrac{1}{2}(\AscendingNode-n)\sin\tfrac{1}{2}(i-\varepsilon)
\]
\[
\cos\tfrac{1}{2}i'\sin\tfrac{1}{2}(\AscendingNode'-\Delta) = \sin\tfrac{1}{2}(\AscendingNode-n)\cos\tfrac{1}{2}(i+\varepsilon)
\]
\[
\cos\tfrac{1}{2}i'\cos\tfrac{1}{2}(\AscendingNode'-\Delta) = \cos\tfrac{1}{2}(\AscendingNode-n)\cos\tfrac{1}{2}(i-\varepsilon).
\]
Duae primae aequationes suppeditabunt $\frac{1}{2}(\AscendingNode'+\Delta)$ atque
$\sin\frac{1}{2}i'$; duae reliquae $\frac{1}{2}(\AscendingNode'-\Delta)$ atque $\cos\frac{1}{2}i'$;
ex $\frac{1}{2}(\AscendingNode'+\Delta)$ et $\frac{1}{2}(\AscendingNode'-\Delta)$ demanabunt $\AscendingNode'$ et
$\Delta$; ex $\sin\frac{1}{2}i'$ aut $\cos\frac{1}{2}i'$ (quorum consensus calculo
confirmando inserviet) prodibit $i'$. Ambiguitas, utrum $\frac{1}{2}(\AscendingNode'+\Delta)$ et
$\frac{1}{2}(\AscendingNode'-\Delta)$ inter $0$ et $180^0$ vel inter $180^0$ et $360^0$ accipere
oporteat, ita tolletur, ut tum $\sin\frac{1}{2}i'$ tum $\cos\frac{1}{2}i'$ fiant positivi,
quoniam per rei naturam $i'$ infra $180^0$ cadere debet.

\par\medskip
\hypertarget{orig-native-074-article056}{}\pdfbookmark[2]{56.}{orig-article-056}
\begin{center}\textbf{56.}\end{center}
Praecepta praecedentia exemplo illustravisse haud inutile erit. Sit $\AscendingNode=172^0\,28^{\prime}\,13^{\prime\prime}{,}7$, $i=34^0\,38^{\prime}\,1^{\prime\prime}{,}1$; porro sit planum novum aequatori parallelum, adeoque $n=180^0$; angulum $\varepsilon$, qui erit obliquitas eclipticae, statuimus $=23^0\,27^{\prime}\,55^{\prime\prime}{,}8$. Habemus itaque
\begin{center}
\begin{tabular}{@{}ll@{}}
$\AscendingNode-n=$ & $-7^0\,31^{\prime}\,46^{\prime\prime}{,}3$\\[.3em]
$i+\varepsilon=$ & $58\quad5\quad56{,}9$\\[.3em]
$i-\varepsilon=$ & $11\quad10\quad5{,}3$\\[.3em]
\makebox[18em][l]{$\log\sin\tfrac{1}{2}(\AscendingNode-n)$\hfill .\,.} & $8{,}817\,3026_n$\\[.3em]
\makebox[18em][l]{$\log\sin\tfrac{1}{2}(i+\varepsilon)$\hfill .\,.\,.} & $9{,}686\,2484$\\[.3em]
\makebox[18em][l]{$\log\cos\tfrac{1}{2}(i+\varepsilon)$\hfill .\,.\,.} & $9{,}941\,6108$
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{@{}ll@{}}
$\tfrac{1}{2}(\AscendingNode-n)=$ & $-3^0\,45^{\prime}\,53^{\prime\prime}{,}15$\\[.3em]
$\tfrac{1}{2}(i+\varepsilon)=$ & $29\quad2\quad58{,}45$\\[.3em]
$\tfrac{1}{2}(i-\varepsilon)=$ & $5\quad35\quad2{,}65$\\[.3em]
\makebox[18em][l]{$\log\cos\tfrac{1}{2}(\AscendingNode-n)$\hfill .\,.\,.} & $9{,}999\,0618$\\[.3em]
\makebox[18em][l]{$\log\sin\tfrac{1}{2}(i-\varepsilon)$\hfill .\,.\,.\,.} & $8{,}988\,1405$\\[.3em]
\makebox[18em][l]{$\log\cos\tfrac{1}{2}(i-\varepsilon)$\hfill .\,.\,.\,.} & $9{,}997\,9342$
\end{tabular}
\end{center}
\noindent Hinc fit
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[18em][l]{$\log\sin\tfrac{1}{2}i'\sin\tfrac{1}{2}(\AscendingNode'+\Delta)$\hfill .\,.\,.} & $8{,}503\,5510_n$\\[.3em]
\makebox[18em][l]{$\log\sin\tfrac{1}{2}i'\cos\tfrac{1}{2}(\AscendingNode'+\Delta)$\hfill .\,.\,.} & $8{,}987\,2023$\\[.3em]
\hline
unde $\tfrac{1}{2}(\AscendingNode'+\Delta)=$ & $341^0\,49^{\prime}\,19^{\prime\prime}{,}01$\\[.3em]
\makebox[18em][l]{$\log\sin\tfrac{1}{2}i'$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $9{,}009\,4368$
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[18em][l]{$\log\cos\tfrac{1}{2}i'\sin\tfrac{1}{2}(\AscendingNode'-\Delta)$\hfill .\,.\,.} & $8{,}758\,9134_n$\\[.3em]
\makebox[18em][l]{$\log\cos\tfrac{1}{2}i'\cos\tfrac{1}{2}(\AscendingNode'-\Delta)$\hfill .\,.\,.} & $9{,}996\,9960$\\[.3em]
\hline
unde $\tfrac{1}{2}(\AscendingNode'-\Delta)=$ & $356^0\,41^{\prime}\,31^{\prime\prime}{,}43$\\[.3em]
\makebox[18em][l]{$\log\cos\tfrac{1}{2}i'$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $9{,}997\,7202$
\end{tabular}
\end{center}
\noindent Obtinemus itaque $\frac{1}{2}i'=5^0\,51^{\prime}\,56^{\prime\prime}{,}445$, $i'=11^0\,43^{\prime}\,52^{\prime\prime}{,}89$,\hfil\break $\AscendingNode'=338^0\,30^{\prime}\,50^{\prime\prime}{,}44$, $\Delta=-14^0\,52^{\prime}\,12^{\prime\prime}{,}42$. Ceterum punctum $n$ in sphaera coelesti manifesto respondet- aequinoctio autumnali; quocirca distantia nodi ascendentis orbitae in aequatore ab aequinoctio vernali (eius \textit{rectascensio}) erit $158^0\,30^{\prime}\,50^{\prime\prime}{,}44$.

\SourceLeaf{075}Ad illustrationem art. 53 hoc exemplum adhuc ulterius continuabimus, formulasque pro coordinatis respectu trium planorum per Solem transeuntium evolvemus, quorum unum aequatori parallelum sit, duorumque reliquorum poli positivi in ascensione recta $0^0$ et $90^0$ sint siti: distantiae ab his planis sint resp. $z$, $x$, $y$. Iam si insuper distantia loci heliocentrici in sphaera coelesti a punctis $\AscendingNode$, $\AscendingNode'$ resp. denotetur per $u$, $u'$, fiet $u'=u-\Delta=u+14^0\,52^{\prime}\,12^{\prime\prime}{,}42$, et quae in art. 53 per $i$, $N-\AscendingNode$, $u$ exprimebantur, hic erunt $i'$, $180^0-\AscendingNode'$, $u'$. Sic per formulas illic datas prodit
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[18em][l]{$\log a\sin A$\hfill .\,.\,.\,.} & $9{,}968\,7197_n$\\[.3em]
\makebox[18em][l]{$\log a\cos A$\hfill .\,.\,.\,.} & $9{,}554\,6380_n$\\[.3em]
\hline
unde $A=$ & $248^0\,55^{\prime}\,22^{\prime\prime}{,}97$\\[.3em]
\makebox[18em][l]{$\log a$\hfill .\,.\,.\,.\,.\,.} & $9{,}998\,7923$
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[18em][l]{$\log b\sin B$\hfill .\,.\,.\,.} & $9{,}563\,8058$\\[.3em]
\makebox[18em][l]{$\log b\cos B$\hfill .\,.\,.\,.} & $9{,}959\,5519_n$\\[.3em]
\hline
unde $B=$ & $158^0\,5^{\prime}\,54^{\prime\prime}{,}97$\\[.3em]
\makebox[18em][l]{$\log b$\hfill .\,.\,.\,.\,.\,.} & $9{,}992\,0848$
\end{tabular}
\end{center}
\noindent Habemus itaque
\[
\begin{aligned}
x&=ar\sin(u'+248^0\,55^{\prime}\,22^{\prime\prime}{,}97)\\
&=ar\sin(u+263^0\,47^{\prime}\,35^{\prime\prime}{,}39)\\[.4em]
y&=br\sin(u'+158\quad5\quad54{,}97)\\
&=br\sin(u+172\quad58\quad7{,}39)\\[.4em]
z&=cr\sin u'\\
&=cr\sin(u+14\quad52\quad12{,}42),
\end{aligned}
\]
ubi $\log c=\log\sin i'=9{,}308\,1870$.

Alia solutio problematis hic tractati invenitur in \textsc{von Zach} \textit{Monatliche Correspondenz} B. IX. S. 385\HistoricalNoteEight{Mai 1804. Band VI. S. 94.]}.

\par\medskip
\hypertarget{orig-native-075-article057}{}\pdfbookmark[2]{57.}{orig-article-057}
\begin{center}\textbf{57.}\end{center}
Corporis itaque coelestis distantia a quovis plano per Solem transeunte reduci poterit ad formam $kr\sin(v + K)$, designante $v$ anomaliam veram, eritque $k$ sinus inclinationis orbitae ad hoc planum, $K$ distantia perihelii a nodo ascendente orbitae in eodem plano. Quatenus situs plani orbitae, lineaeque apsidum in eo, nec non situs plani ad quod distantiae referuntur pro constantibus haberi possunt, etiam $k$ et $K$ constantes erunt. Frequentius tamen illa methodus in tali casu in usum vocabitur, ubi tertia saltem suppositio non permittitur, etiamsi perturbationes negligantur, quae primam atque secundam semper aliquatenus afficiunt. Illud evenit, quoties distantiae referuntur ad
\SourceLeaf{076}aequatorem, sive ad planum aequatorem sub angulo recto in
rectascensione data secans: quum enim situs aequatoris propter
praecessionem aequinoctiorum insuperque propter nutationem (siquidem
de vero non de medio situ sermo fuerit) mutabilis sit, in hoc casu
etiam $k$ et $K$ mutationibus, lentis utique, obnoxiae erunt.
Computus harum mutationum per formulas differentiales absque
difficultate eruendas absolvi potest: hic vero brevitatis caussa
sufficiat, variationes differentiales ipsarum $i'$, $\AscendingNode'$,
$\Delta$ apposuisse, quatenus a variationibus ipsarum $\AscendingNode - n$
atque $\varepsilon$ pendent.
\[
\mathrm{d}i' = \sin\varepsilon \sin\AscendingNode'\, \mathrm{d}(\AscendingNode - n) - \cos\AscendingNode'\, \mathrm{d}\varepsilon
\]
\[
\mathrm{d}\AscendingNode' = \frac{\sin i \cos\Delta}{\sin i'}\, \mathrm{d}(\AscendingNode - n) + \frac{\sin\AscendingNode'}{\operatorname{tang} i'}\, \mathrm{d}\varepsilon
\]
\[
\mathrm{d}\Delta = \frac{\sin\varepsilon \cos\AscendingNode'}{\sin i'}\, \mathrm{d}(\AscendingNode - n) + \frac{\sin\AscendingNode'}{\sin i'}\, \mathrm{d}\varepsilon.
\]
Ceterum quoties id tantum agitur, ut plures corporis coelestis loci
respectu talium planorum mutabilium calculentur, qui temporis
intervallum mediocre complectuntur (e. g. unum annum), plerumque
commodissimum erit, quantitates $a$, $A$, $b$, $B$, $c$, $C$ pro
duabus epochis intra quas illi cadunt reipsa calculare, ipsarumque
mutationes pro singulis temporibus propositis ex illis per simplicem
interpolationem eruere.

\par\medskip
\hypertarget{orig-native-076-article058}{}\pdfbookmark[2]{58.}{orig-article-058}
\begin{center}\textbf{58.}\end{center}
Formulae nostrae pro distantiis a planis datis involvunt $v$ et $r$: quoties has quantitates e tempore prius determinare oportet, partem operationum adhuc contrahere, atque sic laborem notabiliter allevare licebit. Derivari enim possunt illae distantiae per formulam persimplicem statim ex anomalia excentrica in ellipsi, vel e quantitate auxiliari $F$ aut $u$ in hyperbola, ita ut computo anomaliae verae radiique vectoris plane non sit opus. Mutatur scilicet expressio $kr\sin(v+K)$

I. \textit{pro ellipsi}, retentis characteribus art. 8, in
\[
ak\cos\varphi\cos K\sin E+ak\sin K(\cos E-e).
\]
Determinando itaque $l$, $L$, $\lambda$ per aequationes
\[
\begin{aligned}
ak\sin K&=l\sin L\\
ak\cos\varphi\cos K&=l\cos L\\
-eak\sin K&=-el\sin L=\lambda,
\end{aligned}
\]
\SourceLeaf{077}expressio nostra transit in $l\sin(E+L)+\lambda$, ubi $l$, $L$, $\lambda$ constantes erunt, quatenus $k$, $K$, $e$ pro constantibus habere licet; sin minus, de illarum mutationibus computandis eadem valebunt, quae in art. praec. monuimus.

Exempli caussa transformationem expressionis pro $x$ in art. 56 inventi apponimus, ubi longitudinem perihelii $=121^0\,17^{\prime}\,34^{\prime\prime}{,}4$, $\varphi=14^0\,13^{\prime}\,31^{\prime\prime}{,}97$, $\log a=0{,}442\,3790$ statuimus. Fit igitur distantia perihelii a nodo ascendente in ecliptica $=308^0\,49^{\prime}\,20^{\prime\prime}{,}7=u-v$; hinc $K=212^0\,36^{\prime}\,56^{\prime\prime}{,}09$. Habemus itaque
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[13em][l]{$\log ak$\hfill .\,.\,.\,.\,.\,.\,.} & $0{,}441\,1713$\\[.3em]
\makebox[13em][l]{$\log\sin K$\hfill .\,.\,.\,.\,.} & $9{,}731\,5887_n$\\[.3em]
\makebox[13em][l]{$\log ak\cos\varphi$\hfill .\,.\,.} & $0{,}427\,6456$\\[.3em]
\makebox[13em][l]{$\log\cos K$\hfill .\,.\,.\,.\,.} & $9{,}925\,4698_n$
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[13em][l]{$\log l\sin L$\hfill .\,.\,.\,.} & $0{,}172\,7600_n$\\[.3em]
\makebox[13em][l]{$\log l\cos L$\hfill .\,.\,.\,.} & $0{,}353\,1154_n$\\[.3em]
\hline
unde $L=$ & $213^0\,25^{\prime}\,51^{\prime\prime}{,}31$\\[.3em]
\makebox[13em][l]{$\log l$\hfill .\,.\,.\,.\,.\,.\,.\,.} & $0{,}431\,6627$\\[.3em]
\makebox[13em][l]{$\log\lambda$\hfill .\,.\,.\,.\,.\,.\,.\,.} & $9{,}563\,2352$\\[.3em]
$\lambda=$ & $+0{,}365\,7929$
\end{tabular}
\end{center}

II. In hyperbola formula $kr\sin(v+K)$ secundum art. 21 transit in
\[
\lambda+\mu\operatorname{tang}F+\nu\operatorname{secans}F,
\]
si statuitur
\[
ebk\sin K=\lambda,\qquad bk\operatorname{tang}\psi\cos K=\mu,\qquad -bk\sin K=\nu;
\]
manifesto eandem expressionem etiam sub formam $\frac{n\sin(F+N)+\nu}{\cos F}$ reducere licet. Si loco ipsius $F$ quantitas auxiliaris $u$ adhibita est, expressio $kr\sin(v+K)$ per art. 21 transibit in $\alpha+\beta u+\frac{\gamma}{u}$, ubi $\alpha$, $\beta$, $\gamma$ determinantur per formulas
\[
\begin{aligned}
\alpha&=\lambda=ebk\sin K\\
\beta&=\tfrac{1}{2}(\nu+\mu)=-\tfrac{1}{2}ebk\sin(K-\psi)\\
\gamma&=\tfrac{1}{2}(\nu-\mu)=-\tfrac{1}{2}ebk\sin(K+\psi).
\end{aligned}
\]

III. In parabola, ubi anomalia vera e tempore immediate derivatur, nihil aliud supererit, nisi ut pro radio vectore valor suus substituatur. Denotando itaque distantiam in perihelio per $q$, expressio $kr\sin(v+K)$ fit $=\frac{qk\sin(v+K)}{\cos\tfrac{1}{2}v^2}\mathord{\cdot}$

\par\medskip
\SourceLeaf{078}\pdfbookmark[2]{59.}{orig-article-059}
\begin{center}\textbf{59.}\end{center}
Praecepta pro determinandis distantiis a planis per Solem transeuntibus manifesto etiam ad distantias terrae applicare licet: hic vero simplicissimi tantum casus occurrere solent. Sit $R$ distantia terrae a Sole, $L$ longitudo heliocentrica terrae (quae $180^0$ a longitudine geocentrica Solis differt), denique $X$, $Y$, $Z$ distantiae terrae a tribus planis in Sole sub angulis rectis se secantibus. Iam si

I. Planum ipsarum $Z$ est ipsa ecliptica, longitudinesque polorum planorum reliquorum, a quibus distantiae sunt $X$, $Y$, resp. $N$ et $N+90^0$: erit
\[
X=R\cos(L-N),\qquad Y=R\sin(L-N),\qquad Z=0.
\]

II. Si planum ipsarum $Z$ aequatori parallelum est, atque rectascensiones polorum planorum reliquorum, a quibus distantiae sunt $X$, $Y$, resp. $0$ et $90^0$, habebimus, obliquitate eclipticae per $\varepsilon$ designata,
\[
X=R\cos L,\qquad Y=R\cos\varepsilon\sin L,\qquad Z=R\sin\varepsilon\sin L.
\]
Tabularum solarium recentissimarum editores, clarr. \textsc{de Zach} et \textsc{de Lambre}, latitudinis Solis rationem habere coeperunt, quae quantitas a perturbationibus reliquorum planetarum atque lunae producta vix unum minutum secundum attingere potest. Designando latitudinem heliocentricam terrae, quae latitudini Solis semper aequalis sed signo opposito affecta erit, per $B$, habebimus:
\[
\begin{array}{@{}l|l@{}}
\text{in casu I.}&\text{in casu II.}\\[.4em]
X=R\cos B\cos(L-N)&X=R\cos B\cos L\\[.4em]
Y=R\cos B\sin(L-N)&Y=R\cos B\cos\varepsilon\sin L-R\sin B\sin\varepsilon\\[.4em]
Z=R\sin B&Z=R\cos B\sin\varepsilon\sin L+R\sin B\cos\varepsilon.
\end{array}
\]
Pro $\cos B$ hic semper tuto substitui poterit $1$, angulusque $B$ in partibus radii expressus pro $\sin B$.

Coordinatae ita inventae ad \textit{centrum} terrae referuntur: si $\xi$, $\eta$, $\zeta$ sunt distantiae puncti cuiuslibet in terrae \textit{superficie} a tribus planis per centrum terrae ductis iisque quae per Solem ducta erant parallelis, distantiae illius puncti a \SourceLeaf{079}planis per Solem transeuntibus manifesto erunt $X+\xi$, $Y+\eta$, $Z+\zeta$, valores coordinatarum $\xi$, $\eta$, $\zeta$ autem pro utroque casu facile determinantur sequenti modo. Sit $\rho$ radius globi terrestris (sive sinus parallaxis horizontalis mediae Solis), $\lambda$ longitudo puncti sphaerae coelestis, ubi recta a terrae centro ad punctum superficiei ductum proiicitur, $\beta$ eiusdem latitudo, $\alpha$ ascensio recta, $\delta$ declinatio, eritque
\[
\begin{array}{@{}l|l@{}}
\text{in casu I.}&\text{in casu II.}\\[.4em]
\xi=\rho\cos\beta\cos(\lambda-N)&\xi=\rho\cos\delta\cos\alpha\\[.4em]
\eta=\rho\cos\beta\sin(\lambda-N)&\eta=\rho\cos\delta\sin\alpha\\[.4em]
\zeta=\rho\sin\beta&\zeta=\rho\sin\delta.
\end{array}
\]
Punctum illud sphaerae coelestis manifesto respondet ipsi zenith loci in superficie (siquidem terra tamquam sphaera spectatur), quocirca ipsius ascensio recta conveniet cum ascensione recta medii coeli sive cum tempore siderali in gradus converso, declinatio autem cum elevatione poli; si operae pretium esset, figurae terrestris sphaeroidicae rationem habere, pro $\delta$ elevationem poli \textit{correctam}, atque pro $\rho$ distantiam veram loci a centro terrae accipere oporteret, quae per regulas notas eruuntur. Ex $\alpha$ et $\delta$ longitudo et latitudo $\lambda$ et $\beta$ per regulas notas infra quoque tradendas deducentur; ceterum patet, $\lambda$ convenire cum longitudine \textit{nonagesimi}, atque $90^0-\beta$ cum eiusdem altitudine.

\par\medskip
\hypertarget{orig-native-079-article060}{}\pdfbookmark[2]{60.}{orig-article-060}
\begin{center}\textbf{60.}\end{center}
Designantibus $x$, $y$, $z$ distantias corporis coelestis a tribus planis in Sole sub angulis rectis se secantibus; $X$, $Y$, $Z$ distantias terrae (sive centri sive puncti in superficie) ab iisdem planis; patet, $x-X$, $y-Y$, $z-Z$ fore distantias corporis coelestis a tribus planis illis parallele per terram ductis, hasque distantias ad distantiam corporis a terra ipsiusque \textit{locum geocentricum}\footnote{In sensu latiori: proprie enim haec expressio ad eum casum refertur, ubi recta e terrae \textit{centro} ducitur.}, i. e. situm proiectionis rectae a terra ad ipsum ductae in sphaera coelesti, relationem eandem habituras, quam $x$, $y$, $z$ habent ad distantiam a Sole locumque heliocentricum. Sit $\Delta$ distantia corporis coelestis a terra; concipiatur in sphaera \SourceLeaf{080}coelesti perpendiculum a loco geocentrico ad circulum maximum, qui respondet plano distantiarum $z$, demissum, sitque $a$ distantia intersectionis a polo positivo circuli maximi, qui respondet plano ipsarum $x$, denique sit $b$ longitudo ipsius perpendiculi sive distantia loci geocentrici a circulo maximo distantiis $z$ respondente. Tunc erit $b$ latitudo aut declinatio geocentrica, prout planum distantiarum $z$ est ecliptica aut aequator; contra $a+N$ longitudo seu ascensio recta geocentrica, si $N$ designat in casu priori longitudinem in posteriori ascensionem rectam poli plani distantiarum $x$. Quamobrem erit
\[
\begin{aligned}
x-X&=\Delta\cos b\cos a\\
y-Y&=\Delta\cos b\sin a\\
z-Z&=\Delta\sin b.
\end{aligned}
\]
Duae priores aequationes dabunt $a$ atque $\Delta\cos b$; quantitas posterior (quam positivam fieri oportet) cum aequatione tertia combinata dabit $b$ atque $\Delta$.

\par\medskip
\hypertarget{orig-native-080-article061}{}\pdfbookmark[2]{61.}{orig-article-061}
\begin{center}\textbf{61.}\end{center}
Tradidimus in praecedentibus methodum facillimam, corporis coelestis locum geocentricum respectu eclipticae seu aequatoris, a parallaxi liberum sive ea affectum, ac perinde a nutatione liberum seu ea affectum determinandi. Quod enim attinet ad nutationem, omnis differentia in eo versabitur, utrum aequatoris positionem mediam adoptemus an veram, adeoque in casu priori longitudines ab aequinoctio medio, in posteriori a vero numeremus, sicuti in casu illo eclipticae obliquitas media, in hoc vera adhibenda est. Ceterum sponte elucet, quo plures abbreviationes in calculo coordinatarum introducantur, eo plures operationes praeliminares esse instituendas: quamobrem praestantia methodi supra explicatae, coordinatas immediate ex anomalia excentrica deducendi, tunc potissimum se manifestabit, ubi multos locos geocentricos determinare oportet: contra quoties unus tantum locus computandus esset, aut perpauci, neutiquam operae pretium foret, laborem tot quantitates auxiliares calculandi suscipere. Quin potius in tali casu methodum vulgarem haud deserere praestabit, secundum quam ex anomalia excentrica deducitur vera atque radius vector; hinc locus heliocentricus respectu eclipticae; hinc longitudo \SourceLeaf{081}et latitudo geocentrica, atque hinc tandem rectascensio et declinatio. Ne quid igitur hic deesse videatur, duas ultimas operationes adhuc breviter explicabimus.

\par\Needspace{6\baselineskip}\medskip
\hypertarget{orig-native-081-article062}{}\pdfbookmark[2]{62.}{orig-article-062}
\begin{center}\textbf{62.}\end{center}
Sit corporis coelestis longitudo heliocentrica $\lambda$, latitudo $\beta$; longitudo geocentrica $l$, latitudo $b$, distantia a Sole $r$, a terra $\Delta$; denique terrae longitudo heliocentrica $L$, latitudo $B$, distantia a Sole $R$. Quum non statuamus $B=0$, formulae nostrae ad eum quoque casum applicari poterunt, ubi loci heliocentrici et geocentricus non ad eclipticam sed ad quodvis aliud planum referuntur, modo denominationes longitudinis et latitudinis supprimere oportebit: praeterea parallaxeos ratio statim haberi potest, si modo locus heliocentricus terrae non ad centrum sed ad locum in superficie immediate refertur. Statuamus porro $r\cos\beta=r'$, $\Delta\cos b=\Delta'$, $R\cos B=R'$. Iam referendo locum corporis coelestis atque terrae in spatio ad tria plana, quorum unum sit ecliptica, secundumque et tertium polos suos habeant in longitudine $N$ et $N+90^0$, protinus emergent aequationes sequentes:
\[
\begin{gathered}
r'\cos(\lambda-N)-R'\cos(L-N)=\Delta'\cos(l-N)\\
r'\sin(\lambda-N)-R'\sin(L-N)=\Delta'\sin(l-N)\\
r'\operatorname{tang}\beta-R'\operatorname{tang}B=\Delta'\operatorname{tang}b,
\end{gathered}
\]
ubi angulus $N$ omnino arbitrarius est. Aequatio prima et secunda statim determinabunt $l-N$ atque $\Delta'$, unde et ex tertia demanabit $b$; ex $b$ et $\Delta'$ habebis $\Delta$. Iam ut labor calculi quam commodissimus evadat, angulum arbitrarium $N$ tribus modis sequentibus determinamus:

I. Statuendo $N=L$, faciemus $\frac{r'}{R'}\sin(\lambda-L)=P$, $\frac{r'}{R'}\cos(\lambda-L)-1=Q$, invenienturque $l-L$, $\frac{\Delta'}{R'}$ atque $b$ per formulas
\[
\begin{gathered}
\operatorname{tang}(l-L)=\frac{P}{Q}\\[.5em]
\frac{\Delta'}{R'}=\frac{P}{\sin(l-L)}=\frac{Q}{\cos(l-L)}\\[.5em]
\operatorname{tang}b=\frac{\frac{r'}{R'}\operatorname{tang}\beta-\operatorname{tang}B}{\frac{\Delta'}{R'}}\mathord{\cdot}
\end{gathered}
\]

\SourceLeaf{082}II. Statuendo $N=\lambda$, faciemus $\frac{R'}{r'}\sin(\lambda-L)=P$, $1-\frac{R'}{r'}\cos(\lambda-L)=Q$, eritque
\[
\begin{gathered}
\operatorname{tang}(l-\lambda)=\frac{P}{Q}\\[.5em]
\frac{\Delta'}{r'}=\frac{P}{\sin(l-\lambda)}=\frac{Q}{\cos(l-\lambda)}\\[.5em]
\operatorname{tang}b=\frac{\operatorname{tang}\beta-\frac{R'}{r'}\operatorname{tang}B}{\frac{\Delta'}{r'}}\mathord{\cdot}
\end{gathered}
\]

III. Statuendo $N=\frac12(\lambda+L)$, invenientur $l$ atque $\Delta'$ per aequationes
\[
\begin{gathered}
\operatorname{tang}\{l-\tfrac12(\lambda+L)\}=\frac{r'+R'}{r'-R'}\operatorname{tang}\tfrac12(\lambda-L)\\[.5em]
\Delta'=\frac{(r'+R')\sin\frac12(\lambda-L)}{\sin(l-\frac12(\lambda+L))}=\frac{(r'-R')\cos\frac12(\lambda-L)}{\cos(l-\frac12(\lambda+L))}
\end{gathered}
\]
ac dein $b$ per aequationem supra datam. Logarithmus fractionis $\frac{r'+R'}{r'-R'}$ commode calculatur, si statuitur $\frac{R'}{r'}=\operatorname{tang}\zeta$, unde fit $\frac{r'+R'}{r'-R'}=\operatorname{tang}(45^0+\zeta)$. Hoc modo methodus III ad determinationem ipsius $l$ aliquanto brevior est, quam I et II, ad operationes reliquas autem has illi praeferendas censemus.

\par\Needspace{6\baselineskip}\medskip
\hypertarget{orig-native-082-article063}{}\pdfbookmark[2]{63.}{orig-article-063}
\begin{center}\textbf{63.}\end{center}
Exempli caussa calculum in art. 51 usque ad locum heliocentricum productum ulterius continuamus. Respondeat illi loco longitudo heliocentrica terrae $24^0\,19^{\prime}\,49^{\prime\prime}{,}05=L$, atque $\log R=9{,}998\,0979$; latitudinem $B$ statuimus $=0$. Habemus itaque $\lambda-L=-17^0\,24^{\prime}\,20^{\prime\prime}{,}07$, $\log R'=\log R$, adeoque secundum methodum II
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[13em][l]{$\log\frac{R'}{r'}$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.} & $9{,}672\,9813$\\[.3em]
\makebox[13em][l]{$\log\sin(\lambda-L)$\hfill .\,.\,.} & $9{,}475\,8653_n$\\[.3em]
\makebox[13em][l]{$\log\cos(\lambda-L)$\hfill .\,.\,.} & $9{,}979\,6445$\\[.3em]
\hline
\makebox[13em][l]{$\log P$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $9{,}148\,8466_n$\\[.3em]
\makebox[13em][l]{$\log Q$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $9{,}740\,8421$\\[.3em]
\hline
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[13em][l]{$\log(1-Q)$\hfill .\,.\,.\,.\,.\,.} & $9{,}652\,6258$\\[.3em]
$1-Q=$ & $0{,}449\,3925$\\[.3em]
$Q=$ & $0{,}550\,6075$
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{@{}ll@{}}
Hinc $l-\lambda=$ & $-14^0\,21^{\prime}\,6^{\prime\prime}{,}75$\\[.3em]
\makebox[13em][l]{$\log\frac{\Delta'}{r'}$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $9{,}754\,6117$\\[.3em]
\makebox[13em][l]{$\log\operatorname{tang}\beta$\hfill .\,.\,.\,.\,.\,.} & $8{,}802\,0996_n$\\[.3em]
\hline
\makebox[13em][l]{$\log\operatorname{tang}b$\hfill .\,.\,.\,.\,.\,.\,.} & $9{,}047\,4879_n$\\[.3em]
$b=$ & $-6^0\,21^{\prime}\,55^{\prime\prime}{,}07$
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{@{}ll@{}}
unde $l=$ & $352^0\,34^{\prime}\,22^{\prime\prime}{,}23$\\[.3em]
\makebox[13em][l]{unde $\log\Delta'$\hfill .\,.\,.\,.\,.} & $0{,}079\,7283$\\[.3em]
\makebox[13em][l]{$\log\cos b$\hfill .\,.\,.\,.\,.\,.\,.} & $9{,}997\,3144$\\[.3em]
\hline
\makebox[13em][l]{$\log\Delta$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $0{,}082\,4139$
\end{tabular}
\end{center}
\SourceLeaf{083}\noindent Secundum methodum III ex $\log\operatorname{tang}\zeta=9{,}672\,9813$ habetur $\zeta=25^0\,13^{\prime}\,6^{\prime\prime}{,}31$, adeoque
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[16em][l]{$\log\operatorname{tang}(45^0+\zeta)$\hfill .\,.\,.\,.\,.\,.\,.} & $0{,}444\,1090$\\[.3em]
\makebox[16em][l]{$\log\operatorname{tang}\frac{1}{2}(\lambda-L)$\hfill .\,.\,.\,.\,.\,.} & $9{,}184\,8938_n$\\[.3em]
\hline
\makebox[16em][l]{$\log\operatorname{tang}(l-\frac{1}{2}\lambda-\frac{1}{2}L)$\hfill .\,.\,.} & $9{,}629\,0028_n$
\end{tabular}
\end{center}
\[
\left.\begin{array}{rl}
l-\frac{1}{2}\lambda-\frac{1}{2}L=&-23^0\,3^{\prime}\,16^{\prime\prime}{,}79\\[.5em]
\frac{1}{2}\lambda+\frac{1}{2}L=&15\ \ 37\ \ 39{,}015
\end{array}\right\}
\quad\text{unde }l=352^0\,34^{\prime}\,22^{\prime\prime}{,}225
\]

\par\Needspace{6\baselineskip}\medskip
\hypertarget{orig-native-083-article064}{}\pdfbookmark[2]{64.}{orig-article-064}
\begin{center}\textbf{64.}\end{center}
Circa problema art. 62 sequentes adhuc observationes adiicimus.

I. Statuendo in aequatione secunda illic tradita $N=\lambda$, $N=L$, $N=l$, prodit $R'\sin(\lambda-L)=\Delta'\sin(l-\lambda)$; $r'\sin(\lambda-L)=\Delta'\sin(l-L)$; $r'\sin(l-\lambda)=R'\sin(l-L)$; aequatio prima aut secunda commode ad calculi confirmationem applicatur, si methodus I aut II art. 62 adhibita est. Ita habetur in exemplo nostro
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[13em][l]{$\log\sin(\lambda-L)$\hfill .\,.\,.} & $9{,}475\,8653_n$\\[.3em]
\makebox[13em][l]{$\log\frac{\Delta'}{r'}$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.} & $9{,}754\,6117$\\[.3em]
\hline
& $9{,}721\,2536_n$\\[.3em]
\makebox[13em][l]{$\log\sin(l-L)$\hfill .\,.\,.} & $9{,}721\,2536_n$
\end{tabular}
\end{center}
\begin{center}
$l-L=-31^0\,45^{\prime}\,26^{\prime\prime}{,}82$
\end{center}

II. Sol duoque in plano eclipticae puncta, quae sunt proiectiones loci corporis coelestis atque loci terrae, triangulum planum formant, cuius latera sunt $\Delta'$, $R'$, $r'$, angulique oppositi vel $\lambda-L$, $l-\lambda$, $180^0-l+L$, vel $L-\lambda$, $\lambda-l$, $180^0-L+l$: ex hoc principio relationes in I traditae sponte sequuntur.

III. Sol, locus verus corporis coelestis in spatio, locusque verus terrae aliud triangulum formabunt, cuius latera erunt $\Delta$, $R$, $r$: angulis itaque his resp. oppositis per $S$, $T$, $180^0-S-T$ denotatis, erit $\frac{\sin S}{\Delta}=\frac{\sin T}{R}=\frac{\sin(S+T)}{r}\cdot$ Planum huius trianguli in sphaera coelesti circulum maximum proiiciet, in quo locus heliocentricus terrae, locus heliocentricus corporis coelestis eiusdemque locus geocentricus siti erunt, et quidem ita ut distantia secundi a primo, tertii a secundo, tertii a primo, secundum eandem directionem numeratae, resp. sint $S$, $T$, $S+T$.

\SourceLeaf{084}IV. Vel ex notis variationibus differentialibus partium trianguli plani, vel aeque facile e formulis art. 62 sequentes aequationes differentiales derivantur:
\[
\mathrm{d}l=\frac{r'\cos(\lambda-l)}{\Delta'}\,\mathrm{d}\lambda+\frac{\sin(\lambda-l)}{\Delta'}\,\mathrm{d}r'
\]
\[
\mathrm{d}\Delta'=-r'\sin(\lambda-l)\,\mathrm{d}\lambda+\cos(\lambda-l)\,\mathrm{d}r'
\]
\[
\begin{aligned}
\mathrm{d}b={}&\frac{r'\cos b\sin b\sin(\lambda-l)}{\Delta'}\,\mathrm{d}\lambda
+\frac{r'\cos b^2}{\Delta'\cos\beta^2}\,\mathrm{d}\beta\\
&+\frac{\cos b^2}{\Delta'}(\operatorname{tang}\beta-\cos(\lambda-l)\operatorname{tang}b)\,\mathrm{d}r',
\end{aligned}
\]
\noindent ubi partes quae continent $\mathrm{d}r'$, $\mathrm{d}\Delta'$ per $206265^{\prime\prime}$ sunt multiplicandae, vel reliquae per $206265^{\prime\prime}$ dividendae, si mutationes angulorum in minutis secundis exprimuntur.

V. Problema inversum, scilicet determinatio loci heliocentrici e geocentrico, problemati supra evoluto prorsus analogum est, quamobrem superfluum foret, illi amplius inhaerere. Omnes enim formulae art. 62 etiam pro illo problemate valent, si modo, omnibus quantitatibus quae ad locum corporis coelestis heliocentricum spectant cum analogis iis quae ad geocentricum referuntur permutatis, pro $L$, $B$ resp. substituitur $L+180^0$, $-B$, sive quod idem est pro loco heliocentrico terrae geocentricus Solis accipitur.

\par\Needspace{6\baselineskip}\medskip
\hypertarget{orig-native-084-article065}{}\pdfbookmark[2]{65.}{orig-article-065}
\begin{center}\textbf{65.}\end{center}
Etiamsi in eo casu, ubi ex elementis datis paucissimi tantum loci geocentrici sunt determinandi, omnia artificia supra tradita, per quae ab anomalia excentrica statim ad longitudinem et latitudinem geocentricam, vel adeo ad rectascensionem et declinationem, transire licet, in usum vocare vix operae pretium sit, quoniam compendia inde demanantia a multitudine quantitatum auxiliarium antea computandarum absorberentur: semper tamen contractio reductionis ad eclipticam cum calculo longitudinis et latitudinis geocentricae lucrum haud spernendum praestabit. Si enim pro plano coordinatarum $z$ assumitur ipsa ecliptica, poli autem planorum coordinatarum $x$, $y$ collocantur in longitudine $\AscendingNode$, $90^0+\AscendingNode$, coordinatae facillime absque ulla quantitatum auxiliarium necessitate determinantur. Habetur scilicet
\SourceLeaf{085}
\[
\begin{array}{@{}l|l|l@{}}
x=r\cos u & X=R'\cos(L-\AscendingNode) & x-X=\Delta'\cos(l-\AscendingNode)\\[.4em]
y=r\cos i\sin u & Y=R'\sin(L-\AscendingNode) & y-Y=\Delta'\sin(l-\AscendingNode)\\[.4em]
z=r\sin i\sin u & Z=R'\operatorname{tang}B & z-Z=\Delta'\operatorname{tang}b.
\end{array}
\]
\noindent Quoties $B=0$, est $R'=R$, $Z=0$. Secundum has formulas exemplum nostrum numeris sequentibus absolvitur: $L-\AscendingNode=213^0\,12^{\prime}\,0^{\prime\prime}{,}32$
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[13em][l]{$\log r$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $0{,}325\,9877$\\[.3em]
\makebox[13em][l]{$\log\cos u$\hfill .\,.\,.\,.\,.\,.\,.\,.} & $9{,}982\,4141_n$\\[.3em]
\makebox[13em][l]{$\log\sin u$\hfill .\,.\,.\,.\,.\,.\,.\,.} & $9{,}445\,4714_n$\\[.3em]
\hline
\makebox[13em][l]{$\log x$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $0{,}308\,4018_n$\\[.3em]
\hline
\makebox[13em][l]{$\log r\sin u$\hfill .\,.\,.\,.\,.\,.\,.} & $9{,}771\,4591_n$\\[.3em]
\makebox[13em][l]{$\log\cos i$\hfill .\,.\,.\,.\,.\,.\,.\,.} & $9{,}988\,5266$\\[.3em]
\makebox[13em][l]{$\log\sin i$\hfill .\,.\,.\,.\,.\,.\,.\,.} & $9{,}355\,7570$\\[.3em]
\hline
\makebox[13em][l]{$\log y$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $9{,}759\,9857_n$\\[.3em]
\makebox[13em][l]{$\log z$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $9{,}127\,2161_n$
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[13em][l]{$\log R'$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $9{,}998\,0979$\\[.3em]
\makebox[13em][l]{$\log\cos(L-\AscendingNode)$\hfill .\,.\,.} & $9{,}922\,6027_n$\\[.3em]
\makebox[13em][l]{$\log\sin(L-\AscendingNode)$\hfill .\,.\,.} & $9{,}738\,4353_n$\\[.3em]
\hline
\makebox[13em][l]{$\log X$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $9{,}920\,7006_n$\\[.3em]
\makebox[13em][l]{$\log Y$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $9{,}736\,5332_n$\\[.3em]
$Z=$ & $0$
\end{tabular}
\end{center}
\noindent Hinc fit
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[13em][l]{$\log(x-X)$\hfill .\,.\,.\,.\,.\,.} & $0{,}079\,5906_n$\\[.3em]
\makebox[13em][l]{$\log(y-Y)$\hfill .\,.\,.\,.\,.\,.} & $8{,}480\,7165_n$\\[.3em]
unde $(l-\AscendingNode)=$ & $181^0\,26^{\prime}\,33^{\prime\prime}{,}49$\\[.3em]
\makebox[13em][l]{$\log\Delta'$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $0{,}079\,7283$\\[.3em]
\makebox[13em][l]{$\log\operatorname{tang}b$\hfill .\,.\,.\,.\,.\,.\,.} & $9{,}047\,4878_n$
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{@{}rl@{}}
$l=$ & $352^0\,34^{\prime}\,22^{\prime\prime}{,}22$\\[.4em]
$b=$ & $-6\quad21\quad55{,}06$
\end{tabular}
\end{center}

\par\Needspace{6\baselineskip}\medskip
\hypertarget{orig-native-085-article066}{}\pdfbookmark[2]{66.}{orig-article-066}
\begin{center}\textbf{66.}\end{center}
E longitudine et latitudine puncti cuiusvis in sphaera coelesti eius rectascensio et declinatio derivantur per solutionem trianguli sphaerici, quod ab illo puncto polisque arcticis eclipticae et aequatoris formatur. Sit $\varepsilon$ obliquitas eclipticae, $l$ longitudo, $b$ latitudo, $\alpha$ ascensio recta, $\delta$ declinatio, eruntque trianguli latera $\varepsilon$, $90^0-b$, $90^0-\delta$; pro angulis lateri secundo et tertio oppositis accipere licebit $90^0+\alpha$, $90^0-l$ (siquidem trianguli sphaerici ideam maxima generalitate concipimus); angulum tertium lateri $\varepsilon$ oppositum statuemus $=90^0-E$. Habebimus itaque per formulas art. 54
\SourceLeaf{086}
\[
\begin{aligned}
\sin(45^0-\tfrac12\delta)\sin\tfrac12(E+\alpha)&=\sin(45^0+\tfrac12 l)\sin(45^0-\tfrac12(\varepsilon+b))\\[.5em]
\sin(45^0-\tfrac12\delta)\cos\tfrac12(E+\alpha)&=\cos(45^0+\tfrac12 l)\cos(45^0-\tfrac12(\varepsilon-b))\\[.5em]
\cos(45^0-\tfrac12\delta)\sin\tfrac12(E-\alpha)&=\cos(45^0+\tfrac12 l)\sin(45^0-\tfrac12(\varepsilon-b))\\[.5em]
\cos(45^0-\tfrac12\delta)\cos\tfrac12(E-\alpha)&=\sin(45^0+\tfrac12 l)\cos(45^0-\tfrac12(\varepsilon+b)).
\end{aligned}
\]
\noindent Aequationes duae primae dabunt $\tfrac12(E+\alpha)$ atque $\sin(45^0-\tfrac12\delta)$; duae ultimae $\tfrac12(E-\alpha)$ atque $\cos(45^0-\tfrac12\delta)$; ex $\tfrac12(E+\alpha)$ et $\tfrac12(E-\alpha)$ habebitur $\alpha$ simulque $E$; ex $\sin(45^0-\tfrac12\delta)$ aut $\cos(45^0-\tfrac12\delta)$, quorum consensus calculo confirmando inserviet, determinabitur $45^0-\tfrac12\delta$ atque hinc $\delta$. Determinatio angulorum $\tfrac12(E+\alpha)$, $\tfrac12(E-\alpha)$ per tangentes suos ambiguitati non est obnoxia, quoniam tum sinus tum cosinus anguli $45^0-\tfrac12\delta$ positivus evadere debet.

Mutationes differentiales quantitatum $\alpha$, $\delta$ e mutationibus ipsarum $l$, $b$ secundum principia nota ita inveniuntur:
\[
\begin{aligned}
\mathrm{d}\alpha&=\frac{\sin E\cos b}{\cos\delta}\,\mathrm{d}l-\frac{\cos E}{\cos\delta}\,\mathrm{d}b\\[.6em]
\mathrm{d}\delta&=\cos E\cos b\,\mathrm{d}l+\sin E\,\mathrm{d}b.
\end{aligned}
\]

\par\medskip
\hypertarget{orig-native-086-article067}{}\pdfbookmark[2]{67.}{orig-article-067}
\begin{center}\textbf{67.}\end{center}
Methodus alia, problema art. praec. solvendi, ex aequationibus\HistoricalNoteEight{Handschriftliche Bemerkung:]
\[
\begin{aligned}
\sin\alpha\cos\delta&=-\sin\varepsilon\sin b+\cos\varepsilon\cos b\sin l\\[.35em]
\cos\alpha\cos\delta&=\cos b\cos l\\[.35em]
\sin\delta&=\cos\varepsilon\sin b+\sin\varepsilon\cos b\sin l.
\end{aligned}
\]
}
\[
\begin{aligned}
\cos\varepsilon\sin l&=\sin\varepsilon\operatorname{tang}b+\cos l\operatorname{tang}\alpha\\[.4em]
\sin\delta&=\cos\varepsilon\sin b+\sin\varepsilon\cos b\sin l\\[.4em]
\cos b\cos l&=\cos\alpha\cos\delta
\end{aligned}
\]
petitur. Determinetur angulus auxiliaris $\theta$ per aequationem
\[
\operatorname{tang}\theta=\frac{\operatorname{tang}b}{\sin l},
\]
eritque
\[
\begin{aligned}
\operatorname{tang}\alpha&=\frac{\cos(\varepsilon+\theta)\operatorname{tang}l}{\cos\theta}\\[.6em]
\operatorname{tang}\delta&=\sin\alpha\operatorname{tang}(\varepsilon+\theta),
\end{aligned}
\]
\SourceLeaf{087}quibus aequationibus ad calculi confirmationem adiici potest
\[
\cos\delta=\frac{\cos b\cos l}{\cos\alpha}\quad\text{sive}\quad
\cos\delta=\frac{\cos(\varepsilon+\theta)\cos b\sin l}{\cos\theta\sin\alpha}\cdot
\]
Ambiguitas in determinatione ipsius $\alpha$ per aequ. secundam eo tollitur, quod $\cos\alpha$ et $\cos l$ eadem signa habere debent.

Haec methodus minus expedita est, si praeter $\alpha$ et $\delta$ etiam $E$ desideratur: formula commodissima ad hunc angulum determinandum tunc erit $\cos E=\frac{\sin\varepsilon\cos\alpha}{\cos b}=\frac{\sin\varepsilon\cos l}{\cos\delta}\cdot$ Sed per hanc formulam $E$ accurate computari nequit, quoties $\pm\cos E$ parum ab unitate differt; praeterea ambiguitas remanet, utrum $E$ inter $0$ et $180^0$ an inter $180^0$ et $360^0$ accipere oporteat. Incommodum prius raro ullius momenti est, praesertim, quum ad computandas rationes differentiales ultima praecisio in valore ipsius $E$ non requiratur: ambiguitas vero illa adiumento aequationis $\cos b\cos\delta\sin E=\cos\varepsilon-\sin b\sin\delta$ facile tollitur, quae ostendit $E$ inter $0$ et $180^0$ vel inter $180^0$ et $360^0$ accipi debere, prout $\cos\varepsilon$ maior fuerit vel minor quam $\sin b\sin\delta$: manifesto hoc examen ne necessarium quidem est, quoties alteruter angulorum $b$, $\delta$ limitem $66^0\,32'$ non egreditur: tunc enim $\sin E$ semper fiet positivus. Ceterum eadem aequatio in casu supra addigitato ad determinationem exactiorem ipsius $E$, si operae pretium videtur, adhiberi poterit.

\par\Needspace{6\baselineskip}\medskip
\hypertarget{orig-native-087-article068}{}\pdfbookmark[2]{68.}{orig-article-068}
\begin{center}\textbf{68.}\end{center}
Solutio problematis inversi, puta determinatio longitudinis et latitudinis ex ascensione recta et declinatione, eidem triangulo sphaerico superstruitur: formulae itaque supra traditae huic fini accomodabuntur per solam permutationem ipsius $b$ cum $\delta$, ipsiusque $l$ cum $-\alpha$. Etiam has formulas, propter usum frequentem, hic apposuisse haud pigebit:

Secundum methodum art. 66 habemus
\[
\begin{aligned}
\sin(45^0-\tfrac12 b)\sin\tfrac12(E-l)&=\cos(45^0+\tfrac12\alpha)\sin(45^0-\tfrac12(\varepsilon+\delta))\\[.5em]
\sin(45^0-\tfrac12 b)\cos\tfrac12(E-l)&=\sin(45^0+\tfrac12\alpha)\cos(45^0-\tfrac12(\varepsilon-\delta))\\[.5em]
\cos(45^0-\tfrac12 b)\sin\tfrac12(E+l)&=\sin(45^0+\tfrac12\alpha)\sin(45^0-\tfrac12(\varepsilon-\delta))\\[.5em]
\cos(45^0-\tfrac12 b)\cos\tfrac12(E+l)&=\cos(45^0+\tfrac12\alpha)\cos(45^0-\tfrac12(\varepsilon+\delta)).
\end{aligned}
\]

Contra ad instar methodi alterius art. 67 determinabimus angulum \SourceLeaf{088}auxiliarem $\zeta$ per aequationem
\[
\operatorname{tang}\zeta=\frac{\operatorname{tang}\delta}{\sin\alpha},
\]
\noindent eritque
\[
\begin{aligned}
\operatorname{tang}l&=\frac{\cos(\zeta-\varepsilon)\operatorname{tang}\alpha}{\cos\zeta}\\[.5em]
\operatorname{tang}b&=\sin l\operatorname{tang}(\zeta-\varepsilon).
\end{aligned}
\]
\noindent Ad calculi confirmationem adiungi poterit
\[
\cos b=\frac{\cos\delta\cos\alpha}{\cos l}=\frac{\cos(\zeta-\varepsilon)\cos\delta\sin\alpha}{\cos\zeta\sin l}\cdot
\]
\noindent Pro determinatione ipsius $E$ inservient perinde ut in art. praec. aequationes
\[
\begin{aligned}
\cos E&=\frac{\sin\varepsilon\cos\alpha}{\cos b}=\frac{\sin\varepsilon\cos l}{\cos\delta}\\[.5em]
\cos b\cos\delta\sin E&=\cos\varepsilon-\sin b\sin\delta.
\end{aligned}
\]

Variationes differentiales ipsarum $l$, $b$ hisce formulis exhibebuntur:
\[
\begin{aligned}
\mathrm{d}l&=\frac{\sin E\cos\delta}{\cos b}\,\mathrm{d}\alpha+\frac{\cos E}{\cos b}\,\mathrm{d}\delta\\[.5em]
\mathrm{d}b&=-\cos E\cos\delta\,\mathrm{d}\alpha+\sin E\,\mathrm{d}\delta.
\end{aligned}
\]

\par\Needspace{6\baselineskip}\medskip
\hypertarget{orig-native-088-article069}{}\pdfbookmark[2]{69.}{orig-article-069}
\begin{center}\textbf{69.}\end{center}
Exempli caussa ex ascensione recta $355^0\,43'\,45''{,}30=\alpha$, declinatione $-8^0\,47'\,25''=\delta$, obliquitate eclipticae $23^0\,27'\,59''{,}26=\varepsilon$ longitudinem et latitudinem computabimus. Est igitur $45^0+\tfrac12\alpha=222^0\,51'\,52''{,}65$, $45^0-\tfrac12(\varepsilon+\delta)=37^0\,39'\,42''{,}87$, $45^0-\tfrac12(\varepsilon-\delta)=28^0\,52'\,17''{,}87$; hinc porro
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[21em][l]{$\log\cos(45^0+\tfrac12\alpha)$\hfill .\,.\,.\,.\,.\,.\,.} & $9{,}865\,0820_n$\\[.3em]
\makebox[21em][l]{$\log\sin(45^0-\tfrac12(\varepsilon+\delta))$\hfill .\,.\,.} & $9{,}786\,0418$\\[.3em]
\makebox[21em][l]{$\log\cos(45^0-\tfrac12(\varepsilon+\delta))$\hfill .\,.\,.} & $9{,}898\,5222$\\[.3em]
\makebox[21em][l]{$\log\sin(45^0+\tfrac12\alpha)$\hfill .\,.\,.\,.\,.\,.\,.} & $9{,}832\,6803_n$\\[.3em]
\makebox[21em][l]{$\log\sin(45^0-\tfrac12(\varepsilon-\delta))$\hfill .\,.\,.} & $9{,}683\,8112$\\[.3em]
\makebox[21em][l]{$\log\cos(45^0-\tfrac12(\varepsilon-\delta))$\hfill .\,.\,.} & $9{,}942\,3572$\\[.3em]
\hline
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[24em][l]{$\log\sin(45^0-\tfrac12 b)\sin\tfrac12(E-l)$\hfill .\,.\,.} & $9{,}651\,1238_n$\\[.3em]
\makebox[24em][l]{$\log\sin(45^0-\tfrac12 b)\cos\tfrac12(E-l)$\hfill .\,.\,.} & $9{,}775\,0375_n$\\[.3em]
\end{tabular}
\end{center}
\noindent unde $\tfrac12(E-l)=216^0\,56'\,5''{,}39$; $\log\sin(45^0-\tfrac12 b)=9{,}872\,3171$.
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[24em][l]{$\log\cos(45^0-\tfrac12 b)\sin\tfrac12(E+l)$\hfill .\,.\,.} & $9{,}516\,4915_n$\\[.3em]
\makebox[24em][l]{$\log\cos(45^0-\tfrac12 b)\cos\tfrac12(E+l)$\hfill .\,.\,.} & $9{,}763\,6042_n$\\[.3em]
\end{tabular}
\end{center}
\noindent unde $\tfrac12(E+l)=\grave{2}09^0\,30'\,49''{,}94$; $\log\cos(45^0-\tfrac12 b)=9{,}823\,9669$.

\SourceLeaf{089}Fit itaque $E=426^0\,26'\,55''{,}33$, $l=-7^0\,25'\,15''{,}45$, sive quod eodem redit $E=66^0\,26'\,55''{,}33$, $l=352^0\,34'\,44''{,}55$; angulus $45^0-\tfrac12 b$ e logarithmo sinus habetur $48^0\,10'\,58''{,}11$, e logarithmo cosinus $48^0\,10'\,58''{,}17$, e tangente, cuius logarithmus illorum differentia est, $48^0\,10'\,58''{,}14$; hinc $b=-6^0\,21'\,56''{,}28$.

Secundum methodum alteram calculus ita se habet:
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[15em][l]{$\log\operatorname{tang}\delta$\hfill .\,.\,.\,.\,.\,.\,.} & $9{,}189\,3062_n$\\[.3em]
\makebox[15em][l]{$\log\sin\alpha$\hfill .\,.\,.\,.\,.\,.\,.\,.} & $8{,}871\,9792_n$\\[.3em]
\hline
\makebox[15em][l]{$\log\operatorname{tang}\zeta$\hfill .\,.\,.\,.\,.\,.\,.} & $0{,}317\,3270$\\[.3em]
$\zeta=$ & $64^0\,17'\,6''{,}83$\\[.3em]
$\zeta-\varepsilon=$ & $40\quad49\quad7{,}57$\\[.3em]
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[15em][l]{$\mathrm{C.}\log\cos\zeta$\hfill .\,.\,.\,.\,.\,.} & $0{,}362\,6190$\\[.3em]
\makebox[15em][l]{$\log\cos(\zeta-\varepsilon)$\hfill .\,.\,.\,.} & $9{,}878\,9703$\\[.3em]
\makebox[15em][l]{$\log\operatorname{tang}\alpha$\hfill .\,.\,.\,.\,.\,.\,.} & $8{,}873\,1869_n$\\[.3em]
\hline
\makebox[15em][l]{$\log\operatorname{tang}l$\hfill .\,.\,.\,.\,.\,.\,.} & $9{,}114\,7762_n$\\[.3em]
$l=$ & $352^0\,34'\,44''{,}50$\\[.3em]
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[15em][l]{$\log\sin l$\hfill .\,.\,.\,.\,.\,.\,.\,.} & $9{,}111\,1232_n$\\[.3em]
\makebox[15em][l]{$\log\operatorname{tang}(\zeta-\varepsilon)$\hfill .\,.\,.} & $9{,}936\,3874$\\[.3em]
\hline
\makebox[15em][l]{$\log\operatorname{tang}b$\hfill .\,.\,.\,.\,.\,.\,.} & $9{,}047\,5106_n$\\[.3em]
$b=$ & $-6^0\,21'\,56''{,}26$\\[.3em]
\end{tabular}
\end{center}
\noindent Ad determinandum angulum $E$ habemus calculum duplicem:
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[15em][l]{$\log\sin\varepsilon$\hfill .\,.\,.\,.\,.\,.\,.\,.} & $9{,}600\,1144$\\[.3em]
\makebox[15em][l]{$\log\cos\alpha$\hfill .\,.\,.\,.\,.\,.\,.\,.} & $9{,}998\,7924$\\[.3em]
\makebox[15em][l]{$\mathrm{C.}\log\cos b$\hfill .\,.\,.\,.\,.\,.} & $0{,}002\,6859$\\[.3em]
\hline
\makebox[15em][l]{$\log\cos E$\hfill .\,.\,.\,.\,.\,.\,.} & $9{,}601\,5927$\\[.3em]
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[15em][l]{$\log\sin\varepsilon$\hfill .\,.\,.\,.\,.\,.\,.\,.} & $9{,}600\,1144$\\[.3em]
\makebox[15em][l]{$\log\cos l$\hfill .\,.\,.\,.\,.\,.\,.\,.} & $9{,}996\,3470$\\[.3em]
\makebox[15em][l]{$\mathrm{C.}\log\cos\delta$\hfill .\,.\,.\,.\,.\,.} & $0{,}005\,1313$\\[.3em]
\hline
\makebox[15em][l]{$\log\cos E$\hfill .\,.\,.\,.\,.\,.\,.} & $9{,}601\,5927$\\[.3em]
\end{tabular}
\end{center}
\noindent unde $E=66^0\,26'\,55''{,}35$.

\par\Needspace{6\baselineskip}\medskip
\hypertarget{orig-native-089-article070}{}\pdfbookmark[2]{70.}{orig-article-070}
\begin{center}\textbf{70.}\end{center}
Ne quid eorum, quae ad calculum locorum geocentricorum requiruntur, hic desideretur, quaedam adhuc de \emph{parallaxi} atque \emph{aberratione} adiicienda sunt. Methodum quidem supra iam descripsimus, secundum quam locus parallaxi affectus, i. e. cuilibet in superficie terrae puncto respondens, immediate maximaque facilitate determinari potest: sed quum in methodo vulgari in art. 62 et sequ. tradita locus geocentricus ad terrae centrum referri soleat, in quo casu a parallaxi liber dicitur, methodum peculiarem pro determinanda parallaxi, quae est inter utrumque locum differentia, adiicere oportebit.

\SourceLeaf{090}Sint corporis coelestis longitudo et latitudo geocentrica respectu centri terrae $\lambda$, $\beta$; eaedem respectu puncti cuiusvis in superficie terrae $l$, $b$; distantia corporis a terrae centro $r$, a puncto superficiei $\Delta$; denique respondeat in sphaera coelesti ipsi zenith huius puncti longitudo $L$, latitudo $B$, designeturque radius terrae per $R$. Sponte iam patet, omnes aequationes art. 62 etiam hic locum esse habituras; sed notabiliter contrahi poterunt, quum $R$ hic exprimat quantitatem prae $r$ et $\Delta$ tantum non evanescentem. Ceterum eaedem aequationes manifesto etiamnum valebunt, si $\lambda$, $l$, $L$ pro longitudinibus ascensiones rectas, atque $\beta$, $b$, $B$ pro latitudinibus declinationes exprimunt. In hoc casu $l-\lambda$, $b-\beta$ erunt parallaxes ascensionis rectae et declinationis, in illo vero parallaxes longitudinis et latitudinis. Quodsi iam $R$ ut quantitas primi ordinis tractatur, eiusdem ordinis erunt $l-\lambda$, $b-\beta$, $\Delta-r$, neglectisque ordinibus superioribus e formulis art. 62 facile derivabitur:
\[
\begin{aligned}
\mathrm{I.}\quad l-\lambda&=\frac{R\cos B\sin(\lambda-L)}{r\cos\beta}\\[.5em]
\mathrm{II.}\quad b-\beta&=\frac{R\cos B\cos\beta}{r}\{\operatorname{tang}\beta\cos(\lambda-L)-\operatorname{tang}B\}\\[.5em]
\mathrm{III.}\quad \Delta-r&=-R\cos B\sin\beta\{\operatorname{cotang}\beta\cos(\lambda-L)+\operatorname{tang}B\}.
\end{aligned}
\]
\noindent Accipiendo angulum auxiliarem $\theta$ ita ut fiat $\operatorname{tang}\theta=\dfrac{\operatorname{tang}B}{\cos(\lambda-L)}$, aequationes II, III formam sequentem nanciscuntur:
\[
\begin{aligned}
\mathrm{II.}\quad b-\beta&=\frac{R\cos B\cos(\lambda-L)\sin(\beta-\theta)}{r\cos\theta}=\frac{R\sin B\sin(\beta-\theta)}{r\sin\theta}\\[.5em]
\mathrm{III.}\quad \Delta-r&=-\frac{R\cos B\cos(\lambda-L)\cos(\beta-\theta)}{\cos\theta}=-\frac{R\sin B\cos(\beta-\theta)}{\sin\theta}\,\cdot
\end{aligned}
\]
\noindent Ceterum patet, ut in I et II $l-\lambda$ et $b-\beta$ in minutis secundis obtineantur, pro $R$ accipi debere parallaxem mediam solarem in minutis secundis expressam; in III vero pro $R$ eadem parallaxis per $206265''$ divisa accipienda est. Tandem nullo praecisionis detrimento in valoribus parallaxium pro $r$, $\lambda$, $\beta$ adhibere licebit $\Delta$, $l$, $b$, quoties in problemate inverso e loco parallaxi affecto locum ab eadem liberum determinare oportet.

\emph{Exemplum.} Sit ascensio recta Solis pro centro terrae $220^0\,46'\,44''{,}65=\lambda$, declinatio $-15^0\,49'\,43''{,}94=\beta$, distantia $0{,}9904311=r$; porro tempus sidereum in aliquo loco in terrae superficie gradibus expressum $78^0\,20'\,38''=L$, loci \SourceLeaf{091}elevatio poli $45^0\,27'\,57''=B$, parallaxis media solaris $8''{,}6=R$. Quaeritur locus Solis ex hoc loco visus, distantiaque ab eodem.
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[15em][l]{$\log R$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.} & $0{,}93450$\\[.3em]
\makebox[15em][l]{$\log\cos B$\hfill .\,.\,.\,.\,.\,.} & $9{,}84593$\\[.3em]
\makebox[15em][l]{$\mathrm{C.}\log r$\hfill .\,.\,.\,.\,.\,.\,.\,.} & $0{,}00418$\\[.3em]
\makebox[15em][l]{$\mathrm{C.}\log\cos\beta$\hfill .\,.\,.\,.\,.} & $0{,}01679$\\[.3em]
\makebox[15em][l]{$\log\sin(\lambda-L)$\hfill .\,.\,.} & $9{,}78509$\\[.3em]
\hline
\makebox[15em][l]{$\log(l-\lambda)$\hfill .\,.\,.\,.\,.\,.} & $0{,}58649$\\[.3em]
$l-\lambda=$ & $+3''{,}86$\\[.3em]
$l=$ & $220^0\,46'\,48''{,}51$\\[.3em]
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[15em][l]{$\log\operatorname{tang}B$\hfill .\,.\,.\,.\,.} & $0{,}00706$\\[.3em]
\makebox[15em][l]{$\log\cos(\lambda-L)$\hfill .\,.} & $9{,}89909_n$\\[.3em]
\hline
\makebox[15em][l]{$\log\operatorname{tang}\theta$\hfill .\,.\,.\,.\,.\,.} & $0{,}10797_n$\\[.3em]
$\theta=$ & $127^0\,57'\quad0''$\\[.3em]
$\beta-\theta=$ & $-143^0\,46'\,44''$\\[.3em]
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[15em][l]{$\log R$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.} & $0{,}93450$\\[.3em]
\makebox[15em][l]{$\log\sin B$\hfill .\,.\,.\,.\,.\,.} & $9{,}85299$\\[.3em]
\makebox[15em][l]{$\mathrm{C.}\log r$\hfill .\,.\,.\,.\,.\,.\,.\,.} & $0{,}00418$\\[.3em]
\makebox[15em][l]{$\mathrm{C.}\log\sin\theta$\hfill .\,.\,.\,.\,.} & $0{,}10317$\\[.3em]
\makebox[15em][l]{$\log\sin(\beta-\theta)$\hfill .\,.\,.} & $9{,}77152_n$\\[.3em]
\hline
\makebox[15em][l]{$\log(b-\beta)$\hfill .\,.\,.\,.\,.\,.} & $0{,}66636_n$\\[.3em]
$b-\beta=$ & $-4''{,}64$\\[.3em]
$b=$ & $-15^0\,49'\,48''{,}58$\\[.3em]
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[15em][l]{$\log(b-\beta)$\hfill .\,.\,.\,.\,.\,.} & $0{,}66636_n$\\[.3em]
$\log\operatorname{cotang}(\beta-\theta)$ & $0{,}13522$\\[.3em]
\makebox[15em][l]{$\log r$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $9{,}99582$\\[.3em]
\makebox[15em][l]{$\log1''$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.} & $4{,}68557$\\[.3em]
\hline
\makebox[15em][l]{$\log(r-\Delta)$\hfill .\,.\,.\,.\,.} & $5{,}48297_n$\\[.3em]
$r-\Delta=$ & $-0{,}000\,0304$\\[.3em]
$\Delta=$ & $0{,}990\,4615$\\[.3em]
\end{tabular}
\end{center}

\par\Needspace{6\baselineskip}\medskip
\hypertarget{orig-native-091-article071}{}\pdfbookmark[2]{71.}{orig-article-071}
\begin{center}\textbf{71.}\end{center}
Aberratio fixarum, nec non pars ea aberrationis planetarum et cometarum, quae soli motui terrae debetur, oritur inde, quod cum terra integra \emph{tubus} movetur, dum radius luminis ipsius axem opticum percurrit. Corporis coelestis locus observatus (qui et apparens seu aberratione affectus dicitur) determinatur per situm axis optici telescopii ita collocati, ut radius luminis ab illo egressus in via sua utramque huius axis extremitatem attingat: hic autem situs diversus est a situ vero radii luminis in spatio. Distinguamus duo temporis momenta $t$, $t'$, ubi radius luminis extremitatem anteriorem (centrum vitri obiectivi), ubique posteriorem (focum vitri obiectivi) attingit; sint harum extremitatum loci in spatio pro momento priori $a$, $b$; pro posteriori $a'$, $b'$. Tunc patet, rectam $ab'$ esse situm verum radii in spatio, loco apparenti autem respondere rectam $ab$ vel $a'b'$ (quas pro parallelis habere licet): nullo porro negotio \SourceLeaf{092}perspicitur, locum apparentem a longitudine tubi non pendere. Differentia inter situm rectarum $b'a$, $ba$ est aberratio qualis pro stellis fixis locum habet: modum eam calculandi hic tamquam notum silentio transimus. Pro stellis errantibus autem ista differentia nondum est aberratio completa: planeta scilicet, dum radius ex ipso egressus ad terram descendit, locum suum ipse mutat, quapropter situs huius radii non respondet loco geocentrico vero tempore observationis. Supponamus, radium luminis qui tempore $t$ in tubum impingit tempore $T$ e planeta egressum esse; designeturque locus planetae in spatio tempore $T$ per $P$, tempore $t$ autem per $p$; denique sit $A$ locus extremitatis antecedentis axis tubi pro tempore $T$. Tunc patet
\par $1^{\mathrm{o}}$ rectam $AP$ exhibere locum verum planetae tempore $T$;
\par $2^{\mathrm{o}}$ rectam $ap$ autem locum verum tempore $t$;
\par $3^{\mathrm{o}}$ rectam $ba$ vel $b'a'$ locum apparentem tempore $t$ vel $t'$ (quorum differentia ceu quantitas infinite parva spectari potest);
\par $4^{\mathrm{o}}$ rectam $b'a$ eundem locum apparentem ab aberratione fixarum purgatum.

Iam puncta $P$, $a$, $b'$ in linea recta iacent, eruntque partes $Pa$, $ab'$ proportionales temporum intervallis $t-T$, $t'-t$, siquidem motus luminis celeritate uniformi peragitur. Temporis intervallum $t'-T$ propter immensam luminis velocitatem semper est perparvum, intra quod motum terrae tamquam rectilineum ac celeritate uniformi peractum supponere licet: sic etiam $A$, $a$, $a'$ in directum iacebunt, partesque $Aa$, $aa'$ quoque intervallis $t-T$, $t'-t$ proportionales erunt. Hinc facile concluditur, rectas $AP$, $b'a'$ esse parallelas, adeoque locum primum cum tertio identicum.

Tempus $t-T$ erit productum distantiae $Pa$ in $493^{\mathrm{s}}$, intra quod lumen percurrit distantiam mediam terrae a Sole, quam pro unitate accepimus. In hoc calculo pro distantia $Pa$ etiam $PA$ vel $pa$ accipere licebit, quum differentia nullius momenti esse possit.

Ex his principiis tres demanant methodi, planetae vel cometae locum apparentem pro quovis tempore $t$ determinandi, e quibus modo hanc modo illam praeferre conveniet.

I. Subtrahatur a tempore proposito tempus intra quod lumen a planeta ad terram descendit: sic prodibit tempus reductum $T$, pro quo locus verus more solito computatus cum apparente pro $t$ identicus erit. Ad computum \SourceLeaf{093}reductionis temporis $t-T$ distantiam a terra novisse oportet: plerumque ad hunc finem subsidia commoda non deerunt, e. g. per ephemeridem vel levi tantum calamo calculatam, alioquin distantiam veram pro tempore $t$ more solito sed neglecta praecisione nimia per calculum praeliminarem determinare sufficiet.

II. Computetur pro tempore proposito $t$ locus verus atque distantia, ex hac reductio temporis $t-T$, atque hinc adiumento motus diurni (in longitudine et latitudine vel in ascensione recta et declinatione) reductio loci veri ad tempus $T$.

III. Computetur locus heliocentricus terrae quidem pro tempore $t$: locus heliocentricus planetae autem pro tempore $T$: dein ex horum combinatione more solito locus geocentricus planetae, qui aberratione fixarum (per methodum notam eruenda sive e tabulis depromenda) auctus locum apparentem quaesitum suppeditabit.

Methodus secunda, quae vulgo in usum vocari solet, eo quidem prae reliquis se commendat, quod ad distantiam determinandam nunquam opus est calculo duplici, attamen eo laborat incommodo, quod adhiberi nequit, nisi plures loci vicini vel calculentur vel ex observationibus iam innotuerint; alioquin enim motum diurnum pro dato habere non liceret.

Incommodum, quo methodus prima et tertia premuntur, plane tollitur, quoties plures loci sibi vicini calculandi sunt. Quam primum enim pro quibusdam distantiae iam innotuerunt, percommode et praecisione sufficiente distantias proxime sequentes per subsidia trita concludere licebit. Ceterum si distantia est nota, methodus prima tertiae ideo plerumque praeferenda erit, quod aberratione fixarum opus non habet; sin vero ad calculum duplicem refugiendum est, tertia eo se commendat, quod in calculo altero locus terrae saltem retinendus est.

Sponte iam se offerunt, quae ad problema inversum requiruntur, puta si e loco apparente verus derivandus est. Scilicet secundum methodum I retinebis locum ipsum immutatum, sed tempus $t$, cui locus propositus ut apparens respondet, convertes in reductum $T$, cui idem tamquam verus respondebit. Secundum methodum II retinebis tempus $t$, sed loco proposito adiicies motum intra tempus $t-T$, quasi istum ad tempus $t+(t-T)$ reducere velles. Secundum methodum III locum propositum ab aberratione fixarum liberatum \SourceLeaf{094}tamquam locum verum pro tempore $T$ considerabis, sed terrae locus verus tempori $t$ respondens retinendus est ac si ad istud pertineret. Utilitas methodi tertiae in Libro secundo clarius elucebit.

Ceterum, ne quid desit, adhuc observamus, locum Solis ab aberratione perinde affici ac locum planetae: sed quoniam tum distantia a terra tum motus diurnus propemodum sunt constantes, aberratio ipsa semper valorem tantum non constantem obtinet motui medio Solis in $493^{\mathrm{s}}$ aequalem, adeoque $=20''{,}25$, quae quantitas a longitudine vera subtrahenda est, ut apparens prodeat. Valor aberrationis exactus est in ratione composita distantiae et motus diurni, sive quod eodem redit in ratione inversa distantiae, unde ille valor medius in apogeo $0''{,}34$ diminuendus in perigeo tantumdem augendus esset. Ceterum tabulae nostrae solares aberrationem constantem $-20''{,}25$ iam includunt; quapropter ad obtinendum longitudinem veram tabulari $20''{,}25$ addere oportebit.

\par\Needspace{6\baselineskip}\medskip
\hypertarget{orig-native-094-article072}{}\pdfbookmark[2]{72.}{orig-article-072}
\begin{center}\textbf{72.}\end{center}
Finem huic Sectioni imponent quaedam problemata, quae in determinatione orbitarum planetarum et cometarum usum frequentem praestant. Ac primo quidem ad parallaxem reveniemus, a qua locum observatum liberare in art. 70 docuimus. Talis reductio ad centrum terrae, quum planetae distantiam a terra proxime saltem notam supponat, institui nequit, quoties planetae observati orbita omnino adhuc incognita est. Attamen in hoc quoque casu finem saltem eundem assequi licet, cuius caussa reductio ad centrum terrae suscipitur, ideo scilicet, quod hoc centro in plano eclipticae iacente vel iacere supposito plures formulae maiorem simplicitatem et concinnitatem nanciscuntur, quam si observatio ad punctum extra planum eclipticae referretur. Hoc itaque respectu nihil interest, utrum observatio ad centrum terrae an ad quodvis aliud punctum in plano eclipticae reducatur. Iam patet, si ad hunc finem punctum intersectionis plani eclipticae cum recta a planeta ad locum verum observationis ducta eligatur, observationem ipsam nulla prorsus reductione opus habere, quum planeta ex omnibus punctis illius rectae perinde videatur\footnote{Si ultima praecisio desideraretur, intervallum temporis, intra quod lumen a vero loco observationis ad fictum seu ab hoc ad illum delabitur, tempori proposito vel addere vel inde subducere oporteret, siquidem de locis aberratione affectis agitur: sed haec differentia vix ullius momenti esse potest, nisi latitudo perparva fuerit.}: quamobrem \SourceLeaf{095}hoc punctum quasi locum fictum observationis pro vero substituere licebit. Situm illius puncti sequenti modo determinamus.

Sit corporis coelestis longitudo $\lambda$, latitudo $\beta$, distantia $\Delta$, omnia respectu loci veri observationis in terrae superficie, cuius zenith respondeat longitudo $l$, latitudo $b$; porro sit $\pi$ semidiameter terrae, $L$ longitudo heliocentrica centri terrae, $B$ eiusdem latitudo, $R$ eiusdem distantia a Sole; denique $L'$ longitudo heliocentrica loci ficti, $R'$ ipsius distantia a Sole, $\Delta+\delta$ ipsius distantia a corpore coelesti. Tunc nullo negotio eruentur aequationes sequentes, denotante $N$ angulum arbitrarium:
\[
\begin{aligned}
R'\cos(L'-N)+\delta\cos\beta\cos(\lambda-N)
  &=R\cos B\cos(L-N)\\
  &\quad+\pi\cos b\cos(l-N)\\
R'\sin(L'-N)+\delta\cos\beta\sin(\lambda-N)
  &=R\cos B\sin(L-N)\\
  &\quad+\pi\cos b\sin(l-N)\\
\delta\sin\beta&=R\sin B+\pi\sin b.
\end{aligned}
\]
Statuendo itaque
\[
\begin{aligned}
\mathrm{I.}\qquad &(R\sin B+\pi\sin b)\operatorname{cotang}\beta=\mu,
\end{aligned}
\]
erit
\[
\begin{aligned}
\mathrm{II.}\qquad R'\cos(L'-N)&=R\cos B\cos(L-N)\\
 &\quad+\pi\cos b\cos(l-N)-\mu\cos(\lambda-N)\\
\mathrm{III.}\qquad R'\sin(L'-N)&=R\cos B\sin(L-N)\\
 &\quad+\pi\cos b\sin(l-N)-\mu\sin(\lambda-N)\\
\mathrm{IV.}\qquad \delta&=\frac{\mu}{\cos\beta}\mathpunct{\cdot}
\end{aligned}
\]

Ex aequationibus II, III determinari poterunt $R'$ et $L'$, ex IV intervallum temporis tempori observationis addendum quod erit minutis secundis $=493\delta$.

Hae aequationes sunt exactae et generales, poteruntque tunc quoque adhiberi, ubi pro plano eclipticae aequatore substituto $L$, $L'$, $l$, $\lambda$ designant ascensiones rectas, $B$, $b$, $\beta$ declinationes. Sed in casu de quo hic potissimum agimus, scilicet ubi locus fictus in ecliptica situs esse debet, exiguitas quantitatum $B$, $\pi$, $L'-L$ adhuc quandam formularum praecedentium contractionem permittit. Poterit enim pro $\pi$ assumi parallaxis media solaris, $B$ pro $\sin B$, $1$ pro $\cos B$ et $\cos(L'-L)$, $L'-L$ pro $\sin(L'-L)$. Ita faciendo $N=L$, formulae praecedentes assumunt formam sequentem:
\[
\begin{aligned}
\mathrm{I.}\qquad \mu&=(RB+\pi\sin b)\operatorname{cotang}\beta\\
\mathrm{II.}\qquad R'&=R+\pi\cos b\cos(l-L)-\mu\cos(\lambda-L)\\
\mathrm{III.}\qquad L'-L&=\frac{\pi\cos b\sin(l-L)-\mu\sin(\lambda-L)}{R'}\mathpunct{\cdot}
\end{aligned}
\]
\SourceLeaf{096}Proprie quidem hic $B$, $\pi$, $L'-L$ in partibus radii exprimendi sunt; sed patet, si illi anguli in minutis secundis exprimantur, aequationes I, III sine mutatione retineri posse, pro II autem substitui debere
\[
R'=R+\frac{\pi\cos b\cos(l-L)-\mu\cos(\lambda-L)}{206265''}\mathpunct{\cdot}
\]
Ceterum in formula III pro denominatore $R'$ absque errore sensibili semper adhibere licebit $R$. Reductio temporis autem, angulis in minutis secundis expressis, fiet
\[
=\frac{493^{\mathrm{s}}\mathpunct{.}\mu}{206265''\mathpunct{.}\cos\beta}\mathpunct{\cdot}
\]

\par\Needspace{6\baselineskip}\medskip
\hypertarget{orig-native-096-article073}{}\pdfbookmark[2]{73.}{orig-article-073}
\begin{center}\textbf{73.}\end{center}
Exemplum. Sit $\lambda=354^0\,44'\,54''$, $\beta=-4^0\,59'\,32''$, $l=24^0\,29'$, $b=46^0\,53'$, $L=12^0\,28'\,54''$, $B=+0''{,}49$, $R=0{,}9988839$, $\pi=8''{,}60$. Ecce iam calculum:
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[17em][l]{$\log R$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $9{,}99951$\\[.3em]
\makebox[17em][l]{$\log B$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $9{,}69020$\\[.3em]
\hline
\makebox[17em][l]{$\log BR$\hfill .\,.\,.\,.\,.\,.\,.\,.} & $9{,}68971$\\[.3em]
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[17em][l]{$\log\pi$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $0{,}93450$\\[.3em]
\makebox[17em][l]{$\log\sin b$\hfill .\,.\,.\,.\,.\,.\,.\,.} & $9{,}86330$\\[.3em]
\hline
\makebox[17em][l]{$\log\pi\sin b$\hfill .\,.\,.\,.\,.\,.\,.} & $0{,}79780$\\[.3em]
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[17em][l]{Hinc $\log(BR+\pi\sin b)$\hfill .\,.\,.} & $0{,}83041$\\[.3em]
\makebox[17em][l]{$\log\operatorname{cotang}\beta$\hfill .\,.\,.\,.\,.\,.\,.} & $1{,}05873_n$\\[.3em]
\hline
\makebox[17em][l]{$\log\mu$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $1{,}88914_n$\\[.3em]
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[17em][l]{$\log\pi$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $0{,}93450$\\[.3em]
\makebox[17em][l]{$\log\cos b$\hfill .\,.\,.\,.\,.\,.\,.\,.} & $9{,}83473$\\[.3em]
\makebox[17em][l]{$\log1''$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $4{,}68557$\\[.3em]
\makebox[17em][l]{$\log\cos(l-L)$\hfill .\,.\,.} & $9{,}99040$\\[.3em]
\hline
 & $5{,}44520$\\[.3em]
numerus & $+0{,}0000279$\\[.3em]
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[17em][l]{$\log\mu$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $1{,}88914_n$\\[.3em]
\makebox[17em][l]{$\log1''$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $4{,}68557$\\[.3em]
\makebox[17em][l]{$\log\cos(\lambda-L)$\hfill .\,.\,.} & $9{,}97886$\\[.3em]
\hline
 & $6{,}55357_n$\\[.3em]
numerus & $-0{,}0003577$\\[.3em]
\end{tabular}
\end{center}
\noindent Hinc colligitur $R'=R+0{,}000\,3856=0{,}999\,2695$. Porro erit
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[17em][l]{$\log\pi\cos b$\hfill .\,.\,.\,.\,.\,.} & $0{,}76923$\\[.3em]
\makebox[17em][l]{$\log\sin(l-L)$\hfill .\,.\,.\,.} & $9{,}31794$\\[.3em]
\makebox[17em][l]{Compl.\ $\log R'$\hfill .\,.\,.} & $0{,}00032$\\[.3em]
\hline
 & $0{,}08749$\\[.3em]
numerus & $+1''{,}22$\\[.3em]
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[17em][l]{$\log\mu$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $1{,}88914_n$\\[.3em]
\makebox[17em][l]{$\log\sin(\lambda-L)$\hfill .\,.\,.} & $9{,}48371_n$\\[.3em]
\makebox[17em][l]{C.\ $\log R'$\hfill .\,.\,.\,.\,.\,.\,.} & $0{,}00032$\\[.3em]
\hline
 & $1{,}37317$\\[.3em]
numerus & $+23''{,}61$\\[.3em]
\end{tabular}
\end{center}
\noindent \SourceLeaf{097}Unde colligitur $L'=L-22''{,}39$. Denique habetur
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[17em][l]{$\log\mu$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $1{,}88914_n$\\[.3em]
\makebox[17em][l]{C.\ $\log206265$\hfill .\,.\,.} & $4{,}68557$\\[.3em]
\makebox[17em][l]{$\log493$\hfill .\,.\,.\,.\,.\,.\,.\,.} & $2{,}69285$\\[.3em]
\makebox[17em][l]{C.\ $\log\cos\beta$\hfill .\,.\,.\,.\,.} & $0{,}00165$\\[.3em]
\hline
 & $9{,}26921_n$\\[.3em]
\end{tabular}
\end{center}
\noindent unde reductio temporis $=-0^{\mathrm{s}}{,}186$, adeoque nullius momenti.

\par\Needspace{6\baselineskip}\medskip
\hypertarget{orig-native-097-article074}{}\pdfbookmark[2]{74.}{orig-article-074}
\begin{center}\textbf{74.}\end{center}
Problema aliud, \emph{e corporis coelestis loco geocentrico atque situ plani orbitae eius locum heliocentricum in orbita derivare}, eatenus praecedenti affine est, quod quoque ab intersectione rectae inter terram et corpus coeleste ductae cum plano positione dato pendet. Solutio commodissime petitur e formulis art. 65, ubi characterum significatio haec erat:

$L$ longitudo terrae, $R$ distantia a Sole; latitudinem $B$ statuimus $=0$ (quum casus, ubi non est $=0$, ad hunc facile reduci possit per art. 72), unde $R'=R$; $l$ corporis coelestis longitudo geocentrica, $b$ latitudo, $\Delta$ distantia a terra, $r$ distantia a Sole, $u$ argumentum latitudinis, $\AscendingNode$ longitudo nodi ascendentis, $i$ inclinatio orbitae. Ita habemus aequationes
\[
\begin{aligned}
\mathrm{I.}\quad r\cos u-R\cos(L-\AscendingNode)&=\Delta\cos b\cos(l-\AscendingNode)\\[.5em]
\mathrm{II.}\quad r\cos i\sin u-R\sin(L-\AscendingNode)&=\Delta\cos b\sin(l-\AscendingNode)\\[.5em]
\mathrm{III.}\quad r\sin i\sin u&=\Delta\sin b.
\end{aligned}
\]
\noindent Multiplicando aequationem I per $\sin(L-\AscendingNode)\sin b$, II per $-\cos(L-\AscendingNode)\sin b$, III per $-\sin(L-l)\cos b$, fit additis productis
\[
\begin{aligned}
&\cos u\sin(L-\AscendingNode)\sin b\\
&\quad-\sin u\cos i\cos(L-\AscendingNode)\sin b\\
&\quad-\sin u\sin i\sin(L-l)\cos b=0,
\end{aligned}
\]
\noindent unde
\[
\mathrm{IV.}\quad \operatorname{tang}u=\frac{\sin(L-\AscendingNode)\sin b}{\cos i\cos(L-\AscendingNode)\sin b+\sin i\sin(L-l)\cos b}\mathpunct{\cdot}
\]
\noindent \SourceLeaf{098}Multiplicando autem I per $\sin(l-\AscendingNode)$, II per $-\cos(l-\AscendingNode)$, prodit productis additis
\[
\mathrm{V.}\quad r=\frac{R\sin(L-l)}{\sin u\cos i\cos(l-\AscendingNode)-\cos u\sin(l-\AscendingNode)}\mathpunct{\cdot}
\]
\noindent Ambiguitas in determinatione ipsius $u$ per aequ. IV sponte tollitur per aequ. III, quae ostendit, $u$ inter $0$ et $180^0$ vel inter $180^0$ et $360^0$ accipi debere, prout latitudo $b$ fuerit positiva vel negativa; sin vero fuerit $b=0$, aequatio V docet, statui debere $u=0$ vel $u=180^0$, prout $\sin(L-l)$ et $\sin(l-\AscendingNode)$ diversa signa habeant, vel eadem.

Computum numericum formularum IV et V variis modis per introductionem angulorum auxiliarium contrahere licet. E. g.
\[
\begin{aligned}
\text{statuendo}\quad &\frac{\operatorname{tang}b\cos(L-\AscendingNode)}{\sin(L-l)}=\operatorname{tang}A,\\[.4em]
\text{fit}\quad &\operatorname{tang}u=\frac{\sin A\operatorname{tang}(L-\AscendingNode)}{\sin(A+i)}
\end{aligned}
\]
\[
\begin{aligned}
\text{statuendo}\quad &\frac{\operatorname{tang}i\sin(L-l)}{\cos(L-\AscendingNode)}=\operatorname{tang}B,\\[.4em]
\text{fit}\quad &\operatorname{tang}u=\frac{\cos B\sin b\operatorname{tang}(L-\AscendingNode)}{\sin(B+b)\cos i}\mathpunct{\cdot}
\end{aligned}
\]
\noindent Perinde aequ. V per introductionem anguli cuius tangens $=\cos i\operatorname{tang}u$, vel $=\dfrac{\operatorname{tang}(l-\AscendingNode)}{\cos i}$ formam concinniorem nanciscitur. Sicuti formulam V e combinatione aequationum I, II obtinuimus, per combinationem aequationum II, III ad sequentem pervenimus:
\[
r=\frac{R\sin(L-\AscendingNode)}{\sin u(\cos i-\sin i\sin(l-\AscendingNode)\operatorname{cotang}b)}
\]
\noindent et perinde per combinationem aequationum I, III ad hanc:
\[
r=\frac{R\cos(L-\AscendingNode)}{\cos u-\sin u\sin i\cos(l-\AscendingNode)\operatorname{cotang}b}\mathpunct{\cdot}
\]
\noindent Utramque perinde ut V per introductionem angulorum auxiliarium simpliciorem reddere licet. Solutiones e praecedentibus demanantes collectae exemploque illustratae inveniuntur in \textsc{von Zach} \emph{Monatliche Correspondenz Vol. V. p. 540}\HistoricalNoteEight{Juni 1802. Band VI. S. 87.]}, quapropter hic evolutione ulteriori supersedemus. — Si praeter $u$ et $r$ etiam distantia $\Delta$ desideratur, per aequationem III determinari poterit.

\par\Needspace{6\baselineskip}\medskip
\SourceLeaf{099}\hypertarget{orig-native-099-article075}{}\pdfbookmark[2]{75.}{orig-article-075}
\begin{center}\textbf{75.}\end{center}
Alia solutio problematis praec. superstruitur observationi in art. 64 III traditae, quod locus heliocentricus terrae, geocentricus corporis coelestis eiusdemque locus heliocentricus in uno eodemque circulo maximo sphaerae sunt siti. Sint in fig. 3 illi loci resp. $T$, $G$, $H$; porro $\AscendingNode$ locus nodi ascendentis; $\AscendingNode T$, $\AscendingNode H$ partes eclipticae et orbitae, $GP$ perpendiculum ad eclipticam ex $G$ demissum, quod igitur erit $=b$. Hinc et ex arcu $PT=L-l$ determinabitur angulus $T$ atque arcus $TG$. Dein in triangulo sphaerico $\AscendingNode HT$ data sunt angulus $\AscendingNode=i$, angulus $T$ latusque $\AscendingNode T=L-\AscendingNode$, unde eruentur duo reliqua latera $\AscendingNode H=u$ atque $TH$. Tandem erit $HG=TG-TH$ atque $r=\frac{R\sin TG}{\sin HG}$, $\Delta=\frac{R\sin TH}{\sin HG}\mathpunct{\cdot}$

\par\Needspace{6\baselineskip}\medskip
\hypertarget{orig-native-099-article076}{}\pdfbookmark[2]{76.}{orig-article-076}
\begin{center}\textbf{76.}\end{center}
In art.\ 52 variationes differentiales longitudinis et latitudinis heliocentricae distantiaeque curtatae per variationes argumenti latitudinis $u$, inclinationis $i$ radiique vectoris $r$ exprimere docuimus, posteaque (art.\ 64, IV) ex illis deduximus variationes longitudinis et latitudinis geocentricae, $l$ et $b$: per combinationem itaque harum formularum $\mathrm{d}l$ et $\mathrm{d}b$ per $\mathrm{d}u$, $\mathrm{d}i$, $\mathrm{d}\AscendingNode$, $\mathrm{d}r$ expressae habebuntur. Sed operae pretium erit ostendere, quomodo in hoc quoque calculo reductione loci heliocentrici ad eclipticam supersedere liceat, sicuti in art.\ 65 locum geocentricum immediate e loco heliocentrico in orbita deduximus. Ut formulae eo simpliciores evadant, latitudinem terrae negligemus, quum certe in formulis differentialibus effectum sensibilem habere nequeat. Praesto sunt itaque formulae sequentes, in quibus brevitatis caussa $\omega$ pro $l-\AscendingNode$, nec non ut supra $\Delta'$ pro $\Delta\cos b$ scribimus:
\[
\begin{aligned}
\Delta'\cos\omega &= r\cos u - R\cos(L-\AscendingNode) &&= \xi\\
\Delta'\sin\omega &= r\cos i\sin u - R\sin(L-\AscendingNode) &&= \eta\\
\Delta'\operatorname{tang}b &= r\sin i\sin u &&= \zeta,
\end{aligned}
\]
\noindent e quarum differentiatione prodit
\SourceLeaf{100}\[
\begin{aligned}
\cos\omega\mathbin{.}\mathrm{d}\Delta' - \Delta'\sin\omega\mathbin{.}\mathrm{d}\omega &= \mathrm{d}\xi\\
\sin\omega\mathbin{.}\mathrm{d}\Delta' + \Delta'\cos\omega\mathbin{.}\mathrm{d}\omega &= \mathrm{d}\eta\\
\operatorname{tang}b\mathbin{.}\mathrm{d}\Delta' + \frac{\Delta}{\cos b}\mathrm{d}b &= \mathrm{d}\zeta.
\end{aligned}
\]
\noindent Hinc per eliminationem
\[
\begin{aligned}
\mathrm{d}\omega &= \frac{-\sin\omega\mathbin{.}\mathrm{d}\xi+\cos\omega\mathbin{.}\mathrm{d}\eta}{\Delta'}\\
\mathrm{d}b &= \frac{-\cos\omega\sin b\mathbin{.}\mathrm{d}\xi-\sin\omega\sin b\mathbin{.}\mathrm{d}\eta+\cos b\mathbin{.}\mathrm{d}\zeta}{\Delta}\mathpunct{\cdot}
\end{aligned}
\]

Si in his formulis pro $\xi$, $\eta$, $\zeta$ valores sui rite substituuntur, $\mathrm{d}\omega$ et $\mathrm{d}b$ per $\mathrm{d}r$, $\mathrm{d}u$, $\mathrm{d}i$, $\mathrm{d}\AscendingNode$ expressae prodibunt; dein, propter $\mathrm{d}l=\mathrm{d}\omega+\mathrm{d}\AscendingNode$, differentialia partialia ipsarum $l$, $b$ ita se habebunt:
\[
\mathrm{I.}\quad \Delta'\left(\frac{\mathrm{d}l}{\mathrm{d}r}\right) = -\sin\omega\cos u + \cos\omega\sin u\cos i
\]
\[
\mathrm{II.}\quad \frac{\Delta'}{r}\left(\frac{\mathrm{d}l}{\mathrm{d}u}\right) = \sin\omega\sin u + \cos\omega\cos u\cos i
\]
\[
\mathrm{III.}\quad \frac{\Delta'}{r}\left(\frac{\mathrm{d}l}{\mathrm{d}i}\right) = -\cos\omega\sin u\sin i
\]
\[
\begin{aligned}
\mathrm{IV.}\quad \left(\frac{\mathrm{d}l}{\mathrm{d}\AscendingNode}\right) &= 1+\frac{R}{\Delta'}\cos(L-\AscendingNode-\omega)\\
& = 1+\frac{R}{\Delta'}\cos(L-l)
\end{aligned}
\]
\[
\begin{aligned}
\mathrm{V.}\quad \Delta\left(\frac{\mathrm{d}b}{\mathrm{d}r}\right) &= -\cos\omega\cos u\sin b\\
& - \sin\omega\sin u\cos i\sin b + \sin u\sin i\cos b
\end{aligned}
\]
\[
\begin{aligned}
\mathrm{VI.}\quad \frac{\Delta}{r}\left(\frac{\mathrm{d}b}{\mathrm{d}u}\right) &= \cos\omega\sin u\sin b\\
& - \sin\omega\cos u\cos i\sin b + \cos u\sin i\cos b
\end{aligned}
\]
\[
\mathrm{VII.}\quad \frac{\Delta}{r}\left(\frac{\mathrm{d}b}{\mathrm{d}i}\right) = \sin\omega\sin u\sin i\sin b + \sin u\cos i\cos b
\]
\[
\begin{aligned}
\mathrm{VIII.}\quad \frac{\Delta}{R}\left(\frac{\mathrm{d}b}{\mathrm{d}\AscendingNode}\right) &= \sin b\sin(L-\AscendingNode-\omega)\\
& = \sin b\sin(L-l).
\end{aligned}
\]
\noindent Formulae IV et VIII hic iam in forma ad calculum commodissima apparent; formulae I, III, V autem per substitutiones obvias ad formam concinniorem rediguntur, puta
\[
\mathrm{I}^{*}.\quad \left(\frac{\mathrm{d}l}{\mathrm{d}r}\right) = \frac{R}{r\Delta'}\sin(L-l)
\]
\[
\mathrm{III}^{*}.\quad \left(\frac{\mathrm{d}l}{\mathrm{d}i}\right) = -\cos\omega\operatorname{tang}b
\]
\[
\begin{aligned}
\mathrm{V}^{*}.\quad \left(\frac{\mathrm{d}b}{\mathrm{d}r}\right) &= -\frac{R}{r\Delta}\cos(L-l)\sin b\\
& = -\frac{R}{r\Delta'}\cos(L-l)\sin b\cos b.
\end{aligned}
\]

\SourceLeaf{101}Denique formulae reliquae quoque II, VI, VII per introductionem quorundam angulorum auxiliarium in formam simpliciorem abeunt: quod commodissime fit sequenti modo. Determinentur anguli auxiliares $M$, $N$ per formulas
\[
\begin{gathered}
\operatorname{tang}M = \frac{\operatorname{tang}\omega}{\cos i},\\
\operatorname{tang}N = \sin\omega\operatorname{tang}i = \operatorname{tang}M\cos\omega\sin i.
\end{gathered}
\]
\noindent Tunc simul fit
\[
\begin{aligned}
\frac{\cos M^2}{\cos N^2}&=\frac{1+\operatorname{tang}N^2}{1+\operatorname{tang}M^2}\\
&=\frac{\cos i^2+\sin\omega^2\sin i^2}{\cos i^2+\operatorname{tang}\omega^2}=\cos\omega^2:
\end{aligned}
\]
\noindent iam quum ambiguitatem in determinatione ipsorum $M$, $N$ per tangentes suas remanentem ad lubitum decidere liceat, hoc ita fieri posse patet, ut habeatur $\dfrac{\cos M}{\cos N}=+\cos\omega$, ac proin $\dfrac{\sin N}{\sin M}=+\sin i$. Quibus ita factis, formulae II, VI, VII transeunt in sequentes:
\[
\mathrm{II}^{*}.\quad \left(\frac{\mathrm{d}l}{\mathrm{d}u}\right) = \frac{r\sin\omega\cos(M-u)}{\Delta'\sin M}
\]
\[
\begin{aligned}
\mathrm{VI}^{*}.\quad \left(\frac{\mathrm{d}b}{\mathrm{d}u}\right)&=\frac{r}{\Delta}\left\{\cos\omega\sin i\cos(M-u)\cos(N-b)\right.\\
&\qquad\left.+\sin(M-u)\sin(N-b)\right\}
\end{aligned}
\]
\[
\mathrm{VII}^{*}.\quad \left(\frac{\mathrm{d}b}{\mathrm{d}i}\right) = \frac{r\sin u\cos i\cos(N-b)}{\Delta\cos N}\mathpunct{\cdot}
\]
\noindent Hae transformationes respectu formularum II, VII neminem morabuntur, respectu formulae VI autem aliqua explicatio haud superflua erit. Substituendo scilicet in formula VI primo $M-(M-u)$ pro $u$, prodit
\[
\begin{aligned}
\frac{\Delta}{r}\left(\frac{\mathrm{d}b}{\mathrm{d}u}\right) = {}&\cos(M-u)\left\{\cos\omega\sin M\sin b\right.\\
&\qquad\left.-\sin\omega\cos i\cos M\sin b+\sin i\cos M\cos b\right\}\\
&-\sin(M-u)\left\{\cos\omega\cos M\sin b\right.\\
&\qquad\left.+\sin\omega\cos i\sin M\sin b-\sin i\sin M\cos b\right\}.
\end{aligned}
\]
\begingroup\emergencystretch=6em \noindent Iam fit $\cos\omega\sin M =\allowbreak \cos i^2\cos\omega\sin M +\allowbreak \sin i^2\cos\omega\sin M =\allowbreak \sin\omega\cos i\cos M +\allowbreak \sin i^2\cos\omega\sin M$; unde pars prior illius expressionis transit in
\[
\begin{aligned}
&\sin i\cos(M-u)\left\{\sin i\cos\omega\sin M\sin b + \cos M\cos b\right\}\\
&= \sin i\cos(M-u)\left\{\cos\omega\sin N\sin b + \cos\omega\cos N\cos b\right\}\\
&= \cos\omega\sin i\cos(M-u)\cos(N-b).
\end{aligned}
\]\endgroup
\noindent Perinde fit $\cos N =\allowbreak \cos\omega^2\cos N +\allowbreak \sin\omega^2\cos N =\hfil\penalty-10000 \cos\omega\cos M +\allowbreak \sin\omega\cos i\sin M$; unde expressionis pars posterior transit in
\[
-\sin(M-u)\left\{\cos N\sin b - \sin N\cos b\right\} = \sin(M-u)\sin(N-b).
\]
\noindent Hinc expressio VI\textsuperscript{*} protinus demanat.

\SourceLeaf{102}Angulus auxiliaris $M$ etiam ad transformationem formulae I adhiberi potest, quo introducto assumit formam
\[
\mathrm{I}^{**}.\quad \left(\frac{\mathrm{d}l}{\mathrm{d}r}\right) = -\frac{\sin\omega\sin(M-u)}{\Delta'\sin M},
\]
\noindent e cuius comparatione cum formula I\textsuperscript{*} concluditur
\[
-R\sin(L-l)\sin M = r\sin\omega\sin(M-u);
\]
\noindent hinc etiam formulae II\textsuperscript{*} forma paullo adhuc simplicior tribui potest, puta
\[
\mathrm{II}^{**}.\quad \left(\frac{\mathrm{d}l}{\mathrm{d}u}\right) = -\frac{R}{\Delta'}\sin(L-l)\operatorname{cotang}(M-u).
\]

Ut formula VI\textsuperscript{*} adhuc magis contrahatur, angulum auxiliarem novum introducere oportet, quod duplici modo fieri potest, scilicet statuendo vel $\operatorname{tang}P=\dfrac{\operatorname{tang}(M-u)}{\cos\omega\sin i}$, vel $\operatorname{tang}Q=\dfrac{\operatorname{tang}(N-b)}{\cos\omega\sin i}$: quo facto emergit
\[
\begin{aligned}
\mathrm{VI}^{**}.\quad \left(\frac{\mathrm{d}b}{\mathrm{d}u}\right) &= \frac{r\sin(M-u)\cos(N-b-P)}{\Delta\sin P}\\
& = \frac{r\sin(N-b)\cos(M-u-Q)}{\Delta\sin Q}\mathpunct{\cdot}
\end{aligned}
\]
\noindent Ceterum quantitates auxiliares $M$, $N$, $P$, $Q$ non sunt mere fictitiae, facileque, quidnam in sphaera coelesti singulis respondeat, assignare liceret: quin adeo hoc modo aequationum praecedentium plures adhuc elegantius exhiberi possent per arcus angulosve in sphaera, quibus tamen eo minus hic immoramur, quum in calculo numerico ipso formulas supra traditas superfluas reddere non valeant.

\par\Needspace{6\baselineskip}\medskip
\hypertarget{orig-native-102-article077}{}\pdfbookmark[2]{77.}{orig-article-077}
\providecommand{\DailyMotionSign}{\mathord{\text{\itshape 7}}}
\begin{center}\textbf{77.}\end{center}
Iunctis iis, quae in art. praec. evoluta sunt, cum iis quae in artt. 15, 16, 20, 27, 28 pro singulis sectionum conicarum generibus tradidimus, omnia praesto erunt, quae ad calculum variationum differentialium loco geocentrico a variationibus singulorum elementorum inductarum requiruntur. Ad maiorem illustrationem horum praeceptorum exemplum supra in artt. 13, 14, 51, 63, 65 tractatum resumemus. Ac primo quidem ad normam art. praec. $\mathrm{d}l$ et $\mathrm{d}b$ per $\mathrm{d}r$, $\mathrm{d}u$, $\mathrm{d}i$, $\mathrm{d}\AscendingNode$ exprimemus, qui calculus ita se habet:
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[17em][l]{$\log\operatorname{tang}\omega$\hfill .\,.\,.\,.} & $8{,}40113$\\[.4em]
\makebox[17em][l]{$\log\cos i$\hfill .\,.\,.\,.\,.} & $9{,}98853$\\[.4em]
\hline
\makebox[17em][l]{$\log\operatorname{tang}M$\hfill .\,.\,.} & $8{,}41260$\\[.4em]
$M=$ & $1^0\,28'\,52''$\\[.4em]
$M-u=$ & $165\quad17\quad8$\\[.4em]
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[17em][l]{$\log\sin\omega$\hfill .\,.\,.\,.\,.} & $8{,}40099_n$\\[.4em]
\makebox[17em][l]{$\log\operatorname{tang}i$\hfill .\,.\,.\,.} & $9{,}36723$\\[.4em]
\hline
\makebox[17em][l]{$\log\operatorname{tang}N$\hfill .\,.\,.} & $7{,}76822_n$\\[.4em]
$N=$ & $179^0\,39'\,50''$\\[.4em]
$N-b=$ & $186\quad1\quad45$\\[.4em]
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[17em][l]{$\log\operatorname{tang}(M-u)$\hfill .\,.\,.} & $9{,}41932_n$\\[.4em]
\makebox[17em][l]{$\log\cos\omega\sin i$\hfill .\,.\,.\,.\,.} & $9{,}35562_n$\\[.4em]
\hline
\makebox[17em][l]{$\log\operatorname{tang}P$\hfill .\,.\,.\,.\,.\,.\,.\,.} & $0{,}06370$\\[.4em]
$P=$ & $49^0\,11'\,13''$\\[.4em]
$N-b-P=$ & $136\quad50\quad32$\\[.4em]
\end{tabular}
\end{center}
\SourceLeaf{103}
\begin{center}
\begin{tabular}{@{}ll@{}}
\multicolumn{2}{c}{I$^{*}$}\\[.4em]
\makebox[17em][l]{$\log\sin(L-l)$\hfill .\,.\,.} & $9{,}72125$\\[.4em]
\makebox[17em][l]{$\log R$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $9{,}99810$\\[.4em]
\makebox[17em][l]{$\mathrm{C.}\log\Delta'$\hfill .\,.\,.\,.\,.\,.\,.} & $9{,}92027$\\[.4em]
\hline
\makebox[17em][l]{$({}^{*})$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $9{,}63962$\\[.4em]
\makebox[17em][l]{$\mathrm{C.}\log r$\hfill .\,.\,.\,.\,.\,.\,.\,.} & $9{,}67401$\\[.4em]
\hline
\makebox[17em][l]{$\log\left(\frac{\mathrm{d}l}{\mathrm{d}r}\right)$\hfill .\,.\,.\,.\,.\,.\,.} & $9{,}31363$\\[.4em]
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{@{}ll@{}}
\multicolumn{2}{c}{II$^{**}$}\\[.4em]
\makebox[17em][l]{$({}^{*})$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $9{,}63962$\\[.4em]
\makebox[17em][l]{$\log\operatorname{cot}(M-u)$\hfill .} & $0{,}58068_n$\\[.4em]
\hline
\makebox[17em][l]{$\log\left(\frac{\mathrm{d}l}{\mathrm{d}u}\right)$\hfill .\,.\,.\,.\,.\,.} & $0{,}22030$\\[.4em]
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{@{}ll@{}}
\multicolumn{2}{c}{III$^{*}$}\\[.4em]
\makebox[17em][l]{$\log\cos\omega$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $9{,}99986_n$\\[.4em]
\makebox[17em][l]{$\log\operatorname{tang}b$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $9{,}04749_n$\\[.4em]
\hline
\makebox[17em][l]{$\log\left(\frac{\mathrm{d}l}{\mathrm{d}i}\right)$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $9{,}04735_n$\\[.4em]
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{@{}ll@{}}
\multicolumn{2}{c}{IV}\\[.4em]
\makebox[17em][l]{$\log\frac{R}{\Delta'}$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $9{,}91837$\\[.4em]
\makebox[17em][l]{$\log\cos(L-l)$\hfill .\,.} & $9{,}92956$\\[.4em]
\hline
\makebox[17em][l]{$({}^{**})$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $9{,}84793$\\[.4em]
\multicolumn{2}{@{}l@{}}{$=\log\left(\frac{\mathrm{d}l}{\mathrm{d}\AscendingNode}-1\right)$}\\[.4em]
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{@{}ll@{}}
\multicolumn{2}{c}{V$^{*}$}\\[.4em]
\makebox[17em][l]{$({}^{**})$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $9{,}84793$\\[.4em]
\makebox[17em][l]{$\log\sin b\cos b$\hfill .\,.} & $9{,}04212_n$\\[.4em]
\makebox[17em][l]{$\mathrm{C.}\log r$\hfill .\,.\,.\,.\,.\,.\,.} & $9{,}67401$\\[.4em]
\hline
\makebox[17em][l]{$\log\left(\frac{\mathrm{d}b}{\mathrm{d}r}\right)$\hfill .\,.\,.\,.\,.\,.} & $8{,}56406$\\[.4em]
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{@{}ll@{}}
\multicolumn{2}{c}{VI$^{**}$}\\[.4em]
\makebox[17em][l]{$\log\frac{r}{\Delta}$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $0{,}24357$\\[.4em]
\makebox[17em][l]{$\log\sin(M-u)$\hfill .\,.\,.\,.\,.} & $9{,}40484$\\[.4em]
\makebox[17em][l]{$\log\cos(N-b-P)$\hfill .\,.} & $9{,}86301_n$\\[.4em]
\makebox[17em][l]{$\mathrm{C.}\log\sin P$\hfill .\,.\,.\,.\,.\,.\,.\,.} & $0{,}12099$\\[.4em]
\hline
\makebox[17em][l]{$\log\left(\frac{\mathrm{d}b}{\mathrm{d}u}\right)$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $9{,}63241_n$\\[.4em]
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{@{}ll@{}}
\multicolumn{2}{c}{VII$^{*}$}\\[.4em]
\makebox[17em][l]{$\log r\sin u\cos i$\hfill .\,.} & $9{,}75999_n$\\[.4em]
\makebox[17em][l]{$\log\cos(N-b)$\hfill .\,.} & $9{,}99759_n$\\[.4em]
\makebox[17em][l]{$\mathrm{C.}\log\Delta$\hfill .\,.\,.\,.\,.\,.\,.} & $9{,}91759$\\[.4em]
\makebox[17em][l]{$\mathrm{C.}\log\cos N$\hfill .\,.\,.\,.} & $0{,}00001_n$\\[.4em]
\hline
\makebox[17em][l]{$\log\left(\frac{\mathrm{d}b}{\mathrm{d}i}\right)$\hfill .\,.\,.\,.\,.\,.\,.} & $9{,}67518_n$\\[.4em]
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{@{}ll@{}}
\multicolumn{2}{c}{VIII}\\[.4em]
\makebox[17em][l]{$({}^{*})$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $9{,}63962$\\[.4em]
\makebox[17em][l]{$\log\sin b\cos b$\hfill .\,.} & $9{,}04212_n$\\[.4em]
\hline
\makebox[17em][l]{$\log\left(\frac{\mathrm{d}b}{\mathrm{d}\AscendingNode}\right)$\hfill .\,.\,.\,.\,.\,.} & $8{,}68174_n$\\[.4em]
\end{tabular}
\end{center}
\par
Collectis hisce valoribus prodit
\[
\begin{aligned}
\mathrm{d}l={}&+0{,}20589\,\mathrm{d}r+1{,}66073\,\mathrm{d}u-0{,}11152\,\mathrm{d}i+1{,}70458\,\mathrm{d}\AscendingNode\\
\mathrm{d}b={}&+0{,}03665\,\mathrm{d}r-0{,}42895\,\mathrm{d}u-0{,}47335\,\mathrm{d}i-0{,}04806\,\mathrm{d}\AscendingNode.
\end{aligned}
\]
Vix necesse erit quod iam saepius monuimus hic repetere, scilicet, vel variationes $\mathrm{d}l$, $\mathrm{d}b$, $\mathrm{d}u$, $\mathrm{d}i$, $\mathrm{d}\AscendingNode$ in partibus radii exprimendas esse, vel coëfficientes ipsius $\mathrm{d}r$ per $206265''$ multiplicandos, si illae in minutis secundis expressae concipiantur.
\par
Designando iam longitudinem perihelii (quae in exemplo nostro est $52^0\,18'\,9''{,}30$) per $\Pi$ atque anomaliam veram per $v$, erit longitudo in orbita $=u+\AscendingNode=v+\Pi$, adeoque $\mathrm{d}u=\mathrm{d}v+\mathrm{d}\Pi-\mathrm{d}\AscendingNode$, quo valore in formulis praecedentibus substituto, $\mathrm{d}l$ et $\mathrm{d}b$ per $\mathrm{d}r$, $\mathrm{d}v$, $\mathrm{d}\Pi$, $\mathrm{d}\AscendingNode$, $\mathrm{d}i$ expressae habebuntur. \SourceLeaf{104}Nihil itaque iam superest, nisi ut $\mathrm{d}r$ et $\mathrm{d}v$ ad normam artt. 15, 16 per variationes differentiales elementorum ellipticorum exhibeantur\footnote{Characterem $M$ in calculo sequente haud amplius angulum nostrum auxiliarem exprimere, sed (ut in Sect. I) anomaliam mediam, quisque sponte videbit.}.
\par
Erat in exemplo nostro, art. 14, $\log\frac{r}{a}=9{,}90355=\log\left(\frac{\mathrm{d}r}{\mathrm{d}a}\right)$
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[17em][l]{$\log\frac{aa}{rr}$\hfill .\,.\,.\,.\,.\,.} & $0{,}19290$\\[.4em]
\makebox[17em][l]{$\log\cos\varphi$\hfill .\,.\,.\,.} & $9{,}98652$\\[.4em]
\hline
\makebox[17em][l]{$\log\left(\frac{\mathrm{d}v}{\mathrm{d}M}\right)$\hfill .\,.\,.\,.} & $0{,}17942$\\[.4em]
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{@{}ll@{}}
$2-e\cos E=$ & $1{,}80085$\\[.4em]
$ee=$ & $0{,}06018$\\[.4em]
\hline
 & $1{,}74067$\\[.4em]
\makebox[17em][l]{$\log$\hfill .\,.\,.\,.\,.\,.\,.\,.} & $0{,}24072$\\[.4em]
\makebox[17em][l]{$\log\frac{aa}{rr}$\hfill .\,.\,.\,.\,.\,.} & $0{,}19290$\\[.4em]
\makebox[17em][l]{$\log\sin E$\hfill .\,.\,.\,.} & $9{,}76634_n$\\[.4em]
\hline
\makebox[17em][l]{$\log\left(\frac{\mathrm{d}v}{\mathrm{d}\varphi}\right)$\hfill .\,.\,.\,.\,.} & $0{,}19996_n$\\[.4em]
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[17em][l]{$\log a$\hfill .\,.\,.\,.\,.\,.\,.} & $0{,}42244$\\[.4em]
\makebox[17em][l]{$\log\operatorname{tang}\varphi$\hfill .\,.\,.} & $9{,}40320$\\[.4em]
\makebox[17em][l]{$\log\sin v$\hfill .\,.\,.\,.\,.} & $9{,}84931_n$\\[.4em]
\hline
\makebox[17em][l]{$\log\left(\frac{\mathrm{d}r}{\mathrm{d}M}\right)$\hfill .\,.\,.\,.} & $9{,}67495_n$\\[.4em]
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[17em][l]{$\log a$\hfill .\,.\,.\,.\,.\,.\,.} & $0{,}42244$\\[.4em]
\makebox[17em][l]{$\log\cos\varphi$\hfill .\,.\,.\,.} & $9{,}98652$\\[.4em]
\makebox[17em][l]{$\log\cos v$\hfill .\,.\,.\,.} & $9{,}84966$\\[.4em]
\hline
\makebox[17em][l]{$\log\left(\frac{\mathrm{d}r}{\mathrm{d}\varphi}\right)$\hfill .\,.\,.\,.\,.} & $0{,}25862_n$\\[.4em]
\end{tabular}
\end{center}
\noindent Hinc colligitur
\[
\begin{aligned}
\mathrm{d}v&=+1{,}51154\,\mathrm{d}M-1{,}58475\,\mathrm{d}\varphi\\
\mathrm{d}r&=-0{,}47310\,\mathrm{d}M-1{,}81393\,\mathrm{d}\varphi+0{,}80085\,\mathrm{d}a,
\end{aligned}
\]
quibus valoribus in formulis praecedentibus substitutis prodit
\[
\begin{aligned}
\mathrm{d}l={}&+2{,}41287\,\mathrm{d}M-3{,}00531\,\mathrm{d}\varphi+0{,}16488\,\mathrm{d}a\\
 &+1{,}66073\,\mathrm{d}\Pi-0{,}11152\,\mathrm{d}i+0{,}04385\,\mathrm{d}\AscendingNode\\
\mathrm{d}b={}&-0{,}66572\,\mathrm{d}M+0{,}61331\,\mathrm{d}\varphi+0{,}02935\,\mathrm{d}a\\
 &-0{,}42895\,\mathrm{d}\Pi-0{,}47335\,\mathrm{d}i+0{,}38089\,\mathrm{d}\AscendingNode.
\end{aligned}
\]
\par
Si tempus cui locus computatus respondet $n$ diebus ab epocha distare supponitur, longitudoque media pro epocha per $N$, motus diurnus per $\DailyMotionSign$ denotatur, erit $M=N+n\DailyMotionSign-\Pi$, adeoque $\mathrm{d}M=\mathrm{d}N+n\,\mathrm{d}\DailyMotionSign-\mathrm{d}\Pi$. In exemplo nostro tempus loco computato respondens est Octobris dies $17{,}41501$ anni 1804 sub meridiano Parisiensi: quodsi itaque pro epocha assumitur initium anni 1805, est $n=-74{,}58499$; longitudo media pro epocha ista statuta \SourceLeaf{105}fuerat $=41^0\,52'\,21''{,}68$, motusque diurnus $=824''{,}7990$. Substituto iam in formulis modo inventis pro $\mathrm{d}M$ valore suo, mutationes differentiales loci geocentrici per solas mutationes elementorum expressae ita se habent:
\[
\begin{aligned}
\mathrm{d}l={}&+2{,}41287\,\mathrm{d}N-179{,}96\,\mathrm{d}\DailyMotionSign-0{,}75214\,\mathrm{d}\Pi\\
 &-3{,}00531\,\mathrm{d}\varphi+0{,}16488\,\mathrm{d}a-0{,}11152\,\mathrm{d}i+0{,}04385\,\mathrm{d}\AscendingNode\\
\mathrm{d}b={}&-0{,}66572\,\mathrm{d}N+49{,}65\,\mathrm{d}\DailyMotionSign+0{,}23677\,\mathrm{d}\Pi\\
 &+0{,}61331\,\mathrm{d}\varphi+0{,}02935\,\mathrm{d}a-0{,}47335\,\mathrm{d}i+0{,}38089\,\mathrm{d}\AscendingNode.
\end{aligned}
\]
\par
Si corporis coelestis massa vel negligitur vel saltem tamquam cognita spectatur, $\DailyMotionSign$ et $a$ ab invicem dependentes erunt, adeoque vel $\mathrm{d}\DailyMotionSign$ vel $\mathrm{d}a$ e formulis nostris eliminare licebit. Scilicet quum per art. 6 habeatur $\DailyMotionSign a^{\frac{3}{2}}=k\BareRoot{(1+\mu)}$, erit $\frac{\mathrm{d}\DailyMotionSign}{\DailyMotionSign}=-\frac{3}{2}\frac{\mathrm{d}a}{a}$, in qua formula, si $\mathrm{d}\DailyMotionSign$ in partibus radii exprimenda est, etiam $\DailyMotionSign$ perinde exprimere oportebit. Ita in exemplo nostro habetur
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[17em][l]{$\log\DailyMotionSign$\hfill .\,.\,.\,.\,.} & $2{,}91635$\\[.4em]
\makebox[17em][l]{$\log1''$\hfill .\,.\,.\,.} & $4{,}68557$\\[.4em]
\makebox[17em][l]{$\log\frac{3}{2}$\hfill .\,.\,.\,.\,.} & $0{,}17609$\\[.4em]
\makebox[17em][l]{$\mathrm{C.}\log a$\hfill .\,.\,.} & $9{,}57756$\\[.4em]
\hline
\makebox[17em][l]{$\log\frac{\mathrm{d}\DailyMotionSign}{\mathrm{d}a}$\hfill .\,.\,.\,.} & $7{,}35557_n$\\[.4em]
\end{tabular}
\end{center}
\noindent sive $\mathrm{d}\DailyMotionSign=-0{,}0022676\,\mathrm{d}a$, atque $\mathrm{d}a=-440{,}99\,\mathrm{d}\DailyMotionSign$, quo valore in formulis nostris substituto, tandem emergit forma ultima:
\[
\begin{aligned}
\mathrm{d}l={}&+2{,}41287\,\mathrm{d}N-252{,}67\,\mathrm{d}\DailyMotionSign-0{,}75214\,\mathrm{d}\Pi\\
 &-3{,}00531\,\mathrm{d}\varphi-0{,}11152\,\mathrm{d}i+0{,}04385\,\mathrm{d}\AscendingNode\\
\mathrm{d}b={}&-0{,}66572\,\mathrm{d}N+36{,}71\,\mathrm{d}\DailyMotionSign+0{,}23677\,\mathrm{d}\Pi\\
 &+0{,}61331\,\mathrm{d}\varphi-0{,}47335\,\mathrm{d}i+0{,}38089\,\mathrm{d}\AscendingNode.
\end{aligned}
\]
In evolutione harum formularum omnes mutationes $\mathrm{d}l$, $\mathrm{d}b$, $\mathrm{d}N$, $\mathrm{d}\DailyMotionSign$, $\mathrm{d}\Pi$, $\mathrm{d}\varphi$, $\mathrm{d}i$, $\mathrm{d}\AscendingNode$ in partibus radii expressas supposuimus, manifesto autem propter homogeneitatem omnium partium eaedem formulae etiamnum valebunt, si omnes illae mutationes in minutis secundis exprimuntur.
\begin{center}\rule{7em}{.4pt}\end{center}

\clearpage
\SourceLeaf{106}\pdfbookmark[1]{Sectio tertia.}{orig-sectio-tertia}
\begin{center}
{\large SECTIO TERTIA.}\par\medskip
\emph{Relationes inter locos plures in orbita.}\par\bigskip
\hypertarget{orig-native-106-article078}{}\pdfbookmark[2]{78.}{orig-article-078}\textbf{78.}
\end{center}
Comparatio duorum pluriumve locorum corporis coelestis tum in orbita tum in spatio tantam propositionum elegantium copiam subministrat, ut volumen integrum facile complerent. Nostrum vero propositum non eo tendit, ut hoc argumentum fertile exhauriamus, sed eo potissimum, ut amplum apparatum subsidiorum ad solutionem problematis magni de determinatione orbitarum incognitarum ex observationibus inde adstruamus: quamobrem neglectis quae ab instituto nostro nimis aliena essent, eo diligentius omnia quae ullo modo illuc conducere possunt evolvemus. Disquisitionibus ipsis quasdam propositiones trigonometricas praemittimus, ad quas, quum frequentioris usus sint, saepius recurrere oportet.
\par
I. Denotantibus $A$, $B$, $C$ angulos quoscunque, habetur
\[
\begin{aligned}
\sin A\sin(C-B)+\sin B\sin(A-C)+\sin C\sin(B-A)&=0\\
\cos A\sin(C-B)+\cos B\sin(A-C)+\cos C\sin(B-A)&=0.
\end{aligned}
\]
\par
II. Si duae quantitates $p$, $P$ ex aequationibus talibus
\[
\begin{aligned}
p\sin(A-P)&=a\\
p\sin(B-P)&=b
\end{aligned}
\]
determinandae sunt, hoc fiet generaliter adiumento formularum
\SourceLeaf{107}
\[
\begin{aligned}
p\sin(B-A)\sin(H-P)&=b\sin(H-A)-a\sin(H-B)\\
p\sin(B-A)\cos(H-P)&=b\cos(H-A)-a\cos(H-B),
\end{aligned}
\]
in quibus $H$ est angulus arbitrarius. Hinc deducuntur (art. 14, II) angulus $H-P$ atque $p\sin(B-A)$; et hinc $P$ et $p$. Plerumque conditio adiecta esse solet, ut $p$ esse debeat quantitas positiva, unde ambiguitas in determinatione anguli $H-P$ per tangentem suam deciditur; deficiente autem illa conditione, ambiguitatem ad lubitum decidere licebit. Ut calculus commodissimus sit, angulum arbitrarium $H$ vel $=A$ vel $=B$ vel $=\tfrac{1}{2}(A+B)$ statuere conveniet. In casu priori aequationes ad determinandum $P$ et $p$ erunt
\[
\begin{aligned}
p\sin(A-P)&=a\\
p\cos(A-P)&=\frac{b-a\cos(B-A)}{\sin(B-A)}\mathpunct{\cdot}
\end{aligned}
\]
In casu secundo aequationes prorsus analogae erunt; in casu tertio autem
\[
\begin{aligned}
p\sin(\tfrac{1}{2}A+\tfrac{1}{2}B-P)&=\frac{b+a}{2\cos\tfrac{1}{2}(B-A)}\\
p\cos(\tfrac{1}{2}A+\tfrac{1}{2}B-P)&=\frac{b-a}{2\sin\tfrac{1}{2}(B-A)}\mathpunct{\cdot}
\end{aligned}
\]
\par
Quodsi itaque angulus auxiliaris $\zeta$ introducitur, cuius tangens $=\frac{a}{b}$, invenietur $P$ per formulam
\[
\operatorname{tang}(\tfrac{1}{2}A+\tfrac{1}{2}B-P)=\operatorname{tang}(45^0+\zeta)\operatorname{tang}\tfrac{1}{2}(B-A)
\]
ac dein $p$ per aliquam formularum praecedentium, ubi
\[
\begin{aligned}
\tfrac{1}{2}(b+a)&=\sin(45^0+\zeta)\BareRoot{\frac{ab}{\sin2\zeta}}\\
&=\frac{a\sin(45^0+\zeta)}{\sin\zeta\BareRoot{2}}=\frac{b\sin(45^0+\zeta)}{\cos\zeta\BareRoot{2}}\\[.4em]
\tfrac{1}{2}(b-a)&=\cos(45^0+\zeta)\BareRoot{\frac{ab}{\sin2\zeta}}\\
&=\frac{a\cos(45^0+\zeta)}{\sin\zeta\BareRoot{2}}=\frac{b\cos(45^0+\zeta)}{\cos\zeta\BareRoot{2}}\mathpunct{\cdot}
\end{aligned}
\]
\par
III. Si $p$ et $P$ determinandae sunt ex aequationibus
\[
\begin{aligned}
p\cos(A-P)&=a\\
p\cos(B-P)&=b,
\end{aligned}
\]
omnia in II exposita statim applicari possent, si modo illic pro $A$ et $B$ ubique scriberetur $90^0+A$, $90^0+B$: sed ut usus eo commodior sit, formulas evolutas apponere non piget. Formulae generales erunt
\SourceLeaf{108}
\[
\begin{aligned}
p\sin(B-A)\sin(H-P)&=-b\cos(H-A)+a\cos(H-B)\\
p\sin(B-A)\cos(H-P)&=b\sin(H-A)-a\sin(H-B).
\end{aligned}
\]
Transeunt itaque, pro $H=A$, in
\[
\begin{aligned}
p\sin(A-P)&=\frac{a\cos(B-A)-b}{\sin(B-A)}\\
p\cos(A-P)&=a.
\end{aligned}
\]
Pro $H=B$, formam similem obtinent; pro $H=\tfrac{1}{2}(A+B)$ autem fiunt
\[
\begin{aligned}
p\sin(\tfrac{1}{2}A+\tfrac{1}{2}B-P)&=\frac{a-b}{2\sin\tfrac{1}{2}(B-A)}\\
p\cos(\tfrac{1}{2}A+\tfrac{1}{2}B-P)&=\frac{a+b}{2\cos\tfrac{1}{2}(B-A)}\mathpunct{\raisebox{.45ex}{,}}
\end{aligned}
\]
ita ut introducto angulo auxiliari $\zeta$, cuius tangens $=\frac{a}{b}$, fiat
\[
\operatorname{cotang}(\tfrac{1}{2}A+\tfrac{1}{2}B-P)=\operatorname{cotang}(\zeta-45^0)\operatorname{tang}\tfrac{1}{2}(B-A).
\]
\par
Ceterum si $p$ immediate ex $a$ et $b$ sine praevio computo anguli $P$ determinare cupimus, habemus formulam
\[
p\sin(B-A)=\BareRoot{(aa+bb-2ab\cos(B-A))}
\]
tum in problemate praesente tum in II.

\medskip
\hypertarget{orig-native-108-article079}{}\pdfbookmark[2]{79.}{orig-article-079}
\begin{center}\textbf{79.}\end{center}
Ad completam determinationem sectionis conicae in plano suo \emph{tria} requiruntur, situs perihelii, excentricitas et semiparameter. Quae si e quantitatibus datis ab ipsis pendentibus eruenda sunt, tot data adsint oportet, ut tres aequationes ab invicem independentes formare liceat. Quilibet radius vector magnitudine et positione datus unam aequationem suppeditat: quamobrem ad determinationem orbitae tres radii vectores magnitudine et positione dati requiruntur; si vero duo tantum habentur, vel unum elementum ipsum iam datum esse debet, vel saltem alia quaedam quantitas, cui aequationem tertiam superstruere licet. Hinc oritur varietas problematum, quae iam deinceps pertractabimus.
\par
Sint $r$, $r'$ duo radii vectores, qui cum recta in plano orbitae e Sole ad lubitum ducta faciant secundum directionem motus angulos $N$, $N'$; sit porro \SourceLeaf{109}$\Pi$ angulus quem cum eadem recta facit radius vector in perihelio, ita ut radiis vectoribus $r$, $r'$ respondeant anomaliae verae $N-\Pi$, $N'-\Pi$; denique sit $e$ excentricitas, $p$ semiparameter. Tunc habentur aequationes
\[
\begin{aligned}
\frac{p}{r}&=1+e\cos(N-\Pi)\\
\frac{p}{r'}&=1+e\cos(N'-\Pi),
\end{aligned}
\]
e quibus, si insuper una quantitatum $p$, $e$, $\Pi$ data est, duas reliquas determinare licebit.
\par
Supponamus primo, datum esse semiparametrum $p$, patetque determinationem quantitatum $e$ et $\Pi$ ex aequationibus
\[
\begin{aligned}
e\cos(N-\Pi)&=\frac{p}{r}-1\\
e\cos(N'-\Pi)&=\frac{p}{r'}-1
\end{aligned}
\]
fieri posse ad normam lemmatis III in art. praec. Habemus itaque
\[
\begin{aligned}
\operatorname{tang}(N-\Pi)&=\operatorname{cotang}(N'-N)-\frac{r(p-r')}{r'(p-r)\sin(N'-N)}\\[5pt]
\operatorname{tang}(\tfrac12N+\tfrac12N'-\Pi)&=\frac{(r'-r)\operatorname{cotang}\tfrac12(N'-N)}{r'+r-\dfrac{2rr'}{p}}\mathpunct{\cdot}
\end{aligned}
\]

\medskip
\hypertarget{orig-native-109-article080}{}\pdfbookmark[2]{80.}{orig-article-080}
\begin{center}\textbf{80.}\end{center}
Si angulus $\Pi$ datus est, $p$ et $e$ determinabuntur per aequationes
\[
\begin{aligned}
p&=\frac{rr'(\cos(N-\Pi)-\cos(N'-\Pi))}{r\cos(N-\Pi)-r'\cos(N'-\Pi)}\\[4pt]
e&=\frac{r'-r}{r\cos(N-\Pi)-r'\cos(N'-\Pi)}\mathpunct{\cdot}
\end{aligned}
\]
Denominatorem communem in his formulis reducere licet sub formam $a\cos(A-\Pi)$, ita ut $a$ et $A$ a $\Pi$ sint independentes. Designante scilicet $H$ angulum arbitrarium fit
\[
\begin{aligned}
&r\cos(N-\Pi)-r'\cos(N'-\Pi)\\
&\quad=(r\cos(N-H)-r'\cos(N'-H))\cos(H-\Pi)\\
&\qquad-(r\sin(N-H)-r'\sin(N'-H))\sin(H-\Pi),
\end{aligned}
\]
adeoque $=a\cos(A-\Pi)$, si $a$ et $A$ determinantur per aequationes
\SourceLeaf{110}
\[
\begin{aligned}
r\cos(N-H)-r'\cos(N'-H)&=a\cos(A-H)\\
r\sin(N-H)-r'\sin(N'-H)&=a\sin(A-H).
\end{aligned}
\]
Hoc modo fit
\[
\begin{aligned}
p&=\frac{2rr'\sin\tfrac12(N'-N)\sin(\tfrac12N+\tfrac12N'-\Pi)}{a\cos(A-\Pi)}\\[4pt]
e&=\frac{r'-r}{a\cos(A-\Pi)}\mathpunct{\cdot}
\end{aligned}
\]
Hae formulae imprimis sunt commodae, quoties $p$ et $e$ pro pluribus valoribus ipsius $\Pi$ computandae sunt, manentibus $r$, $r'$, $N$, $N'$. — Quum ad calculum quantitatum auxiliarium $a$, $A$ angulum $H$ ad lubitum assumere liceat, e re erit statuere $H=\tfrac12(N+N')$, quo pacto formulae abeunt in has
\[
\begin{aligned}
(r'-r)\cos\tfrac12(N'-N)&=-a\cos(A-\tfrac12N-\tfrac12N')\\
(r'+r)\sin\tfrac12(N'-N)&=-a\sin(A-\tfrac12N-\tfrac12N').
\end{aligned}
\]
Determinato itaque angulo $A$ per aequationem
\[
\operatorname{tang}(A-\tfrac12N-\tfrac12N')=\frac{r'+r}{r'-r}\operatorname{tang}\tfrac12(N'-N),
\]
statim habetur
\[
e=-\frac{\cos(A-\tfrac12N-\tfrac12N')}{\cos\tfrac12(N'-N)\cos(A-\Pi)}\mathpunct{\cdot}
\]
Calculum logarithmi quantitatis $\dfrac{r'+r}{r'-r}$ per artificium saepius iam explicatum contrahere licebit.

\par\Needspace{6\baselineskip}\medskip
\hypertarget{orig-native-110-article081}{}\pdfbookmark[2]{81.}{orig-article-081}
\begin{center}\textbf{81.}\end{center}
Si excentricitas $e$ data est, angulus $\Pi$ per aequationem
\[
\cos(A-\Pi)=-\frac{\cos(A-\tfrac12N-\tfrac12N')}{e\cos\tfrac12(N'-N)}
\]
invenietur, postquam angulus auxiliaris $A$ per aequationem
\[
\operatorname{tang}(A-\tfrac12N-\tfrac12N')=\frac{r'+r}{r'-r}\operatorname{tang}\tfrac12(N'-N)
\]
determinatus est. Ambiguitas in determinatione anguli $A-\Pi$ per ipsius cosinum remanens in natura problematis fundata est, ita ut problemati duabus solutionibus diversis satisfieri possit, e quibus quam adoptare quamve reiicere oporteat aliunde decidendum erit, ad quem finem valor saltem approximatus \SourceLeaf{111}ipsius $\Pi$ iam cognitus esse debet. — Postquam $\Pi$ inventus est, $p$ vel per formulas
\[
p=r(1+e\cos(N-\Pi))=r'(1+e\cos(N'-\Pi))
\]
vel per hanc computabitur
\[
p=\frac{2rr'e\sin\tfrac12(N'-N)\sin(\tfrac12N+\tfrac12N'-\Pi)}{r'-r}\mathpunct{\cdot}
\]

\par\Needspace{6\baselineskip}\medskip
\hypertarget{orig-native-111-article082}{}\pdfbookmark[2]{82.}{orig-article-082}
\begin{center}\textbf{82.}\end{center}
Supponamus denique, tres radios vectores $r$, $r'$, $r''$ datos esse, qui cum recta ad lubitum e Sole in plano orbitae ducta faciant angulos $N$, $N'$, $N''$. Habebuntur itaque, retentis signis reliquis, aequationes:
\[
\begin{aligned}
&\frac{p}{r}=1+e\cos(N-\Pi)\\[4pt]
\mathrm{I.}\qquad&\frac{p}{r'}=1+e\cos(N'-\Pi)\\[4pt]
&\frac{p}{r''}=1+e\cos(N''-\Pi),
\end{aligned}
\]
e quibus $p$, $\Pi$, $e$ pluribus modis diversis elici possunt. Si quantitatem $p$ ante reliquas computare placet, multiplicentur tres aequationes I resp. per $\sin(N''-N')$, $-\sin(N''-N)$, $\sin(N'-N)$, fietque additis productis per lemma I art. 78
\[
p=\frac{\sin(N''-N')-\sin(N''-N)+\sin(N'-N)}{\dfrac1r\sin(N''-N')-\dfrac1{r'}\sin(N''-N)+\dfrac1{r''}\sin(N'-N)}\mathpunct{\cdot}
\]
Haec expressio propius considerari meretur. Numerator manifesto fit
\[
\begin{aligned}
&=2\sin\tfrac12(N''-N')\cos\tfrac12(N''-N')\\
&\qquad-2\sin\tfrac12(N''-N')\cos(\tfrac12N''+\tfrac12N'-N)\\
&=4\sin\tfrac12(N''-N')\sin\tfrac12(N''-N)\sin\tfrac12(N'-N).
\end{aligned}
\]
Statuendo porro
\[
\begin{aligned}
r'r''\sin(N''-N')&=n\\
rr''\sin(N''-N)&=n'\\
rr'\sin(N'-N)&=n'',
\end{aligned}
\]
patet $\tfrac12n$, $\tfrac12n'$, $\tfrac12n''$ esse areas triangulorum inter radium vectorem secundum et tertium, inter primum et tertium, inter primum et secundum. Hinc facile perspicietur, in formula nova
\SourceLeaf{112}
\[
p=\frac{4\sin\tfrac12(N''-N')\sin\tfrac12(N''-N)\sin\tfrac12(N'-N)\mathbin{.}rr'r''}{n-n'+n''}
\]
denominatorem esse duplum areae trianguli inter trium radiorum vectorum extremitates i. e. inter tria corporis coelestis loca in spatio contenti. Quoties haec loca parum ab invicem remota sunt, area ista semper erit quantitas perparva et quidem ordinis tertii, siquidem $N'-N$, $N''-N'$ ut quantitates parvae ordinis primi spectantur. Hinc simul concluditur, si quantitatum $r$, $r'$, $r''$, $N$, $N'$, $N''$ una vel plures erroribus utut levibus affectae sint, in determinatione ipsius $p$ errorem permagnum illinc nasci posse; quamobrem haecce ratio orbitae dimensiones eruendi magnam praecisionem nunquam admittet, nisi tria loca heliocentrica intervallis considerabilibus ab invicem distent.

Ceterum simulac semiparameter $p$ inventus est, $e$ et $\Pi$ determinabuntur e combinatione duarum quarumcunque aequationum I per methodum art. 79.

\par\Needspace{6\baselineskip}\medskip
\hypertarget{orig-native-112-article083}{}\pdfbookmark[2]{83.}{orig-article-083}
\begin{center}\textbf{83.}\end{center}
Si solutionem eiusdem problematis a computo anguli $\Pi$ inchoare malumus, methodo sequente utemur. Subtrahimus ab aequationum I secunda tertiam, a prima tertiam, a prima secundam, quo pacto tres novas sequentes obtinemus:
\[
\begin{aligned}
&\frac{\dfrac1{r'}-\dfrac1{r''}}{2\sin\tfrac12(N''-N')}=\frac{e}{p}\sin(\tfrac12N'+\mathpunct{\cdot}\tfrac12N''-\Pi)\\[6pt]
\mathrm{II.}\qquad&\frac{\dfrac1r-\dfrac1{r''}}{2\sin\tfrac12(N''-N)}=\frac{e}{p}\sin(\tfrac12N+\tfrac12N''-\Pi)\\[6pt]
&\frac{\dfrac1r-\dfrac1{r'}}{2\sin\tfrac12(N'-N)}=\frac{e}{p}\sin(\tfrac12N+\tfrac12N'-\Pi).
\end{aligned}
\]
Duae quaecunque ex his aequationibus secundum lemma II art. 78 dabunt $\Pi$ et $\dfrac{e}{p}$, unde per quamlibet aequationum I habebuntur etiam $e$ et $p$. Quodsi solutionem tertiam in art. 78, II traditam adoptamus, combinatio aequationis primae cum tertia algorithmum sequentem producit. Determinetur angulus auxiliaris $\zeta$ per aequationem
\[
\operatorname{tang}\zeta=\frac{\dfrac{r'}r-1}{1-\dfrac{r'}{r''}}\cdot\frac{\sin\tfrac12(N''-N')}{\sin\tfrac12(N'-N)}\mathpunct{\raisebox{.45ex}{,}}
\]
\SourceLeaf{113}eritque
\[
\operatorname{tang}(\tfrac14N+\tfrac12N'+\tfrac14N''-\Pi)=\operatorname{tang}(45^0+\zeta)\operatorname{tang}\tfrac14(N''-N).
\]
Permutando locum secundum cum primo vel tertio, duae aliae solutiones huic prorsus analogae prodibunt. Quum hac methodo adhibita formulae pro $\dfrac{e}{p}$ minus expeditae evadant, $e$ et $p$ per methodum art. 80 e duabus aequationum I eruere praestabit. Ceterum ambiguitas in determinatione ipsius $\Pi$ per tangentem anguli $\tfrac14N+\tfrac12N'+\tfrac14N''-\Pi$ ita decidi debebit, ut $e$ fiat quantitas positiva: scilicet manifestum est, pro $e$ valores oppositos prodituros esse, si pro $\Pi$ valores $180^0$ diversi accipiantur. Signum ipsius $p$ autem ab hac ambiguitate non pendet, valorque ipsius $p$ negativus evadere nequit, nisi tria puncta data in parte hyperbolae a Sole aversa iaceant, ad quem casum legibus naturae contrarium hic non respicimus.

Quae ex applicatione methodi primae in art. 78, II post substitutiones operosiores orirentur, in casu praesente commodius sequenti modo obtineri possunt. Multiplicetur aequationum II prima per $\cos\tfrac12(N''-N')$, tertia per $\cos\tfrac12(N'-N)$, subtrahaturque productum posterius a priori. Tunc lemmate I art. 78 rite applicato\footnote{Statuendo scilicet in formula secunda $A=\tfrac12(N''-N')$, $B=\tfrac12N+\tfrac12N''-\Pi$, $C=\tfrac12(N-N'')$.} prodibit aequatio
\[
\begin{aligned}
&\tfrac12\left(\dfrac1{r'}-\dfrac1{r''}\right)\operatorname{cotang}\tfrac12(N''-N')-\tfrac12\left(\dfrac1r-\dfrac1{r'}\right)\operatorname{cotang}\tfrac12(N'-N)\\[4pt]
&\qquad=\frac{e}{p}\sin\tfrac12(N''-N)\cos(\tfrac12N+\tfrac12N''-\Pi).
\end{aligned}
\]
Quam combinando cum aequationum II secunda invenientur $\Pi$ et $\dfrac{e}{p}$, et quidem $\Pi$ per formulam
\[
\begin{aligned}
&\operatorname{tang}(\tfrac12N+\tfrac12N''-\Pi)\\[4pt]
&\qquad=\frac{\dfrac{r'}r-\dfrac{r'}{r''}}{\left(1-\dfrac{r'}{r''}\right)\operatorname{cotang}\tfrac12(N''-N')-\left(\dfrac{r'}r-1\right)\operatorname{cotang}\tfrac12(N'-N)}\mathpunct{\cdot}
\end{aligned}
\]
Etiam hinc duae aliae formulae prorsus analogae derivantur, permutando locum secundum cum primo vel tertio.

\par\Needspace{6\baselineskip}\medskip
\hypertarget{orig-native-113-article084}{}\pdfbookmark[2]{84.}{orig-article-084}
\begin{center}\textbf{84.}\end{center}
Quum per duos radios vectores magnitudine et positione datos atque elementum orbitae unum orbitam integram determinare liceat, per illa data etiam \SourceLeaf{114}\emph{tempus,} intra quod corpus coeleste ab uno radio vectore ad alterum movetur, determinabile erit, siquidem corporis massam vel negligimus vel saltem tamquam cognitam spectamus: nos suppositioni priori inhaerebimus, ad quam posterior facile reducitur. Hinc vice versa patet, duos radios vectores magnitudine et positione datos una cum tempore, intra quod corpus coeleste spatium intermedium describit, orbitam integram determinare. Hoc vero problema, ad gravissima in theoria motus corporum coelestium referendum, haud ita facile solvitur, quum expressio temporis per elementa transscendens sit, insuperque satis complicata. Eo magis dignum est, quod omni cura tractetur: quamobrem lectoribus haud ingratum fore speramus, quod praeter solutionem post tradendam, quae nihil amplius desiderandum relinquere videtur, eam quoque oblivioni eripiendam esse censuimus, qua olim antequam ista se obtulisset frequenter usi sumus. Problemata difficiliora semper iuvat pluribus viis aggredi, nec bonam spernere etiamsi meliorem praeferas. Ab expositione huius methodi anterioris initium facimus.

\par\Needspace{6\baselineskip}\medskip
\hypertarget{orig-native-114-article085}{}\pdfbookmark[2]{85.}{orig-article-085}
\begin{center}\textbf{85.}\end{center}
Retinebimus characteres $r$, $r'$, $N$, $N'$, $p$, $e$, $\Pi$ in eadem significatione, in qua supra accepti sunt; differentiam $N'-N$ denotabimus per $\Delta$, tempusque intra quod corpus coeleste a loco priori ad posteriorem movetur per $t$. Iam patet, si valor approximatus alicuius quantitatum $p$, $e$, $\Pi$ sit notus, etiam duas reliquas inde determinari posse, ac dein per methodos in Sectione prima explicatas tempus motui a loco primo ad secundum respondens. Quod si tempori proposito $t$ aequale evadit, valor suppositus ipsius $p$, $e$ vel $\Pi$ est ipse verus, orbitaque ipsa iam inventa; sin minus, calculus cum valore alio a primo parum diverso repetitus docebit, quanta variatio in valore temporis variationi exiguae in valore ipsius $p$, $e$, $\Pi$ respondeat, unde per simplicem interpolationem valor correctus eruetur. Cum quo si calculus denuo repetitur, tempus emergens vel ex asse cum proposito quadrabit, vel saltem perparum ab eo differet, ita ut certe novis correctionibus adhibitis consensum tam exactum attingere liceat, quantum tabulae logarithmicae et trigonometricae permittunt.

Problema itaque eo reductum est, ut pro eo casu, ubi orbita adhuc penitus incognita est, valorem saltem approximatum alicuius quantitatum $p$, $e$, $\Pi$ \SourceLeaf{115}determinare doceamus. Methodum iam trademus, per quam valor ipsius $p$ tanta praecisione eruitur, ut pro parvis quidem valoribus ipsius $\Delta$ nulla amplius correctione indigeat, adeoque tota orbita per primum calculum omni iam praecisione determinetur, quam tabulae vulgares permittunt. Vix unquam autem aliter nisi pro valoribus mediocribus ipsius $\Delta$ ad hanc methodum recurrere oportebit, quum determinationem orbitae omnino adhuc incognitae, propter problematis complicationem nimis intricatam, vix aliter suscipere liceat, nisi per observationes non nimis ab invicem distantes, aut potius tales, quibus motus heliocentricus non nimius respondet.

\par\Needspace{6\baselineskip}\medskip
\hypertarget{orig-native-115-article086}{}\pdfbookmark[2]{86.}{orig-article-086}
\begin{center}\textbf{86.}\end{center}
Designando radium vectorem indefinitum seu variabilem anomaliae verae $v-\Pi$ respondentem per $\rho$, erit area sectoris a corpore coelesti intra tempus $t$ descripti $=\tfrac12\int\rho\rho\,\mathrm{d}v$, hoc integrali a $v=N$ usque ad $v=N'$ extenso, adeoque, accipiendo $k$ in significatione art. 6, $kt\BareRoot{p}=\int\rho\rho\,\mathrm{d}v$. Iam constat, per formulas a \textsc{Cotesio} evolutas, si $\varphi x$ exprimat functionem quamcunque ipsius $x$, valorem continuo magis approximatum integralis $\int\varphi x\mathbin{.}\mathrm{d}x$ ab $x=u$ usque ad $x=u+\Delta$ extensi exhiberi per formulas
\[
\begin{aligned}
&\tfrac12\Delta\{\varphi u+\varphi(u+\Delta)\}\\[4pt]
&\tfrac16\Delta\{\varphi u+4\varphi(u+\tfrac12\Delta)+\varphi(u+\Delta)\}\\[4pt]
&\tfrac18\Delta\{\varphi u+3\varphi(u+\tfrac13\Delta)+3\varphi(u+\tfrac23\Delta)+\varphi(u+\Delta)\}
\end{aligned}
\]
\centerline{etc.:}
\noindent ad institutum nostrum apud duas formulas primas subsistere sufficiet.

Per formulam itaque primam in problemate nostro habemus $\int\rho\rho\,\mathrm{d}v=\tfrac12\Delta(rr+r'r')=\dfrac{\Delta rr'}{\cos2\omega}$, si statuitur $\dfrac{r'}r=\operatorname{tang}(45^0+\omega)$. Quamobrem valor approximatus primus ipsius $\BareRoot{p}$ erit $=\dfrac{\Delta rr'}{kt\cos2\omega}$, quem statuemus $=3a$.

Per formulam secundam habemus exactius $\int\rho\rho\,\mathrm{d}v=\tfrac16\Delta(rr+r'r'+4RR)$, designante $R$ radium vectorem anomaliae intermediae $\tfrac12N+\tfrac12N'-\Pi$ respondentem. Iam exprimendo $p$ per $r$, $R$, $r'$, $N$, $N+\tfrac12\Delta$, $N+\Delta$ ad normam formulae in art. 82 traditae, invenimus
\[
p=\frac{4\sin\tfrac14\Delta^2\sin\tfrac12\Delta}{\left(\dfrac1r+\dfrac1{r'}\right)\sin\tfrac12\Delta-\dfrac1R\sin\Delta}\mathpunct{\raisebox{.45ex}{,}}
\]
\SourceLeaf{116}atque hinc
\[
\begin{aligned}
\frac{\cos\tfrac12\Delta}{R}&=\tfrac12\left(\frac1r+\frac1{r'}\right)-\frac{2\sin\tfrac14\Delta^2}{p}\\[4pt]
&=\frac{\cos\omega}{\BareRoot{(rr'\cos2\omega)}}-\frac{2\sin\tfrac14\Delta^2}{p}\mathpunct{\cdot}
\end{aligned}
\]
Statuendo itaque
\[
\frac{2\sin\tfrac14\Delta^2\BareRoot{(rr'\cos2\omega)}}{\cos\omega}=\delta,
\]
fit
\[
R=\frac{\cos\tfrac12\Delta\mathbin{.}\BareRoot{(rr'\cos2\omega)}}{\cos\omega\mathbin{.}\left(1-\dfrac{\delta}{p}\right)}\mathpunct{\raisebox{.45ex}{,}}
\]
unde valor approximatus secundus ipsius $\BareRoot{p}$ elicitur
\[
\BareRoot{p}=a+\frac{2a\cos\tfrac12\Delta^2\cos2\omega^2}{\cos\omega^2\left(1-\dfrac{\delta}{p}\right)^2}=a+\frac{\varepsilon}{\left(1-\dfrac{\delta}{p}\right)^2}\mathpunct{\raisebox{.45ex}{,}}
\]
si statuitur $2a\left(\dfrac{\cos\tfrac12\Delta\cos2\omega}{\cos\omega}\right)^2=\varepsilon$. Scribendo itaque $\pi$ pro $\BareRoot{p}$, determinabitur $\pi$ per aequationem $(\pi-a)\left(1-\dfrac{\delta}{\pi\pi}\right)^2=\varepsilon$, quae rite evoluta ad quintum gradum ascenderet. Statuamus $\pi=q+\mu$, ita ut sit $q$ valor approximatus ipsius $\pi$, atque $\mu$ quantitas perexigua, cuius quadrata altioresque potestates negligere liceat:

Qua substitutione prodit
\[
\begin{aligned}
&(q-a)\left(1-\frac{\delta}{qq}\right)^2\\[4pt]
&\quad+\mu\left\{\left(1-\frac{\delta}{qq}\right)^2+\frac{4\delta(q-a)}{q^3}\left(1-\frac{\delta}{qq}\right)\right\}=\varepsilon,
\end{aligned}
\]
sive
\[
\mu=\frac{\varepsilon q^5-(qq-aq)(qq-\delta)^2}{(qq-\delta)(q^3+3\delta q-4a\delta)}\mathpunct{\raisebox{.45ex}{,}}
\]
adeoque
\[
\pi=\frac{\varepsilon q^5+(qq-\delta)(aqq+4\delta q-5a\delta)q}{(qq-\delta)(q^3+3\delta q-4a\delta)}\mathpunct{\cdot}
\]
Iam in problemate nostro habemus valorem approximatum ipsius $\pi$, puta $=3a$, quo in formula praecedente pro $q$ substituto, prodit valor correctus
\[
\pi=\frac{243a^4\varepsilon+3a(9aa-\delta)(9aa+7\delta)}{(9aa-\delta)(27aa+5\delta)}\mathpunct{\cdot}
\]
Statuendo itaque $\dfrac{\delta}{27aa}=\beta$, $\dfrac{\varepsilon}{(1-3\beta)a}=\gamma$, formula induit formam hancce $\pi=\dfrac{a(1+\gamma+21\beta)}{1+5\beta}$, omnesque operationes ad problematis solutionem necessariae in his quinque formulis continentur:
\[
\begin{aligned}
\mathrm{I.}\qquad&\frac{r'}{r}=\operatorname{tang}(45^0+\omega)\\[6pt]
\mathrm{II.}\qquad&\frac{\Delta rr'}{3kt\cos2\omega}=a
\end{aligned}
\]
\SourceLeaf{117}
\[
\begin{aligned}
\mathrm{III.}\qquad&\frac{2\sin\tfrac14\Delta^2\BareRoot{(rr'\cos2\omega)}}{27aa\cos\omega}=\beta\\[6pt]
\mathrm{IV.}\qquad&\frac{2\cos\tfrac12\Delta^2\cos2\omega^2}{(1-3\beta)\cos\omega^2}=\gamma\\[6pt]
\mathrm{V.}\qquad&\frac{a(1+\gamma+21\beta)}{1+5\beta}=\BareRoot{p}.
\end{aligned}
\]

Si quid a praecisione harum formularum remittere placet, expressiones adhuc simpliciores evolvere licebit. Scilicet faciendo $\cos\omega$ et $\cos2\omega=1$ et evolvendo valorem ipsius $\BareRoot{p}$ in seriem secundum potestates ipsius $\Delta$ progredientem, prodit neglectis biquadratis altioribusque potestatibus
\[
\BareRoot{p}=a\left(3-\tfrac12\Delta\Delta+\frac{\Delta\Delta\BareRoot{rr'}}{18aa}\right),
\]
ubi $\Delta$ in partibus radii exprimendus est. Quare faciendo $\dfrac{\Delta rr'}{kt}=\BareRoot{p'}$, habetur
\[
\mathrm{VI.}\qquad p=p'\left(1-\tfrac13\Delta\Delta+\frac{\Delta\Delta\BareRoot{rr'}}{3p'}\right).
\]
Simili modo explicando $\BareRoot{p}$ in seriem secundum potestates ipsius $\sin\Delta$ progredientem emergit, posito $\dfrac{rr'\sin\Delta}{kt}=\BareRoot{p''}$,
\[
\mathrm{VII.}\qquad\BareRoot{p}=\left(1+\frac{\sin\Delta^2\BareRoot{rr'}}{6p''}\right)\BareRoot{p''}
\]
sive
\[
\mathrm{VIII.}\qquad p=p''+\tfrac13\sin\Delta^2\BareRoot{rr'}.
\]
Formulae VII et VIII conveniunt cum iis, quas ill. \textsc{Euler} tradidit in \textit{Theoria motus planetarum et cometarum} [p. 56], formula VI autem cum ea, quae in usum vocata est in \textit{Recherches et calculs sur la vraie orbite elliptique de la comète de 1769}, p. 80.

\par\Needspace{6\baselineskip}\medskip
\hypertarget{orig-native-117-article087}{}\pdfbookmark[2]{87.}{orig-article-087}
\begin{center}\textbf{87.}\end{center}
Exempla sequentia usum praeceptorum praecedentium illustrabunt, simulque inde gradus praecisionis aestimari poterit.

I. Sit $\log r=0{,}330\,7640$, $\log r'=0{,}322\,2239$, $\Delta=7^0\,34'\,53''{,}73=27293''{,}73$, $t=21{,}93391$ dies. Hinc invenitur $\omega=-33'\,47''{,}90$, unde calculus ulterior ita se habet:
\SourceLeaf{118}
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[17em][l]{$\log\Delta$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $4{,}436\,0629$\\[.3em]
\makebox[17em][l]{$\log rr'$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $0{,}652\,9879$\\[.3em]
\makebox[17em][l]{$\mathrm{C.}\log3k$\hfill .\,.\,.\,.\,.\,.\,.\,.} & $5{,}972\,8722$\\[.3em]
\makebox[17em][l]{$\mathrm{C.}\log t$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.} & $8{,}658\,8840$\\[.3em]
\makebox[17em][l]{$\mathrm{C.}\log\cos2\omega$\hfill .\,.\,.\,.} & $0{,}000\,0840$\\[.3em]
\hline
\makebox[17em][l]{$\log a$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $9{,}720\,8910$\\[.3em]
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[17em][l]{$\tfrac12\log rr'\cos2\omega$\hfill .\,.\,.} & $0{,}326\,4519$\\[.3em]
\makebox[17em][l]{$2\log\sin\tfrac14\Delta$\hfill .\,.\,.\,.\,.} & $7{,}038\,9972$\\[.3em]
\makebox[17em][l]{$\log\tfrac{2}{27}$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $8{,}869\,6662$\\[.3em]
\makebox[17em][l]{$\mathrm{C.}\log aa$\hfill .\,.\,.\,.\,.\,.\,.} & $0{,}558\,2180$\\[.3em]
\makebox[17em][l]{$\mathrm{C.}\log\cos\omega$\hfill .\,.\,.\,.\,.\,.} & $0{,}000\,0210$\\[.3em]
\hline
\makebox[17em][l]{$\log\beta$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $6{,}793\,3543$\\[.3em]
$\beta=$ & $0{,}000\,6213\,757$\\[.3em]
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[17em][l]{$\log2$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $0{,}301\,0300$\\[.3em]
\makebox[17em][l]{$2\log\cos\tfrac12\Delta$\hfill .\,.\,.\,.\,.} & $9{,}998\,0976$\\[.3em]
\makebox[17em][l]{$2\log\cos2\omega$\hfill .\,,\,.\,.\,.} & $9{,}999\,8320$\\[.3em]
\makebox[17em][l]{$\mathrm{C.}\log(1-3\beta)$\hfill .\,.\,.\,.} & $0{,}000\,8103$\\[.3em]
\makebox[17em][l]{$2\mathrm{C.}\log\cos\omega$\hfill .\,.\,.\,.} & $0{,}000\,0420$\\[.3em]
\hline
\makebox[17em][l]{$\log\gamma$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $0{,}299\,8119$\\[.3em]
$\gamma=$ & $1{,}994\,3982$\\[.3em]
$21\beta=$ & $0{,}013\,0489$\\[.3em]
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{@{}ll@{}}
$1+\gamma+21\beta=$ & $3{,}007\,4471$\\[.3em]
\hline
\makebox[17em][l]{$\log$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $0{,}478\,1980$\\[.3em]
\makebox[17em][l]{$\log a$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $9{,}720\,8910$\\[.3em]
\makebox[17em][l]{$\mathrm{C.}\log(1+5\beta)$\hfill .\,.\,.\,.} & $9{,}998\,6528$\\[.3em]
\hline
\makebox[17em][l]{$\log\BareRoot{p}$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.} & $0{,}197\,7418$\\[.3em]
\makebox[17em][l]{$\log p$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $0{,}395\,4836$\\[.3em]
\end{tabular}
\end{center}
\noindent Hic valor ipsius $\log p$ vix una unitate in figura septima a vero differt: formula VI in hoc exemplo dat $\log p=0{,}395\,4822$; formula VII producit $0{,}395\,4780$; denique formula VIII dat $0{,}395\,4754$.

II. Sit $\log r=0{,}428\,2792$, $\log r'=0{,}406\,2033$, $\Delta=62^0\,55'\,16''{,}64$, $t=259{,}88477$ dies. Hinc eruitur $\omega=-1^0\,27'\,20''{,}14$, $\log a=9{,}748\,2348$, $\beta=0{,}045\,3511\,4$, $\gamma=1{,}681\,121$, $\log\BareRoot{p}=0{,}219\,8013$, $\log p=0{,}439\,6026$, qui valor $211$ unitatibus in figura septima iusto minor est. Valor enim verus in hoc exemplo est $0{,}439\,6237$; per formulam VI invenitur $0{,}436\,8730$; per formulam VII prodit $0{,}415\,9824$; denique per formulam VIII eruitur $0{,}405\,1103$: duo postremi valores hic a vero tantum discrepant, ut ne approximationis quidem vice fungi possint.

\par\Needspace{6\baselineskip}\medskip
\hypertarget{orig-native-118-article088}{}\pdfbookmark[2]{88.}{orig-article-088}
\begin{center}\textbf{88.}\end{center}
Methodi \textit{secundae} expositio permultis relationibus novis atque elegantibus enucleandis occasionem dabit: quae quum in diversis sectionum conicarum generibus formas diversas induant, singula seorsim tractare oportebit: ab ELLIPSI initium faciemus.

\SourceLeaf{119}Respondeant duobus locis anomaliae verae $v$, $v'$ (e quibus $v$ sit tempore anterior), anomaliae excentricae $E$, $E'$, radiique vectores $r$, $r'$; porro sit $p$ semiparameter, $e=\sin\varphi$ excentricitas, $a$ semiaxis maior, $t$ tempus intra quod motus a loco primo ad secundum absolvitur; denique statuamus $v'-v=2f$, $v'+v=2F$, $E'-E=2g$, $E'+E=2G$, $a\cos\varphi=\dfrac{p}{\cos\varphi}=b$. Quibus ita factis e combinatione formularum V, VI art. 8 facile deducuntur aequationes sequentes:
\[
\begin{aligned}
\mathrm{1)}\qquad&b\sin g=\sin f\mathbin{.}\BareRoot{rr'}\\[4pt]
\mathrm{2)}\qquad&b\sin G=\sin F\mathbin{.}\BareRoot{rr'}
\end{aligned}
\]
\[
\begin{aligned}
p\cos g={}&\{\cos\tfrac12v\cos\tfrac12v'\mathbin{.}(1+e)\\[3pt]
&\quad+\sin\tfrac12v\sin\tfrac12v'\mathbin{.}(1-e)\}\BareRoot{rr'}
\end{aligned}
\]
sive
\[
\mathrm{3)}\qquad p\cos g=(\cos f+e\cos F)\BareRoot{rr'}
\]
et perinde
\[
\mathrm{4)}\qquad p\cos G=(\cos F+e\cos f)\BareRoot{rr'}.
\]
E combinatione aequationum 3, 4 porro oritur
\[
\begin{aligned}
\mathrm{5)}\qquad&\cos f\mathbin{.}\BareRoot{rr'}=(\cos g-e\cos G)a\\[4pt]
\mathrm{6)}\qquad&\cos F\mathbin{.}\BareRoot{rr'}=(\cos G-e\cos g)a.
\end{aligned}
\]
E formula III art. 8 nanciscimur
\[
\begin{aligned}
\mathrm{7)}\qquad r'-r&=2ae\sin g\sin G\\[4pt]
r'+r&=2a-2ae\cos g\cos G\\[4pt]
&=2a\sin g^2+2\cos f\cos g\mathbin{.}\BareRoot{rr'},
\end{aligned}
\]
unde
\[
\mathrm{8)}\qquad a=\frac{r+r'-2\cos f\cos g\mathbin{.}\BareRoot{rr'}}{2\sin g^2}\mathpunct{\cdot}
\]
Statuamus
\[
\mathrm{9)}\qquad\frac{\BareRoot{\dfrac{r'}r}+\BareRoot{\dfrac{r}{r'}}}{2\cos f}=1+2l,
\]
eritque
\[
\mathrm{10)}\qquad a=\frac{2(l+\sin\tfrac12g^2)\cos f\mathbin{.}\BareRoot{rr'}}{\sin g^2}
\]
nec non $\BareRoot{a}=\pm\dfrac{\BareRoot{(2(l+\sin\tfrac12g^2)\cos f\mathbin{.}\BareRoot{rr'})}}{\sin g}\mathpunct{\raisebox{.45ex}{,}}$ ubi signum superius accipere oportet vel inferius, prout $\sin g$ positivus est vel negativus. — Formula XII art. 8 \SourceLeaf{120}nobis suppeditat aequationem
\[
\begin{aligned}
\frac{kt}{a^{3/2}}&=E'-e\sin E'-E+e\sin E\\[4pt]
&=2g-2e\sin g\cos G\\[4pt]
&=2g-\sin2g+2\cos f\sin g\frac{\BareRoot{rr'}}a\mathpunct{\cdot}
\end{aligned}
\]
Quodsi iam in hac aequatione pro $a$ substituitur ipsius valor ex 10, ac brevitatis gratia ponitur
\[
\mathrm{11)}\qquad\frac{kt}{2^{3/2}\cos f^{3/2}(rr')^{3/4}}=m,
\]
prodit omnibus rite reductis
\[
\mathrm{12)}\qquad\pm m=(l+\sin\tfrac12g^2)^{1/2}+(l+\sin\tfrac12g^2)^{3/2}\left(\frac{2g-\sin2g}{\sin g^3}\right),
\]
ubi ipsi $m$ signum superius vel inferius praefigendum est, prout $\sin g$ positivus est vel negativus.

Quoties motus heliocentricus est inter $180^0$ et $360^0$, sive generalius quoties $\cos f$ est negativus, quantitas $m$ per formulam 11 determinata evaderet imaginaria, atque $l$ negativa, ad quod evitandum pro aequationibus 9, 11 in hoc casu hasce adoptabimus:
\[
\begin{aligned}
\mathrm{9^*)}\qquad&\frac{\BareRoot{\dfrac{r'}r}+\BareRoot{\dfrac{r}{r'}}}{2\cos f}=1-2L\\[8pt]
\mathrm{11^*)}\qquad&\frac{kt}{2^{3/2}(-\cos f)^{3/2}(rr')^{3/4}}=M,
\end{aligned}
\]
unde pro 10 et 12 hasce obtinebimus
\[
\begin{aligned}
\mathrm{10^*)}\qquad a&=\frac{-2(L-\sin\tfrac12g^2)\cos f\mathbin{.}\BareRoot{rr'}}{\sin g^2}\\[8pt]
\mathrm{12^*)}\qquad\pm M&=-(L-\sin\tfrac12g^2)^{1/2}+(L-\sin\tfrac12g^2)^{3/2}\left(\frac{2g-\sin2g}{\sin g^3}\right),
\end{aligned}
\]
ubi signum ambiguum eodem modo determinandum est ut ante.

\par\Needspace{6\baselineskip}\medskip
\hypertarget{orig-native-120-article089}{}\pdfbookmark[2]{89.}{orig-article-089}
\begin{center}\textbf{89.}\end{center}
Duplex iam negotium nobis incumbit, primum, ut ex aequatione transcendente 12, quoniam solutionem directam non admittit, incognitam $g$ quam commodissime eruamus; secundum, ut ex angulo $g$ invento elementa ipsa deducamus. Quae antequam adeamus, transformationem quandam attingemus, \SourceLeaf{121}cuius adiumento calculus quantitatis auxiliaris $l$ vel $L$ expeditius absolvitur, insuperque plures formulae post evolvendae ad formam elegantiorem reducuntur.

Introducendo scilicet angulum auxiliarem $\omega$ per formulam
\[
\BareRoot[4]{\dfrac{r'}{r}}=\operatorname{tang}(45^0+\omega)
\]
determinandum, fit
\[
\begin{aligned}
\BareRoot{\dfrac{r'}{r}}+\BareRoot{\dfrac{r}{r'}}
&=2+\{\operatorname{tang}(45^0+\omega)-\operatorname{cotang}(45^0+\omega)\}^2\\[4pt]
&=2+4\operatorname{tang}2\omega^2;
\end{aligned}
\]
unde habetur
\[
\begin{aligned}
l&=\frac{\sin\tfrac12f^2}{\cos f}+\frac{\operatorname{tang}2\omega^2}{\cos f}\mathpunct{\raisebox{.45ex}{,}}\\[6pt]
L&=-\frac{\sin\tfrac12f^2}{\cos f}-\frac{\operatorname{tang}2\omega^2}{\cos f}\mathpunct{\cdot}
\end{aligned}
\]

\par\Needspace{6\baselineskip}\medskip
\hypertarget{orig-native-121-article090}{}\pdfbookmark[2]{90.}{orig-article-090}
\begin{center}\textbf{90.}\end{center}
Considerabimus primo casum eum, ubi e solutione aequationis 12 valor non nimis magnus ipsius $g$ emergit, ita ut $\dfrac{2g-\sin 2g}{\sin g^3}$ in seriem secundum potestates ipsius $\sin\tfrac12 g$ progredientem evolvere liceat. Numerator huius expressionis, quam per $X$ denotabimus, fit
\[
=\dfrac{32}{3}\sin\tfrac12 g^3-\dfrac{16}{5}\sin\tfrac12 g^5-\dfrac47\sin\tfrac12 g^7-\text{etc.}
\]
Denominator autem
\[
=8\sin\tfrac12 g^3-12\sin\tfrac12 g^5+3\sin\tfrac12 g^7+\text{etc.}
\]
Unde $X$ obtinet formam
\[
\dfrac43+\dfrac85\sin\tfrac12 g^2+\dfrac{64}{35}\sin\tfrac12 g^4+\text{etc.}
\]
Ut autem legem progressionis coëfficientium eruamus, differentiamus aequationem $X\sin g^3=2g-\sin 2g$, unde prodit
\[
3X\cos g\sin g^2+\sin g^3\dfrac{\mathrm{d}X}{\mathrm{d}g}=2-2\cos 2g=4\sin g^2;
\]
statuendo porro $\sin\tfrac12 g^2=x$, fit $\dfrac{\mathrm{d}x}{\mathrm{d}g}=\tfrac12\sin g$, unde concluditur
\[
\dfrac{\mathrm{d}X}{\mathrm{d}x}=\dfrac{8-6X\cos g}{\sin g^2}=\dfrac{4-3X(1-2x)}{2x(1-x)}\mathpunct{\raisebox{.45ex}{,}}
\]
et proin
\[
(2x-2xx)\dfrac{\mathrm{d}X}{\mathrm{d}x}=4-(3-6x)X.
\]
\SourceLeaf{122}Quodsi igitur statuimus
\[
X=\tfrac43(1+\alpha x+\beta xx+\gamma x^3+\delta x^4+\text{etc.}),
\]
obtinemus aequationem
\[
\begin{gathered}
\tfrac83\{\alpha x+(2\beta-\alpha)xx+(3\gamma-2\beta)x^3+(4\delta-3\gamma)x^4+\text{etc.}\}
\\[4pt]
=(8-4\alpha)x+(8\alpha-4\beta)xx+(8\beta-4\gamma)x^3+(8\gamma-4\delta)x^4+\text{etc.},
\end{gathered}
\]
quae identica esse debet. Hinc colligimus $\alpha=\tfrac65$, $\beta=\tfrac87\alpha$, $\gamma=\tfrac{10}{9}\beta$, $\delta=\tfrac{12}{11}\gamma$ etc., ubi lex progressionis obvia est. Habemus itaque
\[
\begin{aligned}
X={}&\tfrac43+\dfrac{4\mathbin{.}6}{3\mathbin{.}5}x+\dfrac{4\mathbin{.}6\mathbin{.}8}{3\mathbin{.}5\mathbin{.}7}xx+\dfrac{4\mathbin{.}6\mathbin{.}8\mathbin{.}10}{3\mathbin{.}5\mathbin{.}7\mathbin{.}9}x^3
\\[4pt]
&+\dfrac{4\mathbin{.}6\mathbin{.}8\mathbin{.}10\mathbin{.}12}{3\mathbin{.}5\mathbin{.}7\mathbin{.}9\mathbin{.}11}x^4+\text{etc.}
\end{aligned}
\]

Hanc seriem transformare licet in fractionem continuam sequentem:
\[
X=\cfrac{\tfrac43}{1-\cfrac{\tfrac65x}{1+\cfrac{\tfrac{2}{5\mathbin{.}7}x}{1-\cfrac{\tfrac{5\mathbin{.}8}{7\mathbin{.}9}x}{1-\cfrac{\tfrac{1\mathbin{.}4}{9\mathbin{.}11}x}{1-\cfrac{\tfrac{7\mathbin{.}10}{11\mathbin{.}13}x}{1-\cfrac{\tfrac{3\mathbin{.}6}{13\mathbin{.}15}x}{1-\cfrac{\tfrac{9\mathbin{.}12}{15\mathbin{.}17}x}{1-\text{etc.}}}}}}}}}
\]
Lex secundum quam coëfficientes $\tfrac65$, $-\tfrac{2}{5\mathbin{.}7}$, $\tfrac{5\mathbin{.}8}{7\mathbin{.}9}$, $\tfrac{1\mathbin{.}4}{9\mathbin{.}11}$ etc. progrediuntur obvia est; scilicet terminus $n^{\mathrm{tus}}$ huius seriei fit pro $n$ pari $=\dfrac{(n-3)n}{(2n+1)(2n+3)}$, pro $n$ impari autem $=\dfrac{(n+2)(n+5)}{(2n+1)(2n+3)}$: ulterior huius argumenti evolutio\HistoricalNoteEight{Vgl. Band III. S. 135.]} nimis aliena esset ab instituto nostro. Quodsi iam statuimus
\[
\cfrac{x}{1+\cfrac{\tfrac{2}{5\mathbin{.}7}x}{1-\cfrac{\tfrac{5\mathbin{.}8}{7\mathbin{.}9}x}{1-\cfrac{\tfrac{1\mathbin{.}4}{9\mathbin{.}11}x}{1-\text{etc.}}}}}=x-\xi,
\]
\SourceLeaf{123}fit $X=\dfrac{1}{\frac34-\frac{9}{10}(x-\xi)}\mathpunct{\raisebox{.45ex}{,}}$ atque $\xi=x-\frac56+\frac{10}{9X}\mathpunct{\raisebox{.45ex}{,}}$ sive
\[
\xi=\dfrac{\sin g^3-\frac34(2g-\sin 2g)(1-\frac65\sin\frac12 g^2)}{\frac{9}{10}(2g-\sin 2g)}\mathpunct{\cdot}
\]

Numerator huius expressionis est quantitas ordinis septimi, denominator ordinis tertii, adeoque $\xi$ ordinis quarti, siquidem $g$ tamquam quantitas ordinis primi, sive $x$ tamquam ordinis secundi spectatur. Hinc concluditur, formulam hancce ad computum numericum exactum ipsius $\xi$ haud idoneam esse, quoties $g$ angulum non valde considerabilem exprimat: tunc autem ad hunc finem commode adhibentur formulae sequentes, quae ab invicem per ordinem commutatum numeratorum in coëfficientibus fractis differunt, et quarum prior e valore supposito ipsius $x-\xi$ haud difficile derivatur\footnote{Deductio posterioris quasdam transformationes minus obvias aliaque occasione [Band III. S. 137] explicandas supponit.
\par [Handschriftliche Bemerkung:] Fit
\[
\xi=\dfrac{2}{35}xx\dfrac{1+\frac{2\mathbin{.}8}{9}x+\frac{3\mathbin{.}8\mathbin{.}10}{9\mathbin{.}11}xx+\frac{4\mathbin{.}8\mathbin{.}10\mathbin{.}12}{9\mathbin{.}11\mathbin{.}13}x^3+\text{etc.}}{1+\frac65x+\frac{6\mathbin{.}8}{5\mathbin{.}7}xx+\frac{6\mathbin{.}8\mathbin{.}10}{5\mathbin{.}7\mathbin{.}9}x^3+\text{etc.}}\mathpunct{\cdot}
\]
Statuendo itaque $1+\frac{2\mathbin{.}8}{9}x+\frac{3\mathbin{.}8\mathbin{.}10}{9\mathbin{.}11}xx+\text{etc.}=A$, fit $\xi=\dfrac{\frac{2}{35}Axx(1-\frac65x)}{1-\frac{12}{175}Axx}\mathpunct{\cdot}$ Habetur etiam
\[
A=(1-x)^{-\frac32}\left(1+\frac{1\mathbin{.}5}{2\mathbin{.}9}x+\frac{1\mathbin{.}3\mathbin{.}5\mathbin{.}7}{2\mathbin{.}4\mathbin{.}9\mathbin{.}11}xx+\text{etc.}\right).
\]
}:
\[
\mathrm{13)}\qquad \xi=\cfrac{\tfrac{2}{35}xx}{1+\tfrac{2}{35}x-\cfrac{\tfrac{40}{63}x}{1-\cfrac{\tfrac{4}{99}x}{1-\cfrac{\tfrac{70}{143}x}{1-\cfrac{\tfrac{18}{195}x}{1-\cfrac{\tfrac{108}{255}x}{1-\text{etc.}}}}}}}
\]
sive
\[
\xi=\cfrac{\tfrac{2}{35}xx}{1-\tfrac{18}{35}x-\cfrac{\tfrac{4}{63}x}{1-\cfrac{\tfrac{40}{99}x}{1-\cfrac{\tfrac{18}{143}x}{1-\cfrac{\tfrac{70}{195}x}{1-\cfrac{\tfrac{40}{255}x}{1-\text{etc.}}}}}}}
\]
\SourceLeaf{124}In tabula tertia huic operi annexa pro cunctis valoribus ipsius $x$ a 0 usque ad 0,3, per singulas partes millesimas, valores respondentes ipsius $\xi$ ad septem figuras decimales computati reperiuntur. Haec tabula primo aspectu monstrat exiguitatem ipsius $\xi$ pro valoribus modicis ipsius $g$; ita e. g. pro $E'-E=10^0$, sive $g=5^0$, ubi $x=0{,}00190$, fit $\xi=0{,}000\ 0002$. Superfluum fuisset, tabulam adhuc ulterius continuare, quum termino ultimo $x=0{,}3$ respondeat $g=66^0 25'$ sive $E'-E=132^0 50'$. Ceterum tabulae columna tertia, quae valores ipsius $\xi$ valoribus negativis ipsius $x$ respondentes continet, infra loco suo explicabitur.

\par\Needspace{6\baselineskip}\medskip
\hypertarget{orig-native-124-article091}{}\pdfbookmark[2]{91.}{orig-article-091}
\begin{center}\textbf{91.}\end{center}
Aequatio 12, in qua, eo de quo agimus casu, manifesto signum superius adoptare oportet, per introductionem quantitatis $\xi$ obtinet formam
\[
m=(l+x)^{\frac12}+\dfrac{(l+x)^{\frac32}}{\frac34-\frac{9}{10}(x-\xi)}\mathpunct{\cdot}
\]
Statuendo itaque $\BareRoot{(l+x)}=\dfrac{m}{y}\mathpunct{\raisebox{.45ex}{,}}$ atque
\[
\mathrm{14)}\qquad \dfrac{mm}{\frac56+l+\xi}=h,
\]
omnibus rite reductis prodit
\[
\mathrm{15)}\qquad h=\dfrac{(y-1)yy}{y+\frac13}\mbox{\HistoricalDisplayNoteMark}.
\]
\noindent\HistoricalDisplayNoteText{Handschriftliche Bemerkung:]
\[
y-1=\dfrac{l+x}{\frac34-\frac{9}{10}(x-\xi)}
\]
\[
y=1+\frac{10}{9}h-\frac{110}{81}hh+\frac{2410}{729}h^3-\text{etc.}
\]
\[
yy=1+\frac{20}{9}h-\frac{40}{27}hh+\frac{2620}{729}h^3-\text{etc.}
\]
\[
\dfrac{1}{yy}=1-\frac{20}{9}h+\frac{520}{81}hh-\frac{5140}{243}h^3+\text{etc.}
\]
}Quodsi itaque $h$ tamquam quantitatem cognitam spectare licet, $y$ inde per aequationem cubicam determinabitur, ac dein erit
\[
\mathrm{16)}\qquad x=\dfrac{mm}{yy}-l.
\]
Iam etiamsi $h$ implicet quantitatem adhuc incognitam $\xi$, in approximatione \SourceLeaf{125}prima eam negligere atque pro $h$ accipere licebit $\dfrac{mm}{\frac56+l}\mathpunct{\raisebox{.45ex}{,}}$ quoniam certe in eo de quo agimus casu $\xi$ semper est quantitas valde parva. Hinc per aequationes 15, 16 elicientur $y$ et $x$; ex $x$ per tabulam III habebitur $\xi$, cuius adiumento per formulam 14 eruetur valor correctus ipsius $h$, cum quo calculus idem repetitus valores correctos ipsarum $y$, $x$ dabit: plerumque hi tam parum a praecedentibus different, ut $\xi$ iterum e tabula III desumta haud diversa sit a valore primo; alioquin calculum denuo repetere oporteret, donec nullam amplius mutationem patiatur. Simulac quantitas $x$ inventa erit, habebitur $g$ per formulam $\sin\tfrac12 g^2=x$.

Haec praecepta referuntur ad casum primum, ubi $\cos f$ positivus est; in casu altero ubi negativus est statuimus $\BareRoot{(L-x)}=\dfrac{M}{Y}$ atque
\[
\mathrm{14}^{\ast}\mathrm{)}\qquad \dfrac{MM}{L-\frac56-\xi}=H,
\]
unde aequatio $12^{\ast}$ rite reducta transit in hanc
\[
\mathrm{15}^{\ast}\mathrm{)}\qquad H=\dfrac{(Y+1)YY}{Y-\frac13}\mathpunct{\cdot}
\]
Per hanc itaque aequationem cubicam determinare licet $Y$ ex $H$, unde rursus $x$ derivabitur per aequationem
\[
\mathrm{16}^{\ast}\mathrm{)}\qquad x=L-\dfrac{MM}{YY}\mathpunct{\cdot}
\]
In approximatione prima pro $H$ accipietur valor $\dfrac{MM}{L-\frac56}\mathpunct{\raisebox{.45ex}{;}}$ cum valore ipsius $x$ inde per aequationes $15^{\ast}$, $16^{\ast}$ derivato desumetur $\xi$ ex tabula III; hinc per formulam $14^{\ast}$ habebitur valor correctus ipsius $H$, cum quo calculus eodem modo repetetur. Tandem ex $x$ angulus $g$ eodem modo determinabitur ut in casu primo.

\par\Needspace{6\baselineskip}\medskip
\hypertarget{orig-native-125-article092}{}\pdfbookmark[2]{92.}{orig-article-092}
\begin{center}\textbf{92.}\end{center}
Quamquam aequationes 15, $15^{\ast}$ in quibusdam casibus tres radices reales habere possint, tamen ambiguum nunquam erit, quamnam in problemate nostro adoptare oporteat. Quum enim $h$ manifesto sit quantitas positiva, ex aequationum theoria facile concluditur, aequationem 15 habere radicem unicam positivam vel cum duabus imaginariis vel cum duabus negativis: iam quum $y=\dfrac{m}{\BareRoot{(l+x)}}$ necessario esse debeat quantitas positiva, nullam hic incertitudinem \SourceLeaf{126}remanere patet. Quod vero attinet ad aequationem $15^{\ast}$, primo observamus, $L$ necessario esse maiorem quam 1: quod facile probatur, si aequatio in art. 89 tradita sub formam $L=1+\dfrac{\cos\tfrac12 f^2}{-\cos f}+\dfrac{\operatorname{tang}2\omega^2}{-\cos f}$ ponitur. Porro substituendo in aequatione $12^{\ast}$ pro $M$, $Y\BareRoot{(L-x)}$, prodit $Y+1=(L-x)X$, adeoque
\[
\begin{aligned}
Y+1>(1-x)X>{}&\tfrac43+\dfrac{4}{3\mathbin{.}5}x+\dfrac{4\mathbin{.}6}{3\mathbin{.}5\mathbin{.}7}xx
\\[4pt]
&+\dfrac{4\mathbin{.}6\mathbin{.}8}{3\mathbin{.}5\mathbin{.}7\mathbin{.}9}x^3+\text{etc.}>\tfrac43,
\end{aligned}
\]
et proin $Y>\tfrac13$. Statuendo itaque $Y=\tfrac13+Y'$, necessario $Y'$ erit quantitas positiva, aequatio $15^{\ast}$ autem hinc transit in hanc
\[
Y'^3+2Y'Y'+(1-H)Y'+\tfrac{4}{27}-\tfrac29H=0,
\]
quam plures radices positivas habere non posse ex aequationum theoria facile probatur. Hinc colligitur, aequationem $15^{\ast}$ unicam radicem habituram esse maiorem quam $\tfrac13$\footnote{Siquidem problema revera solubile esse supponimus.}, quam neglectis reliquis in problemate nostro adoptare oportebit\HistoricalNoteDouble{Handschriftliche Bemerkung:] Die Gleichung $15^{\ast}$ hat
\par 1) Eine reelle negative Wurzel, wenn $H$ zwischen den Grenzen 0 und $\dfrac{+1+\BareRoot{5}}{6}$ liegt, nebst zwei imaginären.
\par 2) Drei reelle Wurzeln, worunter Eine positive, wenn $H$ zwischen $\dfrac{+1-\BareRoot{5}}{6}$ und 0.
\par 3) Eine reelle positive Wurzel und zwei imaginäre, wenn $H$ zwischen $-\infty$ und $\dfrac{+1-\BareRoot{5}}{6}\mathpunct{\cdot}$
\par 4) Drei reelle Wurzeln, unter denen Eine negativ, wenn $H$ zwischen $\dfrac{+1+\BareRoot{5}}{6}$ und $+\infty$.
\par Offenbar kann also nur von Fall 4 hier die Rede sein, wo sich zwei positive Wurzeln finden. Allein die Eine derselben ist hier immer kleiner als $\dfrac{-1+\BareRoot{5}}{6}\mathpunct{\raisebox{.45ex}{,}}$ die andere grösser; letztere kann also allein gültig sein.
\par Bei dem im Text angezeichneten Verfahren ist klar, dass die letzte Gleichung nur dann zwei positive Wurzeln haben könnte, wenn zugleich $1-H$ negativ und $\tfrac{4}{27}-\tfrac29H$ positiv wäre, welches offenbar unmöglich ist, da $\tfrac{4}{27}-\tfrac29H=\tfrac29(1-H)-\tfrac{2}{27}$.
}.

\par\Needspace{6\baselineskip}\medskip
\hypertarget{orig-native-126-article093}{}\pdfbookmark[2]{93.}{orig-article-093}
\begin{center}\textbf{93.}\end{center}
Ut solutionem aequationis 15 pro casibus in praxi frequentissimis quantum fieri potest commodissimam reddamus, ad calcem huius operis tabulam peculiarem adiungimus (tabulam II), quae pro valoribus ipsius $h$ a 0 usque ad 0,6 logarithmos respondentes ipsius $yy$ ad septem figuras decimales summa cura computatos exhibet. Argumentum $h$ a 0 usque ad 0,04 per singulas partes decies millesimas progreditur, quo pacto differentiae secundae ipsius $\log yy$ \SourceLeaf{127}evanescentes sunt redditae, ita ut in hac quidem tabulae parte interpolatio simplex sufficiat. Quoniam vero tabula, si ubivis eadem extensione gauderet, valde voluminosa evasisset, ab $h=0{,}04$ usque ad finem per singulas tantum millesimas partes progredi debuit; quamobrem in hac parte posteriori ad differentias secundas respicere oportebit, siquidem errores aliquot unitatum in figura septima evitare cupimus. Ceterum valores minores ipsius $h$ in praxi longe sunt frequentissimi.

Solutio aequationis 15 quoties $h$ limitem tabulae egreditur, nec non solutio aequationis $15^{\ast}$, sine difficultate per methodum indirectam vel per alias methodos satis cognitas perfici poterit. Ceterum haud abs re erit monere, valorem parvum ipsius $g$ cum valore negativo ipsius $\cos f$ consistere non posse nisi in orbitis valde excentricis, ut ex aequatione 20 infra in art. 95 tradenda sponte elucebit\footnote{Ostendit ista aequatio, si $\cos f$ sit negativus, $\varphi$ certe maiorem esse debere quam $90^0-g$.}.

\par\Needspace{6\baselineskip}\medskip
\hypertarget{orig-native-127-article094}{}\pdfbookmark[2]{94.}{orig-article-094}
\begin{center}\textbf{94.}\end{center}
Tractatio aequationum 12, $12^{\ast}$ in artt. 91, 92, 93 explicata innixa est suppositioni, angulum $g$ non esse nimis magnum, certe infra limitem $66^0\,25'$, ultra quem tabulam III non extendimus. Quoties haec suppositio locum non habet, aequationes illae tantis artificiis non indigent: poterunt enim \textit{forma non mutata} tutissime semper ac commodissime tentando solvi. \textit{Tuto} scilicet, quoniam valor expressionis $\dfrac{2g-\sin 2g}{\sin g^3}\mathpunct{\raisebox{.45ex}{,}}$ in qua $2g$ in partibus radii exprimendum esse sponte patet, pro valoribus maioribus ipsius $g$ \textit{omni praecisione} computari potest per tabulas trigonometricas, quod utique fieri nequit, quamdiu $g$ est angulus parvus: \textit{commode}, quoniam loci heliocentrici tanto intervallo ab invicem distantes vix unquam ad determinationem orbitae penitus adhuc incognitae adhibebuntur, ex orbitae autem cognitione qualicunque valor approximatus ipsius $g$ nullo propemodum negotio per aequationem 1 vel 3 art. 88 demanat: denique e valore approximato ipsius $g$ valor correctus, aequationi 12 vel $12^{\ast}$ omni quae desideratur praecisione satisfaciens, semper paucis tentaminibus eruetur. Ceterum quoties duo loci heliocentrici propositi plus una revolutione integra complectuntur, memorem esse oportet, quod ab anomalia excentrica totidem revolutiones completae absolutae erunt, ita ut anguli $E'-E$, $v'-v$ vel ambo \SourceLeaf{128}iaceant inter 0 et $360^0$, vel ambo inter multipla similia totius peripheriae, adeoque $f$ et $g$ vel simul inter 0 et $180^0$, vel inter multipla similia semiperipheriae. Quodsi tandem orbita omnino incognita esset, neque adeo constaret, utrum corpus coeleste, transeundo a radio vectore primo ad secundum, descripserit partem tantum revolutionis, an insuper revolutionem integram unam seu plures, problema nostrum nonnunquam plures solutiones diversas admitteret: attamen huic casui in praxi vix unquam occursuro hic non immoramur.

\par\Needspace{6\baselineskip}\medskip
\hypertarget{orig-native-128-article095}{}\pdfbookmark[2]{95.}{orig-article-095}
\begin{center}\textbf{95.}\end{center}
Transimus ad negotium secundum, puta determinationem elementorum ex invento angulo $g$. Semiaxis maior hic statim habetur per formulas 10, $10^{\ast}$, pro quibus etiam sequentes adhiberi possunt:
\[
\begin{aligned}
\mathrm{17)}\qquad a&=\dfrac{2mm\cos f\mathpunct{.}\BareRoot{rr'}}{yy\sin g^2}=\dfrac{kktt}{4yyrr'\cos f^2\sin g^2}\\[6pt]
\mathrm{17}^{\ast}\mathrm{)}\qquad a&=\dfrac{-2MM\cos f\mathpunct{.}\BareRoot{rr'}}{YY\sin g^2}=\dfrac{kktt}{4YYrr'\cos f^2\sin g^2}\mathpunct{\cdot}
\end{aligned}
\]
Semiaxis minor $b=\BareRoot{ap}$ habetur per aequationem 1, qua cum praecedentibus combinata prodit
\[
\begin{aligned}
\mathrm{18)}\qquad p&=\left(\dfrac{yrr'\sin 2f}{kt}\right)^2\\[6pt]
\mathrm{18}^{\ast}\mathrm{)}\qquad p&=\left(\dfrac{Yrr'\sin 2f}{kt}\right)^2\mathpunct{\cdot}
\end{aligned}
\]
Iam sector ellipticus inter duos radios vectores atque arcum ellipticum contentus fit $=\frac12 kt\BareRoot{p}$, triangulum autem inter eosdem radios vectores atque chordam $=\frac12 rr'\sin 2f$: quamobrem ratio sectoris ad triangulum est ut $y:1$ vel $Y:1$. Haec observatio maximi est momenti, simulque aequationes 12, $12^{\ast}$ pulcherrime illustrat: patet enim hinc, in aequatione 12 partes $m$, $(l+x)^{\frac12}$, $X(l+x)^{\frac32}$, in aequatione $12^{\ast}$ autem partes $M$, $(L-x)^{\frac12}$, $X(L-x)^{\frac32}$ respective proportionales esse areae sectoris (inter radios vectores atque arcum ellipticum), areae trianguli (inter radios vectores atque chordam), areae segmenti (inter arcum atque chordam), quoniam manifesto area prima aequalis est vel summae vel differentiae duarum reliquarum, prout $v'-v$ vel inter 0 et $180^0$ iacet vel inter $180^0$ et $360^0$. In casu eo, ubi $v'-v$ maior est quam $360^0$, areae \SourceLeaf{129}sectoris nec non areae segmenti aream integrae ellipsis toties adiectam concipere oportet, quot revolutiones integras ille motus continet.

Quum $b$ sit $=a\cos\varphi$, e combinatione aequationum 1, 10, $10^{\ast}$ porro sequitur
\[
\begin{aligned}
\mathrm{19)}\qquad \cos\varphi&=\dfrac{\sin g\operatorname{tang}f}{2(l+\sin\frac12 g^2)}\\[6pt]
\mathrm{19}^{\ast}\mathrm{)}\qquad \cos\varphi&=\dfrac{-\sin g\operatorname{tang}f}{2(L-\sin\frac12 g^2)}\mathpunct{\raisebox{.45ex}{,}}
\end{aligned}
\]
unde substituendo pro $l$, $L$ valores suos ex art. 89 prodit
\[
\mathrm{20)}\qquad \cos\varphi=\dfrac{\sin f\sin g}{1-\cos f\cos g+2\operatorname{tang}2\omega^2}\mathpunct{\cdot}
\]
Haec formula ad calculum exactum excentricitatis non est idonea, quoties haecce modica est: sed facile ex ista deducitur formula aptior sequens
\[
\mathrm{21)}\qquad \operatorname{tang}\tfrac12\varphi^2=\dfrac{\sin\frac12(f-g)^2+\operatorname{tang}2\omega^2}{\sin\frac12(f+g)^2+\operatorname{tang}2\omega^2}\mathpunct{\raisebox{.45ex}{,}}
\]
cui etiam forma sequens tribui potest (multiplicando numeratorem et denominatorem per $\cos 2\omega^2$)
\[
\mathrm{22)}\qquad \operatorname{tang}\tfrac12\varphi^2=\dfrac{\sin\frac12(f-g)^2+\cos\frac12(f-g)^2\sin 2\omega^2}{\sin\frac12(f+g)^2+\cos\frac12(f+g)^2\sin 2\omega^2}\mathpunct{\cdot}
\]
Per utramque formulam (adhibitis si placet angulis auxiliaribus quorum tangentes $\dfrac{\operatorname{tang}2\omega}{\sin\frac12(f-g)}\mathpunct{\raisebox{.45ex}{,}}$ $\dfrac{\operatorname{tang}2\omega}{\sin\frac12(f+g)}$ pro priori, vel $\dfrac{\sin 2\omega}{\operatorname{tang}\frac12(f-g)}\mathpunct{\raisebox{.45ex}{,}}$ $\dfrac{\sin 2\omega}{\operatorname{tang}\frac12(f+g)}$ pro posteriori) angulum $\varphi$ omni semper praecisione determinare licebit.

Pro determinatione anguli $G$ adhiberi potest formula sequens, quae sponte demanat e combinatione aequationum 5, 7 et sequentis non numeratae:
\[
\mathrm{23)}\qquad \operatorname{tang}G=\dfrac{(r'-r)\sin g}{(r'+r)\cos g-2\cos f\mathpunct{.}\BareRoot{rr'}}\mathpunct{\raisebox{.45ex}{,}}
\]
e qua, introducendo $\omega$, facile derivatur
\[
\mathrm{24)}\qquad \operatorname{tang}G=\dfrac{\sin g\sin 2\omega}{\cos 2\omega^2\sin\frac12(f-g)\sin\frac12(f+g)+\sin 2\omega^2\cos g}\mathpunct{\cdot}
\]
Ambiguitas hic remanens facile deciditur adiumento aequationis 7, quae docet, $G$ inter 0 et $180^0$ vel inter $180^0$ et $360^0$ accipi debere, prout numerator in his duabus formulis positivus fuerit vel negativus.

\SourceLeaf{130}Combinando aequationem 3 cum his, quae protinus demanant ex aequatione II art. 8,
\[
\begin{aligned}
\dfrac1r-\dfrac1{r'}&=\dfrac{2e}{p}\sin f\sin F\\[6pt]
\dfrac1r+\dfrac1{r'}&=\dfrac2p+\dfrac{2e}{p}\cos f\cos F,
\end{aligned}
\]
nullo negotio derivabitur sequens:
\[
\mathrm{25)}\qquad \operatorname{tang}F=\dfrac{(r'-r)\sin f}{2\cos g\mathpunct{.}\BareRoot{rr'}-(r'+r)\cos f}\mathpunct{\raisebox{.45ex}{,}}
\]
e qua, introducto angulo $\grave{\omega}$, prodit
\[
\mathrm{26)}\qquad \operatorname{tang}F=\dfrac{\sin f\sin 2\omega}{\cos 2\omega^2\sin\frac12(f-g)\sin\frac12(f+g)-\sin 2\omega^2\cos f}\mathpunct{\cdot}
\]
Ambiguitas hic perinde tollitur ut ante. — Postquam anguli $F$ et $G$ inventi erunt, habebitur $v=F-f$, $v'=F+f$, unde positio perihelii nota \raisebox{.45ex}{.}erit; nec non $E=G-g$, $E'=G+g$. Denique motus medius intra tempus $t$ erit $=\dfrac{kt}{a^{\frac32}}=2g-2e\cos G\sin g$, quarum expressionum consensus calculo confirmando inserviet; epocha autem anomaliae mediae, respondens temporis momento inter duo proposita medio, erit $G-e\sin G\cos g$, quae pro lubitu ad quodvis aliud tempus transferri poterit. Aliquanto adhuc commodius est, anomalias medias pro duobus temporum momentis datis per formulas $E-e\sin E$, $E'-e\sin E'$ computare, harumque differentia cum $\dfrac{kt}{a^{\frac32}}$ comparanda ad calculi confirmationem uti.

\par\Needspace{6\baselineskip}\medskip
\hypertarget{orig-native-130-article096}{}\pdfbookmark[2]{96.}{orig-article-096}
\begin{center}\textbf{96.}\end{center}
Aequationes in art. praec. traditae tanta quidem concinnitate gaudent, ut nihil amplius desiderari posse videatur. Nihilominus eruere licet formulas quasdam alias, per quas elementa orbitae multo adhuc elegantius et commodius determinantur: verum evolutio harum formularum paullulo magis recondita est.

Resumimus ex art. 8 aequationes sequentes, quas commoditatis gratia numeris novis distinguimus:
\[
\mathrm{I.}\qquad \sin\tfrac12 v\mathpunct{.}\BareRoot{\dfrac{r}{a}}=\sin\tfrac12 E\mathpunct{.}\BareRoot{(1+e)}
\]
\SourceLeaf{131}
\[
\begin{aligned}
\mathrm{II.}\qquad \cos\tfrac12 v\mathpunct{.}\BareRoot{\dfrac{r}{a}}&=\cos\tfrac12 E\mathpunct{.}\BareRoot{(1-e)}\\[6pt]
\mathrm{III.}\qquad \sin\tfrac12 v'\mathpunct{.}\BareRoot{\dfrac{r'}{a}}&=\sin\tfrac12 E'\mathpunct{.}\BareRoot{(1+e)}\\[6pt]
\mathrm{IV.}\qquad \cos\tfrac12 v'\mathpunct{.}\BareRoot{\dfrac{r'}{a}}&=\cos\tfrac12 E'\mathpunct{.}\BareRoot{(1-e)}.
\end{aligned}
\]
Multiplicamus I per $\sin\frac12(F+g)$, II per $\cos\frac12(F+g)$, unde productis additis nanciscimur
\[
\begin{aligned}
\cos\tfrac12(f+g)\mathpunct{.}\BareRoot{\dfrac{r}{a}}&=\sin\tfrac12 E\sin\tfrac12(F+g)\mathpunct{.}\BareRoot{(1+e)}\\[4pt]
&\quad+\cos\tfrac12 E\cos\tfrac12(F+g)\mathpunct{.}\BareRoot{(1-e)}
\end{aligned}
\]
sive, propter $\BareRoot{(1+e)}=\cos\frac12\varphi+\sin\frac12\varphi$, $\BareRoot{(1-e)}=\cos\frac12\varphi-\sin\frac12\varphi$:
\[
\begin{aligned}
\cos\tfrac12(f+g)\mathpunct{.}\BareRoot{\dfrac{r}{a}}&=\cos\tfrac12\varphi\cos(\tfrac12 F-\tfrac12 G+g)\\[4pt]
&\quad-\sin\tfrac12\varphi\cos\tfrac12(F+G).
\end{aligned}
\]
Prorsus simili modo multiplicando III per $\sin\frac12(F-g)$, IV per $\cos\frac12(F-g)$, prodit productis additis
\[
\begin{aligned}
\cos\tfrac12(f+g)\mathpunct{.}\BareRoot{\dfrac{r'}{a}}&=\cos\tfrac12\varphi\cos(\tfrac12 F-\tfrac12 G-g)\\[4pt]
&\quad-\sin\tfrac12\varphi\cos\tfrac12(F+G).
\end{aligned}
\]
Subtrahendo ab hac aequatione praecedentem, oritur
\[
\cos\tfrac12(f+g)\mathpunct{.}\left(\BareRoot{\dfrac{r'}{a}}-\BareRoot{\dfrac{r}{a}}\right)=2\cos\tfrac12\varphi\sin g\sin\tfrac12(F-G)
\]
sive introducendo angulum auxiliarem $\omega$
\[
\begin{aligned}
\mathrm{27)}\qquad &\cos\tfrac12(f+g)\operatorname{tang}2\omega\\[4pt]
&=\sin\tfrac12(F-G)\cos\tfrac12\varphi\sin g\mathpunct{.}\BareRoot[4]{\dfrac{aa}{rr'}}\mathpunct{\cdot}
\end{aligned}
\]
Per transformationes prorsus similes, quarum evolutionem lectori perito relinquimus, invenitur
\[
\begin{aligned}
\mathrm{28)}\qquad &\dfrac{\sin\frac12(f+g)}{\cos 2\omega}\\[4pt]
&=\cos\tfrac12(F-G)\cos\tfrac12\varphi\sin g\mathpunct{.}\BareRoot[4]{\dfrac{aa}{rr'}}\\[8pt]
\mathrm{29)}\qquad &\cos\tfrac12(f-g)\operatorname{tang}2\omega\\[4pt]
&=\sin\tfrac12(F+G)\sin\tfrac12\varphi\sin g\mathpunct{.}\BareRoot[4]{\dfrac{aa}{rr'}}\\[8pt]
\mathrm{30)}\qquad &\dfrac{\sin\frac12(f-g)}{\cos 2\omega}\\[4pt]
&=\cos\tfrac12(F+G)\sin\tfrac12\varphi\sin g\mathpunct{.}\BareRoot[4]{\dfrac{aa}{rr'}}\mathpunct{\cdot}
\end{aligned}
\]
Quum partes primae in his quatuor aequationibus sint quantitates cognitae, ex 27 et 28 determinabuntur $\frac12(F-G)$ et $\cos\frac12\varphi\sin g\mathpunct{.}\BareRoot[4]{\dfrac{aa}{rr'}}=P$, nec non ex 29 et 30 perinde $\frac12(F+G)$ et $\sin\frac12\varphi\sin g\mathpunct{.}\BareRoot[4]{\dfrac{aa}{rr'}}=Q$; ambiguitas in \SourceLeaf{132}determinatione angulorum $\frac12(F-G)$, $\frac12(F+G)$ ita decidenda est, ut $P$ et $Q$ cum $\sin g$ idem signum obtineant. Dein ex $P$ et $Q$ derivabuntur $\frac12\varphi$ et $\sin g\mathpunct{.}\BareRoot[4]{\dfrac{aa}{rr'}}=R$. Ex $R$ deduci potest $a=\dfrac{RR\BareRoot{rr'}}{\sin g^2}\mathpunct{\raisebox{.45ex}{,}}$ nec non $p=\dfrac{\sin f^2\BareRoot{rr'}}{RR}\mathpunct{\raisebox{.45ex}{,}}$ nisi illa quantitate, quae fieri debet $=\pm\BareRoot{\{2(l+\sin\frac12 g^2)\cos f\}}$, $=\pm\BareRoot{\{-2(L-\sin\frac12 g^2)\cos f\}}$, unice ad calculi confirmationem uti malimus, in quo casu $a$ et $p$ commodissime determinantur per formulas
\[
b=\dfrac{\sin f\mathpunct{.}\BareRoot{rr'}}{\sin g}\mathpunct{\raisebox{.45ex}{,}}\qquad a=\dfrac{b}{\cos\varphi}\mathpunct{\raisebox{.45ex}{,}}\qquad p=b\cos\varphi.
\]
Possunt etiam, pro lubito, plures aequationum artt. 88 et 95 ad calculi confirmationem in usum vocari, quibus sequentes adhuc adiicimus:
\[
\begin{aligned}
\dfrac{2\operatorname{tang}2\omega}{\cos 2\omega}\BareRoot{\dfrac{rr'}{aa}}&=e\sin G\sin g\\[6pt]
\dfrac{2\operatorname{tang}2\omega}{\cos 2\omega}\BareRoot{\dfrac{pp}{rr'}}&=e\sin F\sin f\\[6pt]
\dfrac{2\operatorname{tang}2\omega}{\cos 2\omega}&=\operatorname{tang}\varphi\sin G\sin f=\operatorname{tang}\varphi\sin F\sin g.
\end{aligned}
\]
Denique motus medius atque epocha anomaliae mediae perinde invenientur ut in art. praec.

\par\Needspace{6\baselineskip}\medskip
\hypertarget{orig-native-132-article097}{}\pdfbookmark[2]{97.}{orig-article-097}
\begin{center}\textbf{97.}\end{center}
Ad illustrationem methodi inde ab art. 88 expositae duo exempla art. 87 resumemus: anguli auxiliaris $\omega$ significationem hactenus observatam non esse confundendam cum ea, in qua in artt. 86, 87 acceptum erat idem signum, vix opus erit monuisse.

I. In exemplo primo habemus $f=3^0\,47'\,26''{,}865$, porroque
\[
\begin{gathered}
\log\dfrac{r'}r=9{,}991\,4599,\qquad
\log\operatorname{tang}(45^0+\omega)=9{,}997\,8649\,75,\\
\omega=-8'\,27''{,}006.
\end{gathered}
\]
\noindent Hinc per art. 89

\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[17em][l]{$\log\sin\tfrac12 f^2$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $7{,}038\,9972$\\[.3em]
\makebox[17em][l]{$\log\cos f$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $9{,}999\,0488$\\[.3em]
\hline
 & $7{,}039\,9484$\\[.3em]
\multicolumn{2}{l}{$=\log0{,}001\,0963\,480$}\\[.3em]
\end{tabular}
\end{center}

\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[17em][l]{$\log\operatorname{tang}2\omega^2$\hfill .\,.\,.\,.\,.\,.\,.\,.} & $5{,}383\,2428$\\[.3em]
\makebox[17em][l]{$\log\cos f$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $9{,}999\,0488$\\[.3em]
\hline
 & $5{,}384\,1940$\\[.3em]
\multicolumn{2}{l}{$=\log0{,}000\,0242\,211$}\\[.3em]
\end{tabular}
\end{center}

\noindent\SourceLeaf{133}adeoque $l=0{,}001\,1205\,691$, $\tfrac56+l=0{,}834\,4539$. Porro fit $\log kt=9{,}576\,6974$

\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[17em][l]{$2\log kt$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $9{,}153\,3948$\\[.3em]
\makebox[17em][l]{$\mathrm{C.}\tfrac32\log rr'$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $9{,}020\,5181$\\[.3em]
\makebox[17em][l]{$\mathrm{C.}\log8\cos f^3$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.} & $9{,}099\,7636$\\[.3em]
\hline
\makebox[17em][l]{$\log mm$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $7{,}273\,6765$\\[.3em]
\makebox[17em][l]{$\log(\tfrac56+l)$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $9{,}921\,4023$\\[.3em]
\hline
 & $7{,}352\,2742$\\[.3em]
\end{tabular}
\end{center}

\noindent Est itaque valor approximatus ipsius $h=0{,}002\,2504\,7$, cui in tabula nostra II respondet $\log yy=0{,}002\,1633$. Habetur itaque $\log\dfrac{mm}{yy}=7{,}271\,5132$, sive $\dfrac{mm}{yy}=0{,}001\,8685\,87$, unde per formulam 16 fit $x=0{,}000\,7480\,179$; quamobrem quum $\xi$ per tabulam III omnino insensibilis sit, valores inventi pro $h$, $y$, $x$ correctione non indigent. Iam determinatio elementorum ita se habet:

\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[17em][l]{$\log x$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $6{,}873\,9120$\\[.3em]
\makebox[17em][l]{$\log\sin\tfrac12 g$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $8{,}436\,9560$\\[.3em]
\end{tabular}
\end{center}

\[
\begin{gathered}
\tfrac12 g=1^0\,34'\,2''{,}0286,\qquad
\tfrac12(f+g)=3^0\,27'\,45''{,}4611,\\
\tfrac12(f-g)=19'\,41''{,}4039.
\end{gathered}
\]
\noindent Quare ad normam formularum 27, 28, 29, 30 habetur

\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[17em][l]{$\log\operatorname{tang}2\omega$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $7{,}691\,6214_n$\\[.3em]
\makebox[17em][l]{$\log\cos\tfrac12(f+g)$\hfill .\,.\,.\,.\,.\,.\,.\,.} & $9{,}999\,2065$\\[.3em]
\makebox[17em][l]{$\log\cos\tfrac12(f-g)$\hfill .\,.\,.\,.\,.\,.\,.\,.} & $9{,}999\,9929$\\[.3em]
\hline
\makebox[17em][l]{$\log P\sin\tfrac12(F-G)$\hfill .\,.\,.\,.\,.} & $7{,}690\,8279_n$\\[.3em]
\makebox[17em][l]{$\log P\cos\tfrac12(F-G)$\hfill .\,.\,.\,.\,.} & $8{,}781\,0240$\\[.3em]
\hline
$\tfrac12(F-G)=$ & $-4^0\,38'\,41''{,}54$\\[.3em]
$\tfrac12(F+G)=$ & $319\quad21\quad38{,}05$\\[.3em]
\hline
$F=$ & $314\quad42\quad56{,}51$\\[.3em]
$v=$ & $310\quad55\quad29{,}64$\\[.3em]
$v'=$ & $318\quad30\quad23{,}37$\\[.3em]
$G=$ & $324\quad0\quad19{,}59$\\[.3em]
$E=$ & $320\quad52\quad15{,}53$\\[.3em]
$E'=$ & $327\quad8\quad23{,}65$\\[.3em]
\end{tabular}
\end{center}

\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[17em][l]{$\mathrm{C.}\log\cos2\omega$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $0{,}000\,0052$\\[.3em]
\makebox[17em][l]{$\log\sin\tfrac12(f+g)$\hfill .\,.\,.\,.\,.\,.\,.\,.} & $8{,}781\,0188$\\[.3em]
\makebox[17em][l]{$\log\sin\tfrac12(f-g)$\hfill .\,.\,.\,.\,.\,.\,.\,.} & $7{,}757\,9709$\\[.3em]
\hline
\makebox[17em][l]{$\log Q\sin\tfrac12(F+G)$\hfill .\,.\,.\,.\,.} & $7{,}691\,6143_n$\\[.3em]
\makebox[17em][l]{$\log Q\cos\tfrac12(F+G)$\hfill .\,.\,.\,.\,.} & $7{,}757\,9761$\\[.3em]
\hline
\makebox[17em][l]{$\log P=\log R\cos\tfrac12\varphi$\hfill .\,.\,.} & $8{,}782\,4527$\\[.3em]
\makebox[17em][l]{$\log Q=\log R\sin\tfrac12\varphi$\hfill .\,.\,.} & $7{,}877\,8355$\\[.3em]
\hline
$\text{Hinc }\tfrac12\varphi=$ & $7^0\,6'\,0''{,}935$\\[.3em]
$\varphi=$ & $14\quad12\quad1{,}87$\\[.3em]
\makebox[17em][l]{$\log R$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $8{,}785\,7960$\\[.3em]
\end{tabular}
\end{center}

\begin{center}\small Ad calculum confirmandum\end{center}

\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[17em][l]{$\tfrac12\log2\cos f$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $0{,}150\,0394$\\[.3em]
\makebox[17em][l]{$\tfrac12\log(l+x)=\log\dfrac m y$\hfill .\,.\,.\,.} & $8{,}635\,7566$\\[.3em]
\hline
 & $8{,}785\,7960$\\[.3em]
\end{tabular}
\end{center}

\SourceLeaf{134}

\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[17em][l]{$\tfrac12\log rr'$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $0{,}326\,4939$\\[.3em]
\makebox[17em][l]{$\log\sin f$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $8{,}820\,2909$\\[.3em]
\makebox[17em][l]{$\mathrm{C.}\log\sin g$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $1{,}262\,1765$\\[.3em]
\hline
\makebox[17em][l]{$\log b$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $0{,}408\,9613$\\[.3em]
\makebox[17em][l]{$\log\cos\varphi$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $9{,}986\,5224$\\[.3em]
\hline
\makebox[17em][l]{$\log p$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $0{,}395\,4837$\\[.3em]
\makebox[17em][l]{$\log a$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $0{,}422\,4389$\\[.3em]
\end{tabular}
\end{center}

\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[17em][l]{$\log k$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $3{,}550\,0066$\\[.3em]
\makebox[17em][l]{$\tfrac32\log a$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $0{,}633\,6584$\\[.3em]
\hline
 & $2{,}916\,3482$\\[.3em]
\makebox[17em][l]{$\log t$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $1{,}341\,1160$\\[.3em]
\hline
 & $4{,}257\,4642$\\[.3em]
\end{tabular}
\end{center}

\noindent Est itaque motus medius diurnus $=824''{,}7990$. Motus medius intra tempus $t=18091''{,}07=5^0\,1'\,31''{,}07$.

\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[17em][l]{$\log\sin\varphi$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $9{,}389\,7262$\\[.3em]
\makebox[17em][l]{$\log206265$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $5{,}314\,4251$\\[.3em]
\hline
\makebox[17em][l]{$\log e\text{ in secundis}$\hfill .\,.\,.\,.\,.\,.\,.\,.} & $4{,}704\,1513$\\[.3em]
\makebox[17em][l]{$\mathop{\mathrm{lo}\bar{\mathrm{g}}}\nolimits\sin E$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $9{,}800\,0767_n$\\[.3em]
\makebox[17em][l]{$\log\sin E'$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $9{,}734\,4714_n$\\[.3em]
\hline
\makebox[17em][l]{$\log e\sin E$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $4{,}504\,2280_n$\\[.3em]
\makebox[17em][l]{$\log e\sin E'$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $4{,}438\,6227_n$\\[.3em]
\end{tabular}
\end{center}

\[
\begin{aligned}
e\sin E&=-31932''{,}14=-8^0\,52'\,12''{,}14\\
e\sin E'&=-27455{,}08=-7\quad37\quad35{,}08
\end{aligned}
\]
\begin{center}Hinc anomalia media\end{center}

\begin{center}
\begin{tabular}{@{}ll@{}}
$\text{pro loco primo}=$ & $329^0\,44'\,27''{,}67$\\[.3em]
$\text{pro secundo}=$ & $334\quad45\quad58{,}73$\\[.3em]
\hline
$\text{Differentia}=$ & $5\quad1\quad31{,}06$\\[.3em]
\end{tabular}
\end{center}

II. In exemplo altero fit $f=31^0\,27'\,38''{,}32$, $\omega=-21'\,50''{,}565$, $l=0{,}086\,3565\,9$, $\log mm=9{,}353\,0651$, $\dfrac{mm}{\frac56+l}$ sive valor approximatus ipsius $h=0{,}245\,1454$; huic in tabula II respondet $\log yy=0{,}172\,2663$, unde deducitur $\dfrac{mm}{yy}=0{,}151\,6347\,7$, $x=0{,}065\,2781\,8$, hinc e tabula III sumitur $\xi=0{,}000\,2531$. Quo valore adhibito prodeunt valores correcti $h=0{,}245\,0779$, $\log yy=0{,}172\,2303$, $\dfrac{mm}{yy}=0{,}151\,6473\,5$, $x=0{,}065\,2907\,6$, $\xi=0{,}000\,2532$. Quodsi cum hoc valore ipsius $\xi$, unica tantum unitate in figura septima a priori div\={e}rso, calculus denuo repeteretur, $h$, $\log yy$, $x$ mutationem sensibilem non acciperent, quamobrem valor inventus ipsius $x$ iam est verus, statimque inde ad determinationem elementorum progredi licet. Cui hic non immoramur, quum nihil ab exemplo praecedente differat.

III. Haud abs re erit, etiam casum alterum ubi $\cos f$ negativus est exemplo illustrare. Sit $v'-v=224^0\,0'\,0''$, sive $f=112^0\,0'\,0''$, $\log r=0{,}139\,4892$, $\log r'=0{,}397\,8794$, $t=206{,}80919$ dies. Hic invenitur $\omega=+4^0\,14'\,43''{,}82$, $L=1{,}894\,2298$, $\log MM=0{,}672\,4333$, valor primus approximatus ipsius $\log H=0{,}646\,7603$, unde per solutionem aequationis $15^*$ obtinetur $Y=1{,}591\,432$, ac dein $x=0{,}037\,037$, cui respondet, in tabula III, $\xi=0{,}000\,0801$. \SourceLeaf{135}Hinc oriuntur valores correcti $\log H=0{,}646\,7931$, $Y=1{,}591\,5107$, $x=0{,}037\,2195$, $\xi=0{,}000\,0809$. Calculo cum hoc valore ipsius $\xi$ denuo repetito prodit $x=0{,}037\,2213$, qui valor, quum $\xi$ inde haud mutata prodeat, nulla amplius correctione indiget. Invenitur dein $\tfrac12 g=11^0\,7'\,25''{,}40$, atque hinc perinde ut in exemplo I

\begin{center}
\begin{tabular}{@{}ll@{}}
$\tfrac12(F-G)=$ & $3^0\,33'\,53''{,}62$\\[.3em]
$\tfrac12(F+G)=$ & $8\quad26\quad6{,}38$\\[.3em]
$F=$ & $12\quad0\quad0{,}00$\\[.3em]
$v=$ & $-100\quad0\quad0{,}00$\\[.3em]
$v'=$ & $+124\quad0\quad0{,}00$\\[.3em]
$G=$ & $4\quad52\quad12{,}76$\\[.3em]
$E=$ & $-17\quad22\quad38{,}04$\\[.3em]
$E'=$ & $+27\quad7\quad3{,}56$\\[.3em]
\end{tabular}
\end{center}

\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[17em][l]{$\log P=\log R\cos\tfrac12\varphi$\hfill .\,.\,.\,.} & $9{,}970\,0508$\\[.3em]
\makebox[17em][l]{$\log Q=\log R\sin\tfrac12\varphi$\hfill .\,.\,.\,.} & $9{,}858\,0553$\\[.3em]
$\tfrac12\varphi=$ & $37^0\,41'\,34''{,}27$\\[.3em]
$\varphi=$ & $75\quad23\quad8{,}54$\\[.3em]
\makebox[17em][l]{$\log R$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $0{,}071\,7097$\\[.3em]
\end{tabular}
\end{center}

\begin{center}\small Ad calculi confirmationem eruitur\end{center}

\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[17em][l]{$\log\dfrac M Y\BareRoot{(-2\cos f)}$\hfill .\,.\,.\,.\,.\,.\,.} & $0{,}071\,7097$\\[.3em]
\end{tabular}
\end{center}

\noindent In orbitis tam excentricis angulus $\varphi$ paullulo exactius computatur per formulam $19^*$, quae in exemplo nostro dat $\varphi=75^0\,23'\,8''{,}57$; excentricitas quoque $e$ maiori praecisione determinatur per formulam $1-2\sin(45^0-\tfrac12\varphi)^2$ quam per $\sin\varphi$; secundum illam fit $e=0{,}967\,6463\,0$.

Per formulam 1 porro invenitur $\log b=0{,}657\,6611$, unde $\log p=0{,}0595967$, $\log a=1{,}255\,7255$, atque logarithmus distantiae in perihelio
\[
\begin{aligned}
{}={}&\log\dfrac p{1+e}=\log(a(1-e))\\
{}={}&\log(b\operatorname{tang}(45^0-\tfrac12\varphi))=9{,}765\,6496.
\end{aligned}
\]

In orbitis tantopere ad parabolae similitudinem vergentibus loco epochae anomaliae mediae assignari solet tempus transitus per perihelium; intervalla inter hoc tempus atque tempora duobus locis propositis respondentia determinari poterunt ex elementis cognitis per methodum in art. 41 traditam, quorum differentia vel summa (prout perihelium vel extra duo loca proposita iacet vel intra), quum consentire debeat cum tempore $t$, calculo confirmando inserviet. — Ceterum numeri huius tertii exempli superstructi erant elementis in exemplo artt. 38 et 43 suppositis, quin adeo istud ipsum exemplum locum nostrum primum suppeditaverat: differentiae leviusculae elementorum hic erutorum unice a limitata praecisione tabularum logarithmicarum et trigonometricarum originem traxerunt.

\par\Needspace{6\baselineskip}\medskip
\SourceLeaf{136}\pdfbookmark[2]{98.}{orig-article-098}
\begin{center}\textbf{98.}\end{center}
Solutio problematis nostri pro ellipsi in praecc. evoluta etiam ad parabolam et hyperbolam transferri posset, considerando parabolam tamquam ellipsin, in qua $a$ et $b$ essent quantitates infinitae, $\varphi=90^0$, tandem $E$, $E'$, $g$, $G=0$; et perinde hyperbolam tamquam ellipsin in qua $a$ esset negativa, atque $b$, $E$, $E'$, $g$, $G$, $\varphi$ imaginariae: malumus tamen his suppositionibus\raisebox{.45ex}{.} abstinere, problemaque pro utroque sectionum conicarum genere seorsim tractare. Analogia insignis inter omnia tria genera sic sponte se manifestabit.

Retinendo in PARABOLA characteres $p$, $v$, $v'$, $F$, $f$, $r$, $r'$, $t$ in eadem significatione in qua supra accepti sunt, habemus e theoria motus parabolici:
\[
\begin{aligned}
\mathrm{1)}\qquad&\BareRoot{\dfrac p{2r}}=\cos\tfrac12(F-f)\\[.7em]
\mathrm{2)}\qquad&\BareRoot{\dfrac p{2r'}}=\cos\tfrac12(F+f)
\end{aligned}
\]
\[
\begin{aligned}
\frac{2kt}{p^{\frac32}}&=\operatorname{tang}\tfrac12(F+f)-\operatorname{tang}\tfrac12(F-f)\\
&\quad+\tfrac13\operatorname{tang}\tfrac12(F+f)^3-\tfrac13\operatorname{tang}\tfrac12(F-f)^3\\[.5em]
&=\{\operatorname{tang}\tfrac12(F+f)-\operatorname{tang}\tfrac12(F-f)\}\\
&\quad\Bigl\{1+\operatorname{tang}\tfrac12(F+f)\operatorname{tang}\tfrac12(F-f)\\
&\qquad+\tfrac13(\operatorname{tang}\tfrac12(F+f)-\operatorname{tang}\tfrac12(F-f))^2\Bigr\}\\[.5em]
&=\frac{2\sin f\,\mathpunct{.}\BareRoot{rr'}}p
\left\{\frac{2\cos f\,\mathpunct{.}\BareRoot{rr'}}p+\frac{4\sin f^2rr'}{3pp}\right\},
\end{aligned}
\]
\noindent unde
\[
\mathrm{3)}\qquad kt=\frac{2\sin f\cos f\,\mathpunct{.}\,rr'}{\BareRoot{p}}+\frac{4\sin f^3(rr')^{\frac32}}{3p^{\frac32}}\mathpunct{\cdot}
\]
\noindent Porro deducitur ex multiplicatione aequationum 1, 2
\[
\mathrm{4)}\qquad \frac p{\BareRoot{rr'}}=\cos F+\cos f,
\]
\noindent nec non ex additione quadratorum
\[
\mathrm{5)}\qquad \frac{p(r+r')}{2rr'}=1+\cos F\cos f.
\]
\noindent Hinc eliminato $\cos F$
\[
\mathrm{6)}\qquad p=\frac{2rr'\sin f^2}{r+r'-2\cos f\,\mathpunct{.}\BareRoot{rr'}}\mathpunct{\cdot}
\]
\noindent Quodsi itaque aequationes 9, $9^*$ art. 88 hic quoque adoptamus, priorem pro \SourceLeaf{137}$\cos f$ positivo, posteriorem pro negativo, habebimus
\[
\begin{aligned}
\mathrm{7)}\qquad&p=\frac{\sin f^2\BareRoot{rr'}}{2l\cos f}\\[.6em]
\mathrm{7^*)}\qquad&p=\frac{\sin f^2\BareRoot{rr'}}{-2L\cos f}\mathpunct{\raisebox{.45ex}{,}}
\end{aligned}
\]
\noindent quibus valoribus in aequatione 3 substitutis, prodibit, retinendo characteres $m$, $M$ in significatione per aequationes 11, $11^*$ art. 88 stabilita,
\[
\begin{aligned}
\mathrm{8)}\qquad&m=l^{\frac12}+\tfrac43l^{\frac32}\\[.5em]
\mathrm{8^*)}\qquad&M=-L^{\frac12}+\tfrac43L^{\frac32}.
\end{aligned}
\]
\noindent Hae aequationes conveniunt cum 12, $12^*$ art. 88, si illic statuatur $g=0$. Hinc colligitur, si duo loci heliocentrici, quibus per parabolam satisfit, ita tractentur, ac si orbita esset elliptica, ex applicatione praeceptorum art. 91 statim resultare debere $x=0$; vice versa facile perspicitur, si per praecepta ista prodeat $x=\mathpunct{\raisebox{.65ex}{.}}0$, orbitam pro ellipsi parabolam evadere, quum per aequationes 1, 16, 17, 19, 20 fiat $b=\infty$, $a=\infty$, $\varphi=90^0$. Determinatio elementorum facillime dein absolvitur. Pro $p$ enim adhiberi poterit vel aequatio 7 art. praesentis, vel aequ. 18 art. 95\footnote{Unde simul patet, $y$ et $Y$ in parabola easdem rationes exprimere ut in ellipsi, v. art. 95.}: pro $F$ autem fit ex aequationibus 1, 2 huius art. $\operatorname{tang}\tfrac12 F=\dfrac{\BareRoot{r'}-\BareRoot{r}}{\BareRoot{r'}+\BareRoot{r}}\operatorname{cotang}\tfrac12 f=\sin2\omega\operatorname{cotang}\tfrac12 f$, si angulus auxiliaris in eadem significatione accipitur, ut in art. 89.

Hacce occasione adhuc observamus, si in aequ. 3 pro $p$ substituatur valor eius ex 6, prodire aequationem satis notam
\[
kt=\tfrac13(r+r'+\cos f\,\mathpunct{.}\BareRoot{rr'})(r+r'-2\cos f\,\mathpunct{.}\BareRoot{rr'})^{\frac12}\BareRoot{2}.
\]

\par\Needspace{6\baselineskip}\medskip
\hypertarget{orig-native-137-article099}{}\pdfbookmark[2]{99.}{orig-article-099}
\begin{center}\textbf{99.}\end{center}
In HYPERBOLA quoque characteres $p$, $v$, $v'$, $f$, $F$, $r$, $r'$, $t$ in significatione eadem retinemus, pro semiaxi maiori $a$ autem, qui hic negativus est, scribemus $-\alpha$; excentricitatem $e$ perinde ut supra art. 21 etc. statuemus $=\dfrac1{\cos\psi}\mathpunct{\cdot}$ Quantitatem auxiliarem illic per $u$ expressam, statuemus pro loco primo $=\dfrac Cc$, pro secundo $=Cc$, unde facile concluditur, $c$ semper esse maiorem quam 1, \SourceLeaf{138}sed ceteris paribus eo minus differre ab 1, quo minus duo loci propositi ab invicem distent. Ex aequationibus in art. 21 evolutis huc transferimus forma paullulum mutata sextam et septimam
\[
\begin{aligned}
\mathrm{1)}\qquad&\cos\tfrac12v=\tfrac12\left(\BareRoot{\dfrac Cc}+\BareRoot{\dfrac cC}\right)\BareRoot{\dfrac{(e-1)\alpha}r}\\[.8em]
\mathrm{2)}\qquad&\sin\tfrac12v=\tfrac12\left(\BareRoot{\dfrac Cc}-\BareRoot{\dfrac cC}\right)\BareRoot{\dfrac{(e+1)\alpha}r}\\[.8em]
\mathrm{3)}\qquad&\cos\tfrac12v'=\tfrac12\left(\BareRoot{Cc}+\BareRoot{\dfrac1{Cc}}\right)\BareRoot{\dfrac{(e-1)\alpha}{r'}}\\[.8em]
\mathrm{4)}\qquad&\sin\tfrac12v'=\tfrac12\left(\BareRoot{Cc}-\BareRoot{\dfrac1{Cc}}\right)\BareRoot{\dfrac{(e+1)\alpha}{r'}}\mathpunct{\cdot}
\end{aligned}
\]
\noindent Hinc statim demanant sequentes:
\[
\begin{aligned}
\mathrm{5)}\qquad&\sin F=\tfrac12\alpha\left(C-\dfrac1C\right)\BareRoot{\dfrac{ee-1}{rr'}}\\[.8em]
\mathrm{6)}\qquad&\sin f=\tfrac12\alpha\left(c-\dfrac1c\right)\BareRoot{\dfrac{ee-1}{rr'}}\\[.8em]
\mathrm{7)}\qquad&\cos F=\left(e\left(c+\dfrac1c\right)-\left(C+\dfrac1C\right)\right)\dfrac\alpha{2\BareRoot{rr'}}\\[.8em]
\mathrm{8)}\qquad&\cos f=\left(e\left(C+\dfrac1C\right)-\left(c+\dfrac1c\right)\right)\dfrac\alpha{2\BareRoot{rr'}}\mathpunct{\cdot}
\end{aligned}
\]
\noindent Porro fit per aequ. X art. 21
\[
\begin{aligned}
\frac r\alpha&=\tfrac12e\left(\frac Cc+\frac cC\right)-1\\[.6em]
\frac{r'}\alpha&=\tfrac12e\left(Cc+\frac1{Cc}\right)-1,
\end{aligned}
\]
\noindent atque hinc
\[
\begin{aligned}
\mathrm{9)}\qquad&\frac{r'-r}\alpha=\tfrac12e\left(C-\frac1C\right)\left(c-\frac1c\right)\\[.6em]
\mathrm{10)}\qquad&\frac{r'+r}\alpha=\tfrac12e\left(C+\frac1C\right)\left(c+\frac1c\right)-2.
\end{aligned}
\]
\noindent Haec aequatio 10 cum 8 combinata praebet
\[
\mathrm{11)}\qquad\alpha=\frac{r'+r-\left(c+\dfrac1c\right)\cos f\,\mathpunct{.}\BareRoot{rr'}}{\tfrac12\left(c-\dfrac1c\right)^2}\mathpunct{\cdot}
\]
\noindent Statuendo itaque perinde ut in ellipsi $\dfrac{\BareRoot{\dfrac{r'}r}+\BareRoot{\dfrac r{r'}}}{2\cos f}=1+2l$, vel $=1-2L$, \SourceLeaf{139}prout $\cos f$ est positivus vel negativus, fit
\[
\begin{aligned}
\mathrm{12)}\qquad&\alpha=\frac{8\left(l-\tfrac14\left(\BareRoot c-\BareRoot{\dfrac1c}\right)^2\right)\cos f\,\mathpunct{.}\BareRoot{rr'}}{\left(c-\dfrac1c\right)^2}\\[1em]
\mathrm{12^*)}\qquad&\alpha=\frac{-8\left(L+\tfrac14\left(\BareRoot c-\BareRoot{\dfrac1c}\right)^2\right)\cos f\,\mathpunct{.}\BareRoot{rr'}}{\left(c-\dfrac1c\right)^2}\mathpunct{\cdot}
\end{aligned}
\]
\noindent Computus quantitatis $l$ vel $L$ hic perinde ut in ellipsi adiumento anguli auxiliaris $\omega$ instituetur. Denique fit ex aequatione XI art. 22 (accipiendo logarithmos hyperbolicos)
\[
\begin{aligned}
\frac{kt}{\alpha^{\frac32}}&=\tfrac12e\left(Cc-\frac1{Cc}-\frac Cc+\frac cC\right)-\log Cc+\log\frac Cc\\[.6em]
&=\tfrac12e\left(C+\frac1C\right)\left(c-\frac1c\right)-2\log c
\end{aligned}
\]
\noindent sive eliminata $C$ adiumento aequationis 8
\[
\frac{kt}{\alpha^{\frac32}}=\frac{\left(c-\dfrac1c\right)\cos f\,\mathpunct{.}\BareRoot{rr'}}\alpha\mathpunct{\raisebox{-1ex}{.}}+\tfrac12\left(cc-\frac1{cc}\right)-2\log c.
\]
\noindent In hac aequatione pro $\alpha$ substituimus valorem eius ex 12, $12^*$; dein characterem $m$ vel $M$ in eadem significatione, quam formulae 11, $11^*$ art. 88 assignant, introducimus; tandemque brevitatis gratia scribimus
\[
\begin{gathered}
\tfrac14\left(\BareRoot c-\BareRoot{\frac1c}\right)^2=z,\\[.6em]
\frac{cc-\dfrac1{cc}-4\log c}{\tfrac14\left(c-\dfrac1c\right)^3}=Z,
\end{gathered}
\]
\noindent quo facto oriuntur aequationes
\[
\begin{aligned}
\mathrm{13)}\qquad&m=(l-z)^{\frac12}+(l-z)^{\frac32}Z\\[.6em]
\mathrm{13^*)}\qquad&M=-(L+z)^{\frac12}+(L+z)^{\frac32}Z,
\end{aligned}
\]
\noindent quae unicam incognitam $z$ implicant, quum manifesto sit $Z$ functio ipsius $z$ per formulam sequentem expressa
\[
Z=\frac{(1+2z)\BareRoot{(z+zz)}-\log(\BareRoot{1+z}+\BareRoot z)}{2(z+zz)^{\frac32}}\mathpunct{\cdot}
\]

\par\Needspace{6\baselineskip}\medskip
\SourceLeaf{140}\pdfbookmark[2]{100.}{orig-article-100}
\begin{center}\textbf{100.}\end{center}
In solvenda aequatione 13 vel $13^*$ eum casum primo seorsim considerabimus, ubi $z$ obtinet valorem haud magnum, ita ut $Z$ per seriem secundum potestates ipsius $z$ progredientem celeriterque convergentem exprimi possit. Iam fit
\[
\begin{gathered}
(1+2z)\BareRoot{(z+zz)}=z^{\frac12}+\tfrac52z^{\frac32}+\tfrac78z^{\frac52}-\cdots,\\[.5em]
\log(\BareRoot{(1+z)}+\BareRoot z)=z^{\frac12}-\tfrac16z^{\frac32}+\tfrac3{40}z^{\frac52}-\cdots,
\end{gathered}
\]
\noindent adeoque numerator ipsius $Z=\tfrac83z^{\frac32}+\tfrac45z^{\frac52}-\cdots$; denominator autem fit $=2z^{\frac32}+3z^{\frac52}+\cdots$, unde $Z=\tfrac43-\tfrac85z+\cdots$. Ut legem progressionis detegamus, differentiamus aequationem
\[
2(z+zz)^{\frac32}Z=(1+2z)\BareRoot{(z+zz)}-\log(\BareRoot{(1+z)}+\BareRoot z),
\]
\noindent unde prodit omnibus rite reductis
\[
2(z+zz)^{\frac32}\frac{\mathrm dZ}{\mathrm dz}+3Z(1+2z)\BareRoot{(z+zz)}=4\BareRoot{(z+zz)}
\]
\noindent sive
\[
(2z+2zz)\frac{\mathrm dZ}{\mathrm dz}=4-(3+6z)Z,
\]
\noindent unde simili ratione ut in art. 90 deducitur
\[
\begin{aligned}
Z={}&\tfrac43-\frac{4\mathpunct{.}6}{3\mathpunct{.}5}z+\frac{4\mathpunct{.}6\mathpunct{.}8}{3\mathpunct{.}5\mathpunct{.}7}zz\\[.5em]
&-\frac{4\mathpunct{.}6\mathpunct{.}\overset{\mkern2mu .}{8}\mathpunct{.}10}{3\mathpunct{.}5\mathpunct{.}7\mathpunct{.}9}z^3+\frac{4\mathpunct{.}6\mathpunct{.}8\mathpunct{.}10\mathpunct{.}12}{3\mathpunct{.}5\mathpunct{.}7\mathpunct{.}9\mathpunct{.}11}z^4-\text{etc.}
\end{aligned}
\]
\noindent Patet itaque, $Z$ prorsus eodem modo a $-z$ pendere, ut supra in ellipsi $X$ ab $x$: quamobrem si statuimus
\[
Z=\frac1{\tfrac34+\tfrac9{10}(z+\zeta)}\mathpunct{\raisebox{.45ex}{,}}
\]
\noindent determinabitur etiam $\zeta$ perinde per $-z$ ut supra $\xi$ per $x$, ita ut habeatur
\[
\mathrm{14)}\qquad\zeta=\cfrac{\tfrac2{35}zz}{1-\tfrac2{35}z+\cfrac{\tfrac{40}{63}z}{1+\cfrac{\tfrac4{99}z}{1+\cfrac{\tfrac{70}{143}z}{1+\text{etc.}}}}}
\]
\noindent sive
\[
\zeta=\cfrac{\tfrac2{35}zz}{1+\tfrac{18}{35}z+\cfrac{\tfrac4{63}z}{1+\cfrac{\tfrac{40}{99}z}{1+\cfrac{\tfrac{18}{143}z}{1+\text{etc.}}}}}
\]
\noindent\SourceLeaf{141}Hoc modo computati sunt valores ipsius $\zeta$ pro $z=0$ usque ad $z=0{,}3$ per singulas partes millesimas, quos columna tertia tabulae III exhibet.

\par\Needspace{6\baselineskip}\medskip
\hypertarget{orig-native-141-article101}{}\pdfbookmark[2]{101.}{orig-article-101}
\begin{center}\textbf{101.}\end{center}
Introducendo quantitatem $\zeta$ statuendoque $\BareRoot{(l-z)}=\dfrac my$ vel $\BareRoot{(L+z)}=\dfrac MY$, nec non
\[
\mathrm{15)}\qquad\frac{mm}{\tfrac56+l+\zeta}=h
\]
\noindent vel
\[
\mathrm{15^*)}\qquad\frac{MM}{L-\tfrac56-\zeta}=H,
\]
\noindent aequationes 13, $13^*$ hancce formam induunt
\[
\begin{aligned}
\mathrm{16)}\qquad&\frac{(y-1)yy}{y+\tfrac19}=h\\[.6em]
\mathrm{16^*)}\qquad&\frac{(Y+1)YY}{Y-\tfrac19}=H,
\end{aligned}
\]
\noindent adeoque omnino identicae fiunt cum iis ad quas in ellipsi perventum est (15, $15^*$ art. 91). Hinc igitur, quatenus $h$ vel $H$ pro cognita haberi potest, $y$ vel $Y$ deduci poterit, ac dein erit
\[
\begin{aligned}
\mathrm{17)}\qquad&z=l-\frac{mm}{yy}\\[.6em]
\mathrm{17^*)}\qquad&z=\frac{MM}{YY}-L.
\end{aligned}
\]
\noindent Ex his colligitur, omnes operationes supra pro ellipsi praescriptas perinde etiam pro hyperbola valere, donec e valore approximato ipsius $h$ vel $H$ eruta fuerit quantitas $y$ vel $Y$; dein vero quantitas $\dfrac{mm}{yy}-l$ vel $L-\dfrac{MM}{YY}$, quae in ellipsi positiva evadere debebat, in parabolaque $=0$, fieri debet negativa in hyperbola: hoc itaque criterio genus sectionis conicae definietur. Ex inventa $z$ tabula nostra dabit $\zeta$, hinc orietur valor correctus ipsius $h$ vel $H$, cum quo calculus repetendus est, donec omnia ex asse conspirent.
\par
Postquam valor verus ipsius $z$ inventus est, $c$ inde per formulam $c=1+2z+2\BareRoot{(z+zz)}$ derivari posset, sed praestat, etiam ad usus sequentes, angulum auxiliarem $n$ introducere, per aequationem $\operatorname{tang}2n=2\BareRoot{(z+zz)}$ determinandum; hinc fiet $c=\operatorname{tang}2n+\BareRoot{(1+\operatorname{tang}2n^2)}=\operatorname{tang}(45^0+n)$.

\par\Needspace{6\baselineskip}\medskip
\SourceLeaf{142}\pdfbookmark[2]{102.}{orig-article-102}
\begin{center}\textbf{102.}\end{center}
Quum in hyperbola perinde ut in ellipsi $y$ necessario esse debeat positiva, solutio aequationis 16 hic quoque ambiguitati obnoxia esse nequit\footnote{Vix opus erit monere, tabulam nostram II in hyperbola perinde ut in ellipsi ad solutionem huius aequationis adhiberi posse, quamdiu $h$ ipsius limites non egrediatur.}: sed respectu aequationis $16^*$ hic paullo aliter ratiocinandum est quam in ellipsi. Ex aequationum theoria facile demonstratur, pro valore positivo ipsius $H$\HistoricalNoteDoubleUnbracketed{Quantitas $H$ manifesto fieri nequit negativa, nisi fuerit $\zeta>\tfrac16$; tali autem valori ipsius $\zeta$ responderet valor ipsius $z$ maior quam $2{,}684$, adeoque limites huius methodi longe egrediens.} hanc aequationem (siquidem ullam radicem realem positivam habeat) cum una radice negativa duas positivas habere, quae vel ambae aequales erunt puta $=\tfrac16\BareRoot5-\tfrac16=0{,}20601$, vel altera hoc limite maior altera minor. Iam in problemate nostro (suppositioni superstructo, $z$ esse quantitatem haud magnam, saltem non maiorem quam $0{,}3$, ne tabulae tertiae usu destituamur) necessario semper radicem maiorem accipiendam esse sequenti modo demonstramus. Si in aequatione $13^*$ pro $M$ substituitur $Y\BareRoot{(L+z)}$, prodit
\[
Y+1=(L+z)Z>(1+z)Z,
\]
\noindent sive
\[
Y>\tfrac13-\frac4{3\mathpunct{.}5}z+\frac{4\mathpunct{.}6}{3\mathpunct{.}5\mathpunct{.}7}zz-\frac{4\mathpunct{.}6\mathpunct{.}8}{3\mathpunct{.}5\mathpunct{.}7\mathpunct{.}9}z^3+\text{etc.},
\]
\noindent unde facile concluditur, pro valoribus tam parvis ipsius $z$, quales hic supponimus, semper fieri debere $Y>0{,}20601$. Revera calculo facto invenimus, ut $(1+z)Z$ huic limiti aequalis fiat, esse debere $z=0{,}79858$: multum vero abest, quin methodum nostram ad tantos valores ipsius $z$ extendere velimus.

\par\Needspace{6\baselineskip}\medskip
\hypertarget{orig-native-142-article103}{}\pdfbookmark[2]{103.}{orig-article-103}
\begin{center}\textbf{103.}\end{center}
Quoties $z$ valorem maiorem obtinet, tabulae III limites egredientem, aequationes 13, $13^*$ tuto semper ac commode in forma sua non mutata tentando solventur, et quidem ob rationes iis similes quas in art. 94 pro ellipsi exposuimus. In tali casu elementa orbitae obiter saltem cognita esse supponere \SourceLeaf{143}licet: tum vero valor approximatus ipsius $n$ statim habetur per formulam $\operatorname{tang}2n=\dfrac{\sin f\mathpunct{.}\BareRoot{rr'}}{\alpha\BareRoot{(ee-1)}}$, quae sponte demanat ex aequatione 6 art. 99. Ex $n$ autem habebitur $z$ per formulam $z=\dfrac{1-\cos2n}{2\cos2n}=\dfrac{\sin n^2}{\cos2n}$, et ex valore approximato ipsius $z$ paucis tentaminibus derivabitur ille, qui aequationi 13 vel $13^*$ ex asse satisfacit. Possunt quoque illae aequationes in hac forma exhiberi
\[
\begin{aligned}
m={}&\left(l-\frac{\sin n^2}{\cos2n}\right)^{\frac12}\\[.6em]
&+2\left(l-\frac{\sin n^2}{\cos2n}\right)^{\frac32}\frac{\dfrac{\operatorname{tang}2n}{\cos2n}-\log\operatorname{hyp}\operatorname{tang}(45^0+n)}{\operatorname{tang}2n^3}
\end{aligned}
\]
\[
\begin{aligned}
M={}&-\left(L+\frac{\sin n^2}{\cos2n}\right)^{\frac12}\\[.6em]
&+2\left(L+\frac{\sin n^2}{\cos2n}\right)^{\frac32}\frac{\dfrac{\operatorname{tang}2n}{\cos2n}-\log\operatorname{hyp}\operatorname{tang}(45^0+n)}{\operatorname{tang}2n^3}
\end{aligned}
\]
\noindent atque sic, neglecta $z$, statim valor verus ipsius $n$ erui.

\par\Needspace{6\baselineskip}\medskip
\hypertarget{orig-native-143-article104}{}\pdfbookmark[2]{104.}{orig-article-104}
\begin{center}\textbf{104.}\end{center}
Superest, ut ex $z$, $n$ vel $c$ elementa ipsa determinemus. Statuendo
\[
\alpha\BareRoot{(ee-1)}=\beta,
\]
\noindent habebitur ex aequatione 6 art. 99
\[
\mathrm{18)}\qquad\beta=\frac{\sin f\mathpunct{.}\BareRoot{rr'}}{\operatorname{tang}2n}\mathpunct{\cdot}
\]
\noindent Combinando hanc formulam cum 12, $12^*$ art. 99, eruitur
\[
\begin{aligned}
\mathrm{19)}\qquad&\BareRoot{(ee-1)}=\operatorname{tang}\psi=\frac{\operatorname{tang}f\operatorname{tang}2n}{2(l-z)}\\[.6em]
\mathrm{19^*)}\qquad&\operatorname{tang}\psi=-\frac{\operatorname{tang}f\operatorname{tang}2n}{2(L+z)},
\end{aligned}
\]
\noindent unde excentricitas commode atque exacte computatur; ex $\beta$ et $\BareRoot{(ee-1)}$ prodibit per divisionem $\alpha$, per multiplicationem $p$, ita ut sit
\[
\begin{aligned}
\alpha&=\frac{2(l-z)\cos f\mathpunct{.}\BareRoot{rr'}}{\operatorname{tang}2n^2}
=\frac{2mm\cos f\mathpunct{.}\BareRoot{rr'}}{yy\operatorname{tang}2n^2}\\[.7em]
&=\frac{kktt}{4yyrr'\cos f^2\operatorname{tang}2n^2}\\[.7em]
&=\frac{-2(L+z)\cos f\mathpunct{.}\BareRoot{rr'}}{\operatorname{tang}2n^2}
=\frac{-2MM\cos f\mathpunct{.}\BareRoot{rr'}}{YY\operatorname{tang}2n^2}\\[.7em]
&=\frac{kktt}{4YYrr'\cos f^2\operatorname{tang}2n^2}
\end{aligned}
\]
\[
\begin{aligned}
p&=\frac{\sin f\mathpunct{.}\operatorname{tang}f\mathpunct{.}\BareRoot{rr'}}{2(l-z)}
=\frac{yy\sin f\mathpunct{.}\operatorname{tang}f\mathpunct{.}\BareRoot{rr'}}{2mm}\\[.7em]
&=\left(\frac{yrr'\sin2f}{kt}\right)^2\\[.7em]
&=\frac{-\sin f\mathpunct{.}\operatorname{tang}f\mathpunct{.}\BareRoot{rr'}}{2(L+z)}
=\frac{-YY\sin f\mathpunct{.}\operatorname{tang}f\mathpunct{.}\BareRoot{rr'}}{2MM}\\[.7em]
&=\left(\frac{Yrr'\sin2f}{kt}\right)^2\mathpunct{\cdot}
\end{aligned}
\]
\noindent\SourceLeaf{144}Expressio tertia et sexta pro $p$, quae omnino identicae sunt cum formulis 18, $18^*$ art. 95, ostendunt, ea quae illic de significatione quantitatum $y$, $Y$ tradita sunt, etiam pro hyperbola valere.
\par
E combinatione aequationum 6, 9 art. 99 deducitur
\[
(r'-r)\BareRoot{\frac{ee-1}{rr'}}=e\sin f\mathpunct{.}\left(C-\frac1C\right);
\]
\noindent introducendo itaque $\psi$ et $\omega$, statuendoque $C=\operatorname{tang}(45^0+N)$, fit
\[
\mathrm{20)}\qquad\operatorname{tang}2N=\frac{2\sin\psi\operatorname{tang}2\omega}{\sin f\cos2\omega}\mathpunct{\cdot}
\]
\noindent Invento hinc $C$, habebuntur valores quantitatis in art. 21 per $u$ expressae pro utroque loco; dein fiet per aequationem III art. 21
\[
\begin{aligned}
\operatorname{tang}\tfrac12v&=\frac{C-c}{(C+c)\operatorname{tang}\tfrac12\psi}\\[.6em]
\operatorname{tang}\tfrac12v'&=\frac{Cc-1}{(Cc+1)\operatorname{tang}\tfrac12\psi}
\end{aligned}
\]
\noindent sive introducendo pro $C$, $c$ angulos $N$, $n$
\[
\begin{aligned}
\mathrm{21)}\qquad&\operatorname{tang}\tfrac12v=\frac{\sin(N-n)}{\cos(N+n)\operatorname{tang}\tfrac12\psi}\\[.6em]
\mathrm{22)}\qquad&\operatorname{tang}\tfrac12v'=\frac{\sin(N+n)}{\cos(N-n)\operatorname{tang}\tfrac12\psi}\mathpunct{\cdot}
\end{aligned}
\]
\noindent Hinc determinabuntur anomaliae verae $v$, $v'$, quarum differentia cum $2f$ comparata simul calculo confirmando inserviet.
\par
Denique per formulam XI art. 22 facile deducitur, intervallum temporis a perihelio usque ad tempus loco primo respondens esse
\[
=\frac{\alpha^{\frac32}}k\left\{\frac{2e\cos(N+n)\sin(N-n)}{\cos2N\cos2n}-\log\operatorname{hyp}\frac{\operatorname{tang}(45^0+N)}{\operatorname{tang}(45^0+n)}\right\}
\]
\noindent et perinde intervallum temporis a perihelio usque ad tempus loco secundo respondens
\[
=\frac{\alpha^{\frac32}}k\left\{\begin{aligned}&\frac{2e\cos(N-n)\sin(N+n)}{\cos2N\cos2n}\\[.5em]&-\log\operatorname{hyp}\operatorname{tang}(45^0+N)\operatorname{tang}(45^0+n)\end{aligned}\right\}.
\]
\noindent Si itaque tempus primum statuitur $=T-\tfrac12t$, adeoque secundum $=T+\tfrac12t$, fit
\[
\mathrm{23)}\qquad T=\frac{\alpha^{\frac32}}k\left\{\frac{e\operatorname{tang}2N}{\cos2n}-\log\operatorname{hyp}\operatorname{tang}(45^0+N)\right\},
\]
\noindent\SourceLeaf{145}unde tempus transitus per perihelium innotescet; denique
\[
\mathrm{24)}\qquad t=\frac{2\alpha^{\frac32}}k\left\{\frac{e\operatorname{tang}2n}{\cos2N}-\log\operatorname{hyp}\operatorname{tang}(45^0+n)\right\},
\]
\noindent quae aequatio, si placet, ad ultimam calculi confirmationem adhiberi potest.

\par\Needspace{6\baselineskip}\medskip
\hypertarget{orig-native-145-article105}{}\pdfbookmark[2]{105.}{orig-article-105}
\begin{center}\textbf{105.}\end{center}
Ad illustrationem horum praeceptorum exemplum e duobus locis in artt. 23, 24, 26, 46 secundum eadem elementa hyperbolica calculatis conficiemus. Sit itaque $v'-v=48^0\,12'\,0''$ sive $f=24^0\,6'\,0''$, $\log r=0{,}033\,3585$, $\log r'=0{,}200\,8541$, $t=51{,}49788$ dies. Hinc invenitur $\omega=2^0\,45'\,28''{,}47$, $l=0{,}057\,9603\,9$, $\frac{mm}{\tfrac56+l}$ sive valor approximatus ipsius $h=0{,}064\,4371$; hinc, per tabulam II, $\log yy=0{,}056\,0848$, $\frac{mm}{yy}=0{,}050\,4745\,4$, $z=0{,}007\,4858\,5$, cui in tabula III respondet $\zeta=0{,}000\,0032$. Hinc fit valor correctus ipsius $h=0{,}064\,4369\,1$, $\log yy=0{,}056\,0846$, $\frac{mm}{yy}=0{,}050\,4745\,6$, $z=0{,}007\,4858\,3$, qui valores, quum $\zeta$ inde non mutetur, nulla amplius correctione opus habent. Iam calculus elementorum ita se habet:

\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[17em][l]{$\log z$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $7{,}874\,2399$\\[.3em]
\makebox[17em][l]{$\log(1+z)$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $0{,}003\,2389$\\[.3em]
\hline
\makebox[17em][l]{$\log\BareRoot{(z+zz)}$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $8{,}938\,7394$\\[.3em]
\makebox[17em][l]{$\log2$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $0{,}301\,0300$\\[.3em]
\hline
\makebox[17em][l]{$\log\operatorname{tang}2n$\hfill ,\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $9{,}239\,7694$\\[.3em]
$2n=$ & $9^0\,51'\,11''{,}816$\\[.3em]
$n=$ & $4\quad55\quad35{,}908$\\[.3em]
\end{tabular}
\end{center}

\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[17em][l]{$\log\operatorname{tang}f$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $9{,}650\,6199$\\[.3em]
\makebox[17em][l]{$\log\tfrac12\operatorname{tang}2n$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $8{,}938\,7394$\\[.3em]
\makebox[17em][l]{$\mathrm{C.}\log(l-z)$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $1{,}296\,9275$\\[.3em]
\hline
\makebox[17em][l]{$\log\operatorname{tang}\psi$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $9{,}886\,2868$\\[.3em]
$\psi=$ & $37^0\,34'\,59''{,}77$\\[.3em]
(esse deberet $=$ & $37\quad35\quad0$)\\[.3em]
\end{tabular}
\end{center}

\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[17em][l]{$\log\sin f$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $9{,}611\,0118$\\[.3em]
\makebox[17em][l]{$\log\BareRoot{rr'}$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $0{,}117\,1063$\\[.3em]
\makebox[17em][l]{$\mathrm{C.}\log\operatorname{tang}2n$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $0{,}760\,2306$\\[.3em]
\hline
\makebox[17em][l]{$\log\beta$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $0{,}488\,3487$\\[.3em]
\makebox[17em][l]{$\log\operatorname{tang}\psi$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $9{,}886\,2868$\\[.3em]
\hline
\makebox[17em][l]{$\log\alpha$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $0{,}602\,0619$\\[.3em]
\makebox[17em][l]{$\log p$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $0{,}374\,6355$\\[.3em]
\makebox[17em][l]{(esse deberent\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $0{,}602\,0600$\\[.3em]
\makebox[17em][l]{\hspace{2em}atque\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $0{,}374\,6356$)\\[.3em]
\end{tabular}
\end{center}

\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[17em][l]{$\mathrm{C.}\log\tfrac12\sin f$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $0{,}690\,0182$\\[.3em]
\makebox[17em][l]{$\log\operatorname{tang}2\omega$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $8{,}984\,8318$\\[.3em]
\makebox[17em][l]{$\mathrm{C.}\log\cos2\omega$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $0{,}002\,0156$\\[.3em]
\makebox[17em][l]{$\log\sin\psi$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $9{,}785\,2685$\\[.3em]
\hline
\makebox[17em][l]{$\log\operatorname{tang}2N$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $9{,}462\,1341$\\[.3em]
$2N=$ & $16^0\,9'\,46''{,}253$\\[.3em]
$N=$ & $8\quad4\quad53{,}127$\\[.3em]
$N-n=$ & $3\quad9\quad17{,}219$\\[.3em]
$N+n=$ & $13\quad0\quad29{,}035$\\[.3em]
\end{tabular}
\end{center}

\noindent\SourceLeaf{146}

\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[17em][l]{$\log\sin(N-n)$\hfill .\,.\,.\,.\,.\,.\,.\,.} & $8{,}740\,6274$\\[.3em]
\makebox[17em][l]{$\mathrm{C.}\log\cos(N+n)$\hfill .\,.\,.\,.\,.\,.} & $0{,}011\,2902$\\[.3em]
\makebox[17em][l]{$\log\cot\tfrac12\psi$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $0{,}468\,1829$\\[.3em]
\hline
\makebox[17em][l]{$\log\operatorname{tang}\tfrac12v$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $9{,}220\,1005$\\[.3em]
$\tfrac12v=$ & $9^0\,25'\,29''{,}97$\\[.3em]
$v=$ & $18\quad50\quad59{,}94$\\[.3em]
(esse deberet & $18\quad51\quad0$)\\[.3em]
\end{tabular}
\end{center}

\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[17em][l]{$\log\sin(N+n)$\hfill .\,.\,.\,.\,.\,.\,.\,.} & $9{,}352\,3527$\\[.3em]
\makebox[17em][l]{$\mathrm{C.}\log\cos(N-n)$\hfill .\,.\,.\,.\,.\,.} & $0{,}000\,6587$\\[.3em]
\makebox[17em][l]{$\log\cot\tfrac12\psi$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $0{,}468\,1829$\\[.3em]
\hline
\makebox[17em][l]{$\log\operatorname{tang}\tfrac12v'$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $9{,}821\,1943$\\[.3em]
$\tfrac12v'=$ & $33^0\,31'\,29''{,}93$\\[.3em]
$v'=$ & $67\quad2\quad59{,}86$\\[.3em]
(esse deberet & $67\quad3\quad0$)\\[.3em]
\end{tabular}
\end{center}

\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[17em][l]{$\log e$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $0{,}101\,0184$\\[.3em]
\makebox[17em][l]{$\log\operatorname{tang}2N$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $9{,}462\,1341$\\[.3em]
\makebox[17em][l]{$\mathrm{C.}\log\cos2n$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.} & $0{,}006\,4539$\\[.3em]
\hline
 & $9{,}569\,6064$\\[.3em]
numerus $=$ & $0{,}371\,1986\,3$\\[.3em]
$\log\operatorname{hyp}\operatorname{tang}(45^0+N)=$ & $0{,}285\,9125\,1$\\[.3em]
\hline
Differentia $=$ & $0{,}085\,2861\,2$\\[.3em]
\makebox[17em][l]{$\log$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $8{,}930\,8783$\\[.3em]
\makebox[17em][l]{$\tfrac32\log\alpha$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $0{,}903\,0928$\\[.3em]
\makebox[17em][l]{$\mathrm{C.}\log k$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $1{,}764\,4186$\\[.3em]
\hline
\makebox[17em][l]{$\log T$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $1{,}598\,3897$\\[.3em]
$T=$ & $39{,}66338$\\[.3em]
\end{tabular}
\end{center}

\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[17em][l]{$\log e$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $0{,}101\,0184$\\[.3em]
\makebox[17em][l]{$\log\operatorname{tang}2n$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $9{,}239\,7694$\\[.3em]
\makebox[17em][l]{$\mathrm{C.}\log\cos2N$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.} & $0{,}017\,5142$\\[.3em]
\hline
 & $9{,}358\,3020$\\[.3em]
numerus $=$ & $0{,}228\,1928\,4$\\[.3em]
$\log\operatorname{hyp}\operatorname{tang}(45^0+n)=$ & $0{,}172\,8262\,1$\\[.3em]
\hline
Differentia $=$ & $0{,}055\,3666\,3$\\[.3em]
\makebox[17em][l]{$\log$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $8{,}743\,2480$\\[.3em]
\makebox[17em][l]{$\tfrac32\log\alpha$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $0{,}903\,0928$\\[.3em]
\makebox[17em][l]{$\mathrm{C.}\log k$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $1{,}764\,4186$\\[.3em]
\makebox[17em][l]{$\log2$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $0{,}301\,0300$\\[.3em]
\hline
\makebox[17em][l]{$\log t$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $1{,}711\,7894$\\[.3em]
$t=$ & $51{,}49788$\\[.3em]
\end{tabular}
\end{center}

\noindent Distat itaque transitus per perihelium a tempore loco primo respondente $13{,}91444$ diebus, a tempore loco secundo respondente $65{,}41232$ diebus. — Ceterum differentias exiguas elementorum hic erutorum ab iis, secundum quae loco proposita calculata fuerant, tabularum praecisioni limitatae tribuere oportet.

\par\Needspace{6\baselineskip}\medskip
\hypertarget{orig-native-146-article106}{}\pdfbookmark[2]{106.}{orig-article-106}
\begin{center}\textbf{106.}\end{center}
In tractatu de relationibus maxime insignibus ad motum corporum coelestium in sectionibus conicis spectantibus silentio praeterire non possumus expressionem elegantem temporis per semiaxem maiorem, summam $r+r'$ atque chordam duo loca iungentem. Haec formula pro parabola quidem primo \SourceLeaf{147}ab ill. \textsc{Euler} inventa esse videtur (Miscell. Berolin. T. VII p. 20), qui tamen eam in posterum neglexit, neque etiam ad ellipsin et hyperbolam extendit: errant itaque, qui formulam clar. \textsc{Lambert} tribuunt, etiamsi huic geometrae meritum, hanc expressionem oblivione sepultam proprio marte eruisse et ad reliquas sectiones conicas ampliavisse, non possit denegari. Quamquam hoc argumentum a pluribus geometris iam tractatum sit, tamen lectores attenti expositionem sequentem haud superfluam agnoscent. A motu elliptico initium facimus.
\par
Ante omnia observamus, angulum circa Solem descriptum $2f$ (art. 88, unde reliqua quoque signa desumimus) infra $360^0$ supponi posse; patet enim, si iste angulus 360 gradibus augeatur, tempus una revolutione sive $\dfrac{a^{\frac32}\mathpunct{.}360^0}{k}=a^{\frac32}\times365{,}25$ diebus crescere. Iam si chordam per $\rho$ denotamus, manifestum est fieri
\[
\rho\rho=(r'\cos v'-r\cos v)^2+(r'\sin v'-r\sin v)^2
\]
\noindent adeoque per aequationes VIII, IX art. 8
\[
\begin{aligned}
\rho\rho&=aa(\cos E'-\cos E)^2+aa\cos\varphi^2(\sin E'-\sin E)^2\\[.6em]
&=4aa\sin g^2(\sin G^2+\cos\varphi^2\cos G^2)\\[.6em]
&=4aa\sin g^2(1-ee\cos G^2).
\end{aligned}
\]
\noindent Introducamus angulum auxiliarem $h$ talem, ut sit $\cos h=e\cos G$; simul, quo omnis ambiguitas tollatur, supponemus, $h$ accipi inter 0 et $180^0$, unde $\sin h$ erit quantitas positiva. Quoniam itaque etiam $g$ inter eosdem limites iacet (si enim $2g$ ad $360^0$ vel ultra ascenderet, motus circa Solem revolutionem integram attingeret vel superaret), ex aequatione praecedente sponte sequitur
\[
\rho=2a\sin g\sin h,
\]
\noindent siquidem chorda tamquam quantitas positiva consideratur. Quum porro habeatur
\[
r+r'=2a(1-e\cos g\cos G)=2a(1-\cos g\cos h),
\]
\noindent patet, si statuatur $h-g=\delta$, $h+g=\varepsilon$, fieri
\[
\begin{aligned}
\mathrm{1)}\qquad&r+r'-\rho=2a(1-\cos\delta)=4a\sin\tfrac12\delta^2\\[.6em]
\mathrm{2)}\qquad&r+r'+\rho=2a(1-\cos\varepsilon)=4a\sin\tfrac12\varepsilon^2.
\end{aligned}
\]
\par
Denique habetur
\[
kt=a^{\frac32}(2g-2e\sin g\cos G)=a^{\frac32}(2g-2\sin g\cos h),
\]
\noindent\SourceLeaf{148}sive
\[
\mathrm{3)}\qquad kt=a^{\frac32}(\varepsilon-\sin\varepsilon-(\delta-\sin\delta)).
\]
\par
Determinari poterunt itaque, secundum aequationes 1, 2, anguli $\delta$ et $\varepsilon$ ex $r+r'$, $\rho$ et $a$: quamobrem ex iisdem quantitatibus determinabitur, secundum aequationem 3, tempus $t$. Si magis placet, haec formula ita exhiberi potest:
\[
\begin{aligned}
kt=a^{\frac32}\Biggl\{&\operatorname{arc}\cos\frac{2a-(r+r')-\rho}{2a}\\[.6em]
&-\sin\operatorname{arc}\cos\frac{2a-(r+r')-\rho}{2a}\\[.6em]
&-\operatorname{arc}\cos\frac{2a-(r+r')+\rho}{2a}\\[.6em]
&+\sin\operatorname{arc}\cos\frac{2a-(r+r')+\rho}{2a}\Biggr\}\mathpunct{\cdot}
\end{aligned}
\]
\noindent Sed in determinatione angulorum $\delta$, $\varepsilon$ per cosinus suos ambiguitas remanet, quam propius considerare oportet. Sponte quidem patet, $\delta$ iacere debere inter $-180^0$ et $+180^0$, atque $\varepsilon$ inter 0 et $360^0$: sed sic quoque uterque angulus determinationem duplicem, adeoque tempus resultans quadruplicem admittere videtur. Attamen ex aequatione 5 art. 88 habemus
\[
\cos f\mathpunct{.}\BareRoot{rr'}=a(\cos g-\cos h)=2a\sin\tfrac12\delta\sin\tfrac12\varepsilon:
\]
\noindent iam $\sin\tfrac12\varepsilon$ necessario fit quantitas positiva, unde concludimus, $\cos f$ et $\sin\tfrac12\delta$ necessario eodem signo affectos esse, adeoque $\delta$ inter 0 et $180^0$ vel inter $-180^0$ et 0 accipiendum esse, prout $\cos f$ positivus fuerit vel negativus, i. e. prout motus heliocentricus $2f$ fuerit infra vel supra $180^0$. Ceterum sponte patet, pro $2f=180^0$ necessario esse debere $\delta=0$. Hoc itaque modo $\delta$ plene determinatus est. At determinatio anguli $\varepsilon$ necessario ambigua manet, ita ut semper pro tempore \textit{duo} valores prodeant, quorum quis verus sit, nisi aliunde constet, decidi nequit. Ceterum ratio huius phaenomeni facile perspicitur: constat enim, per duo puncta data describi posse \textit{duas} ellipses diversas, quae ambae focum suum habeant in eodem puncto dato, simulque eundem semiaxem maiorem\footnote{Descripto e loco primo circulo radio $2a-r$, alioque radio $2a-r'$ e loco secundo, ellipseos focum alterum in intersectione horum circulorum iacere patet. Quare quum generaliter loquendo duae semper dentur intersectiones, duae ellipses diversae prodibunt.}; manifesto autem motus a loco primo ad secundum in his ellipsibus temporibus inaequalibus absolvetur.

\par\Needspace{6\baselineskip}\medskip
\SourceLeaf{149}\pdfbookmark[2]{107.}{orig-article-107}
\begin{center}\textbf{107.}\end{center}
Denotando per $\chi$ arcum quemcunque inter $-180^0$ et $+180^0$ situm, et per $s$ sinum arcus $\tfrac12\chi$, constat esse
\[
\tfrac12\chi=s+\tfrac13\cdot\tfrac12s^3+\tfrac15\cdot\frac{1\mathpunct{.}3}{2\mathpunct{.}4}s^5+\tfrac17\cdot\frac{1\mathpunct{.}3\mathpunct{.}5}{2\mathpunct{.}4\mathpunct{.}6}s^7+\text{etc.}
\]
\noindent Porro fit
\[
\tfrac12\sin\chi=s\BareRoot{(1-ss)}=s-\tfrac12s^3-\frac{1\mathpunct{.}1}{2\mathpunct{.}4}s^5-\frac{1\mathpunct{.}1\mathpunct{.}3}{2\mathpunct{.}4\mathpunct{.}6}s^7-\text{etc.}
\]
\noindent adeoque
\[
\begin{aligned}
\chi-\sin\chi=4\Bigl(&\tfrac13s^3+\tfrac15\cdot\tfrac12s^5\\[.5em]
&+\tfrac17\cdot\frac{1\mathpunct{.}3}{2\mathpunct{.}4}s^7+\tfrac19\cdot\frac{1\mathpunct{.}3\mathpunct{.}5}{2\mathpunct{.}4\mathpunct{.}6}s^9+\text{etc.}\Bigr).
\end{aligned}
\]
\noindent Substituimus in hac serie pro $s$ deinceps $\tfrac12\BareRoot{\dfrac{r+r'-\rho}{a}}$ et $\tfrac12\BareRoot{\dfrac{r+r'+\rho}{a}}$, quaeque inde proveniunt multiplicamus per $a^{\frac32}$; ita respective oriuntur series
\[
\begin{aligned}
&\tfrac16(r+r'-\rho)^{\frac32}+\tfrac1{80}\cdot\frac1a(r+r'-\rho)^{\frac52}\\[.5em]
&\qquad+\tfrac3{1792}\cdot\frac1{aa}(r+r'-\rho)^{\frac72}+\tfrac5{18432}\cdot\frac1{a^3}(r+r'-\rho)^{\frac92}+\text{etc}
\end{aligned}
\]
\[
\begin{aligned}
&\tfrac16(r+r'+\rho)^{\frac32}+\tfrac1{80}\cdot\frac1a(r+r'+\rho)^{\frac52}\\[.5em]
&\qquad+\tfrac3{1792}\cdot\frac1{aa}(r+r'+\rho)^{\frac72}+\tfrac5{18432}\cdot\frac1{a^3}(r+r'+\rho)^{\frac92}+\text{etc.,}
\end{aligned}
\]
\noindent quarum summas denotabimus per $T$, $U$. Iam nullo negotio patet, quum sit $2\sin\tfrac12\delta=\pm\BareRoot{\dfrac{r+r'-\rho}{a}}$, signo superiori vel inferiori valente prout $2f$ infra vel supra $180^0$ est, fieri $a^{\frac32}(\delta-\sin\delta)=\pm T$, signo perinde determinato. Eodem modo si pro $\varepsilon$ accipitur valor minor infra $180^0$ situs, fiet $a^{\frac32}(\varepsilon-\sin\varepsilon)=U$; accepto vero valore altero, qui est illius complementum ad $360^0$, manifesto fiet $a^{\frac32}(\varepsilon-\sin\varepsilon)=a^{\frac32}\mathpunct{.}360^0-U$. Hinc itaque colliguntur duo valores pro tempore $t$:
\[
\frac{U\mp T}{k}\qquad\text{atque}\qquad\frac{a^{\frac32}\mathpunct{.}360^0}{k}-\frac{U\pm T}{k}\mathpunct{\cdot}
\]

\par\Needspace{6\baselineskip}\medskip
\hypertarget{orig-native-149-article108}{}\pdfbookmark[2]{108.}{orig-article-108}
\begin{center}\textbf{108.}\end{center}
Si parabola tamquam ellipsis spectatur, cuius axis maior infinite magnus est, expressio temporis in art. praec. inventa transit in $\dfrac1{6k}\{(r+r'+\rho)^{\frac32}\mp(r+r'-\rho)^{\frac32}\}$: sed quum haecce formulae deductio fortasse quibusdam dubiis exposita videri possit, aliam ab ellipsi haud pendentem exponemus.
\par\SourceLeaf{150}
Statuendo brevitatis caussa
\[
\operatorname{tang}\tfrac12v=\theta,\qquad\operatorname{tang}\tfrac12v'=\theta',
\]
\noindent fit
\[
\begin{aligned}
r&=\tfrac12p(1+\theta\theta),&r'&=\tfrac12p(1+\theta'\theta'),\\[.6em]
\cos v&=\frac{1-\theta\theta}{1+\theta\theta},&\cos v'&=\frac{1-\theta'\theta'}{1+\theta'\theta'},\\[.6em]
\sin v&=\frac{2\theta}{1+\theta\theta},&\sin v'&=\frac{2\theta'}{1+\theta'\theta'}\mathpunct{\cdot}
\end{aligned}
\]
\noindent Hinc fit
\[
\begin{aligned}
r'\cos v'-r\cos v&=\tfrac12p(\theta\theta-\theta'\theta')\\[.6em]
r'\sin v'-r\sin v&=p(\theta'-\theta),
\end{aligned}
\]
\noindent adeoque
\[
\rho\rho=\tfrac14pp(\theta'-\theta)^2(4+(\theta'+\theta)^2).
\]
\noindent Iam facile perspicitur,
\[
\theta'-\theta=\frac{\sin f}{\cos\tfrac12v\cos\tfrac12v'},
\]
\noindent esse quantitatem positivam: statuendo itaque
\[
\BareRoot{(1+\tfrac14(\theta'+\theta)^2)}=\eta,
\]
\noindent erit
\[
\rho=p(\theta'-\theta)\eta.
\]
\noindent Porro fit
\[
r+r'=\tfrac12p(2+\theta\theta+\theta'\theta')=p(\eta\eta+\tfrac14(\theta'-\theta)^2):
\]
\noindent quamobrem habetur
\[
\begin{aligned}
\frac{r+r'+\rho}{p}&=(\eta+\tfrac12(\theta'-\theta))^2\\[.6em]
\frac{r+r'-\rho}{p}&=(\eta-\tfrac12(\theta'-\theta))^2.
\end{aligned}
\]
\HistoricalUnmarkedNote{[Handschriftliche Bemerkung:] $\eta$ est cosecans anguli inter chordam et axem\\
$\tfrac12(\theta'+\theta)$ eiusdem cotangens\\
$\dfrac{r'-r}{\rho}$ eiusdem cosinus $=\cos\psi$
\[
\begin{aligned}
p&=\tfrac12\sin\psi^2\{r+r'+\BareRoot{((r+r')^2-\rho\rho)}\}\\[.6em]
&=(r'+r)\frac{\rho\rho-(r'-r)^2}{\rho\rho}\Bigl\{1-\tfrac14\frac{\rho\rho}{(r'+r)^2}\\[.6em]
&\qquad-\tfrac1{16}\frac{\rho^4}{(r'+r)^4}-\cdots\Bigr\}.
\end{aligned}
\]}
\par
Ex aequatione priori sponte deducitur
\[
+\BareRoot{\frac{r+r'+\rho}{p}}=\eta+\tfrac12(\theta'-\theta),
\]
\noindent quoniam $\eta$ et $\theta'-\theta$ sunt quantitates positivae; sed quum $\tfrac12(\theta'-\theta)$ minor sit \SourceLeaf{151}vel maior quam $\eta$, prout
\[
\eta\eta-\tfrac14(\theta'-\theta)^2=1+\theta\theta'=\frac{\cos f}{\cos\tfrac12v\cos\tfrac12v'}
\]
\noindent positiva est vel negativa, patet, ex aequatione posteriori concludere oportere
\[
\pm\BareRoot{\frac{r+r'-\rho}{p}}=\eta-\tfrac12(\theta'-\theta),
\]
\noindent ubi signum superius vel inferius adoptandum est, prout angulus circa Solem descriptus infra $180^0$ vel supra $180^0$ fuerit.
\par
Ex aequatione, quae in art. 98 secundam sequitur, porro habemus
\[
\begin{aligned}
\frac{2kt}{p^{\frac32}}&=(\theta'-\theta)(1+\theta\theta'+\tfrac13(\theta'-\theta)^2)\\[.6em]
&=(\theta'-\theta)(\eta\eta+\tfrac1{12}(\theta'-\theta)^2)\\[.6em]
&=\tfrac13(\eta+\tfrac12(\theta'-\theta))^3-\tfrac13(\eta-\tfrac12(\theta'-\theta))^3,
\end{aligned}
\]
\noindent unde sponte sequitur
\[
kt=\tfrac16\{(r+r'+\rho)^{\frac32}\mp(r+r'-\rho)^{\frac32}\}
\]
\noindent signo superiori vel inferiori valente, prout $2f$ infra vel supra $180^0$ est.
\HistoricalUnmarkedNote{[Handschriftliche Bemerkung:] Tempus medium inter duo loca parabolica exhibetur per formulam
\[
\begin{aligned}
&\frac1{2k\BareRoot{18}}\Biggl\{-\Biggl(\frac{r'-r}{\BareRoot{\frac{r'+r+\rho}{2}}\mp\BareRoot{\frac{r'+r-\rho}{2}}}\Biggr)^3\\[.8em]
&\qquad+\frac{3(r'r'-rr)}{\BareRoot{\frac{r'+r+\rho}{2}}\mp\BareRoot{\frac{r'+r-\rho}{2}}}\Biggr\}\\[.8em]
&=-\frac1{3k}\Biggl(\frac{r'-r}{\BareRoot{(r'+r+\rho)}\mp\BareRoot{(r'+r-\rho)}}\Biggr)^3\\[.8em]
&\qquad+\frac1{2k}\frac{r'r'-rr}{\BareRoot{(r'+r+\rho)}\mp\BareRoot{(r'+r-\rho)}}\mathpunct{\cdot}
\end{aligned}
\]
\par\noindent Distantia in perihelio $=\dfrac{\rho\rho-(r'-r)^2}{4\{r'+r\mp\BareRoot{((r'+r)^2-\rho\rho)}\}}\mathpunct{\cdot}$}

\par\Needspace{6\baselineskip}\medskip
\hypertarget{orig-native-151-article109}{}\pdfbookmark[2]{109.}{orig-article-109}
\begin{center}\textbf{109.}\end{center}
Si in hyperbola signa $\alpha$, $C$, $c$ in eadem significatione accipimus, ut in art. 99, habemus ex aequationibus VIII, IX art. 21
\[
\begin{aligned}
r'\cos v'-r\cos v&=-\tfrac12\left(c-\frac1c\right)\left(C-\frac1C\right)\alpha\\[.7em]
r'\sin v'-r\sin v&=\tfrac12\left(c-\frac1c\right)\left(C+\frac1C\right)\alpha\BareRoot{(ee-1)},
\end{aligned}
\]
\noindent adeoque
\[
\rho=\tfrac12\alpha\left(c-\frac1c\right)\BareRoot{\left(ee\left(C+\frac1C\right)^2-4\right)}.
\]
\noindent\SourceLeaf{152}Supponamus $\gamma$ esse quantitatem per aequationem $\gamma+\dfrac1\gamma=e\left(C+\dfrac1C\right)$ determinatam: cui quum manifesto \emph{duo} valores sibi invicem reciproci satisfaciant, adoptamus eum qui est maior quam 1. Ita fit
\[
\rho=\tfrac12\alpha\left(c-\frac1c\right)\left(\gamma-\frac1\gamma\right)\mathpunct{\cdot}
\]
\noindent Porro fit
\[
\begin{aligned}
r+r'&=\tfrac12\alpha\left(e\left(c+\frac1c\right)\left(C+\frac1C\right)-4\right)\\[.7em]
&=\tfrac12\alpha\left(\left(c+\frac1c\right)\left(\gamma+\frac1\gamma\right)-4\right),
\end{aligned}
\]
\noindent adeoque
\[
\begin{aligned}
r+r'+\rho&=\alpha\left(\BareRoot{c\gamma}-\BareRoot{\frac1{c\gamma}}\right)^2\\[.7em]
r+r'-\rho&=\alpha\left(\BareRoot{\frac\gamma c}-\BareRoot{\frac c\gamma}\right)^2\mathpunct{\cdot}
\end{aligned}
\]
\noindent Statuendo itaque
\[
\BareRoot{\frac{r+r'+\rho}{4\alpha}}=m,\qquad\BareRoot{\frac{r+r'-\rho}{4\alpha}}=n,
\]
\noindent erit necessario $\BareRoot{c\gamma}-\BareRoot{\dfrac1{c\gamma}}=2m$; ad decidendam vero quaestionem, utrum $\BareRoot{\dfrac\gamma c}-\BareRoot{\dfrac c\gamma}$ fiat $=+2n$ an $=-2n$, inquirere oportet, utrum $\gamma$ maior an minor sit quam $c$: sed ex aequatione 8 art. 99 facile sequitur, casum priorem locum habere, quoties $2f$ sit infra $180^0$, posteriorem, quoties $2f$ sit supra $180^0$. Denique ex eodem art. habemus
\[
\begin{aligned}
\frac{kt}{\alpha^{\frac32}}&=\tfrac12\left(\gamma+\frac1\gamma\right)\left(c-\frac1c\right)-2\log c\\[.8em]
&=\tfrac12\left(c\gamma-\frac1{c\gamma}\right)-\tfrac12\left(\frac\gamma c-\frac c\gamma\right)-\log c\gamma+\log\frac\gamma c\\[.8em]
&=2m\BareRoot{(1+mm)}\mp2n\BareRoot{(1+nn)}\\[.5em]
&\qquad-2\log\bigl(\BareRoot{(1+mm)}+m\bigr)\pm2\log\bigl(\BareRoot{(1+nn)}+n\bigr)
\end{aligned}
\]
\noindent signis inferioribus semper ad casum $2f>180^0$ spectantibus. Iam
\[
\log\bigl(\BareRoot{(1+mm)}+m\bigr)
\]
\noindent facile evolvitur in seriem sequentem
\[
m-\tfrac13\cdot\tfrac12m^3+\tfrac15\cdot\frac{1\mathpunct{.}3}{2\mathpunct{.}4}m^5-\tfrac17\cdot\frac{1\mathpunct{.}3\mathpunct{.}5}{2\mathpunct{.}4\mathpunct{.}6}m^7+\text{etc.}
\]
\noindent Hoc sponte colligitur ex $\mathrm d\log\bigl(\BareRoot{(1+mm)}+m\bigr)=\dfrac{\mathrm dm}{\BareRoot{(1+mm)}}\mathpunct{\cdot}$ Prodit itaque
\[
\begin{aligned}
&2m\BareRoot{(1+mm)}-2\log\bigl(\BareRoot{(1+mm)}+m\bigr)\\[.6em]
&\qquad=4\left(\tfrac13m^3-\tfrac15\cdot\tfrac12m^5+\tfrac17\cdot\frac{1\mathpunct{.}3}{2\mathpunct{.}4}m^7-\text{etc.}\right)
\end{aligned}
\]
\noindent\SourceLeaf{153}et perinde formula alia prorsus similis, si $m$ cum $n$ permutatur. Hinc tandem colligitur, si statuatur
\[
\begin{aligned}
T={}&\tfrac16(r+r'-\rho)^{\frac32}-\tfrac1{80}\cdot\frac1\alpha(r+r'-\rho)^{\frac52}\\[.6em]
&+\tfrac3{1792}\cdot\frac1{\alpha\alpha}(r+r'-\rho)^{\frac72}-\tfrac5{18432}\cdot\frac1{\alpha^3}(r+r'-\rho)^{\frac92}+\text{etc.}
\end{aligned}
\]
\[
\begin{aligned}
U={}&\tfrac16(r+r'+\rho)^{\frac32}-\tfrac1{80}\cdot\frac1\alpha(r+r'+\rho)^{\frac52}\\[.6em]
&+\tfrac3{1792}\cdot\frac1{\alpha\alpha}(r+r'+\rho)^{\frac72}-\tfrac5{18432}\cdot\frac1{\alpha^3}(r+r'+\rho)^{\frac92}+\text{etc.,}
\end{aligned}
\]
\noindent fieri $kt=U\mp T$, quae expressiones cum iis, quae in art. 107 traditae sunt, omnino coincidunt, si illic $a$ in $-\alpha$ mutetur.
\par
Ceterum hae series tum pro ellipsi tum pro hyperbola ad usum practicum tunc imprimis sunt commodae, ubi $a$ vel $\alpha$ valorem permagnum obtinet, i. e. ubi sectio conica magnopere ad parabolae similitudinem vergit. In tali casu etiam ad solutionem problematis supra tractati (artt. 85---105) adhiberi possent: sed quoniam, nostro iudicio, ne tunc quidem brevitatem solutionis supra traditae praebent, huic methodo fusius exponendae non immoramur.
\par\bigskip\begin{center}\rule{.23\linewidth}{.35pt}\end{center}

\clearpage
\SourceLeaf{154}\pdfbookmark[1]{Sectio quarta.}{orig-sectio-quarta}
\begin{center}
{\large SECTIO QUARTA.}\par\medskip
\emph{Relationes inter locos plures in spatio.}\par\bigskip
\hypertarget{orig-native-154-article110}{}\pdfbookmark[2]{110.}{orig-article-110}\textbf{110.}
\end{center}
Relationes in hac Sectione considerandae ab orbitae indole independentes solique suppositioni innixae erunt, omnia orbitae puncta in eodem plano cum Sole iacere. Placuit autem, hic quasdam simplicissimas tantum attingere, aliasque magis complicatas et speciales ad Librum alterum nobis reservare.

Situs plani orbitae per duos locos corporis coelestis in spatio plene determinatus est, siquidem hi loci non iacent in eadem recta cum Sole. Quare quum duobus potissimum modis locus puncti in spatio assignari possit, duo hinc problemata solvenda se offerunt.

Supponemus primo, duos locos dari per longitudines et latitudines heliocentricas resp. per $\lambda$, $\lambda'$, $\beta$, $\beta'$ designandas: distantiae a Sole in calculum non ingredientur. Tunc si longitudo nodi ascendentis per $\AscendingNode$, inclinatio orbitae ad eclipticam per $i$ denotatur, erit
\[
\begin{aligned}
\operatorname{tang}\beta&=\operatorname{tang}i\sin(\lambda-\AscendingNode)\\
\operatorname{tang}\beta'&=\operatorname{tang}i\sin(\lambda'-\AscendingNode).
\end{aligned}
\]
Determinatio incognitarum $\AscendingNode$, $\operatorname{tang}i$ hic ad problema in art. 78, II consideratum refertur; habemus itaque, ad normam solutionis primae
\[
\begin{aligned}
\operatorname{tang}i\sin(\lambda-\AscendingNode)&=\operatorname{tang}\beta\\
\operatorname{tang}i\cos(\lambda-\AscendingNode)&=\frac{\operatorname{tang}\beta'-\operatorname{tang}\beta\cos(\lambda'-\lambda)}{\sin(\lambda'-\lambda)};
\end{aligned}
\]
\SourceLeaf{155}ad normam solutionis tertiae autem invenimus $\AscendingNode$ per aequationem
\[
\operatorname{tang}(\tfrac12\lambda+\tfrac12\lambda'-\underset{\rule{.45em}{.35pt}}{\AscendingNode})=\frac{\sin(\beta'+\beta)\operatorname{tang}\tfrac12(\lambda'-\lambda)}{\sin(\beta'-\beta)}
\]
utique aliquanto commodius, si anguli $\beta$, $\beta'$ immediate dantur, neque vero per logarithmos tangentium: sed ad determinandum $i$, recurrendum erit ad aliquam formularum
\[
\operatorname{tang}i=\frac{\operatorname{tang}\beta}{\sin(\lambda-\AscendingNode)}=\frac{\operatorname{tang}\beta'}{\sin(\lambda'-\AscendingNode)}\mathpunct{\cdot}
\]
Ceterum ambiguitas in determinatione anguli $\lambda-\AscendingNode$, vel $\tfrac12\lambda+\tfrac12\lambda'-\AscendingNode$ per tangentem suam ita erit decidenda, ut $\operatorname{tang}i$ positiva evadat vel negativa, prout motus ad eclipticam proiectus directus est vel retrogradus: hanc incertitudinem itaque tunc tantum tollere licet, ubi constat, a quanam parte corpus coeleste a loco primo ad secundum pervenerit; quod si ignoraretur, utique impossibile esset, nodum ascendentem a descendente distinguere.

Postquam anguli $\AscendingNode$, $i$ inventi sunt, eruentur argumenta latitudinum $u'$, $u$ per formulas
\[
\operatorname{tang}u=\frac{\operatorname{tang}(\lambda-\AscendingNode)}{\cos i},\qquad
\operatorname{tang}u'=\frac{\operatorname{tang}(\lambda'-\AscendingNode)}{\cos i},
\]
quae in semicirculo primo vel secundo accipienda sunt, prout latitudines respondentes boreales sunt vel australes. His formulis adhuc sequentes adiicimus, e quibus, si placet, una vel altera ad calculum confirmandum in usum vocari poterit:
\[
\begin{aligned}
\cos u&=\cos\beta\cos(\lambda-\AscendingNode),&\quad \cos u'&=\cos\beta'\cos(\lambda'-\AscendingNode),\\[3pt]
\sin u&=\frac{\sin\beta}{\sin i},&\sin u'&=\frac{\sin\beta'}{\sin i},
\end{aligned}
\]
\[
\begin{aligned}
\sin(u'+u)&=\frac{\sin(\lambda+\lambda'-2\AscendingNode)\cos\beta\cos\beta'}{\cos i},\\[3pt]
\sin(u'-u)&=\frac{\sin(\lambda'-\lambda)\cos\beta\cos\beta'}{\cos i}\mathpunct{\cdot}
\end{aligned}
\]

\par\Needspace{6\baselineskip}\medskip
\hypertarget{orig-native-155-article111}{}\pdfbookmark[2]{111.}{orig-article-111}
\begin{center}\textbf{111.}\end{center}
Supponamus secundo, duos locos dari per distantias suas a tribus planis in Sole sub angulis rectis se secantibus; designemus has distantias pro loco primo per $x$, $y$, $z$, pro secundo per $x'$, $y'$, $z'$, supponamusque planum tertium esse ipsam eclipticam, plani primi et secundi autem polos positivos in longitudine $N$ et $90^0+N$ sitos esse. Ita erit per art. 53, duobus radiis vectoribus
\SourceLeaf{156}per $r$, $r'$ designatis,
\[
\begin{aligned}
x&=r\cos u\cos(N-\AscendingNode)+r\sin u\sin(N-\AscendingNode)\cos i\\
y&=r\sin u\cos(N-\AscendingNode)\cos i-r\cos u\sin(N-\AscendingNode)\\
z&=r\sin u\sin i\\
x'&=r'\cos u'\cos(N-\AscendingNode)+r'\sin u'\sin(N-\AscendingNode)\cos i\\
y'&=r'\sin u'\cos(N-\AscendingNode)\cos i-r'\cos u'\sin(N-\AscendingNode)\\
z'&=r'\sin u'\sin i.
\end{aligned}
\]
Hinc sequitur
\[
\begin{aligned}
zy'-yz'&=rr'\sin(u'-u)\sin(N-\AscendingNode)\sin i\\
xz'-zx'&=rr'\sin(u'-u)\cos(N-\AscendingNode)\sin i\\
xy'-yx'&=rr'\sin(u'-u)\cos i.
\end{aligned}
\]
E combinatione formulae primae cum secunda habebitur $N-\AscendingNode$ atque $rr'\sin(u'-u)\sin i$, hinc et ex formula tertia prodibit $i$ atque $rr'\sin(u'-u)$.

Quatenus locus, cui coordinatae $x'$, $y'$, $z'$ respondent, tempore posterior supponitur, $u'$ maior quam $u$ fieri debet: quodsi itaque insuper constat, utrum angulus inter locum primum et secundum circa Solem descriptus duobus rectis minor an maior sit, $rr'\sin(u'-u)\sin i$ atque $rr'\sin(u'-u)$ esse debent quantitates positivae in casu primo, negativae in secundo: tunc itaque $N-\AscendingNode$ sine ambiguitate determinatur, simulque ex signo quantitatis $xy'-yx'$ deciditur, utrum motus directus sit, an retrogradus. Vice versa, si de motus directione constat, e signo quantitatis $xy'-yx'$ decidere licebit, utrum $u'-u$ minor an maior quam $180^0$ accipiendus sit. Sin vero tum motus directio, tum indoles anguli circa Solem descripti plane incognitae sunt, manifestum est, inter nodum ascendentem ac descendentem distinguere non licere.

Ceterum facile perspicitur, sicuti $\cos i$ est cosinus inclinationis plani orbitae versus planum tertium, ita $\sin(N-\AscendingNode)\sin i$, $\cos(N-\AscendingNode)\sin i$ esse resp. cosinus inclinationum plani orbitae versus planum primum et secundum; nec non exprimere $rr'\sin(u'-u)$ duplam aream trianguli inter duos radios vectores inclusi, atque $zy'-yz'$, $xz'-zx'$, $xy'-yx'$ duplam aream proiectionum eiusdem trianguli ad singula plana.

Denique patet, planum tertium pro ecliptica quodvis aliud planum esse posse, si modo omnes magnitudines per relationes suas ad eclipticam definitae perinde ad planum tertium, quidquid sit, referantur.

\par\Needspace{6\baselineskip}\medskip
\SourceLeaf{157}\pdfbookmark[2]{112.}{orig-article-112}
\begin{center}\textbf{112.}\end{center}
Sint $x''$, $y''$, $z''$ coordinatae alicuius loci tertii, atque $u''$ eius argumentum latitudinis, $r''$ radius vector. Designabimus quantitates
\[
r'r''\sin(u''-u'),\qquad rr''\sin(u''-u),\qquad rr'\sin(u'-u),
\]
quae sunt areae duplae triangulorum inter radium vectorem secundum et tertium, primum et tertium, primum et secundum, resp. per $n$, $n'$, $n''$. Habebuntur itaque pro $x''$, $y''$, $z''$ expressiones iis similes, quas in art. praec. pro $x$, $y$, $z$ et $x'$, $y'$, $z'$ tradidimus, unde adiumento lemmatis I art. 78 facile deducuntur aequationes sequentes:
\[
\begin{aligned}
0&=nx-n'x'+n''x''\\
0&=ny-n'y'+n''y''\\
0&=nz-n'z'+n''z''.
\end{aligned}
\]
Sint iam longitudines geocentricae corporis coelestis tribus illis locis respondentes $\alpha$, $\alpha'$, $\alpha''$; latitudines geocentricae $\beta$, $\beta'$, $\beta''$; distantiae a terra ad eclipticam proiectae $\delta$, $\delta'$, $\delta''$; porro respondentes longitudines heliocentricae terrae $L$, $L'$, $L''$; latitudines $B$, $B'$, $B''$, quas non statuimus $=0$, ut liceat, tum parallaxis rationem habere, tum, si placet, pro ecliptica quodvis aliud planum adoptare; denique $D$, $D'$, $D''$ distantiae terrae a Sole ad eclipticam proiectae. Quodsi tunc $x$, $y$, $z$ per $L$, $B$, $D$, $\alpha$, $\beta$, $\delta$ exprimuntur, similiterque coordinatae ad locum secundum et tertium spectantes, aequationes praecedentes sequentem formam induunt:
\[
\begin{aligned}
1)\quad 0&=n(\delta\cos\alpha+D\cos L)-n'(\delta'\cos\alpha'+D'\cos L')\\
&\qquad+n''(\delta''\cos\alpha''+D''\cos L'')\\[.5ex]
2)\quad 0&=n(\delta\sin\alpha+D\sin L)-n'(\delta'\sin\alpha'+D'\sin L')\\
&\qquad+n''(\delta''\sin\alpha''+D''\sin L'')\\[.5ex]
3)\quad 0&=n(\delta\operatorname{tang}\beta+D\operatorname{tang}B)-n'(\delta'\operatorname{tang}\beta'+D'\operatorname{tang}B')\\
&\qquad+n''(\delta''\operatorname{tang}\beta''+D''\operatorname{tang}B'').
\end{aligned}
\]
Si hic $\alpha$, $\beta$, $D$, $L$, $B$, quantitatesque analogae pro duobus reliquis locis, tamquam cognitae spectantur, aequationesque per $n$, vel per $n'$, vel per $n''$ dividuntur, quinque incognitae remanent, e quibus itaque duas eliminare, sive per duas quascunque tres reliquas determinare licet. Hoc modo illae tres aequationes ad conclusiones plurimas gravissimas viam sternunt, e quibus quasdam imprimis insignes hic evolvemus.

\par\Needspace{6\baselineskip}\medskip
\SourceLeaf{158}\pdfbookmark[2]{113.}{orig-article-113}
\begin{center}\textbf{113.}\end{center}
Ne formularum prolixitate nimis obruamur, sequentibus abbreviationibus uti placet. Primo designamus quantitatem
\[
\operatorname{tang}\beta\sin(\alpha''-\alpha')+\operatorname{tang}\beta'\sin(\alpha-\alpha'')+\operatorname{tang}\beta''\sin(\alpha'-\alpha)
\]
per $(0.1.2)$: si in expressione illa pro longitudine et latitudine loco cuivis geocentrico respondentibus substituuntur longitudo et latitudo cuilibet trium locorum heliocentricorum terrae respondentes, in signo $(0.1.2)$ numerum illi respondentem cum numero romano eo commutamus, qui posteriori respondet. Ita e. g. character $(0.1.\mathrm{I})$ exprimet quantitatem
\[
\operatorname{tang}\beta\sin(L'-\alpha')+\operatorname{tang}\beta'\sin(\alpha-L')+\operatorname{tang}B'\sin(\alpha'-\alpha)
\]
nec non character $(0.\mathrm{O}.2)$ hanc
\[
\operatorname{tang}\beta\sin(\alpha''-L)+\operatorname{tang}B\sin(\alpha-\alpha'')+\operatorname{tang}\beta''\sin(L-\alpha).
\]
Simili modo characterem mutamus, si in expressione prima pro \emph{duabus} longitudinibus et latitudinibus geocentricis duae quaecunque heliocentricae terrae substituuntur. Si duae longitudines et latitudines in eandem expressionem ingredientes tantummodo inter se permutantur, etiam in charactere numeros respondentes permutare oportet: hinc autem valor ipse non mutatur, sed tantummodo e positivo negativus, e negativo positivus evadit. Ita e. g. fit $(0.1.2)=-(0.2.1)=(1.2.0)=-(1.0.2)=(2.0.1)=-(2.1.0)$. Omnes itaque quantitates hoc modo oriundae ad sequentes 19 reducuntur
\[
\begin{aligned}
&(0.1.2)\\
&(0.1.\mathrm{O}),\ (0.1.\mathrm{I}),\ (0.1.\mathrm{II}),\\
&(0.\mathrm{O}.2),\ (0.\mathrm{I}.2),\ (0.\mathrm{II}.2),\\
&(\mathrm{O}.1.2),\ (\mathrm{I}.1.2),\ (\mathrm{II}.1.2)\\
&(0.\mathrm{O}.\mathrm{I}),\ (0.\mathrm{O}.\mathrm{II}),\ (0.\mathrm{I}.\mathrm{II}),\\
&(1.\mathrm{O}.\mathrm{I}),\ (1.\mathrm{O}.\mathrm{II}),\ (1.\mathrm{I}.\mathrm{II}),\\
&(2.\mathrm{O}.\mathrm{I}),\ (2.\mathrm{O}.\mathrm{II}),\ (2.\mathrm{I}.\mathrm{II}),
\end{aligned}
\]
quibus accedit vigesima $(\mathrm{O}.\mathrm{I}.\mathrm{II})$.
\par
Ceterum facile demonstratur, singulas has expressiones, per productum e tribus cosinibus latitudinum ipsas ingredientium multiplicatas, aequales fieri volumini sextuplo pyramidis, cuius vertex est in Sole, basis vero triangulum formatum inter tria sphaerae coelestis puncta, quae locis expressionem illam ingredientibus respondent, statuto sphaerae radio $=1$. Quoties itaque hi tres \SourceLeaf{159}loci in eodem circulo maximo iacent, valor expressionis fieri debet $=0$; quod quum in tribus locis heliocentricis terrae semper locum habeat, quoties ad parallaxes et latitudines terrae a perturbationibus ortas non respicimus, i. e. quoties terram in ipso eclipticae plano constituimus, semper, hacce suppositione valente, erit $(\mathrm{O}.\mathrm{I}.\mathrm{II})=0$, quae quidem aequatio identica est, si pro plano tertio ecliptica ipsa accepta fuit. Ceterum quoties tum $B$, tum $B'$, tum $B''=0$, omnes istae expressiones, prima excepta, multo simpliciores fiunt; singulae scilicet a secunda usque ad decimam binis partibus conflatae erunt, ab undecima autem usque ad undevigesimam unico termino constabunt.

\par\Needspace{6\baselineskip}\medskip
\hypertarget{orig-native-159-article114}{}\pdfbookmark[2]{114.}{orig-article-114}
\begin{center}\textbf{114.}\end{center}
Multiplicando aequationem 1 per $\sin\alpha''\operatorname{tang}B''-\sin L''\operatorname{tang}\beta''$, aequationem 2 per $\cos L''\operatorname{tang}\beta''-\cos\alpha''\operatorname{tang}B''$, aequationem 3 per $\sin(L''-\alpha'')$, addendoque producta, prodit
\[
\begin{aligned}
0={}&n\{(0.2.\mathrm{II})\delta+(\mathrm{O}.2.\mathrm{II})D\}\\
&-n'\{(1.2.\mathrm{II})\delta'+(\mathrm{I}.2.\mathrm{II})D'\}
\end{aligned}\tag*{4)}
\]
similique modo, vel commodius per solam locorum inter se permutationem
\[
\begin{aligned}
0={}&n\{(0.1.\mathrm{I})\delta+(\mathrm{O}.1.\mathrm{I})D\}\\
&+n''\{(2.1.\mathrm{I})\delta''+(\mathrm{II}.1.\mathrm{I})D''\}
\end{aligned}\tag*{5)}
\]
\[
\begin{aligned}
0={}&n'\{(1.0.\mathrm{O})\delta'+(\mathrm{I}.0.\mathrm{O})D'\}\\
&-n''\{(2.0.\mathrm{O})\delta''+(\mathrm{II}.0.\mathrm{O})D''\}.
\end{aligned}\tag*{6)}
\]
Quodsi itaque ratio quantitatum $n$, $n'$ data est, adiumento aequationis 4 ex $\delta$ determinare licebit $\delta'$, vel $\delta$ ex $\delta'$; similiterque de aequationibus 5, 6. E combinatione aequationum 4, 5, 6 oritur haec
\[
\begin{aligned}
&\frac{(0.2.\mathrm{II})\delta+(\mathrm{O}.2.\mathrm{II})D}{(0.1.\mathrm{I})\delta+(\mathrm{O}.1.\mathrm{I})D}\\[.6em]
&\qquad\times\frac{(1.0.\mathrm{O})\delta'+(\mathrm{I}.0.\mathrm{O})D'}{(1.2.\mathrm{II})\delta'+(\mathrm{I}.2.\mathrm{II})D'}\\[.6em]
&\qquad\times\frac{(2.1.\mathrm{I})\delta''+(\mathrm{II}.1.\mathrm{I})D''}{(2.0.\mathrm{O})\delta''+(\mathrm{II}.0.\mathrm{O})D''}=-1,
\end{aligned}\tag*{7)}
\]
per quam e duabus distantiis corporis coelestis a terra determinare licet tertiam. Ostendi potest autem, hanc aequationem 7 fieri identicam, adeoque ad determinationem unius distantiae e duabus reliquis ineptam, quoties fuerit $B=B'=B''=0$ atque
\[
\left.\begin{aligned}
&\operatorname{tang}\beta'\operatorname{tang}\beta''\sin(L-\alpha)\sin(L''-L')\\
&+\operatorname{tang}\beta''\operatorname{tang}\beta\sin(L'-\alpha')\sin(L-L'')\\
&+\operatorname{tang}\beta\operatorname{tang}\beta'\sin(L''-\alpha'')\sin(L'-L)
\end{aligned}\right\}=0.
\]
\par
Ab hoc incommodo libera est formula sequens, ex aequationibus 1, 2, 3 \SourceLeaf{160}facile demanans:
\[
\begin{aligned}
&(0.1.2)\delta\delta'\delta''+(\mathrm{O}.1.2)D\delta'\delta''\\
&+(0.\mathrm{I}.2)D'\delta\delta''+(0.1.\mathrm{II})D''\delta\delta'\\
&+(0.\mathrm{I}.\mathrm{II})D'D''\delta+(\mathrm{O}.1.\mathrm{II})DD''\delta'\\
&+(\mathrm{O}.\mathrm{I}.2)DD'\delta''+(\mathrm{O}.\mathrm{I}.\mathrm{II})DD'D''=0.
\end{aligned}\tag*{8)}
\]
\par
Multiplicando aequationem 1 per $\sin\alpha'\operatorname{tang}\beta''-\sin\alpha''\operatorname{tang}\beta'$, aequationem 2 per $\cos\alpha''\operatorname{tang}\beta'-\cos\alpha'\operatorname{tang}\beta''$, aequationem 3 per $\sin(\alpha''-\alpha')$, addendoque producta, prodit
\[
\begin{aligned}
0={}&n\{(0.1.2)\delta+(\mathrm{O}.1.2)D\}\\
&-n'(\mathrm{I}.1.2)D'+n''(\mathrm{II}.1.2)D''
\end{aligned}\tag*{9)}
\]
et perinde
\[
\begin{aligned}
0={}&n(0.\mathrm{O}.2)D-n'\{(0.1.2)\delta'+(0.\mathrm{I}.2)D'\}\\
&+n''(0.\mathrm{II}.2)D''
\end{aligned}\tag*{10)}
\]
\[
\begin{aligned}
0={}&n(0.1.\mathrm{O})D-n'(0.1.\mathrm{I})D'\\
&+n''\{(0.1.2)\delta''+(0.1.\mathrm{II})D''\}.
\end{aligned}\tag*{11)}
\]
Adiumento harum aequationum e ratione inter quantitates $n$, $n'$, $n''$ cognita eruere licebit distantias $\delta$, $\delta'$, $\delta''$. Sed haecce conclusio generaliter tantum loquendo valet, exceptionemque patitur, quoties fit $(0.1.2)=0$. Ostendi enim potest, in hocce casu ex aequationibus 9, 10, 11 nihil aliud sequi, nisi relationem necessariam inter quantitates $n$, $n'$, $n''$, et quidem e singulis tribus eandem. Restrictiones analogae circa aequationes 4, 5, 6 lectori perito sponte se offerent.
\par
Ceterum omnes conclusiones hic evolutae nullius sunt usus, quoties planum orbitae cum ecliptica coincidit. Si enim $\beta$, $\beta'$, $\beta''$, $B$, $B'$, $B''$ omnes sunt $=0$, aequatio 3 \emph{identica} est, ac proin omnes quoque sequentes.
\par\bigskip\begin{center}\rule{.23\linewidth}{.35pt}\end{center}

\clearpage
\SourceLeaf{161}\pdfbookmark[0]{Liber secundus.}{orig-liber-secundus}\hypertarget{orig-liber-secundus}{}\zlabel{orig-liber-secundus}
\begin{center}
{\Large LIBER SECUNDUS.}\par\bigskip
{\large INVESTIGATIO ORBITARUM CORPORUM COELESTIUM EX OBSERVATIONIBUS GEOCENTRICIS.}\par\bigskip
\rule{3em}{.3pt}\par\bigskip
\pdfbookmark[1]{Sectio prima.}{orig-liber-secundus-sectio-prima}
{\large SECTIO PRIMA.}\par\medskip
\emph{Determinatio orbitae e tribus observationibus completis.}\par\bigskip
\hypertarget{orig-native-161-article115}{}\pdfbookmark[2]{115.}{orig-article-115}\textbf{115.}
\end{center}
Ad determinationem completam motus corporis coelestis in orbita sua requiruntur elementa \emph{septem}, quorum autem numerus uno minor evadit, si corporis massa vel cognita est vel negligitur; haec licentia vix evitari poterit in determinatione orbitae penitus adhuc incognitae, ubi omnes quantitates ordinis perturbationum tantisper seponere oportet, donec massae a quibus pendent aliunde innotuerint. Quamobrem in disquisitione praesente massa corporis neglecta elementorum numerum ad sex reducimus, patetque adeo, ad determinationem orbitae incognitae totidem quantitates ab elementis pendentes ab invicem vero independentes requiri. Quae quantitates nequeunt esse nisi loca corporis coelestis e terra observata, quae singula quum bina data subministrent, puta longitudinem et latitudinem, vel ascensionem rectam et declinationem, simplicissimum utique erit, \emph{tria loca geocentrica} adoptare, quae generaliter loquendo sex elementis incognitis determinandis sufficient. Hoc problema \SourceLeaf{162}tamquam gravissimum huius operis spectandum erit, summaque ideo cura in hac Sectione pertractabitur.

Verum enim vero in casu speciali, ubi planum orbitae cum ecliptica coincidit adeoque omnes latitudines tum heliocentricae tum geocentricae natura sua evanescunt, tres latitudines geocentricas evanescentes haud amplius considerare licet tamquam tria data ab invicem independentia: tunc igitur problema istud indeterminatum maneret, tribusque locis geocentricis per orbitas infinite multas satisfieri posset. In tali itaque casu necessario quatuor longitudines geocentricas datas esse oportet, ut quatuor elementa incognita reliqua (excidentibus inclinatione orbitae et longitudine nodi) determinare liceat. Etiamsi vero per principium indiscernibilium haud exspectandum sit, talem casum in rerum natura unquam se oblaturum esse, tamen facile praesumitur, problema, quod in orbita cum plano eclipticae omnino coincidente absolute indeterminatum fit, \emph{in orbitis perparum ad eclipticam inclinatis} propter observationum praecisionem limitatam tantum non indeterminatum manere debere, ubi vel levissimi observationum errores incognitarum determinationem penitus turbare valent. Quamobrem ut huic quoque casui consulamus, alia sex data eligere oportebit: ad quem finem in Sectione secunda orbitam incognitam e quatuor observationibus determinare docebimus, quarum duae quidem completae sint, duae reliquae autem incompletae, latitudinibus vel declinationibus deficientibus.

Denique quum omnes observationes nostrae propter instrumentorum sensuumque imperfectionem non sint nisi approximationes ad veritatem, orbita, sex tantum datis absolute necessariis superstructa, erroribus considerabilibus adhuc obnoxia esse poterit. Quos ut quantum quidem licet extenuemus, summamque adeo praecisionem possibilem attingamus, via alia non dabitur, nisi ut observationes perfectissimas quam plurimas congeramus, elementaque ita perpoliamus, ut non quidem his vel illis praecisione absoluta satisfaciant, sed cum cunctis quam optime conspirent. Quonam pacto talem consensum, si nullibi absolutum tamen ubique quam arctissimum, secundum principia calculi probabilitatis obtinere liceat, in Sectione tertia ostendemus.

Hoc itaque modo determinatio orbitarum, quatenus corpora coelestia secundum leges \textsc{Kepler}i in ipsis moventur, ad omnem quae desiderari potest perfectionem evecta erit. Ultimam quidem expolitionem tunc demum suscipere \SourceLeaf{163}licebit, ubi etiam perturbationes, quas planetae reliqui motui inducunt, ad calculum erunt revocatae: quarum rationem quomodo habere oporteat, quantum quidem ad institutum nostrum pertinere videbitur, in Sectione quarta breviter indicabimus.

\par\medskip
\begin{center}\hypertarget{orig-native-163-article116}{}\pdfbookmark[2]{116.}{orig-article-116}\textbf{116.}\end{center}
Antequam determinatio alicuius orbitae ex observationibus geocentricis suscipitur, his quaedam reductiones applicandae erunt, propter nutationem, praecessionem, parallaxin et aberrationem, siquidem summa praecisio requiritur: in crassiori enim calculo has minutias negligere licebit.

Planetarum et cometarum observationes vulgo expressae proferuntur per ascensiones rectas et declinationes apparentes, i. e. ad situm aequatoris apparentem relatas. Qui situs quum propter nutationem et praecessionem variabilis adeoque pro diversis observationibus diversus sit, ante omnia loco plani variabilis planum aliquod fixum introducere conveniet, ad quem finem vel aequator situ suo medio pro aliqua epocha, vel ecliptica adoptari poterit: planum posterius plerumque adhiberi solet, sed prius quoque commodis peculiaribus haud spernendis se commendat.

Quoties itaque planum aequatoris eligere placuit, ante omnia observationes a nutatione purgandae, ac dein adhibita praecessione ad epocham quandam arbitrariam reducendae sunt: haec operatio prorsus convenit cum ea, per quam e loco stellae fixae observato eiusdem positio media pro epocha data derivatur, adeoque explicatione hic non indiget. Sin vero planum eclipticae adoptare constitutum est, duplex methodus patebit: scilicet vel ex ascensionibus rectis et declinationibus ob nutationem et praecessionem correctis deduci poterunt longitudines et latitudines adiumento obliquitatis mediae, unde longitudines iam ad aequinoctium medium relatae prodibunt; vel commodius ex ascensionibus rectis et declinationibus apparentibus adiumento obliquitatis apparentis computabuntur longitudines et latitudines, ac dein illae a nutatione et praecessione purgabuntur.

Loci terrae singulis observationibus respondentes per tabulas Solares computantur, manifesto autem ad idem planum referendi erunt, ad quod observationes corporis coelestis relatae sunt. Quamobrem in computo longitudinis Solis negligetur nutatio; dein vero haec longitudo adhibita praecessione ad \SourceLeaf{164}epocham fixam reducetur, atque 180 gradibus augebitur; latitudini Solis, siquidem eius rationem habere operae pretium videtur, signum oppositum tribuetur: sic positio terrae heliocentrica habebitur, quam, si aequator pro plano fundamentali electus est, adiumento obliquitatis mediae in ascensionem rectam et declinationem transformare licebit.

\par\medskip
\begin{center}\hypertarget{orig-native-164-article117}{}\pdfbookmark[2]{117.}{orig-article-117}\textbf{117.}\end{center}
Positio terrae hoc modo e tabulis computata ad terrae centrum referenda est, locus observatus autem corporis coelestis ad punctum in terrae superficie spectat: huic dissensui tribus modis remedium afferre licet. Potest scilicet vel observatio ad centrum terrae reduci, sive a parallaxi liberari; vel locus heliocentricus terrae ad locum ipsum observationis reduci, quod efficitur, si loco Solis e tabulis computato parallaxis rite applicatur; vel denique utraque positio ad punctum aliquod tertium transferri, quod commodissime in intersectione radii visus cum plano eclipticae assumitur: observatio ipsa tunc immutata manet, reductionemque loci terrae ad hoc punctum in art. 72 docuimus. Methodus prima adhiberi nequit, nisi corporis coelestis distantia a terra proxime saltem nota fuerit: tunc autem satis commoda est, praesertim quoties observatio in ipso meridiano instituta est, ubi sola declinatio parallaxi afficitur. Ceterum praestabit, hanc reductionem loco observato immediate applicare, antequam transformationes art. praec. adeantur. Si vero distantia a terra penitus adhuc incognita est, ad methodum secundam vel tertiam confugiendum est, et quidem illa in usum vocabitur, quoties aequator pro plano fundamentali accipitur, tertia autem praeferetur, quoties omnes positiones ad eclipticam referre placuit.

\par\medskip
\begin{center}\hypertarget{orig-native-164-article118}{}\pdfbookmark[2]{118.}{orig-article-118}\textbf{118.}\end{center}
Si corporis coelestis distantia a terra alicui observationi respondens proxime iam nota est, hanc ab effectu \emph{aberrationis} liberare licet pluribus modis, qui methodis diversis in art. 71 traditis innituntur. Sit $t$ tempus verum observationis; $\theta$ intervallum temporis, intra quod lumen a corpore coelesti ad terram descendit, quod prodit ducendo $493^{\mathrm{s}}$ in distantiam; $l$ locus observatus, $l'$ idem locus adiumento motus geocentrici diurni ad tempus $t+\theta$ reductus; \SourceLeaf{165}$l''$ locus $l$ ab ea aberrationis parte purgatus, quae planetis cum fixis communis est; $L$ locus terrae verus tempori $t$ respondens (i. e. tabularis $20''{,}25$ auctus): denique ${}'L$ locus terrae verus tempori $t-\theta$ respondens. His ita factis erit
\par I. $l$ locus verus corporis coelestis ex ${}'L$ visus tempore $t-\theta$
\par II. $l'$ locus verus corporis coelestis ex $L$ visus tempore $t$
\par III. $l''$ locus verus corporis coelestis ex $L$ visus tempore $t-\theta$.
\par\noindent Per methodum I itaque locus observatus immutatus retinetur, pro tempore vero autem fictum $t-\theta$ substituitur, loco terrae pro eodem computato; methodus II soli observationi mutationem applicat, quae autem praeter distantiam insuper motum diurnum requirit; in methodo III observatio correctionem patitur a distantia non pendentem, pro tempore vero fictum $t-\theta$ substituitur, sed retento loco terrae tempori vero respondente. Ex his methodis prima longe commodissima est, quoties distantia eatenus iam nota est, ut reductio temporis $\theta$ praecisione sufficiente computari possit.

Quodsi autem haec distantia penitus adhuc incognita est, nulla harum methodorum immediate applicari potest: in prima scilicet habetur quidem corporis coelestis locus geocentricus, sed desideratur tempus et positio terrae a distantia incognita pendentia; in secunda e contrario adsunt haec, deest ille; denique in tertia habetur locus geocentricus corporis coelestis atque positio terrae, sed tempus deest cum illis datis iungendum.

Quid faciendum est itaque in problemate nostro, si in tali casu solutio respectu aberrationis quoque exacta postulatur? Simplicissimum utique est, orbitam primo neglecta aberratione determinare, quae quum effectum considerabilem nunquam producere possit, distantiae hinc ea certe praecisione demanabunt, ut iam observationes per aliquam methodorum modo expositarum ab aberratione purgare, orbitaeque determinationem accuratius iterare liceat. Iam in hocce negotio methodus tertia ceteris longe praeferenda erit: in methodo enim prima omnes operationes a positione terrae pendentes ab ovo rursus inchoandae sunt: in secunda (quae ne applicabilis quidem est, nisi tanta observationum copia adsit, ut motus diurnus inde elici possit) omnes operationes a loco geocentrico corporis coelestis pendentes denuo instituere oportet: contra in tertia (siquidem iam calculus primus superstructus fuerat locis geocentricis ab aberratione fixarum purgatis) omnes operationes praeliminares a \SourceLeaf{166}positione terrae et loco geocentrico corporis coelestis pendentes in computo novo invariatae retineri poterunt. Quin adeo hoc modo primo statim calculo aberrationem complecti licebit, si methodus ad determinationem orbitae adhibita ita comparata est, ut valores distantiarum prodeant prius, quam tempora correcta in calculum introducere opus fuerit. Tunc aberrationis quidem caussa calculus duplex haud necessarius erit, uti in tractatione ampliori problematis nostri clarius apparebit.

\par\medskip
\begin{center}\hypertarget{orig-native-166-article119}{}\pdfbookmark[2]{119.}{orig-article-119}\textbf{119.}\end{center}
Haud difficile esset, e nexu inter problematis nostri data atque incognitas, eius statum ad sex aequationes reducere, vel adeo ad pauciores, quum unam alteramve incognitam satis commode eliminare liceret; sed quoniam nexus ille complicatissimus est, hae aequationes maxime intractabiles evaderent; incognitarum separatio talis, ut tandem aequatio unicam tantummodo continens prodeat, generaliter loquendo\footnote{Quoties observationes ab invicem tam parum remotae sunt, ut temporum intervalla tamquam quantitates infinite parvas tractare liceat, huiusmodi separatio utique succedit, totumque problema ad solutionem aequationis algebraicae septimi octavive gradus reducitur.} pro impossibili haberi potest, multoque adeo minus problematis solutionem integram per solas operationes directas absolvere licebit.

Sed ad \emph{duarum} aequationum solutionem $X=0$, $Y=0$, in quibus duae tantum incognitae $x$, $y$ intermixtae remanserunt, utique reducere licet problema nostrum, et quidem variis modis. Haud equidem necesse est, ut $x$, $y$ sint duo ex elementis ipsis: esse poterunt quantitates qualicunque modo cum elementis connexae, si modo illis inventis elementa inde commode derivare licet. Praeterea manifesto haud opus est, ut $X$, $Y$ per functiones explicitas ipsarum $x$, $y$ exhibeantur: sufficit, si cum illis per systema aequationum ita iunctae sunt, ut a valoribus datis ipsarum $x$, $y$ ad valores respondentes ipsarum $X$, $Y$ descendere in potestate sit.

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{orig-native-166-article120}{}\pdfbookmark[2]{120.}{orig-article-120}\textbf{120.}\end{center}
Quoniam itaque problematis natura reductionem ulteriorem non permittit,
quam ad duas aequationes, duas incognitas mixtim implicantes, rei summa
primo quidem in idonea harum incognitarum \emph{electione} aequationumque
\SourceLeaf{167}\emph{adornatione} versabitur, ut tum $X$ et $Y$ quam simplicissime ab $x,y$ pendeant, tum ex
harum valoribus inventis elementa ipsa quam commodissime demanent: dein
vero circumspiciendum erit, quo pacto incognitarum valores aequationibus satisfacientes per operationes non nimis operosas eruere liceat. Quod si coecis
quasi tentaminibus tantum efficiendum esset, ingens sane ac vix tolerandus
labor requireretur, qualem fere nihilominus saepius susceperunt astronomi,
qui cometarum orbitas per methodum quam indirectam vocant determinaverunt:
magnopere utique in tali negotio labor sublevatur eo, quod in tentaminibus
primis calculi crassiores sufficiunt, donec ad valores approximatos incognitarum
perventum fuerit. Quamprimum vero determinatio approximata iam habetur,
rem tutis semper expeditisque methodis ad finem perducere licebit, quas antequam ulterius progrediamur hic explicavisse iuvabit.

Aequationibus $X=0$, $Y=0$, si pro $x,y$ valores veri ipsi accipiuntur,
ex asse sponte satisfiet: contra si pro $x,y$ valores a veris diversi substituuntur,
$X$ et $Y$ inde valores a $0$ diversos nanciscentur. Quo propius vero illi
ad veros accedunt, eo minores quoque valores ipsarum $X,Y$ emergere debebunt,
quotiesque illorum differentiae a veris perexiguae sunt, supponere licebit,
variationes in valoribus ipsarum $X,Y$ proxime proportionales esse variationi
ipsius $x$, si $y$, vel variationi ipsius $y$, si $x$ non mutetur. Quodsi itaque
valores veri ipsarum $x,y$ resp. designantur per $\xi,\eta$, valores ipsarum $X,Y$ suppositioni
$x=\xi+\lambda$, $y=\eta+\mu$ respondentes per formam $X=\alpha\lambda+\beta\mu$, $Y=\gamma\lambda+\delta\mu$ exhibebuntur, ita ut coëfficientes $\alpha,\beta,\gamma,\delta$ pro constantibus haberi
queant, dum $\lambda$ et $\mu$ perexiguae manent. Hinc concluditur, si pro tribus systematibus
valorum ipsarum $x,y$, a veris parum diversorum, valores respondentes
ipsarum $X,Y$ determinati sint, valores veros ipsarum $x,y$ inde derivari
posse, quatenus quidem suppositionem istam admittere licet. Statuamus
\[
\begin{array}{rlllll}
\text{pro}\quad & x=a, & y=b & \text{fieri}\quad & X=A, & Y=B\\
& x=a', & y=b' && X=A', & Y=B'\\
& x=a'', & y=b'' && X=A'', & Y=B''
\end{array}
\]
habebimusque
\[
\begin{aligned}
A&=\alpha(a-\xi)+\beta(b-\eta),\\
B&=\gamma(a-\xi)+\delta(b-\eta)\\
A'&=\alpha(a'-\xi)+\beta(b'-\eta),\\
B'&=\gamma(a'-\xi)+\delta(b'-\eta)\\
A''&=\alpha(a''-\xi)+\beta(b''-\eta),\\
B''&=\gamma(a''-\xi)+\delta(b''-\eta).
\end{aligned}
\]
\SourceLeaf{168}Hinc fit, eliminatis $\alpha,\beta,\gamma,\delta$
\[
\begin{aligned}
\xi&=\frac{a(A'B''-A''B')+a'(A''B-AB'')+a''(AB'-A'B)}{A'B''-A''B'+A''B-AB''+AB'-A'B}\\[6pt]
\eta&=\frac{b(A'B''-A''B')+b'(A''B-AB'')+b''(AB'-A'B)}{A'B''-A''B'+A''B-AB''+AB'-A'B}
\end{aligned}
\]
sive in forma ad calculum commodiori
\[
\begin{aligned}
\xi&=a+\frac{(a'-a)(A''B-AB'')+(a''-a)(AB'-A'B)}{A'B''-A''B'+A''B-AB''+AB'-A'B}\\[6pt]
\eta&=b+\frac{(b'-b)(A''B-AB'')+(b''-b)(AB'-A'B)}{A'B''-A''B'+A''B-AB''+AB'-A'B}\mathpunct{\cdot}
\end{aligned}
\]
Manifesto quoque in his formulis quantitates $a,b,A,B$ cum $a',b',A',B'$, vel
cum his $a'',b'',A'',B''$ permutare licet.

Ceterum denominator communis omnium harum expressionum, quem etiam
sub formam $(A'-A)(B''-B)-(A''-A)(B'-B)$ ponere licet, fit
\[
=(\alpha\delta-\beta\gamma)\{(a'-a)(b''-b)-(a''-a)(b'-b)\}:
\]
unde patet, $a,a',a'',b,b',b''$ ita accipi debere, ut non fiat
$\dfrac{a''-a}{b''-b}=\dfrac{a'-a}{b'-b}\mathpunct{\raisebox{.45ex}{,}}$
alioquin enim haec methodus haud applicabilis esset, sed pro $\xi$ et $\eta$ valores
fractos suggereret, quorum numeratores et denominatores simul evanescerent.
Simul hinc manifestum est, si forte fiat $\alpha\delta-\beta\gamma=0$, eundem defectum methodi
usum omnino destruere, quomodocunque $a,a',a'',b,b',b''$ accipiantur.
In tali casu pro valoribus ipsius $X$ formam talem supponere oporteret $\alpha\lambda+\beta\mu+\varepsilon\lambda\lambda+\zeta\lambda\mu+\theta\mu\mu$, similemque pro valoribus ipsius $Y$, quo facto analysis
methodos praecedenti analogas suppeditaret, e valoribus ipsarum $X,Y$ pro
quatuor systematibus valorum ipsarum $x,y$ computatis harum valores veros
eruendi. Hoc vero modo calculus permolestus evaderet, praetereaque ostendi
potest, in tali casu orbitae determinationem praecisionem necessariam per
ipsius rei naturam non admittere: quod incommodum quum aliter evitari nequeat,
nisi novis observationibus magis idoneis adscitis, huic argumento hic
non immoramur.

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{orig-native-168-article121}{}\pdfbookmark[2]{121.}{orig-article-121}\textbf{121.}\end{center}
Quoties itaque incognitarum valores approximati iam in potestate sunt,
veri inde per methodum modo explicatam omni quae desideratur praecisione
\SourceLeaf{169}derivari possunt. Primo scilicet computabuntur valores ipsarum $X,Y$ istis
valoribus approximatis $a,b$ respondentes: qui nisi sponte iam evanescunt,
calculus duobus aliis valoribus ab illis parum diversis $a',b'$ repetetur, ac dein
tertio systemate $a'',b''$, nisi fortuito ex secundo $X$ et $Y$ evanuerunt. Tunc
per formulas art. praec. valores veri elicientur, quatenus suppositio, cui illae
formulae innituntur, a veritate haud sensibiliter discrepat. De qua re quo
melius iudicium ferri possit, calculus valorum ipsarum $X,Y$ cum illis valoribus
correctis repetetur: qui si aequationibus $X=0$, $Y=0$ nondum satisfieri
monstrat, certe valores multo minores ipsarum $X,Y$ inde prodibunt, quam
per tres priores hypotheses, adeoque elementa orbitae hinc resultantia longe
exactiora erunt, quam ea, quae primis hypothesibus respondent. Quibus si
acquiescere nolumus, consultissimum erit, omissa ea hypothesi quae maximas
differentias produxerat, duas reliquas cum quarta denuo iungere, atque sic ad
normam art. praec. quintum systema valorum ipsarum $x,y$ formare: eodemque
modo, ubi operae pretium videbitur, ad hypothesin sextam etc. progredi
licebit, donec aequationibus $X=0$, $Y=0$ tam exacte satisfactum fuerit,
quam tabulae logarithmicae et trigonometricae permittunt. Rarissime tamen
opus erit, ultra systema quartum progredi, nisi hypotheses primae nimis adhuc a veritate aberrantes suppositae fuerint.

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{orig-native-169-article122}{}\pdfbookmark[2]{122.}{orig-article-122}\textbf{122.}\end{center}
Quum incognitarum valores in hypothesi secunda et tertia supponendi
quodammodo arbitrarii sint, si modo ab hypothesi prima non nimis differant,
praetereaque caveatur, ne ratio $(a''-a):(b''-b)$ ad aequalitatem huius $(a'-a):(b'-b)$ convergat, plerumque statui solet $a'=a$, $b''=b$. Duplex hinc lucrum
derivatur: namque non solum formulae pro $\xi,\eta$ paullo adhuc simpliciores evadunt, sed pars quoque calculi primi eadem manebit in hypothesi secunda,
aliaque pars in tertia.

Est tamen casus, ubi aliae rationes ab hac consuetudine discedere suadent: fingamus enim, $X$ habere formam $X'-x$, atque $Y$ hanc $Y'-y$, functionesque $X',Y'$ per problematis naturam ita comparatas esse, ut erroribus
mediocribus in valoribus ipsarum $x,y$ commissis perparum afficiantur, sive ut
$\left(\dfrac{\mathrm{d}X'}{\mathrm{d}x}\right)\mathpunct{\raisebox{.45ex}{,}}$ $\left(\dfrac{\mathrm{d}X'}{\mathrm{d}y}\right)\mathpunct{\raisebox{.45ex}{,}}$ $\left(\dfrac{\mathrm{d}Y'}{\mathrm{d}x}\right)\mathpunct{\raisebox{.45ex}{,}}$ $\left(\dfrac{\mathrm{d}Y'}{\mathrm{d}y}\right)$ sint quantitates perexiguae, patetque, differentias
\SourceLeaf{170}inter valores istarum functionum systemati $x=\xi$, $y=\eta$ respondentes, eosque
qui ex $x=a$, $y=b$ prodeunt, ad ordinem quasi altiorem referri posse, quam
differentias $\xi-a$, $\eta-b$; at valores illi sunt $X'=\xi$, $Y'=\eta$, hi vero $X'=a+A$, $Y'=b+B$, unde sequitur, $a+A$, $b+B$ esse valores multo exactiores
ipsarum $x,y$, quam $a,b$. Quibus si hypothesis secunda superstruitur, persaepe
aequationibus $X=0$, $Y=0$ tam exacte iam satisfit, ut ulterius progredi haud
opus sit; sin secus, eodem modo ex hypothesi secunda tertia formabitur faciendo
$a''=a'+A'=a+A+A'$, $b''=b'+B'=b+B+B'$, unde tandem, si
nondum satis praecisa reperitur, quarta ad normam art. 120 elicietur.

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{orig-native-170-article123}{}\pdfbookmark[2]{123.}{orig-article-123}\textbf{123.}\end{center}
In praec. supposuimus, valores approximatos incognitarum $x,y$ alicunde
iam haberi. Quoties quidem totius orbitae dimensiones approximatae in potestate
sunt (ex aliis forte observationibus per calculos anteriores deductae
iamque per novas corrigendae), conditioni illi absque difficultate satisfieri poterit,
quamcunque significationem incognitis tribuamus. Contra in determinatione
prima orbitae penitus adhuc ignotae (quae est problema longe difficillimum)
neutiquam indifferens est, quasnam incognitas adhibeamus; arte potius
talique modo eligendae sunt, ut valores approximatos ex ipsius problematis
natura haurire liceat. Quod exoptatissime succedit, quoties tres observationes
ad orbitae investigationem adhibitae motum heliocentricum corporis coelestis
non nimis magnum complectuntur. Huiusmodi itaque observationes ad determinationem
primam semper adhibendae sunt, quam dein per observationes
magis ab invicem remotas ad lubitum corrigere conveniet. Nullo enim negotio
perspicitur, observationum errores inevitabiles calculum eo magis turbare,
quo propiores observationes adhibeantur. Hinc colligitur, observationes
ad determinationem primam haud temere eligendas, sed cavendum esse, \emph{primo}
ne sint nimis sibi invicem vicinae, \emph{dein} vero etiam ne nimis ab invicem distent:
in primo enim casu calculus elementorum observationibus satisfacientium expeditissime
quidem absolveretur, sed his elementis ipsis parum fidendum foret,
quinimo erroribus tam enormiter depravata evadere possent, ut ne approximationis
quidem vice fungi valerent; in casu altero vero artificiis, quibus ad determinationem
approximatam incognitarum utendum est, destitueremur, neque
\SourceLeaf{171}inde aliam derivaremus, nisi vel crassissimam ubi hypotheses multo plures, vel
omnino ineptam, ubi tentamina fastidiosissima haud evitare liceret. Sed de
hisce methodi limitibus scite iudicare melius per usum frequentem quam per
praecepta ediscitur: exempla infra tradenda ostendent, ex observationibus Iunonis
22 tantum diebus ab invicem dissitis motumque heliocentricum $7^0 35'$
complectentibus elementa multa iam praecisione gaudentia derivari, ac vicissim,
methodum nostram optimo etiamnum successu ad observationes Cereris applicari,
quae 260 diebus ab invicem distant, motumque heliocentricum $62^0 55'$
includunt, quatuorque hypothesibus seu potius approximationibus successivis
adhibitis elementa optime cum observationibus conspirantia producere.

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{orig-native-171-article124}{}\pdfbookmark[2]{124.}{orig-article-124}\textbf{124.}\end{center}
Progredimur iam ad enumerationem methodorum maxime idonearum principiis
praecedentibus innixarum, quarum quidem praecipua momenta in Libro
primo exposita sunt, atque hic tantum instituto nostro accomodari debent.

Methodus simplicissima esse videtur, si pro $x,y$ distantiae corporis coelestis
a terra in duabus observationibus accipiantur, aut potius vel logarithmi
harum distantiarum vel logarithmi distantiarum ad eclipticam sive aequatorem
proiectarum. Hinc per art. 64, V elicientur loca heliocentrica et distantiae a
Sole ad eadem loca pertinentia; hinc porro per art. 110 situs plani orbitae
atque longitudines heliocentricae in ea; hinc atque ex radiis vectoribus temporibusque
respondentibus per problema in artt. 85—105 copiose pertractatum
cuncta reliqua elementa, per quae illas observationes exacte repraesentari
manifestum est, quicunque valores ipsis $x,y$ tributi fuerint. Quodsi iam per
haec elementa locus geocentricus pro tempore observationis tertiae computatur,
huius consensus cum observato vel dissensus decidet, utrum valores suppositi
veri fuerint, an ab iis discrepent; unde quum comparatio duplex derivetur,
differentia altera (in longitudine vel ascensione recta) accipi poterit pro
$X$, alteraque (in latitudine vel declinatione) pro $Y$. Nisi igitur valores harum
differentiarum $X,Y$ sponte prodeunt $=0$, valores veros ipsarum $x,y$ per methodum
in artt. 120 sqq. descriptam eruere licebit. Ceterum per se arbitrarium
est, a quibusnam trium observationum proficiscamur: plerumque tamen praestat,
primam et postremam adoptare, casu speciali de quo statim dicemus excepto.

\SourceLeaf{172}Haecce methodus plerisque post explicandis eo nomine praeferenda est,
quod applicationem maxime generalem patitur. Excipere oportet casum, ubi
duae observationes extremae motum heliocentricum 180 vel 360 vel 540 etc.
graduum complectuntur; tunc enim positio plani orbitae e duobus locis heliocentricis
determinari nequit (art. 110). Perinde methodum applicare haud conveniet,
quoties motus heliocentricus inter duas observationes extremas perparum
differt ab $180^0$ vel $360^0$ etc., quoniam in hoc casu determinatio positionis
orbitae accurata obtineri nequit, sive potius, quoniam variationes levissimae
in valoribus suppositis incognitarum tantas variationes in positione orbitae
et proin etiam in valoribus ipsarum $X,Y$ producerent, ut hae illis non
amplius proportionales censeri possent. Verumtamen remedium hic praesto
est; scilicet in tali casu non proficiscemur a duabus observationibus extremis,
sed a prima et media, vel a media et ultima, adeoque pro $X,Y$ accipiemus
differentias inter computum et observationem in loco tertio vel primo. Quodsi
autem tum locus secundus a primo tum tertius a secundo propemodum 180
gradibus distarent, incommodum illud hoc modo tollere non liceret; sed praestat,
huiusmodi observationes, e quibus per rei naturam determinatio accurata
situs orbitae erui omnino nequit, ad calculum elementorum haud adhibere.

Praeterea haec methodus eo quoque se commendat, quod nullo negotio
aestimari potest, quantas variationes elementa patiantur, si manentibus locis
extremis medius paullulum mutetur: hoc itaque modo iudicium ferri poterit
qualecunque de gradu praecisionis elementis inventis tribuendae.

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{orig-native-172-article125}{}\pdfbookmark[2]{125.}{orig-article-125}\textbf{125.}\end{center}
Levi mutatione applicata e methodo praecedente \emph{secundam} eliciemus. A
distantiis in duabus observationibus profecti, perinde ut in illa, cuncta elementa
determinabimus; ex his vero non locum geocentricum pro observatione
tertia computabimus, sed tantummodo usque ad locum heliocentricum in orbita
progrediemur; ex altera parte eundem locum heliocentricum per problema
in artt. 74, 75 tractatum e loco geocentrico observato atque situ plani orbitae
derivabimus; hae duae determinationes inter se differentes (nisi forte valores
veri ipsarum $x,y$ suppositi fuerint) ipsas $X,Y$ nobis suppeditabunt, accepta
pro $X$ differentia inter duos valores longitudinis in orbita, atque pro $Y$ \SourceLeaf{173}differentia
inter duos valores radii vectoris, aut potius logarithmi eius. Haecce
methodus iisdem monitionibus obnoxia est, quas in art. praec. attigimus: adiungere
oportet aliam, scilicet, quod locus heliocentricus in orbita e geocentrico
deduci nequit, quoties locus terrae in alterutrum nodorum orbitae incidit;
tunc itaque hanc methodum applicare non licet. Sed in eo quoque
casu, ubi locus terrae ab alterutro nodorum perparum distat, hac methodo abstinere
conveniet, quoniam suppositio, variationibus parvis ipsarum $x,y$ respondere
variationes proportionales ipsarum $X,Y$, nimis erronea evaderet, per
rationem ei quam in art. praec. attigimus similem. Sed hic quoque remedium
e permutatione loci medii cum aliquo extremorum, cui locus terrae a nodis
magis remotus respondeat, petere licebit, nisi forte in omnibus tribus observationibus
terra in nodorum viciniis versata fuerit.

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{orig-native-173-article126}{}\pdfbookmark[2]{126.}{orig-article-126}\textbf{126.}\end{center}
Methodus praecedens ad \emph{tertiam} illico sternit viam. Determinentur, perinde
ut ante, e distantiis corporis coelestis a terra in observationibus extremis
longitudines respondentes in orbita cum radiis vectoribus. Adiumento positionis
plani orbitae, quam hic calculus suppeditaverit, eruatur ex observatione
media longitudo in orbita atque radius vector. Tunc autem computentur ex
his tribus locis heliocentricis elementa reliqua per problema in artt. 82, 83
tractatum, quae operatio ab observationum temporibus independens erit. Hoc
itaque modo innotescent tres anomaliae mediae atque motus diurnus, unde
ipsa temporum intervalla inter observationem primam et secundam atque inter
secundam et tertiam computare licebit. Horum differentiae ab intervallis veris
pro $X$ et $Y$ accipientur.

Haec methodus minus idonea esset, quoties motus heliocentricus arcum
exiguum tantum complectitur. In tali enim casu ista orbitae determinatio (ut
iam in art. 82 monuimus) a quantitatibus tertii ordinis pendet, adeoque praecisionem
sufficientem non admittit. Variationes levissimae in valoribus ipsarum
$x,y$ producere possent variationes permagnas in elementis adeoque etiam
in valoribus ipsarum $X,Y$ neque has illis proportionales supponere liceret.
Quoties autem tres loci motum heliocentricum considerabilem subtendunt, methodi
usus utique succedet optime, siquidem exceptionibus in artt. praec. \SourceLeaf{174}explicatis
haud turbetur, ad quas manifesto in hac quoque methodo respiciendum
erit.

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{orig-native-174-article127}{}\pdfbookmark[2]{127.}{orig-article-127}\textbf{127.}\end{center}
Postquam tres loci heliocentrici eo quem in art. praec. descripsimus modo
eruti sunt, sequenti quoque modo procedi poterit. Determinentur elementa
reliqua per problema in artt. 85—105 tractatum primo e loco primo et secundo
cum intervallo temporis respondente, dein vero eodem modo e loco secundo
et tertio temporisque intervallo respondente: ita pro singulis elementis
duo valores prodibunt, e quorum differentiis duas ad libitum pro $X$ et $Y$
accipere licebit. Magnopere hanc methodum commendat commodum haud
spernendum, quod in hypothesibus primis elementa reliqua, praeter duo ea
quae ad stabiliendum $X$ et $Y$ eliguntur, omnino negligere licet, quae in ultimo
demum calculo, valoribus correctis ipsarum $x,y$ superstructo, determinabuntur
sive e sola combinatione prima, sive e sola secunda, sive quod plerumque
praeferendum est e combinatione loci primi cum tertio. Ceterum electio illorum
duorum elementorum, quae generaliter loquendo arbitraria est, magnam
solutionum varietatem suppeditat; adoptari poterunt e. g. logarithmus semiparametri
cum logarithmo semiaxis maioris, vel prior cum excentricitate, vel
cum eadem posterior, vel cum aliquo horum elementorum longitudo perihelii:
combinari quoque poterit aliquod horum quatuor elementorum cum anomalia
excentrica loco medio in utroque calculo respondente, siquidem orbita elliptica
evaserit, ubi formulae 27—30 art. 96 calculum maxime expeditum afferent.
In casibus specialibus autem haec electio quadam circumspectione indiget;
ita e. g. in orbitis ad parabolae similitudinem vergentibus semiaxis maior $a$
ipsiusve logarithmus minus idonei forent, quippe quorum variationes immodicae
variationibus ipsarum $x,y$ haud proportionales censeri possent: in tali
casu magis e re esset eligere $\dfrac{1}{a}\mathpunct{\cdot}$ Sed his cautelis eo minus immoramur,
quum methodus quinta in art. seq. explicanda quatuor hactenus expositis in
omnibus fere casibus palmam praeripiat.

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{orig-native-174-article128}{}\pdfbookmark[2]{128.}{orig-article-128}\textbf{128.}\end{center}
Designemus tres radios vectores eodem modo erutos ut in artt. 125, 126
per $r,r',r''$; motum angularem heliocentricum in orbita a loco secundo ad
\SourceLeaf{175}tertium per $2f$, a primo ad tertium per $2f'$, a primo ad secundum per $2f''$,
ita ut habeatur $f'=f+f''$; sit porro
\[
r'r''\sin2f=n,\qquad rr''\sin2f'=n',\qquad rr'\sin2f''=n'';
\]
denique producta quantitatis constantis $k$ (art. 2) in temporis intervalla ab
observatione secunda ad tertiam, a prima ad tertiam, a prima ad secundam
resp. $\theta,\theta',\theta''$. Incipiatur computus duplex elementorum (perinde ut in art.
praec.) tum ex $r,r',f''$ et $\theta''$, tum ex $r',r'',f,\theta$: in utroque vero calculo non
ad elementa ipsa progredieris, sed subsistes, quamprimum quantitas ea, quae
rationem sectoris elliptici ad triangulum exprimit, supraque (art. 91) per $y$ vel
$-Y$ denotata est, eruta fuerit. Sit valor huius quantitatis in calculo primo
$\eta''$, in secundo $\eta$. Habebimus itaque per formulam 18 art. 95 pro semiparametro
$p$ valorem duplicem:
\[
\BareRoot{p}=\frac{\eta''n''}{\theta''}\qquad\text{atque}\qquad
\BareRoot{p}=\frac{\eta n}{\theta}\mathpunct{\cdot}
\]
Sed per art. 82 habemus insuper valorem tertium
\[
p=\frac{4rr'r''\sin f\sin f'\sin f''}{n-n'+n''}\mathpunct{\raisebox{.45ex}{,}}
\]
qui tres valores manifesto identici esse deberent, si pro $x,y$ ab initio valores
veri accepti fuissent. Quamobrem esse deberet
\[
\frac{\theta''}{\theta}=\frac{\eta''n''}{\eta n}
\]
\[
\begin{aligned}
n-n'+n''&=\frac{4\theta\theta''rr'r''\sin f\sin f'\sin f''}{\eta\eta''nn''}\\[5pt]
&=\frac{n'\theta\theta''}{2\eta\eta''rr'r''\cos f\cos f'\cos f''}\mathpunct{\cdot}
\end{aligned}
\]
Nisi itaque his aequationibus iam in primo calculo sponte satisfit, statuere
licebit
\[
\begin{aligned}
X&=\log\frac{\eta n\theta''}{\eta''n''\theta}\\[5pt]
Y&=n-n'+n''-\frac{n'\theta\theta''}{2\eta\eta''rr'r''\cos f\cos f'\cos f''}\mathpunct{\cdot}
\end{aligned}
\]

Haec methodus applicationem aeque generalem patitur, ac secunda in
art. 125 explicata, magnum vero lucrum est, quod in hacce quinta hypotheses
primae evolutionem elementorum ipsorum non requirunt, sed in media quasi
via subsistunt. Ceterum simulatque in hac operatione eo perventum est, ut
praevideri possit, hypothesin novam a veritate haud sensibiliter discrepaturam
esse, in hac elementa ipsa vel duntaxat ex $r,r',f'',\theta''$, vel ex $r',r'',f,\theta$, vel
quod praestat ex $r,r'',f',\theta'$ determinare sufficiet.

\SourceLeaf{176}\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{orig-native-176-article129}{}\pdfbookmark[2]{129.}{orig-article-129}\textbf{129.}\end{center}
Quinque methodi hactenus expositae protinus ad totidem alias viam sternunt,
quae ab illis eo tantum differunt, quod pro $x$ et $y$ loco distantiarum a
terra, inclinatio orbitae atque longitudo nodi ascendentis accipiuntur. Hae
igitur methodi novae ita se habent:

I. Determinantur ex $x$ et $y$ duobusque locis geocentricis extremis secundum
artt. 74, 75 longitudines heliocentricae in orbita radiique vectores, atque
hinc et ex temporibus respondentibus omnia reliqua elementa; ex his denique
locus geocentricus pro tempore observationis mediae, cuius differentiae a loco
observato in longitudine et latitudine ipsas $X$ et $Y$ suppeditabunt.

Quatuor reliquae methodi in eo conveniunt, quod e positione plani orbitae
locisque geocentricis omnes tres longitudines heliocentricae in orbita radiique
vectores respondentes computantur. Dein autem

II. elementa reliqua determinantur e duobus locis extremis tantum atque
temporibus respondentibus; secundum haec elementa calculantur pro tempore
observationis mediae longitudo in orbita atque radius vector, quarum quantitatum
differentiae a valoribus prius inventis, i. e. e loco geocentrico deductis,
ipsas $X,Y$ exhibebunt.

III. Aut derivantur orbitae dimensiones reliquae ex omnibus tribus locis
heliocentricis (artt. 82, 83), in quem calculum tempora non ingrediuntur: dein
temporum intervalla eruuntur, quae in orbita ita inventa inter observationem
primam et secundam, atque inter hanc et tertiam elapsa esse deberent, et
quorum differentiae a veris ipsas $X,Y$ nobis suggerent.

IV. Calculantur elementa reliqua duplici modo, puta tum e combinatione
loci primi cum secundo, tum e combinatione secundi cum tertio, adhibitis
temporum intervallis respondentibus. Comparatis hisce duobus elementorum
systematibus inter se, e differentiis duae quaecunque pro $X,Y$ accipi poterunt.

V. Sive denique idem calculus duplex tantummodo usque ad valores quantitatis
in art. 91 per $y$ denotatae producitur, ac dein pro $X,Y$ expressiones
in art. praec. traditae adoptantur.

Ut quatuor ultimis harum methodorum tuto uti liceat, loci terrae pro
omnibus tribus observationibus orbitae nodis non nimis vicini esse debent:
\SourceLeaf{177}contra usus methodi primae tamtummodo requirit, ut eadem conditio in duabus
observationibus extremis locum habeat, sive potius (quoniam locum medium
pro aliquo extremorum substituere licet), ut e tribus locis terrae non
plures quam unus in nodorum viciniis versentur.

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{orig-native-177-article130}{}\pdfbookmark[2]{130.}{orig-article-130}\textbf{130.}\end{center}
Decem methodi inde ab art. 124 explicatae innituntur suppositioni, valores
approximatos distantiarum corporis coelestis a terra, aut positionis plani
orbitae, iam in potestate esse. Quoties quidem id agitur, ut dimensiones
orbitae, quarum valores approximati iam alicunde innotuerunt, puta per calculum
anteriorem observationibus aliis innixum, per observationes magis ab invicem
remotas corrigantur, postulatum illud nullis manifesto difficultatibus obnoxium
erit. Sed hinc nondum liquet, quonam modo calculum primum aggredi liceat,
ubi omnes orbitae dimensiones penitus adhuc incognitae sunt: hic vero
problematis nostri casus longe gravissimus atque difficillimus est, uti iam
ex problemate analogo in theoria cometarum praesumi potest, quod quamdiu
geometras torserit quotque tentaminibus irritis originem dederit satis constat.
Ut problema nostrum recte solutum censeri possit, manifesto conditionibus
sequentibus satisfieri oportet, siquidem solutio ad instar normae inde ab
art. 119 explicatae exhibetur: \emph{Primo} quantitates $x,y$ tali modo sunt
eligendae, ut valores ipsarum approximatos ex ipsa problematis natura petere
liceat, saltem, quamdiu corporis coelestis motus heliocentricus intra
observationes non nimis magnus est. \emph{Secundo} autem requiritur, ut variationibus
exiguis quantitatum $x,y$ variationes non nimis magnae in quantitatibus inde
derivandis respondeant, ne errores in illarum valoribus suppositis forte
commissi impediant, quominus has quoque pro approximatis habere liceat.
Denique \emph{tertio} postulamus, ut operationes, per quas a quantitatibus $x,y$
successive usque ad $X,Y$ progrediendum est, non nimis prolixae evadant.

Hae conditiones criterium subministrabunt, secundum quod de cuiusvis
methodi praestantia iudicium ferri poterit: adhuc evidentius quidem ea
applicationibus frequentibus se manifestabit. Methodus ea, quam exponere iam
accingimur, et quae quodammodo tamquam pars gravissima huius operis
consideranda est, illis conditionibus ita satisfacit, ut nihil amplius desiderandum
\SourceLeaf{178}relinquere videatur. Quam antequam in forma ad praxin commodissima explicare
aggrediamur, quasdam considerationes praeliminares praemittemus, aditumque
quasi ad illam, qui alias forsan obscurior minusque obvius videri possit,
illustrabimus atque aperiemus.

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{orig-native-178-article131}{}\pdfbookmark[2]{131.}{orig-article-131}\textbf{131.}\end{center}
In art. 114 ostensum est, si ratio inter quantitates illic atque in art. 128
per $n,n',n''$ denotatas cognita fuerit, corporis coelestis distantias a terra per
formulas persimplices determinari posse. Quodsi itaque pro $x,y$ assumerentur
quotientes $\dfrac{n}{n'},\ \dfrac{n''}{n'}$, pro his quantitatibus in eo casu, ubi motus heliocentricus
inter observationes haud ita magnus est, statim valores approximati $\dfrac{\theta}{\theta'},\ \dfrac{\theta''}{\theta'}$
se offerent (accipiendo characteres $\theta,\theta',\theta''$ in eadem significatione ut in art. 128):
hinc itaque solutio obvia problematis nostri demanare videtur, si ex $x$ et $y$
distantiae duae a terra eliciantur, ac dein ad instar alicuius ex quinque methodis
artt. 124—128 procedatur. Revera, acceptis quoque characteribus $\eta,\eta''$
in significatione art. 128, designatoque analogice per $\eta'$ quotiente orto ex divisione
sectoris inter duos radios vectores contenti per aream trianguli inter
eosdem, erit
\[
\frac{n}{n'}=\frac{\theta}{\theta'}\cdot\frac{\eta'}{\eta}\mathpunct{\raisebox{.45ex}{,}}\qquad
\frac{n''}{n'}=\frac{\theta''}{\theta'}\cdot\frac{\eta'}{\eta''}\mathpunct{\raisebox{.45ex}{,}}
\]
patetque facile, si $n,n',n''$ tamquam quantitates parvae primi ordinis spectentur,
esse generaliter loquendo $\eta-1,\eta'-1,\eta''-1$ quantitates secundi ordinis,
adeoque valores ipsarum $x,y$ approximatos $\dfrac{\theta}{\theta'},\ \dfrac{\theta''}{\theta'}$ a veris differre tantummodo
quantitatibus secundi ordinis. Nihilominus re propius considerata methodus
haecce omnino inepta invenitur, cuius phaenomeni rationem paucis explicabimus.
Levi scilicet negotio perspicitur, quantitatem $(0.1.2)$, per quam
distantiae in formulis 9, 10, 11 art. 114 multiplicatae sunt, ad minimum tertii
ordinis fieri, contra e.\ g. in aequ. 9 quantitates $(\mathrm{O}.1.2)$, $(\mathrm{I}.1.2)$, $(\mathrm{II}.1.2)$ primi
ordinis; hinc autem facile sequitur, errorem secundi ordinis in valoribus quantitatum
$\dfrac{n}{n'},\ \dfrac{n''}{n'}$ commissum producere in valoribus distantiarum errorem ordinis
$0$. Quamobrem, secundum vulgarem loquendi usum, distantiae tunc quoque
errore finito affectae prodirent, quando temporum intervalla infinite parva
sunt, adeoque neque has distantias neque reliquas quantitates inde derivandas
ne pro approximatis quidem habere liceret, methodusque conditioni secundae
art. praec. adversaretur.

\par\Needspace{6\baselineskip}\medskip
\begin{center}\SourceLeaf{179}\hypertarget{orig-native-179-article132}{}\pdfbookmark[2]{132.}{orig-article-132}\textbf{132.}\end{center}
Statuendo brevitatis gratia
\[
(0.1.2)=a,\qquad (0.\mathrm{I}.2)D'=-b,\qquad (0.\mathrm{O}.2)D=c,\qquad (0.\mathrm{II}.2)D''=d,
\]
ita ut aequatio 10 art. 114 fiat
\[
a\delta'=b+c\cdot\frac{n}{n'}+d\cdot\frac{n''}{n'}\mathpunct{\raisebox{.45ex}{,}}
\]
coëfficientes $c$ et $d$ quidem erunt primi ordinis, facile vero ostendi potest,
differentiam $c-d$ ad secundum ordinem referendam esse. Hinc vero sequitur,
valorem quantitatis $\dfrac{cn+dn''}{n+n''}$ ex suppositione approximata $n:n''=\theta:\theta''$ prodeuntem
errore quarti tantum ordinis affectum esse, quin adeo quinti tantum, quoties
observatio media ab extremis aequalibus intervallis distat. Fit enim iste error
\[
=\frac{c\theta+d\theta''}{\theta+\theta_{,}''}
-\frac{cn+dn''}{n+n''}
=\frac{\theta\theta''(d-c)(\eta''-\eta)}{(\theta+\theta'')(\eta''\theta+\eta\theta'')}\mathpunct{\raisebox{.45ex}{,}}
\]
ubi denominator secundi ordinis est, numeratorisque factor alter $\theta\theta''(d-c)$
quarti, alter $\eta''-\eta$ secundi, vel in casu isto speciali tertii ordinis. Exhibita
itaque aequatione illa in hacce forma
\[
a\delta'=b+\frac{cn+dn''}{n+n''}\cdot\frac{n+n''}{n'}\mathpunct{\raisebox{.45ex}{,}}
\]
manifestum est, vitium methodi in art. praec. propositae non inde oriri, quod
quantitates $n,n''$ hisce $\theta,\theta''$ proportionales suppositae sunt, sed inde, quod
\textit{insuper} $n'$ ipsi $\theta'$ proportionalis statuta est. Hoc quippe modo loco factoris
$\dfrac{n+n''}{n'}$ valor minus exactus $\dfrac{\theta+\theta''}{\theta'}=1$ introducitur, a quo verus
\[
=1+\frac{\theta\theta''}{2\eta\eta''rr'r''\cos f\cos f'\cos f''}
\]
quantitate ordinis secundi discrepat (art. 128).

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{orig-native-179-article133}{}\pdfbookmark[2]{133.}{orig-article-133}\textbf{133.}\end{center}
Quum cosinus angulorum $f,f',f''$, perinde ut quantitates $\eta,\eta''$ ab unitate
differentia secundi ordinis discrepent, patet, si pro $\dfrac{n+n''}{n'}$ valor approximatus
$1+\dfrac{\theta\theta''}{2rr'r''}$ introducatur, errorem quarti ordinis committi. Quodsi itaque loco
aequationis art. 114 haecce adhibetur
\[
a\delta'=b+\frac{c\theta+d\theta''}{\theta'}\left(1+\frac{\theta\theta''}{2rr'r''}\right)\mathpunct{\raisebox{.45ex}{,}}
\]
\SourceLeaf{180}in valorem distantiae $\delta'$ redundabit error secundi ordinis, quando observationes
extremae a media aequidistant, vel primi ordinis in casibus reliquis. Sed
haecce nova aequationis illius forma ad determinationem ipsius $\delta'$ haud idonea
est, quia quantitates adhuc incognitas $r,r',r''$ involvit.
\par
Iam generaliter loquendo quantitates $\dfrac{r}{r'}\mathpunct{\raisebox{.45ex}{,}}\;\dfrac{r''}{r'}$ ab unitate differentia primi
ordinis distant, et perinde etiam productum $\dfrac{rr''}{r'r'}$: in casu speciali saepius commemorato
facile perspicitur, hoc productum differentia secundi ordinis tantum
ab unitate discrepare. Quin adeo quoties orbita ellipsis parum excentrica est,
ita ut excentricitatem tamquam quantitatem primi ordinis spectare liceat, differentia
$\dfrac{rr''}{r'r'}$ ad ordinem uno gradu adhuc altiorem referri poterit. Manifestum
est itaque, errorem illum eiusdem ordinis ut antea manere, si in aequatione
nostra pro $\dfrac{\theta\theta''}{2rr'r''}\mathpunct{\raisebox{.45ex}{,}}$ substituatur $\dfrac{\theta\theta''}{2r'^3}\mathpunct{\raisebox{.45ex}{,}}$ unde nanciscitur formam sequentem
\[
a\delta'=b+\frac{c\theta+d\theta''}{\theta'}\left(1+\frac{\theta\theta''}{2r'^3}\right)\mathpunct{\cdot}
\]
Continet quidem haec aequatio etiamnum quantitatem incognitam $r'$, quam
tamen eliminari posse patet, quum tantummodo a $\delta'$ atque quantitatibus cognitis
pendeat. Quodsi dein aequatio rite ordinaretur, ad \textit{octavum} gradum ascenderet.

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{orig-native-180-article134}{}\pdfbookmark[2]{134.}{orig-article-134}\textbf{134.}\end{center}
Ex praecedentibus iam ratio percipietur, cur in methodo nostra pro $\boldsymbol{x},\boldsymbol{y}$
resp. quantitates
\[
\frac{n''}{n}=P\qquad\text{atque}\qquad
2\left(\frac{n+n''}{n'}-1\right)r'^3=Q
\]
accepturi simus. Patet enim \textit{primo}, si $P$ et $Q$ tamquam cognitae spectentur,
$\delta'$ inde per aequationem
\[
a\delta'=b+\frac{c+dP}{1+P}\left(1+\frac{Q}{2r'^3}\right)
\]
determinari posse, ac dein $\delta$ et $\delta''$ per aequationes 4, 6 art. 114, quum habeatur
\[
\frac{n}{n'}=\frac{1}{1+P}\left(1+\frac{Q}{2r'^3}\right)\mathpunct{\raisebox{.45ex}{,}}\qquad
\frac{n''}{n'}=\frac{P}{1+P}\left(1+\frac{Q}{2r'^3}\right)\mathpunct{\cdot}
\]
\textit{Secundo} manifestum est, in hypothesi prima pro quantitatibus $P,Q$, quarum
valores exacte veri sunt
\SourceLeaf{181}
\[
\frac{\theta''}{\theta}\cdot\frac{\eta}{\eta''}\mathpunct{\raisebox{.45ex}{,}}\qquad
\frac{r'r'\theta\theta''}{rr''\eta\eta''\cos f\cos f'\cos f''}\mathpunct{\raisebox{.45ex}{,}}
\]
statim obvios esse valores approximatos $\dfrac{\theta''}{\theta}\mathpunct{\raisebox{.45ex}{,}}\;\theta\theta''$, ex qua hypothesi in determinationem
ipsius $\delta'$ et proin etiam ipsarum $\delta,\delta''$ redundabunt errores primi
ordinis, vel secundi in casu speciali pluries commemorato. Ceterum etiamsi
his conclusionibus, generaliter loquendo, tutissime fidendum sit, tamen in casu
quodam speciali vim suam perdere possunt, scilicet quoties quantitas $(0.1.2)$,
quae in genere est ordinis tertii, fortuito fit $=0$ vel tam parva, ut ad altiorem
ordinem referri debeat. Hoc evenit, quoties motus geocentricus in sphaera
coelesti prope locum medium punctum inflexionis sistit. Denique apparet, ut
methodus nostra in usum vocari possit, necessario requiri, ut motus heliocentricus
inter tres observationes non nimis magnus sit: sed haec restrictio, per
problematis complicatissimi naturam, nullo modo evitari potest, neque etiam
pro incommodo habenda est, quoniam semper in votis erit, determinationem
primam orbitae incognitae corporis coelestis novi quam primum licet suscipere.
Praeterea restrictio illa sensu satis lato accipi potest, uti exempla infra tradenda
ostendent.

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{orig-native-181-article135}{}\pdfbookmark[2]{135.}{orig-article-135}\textbf{135.}\end{center}
Disquisitiones praecedentes eum in finem allatae sunt, ut principia, quibus
methodus nostra innititur, verusque eius quasi nervus eo clarius perspiciantur:
tractatio ipsa autem methodum in forma prorsus diversa exhibebit, quam post
applicationes frequentissimas tamquam commodissimam inter plures alias a
nobis tentatas commendare possumus. Quum in determinanda orbita incognita
e tribus observationibus totum negotium semper ad aliquot hypotheses aut
potius approximationes successivas reducatur, pro lucro eximio habendum erit,
si calculum ita adornare successerit, ut iam ab initio operationes quam plurimas,
quae non a $P$ et $Q$ sed unice a combinatione quantitatum cognitarum
pendeant, ab ipsis hypothesibus separare liceat. Tunc manifesto has operationes
praeliminares, singulis hypothesibus communes, semel tantum exsequi
oportet, hypothesesque ipsae ad operationes quam paucissimas reducuntur.
Perinde maximi momenti erit, si in singulis hypothesibus usque ad ipsa elementa
progredi haud opus fuerit, horumque computum usque ad hypothesin
\SourceLeaf{182}postremam reservare liceat. Utroque respectu methodus nostra, quam exponere
iam aggredimur, nihil desiderandum relinquere videtur.

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{orig-native-182-article136}{}\pdfbookmark[2]{136.}{orig-article-136}\textbf{136.}\end{center}
Ante omnia tres locos heliocentricos terrae in sphaera coelesti $A,A'\;A''$
(fig. 4) cum tribus locis geocentricis respondentibus corporis coelestis $B,B',B''$
per circulos maximos iungere, atque tum positionem horum circulorum maximorum
respectu eclipticae (siquidem eclipticam pro plano fundamentali adoptamus),
tum situm punctorum $B,B',B''$ in ipsis computare oportet. Sint $\alpha,\alpha',\alpha''$
tres corporis coelestis longitudines geocentricae; $\beta,\beta',\beta''$ latitudines; $l,l',l''$
longitudines heliocentricae terrae, cuius latitudines statuimus $=0$ (art. 117, 72).
Sint porro $\gamma,\gamma',\gamma''$ circulorum maximorum ab $A,A',A''$ resp. ad $B,B',B''$ ductorum
inclinationes ad eclipticam: quas inclinationes, ut in ipsarum determinatione
normam fixam sequamur, perpetuo respectu eius eclipticae partis mensurabimus,
quae a punctis $A,A',A''$ secundum ordinem signorum sita est, ita
ut ipsarum magnitudo a $0$ usque ad $360^0$ numeretur, sive quod eodem redit,
in parte boreali a $0$ usque ad $180^0$, in australi a $0$ usque ad $-180^0$. Arcus
$AB,A'B',A''B''$, quos semper intra $0$ et $180^0$ statuere licebit, designamus per
$\delta,\delta',\delta''$. Ita pro determinatione ipsarum $\gamma,\delta$ habemus formulas
\[
\begin{aligned}
1)\quad&\operatorname{tang}\gamma=\frac{\operatorname{tang}\beta}{\sin(\alpha-l)}\\[.7ex]
2)\quad&\operatorname{tang}\delta=\frac{\operatorname{tang}(\alpha-l)}{\cos\gamma}\mathpunct{\raisebox{.45ex}{,}}
\end{aligned}
\]
quibus si placet ad calculi confirmationem adiici possunt sequentes:
\[
\sin\delta=\frac{\sin\beta}{\sin\gamma}\mathpunct{\raisebox{.45ex}{,}}\qquad
\cos\delta=\cos\beta\cos(\alpha-l).
\]
Pro determinandis $\gamma',\delta',\gamma'',\delta''$ manifesto formulae prorsus analogae habentur.
Quodsi simul fuerit $\beta=0$, $\alpha-l=0$ vel $=180^0$, i.\,e. si corpus coeleste simul
in oppositione vel coniunctione atque in ecliptica fuerit, $\gamma$ fieret indeterminata:
at supponemus, hunc casum in nulla trium observationum locum habere.

Si loco eclipticae aequator tamquam planum fundamentale adoptatum est,
ad positionem trium circulorum maximorum respectu aequatoris determinandam
praeter inclinationes insuper requirentur rectascensiones intersectionum cum
\SourceLeaf{183}aequatore: nec non praeter distantias punctorum $B,B',B''$ ab his intersectionibus
etiam distantias punctorum $A,A',A''$ ab iisdem computare oportebit.
Quae quum a problemate in art. 110 tractato pendeant, formularum evolutioni
hic non immoramur.

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{orig-native-183-article137}{}\pdfbookmark[2]{137.}{orig-article-137}\textbf{137.}\end{center}
Negotium \emph{secundum} erit determinatio situs relativi illorum trium circulorum
maximorum inter se, qui pendebit a situ intersectionum mutuarum et ab
inclinationibus. Quae si absque ambiguitate ad notiones claras ac generales
reducere cupimus, ita ut non opus sit pro singulis casibus diversis ad figuras
peculiares recurrere, quasdam dilucidationes praeliminares praemittere oportebit.
\emph{Primo} scilicet in quovis circulo maximo duae \emph{directiones} oppositae aliquo modo
distinguendae sunt, quod fiet, dum alteram tamquam progressivam seu positivam,
alteram tamquam retrogradam seu negativam consideramus. Quod quum
per se prorsus arbitrarium sit, ut normam certam stabiliamus, semper directiones
ab $A,A',A''$ versus $B,B',B''$ ceu positivas considerabimus; ita e.\,g. si
intersectio circuli primi cum secundo per distantiam positivam a puncto $A$
exhibetur, haec capienda subintelligetur ab $A$ versus $B$ (ut $D''$ in figura nostra);
si vero negativa esset, ipsam ab altera parte ipsius $A$ sumere oporteret. \emph{Secundo}
vero etiam duo haemisphaeria, in quae omnis circulus maximus sphaeram
integram dirimit, denominationibus idoneis distinguenda sunt: et quidem
hemisphaerium \emph{superius} vocabimus, quod in superficie interiori sphaerae circulum
maximum directione progressiva permeanti ad dextram est, alterum \emph{inferius}.
Plaga itaque superior analoga erit hemisphaerio boreali respectu eclipticae
vel aequatoris, inferior australi.

His rite intellectis, \emph{ambas} duorum circulorum maximorum intersectiones
commode ab invicem distinguere licebit: in una scilicet circulus primus e secundi
regione inferiori in superiorem tendit, vel quod idem est secundus e
primi regione superiori in inferiorem; in altera intersectione opposita locum
habent. Per se quidem prorsus arbitrarium est, quasnam intersectiones in
problemate nostro eligere velimus: sed ut hic quoque iuxta normam invariabilem
procedamus, eas semper adoptabimus ($D,D',D''$ in fig. 4), ubi resp.
circulus tertius $A''B''$ in secundi $A'B'$, tertius in primi $AB$, secundus in primi
plagam superiorem transit. Situs harum intersectionum determinabitur per
\SourceLeaf{184}ipsarum distantias a punctis $A'$ et $A''$, $A$ et $A''$, $A$ et $A'$, quas simpliciter
per $A'D,A''D,AD',A''D',AD'',A'D''$ designabimus. Quibus ita factis circulorum
inclinationes mutuae erunt anguli, qui resp. in his intersectionum
punctis $D,D',D''$ inter circulorum se secantium partes eas continentur, quae
in directione progressiva iacent: has inclinationes, semper inter $0$ et $180^0$ accipiendas,
per $\varepsilon,\varepsilon',\varepsilon''$ denotabimus. Determinatio harum novem quantitatum
incognitarum e cognitis manifesto ab eodem problemate pendet, quod in art. 55
tractavimus: habemus itaque aequationes sequentes:
\[
\begin{aligned}
3)\quad&\sin\tfrac12\varepsilon\sin\tfrac12(A'D+A''D)=\sin\tfrac12(l''-l')\sin\tfrac12(\gamma''+\gamma')\\[.5ex]
4)\quad&\sin\tfrac12\varepsilon\cos\tfrac12(A'D+A''D)=\cos\tfrac12(l''-l')\sin\tfrac12(\gamma''-\gamma')\\[.5ex]
5)\quad&\cos\tfrac12\varepsilon\sin\tfrac12(A'D-A''D)=\sin\tfrac12(l''-l')\cos\tfrac12(\gamma''+\gamma')\\[.5ex]
6)\quad&\cos\tfrac12\varepsilon\cos\tfrac12(A'D-A''D)=\cos\tfrac12(l''-l')\cos\tfrac12(\gamma''-\gamma').
\end{aligned}
\]
Ex aequationibus 3 et 4 innotescent $\tfrac12(A'D+A''D)$ et $\sin\tfrac12\varepsilon$, e duabus reliquis
$\tfrac12(A'D-A''D)$ et $\cos\tfrac12\varepsilon$; hinc $A'D,A''D$ et $\varepsilon$. Ambiguitas determinationi arcuum
$\tfrac12(A'D+A''D)$, $\tfrac12(A'D-A''D)$ per tangentes adhaerens conditione ea
decidetur, quod $\sin\tfrac12\varepsilon$ et $\cos\tfrac12\varepsilon$ positivi evadere debent, consensusque inter
$\sin\tfrac12\varepsilon$ et $\cos\tfrac12\varepsilon$ toti calculo confirmando inserviet.

Determinatio quantitatum $AD',A''D',\varepsilon',AD'',A'D'',\varepsilon''$ prorsus simili
modo perficietur, neque opus erit octo aequationes ad hunc calculum adhibendas
huc transscribere, quippe quae ex aequ. 3---6 sponte prodeunt, si
\[
\begin{array}{r c|c|c|c|c|c}
 & A'D & A''D & \varepsilon & l''-l' & \gamma'' & \gamma'\\
\text{cum} & AD' & A''D' & \varepsilon' & l''-l & \gamma'' & \gamma\\
\text{vel cum} & AD'' & A'D'' & \varepsilon'' & l'-l & \gamma' & \gamma
\end{array}
\]
resp. commutantur.

Nova adhuc totius calculi confirmatio derivari potest e relatione mutua
inter latera angulosque trianguli sphaerici inter puncta $D,D',D''$ formati,
unde demanant aequationes generalissime verae, quamcunque situm haec puncta
habeant:
\[
\frac{\sin(AD'-AD'')}{\sin\varepsilon}=\frac{\sin(A'D-A'D'')}{\sin\varepsilon'}=\frac{\sin(A''D-A''D')}{\sin\varepsilon''}\mathpunct{\cdot}
\]

Denique si loco eclipticae aequator tamquam planum fundamentale electus
\SourceLeaf{185}est, calculus mutationem non subit, nisi quod pro terrae locis heliocentricis
$A,A',A''$ substituer\rotatebox[origin=c]{180}{e} oportet ea aequatoris puncta, ubi a circulis $AB,A'B',A''B''$
secatur; accipiendae sunt itaque pro $l,l',l''$ ascensiones rectae harum
intersectionum, nec non pro $A'D$ distantia puncti $D$ ab intersectione secunda etc.

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{orig-native-185-article138}{}\pdfbookmark[2]{138.}{orig-article-138}\textbf{138.}\end{center}
Negotium \emph{tertium} iam in eo consistit, ut duo loci geocentrici extremi corporis
coelestis, i.\,e. puncta $B,B''$, per circulum maximum iungantur, huiusque
intersectio cum circulo maximo $A'B'$ determinetur. Sit $B^*$ haec intersectio,
atque $\delta'-\sigma$ eius distantia a puncto $A'$, nec non $\alpha^*$ eius longitudo, $\beta^*$
latitudo. Habemus itaque, propterea quod $B,B^*,B''$ in eodem circulo maximo
iacent, aequationem satis notam
\[
\begin{aligned}
0={}&\operatorname{tang}\beta\sin(\alpha''-\alpha^*)-\operatorname{tang}\beta^*\sin(\alpha''-\alpha)\\
&+\operatorname{tang}\beta''\sin(\alpha^*-\alpha),
\end{aligned}
\]
quae, substituendo $\operatorname{tang}\gamma'\sin(\alpha^*-l')$ pro $\operatorname{tang}\beta^*$, sequentem formam induit
\[
\begin{aligned}
0={}&\cos(\alpha^*-l')\{\operatorname{tang}\beta\sin(\alpha''-l')-\operatorname{tang}\beta''\sin(\alpha-l')\}\\
&-\sin(\alpha^*-l')\{\operatorname{tang}\beta\cos(\alpha''-l')\\
&\qquad+\operatorname{tang}\gamma'\sin(\alpha''-\alpha)-\operatorname{tang}\beta''\cos(\alpha-l')\}.
\end{aligned}
\]
Quare quum sit $\operatorname{tang}(\alpha^*-l')=\cos\gamma'\operatorname{tang}(\delta'-\sigma)$, habebimus
\[
\begin{gathered}
\operatorname{tang}(\delta'-\sigma)=\\[.4ex]
\frac{\operatorname{tang}\beta\sin(\alpha''-l')-\operatorname{tang}\beta''\sin(\alpha-l')}{\begin{gathered}\cos\gamma'(\operatorname{tang}\beta\cos(\alpha''-l')-\operatorname{tang}\beta''\cos(\alpha-l'))\\+\sin\gamma'\sin(\alpha''-\alpha)\end{gathered}}\mathpunct{\cdot}
\end{gathered}
\]

Hinc derivantur formulae sequentes, ad calculum numericum magis accommodatae. Statuatur
\[
\begin{aligned}
7)\quad&\operatorname{tang}\beta\sin(\alpha''-l')-\operatorname{tang}\beta''\sin(\alpha-l')=S\\[.5ex]
8)\quad&\operatorname{tang}\beta\cos(\alpha''-l')-\operatorname{tang}\beta''\cos(\alpha-l')=T\sin t\\[.5ex]
9)\quad&\sin(\alpha''-\alpha)=T\cos t
\end{aligned}
\]
(art. 14, II), eritque
\[
10)\quad\operatorname{tang}(\delta'-\sigma)=\frac{S}{T\sin(t+\gamma')}\mathpunct{\cdot}
\]
Ambiguitas in determinatione arcus $\delta'-\sigma$ per tangentem inde oritur, quod circuli
maximi $A'B',BB''$ in \emph{duobus} punctis se intersecant: nos pro $B^*$ semper
\SourceLeaf{186}adoptabimus intersectionem puncto $B'$ proximam, ita ut $\sigma$ semper cadat inter
limites $-90^0$ et $+90^0$, unde ambiguitas illa tollitur. Plerumque tunc valor
arcus $\sigma$ (qui pendet a \emph{curvatura} motus geocentrici) quantitas satis modica erit,
et quidem generaliter loquendo secundi ordinis, si temporum intervalla tamquam
quantitates primi ordinis spectantur.

Quaenam modificationes calculo applicandae sint, si pro ecliptica aequator
tamquam planum fundamentale electum est, ex annotatione art. praec. sponte
patebit.

Ceterum manifestum est, situm puncti $B^*$ indeterminatum manere, si circuli
$BB'',A'B'$ omnino coinciderent: hunc casum, ubi quatuor puncta $A',B,B',B''$
in eodem circulo maximo iacerent, a disquisitione nostra excludimus.
Conveniet autem in eligendis observationibus eum quoque casum evitare, ubi
situs horum quatuor punctorum a circulo maximo parum distat: tunc enim situs
puncti $B^*$, qui in operationibus sequentibus magni momenti est, per
levissimos observationum errores nimis afficeretur, nec praecisione necessaria
determinari posset. --- Perinde punctum $B^*$ indeterminatum manere patet, quoties
puncta $B,B''$ in unum coincidunt\footnote{Sive etiam quoties sibi opposita sunt, sed de hoc casu non
loquimur, quum methodus nostra ad observationes tantum intervallum
complectentes non sit extendenda.}, in quo casu ipsius circuli $BB''$ positio
indeterminata fieret. Quamobrem hunc quoque casum excludemus, quemadmodum,
per rationes praecedentibus similes, talibus quoque observationibus
abstinendum erit, ubi locus geocentricus primus et ultimus in puncta sphaerae
sibi proxima cadunt.

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{orig-native-186-article139}{}\pdfbookmark[2]{139.}{orig-article-139}\textbf{139.}\end{center}
Sint in sphaera coelesti $C,C',C''$ tria corporis coelestis loca heliocentrica,
quae resp. in circulis maximis $AB,A'B',A''B''$, et quidem inter $A$ et $B$, $A'$ et
$B'$, $A''$ et $B''$ sita erunt (art. 64, III): praeterea puncta $C,C',C''$ in eodem circulo
maximo iacebunt, puta in eo, quem planum orbitae in sphaera coelesti
proiicit. Designabimus per $r,r',r''$ tres corporis coelestis distantias a Sole;
per $\rho,\rho',\rho''$ eiusdem distantias a terra; per $R,R',R''$ terrae distantias a Sole.
Porro statuimus arcus $C'C'',CC'',CC'$ resp. $=2f,2f',2f''$, atque
\[
r'r''\sin2f=n,\qquad rr''\sin2f'=n',\qquad rr'\sin2f''=n''.
\]
\SourceLeaf{187}Habemus itaque
\[
\begin{gathered}
f'=f+f''\\[.4ex]
AC+CB=\delta,\qquad A'C'+C'B'=\delta',\\[.4ex]
A''C''+C''B''=\delta'',
\end{gathered}
\]
nec non
\[
\begin{aligned}
\frac{\sin\delta}{r}&=\frac{\sin AC}{\rho}=\frac{\sin CB}{R}\\[.7ex]
\frac{\sin\delta'}{r'}&=\frac{\sin A'C'}{\rho'}=\frac{\sin C'B'}{R'}\\[.7ex]
\frac{\sin\delta''}{r''}&=\frac{\sin A''C''}{\rho''}=\frac{\sin C''B''}{R''}\mathpunct{\cdot}
\end{aligned}
\]

Hinc patet, simulac situs punctorum $C,C',C''$ innotuerit, quantitates $r,r',r'',\rho,\rho',\rho''$
determinabiles fore. Iam ostendemus, quomodo ille e quantitatibus
\[
\frac{n''}{n}=P,\qquad 2\left(\frac{n+n''}{n'}-1\right)r'^3=Q
\]
elici possit, a quibus methodum nostram proficisci iam supra declaravimus.

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{orig-native-187-article140}{}\pdfbookmark[2]{140.}{orig-article-140}\textbf{140.}\end{center}
Primo observamus, si $N$ fuerit punctum quodcunque circuli maximi $CC'C''$,
distantiaeque punctorum $C,C',C''$ a puncto $N$ secundum directionem eandem
numerentur, quae tendit a $C$ ad $C''$, ita ut generaliter fiat
\[
NC''-NC'=2f,\qquad NC''-NC=2f',\qquad NC'-NC=2f'',
\]
haberi aequationem
\[
\text{I.}\qquad 0=\sin2f\sin NC-\sin2f'\sin NC'+\sin2f''\sin NC''.
\]
Iam supponemus, $N$ accipi in intersectione circulorum maximorum $BB^*B''$,
$CC'C''$, quasi in nodo ascendente prioris supra posteriorem. Designemus per
$\mathfrak{C},\mathfrak{C}',\mathfrak{C}'',\mathfrak{D},\mathfrak{D}',\mathfrak{D}''$ resp. distantias punctorum $C,C',C'',D,D',D''$ a circulo
maximo $BB^*B''$, ab alterutra ipsius parte positive, ab altera opposita negative
acceptas. Hinc manifesto $\sin\mathfrak{C},\sin\mathfrak{C}',\sin\mathfrak{C}''$ resp. proportionales erunt ipsis
$\sin NC,\sin NC',\sin NC''$, unde aequatio I sequentem induit formam
\[
0=\sin2f\sin\mathfrak{C}-\sin2f'\sin\mathfrak{C}'+\sin2f''\sin\mathfrak{C}''
\]
sive multiplicando per $rr'r''$
\SourceLeaf{188}
\[
\text{II.}\qquad 0=nr\sin\mathfrak{C}-n'r'\sin\mathfrak{C}'+n''r''\sin\mathfrak{C}''.
\]
Porro patet, esse $\sin\mathfrak{C}$ ad $\sin\mathfrak{D}'$ ut sinum distantiae puncti $C$ a $B$ ad sinum
distantiae puncti $D'$ a $B$, utraque distantia secundum eandem directionem mensurata. Habetur itaque
\[
-\sin\mathfrak{C}=\frac{\sin\mathfrak{D}'\sin CB}{\sin(AD'-\delta)}\mathpunct{\raisebox{.45ex}{,}}
\]
prorsusque simili modo eruitur
\[
\begin{aligned}
-\sin\mathfrak{C}&=\frac{\sin\mathfrak{D}''\sin CB}{\sin(AD''-\delta)}\\[.8ex]
-\sin\mathfrak{C}'&=\frac{\sin\mathfrak{D}\sin C'B^*}{\sin(A'D-\delta'+\sigma)}
=\frac{\sin\mathfrak{D}''\sin C'B^*}{\sin(A'D''-\delta'+\sigma)}\\[.8ex]
-\sin\mathfrak{C}''&=\frac{\sin\mathfrak{D}\sin C''B''}{\sin(A''D-\delta'')}
=\frac{\sin\mathfrak{D}'\sin C''B''}{\sin(A''D'-\delta'')}\mathpunct{\cdot}
\end{aligned}
\]
Dividendo itaque aequationem II per $r''\sin\mathfrak{C}''$, prodit
\[
\begin{aligned}
0={}&n\cdot\frac{r\sin CB}{r''\sin C''B''}\cdot\frac{\sin(A''D'-\delta'')}{\sin(AD'-\delta)}\\[.8ex]
&-n'\cdot\frac{r'\sin C'B^*}{r''\sin C''B''}\cdot\frac{\sin(A''D-\delta'')}{\sin(A'D-\delta'+\sigma)}+n''.
\end{aligned}
\]
Quodsi hic arcum $C'B'$ per $z$ designamus, pro $r,r',r''$ valores suos ex art.
praec. substituimus, brevitatisque caussa ponimus
\[
\begin{aligned}
11)\quad&\frac{R\sin\delta\sin(A''D'-\delta'')}{R''\sin\delta''\sin(AD'-\delta)}=a\\[.8ex]
12)\quad&\frac{R'\sin\delta'\sin(A''D-\delta'')}{R''\sin\delta''\sin(A'D-\delta'+\sigma)}=b,
\end{aligned}
\]
aequatio nostra ita se habebit
\[
\text{III.}\qquad 0=an-bn'\cdot\frac{\sin(z-\sigma)}{\sin z}+n''.
\]
Coëfficientem $b$ etiam per formulam sequentem computare licet, quae ex aequationibus modo allatis facile deducitur:
\[
13)\qquad a\cdot\frac{R'\sin\delta'\sin(AD''-\delta)}{R\sin\delta\sin(A'D''-\delta'+\sigma)}=b.
\]
Calculi confirmandi caussa haud inutile erit, utraque formula 12 et 13 uti.\HistoricalUnmarkedNote{[Handschriftliche Bemerkung:] Ad fig. 4: Sit $P$ polus circuli maximi $CC'C''$ eritque
\[
\begin{aligned}
&\left(\frac{n''\cos BP}{N''\sin\beta}-1\right)\sin A'D''.\sin B'D\\[.7ex]
&\qquad=\left(\frac{n\cos B''P}{N\sin\beta''}-1\right)\sin A'D.\sin B'D''
\end{aligned}
\]
[wo $N,N''$ die doppelten Dreiecksflächen zwischen den Radien vectoren der Erde sind.]}
\SourceLeaf{189}Quoties $\sin(A'D''-\delta'+\sigma)$ maior est quam $\sin(A'D-\delta'+\sigma)$, formula posterior
a tabularum erroribus inevitabilibus minus afficietur, quam prior, adeoque huic
praeferenda erit, si forte parvula discrepantia illinc explicanda in valoribus
ipsius $b$ se prodiderit; contra formulae priori magis fidendum erit, quoties
$\sin(A'D''-\delta'+\sigma)$ minor est quam $\sin(A'D-\delta'+\sigma)$: si magis placet, medium
idoneum inter ambos valores adoptabitur.

Calculo examinando sequentes quoque formulae inservire possunt, quarum
tamen derivationem non ita difficilem brevitatis caussa supprimimus:
\[
\begin{aligned}
0&=\frac{a\sin(l''-l')}{R}-\frac{b\sin(l''-l)}{R'}\cdot\frac{\sin(\delta'-\sigma)}{\sin\delta'}+\frac{\sin(l'-l)}{R''}\\[.8ex]
b&=\frac{R'\sin\delta'}{R''\sin\delta''}\cdot\frac{U\cos\beta\cos\beta''}{\sin(AD'-\delta)\sin\varepsilon'}\mathpunct{\raisebox{.45ex}{,}}
\end{aligned}
\]
ubi $U$ exprimit quotientem $\frac{S}{\sin(\delta'-\sigma)}=\frac{T\sin(t+\gamma')}{\cos(\delta'-\sigma)}$ (art. 138 aequ. 10).

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{orig-native-189-article141}{}\pdfbookmark[2]{141.}{orig-article-141}\textbf{141.}\end{center}
Ex $P=\dfrac{n''}{n}$ atque aequatione III art. praec. sequitur
\[
(n+n'')\frac{P+a}{P+1}=bn'\frac{\sin(z-\sigma)}{\sin z}\mathpunct{\raisebox{.45ex}{;}}
\]
hinc vero et ex $Q=2\left(\dfrac{n+n''}{n'}-1\right)r'^3$ atque $r'=\dfrac{R'\sin\delta'}{\sin z}$ elicitur
\[
\sin z+\frac{Q\sin z^4}{2R'^3\sin\delta'^3}=b\frac{P+1}{P+a}\sin(z-\sigma)
\]
sive
\[
\begin{aligned}
\frac{Q\sin z^4}{2R'^3\sin\delta'^3}&=\left(b\frac{P+1}{P+a}-\cos\sigma\right)\sin(z-\sigma)\\[.5ex]
&\quad-\sin\sigma\cos(z-\sigma).
\end{aligned}
\]
Statuendo itaque brevitatis caussa
\[
\tag*{14)}\frac{1}{2R'^3\sin\delta'^3\sin\sigma}=c
\]
introducendoque angulum auxiliarem $\omega$ talem ut fiat
\[
\operatorname{tang}\omega=\frac{\sin\sigma}{b\dfrac{P+1}{P+a}-\cos\sigma}\mathpunct{\raisebox{.45ex}{,}}
\]
prodit aequatio
\[
\tag*{IV.}cQ\sin\omega\sin z^4=\sin(z-\omega-\sigma),
\]
\SourceLeaf{190}ex qua incognitam $z$ eruere oportebit. Ut angulus $\omega$ commodius computetur,
formulam praecedentem pro $\operatorname{tang}\omega$ ita exhibere conveniet
\[
\operatorname{tang}\omega=\frac{(P+a)\operatorname{tang}\sigma}{P\left(\dfrac{b}{\cos\sigma}-1\right)+\left(\dfrac{b}{\cos\sigma}-a\right)}\mathpunct{\cdot}
\]
Quamobrem statuendo
\[
\tag*{15)}\frac{\dfrac{b}{\cos\sigma}-a}{\dfrac{b}{\cos\sigma}-1}=d
\]
\[
\tag*{16)}\frac{\operatorname{tang}\sigma}{\dfrac{b}{\cos\sigma}-1}=e
\]
habebimus ad determinandum $\omega$ formulam simplicissimam
\[
\operatorname{tang}\omega=\frac{e(P+a)}{P+d}\mathpunct{\cdot}
\]
Computum quantitatum $a,b,c,d,e$ per formulas 11–16, a solis quantitatibus
datis pendentem, tamquam negotium quartum consideramus. Quantitates $b,c,e$
ipsae non erunt necessariae, verum soli ipsarum logarithmi.

Ceterum datur casus specialis, ubi haec praecepta aliqua mutatione indigent.
Quoties scilicet circulus maximus $BB''$ cum $A''B''$ coincidit, adeoque
puncta $B,B^\ast$ resp. cum $D',D$, quantitates $a,b$ valores infinitos nanciscerentur.
Statuendo in hoc casu
\[
\frac{R\sin\delta\sin(A'D''-\delta'+\sigma)}{R'\sin\delta'\sin(AD''-\delta)}=\pi,
\]
habebimus loco aequationis III hancce: $0=\pi n-\dfrac{n'\sin(z-\sigma)}{\sin z}\mathpunct{\raisebox{.45ex}{,}}$ unde faciendo
\[
\operatorname{tang}\omega=\frac{\pi\sin\sigma}{P+(1-\pi\cos\sigma)}
\]
eadem aequatio IV elicitur.

Perinde in casu speciali, ubi $\sigma=0$, fit $c$ infinita atque $\omega=0$, unde factor
$c\sin\omega$ in aequatione IV indeterminatus esse videtur: nihilominus revera
determinatus est, ipsiusque valor
\[
=\frac{P+a}{2R'^3\sin\delta'^3(b-1)(P+d)}\mathpunct{\raisebox{.45ex}{,}}
\]
uti levis attentio docebit. In hoc itaque casu fit
\[
\sin z=R'\sin\delta'\;\BareRoot[3]{\frac{2(b-1)(P+d)}{Q(P+a)}}\mathpunct{\cdot}
\]

\SourceLeaf{191}
\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{orig-native-191-article142}{}\pdfbookmark[2]{142.}{orig-article-142}\textbf{142.}\end{center}
Aequatio IV, quae evoluta ad ordinem octavum ascenderet, in forma sua non mutata expeditissime tentando solvitur. Ceterum e theoria aequationum facile ostendi potest (quod tamen fusius evolvere brevitatis caussa hic supersedemus), hanc aequationem vel duas vel quatuor solutiones per valores reales admittere\HistoricalNoteEight{Handschriftliche Bemerkung:] $z$ saltem duos valores reales habet, quoniam valores ipsius $G\sin z^4-\sin(z+H)$ pro $z=0$ atque pro $z=180^0$ signa opposita habent; $z$ non habet plures valores reales quam 4, quoniam $\dfrac{\sin(z+A)}{\sin z^4}$ inter $z=0$ atque $z=180^0$ semel tantum fit maximum semelque minimum, ac perinde inter $z=180^0$ et $360^0$. Scilicet hoc evenit, quoties $2\operatorname{tang}z=-3\operatorname{cotang}A\pm\BareRoot{(9\operatorname{cotang}A^2-16)}=8\operatorname{tang}(z+A)$. —
\par\indent Die Auflösung der Gleichung $a\sin z^4=\sin(z-A)$ lässt sich auf eine zierliche Construction zurückführen. Man setze $\operatorname{cotang}z=x$, also $\sin z=\dfrac{1}{\BareRoot{(1+xx)}}\mathpunct{\cdot}$ Folglich die Gleichung
\[
\frac{1}{(1+xx)^{\frac{3}{2}}}=\frac{\cos A}{a}-\frac{\sin A}{a}x.
\]
Es handelt sich also nun um den Schnitt der Curve $y=\dfrac{1}{(1+xx)^{\frac{3}{2}}}$ mit der Geraden $y=\dfrac{\cos A}{a}-\dfrac{\sin A}{a}x$.
\par\noindent\textsc{Binet}, \textit{Ecole polyt. Cah. 20. p. 285.}}. In casu priori valor alter ipsius $\sin z$ positivus erit, alterum negativum reiicere oportebit, quia per problematis naturam $r'$ negativus evadere nequit. In casu posteriori inter valores ipsius $\sin z$ vel unus positivus erit tresque reliqui negativi — ubi igitur haud ambiguum erit, quemnam adoptare oporteat — vel tres positivi cum uno negativo; in hoc casu e valoribus positivis ii quoque si qui adsunt reiici debent, ubi $z$ maior evadit quam $\delta'$, quoniam per aliam problematis conditionem essentialem $\rho'$ adeoque etiam $\sin(\delta'-z)$ quantitas positiva esse debet.

Quoties observationes mediocribus temporum intervallis ab invicem distant, plerumque casus postremus locum habebit, ut tres valores positivi ipsius $\sin z$ aequationi satisfaciant. Inter has solutiones praeter veram reperiri solet aliqua, ubi $z$ parum differt a $\delta'$, modo excessu, modo defectu: hoc phaenomenon sequenti modo explicandum est. Problematis nostri tractatio analytica ei soli conditioni superstructa est, quod tres corporis coelestis in spatio loci iacere debent \textit{in} rectis, quarum situs per locum absolutum terrae positionemque \SourceLeaf{192}observatam determinatur. Iam per ipsius rei naturam loci illi iacere quidem debent in \textit{iis} rectarum partibus, \textit{unde} lumen ad terram descendit: sed aequationes analyticae hanc restrictionem non agnoscunt, omniaque locorum systemata, qui quidem cum \textsc{Kepler}i legibus consentiunt, perinde complecti debent, sive ab hac terrae parte in illis rectis iaceant, sive ab illa, sive denique cum ipsa terra coincidant. Iam hic ultimus casus utique problemati nostro satisfaciet, quum terra ipsa ad normam illarum legum moveatur. Hinc patet, aequationes comprehendere debere solutionem, in qua puncta $C,C',C''$ cum punctis $A,A',A''$ coincidant (quatenus variationes minutissimas locis terrae ellipticis a perturbationibus et parallaxi inductas negligimus): aequatio itaque IV semper admittere deberet solutionem $z=\delta'$, si pro $P$ et $Q$ valores veri locis terrae respondentes acciperentur. Quatenus autem illis quantitatibus valores tribuuntur ab his non multum discrepantes (quod semper supponere licet, quoties temporum intervalla modica sunt), inter solutiones aequationis IV necessario aliqua reperiri debet, quae proxime ad valorem $z=\delta'$ accedit.

Plerumque quidem in eo casu, ubi aequatio IV tres solutiones per valores positivos ipsius $\sin z$ admittit, tertia ex his (praeter veram eamque de qua modo diximus) valorem ipsius $z$ maiorem quam $\delta'$ sistet, adeoque analytice tantum possibilis, physice vero impossibilis erit: tunc itaque quamnam adoptare oporteat ambiguum esse nequit. Attamen contingere utique potest, ut aequatio illa duas solutiones idoneas diversas admittat, adeoque problemati nostro per duas orbitas prorsus diversas satisfacere liceat. Ceterum in tali casu orbita vera a falsa facile dignoscetur, quamprimum observationes alias magis remotas ad examen revocare licuerit.

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{orig-native-192-article143}{}\pdfbookmark[2]{143.}{orig-article-143}\textbf{143.}\end{center}
Simulac angulus $z$ erutus est, statim habetur $r'$ per aequationem
\[
r'=\frac{R'\sin\delta'}{\sin z}\mathpunct{\cdot}
\]
Porro ex aequationibus $P=\dfrac{n''}{n}$ atque III elicimus
\[
\frac{n'r'}{n}=\frac{(P+a)R'\sin\delta'}{b\sin(z-\sigma)}
\]
\[
\frac{n'r'}{n''}=\frac{1}{P}\cdot\frac{n'r'}{n}\mathpunct{\cdot}
\]

\SourceLeaf{193}Iam ut formulas, secundum quas situs punctorum $C,C''$ e situ puncti $C'$
determinandus est, tali modo tractemus, ut ipsarum veritas generalis pro iis
quoque casibus, quos figura 4 non monstrat, statim eluceat, observamus, sinum
distantiae puncti $C'$ a circulo maximo $CB$ (positive sumtae in regione
superiori, negative in inferiori) aequalem fieri producto ex $\sin\varepsilon''$
in sinum distantiae puncti $C'$ a $D''$ secundum directionem progressivam
mensuratae, adeoque $=-\sin\varepsilon''\sin C'D''=-\sin\varepsilon''\sin(z+A'D''-\delta')$;
perinde fit sinus distantiae puncti $C''$ ab eodem circulo maximo
$=-\sin\varepsilon'\sin C''D'$. Manifesto autem iidem sinus sunt ut $\sin CC'$ ad
$\sin CC''$, sive ut $\dfrac{n''}{rr'}$ ad $\dfrac{n'}{rr''}\mathpunct{\raisebox{.45ex}{,}}$ sive ut $n''r''$ ad
$n'r'$. Statuendo itaque $C''D'=\zeta''$, habemus
\[
\tag*{V.}r''\sin\zeta''=\frac{n'r'}{n''}\cdot\frac{\sin\varepsilon''}{\sin\varepsilon'}\sin(z+A'D''-\delta').
\]
Prorsus simili modo statuendo $CD'=\zeta$ eruitur
\[
\tag*{VI.}r\sin\zeta=\frac{n'r'}{n}\cdot\frac{\sin\varepsilon}{\sin\varepsilon'}\sin(z+A'D-\delta')
\]
\[
\tag*{VII.}r\sin(\zeta+AD''-AD')=r''P\cdot\frac{\sin\varepsilon}{\sin\varepsilon''}\sin(\zeta''+A''D-A''D').
\]
Combinando aequationes V et VI cum sequentibus ex art. 139 transscriptis
\[
\tag*{VIII.}r''\sin(\zeta''-A''D'+\delta'')=R''\sin\delta''
\]
\[
\tag*{IX.}r\sin(\zeta-AD'+\delta)=R\sin\delta,
\]
quantitates $\zeta,\zeta'',r,r''$ ad normam art. 78 inde derivabuntur.
Qui calculus quo commodius absolvatur, formulas ipsas huc attulisse haud
ingratum erit. Statuatur
\[
\tag*{17)}\frac{R\sin\delta}{\sin(AD'-\delta)}=\varkappa
\]
\[
\tag*{18)}\frac{R''\sin\delta''}{\sin(A''D'-\delta'')}=\varkappa''
\]
\[
\tag*{19)}\frac{\cos(AD'-\delta)}{R\sin\delta}=\lambda
\]
\[
\tag*{20)}\frac{\cos(A''D'-\delta'')}{R''\sin\delta''}=\lambda''.
\]
Computus harum quantitatum, aut potius logarithmorum earum, a $P$ et $Q$
etiamnum independens, tamquam negotium \emph{quintum} et ultimum in
operationibus quasi praeliminaribus spectandum est, commodeque statim cum
computo ipsarum $a,b$ sive cum negotio quarto absolvitur, ubi fit
$a=\dfrac{\varkappa}{\varkappa''}\mathpunct{\cdot}$ — Faciendo \SourceLeaf{194}dein
\[
\begin{aligned}
\frac{n'r'}{n}\cdot\frac{\sin\varepsilon}{\sin\varepsilon'}\cdot\sin(z+A'D-\delta')&=p\\[.5ex]
\frac{n'r'}{n''}\cdot\frac{\sin\varepsilon''}{\sin\varepsilon'}\cdot\sin(z+A'D''-\delta')&=p''\\[.5ex]
\varkappa(\lambda p-1)&=q\\[.5ex]
\varkappa''(\lambda''p''-1)&=q''
\end{aligned}
\]
eliciemus $\zeta$ et $r$ ex $r\sin\zeta=p$, $r\cos\zeta=q$, atque $\zeta''$ et $r''$ ex $r''\sin\zeta''=p''$,
$r''\cos\zeta''=q''$. Ambiguitas in determinandis $\zeta$ et $\zeta''$ hic adesse nequit, quia $r$
et $r''$ necessario evadere debent quantitates positivae. Calculus perfectus per
aequationem VII si lubet confirmari poterit.

Sunt tamen duo casus, ubi aliam methodum sequi oportet. Quoties scilicet punctum $D'$ cum $B$ vel coincidit vel ipsi in sphaera oppositum est,
sive quoties $AD'-\delta=0$ vel $=180^0$, aequationes VI et IX necessario identicae esse debent, fieretque $\varkappa=\infty$, $\lambda p-1=0$, adeoque $q$ indeterminata. In
hoc casu $\zeta''$ et $r''$ quidem eo quo docuimus modo determinabuntur, dein vero
$\zeta$ et $r$ e combinatione aequationis VII cum VI vel IX elicere oportebit. Formulas ipsas ex art. 78 desumendas huc transscribere supersedemus; observamus tantummodo, quod in eo quoque casu, ubi est $AD'-\delta$ non quidem $=0$
neque $=180^0$, attamen arcus valde parvus, eandem methodum sequi praestat,
quoniam tunc methodus prior praecisionem necessariam non admitteret. Et
quidem adoptabitur combinatio aequationis VII cum VI vel cum IX, prout
$\sin(AD''-AD')$ maior vel minor est quam $\sin(AD''-\delta)$.

Perinde in casu, ubi punctum $D'$, vel ipsi oppositum, cum $B''$ vel coincidit vel parum ab eodem distat, determinatio ipsarum $\zeta'',r''$ per methodum
praecedentem vel impossibilis vel parum tuta foret. Tunc itaque $\zeta$ et $r$ quidem per illam methodum determinabuntur, dein vero $\zeta''$ et $r''$ e combinatione
aequationis VII vel cum V vel cum VIII, prout $\sin(A''D-A''D')$ maior vel
minor est quam $\sin(A''D-\delta'')$. Ceterum haud metuendum est, ne \emph{simul} $D'$
cum punctis $B,B''$ vel cum punctis oppositis coincidat, vel parum ab ipsis
distet: casum enim eum, ubi $B$ cum $B''$ coincidit, vel perparum ab eo distat,
iam supra art. 138 a disquisitione nostra exclusimus.

\par\Needspace{6\baselineskip}\medskip
\SourceLeaf{195}\begin{center}\hypertarget{orig-native-195-article144}{}\pdfbookmark[2]{144.}{orig-article-144}\textbf{144.}\end{center}
Arcubus $\zeta,\zeta''$ inventis, punctorum $C,C''$ positio data erit, poteritque distantia
$CC''=2f'$ ex $\zeta,\zeta''$ et $\varepsilon'$ determinari. Sint $u,u''$ inclinationes circulorum
maximorum $AB,A''B''$ ad circulum maximum $CC''$ (quae in figura 4 resp.
erunt anguli $C''CD'$ et $180^{0}-CC''D'$), habebimusque aequationes sequentes,
aequationibus 3—6 art. 137 prorsus analogas:
\[
\begin{aligned}
\sin f'\sin\tfrac12(u''+u)&=\sin\tfrac12\varepsilon'\sin\tfrac12(\zeta+\zeta'')\\
\sin f'\cos\tfrac12(u''+u)&=\cos\tfrac12\varepsilon'\sin\tfrac12(\zeta-\zeta'')\\
\cos f'\sin\tfrac12(u''-u)&=\sin\tfrac12\varepsilon'\cos\tfrac12(\zeta+\zeta'')\\
\cos f'\cos\tfrac12(u''-u)&=\cos\tfrac12\varepsilon'\cos\tfrac12(\zeta-\zeta'').
\end{aligned}
\]
Duae priores dabunt $\tfrac12(u''+u)$ et $\sin f'$, duae posteriores $\tfrac12(u''-u)$ et $\cos f'$; ex
$\sin f'$ et $\cos f'$ habebitur $f'$. Angulos $\tfrac12(u''+u)$ et $\tfrac12(u''-u)$, qui in ultima demum
hypothesi ad determinandum situm plani orbitae adhibebuntur, in hypothesibus
primis negligere licebit.

Prorsus simili modo $f$ ex $\varepsilon,C'D$ et $C''D$, nec non $f''$ ex $\varepsilon'',CD'',C'D''$
derivari possent: sed multo commodius ad hunc finem formulae sequentes adhibentur
\[
\begin{aligned}
\sin2f&=r\sin2f'\cdot\frac{n}{n'r'}\\
\sin2f''&=r''\sin2f'\cdot\frac{n''}{n'r'}\mathpunct{\raisebox{.45ex}{,}}
\end{aligned}
\]
ubi logarithmi quantitatum $\dfrac{n}{n'r'}\mathpunct{\raisebox{.45ex}{,}}$ $\dfrac{n''}{n'r'}$ iam e calculis praecedentibus adsunt.
Totus denique calculus confirmationem novam inde nanciscetur, quod fieri
debet $2f+2f''=2f'$: si qua forte differentia prodeat, nullius certe momenti
esse poterit, siquidem omnes operationes quam accuratissime peractae fuerint.
Interdum tamen, calculo ubique septem figuris decimalibus subducto, ad aliquot
minuti secundi partes decimas assurgere poterit, quam si operae pretium
videtur facillimo negotio inter $2f,2f''$ ita dispertiemur, ut logarithmi sinuum
aequaliter vel augeantur vel diminuantur, quo pacto aequationi $P=\dfrac{r\sin2f''}{r''\sin2f}=\dfrac{n''}{n}$
omni quam tabulae permittunt praecisione satisfactum erit. Quoties $f$ et
$f''$ parum differunt, differentiam illam inter $2f$ et $2f''$ aequaliter distribuisse
sufficiet.

\par\Needspace{6\baselineskip}\medskip
\SourceLeaf{196}\begin{center}\hypertarget{orig-native-196-article145}{}\pdfbookmark[2]{145.}{orig-article-145}\textbf{145.}\end{center}
Postquam hoc modo corporis coelestis positiones in orbita determinatae sunt,
duplex elementorum calculus tum e combinatione loci secundi cum tertio,
tum e combinatione primi cum secundo, una cum temporum intervallis respondentibus,
inchoabitur. Antequam vero haec operatio suscipiatur, ipsa temporum
intervalla quadam correctione opus habent, siquidem constitutum fuerit,
secundum methodum tertiam art. 118 aberrationis rationem habere. In hocce
scilicet casu pro temporibus veris ficta substituenda sunt, illis resp. $493\rho,493\rho',493\rho''$
minutis secundis anteriora. Pro computandis distantiis $\rho,\rho',\rho''$ habemus
formulas
\[
\begin{aligned}
\rho&=\frac{R\sin(AD'-\zeta)}{\sin(\zeta-AD'+\delta)}=\frac{r\sin(AD'-\zeta)}{\sin\delta}\\[3pt]
\rho'&=\frac{R'\sin(\delta'-z)}{\sin z}=\frac{r'\sin(\delta'-z)}{\sin\delta'}\\[3pt]
\rho''&=\frac{R''\sin(A''D'-\zeta'')}{\sin(\zeta''-A''D'+\delta'')}=\frac{r''\sin(A''D'-\zeta'')}{\sin\delta''}\mathpunct{\cdot}
\end{aligned}
\]

Ceterum si observationes ab initio statim per methodum primam vel secundam
art. 118 ab aberratione purgatae fuissent, hicce calculus omittendus,
neque adeo necessarium foret, valores distantiarum $\rho,\rho',\rho''$ eruere, nisi forte
ad confirmandum, an ii, quibus calculus aberrationum superstructus erat, satis
exacti fuerint. Denique sponte patet, totum istum calculum tunc quoque supprimendum
esse, quando aberrationem omnino negligere placuerit.

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{orig-native-196-article146}{}\pdfbookmark[2]{146.}{orig-article-146}\textbf{146.}\end{center}
Calculus elementorum, hinc ex $r',r'',2f$ atque temporis intervallo correcto
inter observationem secundam et tertiam, cuius productum in quantitatem $k$
(art. 1) per $\theta$ denotamus, illinc ex $r,r',2f''$ atque temporis intervallo inter observationem
primam et secundam, cuius productum per $k$ esto $=\theta''$, secundum
methodum in artt.$^{\prime}$ 88—105 expositam tantummodo usque ad quantitatem illic
per $y$ denotatam producendus est, cuius valorem in combinatione priori per $\eta$,
in posteriori per $\eta''$ denotabimus. Fiat deinde
\[
\frac{\theta''\eta}{\theta\eta''}=P',\qquad
\frac{r'r'\theta\theta''}{rr''\eta\eta''\cos f\cos f'\cos f''}=Q',
\]
\SourceLeaf{197}patetque, si valores quantitatum $P,Q$, quibus totus hucusque calculus superstructus
erat, ipsi veri fuerint, evadere debere $P'=P,Q'=Q$. Vice versa
facile perspicitur, si prodeat $P'=P,Q'=Q$, duplicem elementorum calculum,
si utrimque ad finem perducatur, numeros prorsus aequales suppeditaturum
esse, per quos itaque omnes tres observationes exacte repraesentabuntur, adeoque
problemati ex asse satisfiet. Quoties autem non fit $P'=P,Q'=Q$, accipientur
$P'-P,Q'-Q$ pro $X$ et $Y$, siquidem $P$ et $Q$ pro $x$ et $y$ acceptae fuerint:
adhuc magis commodum erit statuere $\log P=x$, $\log Q=y$, $\log P'-\log P=X$, $\log Q'-\log Q=Y$.
Dein calculus cum aliis valoribus ipsarum $x,y$ repetendus erit.

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{orig-native-197-article147}{}\pdfbookmark[2]{147.}{orig-article-147}\textbf{147.}\end{center}
Proprie quidem etiam hic, sicuti in decem methodis supra traditis, arbitrarium
esset, quosnam valores novos pro $x$ et $y$ in hypothesi secunda supponamus,
si modo conditionibus generalibus supra explicatis non adversentur:
attamen quum manifesto pro lucro magno habendum sit, si statim a valoribus
magis exactis proficisci liceat, in methodo hacce parum prudenter ageres, si
valores secundos temere quasi adoptares, quum ex ipsa rei natura facile perspiciatur,
si valores primi ipsarum $P,Q$ levibus erroribus affecti fuerint, ipsas
$P',Q'$ valores multo exactiores exhibituras esse, siquidem motus heliocentricus
fuerit modicus. Quamobrem semper ipsas $P',Q'$ pro valoribus secundis
ipsarum $P,Q$ adoptabimus, sive $\log P',\log Q'$ pro valoribus secundis ipsarum
$x,y$, si $\log P,\log Q$ primos designare suppositi sint.

Iam in hac hypothesi secunda, ubi omnes operationes praeliminares per
formulas 1—20 exhibitae invariatae retinendae sunt, calculus prorsus simili modo
repetetur. Primo scilicet determinabitur angulus $\omega$; dein $z,r',\dfrac{n'r'}{n}\mathpunct{\raisebox{.45ex}{,}}$ $\dfrac{n'r'}{n''}$
$\zeta,r,\zeta'',r'',f',f,f''$. E differentia plus minusve considerabili inter valores novos
harum quantitatum atque primos facile aestimabitur, utrum operae pretium sit,
necne, correctionem quoque temporum propter aberrationem denuo computare:
in casu posteriori temporum intervalla, adeoque etiam quantitates $\theta$ et $\theta''$,
eaedem manebunt ut ante. Denique ex $f,r',r''$; $f'',r,r'$ temporumque intervallis
eruentur $\eta,\eta''$ atque hinc valores novi ipsarum $P',Q'$, qui plerumque ab iis,
quos hypothesis prima suppeditaverat, multo minus different, quam hi ipsi a
valoribus primis ipsarum $P,Q$. Valores secundi ipsarum $X,Y$ itaque multo
\SourceLeaf{198}minores erunt, quam primi, valoresque secundi ipsarum $P',Q'$ tamquam valores
tertii ipsarum $P,Q$ adoptabuntur, et cum his calculus denuo repetetur.
Hoc igitur modo sicuti ex hypothesi secunda numeri exactiores resultaverant,
quam ex prima, ita e tertia iterum exactiores resultabunt, quam e secunda,
possentque valores tertii ipsarum $P',Q'$ tamquam quarti ipsarum $P,Q$ adoptari,
atque sic calculos toties repeti, usque dum ad hypothesin perveniatur, in qua
$X$ et $Y$ pro evanescentibus habere liceret: sed quoties hypothesis tertia nondum
sufficiens videatur, valores ipsarum $P,Q$ in hypothesi quarta adoptandos
secundum methodum in artt. 120, 121 explicatam e tribus primis deducere
praestabit, quo pacto approximatio celerior obtinebitur, raroque opus erit, ad
hypothesin quintam progredi.

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{orig-native-198-article148}{}\pdfbookmark[2]{148.}{orig-article-148}\textbf{148.}\end{center}
Quoties elementa e tribus observationibus derivanda adhuc penitus incognita
sunt (cui casui methodus nostra imprimis accomodata est), in hypothesi
prima ut iam monuimus pro $P$ et $Q$ valores approximati $\dfrac{\theta''}{\theta}$ et $\theta\theta''$
accipientur, ubi $\theta$ et $\theta''$ aliquantisper ex intervallis temporum non correctis
derivandae sunt. Quorum ratione ad interva\'{l}la correcta per $\mu:1$ et $\mu'':1$
resp. expressa, habebimus in hypothesi prima
\[
\begin{aligned}
X&=\log\mu-\log\mu''+\log\eta-\log\eta''\\
Y&=-\log\mu-\log\mu''-\log\eta-\log\eta''\\
&\quad+\mathrm{Comp.}\log\cos f+\mathrm{Comp.}\log\cos f'\\
&\quad+\mathrm{Comp.}\log\cos f''+2\log r'-\log r-\log r''.
\end{aligned}
\]
Logarithmi quantitatum $\mu,\mu''$ respectu partium reliquarum nullius sunt momenti;
$\log\eta$ et $\log\eta''$, qui ambo sunt positivi, in $X$ aliquatenus se invicem
destruunt, praesertim quoties temporum intervalla fere aequalia sunt, unde
$X$ valorem exiguum modo positivum modo negativum obtinet; contra in $Y$ e
partibus negativis $\log\eta$ et $\log\eta''$ compensatio quidem aliqua partium positivarum
$\mathrm{Comp.}\log\cos f$, $\mathrm{Comp.}\log\cos f'$, $\mathrm{Comp.}\log\cos f''$ oritur, sed minus perfecta,
plerumque enim hae illas notabiliter superant. De signo ipsius $\log\dfrac{r'r'}{rr''}$ in genere
nihil determinare licet.

Iam quoties motus heliocentricus inter observationes modicus est, raro
opus erit, usque ad hypothesin quartam progredi: plerumque tertia, saepius
\SourceLeaf{199}iam secunda praecisionem sufficientem praestabit, quin adeo interdum numeris
ex ipsa hypothesi prima resultantibus acquiescere licebit. Iuvabit semper, ad
maiorem minoremve praecisionis gradum, qua observationes gaudent, respicere:
ingratum enim foret opus, in calculo praecisionem affectare centies milliesve
maiorem ea quam observationes permittunt. In his vero rebus iudicium per
exercitationem frequentem practicam melius quam per praecepta acuitur, peritique
facile acquirent facultatem quandam ubi consistere conveniat recte diiudicandi.

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{orig-native-199-article149}{}\pdfbookmark[2]{149.}{orig-article-149}\textbf{149.}\end{center}
In ultima demum hypothesi elementa ipsa calculabuntur, vel ex $f,r',r''$,
vel ex $f'',r,r'$, perducendo scilicet ad finem calculum alterutrum, quem in hypothesibus
antecedentibus tantummodo usque ad $\eta$ vel $\eta''$ prosequi oportuerat:
si utrumque perficere placuerit, harmonia numerorum resultantium novam totius
laboris confirmationem suppeditabit. Attamen praestat, quam primum $f,f',f''$
erutae sunt, elementa e sola combinatione loci primi cum tertio derivare,
puta ex $f',r,r''$ atque temporis intervallo, tandemque ad maiorem calculi
certitudinem locum medium in orbita secundum elementa inventa determinare.

Hoc itaque modo sectionis conicae dimensiones innotescent, puta excentricitas,
semiaxis maior sive semiparameter, positio perihelii respectu locorum
heliocentricorum $C,C',C''$, motus medius, atque anomalia media pro epocha
arbitraria, siquidem orbita elliptica est, vel tempus transitus per perihelium,
si orbita fit hyperbolica vel parabolica. Superest itaque tantummodo, ut positio
locorum heliocentricorum in orbita respectu nodi ascendentis, positio huius
nodi respectu puncti aequinoctialis, atque inclinatio orbitae ad eclipticam (vel
aequatorem) determinentur. Haec omnia per solutionem unius trianguli sphaerici
efficere licet. Sit $\AscendingNode$ longitudo nodi ascendentis; $i$ inclinatio orbitae; $g$ et
$g''$ argumenta latitudinis in observatione prima et tertia; denique $l-\AscendingNode=h$,
$l''-\AscendingNode=h''$. Exprimente iam in fig. quarta $\AscendingNode$ nodum ascendentem, trianguli
$\AscendingNode AC$ latera erunt $AD'-\zeta,g,h$, angulique his resp. oppositi $i,180^{0}-\gamma,u$.
Habebimus itaque
\SourceLeaf{200}
\[
\begin{aligned}
\sin\tfrac12i\sin\tfrac12(g+h)&=\sin\tfrac12(AD'-\zeta)\sin\tfrac12(\gamma+u)\\
\sin\tfrac12i\cos\tfrac12(g+h)&=\cos\tfrac12(AD'-\zeta)\sin\tfrac12(\gamma-u)\\
\cos\tfrac12i\sin\tfrac12(g-h)&=\sin\tfrac12(AD'-\zeta)\cos\tfrac12(\gamma+u)\\
\cos\tfrac12i\cos\tfrac12(g-h)&=\cos\tfrac12(AD'-\zeta)\cos\tfrac12(\gamma-u).
\end{aligned}
\]

Duae primae aequationes dabunt $\tfrac12(g+h)$ et $\sin\tfrac12i$, duae reliquae $\tfrac12(g-h)$
et $\cos\tfrac12i$; ex $g$ innotescet situs perihelii respectu nodi ascendentis, ex $h$ situs
nodi in ecliptica; denique innotescet $i$, sinu et cosinu se mutuo confirmantibus.
Ad eundem scopum pervenire possumus adiumento trianguli $\AscendingNode A''C''$,
ubi tantummodo in formulis praecedentibus characteres $g,h,A,\zeta,\gamma,u$ in $g'',h'',A'',\zeta'',\gamma'',u''$
mutare oportet. Ut toti labori adhuc alia confirmatio concilietur,
haud abs re erit, calculum utroque modo perficere: unde si quae leviusculae
differentiae inter valores ipsius $i,\AscendingNode$ atque longitudinis perihelii in
orbita prodeunt, valores medios adoptare conveniet. Raro tamen hae differentiae
ad $0''{,}1$ vel $0''{,}2$ ascendent, siquidem omnes calculi septem figuris decimalibus
accurate elaborati fuerant.

Ceterum quoties loco eclipticae aequator tamquam planum fundamentale
adoptatum est, nulla hinc in calculo differentia orietur, nisi quod loco punctorum
$A,A''$ intersectiones aequatoris cum circulis maximis $AB,A''B''$ accipiendae
sunt.

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{orig-native-200-article150}{}\pdfbookmark[2]{150.}{orig-article-150}\textbf{150.}\end{center}
Progredimur iam ad illustrationem huius methodi per aliquot exempla
copiose explicanda, quae simul evidentissime ostendent, quam late pateat, et
quam commode et expedite semper ad finem exoptatum perducat\footnote{Male loquuntur, qui methodum aliquam alia \textit{magis minusve exactam} pronunciant. Ea enim sola methodus problema solvisse censeri potest, per quam quemvis praecisionis gradum attingere saltem in potestate est. Quamobrem methodus alia alii eo tantum nomine palmam praeripit, quod \textit{eundem} praecisionis gradum per aliam celerius minorique labore, per aliam tardius graviorique opera assequi licet.}.

Exemplum \textit{primum} planeta novus Iuno nobis suppeditabit, ad quem finem
observationes sequentes Grenovici factas et a cel. \textsc{Maskelyne} nobiscum communicatas
eligimus.
\SourceLeaf{201}
\begin{center}
\small\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.2}
\begin{tabular}{|r|c|c|}
\hline
Temp. med. Grenov. & Ascens. recta app. & Decl. austr. app.\\
\hline
1804 Oct. 5.\ $10^{\mathrm{h}}\,51^{\mathrm{m}}\,6^{\mathrm{s}}$ & $357^{0}\,10'\,22''{,}35$ & $6^{0}\,40'\,8''$\\
17.\quad $9\quad58\quad10$ & $355\quad43\quad45{,}30$ & $8\quad47\quad25$\\
27.\quad $9\quad16\quad41$ & $355\quad11\quad10{,}95$ & $10\quad2\quad28$\\
\hline
\end{tabular}
\end{center}

E tabulis Solaribus pro iisdem temporibus invenitur
\begin{center}
\footnotesize\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.2}
\begin{tabular}{|r|c|c|c|c|c|}
\hline
 & \shortstack{Longit. Solis ab\\aequin. appar.} & Nutatio & \shortstack{Distantia a\\terra} & \shortstack{Latitudo\\Solis} & \shortstack{Obliquitas appar.\\eclipticae}\\
\hline
Oct. 5 & $192^{0}\,28'\,53''{,}71$ & $+15''{,}43$ & $0{,}998\,8839$ & $-0''{,}49$ & $23^{0}\,27'\,59''{,}48$\\
17 & $204\quad20\quad21{,}54$ & $+15{,}51$ & $0{,}995\,3968$ & $+0{,}79$ & $59{,}26$\\
27 & $214\quad16\quad52{,}21$ & $+15{,}60$ & $0{,}992\,8340$ & $-0{,}15$ & $59{,}06$\\
\hline
\end{tabular}
\end{center}

Calculum ita adstruemus, ac si orbita adhuc penitus incognita esset:
quamobrem loca Iunonis a parallaxi liberare non licebit, sed hanc ad loca
terrae transferre oportebit. Primo itaque ipsa loca observata ab aequatore ad
eclipticam reducimus, adhibita obliquitate apparente, unde prodit:
\begin{center}
\small\setlength{\tabcolsep}{6pt}\GaussNewcommand{\arraystretch}{1.2}
\begin{tabular}{|r|c|c|}
\hline
 & \shortstack{Longit. appar.\\Iunonis} & \shortstack{Latit. appar.\\Iunonis}\\
\hline
Oct. 5 & $354^{0}\,44'\,54''{,}28$ & $-4^{0}\,59'\,31''{,}59$\\
17 & $352\quad34\quad44{,}51$ & $-6\quad21\quad56{,}25$\\
27 & $351\quad34\quad51{,}57$ & $-7\quad17\quad52{,}70$\\
\hline
\end{tabular}
\end{center}

Cum hoc calculo statim iungimus determinationem longitudinis et latitudinis
ipsius zenith loci observationis in tribus observationibus: rectascensio quidem
cum rectascensione Iunonis convenit (quod observationes in ipso meridiano
sunt factae), declinatio autem aequalis est altitudini poli $=51^{0}\,28'\,39''$.
Ita obtinemus
\begin{center}
\small\setlength{\tabcolsep}{6pt}\GaussNewcommand{\arraystretch}{1.2}
\begin{tabular}{|r|c|c|}
\hline
 & Long. ipsius zenith & Latitudo\\
\hline
Oct. 5 & $24^{0}\,29'$ & $46^{0}\,53'$\\
17 & $23\quad25$ & $47\quad24$\\
27 & $23\quad1$ & $47\quad36$\\
\hline
\end{tabular}
\end{center}
\noindent\SourceLeaf{202}Iam ad normam praeceptorum in art. 72 traditorum determinabuntur terrae
loci ficti in ipso plano eclipticae, in quibus corpus coeleste perinde apparuisset
atque in locis veris observationum. Hoc modo prodit, statuendo parallaxin
Solis mediam $=8''{,}6$
\begin{center}
\small\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.2}
\begin{tabular}{|r|c|c|c|}
\hline
 & Reductio longit. & Reductio distantiae & Reductio temporis\\
\hline
Oct. 5 & $-22''{,}39$ & $+0{,}000\,3856$ & $-0^{\mathrm{s}}{,}19$\\
17 & $-27{,}21$ & $+0{,}000\,2329$ & $-0{,}12$\\
27 & $-35{,}82$ & $+0{,}000\,2085$ & $-0{,}12$\\
\hline
\end{tabular}
\end{center}
\noindent Reductio temporis ideo tantum adiecta est, ut appareat, eam omnino insensibilem
esse.

Deinde omnes longitudines tum planetae tum terrae reducendae sunt ad
aequinoctium vernale medium pro aliqua epocha, pro qua adoptabimus initium
anni 1805; subducta itaque nutatione adhuc adiicienda est praecessio, quae
pro tribus observationibus resp. est $11''{,}87$, $10''{,}23$, $8''{,}86$, ita ut pro observatione
prima addere oporteat $-3''{,}56$, pro secunda $-5''{,}28$, pro tertia $-6''{,}74$.

Denique longitudines et latitudines Iunonis ab aberratione fixarum purgandae
sunt; sic per regulas notas invenitur, a longitudinibus resp. subtrahi
debere $19''{,}12$, $17''{,}11$, $14''{,}82$, latitudinibus vero addi $0''{,}53$, $1''{,}18$, $1''{,}75$, per quam
additionem valores absoluti diminutionem patientur, quoniam latitudines australes
tamquam negativae spectantur.

\par\Needspace{6\baselineskip}\medskip
\hypertarget{orig-native-202-article151}{}\pdfbookmark[2]{151.}{orig-article-151}
\begin{center}\textbf{151.}\end{center}
Omnibus hisce reductionibus rite applicatis, vera problematis data ita se habent:
\begin{center}
\footnotesize\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.3}

\end{center}

\SourceLeaf{203}Hinc calculi artt. 136, 137 numeros sequentes producunt
\begin{center}
\footnotesize\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.3}
%
\end{center}

Porro secundum art. 138 habemus
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[17em][l]{$\log\operatorname{tang}\beta$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $8{,}941\,2494_n$\\[.3em]
\makebox[17em][l]{$\log\sin(\alpha''-l')$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.} & $9{,}733\,2391_n$\\[.3em]
\makebox[17em][l]{$\log\cos(\alpha''-l')$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.} & $9{,}924\,7904$\\[.3em]
\hline
\end{tabular}%
\end{center}
\noindent Formula 13 produceret $\log b=9{,}861\,3531$, sed va\={l}orem illum praeferimus, quoniam $\sin(A'D-\delta'+\sigma)$ maior est quam $\sin(A'D''-\delta'+\sigma)$.

Porro fit per art. 141
\begin{center}
%
\end{center}
\noindent Hinc eruitur $d=-1{,}362\,5052$, $\log e=8{,}392\,9518_n$.

Denique per formulas art. 143 eruitur
\begin{center}
%
\end{center}

\par\Needspace{6\baselineskip}\medskip
\hypertarget{orig-native-204-article152}{}\pdfbookmark[2]{152.}{orig-article-152}
\begin{center}\textbf{152.}\end{center}
Calculis praeliminaribus hoc modo absolutis, ad hypothesin primam transimus. Intervallum temporis (non correctum) inter observationem secundam et tertiam est dierum $9{,}971\,192$, inter primam et secundam $11{,}963\,241$. Logarithmi horum numerorum sunt $0{,}998\,7471$ et $1{,}077\,8489$, unde $\log\theta=9{,}234\,3285$, $\log\theta''=9{,}313\,4303$. Statuemus itaque ad \textit{hypothesin primam}
\[
\begin{aligned}
x&=\log P=0{,}079\,1018\\
y&=\log Q=8{,}547\,7588.
\end{aligned}
\]
Hinc fit $P=1{,}199\,7804$, $P+a=1{,}554\,1396$, $P+d=-0{,}162\,7248$;
\SourceLeaf{205}
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[18em][l]{$\log e$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $8{,}392\,9518_n$\\[.3em]
\makebox[18em][l]{$\log(P+a)$\hfill .\,.\,.\,.\,.} & $0{,}191\,4900$\\[.3em]
\makebox[18em][l]{C. $\log(P+d)$\hfill .\,.\,.} & $0{,}788\,5463_n$\\[.3em]
\hline
\makebox[18em][l]{$\log\operatorname{tang}\omega$\hfill .\,.\,.\,.\,.} & $9{,}372\,9881$\\[.3em]
\hline
\end{tabular}
\end{center}
\noindent unde $\omega=+13^0\,16'\,51''{,}89$, $\omega+\sigma=+13^0\,40'\,5''{,}01$.
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[18em][l]{$\log Q$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.} & $8{,}547\,7588$\\[.3em]
\makebox[18em][l]{$\log c$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $2{,}690\,7847$\\[.3em]
\makebox[18em][l]{$\log\sin\omega$\hfill .\,.\,.\,.\,.\,.\,.} & $9{,}361\,2147$\\[.3em]
\hline
\makebox[18em][l]{$\log Qc\sin\omega$\hfill .\,.\,.} & $0{,}599\,7582$\\[.3em]
\end{tabular}
\end{center}
\noindent Aequationi $Qc\sin\omega\sin z^4=\sin(z-13^0\,40'\,5''{,}01)$ paucis tentaminibus factis satisfieri invenitur per valorem $z=14^0\,35'\,4''{,}90$, unde fit $\log\sin z=9{,}401\,0744$, $\log r'=0{,}325\,1340$. Aequatio illa praeter hanc solutionem tres alias admittit, puta
\[
\begin{aligned}
z&=32^0\quad2'\,28''\\
z&=137\quad27\quad59\\
z&=193\quad4\quad18.
\end{aligned}
\]
Tertiam reiicere oportet, quod $\sin z$ negativus evadit; secundam, quod $z$ maior fit quam $\delta'$; prima respondet approximationi ad orbitam terrae, de qua in art. 142 loquuti sumus.

Porro habemus secundum art. 143
\begin{center}

\end{center}
\noindent Denique per art. 144 obtinemus
\[
\begin{aligned}
\tfrac12(u''+u)&=205^0\,18'\,10''{,}53\\
\tfrac12(u''-u)&=-3\quad14\quad2{,}02\\
f'&=3\quad48\quad14{,}66
\end{aligned}
\]
\begin{center}
%
\end{center}
\noindent Aggregatum $2f+2f''$ hic a $2f'$ tantummodo $0''{,}01$ differt.

Iam ut tempora propter aberrationem corrigantur, distantias $\rho,\rho',\rho''$ per formulas art. 145 computare, ac dein per ipsas tempus $493^{\mathrm{s}}$ vel $0^{\mathrm{d}}{,}005\,706$ multiplicare oportet. Ecce calculum
\begin{center}
%
\end{center}
\noindent Fiunt itaque logarithmi quantitatum $\theta,\theta''$ correcti $9{,}234\,3153$ et $9{,}313\,4223$. Incipiendo iam determinationem elementorum ex $f,r',r'',\theta$ prodit $\log\eta=0{,}000\,2285$, perinde ex $f'',r,r',\theta''$ fit $\log\eta''=0{,}000\,3191$. Hunc calculum in Libri primi Sect. III copiose explicatum hic apponere supersedemus.

\SourceLeaf{207}Tandem habemus per art. 146
\begin{center}
%
\end{center}
\noindent E prima itaque hypothesi resultat $X=-0{,}000\,0854$, $Y=-0{,}000\,1607$.

\par\Needspace{6\baselineskip}\medskip
\hypertarget{orig-native-207-article153}{}\pdfbookmark[2]{153.}{orig-article-153}
\begin{center}\textbf{153.}\end{center}
In \textit{hypothesi secunda} ipsis $P$, $Q$ eos ipsos valores tribuemus, quos in prima pro $P'$, $Q'$ invenimus. Statuemus itaque
\[
\begin{aligned}
x&=\log P=0{,}079\,0164\\
y&=\log Q=8{,}5475981.
\end{aligned}
\]

Quum calculus hic prorsus eodem modo tractandus sit, ut in hypothesi prima, praecipua eius momenta hic apposuisse sufficiet:
\begin{center}
\small
\setlength{\tabcolsep}{6pt}
\begin{tabular}{@{}r|r@{}}
$\omega=13^0\,15'\,38''{,}13$ & $\zeta''=210^0\,8'\,24''{,}98$\\[.5em]
$\omega+\sigma=13\;\;38\;\;51{,}25$ & $\log r=0{,}330\,7676$\\[.5em]
$\log Qc\sin\omega=0{,}598\,9389$ & $\log r''=0{,}322\,2280$\\[.5em]
$z=14^0\,33'\,19''{,}00$ & $\tfrac12(u''+u)=205^0\,22'\,15''{,}58$\\[.5em]
$\log r'=0{,}325\,9918$ & $\tfrac12(u''-u)=-3\;\;14\;\;4{,}79$\\[.7em]
$\log\dfrac{n'r'}{n}=0{,}667\,5193$ & $2f'=7\;\;34\;\;53{,}32$\\[.7em]
$\log\dfrac{n'r'}{n''}=0{,}588\,5029$ & $2f=3\;\;29\;\;0{,}18$\\[.5em]
$\zeta=203^0\,16'\,38''{,}16$ & $2f''=4\;\;5\;\;53{,}12$
\end{tabular}
\end{center}

Reductiones temporum propter aberrationem denuo computare operae haud pretium esset, vix enim $2^{\mathrm{s}}$ ab iis quas in hypothesi prima eruimus differunt.

Calculi ulteriores praebent $\log\eta=0{,}000\,2270$, $\log\eta''=0{,}000\,3173$, unde deducitur
\SourceLeaf{208}
\[
\begin{aligned}
\log P'&=0{,}079\,0167,&\qquad X&=+0{,}000\,0003\\
\log Q'&=8{,}5476110,&\qquad Y&=+0{,}000\,0129.
\end{aligned}
\]
Hinc patet, quanto adhuc magis exacta sit hypothesis secunda quam prima.

\par\Needspace{6\baselineskip}\medskip
\hypertarget{orig-native-208-article154}{}\pdfbookmark[2]{154.}{orig-article-154}
\begin{center}\textbf{154.}\end{center}
Ne quidquam desiderandum relinquatur, adhuc \textit{tertiam hypothesin} extruemus, ubi rursus valores ipsarum $P',Q'$ in hypothesi secunda erutos tamquam valores ipsarum $P,Q$ adoptabimus. Statuendo itaque
\[
\begin{aligned}
x&=\log P=0{,}079\,0167\\
y&=\log Q=8{,}547\,6110,
\end{aligned}
\]
praecipua calculi momenta haec inveniuntur:
\begin{center}\small\setlength{\tabcolsep}{6pt}
\begin{tabular}{@{}r|r@{}}
$\omega=13^{0}\,15'\,38''{,}39$ & $\zeta''=210^{0}\,8'\,25''{,}65$\\[.5em]
$\omega+\sigma=13\quad38\quad51{,}51$ & $\log r=0{,}330\,7640$\\[.5em]
$\log Qc\sin\omega=0{,}598\,9542$ & $\log r''=0{,}322\,2239$\\[.5em]
$z=14^{0}\,33'\,19''{,}50$ & $\tfrac12(u''+u)=205^{0}\,22'\,14''{,}57$\\[.5em]
$\log r'=0{,}325\,9878$ & $\tfrac12(u''-u)=-3\quad14\quad4{,}78$\\[.5em]
$\log\dfrac{n'r'}{n}=0{,}667\,5154$ & $2f'=7\quad34\quad53{,}73$\\[.7em]
$\log\dfrac{n'r'}{n''}=0{,}588\,4987$ & $2f=3\quad29\quad0{,}39$\\[.7em]
$\zeta=203^{0}\,16'\,38''{,}41$ & $2f''=4\quad5\quad53{,}34$
\end{tabular}
\end{center}

Omnes hi numeri ab iis quos hypothesis secunda suppeditaverat tam parum differunt, ut certo concludere liceat, hypothesin tertiam nulla amplius correctione indigere\footnote{Si calculus perinde ut in hypothesibus antecedentibus ad finem perduceretur, prodiret $X=0$, $Y=-0{,}000\,0003$, qui valor tamquam evanescens considerandus est, et vix supra incertitudinem figurae decimali ultimae semper inhaerentem exsurgit.}. Progredi itaque licet ad ipsam elementorum determinationem ex $2f',r,r'',\theta'$, quam huc transscribere supersedemus, quum iam supra art.~97 exempli loco in extenso allata sit. Nihil itaque superest, nisi ut positionem plani orbitae ad normam art.~149 computemus, epochamque ad initium anni 1805 transferamus. Calculus ille superstruendus est numeris sequentibus:
\SourceLeaf{209}
\[
\begin{aligned}
AD'-\zeta&=9^{0}\,55'\,51''{,}41\\
\tfrac12(\gamma+u)&=202\quad18\quad13{,}855\\
\tfrac12(\gamma-u)&=-6\quad18\quad5{,}495,
\end{aligned}
\]
unde derivamus
\[
\begin{aligned}
\tfrac12(g+h)&=196^{0}\,43'\,14''{,}62\\
\tfrac12(g-h)&=-4\quad37\quad24{,}41\\
\tfrac12i&=6\quad33\quad22{,}05.
\end{aligned}
\]
Fit igitur $h=201^{0}\,20'\,39''{,}03$, adeoque $\AscendingNode=l-h=171^{0}\,7'\,48''{,}73$; porro $g=192^{0}\,5'\,50''{,}21$, et proin, quum anomalia vera pro observatione prima in art.~97 inventa sit $=310^{0}\,55'\,29''{,}64$, distantia perihelii a nodo ascendente in orbita $=241^{0}\,10'\,20''{,}57$, longitudoque perihelii $=52^{0}\,18'\,9''{,}30$; denique inclinatio orbitae $=13^{0}\,6'\,44''{,}10$. --- Si ad eundem calculum a loco tertio proficisci malumus, habemus
\[
\begin{aligned}
A''D'-\zeta''&=24^{0}\,18'\,35''{,}25\\
\tfrac12(\gamma''+u'')&=196\quad24\quad54{,}98\\
\tfrac12(\gamma''-u'')&=-5\quad43\quad14{,}81.
\end{aligned}
\]
Hinc elicitur
\[
\begin{aligned}
\tfrac12(g''+h'')&=211^{0}\,24'\,32''{,}44\\
\tfrac12(g''-h'')&=-11\quad43\quad48{,}49\\
\tfrac12i&=6\quad33\quad22{,}05,
\end{aligned}
\]
atque hinc longitudo nodi ascendentis $=l''-h''=171^{0}\,7'\,48''{,}72$, longitudo perihelii $=52^{0}\,18'\,9''{,}30$, inclinatio orbitae $=13^{0}\,6'\,44''{,}10$, prorsus eaedem ut ante.

Intervallum temporis ab observatione ultima usque ad initium anni 1805 est dierum $64{,}614\,102$; cui respondet motus heliocentricus medius $53293''{,}65=14^{0}\,48'\,13''{,}65$; hinc fit epocha anomaliae mediae pro initio anni 1805 in meridiano Parisino $=349^{0}\,34'\,12''{,}38$, atque epocha longitudinis mediae $=41^{0}\,52'\,21''{,}68$.

\par\Needspace{6\baselineskip}\medskip
\hypertarget{orig-native-209-article155}{}\pdfbookmark[2]{155.}{orig-article-155}
\begin{center}\textbf{155.}\end{center}
Quo clarius elucescat, quanta praecisione elementa inventa gaudeant, locum medium ex ipsis computabimus. Pro Oct.\ $17{,}415\,011$ anomalia media invenitur $=332^{0}\,28'\,54''{,}76$, hinc vera $315^{0}\,1'\,23''{,}02$ atque $\log r'=0{,}325\,9877$ (vid.\ \SourceLeaf{210}exempla artt.\ 13, 14); illa aequalis esse deberet anomaliae verae in observatione prima auctae angulo $2f''$, vel anomaliae verae in observatione tertia diminutae angulo $2f$, i.\ e.\ $=315^{0}\,1'\,22''{,}98$; logarithmus radii vectoris vero $=0{,}325\,9878$: differentiae pro nihilo habendae sunt. Si calculus pro observatione media usque ad locum geocentricum continuatur, numeri resultant ab observatione paucis tantum minuti secundi partibus centesimis deviantes (art.\ 63), quales differentiae ab erroribus inevitabilibus e tabularum praecisione limitata oriundis quasi absorbentur.

Exemplum praecedens summa praecisione ideo tractavimus, ut appareat, quam facile per methodum nostram solutio quam accuratissima obtineri possit. In ipsa praxi raro opus erit, hunc typum aeque anxie imitari: plerumque sufficiet, \textit{sex} figuras decimales ubique adhibere, et in exemplo nostro secunda iam hypothesis praecisionem haud minorem, primaque praecisionem abunde sufficientem suppeditavisset. Haud ingratam fore lectoribus censemus comparationem elementorum ex hypothesi tertia erutorum cum iis, quae prodeunt, si hypothesis secunda vel adeo prima perinde ad eundem scopum adhibitae fuissent. Haec tria elementorum systemata in schemate sequente exhibemus:
\begin{center}
\begingroup\footnotesize\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.2}
\begin{tabular}{|p{1.35in}|r|r|r|}\hline
& ex hypothesi III & ex hypothesi II & ex hypothesi I\\\hline
Epocha longit.\ med.\ 1805 & $41^{0}\,52'\,21''{,}68$ & $41^{0}\,52'\,18''{,}40$ & $42^{0}\,12'\,37''{,}83$\\
motus medius diurnus & $824''{,}7990$ & $824''{,}7978$ & $823''{,}5026$\\
perihelium & $52^{0}\,18'\,9''{,}30$ & $52^{0}\,18'\,6''{,}66$ & $52^{0}\,41'\,9''{,}81$\\
$\varphi$ & $14\quad12\quad1{,}87$ & $14\quad11\quad59{,}94$ & $14\quad24\quad27{,}49$\\
logar.\ semiaxis maioris & $0{,}422\,4389$ & $0{,}422\,4394$ & $0{,}422\,8944$\\
nodus ascendens & $171^{0}\,7'\,48''{,}73$ & $171^{0}\,7'\,49''{,}15$ & $171^{0}\,5'\,48''{,}86$\\
inclinatio orbitae & $13\quad6\quad44{,}10$ & $13\quad6\quad45{,}12$ & $13\quad2\quad37{,}50$\\\hline
\end{tabular}\endgroup
\end{center}

Computando locum heliocentricum in orbita pro observatione media per secundum elementorum systema, invenitur error logarithmi radii vectoris $=0$, error longitudinis in orbita $=0''{,}03$; computando vero istum locum per systema ex hypothesi prima derivatum prodit error logarithmi radii vectoris $=0{,}000\,0002$, error longitudinis in orbita $=1''{,}31$. Continuando vero calculum usque ad locum geocentricum invenitur
\SourceLeaf{211}
\begin{center}
\begingroup\small\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.2}
\begin{tabular}{|l|r|r|}\hline
& ex hypothesi II & ex hypothesi I\\\hline
Longitudo geocentrica & $352^{0}\,34'\,22''{,}26$ & $352^{0}\,34'\,19''{,}97$\\
error & $0{,}14$ & $2{,}15$\\
latitudo geocentrica & $-6\quad21\quad55{,}06$ & $-6\quad21\quad54{,}47$\\
error & $0{,}01$ & $0{,}60$\\\hline
\end{tabular}\endgroup
\end{center}

\par\Needspace{6\baselineskip}\medskip
\hypertarget{orig-native-211-article156}{}\pdfbookmark[2]{156.}{orig-article-156}
\begin{center}\textbf{156.}\end{center}
Exemplum \textit{secundum} a Pallade sumemus, cuius observationes sequentes Mediolani factas e Commercio litterario clar.\ \textsc{de Zach}, Vol.\ XIV. pag.\ 90 excerpimus.
\begin{center}
\begingroup\footnotesize\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.2}
\endgroup
\end{center}

Loco eclipticae hic aequatorem tamquam planum fundamentale accipiemus, calculoque ita defungemur, ac si orbita penitus adhuc incognita esset. Primo e tabulis Solis pro temporibus propositis sequentia petimus:
\begin{center}
\begingroup\footnotesize\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.2}
%
\endgroup
\end{center}

Longitudines Solis, adiectis praecessionibus $+7''{,}59$, $+3''{,}36$, $-2''{,}11$ ad initium anni 1806 reducimus, ac dein, adhibita obliquitate media $23^{0}\,27'\,53''{,}53$ latitudinumque ratione rite habita, ascensiones rectas et declinationes inde deducimus. Ita invenimus
\SourceLeaf{212}
\begin{center}
\begingroup\small\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.2}
%
\endgroup
\end{center}

Hae positiones ad centrum terrae referuntur, adeoque parallaxi adiecta ad locum observationis reducendae sunt, quum positiones planetae a parallaxi purgare non liceat. Rectascensiones ipsius zenith in hoc calculo adhibendae cum rectascensionibus planetae conveniunt (quoniam observationes in ipso meridiano sunt institutae), declinatio vero ubique erit altitudo poli $=45^{0}\,28'$. Hinc eruuntur numeri sequentes:
\begin{center}
\begingroup\footnotesize\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.2}
%
\endgroup
\end{center}

Loca observata Palladis a nutatione et aberratione fixarum liberanda, ac dein adiecta praecessione ad initium anni 1806 reducenda sunt. Hisce titulis sequentes correctiones positionibus observatis applicare oportebit:
\begin{center}
\begingroup\footnotesize\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.2}
%
\endgroup
\end{center}

Hinc prodeunt positiones sequentes Palladis, calculo substruendae:
\begin{center}
\begingroup\small\setlength{\tabcolsep}{6pt}\GaussNewcommand{\arraystretch}{1.2}
%
\endgroup
\end{center}

\par\Needspace{6\baselineskip}\medskip
\SourceLeaf{213}\hypertarget{orig-native-213-article157}{}\pdfbookmark[2]{157.}{orig-article-157}
\begin{center}\textbf{157.}\end{center}
Primo nunc situm circulorum maximorum a locis heliocentricis terrae ad locos geocentricos planetae ductorum determinabimus. Intersectionibus horum circulorum cum aequatore, aut si mavis illorum nodis ascendentibus, characteres $\mathfrak A,\mathfrak A',\mathfrak A''$ adscriptos concipimus, distantiasque punctorum $B,B',B''$ ab his punctis per $\Delta,\Delta',\Delta''$ designamus. In maiori operationum parte pro $A,A',A''$ iam $\mathfrak A,\mathfrak A',\mathfrak A''$, et pro $\delta,\delta',\delta''$ iam $\Delta,\Delta',\Delta''$ substituere oportebit; ubi vero $A,A',A'',\delta,\delta',\delta''$ retinere oporteat, lector attentus vel nobis non monentibus facile intelliget.

Calculo facto iam invenimus
\begin{center}
\begingroup\footnotesize\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.25}
\endgroup
\end{center}

In calculo art. 138 pro $l'$ ascensio recta puncti $\mathfrak A'$ adhibebitur. Sic invenitur
\begin{center}\begin{tabular}{ll}
$\log T\sin t$ .\,.\,.\,. & $8{,}486\,8236_n$\\
$\log T\cos t$ .\,.\,. & $9{,}284\,8162_n$.
\end{tabular}%
\end{center}
\noindent unde $\Delta'-\sigma=208^0\,1'\,55''{,}64$, atque $\sigma=4^0\,50'\,53''{,}32$.

In formulis art. 140 pro $a$, $b$ et $\dfrac b a$ ipsos $\sin\delta$, $\sin\delta'$, $\sin\delta''$ retinere oportet, et perinde in formulis art. 142. Ad hos calculos habemus
\SourceLeaf{214}
\begin{center}\begingroup\footnotesize\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.3}
%
\endgroup\end{center}
\noindent Hinc elicimus
\[
\begin{aligned}
\log\varkappa&=0{,}921\,1850&\log\lambda&=0{,}081\,2057_n\\
\log\varkappa''&=0{,}811\,2762&\log\lambda''&=0{,}031\,9691_n\\
\log a&=0{,}109\,9088,&a&=+1{,}287\,9790\\
\log b&=0{,}181\,0404&&\\
\log\frac b a&=0{,}071\,1314&&
\end{aligned}
\]
\noindent unde fit $\log b=0{,}181\,0402$. Inter hos duos valores tantum non aequales medium $\log b=0{,}181\,0403$ adoptabimus. Denique prodit
\[
\begin{aligned}
\log c&=1{,}045\,0295\\
d&=+0{,}448\,9906\\
\log e&=9{,}210\,2894,
\end{aligned}
\]
\noindent quo pacto calculi praeliminares absoluti sunt.

Temporis intervallum inter observationem secundam et tertiam est dierum $39{,}874\,409$, inter primam et secundam dierum $30{,}900\,961$; hinc fit $\log\theta=9{,}836\,2757$, $\log\theta''=9{,}725\,5533$. Statuimus itaque \textit{ad hypothesin primam}
\[
\begin{aligned}
x=\log P&=9{,}889\,2776\\
y=\log Q&=9{,}561\,8290.
\end{aligned}
\]
\noindent Praecipua dein calculi momenta haec prodeunt:
\[
\begin{aligned}
\omega+\sigma&=20^0\,8'\,46''{,}72\\
\log Qc\sin\omega&=0{,}028\,2028.
\end{aligned}
\]
\noindent Hinc fit valor verus ipsius $z=21^0\,11'\,24''{,}30$, atque $\log r'=0{,}350\,9379$. Tres reliqui valores ipsius $z$ aequationi IV art. 141 satisfacientes in hoc casu fiunt
\[
\begin{aligned}
z&=63^0\,40'\,50''\\
z&=101\quad12\quad58\\
z&=199\quad24\quad7,
\end{aligned}
\]
\noindent\SourceLeaf{215}e quibus primus tamquam approximatio ad orbitam terrestrem spectandus est, cuius quidem aberratio, propter nimium temporis intervallum, longe hic maior est, quam in exemplo praecedente. --- E calculo ulteriori sequentes numeri resultant:
\begin{center}\begingroup\footnotesize\setlength{\tabcolsep}{6pt}\GaussNewcommand{\arraystretch}{1.3}
\begin{tabular}{ll}
$\zeta=195^0\,12'\,2''{,}48$ & $\zeta''=196^0\,57'\,50''{,}78$\\
$\log r=0{,}364\,7022$ & $\log r''=0{,}335\,5758$\\
$\tfrac12(u''+u)=266^0\,47'\,50''{,}47$ & $\tfrac12(u''-u)=-43^0\,39'\,5''{,}33$
\end{tabular}\endgroup\end{center}
\[
\begin{aligned}
2f'&=22^0\,32'\,40''{,}86\\
2f&=13\quad5\quad41{,}17\\
2f''&=9\quad27\quad0{,}05.
\end{aligned}
\]
\noindent Differentiam inter $2f'$ et $2f+2f''$, quae hic est $0''{,}36$, inter $2f$ et $2f''$ ita dispertiemur, ut statuamus $2f=13^0\,5'\,40''{,}96$, $2f''=9^0\,26'\,59''{,}90$.

Corrigenda iam sunt tempora propter aberrationem, ubi in formulis art. 145 statuendum est $AD'-\zeta=\mathfrak AD'-\Delta+\delta-\zeta$, $A''D'-\zeta''=\mathfrak A''D'-\Delta''+\delta''-\zeta''$. Habemus itaque
\begin{center}\begin{tabular}{ll}
$\log r$ .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & $0{,}36470$\\
$\log\sin(AD'-\zeta)$ .\,.\,. & $9{,}76462$\\
$\mathrm C.\log\sin\delta$ .\,.\,.\,.\,.\,.\,. & $0{,}07918$\\
$\log\mathrm{const.}$ .\,.\,.\,.\,.\,.\,.\,. & $7{,}75633$\\\hline
& $7{,}96483$\\
reductio temporis$=$ & $0{,}009222$
\end{tabular}\end{center}
\begin{center}\begin{tabular}{ll}
$\log r'$ .\,.\,.\,.\,.\,. & $0{,}35094$\\
$\log\sin(\delta'-z)$ & $9{,}75038$\\
$\mathrm C.\log\sin\delta'$ . & $0{,}08431$\\
& $7{,}75633$\\\hline
& $7{,}94196$\\
& $0{,}008749$
\end{tabular}\end{center}
\begin{center}\begin{tabular}{ll}
$\log r''$ .\,.\,.\,.\,.\,.\,.\,.\,.\,. & $0{,}33558$\\
$\log\sin(A''D'-\zeta'')$ & $9{,}84220$\\
$\mathrm C.\log\sin\delta''$ .\,.\,.\,.\,. & $0{,}02932$\\
& $7{,}75633$\\\hline
& $7{,}96343$\\
& $0{,}009192$
\end{tabular}\end{center}
\noindent Hinc prodeunt
\begin{center}\begin{tabular}{r|r|r}
Tempora correcta & intervalla & logarithmi\\
Nov.\ $5{,}564\,852$ & &\\
& $30{,}901\,434$ & $1{,}489\,9785$\\
$36{,}466\,286$ & &\\
& $39{,}873\,966$ & $1{,}60\overset{.}{0}\,6894$\\
$76{,}340\,252$ & &
\end{tabular}\end{center}
\noindent unde derivantur logarithmi correcti quantitatum $\theta,\theta''$ resp. $9{,}836\,2708$ atque $9{,}725\,5599$. Incipiendo dein calculum elementorum ex $r',r'',2f,\theta$, prodit $\log\eta=0{,}003\,1921$, sicuti ex $r,r',2f'',\theta''$ obtinemus $\log\eta''=0{,}001\,7300$. Hinc colligitur $\log P'=9{,}890\,7512$, $\log Q'=9{,}571\,2864$, adeoque
\[X=+0{,}001\,4736,\qquad Y=+0{,}009\,4574.\]

Praecipua momenta \textit{hypothesis secundae}, in qua statuimus
\SourceLeaf{216}
\[
\begin{aligned}
x=\log P&=9{,}890\,7512\\
y=\log Q&=9{,}571\,2864,
\end{aligned}
\]
\noindent haec sunt:
\begin{center}\begingroup\footnotesize\setlength{\tabcolsep}{6pt}\GaussNewcommand{\arraystretch}{1.3}
\begin{tabular}{r|r}
$\omega+\sigma=20^0\,8'\,0''{,}87$ & $\log r''=0{,}336\,9708$\\
$\log Qc\sin\omega=0{,}037\,3071$ & $\tfrac12(u''+u)=267^0\,6'\,10''{,}75$\\
$z=21^0\,12'\,6''{,}09$ & $\tfrac12(u''-u)=-43\quad39\quad4{,}00$\\
$\log r'=0{,}350\,7110$ & $2f'=22\quad32\quad8{,}69$\\
$\zeta=195^0\,16'\,59''{,}90$ & $2f=13\quad1\quad54{,}65$\\
$\zeta''=196\quad52\quad40{,}63$ & $2f''=9\quad30\quad14{,}38$\\
$\log r=0{,}363\,0642$ &
\end{tabular}\endgroup\end{center}
\noindent Differentia $0''{,}34$ inter $2f'$ et $2f+2f''$ ita distribuenda est, ut statuatur $2f=13^0\,1'\,54''{,}45$, $2f''=9^0\,30'\,14''{,}24$.

Si operae pretium videtur correctiones temporum hic denuo computare, invenietur pro observatione prima $0{,}009\,169$, pro secunda $0{,}008\,742$, pro tertia $0{,}009\,236$, adeoque tempora correcta Nov.\ $5{,}564\,905$, Nov.\ $36{,}466\,293$, Nov.\ $76{,}340\,208$. Hinc fit
\[
\begin{aligned}
\log\theta&=9{,}836\,2703,&\log\theta''&=9{,}725\,5594\\
\log\eta&=0{,}003\,1790,&\log\eta''&=0{,}001\,7413\\
\log P'&=9{,}890\,7268,&\log Q'&=9{,}571\,0593.
\end{aligned}
\]
\noindent Hoc itaque modo ex hypothesi secunda resultat
\[X=-0{,}000\,0244,\qquad Y=-0{,}000\,2271.\]

Denique in \textit{hypothesi tertia}, in qua statuimus
\[
\begin{aligned}
x=\log P&=9{,}890\,7268\\
y=\log Q&=9{,}571\,0593,
\end{aligned}
\]
\noindent praecipua calculi momenta ita se habent:
\begin{center}\begingroup\footnotesize\setlength{\tabcolsep}{6pt}\GaussNewcommand{\arraystretch}{1.3}
\begin{tabular}{r|r}
$\omega+\sigma=20^0\,8'\,1''{,}62$ & $\log r''=0{,}336\,9536$\\
$\log Qc\sin\omega=0{,}037\,0857$ & $\tfrac12(u''+u)=267^0\,5'\,53''{,}09$\\
$z=21^0\,12'\,4''{,}60$ & $\tfrac12(u''-u)=-43\quad39\quad4{,}19$\\
$\log r'=0{,}350\,7191$ & $2f'=22\quad32\quad7{,}67$\\
$\zeta=195^0\,16'\,54''{,}08$ & $2f=13\quad1\quad57{,}42$\\
$\zeta''=196\quad52\quad44{,}45$ & $2f''=9\quad30\quad10{,}55$\\
$\log r=0{,}363\,0960$ &
\end{tabular}\endgroup\end{center}
\noindent\SourceLeaf{217}Differentia $0''{,}30$ hic ita distribuetur, ut statuatur $2f=13^0\,1'\,57''{,}25$, $2f''=9^0\,30'\,10''{,}42$\footnote{Haecce differentia maiuscula, in omnibusque hypothesibus tantum non aequalis, ad maximam partem inde orta est, quod $\sigma$ duabus \underline{f}ere partibus centesimis minuti secundi iusto minor, logarithmusque ipsius $b$ aliquot unitatibus iusto maior erutus erat.}.

Quum differentiae omnium horum numerorum ab iis, quos hypothesis secunda suppeditaverat, levissimae sint, tuto iam concludere licebit, hypothesin tertiam nulla amplius correctione opus habituram, adeoque hypothesin novam superfluam esse. Quocirca nunc ad calculum elementorum ex $2f',\theta',r,r''$ progredi licebit: qui quum operationibus supra amplissime iam explicatis contineatur, elementa ipsa inde resultantia in eorum gratiam, qui proprio marte eum exsequi cupient, hic apposuisse sufficiet:
\begin{center}\begingroup\footnotesize\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.3}
\begin{tabular}{ll}
\shortstack{Ascensio recta nodi ascendentis in aequatore\\.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $158^0\,40'\,38''{,}93$\\
\shortstack{Inclinatio orbitae ad aequatorem\\.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $11\quad42\quad49{,}13$\\
\shortstack{Distantia perihelii a nodo illo ascendente\\.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $323\quad14\quad56{,}92$\\
\shortstack{Anomalia media pro epocha 1806\\.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $335\quad4\quad13{,}05$\\
\shortstack{Motus medius (sidereus) diurnus\\.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $770''{,}2663$\\
\shortstack{Angulus $\varphi$\\.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $14^0\,9'\,3''{,}91$\\
\shortstack{Logarithmus semiaxis maioris\\.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $0{,}442\,2438$.
\end{tabular}\endgroup\end{center}

\par\Needspace{6\baselineskip}\medskip
\hypertarget{orig-native-217-article158}{}\pdfbookmark[2]{158.}{orig-article-158}
\begin{center}\textbf{158.}\end{center}
Duo exempla praecedentia occasionem nondum suppeditaverunt, methodum art.~120 in usum vocandi: hypotheses enim successivae tam rapide convergebant, ut iam in secunda subsistere licuisset, tertiaque a veritate vix sensibiliter aberraret. Revera hocce commodo semper fruemur, quartaque hypothesi supersedere poterimus, quoties motus heliocentricus modicus est, tresque radii vectores non nimis inaequales sunt, praesertim si insuper temporum intervalla parum inter se discrepant. Quanto magis autem problematis conditiones hinc recedunt, tanto fortius valores primi suppositi quantitatum $P$, $Q$ a veris different, tantoque lentius valores sequentes ad veros convergent. In tali itaque casu tres quidem primae hypotheses ita absolvendae sunt, uti duo exempla praecedentia monstrant (ea sola differentia, quod in hypothesi tertia non elementa ipsa, sed, perinde ut in hypothesi prima et secunda,
\SourceLeaf{218}
quantitates $\eta$, $\eta''$, $P'$, $Q'$, $X$, $Y$ computare oportet): dein vero haud amplius valores postremi ipsarum $P'$, $Q'$ tamquam valores novi quantitatum $P$, $Q$ in hypothesi quarta accipientur, sed hi per methodum art.~120 e combinatione trium primarum hypothesium eruentur. Rarissime tunc opus erit, ad hypothesin quintam secundum praecepta art.~121 progredi. --- Iam hos quoque calculos exemplo illustrabimus, ex quo simul elucebit, quam late methodus nostra pateat.

\par\Needspace{6\baselineskip}\medskip
\hypertarget{orig-native-218-article159}{}\pdfbookmark[2]{159.}{orig-article-159}
\begin{center}\textbf{159.}\end{center}
Ad exemplum \emph{tertium} observationes sequentes Cereris eligimus, quarum
prima Bremae a clar. \textsc{Olbers}, secunda Gottingae a clar. \textsc{Harding}, tertia Lilienthalii a clar. \textsc{Bessel} instituta est:
\begin{center}\begingroup\footnotesize\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.3}
\begin{tabular}{|c|c|c|}
\hline
\shortstack{Tempus medium loci\\observationis} & Asc. recta & Declin. boreal. \\
\hline
1805 Sept. 5. $13^{\mathrm h}$ $8^{\mathrm m}$ $54^{\mathrm s}$ & $95^0\,59'\,25''$ & $22^0\,21'\,25''$ \\
1806 Ian. 17. $10$ $58$ $51$ & $101\quad18\quad40{,}6$ & $30\quad21\quad22{,}3$ \\
1806 Maii 23. $10$ $23$ $53$ & $121\quad56\quad7$ & $28\quad2\quad45$ \\
\hline
\end{tabular}
\endgroup\end{center}

Quum methodi, per quas parallaxis et aberrationis rationem habere licet,
si distantiae a terra tamquam omnino incognitae spectantur, per duo exempla
praecedentia abunde iam illustratae sint: superfluae laboris augmentationi in
hoc tertio exemplo renunciabimus, distantiasque approximatas e Commercio
litterario clar. de \textsc{Zach} (Vol. XI p. 284) eum in finem excerpemus, ut observationes ab effectu parallaxis et aberrationis purgentur. Has distantias una
cum reductionibus inde derivatis tabula sequens exhibet:
\begin{center}\begingroup\footnotesize\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.3}
\begin{tabular}{l|c|c|c}
Distantia Cereris a terra & $2{,}899$ & $1{,}638$ & $2{,}964$ \\
\shortstack[l]{tempus, intra quod lumen\\ad terram descendit} & $23^{\mathrm m}49^{\mathrm s}$ & $13^{\mathrm m}28^{\mathrm s}$ & $24^{\mathrm m}21^{\mathrm s}$ \\
tempus observationis reductum & $12^{\mathrm h}45^{\mathrm m}5^{\mathrm s}$ & $10^{\mathrm h}45^{\mathrm m}23^{\mathrm s}$ & $9^{\mathrm h}59^{\mathrm m}32^{\mathrm s}$ \\
tempus sidereum in gradibus & $355^0\,55'$ & $97^0\,59'$ & $210^0\,41'$ \\
parallaxis ascensionis rectae & $+1''{,}90$ & $+0''{,}22$ & $-1''{,}97$ \\
parallaxis declinationis & $-2{,}08$ & $-1{,}90$ & $-2{,}04$ \\
\end{tabular}
\endgroup\end{center}

\SourceLeaf{219}Problematis itaque data, postquam a parallaxi et aberratione liberata,
temporaque ad meridianum Parisinum reducta sunt, ita se habent:
\begin{center}\begingroup\footnotesize\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.3}
\begin{tabular}{|c|c|c|}
\hline
 & Asc. recta & Declinatio \\
\hline
1805 Sept. 5. $12^{\mathrm h}$ $19^{\mathrm m}$ $14^{\mathrm s}$ & $95^0\,59'\,23''{,}10$ & $22^0\,21'\,27''{,}08$ \\
1806 Ian. 17. $10$ $15$ $2$ & $101\quad18\quad40{,}38$ & $30\quad21\quad24{,}20$ \\
1806 Maii 23. $9$ $33$ $18$ & $121\quad56\quad8{,}97$ & $28\quad2\quad47{,}04$ \\
\hline
\end{tabular}
\endgroup\end{center}

Ex his ascensionibus rectis et declinationibus deductae sunt longitudines
et latitudines adhibita obliquitate eclipticae $23^0\,27'\,55''{,}90$, $23^0\,27'\,54''{,}59$,
$23^0\,27'\,53''{,}27$; dein longitudines a nutatione purgatae sunt, quae resp. fuit
$+17''{,}31$, $+17''{,}88$, $+18''{,}00$, posteaque ad initium anni 1806 reductae, applicata praecessione $+15''{,}98$, $-2''{,}39$, $-19''{,}68$. Denique pro temporibus reductis
e tabulis excerpta sunt loca Solis, ubi in longitudinibus nutatio praetermissa,
contra praecessio perinde ut longitudinibus Cereris adiecta est. Latitudo Solis
omnino neglecta. Hoc modo numeri sequentes in calculo adhibendi resultaverunt:
\begin{center}\begingroup\footnotesize\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.3}

\endgroup\end{center}

Iam calculi praeliminares in artt. 136---143 explicati sequentia suppeditant:
\begin{center}\begingroup\footnotesize\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.3}
%
\endgroup\end{center}

Intervallum temporis inter observationem primam et secundam est dierum
$133{,}91375$, inter secundam et tertiam $125{,}97102$: hinc fit $\log\theta = 0{,}335\,8520$,
$\log\theta'' = 0{,}362\,4066$, $\log\dfrac{\theta''}{\theta} = 0{,}026\,5546$, $\log\theta\theta'' = 0{,}698\,2586$. Iam praecipua
momenta hypothesium trium primarum deinceps formatarum in conspectu sequenti exhibemus:
\begin{center}\begingroup\footnotesize\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.3}
%
\endgroup\end{center}
\SourceLeaf{221}

Iam designando tres valores ipsius $X$ per $A$, $A'$, $A''$; tres valores ipsius $Y$
per $B$, $B'$, $B''$; quotientes e divisione quantitatum $A'B''-A''B'$, $A''B-AB''$,
$AB'-A'B$ per earundem aggregatum ortos resp. per $k$, $k'$, $k''$, ita ut habeatur $k+k'+k''=1$; denique valores ipsorum $\log P'$ et $\log Q'$ in hypothesi
tertia per $M$ et $N$ (qui forent valores novi ipsarum $x$, $y$, si hypothesin
quartam perinde e tertia derivare conveniret, ut tertia e secunda derivata
fuerat): e formulis art. 120 facile colligitur, valorem correctum ipsius $x$ fieri
$=M-k(A'+A'')-k'A''$, valoremque correctum ipsius $y = N-k(B'+B'')-k'B''$.
Calculo facto prior eruitur $=0{,}025\,6331$, posterior $=0{,}750\,9143$. Hisce valoribus correctis iam \emph{hypothesin quartam} superstruimus, cuius praecipua momenta haec sunt:
\begin{center}\begingroup\footnotesize\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.3}
\begin{tabular}{r|r}
$\omega + \sigma=7^0\,14'\,45''{,}247$ & $\log r''=0{,}406\,2033$\\
$\log Qc\sin\omega=1{,}209\,4284_n$ & $\tfrac12(u''+u)=262^0\,57'\,38''{,}78$\\
$z=7^0\,2'\,12''{,}736$ & $\tfrac12(u''-u)=273\quad29\quad20{,}73$\\
$\log r'=0{,}413\,2817$ & $2f'=62\quad55\quad16{,}64$\\
$\zeta=160^0\,22'\,45''{,}38$ & $2f=31\quad19\quad1{,}49$\\
$\zeta''=262\quad15\quad3{,}90$ & $2f''=31\quad36\quad15{,}20$\\
$\log r=0{,}428\,2792$ & \\
\end{tabular}
\endgroup\end{center}

Inter $2f'$ et $2f+2f''$ differentia $0''{,}05$ emergit, quam ita distribuemus, ut
statuamus $2f=31^0\,19'\,1''{,}47$, $2f''=31^0\,36'\,15''{,}17$. Quodsi iam e duobus locis
extremis elementa ipsa determinantur, sequentes numeri resultant:
\begin{center}\begingroup\footnotesize\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.3}
\begin{tabular}{ll}
\shortstack[l]{Anomalia vera pro loco primo\\.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $289^0\,7'\,39''{,}75$\\
\shortstack[l]{Anomalia vera pro loco tertio\\.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $352\quad2\quad56{,}39$\\
\shortstack[l]{Anomalia media pro loco primo\\.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $297\quad41\quad35{,}65$\\
\shortstack[l]{Anomalia media pro loco tertio\\.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $353\quad15\quad22{,}49$\\
\shortstack[l]{Motus medius diurnus sidereus\\.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $769''{,}6750$\\
\shortstack[l]{Anomalia media pro initio anni 1806\\.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $322^0\,35'\,52''{,}51$\\
\shortstack[l]{Angulus $\varphi$\\.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $4\quad37\quad57{,}78$\\
\shortstack[l]{Logarithmus semiaxis maioris\\.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $0{,}442\,4661$.
\end{tabular}
\endgroup\end{center}

Computando ex hisce elementis locum heliocentricum pro tempore observationis mediae, invenitur anomalia media $326^0\,19'\,25''{,}72$, logarithmus radii
vectoris $0{,}413\,2825$, anomalia vera $320^0\,43'\,54''{,}87$: haecce distare deberet ab \SourceLeaf{222} anomalia vera pro loco primo differentia $2f''$, sive ab anomalia vera pro loco
tertio differentia $2f$, adeoque fieri deberet $=320^{0}\,43'\,54''{,}92$, sicuti
logarithmus radii vectoris $=0{,}413\,2817$: differentia $0''{,}05$ in anomalia vera,
octoque unitatum in isto logarithmo nullius momenti censenda est.

Si hypothesis quarta eodem modo ad finem perduceretur, ut tres praecedentes,
prodiret $X=0$, $Y=-0{,}000\,0168$, unde valores correcti ipsarum $x$, $y$ hi
colligerentur
\[
\begin{aligned}x &= \log P = 0{,}025\,6331 \\ &\quad\text{(idem ut in hypothesi quarta)}
\\
y &= \log Q = 0{,}750\,8973.
\end{aligned}
\]
\noindent Quibus valoribus si hypothesis quinta superstrueretur, solutio ultimam quam
tabulae permittunt praecisionem nancisceretur: sed elementa hinc resultantia vix
sensibiliter ab iis discreparent, quae hypothesis quarta suggessit.

Ut elementa completa habeantur, nihil iam superest, nisi ut situs plani orbitae
computetur. Ad normam praeceptorum art. 149 hic prodit
\begin{center}\begingroup\footnotesize\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.3}
\begin{tabular}{ll}\multicolumn{2}{c}{e loco primo}\\
\shortstack[l]{$g$\\.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $354^0\,9'\,44''{,}22$\\
\shortstack[l]{$h$\\.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $261\quad56\quad6{,}94$\\
\shortstack[l]{$i$\\.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $10\quad37\quad33{,}02$\\
\shortstack[l]{$\AscendingNode$\\.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $80\quad58\quad49{,}06$\\
Distantia perihelii a nodo ascendente & $65\quad2\quad4{,}47$\\
\shortstack[l]{Longitudo perihelii\\.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $146\quad0\quad53{,}53$\\
\end{tabular}
\par\smallskip
\begin{tabular}{ll}\multicolumn{2}{c}{e loco tertio}\\
\shortstack[l]{$g''$\\.\,.\,.\,.\,.} & $57^0\,5'\,0''{,}91$\\
\shortstack[l]{$h''$\\.\,.\,.\,.\,.} & $161\quad0\quad1{,}61$\\
.\,.\,.\,.\,.\,.\,. & $10\quad37\quad33{,}00$\\
.\,.\,.\,.\,.\,.\,. & $80\quad58\quad49{,}10$\\
.\,.\,.\,.\,.\,.\,. & $65\quad2\quad4{,}52$\\
.\,.\,.\,.\,.\,.\,. & $146\quad0\quad53{,}62$.
\end{tabular}
\endgroup\end{center}
\noindent Sumto itaque medio statuetur $i=10^{0}\,37'\,33''{,}01$, $\AscendingNode=80^{0}\,58'\,49''{,}08$,
longitudo perihelii $=146^{0}\,0'\,53''{,}57$. Denique longitudo media pro initio
anni 1806 erit $=108^{0}\,36'\,46''{,}08$.

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{orig-native-222-article160}{}\pdfbookmark[2]{160.}{orig-article-160}\textbf{160.}\end{center}
In expositione methodi, cui disquisitiones praecedentes dicatae fuerunt,
in quosdam casus speciales incidimus, ubi applicationem non patitur, saltem
non in forma ea, in qua a nobis exhibita est. Hunc defectum locum habere
vidimus:

\SourceLeaf{223}\noindent\emph{primo}, quoties aliquis trium locorum geocentricorum vel cum loco respondente
heliocentrico terrae, vel cum puncto opposito coincidit (casus posterior
manifesto tunc tantum occurrere potest, ubi corpus coeleste inter Solem
et terram transiit),

\noindent\emph{secundo}, quoties locus geocentricus primus corporis coelestis cum tertio
coincidit,

\noindent\emph{tertio}, quoties omnes tres loci geocentrici una cum loco heliocentrico terrae
secundo in eodem circulo maximo siti sunt.

In casu primo situs alicuius circulorum maximorum $AB$, $A'B'$, $A''B''$
indeterminatus manebit, in secundo atque tertio situs puncti $B^*$. In hisce
itaque casibus methodi supra expositae, per quas, si quantitates $P$, $Q$ tamquam
cognitae spectantur, e locis geocentricis heliocentricos determinare docuimus,
vim suam perdunt: attamen discrimen essentiale hic notandum est, scilicet in
casu primo hic defectus soli methodo attribuendus erit, in casu secundo et
tertio autem ipsius problematis naturae; in casu primo itaque ista determinatio
utique effici poterit, si modo methodus apte varietur, in secundo et
tertio autem absolute impossibilis erit, locique heliocentrici indeterminati
manebunt. Haud pigebit, hasce relationes paucis evolvere: omnia vero, quae ad
hoc argumentum pertinent, exhaurire eo minus e re esset, quod in omnibus
his casibus specialibus orbitae determinatio exacta impossibilis est, ubi a
levissimis observationum erroribus enormiter afficeretur. Idem defectus etiamnum
valebit, quoties observationes haud quidem exacte, attamen proxime ad
aliquem horum casuum referuntur: quamobrem in eligendis observationibus
huc respiciendum, probeque cavendum est, ne adhibeatur ullus locus, ubi
corpus coeleste simul in viciniis nodi atque oppositionis vel coniunctionis
versatur, neque observationes tales, ubi corpus coeleste in ultima ad eundem
locum geocentricum proxime rediit, quem in prima occupaverat, neque demum
tales, ubi circulus maximus a loco heliocentrico terrae medio ad locum
geocentricum medium corporis coelestis ductus angulum acutissimum cum
directione motus geocentrici format, atque locum primum et tertium quasi
stringit.

\par\Needspace{6\baselineskip}\medskip
\SourceLeaf{224}\begin{center}\hypertarget{orig-native-224-article161}{}\pdfbookmark[2]{161.}{orig-article-161}\textbf{161.}\end{center}
\emph{Casus primi} tres subdivisiones faciemus:

I. Si punctum $B$ cum $A$ vel cum puncto opposito coincidit, erit $\delta=0$
vel $=180^0$; $\gamma$, $\varepsilon'$, $\varepsilon''$ atque puncta $D'$, $D''$
indeterminata erunt; contra $\gamma'$, $\gamma''$, $\varepsilon$ atque puncta $D$, $B^*$
determinata; punctum $C$ necessario coincidit cum $A$. Per ratiocinia, iis,
quae in art. 140 tradita sunt, analoga, facile elicietur aequatio haecce:
\[
0=n'\frac{\sin(z-\sigma)}{\sin z}\cdot\frac{R'\sin\delta'}{R''\sin\delta''}
\cdot\frac{\sin(A''D-\delta'')}{\sin(A'D-\delta'+\sigma)}-n''.
\]
Omnia itaque, quae in artt. 141, 142 exposita sunt, etiam huc transferre licebit,
si modo statuatur $a=0$, atque $b$ per ipsam aequationem 12 art. 140 determinetur,
quantitatesque $z$, $r'$, $\dfrac{n'r'}{n}\mathpunct{\raisebox{.45ex}{,}}$
$\dfrac{n'r'}{n''}$ perinde ut supra computabuntur. Iam simulac $z$ adeoque
situs puncti $C'$ innotuit, assignare licebit situm circuli maximi $CC'$, huius
intersectionem cum circulo maximo $A''B''$ i.\ e.\ punctum $C''$, et proin arcus
$CC'$, $CC''$, $C'C''$ sive $2f''$, $2f'$, $2f$: hinc denique habebitur
\[
r=\frac{n'r'}{n}\cdot\frac{\sin2f}{\sin2f'}\mathpunct{\raisebox{.45ex}{,}}\qquad
r''=\frac{n'r'}{n''}\cdot\frac{\sin2f''}{\sin2f'}\mathpunct{\cdot}
\]

II. Ad casum eum, ubi punctum $B''$ cum $A''$ vel cum puncto opposito coincidit,
omnia quae modo tradidimus transferre licet, si modo omnia, quae ad locum
primum spectant, cum iis, quae ad tertium referuntur, permutantur.

III. Paullo aliter vero casum eum tractare oportet, ubi $B'$ vel cum $A'$ vel
cum puncto opposito coincidit. Hic punctum $C'$ cum $A'$ coincidet; $\gamma'$,
$\varepsilon$, $\varepsilon''$ punctaque $D$, $D''$, $B^*$ indeterminata erunt: contra
assignari poterit intersectio circuli maximi $BB''$ cum ecliptica\footnote{Generalius, cum circulo maximo $AA''$: sed brevitatis caussa eum tantummodo casum hic consideramus, ubi ecliptica tamquam planum fundamentale accipitur.},
cuius longitudo ponatur $=l'+\pi$. Per ratiocinia, iis, quae in art. 140 evoluta
sunt, similia, eruetur aequatio
\[
0=n\frac{R\sin\delta\sin(A''D'-\delta'')}{R''\sin\delta''\sin(AD'-\delta)}
+n'r'\frac{\sin\pi}{R''\sin(l''-l'-\pi)}+n''.
\]
Designemus coëfficientem ipsius $n$, qui convenit cum $a$ art. 140, per eundem
\SourceLeaf{225}characterem $a$, coëfficientemque ipsius $n'r'$ per $\beta$: ipsum $a$
hic etiam per formulam
\[
a=-\frac{R\sin(l'+\pi-l)}{R''\sin(l''-l'-\pi)}
\]
determinare licet. Habemus itaque $0=an+\beta n'r'+n''$, qua aequatione cum his combinata
\[
P=\frac{n''}{n}\mathpunct{\raisebox{.45ex}{,}}\qquad
Q=2\left(\frac{n+n''}{n'}-1\right)r'^3,
\]
emergit
\[
\frac{\beta(P+1)}{P+a}r'^4+r'^3+\tfrac12Q=0,
\]
unde distantiam $r'$ elicere poterimus, siquidem non fuerit $\beta=0$, in quo
casu nihil aliud illinc sequeretur, nisi $P=-a$. Ceterum etiamsi non fuerit
$\beta=0$ (ubi ad casum tertium in art. sequ. considerandum delaberemur), tamen
semper $\beta$ quantitas perexigua erit, adeoque $P$ parum a $-a$ differre
debebit: hinc vero manifestum est, determinationem coëfficientis
$\dfrac{\beta(P+1)}{P+a}$ valde lubricam fieri, neque adeo $r'$ ulla praecisione
determinabilem esse.

Porro habebimus $\dfrac{n'r'}{n}=-\dfrac{P+a}{\beta}\mathpunct{\raisebox{.45ex}{,}}$
$\dfrac{n'r'}{n''}=-\dfrac{P+a}{\beta P}\mathpunct{:}$ dein simili modo ut in
art. 143 facile evolventur aequationes
\[
\begin{aligned}
r\sin\zeta&=\frac{n'r'}{n}\cdot\frac{\sin\gamma''}{\sin\varepsilon'}\sin(l''-l')\\[.5em]
r''\sin\zeta''&=-\frac{n'r'}{n''}\cdot\frac{\sin\gamma}{\sin\varepsilon'}\sin(l'-l)\\[.5em]
r\sin(\zeta-AD')&=r''P\frac{\sin\gamma''}{\sin\gamma}\sin(\zeta''-A''D'),
\end{aligned}
\]
e quarum combinatione cum aequatt. VIII et IX art. 143 quantitates $r$, $\zeta$,
$r''$, $\zeta''$ determinare licebit. Calculi operationes reliquae cum supra
descriptis convenient.

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{orig-native-225-article162}{}\pdfbookmark[2]{162.}{orig-article-162}\textbf{162.}\end{center}
In casu \emph{secundo}, ubi $B''$ cum $B$ coincidit, etiam $D'$ cum iisdem vel
cum puncto opposito coincidet. Erunt itaque $AD'-\delta$ et $A''D'-\delta''$
vel $=0$ vel $=180^0$: unde ex aequationibus art. 143 derivamus
\SourceLeaf{226}\[
\frac{n'r'}{n}=\pm\frac{\sin\varepsilon'}{\sin\varepsilon}\cdot
\frac{R\sin\delta}{\sin(z+A'D-\delta')}
\]
\[
\frac{n'r'}{n''}=\pm\frac{\sin\varepsilon'}{\sin\varepsilon''}\cdot
\frac{R''\sin\delta''}{\sin(z+A'D''-\delta')}
\]
\[
\begin{aligned}
&R\sin\delta\sin\varepsilon''\sin(z+A'D''-\delta')\notag\\
&\qquad=PR''\sin\delta''\sin\varepsilon\sin(z+A'D-\delta').
\end{aligned}
\]
Hinc manifestum est, $z$, independenter a $Q$, per solam $P$ determinabilem esse
(nisi forte fuerit $A'D''=A'D$ vel $=A'D\pm180^0$, ubi ad casum tertium
delaberemur): inventa autem $z$, innotescet etiam $r'$, et proin adiumento
valorum quantitatum $\dfrac{n'r'}{n}\mathpunct{\raisebox{.45ex}{,}}$
$\dfrac{n'r'}{n''}$ etiam $\dfrac{n}{n'}$ et
$\dfrac{n''}{n'}\mathpunct{\raisebox{.45ex}{;}}$ hinc denique etiam
$Q=2\left(\dfrac{n}{n'}+\dfrac{n''}{n'}-1\right)r'^3$.
Manifesto igitur $P$ et $Q$ tamquam data ab invicem independentia considerari
nequeunt, sed vel unicum tantummodo datum exhibebunt, vel data incongrua.
Situs punctorum $C$, $C''$ in hoc casu arbitrarius manebit, si modo in eodem
circulo maximo cum $C'$ capiantur.

In casu \emph{tertio}, ubi $A'$, $B$, $B'$, $B''$ in eodem circulo maximo
iacent, $D$ et $D''$ resp. cum punctis $B''$, $B$, vel cum punctis oppositis
coincident: hinc e combinatione aequationum VII, VIII, IX art. 143 colligitur
\[
P=\frac{R\sin\delta\sin\varepsilon''}{R''\sin\delta''\sin\varepsilon}
=\frac{R\sin(l'-l)}{R''\sin(l''-l')}\mathpunct{\cdot}
\]
In hoc itaque casu valor ipsius $P$, per ipsa problematis data iam habetur,
adeoque positio punctorum $C$, $C'$, $C''$ indeterminata manebit.

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{orig-native-226-article163}{}\pdfbookmark[2]{163.}{orig-article-163}\textbf{163.}\end{center}
Methodus, quam inde ab art. 136 exposuimus, praecipue quidem determinationi
primae orbitae penitus adhuc incognitae accomodata est: attamen successu aeque
felici tunc quoque in usum vocatur, ubi de correctione orbitae proxime iam
cognitae per tres observationes quantumvis ab invicem distantes agitur.
In tali autem casu quaedam immutare conveniet. Scilicet quoties observationes
motum heliocentricum permagnum complectuntur, haud amplius licebit,
$\dfrac{\theta''}{\theta}$ atque $\theta\theta''$ tamquam valores approximatos
quantitatum $P$, $Q$ considerare: quin potius ex elementis proxime cognitis
valores multo magis exacti elici poterunt. Calculabuntur itaque levi calamo
per ista elementa pro tribus observationum temporibus loca heliocentrica in
orbita, unde designando anomalias veras per $v$, $v'$, $v''$, radios vectores
per $r$, $r'$, $r''$, semiparametrum per \SourceLeaf{227}$p$, prodibunt valores approximati sequentes:
\[
\begin{aligned}
P&=\frac{r\sin(v'-v)}{r''\sin(v''-v')}\mathpunct{\raisebox{.45ex}{,}}\\[.6em]
Q&=\frac{4r'^4\sin\frac12(v'-v)\sin\frac12(v''-v')}{p\cos\frac12(v''-v)}\mathpunct{\cdot}
\end{aligned}
\]
\noindent His itaque hypothesis prima superstruetur, paullulumque ad libitum immutatis
secunda et tertia: haud enim e re esset, $P'$ et $Q'$ hic pro novis valoribus
adoptare (uti supra fecimus), quum hos valores magis exactos evadere haud
amplius supponere liceat. Hac ratione omnes tres hypotheses commodissime
\emph{simul} absolvi poterunt: quarta dein secundum praecepta art. 120 formabitur.
Ceterum haud abnuemus, si quis unam alteramve decem methodorum in artt.
124---129 expositarum in tali casu si non magis tamen aeque fere expeditam
existimet, ideoque in usum vocare malit.
\par\bigskip\begin{center}\rule{.23\linewidth}{.35pt}\end{center}

\clearpage
\SourceLeaf{228}\pdfbookmark[1]{Sectio secunda.}{orig-liber-secundus-sectio-secunda}
\begin{center}
{\large SECTIO SECUNDA.}\par\medskip
\emph{Determinatio orbitae e quatuor observationibus, quarum duae tantum completae sunt.}\par\bigskip
\hypertarget{orig-native-228-article164}{}\pdfbookmark[2]{164.}{orig-article-164}\textbf{164.}
\end{center}
Iam in ipso limine Libri secundi (art. 115) declaravimus, usum problematis
in Sect. praec. pertractati ad eas orbitas limitari, quarum inclinatio nec
evanescit, nec nimis exigua est, determinationemque orbitarum parum inclinatarum
necessario quatuor observationibus superstrui debere. Quatuor autem
observationes completae, quum octo aequationibus aequivaleant, incognitarumque
numerus ad sex tantum ascendat, problema plus quam determinatum redderent:
quapropter a duabus observationibus latitudines (sive declinationes) seponere
oportebit, ut datis reliquis exacte satisfieri possit. Sic oritur problema,
cui haec Sectio dicata erit: solutio autem, quam hic trademus, non solum ad
orbitas parum inclinatas patebit, sed etiam ad orbitas inclinationis quantumvis
magnae pari successu applicari poterit. Etiam hic, perinde ut in problemate
Sect. praec., casum eum, ubi orbitae dimensiones approximatae iam in potestate
sunt, segregare oportet a determinatione prima orbitae penitus adhuc incognitae:
ab illo initium faciemus.

\begin{center}\hypertarget{orig-native-228-article165}{}\pdfbookmark[2]{165.}{orig-article-165}\textbf{165.}\end{center}
Methodus simplicissima, orbitam proxime iam cognitam quatuor observationibus
adaptandi, haec esse videtur. Sint $x$, $y$ distantiae approximatae \SourceLeaf{229}corporis
coelestis a terra in duabus observationibus completis: harum adiumento
computentur loci respondentes heliocentrici, atque hinc ipsa elementa: ex his
dein elementis longitudines vel ascensiones rectae geocentricae pro duabus
reliquis observationibus. Quae si forte cum observatis conveniunt, elementa
nulla amplius correctione egebunt: sin minus, differentiae $X$, $Y$ notabuntur,
idemque calculus iterum bis repetetur, valoribus ipsarum $x$, $y$ paullulum mutatis.
Ita prodibunt tria systemata valorum quantitatum $x$, $y$ atque differentiarum
$X$, $Y$, unde per praecepta art. 120 valores correcti quantitatum $x$, $y$
eruentur, quibus valores $X=0$, $Y=0$ respondebunt. Calculo itaque simili huic
quarto systemati superstructo elementa emergent, per quae omnes quatuor
observationes rite repraesentabuntur.

Ceterum, siquidem eligendi potestas datur, eas observationes completas retinere
praestabit, e quibus situm orbitae maxima praecisione determinare licet, proin
duas observationes extremas, quoties motum heliocentricum $90$ graduum minoremve
complectuntur. Sin vero praecisione aequali non gaudent, earum latitudines vel
declinationes sepones, quas minus exactas esse suspicaberis.

\Needspace{6\baselineskip}
\begin{center}\hypertarget{orig-native-229-article166}{}\pdfbookmark[2]{166.}{orig-article-166}\textbf{166.}\end{center}
Ad determinationem primam orbitae penitus adhuc incognitae e quatuor
observationibus necessario eiusmodi positiones adhibendae erunt, quae motum
heliocentricum non nimis magnum complectuntur: alioquin enim careremus
subsidiis ad approximationem primam commode formandam. Methodus tamen ea
quam statim trademus extensione tam lata gaudet, ut absque haesitatione
observationes motum heliocentricum $30$ vel $40$ graduum complectentes in
usum vocare liceat, si modo distantiae a Sole non nimis inaequales fuerint:
quoties eligendi copia datur, temporum intervalla inter primam et secundam,
secundam et tertiam, tertiam et quartam ab aequalitate parum recedentia accipere
iuvabit. Sed hoc quoque respectu anxietate nimia haud opus erit, uti exemplum
subnexum monstrabit, ubi temporum intervalla sunt $48$, $55$ et $59$ dierum,
motusque heliocentricus ultra $50^0$.

Porro solutio nostra requirit, ut completae sint observatio secunda et tertia,
adeoque latitudines vel declinationes in observationibus extremis \SourceLeaf{230}negligantur.
Supra quidem monuimus, praecisionis maioris gratia plerumque praestare,
si elementa duabus observationibus extremis completis, atque intermediarum
longitudinibus vel ascensionibus rectis accomodentur: attamen in prima orbitae
determinatione huic lucro renuntiavisse haud poenitebit, quum approximatio
expeditissima longe maioris momenti sit, iacturamque illam, quae praecipue
tantum in longitudinem nodi atque inclinationem orbitae cadit, elementaque
reliqua vix sensibiliter afficiat, postea facile explere liceat.

Brevitatis caussa methodi expositionem ita adornabimus, ut omnes locos ad
eclipticam referamus, adeoque quatuor longitudines cum duabus latitudinibus
datas esse supponemus: attamen quoniam in formulis nostris ad terrae latitudinem
quoque respicietur, sponte ad eum casum transferri poterunt, ubi aequator
tamquam planum fundamentale accipitur, si modo ascensiones rectae ac declinationes
in locum longitudinum et latitudinum substituuntur.

Ceterum respectu nutationis, praecessionis et parallaxis, nec non aberrationis,
omnia quae in Sectione praec. exposuimus etiam hic valent: nisi itaque
distantiae approximatae a terra aliunde iam innotuerunt, ut respectu aberrationis
methodum I art. 118 in usum vocare liceat, loca observata initio tantum ab
aberratione fixarum purgabuntur, temporaque corrigentur, quamprimum inter
calculi decursum distantiarum determinatio approximata in potestatem venit,
ut infra clarius elucebit.

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{orig-native-230-article167}{}\pdfbookmark[2]{167.}{orig-article-167}\textbf{167.}\end{center}
Solutionis expositioni signorum praecipuorum indicem praemittimus. Erunt nobis
\par\noindent
\begin{tabular}{@{}ll@{}}
$t,\ t',\ t'',\ t'''$ & quatuor observationum tempora\\
$a,\ a',\ a'',\ a'''$ & corporis coelestis longitudines geocentricae\\
$\beta,\ \beta',\ \beta'',\ \beta'''$ & eiusdem latitudines\\
$r,\ r',\ r'',\ r'''$ & distantiae a Sole\\
$\rho,\ \rho',\ \rho'',\ \rho'''$ & distantiae a terra\\
$l,\ l',\ l'',\ l'''$ & terrae longitudines heliocentricae\\
$B,\ B',\ B'',\ B'''$ & terrae latitudines heliocentricae\\
$R,\ R',\ R'',\ R'''$ & terrae distantiae a Sole
\end{tabular}
\par\noindent\SourceLeaf{231}
$(n01),\ (n12),\ (n23),\ (n02),\ (n13)$ areae duplicatae triangulorum, quae resp.
inter Solem atque corporis coelestis locum primum et secundum,
secundum et tertium, tertium et quartum, primum et tertium, secundum et quartum continentur
\par\noindent
$\dfrac{1}{(\eta01)}\mathpunct{\raisebox{.45ex}{,}}\quad
\dfrac{1}{(\eta12)}\mathpunct{\raisebox{.45ex}{,}}\quad
\dfrac{1}{(\eta23)}$ quotientes e divisione arearum
\newline
$\frac12(n01),\ \frac12(n12),\ \frac12(n23)$
per areas sectorum respondentium oriundi
\[
P'=\frac{(n12)}{(n01)}\mathpunct{\raisebox{.45ex}{,}}\qquad
P''=\frac{(n12)}{(n23)}
\]
\[
\begin{aligned}
Q'&=\left(\frac{(n01)+(n12)}{(n02)}-1\right)r'^3,\\[.5em]
Q''&=\left(\frac{(n12)+(n23)}{(n13)}-1\right)r''^3
\end{aligned}
\]
\noindent $v,\ v',\ v'',\ v'''$ corporis coelestis longitudines in orbita a puncto arbitrario numeratae.
\par
Denique pro observatione secunda et tertia locos heliocentricos terrae in
sphaera coelesti per $A'$, $A''$ denotabimus, locos geocentricos corporis coelestis
per $B'$, $B''$, eiusdemque locos heliocentricos per $C'$, $C''$.
\par
His ita intellectis negotium primum perinde ut in problemate Sect. praec.
(art. 136) consistet in determinatione situs circulorum maximorum $A'C'B'$,
$A''C''B''$, quorum inclinationes ad eclipticam per $\gamma'$, $\gamma''$ designamus: cum hoc
calculo simul iungetur determinatio arcuum $A'B'=\delta'$, $A''B''=\delta''$. Hinc
manifesto erit
\[
\begin{aligned}
r'&=\surd(\rho'\rho'+2\rho'R'\cos\delta'+R'R')\\
r''&=\surd(\rho''\rho''+2\rho''R''\cos\delta''+R''R''),
\end{aligned}
\]
\noindent sive statuendo $\rho'+R'\cos\delta'=x'$, $\rho''+R''\cos\delta''=x''$,
$R'\sin\delta'=a'$, $R''\sin\delta''=a''$:
\[
\begin{aligned}
r'&=\surd(x'x'+a'a')\\
r''&=\surd(x''x''+a''a'').
\end{aligned}
\]

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{orig-native-231-article168}{}\pdfbookmark[2]{168.}{orig-article-168}\textbf{168.}\end{center}
Combinando aequationes 1 et 2 art. 112, prodeunt in signis disquisitionis praesentis aequationes sequentes:
\[
\begin{aligned}
0={}&(n12)R\cos B\sin(l-a)\\
&-(n02)\bigl(\rho'\cos\beta'\sin(a'-a)+R'\cos B'\sin(l'-a)\bigr)\\
&+(n01)\bigl(\rho''\cos\beta''\sin(a''-a)+R''\cos B''\sin(l''-a)\bigr)
\end{aligned}
\]
\SourceLeaf{232}
\[
\begin{aligned}
0={}&(n23)\bigl(\rho'\cos\beta'\sin(a'''-a')+R'\cos B'\sin(a'''-l')\bigr)\\
&-(n13)\bigl(\rho''\cos\beta''\sin(a'''-a'')+R''\cos B''\sin(a'''-l'')\bigr)\\
&+(n12)R'''\cos B'''\sin(a'''-l''').
\end{aligned}
\]

Hae aequationes, statuendo
\[
\begin{gathered}
\frac{R'\cos B'\sin(l'-a)}{\cos\beta'\sin(a'-a)}-R'\cos\delta'=b'\\[.7em]
\frac{R\cos B\sin(l-a)}{\cos\beta''\sin(a''-a)}=\lambda\\[.7em]
\frac{R''\cos B''\sin(a'''-l'')}{\cos\beta''\sin(a'''-a'')}-R''\cos\delta''=b''\\[.7em]
\frac{R'''\cos B'''\sin(a'''-l''')}{\cos\beta'\sin(a'''-a')}=\lambda'''\\[.7em]
\frac{R'\cos B'\sin(a'''-l')}{\cos\beta'\sin(a'''-a')}-R'\cos\delta'=\varkappa'\\[.7em]
\frac{\cos\beta'\sin(a'-a)}{\cos\beta''\sin(a''-a)}=\mu'\\[.7em]
\frac{R''\cos B''\sin(l''-a)}{\cos\beta''\sin(a''-a)}-R''\cos\delta''=\varkappa''\\[.7em]
\frac{\cos\beta''\sin(a'''-a'')}{\cos\beta'\sin(a'''-a')}=\mu''
\end{gathered}
\]
omnibusque rite reductis, transeunt in sequentes
\[
\begin{gathered}
\frac{\mu'(1+P')(x'+b')}{1+\dfrac{Q'}{(x'x'+a'a')^{\frac32}}}=x''+\varkappa''+\lambda P'\\[1em]
\frac{\mu''(1+P'')(x''+b'')}{1+\dfrac{Q''}{(x''x''+a''a'')^{\frac32}}}=x'+\varkappa'+\lambda'''P'',
\end{gathered}
\]
sive, statuendo insuper
\[
\begin{gathered}
-\varkappa''-\lambda P'=c',\qquad\mu'(1+P')=d'\\[.5em]
-\varkappa'-\lambda'''P''=c'',\qquad\mu''(1+P'')=d'',
\end{gathered}
\]
in hasce
\[
\tag*{I.}x''=c'+\frac{d'(x'+b')}{1+\dfrac{Q'}{(x'x'+a'a')^{\frac32}}}
\]
\[
\tag*{II.}x'=c''+\frac{d''(x''+b'')}{1+\dfrac{Q''}{(x''x''+a''a'')^{\frac32}}}\mathpunct{\cdot}
\]
Adiumento harum duarum aequationum $x'$ et $x''$ ex \newline $a',b',c',d',Q',a'',b'',c'',d'',Q''$ determinari poterunt. Quodsi quidem $x'$ vel $x''$ inde eliminanda esset, ad aequationem ordinis permagni\HistoricalNoteEight{Handschriftliche Bemerkung:] ordinis $64^{\mathrm{ti}}$.} delaberemur: attamen per methodos indirectas incognitarum $x',x''$ valores ex illis aequationibus forma non mutata \SourceLeaf{233}satis expedite elicientur. Plerumque valores incognitarum approximati iam prodeunt, si primo $Q'$ atque $Q''$ negliguntur; scilicet
\[
\begin{gathered}
x'=\frac{c''+d''(b''+c')+d'd''b'}{1-d'd''}\\[.6em]
x''=\frac{c'+d'(b'+c'')+d'd''b''}{1-d'd''}\mathpunct{\cdot}
\end{gathered}
\]
Quamprimum autem valor approximatus alterutrius incognitae habetur, valores aequationibus exacte satisfacientes facillime elicientur. Sit scilicet $\xi'$ valor approximatus ipsius $x'$, quo in aequatione I substituto prodeat $x''=\xi''$; perinde substituto $x''=\xi''$ in aequatione II prodeat inde $x'=X'$; repetantur eaedem operationes, substituendo pro $x'$ in I valorem alium $\xi'+\nu'$, unde prodeat $x''=\xi''+\nu''$, quo valore in II substituto prodeat inde $x'=X'+N'$. Tum valor correctus ipsius $x'$ erit
\[
=\xi'+\frac{(\xi'-X')\nu'}{N'-\nu'}=\frac{\xi'N'-X'\nu'}{N'-\nu'}\mathpunct{\raisebox{.45ex}{,}}
\]
valorque correctus ipsius $x''$
\[
=\xi''+\frac{(\xi'-X')\nu''}{N'-\nu'}\mathpunct{\cdot}
\]
Si operae pretium videtur, cum valore correcto ipsius $x'$ alioque levius mutato eaedem operationes repetentur, donec valores ipsarum $x',x''$ aequationibus I, II exacte satisfacientes prodierint. Ceterum analystae vel mediocriter tantum exercitato subsidia calculum contrahendi haud deerunt.

In his operationibus quantitates irrationales $(x'x'+a'a')^{\frac32}$, $(x''x''+a''a'')^{\frac32}$ commode calculantur per introductionem arcuum $z',z''$, quorum tangentes resp. sunt $\dfrac{a'}{x'}\mathpunct{\raisebox{.45ex}{,}}$ $\dfrac{a''}{x''}\mathpunct{\raisebox{.45ex}{,}}$ unde fit
\[
\begin{gathered}
\surd(x'x'+a'a'\mathpunct{\raisebox{-.5ex}{.}})=r'=\frac{a'}{\sin z'}=\frac{x'}{\cos z'}\\[.6em]
\surd(x''x''+a''a'')=r''=\frac{a''}{\sin z''}=\frac{x''}{\cos z''}\mathpunct{\cdot}
\end{gathered}
\]
Hi arcus auxiliares, quos inter $0$ et $180^0$ accipere oportet, ut $r',r''$ positivi evadant, manifesto cum arcubus $C'B'$, $C''B''$ identici erunt, unde patet, hacce ratione non modo $r'$ et $r''$, sed etiam situm punctorum $C',C''$ innotescere.

Haecce determinatio quantitatum $x',x''$ requirit, ut\newline $a',a'',b',b'',c',c'',d',d'',Q',Q''$ cognitae sint, quarum quantitatum quatuor primae quidem per problematis data habentur, quatuor sequentes autem a $P',P''$ pendent. Iam \SourceLeaf{234}quantitates $P',P'',Q',Q''$ exacte quidem nondum determinari possunt; attamen quum habeatur
\[
\tag*{III.}P'=\frac{t''-t'}{t'-t}\cdot\frac{(\eta01)}{(\eta12)}
\]
\[
\tag*{IV.}P''=\frac{t''-t'}{t'''-t''}\cdot\frac{(\eta23)}{(\eta12)}
\]
\[
\tag*{V.}\begin{aligned}
Q'={}&\tfrac12kk(t'-t)(t''-t')\cdot\frac{r'r'}{rr''}\cdot{}\\[.5em]
&\frac{1}{(\eta01)(\eta12)\cos\tfrac12(v'-v)\cos\tfrac12(v''-v)\cos\tfrac12(v''-v')}
\end{aligned}
\]
\[
\tag*{VI.}\begin{aligned}
Q''={}&\tfrac12kk(t''-t')(t'''-t'')\cdot\frac{r''r''}{r'r'''}\cdot{}\\[.5em]
&\frac{1}{(\eta12)(\eta23)\cos\tfrac12(v''-v')\cos\tfrac12(v'''-v')\cos\tfrac12(v'''-v'')}\mathpunct{\raisebox{.45ex}{,}}
\end{aligned}
\]
statim adsunt valores approximati
\[
\begin{gathered}
P'=\frac{t''-t'}{t'-t}\mathpunct{\raisebox{.45ex}{,}}\qquad P''=\frac{t''-t'}{t'''-t''}\\[.6em]
Q'=\tfrac12kk(t'-t)(t''-t'),\qquad Q''=\tfrac12kk(t''-t')(t'''-t''),
\end{gathered}
\]
quibus calculus primus superstruetur.

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{orig-native-234-article169}{}\pdfbookmark[2]{169.}{orig-article-169}\textbf{169.}\end{center}
Absoluto calculo art. praec. ante omnia arcum $C'C''$ determinare oportebit. Quod fiet commodissime, si antea perinde ut in art. 137 intersectio $D$ circulorum maximorum $A'C'B'$, $A''C''B''$ mutuaque inclinatio $\varepsilon$ eruta fuerit: invenietur dein ex $\varepsilon$, $C'D=z'+B'D$ atque $C''D=z''+B''D$, per formulas easdem quas in art. 144 tradidimus, non modo $C'C''=v''-v'$, sed etiam anguli $(u',u'')$, sub quibus circuli maximi $A'B'$, $A''B''$ circulum maximum $C'C''$ secant.

Postquam arcus $v''-v'$ inventus est, $v'-v$ et $r$ eruentur e combinatione aequationum
\[
r\sin(v'-v)=\frac{r''\sin(v''-v')}{P'}
\]
\[
r\sin(v'-v+v''-v')=\frac{1+P'}{P'}\cdot\frac{r'\sin(v''-v')}{1+\dfrac{Q'}{r'^3}}
\]
et perinde $r'''$ atque $v'''-v''$ e combinatione harum
\[
r'''\sin(v'''-v'')=\frac{r'\sin(v''-v')}{P''}
\]
\[
r'''\sin(v'''-v''+v''-v')=\frac{1+P''}{P''}\cdot\frac{r''\sin(v''-v')}{1+\dfrac{Q''}{r''^3}}\mathpunct{\cdot}
\]
\SourceLeaf{235}Omnes numeri hoc modo inventi exacti forent, si ab initio a valoribus veris ipsarum $P',P'',Q',Q''$ proficisci licuisset: tumque situm plani orbitae perinde ut in art. 149 vel ex $A'C',u'$ et $\gamma'$ vel ex $A''C'',u''$ et $\gamma''$ determinare conveniret, ipsasque orbitae dimensiones vel ex $r',r'',t',t''$ et $v''-v'$ vel, quod exactius est, ex $r,r''',t,t'''$ et $v'''-v$. Sed in calculo primo haec omnia praeteribimus, atque in id potissimum incumbemus, ut valores magis approximatos pro quantitatibus $P',P'',Q',Q''$ obtineamus. Hunc finem assequemur, si per methodum inde ab art. 88 expositam
\begin{center}
\begin{tabular}{@{}llll@{}}
ex & $r,\ r',\ v'-v,\ t'-t$ & eliciamus & $(\eta01)$\\
& $r',\ r'',\ v''-v',\ t''-t'$ & . . . . . . . . & $(\eta12)$\\
& $r'',\ r''',\ v'''-v'',\ t'''-t''$ & . . . . . . . . & $(\eta23)$.
\end{tabular}
\end{center}
Has quantitates, nec non valores ipsarum $r,r',r'',r''',\cos\tfrac12(v'-v)$ etc. in formulis III—VI substituemus, unde valores ipsarum $P',Q',P'',Q''$ resultabunt multo magis exacti quam ii, quibus hypothesis prima superstructa erat. Cum illis itaque hypothesis secunda formabitur, quae si prorsus eodem modo ut prima ad finem perducitur, valores ipsarum $P',Q',P'',Q''$ multo adhuc exactiores suppeditabit, atque sic ad hypothesin tertiam deducet. Hae operationes tam diu iterabuntur, donec valores ipsarum $P',Q',P'',Q''$ nulla amplius correctione opus habere videantur, quod recte iudicare exercitatio frequens mox docebit. Quoties motus heliocentricus parvus est, plerumque prima hypothesis illos valores iam satis exacte subministrat: si vero ille arcum maiorem complectitur, si insuper temporum intervalla ab aequalitate notabiliter recedunt, hypothesibus pluries repetitis opus erit; in tali vero casu hypotheses primae magnam calculi praecisionem haud postulant. In ultima denique hypothesi elementa ipsa ita ut modo indicavimus determinabuntur.

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{orig-native-235-article170}{}\pdfbookmark[2]{170.}{orig-article-170}\textbf{170.}\end{center}
In hypothesi prima quidem temporibus non correctis $t,t',t'',t'''$ uti oportebit, quum distantias a terra computare nondum liceat: simulac vero valores approximati quantitatum $x',x''$ innotuerunt, illas distantias quoque proxime determinare poterimus. Attamen quum formulae pro $\rho$ et $\rho'''$ hic paullo complicatiores evadant, computum correctionis temporum eousque differre conveniet, ubi distantiarum valores satis praecisi evaserunt, ne calculo repetito opus \SourceLeaf{236}sit. Quamobrem e re erit, hanc operationem iis valoribus quantitatum $x',x''$ superstruere, ad quas hypothesis penultima produxit, ita ut ultima demum hypothesis a valoribus correctis temporum atque quantitatum $P',P'',Q',Q''$ proficiscatur. Ecce formulas, ad hunc finem in usum vocandas:
\[
\tag*{VII.}
\rho'=x'-R'\cos\delta'
\]
\[
\tag*{VIII.}
\rho''=x''-R''\cos\delta''
\]
\[
\tag*{IX.}
\begin{aligned}
\rho\cos\beta={}&-R\cos B\cos(a-l)\\
&+\frac{1+P'}{P'\left(1+\dfrac{Q'}{r'^3}\right)}\bigl(\rho'\cos\beta'\cos(a'-a)+R'\cos B'\cos(l'-a)\bigr)\\
&-\frac{1}{P'}\bigl(\rho''\cos\beta''\cos(a''-a)+R''\cos B''\cos(l''-a)\bigr)
\end{aligned}
\]
\[
\tag*{X.}
\begin{aligned}
\rho\sin\beta={}&-R\sin B\\
&+\frac{1+P'}{P'\left(1+\dfrac{Q'}{r'^3}\right)}\bigl(\rho'\sin\beta'+R'\sin B'\bigr)\\
&-\frac{1}{P'}\bigl(\rho''\sin\beta''+R''\sin B''\bigr)
\end{aligned}
\]
\[
\tag*{XI.}
\begin{aligned}
\rho'''\cos\beta'''={}&-R'''\cos B'''\cos(a'''-l''')\\
&+\frac{1+P''}{P''\left(1+\dfrac{Q''}{r''^3}\right)}\bigl(\rho''\cos\beta''\cos(a'''-a'')\\
&\qquad{}+R''\cos B''\cos(a'''-l'')\bigr)\\
&-\frac{1}{P''}\bigl(\rho'\cos\beta'\cos(a'''-a')+R'\cos B'\cos(a'''-l')\bigr)
\end{aligned}
\]
\[
\tag*{XII.}
\begin{aligned}
\rho'''\sin\beta'''={}&-R'''\sin B'''\\
&+\frac{1+P''}{P''\left(1+\dfrac{Q''}{r''^3}\right)}\bigl(\rho''\sin\beta''+R''\sin B''\bigr)\\
&-\frac{1}{P''}\bigl(\rho'\sin\beta'+R'\sin B'\bigr).
\end{aligned}
\]
Formulae IX—XII nullo negotio ex aequationibus 1, 2, 3 art. 112 derivantur, si modo characteres illic adhibiti in eos quibus hic utimur rite convertuntur. Manifesto formulae multo simpliciores evadunt, si $B,B',B''$ evanescunt. E combinatione formularum IX et X non modo $\rho$ sed etiam $\beta$, et perinde ex XI et XII praeter $\rho'''$ etiam $\beta'''$ demanat: valores harum latitudinum cum observatis (calculum non ingredientibus), siquidem datae sunt, comparati ostendent, quonam praecisionis gradu latitudines extremae per elementa sex reliquis datis adaptata repraesentari possint.

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{orig-native-236-article171}{}\pdfbookmark[2]{171.}{orig-article-171}\textbf{171.}\end{center}
Exemplum ad illustrationem huius disquisitionis a \emph{Vesta} desumere conveniet, quae inter omnes planetas recentissime detectos inclinatione ad \SourceLeaf{237}eclipticam minima gaudet\footnote{Nihilominus haec inclinatio etiamnum satis considerabilis est, ut orbitae determinationem satis tuto atque exacte \emph{tribus} observationibus superstruere liceat: revera elementa prima, quae hoc modo ex observationibus 19 tantum diebus ab invicem distantibus deducta erant (vid. \textsc{von Zach} Monatl. Corresp. Vol. XV. p. 595), proxime iam accedunt ad ea, quae hic ex observationibus quatuor, 162 diebus ab invicem dissitis, derivabuntur.}. Eligimus observationes sequentes Bremae, Parisiis, Lilienthalii et Mediolani ab astronomis clarr. \textsc{Olbers}, \textsc{Bouvard}, \textsc{Bessel} et \textsc{Oriani} institutas:
\begin{center}
\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}
\begin{tabular}{|l|c|l|}
\hline
\shortstack{Tempus med. loci\\observationis} & Ascensio recta & Declinatio\\\hline
1807 Martii 30. $12^{\mathrm h}33^{\mathrm m}17^{\mathrm s}$ & $183^0\,52'\,40''{,}8$ & $11^0\,54'\,27''$ Bor.\\
\phantom{1807 }Maii 17. $8\quad16\quad5$ & $178\quad36\quad42{,}3$ & $11\quad39\quad46{,}8$ —\\
\phantom{1807 }Iulii 11. $10\quad30\quad19$ & $189\quad49\quad7{,}7$ & $3\quad9\quad10{,}1$ —\\
\phantom{1807 }Sept. 8. $7\quad22\quad16$ & $212\quad50\quad3{,}4$ & $8\quad38\quad17{,}0$ Austr.\\\hline
\end{tabular}\endgroup
\end{center}
Pro iisdem temporibus e tabulis motuum Solis invenimus
\begin{center}
\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}
\begin{tabular}{|l|c|c|c|c|c|}
\hline
& \shortstack{Longit. Solis ab\\aequin. app.} & Nutatio & \shortstack{Distantia a\\terra} & \shortstack{Latitudo\\Solis} & \shortstack{Obliquitas eclipt.\\apparens}\\\hline
Martii 30 & $9^0\,21'\,59''{,}5$ & $+16''{,}8$ & $0{,}999\,6448$ & $+0''{,}23$ & $23^0\,27'\,50''{,}82$\\
Maii 17 & $55\quad56\quad20{,}0$ & $+16{,}2$ & $1{,}0119789$ & $-0{,}63$ & $49{,}83$\\
Iulii 11 & $108\quad34\quad53{,}3$ & $+17{,}3$ & $1{,}0165795$ & $-0{,}46$ & $49{,}19$\\
Sept. 8 & $165\quad8\quad57{,}1$ & $+16{,}7$ & $1{,}0067421$ & $+0{,}29$ & $49{,}26$\\\hline
\end{tabular}\endgroup
\end{center}

Iam loca observata planetae, adhibita eclipticae obliquitate apparente, in longitudines et latitudines conversa, a nutatione et aberratione fixarum purgata, tandemque demta praecessione ad initium anni 1807 reducta sunt, dein e locis Solis ad normam praeceptorum art. 72 derivata sunt loca terrae ficta (ut parallaxis ratio habeatur), longitudinesque demta nutatione et praecessione ad eandem epocham translatae; tandem tempora ab initio anni numerata et ad meridianum Parisinum reducta. Hoc modo orti sunt numeri sequentes:
\begin{center}
\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2.5pt}

\]
His calculis praeliminaribus absolutis, \emph{hypothesin primam} aggredimur. E
temporum intervallis elicimus
\[
%
\]
atque hinc valores primos approximatos
\[
%
\]
Hisce valoribus, paucis tentaminibus factis, solutio sequens aequationum I. II
elicitur:
\[
%
\]
Ex $z'$, $z''$ atque $\varepsilon$ eruimus $C'C'' = v''-v' = 17^{0}7'5''$: hinc
$v'-v$, $r$, $v'''-v''$, $r'''$ per aequationes sequentes determinandae erunt:
\[
%
\]
Denique invenitur
\[
\begin{gathered}
\log(\eta 01) = 0{,}00426, \\ \log(\eta 12) = 0{,}00599, \\ \log(\eta 23) = 0{,}00711,
\end{gathered}
\]
atque hinc valores correcti ipsarum $P'$, $P''$, $Q'$, $Q''$:
\[
%
\]
quibus \emph{hypothesis secunda} superstruenda erit. Huius praecipua momenta
ita se habent:
\[
%
\]
\[
\begin{gathered}
\log(\eta 01) = 0{,}004\,359, \\ \log(\eta 12) = 0{,}006\,102, \\ \log(\eta 23) = 0{,}007\,280.
\end{gathered}
\]
Hinc prodeunt valores denuo correcti ipsarum $P'$, $P''$, $Q'$, $Q''$:
\[
%
\]
quibus si ad \emph{tertiam hypothesin} progredimur, numeri sequentes
resultant:
\[
%
\]
\[
\begin{gathered}
\log(\eta 01) = 0{,}004\,363, \\ \log(\eta 12) = 0{,}006\,106, \\ \log(\eta 23) = 0{,}007\,290.
\end{gathered}
\]
\SourceLeaf{240}
Quodsi iam ad normam praeceptorum art.\ praec.\ distantiae a terra
supputantur, prodit:
\[
%
\]
unde prodeunt valores quantitatum $P'$, $P''$, $Q'$, $Q''$ denuo correcti
\[
%
\]
Tandem si hisce valoribus novis \emph{hypothesis quarta} formatur, numeri
sequentes prodeunt:
\[
%
\]
Hi numeri ab iis, quos hypothesis tertia suppeditaverat, tam parum
differunt, ut iam tuto ad ipsorum elementorum determinationem progredi
liceat. Primo situm plani orbitae eruimus. Per praecepta art.\ 149
invenitur, ex $\gamma'$, $u'$ atque $A'C' = \delta'-z'$, inclinatio orbitae
$= 7^{0}8'14''{,}8$, longitudo nodi ascendentis $103^{0}16'37''{,}2$, argumentum
latitudinis in observatione secunda $94^{0}36'4''{,}9$, \SourceLeaf{241}adeoque longitudo in orbita $197^{0}52'42''{,}1$; perinde ex $\gamma''$, $u''$
atque $A''C'' = \delta''-z''$ elicitur inclinatio orbitae $= 7^{0}8'14''{,}8$,
longitudo nodi ascendentis $103^{0}16'37''{,}5$, argumentum latitudinis in
observatione tertia $111^{0}44'9''{,}7$, adeoque longitudo in orbita
$215^{0}0'47''{,}2$. Hinc erit longitudo in orbita pro observatione prima
$183^{0}30'50''{,}2$, pro quarta $233^{0}51'56''{,}7$. Quodsi iam ex $t'''-t$,
$r$, $r'''$ atque $v'''-v = 50^{0}21'6''{,}5$ orbitae dimensiones
determinantur, prodit:
\begin{center}
\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}lr@{}}
Anomalia vera pro loco primo . . . . . . . . . . . . . . . . . & $293^{0}33'43''{,}7$ \\
Anomalia vera pro loco quarto . . . . . . . . . . . . . . . . . & $343\ \ 54\ \ 50{,}2$ \\
Hinc longitudo perihelii . . . . . . . . . . . . . . . . . . . . . . . & $249\ \ 57\ \ \ 6{,}5$ \\
Anomalia media pro loco primo . . . . . . . . . . . . . . . . & $302\ \ 33\ \ 32{,}6$ \\
Anomalia media pro loco quarto . . . . . . . . . . . . . . . & $346\ \ 32\ \ 25{,}2$ \\
Motus medius diurnus sidereus . . . . . . . . . . . . . . . . . & $978''{,}7216$ \\
Anomalia media pro initio anni 1807 . . . . . . . . . . . & $278^{0}13'39''{,}1$ \\
Longitudo media pro eadem epocha . . . . . . . . . . . . & $168\ \ 10\ \ 45{,}6$ \\
Angulus $\varphi$ . . . . . . . . . . . . . . . . . . . . . . . . . . . . . . . . . . & $5\ \ \ 2\ \ 58{,}1$ \\
Logarithmus semiaxis maioris . . . . . . . . . . . . . . . . . . & $0{,}372\,898.$
\end{tabular}\endgroup
\end{center}

Si secundum haecce elementa pro temporibus $t$, $t'$, $t''$, $t'''$ correctis
loca planetae geocentrica computantur, quatuor longitudines cum $a$, $a'$,
$a''$, $a'''$, duaeque latitudines intermediae cum $\beta'$, $\beta''$ ad
unam minuti secundi partem decimam conspirant; latitudines extremae vero
prodeunt $12^{0}26'43''{,}7$ atque $4^{0}20'40''{,}1$, illa $22''{,}4$ errans
defectu, haec $18''{,}5$ excessu. Attamen si manentibus elementis reliquis
tantummodo inclinatio orbitae $6''$ augeatur, longitudoque nodi $4' 40''$
diminuatur, errores inter omnes latitudines distributi ad pauca minuta
secunda deprimentur, longitudinesque levissimis tantum erroribus
afficientur, qui et ipsi propemodum ad nihilum reducentur, si insuper
epocha longitudinis $2''$ diminuatur.
\par\medskip\begin{center}\rule{.24\linewidth}{.35pt}\end{center}

\clearpage
\SourceLeaf{242}\pdfbookmark[1]{Sectio tertia.}{orig-liber-secundus-sectio-tertia}
\begin{center}
{\large SECTIO TERTIA.}\par\medskip
\emph{Determinatio orbitae observationibus quotcunque quam proxime satisfacientis.}\par\bigskip
\hypertarget{orig-native-242-article172}{}\pdfbookmark[2]{172.}{orig-article-172}\textbf{172.}
\end{center}
Si observationes astronomicae ceterique numeri, quibus orbitarum computus
innititur, absoluta praecisione gauderent, elementa quoque, sive tribus
observationibus sive quatuor superstructa fuerint, absolute exacta statim
prodirent (quatenus quidem motus secundum leges \textsc{Kepler}i exacte fieri
supponitur), adeoque accitis aliis aliisque observationibus confirmari tantum
possent, haud corrigi. Verum enim vero quum omnes mensurationes atque
observationes nostrae nihil sint nisi approximationes ad veritatem, idemque de
omnibus calculis illis innitentibus valere debeat, scopum summum omnium
computorum circa phaenomena concreta institutorum in eo ponere oportebit, ut
ad veritatem quam proxime fieri potest accedamus. Hoc autem aliter fieri
nequit, nisi per idoneam combinationem observationum \emph{plurium}, quam quot
ad determinationem quantitatum incognitarum absolute requiruntur. Hoc negotium
tunc demum suscipere licebit, quando orbitae cognitio approximata iam
innotuit, quae dein ita rectificanda est, ut omnibus observationibus
\emph{quam exactissime} satisfaciat. Etiamsi haec expressio aliquid vagi
implicare videatur, tamen infra principia tradentur, secundum quae problema
solutioni legitimae ac methodicae subiicietur.

Praecisionem summam ambire tunc tantummodo operae pretium esse potest, quando
orbitae determinandae postrema quasi manus apponenda est. Contra quamdiu spes
affulget, mox novas observationes novis correctionibus \SourceLeaf{243}occasionem daturas esse, prout res fert plus minusve ab extrema praecisione
remittere conveniet, si tali modo operationum prolixitatem notabiliter
sublevare licet. Nos utrique casui consulere studebimus.

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{orig-native-243-article173}{}\pdfbookmark[2]{173.}{orig-article-173}\textbf{173.}\end{center}
Maximi imprimis momenti est, ut singulae corporis coelestis positiones
geocentricae, quibus orbitam superstruere propositum est, non ex observationibus
solitariis petitae sint, sed si fieri potest e pluribus ita combinatis, ut
errores forte commissi quantum licet sese mutuo destruxerint. Observationes
scilicet tales, quae paucorum dierum intervallo ab invicem distant --- vel adeo
prout res fert intervallo 15 aut 20 dierum --- in calculo non adhibendae erunt
tamquam totidem positiones diversae, sed potius positio unica inde derivabitur,
quae inter cunctas quasi media est, adeoque praecisionem longe maiorem
admittit, quam observationes singulae seorsim consideratae. Quod negotium
sequentibus principiis innititur.

Corporis coelestis loca geocentrica ex elementis approximatis calculata a
locis veris parum discrepare, differentiaeque inter haec et illa mutationes
lentissimas tantum subire debent, ita ut intra paucorum dierum decursum
propemodum pro constantibus haberi queant, vel saltem variationes tamquam
temporibus proportionales spectandae sint. Si itaque observationes ab omni
errore immunes essent, differentiae inter locos observatos temporibus $t$, $t'$, $t''$, $t'''$
etc. respondentes eosque qui ex elementis computati sunt, i.\,e. differentiae
tum longitudinum tum latitudinum, sive tum ascensionum rectarum tum
declinationum, observatarum a computatis, forent quantitates vel sensibiliter
aequales, vel saltem uniformiter lentissimeque increscentes aut decrescentes.
Respondeant e.\,g. illis temporibus ascensiones rectae observatae $a$, $a'$, $a''$, $a'''$
etc., computatae autem sint $a+\delta$, $a'+\delta'$, $a''+\delta''$, $a'''+\delta'''$
etc.; tunc differentiae $\delta$, $\delta'$, $\delta''$, $\delta'''$ etc. a veris
elementorum deviationibus eatenus tantum discrepabunt, quatenus observationes
ipsae sunt erroneae: si itaque illas deviationes pro omnibus istis
observationibus tamquam constantes spectare licet, exhibebunt quantitates
$\delta$, $\delta'$, $\delta''$, $\delta'''$ etc. totidem determinationes diversas
eiusdem magnitudinis, pro cuius valore correcto itaque assumere conveniet
medium arithmeticum inter illas determinationes, quatenus quidem nulla adest
ratio, cur unam \SourceLeaf{244}alteramve praeferamus. Sin vero observationibus
singulis idem praecisionis gradus haud attribuendus videtur, supponamus
praecisionis gradum in singulis resp. proportionalem aestimandum esse numeris
$e$, $e'$, $e''$, $e'''$ etc., i.\,e. errores his numeris reciproce proportionales
in observationibus aeque facile committi potuisse; tum secundum principia
infra tradenda valor medius maxime probabilis haud amplius erit medium
arithmeticum simplex, sed
\[
=\frac{ee\delta+e'e'\delta'+e''e''\delta''+e'''e'''\delta'''+\text{etc.}}
{ee+e'e'+e''e''+e'''e'''+\text{etc.}}\mathpunct{\cdot}
\]
Statuendo iam hunc valorem medium $=\Delta$, pro ascensionibus rectis veris
assumere licebit resp. $a+\delta-\Delta$, $a'+\delta'-\Delta$, $a''+\delta''-\Delta$,
$a'''+\delta'''-\Delta$ etc., tumque arbitrarium erit, quanam in calculo utamur.
Quodsi vero vel observationes temporis intervallo nimis magno ab invicem
distant, aut si orbitae elementa satis approximata nondum innotuerant, ita ut
non licuerit, horum deviationes tamquam constantes pro observationibus cunctis
spectare, facile perspicietur, aliam hinc differentiam non oriri, nisi quod
deviatio media sic inventa non tam omnibus observationibus communis
supponenda erit, quam potius ad tempus medium quoddam referenda, quod perinde
e singulis temporum momentis derivare oportet, ut $\Delta$ ex singulis
deviationibus, adeoque generaliter ad tempus
$\frac{eet+e'e't'+e''e''t''+e'''e'''t'''+\text{etc.}}{ee+e'e'+e''e''+e'''e'''+\text{etc.}}\mathpunct{\cdot}$
Si itaque summam praecisionem appetere placet, pro eodem tempore locum
geocentricum ex elementis computare, ac dein ab errore medio $\Delta$ liberare
oportebit, ut positio quam accuratissima emergat: plerumque tamen abunde
sufficiet, si error medius ad observationem tempori medio proximam referatur.
Quae hic de ascensionibus rectis diximus, perinde de declinationibus, aut si
mavis de longitudinibus et latitudinibus valent: attamen semper praestabit,
immediate ascensiones rectas et declinationes ex elementis computatas cum
observatis comparare; sic enim non modo calculum magis expeditum lucramur,
praesertim si methodis in artt.\ 53---60 expositis utimur, sed eo insuper
titulo illa ratio se commendat, quod observationes incompletas quoque in usum
vocare licet, praetereaque, si omnia ad longitudines et latitudines
referrentur, metuendum esset, ne observatio quoad ascensionem recte, quoad
declinationem male instituta (vel vice versa) ab utraque parte depravetur,
atque sic prorsus inutilis evadat. --- Ceterum gradus praecisionis medio ita
invento attribuendus secundum principia mox explicanda erit
$=\surd(ee+e'e'+e''e''+e'''e'''+\text{etc.})$, ita ut quatuor vel novem
observationes aeque \SourceLeaf{245}exactae requirantur, si medium praecisione
dupla vel tripla gaudere debet, et sic porro.

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{orig-native-245-article174}{}\pdfbookmark[2]{174.}{orig-article-174}\textbf{174.}\end{center}
Si corporis coelestis orbita secundum methodos in Sectionibus praec. traditas
e tribus quatuorve positionibus geocentricis talibus determinata est, quae
ipsae singulae ad normam art.\ praec. e compluribus observationibus petitae
fuerant. orbita ista inter omnes hasce observationes medium quasi tenebit,
neque in differentiis inter locos observatos et calculatos ullum ordinis
vestigium remanebit, quod per elementorum correctionem tollere vel sensibiliter
extenuare liceret. Iam quoties tota observationum copia intervallum temporis
non nimis magnum complectitur, hoc modo consensum exoptatissimum elementorum
cum omnibus observationibus assequi licebit, si modo tres quatuorve positiones
quasi normales scite eligantur. In determinandis orbitis cometarum
planetarumve novorum, quorum observationes annum unum nondum egrediuntur,
ista ratione plerumque tantum proficiemus, quantum ipsa rei natura permittit.
Quoties itaque orbita determinanda angulo considerabili versus eclipticam
inclinata est, in genere tribus observationibus superstruetur, quas quam
remotissimas ab invicem eligemus: si vero hoc pacto in aliquem casuum supra
exclusorum (artt.\ 160---162) fortuito incideremus, aut quoties orbitae
inclinatio nimis parva videtur, determinationem ex positionibus quatuor
praeferemus, quas itidem quam remotissimas ab invicem accipiemus.

Quando autem iam adest observationum series longior plures annos complectens,
plures inde positiones normales derivari poterunt: quamobrem praecisioni
maximae male consuleremus, si ad orbitae determinationem tres tantum
quatuorve positiones excerperemus, omnesque reliquas omnino negligeremus.
Quin potius in tali casu, si summam praecisionem assequi propositum est,
operam dabimus, ut positiones exquisitas quam plurimas congeramus, atque in
usum vocemus. Tunc itaque aderunt data plura, quam ad incognitarum
determinationem requiruntur: sed omnia ista data erroribus utut exiguis
obnoxia erunt, ita ut generaliter impossibile sit, omnibus ex asse satisfacere.
Iam quum nulla adsit ratio, cur ex hisce datis sex haec vel illa tamquam
absolute exacta consideremus, sed potius, secundum probabilitatis principia,
in \SourceLeaf{246}cunctis promiscue errores maiores vel minores aeque possibiles
supponere oporteat; porro quum generaliter loquendo errores leviores saepius
committantur quam graviores: manifestum est, orbitam talem, quae dum sex
datis ad amussim satisfacit a reliquis plus minusve deviat, principiis calculi
probabilitatis minus consentaneam censendam esse, quam aliam, quae, dum ab
illis quoque sex datis aliquantulum discrepat, consensum tanto meliorem cum
reliquis praestat. Investigatio orbitae sensu stricto \emph{maximam} probabilitatem
prae se ferentis a cognitione legis pendebit, secundum quam errorum
crescentium probabilitas decrescit: illa vero a tot considerationibus vagis vel
dubiis --- physiologicis quoque --- pendet, quae calculo subiici nequeunt, ut
huiusmodi legem vix ac ne vix quidem in ullo astronomiae practicae casu rite
assignare liceat. Nihilominus indagatio nexus inter hanc legem orbitamque
maxime probabilem, quam summa iam generalitate suscipiemus, neutiquam pro
speculatione sterili habenda erit.

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{orig-native-246-article175}{}\pdfbookmark[2]{175.}{orig-article-175}\textbf{175.}\end{center}
Ad hunc finem a problemate nostro speciali ad disquisitionem generalissimam
in omni. calculi ad philosophiam naturalem applicatione foecundissimam
ascendemus. Sint $V$, $V'$, $V''$ etc. functiones incognitarum $p$, $q$, $r$,
$s$ etc., $\mu$ multitudo illarum functionum, $\nu$ multitudo incognitarum,
supponamusque, per observationes immediatas valores functionum ita inventos
esse $V=M$, $V'=M'$, $V''=M''$ etc. Generaliter itaque loquendo evolutio
valorum incognitarum constituet problema indeterminatum, determinatum, vel
plus quam determinatum, prout fuerit $\mu<\nu$, $\mu=\nu$, vel
$\mu>\nu$\footnote{Si in casu tertio functiones $V$, $V'$, $V''$ etc. ita
comparatae essent, ut $\mu+1-\nu$ ex ipsis vel plures tamquam functiones
reliquarum spectare liceret, problema respectu harum functionum etiamnum
plus quam determinatum foret, respectu quantitatum $p$, $q$, $r$, $s$ etc.
autem indeterminatum: harum scilicet valores ne tunc quidem determinare
liceret, quando valores functionum $V$, $V'$, $V''$ etc. absolute exacti
dati essent: sed hunc casum a disquisitione nostra excludemus.}.
Hic de ultimo tantum casu sermo erit, in quo manifesto exacta cunctarum
observationum repraesentatio tunc tantum possibilis foret, ubi illae omnes
ab erroribus absolute immunes essent. Quod quum in rerum natura locum non
habeat, omne systema valorum incognitarum $p$, $q$, $r$, $s$ etc. pro possibili
habendum erit, ex quo valores \SourceLeaf{247}functionum $M-V$, $M'-V'$,
$M''-V''$ etc. oriuntur, limitibus errorum, qui in istis observationibus
committi potuerunt, non maiores: quod tamen neutiquam ita intelligendum est,
ac si singula haec systemata possibilia aequali probabilitatis gradu gauderent.

Supponemus primo, eum rerum statum fuisse in omnibus observationibus, ut
nulla ratio adsit, cur aliam alia minus exactam esse suspicemur, sive ut
errores aeque magnos in singulis pro aeque probabilibus habere oporteat.
Probabilitas itaque cuilibet errori $\Delta$ tribuenda exprimetur per functionem
ipsius $\Delta$, quam per $\varphi\Delta$ denotabimus. Iam etiamsi hanc
functionem praecise assignare non liceat, saltem affirmare possumus, eius
valorem fieri debere maximum pro $\Delta=0$, plerumque aequalem esse pro
valoribus aequalibus oppositis ipsius $\Delta$, denique evanescere, si pro
$\Delta$ accipiatur error maximus vel maior valor. Proprie itaque
$\varphi\Delta$ ad functionum discontinuarum genus referre oportet, et si
quam functionem analyticam istius loco substituere ad usus practicos nobis
permittimus, haec ita comparata esse debebit, ut utrimque a $\Delta=0$
asymptotice quasi ad $0$ convergat, ita ut ultra istum limitem tamquam vere
evanescens considerari possit. Porro probabilitas, errorem iacere inter
limites $\Delta$ et $\Delta+\mathrm{d}\Delta$ differentia infinite parva
$\mathrm{d}\Delta$ ab invicem distantes, exprimenda erit per
$\varphi\Delta\, .\,\mathrm{d}\Delta$; proin generaliter probabilitas,
errorem iacere inter $D$ et $D'$, exhibebitur per integrale
$\int\varphi\Delta\, .\,\mathrm{d}\Delta$, a $\Delta=D$ usque ad $\Delta=D'$
extensum. Hoc integrale a valore maximo negativo ipsius $\Delta$ usque ad
valorem maximum positivum, sive generalius a $\Delta=-\infty$ usque ad
$\Delta=+\infty$ sumtum, necessario fieri debet $=1$.

Supponendo igitur, systema aliquod determinatum valorum quantitatum $p$,
$q$, $r$, $s$ etc. locum habere, probabilitas, pro $V$ ex observatione
proditurum esse valorem $M$, exprimetur per $\varphi(M-V)$, substitutis
in $V$ pro $p$, $q$, $r$, $s$ etc. valoribus suis; perinde
$\varphi(M'-V')$, $\varphi(M''-V'')$ etc. expriment probabilitates, ex
observationibus resultaturos esse functionum $V'$, $V''$ etc. valores $M'$,
$M''$ etc. Quamobrem quandoquidem omnes observationes tamquam eventus ab
invicem independentes spectare licet, productum
\[
\varphi(M-V)\, .\,\varphi(M'-V')\, .\,\varphi(M''-V'')\, .\,\text{etc.}=\Omega
\]
exprimet exspectationem seu probabilitatem, omnes istos valores simul ex
observationibus prodituros esse.

\Needspace{6\baselineskip}
\begin{center}\SourceLeaf{248}\pdfbookmark[2]{176.}{orig-article-176}\textbf{176.}\end{center}
Iam perinde, ut positis valoribus incognitarum determinatis quibuscunque,
cuivis systemati valorum functionum $V$, $V'$, $V''$ etc. ante observationem
factam probabilitas determinata competit, ita vice versa, postquam ex
observationibus valores determinati functionum prodierunt, ad singula
systemata valorum incognitarum, e quibus illi demanare potuerunt, probabilitas
determinata redundabit: manifesto enim systemata ea pro magis probabilibus
habenda erunt, in quibus eventus eius qui prodiit exspectatio maior affuerat.
Huiusce probabilitatis aestimatio sequenti theoremati innititur:

\emph{Si posita hypothesi aliqua $H$ probabilitas alicuius eventus determinati
$E$ est $=h$, posita autem hypothesi alia $H'$ illam excludente et per se aeque
probabili eiusdem eventus probabilitas est $=h'$: tum dico, quando eventus $E$
revera apparuerit, probabilitatem, quod $H$ fuerit vera hypothesis, fore ad
probabilitatem, quod $H'$ fuerit hypothesis vera, ut $h$ ad $h'$}\HistoricalNoteEight{Handschriftliche Bemerkung:] Hätten die Hypothesen $H$, $H'$ an sich (d. i. vor dem Eintreten von $E$ oder vor erlangter Kenntniss von diesem Eintreten), ungleiche Wahrscheinlichkeiten $\mu$, $\mu'$ gehabt, so wird man ihnen, nach der Erscheinung von $E$, Wahrscheinlichkeiten beilegen müssen, die den Producten $\mu h$, $\mu' h'$ proportional sind.}.

Ad quod demonstrandum supponamus, per distinctionem omnium circumstantiarum,
a quibus pendet, num $H$ aut $H'$ aut alia hypothesis locum habeat, utrum eventus
$E$ an alius emergere debeat, formari systema quoddam casuum diversorum, qui
singuli per se (i. e. quamdiu incertum est, utrum eventus $E$ an alius
proditurus sit) tamquam aeque probabiles considerandi sint, hosque casus ita
distribui,
\begin{center}
\small
\begin{tabular}{c|c|c}
\shortstack{ut inter ipsos\\reperiantur} & \shortstack{ubi locum habere\\debet hypothesis} & \shortstack{cum modificationibus talibus,\\ut prodire debeat eventus} \\
\hline
$m$ & $H$ & $E$ \\
$n$ & $H$ & ab $E$ diversus \\
$m'$ & $H'$ & $E$ \\
$n'$ & $H'$ & ab $E$ diversus \\
$m''$ & ab $H$ et $H'$ diversa & $E$ \\
$n''$ & ab $H$ et $H'$ diversa & ab $E$ diversus
\end{tabular}
\end{center}
Tunc erit $h=\dfrac{m}{m+n}\mathpunct{\raisebox{.45ex}{,}}$
$h'=\dfrac{m'}{m'+n'}\mathpunct{\raisebox{.45ex}{;}}$ porro ante eventum
cognitum probabilitas \SourceLeaf{249}hypothesis $H$ erat
$=\dfrac{m+n}{m+n+m'+n'+m''+n''}\mathpunct{\raisebox{.45ex}{,}}$ post eventum
cognitum autem, ubi casus $n$, $n'$, $n''$ e possibilium numero abeunt, eiusdem
hypothesis probabilitas erit $=\dfrac{m}{m+m'+m''}\mathpunct{\raisebox{.45ex}{;}}$
perinde hypothesis $H'$ probabilitas ante et post eventum resp. exprimetur per
$\dfrac{m'+n'}{m+n+m'+n'+m''+n''}$ et $\dfrac{m'}{m+m'+m''}\mathpunct{:}$
quoniam itaque hypothesibus $H$ et $H'$ ante eventum cognitum eadem probabilitas
supponitur, erit $m+n=m'+n'$, unde theorematis veritas sponte colligitur.

Iam quatenus supponimus, praeter observationes $V=M$, $V'=M'$, $V''=M''$ etc.
nulla alia data ad incognitarum determinationem adesse, adeoque omnia systemata
valorum harum incognitarum ante illas observationes aeque probabilia fuisse,
manifesto probabilitas cuiusvis systematis determinati post illas observationes
ipsi $\Omega$ proportionalis erit. Hoc ita intelligendum est, probabilitatem,
quod valores incognitarum resp. iaceant inter limites infinite vicinos $p$ et
$p+\mathrm{d}p$, $q$ et $q+\mathrm{d}q$, $r$ et $r+\mathrm{d}r$, $s$ et
$s+\mathrm{d}s$ etc., exprimi per $\lambda\Omega\,\mathrm{d}p\,\mathrm{d}q\,\mathrm{d}r\,\mathrm{d}s$
etc., ubi $\lambda$ erit quantitas constans a $p$, $q$, $r$, $s$ etc. independens.
Et quidem manifesto erit $\dfrac{1}{\lambda}$ valor integralis ordinis
$\nu^{ti}$: $\int^{\nu}\Omega\,\mathrm{d}p\,\mathrm{d}q\,\mathrm{d}r\,\mathrm{d}s\, .\, .\, .\, .$,
singulis variabilibus $p$, $q$, $r$, $s$ etc. a valore $-\infty$ usque ad valorem
$+\infty$ extensis.

\Needspace{6\baselineskip}
\begin{center}\hypertarget{orig-native-249-article177}{}\pdfbookmark[2]{177.}{orig-article-177}\textbf{177.}\end{center}
Hinc iam sponte sequitur, systema maxime probabile valorum quantitatum
$p$, $q$, $r$, $s$ etc. id fore, in quo $\Omega$ valorem maximum obtineat,
adeoque ex $\nu$ aequationibus $\frac{\mathrm{d}\Omega}{\mathrm{d}p}=0$,
$\frac{\mathrm{d}\Omega}{\mathrm{d}q}=0$,
$\frac{\mathrm{d}\Omega}{\mathrm{d}r}=0$,
$\frac{\mathrm{d}\Omega}{\mathrm{d}s}=0$ etc. eruendum esse. Hae aequationes,
statuendo $M-V=v$, $M'-V'=v'$, $M''-V''=v''$ etc., atque
$\frac{\mathrm{d}\varphi\Delta}{\varphi\Delta\,.\,\mathrm{d}\Delta}=\varphi'\Delta$,
formam sequentem nanciscuntur:
\[
\begin{gathered}
\frac{\mathrm{d}v}{\mathrm{d}p}\varphi'v+
\frac{\mathrm{d}v'}{\mathrm{d}p}\varphi'v'+
\frac{\mathrm{d}v''}{\mathrm{d}p}\varphi'v''+\text{etc.}=0\\
\frac{\mathrm{d}v}{\mathrm{d}q}\varphi'v+
\frac{\mathrm{d}v'}{\mathrm{d}q}\varphi'v'+
\frac{\mathrm{d}v''}{\mathrm{d}q}\varphi'v''+\text{etc.}=0\\
\frac{\mathrm{d}v}{\mathrm{d}r}\varphi'v+
\frac{\mathrm{d}v'}{\mathrm{d}r}\varphi'v'+
\frac{\mathrm{d}v''}{\mathrm{d}r}\varphi'v''+\text{etc.}=0\\
\frac{\mathrm{d}v}{\mathrm{d}s}\varphi'v+
\frac{\mathrm{d}v'}{\mathrm{d}s}\varphi'v'+
\frac{\mathrm{d}v''}{\mathrm{d}s}\varphi'v''+\text{etc.}=0\\
\text{etc.}
\end{gathered}
\]

Hinc itaque per eliminationem problematis solutio plene determinata derivari
poterit, quamprimum functionis $\varphi'$ indoles innotuit. Quae quoniam a
priori definiri nequit, rem ab altera parte aggredientes inquiremus, cuinam
\SourceLeaf{250}functioni, tacite quasi pro basi acceptae, proprie innixum sit
principium trivium, cuius praestantia generaliter agnoscitur. Axiomatis
scilicet loco haberi solet hypothesis, si quae quantitas per plures
observationes immediatas, sub aequalibus circumstantiis aequalique cura
institutas, determinata fuerit, medium arithmeticum inter omnes valores
observatos exhibere valorem maxime probabilem, si non absoluto rigore, tamen
proxime saltem, ita ut semper tutissimum sit illi inhaerere. Statuendo itaque
$V=V'=V''=\text{etc.}=p$, generaliter esse debebit
$\varphi'(M-p)+\varphi'(M'-p)+\varphi'(M''-p)+\text{etc.}=0$, si pro $p$
substituitur valor $\frac{1}{\mu}(M+M'+M''+\text{etc.})$, quemcunque integrum
positivum exprimat $\mu$. Supponendo itaque $M'=M''=\text{etc.}=M-\mu N$,
erit generaliter, i. e. pro quovis valore integro positivo ipsius $\mu$,
$\varphi'(\mu-1)N=(1-\mu)\varphi'(-N)$, unde facile colligitur, generaliter
esse debere $\frac{\varphi'\Delta}{\Delta}$ quantitatem constantem, quam per
$k$ designabimus. Hinc fit $\log\varphi\Delta=\tfrac12 k\Delta\Delta+\text{Const.}$,
sive designando basin logarithmorum hyperbolicorum per $e$, supponendoque
$\text{Const.}=\log\varkappa$,
\[
\varphi\Delta=\varkappa e^{\frac12 k\Delta\Delta}.
\]
Porro facile perspicitur, $k$ necessario negativam esse debere, quo $\Omega$
revera fieri possit maximum, quamobrem statuemus $\tfrac12 k=-hh$; et quum
per theorema elegans primo ab ill. \textsc{Laplace} inventum, integrale
$\int e^{-hh\Delta\Delta}\mathrm{d}\Delta$, a $\Delta=-\infty$ usque ad
$\Delta=+\infty$, fiat $=\frac{\BareRoot{\pi}}{h}\mathpunct{\raisebox{.45ex}{,}}$
(denotando per $\pi$ semicircumferentiam circuli cuius radius $1$), functio
nostra fiet
\[
\varphi\Delta=\frac{h}{\BareRoot{\pi}}e^{-hh\Delta\Delta}.
\]

\Needspace{6\baselineskip}
\begin{center}\hypertarget{orig-native-250-article178}{}\pdfbookmark[2]{178.}{orig-article-178}\textbf{178.}\end{center}
Functio modo eruta omni quidem rigore errorum probabilitates exprimere
certo non potest: quum enim errores possibiles semper limitibus certis
coërceantur, errorum maiorum probabilitas semper evadere deberet $=0$, dum
formula nostra semper valorem finitum exhibet. Attamen hic defectus, quo omnis
functio analytica natura sua laborare debet, ad omnes usus practicos nullius
momenti est, quum valor functionis nostrae tam rapide decrescat, quamprimum
$h\Delta$ valorem considerabilem acquisivit, ut tuto ipsi $0$ aequivalens censeri
possit. Praeterea ipsos errorum limites absoluto rigore assignare, rei natura
nunquam permittet.

\SourceLeaf{251}Ceterum constans $h$ tamquam mensura praecisionis observationum considerari
poterit. Si enim probabilitas erroris $\Delta$ in aliquo observationum systemate
per $\frac{h}{\BareRoot{\pi}}e^{-hh\Delta\Delta}$, in alio vero systemate
observationum magis minusve exactarum per
$\frac{h'}{\BareRoot{\pi}}e^{-h'h'\Delta\Delta}$ exprimi concipitur,
exspectatio, in observatione aliqua e systemate priori errorem inter limites
$-\delta$ et $+\delta$ contineri, exprimetur per integrale
$\int\frac{h}{\BareRoot{\pi}}e^{-hh\Delta\Delta}\,\mathrm{d}\Delta$,
a $\Delta=-\delta$ usque ad $\Delta=+\delta$ sumtum, et perinde exspectatio,
errorem alicuius observationis e systemate posteriori limites $-\delta'$ et
$+\delta'$ non egredi, exprimetur per integrale
$\int\frac{h'}{\BareRoot{\pi}}e^{-h'h'\Delta\Delta}\,\mathrm{d}\Delta$,
a $\Delta=-\delta'$ usque ad $\Delta=+\delta'$ extensum: ambo autem integralia
manifesto aequalia fiunt, quoties habetur $h\delta=h'\delta'$. Quodsi igitur
e. g. $h'=2h$, aeque facile in systemate priori error duplex committi poterit
ac simplex in posteriori, in quo casu observationibus posterioribus secundum
vulgarem loquendi morem praecisio duplex tribuitur.

\Needspace{6\baselineskip}
\begin{center}\hypertarget{orig-native-251-article179}{}\pdfbookmark[2]{179.}{orig-article-179}\textbf{179.}\end{center}
Iam ea quae ex hac lege sequuntur evolvemus. Sponte patet, ut productum
$\Omega=h^\mu\pi^{-\frac{1}{2}\mu}e^{-hh(vv+v'v'+v''v''+\mathord{.}\,\mathord{.})}$
fiat maximum, aggregatum $vv+v'v'+v''v''+\mathord{.}\,\mathord{.}$ minimum fieri
debere. \emph{Systema itaque maxime probabile valorum incognitarum $p$, $q$, $r$,
$s$ etc. id erit, in quo quadrata differentiarum inter functionum $V$, $V'$,
$V''$ etc. valores observatos et computatos summam minimam efficiunt,} siquidem
in omnibus observationibus idem praecisionis gradus praesumendus est.

Hocce principium, quod in omnibus applicationibus mathesis ad philosophiam
naturalem usum frequentissimum offert, ubique axiomatis loco eodem iure valere
debet, quo medium arithmeticum inter plures valores observatos eiusdem
quantitatis tamquam valor maxime probabilis adoptatur.

Ad observationes praecisionis \emph{inaequalis} principium nullo iam negotio
extendi potest. Scilicet si mensura praecisionis observationum, per quas inventum
est $V=M$, $V'=M'$, $V''=M''$ etc. resp. per $h$, $h'$, $h''$ etc. exprimitur,
i. e. si supponitur, errores his quantitatibus reciproce proportionales in istis
observationibus aeque facile committi potuisse, manifesto hoc idem erit, ac si
per observationes praecisionis aequalis (cuius mensura $=1$) valores functionum
$hV$, $h'V'$, $h''V''$ etc. immediate inventi essent $=hM$, $h'M'$, $h''M''$
etc.: \SourceLeaf{252}quamobrem systema maxime probabile valorum pro quantitatibus
$p$, $q$, $r$, $s$ etc. id erit, ubi aggregatum
$hhvv+h'h'v'v'+h''h''v''v''+\text{etc.}$, i. e. \emph{ubi summa quadratorum
differentiarum inter valores revera observatos et computatos per numeros qui
praecisionis gradum metiuntur multiplicatarum fit minimum.} Hoc pacto ne
necessarium quidem est, ut functiones $V$, $V'$, $V''$ etc. ad quantitates
homogeneas referantur, sed heterogeneas quoque (e. g. minuta secunda arcuum
et temporis) repraesentare poterunt, si modo rationem errorum, qui in singulis
aeque facile committi potuerunt, aestimare licet.

\Needspace{6\baselineskip}
\begin{center}\hypertarget{orig-native-252-article180}{}\pdfbookmark[2]{180.}{orig-article-180}\textbf{180.}\end{center}
Principium in art. praec. expositum eo quoque nomine se commendat, quod
determinatio incognitarum numerica ad algorithmum expeditissimum reducitur,
quoties functiones $V$, $V'$, $V''$ etc. lineares sunt. Supponamus esse
\[
\begin{gathered}
M-V=v=-m+ap+bq+cr+ds+\text{etc.}\\
M'-V'=v'=-m'+a'p+b'q+c'r+d's+\text{etc.}\\
M''-V''=v''=-m''+a''p+b''q+c''r+d''s+\text{etc.}\\
\text{etc.,}
\end{gathered}
\]
statuamusque
\[
\begin{gathered}
av+a'v'+a''v''+\text{etc.}=P\\
bv+b'v'+b''v''+\text{etc.}=Q\\
cv+c'v'+c''v''+\text{etc.}=R\\
dv+d'v'+d''v''+\text{etc.}=S\\
\text{etc.}
\end{gathered}
\]
Tunc $\nu$ aequationes art. 177, e quibus incognitarum valores determinare
oportet, manifesto hae erunt:
\[
P=0,\qquad Q=0,\qquad R=0,\qquad S=0\quad\text{etc.,}
\]
siquidem observationes aeque bonas supponimus, ad quem casum reliquos reducere
in art. praec. docuimus. Adsunt itaque totidem aequationes lineares, quot
incognitae determinandae sunt, unde harum valores per eliminationem vulgarem
elicientur.

Videamus nunc, utrum haec eliminatio semper possibilis sit, an unquam
\SourceLeaf{253}solutio indeterminata vel adeo impossibilis evadere possit. Ex
eliminationis theoria constat, casum secundum vel tertium tunc locum habiturum
esse, quando ex aequationibus $P=0$, $Q=0$, $R=0$, $S=0$ etc., omissa una,
aequatio conflari potest vel identica cum omissa vel eidem repugnans, sive,
quod eodem redit, quando assignare licet functionem linearem
\[
\alpha P+\beta Q+\gamma R+\delta S+\text{etc.,}
\]
quae fit identice vel $=0$ vel saltem ab omnibus incognitis $p$, $q$, $r$, $s$
etc. libera. Supponamus itaque fieri
$\alpha P+\beta Q+\gamma R+\delta S+\text{etc.}=\varkappa$. Sponte habetur
aequatio identica
\[
\begin{aligned}
&(v+m)v+(v'+m')v'+(v''+m'')v''+\text{etc.}\\
&\qquad=pP+qQ+rR+sS+\text{etc.}
\end{aligned}
\]
Quodsi itaque per substitutiones $p=\alpha x$, $q=\beta x$, $r=\gamma x$,
$s=\delta x$ etc. functiones $v$, $v'$, $v''$ etc. resp. in $-m+\lambda x$,
$-m'+\lambda'x$, $-m''+\lambda''x$ etc. transire supponimus, manifesto aderit
aequatio identica
\[
\begin{aligned}
&(\lambda\lambda+\lambda'\lambda'+\lambda''\lambda''+\text{etc.})xx\\
&\qquad-(\lambda m+\lambda'm'+\lambda''m''+\text{etc.})x=\varkappa x,
\end{aligned}
\]
i. e. erit $\lambda\lambda+\lambda'\lambda'+\lambda''\lambda''+\text{etc.}=0$,
$\varkappa+\lambda m+\lambda'm'+\lambda''m''+\text{etc.}=0$: hinc vero
necessario esse debebit $\lambda=0$, $\lambda'=0$, $\lambda''=0$ etc. atque
$\varkappa=0$. Hinc patet, functiones omnes $V$, $V'$, $V''$ etc. ita
comparatas esse, ut valores ipsarum non mutentur, si quantitates $p$, $q$, $r$,
$s$ etc. capiant incrementa vel decrementa quaecunque numeris $\alpha$,
$\beta$, $\gamma$, $\delta$ etc. proportionalia: huiusmodi autem casus, in
quibus manifesto determinatio incognitarum ne tunc quidem possibilis esset,
si ipsi veri valores functionum $V$, $V'$, $V''$ etc. darentur, huc non
pertinere iam supra monuimus.

Ceterum ad casum hic consideratum omnes reliquos, ubi functiones $V$, $V'$,
$V''$ etc. non sunt lineares, facile reducere possumus. Scilicet designantibus
$\pi$, $\chi$, $\rho$, $\sigma$ etc. valores approximatos incognitarum $p$,
$q$, $r$, $s$ etc. (quos facile eliciemus, si ex $\mu$ aequationibus $V=M$,
$V'=M'$, $V''=M''$ etc. primo $\nu$ tantum in usum vocamus), introducemus
incognitarum loco alias $p'$, $q'$, $r'$, $s'$ etc., statuendo $p=\pi+p'$,
$q=\chi+q'$, $r=\rho+r'$, $s=\sigma+s'$ etc.: manifesto harum novarum
incognitarum valores tam parvi erunt, ut quadrata productaque negligere
liceat, quo pacto aequationes sponte evadent lineares. Quodsi dein calculo
absoluto contra exspectationem valores incognitarum $p'$, $q'$, $r'$, $s'$
etc. \SourceLeaf{254}tanti emergerent, ut parum tutum videatur, quadrata
productaque neglexisse, eiusdem operationis repetitio (acceptis loco ipsarum
$\pi$, $\chi$, $\rho$, $\sigma$ etc. valoribus correctis ipsarum $p$, $q$,
$r$, $s$ etc.) remedium promtum afferet.

\Needspace{6\baselineskip}
\begin{center}\hypertarget{orig-native-254-article181}{}\pdfbookmark[2]{181.}{orig-article-181}\textbf{181.}\end{center}
Quoties itaque unica tantum incognita $p$ adest, ad cuius determinationem
valores functionum $ap+n$, $a'p+n'$, $a''p+n''$ etc. resp. inventi sunt $=M$,
$M'$, $M''$ etc. et quidem per observationes aeque exactas, valor maxime
probabilis ipsius $p$ erit
\[
=\frac{am+a'm'+a''m''+\text{etc.}}{aa+a'a'+a''a''+\text{etc.}}=A,
\]
scribendo $m$, $m'$, $m''$ etc. resp. pro $M-n$, $M'-n'$, $M''-n''$ etc.

Iam ut gradus praecisionis in hoc valore praesumendae aestimetur,
supponemus, probabilitatem erroris $\Delta$ in observationibus exprimi per
$\frac{h}{\BareRoot{\pi}}e^{-hh\Delta\Delta}$. Hinc probabilitas, valorem
verum ipsius $p$ esse $=A+p'$, proportionalis erit functioni
\[
e^{-hh((ap-m)^2+(a'p-m')^2+(a''p-m''^2+\text{etc.})},
\]
si pro $p$ substituitur $A+p'$. Exponens huius functionis reduci potest ad
formam $-hh(aa+a'a'+a''a''+\text{etc.})(pp-2pA+B)$, ubi $B$ a $p$
independens est: proin functio ipsa proportionalis erit huic
\[
e^{-hh(aa+a'a'+a''a''+\text{etc.})p'p'}.
\]
Patet itaque, valori $A$ eundem praecisionis gradum tribuendum esse, ac si
inventus esset per observationem immediatam, cuius praecisio ad
praecisionem observationum primitivarum esset ut
$h\BareRoot{(aa+a'a'+a''a''+\text{etc.})}$ ad $h$, sive ut
$\BareRoot{(aa+a'a'+a''a''+\text{etc.})}$ ad $1$.

\Needspace{6\baselineskip}
\begin{center}\hypertarget{orig-native-254-article182}{}\pdfbookmark[2]{182.}{orig-article-182}\textbf{182.}\end{center}
Disquisitioni de gradu praecisionis incognitarum valoribus tribuendo,
quoties plures adsunt, praemittere oportebit considerationem accuratiorem
functionis $vv+v'v'+v''v''+\text{etc.}$, quam per $W$ denotabimus.

I. Statuamus $\tfrac12\frac{\mathrm{d}W}{\mathrm{d}p}=p'
=\lambda+\alpha p+\beta q+\gamma r+\delta s+\text{etc.}$, atque
$W-\frac{p'p'}{\alpha}=W'$, \SourceLeaf{255}patetque fieri $p'=P$, et,
quum sit $\frac{\mathrm{d}W'}{\mathrm{d}p}=\frac{\mathrm{d}W}{\mathrm{d}p}
-\frac{2p'}{\alpha}\cdot\frac{\mathrm{d}p'}{\mathrm{d}p}=0$, functionem
$W'$ a $p$ liberam fore. Coëfficiens $\alpha=aa+a'a'+a''a''+\text{etc.}$
manifesto semper erit quantitas positiva.

II. Perinde statuemus $\tfrac12\cdot\frac{\mathrm{d}W'}{\mathrm{d}q}=q'
=\lambda'+\beta'q+\gamma'r+\delta's+\text{etc.}$, atque
$W'-\frac{q'q'}{\beta'}=W''$, eritque
$q'=\tfrac12\cdot\frac{\mathrm{d}W}{\mathrm{d}q}
-\frac{p'}{\alpha}\cdot\frac{\mathrm{d}p'}{\mathrm{d}q}
=Q-\frac{\beta}{\alpha}\cdot p'$, atque
$\frac{\mathrm{d}W''}{\mathrm{d}q}=0$, unde patet, functionem $W''$ tum a
$p$ tum a $q$ liberam fore. Haec locum non haberent, si fieri posset
$\beta'=0$. Sed patet, $W'$ oriri ex $vv+v'v'+v''v''+\text{etc.}$,
eliminata quantitate $p$ ex $v$, $v'$, $v''$ etc. adiumento aequationis
$p'=0$; hinc $\beta'$ erit summa coëfficientium ipsius $qq$ in $vv$,
$v'v'$, $v''v''$ etc. post illam eliminationem; hi vero singuli
coëfficientes ipsi sunt quadrata, neque omnes simul evanescere possunt,
nisi in casu supra excluso, ubi incognitae indeterminatae manent. Patet
itaque, $\beta'$ esse debere quantitatem positivam.

III. Statuendo denuo $\tfrac12\cdot\frac{dW''}{dr}=r'
=\lambda''+\gamma''r+\delta''s+\text{etc.}$, atque
$W''-\frac{r'r'}{\gamma''}=W'''$, erit
$r'=R-\frac{\gamma}{\alpha}p'-\frac{\gamma'}{\beta'}q'$, atque $W'''$
libera tum a $p$, tum a $q$, tum a $r$. Ceterum coëfficientem $\gamma''$
necessario positivum fieri, simili modo probatur, ut in II. Facile
scilicet perspicitur, $\gamma''$ esse summam coëfficientium ipsius $rr$ in
$vv$, $v'v'$, $v''v''$ etc., postquam quantitates $p$ et $q$ adiumento
aequationum $p'=0$, $q'=0$ ex $v$, $v'$, $v''$ etc. eliminatae sunt.

IV. Eodem modo statuendo $\tfrac12\frac{dW'''}{ds}=s'
=\lambda'''+\delta'''s+\text{etc.}$,
$W^{\mathrm{IV}}=W'''-\frac{s's'}{\delta'''}$, erit
$s'=S-\frac{\delta}{\alpha}p'-\frac{\delta'}{\beta'}q'-\frac{\delta''}{\gamma''}r'$,
$W^{\mathrm{IV}}$ a $p$, $q$, $r$, $s$ libera, atque $\delta'''$ quantitas positiva.

V. Hoc modo, si praeter $p$, $q$, $r$, $s$ adhuc aliae incognitae adsunt,
ulterius progredi licebit, ita ut tandem habeatur
\[
W=\frac{1}{\alpha}p'p'+\frac{1}{\beta'}q'q'+\frac{1}{\gamma''}r'r'
+\frac{1}{\delta'''}s's'+\text{etc.}+\text{Const.},
\]
ubi omnes coëfficientes $\alpha$, $\beta'$, $\gamma''$, $\delta'''$ etc.
erunt quantitates positivae.

VI. Iam probabilitas alicuius systematis valorum determinatorum pro
quantitatibus $p$, $q$, $r$, $s$ etc. proportionalis\HistoricalNoteEight{Handschriftliche Bemerkung:] \emph{Aequalis} [producto] functioni[s\quad\raisebox{.65ex}{.}
\[
e^{-hh\left(\frac{1}{\alpha}p'p'+\frac{1}{\beta'}q'q'+\frac{1}{\gamma''}r'r'+\frac{1}{\delta'''}s's'+\text{etc.}\right)}
\]
per factorem constantem]
$\frac{h^\nu\BareRoot{(\alpha\beta'\gamma''\delta'''\ldots)}}{(\BareRoot{\pi})^\nu}e^{-hh\,\text{Const.}}$,
ubi Const. designat partem ultimam constantem ipsius $W$.}
est functioni $e^{-hhW}$; quamobrem,
\SourceLeaf{256}manente valore quantitatis $p$ indeterminato, probabilitas
systematis valorum determinatorum pro reliquis, proportionalis erit
integrali $\int e^{-hhW}\mathrm{d}p$, a $p=-\infty$ usque ad $p=+\infty$
extenso, quod per theorema ill. \textsc{Laplace} fit
\[
=h^{-1}\alpha^{-\frac12}\pi^{\frac12}
e^{-hh\left(\frac{1}{\beta'}q'q'+\frac{1}{\gamma''}r'r'+\frac{1}{\delta'''}s's'+\text{etc.}\right)};
\]
haecce itaque probabilitas proportionalis erit functioni $e^{-hhW'}$.
Perinde si insuper $q$ tamquam indeterminata tractatur, probabilitas
systematis valorum determinatorum pro $r$, $s$ etc. proportionalis erit
integrali $\int e^{-hhW'}\mathrm{d}q$, a $q=-\infty$ usque ad $q=+\infty$
extenso, quod fit
\[
=h^{-1}{\beta'}^{-\frac12}\pi^{\frac12}
e^{-hh\left(\frac{1}{\gamma''}r'r'+\frac{1}{\delta'''}s's'+\text{etc.}\right)},
\]
sive proportionalis functioni $e^{-hhW''}$. Prorsus simili modo, si etiam
$r$ tamquam indeterminata consideratur, probabilitas valorum
determinatorum pro reliquis $s$ etc. proportionalis erit functioni
$e^{-hhW'''}$ et sic porro. Supponamus, incognitarum numerum ad quatuor
ascendere; eadem enim conclusio valebit, si maior vel minor est. Valor
maxime probabilis ipsius $s$ hic erit
$=-\frac{\lambda'''}{\delta'''}\mathpunct{\raisebox{.45ex}{,}}$
probabilitasque, hunc a vero differentia $\sigma$ distare, proportionalis
erit functioni $e^{-hh\delta'''\sigma\sigma}$, unde concludimus, mensuram
praecisionis relativae isti determinationi tribuendae exprimi per
$\BareRoot{\delta'''}$, si mensura praecisionis observationibus primitivis
tribuendae statuatur $=1$.

\Needspace{6\baselineskip}
\begin{center}\hypertarget{orig-native-256-article183}{}\pdfbookmark[2]{183.}{orig-article-183}\textbf{183.}\end{center}
Per methodum art. praec. mensura praecisionis pro ea sola incognita commode
exprimitur, cui in eliminationis negotio ultimus locus assignatus est,
quod incommodum ut evitemus, coëfficientem $\delta'''$ alio modo exprimere
conveniet. Ex aequationibus
\[
\begin{aligned}
P&=p'\\
Q&=q'+\frac{\beta}{\alpha}p'\\
R&=r'+\frac{\gamma'}{\beta'}q'+\frac{\gamma}{\alpha}p'\\
S&=s'+\frac{\delta''}{\gamma''}r'+\frac{\delta'}{\beta'}q'+\frac{\delta}{\alpha}p'
\end{aligned}
\]
sequitur, ipsas $p'$, $q'$, $r'$, $s'$ per $P$, $Q$, $R$, $S$ ita exprimi posse
\SourceLeaf{257}
\[
\begin{aligned}
p'&=P\\
q'&=Q+\mathfrak{A}P\\
r'&=R+\mathfrak{B}'Q+\mathfrak{A}'P\\
s'&=S+\mathfrak{C}''R+\mathfrak{B}''Q+\mathfrak{A}''P,
\end{aligned}
\]
ita ut $\mathfrak{A}$, $\mathfrak{A}'$, $\mathfrak{B}'$, $\mathfrak{A}''$,
$\mathfrak{B}''$, $\mathfrak{C}''$ sint quantitates determinatae. Erit itaque
(incognitarum numerum ad quatuor restringendo)
\[
s=-\frac{\lambda'''}{\delta'''}+\frac{\mathfrak{A}''}{\delta'''}P
+\frac{\mathfrak{B}''}{\delta'''}Q+\frac{\mathfrak{C}''}{\delta'''}R
+\frac{1}{\delta'''}S.
\]
Hinc conclusionem sequentem deducimus. Valores maxime probabiles incognitarum
$p$, $q$, $r$, $s$ etc. per eliminationem ex aequationibus $P=0$, $Q=0$,
$R=0$, $S=0$ etc. deducendi, manifesto, si aliquantisper $P$, $Q$, $R$, $S$
etc. tamquam indeterminatae spectentur, secundum eandem eliminationis
operationem in forma lineari per $P$, $Q$, $R$, $S$ etc. exprimentur,
ita ut habeatur
\[
\begin{gathered}
\begin{aligned}
p&=L+AP+BQ+CR+DS+\text{etc.}\\
q&=L'+A'P+B'Q+C'R+D'S+\text{etc.}\\
r&=L''+A''P+B''Q+C''R+D''S+\text{etc.}\\
s&=L'''+A'''P+B'''Q+C'''R+D'''S+\text{etc.}
\end{aligned}\\
\text{etc.}
\end{gathered}
\]
His ita factis, valores maxime probabiles ipsarum $p$, $q$, $r$, $s$ etc.
manifesto erunt resp. $L$, $L'$, $L''$, $L'''$ etc., mensuraque praecisionis
his determinationibus tribuendae resp. exprimetur per
$\BareRoot{\dfrac{1}{A}}\mathpunct{\raisebox{.45ex}{,}}$
$\BareRoot{\dfrac{1}{B'}}\mathpunct{\raisebox{.45ex}{,}}$
$\BareRoot{\dfrac{1}{C''}}\mathpunct{\raisebox{.45ex}{,}}$
$\BareRoot{\dfrac{1}{D'''}}$ etc., posita praecisione observationum
primitivarum $=1$. Quae enim de determinatione incognitae $s$ ante
demonstravimus (pro qua $\dfrac{1}{\delta'''}$ respondet ipsi $D'''$),
per solam incognitarum permutationem ad omnes reliquas transferre licebit.%
\HistoricalUnmarkedNote{[Handschriftliche Bemerkung:] Si gradus praecisionis
quantitatum $a$, $b$, $c$ etc. est $\alpha$, $\beta$, $\gamma$ etc.,
gradus praecisionis quantitatis $x=a+b+c+\text{etc.}$ erit
$\dfrac{1}{\BareRoot{\left(\dfrac{1}{\alpha\alpha}+\dfrac{1}{\beta\beta}+\dfrac{1}{\gamma\gamma}+\text{etc.}\right)}}\mathpunct{\cdot}$}

\Needspace{6\baselineskip}
\begin{center}\hypertarget{orig-native-257-article184}{}\pdfbookmark[2]{184.}{orig-article-184}\textbf{184.}\end{center}
Ut disquisitiones praecedentes per exemplum illustrentur, supponamus,
per observationes, in quibus praecisio aequalis praesumenda sit, inventum esse
\[
\begin{aligned}
p-q+2r&=3\\
3p+2q-5r&=5\\
4p+q+4r&=21,
\end{aligned}
\]
\SourceLeaf{258}per quartam vero, cui praecisio dimidia tantum tribuenda est, prodiisse
\[
-2p+6q+6r=28.
\]
Loco aequationis ultimae itaque hanc substituemus
\[
-p+3q+3r=14
\]
hancque ex observatione prioribus praecisione aequali provenisse supponemus.
Hinc fit
\[
\begin{aligned}
P&=27p+6q-88\\
Q&=6p+15q+r-70\\
R&=q+54r-107,
\end{aligned}
\]
atque hinc per eliminationem
\[
\begin{aligned}
19899p&=49154+809P-324Q+6R\\
737q&=2617-12P+54Q-R\\
6633r&=12707+2P-9Q+123R.
\end{aligned}
\]
Incognitarum itaque valores maxime probabiles erunt
\[
\begin{aligned}
p&=2{,}470\\
q&=3{,}551\\
r&=1{,}916,
\end{aligned}
\]
atque praecisio relativa his determinationibus tribuenda, posita praecisione
observationum primitivarum $=1$,
\[
\begin{aligned}
\text{pro }p\quad .\,.\,.\,.\quad &\BareRoot{\frac{19899}{809}}=4{,}96\\[4pt]
\text{pro }q\quad .\,.\,.\,.\quad &\BareRoot{\frac{737}{54}}=3{,}69\\[4pt]
\text{pro }r\quad .\,.\,.\,.\quad &\BareRoot{\frac{2211}{41}}=7{,}34.
\end{aligned}
\]

\Needspace{6\baselineskip}
\begin{center}\hypertarget{orig-native-258-article185}{}\pdfbookmark[2]{185.}{orig-article-185}\textbf{185.}\end{center}
Argumentum hactenus pertractatum pluribus disquisitionibus analyticis
elegantibus occasionem dare posset, quibus tamen hic non immoramur, ne
nimis ab instituto nostro distrahamur. Eadem ratione expositionem artificiorum,
per quae calculus numericus ad algorithmum magis expeditum reduci
potest, ad aliam occasionem nobis reservare debemus. Unicam observationem
hic adiicere liceat. Quoties multitudo functionum seu aequationum
\SourceLeaf{259}propositarum considerabilis est, calculus ideo potissimum paullo molestior evadit, quod
coëfficientes per quos aequationes primitivae multiplicandae sunt ut $P$, $Q$, $R$,
$S$ etc. obtineantur, plerumque fractiones decimales parum commodas involvunt.
Si in hoc casu operae pretium non videtur, has multiplicationes adiumento
tabularum logarithmicarum quam accuratissime perficere, in plerisque casibus
sufficiet, horum multiplicatorum loco alios ad calculum commodiores adhibere,
qui ab illis parum differant. Haecce licentia errores sensibiles producere nequit,
eo tantummodo casu excepto, ubi mensura praecisionis in determinatione
incognitarum multo minor evadit, quam praecisio observationum primitivarum
fuerat.

\Needspace{6\baselineskip}
\begin{center}\hypertarget{orig-native-259-article186}{}\pdfbookmark[2]{186.}{orig-article-186}\textbf{186.}\end{center}
Ceterum principium, quod quadrata differentiarum inter quantitates observatas
et computatas summam quam minimam producere debeant, etiam independenter
a calculo probabilitatis sequenti modo considerari poterit.

Quoties multitudo incognitarum multitudini quantitatum observatarum
independentium aequalis est, illas ita determinare licet, ut his exacte satisfiat.
Quoties autem multitudo illa hac minor est, consensus absolute exactus obtineri
nequit, quatenus observationes praecisione absoluta non gaudent. In hoc
itaque casu operam dare oportet, ut consensus quam optimus stabiliatur, sive
ut differentiae quantum fieri potest extenuentur. Haec vero notio natura sua
aliquid vagi involvit. Etiamsi enim systema valorum pro incognitis, quod
\emph{omnes} differentias resp. minores reddit quam aliud, procul dubio huic praeferendum
sit, nihilominus optio inter duo systemata, quorum alterum in aliis
observationibus consensum meliorem offert, alterum in aliis, arbitrio nostro
quodammodo relinquitur, manifestoque innumera principia diversa proponi
possunt, per quae conditio prior impletur. Designando differentias inter observationes
et calculum per $\Delta$, $\Delta'$, $\Delta''$ etc., conditioni priori non modo satisfiet,
si $\Delta\Delta+\Delta'\Delta'+\Delta''\Delta''+\text{etc.}$ fit minimum (quod est principium nostrum), sed etiam
si $\Delta^4+\Delta'^4+\Delta''^4+\text{etc.}$, vel $\Delta^6+\Delta'^6+\Delta''^6+\text{etc.}$, vel generaliter summa potestatum
exponentis cuiuscunque paris in minimum abit. Sed ex omnibus his
principiis nostrum simplicissimum est, dum in reliquis ad calculos complicatissimos
deferremur. Ceterum principium nostrum, quo iam inde ab anno 1795
usi sumus, nuper etiam a clar. \textsc{Legendre} in opere \emph{Nouvelles méthodes pour la
\SourceLeaf{260}détermination des orbites des comètes, Paris} 1806, prolatum est, ubi plures aliae
proprietates huius principii expositae sunt, quas hic brevitatis caussa supprimimus.

Si potestatem exponentis paris infinite magni adoptaremus, ad systema id
reduceremur, in quo differentiae maximae fiunt quam minimae.

Ill. \textsc{Laplace} ad solutionem aequationum linearium, quarum multitudo maior
est quam multitudo quantitatum incognitarum, principio alio utitur, quod olim
iam a clar. \textsc{Boscovich} propositum erat, scilicet ut differentiae ipsae sed omnes
positive sumtae summam minimam conficiant. Facile ostendi potest, systema
valorum incognitarum, quod ex hoc solo principio erutum sit, necessario\footnote{Casibus specialibus exceptis, ubi solutio quodammodo indeterminata manet.}
tot aequationibus e propositarum numero exacte satisfacere debere, quot sint
incognitae, ita ut reliquae aequationes eatenus tantum in considerationem veniant,
quatenus \emph{ad optionem decidendam conferunt}: si itaque e.\,g. aequatio
$V=M$ est ex earum numero, quibus non satisfit, systema valorum secundum
illud principium inventorum nihil mutaretur, etiamsi loco ipsius $M$ valor quicunque
alius $N$ observatus esset, si modo designando per $n$ valorem computatum
differentiae $M-n$, et $N-n$ eodem signo affectae sint. Ceterum ill.
\textsc{Laplace} principium istud per adiectionem conditionis novae quodammodo
temperat: postulat scilicet, ut summa differentiarum ipsa, signis non mutatis,
fiat $=0$. Hinc efficitur, ut multitudo aequationum exacte repraesentatarum
unitate minor fiat quam multitudo quantitatum incognitarum, verumtamen
quod ante observavimus etiamnum locum habebit, siquidem duae saltem incognitae
affuerint.

\Needspace{6\baselineskip}
\begin{center}\hypertarget{orig-native-260-article187}{}\pdfbookmark[2]{187.}{orig-article-187}\textbf{187.}\end{center}
Revertimur ab his disquisitionibus generalibus ad propositum nostrum proprium,
cuius caussa illae susceptae fuerant. Antequam determinationem quam
exactissimam orbitae ex observationibus pluribus, quam quot necessario requiruntur,
aggredi liceat, determinatio approximata iam adesse debet, quae ab
omnibus observationibus datis haud multum discrepet. Correctiones his elementis
approximatis adhuc applicandae, ut consensus quam accuratissimus
efficiatur, tamquam problematis quaesita considerabuntur. Quas quum tam
\SourceLeaf{261}exiguas evasuras esse supponi possit, ut quadrata productaque negligere liceat,
variationes, quas corporis coelestis loca geocentrica computata inde nanciscuntur,
per formulas differentiales in Sect. secunda Libri primi traditas computari poterunt.
Loca igitur secundum elementa correcta quae quaerimus computata, exhibebuntur
per functiones lineares correctionum elementorum, illorumque comparatio
cum locis observatis secundum principia supra exposita ad determinationem
valorum maxime probabilium perducet. Hae operationes tanta simplicitate
gaudent, ut ulteriori illustratione opus non habeant, sponteque patet, observationes
quotcunque et quantumvis ab invicem remotas in usum vocari posse. --- Eadem
methodo etiam ad correctionem orbitarum \emph{parabolicarum} cometarum uti licet,
si forte observationum series longior adest, consensusque quam optimus postulatur.

\Needspace{6\baselineskip}
\begin{center}\hypertarget{orig-native-261-article188}{}\pdfbookmark[2]{188.}{orig-article-188}\textbf{188.}\end{center}
Methodus praecedens iis potissimum casibus adaptata est, ubi praecisio
summa desideratur: saepissime autem occurrunt casus, ubi sine haesitatione
paullulum ab illa remitti potest, si hoc modo calculi prolixitatem considerabiliter
contrahere licet, praesertim quando observationes magnum temporis
intervallum nondum includunt, adeoque de orbitae determinatione ut sic dicam
definitiva nondum cogitatur. In talibus casibus methodus sequens lucro notabili
in usum vocari poterit.

Eligantur e tota observationum copia duo loca completa $L$ et $L'$, computenturque
pro temporibus respondentibus ex elementis approximatis corporis
coelestis distantiae a terra. Formentur dein respectu harum distantiarum
tres hypotheses, retentis in prima valoribus computatis, mutataque in hypothesi
secunda distantia prima, secundaque in hypothesi tertia; utraque mutatio
pro ratione incertitudinis, quae in illis distantiis remanere praesumitur, ad
lubitum accipi poterit. Secundum has tres hypotheses, quas in schemate sequente
exhibemus:
\begin{center}
\begingroup
\setlength{\tabcolsep}{4pt}
\GaussNewcommand{\arraystretch}{1.3}
\begin{tabular}{|l|c|c|c|}
\hline
 & Hyp. I & Hyp. II & Hyp. III\\
\hline
Distantia\footnotemark\ loco primo respondens & $D$ & $D+\delta$ & $D$\\
Distantia loco secundo respondens & $D'$ & $D'$ & $D'+\delta'$\\
\hline
\end{tabular}
\endgroup
\end{center}
\footnotetext{Adhuc commodius erit, loco distantiarum ipsarum logarithmis distantiarum curtatarum uti.}
\noindent\SourceLeaf{262}computentur e duobus locis $L,L'$ per methodos in Libro primo explicatas
tria elementorum systemata, ac dein ex his singulis loca geocentrica corporis
coelestis temporibus omnium reliquarum observationum respondentia. Sint
haec (singulis longitudinibus et latitudinibus, vel ascensionibus rectis et declinationibus
seorsim denotatis)
\begin{center}
\begin{tabular}{@{}l@{\quad}l@{\quad}l@{\quad}l@{\quad}l@{}}
\makebox[12.8em][l]{in systemate primo\hfill .\,.\,.\,.\,.\,.} & $M$, & $M'$, & $M''$ & etc.\\[.3em]
\makebox[12.8em][l]{in systemate secundo\hfill .\,.\,.\,.\,.} & $M+a$, & $M'+a'$, & $M''+a''$ & etc.\\[.3em]
\makebox[12.8em][l]{in systemate tertio\hfill .\,.\,.\,.\,.\,.\,.} & $M+\beta$, & $M'+\beta'$, & $M''+\beta''$ & etc.
\end{tabular}
\end{center}
\noindent Sint porro resp.
\begin{center}
\begin{tabular}{@{}l@{\quad}l@{\quad}l@{\quad}l@{\quad}l@{}}
\makebox[12.8em][l]{loca observata\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $N$, & $N'$, & $N''$ & etc.
\end{tabular}
\end{center}

Iam quatenus mutationibus parvis distantiarum $D,D'$ respondent mutationes
proportionales singulorum elementorum, nec non locorum geocentricorum
ex his computatorum, supponere licebit, loca geocentrica e quarto elementorum
systemate computata, quod distantiis a terra $D+x\delta,D'+y\delta'$ superstructum
sit, resp. fore $M+ax+\beta y,M'+a'x+\beta'y,M''+a''x+\beta''y$ etc. Hinc
dein, secundum disquisitiones praecedentes, quantitates $x,y$ ita determinabuntur,
ut illae quantitates cum $N,N',N''$ etc. resp. quam optime consentiant (ratione
praecisionis relativae observationum habita). Systema elementorum correctum
ipsum vel perinde ex $L,L'$ et distantiis $D+x\delta,D'+y\delta'$, vel secundum
regulas notas e tribus elementorum systematibus primis per simplicem
interpolationem derivari poterit.

\Needspace{6\baselineskip}
\begin{center}\hypertarget{orig-native-262-article189}{}\pdfbookmark[2]{189.}{orig-article-189}\textbf{189.}\end{center}
Methodus haecce a praecedente in eo tantum differt, quod duobus locis
geocentricis exacte, \'{a}c dein reliquis quam exactissime satisfit, dum secundum
methodum alteram observatio nulla reliquis praefertur, sed errores quantum
fieri potest inter omnes distribuuntur\rlap{\raisebox{1.4ex}{\rule{.6em}{.35pt}}}. Methodus art. praec. itaque priori
eatenus tantum postponenda erit, quatenus locis $L,L'$ aliquam errorum partem
recipientibus errores in locis reliquis notabiliter diminuere licet: attamen plerumque
per idoneam electionem observationum $L,L'$ facile caveri potest, ne
haec differentia magni momenti evadere possit. Operam scilicet dare \SourceLeaf{263}oportebit,
ut pro $L,L'$ tales observationes adoptentur, quae non solum exquisita
praecisione gaudeant, sed ita quoque comparatae sint, ut elementa ex ipsis
distantiisque derivata a variationibus parvis ipsarum positionum geocentricarum
non nimis afficiantur. Parum prudenter itaque ageres, si observationes parvo
temporis intervallo ab invicem distantes eligeres, talesve, quibus loci heliocentrici
proxime oppositi vel coincidentes responderent.
\begin{center}\rule{3cm}{.4pt}\end{center}

\clearpage
\SourceLeaf{264}
\begin{center}
{\large SECTIO QUARTA.}\par\medskip
\pdfbookmark[1]{De determinatione orbitarum, habita ratione perturbationum.}{orig-liber-ii-sectio-iv}
\textit{De determinatione orbitarum, habita ratione perturbationum.}
\end{center}
\Needspace{6\baselineskip}
\begin{center}\hypertarget{orig-native-264-article190}{}\pdfbookmark[2]{190.}{orig-article-190}\textbf{190.}\end{center}
Perturbationes, quas planetarum motus per actionem planetarum reliquorum
patiuntur, tam exiguae lentaeque sunt, ut post longius demum temporis
intervallum sensibiles fiant: intra tempus brevius --- vel adeo, prout circumstantiae
sunt, per revolutionem integram unam pluresve --- motus tam parum
differet a motu in ellipsi perfecta secundum leges \textsc{Kepler}i exacte descripta,
ut observationes deviationem indicare non valeant. Quamdiu res ita se habet,
operae haud pretium esset, calculum praematurum perturbationum suscipere,
sed potius sufficiet, sectionem conicam quasi osculatricem observationibus adaptare:
dein vero, postquam planeta per tempus longius accurate observatus
est, effectus perturbationum tandem ita se manifestabit, ut non amplius possibile
sit, omnes observationes per motum pure ellipticum exacte conciliare;
tunc itaque harmonia completa et stabilis parari non poterit, nisi perturbationes
cum motu elliptico rite iungantur.

Quum determinatio elementorum ellipticorum, cum quibus perturbationes
iungendae sunt, ut observationes exacte repraesententur, illarum cognitionem
supponat, vicissim vero theoria perturbationum accurate stabiliri nequeat, nisi
elementa iam proxime cognita sint: natura rei non permittit, arduum hoc
negotium primo statim conatu perfectissime absolvere, sed potius perturbationes
et elementa per correctiones alternis demum vicibus pluries repetitas ad summum
praecisionis fastigium evehi poterunt. Prima itaque perturbationum
\SourceLeaf{265}theoria superstruetur elementis pure ellipticis, quae observationibus proxime
adaptata fuerant: dein orbita nova investigabitur, quae cum his perturbationibus
iuncta observationibus quam proxime satisfaciat. Quae si a priori considerabiliter
discrepat, iterata perturbationum evolutio ipsi superstruenda erit,
quae correctiones alternis vicibus toties repetentur, donec observationes, elementa
et perturbationes quam arctissime consentiant.

\Needspace{6\baselineskip}
\begin{center}\hypertarget{orig-native-265-article191}{}\pdfbookmark[2]{191.}{orig-article-191}\textbf{191.}\end{center}
Quum evolutio theoriae perturbationum ex elementis datis ab instituto
nostro aliena sit, hic tantummodo ostendendum erit, quomodo orbita approximata
ita corrigi possit, ut cum perturbationibus datis iuncta observationibus
satisfaciat quam proxime. Simplicissime hoc negotium absolvitur per methodum
iis quas in artt.~124, 165, 188 exposuimus analogam. Pro temporibus
omnium observationum, quibus ad hunc finem uti propositum est, et quae
prout res fert esse poterunt vel tres vel quatuor vel plures, computabuntur
ex aequationibus perturbationum harum valores numerici, tum pro longitudinibus
in orbita, tum pro radiis vectoribus, tum pro latitudinibus heliocentricis:
ad hunc calculum argumenta desumentur ex elementis ellipticis approximatis,
quibus perturbationum theoria superstructa erat. Dein ex omnibus observationibus
eligentur duae, pro quibus distantiae a terra ex iisdem elementis
approximatis computabuntur: hae hypothesin primam constituent; hypothesis
secunda et tertia formabuntur, distantiis illis paullulum mutatis. In singulis
dein hypothesibus e duobus locis geocentricis determinabuntur positiones heliocentricae
distantiaeque a Sole; ex illis, postquam latitudines a perturbationibus
purgatae fuerint, deducentur longitudo nodi ascendentis, inclinatio orbitae,
longitudinesque in orbita. In hoc calculo methodus art.~110 aliqua modificatione
opus habet, siquidem ad variationem secularem longitudinis nodi et
inclinationis respicere operae pretium videtur. Scilicet designantibus $\beta,\beta'$ latitudines
heliocentricas a perturbationibus periodicis purgatas; $\lambda,\lambda'$ longitudines
heliocentricas; $\AscendingNode,\AscendingNode+\Delta$ longitudines nodi ascendentis; $i,i+\delta$ inclinationes
orbitae; aequationes in hac forma exhibere conveniet:
\[
\begin{gathered}
\mathrm{tang}\,\beta=\mathrm{tang}\,i\sin(\lambda-\AscendingNode)\\
\frac{\mathrm{tang}\,i}{\mathpunct{.}\mathrm{tang}(i+\delta)}\mathrm{tang}\,\beta'
=\mathrm{tang}\,i\sin(\lambda'-\Delta-\AscendingNode).
\end{gathered}
\]
\SourceLeaf{266}Hic valor ipsius $\frac{\mathrm{tang}\,i}{\mathrm{tang}(i+\delta)}$ omni praecisione necessaria obtinetur, substituendo
pro $i$ valorem approximatum: dein $i$ et $\AscendingNode$ per methodos vulgares erui poterunt.

A duabus porro longitudinibus in orbita, nec non a duobus radiis vectoribus
aggregata perturbationum subtrahentur, ut valores pure elliptici prodeant.
Hic vero etiam effectus, quem variationes seculares positionis perihelii et excentricitatis
in longitudinem in orbita radiumque vectorem exserunt, et qui per
formulas differentiales Sect.~I Libri primi determinandus est, statim cum perturbationibus
periodicis iungendus est, siquidem observationes satis ab invicem
distant, ut illius rationem habere operae pretium videatur. Ex his longitudinibus
in orbita radiisque vectoribus correctis, una cum temporibus respondentibus,
elementa reliqua determinabuntur: tandemque ex his elementis positiones
geocentricae pro omnibus reliquis observationibus calculabuntur. Quibus
cum observatis comparatis, eodem modo quem in art.~188 explicavimus systema
id distantiarum elicietur, ex quo elementa omnibus reliquis observationibus
quam optime satisfacientia demanabunt.

\Needspace{6\baselineskip}
\begin{center}\hypertarget{orig-native-266-article192}{}\pdfbookmark[2]{192.}{orig-article-192}\textbf{192.}\end{center}
Methodus in art. praec. exposita praecipue determinationi \emph{primae} orbitae
perturbationes implicantis accommodata est: quamprimum vero tum elementa
media elliptica tum aequationes perturbationum proxime iam sunt cognitae,
determinatio exactissima adiumento observationum quam plurimarum commodissime
per methodum art. 187 absolvetur, quae hic explicatione peculiari
opus non habebit. Quodsi hic observationum praestantissimarum copia satis
magna est, magnumque temporis intervallum complectitur, haec methodus in
pluribus casibus simul determinationi exactiori massarum planetarum perturbantium,
saltem maiorum, inservire poterit. Scilicet, si massa cuiusdam planetae
perturbantis in calculo perturbationum supposita nondum satis certa
videtur, introducetur, praeter sex incognitas a correctionibus elementorum pendentes,
adhuc alia $\mu$, statuendo rationem massae correctae ad massam suppositam
ut $1+\mu$ ad $1$; supponere tunc licebit, perturbationes ipsas in eadem
ratione mutari, unde manifesto in singulis positionibus calculatis terminus
novus linearis ipsam $\mu$ continens producetur, cuius evolutio nulli difficultati
obnoxia erit. Comparatio positionum calculatarum cum observatis secundum
\SourceLeaf{267}principia supra exposita, simul cum correctionibus elementorum etiam correctionem
$\mu$ suppeditabit. Quinadeo hoc modo massae \emph{plurium} planetarum exactius
determinari poterunt, qui quidem perturbationes satis considerabiles
exercent. Nullum dubium est, quin motus planetarum novorum, praesertim
Palladis et Iunonis, qui tantas a Iove perturbationes patiuntur, post aliquot
decennia hoc modo determinationem exactissimam massae Iovis allaturi sint:
quinadeo forsan ipsam massam unius alteriusve horum planetarum novorum
ex perturbationibus, quas in reliquos exercet, aliquando cognoscere licebit.
\begin{center}\rule{3cm}{.4pt}\end{center}

\clearpage
\SourceLeaf{269}\pdfbookmark[0]{Tabulae}{orig-tabulae}\hypertarget{orig-tabulae}{}\zlabel{orig-tabulae}
\thispagestyle{empty}
\vspace*{2.5in}
\begin{center}{\Large T A B U L A E.}\end{center}
\clearpage
\SourceLeaf{270}
\begingroup
\centering
\fontsize{9}{9}\selectfont
\setlength{\tabcolsep}{6pt}
\GaussNewcommand{\arraystretch}{1}
\setlength{\parskip}{0pt}
\textbf{TABULA I.}\quad (v. artt. 42, 45).
\par\vspace{7pt}
\par
\endgroup

\clearpage
\phantomsection\pdfbookmark[0]{Bemerkungen}{orig-bemerkungen}\hypertarget{orig-bemerkungen}{}\zlabel{orig-bemerkungen}
\SourceLeaf{287}
\begin{center}\large BEMERKUNGEN.\end{center}
Bei dem vorstehenden Abdruck der Theoria motus ist besondere Sorgfalt auf Berichtigung
aller Druckfehler und sonstigen Unrichtigkeiten verwandt worden, wobei ausser den bereits
allgemein bekannten viele neu aufgefundene Berücksichtigung gefunden haben. Die
numerischen Beispiele wurden einer Nachrechnung unterzogen, wobei sich auch eine grössere
Anzahl verbesserungsbedürftiger Stellen ergab. Sehr häufig fanden sich die numerischen
Werthe bei Anwendung moderner Logarithmentafeln um ein bis zwei Einheiten der letzten
Stelle abweichend, was wohl meist seinen Grund darin hat, dass die ältern Tafeln, mit
Hülfe derer diese Beispiele seinerzeit berechnet worden sind, in den Proportionaltäfelchen
keine Decimalen angeben (vgl. hiezu den Inhalt des Art. 31). In einigen Fällen geben diese
kleinen Abweichungen im weitern Verlauf der Rechnung zu grössern Differenzen Anlass; so
fand sich z.\,B. auf Seite 35 die Grösse $N$ gleich 0,012\,9939, also nur um eine Einheit
der 7. Decimale kleiner als der von \textsc{Gauss} angegebene Werth; da \textsc{Gauss} aber den
entsprechenden Logarithmen auch auf 7 Stellen angibt, so beträgt hier die Differenz 33
Stellen (nemlich $\log N = 8{,}113\,7396$), und das Endresultat wird $t = 13{,}91438$
statt $13{,}91448$; ebenso sind die letzten Stellen im Beispiel Seite 36 rechter Hand und
an andern Orten unsicher. Da aber diese Differenzen überhaupt innerhalb der
Genauigkeitsgrenzen der Rechnung liegen, so wurde in allen solchen Fällen von einer
Umänderung Abstand genommen; das Gleiche gilt von allen sonst aufgefundenen unerheblichen
Differenzen in den letzten Decimalen.

Die Stellen, bei denen eine Verbesserung vorgenommen wurde, sind die folgenden; hiebei
sind aber die bereits in der deutschen Ausgabe (»Theorie der Bewegung der Himmelskörper
etc.«, von C.\,F. \textsc{Gauss}, ins Deutsche übertragen von C. \textsc{Haase}, Hannover 1865) angegebenen,
ebenso wie alle rein orthographischen und grammatikalischen Textänderungen, in der Regel
nicht erwähnt, um das Verzeichniss nicht übermässig lang zu gestalten; die Druckfehler in
den Tafeln sind jedoch vollständig aufgeführt worden. Ein hinzugesetztes G. bedeutet, dass
\textsc{Gauss} selbst den betreffenden Fehler angezeigt hat:

\begingroup
\GaussNewcommand{\BM}[2]{\parbox[c]{#1}{\centering\strut #2\strut}}
\GaussNewcommand{\BN}[1]{\parbox[c]{90pt}{\raggedright\strut #1\strut}}
\GaussNewcommand{\BS}[1]{

\end{landscape}

Die Verbesserung einer Reihe anderer Unrichtigkeiten ist unterlassen worden, weil dann sämmtliche folgende Zahlen hätten geändert werden müssen; vielmehr ist in solchen Fällen nur die Richtigkeit der weitern Rechnung unter Annahme der unverbesserten Werthe controllirt worden; es sind dies die folgenden Stellen:

\begin{landscape}
\fontsize{10}{12.5}\selectfont
%
\end{landscape}\endgroup

\hypertarget{orig-native-291-remarks}{}\pdfbookmark[1]{Bemerkungen: Einzelbemerkungen}{orig-bemerkungen-remarks}
Zu Seite 45, Zeile 1 findet sich eine Notiz von \textsc{Gauss} in seinem Handexemplar,
wonach dort $\omega'$ statt $\omega$ stehen soll; indessen ist $\omega$ richtig, falls in
Gleichung XI., Art. 22, nur das zweite Glied mit Hülfe hyperbolischer Logarithmen berechnet
wird, das erste ($e\operatorname{tang} F$) aber durch briggische; $\omega'$ muss stehen,  wenn \textls[150]{beide}
Glieder mit hyperbolischen Logarithmen berechnet werden; dann muss aber $\lambda$ im
Nenner fortfallen.

Zu den numerischen Beispielen ist im Speciellen folgendes zu bemerken: Auf den Planeten
\textls[150]{Juno} beziehen sich ausser Art. 150---155 auch die Zahlen in den Art. 10, 13, 14, 51,
63---65, 69, 77, 87\,I, 97\,I und die Berechnung des Sonnenorts Art. 73; auf den Planeten
\textls[150]{Pallas} ausser Art. 156---157 auch Art. 56 und 58 und die Berechnung des Sonnenorts
Art. 70; auf den Planeten \textls[150]{Ceres} ausser Art. 159 auch Art. 87\,II, 97\,II. Ausserdem stehen
im Zusammenhang die Beispiele in den Art. 38, 43, 97\,III für eine Ellipse mit grosser
Excentricität, und Art. 23, 24, 26, 46, 105 für eine Hyperbel.

Zu Art. 150---155: Die Beobachtungen der Juno teilt \textsc{Maskelyne} in einem Brief an
\textsc{Gauss} vom 8. Mai 1805 mit. Die Sonnenörter, sowie die Nutation und die Schiefe der
Ekliptik hat \textsc{Gauss} aus den \textsc{Zach}schen Sonnentafeln entnommen; auf eine
genaue Controlle derselben (Seite 195, Zeile 8---10) wurde verzichtet, da ihre strenge
Richtigkeit für die Durchführung der Beispiele unwesentlich ist und sie mit Rücksicht auf
die weitere Rechnung auch nicht hätten geändert werden können; doch ist Seite 195, Zeile 8
im ersten Sonnenort $53''{,}72$ in $53''{,}71$ verwandelt worden, um das Folgende hiemit zur
Übereinstimmung zu bringen. Die Werthe der Constanten, welche \textsc{Gauss} zur Reduction
der Beobachtungen benutzt hat, sind
\[
\begin{aligned}
\text{Präcession}&=50''{,}11\\
\text{Aberration}&=20''{,}00\\
\text{Längendifferenz Paris-Greenwich}&=9^{\mathrm m}20^{\mathrm s}{,}8.
\end{aligned}
\]

Die Werthe für die Elemente (Seite 204) ergaben sich bei der Controllrechnung theilweise
etwas abweichend; die Genauigkeitsgrenze, innerhalb welcher sie überhaupt zu bestimmen
sind, hängt von der Schärfe ab, mit der die Grösse $x = \sin\tfrac12 g^2$ bekannt ist. In
der ersten Hypothese wurde bei der \SourceLeaf{292}Controllrechnung gefunden
\[
\tfrac12 g = 1^0 34' 10''{,}046 \qquad x = 0{,}000\,7501\,446
\]
und hieraus ergab sich:
\[
\begin{aligned}
\text{Epoche} &= 42^0 12' 39''{,}89 \\
\text{mittl. Bewegung} &= 823''{,}4987 \\
\text{Perihel} &= 52^0 41' 13''{,}24 \\
\varphi &= 14\ 24\ 28{,}58 \\
\text{Logarithm. der halben grossen Axe} &= 0{,}422\,8958 \\
\text{Aufsteigender Knoten} &= 171^0 5' 48''{,}84 \\
\text{Neigung} &= 13^0 2' 37''{,}50.
\end{aligned}
\]

Die von \textsc{Gauss} angegebenen Werthe scheinen auf der Annahme
\[
\tfrac12 g = 1^0 34' 10''{,}056 \qquad x = 0{,}000\,7501\,474
\]
zu beruhen. Die Differenzen liegen also unterhalb der zu erreichenden Genauigkeitsgrenze.
In der zweiten Hypothese wurden sie noch geringer gefunden, in der dritten ergaben sich
genau die \textsc{Gauss}schen Werthe, abgesehen von den im Fehlerverzeichniss vermerkten
Stellen.

Zu Art. 156---157. Die Declination der dritten Beobachtung der Pallas ist in
\textsc{Zach}s Monatlicher Correspondenz a.\,a.\,O. zu $-28^0 38' 8''{,}3$ angegeben; die
Sonnenörter Seite 205, Zeile 5---7 von unten sind nicht controllirt. Die Nutation hat
\textsc{Gauss} vermuthlich nach seinen eigenen Tafeln gerechnet, und zwar nicht nach den in
der Monatlichen Correspondenz (s. Band VI, Seite 123) abgedruckten, sondern nach
handschriftlich in ein Handbuch (B\,b) eingetragenen, die als Vorarbeit von den gedruckten
sich nur durch andere Werthe der Constanten unterscheiden; die Nutation fand sich richtig
bis auf den dritten Werth ($13''{,}68$ statt $12''{,}20$), die Aberration mit dem Werth der
Constanten $20''{,}00$ gerechnet, bis auf den dritten und vierten ($21''{,}51$ und $1''{,}63$ statt
$23''{,}68$ und $1''{,}31$). Die Präcession hat \textsc{Gauss} mit den Werthen $m = 45''{,}93$,
$n = 20''{,}02$ gerechnet; hier differirt der dritte Ort ($2''{,}55$ statt $2''{,}25$). Diese
Differenzen haben beim Abdruck nur theilweise berücksichtigt werden können, vgl. das
Fehlerverzeichniss.

Die Elemente Seite 211 fanden sich z.\,Th. auch etwas abweichend, aber innerhalb der
Genauigkeitsgrenze der ganzen Rechnung, z.\,B. Perihel vom Knoten: $323^0 44' 56''{,}64$.

Zu Art. 159. Die Beobachtungszeit des ersten Orts der Ceres ist im Briefe \textsc{Olbers}
an \textsc{Gauss} vom 8. September 1805 zu $13^{\mathrm h} 8^{\mathrm m} 47^{\mathrm s}$
angegeben; der Reduction sind die Längendifferenzen Bremen-Paris $= 25^{\mathrm m}
51^{\mathrm s}$, Göttingen-Paris $= 30^{\mathrm m} 21^{\mathrm s}$, Lilienthal-Paris $=
26^{\mathrm m} 14^{\mathrm s}$ zum Grunde gelegt, welche in \textsc{Zach}, Tabulae motuum
Solis, Supplementum, Gotha 1804, mitgetheilt sind. Seite 213 Zeile 8---11 sind die Werthe
für Schiefe der Ekliptik, Präcession und Nutation und Zeile 9 u. 8 von unten die
Sonnenörter keiner Controlle unterworfen worden. Seite 214 haben sich in den
Zahlenangaben für Hypothese II grössere Unrichtigkeiten herausgestellt, die nur zum Theil
verbessert werden konnten. Die Werthe von $\omega+\sigma$, $\log Qc\sin\omega$ und $z$
sind verbessert worden; der darauf folgende Werth von $r'$ ergibt sich dann auch so, wie
\textsc{Gauss} ihn angibt, ist also wahrscheinlich mit dem eingesetzten richtigen Werthe
von $z$ gerechnet; dagegen ist von hier ab die weitere Rechnung mit dem unrichtigen
Werthe der alten Ausgabe ($z = 7^0 2' 32''{,}870$) richtig weitergeführt Seite 215 ist die
Rechnung bis zum $\log r' = 0{,}413\,2817$ richtig; von hier ab aber scheint
\textsc{Gauss} mit den unrichtigen Werthen $\log\dfrac{n'r'}{n} = 0{,}662\,0412$ (statt
$0{,}662\,0380$) und $\log\dfrac{n'r'}{n''} = 0{,}636\,4081$ (statt $0{,}636\,4049$)
gerechnet zu haben, denen die weitere Rechnung richtig entspricht. Auch die Werthe für die
wahren Anomalien, den Winkel $\varphi$ und die halbe grosse Axe Seite 215, Zeile 11, 10,
5, 4 v. unten ergaben sich bei der Nachrechnung etwas abweichend, sowohl mit Anwendung des
in der alten Ausgabe Art. 97 gegebenen
\SourceLeaf{293}
Werthes $x = 0{,}065\,29078$, als auch des verbesserten $x = 0{,}065\,29076$; den von
\textsc{Gauss} angegebenen Werthen würde $g = 29^0 36' 31''{,}975$ ($x = 0{,}065\,290798$)
entsprechen.

Zu Art. 171. In der ersten Beobachtung der \textls[150]{Vesta} gibt \textsc{Olbers} im Briefe an
\textsc{Gauss} vom 5. April 1807 die Rectascension zu $183^0 52' 37''$ an. Seite 231 sind
die Sonnenörter Zeile 12---15, sowie die Ableitung der Zahlen ebenda Zeile 9---6 v. unten
aus den Beobachtungen nicht controllirt. Seite 235 scheinen die Werthe der Elemente mit
Hülfe von $g = 23^0 34' 22''{,}34$ ($x = 0{,}041\,7240$) gerechnet zu sein. Die Zahlen Seite
235, Zeile 7 bis 2 v. unten wurden ebenfalls nicht controllirt.

Alle handschriftlichen Bemerkungen, welche \textsc{Gauss} in sein Handexemplar der
Theoria motus eingetragen hat, sind als Fussnoten eingefügt und zwar Seite 20, 30, 52,
53, 56, 65, 66, 80, 117---118, 120, 144, 145, 183, 226, 242, 249, 251, 270, wobei in der
Notiz Seite 118, letzte Zeile, $\dfrac{17420}{729}$ in $\dfrac{15420}{729} =
\dfrac{5120}{243}$ und Seite 185, Zeile 7 v. unten $-3 \pm \BareRoot{(9-16\operatorname{cotang} A^2)}$ in
$-3\operatorname{cotang} A \pm \BareRoot{(9\operatorname{cotang} A^2-16)}$ verbessert worden ist. Die Entwickelung des
Ausdrucks in der Fussnote S. 270 gibt $y = 1 + \dfrac{10}{9}h + \dfrac{110}{81}hh +
\cdots$; es ist also vermuthlich (vgl. S. 118) ein Zeichenfehler begangen worden, und
sollte etwa heissen: $y = \left(1+\dfrac{32}{9}h\right)^{\frac{5}{16}}$. Zu Seite 144
vgl. die Bemerkungen über \textsc{Ivory}s Methode zur Cometenbahnbestimmung im Briefe
\textsc{Gauss} an \textsc{Olbers} vom 31. December 1814.

Ferner mag Folgendes bemerkt werden:

Zu Art. 32\,IV: Der Maximalfehler in der wahren Anomalie tritt für den Werth von $v$ ein,
der sich aus der Gleichung $\cos v + e\cos 2v = 0$ oder $\cos v = \dfrac1e\left\{
-\tfrac14 + \BareRoot{\left(\tfrac1{16}+\tfrac12 ee\right)}\right\}$ bestimmt; für alle auf
Seite 43 angegebenen Werthe von $e$ ist $v$ ungefähr gleich $60^0$.

Zu Art. 32\,VII: In der Hyperbel tritt der Maximalfehler für $F$ ein, wenn $\cos F +
\tfrac13\sin 2F - e\cos 2F = 0$. Die der Tabelle auf Seite 44 entsprechenden Werthe von
$F$ sind:

\begin{center}
\begin{tabular}{c|c}
$e$ & $F$ \\
\hline
$1{,}3$ & $14^0 46'$ \\
$1{,}2$ & $11\ 16$ \\
$1{,}1$ & $6\ 41$ \\
$1{,}05$ & $3\ 44$ \\
$1{,}01$ & $0\ 50$ \\
$1{,}001$ & $0\ 5$ \\
\end{tabular}
\end{center}

Zu Art. 36. Der Maximalfehler in der Ellipse tritt ein für $1-2ee+e\cos E = 0$, in der
Hyperbel für $ee(1+6\sin F)+e(\cos F-3\operatorname{tang} F) = 2+3\sin F$; die zu den Seite 48
gegebenen Tabellen gehörigen Werthe von $e$ sind also die folgenden:

\begin{center}
\begin{minipage}[t]{.42\linewidth}\centering
Ellipse:\par\smallskip
\begin{tabular}{c|c}
$E$ & $e$ \\
\hline
$10^0$ & $0{,}99494$ \\
$20$ & $0{,}98003$ \\
$30$ & $0{,}95602$ \\
$40$ & $0{,}92409$ \\
$50$ & $0{,}88583$ \\
$60$ & $0{,}83534$ \\
\end{tabular}
\end{minipage}\hfill
\begin{minipage}[t]{.42\linewidth}\centering
Hyperbel:\par\smallskip
\begin{tabular}{c|c}
$F$ & $e$ \\
\hline
$10^0$ & $1{,}00508$ \\
$20$ & $1{,}02094$ \\
$30$ & $1{,}04993$ \\
$40$ & $1{,}09754$ \\
$50$ & $1{,}17671$ \\
$60$ & $1{,}32007$ \\
$70$ & $1{,}63435$ \\
\end{tabular}
\end{minipage}
\end{center}
\SourceLeaf{294}
\textsc{Gauss}’ Vorarbeiten zur Theoria motus finden sich hauptsächlich in den mit B\,b, B\,c, B\,d bezeichneten Handbüchern, die Tafeln im Handbuch B\,b S. 30, 31, 35. Zur Entstehung des Manuskriptes und für die Vorbereitungen zur Drucklegung vergleiche man den Briefwechsel mit \textsc{Olbers} (W. \textsc{Olbers}, sein Leben und seine Werke, herausgegeben von C. \textsc{Schilling}, Band II).

\begin{flushright}
\textsc{Brendel}.
\end{flushright}

\begin{center}
\rule{0.3\linewidth}{0.4pt}
\end{center}

\clearpage
\thispagestyle{empty}
\SourceLeaf{295}\pdfbookmark[0]{Zusätze zur Theoria motus}{orig-zusaetze-title}\hypertarget{orig-zusaetze-title}{}\zlabel{orig-zusaetze-title}
\vspace*{1.6in}
\begin{center}
{\LARGE ZUSÄTZE\par}
\bigskip
{\large ZUR\par}
\bigskip
{\large THEORIA MOTUS CORPORUM COELESTIUM\par}
\bigskip
{\large UND\par}
\bigskip
{\Large ANDERE NACHTRÄGE\par}
\medskip
{\large ZUR ELLIPTISCHEN BEWEGUNG.\par}
\end{center}
\clearpage
\SourceLeaf{297}\pdfbookmark[0]{Nachlass und Veröffentlichungen}{orig-nachlass-veroeffentlichungen}\hypertarget{orig-nachlass-veroeffentlichungen}{}\zlabel{orig-nachlass-veroeffentlichungen}
\begin{center}
{\large NACHLASS UND VERÖFFENTLICHUNGEN.\par}
\bigskip
\pdfbookmark[1]{1. Zu Art. 7.}{orig-zusatz-001}[1. Zu Art. 7.]
\medskip

Genäherte Formeln für die grösste Mittelpunktsgleichung.
\end{center}
\[
e=\sin\varphi
\]
\[
\begin{aligned}
\mathrm{I.}\quad &[v-M=]\ \varphi+e+\frac{3}{8}(\varphi-e),\\
&\text{gibt: }2e+\frac{11}{48}e^3+\frac{33}{320}e^5,\\
&\text{Fehler: }-\frac{71}{5120}e^5.
\end{aligned}
\]
\[
\begin{aligned}
\mathrm{II.}\quad &[v-M=]\ e+2\operatorname{arc}\sin\BareRoot{(\sin\frac{1}{2}\varphi\operatorname{tang}\frac{1}{2}\varphi)},\\
&\text{gibt: }2e+\frac{11}{48}e^3+\frac{297}{2560}e^5;\\
&\text{Fehler: }-\frac{5}{5120}e^5.
\end{aligned}
\]
\begin{center}\rule{.3\linewidth}{.4pt}\end{center}

\needspace{10\baselineskip}
\begin{center}
\pdfbookmark[1]{2. Zu Art. 53. Projection einer Planetenbahn auf die Ekliptik.}{orig-zusatz-002}
[2. Zu Art. 53.]
\medskip

Projection einer Planetenbahn auf die Ekliptik.
\end{center}
\noindent \(e,\varphi,a,i,\AscendingNode,E\) in gewöhnlicher Bedeutung\\
\(\tilde\omega\) Perihel\\
\(g=\tilde\omega-\AscendingNode\)\\
\(\lambda\) hel[iocentrische] L[än]ge\\
\(\rho\) curtirter Abstand [von der Sonne].

[Für die rechtwinkligen Coordinaten in der Ebene der Ekliptik, gezählt von der Knotenlinie als Abscissenlinie hat man nach Art. 53 und 58 der Theoria motus corporum coelestium]
\[
\begin{aligned}
\text{[1]}\quad &a\cos g(\cos E-e)-a\cos\varphi\sin g\sin E\\
&\qquad=\rho\cos(\lambda-\AscendingNode)\\
&a\cos i\sin g(\cos E-e)+a\cos\varphi\cos i\cos g\sin E\\
&\qquad=\rho\sin(\lambda-\AscendingNode).
\end{aligned}
\]

[Man setze
\[
[2]\quad\begin{aligned}
a\cos g&=\alpha\cos\varepsilon\cos\gamma-\beta\sin\varepsilon\sin\gamma\\
a\cos\varphi\sin g&=\alpha\sin\varepsilon\cos\gamma+\beta\cos\varepsilon\sin\gamma\\
a\cos i\sin g&=\alpha\cos\varepsilon\sin\gamma+\beta\sin\varepsilon\cos\gamma\\
a\cos\varphi\cos i\cos g&=-\alpha\sin\varepsilon\sin\gamma+\beta\cos\varepsilon\cos\gamma,]
\end{aligned}
\]
\SourceLeaf{298}man bestimme [also] \(\alpha,\beta,\gamma,\varepsilon\) durch die Gleichungen
\[
[3]\quad\begin{aligned}
a(1-\cos\varphi\cos i)\cos g&=(\alpha-\beta)\cos(\gamma-\varepsilon)\\
a(\cos i-\cos\varphi)\sin g&=(\alpha-\beta)\sin(\gamma-\varepsilon)\\
a(1+\cos\varphi\cos i)\cos g&=(\alpha+\beta)\cos(\gamma+\varepsilon)\\
a(\cos i+\cos\varphi)\sin g&=(\alpha+\beta)\sin(\gamma+\varepsilon),
\end{aligned}
\]
[so wird
\[
\begin{aligned}
&\alpha(\cos(E+\varepsilon)-e\cos\varepsilon)\cos\gamma\\
&\qquad-\beta(\sin(E+\varepsilon)-e\sin\varepsilon)\sin\gamma
=\rho\cos(\lambda-\AscendingNode)\\
&\alpha(\cos(E+\varepsilon)-e\cos\varepsilon)\sin\gamma\\
&\qquad+\beta(\sin(E+\varepsilon)-e\sin\varepsilon)\cos\gamma
=\rho\sin(\lambda-\AscendingNode)
\end{aligned}
\]
oder]
\[
[4]\quad\begin{aligned}
\alpha\cos(E+\varepsilon)-\alpha e\cos\varepsilon&=\rho\cos(\lambda-\gamma-\AscendingNode)\\
\beta\sin(E+\varepsilon)-\beta e\sin\varepsilon&=\rho\sin(\lambda-\gamma-\AscendingNode).
\end{aligned}
\]

Hier sind \(\alpha,\beta\) die beiden halben Hauptaxen der Projectionsellipse;
\(-\alpha e\cos\varepsilon,-\beta e\sin\varepsilon\) die Coordinaten des Mittelpunkts,
[\(\rho\cos(\lambda-\gamma-\AscendingNode),\allowbreak\rho\sin(\lambda-\gamma-\AscendingNode)\) die rechtwinkligen Coordinaten des Planeten,] die [durch die Sonne zur] Axe \(2\alpha\) [gezogene Parallele] als Abscissenlinie angenommen; \(\gamma+\AscendingNode\) deren Neigung gegen die Äquinoctiallinie.

Bei der Berechnung kann man noch folgende Hülfsgrössen einführen:
\[
\cos i=\operatorname{tang}k,\qquad
\cos\varphi=\operatorname{tang}l,\qquad
\frac{a}{\cos k\cos l}=c;
\]
alsdann ist
\[
[5]\quad\begin{aligned}
a(1-\cos\varphi\cos i)&=c\cos(k+l)\\
a(\cos i-\cos\varphi)&=c\sin(k-l)\\
a(1+\cos\varphi\cos i)&=c\cos(k-l)\\
a(\cos i+\cos\varphi)&=c\sin(k+l).
\end{aligned}
\]

Beispiel. Juno. Elemente für 1810.
\[
\begin{aligned}
\varphi&=14^0\,45'\,35''\\
\log a&=0{,}42648\\
\text{mot. diu. trop.}&=813''{,}5165\quad\text{sid.}=813''{,}379\\
i&=13^0\,4'\,12''\\
\AscendingNode&=171\quad7\quad48\\
\tilde\omega&=53\quad10\quad52
\end{aligned}
\]
\[
\begin{gathered}
\text{Epoche [der mittl. Länge] }1810=95^0\,33'\,50'',\\
g=242^0\,3'\,4''
\end{gathered}
\]
\SourceLeaf{299}
\[

\]

[Man kann also die heliocentrischen Coordinaten jetzt nach der Formel
\[
\begin{aligned}
&\rho\cos(\lambda-28^0\,38'\,2'')\\
&\qquad=-0{,}60923+(0{,}41974)\cos(E+24^0\,32'\,12'')\\
&\rho\sin(\lambda-28\quad38\quad2)\\
&\qquad=-0{,}27022+(0{,}40725)\sin(E+24\quad32\quad12)
\end{aligned}
\]
berechnen, sobald nur die excentrische Anomalie bekannt ist.

Die Zahlen in Parenthese bedeuten Logarithmen.]
\begin{center}\rule{.3\linewidth}{.4pt}\end{center}

Die Hauptmomente der Auflösung der umgekehrten Aufgabe: aus der Projection einer Planetenbahn und ihres Brennpunkts, jene selbst zu finden, sind folgende:

\SourceLeaf{300}Es sei \(\alpha\) die halbe grosse, \(\beta\) die halbe kleine Axe der Projectionsellipse; ferner, vom Mittelpunkt der Ellipse an gerechnet, gegen eine willkürliche Abscissenlinie
\begin{center}
\begin{tabular}{@{}lcl@{}}
\(P\)&.\ .\ .\ .&Richtung von \(\alpha\)\\
\(Q\)&.\ .\ .\ .&\begin{minipage}[t]{.75\linewidth}Richtung der Linie zum Brennpunkte, deren Grösse \(=\delta\).\end{minipage}
\end{tabular}
\end{center}

Man setze
\[
[6]\quad\operatorname{tang}(R-P)\,.\,\operatorname{tang}(Q-P)
=-\frac{\beta\beta}{\alpha\alpha}\mathpunct{\raisebox{.45ex}{,}}
\]
[so dass also \(R\) die Richtung des zur Linie zum Brennpunkt conjugirten Durchmessers ist; wenn \(q\) den durch den Brennpunkt gehenden Halbmesser und \(r\) den ihm conjugirten bezeichnet, so ist]
\[
[7]\quad\begin{aligned}
\BareRoot{\left\{\frac{\cos(Q-P)^2}{\alpha\alpha}+
\frac{\sin(Q-P)^2}{\beta\beta}\right\}}&=\frac{1}{q}\\
\BareRoot{\left\{\frac{\cos(R-P)^2}{\alpha\alpha}+
\frac{\sin(R-P)^2}{\beta\beta}\right\}}&=\frac{1}{r}\mathpunct{\raisebox{.45ex}{,}}
\end{aligned}
\]
also
\[
[8]\quad\frac{qq}{rr}=-\frac{\sin2(R-P)}{\sin2(Q-P)}\mathpunct{\cdot}
\]

[Die Excentricität der Ellipse ist]
\[
[9]\quad e=\frac{\delta}{q}\mathpunct{\cdot}
\]

[Durch Einführung des auch im vorigen benutzten Winkels \(\varepsilon\), welcher die zum Radius Vector \(q\) gehörige excentrische Anomalie in der Projectionsellipse darstellt, lassen sich die Endpunkte der conjugirten Radii Vectores \(q\) und \(r\) in rechtwinkligen Coordinaten, jetzt bezogen auf die Axe \(2\alpha\) als Abscissenlinie, wie folgt, ausdrücken:
\[
\begin{aligned}
q\cos(Q-P)&=\alpha\cos\varepsilon,&
r\cos(R-P)&=-\alpha\sin\varepsilon,\\
q\sin(Q-P)&=\beta\sin\varepsilon,&
r\sin(R-P)&=\beta\cos\varepsilon;
\end{aligned}
\]
leitet man aus diesen die rechtwinkligen Coordinaten, bezogen auf die Knotenlinie als Abscissenlinie ab, indem man um den Winkel \(\gamma=P-\AscendingNode\) dreht, so hat man mit Rücksicht auf die Gleichungen 2:]
\[
[10]\quad\begin{aligned}
q\cos(Q-\AscendingNode)&=a\cos g,\\
\frac{r}{\BareRoot{(1-ee)}}\cos(R-\AscendingNode)&=-a\sin g\\
q\sin(Q-\AscendingNode)&=a\cos i\sin g,\\
\frac{r}{\BareRoot{(1-ee)}}\sin(R-\AscendingNode)&=a\cos i\cos g,
\end{aligned}
\]
\SourceLeaf{301}[woraus man leicht ableitet]
\[
[11]\quad\frac{qq}{rr}(1-ee)
=-\frac{\sin2(R-\AscendingNode)}{\sin2(Q-\AscendingNode)}\mathpunct{\cdot}
\]

[Ferner findet sich]
\[
[12]\quad\begin{aligned}
qq+\frac{rr}{1-ee}&=aa(1+\cos i^2)\\
\frac{qr}{\BareRoot{(1-ee)}}\sin(R-Q)&=aa\cos i\\
\frac{qr}{\BareRoot{(1-ee)}}\cos(R-Q)&=-\tfrac{1}{2}aa\sin i^2\sin2g\\
qq-\frac{rr}{1-ee}&=aa\sin i^2\cos2g.
\end{aligned}
\]

[In ähnlicher Weise leitet man ab
\[
\begin{aligned}
\frac{qr}{\BareRoot{(1-ee)}}\cos(Q+R-2\AscendingNode)
&=-\tfrac{1}{2}aa(1+\cos i^2)\sin2g\\
\frac{qr}{\BareRoot{(1-ee)}}\sin(Q+R-2\AscendingNode)
&=aa\cos i\cos2g,
\end{aligned}
\]
also mit Rücksicht auf die Gleichungen 12:]
\[
[13]\quad\begin{aligned}
&aa\sin i^2\cos(Q+R-2\AscendingNode)\\
&\qquad=\left(qq+\frac{rr}{1-ee}\right)\cos(R-Q)\\
&aa\sin i^2\sin(Q+R-2\AscendingNode)\\
&\qquad=\left(qq-\frac{rr}{1-ee}\right)\sin(R-Q).
\end{aligned}
\]

[Die abgeleiteten Gleichungen enthalten alles nöthige zur Lösung der Aufgabe und können auf mannigfaltige Weise benutzt werden; sind \(\alpha,\beta,P,Q,\delta\) gegeben, so kann man z.\,B. \(R\) aus 6, \(q\) und \(r\) aus 7, \(e\) aus 9 bestimmen; sodann finden sich \(\AscendingNode,a,i,g\) aus 13 und 10. Die Lage der Abscissenlinie, von der die Richtungen \(P,Q,R,\AscendingNode\) gerechnet werden, bleibt vollkommen willkürlich.]
\begin{center}\rule{.3\linewidth}{.4pt}\end{center}

\needspace{9\baselineskip}
\begin{center}
\pdfbookmark[1]{3. Zu Art. 70.}{orig-zusatz-003}
[3. Zu Art. 70.]
\end{center}
Da in den Gleichungen Art. 62 der Winkel \(N\) willkürlich ist, so setze man \(N=\lambda\); dadurch werden jene, wegen \(r'=r\cos\beta\), \(R'=R\cos B\), \(\Delta'=\Delta\cos b\):
\[
\begin{aligned}
1)\quad&r\cos\beta-R\cos B\cos(L-\lambda)=\Delta\cos b\cos(l-\lambda)\\
2)\quad&R\cos B\sin(\lambda-L)=\Delta\cos b\sin(l-\lambda)\\
3)\quad&r\sin\beta-R\sin B=\Delta\sin b.
\end{aligned}
\]

\SourceLeaf{302}Aus 2 und 3 folgt
\[
\operatorname{tang}(l-\lambda)=\frac{R\cos B\sin(\lambda-L)}{r\cos\beta-R\cos B\cos(\lambda-L)}\,\mathpunct{\vcenter{\hbox{\rule{.45em}{.35pt}}}}
\]
oder näherungsweise
\[
4)\quad l-\lambda=\frac{R\cos B\sin(\lambda-L)}{r\cos\beta}\mathpunct{\cdot}
\]

Ferner folgt aus 1 und 3
\[
\begin{aligned}
&R\cos B\sin\beta\cos(\lambda-L)-R\sin B\cos\beta\\
&\qquad=\Delta(\sin b\cos\beta-\cos b\sin\beta\cos(l-\lambda))
\end{aligned}
\]
oder
\[
\begin{aligned}
5)\quad&\frac{R\cos B\cos\beta(\operatorname{tang}\beta\cos(\lambda-L)-\operatorname{tang}B)}{r}\\
&\qquad=\frac{\Delta}{r}(\sin(b-\beta)+2\cos b\sin\beta\sin\tfrac12(l-\lambda)^2)
\end{aligned}
\]
oder näherungsweise
\[
=b-\beta.
\]
\begin{center}\rule{.18\textwidth}{.35pt}\end{center}

\needspace{12\baselineskip}
\begin{center}
\pdfbookmark[1]{4. Zu Art. 76–77.}{orig-zusatz-004}
[4. Zu Art. 76–77.]\par
Allgemeine Differentialformeln für die geocentrischen Örter der Planeten.
\end{center}
\noindent
\(l\) geocentrische Länge des Planeten,\\
\hfill \(l-\AscendingNode=\eta\)\\
\(L\) heliocentrische Länge der Erde\\
\(u\) Argument der Breite\\
\(b\) geocentrische Breite\\{}
[\(v\) wahre Anomalie\\
\(\tilde\omega\) Länge des Perihels\\
\(\DailyMotionSign\) mittlere tägliche Bewegung\\
Ep. mittlere Länge für die Epoche\\
\(n\) seit der Epoche verflossene Zeit in Tagen.]
\[
\begin{aligned}
1.\quad&a\operatorname{tang}\varphi\sin v=\alpha=\left(\frac{\mathrm{d}r}{\mathrm{d}M}\right)\\
2.\quad&-a\cos\varphi\cos v=\alpha'=\left(\frac{\mathrm{d}r}{\mathrm{d}\varphi}\right)\\
3.\quad&\frac{aa\cos\varphi}{rr}=\beta=\left(\frac{\mathrm{d}v}{\mathrm{d}M}\right)\\
4.\quad&\frac{aa\sin E}{rr}(2-ee-e\cos E)=\beta'=\left(\frac{\mathrm{d}v}{\mathrm{d}\varphi}\right)
\end{aligned}
\]
\[
5.\quad\frac{\operatorname{tang}\eta}{\cos i}=\operatorname{tang}M
\]
\[
\begin{aligned}
6.\quad&\sin\eta\operatorname{tang}i=\operatorname{tang}N;\\
&\cos N=\frac{\cos M}{\cos\eta}\mathpunct{\raisebox{.45ex}{,}}\quad\sin N=\sin M\sin i
\end{aligned}
\]
\[
\begin{aligned}
7.\quad&\frac{\operatorname{tang}(M-u)}{\cos\eta\sin i}=\operatorname{tang}P\\
8.\quad&\frac{R}{\Delta'}\sin(L-l)=x
\end{aligned}
\]
\SourceLeaf{303}
\[
\begin{aligned}
9.\quad&\frac{x}{r}=A=\left(\frac{\mathrm{d}l}{\mathrm{d}r}\right)\\
10.\quad&-x\operatorname{cotang}(M-u)=B=\left(\frac{\mathrm{d}l}{\mathrm{d}u}\right)\\
11.\quad&-\cos\eta\operatorname{tang}b=C=\left(\frac{\mathrm{d}l}{\mathrm{d}i}\right)\\
12.\quad&\frac{R}{\Delta'}\cos(L-l)=y\\
13.\quad&1+y=D=\left(\frac{\mathrm{d}l}{\mathrm{d}\AscendingNode}\right)
\end{aligned}
\]
\[
\begin{aligned}
14.\quad&-\frac{y\sin b\cos b}{r}=A'=\left(\frac{\mathrm{d}b}{\mathrm{d}r}\right)\\
15.\quad&\frac{r\sin(M-u)\cos(N-b-P)}{\Delta\sin P}=B'=\left(\frac{\mathrm{d}b}{\mathrm{d}u}\right)\\
16.\quad&\frac{r\sin u\cos i\cos(N-b)}{\Delta\cos N}=C'=\left(\frac{\mathrm{d}b}{\mathrm{d}i}\right)\\
17.\quad&x\sin b\cos b=D'=\left(\frac{\mathrm{d}b}{\mathrm{d}\AscendingNode}\right)
\end{aligned}
\]
\[
\begin{aligned}
18.\quad&A\alpha+B\beta=E\\
19.\quad&A'\alpha+B'\beta=E'\\
20.\quad&A\alpha'+B\beta'=F\\
21.\quad&A'\alpha'+B'\beta'=F'
\end{aligned}
\]
\[
\begin{aligned}
\mathrm{d}l={}&E\,\mathrm{d}\mathrm{Ep.}+\left(nE-\frac{2rA}{3\DailyMotionSign}\right)\mathrm{d}\DailyMotionSign+(B-E)\,\mathrm{d}\tilde\omega\\
&+F\,\mathrm{d}\varphi+C\,\mathrm{d}i+(D-B)\,\mathrm{d}\AscendingNode
\end{aligned}
\]
\[
\begin{aligned}
\mathrm{d}b={}&E'\,\mathrm{d}\mathrm{Ep.}+\left(nE'-\frac{2rA'}{3\DailyMotionSign}\right)\mathrm{d}\DailyMotionSign+(B'-E')\,\mathrm{d}\tilde\omega\\
&+F'\,\mathrm{d}\varphi+C'\,\mathrm{d}i+(D'-B')\,\mathrm{d}\AscendingNode.
\end{aligned}
\]
\begin{center}\rule{.18\textwidth}{.35pt}\end{center}

\needspace{9\baselineskip}
\begin{center}
\pdfbookmark[1]{5. Zu Art. 78 II.}{orig-zusatz-005}
[5. Zu Art. 78 II.]
\end{center}
Directe Auflösung der Gleichungen
\[
\begin{aligned}
1)\quad&\sin(P-A)=k\sin(Q-B)\\
2)\quad&\sin(P-A')=k'\sin(Q-B')
\end{aligned}
\]
[wo \(A,A',B,B',k,k'\) gegebene Grössen und \(P,Q\) zu bestimmen sind].

Es folgt daraus
\[
\begin{aligned}
\operatorname{tang}\tfrac12(P+Q-A-B)&=\frac{k+1}{k-1}\operatorname{tang}\tfrac12(P-Q-A+B)\\
\operatorname{tang}\tfrac12(P+Q-A'-B')&=\frac{k'+1}{k'-1}\operatorname{tang}\tfrac12(P-Q-A'+B')
\end{aligned}
\]
oder wenn wir
\[
\begin{aligned}
\tfrac12(P+Q-A-B)&=x, &\tfrac12(P-Q-A+B)&=y\\
\tfrac12(A+B-A'-B')&=\alpha, &\tfrac12(A-B-A'+B')&=\beta\\
\frac{k+1}{k-1}&=m, &\frac{k'+1}{k'-1}&=n
\end{aligned}
\]
setzen:
\[
\begin{aligned}
3)\quad&\operatorname{tang}x=m\operatorname{tang}y\\
4)\quad&\operatorname{tang}(x+\alpha)=n\operatorname{tang}(y+\beta)
\end{aligned}
\]
\SourceLeaf{304}
oder in imaginärer Form
\[
\frac{e^{ix}-e^{-ix}}{e^{ix}+e^{-ix}}=m\frac{e^{iy}-e^{-iy}}{e^{iy}+e^{-iy}}
\]
[und analog für Gleichung 4] oder
\[
e^{2ix}=\frac{(1+m)e^{iy}+(1-m)e^{-iy}}{(1-m)e^{iy}+(1+m)e^{-iy}}
\]
und
\[
e^{2i(x+\alpha)}=\frac{(1+n)e^{i(y+\beta)}+(1-n)e^{-i(y+\beta)}}{(1-n)e^{i(y+\beta)}+(1+n)e^{-i(y+\beta)}}\mathpunct{\raisebox{.45ex}{;}}
\]
folglich
\[
\begin{aligned}
&\bigl((1+m)e^{iy}+(1-m)e^{-iy}\bigr)\bigl((1-n)e^{i(y+\beta)}+(1+n)e^{-i(y+\beta)}\bigr)e^{i\alpha}\\
={}&\bigl((1-m)e^{iy}+(1+m)e^{-iy}\bigr)\bigl((1+n)e^{i(y+\beta)}+(1-n)e^{-i(y+\beta)}\bigr)e^{-i\alpha}
\end{aligned}
\]
oder wenn man entwickelt und mit 2 dividirt:
\[
\begin{aligned}
&e^{i(2y+\beta)}\bigl((m-n)\cos\alpha+i(1-mn)\sin\alpha\bigr)\\
&\quad-e^{-i(2y+\beta)}\bigl((m-n)\cos\alpha-i(1-mn)\sin\alpha\bigr)\\
={}&2i\bigl\{(m+n)\cos\alpha\sin\beta-(1+mn)\sin\alpha\cos\beta\bigr\}.
\end{aligned}
\]

Führt man also die Hülfsgrössen \(g,G,h,H\) ein, so dass
\[
\begin{aligned}
(m-n)\cos\alpha&=g\cos G, &(m+n)\cos\alpha&=h\cos H\\
(1-mn)\sin\alpha&=g\sin G, &(1+mn)\sin\alpha&=h\sin H,
\end{aligned}
\]
so wird diese Gleichung
\[
5)\quad g\sin(2y+\beta+G)=h\sin(\beta-H),
\]
woraus die beiden Werthe von \(y\) sich ergeben. Die correspondirenden Werthe von \(x\) finden sich dann aus (3) oder (4).

Man kann auch setzen
\[
\begin{aligned}
(k'-k)\cos\alpha&=g^*\cos G, &(kk'-1)\cos\alpha&=h^*\cos H\\
-(k'+k)\sin\alpha&=g^*\sin G, &(kk'+1)\sin\alpha&=h^*\sin H
\end{aligned}
\]
und hat dann
\[
g^*\sin(2y+\beta+G)=h^*\sin(\beta-H).
\]
[Übrigens ist hier
\[
\begin{aligned}
g^*&=\tfrac12(k-1)(k'-1)g\\
h^*&=\tfrac12(k-1)(k'-1)h.]
\end{aligned}
\]
\begin{center}\rule{.18\textwidth}{.35pt}\end{center}

\SourceLeaf{305}
\needspace{9\baselineskip}
\begin{center}
\pdfbookmark[1]{6. Zu Art. 88–90.}{orig-zusatz-006}
[6. Zu Art. 88–90.]
\end{center}
Um aus \(\sin\tfrac14\varphi\) den Logarithmen von \(\frac{\varphi-\sin\varphi}{\tfrac43\sin\tfrac12\varphi^3}\) zu finden, bediene man sich folgender Näherungsformel
\[
\log\left(\frac{1}{\sin\tfrac14\varphi^2}+\tfrac{2}{35}\right)-\log\left(\frac{1}{\sin\tfrac14\varphi^2}-\tfrac87\right).
\]

Hiedurch findet man den gesuchten Logarithmen zu gross: folgende Tafel gibt die abzuziehende Correction in der 7\textsuperscript{ten} Decimale an.
\begin{center}
\begingroup\GaussNewcommand{\arraystretch}{.7}

\endgroup
\end{center}
\begin{center}\rule{.22\textwidth}{.35pt}\end{center}

Vorschriften, um den Logar. Sinus eines kleinen Bogens zu finden.
\[
\begin{aligned}
\log\sin n''&=\log\sin\varphi\\
&=\log\varphi-k\bigl(\tfrac16\varphi\varphi+\tfrac1{180}\varphi^4+\tfrac1{2835}\varphi^6+\tfrac1{37800}\varphi^8+\text{etc.}\bigr)
\end{aligned}
\]

Man bilde die Grössen \(%
\) nach folgendem Gesetze
\[
\begin{aligned}
\lambda&=2\log n+8{,}230\,7828-20&\lambda&=\log\mu\\
\lambda'&=\lambda+\tfrac15\mu&\lambda'&=\log\mu'\\
\lambda''&=\lambda'+\tfrac{59}{210}(\mu'-\mu)&\lambda''&=\log\mu''\\
\lambda'''&=\lambda''+\tfrac{169}{590}(\mu''-\mu')&\lambda'''&=\log\mu'''
\end{aligned}
\]
\noindent u. s. w.,
\SourceLeaf{306}
so ist
\[
\log\sin\varphi=4{,}685\,5749-10+\log n-\mu^{\infty}
\]

Beispiel: \(\varphi=37^0\,6'=133560''\).
\begin{center}
%
\end{center}
.... Noch füge ich Ihrem Wunsche zufolge einen kleinen Zusatz zu meiner Theoria motus corporum coelestium bei.

Zur Auflösung der wichtigen Aufgabe, aus zweien Radiis vectoribus und dem eingeschlossenen Winkel die elliptischen oder hyperbolischen Elemente zu bestimmen, habe ich mich mit grossem Vortheil einer Hülfsgrösse \(\xi\) bei der Ellipse, \(\zeta\) bei der Hyperbel bedient, für welche ich jenem Werke eine Tafel angehängt habe. Berechnet ist diese Tafel nach einem dort angeführten continuirlichen Bruche, dessen vollständige Ableitung aber dort nicht gegeben ist, und zu dessen theoretischer Entwickelung, die mit andern Untersuchungen zusammenhängt, ich bisher noch nicht Gelegenheit gefunden habe. Es wird daher manchem lieb sein, hier einen andern Weg angezeigt zu finden, auf welchem man jene Hülfsgrösse eben so bequem hätte berechnen können.

Wir haben (Art. 90)
\[
\xi=x-\tfrac56+\frac{10}{9X}=\frac{xX-\tfrac56X+\tfrac{10}{9}}{X}\mathpunct{\cdot}
\]

\SourceLeaf{307}
Der Zähler dieses Bruchs verwandelt sich leicht, wenn man für \(X\) die dort gegebene Reihe substituirt, in
\[
\begin{aligned}
&\tfrac8{105}xx\Bigl(1+\frac{2.8}{9}x+\frac{3.8.10}{9.11}xx+\frac{4.8.10.12}{9.11.13}x^3\\
&\qquad+\frac{5.8.10.12.14}{9.11.13.15}x^4+\text{etc.}\Bigr).
\end{aligned}
\]

Setzt man also die Reihe
\[
1+\frac{2.8}{9}x+\frac{3.8.10}{9.11}xx+\ldots=A,
\]
so wird
\[
\begin{aligned}
xX-\tfrac56X+\tfrac{10}{9}&=\tfrac8{105}Axx\\[.5ex]
X&=\frac{\tfrac43\bigl(1-\tfrac{12}{175}Axx\bigr)}{1-\tfrac65x}\\[.5ex]
\xi&=\frac{\tfrac2{35}Axx\bigl(1-\tfrac65x\bigr)}{1-\tfrac{12}{175}Axx}\mathpunct{\raisebox{.45ex}{,}}
\end{aligned}
\]
nach welcher Formel man \(\xi\) immer bequem und sicher berechnen kann. Für \(\zeta\) braucht man nur \(z\) anstatt \(x\) zu setzen.

Ich bemerke nur noch, dass man \(A\) noch bequemer nach folgender Formel berechnen kann
\[
\begin{aligned}
A=(1-x)^{-\frac32}\Bigl(&1+\frac{1.5}{2.9}x+\frac{1.3.5.7}{2.4.9.11}xx\\
&+\frac{1.3.5.5.7.9}{2.4.6.9.11.13}x^3+\text{etc.}\Bigr);
\end{aligned}
\]
allein die Ableitung dieser Reihe aus der vorigen beruht auf Gründen, die hier nicht ausgeführt werden können\HistoricalNoteEight{Vgl. Band III S. 209.]}.
\begin{center}\rule{.18\textwidth}{.35pt}\end{center}

\needspace{12\baselineskip}
\begin{center}
\pdfbookmark[1]{8. Zu Art. 114 und 177.}{orig-zusatz-008}
[8. Zu Art. 114 und 177.]
\end{center}
\begin{center}
\{Druckfehler in Dr. \textsc{Gauss}' Theoria motus corporum coelestium etc. Hamburgi 1809, vom Senator Bar. \textsc{Oriani}.\}
\end{center}
\begin{center}
\begin{tabular}{c}\hline
\small Monatliche Correspondenz Band XXI, S. 282--283, 1810 März.\\\hline
\end{tabular}
\end{center}
\{.... Ut aequatio 7 [art. 114] fiat identica, debent coëfficientes ipsorum \(\delta\delta'\delta''\), \(D\delta'\delta''\), \(DD'\delta''\) etc. esse \(=0\); sed post debitas reductiones coefficiens ipsius \(\delta\delta'\delta''\) est
\SourceLeaf{308}
\[
(0.1.2)=\left\{\begin{aligned}
&\operatorname{tang}\beta'\operatorname{tang}\beta\,\sin(L''-\alpha'')\sin(L'-L)\\
&+\operatorname{tang}\beta'\operatorname{tang}B\,\sin(L''-\alpha'')\sin(L'-\alpha)\\
&+\operatorname{tang}\beta\operatorname{tang}\beta''\sin(L'-\alpha')\sin(L-L'')\\
&+\operatorname{tang}B\operatorname{tang}\beta''\sin(L'-\alpha')\sin(\alpha-L'')\\
&+\operatorname{tang}\beta''\operatorname{tang}\beta'\sin(L-\alpha)\sin(L''-L')\\
&+\operatorname{tang}\beta''\operatorname{tang}B'\sin(L-\alpha)\sin(L''-\alpha')\\
&+\operatorname{tang}B'\operatorname{tang}\beta\,\sin(L''-\alpha'')\sin(\alpha'-L)\\
&+\operatorname{tang}B'\operatorname{tang}B\,\sin(L''-\alpha'')\sin(\alpha'-\alpha)\\
&+\operatorname{tang}\beta\operatorname{tang}B''\sin(L'-\alpha')\sin(L-\alpha'')\\
&+\operatorname{tang}B\operatorname{tang}B''\sin(L'-\alpha')\sin(\alpha-\alpha'')\\
&+\operatorname{tang}B''\operatorname{tang}\beta'\sin(L-\alpha)\sin(\alpha''-L')\\
&+\operatorname{tang}B''\operatorname{tang}B'\sin(L-\alpha)\sin(\alpha''-\alpha').
\end{aligned}\right.
\]
Hinc si habeatur tantummodo
\[
\left.\begin{aligned}
&\operatorname{tang}\beta'\operatorname{tang}\beta\,\sin(L''-\alpha'')\sin(L'-L)\\
&+\operatorname{tang}\beta\operatorname{tang}\beta''\sin(L'-\alpha')\sin(L-L'')\\
&+\operatorname{tang}\beta''\operatorname{tang}\beta'\sin(L-\alpha)\sin(L''-L')
\end{aligned}\right\}=0,
\]
idem coefficiens non fit \(=0\), sed requiritur praeterea ut sit
\[
B=0,\qquad B'=0,\qquad B''=0.\}
\]
\begin{center}\rule{.25\textwidth}{.35pt}\end{center}

\{Elegans theorema, quod tribuitur [art. 117] illustr. \textsc{Laplace}, revera a \textsc{Leonardo Eulero} primum inventum est. Et enim in Comment. Acad. Petropol. Tom. XVI\HistoricalNoteEight{Handschriftliche Bemerkung von \textsc{Gauss}:] \textls[150]{Dies} Theorem findet sich a. a. O. nicht, wohl aber p. 101 folgendes: \(\int_0^1\BareRoot{\left(\log\frac1x\right)}\mathrm{d}x=\tfrac12\BareRoot{\pi}.\) Schreibt man hier \(x=e^{-tt}\), so wird \(\int_0^\infty2tte^{-tt}\mathrm{d}t=\tfrac12\BareRoot{\pi}.\) Es ist aber \(2tte^{-tt}\mathrm{d}t=-\mathrm{d}(te^{-tt})+e^{-tt}\mathrm{d}t\) und \(te^{-tt}=0\) sowohl für \(t=0\) als für \(t=\infty\), also \(\int_0^\infty e^{-tt}\mathrm{d}t=\tfrac12\BareRoot{\pi}.\)} \textsc{Eulerus} ostendit, integrale \(-\int\frac{\mathrm{d}x}{\BareRoot{\left(\log\frac1x\right)}}\) sumtum ab \(x=1\) ad \(x=0\) esse \(=\BareRoot{\pi}\), existente \(\pi\) semicircumferentia circuli, radio \(=1\) descripti. Iamvero ponendo \(x=e^{-tt}\) habetur
\[
\frac{-\mathrm{d}x}{\BareRoot{\left(\log\frac1x\right)}}=2e^{-tt}\mathrm{d}t.
\]

Ideoque integrale \(\int e^{-tt}\mathrm{d}t\) a \(t=0\) ad \(t=\infty\) erit \(=\tfrac12\BareRoot{\pi}\), et propterea idem integrale a \(t=-\infty\) ad \(t=+\infty\) fiet \(=\BareRoot{\pi}.\)\}
\begin{center}\rule{.25\textwidth}{.35pt}\end{center}

\SourceLeaf{309}
\begin{center}
\begin{tabular}{c}\hline
\small Monatliche Correspondenz. Band XXI. S. 280. 1810 März.\\\hline
\end{tabular}
\end{center}
Für die Notirung der Druckfehler in meiner Theoria bin ich Herrn \textsc{Oriani} sehr verbunden. Er hat ganz Recht, dass ich pag. 129 [Art. 114] hinzuzufügen vergessen habe, dass \(B,B',B''=0\) vorausgesetzt werden müssen, wenn die Bedingungsgleichung, bei welcher die Gleichung 7 unbrauchbar ist, die dort angegebene Gestalt haben soll. Es ist übrigens klar, dass wenn auch nicht \(B,B',B''=0\) sind, doch die Gleichung 7 unbrauchbar sein kann, wenn nemlich der 12-gliedrige Ausdruck, welchen \textsc{Oriani} entwickelt hat, zufällig \(=0\) oder sehr klein wird.

Dass \textsc{Euler} schon das Theorem gefunden hat, woraus der schöne von mir \textsc{Laplace} beigelegte Lehrsatz sehr leicht abgeleitet werden kann, fiel mir selbst schon früher ein, als aber die Stelle pag. 212 [Art. 177] schon abgedruckt war; ich wollte es aber nicht unter die Errata setzen, weil \textsc{Laplace} wenigstens das obige Theorem doch erst in der dort gebrauchten Form aufgestellt hat. ....
\begin{center}\rule{.18\textwidth}{.35pt}\end{center}

\needspace{10\baselineskip}
\begin{center}
\pdfbookmark[1]{9. Zu Art. 138.}{orig-zusatz-009}
[9. Zu Art. 138.]
\end{center}
Das Criterium des Falls, wo der die geocentrische Bewegung tangirende grösste Kreis durch den Sonnenort geht, lässt sich sehr elegant auf die heliocentrischen Positionen beziehen.

Es seien
\begin{center}
\begin{tabular}{@{}l@{\quad}p{.79\linewidth}@{}}
\(R,r\)&Abstände von der Sonne für Erde und Planet;\\
\(L,l\)&Längen der Erde und des Planeten, letztere in der Bahn und beide vom aufsteigenden Knoten gezählt;\\
\(E,e\)&Excentricitäten;\\
\(V,v\)&wahre Anomalien;\\
\(P,p\)&halbe Parameter;
\end{tabular}
\end{center}
dann ist das Criterium jenes Falls in der Gleichung
\[
\frac{r\sin l}{\BareRoot{p}}=\frac{R\sin L}{\BareRoot{P}}
\quad\text{oder}\quad
\frac{\BareRoot{p}\mathbin{.}\sin l}{1+e\cos v}=\frac{\BareRoot{P}\mathbin{.}\sin L}{1+E\cos V}
\]
enthalten.

\SourceLeaf{310}
Der Beweis stützt sich auf folgende Figur:
\begin{center}
\begin{tikzpicture}[x=.35pt,y=-.35pt,line width=.6pt,line cap=round,line join=round]
\path[use as bounding box] (1640,600) rectangle (2440,1010);
\draw (1665,818)..controls(1720,816)and(1790,816)..(1855,817)..controls(2040,815)and(2260,840)..(2371,865);
\draw (1678,952)..controls(1755,951)and(1820,946)..(1887,937)..controls(2070,927)and(2260,886)..(2371,865);
\draw (1796,632)--(1855,817)--(1887,937);
\fill (1796,632) circle[radius=2.5pt];
\fill (1800,816.5) circle[radius=2.5pt];
\fill (1835,944) circle[radius=2.5pt];
\node[inner sep=0pt,font=\fontsize{10}{11}\selectfont] at (1822,632) {\(\mathsf{B}\)};
\node[inner sep=0pt,font=\fontsize{10}{11}\selectfont] at (1805,781) {\(\mathsf{C}'\)};
\node[inner sep=0pt,font=\fontsize{10}{11}\selectfont] at (1870,782) {\(\mathsf{C}\)};
\node[inner sep=0pt,font=\fontsize{10}{11}\selectfont] at (2081,785) {\(\mathsf{l}\)};
\node[inner sep=0pt,font=\fontsize{10}{11}\selectfont] at (1833,982) {\(\mathsf{A}'\)};
\node[inner sep=0pt,font=\fontsize{10}{11}\selectfont] at (1890,980) {\(\mathsf{A}\)};
\node[inner sep=0pt,font=\fontsize{10}{11}\selectfont] at (2075,951) {\(\mathsf{L}\)};
\node[inner sep=0pt,font=\fontsize{10}{11}\selectfont] at (2400,872) {\(\AscendingNode\)};
\end{tikzpicture}
\end{center}

\(A\) Ort der Erde, \(B\) geoc., \(C\) helioc. Ort des Planeten; \(A',C'\) Plätze von \(A\) und \(C\) nach unendl. kl. Zwischenzeit \(\mathrm{d}t\).

Es ist also
\[
AA'=\mathrm{d}L,\qquad CC'=\mathrm{d}l.
\]
Vermöge der Natur des Problems müssen die beiden neuen Plätze von der durch Sonne, Erde und Planet gelegten (durch \(ACB\) repräs. Ebene) gleich weit abstehen. Diese Abstände sind \(R\mathrm{d}L\sin A\) und \(r\mathrm{d}l\sin C\); da nun \(\sin A:\sin C=\sin l:\sin L\), so wird \(\dfrac{R\mathrm{d}L}{\sin L}=\dfrac{r\mathrm{d}l}{\sin l}\mathpunct{\raisebox{.45ex}{,}}\) oder da \(RR\mathrm{d}L:rr\mathrm{d}l=\BareRoot{P}:\BareRoot{p}\):
\[
\frac{\BareRoot{P}}{R\sin L}=\frac{\BareRoot{p}}{r\sin l}\mathpunct{\raisebox{.45ex}{,}}
\]
welches die obige Gleichung ist.
\begin{center}\rule{.18\textwidth}{.35pt}\end{center}

\needspace{10\baselineskip}
\begin{center}
\pdfbookmark[1]{10. Zu Art. 140.}{orig-zusatz-010}
[10. Zu Art. 140.]
\end{center}
I. Es seien \(\mathfrak{A},\mathfrak{A}',\mathfrak{A}''\) die Abstände der drei Punkte \(A,A',A''\) von dem grössten Kreise \(BB^*B''\); \(h\) die Neigung dieses grössten Kreises gegen die Ekliptik, und \(H\) die Länge seines aufsteigenden Knotens auf der Ekliptik. Man hat dann
\[
\begin{aligned}
\sin\mathfrak{A}&=\sin h\sin(l-H)\\
\sin\mathfrak{A}'&=\sin h\sin(l'-H)\\
\sin\mathfrak{A}''&=\sin h\sin(l''-H),
\end{aligned}
\]
woraus leicht mit Hülfe des Lemma I in Art. 78 folgt:
\[
\begin{aligned}
1)\quad &\sin\mathfrak{A}\sin(l''-l')+\sin\mathfrak{A}'\sin(l-l'')\\
&\qquad+\sin\mathfrak{A}''\sin(l'-l)=0.
\end{aligned}
\]

II. Es seien ferner \(B,B^*,B''\) die Winkel, welche der grösste Kreis \(BB^*B''\) mit \(AB,A'B^*,A''B''\) macht, wodurch
\[
\begin{aligned}
\sin\mathfrak{A}&=\sin\delta\sin B\\
\sin\mathfrak{A}'&=\sin(\delta'-\sigma)\sin B^*\\
\sin\mathfrak{A}''&=\sin\delta''\sin B''.
\end{aligned}
\]

\SourceLeaf{311}
Die Gleichung 1 erhält demnach folgende Gestalt:
\[
\begin{aligned}
2)\quad &\sin\delta\sin B\sin(l''-l')\\
&\quad+\sin(\delta'-\sigma)\sin B^*\sin(l-l'')\\
&\quad+\sin\delta''\sin B''\sin(l'-l)=0.
\end{aligned}
\]

III. Man hat ferner
\[
\left.\begin{aligned}
A''D'-\delta''&=B''D'\\
AD'-\delta&=BD'\\
\frac{\sin B''D'}{\sin BD'}&=\frac{\sin B}{\sin B''}
\end{aligned}\right\}
\quad\text{folglich}\quad a=\frac{R\sin\delta\sin B}{R''\sin\delta''\sin B''}
\]
und
\[
3)\qquad \sin\delta\sin B=\frac{aR''\sin\delta''\sin B''}{R}\mathpunct{\raisebox{.45ex}{,}}
\]
wie auch
\[
\left.\begin{aligned}
A''D-\delta''&=B''D\\
A'D-\delta'+\sigma&=B^*D\\
\frac{\sin B''D}{\sin B^*D}&=\frac{\sin B^*}{\sin B''}
\end{aligned}\right\}
\quad\text{folglich}\quad b=\frac{R'\sin\delta'\sin B^*}{R''\sin\delta''\sin B''}
\]
und
\[
4)\qquad \sin B^*=\frac{bR''\sin\delta''\sin B''}{R'\sin\delta'}\mathpunct{\cdot}
\]

Diese Werthe aus 3, 4 in 2 substituirt geben eine Gleichung, die bei näherer Betrachtung mit der ersten Gleichung am Schluss von Art. 140 identisch gefunden wird.

IV. Um zum Beweise der andern Formel zu gelangen, sei \(P\) der Pol der Ekliptik, \(H\) der Punkt der Ekliptik, dessen Länge oben mit demselben Buchstaben bezeichnet wurde, also mit \(BB''\) in Einem grössten Kreise,
\[
\begin{aligned}
\text{also}\qquad HP&=90^0\\
BP&=90^0-\beta\\
B''P&=90^0-\beta''\\
BHP&=90^0-h\\
BPB''&=\alpha''-\alpha;
\end{aligned}
\]
\begin{center}
\begin{tikzpicture}[x=.25pt,y=-.25pt,line width=.6pt,line cap=round,line join=round]
\path[use as bounding box] (1850,2220) rectangle (2310,2885);
\draw (2151,2266)..controls(2060,2365)and(1970,2470)..(1929,2590);
\draw (1929,2590)..controls(1965,2635)and(2017,2685)..(2066,2723)..controls(2125,2770)and(2200,2810)..(2253,2828);
\draw (2253,2828)..controls(2260,2640)and(2215,2425)..(2151,2266);
\draw (2151,2266)..controls(2110,2395)and(2083,2575)..(2066,2723);
\node[inner sep=0pt,font=\fontsize{10}{11}\selectfont] at (2180,2262) {\(\mathsf{P}\)};
\node[inner sep=0pt,font=\fontsize{10}{11}\selectfont] at (1898,2598) {\(\mathsf{B}''\)};
\node[inner sep=0pt,font=\fontsize{10}{11}\selectfont] at (2056,2753) {\(\mathsf{B}\)};
\node[inner sep=0pt,font=\fontsize{10}{11}\selectfont] at (2253,2858) {\(\mathsf{H}\)};
\end{tikzpicture}
\end{center}
\[
\sin HB''P=\frac{\cos\beta\sin(\alpha''-\alpha)}{\sin BB''}\quad\text{(im Dreieck }BPB''\text{)}
\]
\[
\sin HB''P=\frac{\cos h}{\cos\beta''}\quad\text{(in dem Dreieck }HB''P\text{),}
\]
folglich
\[
5)\qquad \sin(\alpha''-\alpha)=\frac{\sin BB''\mathbin{.}\cos h}{\cos\beta\cos\beta''}\mathpunct{\cdot}
\]

Nun ist nach Art. 138, (7),
\[
S=\operatorname{tang}\beta\sin(\alpha''-l')-\operatorname{tang}\beta''\sin(\alpha-l'),
\]
\SourceLeaf{312}
also, da leicht zu übersehen ist, dass
\[
\operatorname{tang}\beta=\operatorname{tang}h\sin(\alpha-H),\quad\operatorname{tang}\beta''=\operatorname{tang}h\sin(\alpha''-H):
\]
\[
\begin{aligned}
S=\operatorname{tang}h\{&\sin(\alpha''-l')\sin(\alpha-H)\\
&-\sin(\alpha-l')\sin(\alpha''-H)\}
\end{aligned}
\]
oder, da nach Lemma I Art. 78 (wenn dort statt \(A,B,C\ldots\ \alpha-l',\alpha''-l',H-l'\) gesetzt wird) identisch ist
\[
\begin{aligned}
&\sin(\alpha-H)\sin(\alpha''-l')+\sin(H-\alpha'')\sin(\alpha-l')\\
&\qquad+\sin(\alpha''-\alpha)\sin(H-l')=0:
\end{aligned}
\]
\[
S=\operatorname{tang}h\sin(\alpha''-\alpha)\sin(l'-H),
\]
oder, für \(\sin(\alpha''-\alpha)\) den Werth aus 5 substituirt,
\[
6)\qquad S=\frac{\sin h\sin(l'-H)\sin BB''}{\cos\beta\cos\beta''}=\frac{\sin\mathfrak{A}'\sin BB''}{\cos\beta\cos\beta''}\mathpunct{\cdot}
\]

V. Wir haben ferner
\[
\sin\mathfrak{A}'=\sin AB^*\mathbin{.}\sin B^*=\sin(\delta'-\sigma)\sin B^*.
\]

Es ist also (Schluss von Art. 140)
\[
U=\frac{S}{\sin(\delta'-\sigma)}=\frac{\sin B^*\sin BB''}{\cos\beta\cos\beta''}
\]
oder da
\[
\sin BB'':\sin BD'=\sin\varepsilon':\sin B'',
\]
d. i.
\[
\sin BB''=\frac{\sin(AD'-\delta)\sin\varepsilon'}{\sin B''}:
\]
\[
U=\frac{\sin(AD'-\delta)\sin\varepsilon'\sin B^*}{\cos\beta\cos\beta''\sin B''}
\]
oder
\[
\frac{\sin B^*}{\sin B''}=\frac{U\cos\beta\cos\beta''}{\sin(AD'-\delta)\sin\varepsilon'}\mathpunct{\cdot}
\]

Dies in der obigen Gleichung \(b=\dfrac{R'\sin\delta'\sin B^*}{R''\sin\delta''\sin B''}\) substituirt, gibt
\[
b=\frac{R'\sin\delta'}{R''\sin\delta''}\cdot\frac{U\cos\beta\cos\beta''}{\sin(AD'-\delta)\sin\varepsilon'}\mathpunct{\raisebox{.45ex}{,}}
\]
identisch mit der Gleichung am Schluss von Art. 140.
\begin{center}\rule{.18\textwidth}{.35pt}\end{center}

\needspace{12\baselineskip}
\SourceLeaf{313}
\begin{center}
\pdfbookmark[1]{11. Zu Art. 182–184.}{orig-zusatz-011}
[11. Zu Art. 182--184.]
\end{center}
\begin{center}
\small
\rule{\textwidth}{.35pt}\par
Zeitschrift für Astronomie, herausgegeben von B. \textsc{von Lindenau} und J. G. F. \textsc{Bohnenberger}.\par
Erster Band. Heft für März und April 1816.\par
\rule{\textwidth}{.35pt}
\end{center}
Ich zeige bei dieser Gelegenheit noch eine Berichtigung an, die S. 218 und] 219 [S. 250--252 dieses Bandes] der Theoria Motus Corporum Coelestium zu machen ist. Man lese nemlich
\[
\begin{aligned}
&\text{S. 218 Z. 3 statt}\quad e^{-\frac{hh\sigma\sigma}{\delta'''}}\quad\text{. . . .}\quad e^{-hh\delta'''\sigma\sigma}\\[5pt]
&\phantom{\text{S. 218 }}\text{Z. 4 statt}\quad\BareRoot{\frac{1}{\delta'''}}\quad\text{. . . . . .}\quad\BareRoot{\delta'''}\\[5pt]
&\text{S. 219 Z. 8 statt}\quad\BareRoot{A},\BareRoot{B'},\BareRoot{C''},\BareRoot{D'''}\\[4pt]
&\qquad\text{der Ordnung nach}\quad
\frac{1}{\BareRoot{A}}\mathpunct{\raisebox{.45ex}{,}}\quad
\frac{1}{\BareRoot{B'}}\mathpunct{\raisebox{.45ex}{,}}\quad
\frac{1}{\BareRoot{C''}}\mathpunct{\raisebox{.45ex}{,}}\quad
\frac{1}{\BareRoot{D'''}}\mathpunct{\cdot}
\end{aligned}
\]

Diese Unrichtigkeit hat ihren Ursprung in dem Umstande, dass früher bei der Untersuchung andere Bezeichnungen angewandt waren, deren Umtausch an den angezeigten Stellen versäumt war. Das numerische Beispiel ist, wie man sieht, den berichtigten Ausdrücken gemäss berechnet, doch ist darin ein Rechnungsfehler begangen. Die Gleichung S. 219 Z. 5 v. u. muss nemlich sein
\[
6633r=12707+2P-9Q+123R,
\]
folglich die Genauigkeit von \(r\) S. 220
\[
=\BareRoot{\frac{2211}{41}}=7{,}34.
\]

Ich bin auf diese Berichtigungen durch Herrn \textsc{Nicolai} aufmerksam gemacht worden, welchem ich dafür hier den verbindlichsten Dank sage.
\begin{center}\rule{.18\textwidth}{.35pt}\end{center}

\needspace{10\baselineskip}
\begin{center}
\pdfbookmark[1]{12. Zu Art. 183.}{orig-zusatz-012}
[12. Zu Art. 183.]
\end{center}
\begin{center}
Bestimmung der wahrscheinlichen Fehler der Resultate\\
der Methode der kleinsten Quadrate.
\end{center}
Man setze, der Algorithmus, welcher im I. Bde der G[öttinger] C[ommenta\-tiones: Disquisitio de elementis ellipticis Palladis, Werke, Band VI, S. 21--22] ge\-lehrt ist, führe auf folgende Gleichungen zur Bestimmung der unbekannten \SourceLeaf{314}Grössen \(p,q,r,s\)
\[
\begin{aligned}
\relax[A=]\;0&=\lambda+\alpha p+\beta q+\gamma r+\delta s\\
[B=]\;0&=\lambda'\phantom{+\alpha p}+\beta'q+\gamma'r+\delta's\\
[C=]\;0&=\lambda''\phantom{+\alpha p+\beta q}+\gamma''r+\delta''s\\
[D=]\;0&=\lambda'''\phantom{+\alpha p+\beta q+\gamma r}+\delta'''s.
\end{aligned}
\]

Man bestimme \(\pi,\chi,\rho,\sigma\) durch die Gleichungen
\[
\begin{aligned}
&\alpha\pi=\text{Wahrsch. Beob.-Fehler}\\
&\beta\pi+\beta'\chi=0\\
&\gamma\pi+\gamma'\chi+\gamma''\rho=0\\
&\delta\pi+\delta'\chi+\delta''\rho+\delta'''\sigma=0,
\end{aligned}
\]
so ist der wahrscheinliche Fehler von \(p\):
\[
\BareRoot{(\alpha\pi\pi+\beta'\chi\chi+\gamma''\rho\rho+\delta'''\sigma\sigma)}.
\]
Noch zierlicher so: Aus den Gleichungen
\[
\begin{aligned}
\alpha p+\beta q+\gamma r+\delta s&=u\\
\beta'q+\gamma'r+\delta's&=u'\\
\gamma''r+\delta''s&=u''\\
\delta'''s&=u'''
\end{aligned}
\]
entstehe durch Elimination
\[
\begin{aligned}
p&=p^0u+p'u'+p''u''+p'''u'''\\
q&=\phantom{p^0u+{}}q'u'+q''u''+q'''u'''\\
r&=\phantom{p^0u+p'u'+{}}r''u''+r'''u'''\\
s&=\phantom{p^0u+p'u'+p''u''+{}}s'''u''';
\end{aligned}
\]
sodann sind die wahrscheinlichsten Werthe
\[
\begin{aligned}
-p&=p^0\lambda+p'\lambda'+p''\lambda''+p'''\lambda'''\\
-q&=\phantom{p^0\lambda+{}}q'\lambda'+q''\lambda''+q'''\lambda'''\\
-r&=\phantom{p^0\lambda+p'\lambda'+{}}r''\lambda''+r'''\lambda'''\\
-s&=\phantom{p^0\lambda+p'\lambda'+p''\lambda''+{}}s'''\lambda'''
\end{aligned}
\]
und die wahrscheinlichen Fehler dieser Bestimmungen, den wahrscheinlichen Fehler der Beobachtungen \(=1\) gesetzt:
\SourceLeaf{315}
\[
\begin{aligned}
\text{für }p\;\text{. . . . .}\quad&\BareRoot{(\alpha p^0p^0+\beta'p'p'+\gamma''p''p''+\delta'''p'''p''')}\\[5pt]
\text{» }q\;\text{. . . . .}\quad&\BareRoot{(\beta'q'q'+\gamma''q''q''+\delta'''q'''q''')}\\[5pt]
\text{» }r\;\text{. . . . .}\quad&\BareRoot{(\gamma''r''r''+\delta'''r'''r''')}\\[5pt]
\text{» }s\;\text{. . . . .}\quad&s'''\BareRoot{\delta'''}=\BareRoot{\frac{1}{\delta'''}}\\[10pt]
\text{» }r\;\text{. . . . .}\quad&\BareRoot{\left(\frac{1}{\gamma''}+\frac{\delta''\delta''}{\gamma''\gamma''\delta'''}\right)}\mathpunct{\cdot}
\end{aligned}
\]
\begin{center}\rule{.18\textwidth}{.35pt}\end{center}

\needspace{12\baselineskip}
\begin{center}
\pdfbookmark[1]{13. Initialzustand und Elemente einer Planetenbahn}{orig-zusatz-013}
[13.]
\end{center}
\begin{center}
Zusammenhang des Initialzustandes mit den Elementen [einer Planetenbahn].
\end{center}
\begin{center}
\begin{tabular}{@{}ll@{}}
\(r\) . . . . . . . . . . . & Radius Vector\\
\(v\) . . . . . . . . . . . & Länge in der Bahn\\
\(\lambda\) . . . . . . . . . . . & Länge in der Ekliptik\\
\(\beta\) . . . . . . . . . . . & Breite\\
\(\AscendingNode\) . . . . . . . . . . . & Länge des aufsteigenden Knotens\\
\(i\) . . . . . . . . . . . & Neigung der Bahn\\
\(e=\sin\varphi\) . . . . & Excentricität\\
\(p\) . . . . . . . . . . . & halber Parameter\\
\(\omega\) . . . . . . . . . . & Perihelium\\
\(t\) . . . . . . . . . . . & Zeit\\
\(k\) . . . . . . . . . . & Constante \(=\BareRoot{\odot}\)
\end{tabular}
\end{center}
\[
\begin{aligned}
1)\quad&\operatorname{tang}\beta=\operatorname{tang}i\sin(\lambda-\AscendingNode)\\[6pt]
2)\quad&\frac{\mathrm{d}\beta}{\cos\beta^2\,\mathrm{d}\lambda}=\operatorname{tang}i\cos(\lambda-\AscendingNode)\\[6pt]
3)\quad&\frac{rr\,\mathrm{d}v}{k\,\mathrm{d}t}=\BareRoot{p}
\end{aligned}\qquad\begin{aligned}
4)\quad&\frac{r^3\mathrm{d}v^2}{\odot\,\mathrm{d}t^2}-1=e\cos(v-\omega)\\[6pt]
5)\quad&\frac{rr\,\mathrm{d}r\,\mathrm{d}v}{\odot\,\mathrm{d}t^2}=e\sin(v-\omega)\\[6pt]
6)\quad&\frac{2}{r}-\frac{rr\,\mathrm{d}v^2+\mathrm{d}r^2}{\odot\,\mathrm{d}t^2}=\frac{1}{a}
\end{aligned}
\]
\[
\begin{aligned}
7)\quad&2\operatorname{Arc\,tang}\left\{\BareRoot{\frac{1-e}{1+e}}\cdot\operatorname{tg}\tfrac12(v-\omega)\right\}\\[5pt]
&\quad-\frac{e\BareRoot{(1-ee)}\mathord{.}\sin(v-\omega)}{1+e\cos(v-\omega)}-k\int\frac{\mathrm{d}t}{a^{\frac32}}=\varepsilon-\omega.
\end{aligned}
\]
\begin{center}\rule{.18\textwidth}{.35pt}\end{center}

\needspace{10\baselineskip}
\SourceLeaf{316}
\begin{center}
\pdfbookmark[1]{14. Verbesserung der Elemente durch vier Oppositionen}{orig-zusatz-014}
[14.]
\end{center}
\begin{center}
\{Über die Verbesserung der Elemente eines Planeten\\
durch vier beobachtete Oppositionen.\}
\end{center}
Wenn die Elemente eines Planeten schon so genau bekannt sind, dass die
angenommenen Werthe von den wahren nur sehr wenig abweichen und man hat die
Beobachtungen von vier Oppositionen, so lässt sich die Verbesserung der
Elemente leichter und einfacher vollbringen, als wenn die vier gegebenen
Örter des Planeten beliebig genommen wären. Das Theoretische dieser
Untersuchung ist schon in der Abhandlung »Disquisitio de elementis ellipticis
Palladis« mitgetheilt; hier folgen einige praktische Bemerkungen, die überhaupt
bei der Berechnung der Oppositionen und dergl. brauchbar sind.

Zuerst muss die Epoche verbessert werden. Man berechnet also aus einer
beliebigen Beobachtung, am besten aus einer solchen, die zu einer der mittlern
Oppositionen gehört, die geocentrische Länge und Breite des Planeten, aus
diesen mit Hülfe des aus der unveränderten Epoche durch die bekannten Formeln
erhaltenen Radius Vector, die heliocentrische Länge und Breite, aus diesen die
Länge in der Bahn. Nachdem an diese Länge die Störungen (wenn schon Formeln
für sie vorhanden sind) angebracht, leitet man aus ihr die mittlere Anomalie
her, welche mit der aus der unveränderten Epoche erhaltenen verglichen, die
Änderung der Epoche gibt. Sind keine Beobachtungen, sondern nur die
berechneten Längen und Breiten zu der Zeit der vier Oppositionen gegeben, so
wird man eine dieser Längen zu wählen haben; besser ist es indessen, die
Beobachtungen selbst vorzunehmen, als sich auf die Berechnungen Anderer zu
verlassen.

Mit der auf solche Art verbesserten Epoche und den übrigen unverändert
gelassenen Elementen werden nun die vier Oppositionen vorläufig berechnet,
wobei man sich mit hinlänglicher Genauigkeit früherer Berechnungen bedienen
kann. Um eine Opposition am bequemsten berechnen zu können, verfährt man
folgendermaassen.

Man wählt, wenn von mehrern Orten Beobachtungen da sind, die Beobachtungen
desjenigen Orts, der die meisten geliefert hat, bestimmt aus den angegebenen
Zeiten des Durchgangs durch den Mittagskreis, die Culminationszeiten des
Planeten von zwei zu zwei Tagen für die ganze Zeit, welche alle Beobachtungen
umfassen. Durch eine vorläufige Rechnung, für einen in der Mitte der
Beobachtungszeit liegenden Tag, bestimmt man die Entfernung des Planeten von
der Erde und aus dieser die Zeit, welche das Licht gebraucht, um von dem
Planeten auf die Erde zu kommen, welche Zeit von den Culminationszeiten
abzuziehen ist; hiedurch hat man für die Aberration Rechnung gehalten. Aus
der verbesserten Epoche leitet man nun durch Abziehung der für die Zeit der
Epoche stattfindenden Länge des Perihels die mittlere Anomalie her und
bestimmt aus dieser mittelst der täglichen tropischen Bewegung die mittlern
Anomalien für die angenommenen Tage und aus diesen die Rectascensionen und
Declinationen. Um für die Nutation Rechnung zu halten, wendet man nicht die
mittlere durch die Elemente gegebene Länge des Knotens, sondern die wahre an,
die man durch Hinzufügung der Nutation in der Länge (\textsc{Bohnenbergers}
Astron. p. 672) zu jener erhält; die Parallaxe aber bringt man nach den in der
Theoria motus Corpor. Coel. art. 59 oder 70 erklärten Methode an. Übrigens
sieht man leicht ein, weshalb die Rechnung von zwei zu zwei Tagen
durchgeführt ist, auch wenn an einigen derselben nicht sollte beobachtet sein;
man kann nemlich die Rechnung sehr bequem durch Differenzen prüfen, so dass
es nicht möglich ist, einen Fehler zu übersehen, und dann vermittelst einer
scharfen Interpolation die Berechnungen für \textls[150]{alle} Tage erhalten.

Die auf solche Weise erhaltenen Rectascensionen und Declinationen vergleicht
man mit den beobachteten, bestimmt hieraus die mittlere Abweichung sowohl der
Rectascension als der Declination und indem man diese zu den berechneten
hinzufügt, leitet man für den Tag der Opposition, welcher sehr bald
\SourceLeaf{317}durch Vergleichung der Beobachtungen mit den berechneten Sonnenlängen gefunden wird, die geocentrische Länge her, bestimmt eben dieselbe für einen um eine beliebige Grösse (etwa einige Stunden) von der vorhin angenommenen Zeit abweichenden Zeitpunkt und sucht nun durch Interpolation den Augenblick zu bestimmen, in welchem die Länge der Sonne und die des Planeten genau um \(180^{0}\) von einander verschieden sind. Bei der Berechnung der Sonne ist übrigens für die durch die Aberration des Planeten verbesserte Culminationszeit die \textls[150]{wahre} Länge zu suchen, also die durch die Tafeln gefundene, welche die Aberration der Sonne bereits einschliesst, um diese zu vermehren.

Sind nur wenige Beobachtungen vorhanden (etwa bis sechs), so kann man auch, wenn man es für vortheilhafter hält, die Rectascensionen und Declinationen bloss für die Beobachtungstage berechnen.

Bei der vorläufigen Berechnung der Oppositionen kann man allenfalls die Aberration, Nutation und Parallaxe vernachlässigen; will man aber die Oppositionen nur einmal berechnen, so muss nothwendig auf sie Rücksicht genommen werden.

Aus den gefundenen Längen und Breiten zu der Zeit der vier Oppositionen leitet man nun nach der in der Abhandlung de Elementis Palladis angeführten Methode die Verbesserungen der einzelnen Elemente her.

\par\medskip\begin{center}\rule{.22\textwidth}{.3pt}\end{center}

\needspace{10\baselineskip}
\hypertarget{orig-native-317-zusatz15}{}
\begin{center}
\pdfbookmark[1]{15. Differentialformeln bei Berechnung der Oppositionen}{orig-zusatz-015}
[15.]
\end{center}
\begin{center}
Differentialformeln bei Berechnung der Oppositionen.
\end{center}
\begin{center}
\begin{tabular}{@{}ll@{}}
\(\lambda\) & ber. hel. Länge\\
\(\lambda^{\prime}\) & beob. hel. Länge\\
\(\omega\) & Sonnennähe\\
\(v\) & wahre Anomalie\\
\(E\) & excentrische Anomalie\\
\(e=\sin\varphi\) & Excentricität\\[5pt]
\(r\) & Radius Vector\\
\(a\) & halbe grosse Axe\\
\(i\) & Neigung der Bahn\\
\(\AscendingNode\) & Knoten\\
\(\vartheta\) & heliocentrische Breite\\
\(\beta\) & geocentrische Breite\\[5pt]
\(n\) & Tage seit Epoche\\
\(\mathord{7}\) & tägliche Bewegung
\end{tabular}
\end{center}
\[
\begin{aligned}
\frac{\sin2(\lambda-\AscendingNode)}{\sin2(v+\omega-\AscendingNode)}&=A,\\[5pt]
\frac{Aaa\cos\varphi}{rr}&=B,\\[5pt]
\frac{Aaa\sin E(2-ee-e\cos E)}{rr}&=C,
\end{aligned}
\]
\[
\begin{aligned}
\mathrm{d}\lambda={}&B\mathord{.}\mathrm{dEp.}+nB\mathord{.}\mathrm{d}\mathord{7}+(A-B)\mathrm{d}\omega+C\mathord{.}\mathrm{d}\varphi\\
&+(1-A)\mathrm{d}\AscendingNode-\tfrac12\operatorname{tang}i\sin2(\lambda-\AscendingNode)\mathrm{d}i;
\end{aligned}
\]
\[
\frac{\sin\beta\sin(\beta-\vartheta)}{\sin\vartheta}=D,\qquad
\sin\beta\cos(\beta-\vartheta)\cos\vartheta=\mathrm{E},
\]
\[
\frac{Da\operatorname{tang}\varphi\sin v}{r}=F,\qquad
\frac{Da\cos\varphi\cos v}{r}=G,
\]
\[
\begin{aligned}
\mathrm{d}\beta={}&-F\mathord{.}\mathrm{dEp.}+\left(\frac{2D}{3\mathord{7}}-nF\right)\mathrm{d}\mathord{7}+F\mathord{.}\mathrm{d}\omega+G\mathord{.}\mathrm{d}\varphi\\
&-\frac{\mathrm{E}}{\operatorname{tang}(\lambda^{\prime}-\AscendingNode)}\mathrm{d}\AscendingNode
+\frac{\mathrm{E}}{\sin i\cos i}\mathrm{d}i.
\end{aligned}
\]
\SourceLeaf{318}
\begin{center}
Beispiel. Opposition der Pallas von 1807.
\end{center}
[Mit den in der Disquisitio de elementis ellipticis Palladis art. 2. 3. 8 gegebenen Werthen
\begin{center}

\end{center}
[und den leicht zu findenden
\[
E=93^{0}\,46^{\prime}\,4^{\prime\prime}\qquad \log r=0{,}44916
\]
ergibt die Rechnung:]
\begin{center}
\GaussNewcommand{\arraystretch}{1.4}
%
\end{center}
\[
\begin{aligned}
\mathrm{d}\lambda={}&0{,}99584\,\mathrm{dEp.}+1579{,}03\,\mathrm{d}\mathord{7}+2{,}00486\,\mathrm{d}\varphi\\
&+0{,}06456\,\mathrm{d}\omega-0{,}06040\,\mathrm{d}\AscendingNode-0{,}33750\,\mathrm{d}i
\end{aligned}
\]
\[
\begin{aligned}
\mathrm{d}\beta={}&-0{,}08089\,\mathrm{dEp.}-67{,}22\,\mathrm{d}\mathord{7}-0{,}09970\,\mathrm{d}\varphi\\
&+0{,}08089\,\mathrm{d}\omega-0{,}46359\,\mathrm{d}\AscendingNode+1{,}22803\,\mathrm{d}i.
\end{aligned}
\]
\par\medskip\begin{center}\rule{.22\textwidth}{.3pt}\end{center}

\needspace{12\baselineskip}
\SourceLeaf{319}
\pdfbookmark[1]{16. Über die Zodiaken der Himmelskörper}{orig-zusatz-016}
\begin{center}
[Über die Zodiaken der Himmelskörper.]
\end{center}

\begin{center}
[16.]
\end{center}

\par\noindent\rule{\textwidth}{.3pt}\par

\noindent\small Astronomische Nachrichten. Band XXVII. Nr. 625. Seite 1. 1848 Januar 29.\normalsize

\par\noindent\rule{\textwidth}{.3pt}\par

\begin{center}
Schreiben des Herrn Geheimen Hofraths \textsc{Gauss} an den Herausgeber.

Göttingen 1847 November 23.
\end{center}

Da die in Nr. 615 der A.\,N. abgedruckten zweiten Elemente der Iris, welche Herr Prof. \textsc{Goldschmidt} gleich nach dem 19\textsuperscript{ten} September berechnet hatte, auch noch in den beiden folgenden Monaten eine gute Übereinstimmung mit den Beobachtungen gezeigt haben (am 17\textsuperscript{ten} und 18\textsuperscript{ten} November war die Differenz von Herrn \textsc{Rümkers} Meridianbeobachtung \(16^{\prime\prime}\) in ger. Aufst.\ und \(2^{\prime\prime}\) in der Abweichung), so ist man berechtigt, sie als schon sehr genähert zu betrachten, und ich habe deshalb Herrn Prof. \textsc{Goldschmidt} veranlasst, danach den Zodiakus der Iris zu berechnen. Das Resultat dieser Arbeit, welches zur Erleichterung der Nachforschungen auf Identität in frühern Beobachtungen wird dienen können, lasse ich hier nachfolgen.

Indem ich bei dieser Veranlassung den Aufsatz\HistoricalNoteEight{Band VI, S. 106.]} wieder in die Hände nehme, in welchem ich vor 44 Jahren die allgemeine Methode zur Bestimmung der Limiten eines solchen Zodiakus gegeben habe, sehe ich, dass ich darin auch schon die Ausnahmefälle angedeutet habe, wo das Feld der geocentrischen Erscheinung eines die Sonne nach \textsc{Kepler}schen Gesetzen umkreisenden Himmelskörpers auf der Himmelskugel entweder gar keine oder nur Eine Limite hat, obgleich die Methode im erstern Falle eine in sich zurücklaufende
\SourceLeaf{320}Linie, im andern zwei solche Linien ergibt. Auch ist die Frage daselbst
aufgeworfen, was denn in solchen Ausnahmsfällen diese durch Rechnung
gefundenen Linien eigentlich bedeuten. Ich habe mich damals auf diese
Andeutungen beschränkt, weil eine weitere Ausführung dort ein Horsd’oeuvre
gewesen wäre, und ich auch gern andern das Vergnügen lassen wollte, sich mit
einer meiner Meinung nach nicht uninteressanten mathematischen Aufgabe zu
beschäftigen. Da mir jedoch nicht bekannt geworden ist, dass ein anderer in
der langen Zwischenzeit die mir inzwischen ganz aus dem Gedächtniss gekommene
Frage aufgenommen hätte, so ergreife ich diese Gelegenheit, um wenigstens den
Hauptnerv des zur Beantwortung Nöthigen hier mitzutheilen.

Ein geocentrischer Ort des in Rede stehenden Planeten (oder Cometen) geht
hervor, indem man einen Punkt der Bahn des letztern mit einem Punkt der
Erdbahn combinirt; es kann aber auch einerlei geocentrischer Ort aus zwei,
drei oder vier verschiedenen Combinationen hervorgehen. Um die Vorstellungen
zu fixiren, lege man durch die Sonne eine Ebene, gegen welche die einen
vorgegebenen geocentrischen Ort, auf der Himmelskugel, repräsentirende gerade
Linie normal ist, und projicire orthographisch auf diese Ebene sowohl die
Erdbahn als die Planetenbahn. Beide Projectionen sind Ellipsen, oder
allgemeiner Kegelschnitte, die sich entweder garnicht, oder zweimal oder
viermal schneiden werden; eine Berührung ist dabei wie das Verschmelzen
zweier Schnitte zu betrachten. Durch jeden Schnitt wird ein geocentrischer
Ort vorgestellt, der entweder mit dem vorgegebenen identisch oder ihm auf der
Himmelskugel entgegengesetzt ist, je nachdem von den beiden Punkten der
Planetenbahn und der Erdbahn, deren Projection zusammenfällt, der erstere oder
der letztere höherliegend ist; als obere Seite der Projectionsebene diejenige
betrachtet, auf welcher der vorgegebene geocentrische Ort liegt.

Es ist hieraus klar, dass wenn irgend ein Punkt der Himmelskugel, fragweise
als geocentrischer Ort, aufgegeben wird, er dies entweder auf gar keine Weise
oder auf Eine Art, oder auf zwei, drei oder vier Arten sein kann. Für einen
gegebenen Planeten scheidet sich so die ganze Fläche der Himmelskugel in
verschiedene Theile, und die nach der von mir gegebenen Methode bestimmten
Linien sind, allgemein zu reden, nichts anderes, als Scheidungen zwischen
zwei Flächentheilen der Kugel, wo die auf der einen Seite liegenden Punkte
auf zwei Arten mehr geocentrische Örter sein können als die auf der
\SourceLeaf{321}andern. Die in den Scheidungslinien liegenden Punkte machen den Übergang,
d. i. sie sind auf Eine Art mehr als die Punkte auf der einen Seite, und auf
Eine Art weniger als die Punkte auf der andern Seite fähig geocentrische Örter
zu sein. Übrigens lässt sich auch das Criterium angeben, wonach a priori
entschieden wird, auf welcher Seite der Scheidungslinie zwei Auflösungen mehr
stattfinden als auf der andern, wobei ich jedoch gegenwärtig mich nicht
aufhalten will\HistoricalNoteEight{Siehe Notiz 17.]}.

Alle bisher bekannten Planeten haben solche Bahnen, dass die durch die Theorie
gefundenen Scheidungslinien immer wahre Limiten sind. Es sind nemlich zwei
Scheidungslinien, die die Himmelskugel in drei Flächenräume abtheilen; zwei
sind isolirte Flächen, in welche gar keine geocentrische Örter fallen, der
dritte zwischen jenen, gürtelartig, enthält alle geocentrischen Örter und jeder
Punkt innerhalb des Gürtels kann auf zwei Arten, jeder Punkt auf der Limite
auf Eine Art geocentrischer Ort sein.

Es lassen sich aber fingirte Bahnen denken\HistoricalNoteDouble{Siehe Notiz 18.]} (Cometenbahnen werden
vielleicht mehrere in dem Fall sein, worüber ich jedoch bisher keine
Nachforschung gemacht habe), wo zwei Limiten die Himmelskugel auch in drei
Stücke scheiden, und wo der eine Theil gar keine geocentrische Örter enthält,
der andere die geocentrischen Örter zu zwei Arten, der dritte hingegen die
Punkte, die auf vier verschiedene Arten geocentrische Örter sein können.

Noch weitere Mannigfaltigkeit ergibt sich, wenn Eine Scheidungslinie sich
selbst einmal oder zweimal schneidet, eine einfache oder doppelte Schleife
bildet. Im ersten Fall wird sie zwei, im zweiten drei Flächenräume von dem
gürtelförmigen Theile abtrennen, in denen resp. 4 und 0 oder 4, 0, 4
Auflösungsarten stattfinden.

Noch anders verhält es sich mit einer Bahn, die in die Erdbahn wie ein
Kettenring eingreift. In einem solchen Fall ist nur Eine zusammenhängende
Limitenlinie, also zwei geschiedene Flächentheile, wo die Punkte des einen
Theils auf Eine Art, die des andern Theils auf drei Arten geocentrische Örter
sein können.

\needspace{29\baselineskip}
\SourceLeaf{322}
\begin{center}
Zodiakus der Iris.
\end{center}
\begingroup\small
\setlength{\tabcolsep}{7pt}
\GaussNewcommand{\arraystretch}{1.15}
\begin{center}

\end{center}
\endgroup
\par\medskip\begin{center}\rule{.22\textwidth}{.3pt}\end{center}

\needspace{10\baselineskip}
\hypertarget{orig-native-322-zusatz17}{}
\pdfbookmark[1]{17. Zodiakus auf der Himmelskugel}{orig-zusatz-017}
\begin{center}
[17.]

Zodiakus auf der Himmelskugel.

1847 Oct. 28.
\end{center}

Für jeden Punkt der Himmelskugel ist entweder gar keine, eine, oder mehr als eine Combination vorhanden, die die Sichtbarkeit daselbst des einen Planeten vom andern aus bedingt, oder eine bestimmte Zahl von Auflösungen. Beim Durchgange durch die Limitenlinie ändert sich allemal die Anzahl der Auflösungen um 2 Einheiten; so lange aber, bei irgend einem Wege auf der Himmelskugel, die Limitenlinie nicht getroffen wird, bleibt die Zahl der Auflösungen ungeändert. Die Frage ist nun, wie man die Seite der Limite, wo zwei Auflösungen mehr sind, von der andern, wo zwei weniger sind, unterscheidet. Folgende Betrachtungen dienen dazu.

1. Es sei \(p\) ein Punkt der Planetenbahn, von welcher aus die Punkte der andern Bahn auf die Himmelskugel projicirt werden; \(P\) der \SourceLeaf{323}correspondirende Punkt der andern Bahn; \(\Pi\) der Punkt der Knotenlinie, wo die Tangenten an den beiden Planetenbahnen in \(p\) und \(P\) einander schneiden; ferner sei
\[
p\Pi=n,\qquad P\Pi=N,\qquad pP=\Delta,
\]
\(S\) ein anderer beliebiger fester Punkt der Knotenlinie (etwa die Sonne). Die drei Figuren hat man sich in drei verschiedenen Ebenen vorzustellen: I in der Ebene durch \(\Pi pP\); II in der Ebene durch \(\Pi Sp\); III in der Ebene durch \(\Pi SP\). Noch bezeichnen wir mit
\begin{quote}
\noindent \(p,P\) die Winkel der Ebenen II und III mit I,\\
\(q,Q\) die Winkel \(p\Pi S,P\Pi S\),\\
\(u,U\) die Winkel \(\Pi pP,\Pi Pp\),\\
\(r,R\) die Krümmungshalbmesser der beiden Bahnen in \(p\) und \(P\).
\end{quote}

Es seien nun \(p^{\prime},P^{\prime}\) zwei andere Punkte correspondirend, und dazu der Punkt \(\Pi^{\prime}\) der Knotenlinie. \(\Pi\Pi^{\prime}=\delta\) ist als unendlich klein angenommen. Es werden dann die Normalen aus \(p^{\prime},P^{\prime}\) auf \(pP\):
\[
p^{*}p^{\prime}=\frac{\delta r\sin q\sin u}{n}\mathpunct{\raisebox{.45ex}{\normalfont,}}\qquad
P^{*}P^{\prime}=\frac{\delta R\sin Q\sin U}{N}\mathpunct{\cdot}
\]

Ferner seien \(p^{\prime\prime},P^{\prime\prime}\) zwei andere Punkte in den Tangenten \(p\Pi,P\Pi\), so dass \(p^{\prime\prime}P^{\prime\prime}\) parallel mit \(pP\), und \(\frac{pp^{\prime\prime}}{p\Pi}=\frac{PP^{\prime\prime}}{P\Pi}=\omega\) unendlich klein. Eine durch \(p^{\prime\prime}P^{\prime\prime}\) normal gegen I gelegte Ebene treffe die Curven in \(p^{\prime\prime\prime},P^{\prime\prime\prime}\), und \(p^{\mathrm{IV}},P^{\mathrm{IV}}\) seien die Fusspunkte der von \(p^{\prime\prime\prime},P^{\prime\prime\prime}\) auf I gefällten Perpendikel. Man hat dann
\[
\begin{aligned}
p^{\prime\prime\prime}p^{\mathrm{IV}}&=p^{\prime\prime}p^{\prime\prime\prime}\mathord{.}\sin p=\frac{nn\omega\omega}{2r}\sin p\\[5pt]
P^{\prime\prime\prime}P^{\mathrm{IV}}&=P^{\prime\prime}P^{\prime\prime\prime}\mathord{.}\sin P=\frac{NN\omega\omega}{2R}\sin P\\[5pt]
p^{\prime\prime\prime}p^{\mathrm{IV}}\mathord{.}p^{*}p^{\prime}&=\frac{\delta\omega\omega n\sin p\sin q\sin u}{2}\\[5pt]
P^{\prime\prime\prime}P^{\mathrm{IV}}\mathord{.}P^{*}P^{\prime}&=\frac{\delta\omega\omega N\sin P\sin Q\sin U}{2}\mathpunct{\cdot}
\end{aligned}
\]

Man sieht aber leicht, dass \(n\sin u=N\sin U\) das Perpendikel aus \(\Pi\) auf \(pP\); ferner \(\sin p\sin q=\sin P\sin Q={}\) Sinus des Winkels, welchen die Linie \(\Pi S\) mit der Ebene I, und folglich mit dem gedachten Perpendikel macht, woraus man leicht schliesst, dass \(n\sin p\sin q\sin u=N\sin P\sin Q\sin U\) nichts anderes ist, als die kürzeste Entfernung der Geraden \(pP,\Pi S\) von einander.

\SourceLeaf{324}Endresultat ist also
\[
p^{\prime\prime\prime}p^{\mathrm{IV}}\mathord{.}p^{*}p^{\prime}=P^{\prime\prime\prime}P^{\mathrm{IV}}\mathord{.}P^{*}P^{\prime}.
\]
Ist folglich \(p^{\prime\prime\prime}p^{\mathrm{IV}}>P^{\prime\prime\prime}P^{\mathrm{IV}}\), so ist \(p^{*}p^{\prime}<P^{*}P^{\prime}\) und umgekehrt. Die erste Ungleichheit zeigt aber an, dass eine mit \(p^{\prime\prime\prime}P^{\prime\prime\prime}\) parallel aus \(p\) gezogene Gerade einerseits und \(S\) andererseits auf entgegengesetzte Seite von I fallen; die zweite, dass die Projectionen auf die Himmelskugel von den beiden Geraden \(p^{\prime}P^{\prime}\) und \(pP^{\prime}\) (wovon die letztere nur um ein unendlich kleines 2\textsuperscript{ter} Ordnung von der Limitenlinie absteht) auf Einer Seite von der Projection von \(pP\) liegen.

Hieraus ist das gewünschte Criterium leicht abzuleiten; man kann es so vortragen:

[Sei] \(B\) [die] äussere Planetenbahn von der Sonne aus auf die Himmelskugel bezogen; dieser grösste Kreis theilt die Himmelskugel in zwei Hälften (1) und (2). Es sei (1) diejenige, in welcher der heliocentrische Ort des innern Planeten erscheint. Dann liegt gegen ein Stück der Limite \(LL^{\prime}\) diejenige Gegend, wo zwei Auflösungen mehr gelten, eben so wie (1) gegen \(B\), indem man in \(LL^{\prime}\) und \(B\) als vorwärts gehenden Sinn Zusammengehöriges annimmt. Es ist hiebei angenommen, dass der Planet der äussern Bahn der beobachtete ist. Im entgegengesetzten Fall ist es umgekehrt.

Symbolisch und noch allgemeiner kann das Criterium so ausgedrückt werden:

Es seien \(l,l^{\prime}\) zwei einander unendlich nahe Punkte in einer Limite; \(p,p^{\prime}\) die entsprechenden heliocentrischen Örter des Planeten, von welchem aus [beobachtet wird], \(P,P^{\prime}\) hingegen die des Planeten, welcher beobachtet wird; \(a\) ein Punkt nahe an \(ll^{\prime}\) auf der Seite, wo zwei Auflösungen mehr gelten als auf der andern. Dann ist, wenn das Congruenzzeichen \(\equiv\) zur Bezeichnung gleicher Lageordnung [dient], und ein vorgesetztes \(-\)Zeichen die entgegengesetzte Lageordnung bedeutet:
\[
ll^{\prime}a\equiv PP^{\prime}p\equiv-pp^{\prime}P.
\]
\begin{center}\rule{.22\textwidth}{.3pt}\end{center}

\needspace{10\baselineskip}
\SourceLeaf{325}
\pdfbookmark[1]{18. Zodiak[u]s}{orig-zusatz-018}
\begin{center}
[18.]

Zodiak[u]s.
\end{center}

[Um ein Beispiel für den Fall zu erhalten, wo zwei Limiten die Himmelskugel in mehrere Stücke scheiden, und wo einige dieser Stücke gar keine geocentrische Örter enthalten, andere solche, die auf zwei Arten, wieder andere solche, die auf vier Arten geocentrische Örter sein können, wähle man für die]
\[
\begin{aligned}
\text{Äussere Bahn}\quad &k=1&\qquad e&=0\\
\text{Innere Bahn}\quad &k^{\prime}=0{,}8&g^{\prime}&=270^{0}
\end{aligned}
\qquad [i=90^{0}]
\]
[wo die Bezeichnungen dieselben sind, wie in der Abhandlung »Über die Grenzen der geocentrischen Örter etc.« Band VI S. 106. Man hat dann die]
\[
\begin{aligned}
\text{Formeln:}\qquad &\cos t^{\prime}=\frac{k^{\prime}}{k}\cos t\\[5pt]
&r^{\prime}=\frac{k^{\prime}}{1-e^{\prime}\sin t^{\prime}}\\[5pt]
&r^{\prime}\cos t^{\prime}-k\cos t=\Delta\cos\alpha\cos\beta\\[5pt]
&-k\sin t=\Delta\sin\alpha\cos\beta\\[5pt]
&r^{\prime}\sin t^{\prime}=\Delta\sin\beta.
\end{aligned}
\]

[In diesem Falle existiren zwei getrennte Limitenlinien, welche sich selbst schneiden können, und zwar findet sich die] critische Stelle [für]
\[
\sin t^{\prime}=\BareRoot[3]{\frac{1-\dfrac{k^{\prime}k^{\prime}}{kk}}{e^{\prime}}}\mathpunct{\cdot}
\]
[Es sind hier vier Typen von Limiten zu unterscheiden, für welche die folgenden Zahlen Beispiele geben:]
\begin{center}
Bahn I.\\[3pt]
Critische Stelle \(t=90^{0}\)\\
\(e^{\prime}=0{,}36\)\\
\(\log e^{\prime}=9{,}55630\)\par\smallskip

\end{center}

[Die Rechnung ist nur für die nördliche Limitenlinie ausgeführt und für diese lässt sich] also bei symmetrischer Lage der Übergang [von einem Typus zum andern durch die folgenden Figuren darstellen:]
\SourceLeaf{327}
\begin{center}
%
\end{center}

[Als Mittelpunkt der Figuren ist der Nordpol der innern Bahn vorzustellen; die Zahlen in den Figuren bedeuten die Anzahl der Arten, auf welche die betreffenden Theile der Himmelskugel geocentrische Örter sein können.]
\begin{center}\rule{.22\textwidth}{.3pt}\end{center}

\clearpage
\SourceLeaf{328}
\pdfbookmark[1]{Bemerkungen zu den Zusätzen}{orig-zusaetze-bemerkungen}
\begin{center}
\textbf{BEMERKUNGEN.}
\end{center}

Die Notizen [2], [4], [5], [13], [15] finden sich in einem Handbuche; [3], [9], [10], [17], [18] auf losen Blättern; [1] u. [12] in \textsc{Gauss}’ Exemplaren des Berliner Astronomischen Jahrbuchs für 1805 und 1818; [6] in \textsc{Gauss}’ Exemplar von \textsc{Vega}, log.-trig. Handbuch, Leipzig, 1797; [7], [8], [11], [16] sind bereits an den angegebenen Orten veröffentlicht. Die Notiz [14] ist einem Heft mit dem Titel »Abhandlungen von \textsc{Carl Friedrich Gauss}, Erstes Heft« entnommen, welches von Herrn Professor \textsc{Jacobi} in Göttingen freundlichst zur Verfügung gestellt wurde und aus dem Nachlass von \textsc{Wilhelm Weber} stammt; im Einbande findet sich die Namenseintragung »\textsc{J. H. Westphal}, Danzig 1818«; es enthält ausser einigen Copien \textsc{Gauss}scher Aufsätze Notizen derselben Art, wie die Notiz [14], welche aus Vorlesungen oder sonstigen mündlichen Mittheilungen von \textsc{Gauss} herzurühren scheinen.

Der zweite Theil der Notiz [6] ist mit aufgenommen worden, obwohl er in keinem direkten Zusammenhang mit den Art. 88---90 steht; man vergleiche Band VIII, S. 128.

Die Formeln der Notiz [15] finden sich bereits in der Disquisitio de elementis ellipticis Palladis (Bd. VI, S. 17---18); sie sind hier in eine für die numerische Rechnung geeignetere Form gebracht. Auch das Resultat des numerischen Beispiels findet man a. a. O. S. 19; die Abweichung beim Werthe von \(C\) rührt daher, dass in der Notiz [15] bei der Herausgabe ein Rechenfehler verbessert wurde.

Über die Grenzen der geocentrischen Örter der Himmelskörper (Zodiakus, Notiz [16]---[18]) finden sich im Nachlass auf losen Blättern noch mehr einzelne Entwickelungen und Rechnungen, deren Bearbeitung sich aber wegen ihrer allzu fragmentarischen Beschaffenheit als unthunlich erwies.

Unerhebliche Änderungen des Originaltextes haben an mehrern Stellen vorgenommen werden müssen.
\begin{flushright}
\textsc{Brendel}.
\end{flushright}
\begin{center}
\rule{0.3\linewidth}{0.4pt}
\end{center}

\clearpage
\thispagestyle{empty}
\SourceLeaf{329}\pdfbookmark[0]{Zur parabolischen Bewegung}{orig-parabolische-bewegung}\hypertarget{orig-parabolische-bewegung}{}\zlabel{orig-parabolische-bewegung}
\vspace*{1.6in}
\begin{center}
{\Large ZUR PARABOLISCHEN BEWEGUNG.\par}
\end{center}
\clearpage
\fancyhead[L]{\small ZUR PARABOLISCHEN BEWEGUNG}
\SourceLeaf{331}\pdfbookmark[1]{Nachlass und Briefwechsel}{orig-parabolisch-nachlass}
\begin{center}
{\large NACHLASS UND BRIEFWECHSEL.\par}
\bigskip
[I. Zur Cometenbahnbestimmung.]\par
\medskip
\pdfbookmark[2]{1. Parabolische Bewegung. Zeit durch zwei Radios Vectores und Chorde.}{orig-parabolisch-001}[1.]\par
\medskip
Parabolische Bewegung.\par
\medskip

Zeit durch zwei Radios Vectores und Chorde.
\medskip

[Bezeichnungen, wie in Theoria motus corporum coelestium, Art.~108.]
\end{center}
\[
\begin{aligned}
r&=\tfrac{1}{2}p(1+\theta\theta),\qquad r'=\tfrac{1}{2}p(1+\theta'\theta')\\
\rho&=p(\theta'-\theta)\eta,\qquad \eta=\tfrac{1}{2}\BareRoot{(4+(\theta'+\theta)^2)}
\end{aligned}
\]
\[
r'+r=\tfrac{1}{4}p(4+2\theta\theta+2\theta'\theta')=\tfrac{1}{4}p(4\eta\eta+(\theta'-\theta)^2)
\]
\[
r'+r+\rho=\tfrac{1}{4}p(2\eta+\theta'-\theta)^2,\qquad
r'+r-\rho=\tfrac{1}{4}p(2\eta-\theta'+\theta)^2.
\]

Setzt man also
\[
\BareRoot{(r'+r+\rho)}=m,\qquad \pm\BareRoot{(r'+r-\rho)}=n,
\]
wo das obere oder untere Zeichen gelten soll, je nachdem die Bewegung weniger oder mehr als \(180^0\) beträgt, so ist
\[
\begin{aligned}
m&=\BareRoot{p}\,.(\eta+\tfrac{1}{2}\theta'-\tfrac{1}{2}\theta)\\
&=\frac{\rho}{(\theta'-\theta)\BareRoot{p}}+\frac{(\theta'-\theta)\BareRoot{p}}{2}\\[.5ex]
n&=\BareRoot{p}\,.(\eta-\tfrac{1}{2}\theta'+\tfrac{1}{2}\theta)\\
&=\frac{\rho}{(\theta'-\theta)\BareRoot{p}}-\frac{(\theta'-\theta)\BareRoot{p}}{2}\mathpunct{\cdot}
\end{aligned}
\]
Also
\[
m-n=(\theta'-\theta)\BareRoot{p};
\]
ferner ist
\[
r'-r=\tfrac{1}{2}p(\theta'-\theta)(\theta'+\theta),
\]
also
\[
\frac{2(r'-r)}{m-n}=(\theta'+\theta)\BareRoot{p},
\]
\SourceLeaf{332}[womit man erhält]
\[
\begin{aligned}
\theta\BareRoot{p}&=\frac{2(r'-r)-(m-n)^2}{2(m-n)}\\[.5ex]
\theta'\BareRoot{p}&=\frac{2(r'-r)+(m-n)^2}{2(m-n)}\mathpunct{\cdot}
\end{aligned}
\]

Weiter ist
\[
\begin{aligned}
\rho\rho&=pp(\theta'-\theta)^2\eta\eta\\
&=pp(\theta'-\theta)^2+\tfrac{1}{4}pp(\theta'-\theta)^2(\theta'+\theta)^2\\
&=pp(\theta'-\theta)^2+(r'-r)^2
\end{aligned}
\]
[oder, da \(2\rho=mm-nn\),]
\[
\frac{\rho\rho-(r'-r)^2}{(m-n)^2}=p=\frac{(mm-nn)^2-4(r'-r)^2}{4(m-n)^2}\mathpunct{\cdot}
\]

[Sind nun \(t\) resp. \(t'\) die seit dem Durchgang durch das Perihel verflossenen Zeiten, so wird also]
\[
\begin{aligned}
t&=\frac{p^{\frac{3}{2}}}{6k}(3\theta+\theta^3)=\frac{p}{2k}\theta\BareRoot{p}+\frac{1}{6k}(\theta\BareRoot{p})^3\\[.5ex]
&=\frac{1}{48k(m-n)^3}\Bigl\{(2(r'-r)-(m-n)^2)^3\\
&\qquad-3(2(r'-r)-(m-n)^2)(4(r'-r)^2-(mm-nn)^2)\Bigr\}\\[.5ex]
&=\frac{1}{12k(m-n)^3}\Bigl\{-4(r'-r)^3+3(r'-r)(m-n)^2(mm+nn)\\
&\qquad-(m-n)^4(mm+mn+nn)\Bigr\}
\end{aligned}
\]
[und analog]
\[
\begin{aligned}
t'&=\frac{1}{12k(m-n)^3}\Bigl\{-4(r'-r)^3+3(r'-r)(m-n)^2(mm+nn)\\
&\qquad+(m-n)^4(mm+mn+nn)\Bigr\}.
\end{aligned}
\]

Also:
\[
\begin{aligned}
\mathrm{[I]}\quad&t'-t=\frac{1}{6k}(m^3-n^3)\\[1ex]
\mathrm{[II]}\quad&\tfrac{1}{2}(t'+t)=\frac{1}{6k}\left\{-2\left(\frac{r'-r}{m-n}\right)^2+\frac{3(r'r'-rr)}{m-n}\right\}\mathpunct{\cdot}
\end{aligned}
\]

Letztere Formel allein findet sich leichter so:
\[
\begin{aligned}
&\tfrac{1}{2}(t'+t)=\frac{p^{\frac{3}{2}}}{12k}(\theta'+\theta)(3+\theta'\theta'-\theta'\theta+\theta\theta)\\
&\qquad=\frac{p^{\frac{3}{2}}}{12k}(\theta'+\theta)\left(\frac{3(r'+r)}{p}-\tfrac{1}{2}(\theta'+\theta)^2\right)\\[.5ex]
&\qquad=\frac{r'+r}{4k}\cdot\frac{2(r'-r)}{m-n}-\frac{1}{24k}\left(\frac{2(r'-r)}{m-n}\right)^3\\[.5ex]
\mathrm{[II^{*}]}\quad&\qquad=\frac{1}{2k}\cdot\frac{r'r'-rr}{m-n}-\frac{1}{3k}\left(\frac{r'-r}{m-n}\right)^3\mathpunct{\cdot}
\end{aligned}
\]
\begin{center}\rule{.3\linewidth}{.4pt}\end{center}

\clearpage
\SourceLeaf{333}\pdfbookmark[2]{2. Zur Berechnung der Chorde aus der Zeit}{orig-parabolisch-002}
\begin{center}
[2.]\par
\medskip
Zur Berechnung der Chorde \(\rho\) aus der Zeit \(=T\;[=t'-t]\), u[nd der] Summe der beiden Rad[ien] \(=r+r'\).
\end{center}
\[
6kT=(r+r'+\rho)^{\frac{3}{2}}-(r+r'-\rho)^{\frac{3}{2}}.
\]

Es sei
\[
\frac{\BareRoot{\left(1+\frac{\rho}{r+r'}\right)}-\BareRoot{\left(1-\frac{\rho}{r+r'}\right)}}{\BareRoot{8}}=\sin\psi
\]
\[
\frac{1-\BareRoot{\left(1-\frac{\rho\rho}{(r+r')^2}\right)}}{4}=\sin\psi^2
\]
\[
\frac{1+\BareRoot{\left(1-\frac{\rho\rho}{(r+r')^2}\right)}}{2}=\cos2\psi
\]
\[
\frac{\BareRoot{\left(1+\frac{\rho}{r+r'}\right)}+\BareRoot{\left(1-\frac{\rho}{r+r'}\right)}}{2}=\BareRoot{\cos2\psi}
\]
\[
\mathrm{[I]}\qquad \frac{\rho}{\BareRoot{8}\,.(r+r')}=\sin\psi\,.\BareRoot{\cos2\psi}.
\]

[Ferner ist, wenn vorübergehend \(t=\BareRoot{\left(1+\frac{\rho}{r+r'}\right)}\) und \(u=\BareRoot{\left(1-\frac{\rho}{r+r'}\right)}\) gesetzt wird,]
\[
\begin{aligned}
6kT&=(r+r')^{\frac{3}{2}}(t-u)(tt+tu+uu)\\
&=(r+r')^{\frac{3}{2}}(t-u)\left(3-\frac{(t-u)^2}{2}\right)
\end{aligned}
\]
[also, wegen] \(\frac{t-u}{\BareRoot{8}}=\sin\psi\):
\[
\mathrm{[II]}\qquad \frac{3}{\BareRoot{2}}\frac{kT}{(r+r')^{\frac{3}{2}}}=\sin3\psi.
\]
[Nachdem \(\psi\) aus Gleichung II gefunden ist, ergibt sich \(\rho\) aus Gleichung I.]
\begin{center}\rule{.3\linewidth}{.4pt}\end{center}

\clearpage
\pdfbookmark[2]{3. Bestimmung der Elemente}{orig-parabolisch-003}
\begin{center}
[3.]\par
\medskip
Zur parabolischen Bewegung.\par
\medskip
[Bestimmung der Elemente durch zwei Radios Vectores \(r\), \(r'\) und Chorde \(\rho\).]
\end{center}

Es sei
\[
\mathrm{[1]}\qquad \frac{r'-r}{\rho}=\sin\psi,\qquad \frac{\rho}{r'+r}=\sin\varphi.
\]
\SourceLeaf{334}[Mit den Bezeichnungen der Theoria motus Art. 98 und 108 hat man:
\[
\begin{gathered}
\frac{p(r'+r)}{2rr'}=1+\cos f\cos F,\qquad
\frac{p(r'-r)}{2rr'}=\sin f\sin F\\
\frac{pp}{rr'}=(\cos f+\cos F)^2;
\end{gathered}
\]
also
\[
\begin{gathered}
\frac{r'+r}{2p}=\frac{1+\cos f\cos F}{(\cos f+\cos F)^2}\mathpunct{\raisebox{.45ex}{,}}\\
\frac{r'-r}{2p}=\frac{\sin f\sin F}{(\cos f+\cos F)^2}
\end{gathered}
\]
oder, da
\[
p=\frac{\rho}{\eta(\theta'-\theta)}\mathpunct{\raisebox{.45ex}{,}}
\]
wo
\[
\begin{gathered}
\eta\eta=1+\tfrac14(\theta'+\theta)^2=\frac{1+\cos f^2+2\cos f\cos F}{(\cos f+\cos F)^2}\mathpunct{\raisebox{.45ex}{,}}\\
\theta'-\theta=\frac{2\sin f}{\cos f+\cos F}\mathpunct{\raisebox{.45ex}{,}}
\end{gathered}
\]
so wird
\[
\begin{gathered}
\frac{\rho}{r'+r}=\sin\varphi=\frac{\sin f\BareRoot{(1+\cos f^2+2\cos f\cos F)}}{1+\cos f\cos F}\\
\frac{r'-r}{\rho}=\sin\psi=\frac{\sin F}{\BareRoot{(1+\cos f^2+2\cos f\cos F)}}\mathpunct{\cdot}
\end{gathered}
\]

Hieraus:
\[
\begin{gathered}
\cos\varphi=\frac{\cos f(\cos f+\cos F)}{1+\cos f\cos F}\mathpunct{\raisebox{.45ex}{,}}\\
\cos\psi=\frac{\cos f+\cos F}{\BareRoot{(1+\cos f^2+2\cos f\cos F)}}\mathpunct{\raisebox{.45ex}{,}}
\end{gathered}
\]
also]
\[
\mathrm{[2]}\qquad \cos\psi\,\mathrm{tang}\,\varphi=\mathrm{tang}\,f
\]
[woraus \(f\) gefunden wird.

Ferner
\[
\begin{gathered}
\sin\varphi\sin\psi=\frac{\sin f\sin F}{1+\cos f\cos F}\\
\sin\varphi\cos\psi=\frac{\sin f(\cos f+\cos F)}{1+\cos f\cos F}\mathpunct{\raisebox{.25ex}{;}}
\end{gathered}
\]
hieraus
\[
\begin{gathered}
\sin\varphi\sin(F-\psi)=\cos f\sin\varphi\sin\psi=\sin f\,\mathrm{tang}\,\psi\cos\varphi\\
\sin\varphi\cos(F-\psi)=\sin f.
\end{gathered}
\]

Diese Gleichungen selbst, oder die daraus folgenden:]
\[
\mathrm{tang}\,\psi\cos\varphi=\mathrm{tang}\,(F-\psi)
\]
oder
\[
\begin{gathered}
\sin f\sin\psi\,\mathrm{tang}\,\tfrac12\varphi=\sin(2\psi-F)\\
\sin f\sin\psi\,\mathrm{cotang}\,\tfrac12\varphi=\sin F
\end{gathered}
\]
\SourceLeaf{335}[dienen zur Bestimmung von \(F\);] die wahren Anomalien [sind dann] \(F-f\) und \(F+f\).

[Weiter ist
\[
\frac{r'+r}{2p}=\frac{\sin f}{\sin F}\frac{\mathrm{tang}\,\psi}{\sin\varphi\cos\psi}=\frac{\mathrm{tang}\,\tfrac12\varphi}{\sin\varphi\cos\psi^2}\mathpunct{\raisebox{.45ex}{,}}
\]
also]
\[
q=\left[\frac p2=\right]\tfrac12(r'+r)\cos\tfrac12\varphi^2\,.\cos\psi^2,
\]
[woraus \(q\) bekannt ist.

Zur Berechnung der seit dem Periheldurchgange verflossenen Zeiten hat man mit der Bezeichnung der Notiz 1:
\[
\begin{aligned}
mm&=2(r'+r)\cos(45^0-\tfrac12\varphi)^2\\
nn&=2(r'+r)\sin(45^0-\tfrac12\varphi)^2\\
mn&=(r'+r)\cos\varphi
\end{aligned}
\]
also
\[
\begin{aligned}
m+n&=2\BareRoot{(r'+r)}\,.\cos\tfrac12\varphi\\
m-n&=2\BareRoot{(r'+r)}\,.\sin\tfrac12\varphi.
\end{aligned}
\]
Da nun
\[
r'-r=(r'+r)\sin\psi\sin\varphi,
\]
so wird]
\[
\tfrac12(t'+t)=\frac{(r'+r)^{\frac32}\sin\psi\cos\tfrac12\varphi}{6k}(3-2\sin\psi^2\cos\tfrac12\varphi^2).
\]
\begin{center}\rule{.3\linewidth}{.4pt}\end{center}

\clearpage
\pdfbookmark[2]{4. Verhältniss von Dreieck und Sector}{orig-parabolisch-004}
\begin{center}
[4.]\par
\medskip
[Verhältniss von Dreieck und Sector zwischen zwei Radiis vectoribus in der parabolischen Bewegung.]
\end{center}

[Nach dem Vorigen findet man:
\[
\begin{aligned}
m^3-n^3&=2^{\frac32}(r'+r)^{\frac32}\bigl(\cos(45^0-\tfrac12\varphi)^3-\sin(45^0-\tfrac12\varphi)^3\bigr)\\
&=2(r'+r)^{\frac32}\sin\tfrac12\varphi\,.(2+\cos\varphi),
\end{aligned}
\]
also]
\[
2k(t'-t)=\rho\BareRoot{(r'+r)}\frac{2+\cos\varphi}{3\cos\tfrac12\varphi}\mathpunct{\cdot}
\]

[Hieraus ergibt sich der in der Zeit \(t'-t\) beschriebene Ausschnitt
\[
=\frac{k\BareRoot q}{\BareRoot2}(t'-t)=\frac{\rho(r'+r)}4\frac{2+\cos\varphi}3\cos\psi.
\]

\SourceLeaf{336}Das Dreieck zwischen \(r\) und \(r'\) ist aber
\[
\begin{aligned}
&=\tfrac14\BareRoot{\bigl((r'+r+\rho)(r'+r-\rho)(\rho+r'-r)(\rho-r'+r)\bigr)}\\
&=\frac{\rho(r'+r)}4\cos\varphi\cos\psi;
\end{aligned}
\]
also]
\[
\frac{\mathrm{Ausschnitt}}{\mathrm{Dreieck}}=\frac{2+\cos\varphi}{3\cos\varphi}\mathpunct{\cdot}
\]
\begin{center}\rule{.3\linewidth}{.4pt}\end{center}

[Durch Entwickelung der Gleichung \(6k(t'-t)=(r'+r+\rho)^{\frac32}-(r'+r-\rho)^{\frac32}\) ergibt sich:]
\[
\begin{gathered}
\begin{aligned}
2k(t'-t)=\rho\BareRoot{(r'+r)}\,.\bigl\{1&-\tfrac1{24}a-\tfrac1{128}aa-\tfrac3{1024}a^3\\
&-\bigl[\tfrac{143}{98304}a^4\bigr]\mathrm{etc.}\bigr\}
\end{aligned}\\
\frac{\mathrm{Ausschnitt}}{\mathrm{Dreieck}}=1+\tfrac13a+\tfrac14aa+\tfrac5{24}a^3+\tfrac{35}{192}a^4+\mathrm{etc.},
\end{gathered}
\]
wo \(a=\dfrac{\rho\rho}{(r'+r)^2}\ [=\sin\varphi^2].\)

Setzt man \(\dfrac{4kk(t'-t)^2}{(r'+r)^3}=\beta,\) so wird
\[
\beta=a-\tfrac1{12}aa-\tfrac1{72}a^3-\tfrac1{192}a^4-\tfrac1{384}a^5-\mathrm{etc.}
\]
Folglich
\[
\frac{\mathrm{Dreieck}}{\mathrm{Ausschnitt}}=1-\tfrac13\beta-\tfrac16\beta\beta-\tfrac19\beta^3-\tfrac{55}{648}\beta^4-\mathrm{etc.}
\]
\begin{center}\rule{.3\linewidth}{.4pt}\end{center}

[Die obige Reihe im Ausdruck für \(2k(t'-t)\) lässt sich sehr nahe darstellen durch]
\[
\BareRoot[10]{(1-\tfrac5{12}a)}.
\]
\begin{center}\rule{.3\linewidth}{.4pt}\end{center}

[Setzt man
\[
\begin{gathered}
\frac{\rho}{r'+r}=\biggr]x=\sin\varphi,\\
\left[\frac{\rho\BareRoot{(r'+r)}}{2k(t'-t)}=\right]y=\frac{3\cos\tfrac12\varphi}{2+\cos\varphi}\mathpunct{\raisebox{.45ex}{,}}
\end{gathered}
\]
so ist]
\[
(1+x)^{\frac32}-(1-x)^{\frac32}=\frac{3x}y\mathpunct{\cdot}
\]

[Zur Lösung dieser Gleichung kann man sich eine Tafel von folgender Form entwerfen:]
\SourceLeaf{337}
\[
\setlength{\arraycolsep}{5pt}
\GaussNewcommand{\arraystretch}{1.08}
\begin{array}{r|r||r|r||r|r||r|r}
\hline
\log x&\log y&\log x&\log y&\log x&\log y&\log x&\log y\\
\hline\hline
-10&&-10&&-10&&-10&\\
8{,}22&0{,}00000&9{,}00&0{,}00018&9{,}32&0{,}00080&9{,}64&0{,}00360\\
8{,}23&1&9{,}01&19&9{,}33&84&9{,}65&377\\
8{,}45&1&9{,}02&20&9{,}34&87&9{,}66&396\\
8{,}46&2&9{,}03&21&9{,}35&92&9{,}67&416\\
8{,}57&2&9{,}04&22&9{,}36&96&9{,}68&436\\
8{,}58&3&9{,}05&23&9{,}37&101&9{,}69&458\\
8{,}64&3&9{,}06&24&9{,}38&105&9{,}70&481\\
8{,}65&4&9{,}07&25&9{,}39&110&9{,}71&505\\
8{,}69&4&9{,}08&26&9{,}40&116&9{,}72&530\\
8{,}70&5&9{,}09&27&9{,}41&121&9{,}73&557\\
8{,}74&5&9{,}10&29&9{,}42&127&9{,}74&585\\
8{,}75&6&9{,}11&30&9{,}43&133&9{,}75&615\\
8{,}77&6&9{,}12&32&9{,}44&140&9{,}76&647\\
8{,}78&7&9{,}13&33&9{,}45&146&9{,}77&680\\
8{,}80&7&9{,}14&35&9{,}46&153&9{,}78&715\\
8{,}81&8&9{,}15&36&9{,}47&161&9{,}79&752\\
8{,}83&8&9{,}16&38&9{,}48&168&9{,}80&791\\
8{,}84&9&9{,}17&40&9{,}49&176&9{,}81&833\\
8{,}85&9&9{,}18&42&9{,}50&185&9{,}82&877\\
8{,}86&10&9{,}19&44&9{,}51&194&9{,}83&924\\
8{,}88&10&9{,}20&46&9{,}52&203&9{,}84&973\\
8{,}89&11&9{,}21&48&9{,}53&213&9{,}85&1026\\
8{,}90&11&9{,}22&50&9{,}54&223&9{,}86&1082\\
8{,}91&12&9{,}23&53&9{,}55&234&9{,}87&1142\\
8{,}92&13&9{,}24&55&9{,}56&245&9{,}88&1205\\
8{,}93&13&9{,}25&58&9{,}57&257&9{,}89&1273\\
8{,}94&14&9{,}26&60&9{,}58&270&9{,}90&1346\\
8{,}95&14&9{,}27&63&9{,}59&283&\text{—}&\text{—}\\
8{,}96&15&9{,}28&66&9{,}60&297&\text{—}&\text{—}\\
8{,}97&16&9{,}29&69&9{,}61&311&\text{—}&\text{—}\\
8{,}98&17&9{,}30&73&9{,}62&327&\text{—}&\text{—}\\
8{,}99&0{,}00017&9{,}31&0{,}00076&9{,}63\mathpunct{\cdot}&0{,}00343&0{,}00&0{,}02558
\end{array}
\]
\begin{center}\rule{.3\linewidth}{.4pt}\end{center}

\clearpage
\SourceLeaf{338}
\pdfbookmark[2]{5. Gauss an Olbers, 7. Januar 1815}{orig-parabolisch-005}
\begin{center}
[5.]\par
\medskip
\textsc{Gauss} an \textsc{Olbers}, Göttingen, 7. Januar 1815.
\end{center}
\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .\par
Ich habe Ihnen in meinem vorigen Briefe die Annäherungsformel für die Zwischenzeit
\[
t''-t=3mk\BareRoot{(r+r'')}\,.\BareRoot[10]{\left(1-\tfrac5{12}\frac{kk}{(r+r'')^2}\right)}\text{\begingroup\GaussNewcommand{\thefootnote}{[*]}\footnotemark\endgroup}
\]
\HistoricalDisplayNoteText{Hier bezeichnet, abweichend von den vorstehenden Notizen, \(k\) die Chorde, \(\frac1{6m}\) die im Vorigen mit \(k\) bezeichnete Constante, vgl. S. 330.]}
geschrieben und gesagt, dass sie in den meisten Fällen hinreichend genau sei. Ich hätte sagen sollen, es werde in der Praxis kein Fall vorkommen, wo sie nicht überflüssig genau wäre. So lange \(k<\tfrac12(r+r'')\), afficirt der Fehler noch nicht die 5\textsuperscript{te} Decimale. Es ist eine Lust, zu sehen, wie bequem die Versuche für \(u\) danach durchgeführt werden. Jeder Versuch erfordert bloss 8 Aufschlagungen, 3 in den Logarithmen, 4 in den Sinustafeln und eine in meiner Hülfstafel für Logarithmen von Summen und Differenzen. Um so wenig wie möglich zu schreiben zu haben, setze ich \(r\BareRoot{\frac{12}5}=s\), \(r''\BareRoot{\frac{12}5}=s''\); dadurch wird, wenn man noch \(\frac{k}{s+s''}=\sin Q\) setzt:
\[
\frac{t''-t}{m\BareRoot[4]{\frac{135}4}}=\frac{k\BareRoot{(s+s'')}}{\BareRoot[5]{\sec Q}}\mathpunct{\cdot}
\]

Die ganze Rechnung besteht also vorher nur noch in folgendem:
\[
\begin{aligned}
\frac{bB}{u+c}&=\operatorname{tang}\theta,&\frac{b''B''}{u+c''}&=\operatorname{tang}\theta'',&\frac Au&=\operatorname{tang}\eta\\[5pt]
\frac{B\BareRoot{\frac{12}5}}{\sin\theta}&=s,&\frac{B''\BareRoot{\frac{12}5}}{\sin\theta''}&=s'',&\frac A{\sin\eta}&=\frac u{\cos\eta}=k.
\end{aligned}
\]

\SourceLeaf{339}\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .\par
Die ausserordentliche Leichtigkeit dieser Versuche macht, dass es ziemlich gleichgültig ist, mit was für einem Werthe von \(u\) man den Anfang macht. Indessen kann man doch auch hiebei einigermassen methodisch zu Werke gehen. Um nicht ganz im Blinden zu tappen, bestimme ich den ersten Werth von \(u\) auf folgende Art. Ich setze
\[
\frac{\BareRoot[6]{(A^4BB'')}}{\left(\frac{t''-t}{m\BareRoot{18}}\right)^{\frac23}}=\sin P,
\]
\[
u=-\tfrac16(c+c'')+\cos P\cdot\left(\frac{t''-t}{m\BareRoot{18}}\right)^{\frac23}\cdot\BareRoot[6]{(bb'')},
\]
was freilich nur eine höchst grobe Annäherung sein kann. Der Grund dieser Formel ist folgender. Ich abstrahire anfangs von \(\BareRoot[5]{\sec Q}\). Ich setze:
\[
\tfrac12(r+r'')=\BareRoot{\left\{\left(\frac{u+\frac12(c+c'')}{\BareRoot{(bb'')}}\right)^2+\BareRoot{(BB'')}^2\right\}}
\]
und, was freilich noch kühner ist,
\[
k^{\frac23}\left(\frac{r+r''}2\right)^{\frac13}=\BareRoot{\left\{\left(\frac{u+\frac16(c+c'')}{\BareRoot[3]{(\BareRoot{(bb'')})}}\right)^2+\left(A^{\frac23}(\BareRoot{(BB'')})^{\frac13}\right)^2\right\}}.
\]
Nachdem ich mit diesem ersten Werthe von \(u\) die Rechnung durchgeführt habe, erhalte ich den Fehler in Beziehung auf \(\log\frac{t''-t}{m\BareRoot[4]{\frac{135}4}}\mathpunct{\cdot}\) Jetzt mache ich die zweite Hypothese nicht auf gut Glück, sondern ich überlege, dass eine Veränderung von \(u\) bei mässigen Zwischenzeiten immer viel stärker auf \(\log k\) als auf \(\tfrac12\log(r+r'')\) wirkt, \(\sec Q\) gar nicht zu gedenken. Ich werfe also den ganzen Fehler der ersten Hypothese auf \(\log k\), und gehe so bei der zweiten Hypothese von dem geänderten Werthe von \(\log k\) aus, um danach \(u\) vermittelst der Formeln
\[
\frac Ak=\sin\eta,\qquad u=k\cos\eta
\]
zu bestimmen. Nachdem nun auch diese Hypothese durchgerechnet und ihr Fehler ausgemittelt ist, bestimme ich den dritten Werth von \(u\) schon durch Interpolation, und habe nun schon gewonnen Spiel. Sehen Sie hier die Anwendung auf das Beispiel meiner Abhandlung:

Die obige Formel gibt:
\[
\mathrm{I.}\quad u=0{,}15599.
\]

Aus der Zwischenzeit folgt \(\log\frac{t''-t}{m\BareRoot[4]{\frac{135}4}}=9{,}77932\), aus diesem Werthe \SourceLeaf{340}von \(u\) hingegen, wobei \(\log k=9{,}36029\) wird, folgt dafür \(9{,}65406\), also zu klein um 12526 Einheiten in der fünften Stelle. Ich nehme also für die zweite Hypothese \(\log k=9{,}48555\), woraus
\[
\mathrm{II.}\quad u=0{,}25561.
\]

Der Fehler dieser Hypothese wird \(+1598\), sie gibt nemlich \(9{,}79530\). Hienach finde ich durch Interpolation Verbesserung des zweiten \(u\): \(-0{,}01127\), also
\[
\mathrm{III.}\quad u=0{,}24434.
\]

Der Fehler dieser Hypothese ist \(+67\), also durch abermalige Interpolation zwischen II und III
\[
\mathrm{IV.}\quad u=0{,}24385,
\]
welcher Werth bis auf die letzte Einheit richtig ist. In meiner Abhandlung steht \(0{,}24388\), aber dort ist nach der strengen Formel gerechnet, die, wenn man nur fünf Decimalen anwendet, weniger zuverlässig ist als die Näherungsformel. Sehen Sie hier in extenso die Durchführung des vierten Versuchs. Die rothen\HistoricalNoteEight{Die im Original mit rother Tinte geschriebenen Zahlen sind hier unterstrichen.]} Zahlen sind bei allen Versuchen dieselben und die Bedeutung der einzelnen Zahlen steht daneben:
\begingroup
\small
\setlength{\arraycolsep}{5pt}
\GaussNewcommand{\arraystretch}{1.35}
\[
\begin{array}{rrr@{\quad}l}
0{,}24385&&&u\\
\underline{0{,}31365}&&&c\\
\underline{0{,}95443}&&&c''\\
\underline{9{,}74351}&\underline{9{,}91066}&\underline{9{,}22527}&bB,\ b''B'',\ A\\
9{,}74624&0{,}07856&9{,}38712&u+c,\ u+c'',\ u\\
\underline{0{,}17717}&\underline{0{,}05049}&9{,}91567&B\BareRoot{\frac{12}5},\ B''\BareRoot{\frac{12}5},\ \cos\eta\\
9{,}84812&9{,}74970&&\sin\theta,\ \sin\theta''\\
0{,}32905&&&s\\
0{,}30079&&&s''\\
0{,}28713&&&\text{\footnotemark}\\
0{,}61618&&&s+s''
\end{array}
\]
\[
\left.\begin{array}{r}9{,}47145\\0{,}30809\\-22\end{array}\right\}
9{,}77932\ \text{vollkommen genau}
\qquad
\left.\begin{array}{l}k\\\BareRoot{(s+s'')}\\-\BareRoot[5]{\sec Q}\end{array}\right\}\text{Resultat}
\]
\endgroup
\footnotetext{Aus der zweiten Columne meiner Hülfstafel, indem man in die erste mit der Differenz der Logarithmen von \(s\) und \(s''\) eingeht.}

\SourceLeaf{341}\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .\par
Ich bemerke noch, dass von den oben behuf der ersten Annäherung gemachten Voraussetzungen die erste bei mässigen Zwischenzeiten völlig \textls[150]{legitim} ist. Insofern \(r\), \(r''\) ähnliche Functionen von Grössen sind, die sich nach dem Gesetz der Stetigkeit ändern, kann man näherungsweise das arithmetische Mittel \(\tfrac12(r+r'')\) als dieselbe Function der respectiven Mittel ansehen. Die Ausdehnung auf \(k\) kann freilich in manchen Fällen gar zu gewagt sein, indessen ist der Versuch auf alle Fälle unschädlich. Lässt man die letzte Licenz weg, so wird \(u\) durch folgende Gleichung zu bestimmen sein:
\[
\BareRoot[4]{(bb'')}\cdot\frac{t''-t}{m\BareRoot{18}}=\BareRoot{(uu+AA)}\,.\BareRoot[4]{\left\{\bigl(u+\tfrac12(c+c'')\bigr)^2+bb''BB''\right\}},
\]
die entwickelt auf den 6. Grad steigen würde, aber sich leicht durch Versuche auflösen lässt. Dies wird wohl immer eine wirklich brauchbare Annäherung geben. In unserm Beispiel folgt daraus \(u=0{,}2382\), wie Sie sehen, der Wahrheit schon sehr nahe. Am besten wird es wohl sein, vermittelst dieser Gleichung nur eine oder zwei Ziffern von \(u\) zu berechnen, und dann sofort zu den genauen Versuchen zu schreiten.
\par\medskip\noindent\makebox[\linewidth]{\rule{.18\linewidth}{.35pt}}\par

\clearpage
\pdfbookmark[2]{6. Gauss an Olbers, 13. Januar 1815}{orig-parabolisch-006}
\begin{center}
[6.]\par
\medskip
\textsc{Gauss} an \textsc{Olbers}, Göttingen, 13. Januar 1815.
\end{center}
\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .\par
Ich habe mich diese Woche hindurch noch mit der Theorie der Cometenbahnen beschäftigt, und bin noch auf eine Vereinfachung gekommen, nach welcher mir nun nichts mehr zu wünschen übrig zu bleiben scheint. Ich finde nemlich für die Zwischenzeit den Ausdruck:
\[
t''-t=3mk\BareRoot{(r+r'')}\cdot\BareRoot{\left(1-\frac{27m^4k^6}{4(t''-t)^4}\right)}\mathpunct{\raisebox{.45ex}{,}}
\]
der in allen in der Praxis vorkommenden Fällen genau genug ist. Nach völliger Strenge sollte die letzte Quadratwurzel eine unendliche Reihe sein, die, wenn ich der Kürze halber \(\frac{27m^4k^6}{4(t''-t)^4}=x\) setze, nach meiner Entwickelung wird \(=\BareRoot{(1-x-2x^3-8x^4-\ldots)}\) und wo also glücklicherweise das zweite Glied fehlt. Selbst, wenn \(k=\tfrac12(r+r'')\), würde \(x\) nur etwa \(\frac1{47}\), also der Fehler, \SourceLeaf{342}wenn man sich auf \(\BareRoot{(1-x)}\) einschränkt, nur etwa \(\frac1{100000}\) des Ganzen\HistoricalNoteEight{In einem Exemplar der deutschen Übersetzung der Abhandlung »Observationes Cometae secundi A. 1813 etc.« findet sich die handschriftliche Bemerkung:] NB. Die Reihe \(1-z-2z^3-8z^4-45z^5-272z^6-\ldots\) convergirt, so lange \(z<\frac{27}{256}\); für diese Grenze, der \(k=r+r''\) entspricht, wird ihr Werth \(=\frac89\).}. Ich wende nun obige Formel auf folgende Art an. Ich setze
\[
u=A\operatorname{tang}Q,
\]
wodurch
\[
k=\frac A{\cos Q}\quad\text{und}\quad\rho=\frac{g\cos(Q-\varphi)}{h\cos Q}\mathpunct{\cdot}
\]

Man hat also
\[
\begin{aligned}
(t''-t)^2\cos Q^2={}&9mmAA\left(1-\frac{27m^4A^6}{4(t''-t)^4\cos Q^6}\right)\\[4pt]
&\quad\Biggl\{\BareRoot{\left(BB+\left(\frac{A\operatorname{tang}Q+c}{b}\right)^2\right)}\\[4pt]
&\qquad+\BareRoot{\left(B''B''+\frac{A\operatorname{tang}Q+c''}{b''}\right)^2}\Biggr\}
\end{aligned}
\]
oder, indem ich folgende Bezeichnungen einführe
\[
\begin{gathered}
\frac{9mmAAB}{(t''-t)^2}=\delta,\qquad\frac{9mmAAB''}{(t''-t)^2}=\delta'',\\[5pt]
\frac A{bB}=\varepsilon,\qquad\frac A{b''B''}=\varepsilon'',\\[5pt]
\frac c{bB}=\eta,\qquad\frac{c''}{b''B''}=\eta'',\qquad\frac{27m^4A^6}{4(t''-t)^4}=\omega,
\end{gathered}
\]
wird:
\[
\begin{aligned}
\frac{\cos Q^2}{1-\dfrac\omega{\cos Q^6}}={}&\delta\BareRoot{\bigl(1+(\varepsilon\operatorname{tang}Q+\eta)^2\bigr)}\\[4pt]
&+\delta''\BareRoot{\bigl(1+(\varepsilon''\operatorname{tang}Q+\eta'')^2\bigr)}.
\end{aligned}
\]

Etwas einfacheres ist wohl nicht zu wünschen. Man könnte noch zwei Hülfswinkel \(\vartheta\), \(\vartheta''\) einführen, indem man
\[
\begin{aligned}
\delta\varepsilon&=\lambda\sin\vartheta, &\delta''\varepsilon''&=\lambda''\sin\vartheta''\\
\delta\eta&=\lambda\cos\vartheta, &\delta''\eta''&=\lambda''\cos\vartheta''
\end{aligned}
\]
setzte, wodurch die Gleichung würde
\[
\begin{aligned}
\frac{\cos Q^3}{1-\dfrac\omega{\cos Q^6}}={}&\BareRoot{\bigl(\delta\delta\cos Q^2+\lambda\lambda\cos(Q-\vartheta)^2\bigr)}\\[4pt]
&+\BareRoot{\bigl(\delta''\delta''\cos Q^2+\lambda''\lambda''\cos(Q-\vartheta'')^2\bigr)}.
\end{aligned}
\]

Man könnte selbst noch weiter gehen und durch bekannte Verwandlungen der Gleichung folgende Form geben:
\[
\begin{aligned}
\frac{\cos Q^3}{1-\dfrac\omega{\cos Q^6}}={}&\mu\BareRoot{\bigl(1+\nu\nu\cos(Q+\pi)^2\bigr)}\\[4pt]
&+\mu''\BareRoot{\bigl(1+\nu''\nu''\cos(Q+\pi'')^2\bigr)}.
\end{aligned}
\]

\SourceLeaf{343}Allein der Gewinn\footnote{Er würde nemlich \textls[150]{bloss} darin bestehen, dass man sogleich das Maximum und Minimum des Werthes der beiden Wurzelgrössen beurtheilen könnte, wodurch man, anfangs \(\omega\) vernachlässigend, \textls[150]{Grenzen} für \(\cos Q^3\) und folglich für \(Q\) erhielte. Bei der Berechnung jedes einzelnen Versuchs werden doch immer 7 Aufschlagungen erfordert, man wähle welche Form man wolle.} würde zu unerheblich sein, um die Mühe dieser Verwandlungen zu belohnen. Immer ist die Gleichung vollkommen strenge, sobald man statt des Nenners im ersten Theile die Reihe setzt
\[
1-\frac\omega{\cos Q^6}-\frac{2\omega^3}{\cos Q^{18}}-\frac{8\omega^4}{\cos Q^{24}}-\text{etc.}
\]

Das Problem ist also auf Eine Gleichung mit sieben bekannten Grössen gebracht, und ich glaube nicht, dass es möglich ist, es auf eine geringere Anzahl zu reduciren.

Die allgemeine Aufgabe, nemlich, wenn der mittelste Ort unvollständig bekannt ist, und man bloss irgend einen grössten Kreis kennt, worin er liegt — von welcher das Gegenwärtige eigentlich nur der einzelne Fall ist, wo dieser grösste Kreis durch den mittlern \(\odot\)ort geht — zu welcher man seine Zuflucht nehmen muss, so oft dieser \(\odot\)ort nahe bei der Richtung der geoc[entrischen] Bewegung liegt, diese allgemeine Aufgabe habe ich mir nun auch auf eine analoge Art durchgeführt und ein Musterbeispiel sorgfältig berechnet\HistoricalNoteEight{Siehe die folgende Notiz.]}. Der Natur der Sache nach ist die Arbeit hier viel verwickelter, ich komme am Ende auf zwei Gleichungen mit 11\HistoricalNoteDoubleUnbracketed{Jeder Versuch 11 Aufschlagungen erfordernd.} bekannten Grössen, und zweifle auch, ob es möglich ist, diese Anzahl kleiner zu machen. Wenn nach allen Abkürzungen jetzt die Berechnung einer Cometenbahn im ersten Fall im Minimum 1 Stunde erfordert (so ist es etwa bei mir), so möchte der andere Fall leicht 2—3 Stunden erfordern.
\par\medskip\noindent\makebox[\linewidth]{\rule{.18\linewidth}{.35pt}}\par

\clearpage
\SourceLeaf{344}
\pdfbookmark[2]{7. Allgemeine Theorie der Berechnung der Cometenbahnen}{orig-parabolisch-007}
\begin{center}
[7.]\par\medskip
Allgemeine Theorie der Berechnung der Cometenbahnen\par
[nebst Anwendung auf den zweiten Cometen des Jahrs 1813].
\end{center}
\begin{center}\small
\setlength{\tabcolsep}{3pt}
\begin{tabular}{c|c|c}
Beobachtungszeiten & Beobachtete Längen & Beobachtete Breiten\\\hline
\(t=[1813\ \text{April}]\ 7{,}55002\)&\(\alpha=271^{0}\,16'\,38''\)&\(\beta=+29^{0}\,2'\,0''\)\\
\(t'=\text{»}\quad\text{»}\quad14{,}54694\)&\(\alpha'=266\quad27\quad22\)&\(\beta'=+22\quad52\quad18\)\\
\(t''=\text{»}\quad\text{»}\quad21{,}59931\)&\(\alpha''=256\quad48\quad8\)&\(\beta''=+\ 9\quad53\quad12\)
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{c|c}
\shortstack{Längen der Sonne}&\shortstack{Logarithmen der Abstände\\von der Erde}\\\hline
\(\odot=17^{0}\,47'\,41''\)&\(\log R=0{,}00091\)\\
\(\odot'=24\quad38\quad45\)&\(\log R'=0{,}00175\)\\
\(\odot''=31\quad31\quad25\)&\(\log R''=0{,}00260\)
\end{tabular}
\end{center}
\noindent[\(r,r',r''\) die Abstände von der Sonne,\par
\noindent\(\rho,\rho',\rho''\) die Abstände von der Erde.]
\begin{center}Vorläufige Operationen:\end{center}
[Es ist
\[
\begin{aligned}
rr&=\rho\rho-2\rho R\cos\beta\cos(\alpha-\odot)+RR\\
r''r''&=\rho''\rho''-2\rho''R''\cos\beta''\cos(\alpha''-\odot'')+R''R'';
\end{aligned}
\]
setzt man, wie in der Abhandlung »Observationes cometae secundi A. MDCCCXIII« etc.]
\[
\begin{array}{l@{\quad}l}
[\mathrm{I}]&\begin{aligned}
\cos\psi&=\cos\beta\cos(\alpha-\odot),& A&=R\sin\psi\\
\cos\psi''&=\cos\beta''\cos(\alpha''-\odot''),& A''&=R''\sin\psi'',
\end{aligned}
\end{array}
\]
[so wird
\[
\begin{aligned}
rr&=(\rho-R\cos\psi)^2+AA\\
r''r''&=(\rho''-R''\cos\psi'')^2+A''A''.
\end{aligned}
\]

Legt man durch den ersten und dritten geocentrischen Ort einen grössten Kreis, der die Ekliptik im Punkte \(N\) unter dem Neigungswinkel \(J\) schneide, so ist, wenn die Länge dieses Punkts ebenfalls mit \(N\) bezeichnet wird,
\SourceLeaf{345}
\[
\begin{aligned}
\operatorname{tang}J\sin(\alpha-N)&=\operatorname{tang}\beta\\
\operatorname{tang}J\sin(\alpha''-N)&=\operatorname{tang}\beta'';
\end{aligned}
\]
\(J\) und \(N\) können aus den Formeln, vgl. Theoria motus corporum coelestium Art. 78,]
\[
\begin{array}{l@{\quad}l}
[\mathrm{II}]&\begin{aligned}
\operatorname{tang}J\sin(\alpha-N)&=\operatorname{tang}\beta\\
\operatorname{tang}J\cos(\alpha-N)&=\frac{\operatorname{tang}\beta''-\operatorname{tang}\beta\cos(\alpha''-\alpha)}{\sin(\alpha''-\alpha)}
\end{aligned}
\end{array}
\]
[berechnet werden.

Indem man die Längen vom Punkte \(N\) aus zählt, hat man für die Chorde zwischen dem ersten und dritten Ort
\[
\begin{aligned}
\text{Chorde}^2={}&\bigl\{\rho''\cos\beta''\cos(\alpha''-N)-\rho\cos\beta\cos(\alpha-N)\\
&\qquad{}-R''\cos(\odot''-N)+R\cos(\odot-N)\bigr\}^2\\
&+\bigl\{\rho''\cos\beta''\sin(\alpha''-N)-\rho\cos\beta\sin(\alpha-N)\\
&\qquad{}-R''\sin(\odot''-N)+R\sin(\odot-N)\bigr\}^2\\
&+\{\rho''\sin\beta''-\rho\sin\beta\}^2.
\end{aligned}
\]

Man setze
\[
\begin{aligned}
R''\cos(\odot''-N)-R\cos(\odot-N)&=f\cos(F-N)\\
R''\sin(\odot''-N)-R\sin(\odot-N)&=f\sin(F-N)
\end{aligned}
\]
und bezeichne mit \(K,K''\) die Abstände des ersten und dritten geocentrischen Orts vom Punkte \(N\); alsdann ist
\[
\begin{aligned}
\cos\beta\cos(\alpha-N)&=\cos K,\\
\cos\beta\sin(\alpha-N)&=\cos J\sin K,\\
\sin\beta&=\sin J\sin K\\
\cos\beta''\cos(\alpha''-N)&=\cos K'',\\
\cos\beta''\sin(\alpha''-N)&=\cos J\sin K'',\\
\sin\beta''&=\sin J\sin K'',
\end{aligned}
\]
womit wird
\[
\begin{aligned}
\text{Chorde}^2={}&(\rho''\cos K''-\rho\cos K-f\cos(F-N))^2\\
&+(\rho''\cos J\sin K''-\rho\cos J\sin K-f\sin(F-N))^2\\
&+(\rho''\sin J\sin K''-\rho\sin J\sin K)^2.
\end{aligned}
\]

Man kann die Grössen \(f,F,K,K''\) aus den Formeln]
\[

\]
\SourceLeaf{346}
[berechnen und noch setzen]
\[
%
\]

[Legt man nun durch den mittlern geocentrischen Ort einen grössten Kreis, welcher den durch die beiden äussern Örter gehenden grössten Kreis rechtwinklig schneidet und nennt man \(Q\) die Länge des Punkts, in dem dieser Kreis die Ekliptik schneidet, so ist]
\[
%
\]

[In unserm Beispiel wird]
\[
%
\\\hline
\cos(\alpha-N)&\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}&9{,}97041\\
\operatorname{tang}J&\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}&0{,}19183\\
\sin J&\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}&9{,}92487\\
\cos J&\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}&9{,}73304\\
\multicolumn{2}{r}{\alpha-N=}&20^{0}\,54'\,32''
\end{array}
\]
\[

\]

Die bisherigen Vorschriften sind allgemein. Jetzt muss man sich entschliessen, was man von den Beobachtungsdatis weglassen will. Man denke sich durch den mittelsten geocentrischen Ort zwei grösste Kreise gezogen. Er befindet sich also wirklich in beiden zugleich, allein da man zu viele Data hat, so wird man die eine Bedingung aufopfern, und bloss die beibehalten, dass er in \textls[150]{einem} gegebenen grössten Kreise liegt. Dieser ist an sich ganz willkürlich; legt man ihn durch den [mittelsten] Ort der Sonne, so hat man die bequemste Rechnung, aber zuweilen nicht hinlängliche Schärfe. Allgemein schneide derselbe die Ekliptik in dem Punkte, dessen Länge \(=P\). Setzt man \(P=N\), so wird bloss die Krümmung der scheinbaren Cometenbahn dargestellt, aber nicht die veränderte Geschwindigkeit. Setzt man \(P=Q\), so verhält sichs umgekehrt, und dies wird im allgemeinen das schärfste Resultat geben.

Wir haben nunmehro, wenn wir \(n,n',n'',k\) in der Bedeutung der Th[eoria] M[otus] C[orporum] C[oelestium] nehmen, hingegen \(\rho,\rho''\) die wahren Abstände des Cometen [von der Erde] bedeuten lassen [und wenn wir die Längen von dem noch ganz willkürlichen Punkte \(P\) zählen, nach Art. 112 der genannten
\SourceLeaf{348}Theoria
\[
\begin{aligned}
&n\rho\cos\beta\sin(\alpha-P)-n'\rho'\cos\beta'\sin(\alpha'-P)\\
&\qquad{}+n''\rho''\cos\beta''\sin(\alpha''-P)\\
&\quad=nR\sin(\odot-P)-n'R'\sin(\odot'-P)+n''R''\sin(\odot''-P)\\
&n\rho\sin\beta-n'\rho'\sin\beta'+n''\rho''\sin\beta''=0
\end{aligned}
\]
und hieraus zur Herstellung einer Beziehung zwischen \(\rho\) und \(\rho''\)] die vollkommen strenge Gleichung
\[

\]

Nun kann man ohne Bedenken setzen [vgl. Art. 133 und 134 der Theoria motus]
\[
\begin{aligned}
\frac{n''}{n}&=\frac{t'-t}{t''-t'}\\
n'&=(n+n'')\left(1-\frac{4kk(t'-t)(t''-t')}{(r+r'')^3}\right)
\end{aligned}
\]
[oder
\[
\frac{n'}{n}=\frac{t''-t}{t''-t'}-\frac{4kk(t''-t)(t'-t)}{(r+r'')^3}\Biggr]\mathpunct{\cdot}
\]
Wir haben also
\[
%
\]
wenn wir setzen
\[
%
\]

Man kann indessen hier füglich annehmen \(\mu=\dfrac{1}{(R+R'')^3}\) oder \(\mu=\dfrac{1}{8R'^3}\) [denn die Gleichungen VII und VIII gelten auch, die letztere genähert, wenn man anstatt aller auf den Cometen sich beziehender Data die entsprechenden für die Erde setzt, wobei \(\rho\) und \(\rho''\) verschwinden und der vorstehende Näherungswert sich ergibt.

Unser Beispiel gibt, wenn \(P=272^{0}\,40'\,21''\) genommen wird:]
\SourceLeaf{349}
\[
%
\]

Die übrigen Vorbereitungsrechnungen sind folgende:

[Man setze
\[
\begin{aligned}
M\sin K''+M''\sin K&=h\sin H\\
M\cos K''+M''\cos K&=h\cos H,
\end{aligned}
\]
oder für die Rechnung bequemer]
\[
%
\\\hline
[\cos(H-K)]&\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}&9{,}97892_n\\
h&\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}&0{,}09621\\
\multicolumn{2}{r}{H-K=}&197^{0}\,42'\,23''\\
\multicolumn{2}{r}{H=}&232\quad56\quad42\\
\multicolumn{2}{r}{H-K''=}&221\quad10\quad0.
\end{array}
\]

\SourceLeaf{350}
[Der Ausdruck für die Chorde geht nun in folgenden über, indem man für \(\rho''\) seinen Wert aus VIII einsetzt:
\[
\begin{aligned}
\text{Chorde}^2={}&\Bigl\{\frac{\rho}{M''}h\cos H+g\cos G\\
&\qquad{}+\frac{\cos K''}{M''}\left(\mu-\frac{1}{(r+r'')^3}\right)\Bigr\}^2\\
&+\Bigl\{\frac{\rho}{M''}h\cos J\sin H+\frac{g\sin G}{\cos J}\\
&\qquad{}+\frac{\cos J\sin K''}{M''}\left(\mu-\frac{1}{(r+r'')^3}\right)\Bigr\}^2\\
&+\Bigl\{\frac{\rho}{M''}h\sin J\sin H\\
&\qquad{}+\frac{\sin J\sin K''}{M''}\left(\mu-\frac{1}{(r+r'')^3}\right)\Bigr\}^2\\
={}&\frac{\rho\rho hh}{M''M''}+gg+gg\operatorname{tang}J^2\sin G^2\\
&+\frac{1}{M''M''}\left(\mu-\frac{1}{(r+r'')^3}\right)^2\\
&+\frac{2\rho gh}{M''}\cos(H-G)\\
&+\frac{2\rho h}{M''M''}\left(\mu-\frac{1}{(r+r'')^3}\right)\cos(H-K'')\\
&+\frac{2g}{M''}\left(\mu-\frac{1}{(r+r'')^3}\right)\cos(G-K'')
\end{aligned}
\]
oder, wenn man \(\cos(G-K'')=\cos(H-G)\cos(H-K'')+\sin(H-G)\sin(H-K'')\) setzt und einige leicht ersichtliche Transformationen ausführt:
\[
\begin{aligned}
\text{Chorde}^2={}&\Bigl\{\frac{\rho h}{M''}+g\cos(H-G)\\
&\qquad{}+\frac{\cos(H-K'')}{M''}\left(\mu-\frac{1}{(r+r'')^3}\right)\Bigr\}^2\\
&+(f\sin J\sin(F-N))^2\\
&+\Bigl\{g\sin(H-G)\\
&\qquad{}+\frac{\sin(H-K'')}{M''}\left(\mu-\frac{1}{(r+r'')^3}\right)\Bigr\}^2\mathpunct{\cdot}\Bigr]
\end{aligned}
\]
Hienächst hat man folgende Ausdrücke [wenn man
\[
\begin{aligned}
-u={}&\frac{\rho h}{M''}+g\cos(H-G)\\
&+\frac{\cos(H-K'')}{M''}\left(\mu-\frac{1}{(r+r'')^3}\right)\\
={}&-\frac{\rho''h}{M}+g\cos(H-G)\\
&-\frac{\cos(H-K)}{M}\left(\mu-\frac{1}{(r+r'')^3}\right)
\end{aligned}
\]
setzt, und beachtet, dass \(\dfrac{\sin(H-K'')}{M''}=-\dfrac{\sin(K''-K)}{h}\) ist]:
\[

\]

\SourceLeaf{351}
[Numerisch gestalten sich die Gleichungen 1—5 folgendermaassen:]
\[
%
\]

Hiemit sind nun noch folgende Formeln zu verbinden
\[
%
\]

[Entwickelt man nemlich die bekannte Gleichung, vgl. Band VI, Seite 33,
\SourceLeaf{352}
\[
(r+r''+\text{Chorde})^{\frac{3}{2}}-(r+r''-\text{Chorde})^{\frac{3}{2}}=\frac{t''-t}{m}
\]
nach Potenzen der Grösse \(\dfrac{\text{Chorde}}{r+r''}\mathpunct{\raisebox{.45ex}{,}}\) so wird
\[
\begin{aligned}
\frac{t''-t}{3m}={}&(r+r'')^{\frac{3}{2}}\frac{\text{Chorde}}{r+r''}\Bigl\{1-\frac{1}{24}\left(\frac{\text{Chorde}}{r+r''}\right)^2\\
&\qquad{}-\frac{1}{8\mathord{.}16}\left(\frac{\text{Chorde}}{r+r''}\right)^4\\
&\qquad{}-\frac{3}{16\mathord{.}64}\left(\frac{\text{Chorde}}{r+r''}\right)^6-\mathord{.}\,\mathord{.}\,\mathord{.}\Bigr\}
\end{aligned}
\]
und setzt man
\[
\frac{\text{Chorde}}{r+r''}=\BareRoot{\frac{12}{5}}\mathord{.}\operatorname{tang}W,
\]
so ist
\[
\begin{aligned}
\frac{t''-t}{m}={}&(r+r'')^{\frac{3}{2}}\BareRoot{\frac{108}{5}}\operatorname{tang}W\Bigl\{1-\frac{1}{10}\operatorname{tang}W^2\\
&\qquad{}-\frac{9}{200}\operatorname{tang}W^4-\mathord{.}\,\mathord{.}\,\mathord{.}\Bigr\};
\end{aligned}
\]
nun ist aber
\[
\BareRoot[5]{\cos W}=1-\frac{1}{10}\operatorname{tang}W^2+\frac{11}{200}\operatorname{tang}W^4-\mathord{.}\,\mathord{.}\,\mathord{.}\Bigr\},
\]
also genähert
\[
\frac{t''-t}{m\BareRoot{\dfrac{108}{5}}}=(r+r'')^{\frac{3}{2}}\operatorname{tang}W\BareRoot[5]{\cos W},
\]
womit die Gleichungen 6 und 7 sich ergeben.]
\[
\begin{array}{l@{\;}l@{\;}r}
m&\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}&0{,}986\,2673\\
\BareRoot{\dfrac{108}{5}}&\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}&0{,}667\,2269\\[3pt]\hline
&&1{,}653\,4942\\
t''-t&\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}&1{,}147\,6544\\\hline
&&0{,}505\,8398
\end{array}
\]
\[
\begin{array}{l@{\;}l@{\;}r}
&\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}&0{,}986\,2673\\
\BareRoot[4]{\dfrac{135}{4}}&\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}&0{,}382\,0684\\[3pt]\hline
&&1{,}368\,3357\\
&\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}&1{,}147\,6544\\\hline
&&0{,}220\,6813
\end{array}
\]
\[
\begin{array}{l@{\quad}l}
[6]&\displaystyle r+r''=\frac{(9{,}66277)}{\left(\dfrac{\operatorname{tang}W}{\BareRoot[5]{\sec W}}\right)^{\frac{2}{3}}}\mathpunct{\raisebox{.45ex}{,}}\\[8pt]
[7]&\displaystyle\text{Chorde}=(9{,}85288)\operatorname{tang}W^{\frac{1}{3}}\mathord{.}\sec W^{\frac{2}{15}}.
\end{array}
\]

Nach einem vorausgesetzten Werthe von \(W\) berechnet man aus den Formeln 6 und 7 die Chorde und \(r+r''\); demnächst aus der Formel 5 den Werth von \(u\) und endlich aus 3 und 4 den zweiten Werth von \(r+r''\).

Noch zweckmässiger ist folgende Formel
\[
\begin{array}{l@{\quad}l}
[8]&\begin{aligned}
\text{Chorde}&=\frac{\dfrac{t''-t}{3m}}{\BareRoot{(r+r'')}\mathord{.}\BareRoot[14]{\left(1-\dfrac{(t''-t)^2}{\dfrac{108}{7}mm(r+r'')^3}\right)}}\\[5pt]
&=\frac{(9{,}68427)}{\BareRoot{(r+r'')}\mathord{.}\BareRoot[14]{\left(1-\dfrac{(9{,}1344484)}{(r+r'')^3}\right)}}
\end{aligned}
\end{array}
\]
\SourceLeaf{353}
[aus welcher man mit einem vorausgesetzten Werth von \(r+r''\) die Chorde berechnet, worauf, wie vorher, die Gleichung 5 den Werth von \(u\) und 3 und 4 den zweiten Werth von \(r+r''\) liefern.

Man findet die Gleichung 8, indem man die obige Reihe umkehrt, womit
\[
\begin{aligned}
\text{Chorde}={}&\frac{t''-t}{3m\BareRoot{(r+r'')}}\Bigl\{1+\frac{1}{2\mathord{.}108}\left(\frac{t''-t}{m(r+r'')^{\frac{3}{2}}}\right)^2\\
&\qquad{}+\frac{15}{8\mathord{.}108^2}\left(\frac{t''-t}{m(r+r'')^{\frac{3}{2}}}\right)^4\\
&\qquad{}+\frac{177}{16\mathord{.}108^3}\left(\frac{t''-t}{m(r+r'')^{\frac{3}{2}}}\right)^6+\mathord{.}\,\mathord{.}\,\mathord{.}\Bigr\}
\end{aligned}
\]
wird; da nun
\[
\begin{aligned}
\frac{1}{\BareRoot[14]{\left(1-\dfrac{(t''-t)^2}{\dfrac{108}{7}mm(r+r'')^3}\right)}}
&=1+\frac{1}{2\mathord{.}108}\left(\frac{t''-t}{m(r+r'')^{\frac{3}{2}}}\right)^2\\
&\quad{}+\frac{15}{8\mathord{.}108^2}\left(\frac{t''-t}{m(r+r'')^{\frac{3}{2}}}\right)^4\\
&\quad{}+\frac{145}{16\mathord{.}108^3}\left(\frac{t''-t}{m(r+r'')^{\frac{3}{2}}}\right)^6+\mathord{.}\,\mathord{.}\,\mathord{.},
\end{aligned}
\]
so folgt die Gleichung 8, welche eine noch grössere Annäherung gibt, als die Gleichungen 6 und 7].
\begin{center}Numerische Rechnung.\end{center}
Vorausgesetzter Werth \(\log(r+r'')=0{,}42622\).
\[

\]
\noindent wie vorausgesetzt, wird \(r+r''\quad\mathord{.}\,\mathord{.}\,\mathord{.}\quad0{,}42622\).
\SourceLeaf{354}
\[
%
\]

Wir fügen zugleich die vollständige Berechnung der Elemente bei [vgl. Band VI, Seite 34—36]:
\[
\alpha-\odot=253^{0}\,28'\,57''
\]
\[
%
}_{\textstyle[\text{Mittel }T=]\ 49{,}3742}}\\[4pt]
\multicolumn{2}{c}{[=\text{ Mai }19{,}3742.]}
\end{array}
\]
\par\medskip\centerline{\rule{.18\linewidth}{.4pt}}\medskip

\clearpage
\SourceLeaf{356}
\pdfbookmark[2]{8. Gauss an Olbers, 29. Mai 1815}{orig-parabolisch-008}
\begin{center}
[8.]\par
\medskip
\textsc{Gauss} an \textsc{Olbers}, Göttingen, 29. Mai 1815.
\end{center}
\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .\quad Meine theoretischen Untersuchungen über die Berechnung der Cometenbahnen im allgemeinen hätte ich wohl einige Neigung, in Zukunft einmal in einem eigenen Werke bekannt zu machen, als Supplement zu meiner Th. M. C. C. Es könnte vielleicht 6—8 Bogen stark werden, und ich würde dann noch eine Tafel für die parabolische Bewegung von einer neuen Einrichtung beifügen, deren Gebrauch noch etwas bequemer ist als der der \textsc{Barker}schen. Diese möchte auch noch 3 Bogen betragen. Der Grund dazu ist schon gelegt, wobei mir Hr. \textsc{Encke} noch geholfen hat.\quad .\ .\ .\ .\ .
\par\medskip
\begin{center}\rule{.18\textwidth}{.4pt}\end{center}
\medskip
\pdfbookmark[2]{9. Gauss an Bessel, 24. Junius 1815}{orig-parabolisch-009}
\begin{center}
[9.]\par
\medskip
\textsc{Gauss} an \textsc{Bessel}, Göttingen, 24. Junius 1815.
\end{center}
\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .\quad Ich habe halb und halb die Absicht, demnächst ein Supplement der Theoria motus corporum coelestium für die parabolischen Bahnen zu geben. Ich habe dazu mehrere nicht ganz unerhebliche theoretische Zusätze; auch denke ich eine neue Tafel für die parabolische Bewegung beizufügen, noch bequemer eingerichtet als die \textsc{Barker}sche, deren Berechnung bereits so weit gediehen ist, dass ich mich schon jetzt zu meinem eigenen Gebrauch keiner andern mehr bediene.\quad .\ .\ .\ .\ .
\par\medskip
\begin{center}\rule{.22\textwidth}{.4pt}\end{center}

\clearpage
\SourceLeaf{357}\pdfbookmark[1]{Nachlass und Veröffentlichung}{orig-parabolisch-veroeffentlichung}
\begin{center}
{\large NACHLASS UND VERÖFFENTLICHUNG.\par}
\bigskip
\pdfbookmark[2]{II. Zur Berechnung der wahren Anomalie in der parabolischen Bewegung}{orig-parabolisch-anomalie}
\textbf{[II. Zur Berechnung der wahren Anomalie in der parabolischen Bewegung.]}\par
\bigskip
\pdfbookmark[3]{1. Tabula nova motus parabolici}{orig-tabula-nova}
\textbf{[1. Tabula nova motus parabolici.]}\par
\medskip
\textbf{Explicatio tabulae novae motus parabolici.}
\end{center}
\medskip
\pdfbookmark[4]{1.}{orig-tabula-nova-001}
\begin{center}1.\end{center}
\noindent\hspace*{\parindent}Denotabimus, perinde ut in Theoria Motus art. 18–20, distantiam a Sole in perihelio per \(q\), anomaliam veram per \(v\), tempus inde a transitu per perihelium per \(t\), denique per [\(k\)] constantem \(3548''{,}188\) (art. [6]). Quum in motu parabolico cometae, cuius massam negligimus, velocitas angularis in secundis expressa fiat generaliter
\[
\frac{\mathrm{d}v}{\mathrm{d}t}=\frac{k\BareRoot{2}}{q^{\frac32}}\cos\tfrac12v^4,
\]
statuemus brevitatis caussa
\[
\frac{k\BareRoot{2}}{q^{\frac32}}=A,
\]
ita ut \(A\) exhibeat velocitatem angularem in perihelio, quam elementis parabolicis cuiusvis cometae adiungere conveniet. Est vero
\[
\log k\BareRoot{2}=3{,}700\ 5216.
\]
\par\medskip
\pdfbookmark[4]{2.}{orig-tabula-nova-002}
\begin{center}2.\end{center}
\noindent\hspace*{\parindent}Relatio inter anomaliam veram atque tempus exprimitur per formulam
\SourceLeaf{358}
\[
\operatorname{tang}\tfrac12v+\tfrac13\operatorname{tang}\tfrac12v^3
=\frac{At}{2\mathpunct{.}206265''}=\frac{\pi}{1296000''}At
\]
denotante \(\pi\) semicircumferentiam circuli cuius radius est unitas. Habetur itaque tempus per anomaliam veram directe; pro calculo inverso, \textsc{Cardan}i regula, introductis duobus angulis auxiliaribus \(P\), \(Q\), formulas sequentes suppeditat:
\[
\operatorname{tang}P=\frac{4\mathpunct{.}206265''}{3At}=\frac{864000''}{\pi At}
\]
\[
\operatorname{tang}Q=\BareRoot[3]{\operatorname{tang}\tfrac12P}
\]
\[
\operatorname{tang}\tfrac12v=2\operatorname{cotang}2Q.
\]
\par\medskip
\pdfbookmark[4]{3.}{orig-tabula-nova-003}
\begin{center}3.\end{center}
\noindent\hspace*{\parindent}At quoniam problema posterius frequentissime occurrit, taediosum foret, semper ad has formulas vel ad methodos indirectas confugere; quamobrem astronomi ad hunc finem tabula auxiliari uti solent. Tabula vulgaris pro argumento
\[
\frac{t}{q^{\frac32}}=\frac{At}{k\BareRoot{2}}
\]
anomaliam veram suppeditat. Cel. \textsc{Burckhardt} illius quantitatis logarithmum adoptavit\footnote{Connaiss. des tems 1816.}. Tabulae \textsc{Barker}ianae argumentum est anomalia vera, cui valor respondens quantitatis
\[
\frac{k\pi\BareRoot{2}\mathpunct{.}t}{17280''\mathpunct{.}q^{\frac32}}=\frac{\pi At}{17280''}
\]
appositus est. In tabula nova huic operi annexa (quae iam constructa erat, quando tabula cel. \textsc{Burckhardt} promulgata est) logarithmum quantitatis \(At\) pro argumento accepimus, per singulas partes millesimas unitatis progredientem. Quum in motu parabolico valor ipsius \(At\) a \(0\) in infinitum progrediatur, hac ratione tabula manifesto neque ab initio neque in fine completa evadere potuisset, quapropter in tabulae initio quantitatem \(At\) ipsam tamquam argumentum accepimus per centenas unitates progredientem usque ad valorem \(40000\) cui respondet anomalia vera \(11^0\ 2'\ 32''\). Dein logarithmi progrediuntur a valore \(4{,}6\) usque ad \(8{,}2\), quibus limitibus respondent anomaliae \(10^0\ 59'\ 26''\) atque \(169^0\ 0'\ 15''\).
\par
\SourceLeaf{359}
Rarissime anomaliis maioribus opus erit. Attamen ut tabula ab utraque parte completa evadat, adiecimus partem tertiam, in qua pro argumento accepimus quantitatem
\[
\BareRoot[3]{\frac{B}{t}}\mathpunct{\raisebox{.45ex}{,}}
\]
ubi
\[
B=\frac{1296000^4}{3\pi^4A}=\frac{1296000^4}{3\pi^4k\BareRoot{2}}q^{\frac32}.
\]
\par
Hoc argumentum decrescendo a valore \(40000\) usque ad \(0\) extenditur, quibus respondent anomaliae \(168^0\ 49'\ 9''\) atque \(180^0\). Ad inveniendum logarithmum constantis \(B\), adscribimus logarithmos sequentes
\[
\log\frac{1296000^4}{3\pi^4}=[22{,}461\ 8207]
\]
\[
\log\frac{1296000^4}{3\pi^4k\BareRoot{2}}=[18{,}761\ 2991.]
\]
\par
Usus partis primae tabulae itaque extenditur
\[
\begin{array}{rll}
\text{a}&t=0&\text{usque ad }[t=]\ 7{,}971\,q^{\frac32}\\
\text{partis secundae a}&t=7{,}934\,q^{\frac32}&\text{usque ad }t=31585\,q^{\frac32}\\
\text{partis tertiae a}&t=30061\,q^{\frac32}&\text{in infinitum.}
\end{array}
\]
\par
Ceterum observamus tabulam integram ad partes centies millesimas minutorum secundorum anomaliae ab initio constructam esse, ut figurae secundae semper tuto fidere liceret.
\par\medskip
\pdfbookmark[4]{4.}{orig-tabula-nova-004}
\begin{center}4.\end{center}
\noindent\hspace*{\parindent}Operae pretium erit, tabulae nostrae initium et finem seorsim considerare, atque anomaliam in seriem explicare secundum potestates argumenti progredientem.
\par
Statuamus
\[
\operatorname{tang}\tfrac12v=\theta
\]
\[
\frac{At}{206265''}=\alpha
\]
eritque
\[
\theta=\tfrac12\alpha-\tfrac13\theta^3.
\]
Hinc eruitur adiumento theorematis \textsc{Lagrang}iani generaliter
\SourceLeaf{360}
\[
\begin{aligned}
\theta^n={}&\left(\frac{\alpha}{2}\right)^n-\frac{n}{3}\left(\frac{\alpha}{2}\right)^{n+2}
+\frac{n\mathpunct{.}n+5}{3\mathpunct{.}6}\left(\frac{\alpha}{2}\right)^{n+4}\\
&-\frac{n\mathpunct{.}+n+7\mathpunct{.}n+8}{3\mathpunct{.}6\mathpunct{.}9}\left(\frac{\alpha}{2}\right)^{n+6}\\
&+\frac{n\mathpunct{.}n+9\mathpunct{.}n+10\mathpunct{.}n+11}{3\mathpunct{.}6\mathpunct{.}9\mathpunct{.}12}\left(\frac{\alpha}{2}\right)^{n+8}-\text{etc.}
\end{aligned}
\]
Substituendo hanc expressionem singularum potestatum \(\theta^n\) in serie
\[
v=2\theta-\tfrac23\theta^3+\tfrac25\theta^5-\tfrac27\theta^7+\text{etc.}
\]
habemus
\[
\begin{aligned}
v={}&\alpha-\tfrac13\cdot\tfrac14\left(1+\tfrac33\right)\alpha^3\\
&+\tfrac15\cdot\tfrac1{16}\left(1+\tfrac53+\tfrac{5\mathpunct{.}6}{3\mathpunct{.}6}\right)\alpha^5\\
&-\tfrac17\cdot\tfrac1{64}\left(1+\tfrac73+\tfrac{7\mathpunct{.}8}{3\mathpunct{.}6}+\tfrac{7\mathpunct{.}8\mathpunct{.}9}{3\mathpunct{.}6\mathpunct{.}9}\right)\alpha^7\\
&+\tfrac19\cdot\tfrac1{256}\Bigl(1+\tfrac93+\tfrac{9\mathpunct{.}10}{3\mathpunct{.}6}+\tfrac{9\mathpunct{.}10\mathpunct{.}11}{3\mathpunct{.}6\mathpunct{.}9}\\
&\hspace{5em}+\tfrac{9\mathpunct{.}10\mathpunct{.}11\mathpunct{.}12}{3\mathpunct{.}6\mathpunct{.}9\mathpunct{.}12}\Bigr)\alpha^9-\text{etc.,}
\end{aligned}
\]
cuius seriei lex est obvia. Eruendo coëfficientium valores numericos fit
\[
\begin{aligned}
v={}&\alpha-\tfrac16\alpha^3+\tfrac{13}{240}\alpha^5-\tfrac{43}{2016}\alpha^7\\
&+\tfrac{191}{20736}\alpha^9-\tfrac{479}{114048}\alpha^{11}+\text{etc.}
\end{aligned}
\]
\par
Manifesto hic \(v\) tamquam arcus in partibus radii expressus considerandus est. Qui si in minutis secundis desideratur, series per \(206265''\) multiplicanda est, ita ut fiat
\[
v=At-\tfrac16\frac{(At)^3}{206265^2}+\tfrac{13}{240}\frac{(At)^5}{206265^4}-\text{etc.}
\]
Anomaliae parvae itaque ab argumentis respondentibus parum differunt.
\par
Ceterum expressio pro \(\theta^n\) supra data etiam seriem elegantem pro radio vectore \(r\) suppeditat; fit enim
\[
\begin{aligned}
r={}&q(1+\theta\theta)\\
={}&q\Bigl(1+\tfrac14\alpha\alpha-\tfrac13\cdot\frac{\alpha^4}{8}+\frac{7}{3\mathpunct{.}6}\frac{\alpha^6}{32}\\
&-\frac{9\mathpunct{.}10}{3\mathpunct{.}6\mathpunct{.}9}\frac{\alpha^8}{128}
+\frac{11\mathpunct{.}12\mathpunct{.}13}{3\mathpunct{.}6\mathpunct{.}9\mathpunct{.}12}\frac{\alpha^{10}}{512}\\
&-\frac{13\mathpunct{.}14\mathpunct{.}15\mathpunct{.}16}{3\mathpunct{.}6\mathpunct{.}9\mathpunct{.}12\mathpunct{.}15}\frac{\alpha^{12}}{2048}+\text{etc.}\Bigr).
\end{aligned}
\]
Ostendi potest utramque seriem convergere quamdiu \(\alpha<\tfrac43\) sive \(v<61^0\ 35'\ 45''{,}4\).
\par

\par\medskip
\pdfbookmark[4]{5.}{orig-tabula-nova-005}
\begin{center}5.\end{center}
\noindent\hspace*{\parindent}Statuendo argumentum partis tertiae tabulae nostrae, puta quantitatem
\[
\BareRoot[3]{\frac{B}{t}}=206265''\mathpunct{.}\beta=\frac{648000''}{\pi}\beta,
\]
habetur
\[
\theta+\tfrac13\theta^3=\frac{8}{3\beta^3}\mathpunct{\raisebox{.45ex}{,}}
\]
\SourceLeaf{361}quam formulam, statuendo \(\dfrac{1}{\theta^3}=\eta\), ita exhibere possumus
\[
\eta=\frac{\beta^3}{8}+\frac{3\beta^3}{8}\eta^{\frac23}.
\]
Applicando huic aequationi theorema \textsc{Lagrang}ianum, invenimus generaliter
\[
\begin{aligned}
\eta^{\frac n3}=\frac{1}{\theta^n}={}&\left(\frac{\beta}{2}\right)^n+n\left(\frac{\beta}{2}\right)^{n+2}
+\frac{n\mathpunct{.}n+1}{1\mathpunct{.}2}\left(\frac{\beta}{2}\right)^{n+4}\\
&+\frac{n\mathpunct{.}n\mathpunct{.}n+3}{1\mathpunct{.}2\mathpunct{.}3}\left(\frac{\beta}{2}\right)^{n+6}\\
&+\frac{n\mathpunct{.}n-1\mathpunct{.}n+2\mathpunct{.}n+5}{1\mathpunct{.}2\mathpunct{.}3\mathpunct{.}4}\left(\frac{\beta}{2}\right)^{n+8}\\
&+\frac{n\mathpunct{.}n-2\mathpunct{.}n+1\mathpunct{.}n+4\mathpunct{.}n+7}{1\mathpunct{.}2\mathpunct{.}3\mathpunct{.}4\mathpunct{.}5}\left(\frac{\beta}{2}\right)^{n+10}+\text{etc.,}
\end{aligned}
\]
cuius seriei lex facile elucet. Hinc fit
\[
\begin{aligned}
2\operatorname{arc.}\operatorname{tang}\frac1\theta
={}&\frac2\theta-\frac2{3\theta^3}+\frac2{5\theta^5}-\frac2{7\theta^7}+\text{etc.}\\
={}&\beta-\tfrac13\cdot\tfrac14\left(1-\tfrac31\right)\beta^3
+\tfrac15\cdot\tfrac1{16}\left(1-\tfrac51+\tfrac{5\mathpunct{.}2}{1\mathpunct{.}2}\right)\beta^5\\
&-\tfrac17\cdot\tfrac1{64}\left(1-\tfrac71+\tfrac{7\mathpunct{.}4}{1\mathpunct{.}2}-\tfrac{7\mathpunct{.}4\mathpunct{.}1}{1\mathpunct{.}2\mathpunct{.}3}\right)\beta^7\\
&+\tfrac19\cdot\tfrac1{256}\Bigl(1-\tfrac91+\tfrac{9\mathpunct{.}6}{1\mathpunct{.}2}-\tfrac{9\mathpunct{.}6\mathpunct{.}3}{1\mathpunct{.}2\mathpunct{.}3}\\
&\hspace{5em}+\tfrac{9\mathpunct{.}6\mathpunct{.}3\mathpunct{.}0}{1\mathpunct{.}2\mathpunct{.}3\mathpunct{.}4}\Bigr)\beta^9-\text{etc.}
\end{aligned}
\]
\par
Haec series exhibet complementum anomaliae ad \(180^0\) in partibus radii expressam, coëfficentiumque lex satis manifesta est, scilicet coëfficiens potestatis \(\beta^{2m+1}\) erit generaliter
\[
\begin{aligned}
&\pm\frac{1}{2m+1}\times\frac{1}{2^{2m}}\times\text{aggregatum }m+1\text{ terminorum}\\
&\text{primorum seriei, quae ex evolutione binomii }(1-3)^{\frac{2m+1}{3}}\text{ oritur.}
\end{aligned}
\]
Eruendo valores numericos, habemus in partibus radii
\[
\begin{aligned}
v={}&\pi-\beta-\tfrac16\beta^3-\tfrac1{80}\beta^5+\tfrac5{672}\beta^7+\tfrac1{288}\beta^9\\
&+\tfrac7{16896}\beta^{11}-\tfrac{113}{479232}\beta^{13}-\tfrac1{7680}\beta^{15}\text{etc.,}
\end{aligned}
\]
adeoque in minutis secundis
\[
v=180^0-\BareRoot[3]{\frac{B}{t}}-\tfrac16\frac{B}{t}\frac1{206265^2}
-\tfrac1{80}\left(\frac{B}{t}\right)^{\frac53}\frac1{206265^4}+\text{etc.}
\]
\par
Hinc perspicitur ratio propter quam quantitatem \(\BareRoot[3]{\frac{B}{t}}\) potissimum tamquam argumentum tabulae in parte tertia adoptavimus; ita scilicet argumentum proxime cum complemento anomaliae ad \(180^0\) convenit.
\par
Pro radio vectore nanciscimur, statuendo \(n=-2\),
\SourceLeaf{362}
\[
\begin{aligned}
r={}&q\Biggl(\left(\frac2\beta\right)^2-1+\left(\frac\beta2\right)^2
+\frac{-2\mathpunct{.}-2\mathpunct{.}+1}{1\mathpunct{.}2\mathpunct{.}3}\left(\frac\beta2\right)^4+\ast\\
&+\frac{-2\mathpunct{.}-4\mathpunct{.}-1\mathpunct{.}+2\mathpunct{.}+5}{1\mathpunct{.}2\mathpunct{.}3\mathpunct{.}4\mathpunct{.}5}\left(\frac\beta2\right)^8\\
&+\frac{-2\mathpunct{.}-5\mathpunct{.}-2\mathpunct{.}+1\mathpunct{.}+4\mathpunct{.}+7}{1\mathpunct{.}2\mathpunct{.}3\mathpunct{.}4\mathpunct{.}5\mathpunct{.}6}\left(\frac\beta2\right)^{10}+\ast+\text{etc.}\Biggr)
\end{aligned}
\]
\[
\begin{aligned}
={}&q\Biggl(\left(\frac2\beta\right)^2-1+\left(\frac\beta2\right)^2
+\frac{1\mathpunct{.}2\mathpunct{.}2}{1\mathpunct{.}2\mathpunct{.}3}\left(\frac\beta2\right)^4+\ast\\
&-\frac{1\mathpunct{.}2\mathpunct{.}2\mathpunct{.}4\mathpunct{.}5}{1\mathpunct{.}2\mathpunct{.}3\mathpunct{.}4\mathpunct{.}5}\left(\frac\beta2\right)^8\\
&-\frac{1\mathpunct{.}2\mathpunct{.}2\mathpunct{.}4\mathpunct{.}5\mathpunct{.}7}{1\mathpunct{.}2\mathpunct{.}3\mathpunct{.}4\mathpunct{.}5\mathpunct{.}6}\left(\frac\beta2\right)^{10}+\ast\\
&+\frac{1\mathpunct{.}2\mathpunct{.}2\mathpunct{.}4\mathpunct{.}5\mathpunct{.}7\mathpunct{.}8\mathpunct{.}11}{1\mathpunct{.}2\mathpunct{.}3\mathpunct{.}4\mathpunct{.}5\mathpunct{.}6\mathpunct{.}7\mathpunct{.}8}\left(\frac\beta2\right)^{14}\\
&+\frac{1\mathpunct{.}2\mathpunct{.}2\mathpunct{.}4\mathpunct{.}5\mathpunct{.}7\mathpunct{.}8\mathpunct{.}10\mathpunct{.}13}{1\mathpunct{.}2\mathpunct{.}3\mathpunct{.}4\mathpunct{.}5\mathpunct{.}6\mathpunct{.}7\mathpunct{.}8\mathpunct{.}9}\left(\frac\beta2\right)^{16}+\ast\\
&-\frac{1\mathpunct{.}2\mathpunct{.}2\mathpunct{.}4\mathpunct{.}5\mathpunct{.}7\mathpunct{.}8\mathpunct{.}10\mathpunct{.}11\mathpunct{.}14\mathpunct{.}17}{1\mathpunct{.}2\mathpunct{.}3\mathpunct{.}4\mathpunct{.}5\mathpunct{.}6\mathpunct{.}7\mathpunct{.}8\mathpunct{.}9\mathpunct{.}10\mathpunct{.}11}\left(\frac\beta2\right)^{20}-\text{etc.}\Biggr)
\end{aligned}
\]
sive
\[
\begin{aligned}
[r]={}&q\Biggl[\Biggl(\left(\frac2\beta\right)^2-1+\left(\frac\beta2\right)^2
+\frac23\left(\frac\beta2\right)^4-\frac23\left(\frac\beta2\right)^8\\
&-\frac79\left(\frac\beta2\right)^{10}+\frac{11}{9}\left(\frac\beta2\right)^{14}+\frac{130}{81}\left(\frac\beta2\right)^{16}
-\frac{238}{81}\left(\frac\beta2\right)^{20}-\ldots\Biggr)\Biggr].
\end{aligned}
\]
\par
Ceterum utraque series converget quamdiu \(\beta<\BareRoot[3]{4}\) sive quamdiu anomalia vera maior est [quam] \(61^0\ 35'\ 45''{,}4\).
\par\medskip
\begin{center}\rule{.18\textwidth}{.35pt}\end{center}

\clearpage
\SourceLeaf{363}\pdfbookmark[2]{Tabulae novae motus parabolici, Pars I}{orig-tabula-nova-pars-I}
\begingroup
\centering
\fontsize{9}{9}\selectfont
\setlength{\tabcolsep}{3pt}
\GaussNewcommand{\arraystretch}{.9}
\setlength{\parskip}{0pt}
\textbf{[TABULAE NOVAE MOTUS PARABOLICI PARS I.]}
\par\vspace{7pt}
\par
\endgroup
\clearpage

\clearpage
\SourceLeaf{364}\pdfbookmark[2]{Tabulae novae motus parabolici, Pars II}{orig-tabula-nova-pars-II}
\begingroup
\centering
\fontsize{8.4}{9}\selectfont
\setlength{\tabcolsep}{1.25pt}
\GaussNewcommand{\arraystretch}{.9}
\setlength{\parskip}{0pt}
\textbf{[TABULAE NOVAE MOTUS PARABOLICI PARS II.]}
\par\vspace{7pt}
%
\par
\endgroup
\clearpage

\clearpage
\SourceLeaf{365}\pdfbookmark[2]{Tabulae novae motus parabolici, Pars II, 359}{orig-tabula-nova-pars-II-359}
\begingroup
\centering
\fontsize{8.4}{9}\selectfont
\setlength{\tabcolsep}{1.25pt}
\GaussNewcommand{\arraystretch}{.9}
\setlength{\parskip}{0pt}
\textbf{[TABULAE NOVAE MOTUS PARABOLICI PARS II.]}
\par\vspace{7pt}
%
\par
\endgroup
\clearpage

\clearpage
\SourceLeaf{366}\pdfbookmark[2]{Tabulae novae motus parabolici, Pars II, 360}{orig-tabula-nova-pars-II-360}
\begingroup
\centering
\fontsize{8.4}{9}\selectfont
\setlength{\tabcolsep}{1.25pt}
\GaussNewcommand{\arraystretch}{.9}
\setlength{\parskip}{0pt}
\textbf{[TABULAE NOVAE MOTUS PARABOLICI PARS II.]}
\par\vspace{7pt}
%
\par
\endgroup
\clearpage

\clearpage
\SourceLeaf{367}\pdfbookmark[2]{Tabulae novae motus parabolici, Pars II, 361}{orig-tabula-nova-pars-II-361}
\begingroup
\centering
\fontsize{8.4}{9}\selectfont
\setlength{\tabcolsep}{1pt}
\GaussNewcommand{\arraystretch}{.9}
\setlength{\parskip}{0pt}
\textbf{[TABULAE NOVAE MOTUS PARABOLICI PARS II.]}
\par\vspace{7pt}
%
\par
\endgroup
\clearpage

\clearpage
\SourceLeaf{368}\pdfbookmark[2]{Tabulae novae motus parabolici, Pars II, 362}{orig-tabula-nova-pars-II-362}
\begingroup
\centering
\fontsize{8.4}{9}\selectfont
\setlength{\tabcolsep}{.2pt}
\GaussNewcommand{\arraystretch}{.9}
\setlength{\parskip}{0pt}
\textbf{[TABULAE NOVAE MOTUS PARABOLICI PARS II.]}
\par\vspace{7pt}
%
\par
\endgroup
\clearpage

\clearpage
\SourceLeaf{369}\pdfbookmark[2]{Tabulae novae motus parabolici, Pars II, 363}{orig-tabula-nova-pars-II-363}
\begingroup
\centering
\fontsize{8.4}{9}\selectfont
\setlength{\tabcolsep}{.75pt}
\GaussNewcommand{\arraystretch}{.9}
\setlength{\parskip}{0pt}
\textbf{[TABULAE NOVAE MOTUS PARABOLICI PARS II.]}
\par\vspace{7pt}
%
\par
\endgroup
\clearpage

\clearpage
\SourceLeaf{370}\pdfbookmark[2]{Tabulae novae motus parabolici, Pars II, 364}{orig-tabula-nova-pars-II-364}
\begingroup
\centering
\fontsize{8.4}{9}\selectfont
\setlength{\tabcolsep}{.2pt}
\GaussNewcommand{\arraystretch}{.9}
\setlength{\parskip}{0pt}
\textbf{[TABULAE NOVAE MOTUS PARABOLICI PARS II.]}
\par\vspace{7pt}
%
\par
\endgroup
\clearpage

\clearpage
\SourceLeaf{372}\pdfbookmark[2]{Tabulae novae motus parabolici, Pars II, 366}{orig-tabula-nova-pars-II-366}
\begingroup
\centering
\fontsize{9}{9}\selectfont
\setlength{\tabcolsep}{.2pt}
\GaussNewcommand{\arraystretch}{.9}
\setlength{\parskip}{0pt}
\textbf{[TABULAE NOVAE MOTUS PARABOLICI PARS II.]}
\par\vspace{7pt}
%
\par
\endgroup
\clearpage

\clearpage
\SourceLeaf{373}\pdfbookmark[2]{Tabulae novae motus parabolici, Pars III, 367}{orig-tabula-nova-pars-III-367}
\begingroup
\centering
\fontsize{9}{9}\selectfont
\setlength{\tabcolsep}{.75pt}
\GaussNewcommand{\arraystretch}{.9}
\setlength{\parskip}{0pt}
\textbf{[TABULAE NOVAE MOTUS PARABOLICI PARS III.]}
\par\vspace{7pt}
%
\par
\endgroup
\clearpage

\clearpage
\SourceLeaf{374}
\pdfbookmark[2]{3. Gauss an Encke und Olbers}{orig-tabula-nova-brief-003}
\begingroup
\makeatletter
\GaussNewcommand{\LetterThreeFirstNote}[1]{\begingroup\GaussNewcommand{\thefootnote}{*)}\long\def\@makefntext##1{\noindent [*)\ ##1}\footnote{#1}\endgroup}
\makeatother
\begin{center}
[3.]\par\medskip
\textsc{Gauss} an [\textsc{Encke}, Göttingen 1815\LetterThreeFirstNote{Vgl. \textsc{Gauss} an \textsc{Olbers}, 29. Mai 1815, S. 350.]}.]\par\medskip
{\bfseries [Zur Berechnung der vorstehenden Tafel für die parabolische Bewegung.]}
\end{center}
\noindent\hspace*{\parindent}Auflösung der Gleichung
\[
\alpha\,\mathrm{tang}\,\tfrac12v+\beta\,\mathrm{tang}\,\tfrac12v^3=A,
\]
wo \(A\) durch seinen Logarithmus gegeben ist und
\[
\begin{aligned}
\alpha&=2\mathpunct{.}206265&&\text{u. genau}\quad\log\alpha=5{,}61545\ 51288\ 4044\\
\beta&=\tfrac23\mathpunct{.}206265&&\phantom{\text{u. genau}\quad}\log\beta=5{,}13833\ 38741\ 2078.
\end{aligned}
\]
Es sei \(V\) derjenige Winkel in runden \(20^{\mathrm{ern}}\) von Secunden, welcher \(v\) am nächsten kommt; man berechne
\[
\frac{\alpha\,\mathrm{tang}\,\tfrac12V}{\mathord{\text{\raisebox{-.35ex}{\(\scriptstyle:\)}}}A}
+\frac{\beta\,\mathrm{tang}\,\tfrac12V^3}{A}=m,
\]
welches von 1 sehr wenig verschieden sein wird. Sodann hat man
\[
v=V+(1-m)A\cos\tfrac12\left(\frac{v+V}{2}\right)^4;
\]
um diese Formel berechnen zu können, bedient man sich für \(v\) desjenigen Werths, den die \textsc{Barker}sche Tafel gibt\HistoricalNoteDoubleUnbracketed{Wenn es nöthig ist, kann man die Rechnung mit dem aus der Formel gefundenen verbesserten Werthe wiederholen.}, indem man mit \(\dfrac{75}{2\mathpunct{.}206265}\cdot A\) eingeht (oder mit dem Logarithm dieser Grösse). Hier ist
\[
\log\frac{75}{2\mathpunct{.}206265}=6{,}259\ 6061\,[-10].
\]
\par\medskip
\noindent\hspace*{2\parindent}Beispiel: \(\log A=6{,}166.\)
\par
\noindent\hspace*{\parindent}Hier gibt die \textsc{Barker}sche Tafel
\[
v=120^0\ 37'\ 18''{,}67,
\]
wir setzen also
\[
\begin{aligned}
V&=120\ \ 37\ \ 20\\
\tfrac14(V+v)&=\phantom1 60\ \ 18\ \ 39{,}6675
\end{aligned}
\]
\SourceLeaf{375}
\[
\begin{array}{l@{\;}l@{\;}l}
\mathrm{tang}\,\tfrac12V & .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & 0{,}24402\ 38664\\[3pt]
\dfrac{\alpha}{A} & .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & 9{,}44945\ 51288\\[3pt]\hline
&&9{,}69347\ 89952
\end{array}
\]
\[
\begin{array}{l@{\;}l@{\;}l}
\mathrm{tang}\,\tfrac12V^3 & .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & 0{,}73207\ 15992\\[3pt]
\dfrac{\beta}{A} & .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & 8{,}97233\ 38741\\[3pt]\hline
&&9{,}70440\ 54733
\end{array}
\]
\[
\begin{array}{r@{\;}l}
\text{Zahl}&0{,}49371\ 80388\ 54\\
.\,.\,.\,.\,.\,.\,.\,.\,.&0{,}50629\ 71390\ 22\\\hline
m=&1{,}00001\ 51778\ 76
\end{array}
\]
\[
\begin{array}{l@{\;}l@{\;}l@{\quad}l}
1-m & .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. &5{,}181\ 2109_n&\\[3pt]
\multicolumn{2}{r}{4\log\cos\dfrac{v+V}{4}=}&8{,}779\ 4436&\\[3pt]
A & .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.&6{,}166\ 0000&\\\cline{1-3}
&&0{,}126\ 6545_n&\text{Zahl }-1''{,}33861.
\end{array}
\]
Also
\[
v=120^0\ 37'\ 18''{,}66139.
\]
Die Wiederholung mit \(\dfrac{v+V}{4}=60^0\ 18'\ 34''{,}665\) gibt kein verändertes Resultat.
\par
\noindent\hspace*{\parindent}Um zu einem Logarithmen \(l\) die Zahl \(m\) zu finden, dient folgendes Verfahren. Es sei \(L\) der nächste Logarithm der Tafeln und \(M\) die dazu gehörige Zahl. Sodann hat man
\[
m=M+\frac{(l-L)\BareRoot{(mM)}}{k}\mathpunct{\text{\raisebox{.45ex}{,}}}
\]
wo \(k\) der Modulus der \textsc{Brigg}ischen Logarithmen und \(\log\dfrac1k=0{,}362\ 2157.\)
\par\nobreak
\noindent\hspace*{2\parindent}Beispiel:
\[
\begin{array}{r@{\;}l@{\;}l}
l&.\,.\,.\,.\,.&9{,}69347\ 90052\\
L&.\,.\,.\,.&9{,}69348\ 07203\\
&&0{,}.\,.\,.\,.\,.\,17151
\end{array}
\qquad M=0{,}49372
\]
\[
\begin{array}{l@{\;}l@{\;}l}
l-L&.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.&4{,}234\ 2894_n\\[3pt]
\multicolumn{2}{r}{\tfrac12\log(mM)=}&9{,}693\ 4799\\[3pt]
\dfrac1k&.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.&0{,}362\ 2157\\[3pt]\hline
&&4{,}289\ 9850_n
\end{array}
\]
\[
\begin{array}{r@{\;}l}
\text{Zahl}&-0{,}.\,.\,.\,.\,.\,19497\ 8\\\hline
m=&0{,}49371\ 80502\ 2.
\end{array}
\]
\par
\noindent\hspace*{\parindent}Sie könnten nun den Anfang machen (um dies Beispiel mit benutzen zu \SourceLeaf{376}können) von \(\log A=6{,}166\), welches ungefähr in die Mitte der Tafel fällt, vorwärts zu gehen, indem Sie
\[
\begin{aligned}
\log A&=6{,}230\\
\log A&=6{,}294\\
\log A&=6{,}358\quad\text{etc.}
\end{aligned}
\]
setzen, während ich, so wie ich Zeit habe, rückwärts gehe, wozu Sie sich \textsc{Vegas} Thesaurus Logarithmorum von der Bibliothek nehmen können, da ich mein Exemplar hiebei selbst anwende. Die Gründe der Vorschriften werden Sie leicht selbst entwickeln können. Dies Blatt, wovon ich keine Abschrift behalten habe, erbitte ich mir bald zurück.\hfill G.
\par\medskip
\begin{center}\rule{.22\textwidth}{.4pt}\end{center}
\Needspace{8\baselineskip}
\pdfbookmark[3]{Gauss an Olbers, 16. Februar 1816}{orig-tabula-nova-brief-003-olbers}
\begin{center}\textsc{Gauss} an \textsc{Olbers}, Göttingen, 16. Februar 1816.\end{center}
\noindent\hspace*{\parindent}.\ .\ .\ .\ .\quad Ich sehe aus Ihrem Briefe nicht bestimmt, ob \textsc{Burckhardt}s neue Tafel in der C[onn.] d[es] t[ems] abgedruckt oder bloss angezeigt ist. Im erstern Fall bitte ich mir ein paar auf einander folgende Glieder mitzutheilen. Ich selbst habe eine ganz ähnliche Tafel in müssigen Stunden angefangen und bereits zum grössern Theile vollendet. Wahrscheinlich ist aber doch noch einiger Unterschied in der Einrichtung. Ich habe die Tafel durchgehends auf 100000 Theile der Secunde berechnet, um die Hunderttheile (bis auf wenige Ausnahmen) immer gewiss zu geben; meine Argumente wachsen immer um 0,001, aber sie sind von den Logarithmen der Tage in \textsc{Lacailles} Tafel um eine Constante verschieden, die so gewählt ist, dass die absolute Zahl der Logarithmen für unendlich kleine Anomalien diesen selbst in Secunden gleich ist. Für die ersten \(11^0\) gebe ich die Zahlen selbst, wo dann das Interpoliren sehr leicht à vue geschehen kann, da die Differenz immer sehr wenig von 100 abweicht. Hier einige Proben\HistoricalNoteEight{\textsc{Gauss} gibt drei Proben, von denen hier nur die erste abgedruckt ist.]}:
\[
\GaussNewcommand{\arraystretch}{.65}
\begin{array}{r@{\qquad}r@{\qquad}l}
\text{Argum.}&&\\[4pt]
8000&2^0\ 13'\ 18''{,}00&\\
&&99''{,}92\\
8100&14\ \ 57{,}92&\\
&&99{,}92\\
8200&16\ \ 37{,}84&\\
&&99{,}92\\
8300&18\ \ 17{,}76&\\
&&99{,}92.\\
8400&19\ \ 57{,}68&
\end{array}
\]
\par
\SourceLeaf{377}
\noindent\hspace*{\parindent}.\ .\ .\ .\ .\quad Die Tafel wird etwa bis \(167^0\) oder \(169^0\) fortgehen, und für den Schluss bis \(180^0\) wird wieder eine andere Einrichtung stattfinden, wobei man dieselbe Bequemlichkeit hat wie im Anfange, so dass die Tafel eine absolute Vollständigkeit hat und auch sonst für cubische Gleichungen mit Vortheil gebraucht werden kann. Bis jetzt ist die Tafel erst für die Hälfte der Argumente berechnet; durch eine bequeme Interpolationsmethode, die fast nichts als das Schreiben erfordert, wird das übrige ausgefüllt werden, so dass sie zusammen etwas über 4000 Glieder enthalten wird. Die Differenz \(348''{,}58\) ist das Maximum. Ich habe diese Tafel schon im vorigen Jahre bei Ihrem Cometen mit Vortheil angewandt.\quad .\ .\ .\ .\ .
\par\medskip
\begin{center}\rule{.22\textwidth}{.4pt}\end{center}
\endgroup

\clearpage
\hypertarget{orig-native-377-letter4}{}\label{orig-native-377-letter4}
\pdfbookmark[2]{4. Gauss an den Herausgeber, 1. April 1843}{orig-tabula-nova-brief-004}
\begin{center}
[4.]\par\medskip
\rule{\linewidth}{.4pt}\par
{\small Astronomische Nachrichten. Band XX. Nr. 474. Seite 299. 1843 April 13.}\par
\rule{\linewidth}{.4pt}\par\medskip
Schreiben des Herrn Hofraths \textsc{Gauss} an den Herausgeber.\par
Göttingen 1843 April 1.
\end{center}
\noindent\hspace*{\parindent}Um aus Elementen für eine gegebene Zeit einen Ort zu berechnen, brauche ich zur Berechnung der Anomalie gern die \textsc{Burckhardt}sche Tafel, die aber nur bis \(163^0\ 45'\) geht, und daher für den gegenwärtigen Stand des Cometen nach Herrn \textsc{Galles} Elementen unzureichend wird. \textsc{Barkers} Tafel reicht zwar überall aus, wird aber bei grossen Anomalien wegen des beschwerlichen Interpolirens sehr unbequem. In solchen Fällen pflege ich ein besonderes Verfahren anzuwenden, dessen Mittheilung Ihnen vielleicht angenehm sein wird. Ist \(M\) die Zahl, mit der (oder für grössere Werthe, mit deren Logarithmen) man in die \textsc{Barker}sche Tafel eingehen müsste, also \(M=\dfrac{\text{Zwischenzeit}}{nq^{\frac32}}\), wo \(\log n=0{,}039\ 8723\), so setze ich \(\log\dfrac{MM}{16875}=3P\), und suche in meiner kleinen Logarithmentafel, \(A\) und \(B\) in der dortigen Bedeutung genommen, der Gleichung \(3A+2B=3P\) Genüge zu leisten, was immer, wenn \(P\) gross ist, sehr schnell bewirkt wird. Ist dann \(a\) die zum Logarithmen \(A\) gehörige Zahl, so wird, die Anomalie \(=v\) gesetzt,
\[
\mathrm{tang}\,\tfrac12v=\BareRoot{(3a)}\qquad\text{oder}\qquad\log\mathrm{tang}\,\tfrac12v=\tfrac12(A+\log3).
\]
\SourceLeaf{378}
Auch der Logarithm des Radius Vector wird dann äusserst bequem berechnet, indem man mit \(A+\log3\) wieder in die erste Columne eingeht, oder \(A+\log3=A^*\) und die dazu gehörige Grösse in der zweiten Columne \(=B^*\) [setzt], wodurch sogleich der Logarithm des Radius Vector \(=A^*+B^*+\log q\) wird.
\par
\noindent\hspace*{\parindent}Die indirecte Auflösung jener Gleichung geschieht, wenigstens für die ersten Versuche, etwas bequemer und fast à vue in der Form \(C=P+\tfrac13B\); man kann zuerst \(P\) in der dritten Columne aufsuchen, oder \(P=C'\) und die dazu gehörige Grösse in der zweiten Columne \(=B'\) setzen, dann \(P+\tfrac13B'=C''\) und dazu aus der Tafel die Grösse der zweiten Columne \(=B''\), dann (wo nöthig) \(P+\tfrac13B''=C'''\) und dazu gehörig \(B'''\) nehmen u. s. w., welche Rechnung sehr schnell zum Stillstand kommt. Will man sich mit der Genauigkeit, welche fünfziffrige Logarithmen geben, nicht begnügen, so kann man die \textsc{Matthiessen}sche Tafel (welche ich sonst wegen der unzeitigen Öconomie, womit sie ganz unnöthigerweise gedruckt ist, nicht gern gebrauche) hier mit Vortheil zu Hülfe nehmen, was ich aber lieber erst dann thue, wenn ich durch die kleinere Tafel die beiden Stellen, zwischen welchen der Definitivwerth von \(A\) fällt, schon bestimmt habe, und dann wende ich lieber die Gleichung in ihrer ursprünglichen Form \(3A+2B=3P\) an.
\par
\noindent\hspace*{\parindent}Soll z. B. die Anomalie für Februar \(48{,}33333\), oder für die Zeit nach der Sonnennähe \(20^{\mathrm T}{,}87663\) bestimmt werden, so ist nach \textsc{Galles} Elementen
\[
\begin{array}{l@{\;}l@{\;}l}
q^{\frac32}&.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.&7{,}080\ 9490\\[3pt]
n\BareRoot{16875}&.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.&2{,}153\ 4942\\[3pt]\hline
\multicolumn{2}{r}{\text{Const. Logarithm}=}&9{,}234\ 4432
\end{array}
\]
\[
\begin{array}{r@{\;}l@{\;}l}
20{,}87663&.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.&1{,}319\ 6604\\[3pt]
&&9{,}234\ 4432\\[3pt]\cline{3-3}
&&2{,}085\ 2172\\[3pt]
\multicolumn{2}{r}{\text{Also }3P=}&4{,}170\ 4344\\[3pt]
\multicolumn{2}{r}{P=}&1{,}390\ 1448.
\end{array}
\]
\par
\noindent\hspace*{\parindent}Mit den kleinen Tafeln findet sich daraus
\[
\begin{aligned}
B'&=0{,}01806&\qquad C''&=1{,}39616\\[3pt]
B''&=0{,}01781&C'''&=1{,}39608,
\end{aligned}
\]
womit die Rechnung schon steht, und \(A=1{,}37827\) wird, \textsc{Matthiessens} Tafel gibt genauer \(A=1{,}378\ 2739.\) Die weitere Rechnung wird dann
\SourceLeaf{379}
\[
\begin{array}{r@{\;}l@{\;}l@{\quad}l}
\multicolumn{2}{r}{A=}&1{,}378\ 2739&\\[3pt]
3&.\,.\,.\,.\,.\,.\,.&0{,}477\ 1213&\\[3pt]\cline{1-3}
&&1{,}855\ 3952&\\[3pt]
&&0{,}927\ 6976&=\log\mathrm{tang}\ 83^0\ 15'\ 49''{,}53\\[3pt]
\multicolumn{3}{r}{\text{und die wahre Anomalie}=}&166\ \ 31\ \ 39{,}06.
\end{array}
\]
\par
\noindent\hspace*{\parindent}Ferner gehört zu
\[
\begin{array}{r@{\;}l@{\;}l}
\multicolumn{2}{r}{A^*=}&1{,}855\ 3952\\[3pt]
\multicolumn{2}{r}{B^*=}&0{,}006\ 0170\\[3pt]
q&.\,.\,.\,.&8{,}053\ 9660\\[3pt]\hline
\multicolumn{2}{r}{\text{Logarithm des Radius Vector}=}&9{,}915\ 3782.
\end{array}
\]
\par
\noindent\hspace*{\parindent}Man sieht übrigens, dass diese Methode nichts weiter ist, als eine indirecte Auflösung der bekannten cubischen Gleichung\raisebox{-.35ex}{.} zwischen der Tangente der halben Anomalie und der Sectorfläche, und zugleich, dass meine, oder für schärfere Rechnung die \textsc{Matthiessen}sche Logarithmentafel auf ganz ähnliche Weise zu einer sehr bequemen Auffindung aller reellen Wurzeln \textls[80]{jeder algebraischen Gleichung, die nicht mehr als drei effective Glieder hat}, benutzt werden kann, wie ich in Beziehung auf die quadratische Gleichung unlängst bei der letzten Ausgabe der \textsc{Vega}schen Logarithmentafel schon gezeigt habe.
\par\medskip
\begin{center}\rule{.2\linewidth}{.4pt}\end{center}

\par\bigskip
\hypertarget{orig-native-379-parabolic-remarks}{}\label{orig-native-379-parabolic-remarks}
\pdfbookmark[2]{Bemerkungen zur parabolischen Bewegung}{orig-parabolic-bemerkungen}
\begin{center}\textsc{Bemerkungen.}\end{center}
\begingroup\small
\noindent\hspace*{\parindent}In der »Zeitschrift für Astronomie, herausgegeben von \textsc{Lindenau} und \textsc{Bohnenberger}«, Erster Band, steht in der von \textsc{Lindenau} im November 1815 entworfenen Einleitung, S. 46, die Bemerkung: »\textsc{Gauss} hat neuerlich beinahe die ganze Cometentheorie umgearbeitet, neue Tafeln entworfen, und wir haben ein eigenthümliches Werk darüber von ihm zu erwarten, was wohl nichts zu wünschen übrig lassen wird.« Die Schlussworte bilden eine von \textsc{Gauss} häufig gebrauchte Redewendung, dürften also einem Briefe von \textsc{Gauss} an \textsc{Lindenau} entnommen sein. Hiemit in Übereinstimmung steht der Brief an \textsc{Olbers} vom 13. Jan. 1815, S. 335, wo sich dieselbe Redewendung findet. In einem Brief an \textsc{Schumacher} vom 21. Nov. 1825 sagt \textsc{Gauss}: »Der Wunsch, den ich immer bei meinen Arbeiten gehabt habe, ihnen eine solche Vollendung zu geben, ut nihil amplius desiderari possit, erschwert sie mir freilich ausserordentlich.« Man sehe auch \textsc{Schumachers} Antwort darauf vom 2. Dec. 1825. Dass \textsc{Gauss} sich namentlich im December 1814 und im Januar 1815 mit der Bahnbestimmung der Cometen beschäftigt hat, geht auch aus dem Briefwechsel mit \textsc{Olbers} (S. 332 u. 350) hervor, während die in Band VI, Seite 25 ff. abgedruckte Abhandlung über diesen Gegenstand bereits im September 1813 der Göttinger Societät vorgelegt worden ist.
\par
\SourceLeaf{380}
\noindent\hspace*{\parindent}Auf Seite 325—370 sind alle Notizen zusammengestellt, welche sich im Nachlass darüber vorgefunden haben. Die Notizen [1] und [2] stehen in Handbüchern, [3] auf der Einbandseite eines Exemplars von »\textsc{Lambert}, insigniores orbitae cometarum proprietates, Augustae Vindelicorum 1761«; [4] ist aus Eintragungen im vorgenannten Buche und einem Handbuche zusammengestellt. Die Fussnote auf S. 336 stammt aus dem Umschlag eines Exemplars der deutschen Übersetzung der oben erwähnten Band VI, S. 25 ff. abgedruckten Abhandlung, welches auch viele andere hieher gehörige Notizen enthält (z. B. eine andere Ableitung der Formel \(\dfrac{\text{Ausschnitt}}{\text{Dreieck}}=\dfrac{2+\cos\varphi}{3\cos\varphi}\mathpunct{\text{\raisebox{.45ex}{,}}}\) als die S. 329—330 gegebene), deren Inhalt sich aber durch die abgedruckten Notizen und Briefstellen erledigt. Ausser der S. 331 abgedruckten Tafel finden sich Andeutungen über weitere Hülfstafeln, die \textsc{Gauss} zur Lösung der auftretenden Gleichungen zu entwerfen beabsichtigte.
\par
\noindent\hspace*{\parindent}Merkwürdigerweise ist von den in den vorgenannten Notizen benutzten Kunstgriffen in der Notiz [7], welche im Januar 1815 entstanden zu sein scheint und vermuthlich das im Brief an \textsc{Olbers} vom 13. Januar 1815 (S. 337) erwähnte »Musterbeispiel« enthält, nur weniges wiederzufinden. Diese Notiz steht in einem Handbuche, die Bezeichnungen sind wohl verständlich, wenn sie auch zum Theil von denen der Abhandlung vom September 1813 abweichen. Übrigens ist in dieser Notiz ein Rechenfehler untergelaufen: \textsc{Gauss} hatte (vgl. Seite 341) den Werth von \(Q\) zu \(272^0\ 40'\ 21''\) gefunden statt \(294^0\ 31'\ 57''\) und hat auch diesen Fehler selbst später bemerkt. Er hatte beabsichtigt, dass Beispiel mit dem Werthe \(P=Q\) weiter zu rechnen, weil diese Wahl von \(P\) die grösste Schärfe (vgl. Seite 341) bietet. Infolge des Rechenfehlers ist aber die weitere Rechnung mit \(P=272^0\ 40'\ 21''\) (S. 342) ausgeführt, und in dieser Form bei der Herausgabe beibehalten, weil ja doch die Wahl von \(P\) beliebig und die Abweichung von dem richtigen Werthe von \(Q\) nicht sehr erheblich ist.
\par
\noindent\hspace*{\parindent}Zu der Seite 351—367 abgedruckten Tafel zur parabolischen Bewegung vergleiche man die Fussnote in der Theoria motus S. 56 dieses Bandes. Gauss hat diese Tafel, wie er selbst (S. 353) sagt, auf 5 Decimalen der Bogensecunde berechnet und beabsichtigte, sie in Intervalle von \(\frac1{1000}\) für das Argument \(\log(At)\) und auf 2 Decimalen der Bogensecunde abzudrucken; aus diesem Grunde ist bei der Herausgabe die 3. Decimale beibehalten worden, so dass sich die Interpolation (vgl. S. 371) mit der von \textsc{Gauss} gewünschten Schärfe für das von ihm beabsichtigte Intervall ausführen lässt.
\par
\noindent\hspace*{\parindent}Die Tafel steht so, wie sie abgedruckt ist, in einem Handbuch, zum Theil auch auf einem Convolut loser Blätter; an ersterer Stelle trägt sie die Unterschrift »Vollendet Febr. 25. 1816«, an letzterer: »Vollendet 1816 Febr. 21.«
\par
\noindent\hspace*{\parindent}Das hinter der Tafel abgedruckte Schreiben, das sich im Nachlass vorfand, war offenbar an \textsc{Encke} gerichtet, der hier rechnen half; es verdient besonders deswegen Interesse, weil es die ganze Technik zeigt, mit der \textsc{Gauss} seine Tafeln zu berechnen pflegte.
\par
\noindent\hspace*{\parindent}Auffallend ist übrigens, dass der S. 371 abgedruckte im Jahre 1843 veröffentlichte Artikel gar keine Andeutung mehr von \textsc{Gauss} eigener Tafel enthält.
\par\smallskip
\hfill\textsc{Brendel}.
\par\endgroup\bigskip
\begin{center}\rule{.27\linewidth}{.4pt}\end{center}

\clearpage
\thispagestyle{empty}
\SourceLeaf{381}\pdfbookmark[0]{Störungen der Ceres}{orig-ceres}\hypertarget{orig-ceres}{}\zlabel{orig-ceres}
\vspace*{1.6in}
\begin{center}{\Large STÖRUNGEN DER CERES.\par}\end{center}
\clearpage
\fancyhead[L]{\small STÖRUNGEN DER CERES}
\SourceLeaf{383}\pdfbookmark[1]{Briefwechsel und Nachlass}{orig-ceres-briefwechsel}
\begin{center}
{\large BRIEFWECHSEL UND NACHLASS.\par}
\bigskip
[I. ERSTE METHODE.]\par
[OCTOBER—DECEMBER 1802.]\par
\bigskip
\pdfbookmark[2]{1. Briefe, 12. und 26. October 1802; 28. Dezember 1815}{orig-ceres-001}[1.]\par
\medskip
\textsc{Gauss} an \textsc{Olbers}, Braunschweig, 12. October 1802.
\end{center}
\noindent\hspace*{\parindent}.\quad.\quad.\quad.\quad.\quad Ich habe angefangen, mich mit der Verbesserung der {\GaussGlyph{26B3}{GaussCeres.pdf}}-Bahn zu beschäftigen. Ich habe erstlich nach den VII. Elementen die Störungen berechnet, aber bloss erst die erste Potenz der Excentricität in Betracht gezogen, weil der Bogen noch zu klein ist, um die beträchtliche Arbeit der Berechnung der höhern Potenzen zu vergüten. Ich habe einige beträchtliche Unterschiede mit \textsc{Oriani}. Mit diesen Störungen habe ich bereits eine neue Bahn, und nach dieser neuen Bahn wiederum die Störungen aufs neue bestimmt. Ich habe in allem 54 Gleichungen. Mit diesen Störungen, die von den erstern nicht \textls[180]{sehr} verschieden sind, berechne ich morgen oder übermorgen eine neue Bahn, das Resultat schicke ich Ihnen dann zusammen. Die gefundenen Störungen sind in der Länge:
\begin{center}
\begingroup\footnotesize\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.25}
\begin{tabular}{l|c|c|c|c|c}
 & 1801 Jan. 1. & Febr. 11. & Dec. 7. & 1802 März 17. & Mai 24.\\
\hline
nach d. 1. Form. & \(-428''{,}72\) & \(-358''{,}23\) & \(+646''{,}91\) & \(+954''{,}39\) & \(+1083''{,}37\)\\
»\quad »\quad 2.\quad » & \(-415{,}82\) & \(-346{,}12\) & \(+641{,}41\) & \(+945{,}31\) & \(+1069{,}42\)\\
\end{tabular}\endgroup
\end{center}
\par
\noindent\hspace*{\parindent}In der Breite ist der Unterschied ganz unbedeutend, beim Radius vector bin ich noch nicht fertig. — In der Zeit, dass ich nach den Störungsformeln den numerischen Werth berechne, könnte ich mehr wie eine Bahnbestimmung \SourceLeaf{384}machen. Übrigens hoffe ich, alle bisher vorhandenen Beobachtungen durchgehends fast haarscharf darstellen zu können, und darf so auf künftiges Jahr noch eine sehr gute Übereinstimmung erwarten. — Bei der Ceres wird man nun für die Störungen wohl noch eine brauchbare Convergenz erhalten, und ich habe schon einige Ideen zu einer bequemen Abkürzung und Zusammenziehung der Tafeln entworfen, aber bei der {\GaussGlyph{26B4}{GaussPallas.pdf}} wird sicher die Theorie noch einer Art von Revolution bedürfen.\quad.\quad.\quad.\quad.\quad.
\par\bigskip
\begin{center}\textsc{Gauss} an \textsc{Olbers}, Braunschweig, 26. October 1802.\end{center}
\noindent\hspace*{\parindent}.\quad.\quad.\quad.\quad.\quad Die in meinem letzten Briefe erwähnten Rechnungen über die {\GaussGlyph{26B3}{GaussCeres.pdf}} habe ich beendigt.\quad.\quad.\quad.\quad.\quad.
\par\medskip
\begin{center}\rule{.27\linewidth}{.4pt}\end{center}
\par\bigskip
\begin{center}\textsc{Gauss} an \textsc{Gerling}, Göttingen, 28. Dezember 1815.\end{center}
\noindent\hspace*{\parindent}.\quad.\quad.\quad.\quad.\quad Die Anordnung des Calculs der Störungen nach dem gewöhnlichen Verfahren hatte ich 1802, als ich es auf die Ceres anwandte, mir selbst entwickelt; allein meine Papiere sind freilich nicht so, dass ein anderer als ich sie gebrauchen könnte. Indessen müssen die Vorschriften von \textsc{Laplace} in der Mec. Cel. Vol. I oder auch von \textsc{Schubert} B. 3 im Wesentlichen damit übereinstimmen.\quad.\quad.\quad.\quad.\quad.
\par\medskip
\begin{center}\rule{.27\linewidth}{.4pt}\end{center}

\par\bigskip
\hypertarget{orig-native-384-ceres2}{}
\begin{center}
\pdfbookmark[2]{2. Die Störungen der Planeten}{orig-ceres-002}[2.]\par
\medskip
\textls[120]{Die Störungen der Planeten.}
\end{center}
\[
\begin{gathered}
\left.\begin{array}{c}x,y,z\\x',y',z'\end{array}\right\}
\text{ Coordinaten des }
\left\{\begin{array}{l}\text{gestörten}\\\text{störenden}\end{array}\right\},\\[4pt]
\mu=\frac{\text{Masse des st. Pl.}}{\text{Masse der Sonne}}
\end{gathered}
\]
\[
\begin{gathered}
r=\BareRoot{(xx+yy+zz)},\qquad
r'r'=\BareRoot{(x'x'+y'y'+z'z')},\\
\mathfrak{R}=\text{Abst[and] d. beiden Planeten [von einander]}
\end{gathered}
\]
\noindent\(m,A\) mittlere [Länge] und [mittlerer] Abstand eines beliebigen Plan[eten von der Sonne]
\[
\begin{aligned}
R&=\frac{xx'+yy'+zz'}{r'^{3}}-\frac{1}{\mathfrak{R}}\\
 &=\frac{r}{r'r'}\cos(\text{Dist. pl. angul.})-\frac{1}{\mathfrak{R}}\mathpunct{\cdot}
\end{aligned}
\]
\SourceLeaf{385}
\par\medskip
\noindent\hspace*{\parindent}\textls[120]{Fundamentalgleichungen:}
\[
\begin{aligned}
0&=\frac{\mathrm{d}\mathrm{d}x}{\mathrm{d}m^{2}}+\frac{xA^{3}}{r^{3}}+\mu A^{3}\left(\frac{\mathrm{d}R}{\mathrm{d}x}\right)\\[4pt]
0&=\frac{\mathrm{d}\mathrm{d}y}{\mathrm{d}m^{2}}+\frac{yA^{3}}{r^{3}}+\mu A^{3}\left(\frac{\mathrm{d}R}{\mathrm{d}y}\right)\\[4pt]
0&=\frac{\mathrm{d}\mathrm{d}z}{\mathrm{d}m^{2}}+\frac{zA^{3}}{r^{3}}+\mu A^{3}\left(\frac{\mathrm{d}R}{\mathrm{d}z}\right)
\end{aligned}
\]
\[
\begin{aligned}
[1]\quad 0&=\frac{\mathrm{d}r^{2}+rr\mathrm{d}v^{2}}{\mathrm{d}m^{2}}-\frac{2A^{3}}{r}+\frac{A^{3}}{a}+2\mu A^{3}\int\partial R\\[6pt]
[2]\quad 0&=\frac{\mathrm{d}r^{2}+r\mathrm{d}\mathrm{d}r}{\mathrm{d}m^{2}}-\frac{\mathrm{d}r^{2}+rr\mathrm{d}v^{2}}{\mathrm{d}m^{2}}\\
&\qquad+\frac{A^{3}}{r}+\mu A^{3}r\left(\frac{\mathrm{d}R}{\mathrm{d}r}\right)\\[6pt]
[3]\quad 0&=\frac{r\mathrm{d}\mathrm{d}r+\mathrm{d}r^{2}}{\mathrm{d}m^{2}}-\frac{A^{3}}{r}+\frac{A^{3}}{a}\\
&\qquad+2\mu A^{3}\int\partial R+\mu A^{3}r\left(\frac{\mathrm{d}R}{\mathrm{d}r}\right)\mathpunct{\cdot}
\end{aligned}
\]
\par
\noindent\hspace*{\parindent}Wir setzen
\[
2\mu A^{3}\int\partial R+\mu A^{3}r\left(\frac{\mathrm{d}R}{\mathrm{d}r}\right)=Q;
\]
[der Ausdruck \(\partial R\) ist so zu verstehen, dass bei der Differentiation nur die Coordinaten des gestörten Planeten zu variiren sind.
\par
\noindent\hspace*{\parindent}Sind \(\delta r\) die Störungen von \(r\), so wird aus der Gleichung 3 mit Vernachlässigung der 2. Potenzen der störenden Masse]
\[
[4]\qquad 0=\frac{\mathrm{d}\mathrm{d}(r\delta r)}{\mathrm{d}m^{2}}+\frac{A^{3}}{r^{3}}r\delta r+Q.
\]
\par
\noindent\hspace*{\parindent}[Zur Einführung der wahren Länge \(v\) als unabhängige Veränderliche schreibt sich] die vollständige Gleichung also, \(\delta r=\rho\) gesetzt,
\[
\begin{aligned}
[5]\quad 0&=\frac{r\mathrm{d}\mathrm{d}\rho+2\mathrm{d}r\mathrm{d}\rho+\rho\mathrm{d}\mathrm{d}r}{\mathrm{d}m^{2}}\\
&\qquad-(r\mathrm{d}\rho+\rho\mathrm{d}r)\frac{\mathrm{d}\mathrm{d}m}{\mathrm{d}m^{3}}+\frac{A^{3}}{r^{3}}r\rho+Q.
\end{aligned}
\]
\par
\noindent\hspace*{\parindent}Nun ist, die Excentric[ität] des gest. Pl.\(=e\) und \(\BareRoot{(1-ee)}=\gamma\) gesetzt, [mit demselben Genauigkeitsgrade]
\[
rr\mathrm{d}v=\gamma A^{\frac32}a^{\frac12}\mathrm{d}m
\]
und, \(\mathrm{d}v\) als constant betrachtet,
\[
2r\mathrm{d}r\mathrm{d}v=\gamma A^{\frac32}a^{\frac12}\mathrm{d}\mathrm{d}m
\]
[also wird Gleichung 5]
\[
[6]\qquad 0=\frac{r\mathrm{d}\mathrm{d}\rho+\rho\mathrm{d}\mathrm{d}r-\frac{2\rho}{r}\mathrm{d}r^{2}}{\mathrm{d}m^{2}}+\frac{A^{3}}{r^{3}}r\rho+Q.
\]
\par
\noindent\hspace*{\parindent}Endlich ist [wieder mit dem gleichen Genauigkeitsgrade]
\SourceLeaf{386}
\[
\begin{gathered}
\frac{\mathrm{d}\mathrm{d}\dfrac1r}{\mathrm{d}v^{2}}+\frac1r=\frac1{a\gamma\gamma}\qquad\text{oder}\\[4pt]
\frac{\mathrm{d}v^{2}}{r}-\frac{\mathrm{d}\mathrm{d}r}{rr}+\frac{2\mathrm{d}r^{2}}{r^{3}}=\frac{\mathrm{d}v^{2}}{a\gamma\gamma}\mathpunct{\cdot}
\end{gathered}
\]
\par
\noindent\hspace*{\parindent}Also
\[
[7]\qquad 0=\frac{r\mathrm{d}\mathrm{d}\rho+r\rho\mathrm{d}v^{2}-\frac{rr\rho}{a\gamma\gamma}\mathrm{d}v^{2}}{\mathrm{d}m^{2}}+\frac{A^{3}}{r^{3}}r\rho+Q
\]
oder [da das dritte und vierte Glied rechter Hand sich fortheben]
\[
0=\frac{\mathrm{d}\mathrm{d}\rho}{\mathrm{d}v^{2}}+\rho+\frac{\mathrm{d}m^{2}}{\mathrm{d}v^{2}}\frac{Q}{r}
\]
oder
\[
[8]\qquad 0=\frac{\mathrm{d}\mathrm{d}\rho}{\mathrm{d}v^{2}}+\rho+\frac{r^{3}Q}{A^{3}a\gamma\gamma}\mathpunct{\cdot}
\]
\par
\noindent\hspace*{\parindent}Hieraus ergibt sich sogleich
\[
\rho=\cos v\int\frac{r^{3}Q}{A^{3}a\gamma\gamma}\sin v\,\mathrm{d}v-\sin v\int\frac{r^{3}Q}{A^{3}a\gamma\gamma}\cos v\,\mathrm{d}v
\]
oder [da \(rr\mathrm{d}v=\gamma aa\mathrm{d}(nt)\)]
\[
*\quad\rho=\left\{\begin{aligned}&\cos v\int rQ\sin v\,\mathrm{d}(nt)\\[-2pt]&-\sin v\int rQ\cos v\,\mathrm{d}(nt)\end{aligned}\right\}\frac{a}{A^{3}\BareRoot{(1-ee)}}\mathpunct{\cdot}
\]
\par\medskip
\begin{center}\rule{.27\linewidth}{.4pt}\end{center}
\par
\noindent\hspace*{\parindent}[Ferner folgt aus den Gleichungen 1 und 3]
\[
\begin{aligned}
0&=\frac{\frac32\mathrm{d}r^{2}-\frac12rr\mathrm{d}v^{2}+2r\mathrm{d}\mathrm{d}r}{\mathrm{d}m^{2}}-\frac{A^{3}}{r}+\frac32\frac{A^{3}}{a}\\
&\qquad+3\mu A^{3}\int\partial R+2\mu A^{3}r\left(\frac{\mathrm{d}R}{\mathrm{d}r}\right)
\end{aligned}
\]
[also nach Einführung von \(\rho\) und \(\delta v\), Forthebung der ungestörten Werthe, und Vernachlässigung der 2. Potenzen der Störungen]
\[
\begin{aligned}
0&=\frac{3\mathrm{d}r\mathrm{d}\rho-rr\mathrm{d}v\mathrm{d}(\delta v)-r\rho\mathrm{d}v^{2}+2\rho\mathrm{d}\mathrm{d}r+2r\mathrm{d}\mathrm{d}\rho}{\mathrm{d}m^{2}}\\
&\qquad+\frac{A^{3}\rho}{rr}+3\mu A^{3}\int\partial R+2\mu A^{3}r\left(\frac{\mathrm{d}R}{\mathrm{d}r}\right)\\[6pt]
[9]\quad&=\frac{\mathrm{d}(\rho\mathrm{d}r+2r\mathrm{d}\rho)-rr\mathrm{d}v\mathrm{d}(\delta v)-r\rho\mathrm{d}v^{2}+\rho\mathrm{d}\mathrm{d}r}{\mathrm{d}m^{2}}\\
&\qquad+\frac{A^{3}\rho}{rr}+3\mu A^{3}\int\partial R+2\mu A^{3}r\left(\frac{\mathrm{d}R}{\mathrm{d}r}\right)\mathpunct{\cdot}
\end{aligned}
\]
\par
\noindent\hspace*{\parindent}Nun ist nach obiger Gleichung [2 mit ausreichender Genauigkeit]
\[
0=\frac{-r\mathrm{d}v^{2}+\mathrm{d}\mathrm{d}r}{\mathrm{d}m^{2}}+\frac{A^{3}}{rr}\mathpunct{\text{\raisebox{.45ex}{,}}}
\]
also
\[
\begin{aligned}
[10]\quad 0&=\frac{\mathrm{d}(\rho\mathrm{d}r+2r\mathrm{d}\rho)-rr\mathrm{d}v\mathrm{d}(\delta v)}{\mathrm{d}m^{2}}\\
&\qquad+3\mu A^{3}\int\partial R+2\mu A^{3}r\left(\frac{\mathrm{d}R}{\mathrm{d}r}\right)\mathpunct{\cdot}
\end{aligned}
\]
\par
\noindent\hspace*{\parindent}Folglich
\[
\begin{aligned}
*\quad\delta v&=\frac{\rho\mathrm{d}r+2r\mathrm{d}\rho}{aa\BareRoot{(1-ee)}\mathord{.}\mathrm{d}(nt)}\\
&\quad+\frac{3\mu a\int\!\int\partial R\mathord{.}\mathrm{d}(nt)+2\mu a\int r\left(\frac{\mathrm{d}R}{\mathrm{d}r}\right)\mathrm{d}(nt)}{\BareRoot{(1-ee)}}\mathpunct{\cdot}
\end{aligned}
\]
\par\medskip
\begin{center}\rule{.27\linewidth}{.4pt}\end{center}
\SourceLeaf{387}
\par
\noindent\hspace*{\parindent}Nehmen wir endlich für die Fundamentalebene, worin die Coordinaten \(x,y\) liegen, die ursprüngliche Bahn des [gestörten] Planeten an und setzen \(z=r\theta\), so ist
\[
0=\frac{\mathrm{d}\mathrm{d}(r\theta)}{\mathrm{d}m^{2}}+\frac{A^{3}\theta}{rr}+\mu A^{3}\left(\frac{\mathrm{d}R}{\mathrm{d}z}\right)\mathpunct{\text{\raisebox{.45ex}{,}}}
\]
welche [Gleichung] sich eben so integriren lässt wie obige [4], daher
\[
*\quad\theta=\left\{\begin{aligned}&\cos v\int r\left(\frac{\mathrm{d}R}{\mathrm{d}z}\right)\sin v\mathord{.}\mathrm{d}(nt)\\[2pt]&-\sin v\int r\left(\frac{\mathrm{d}R}{\mathrm{d}z}\right)\cos v\mathord{.}\mathrm{d}(nt)\end{aligned}\right\}\frac{\mu a}{\BareRoot{(1-ee)}}\mathpunct{\cdot}
\]
\par
\noindent\hspace*{\parindent}[\(\theta\) bedeutet die Breite resp. den Sinus der Breite über der als fest angenommenen ungestörten Bahnebene.] Dadurch wird also
\[
\begin{gathered}
\text{die hel[iocentrische] Breite vermehrt um }\\[2pt]
\frac{\cos(\mathrm{incl.})}{\cos(\mathrm{lat.\ hel.})}\theta\\[6pt]
\text{die hel[iocentrische] Länge vermindert um }\\[2pt]
\frac{\theta\sin(\mathrm{incl.})\cos(\mathrm{arg.\ lat.})}{\cos(\mathrm{lat.\ hel.})^{2}}\mathpunct{\cdot}
\end{gathered}
\]
\par\medskip
\begin{center}\rule{.27\linewidth}{.4pt}\end{center}

\begingroup
\setlength{\abovedisplayskip}{8pt plus2pt minus1pt}
\setlength{\belowdisplayskip}{8pt plus2pt minus1pt}
\setlength{\abovedisplayshortskip}{4pt plus2pt}
\setlength{\belowdisplayshortskip}{6pt plus2pt minus1pt}
\par\bigskip
\hypertarget{orig-native-387-ceres3}{}
\begin{center}\pdfbookmark[2]{3. Entwickelung der Störungsfunction}{orig-ceres-003}[3.]\end{center}
\noindent\hspace*{\parindent}[Die obigen Gleichungen für die Störungen \(\rho=\delta r\) und \(\delta v\) lassen sich schreiben, wenn mit \(V\) die wahre Anomalie der Ceres bezeichnet, und die Grösse \(Q\) etwas anders definirt wird,]
\[
\begin{aligned}
{}[11]\quad\delta r=\frac{\mu a}{\BareRoot{(1-ee)}}\Big\{&\cos V\int rQ\sin V\mathord{.}\,n\mathrm{d}t\\
&-\sin V\int rQ\cos V\mathord{.}\,n\mathrm{d}t\Big\}
\end{aligned}
\]
\[
\begin{aligned}
{}[12]\quad\delta v=\frac{1}{\BareRoot{(1-ee)}}\Big\{&\frac{2r\mathrm{d}\rho+\rho\mathrm{d}r}{aan\mathrm{d}t}+3\mu a\iint\partial R\mathord{.}\,n\mathrm{d}t\\
&+2\mu a\int r\left(\frac{\mathrm{d}R}{\mathrm{d}r}\right)n\mathrm{d}t\Big\},
\end{aligned}
\]
\noindent[wo]
\[Q=2\int\partial R+r\left(\frac{\mathrm{d}R}{\mathrm{d}r}\right)\]
\[
R=\frac{r\cos w}{r'r'}-\frac{1}{\mathfrak{R}}\qquad
[\mathfrak{R}=\BareRoot{(rr+r'r'-2rr'\cos w)};
\]
\noindent\(w\) ist der von den beiden Radiis vectoribus eingeschlossene Winkel.

Zur Entwickelung der Störungsfunction ist (vgl. \textsc{Laplace}, Méc. cél. Tome I. p. 263):]
\[
\begin{aligned}
&\frac{a}{a'a'}\cos w-\frac{1}{\BareRoot{(aa+a'a'-2aa'\cos w)}}\\
&\qquad=\tfrac12 A^{(0)}+A^{(1)}\cos w+A^{(2)}\cos2w+\cdot\cdot\cdot\\
&\qquad=\Sigma\tfrac12 A^{(i)}\cos iw,
\end{aligned}
\]
\noindent[wo für \(i\) alle positiven und negativen ganzen Zahlen mit Einschluss der Null zu nehmen sind.
\SourceLeaf{388}

Setzt man
\[
\begin{gathered}
r=a(1+\Delta r),\qquad r'=a'(1+\Delta r'),\\
w=D+\Delta w,\qquad D=\text{\GaussGlyph{26B3}{GaussCeres.pdf}}-\text{\GaussWasy{88}},
\end{gathered}
\]
\noindent wo \(\text{\GaussGlyph{26B3}{GaussCeres.pdf}}=nt+\varepsilon\) und \(\text{\GaussWasy{88}}=n't+\varepsilon'\) die mittlern Längen von Ceres und Jupiter sind, so ist (\textsc{Laplace}, a. a. O., p. 264) mit Vernachlässigung der zweiten Potenzen der Excentricitäten und der gegenseitigen Neigung:
\[
\begin{aligned}
R={}&\Sigma\tfrac12 A^{(i)}\cos iD+\tfrac12\Delta r\mathord{.}\,\Sigma a\left(\frac{\mathrm{d}A^{(i)}}{\mathrm{d}a}\right)\cos iD\\
&+\tfrac12\Delta r'\mathord{.}\,\Sigma a'\left(\frac{\mathrm{d}A^{(i)}}{\mathrm{d}a'}\right)\cos iD-\tfrac12\Delta w\mathord{.}\,\Sigma iA^{(i)}\sin iD.
\end{aligned}
\]

Mit der gleichen Genauigkeit ist, wenn \(M\) und \(M'\) die mittlern Anomalien, vom Aphel gezählt, sind:]
\[
\begin{gathered}
r=a(1+e\cos M),\qquad [r'=a'(1+e'\cos M'),]\\
w=D-2e\sin M+2e'\sin M'
\end{gathered}
\]
\[
\begin{gathered}
{}[\Delta r=e\cos M,\qquad\Delta r'=e'\cos M',\\
\Delta w=-2e\sin M+2e'\sin M;
\end{gathered}
\]
\noindent also, da \(A^{(-i)}=A^{(i)}\):]
\[
\begin{aligned}
R={}&\Sigma\tfrac12 A^{(i)}\cos iD\\
&+\tfrac12 e\Sigma a\left(\frac{\mathrm{d}A^{(i)}}{\mathrm{d}a}\right)\cos(iD+M)-e\Sigma iA^{(i)}\cos(iD+M)\\
&+\tfrac12 e'\Sigma a'\left(\frac{\mathrm{d}A^{(i)}}{\mathrm{d}a'}\right)\cos(iD+M')+e'\Sigma iA^{(i)}\cos(iD+M').
\end{aligned}
\]

[Da nun
\[
\begin{gathered}
\partial R=\left(\frac{\mathrm{d}R}{\mathrm{d}r}\right)\mathrm{d}r+\left(\frac{\mathrm{d}R}{\mathrm{d}V}\right)\mathrm{d}V\qquad\text{und}\\
\left(\frac{\mathrm{d}R}{\mathrm{d}V}\right)=\left(\frac{\mathrm{d}R}{\mathrm{d}w}\right)=\left(\frac{\mathrm{d}R}{\mathrm{d}D}\right)\text{\raisebox{.45ex}{,}}\qquad
\left(\frac{\mathrm{d}R}{\mathrm{d}r}\right)=\left(\frac{\mathrm{d}R}{\mathrm{d}a}\right)\text{\raisebox{.45ex}{,}}
\end{gathered}
\]
\noindent wo der letztere Differentialquotient so zu verstehen ist, dass \(a\) nur in soweit variirt werden darf, als es in den Coefficienten \(A^{(i)}\) vorkommt, so wird:
\[
\begin{aligned}
\left(\frac{\mathrm{d}R}{\mathrm{d}r}\right)={}&\Sigma\tfrac12\left(\frac{\mathrm{d}A^{(i)}}{\mathrm{d}a}\right)\cos iD\\
&+\tfrac12 e\Sigma\left\{a\left(\frac{\mathrm{d}\mathrm{d}A^{(i)}}{\mathrm{d}a^2}\right)-2i\left(\frac{\mathrm{d}A^{(i)}}{\mathrm{d}a}\right)\right\}\cos(iD+M)\\
&+\tfrac12 e'\Sigma\left\{a'\left(\frac{\mathrm{d}\mathrm{d}A^{(i)}}{\mathrm{d}a\,\mathrm{d}a'}\right)+2i\left(\frac{\mathrm{d}A^{(i)}}{\mathrm{d}a}\right)\right\}\cos(iD+M')
\end{aligned}
\]
\[
\begin{aligned}
\left(\frac{\mathrm{d}R}{\mathrm{d}V}\right)={}&-\Sigma\tfrac12 iA^{(i)}\sin iD\\
&-\tfrac12 e\Sigma i\left\{a\left(\frac{\mathrm{d}A^{(i)}}{\mathrm{d}a}\right)-2iA^{(i)}\right\}\sin(iD+M)\\
&-\tfrac12 e'\Sigma i\left\{a'\left(\frac{\mathrm{d}A^{(i)}}{\mathrm{d}a'}\right)+2iA^{(i)}\right\}\sin(iD+M').
\end{aligned}
\]

Es wird also:]
\[
\begin{aligned}
r\frac{\mathrm{d}R}{\mathrm{d}r}={}&\tfrac12\Sigma a\left(\frac{\mathrm{d}A^{(i)}}{\mathrm{d}a}\right)\cos iD\\
&+\tfrac12 ea\Sigma\left\{a\left(\frac{\mathrm{d}\mathrm{d}A^{(i)}}{\mathrm{d}a^2}\right)-(2i-1)\left(\frac{\mathrm{d}A^{(i)}}{\mathrm{d}a}\right)\right\}\cos(iD+M)\\
&+\tfrac12 e'a\Sigma\left\{a'\left(\frac{\mathrm{d}\mathrm{d}A^{(i)}}{\mathrm{d}a\,\mathrm{d}a'}\right)+2i\left(\frac{\mathrm{d}A^{(i)}}{\mathrm{d}a}\right)\right\}\cos(iD+M')
\end{aligned}
\]
\SourceLeaf{389}
\noindent[und wegen \(\mathrm{d}r=-ae\sin M\mathord{.}\,n\mathrm{d}t\), \(\mathrm{d}V=(1-2e\cos M)n\mathrm{d}t\):
\[
\begin{aligned}
\frac{\partial R}{n\mathrm{d}t}={}&-\tfrac12\Sigma iA^{(i)}\sin iD\\
&-\tfrac12 e\Sigma(i+1)\left\{a\left(\frac{\mathrm{d}A^{(i)}}{\mathrm{d}a}\right)-2iA^{(i)}\right\}\sin(iD+M)\\
&-\tfrac12 e'\Sigma i\left\{a'\left(\frac{\mathrm{d}A^{(i)}}{\mathrm{d}a'}\right)+2iA^{(i)}\right\}\sin(iD+M')
\end{aligned}
\]
\noindent und hieraus, wenn man
\[\theta=\frac{n'}{n}\]
\noindent setzt:]
\[
\begin{aligned}
2\int\partial R={}&2g+\Sigma\frac{1}{1-\theta}A^{(i)}\cos iD\\
&+e\Sigma\frac{i+1}{i+1-i\theta}\left\{a\left(\frac{\mathrm{d}A^{(i)}}{\mathrm{d}a}\right)-2iA^{(i)}\right\}\cos(iD+M)\\
&+e'\Sigma\frac{i}{i-(i-1)\theta}\left\{a'\left(\frac{\mathrm{d}A^{(i)}}{\mathrm{d}a'}\right)+2iA^{(i)}\right\}\cos(iD+M')
\end{aligned}
\]
\noindent[wo \(g\) eine noch beliebig zu wählende Constante ist.

Setzt man also:]
\[
\begin{aligned}
2\int\partial R={}&2g+\Sigma\alpha^{(i)}\cos iD+\Sigma e\beta^{(i)}\cos(iD+M)\\
&+\Sigma e'\gamma^{(i)}\cos((i+1)D+M')
\end{aligned}
\]
\[
\begin{aligned}
{}[13]\quad Q={}&2g+\Sigma\mathfrak{A}^{(i)}\cos iD+\Sigma e\mathfrak{B}^{(i)}\cos(iD+M)\\
&+\Sigma e'\mathfrak{C}^{(i)}\cos((i+1)D+M'),
\end{aligned}
\]
\noindent[so haben die hier auftretenden Constanten folgende Werthe:]
\[
\begin{gathered}
\alpha^{(i)}=\frac{i}{h}A^{(i)},\qquad[\alpha^{(0)}=0,]\qquad\mathfrak{A}^{(i)}=\alpha^{(i)}+\tfrac12 B^{(i)},\\[4pt]
\beta^{(i)}=\frac{i+1}{h+1}(B^{(i)}-2iA^{(i)}),\qquad\mathfrak{B}^{(i)}=\beta^{(i)}+\tfrac12 C^{(i)}-iB^{(i)},\\[4pt]
\gamma^{(i)}=\frac{i+1}{h+1}({}'B^{(i+1)}+2(i+1)A^{(i+1)}),\\
\mathfrak{C}^{(i)}=\gamma^{(i)}+\tfrac12{}'C^{(i+1)}+(i+1)B^{(i+1)},
\end{gathered}
\]
\noindent[wo gesetzt ist:]
\[
\begin{gathered}
a\left(\frac{\mathrm{d}A^{(i)}}{\mathrm{d}a}\right)=B^{(i)},\qquad a'\left(\frac{\mathrm{d}A^{(i)}}{\mathrm{d}a'}\right)={}'B^{(i)},\\[4pt]
a\left(\frac{\mathrm{d}B^{(i)}}{\mathrm{d}a}\right)=C^{(i)},\qquad a\left(\frac{\mathrm{d}{}'B^{(i)}}{\mathrm{d}a}\right)={}'C^{(i)},\qquad h=i(1-\theta).
\end{gathered}
\]

[Übrigens ist auch]
\[A^{(i)}+B^{(i)}+{}'B^{(i)}=0,\qquad B^{(i)}+C^{(i)}+{}'C^{(i)}=0.\]

Daher
\[
\begin{gathered}
\gamma^{(i)}=\frac{i+1}{h+1}\{-B^{(i+1)}+(2i+1)A^{(i+1)}\},\\
\mathfrak{C}^{(i)}=\gamma^{(i)}-\tfrac12 C^{(i+1)}+(i+\tfrac12)B^{(i+1)},
\end{gathered}
\]
\noindent[so dass die Coefficienten \({}'B^{(i)}\) und \({}'C^{(i)}\) nicht erst berechnet zu werden brauchen].
\par\medskip\noindent\rule{\linewidth}{.4pt}

\endgroup

\par\bigskip
\SourceLeaf{390}
\begin{center}\pdfbookmark[2]{4. Berechnung der Coefficienten}{orig-ceres-004}[4.]\end{center}
\noindent\hspace*{\parindent}[Zur Berechnung der Coefficienten \(A^{(i)}, B^{(i)}, C^{(i)}\) u. s. w. verfährt man auf folgende Weise:]

Man macht
\[
\frac{1}{\BareRoot{(aa+a'a'-2aa'\cos w)}}=\tfrac12P^{(0)}+P'\cos w+P''\cos2w+\text{etc.}
\]
\[
\frac{1}{\BareRoot{(aa+a'a'-2aa'\cos w)}^{\frac32}}=\tfrac12Q^{(0)}+Q'\cos w+Q''\cos2w+\text{etc.}
\]
\noindent[und hat dann in Analogie mit den Entwickelungen, die \textsc{Laplace} a. a. O. p. 268—269 gibt, die Recursionsformeln:]
\[
0=(i-\tfrac12)P^{(i-1)}-i\left(\frac a{a'}+\frac{a'}a\right)P^{(i)}+(i+\tfrac12)P^{(i+1)}
\]
\[
0=(i+\tfrac12)Q^{(i-1)}-i\left(\frac a{a'}+\frac{a'}a\right)Q^{(i)}+(i-\tfrac12)Q^{(i+1)}
\]
\[
\tfrac12\left(\frac a{a'}-\frac{a'}a\right)^2Q^{(i)}=\left(\frac a{a'}+\frac{a'}a\right)(i+\tfrac12)P^{(i)}-2(i+\tfrac12)P^{(i+1)},
\]
\noindent[aus denen man alle \(P^{(i)}\) und \(Q^{(i)}\) berechnen kann, so bald die beiden ersten Coefficienten \(P^{(0)}\) und \(P'\) gefunden sind; zur Berechnung dieser führt ein eigenes Verfahren schneller zum Ziele als die üblichen von \textsc{Laplace} a. a. O. p. 271—272 gegebenen Reihen:]

Man macht
\[
\tfrac12(a+a')=x,\qquad\pm\tfrac12(a-a')=y
\]
\noindent[wo in unserm Falle, \(a<a'\), das untere Zeichen zu nehmen ist], und bildet die Reihen
\[
\begin{gathered}
x,\ x',\ x''\quad\text{etc.}\\
y,\ y',\ y''\quad\text{etc.}\\
z,\ z',\ z''\quad\text{etc.}
\end{gathered}
\]
\noindent auf folgende Art:
\[
\begin{aligned}
x'&=\tfrac12(x+y),&y'&=\BareRoot{(xy)},\\
x''&=\tfrac12(x'+y'),&y''&=\BareRoot{(x'y')}\\
&\text{etc.}&&\text{etc.}
\end{aligned}
\]
\[
z=xx-yy=aa',
\]
\[
\begin{aligned}
z'&=x'x'-y'y'=\left(\frac z{4x'}\right)^2\\
&=\tfrac14aa\ \text{vel}\ \tfrac14a'a',\ \text{prout}\ a<\text{vel}>a',
\end{aligned}
\]
\[
\begin{gathered}
z''=x''x''-y''y''=\left(\frac{z'}{4x''}\right)^2\\
[\text{etc.}].
\end{gathered}
\]

\SourceLeaf{391}Alsdann ist
\[
P^{(0)}=\frac1{x^{(\infty)}}=\frac1{y^{(\infty)}}\mathpunct{\text{\raisebox{.45ex}{,}}}
\]
\refstepcounter{footnote}
\[
\begin{aligned}
P'&=\frac{2P^{(0)}}z\left(z'+2z''+4z'''+8z^{\mathrm{IV}}+\text{etc.}\right)\\
&=\frac{P^{(0)}}2\frac{a'}a\hyperlink{orig-ceres4-note}{\text{[*)]}}\left(1+\frac{2z''}{z'}+\frac{4z'''}{z'}+\text{etc.}\right).
\end{aligned}
\]
\begingroup
\makeatletter
\long\def\@makefntext#1{\noindent[*)] #1}
\makeatother
\footnotetext{\hypertarget{orig-ceres4-note}{}oder \(\frac a{a'}\), minor in num., maior in denom.}
\endgroup

[Für unser] Beispiel [ist nach den VII. Elementen]
\[
a=2{,}76996\,44796,\qquad\log a=0{,}44247\,42000
\]
\noindent[und]
\[
a'=5{,}20277\,80000,\qquad\log a'=0{,}71623\,52952
\]
\[
\begin{array}{r@{\;}l@{\qquad}r@{\;}l}
x&=3{,}98637\,12398&\log=&0{,}60057\,77409\\
y&=1{,}21640\,67602&&0{,}08507\,88250\\\hline
x'&=2{,}60138\,90000&\log=&0{,}41520\,52995\\
y'&=2{,}20205\,56130&&0{,}34282\,82829\\\hline
x''&=2{,}40172\,23065&\log=&0{,}38052\,27916\\
y''&=2{,}39340\,82913&&0{,}37901\,67912\\\hline
x'''&=2{,}39756\,52989&\log=&0{,}37977\,04442\\
y'''&=2{,}39756\,16953&&0{,}37976\,97914\\\hline
\left.\begin{gathered}x^{\mathrm{IV}}\\y^{\mathrm{IV}}\end{gathered}\right\}&=2{,}39756\,39971&\log=&0{,}37977\,01178
\end{array}
\]
\[
[\text{also}]\quad\log P^{(0)}=9{,}62022\,98822.
\]

[Ferner]
\[
\log P'=9{,}06314\,11941.
\]

Es sei \(\frac a{a'}+\frac{a'}a=u\), [so hat man nach den obigen Recursionsformeln]
\[
\begin{aligned}
P''&=-\tfrac13P^{(0)}+\tfrac23uP'\\
P'''&=-\tfrac35P'+\tfrac45uP''\\
P^{\mathrm{IV}}&=-\tfrac57P''+\tfrac67uP'''\\
P^{\mathrm{V}}&=-\tfrac79P'''+\tfrac89uP^{\mathrm{IV}}\\
&\text{etc.}
\end{aligned}
\]
\[
\left[\begin{aligned}
\left(\frac{a'}a-\frac a{a'}\right)^2Q^{(0)}&=uP^{(0)}-2P'\\
\left(\frac{a'}a-\frac a{a'}\right)^2Q'&=2P^{(0)}-uP'
\end{aligned}\right]
\]
\[
\begin{aligned}
Q''&=-3Q^{(0)}+2uQ'\\
Q'''&=-\tfrac53Q'+\tfrac43uQ''\\
Q^{\mathrm{IV}}&=-\tfrac75Q''+\tfrac65uQ'''\\
&\text{etc.}
\end{aligned}
\]
\noindent[wonach die Rechnung gibt:]
\SourceLeaf{392}
\[
\begin{array}{r@{\;}l@{\qquad}r@{\;}l}
P^{(0)}&=0{,}417\,0901&Q^{(0)}&=0{,}427\,3906\\
P'&=0{,}113\,6488&Q'&=0{,}306\,6070\\
P''&=0{,}046\,8318&Q''&=0{,}196\,0930\\
P'''&=0{,}020\,9281&Q'''&=0{,}119\,2794\\
P^{\mathrm{IV}}&=0{,}009\,7925&Q^{\mathrm{IV}}&=0{,}070\,5238\\
P^{\mathrm{V}}&=0{,}004\,7063&Q^{\mathrm{V}}&=0{,}040\,9390\\
P^{\mathrm{VI}}&=0{,}002\,3019&Q^{\mathrm{VI}}&=0{,}023\,4617\\
P^{\mathrm{VII}}&=0{,}001\,1400&Q^{\mathrm{VII}}&=0{,}013\,3179.
\end{array}
\]

[Zur Berechnung der \(A^{(i)}\) und ihrer Differentialquotienten findet man leicht die folgenden Formeln, welche aus den \textsc{Laplace}schen Entwickelungen, a. a. O. p. 270, hergestellt werden können:]
\[
A^{(i)}=-P^{(i)}\qquad[\text{aber}]\qquad A^{(1)}=-P'+\frac a{a'a'}
\]
\[
B^{(i)}=\tfrac12P^{(i)}-\tfrac12\left(\frac{a'}a-\frac a{a'}\right)Q^{(i)}
\]
\[
B^{(1)}=\tfrac12P'-\tfrac12\left(\frac{a'}a-\frac a{a'}\right)Q'+\frac a{a'a'}
\]
\[
C^{(i)}=-iiP^{(i)}-\frac a{a'}Q^{(i)}
\]
\[
C^{(1)}=-P'-\frac a{a'}Q'+\frac a{a'a'}
\]
\[
\begin{gathered}
A^{(i)}+B^{(i)}+{}'B^{(i)}=0\\
B^{(i)}+C^{(i)}+{}'C^{(i)}=0.
\end{gathered}
\]
\begin{center}\rule{.18\linewidth}{.3pt}\end{center}

\par\bigskip
\hypertarget{orig-native-392-ceres5}{}
\begin{center}\pdfbookmark[2]{5. Integration der Störungsgleichungen}{orig-ceres-005}[5.]\end{center}
\noindent\hspace*{\parindent}[Die rechten Seiten der Gleichungen 11 und 12 für \(\delta r\) und \(\delta v\) können auf folgende Weise berechnet werden;] es sei [allgemein]
\[
\text{ein Glied von }Q=A\cos\{(kn-k'n')t-\alpha\}=A\cos\psi,
\]
\noindent[und man setze] näherungsweise [d. i. mit Vernachlässigung der 2. Potenzen der Excentricitäten:]
\[V=M-2e\sin M,\]
\[\sin V=\sin M-e\sin2M,\]
\[\cos V=\cos M+e-e\cos2M,\]
\[r=a(1+e\cos M),\]
\[r\sin V=a(\sin M-\tfrac12e\sin2M),\]
\[r\cos V=a(\cos M+\tfrac32e-\tfrac12e\cos2M),\]
\noindent so ist [das entsprechende \SourceLeaf{393}Glied von] \(rQ\sin V\)
\[
\begin{aligned}
={}&\tfrac12aA\{\sin(M+\psi)+\sin(M-\psi)\}\\
&-\tfrac14eaA\{\sin(2M+\psi)+\sin(2M-\psi)\}
\end{aligned}
\]
\noindent Glied von] \(rQ\cos V\)
\[
\begin{aligned}
={}&\tfrac12aA\{\cos(M+\psi)+\cos(M-\psi)\}+\tfrac32eaA\cos\psi\\
&-\tfrac14eaA\{\cos(2M+\psi)+\cos(2M-\psi)\}.
\end{aligned}
\]

Nach der Integration
\[
\begin{gathered}
{}[\text{Glied von }\cos V\int rQ\sin V\mathord{.}\,n\mathrm{d}t=]\\[1ex]
\left\{\begin{aligned}
&-\frac{\tfrac12aA\cos(M+\psi)}{1+k-k'\theta}-\frac{\tfrac12aA\cos(M-\psi)}{1-k+k'\theta}\\
&+\frac{\tfrac14eaA\cos(2M+\psi)}{2+k-k'\theta}+\frac{\tfrac14eaA\cos(2M-\psi)}{2-k+k'\theta}
\end{aligned}\right\}\\[1ex]
(\cos M+e-e\cos2M)
\end{gathered}
\]
\[
\begin{gathered}
{}[\text{Glied von }-\sin V\int rQ\cos V\mathord{.}\,n\mathrm{d}t=]\\[1ex]
\left\{\begin{aligned}
&-\frac{\tfrac12aA\sin(M+\psi)}{1+k-k'\theta}-\frac{\tfrac12aA\sin(M-\psi)}{1-k+k'\theta}\\
&-\frac{\tfrac32eaA\sin\psi}{k-k'\theta}\\
&+\frac{\tfrac14eaA\sin(2M+\psi)}{2+k-k'\theta}+\frac{\tfrac14eaA\sin(2M-\psi)}{2-k+k'\theta}
\end{aligned}\right\}\\[1ex]
(\sin M-e\sin2M).
\end{gathered}
\]

Hieraus folgt [nach 11] das zugehörige
\[
\begin{gathered}
{}[14]\quad\text{Glied von }\delta r=\\[1ex]
\frac{\mu aaA}{\BareRoot{(1-ee)}}\left\{\begin{aligned}
&-\frac{\cos\psi}{1-(k-k'\theta)^2}+\frac{\tfrac14e\cos(M+\psi)}{2+k-k'\theta}\\
&+\frac{(k-k'\theta)e\cos(M+\psi)}{1-(k-k'\theta)^2}+\frac{\tfrac34e\cos(M+\psi)}{k-k'\theta}\\
&+\frac{\tfrac14e\cos(M-\psi)}{2-k+k'\theta}-\frac{(k-k'\theta)e\cos(M-\psi)}{1-(k-k'\theta)^2}\\
&-\frac{\tfrac34e\cos(M-\psi)}{k-k'\theta}
\end{aligned}\right\}.
\end{gathered}
\]

[Diese Formel erleidet eine Ausnahme, wenn einer der Nenner verschwindet; und zwar erstens, wenn \(\psi=0\), also \(k=k'=0\) ist; dann ist dafür zu setzen
\[
-\frac{\mu aaA}{\BareRoot{(1-ee)}}(1-\tfrac14e\cos M+\tfrac32ent\sin M);
\]
\noindent und zweitens] für \(\psi=nt-\text{constans}\) [also \(k=1\), \(k'=0\)] wird [dieses Glied:]
\[
\begin{gathered}
=\frac{\mu aaA}{\BareRoot{(1-ee)}}\\[1ex]
\left\{\begin{aligned}
&-\tfrac14\cos\psi-\tfrac12nt\sin\psi\\
&\left[\begin{aligned}
&+\tfrac7{12}e\cos(M+\psi)+\tfrac12ent\sin(M+\psi)\\
&-\tfrac14e\cos(M-\psi)+\tfrac12ent\sin(M-\psi)
\end{aligned}\right]
\end{aligned}\right\}
\end{gathered}
\]
\noindent[wo übrigens \(M-\psi\) eine Constante ist.

Der Ausdruck 12 für \(\delta v\) lässt sich schreiben:]
\[
\begin{aligned}
{}[15]\quad\delta v=\frac1{\BareRoot{(1-ee)}}\Bigg\{&\frac{2\BareRoot{\frac ra}\,\mathrm{d}\left(\rho\BareRoot{\frac ra}\right)}{an\mathrm{d}t}\\
&+2\mu a\int Qn\mathrm{d}t-\mu a\iint\partial Rn\mathrm{d}t\Bigg\}
\end{aligned}
\]

[Zunächst ist das erste Glied in der Klammer zu berechnen:] es ist der aus [dem Theil von \(Q\), welcher gleich] \(A\cos\psi\), entsprungene Theil von \(\rho\) \SourceLeaf{394}[aus der Gleichung 14 zu entnehmen; er gibt, nach der Multiplication mit] \(\BareRoot{\frac ra}=1+\tfrac12e\cos M\), [den zugehörigen Theil von \(\frac\rho a\BareRoot{\frac ra}\)]=
\[
\begin{gathered}
\frac{\mu aA}{\BareRoot{(1-ee)}}\\[1ex]
\left\{\begin{aligned}
&-\frac{\cos\psi}{1-(k-k'\theta)^2}\\
&+\left(\frac{\tfrac14}{2+k-k'\theta}+\frac{k-k'\theta-\tfrac14}{1-(k-k'\theta)^2}+\frac{\tfrac34}{k-k'\theta}\right)e\cos(M+\psi)\\
&+\left(\frac{\tfrac14}{2-k+k'\theta}-\frac{k-k'\theta+\tfrac14}{1-(k-k'\theta)^2}-\frac{\tfrac34}{k-k'\theta}\right)e\cos(M-\psi)
\end{aligned}\right\},
\end{gathered}
\]
\noindent folglich [der zugehörige Theil von] \(2\frac{\mathrm{d}\left(\frac\rho a\BareRoot{\frac ra}\right)}{n\mathrm{d}t}=\)
\[
\begin{gathered}
\frac{\mu aA}{\BareRoot{(1-ee)}}\\[1ex]
\left\{\begin{aligned}
&\frac{2(k-k'\theta)}{1-(k-k'\theta)^2}\sin\psi\\
&-\left(\frac{\tfrac12(1+k-k'\theta)}{2+k-k'\theta}+\frac{2(k-k'\theta)-\tfrac12}{1-k+k'\theta}+\frac{\tfrac32(1+k-k'\theta)}{k-k'\theta}\right)\\
&\hfill e\sin(M+\psi)\\
&-\left(\frac{\tfrac12(1-k+k'\theta)}{2-k+k'\theta}-\frac{2(k-k'\theta)+\tfrac12}{1+k-k'\theta}-\frac{\tfrac32(1-k+k'\theta)}{k-k'\theta}\right)\\
&\hfill e\sin(M-\psi)
\end{aligned}\right\}.
\end{gathered}
\]

[Hieraus ergibt sich der entsprechende Theil von \(\frac{2\BareRoot{\frac ra}\,\mathrm{d}\left(\rho\BareRoot{\frac ra}\right)}{an\mathrm{d}t}\) gleich dem vorstehenden, dem] rechter Hand durch die Multiplication mit \(\BareRoot{\frac ra}\) hinzugefügt wird:
\[
\frac{\mu aA}{\BareRoot{(1-ee)}}\left\{\begin{aligned}
&\tfrac12\frac{k-k'\theta}{1-(k-k'\theta)^2}e\sin(M+\psi)\\
&-\tfrac12\frac{k-k'\theta}{1-(k-k'\theta)^2}e\sin(M-\psi)
\end{aligned}\right\}.
\]

[In den beiden letzten Ausdrücken findet wieder Ausnahme statt, erstens wenn \(\psi=\text{constans}\); dann wird das Glied in \(\frac{2\BareRoot{\frac ra}\,\mathrm{d}\left(\rho\BareRoot{\frac ra}\right)}{an\mathrm{d}t}\) gleich
\[
-\frac{\mu aA}{\BareRoot{(1-ee)}}\{\tfrac52e\sin M+3entM\}
\]
\noindent und zweitens] für \(\psi=nt-\text{constans}\) [ergibt die Rechnung dieses Glied in] \(\frac{2\BareRoot{\frac ra}\,\mathrm{d}\left(\rho\BareRoot{\frac ra}\right)}{an\mathrm{d}t}=\)
\[
\begin{gathered}
\frac{\mu aA}{\BareRoot{(1-ee)}}\\[1ex]
\left\{\begin{aligned}
&-\tfrac12\sin\psi-nt\cos\psi\\
&\left[\begin{aligned}
&-\tfrac{35}{24}e\sin(M+\psi)+\tfrac{11}8e\sin(M-\psi)\\
&+\tfrac54ent\cos(M+\psi)-\tfrac14ent\cos(M-\psi)
\end{aligned}\right]
\end{aligned}\right\}.
\end{gathered}
\]
\noindent[Der übrige Theil von \(\delta v\) ist leicht zu bilden.]
\par\medskip\centerline{\rule{.28\linewidth}{.35pt}}\par

\par\bigskip
\SourceLeaf{395}
\begin{center}\pdfbookmark[2]{6. Secularstörungen}{orig-ceres-006}[6.]\end{center}
\noindent\hspace*{\parindent}[Man kann nun alle Glieder bilden, aus denen sich \(\delta r\) und \(\delta v\) zusammensetzen, indem man in die Gleichung 14 die einzelnen Theile von \(Q\) nach 13 einsetzt.] So hat man die Theile von \(\delta r\) folgendermassen
\[
\begin{gathered}
1)\quad\text{aus }2g+\mathfrak A^{(0)}\quad .\, .\, .\, .\, .\, .\, .\, .\, .\, .\, .\, .\\[.5ex]
-aa(2g+\mathfrak A^{(0)})\{1-\tfrac14e\cos M+\underline{\tfrac32ent\sin M\}}
\end{gathered}
\]
\[
\begin{gathered}
2)\quad\text{aus }\mathfrak A^{(i)}\cos iD\quad .\, .\, .\, .\, .\, .\, .\, .\, .\, .\, .\, .\, .\, .\\[.5ex]
aa\mathfrak A^{(i)}\left\{\begin{aligned}
&\frac1{hh-1}\cos iD\\
&+\tfrac14e\left(\frac1{h+2}-\frac{4h}{hh-1}+\frac3h\right)\cos(iD+M)\\
&-\tfrac14e\left(\frac1{h-2}-\frac{4h}{hh-1}+\frac3h\right)\cos(iD-M)
\end{aligned}\right\}
\end{gathered}
\]
\[
\begin{gathered}
3)\quad\text{aus }e\mathfrak B^{(0)}\cos M\quad .\, .\, .\, .\, .\, .\, .\, .\, .\, .\, .\\[.5ex]
-eaa\mathfrak B^{(0)}\{\tfrac14\cos M+\underline{\tfrac12nt\sin M}\}
\end{gathered}
\]
\[
\begin{gathered}
4)\quad\text{aus }e'\mathfrak C^{(0)}\cos(D+M')\quad .\, .\, .\, .\, .\\[.5ex]
-e'aa\mathfrak C^{(0)}\{\tfrac14\cos(D+M')+\underline{\tfrac12nt\sin(D+M')}\}
\end{gathered}
\]
\[
\begin{gathered}
5)\quad\text{aus }e\mathfrak B^{(i)}\cos(iD+M)\quad .\, .\, .\, .\, .\, .\, .\\[.5ex]
eaa\mathfrak B^{(i)}\cdot\frac1{hh+2h}\cos(iD+M)
\end{gathered}
\]
\[
\begin{gathered}
6)\quad\text{aus }e'\mathfrak C^{(i)}\cos((i+1)D+M')\quad .\, .\\[.5ex]
e'aa\mathfrak C^{(i)}\cdot\frac1{hh+2h}\cos((i+1)D+M').
\end{gathered}
\]

[Die Summe aller dieser Theile, welche noch mit der störenden Masse \(\mu\) zu multipliciren sind, ist \(\delta r\), wobei in 2, 5, 6 \(i\) alle positiven und negativen ganzen Zahlen, Null ausgeschlossen, darstellt.

Hingegen [ergeben sich] die Theile von \(\delta v\) [welche aus dem ersten Gliede der Gleichung 15 stammen, folgendermassen:]
\[
\begin{gathered}
1)\quad\text{aus }2g+A^{(0)}\quad .\, .\, .\, .\, .\, .\, .\, .\, .\, .\, .\, .\\[.5ex]
-a(2g+\mathfrak A^{(0)})\{\tfrac52e\sin M+\underline{3ent\cos M\}}
\end{gathered}
\]
\[
\begin{gathered}
2)\quad\text{aus }\mathfrak A^{(i)}\cos iD\quad .\, .\, .\, .\, .\, .\, .\, .\, .\, .\, .\, .\\[.5ex]
-a\mathfrak A^{(i)}\left\{\begin{aligned}
&\frac{2h}{hh-1}\sin iD\\
&+\left(\frac{\tfrac12(h+1)}{h+2}-\frac{2hh+h-\tfrac12}{hh-1}+\frac{\tfrac32(h+1)}h\right)e\sin(iD+M)\\
&-\left(\frac{\tfrac12(h-1)}{h-2}-\frac{2hh-h-\tfrac12}{hh-1}+\frac{\tfrac32(h-1)}h\right)e\sin(iD-M)
\end{aligned}\right\}
\end{gathered}
\]
\[
\begin{gathered}
3)\quad\text{aus }e\mathfrak B^{(0)}\cos M\quad .\, .\, .\, .\, .\, .\, .\, .\, .\, .\, .\\[.5ex]
-\tfrac12ea\mathfrak B^{(0)}\{\sin M+\underline{2nt\cos M}\}
\end{gathered}
\]
\[
\begin{gathered}
4)\quad\text{aus }e'\mathfrak C^{(0)}\cos(D+M')\quad .\, .\, .\, .\, .\\[.5ex]
-\tfrac12ea\mathfrak C^{(0)}\{\sin(D+M')+\underline{2nt\cos(D+M')}\}
\end{gathered}
\]
\[
\begin{gathered}
5)\quad\text{aus }e\mathfrak B^{(i)}\cos(iD+M)\quad .\, .\, .\, .\, .\\[.5ex]
-2ea\mathfrak B^{(i)}\frac{h+1}{hh+2h}\sin(iD+M)
\end{gathered}
\]
\[
\begin{gathered}
6)\quad\text{aus }e'\mathfrak C^{(i)}\cos((i+1)D+M')\quad .\, .\\[.5ex]
-2e'a\mathfrak C^{(i)}\frac{h+1}{hh+2h}\sin((i+1)D+M').
\end{gathered}
\]

[Die aus den beiden letzten Gliedern von 15] noch hinzuzusetzenden Theile sind:
\SourceLeaf{396}
\[
\begin{aligned}
&a(3g+2\mathfrak A^{(0)})nt+\Sigma\frac{a(2\mathfrak A^{(i)}-\tfrac12\alpha^{(i)})}h\sin iD\\
&+(2\mathfrak B^{(0)}-\tfrac12\beta^{(0)})ea\sin M+\Sigma\frac{2\mathfrak B^{(i)}-\tfrac12\beta^{(i)}}{h+1}ea\sin(iD+M)\\
&+(2\mathfrak C^{(0)}-\tfrac12\gamma^{(0)})e'a\sin(D+M')\\
&\qquad+\Sigma\frac{2\mathfrak C^{(i)}-\tfrac12\gamma^{(i)}}{h+1}e'a\sin((i+1)D+M'),
\end{aligned}
\]
\noindent[wo der Coefficient \(\alpha^{(0)}\) bei Seite gelassen ist, weil für den constanten Theil von \(\int\partial R\) die Bezeichnung \(g\) eingeführt ist. Auch hier sind alle Glieder noch mit \(\mu\) zu multipliciren.]

[Es sollen nun noch einige passende Transformationen vorgenommen werden:

In \(\delta v\) ist das Glied \(a(3g+2\mathfrak A^{(0)})nt\) gefunden worden, das durch passende Wahl von \(g\) zum Verschwinden gebracht werden kann, so dass \(n\) in der That die Bedeutung der mittlern Bewegung erlangt;] hieraus folgt
\[g=-\tfrac13a\left(\frac{\mathrm{d}A^{(0)}}{\mathrm{d}a}\right)\mathpunct{\cdot}\]

[Weiter sollen die secularen Glieder in \(\delta r\) und \(\delta v\) in Secularstörungen der Excentricität und der Sonnenferne verwandelt werden; es ist nach den obigen Formeln
\[
\begin{gathered}
\text{der seculare Theil von }\delta r\text{ gleich}\\[.5ex]
\tfrac14aa(B^{(0)}-2\mathfrak B^{(0)})ent\sin M-\tfrac12aa\mathfrak C^{(0)}e'nt\sin(D+M')\\[1ex]
\text{»}\qquad\text{»}\qquad\text{»}\qquad\text{»}\quad\delta v\quad\text{»}\\[.5ex]
\tfrac12a(\mathfrak B^{(0)}-2\mathfrak B^{(0)})ent\cos M-a\mathfrak C^{(0)}e'nt\cos(D+M')
\end{gathered}
\]
\noindent und, da \(D=M-M'+\tilde\omega-\tilde\omega'\), so wird
\[
\begin{gathered}
\text{der erstere gleich}\\[.5ex]
\begin{aligned}
&\tfrac14aa\left(B^{(0)}-2\mathfrak B^{(0)}-2\frac{e'}e\mathfrak C^{(0)}\cos(\tilde\omega-\tilde\omega')\right)ent\sin M\\
&\hfill-\tfrac12aa\mathfrak C^{(0)}\sin(\tilde\omega-\tilde\omega')e'nt\cos M
\end{aligned}
\end{gathered}
\]
\[
\begin{gathered}
\text{der letztere gleich}\\[.5ex]
\begin{aligned}
&\tfrac12a\left(B^{(0)}-2\mathfrak B^{(0)}-2\frac{e'}e\mathfrak C^{(0)}\cos(\tilde\omega-\tilde\omega')\right)ent\cos M\\
&\hfill+a\mathfrak C^{(0)}\sin(\tilde\omega-\tilde\omega')e'nt\sin M.
\end{aligned}
\end{gathered}
\]

Aus den Relationen
\[r=a(1+e\cos M)\qquad v=nt+\varepsilon-2e\sin M\]
\noindent erhält man aber
\[
\begin{aligned}
\delta r&=a\cos M\mathord{.}\,\delta e+ae\sin M\mathord{.}\,\delta\tilde\omega\\
\delta v&=-2\sin M\mathord{.}\,\delta e+2e\cos M\mathord{.}\,\delta\tilde\omega;
\end{aligned}
\]
\noindent\SourceLeaf{397}also wird
\[
\begin{aligned}
\delta e&=\tfrac12e'a\mathfrak C^{(0)}nt\sin(\tilde\omega'-\tilde\omega)\\
\delta\tilde\omega&=\tfrac14a\left(B^{(0)}-2\mathfrak B^{(0)}-2\frac{e'}e\mathfrak C^{(0)}\cos(\tilde\omega'-\tilde\omega)\right)nt.]
\end{aligned}
\]
\par\medskip\centerline{\rule{.28\linewidth}{.35pt}}\par

\par\bigskip
\begin{center}\pdfbookmark[2]{7. Seculare und periodische Störungen}{orig-ceres-007}[7.]\end{center}
\noindent\hspace*{\parindent}Aus obigen Formeln folgt nunmehr

I) Secularer Zuwachs der Excentricität \(=\tfrac12e'a\mathfrak C^{(0)}nt\sin(\tilde\omega'-\tilde\omega)\); [nun ist] \(\mathfrak C^{(0)}=\tfrac12Q''\), also der Zuwachs \(=\tfrac14e'aQ''nt\sin(\tilde\omega'-\tilde\omega)\)
\[
\begin{array}{cc}
\text{Für Ceres ist:}&\text{[Für Jupiter:]}\\[.5ex]
\tilde\omega=352^{0}\,58'\,0''&\tilde\omega'=191^{0}\,10'\,20''\\[.5ex]
\log n\ \text{[täglich]}=2{,}886\,2959&\log e'=8{,}681\,3317\,[-10]
\end{array}
\]
[und hieraus findet man
\[
\text{jährliche Abnahme der Excentricität]}\quad0{,}00000\,59089.
\]

II) Secularzunahme der Länge der Sonnenferne:
\[
=\frac a4\left(B^{(0)}-2\mathfrak B^{(0)}-2\frac{e'}e\mathfrak C^{(0)}\cos(\tilde\omega'-\tilde\omega)\right)nt.
\]
Nun ist
\[
B^{(0)}-2\mathfrak B^{(0)}=Q',
\]
also jene Zunahme
\[
=\frac a4\left(Q'-\frac{e'}eQ''\cos(\tilde\omega'-\tilde\omega)\right)nt.
\]

Für Ceres, Motus Annuus Apsidum \(=+70''{,}1503.\)

Nach diesen Secularänderungen der Excentricität und Sonnenferne fallen die oben roth\refstepcounter{footnote}\hyperlink{orig-ceres7-note}{[*)]}\begingroup
\makeatletter
\long\def\@makefntext#1{\noindent[*) #1}
\makeatother
\footnotetext{\hypertarget{orig-ceres7-note}{}Seite 389, wo sie im Abdruck ebenfalls unterstrichen worden sind.]}
\endgroup{} unterstrichenen Gleichungen ganz weg.

III) Der beständige Theil von \(\delta r\) ist \(=[-aa(2g+\mathfrak A^{(0)})=]+\tfrac16aaB^{(0)}\)
\[
\text{[also]}\quad=-0{,}000\,9475.
\]

IV) Der Coefficient von \(\cos iD\) [in \(\delta r\)] wird (weil \(i\) \textls[180]{oben} sowohl die positiven als die negativen Zahlen bedeutete und nun auf die positiven eingeschränkt wird)
\[
\left[\frac{2aa\mathfrak A^{(i)}}{hh-1}=\right]\frac{2aa}{hh-1}\left(\frac ihA^{(i)}+\tfrac12B^{(i)}\right).
\]

\SourceLeaf{398}[In unserm Falle, \(\log n'=2{,}475\,8562\)] wird \(\log\theta=9{,}589\,5603\) [und hiemit der Theil von \(\delta r\):]
\[
\begin{aligned}
&+0{,}001\,0304\cos D&&-0{,}000\,0350\cos5D\\
&-0{,}003\,8023\cos2D&&-0{,}000\,0128\cos6D\\
&-0{,}000\,4206\cos3D&&-0{,}000\,0050\cos7D.\\
&-0{,}000\,1077\cos4D
\end{aligned}
\]

V) In \(\delta v\) wird der Coefficient von \(\sin iD\)
\[
\begin{aligned}
&-\frac{4ai(1-\theta)}{ii(1-\theta)^2-1}\left(\frac1{1-\theta}A^{(i)}+\tfrac12B^{(i)}\right)\\
&+\frac a{i(1-\theta)}\left(\frac{3A^{(i)}}{1-\theta}+2B^{(i)}\right)
\end{aligned}
\]
[also in unserm Falle die entsprechenden Glieder:]
\[
\begin{aligned}
&-231''{,}94\sin D&&+3''{,}05\sin5D\\
&+496{,}68\sin2D&&+1{,}07\sin6D\\
&+44{,}15\sin3D&&+0{,}41\sin7D.\\
&+10{,}07\sin4D
\end{aligned}
\]

VI) Zum Behuf der von \(M\) und \(M'+D\) [abhängigen Glieder] dient folgende Untersuchung. [Bisher sind in \(\delta v\) die Integrationsconstanten, welche die Gleichung 11 enthält, unberücksichtigt geblieben; sie können beliebig gewählt werden, da sie sich mit den elliptischen Elementen \(e\) und \(\tilde\omega\) vereinigen, und sollen so bestimmt werden, dass die von \(M\) und \(D+M'=M+\tilde\omega-\tilde\omega'\) abhängigen Glieder in \(\delta v\) verschwinden. Wenn die Integrationsconstanten \(f_1\) und \(f_1'\) so eingeführt werden, dass die Constante von \(\int rQ\sin V\mathord{.}\,n\,\mathrm{d}t\) gleich \(aaef_1+aae'f_1'\cos(\tilde\omega-\tilde\omega')\) und die aus \(\int rQ\cos V\mathord{.}\,n\,\mathrm{d}t\) entspringende gleich \(aae'f_1'\sin(\tilde\omega-\tilde\omega')\) wird, so ist der entsprechende Theil von \(\delta r\) mit Vernachlässigung der zweiten Potenzen der Excentricitäten
\[
\alpha)\qquad aaef_1\cos M+aae'f_1'\cos(M+\tilde\omega-\tilde\omega')
\]
und hiedurch entsteht in \(\delta v\) der Theil
\[
\beta)\qquad-2aef_1\sin M-2ae'f_1'\sin(M+\tilde\omega-\tilde\omega').]
\]

Die [gesamten von \(M\) und \(D+M'\) abhängigen] Glieder mit Inbegriff derer [\(\alpha\)], die aus den Constanten entspringen, seien
\SourceLeaf{399}
\[
\text{in }\delta r\ .\, .\, .\, .\quad aaef\cos M+aae'f'\cos(M+\tilde\omega-\tilde\omega')
\]
[so dass also
\[
\begin{aligned}
f&=f_1-\tfrac1{24}B^{(0)}-\tfrac14\mathfrak B^{(0)}\\
f'&=f_1'-\tfrac14\mathfrak C^{(0)}.
\end{aligned}
\]

Hiemit wird der gesamte von den beiden Argumenten abhängige Theil
\[
\begin{aligned}
\text{in }\delta v\ .\, .\, .\, .\quad&-2a\{f-\tfrac16B^{(0)}-\tfrac12\mathfrak B^{(0)}+\tfrac14\beta^{(0)}\}e\sin M\\
&-2a\{f'-\tfrac12\mathfrak C^{(0)}+\tfrac14\gamma^{(0)}\}e'\sin(M+\tilde\omega-\tilde\omega').]
\end{aligned}
\]
Man bestimmt \(f,f'\) so, dass der Inbegriff dieser Grössen in \(\delta v\) verschwindet. So bleibt
\[
\begin{aligned}
\text{in }\delta r\ .\, .\, .\, .\quad&aae(\tfrac12\mathfrak B^{(0)}-\tfrac14\beta^{(0)}+\tfrac16B^{(0)})\cos M\\
&+aae'(\tfrac12\mathfrak C^{(0)}-\tfrac14\gamma^{(0)})\cos(M+\tilde\omega-\tilde\omega')
\end{aligned}
\]
oder
\[
\begin{aligned}
&aae(\tfrac5{12}B^{(0)}+\tfrac14C^{(0)})\cos M\\
&+aae'(\tfrac14A'-\tfrac14C')\cos(M+\tilde\omega-\tilde\omega')
\end{aligned}
\]
[und numerisch]
\[
-0{,}000\,0526\cos M\qquad+0{,}000\,0141\cos(M+\tilde\omega-\tilde\omega').
\]

[Diese beiden Glieder lassen sich in eines vereinigen; bezeichnet man sie vorübergehend mit
\[
b_1\cos M+b_2\cos(M+\tilde\omega-\tilde\omega')
\]
und bestimmt man die Constanten \(c\) und \(C\) aus den Gleichungen
\[
\begin{aligned}
c\cos C&=b_1+b_2\cos(\tilde\omega-\tilde\omega')\\
c\sin C&=b_2\sin(\tilde\omega-\tilde\omega'),
\end{aligned}
\]
so erhalten sie die Form
\[
c\cos(M+C),
\]
numerisch] \(-0{,}000\,0633\cos(M+25^{0}\,56'\,46'').\)

VII) In \(\delta r\) wird der Coefficient von \(\cos(iD+M)\), [der mit] \(aaeE^{(i)}\) [bezeichnet werden mag]
\[
\begin{aligned}
aaeE^{(i)}&=aae\left\{\frac{\mathfrak B^{(i)}}{hh+2h}+\tfrac12\mathfrak A^{(i)}\left(\frac1{h+2}-\frac{4h}{hh-1}+\frac3h\right)\right\}\\
&=\frac{aae}{h(h+2)}\left\{\begin{aligned}
&\tfrac12C^{(i)}-\tfrac12B^{(i)}-\frac{3A^{(i)}}{1-\theta}\\
&-2\mathfrak A^{(i)}\left(\frac{3+ih(h-1)}{hh-1}\right)
\end{aligned}\right\}\mathpunct{\cdot}
\end{aligned}
\]

VIII) In \(\delta r\) wird der Coefficient von \(\cos((i+1)D+M')\), [der mit] \(aae'D^{(i)}\) \SourceLeaf{400}[bezeichnet werden mag]
\[
\begin{aligned}
aae'D^{(i)}&=\frac{aae'\mathfrak C^{(i)}}{hh+2h}\\
&=\frac{aae'}{hh+2h}\left\{\begin{aligned}
&\frac{i+1}{h+1}\bigl((2i+1)A^{(i+1)}-B^{(i+1)}\bigr)\\
&+(i+\tfrac12)B^{(i+1)}-\tfrac12C^{(i+1)}
\end{aligned}\right\}.
\end{aligned}
\]

[Auch hier unterscheiden sich die Argumente \(iD+M\) und \((i+1)D+M'\) nur um constante Grössen; sie lassen sich auch in ein Glied vereinigen. Setzt man ähnlich, wie unter VI]
\[
\alpha\genfrac{}{}{0pt}{1}{\sin}{\cos}(x-A)+\beta\genfrac{}{}{0pt}{1}{\sin}{\cos}(x-B)
=f\genfrac{}{}{0pt}{1}{\sin}{\cos}(x-A+z),
\]
[so bestimmen sich \(f\) und \(z\) aus
\[
\begin{aligned}
\beta\sin(A-B)&=f\sin z\\
\alpha+\beta\cos(A-B)&=f\cos z.]
\end{aligned}
\]

IX) In \(\delta v\) wird der Coefficient von \(\sin(iD+M)\)
\[
\begin{aligned}
&=ae\left\{\begin{aligned}
&-2(h+1)E^{(i)}+\frac{2\mathfrak B^{(i)}-\tfrac12\beta^{(i)}}{h+1}\\
&-(2h+1)\frac{\mathfrak A^{(i)}}{hh-1}
\end{aligned}\right\}\\
&=\frac{ae}{h+1}\left\{\begin{aligned}
&-2E^{(i)}-2\mathfrak A^{(i)}\frac{\tfrac12i(h-1)-3}{hh-1}\\
&+\frac{(i+1)A^{(i)}}{1-\theta}
\end{aligned}\right\}\mathpunct{\cdot}
\end{aligned}
\]

X) In \(\delta v\) wird der Coefficient von \(\sin((i+1)D+M')\)
\[
\begin{aligned}
&=ae'\left\{-2(h+1)D^{(i)}+\frac{2\mathfrak C^{(i)}-\tfrac12\gamma^{(i)}}{h+1}\right\}\\
&=\frac{ae'}{h+1}\left\{\begin{aligned}
&-2D^{(i)}\\
&-\tfrac12\frac{i+1}{h+1}\bigl((2i+1)A^{(i+1)}-B^{(i+1)}\bigr)
\end{aligned}\right\}\mathpunct{\cdot}
\end{aligned}
\]
\par\medskip\centerline{\rule{.23\textwidth}{.35pt}}\medskip

\par\bigskip
\begin{center}\pdfbookmark[2]{8. Breitenstörungen}{orig-ceres-008}[8.]\end{center}
\noindent\hspace*{\parindent}[Die Formeln für die Breitenstörungen wurden in ähnlicher Weise abgeleitet, wobei aber nicht, wie in Notiz 2, die ungestörte Bahnebene, sondern die Ekliptik als feste Fundamentalebene angenommen wurde. Es seien] \(I,I'\) die Tangenten der Neigungen; \(N,N'\) die aufst[eigenden] \(\AscendingNode\), [und] man mache
\[
\begin{gathered}
I\sin(v'-N)-I'\sin(v'-N')=\mathfrak I\sin(v'-\mathfrak N)\\[.7ex]
[I\cos(v'-N)-I'\cos(v'-N')=\mathfrak I\cos(v'-\mathfrak N)]
\end{gathered}
\]
so ist:

\SourceLeaf{401}XI) Secularbewegung des Knoten
\[
=-\tfrac14antQ'\frac{\mathfrak I}{I}\cos(N-\mathfrak N).
\]

XII) Secularzunahme der Neigung
\[
=-\tfrac14antQ'\mathfrak I\sin(N-\mathfrak N).
\]

XIII) Periodische Gleichungen der Breite
\[
\begin{aligned}
&=\frac{a\mathfrak I}{1-\theta\theta}\left(\frac a{a'a'}-\tfrac12Q^{(0)}\right)\sin(v'-\mathfrak N)\\[.7ex]
&\quad+\frac{a\mathfrak I}{2(1-\theta)}\left\{\begin{aligned}
&\sum_{2}^{\infty}\frac{Q^{(i)}}{i+1-(i-1)\theta}\frac{\sin(iD+v'-\mathfrak N)}{i-1}\\[.7ex]
&-\sum_{1}^{\infty}\frac{Q^{(i)}}{i-1-(i+1)\theta}\frac{\sin(iD-v'+\mathfrak N)}{i+1}
\end{aligned}\right\}\mathpunct{\cdot}
\end{aligned}
\]

[Die vollständigen numerischen Resultate der vorstehenden Entwickelungen sind veröffentlicht in \textsc{Zachs} Monatlicher Correspondenz, Band VI, S. 492—498.\refstepcounter{footnote}\hyperlink{orig-ceres8-note}{\textsuperscript{*)}}]\begingroup
\makeatletter
\long\def\@makefntext#1{\noindent[*) #1}
\makeatother
\footnotetext{\hypertarget{orig-ceres8-note}{}Band VI, S. 227—230.]}
\endgroup{}
\par\medskip\centerline{\rule{.24\linewidth}{.4pt}}\medskip

\clearpage
\SourceLeaf{402}\pdfbookmark[1]{II. Tafeln für die Störungen der Ceres}{orig-ceres-tables-letters}
\begin{center}
{\large BRIEFWECHSEL.\par}
\bigskip
[II. TAFELN FÜR DIE STÖRUNGEN DER CERES.]\par
\bigskip
\textsc{Gauss} an \textsc{Olbers}, Braunschweig, 3. December 1802.
\end{center}
\noindent\hspace*{\parindent}.\quad.\quad.\quad.\quad.\quad Ich berechne mir jetzt eine Tafel für die im \rlap{\kern.02em\raisebox{1.02em}{\rule{.2em}{.25pt}}}Nov. der M. C. a\rlap{\kern.35em\raisebox{1.02em}{\rule{.2em}{.25pt}}}ngezeigten Störungen der {\GaussGlyph{26B3}{GaussCeres.pdf}}, wobei ich zum Theil eine Einrichtung mache, die von der sonst üblichen verschieden ist. Die Tafeln für die bloss von \(\text{\GaussGlyph{26B3}{GaussCeres.pdf}}-\text{\GaussWasy{88}}\) abhängenden Störungen der Länge und des Radius vector und für die Breite sind schon fertig. Ich schreibe Ihnen darüber nächstens ausführlicher.\quad.\quad.\quad.\quad.\quad.

\begin{center}
\textsc{Gauss} an \textsc{Olbers}, Braunschweig, 21. December 1802.
\end{center}
\noindent\hspace*{\parindent}.\quad.\quad.\quad.\quad.\quad Meine, jetzt vollendeten, Tafeln\refstepcounter{footnote}\hyperlink{orig-ceresII-note}{[*)]}\begingroup
\makeatletter\long\def\@makefntext#1{\noindent[*) #1}\makeatother
\footnotetext{\hypertarget{orig-ceresII-note}{}Band VI, Seite 235—243.]}
\endgroup{} der Störungen der {\GaussGlyph{26B3}{GaussCeres.pdf}} vom {\GaussWasy{88}} werde ich noch in dieser Woche an \textsc{Zach} schicken; sind sie für die M. C. noch zu weitläufig, so werde ich Ihnen eine Abschrift davon besorgen. Ihnen kann ich die Einrichtung mit ein paar Worten beschreiben. Bei der Länge machen erstlich alle Gleichungen, deren Argument ein Vielfaches von \(\text{\GaussGlyph{26B3}{GaussCeres.pdf}}-\text{\GaussWasy{88}}\) ist, Eine Tafel; die Summe aller übrigen, von der einfachen Excentricität abhängigen, lässt sich durch \(A\sin(B-\text{\GaussGlyph{26B3}{GaussCeres.pdf}})\) ausdrücken, so dass \(A\) und \(B\) bloss von \(\text{\GaussGlyph{26B3}{GaussCeres.pdf}}-\text{\GaussWasy{88}}\) Functionen sind; diese Grössen \(A\) und \(B\) gibt, für alle Werthe von \(\text{\GaussGlyph{26B3}{GaussCeres.pdf}}-\text{\GaussWasy{88}}\) von Grad zu Grad, eine zweite Tafel. Eben so kommen 2 Tafeln für den Radius vector und Eine für die Breite, zusammen 5 Tafeln, da man sonst für alle die von mir gebrauchten Gleichungen 40 Tafeln oder doch an 30 brauchen \SourceLeaf{403}würde, wenn man die wegliesse, die nicht auf \(2''\) gehen. Mir wenigstens ist es \textls[180]{weit} leichter, diese leichten trigonometrischen Rechnungen zu machen, als so viele Argumente zu bilden, in so viele Tafeln einzugehen, so viele Additionen zu machen. Man könnte auch leicht den Gebrauch meiner Tafel noch mehr erleichtern, wenn man z. B. statt \(A\) gleich \(\log A\) aufnähme; oder auch, wenn man nach Gefallen eine beständige Grösse \(=2M\) annähme, die nicht kleiner, als irgend ein Werth von \(A\) wäre, \(\frac{A}{M}=\cos C\) machte: hiedurch würde die Summe der von der Excentricität abhängigen Gleichungen
\[
=M\sin(B-C-\text{\GaussGlyph{26B3}{GaussCeres.pdf}})+M\sin(B+C-\text{\GaussGlyph{26B3}{GaussCeres.pdf}}).
\]
Man nähme dann in die Tafel, für jeden Werth von \(\text{\GaussGlyph{26B3}{GaussCeres.pdf}}-\text{\GaussWasy{88}}\) die Werthe von \(B-C\) und von \(B+C\) auf und fügte noch eine Tafel hinzu, die \(M\sin\varphi\) für alle Werthe von \(\varphi\) enthielte. — In meiner Tafel habe ich übrigens nicht die Winkel \(B\), sondern für:
\[
\begin{array}{@{}l@{\quad}l@{}}
\text{die Länge}\quad\text{.\ .\ .\ .}&B-2(\text{\GaussGlyph{26B3}{GaussCeres.pdf}}-\text{\GaussWasy{88}})\\[3pt]
\left.\begin{array}{@{}l@{}}\text{den R. V.}\\\text{Breite}\end{array}\right\}\ \text{.\ .\ .}&B-3(\text{\GaussGlyph{26B3}{GaussCeres.pdf}}-\text{\GaussWasy{88}})
\end{array}
\]
angesetzt oder der Summe der Gleichungen die Form
\[
\begin{array}{@{}l@{\quad}l@{}}
\text{für die Länge}\ \text{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}&A\sin(B'+\text{\GaussGlyph{26B3}{GaussCeres.pdf}}-2\text{\GaussWasy{88}})\\[4pt]
\text{für den R. V. und die Br.}\ \text{.\ .\ .\ .}&A\sin(B'+2\text{\GaussGlyph{26B3}{GaussCeres.pdf}}-3\text{\GaussWasy{88}})
\end{array}
\]
gegeben.

Dieses \(B'\) bleibt so immer zwischen bestimmten Grenzen, wenn \(\text{\GaussGlyph{26B3}{GaussCeres.pdf}}-\text{\GaussWasy{88}}\) alle Werthe durchläuft, da hingegen \(B\) einen oder zwei Umläufe machen würde während einer Periode von \(\text{\GaussGlyph{26B3}{GaussCeres.pdf}}-\text{\GaussWasy{88}}\).\quad.\quad.\quad.\quad.\quad.

\begin{center}
\textsc{Gauss} an \textsc{Olbers}, Braunschweig, 4. Januar 1803.
\end{center}
\noindent\hspace*{\parindent}.\quad.\quad.\quad.\quad.\quad Nach meinen vorläufigen Tafeln der {\GaussGlyph{26B3}{GaussCeres.pdf}}-Störungen .\quad.\quad.\quad.\quad habe ich schon häufige Rechnungen gemacht, und ihre vorzügliche \textls[180]{Bequemlichkeit} bewährt gefunden. Aber mit den VIII. im Nov. der M. C. abgedruckten Elementen bin ich noch nicht recht zufrieden. Ich hatte dazu lediglich Meridianbeobachtungen gebraucht, die dadurch sehr gut, und viel besser als durch die\,\raisebox{.65ex}{.} VII. dargestellt wurden. Aber jetzt, nachdem die ohne Tafeln so \SourceLeaf{404}sehr beschwerlichen Berechnungen der Störungen kein Hinderniss mehr in den Weg legten, habe ich auch die letzten \textsc{Oriani}schen Beobachtungen damit verglichen, und zu meiner Verwunderung den Fehler merklich grösser gefunden, als nach den VII. Elementen. Die Ascensionen stimmen alle ziemlich gut, aber die Declinationen sind mit vieler Harmonie etwa \(40''\) zu klein, so dass ich den Längenfehler für den 5. Aug. \(+18''\), den Breitenfehler \(-37''\) im Mittel ansetze; der Fehler der VII. Elemente ist nur etwa halb so gross. Mich dünkt, dies bestätigt eine schon ehemals von mir geäusserte Meinung, dass die Unsicherheit, die eine Folge der noch zu kurzen Dauer der Beobachtungen ist, bis jetzt auf die Voraussagung des künftigen Laufs nachtheiliger wirken kann, als die Vernachlässigung der Störungen. Ich will deswegen erst noch eine Politur vornehmen und die Elemente allen vorhandenen Beobachtungen möglichst genau anpassen. Fast alle Rechnungen, die ich dazu machen muss, müsste ich ohnehin in diesem Jahre 1803 zur Benutzung der künftigen Beobachtungen doch auch machen; die Arbeit ist also nicht verloren, ob sie gleich zur Wiederauffindung am östlichen Himmel eben nicht nöthig ist; dazu werden, denke ich, die von \textsc{Triesnecker} und \textsc{Bode} berechneten Ephemeriden hinreichend genau sein. — Was übrigens die Erreichung einer grossen Präcision in den Elementen noch hindert, ist hauptsächlich die kurze Dauer der \textsc{Piazzi}schen Beobachtungen von 1801. Zu einer genauen Bestimmung, wenn so wie hier die mittlere Bewegung nicht aus sehr entfernten Beobachtungen abgeleitet werden kann, ist es \textls[180]{wesentlich}, dass man 4 Beobachtungen \(A,B,C,D\) habe, die alle weit genug von einander liegen, auch wo möglich das Intervall \(B,C\) viel grösser sei, als \(A,B\) und\,\raisebox{.8ex}{.} \(C,D\). Dazu kann man nicht umhin, dass man für \(A\) und \(B\) die ersten und letzten \textsc{Piazzi}schen Beobachtungen nehme, die nur 41 Tage von einander abstehen. Man kann sich daher einen viel grössern Grad von Genauigkeit versprechen, wenn man von \textsc{Piazzi}s Beobachtungen nur noch Eine für \(A\) nöthig hat (die man natürlich durch Vergleichung mit den benachbarten genauer macht, als Eine einzelne ist), also 1803
\[\textstyle
\text{wo man }\left\{\begin{array}{c}A\\B\\C\\D\end{array}\right\}
\text{ aus }\left\{\begin{array}{ll}
1801&\\
1802&\text{(oder \textsc{Zach}s Beob. vom 7. Decbr. 1801)}\\
1802&\\
1803&
\end{array}\right.
\]
\SourceLeaf{405}nehmen kann. Aber eine recht grosse Genauigkeit darf man erst nach der {\GaussWasy{87}} von 1804 hoffen, wenn man \(A,B,C,D\) aus so viel verschiedenen Jahren nehmen kann, und 1806, wenn man 4 Oppositionen benutzen kann, wird man hoffentlich die Bahn der {\GaussGlyph{26B3}{GaussCeres.pdf}}, etwa die mittlere Bewegung ausgenommen, fast eben so genau kennen, als die der übrigen Planeten. Mit der {\GaussGlyph{26B4}{GaussPallas.pdf}} wird alles Ein Jahr länger dauern. — Finden wir aber, woran wir noch nicht verzweifeln wollen, einen von beiden in einer ältern Beobachtung wieder, so wird freilich alles viel geschwinder gehen.\quad.\quad.\quad.\quad.\quad.

\begin{center}
\textsc{Gauss} an \textsc{Olbers}, Braunschweig, 1. März 1803.
\end{center}
\noindent\hspace*{\parindent}.\quad.\quad.\quad.\quad.\quad Meine Tafeln für die Störungen der {\GaussGlyph{26B3}{GaussCeres.pdf}} hätte ich Ihnen längst geschickt, wenn nicht von \textsc{Zach} mir geschrieben hätte, dass alles im Februarhefte der M. C. erscheinen würde. Da in diesem der Platz nicht zugereicht haben wird, so erhalten Sie dieselben in meinem nächsten Briefe. Ich habe mir auch die übrigen für die Bewegung der {\GaussGlyph{26B3}{GaussCeres.pdf}} nöthigen Tafeln leni calamo nur auf Minuten berechnet, eigentlich nur zu meinem Gebrauch, um die ganz neuerlich erhaltene Histoire Céleste durchzumustern; ich habe sie bereits durchblättert und einige flüchtige Versuche angestellt; ich verzweifle aber fast, die {\GaussGlyph{26B3}{GaussCeres.pdf}} darin zu finden, ob ich gleich mehrere Tage angetroffen habe, wo der Unterschied der Declination nur einige Grade betrug. Auch diese Tafel schicke ich Ihnen nächstens. Beide Tafeln sind indess nur provisorisch; nach dem Schluss der diesjährigen Beobachtungen werden wir weit genauere Elemente haben, und dann wird es schon die Mühe belohnen, die Störungen genauer und vollständiger zu berechnen und aufzunehmen.\quad.\quad.\quad.\quad.\quad.

\begin{center}
\textsc{Gauss} an \textsc{Olbers}, Braunschweig, 8. April 1803.
\end{center}
\noindent\hspace*{\parindent}.\quad.\quad.\quad.\quad.\quad Hiebei schicke ich Ihnen die so lange versprochenen kleinen {\GaussGlyph{26B3}{GaussCeres.pdf}}- und {\GaussGlyph{26B4}{GaussPallas.pdf}}-Tafeln; die eine noch rückständige für die {\GaussGlyph{26B4}{GaussPallas.pdf}} erhalten Sie nächstens nach.\quad.\quad.\quad.\quad.\quad.

Erst in gegenwärtigem Jahre werde ich zur fernern Verbesserung der {\GaussGlyph{26B3}{GaussCeres.pdf}}-Elemente diejenige Methode anwenden können, die dann immerfort zur weitern Ausfeilung brauchbar sein wird; bisher war es dazu zu früh. Da diese \SourceLeaf{406}Methode meiner Meinung nach kein unwichtiger Theil des Ganzen ist, denke ich an die Bearbeitung des Ganzen dann zu gehen, wenn ich diesen Theil erst \textls[180]{praktisch} geprüft und, wie das zu gehen pflegt, ihn praktisch vervollkommnet habe.\quad.\quad.\quad.\quad.\quad.

\begin{center}
\textsc{Gauss} an \textsc{Olbers}, Braunschweig, 25. Januar 1805.
\end{center}
\noindent\hspace*{\parindent}.\quad.\quad.\quad.\quad.\quad Meine neuen Elemente der Ceres .\quad.\quad.\quad.\quad.\quad sind folgende:
\begin{center}
\begingroup\small\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.25}
\begin{tabular}{r r r r}
 & Epoche & Aphelium & Excentricität\\
1801 & \(77^0\ 17'\ \ 0''{,}1\) & \(326^0\ 19'\ 59''\) & \(0{,}078\ 4929\)\\
1802 & \(155\ \ 27\ \ 34{,}2\) & \(22\ \ \ 0\) & \(4871\)\\
1803 & \(233\ \ 38\ \ \ 8{,}3\) & \(24\ \ \ 2\) & \(4814\)\\
1804 & \(312\ \ \ 1\ \ 33{,}5\) & \(26\ \ \ 3\) & \(4757\)\\
1805 & \(30\ \ 12\ \ \ 7{,}7\) & \(28\ \ \ 4\) & \(4700\)
\end{tabular}\endgroup
\end{center}
\begin{center}
\begingroup\footnotesize\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.25}
\begin{tabular}{l@{\quad}r}
Logarithm der halben grossen Axe .\ .\ .\ .\ . & \(0{,}442\ 0004\)\\
Tägliche tropische Bewegung .\ .\ .\ .\ .\ .\ .\ .\ .\ . & \(771''{,}0524\)\\
\(\AscendingNode\) 1801 .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ . & \(80^0\ 54'\ 46''\)\\
Neigung 1801 .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ . & \(10^0\ 38'\ 13''\).
\end{tabular}\endgroup
\end{center}

Diese Elemente, mit denen noch meine alten Perturbationstafeln verbunden werden müssen, sind auf die 3 {\GaussWasy{87}} und \textsc{Piazzis} Beobachtungen von 1801 gegründet. Inzwischen lassen sich die \textls[180]{Breiten} in den 4 Jahren nicht mit der gefundenen Säcularänderung vom \(\AscendingNode\) und Inclination darstellen (das erstere bemerkte ich schon voriges Jahr); und ich muss, um die Beobachtungen mit meinen Störungstafeln zu vereinigen,
\begin{center}
\begin{tabular}{l l l}
dem Knoten & \(0''{,}243\) & tägl. Verrückung\\
der Neigung & \(0''{,}025\) & tägl. Abnahme
\end{tabular}
\end{center}
geben, beide viel grösser, als sie die Rechnung gibt. Ohne Zweifel liegt dies bloss an der Unvollständigkeit der periodischen Gleichungen für den Radius vector und die Breite, und wird sich künftig bei umständlicher Rechnung der Störungen schon ausweisen.
\par\medskip\begin{center}\rule{.22\linewidth}{.4pt}\end{center}

\clearpage
\SourceLeaf{407}\pdfbookmark[1]{III. Zweite Methode. Mai–Juli 1805}{orig-ceres-second-method}
\begin{center}
{\large BRIEFWECHSEL UND NACHLASS.\par}
\bigskip
[III. ZWEITE METHODE.]\par
[MAI—JULI 1805.]\par
\bigskip
[1.]\par
\medskip
\textsc{Gauss} an \textsc{Olbers}, Braunschweig, 10. Mai 1805.
\end{center}
\noindent\hspace*{\parindent}.\quad.\quad.\quad.\quad.\quad Die Methode, nach der ich die {\GaussGlyph{26B3}{GaussCeres.pdf}}-Störungen zu berechnen angefangen hatte, habe ich doch wieder aufgegeben. Das gar zu viele mechanische todte Rechnen, was ich dabei vor mir sah, hat mich abgeschreckt; auch selbst wenn alle Rechnungen, die ich Fremden hätte übertragen können, von Hrn. \textsc{Bessel} und Hrn. v. \textsc{Lindenau}\quad.\quad.\quad.\quad.\quad übernommen wären, würde für mich noch mehr übrig geblieben sein, als meine Geduld hätte bestreiten können.

Ich habe indessen bereits eine andere Methode ausgesonnen, die eben so weit führen kann, als jene, aber bei weitem weniger — obwohl künstlichere — Arbeit erfordert. Ich habe schon stark angefangen, sie auf die Ceres anzuwenden, wiewohl vorerst nur nach einem eingeschränktern Plane, indem ich nur bis an die 5. Potenzen der Excentricitäten von {\GaussWasy{88}} und {\GaussGlyph{26B3}{GaussCeres.pdf}} gehe. Diese Methode hat um so mehr Reiz für mich, da ich dabei von vielen, schon vor längerer Zeit angestellten, ziemlich tiefen Untersuchungen über eigene Arten von transcendenten Functionen einen glücklichen Gebrauch machen kann. Ich werde in [der] Folge Ihnen eine Idee davon zu geben suchen. Auch hoffe ich, dass ich im Stande sein werde, alles so einzurichten, dass ich durch eine fremde Unterstützung eine ansehnliche Erleichterung erhalte, zwar nicht bei meiner diesmaligen Rechnung für die {\GaussGlyph{26B3}{GaussCeres.pdf}} (denn gerade in dem Theile, wo Hülfe zu brauchen wäre, bin ich schon selbst zu weit \SourceLeaf{408}vorgerückt), aber doch wenn ich dieselbe wiederhole, welches nöthig sein wird, da ohne Zweifel die erweiterten Störungsgleichungen noch mit ansehnlichen Änderungen in den Elementen selbst verbunden sein werden — oder auch wenn ich einst diese Arbeit bei der {\GaussGlyph{26B4}{GaussPallas.pdf}} und {\GaussGlyph{26B5}{GaussJuno.pdf}} vornehme, wo sie beträchtlich weitläufiger sein wird.\quad.\quad.\quad.\quad.\quad.
\par\medskip
\begin{center}\rule{.30\linewidth}{.4pt}\end{center}

\par\bigskip\Needspace{9\baselineskip}
\pdfbookmark[2]{Zweite Methode, [2]}{orig-ceres-second-2}
\begin{center}[2.]\end{center}
\begingroup\small
\noindent\hspace*{\parindent}[Zur Berechnung der Breitenstörungen soll die ungestörte Bahn der Ceres als Fundamentalebene gewählt werden; es ist also zunächst die gegenseitige Lage der Bahnen von {\GaussGlyph{26B3}{GaussCeres.pdf}} und {\GaussWasy{88}} zu berechnen\refstepcounter{footnote}\hyperlink{orig-ceresIII2-note}{\textsuperscript{*)}}\begingroup
\makeatletter\long\def\@makefntext#1{\noindent[*) #1}\makeatother
\footnotetext{\hypertarget{orig-ceresIII2-note}{}Siehe Art. 15 der weiter unten abgedruckten: Exposition d’une nouvelle méthode de calculer les perturbations planétaires oder auch die etwas ausführlichere Darstellung bei der Berechnung der Pallasstörungen.]}
\endgroup{}.

Nimmt man an, wenn \(N\) und \(N'\) die Längen der aufsteigenden Knoten beider Bahnen bedeuten:
\[
\begin{array}{@{}r@{\;}l@{\qquad}r@{\;}l@{}}
i=&10^{0}37'54''&i'=&1^{0}18'51''\\
N=&80\ 57\ 43&N'=&98\ 26\ 27,
\end{array}
\]
so ergibt sich:
\[
\text{Neigung beider Bahnen}=\mathrm{J}=9^{0}23'11'',\qquad \log\sin\mathrm{J}=9{,}2124316,
\]
Länge des aufsteigenden Knotens der {\GaussGlyph{26B3}{GaussCeres.pdf}}-Bahn auf der {\GaussWasy{88}}-Bahn:
\[
\begin{array}{@{}c@{\;}c@{\;}c@{\;}l@{\quad}l@{}}
\text{gezählt}&\text{in}&\text{der}&\text{{\GaussGlyph{26B3}{GaussCeres.pdf}}-Bahn:}&78^{0}32'26''\\
\text{»}&\text{»}&\text{»}&\text{{\GaussWasy{88}}-Bahn:}&\AscendingNode=78^{0}34'38''.
\end{array}
\]

Schreibt man in der Gleichung \(*\) für \(\theta\) (S. 381) statt der Länge \(v\) die wahre Anomalie \(V\), so wird
\[
\theta=\frac{\mu a}{\BareRoot{(1-ee)}}
\left\{\begin{aligned}
&\cos V\!\int r\left(\frac{\mathrm{d}R}{\mathrm{d}z}\right)\sin V.n\,\mathrm{d}t\\
&-\sin V\!\int r\left(\frac{\mathrm{d}R}{\mathrm{d}z}\right)\cos V.n\,\mathrm{d}t
\end{aligned}\right\}.
\]
Nun ist (vgl. S. 378)
\[
\begin{gathered}
\left(\frac{\mathrm{d}R}{\mathrm{d}z}\right)=z'\left(\frac{1}{r'^{3}}-\frac{1}{\mathfrak{R}^{3}}\right)\mathpunct{\raisebox{.45ex}{,}}\qquad
\mathfrak{R}=\BareRoot{(rr+r'r'-2rr'\cos w)}.
\end{gathered}
\]

Bezeichnet man mit \(l\) und \(b\) heliocentrische Länge und Breite der Ceres, bezogen auf die {\GaussWasy{88}}-Bahn als Fundamentalebene, und mit \(v'\) die wahre Länge des {\GaussWasy{88}} in seiner Bahn, so ist
\[
\cos w=\cos b\cos(v'-l).
\]

Setzt man
\[
\begin{array}{@{}l@{\qquad}l@{}}
l=v+\delta&D=\text{\GaussWasy{88}}-\text{\GaussGlyph{26B3}{GaussCeres.pdf}}\\
v=\text{\GaussGlyph{26B3}{GaussCeres.pdf}}+\varepsilon&\alpha=\varepsilon+\delta,\\
v'=\text{\GaussWasy{88}}+\varepsilon'&
\end{array}
\]
wo \(v\) die wahre Länge der {\GaussGlyph{26B3}{GaussCeres.pdf}} in ihrer Bahn, \(\delta\) bis auf das Vorzeichen die Reduction dieser Länge auf die {\GaussWasy{88}}-Bahn, {\GaussGlyph{26B3}{GaussCeres.pdf}}, {\GaussWasy{88}} die mittlern Längen, ferner \(\varepsilon=\text{Aequ. Centri {\GaussGlyph{26B3}{GaussCeres.pdf}}}\), \(\varepsilon'=\text{Aequ. Centri {\GaussWasy{88}}}\) sind, so kommt
\[
\cos w=\cos b\cos(D+\varepsilon'-\alpha).
\]
\SourceLeaf{409}Also
\[
\frac{1}{\mathfrak{R}^{3}}=\frac{1}{(rr+r'r'-2rr'\cos b\cos(D+\varepsilon'-\alpha))^{\frac{8}{2}}}\mathpunct{\cdot}
\]

Dieser Ausdruck lässt sich in die Reihe
\[
\frac{2}{\mathfrak{R}^{3}}=\tfrac12 Q+Q'\cos(D+\varepsilon'-\alpha)+Q''\cos2(D+\varepsilon'-\alpha)+\ldots
\]
entwickeln, und
\[
\begin{aligned}
1)\quad\frac{2}{\mathfrak{R}^{3}}-\frac{2}{r'^{3}}={}&\tfrac12 Q^{(0)}+Q'\cos(D+\varepsilon'-\alpha)\\
&+Q''\cos2(D+\varepsilon'-\alpha)+\ldots
\end{aligned}
\]
setzen, wo also die \(Q^{(i)}\) Functionen von \(r\), \(r'\), \(\cos b\) sind und wo \(Q^{(0)}=Q-\frac{4}{r'^{3}}\) ist.

Ferner ist
\[
z'=r'\sin\mathrm{J}\sin(v'-\AscendingNode)=r'\sin\mathrm{J}\sin(\text{\GaussWasy{88}}+\varepsilon'-\AscendingNode);
\]
folglich wird der Ausdruck für \(\theta\):
\[
\begin{aligned}
2)\enspace\theta={}&-\frac{\mu a\sin\mathrm{J}}{4\BareRoot{(1-ee)}}\Biggl\{\pm\genfrac{}{}{0pt}{}{\cos}{\sin}V\!\int rr'\genfrac{}{}{0pt}{}{\sin}{\cos}V.\\
&\left\{\begin{array}{@{}l@{\;}l@{}}
Q'\sin(\text{\GaussGlyph{26B3}{GaussCeres.pdf}}+\alpha-\AscendingNode)&\\[3pt]
+Q^{(0)}\sin(D+\text{\GaussGlyph{26B3}{GaussCeres.pdf}}+\varepsilon'-\AscendingNode)&-Q''\sin(D-\text{\GaussGlyph{26B3}{GaussCeres.pdf}}+\varepsilon'-2\alpha+\AscendingNode)\\[3pt]
+Q'\sin(2D+\text{\GaussGlyph{26B3}{GaussCeres.pdf}}+2\varepsilon'-\alpha-\AscendingNode)&-Q'''\sin(2D-\text{\GaussGlyph{26B3}{GaussCeres.pdf}}+2\varepsilon'-3\alpha+\AscendingNode)\\[3pt]
+Q''\sin(3D+\text{\GaussGlyph{26B3}{GaussCeres.pdf}}+3\varepsilon'-2\alpha-\AscendingNode)&-Q^{\mathrm{V}}\sin(3D-\text{\GaussGlyph{26B3}{GaussCeres.pdf}}+3\varepsilon'-4\alpha+\AscendingNode)\\[3pt]
+\ldots&-\ldots
\end{array}\right\}n\,\mathrm{d}t
\end{aligned}
\]
wo unter der Abkürzung \(\displaystyle\pm\genfrac{}{}{0pt}{}{\cos}{\sin}\) und entsprechend \(\displaystyle\genfrac{}{}{0pt}{}{\sin}{\cos}\) die Summe dieser \textls[180]{beiden} Glieder zu verstehen ist.]
\par\endgroup
\begin{center}\rule{.30\linewidth}{.4pt}\end{center}

\par\bigskip\Needspace{9\baselineskip}
\pdfbookmark[2]{Zweite Methode, [3]}{orig-ceres-second-3}
\begin{center}[3.]\end{center}
\begingroup\small
\noindent\hspace*{\parindent}[Der Ausdruck unter dem Integralzeichen ist eine periodische Function der beiden Argumente {\GaussGlyph{26B3}{GaussCeres.pdf}} und {\GaussWasy{88}}, resp. der beiden mittlern Anomalien \(M\) und \(M'\) und kann in eine Reihe nach Vielfachen derselben entwickelt werden. Diese Entwickelung wurde einzeln für jedes Glied nach der in der Theoria interpolationis methodo nova tractata vorbereiteten Methode\refstepcounter{footnote}\hyperlink{orig-ceresIII3-note}{\textsuperscript{*)}}\begingroup
\makeatletter\long\def\@makefntext#1{\noindent[*) #1}\makeatother
\footnotetext{\hypertarget{orig-ceresIII3-note}{}Band III, Seite 265; vgl. auch die Entwickelungen bei den Störungen der Pallas.]}
\endgroup{} vorgenommen und soll hier als Beispiel für das Glied
\[
3)\quad \mathrm{const.}\,rr'Q''\sin(3D+\text{\GaussGlyph{26B3}{GaussCeres.pdf}}+3\varepsilon'-2\alpha-\AscendingNode),\qquad
\text{wo }\mathrm{const.}=\frac{\mu a\sin\mathrm{J}}{4\BareRoot{(1-ee)}.\sin i}\mathpunct{\raisebox{.45ex}{,}}
\]
\[
\text{numerisch}\qquad\log\mathrm{const.}=2{,}073\ 9541\text{ in Secunden,}
\]
mitgetheilt werden. Zwecks dieser Entwickelung wurde der Umkreis in 10 Theile getheilt und die numerischen Werthe der zu entwickelnden Functionen für die Werthe: \(M\) resp. \(M'=\pm18^{0},\ \pm54^{0},\ \pm90^{0},\ \pm126^{0},\ \pm162^{0}\) berechnet, wo \(M\) und \(M'\) von der Sonnenferne gezählt sind. Setzt man für den Augenblick, um die weiter unten Art. 2 der allgemeinen Störungen der Pallas, erste Rechnung, gegebenen Formeln benutzen zu können, \(m=90^{0}-M\), und will man eine Function \(T\) in die Reihe:
\SourceLeaf{410}
\[
\begin{aligned}
T={}&\begin{aligned}[t]&\alpha_0+\alpha_1\cos m+\alpha_2\cos2m+\ldots\\&+\beta_1\sin m+\beta_2\sin2m+\ldots\end{aligned}\\[4pt]
={}&\begin{aligned}[t]&\alpha_0-\beta_1\cos M-\alpha_2\cos2M+\ldots\\&+\alpha_1\sin M-\beta_2\sin2M-\ldots\end{aligned}
\end{aligned}
\]
entwickeln, und sei
\[
\begin{aligned}
\text{für die Werthe }m={}&0,\ 36^{0},\ 72^{0},\ \ldots\ 288^{0},\ 324^{0}\\
T={}&A_0,\ A_1,\ A_2,\ \ldots\ A_8,\ A_9
\end{aligned}
\]
gegeben, so ist nach den a. a. O. entwickelten Formeln
\[
10\alpha_0=A_0+A_2+A_4+A_6+A_8-(A_1+A_3+A_5+A_7+A_9)
\]
\[
\left.\begin{aligned}
5\alpha_n={}&A_0-A_5+(A_1+A_9-A_4-A_6)\cos na\\
&+(A_2+A_8-A_3-A_7)\cos2na\\[3pt]
5\beta_n={}&(A_1-A_9+A_4-A_6)\sin na\\
&+(A_2-A_8+A_3-A_7)\sin2na
\end{aligned}\right\}\quad n\text{ ungerade}
\]
\[
\left.\begin{aligned}
5\alpha_n={}&A_0+A_5+(A_1+A_9+A_4+A_6)\cos na\\
&+(A_2+A_8+A_3+A_7)\cos2na\\[3pt]
5\beta_n={}&(A_1-A_9-A_4+A_6)\sin na\\
&+(A_2-A_8-A_3+A_7)\sin2na
\end{aligned}\right\}\quad n\text{ gerade}
\]
\[
a=36^{0}.
\]

Das zu entwickelnde Glied 3) wurde nun wie folgt zerlegt:
\[
\begin{aligned}
&rr'Q''\sin(3D+\text{\GaussGlyph{26B3}{GaussCeres.pdf}}+3\varepsilon'-2\alpha-\AscendingNode)=\\
&\quad r'\cos3\varepsilon'\left\{\begin{aligned}&r\cos2\alpha.\,Q''\sin(3D+\text{\GaussGlyph{26B3}{GaussCeres.pdf}}-\AscendingNode)\\&-r\sin2\alpha.\,Q''\cos(3D+\text{\GaussGlyph{26B3}{GaussCeres.pdf}}-\AscendingNode)\end{aligned}\right\}\\[4pt]
&\quad+r'\sin3\varepsilon'\left\{\begin{aligned}&r\cos2\alpha.\,Q''\cos(3D+\text{\GaussGlyph{26B3}{GaussCeres.pdf}}-\AscendingNode)\\&+r\sin2\alpha.\,Q''\sin(3D+\text{\GaussGlyph{26B3}{GaussCeres.pdf}}-\AscendingNode)\end{aligned}\right\}
\end{aligned}
\]
und es wurden zunächst die Ausdrücke \(\displaystyle r\genfrac{}{}{0pt}{}{\cos}{\sin}2\alpha.\,Q''\) für alle Werthepaare
\[
M\text{ resp. }M'=\pm18^{0},\ \pm54^{0},\ \pm90^{0},\ \pm126^{0},\ \pm162^{0}
\]
berechnet.]
\par\endgroup
\begin{center}\rule{.30\linewidth}{.4pt}\end{center}

\clearpage
\par\bigskip\Needspace{9\baselineskip}
\pdfbookmark[2]{Zweite Methode, [4]}{orig-ceres-second-4}
\begin{center}[4.]\end{center}
\begingroup\small
\noindent\hspace*{\parindent}[Zur Berechnung der \(Q^{(i)}\) bedient man sich der bereits früher, S. 385, angewandten Methode; man setzt
\[
4)\qquad \mathfrak{R}\mathfrak{R}=\frac{rr'\cos b}{\beta}(1+\beta\beta-2\beta\cos(D+\varepsilon'-\alpha)),
\]
wo
\[
\beta=\frac{\BareRoot{(rr+r'r'+2rr'\cos b)}-\BareRoot{(rr+r'r'-2rr'\cos b)}}{\BareRoot{(rr+r'r'+2rr'\cos b)}+\BareRoot{(rr+r'r'-2rr'\cos b)}}\mathpunct{\raisebox{.45ex}{;}}
\]
sobald man also für ein Werthepaar von \(M,M'\) die Grössen \(r,r',\cos b\) und hieraus \(\beta\) berechnet hat, ergeben sich die entsprechenden Werthe der \(Q^{(i)}\) nach dem Seite 385 gegebenen Verfahren mit den nöthigen Modificationen, die sich aus der Form der Gleichungen 1 und 4 ergeben; auch \(\alpha\) rechnet sich nach bekannten Formeln. Man findet auf diese Weise für unser Beispiel mit Annahme von
\[
\begin{aligned}
\log a&=0{,}442\ 0004&\log a'&=0{,}716\ 2304\\
\log e&=8{,}894\ 7674&\log e'&=8{,}682\ 7554
\end{aligned}
\]
\[
\text{Sonnenferne}=\tilde\omega=326^{0}\,24'\,2''
\]
\SourceLeaf{411}z. B. für \(M'=\pm18^{0}\):
\[
\log r'=0{,}735\ 7693\qquad \varepsilon'=-1^{0}\,36'\,46''{,}36
\]
\begingroup\footnotesize\setlength{\arraycolsep}{2pt}
\[

\]
\endgroup
woraus man nach den obigen Interpolationsformeln erhält
\[
\begin{aligned}
\mathrm{const.}\,r\cos2\alpha.\,Q''={}&1{,}1961+0{,}3761\cos M\ .\ .\ .\ .\\
&\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\\
\mathrm{const.}\,r\sin2\alpha.\,Q''={}&.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\\
&\quad-0{,}3770\sin M-\ldots,
\end{aligned}
\]
wo nur die grössten Glieder berechnet sind. Dieselbe Rechnung ist auszuführen für die übrigen Werthe von \(M'\); es fand sich so mit Berücksichtigung nur der grössten Glieder
\[
%
\]

Für die Grösse
\[
\begin{aligned}
&\mathrm{const.}\,r\cos2\alpha.\,Q''\cos(3D+\text{\GaussGlyph{26B3}{GaussCeres.pdf}}-\AscendingNode)\\
&+\mathrm{const.}\,r\sin2\alpha.\,Q''\sin(3D+\text{\GaussGlyph{26B3}{GaussCeres.pdf}}-\AscendingNode)
\end{aligned}
\]
gelten dieselben Werthe, wie vorstehend, nur sind statt \(\sin(3D+\text{\GaussGlyph{26B3}{GaussCeres.pdf}}-\AscendingNode)\) und \(\sin(3D+\text{\GaussGlyph{26B3}{GaussCeres.pdf}}-\AscendingNode+M)\) die entsprechenden Cosinus zu setzen.

\SourceLeaf{412}Die vorigen Ausdrücke sind nun endlich mit \(r'\cos3\varepsilon'\) resp. \(r'\sin3\varepsilon'\) zu multipliciren; es fand sich:
\begingroup\footnotesize\setlength{\arraycolsep}{4pt}
\[

\]
\endgroup
\end{landscape}

Wird hienach noch die Interpolation nach dem Argument \(M'\) vorgenommen, so finden sich die Hauptglieder der Entwickelung:
\[
\begin{aligned}
&r'\cos3\varepsilon'\left\{\begin{aligned}&\mathrm{const.}\,r\cos2\alpha.\,Q''\sin(3D+\text{\GaussGlyph{26B3}{GaussCeres.pdf}}-\AscendingNode)\\&-\mathrm{const.}\,r\sin2\alpha.\,Q''\cos(3D+\text{\GaussGlyph{26B3}{GaussCeres.pdf}}-\AscendingNode)\end{aligned}\right\}=\\
&\quad(8''{,}2112-2''{,}1246\cos M')\sin(3D+\text{\GaussGlyph{26B3}{GaussCeres.pdf}}-\AscendingNode)\\
&\quad+(2''{,}6312-0''{,}7243\cos M')\sin(3D+\text{\GaussGlyph{26B3}{GaussCeres.pdf}}-\AscendingNode+M)
\end{aligned}
\]
\[
\begin{aligned}
&r'\sin3\varepsilon'\left\{\begin{aligned}&\mathrm{const.}\,r\cos2\alpha.\,Q''\cos(3D+\text{\GaussGlyph{26B3}{GaussCeres.pdf}}-\AscendingNode)\\&+\mathrm{const.}\,r\sin2\alpha.\,Q''\sin(3D+\text{\GaussGlyph{26B3}{GaussCeres.pdf}}-\AscendingNode)\end{aligned}\right\}=\\
&\quad-2''{,}3726\sin M'.\cos(3D+\text{\GaussGlyph{26B3}{GaussCeres.pdf}}-\AscendingNode)\\
&\quad-0''{,}7592\sin M'.\cos(3D+\text{\GaussGlyph{26B3}{GaussCeres.pdf}}-\AscendingNode+M)
\end{aligned}
\]

Die Summe dieser beiden Ausdrücke gibt die Entwickelung des Gliedes 3).]
\par\endgroup
\begin{center}\rule{.30\linewidth}{.4pt}\end{center}

\par\bigskip\Needspace{9\baselineskip}
\pdfbookmark[2]{Zweite Methode, [5]}{orig-ceres-second-5}
\begin{center}[5.]\end{center}
\begingroup\small
\noindent\hspace*{\parindent}[Nachdem auf diese Weise alle Glieder des Ausdrucks 2) auf die Form
\[
A\sin(iD\pm\text{\GaussGlyph{26B3}{GaussCeres.pdf}}\mp\AscendingNode+kM-k'M')
\]
gebracht sind, wird das entsprechende
\[
\begin{aligned}
&5)\qquad\text{Glied in }\frac{\theta}{\sin i}=\\
&\quad-A\cos V\int\sin V.\sin(iD\pm\text{\GaussGlyph{26B3}{GaussCeres.pdf}}\mp\AscendingNode+kM-k'M')\,n\,\mathrm{d}t\\
&\quad+A\sin V\int\cos V.\sin(iD\pm\text{\GaussGlyph{26B3}{GaussCeres.pdf}}\mp\AscendingNode+kM-k'M')\,n\,\mathrm{d}t.
\end{aligned}
\]

Der nächste Schritt besteht nun in der Entwickelung von \(\displaystyle\genfrac{}{}{0pt}{}{\sin}{\cos}V\) nach Vielfachen von \(M\), welche auch nach der interpolatorischen Methode erfolgen kann. Es fand sich
\[
\begin{aligned}
\cos V&=0{,}07848+0{,}99308\cos M-0{,}07784\cos2M\quad\text{etc.}\\
\sin V&=\phantom{0{,}07848+}0{,}99461\sin M-0{,}07792\sin2M\quad\text{etc.}
\end{aligned}
\]

Nachdem die Ausmultiplication mit diesen Grössen unter den Integralzeichen in 5) ausgeführt ist, kann die Ausführung der Integration ohne Weiteres erfolgen und nach nochmaliger Multiplication mit \(\cos V\) resp. \(\sin V\) erhält man das entsprechende Glied in \(\theta\). Das oben als Beispiel benutzte Glied 3) ergab so:
\SourceLeaf{413}
\[
\begin{aligned}
&-27''{,}47\sin(3D+\text{\GaussGlyph{26B3}{GaussCeres.pdf}}-\AscendingNode)\\
&-\phantom{2}4''{,}56\sin(3D+\text{\GaussGlyph{26B3}{GaussCeres.pdf}}-\AscendingNode+M)\\
&+\phantom{2}2''{,}26\sin(3D+\text{\GaussGlyph{26B3}{GaussCeres.pdf}}-\AscendingNode-M)\\
&+\phantom{2}2''{,}81\sin(3D+\text{\GaussGlyph{26B3}{GaussCeres.pdf}}-\AscendingNode+M').
\end{aligned}
\]

Die gesammten numerischen Resultate finden sich im folgenden Briefe, aus welchem auch zu ersehen ist, wie die Glieder, deren Argumente sich nur um constante Grössen unterscheiden, in eines zusammengezogen worden sind.]
\par\endgroup
\begin{center}\rule{.30\linewidth}{.4pt}\end{center}

\par\bigskip\Needspace{9\baselineskip}
\pdfbookmark[2]{Zweite Methode, [6], Olbers, 2. Julius 1805}{orig-ceres-second-6}
\begin{center}[6.]\par\medskip
\textsc{Gauss} an \textsc{Olbers}, Braunschweig, 2. Julius 1805.
\end{center}
\noindent\hspace*{\parindent}. . . . .\quad Mit meiner Rechnung der Störungen der {\GaussGlyph{26B3}{GaussCeres.pdf}} bin ich leider noch nicht fertig. Theils habe ich nicht immer anhaltend daran gearbeitet, theils habe ich auch daran bei weitem mehr Mühe gehabt, als ich vorher glaubte, hie und da auch wohl mehr, als nothwendig gewesen wäre. Aber die zweckmässigste Ausübung einer Methode lernt man erst bei ihrer Anwendung. Mit den Störungen der Breite hatte ich angefangen. Ich hatte bei meiner ersten Rechnung alles, was von den Excentricitäten abhing, übergangen: \textsc{Oriani} hatte nur Ein Glied mitgenommen. Nunmehro habe ich alle Gleichungen, die ich über \(1''\) fand, mitgenommen, worunter auch ein paar sind, die von dem Producte der Excentricitäten abhangen, also (da ohnehin in alle Breitengleichungen die Neigung entrirt) von der Ordnung 3 sind. Von dieser Arbeit habe ich nun gewissermassen auch schon Früchte geerndtet. Sie erinnern sich, dass ich mich schon seit 1803 beklagt habe, dass sich die Breiten in der {\GaussWasy{87}} von 1803 mit denen von 1801 nach der aus der Theorie gefundenen Bewegung des \(\AscendingNode\) nicht mehr vereinigen liessen, und dass ich gezwungen war, den \(\AscendingNode\) 1803 um \(3'\) weiter zu rücken. Eben so stimmte in der {\GaussWasy{87}} 1804 die Breite nicht mit der von 1802; die Neigung musste weit mehr verringert werden, als die Theorie angab.

Bei meinen neuesten Elementen musste ich dem \(\AscendingNode\) eine tägliche tropische Bewegung von \(0''{,}241\) und der Neigung eine tägliche Abnahme von \(0''{,}0243\) geben, um die Beobb. zu vereinigen, so dass
\begin{center}\small

\end{center}

\SourceLeaf{414}Zu meiner grossen Freude ist dies nun nicht mehr nöthig, und die Beobachtungen stimmen jetzt mit den neuen Breitengleichungen und Säcularbewegungen recht gut. Die an sich unbedeutenden noch zurückbleibenden Differenzen von ein paar Secunden können recht gut dadurch erklärt werden, dass die dabei gebrauchten Radii vectores noch Verbesserung nöthig haben, weil dabei die Störungsgleichungen noch nicht vollständig angewandt sind. Hier die Breitenstörungen:
\begin{center}\small
%
\par\smallskip
\(\AscendingNode\) Länge des aufst. Knotens der {\GaussGlyph{26B3}{GaussCeres.pdf}} auf der {\GaussWasy{88}}-Bahn \(=78^{0}\,35'\)
\end{center}
\begin{center}\small
%
\]
\endgroup

Hiemit ist \textsc{Orianis} Rechnung im Dec. 1802 der M. C. zu vergleichen. Alle roth unterstrichenen\HistoricalNoteEight{Die Striche sind im Abdruck wiedergegeben worden.]} Gleichungen sind von ihm übergangen. Der numerische Werth ist
\begin{center}\small
\setlength{\tabcolsep}{6pt}
%
\end{center}

Hieraus ist klar, dass die Vernachlässigung der Gleichungen B dem alleinigen Gebrauche der A allen Werth nahm.
\begin{center}\rule{.30\linewidth}{.4pt}\end{center}

\par\bigskip\Needspace{8\baselineskip}
\pdfbookmark[1]{Störungen der Ceres: Bemerkungen}{orig-ceres-bemerkungen}
\SourceLeaf{416}
\begin{center}BEMERKUNGEN.\end{center}
\begingroup\small
\noindent\hspace*{\parindent}Die Notiz [2] des Abschnitts I. ist einem Heftchen Schedae, die Notizen [3]---[7] einem Handbuche entnommen; wegen der fragmentarischen Beschaffenheit der Originale musste die Bearbeitung ziemlich frei gehalten werden. Das genannte Handbuch enthält auch die erste numerische Rechnung der Störungen nach den in [7] gegebenen Formeln, deren Resultate in \textsc{Zachs} Monatlicher Correspondenz Bd. VI (Werke, Bd. VI S. 225) abgedruckt sind. Auf Grund dieser Störungen hat \textsc{Gauss} die Elemente wiederum verbessert (Bd. VI S. 228 und Notiz [1]), und dann mit den so verbesserten Elementen die Störungen von neuem berechnet; diese letztere Rechnung findet sich in einigen zusammengehefteten Blättern, welche den Titel »Praktische Anweisung zur Berechnung der Störungen« tragen, und Eingangs auch eine Zusammenstellung der angewandten Formeln mit Einschluss derer für die Breitenstörungen (Notiz [8]) enthalten. Die letztern hatte \textsc{Gauss} in der ersten Rechnung bei Seite gelassen; ihre Ableitung hat sich nicht gefunden. Die Resultate der zweiten Rechnung sind abgedruckt in \textsc{Zachs} Monatlicher Correspondenz, Bd. VI (Werke Bd. VI S. 228---229). Die Jupitersmasse hat \textsc{Gauss} gleich \(\dfrac{1}{1067{,}09}\) (nach \textsc{Laplace}) angenommen.

Die unter II. abgedruckten Briefstellen beziehen sich auf die Tafeln, welche \textsc{Gauss} im Anschluss an die vorerwähnten Rechnungen hergestellt und in \textsc{Zachs} Monatlicher Correspondenz Bd. VII (Werke Bd. VI S. 235---243) veröffentlicht hat.

In der zwischen den beiden Briefen an \textsc{Olbers} vom 25. Januar und 10. Mai 1805 liegenden Zeit (oder früher) hat \textsc{Gauss} begonnen, seine erste Methode auf die zweiten Potenzen der Excentricitäten auszudehnen. Der Beginn dieser Entwickelungen findet sich ebenfalls im genannten Handbuch; sie sind aber ihrer Weitläuftigkeit wegen von \textsc{Gauss} sehr bald wieder aufgegeben worden, worauf dann die Rechnung nach der zweiten unter III. mitgetheilten Methode erfolgte. Vgl. hierzu den Brief an \textsc{Olbers} vom 10. Mai 1805.

Von dieser zweiten Methode, bei welcher \textsc{Gauss} bereits die spätere \textsc{Hansen}sche interpolatorische Entwickelung der Störungsfunction angewandt hat (vgl. \textsc{Gauss} an \textsc{Hansen}, 11. März 1843), und die auch die Grundlage der spätern Rechnung der Pallasstörungen bildet, sind nur die numerischen Rechnungen in demselben Handbuch aufzufinden gewesen, auf Grund deren die Entwickelungen reconstruirt worden sind. Da demnach die Notizen [2]---[5] gänzlich neu verfasst sind, so sind sie in Petitsatz gedruckt. Aus dem Originale stammen nur: S. 402 die Werthe von \(N\), \(\sin J\), \(\AscendingNode\), und die Erklärung der Bedeutung von \(\alpha,\varepsilon,\varepsilon'\); S. 403 die Gleichung 2) und der Werth der Constante bei Gleichung 3); S. 405---407 die numerischen Werthe mit Ausnahme derer auf S. 405, Zeile 9---5 von unten, und der Factoren von \(\cos(3D+\text{\GaussGlyph{26B3}{GaussCeres.pdf}}-\AscendingNode+M)\) auf S. 406, Zeile 11---15, welche ergänzt wurden. \textsc{Gauss} hat hier nur die Breitenstörungen gerechnet; von der Anwendung auf die Störungen des Radius Vector und der Länge fand sich nur der allererste Anfang vor, \textsc{Gauss} ist dann zur Bearbeitung der Pallasstörungen übergegangen. Die Resultate finden sich im Briefe an \textsc{Olbers} vom 2. Juli 1805; sie sind damals nicht abgedruckt worden.

Im ganzen haben \textsc{Gauss}’ Arbeiten über Ceres den Charakter von Vorarbeiten zu seinen ausgedehnten Untersuchungen über Pallas, womit es sich wohl rechtfertigt, dass manche Punkte dort ausführlicher bearbeitet worden sind, als hier.

Man vergleiche auch die bereits in Bd. VI abgedruckten einzelnen Mittheilungen über den Fortgang von \textsc{Gauss}’ Untersuchungen. Mehrfach wurden kleinere Unrichtigkeiten verbessert.
\begin{flushright}\textsc{Brendel}.\end{flushright}
\par\endgroup
\begin{center}\rule{.38\linewidth}{.4pt}\end{center}

\clearpage
\thispagestyle{empty}
\SourceLeaf{417}\pdfbookmark[0]{Störungen der Pallas}{orig-pallas}\hypertarget{orig-pallas}{}\zlabel{orig-pallas}
\vspace*{1.6in}
\begin{center}{\Large STÖRUNGEN DER PALLAS.\par}\end{center}
\clearpage
\fancyhead[L]{\small STÖRUNGEN DER PALLAS}
\SourceLeaf{419}\pdfbookmark[1]{I. Briefwechsel}{orig-pallas-briefwechsel}
\begin{center}
{\large [I. BRIEFWECHSEL.]\par}
\bigskip
\pdfbookmark[2]{Gauss an Olbers, 3. Januar 1806}{orig-pallas-brief-18060103}
\textsc{Gauss} an \textsc{Olbers}, Braunschweig, 3. Januar 1806.
\end{center}
\noindent\hspace*{\parindent}.\quad.\quad.\quad.\quad.\quad Einige zufällige Umstände waren vor einiger Zeit Ursache, dass ich verschiedene Untersuchungen über die Interpolationstheorie\HistoricalNoteEight{Vgl. Band III, S. 265.]} auszuarbeiten anfing; ich glaubte dies auf einen oder ein paar Bogen bringen zu können, nun sind es aber 4 geworden, die gedruckt wohl 8 füllen könnten. Gerade die letztere grössere Hälfte ist es, von der ich bei meiner Methode, die Perturbationen zu berechnen, einen sehr nothwendigen und vortheilhaften Gebrauch mache, daher ich wohl Gelegenheit wünschte, jene Abhandlung vorher irgend wo zum Druck zu befördern.\quad.\quad.\quad.\quad.\quad.
\par\bigskip
\begin{center}
\pdfbookmark[2]{Gauss an Olbers, 6. August 1810}{orig-pallas-brief-18100806}
\textsc{Gauss} an \textsc{Olbers}, Göttingen, 6. August 1810.
\end{center}
\noindent\hspace*{\parindent}.\quad.\quad.\quad.\quad.\quad Ich habe angefangen, einen für die Societät bestimmten Aufsatz\HistoricalNoteDouble{Vgl. Band VI, S. 1.]} über meine die Pallas betreffenden Rechnungen zu schreiben, worin ausser den numerischen Resultaten mein Verfahren, aus 4 Oppositionen eine Planetenbahn zu bestimmen (eigentlich aus 4 Längen in der Bahn die elliptischen Elemente), sowie diejenigen Abkürzungen, deren ich mich bei der Methode der kleinsten Quadrate bediene, Ihnen vielleicht nicht ganz uninteressant sein werden. Wäre der Termin für die Pariser Preisfrage noch 4 Monate weiter entfernt, so würde ich jetzt vielleicht mich noch darum bewerben; aber so ist die Zeit zu kurz, und seit 10 Monaten fehlte es zu jeder \SourceLeaf{420}etwas weitläuftigern zusammenhängenden Arbeit mir durchaus an Lust und Muth. Aber demungeachtet denke ich nun alle Theile der Methode, nach der, wie ich glaube, die Pallasstörungen zweckmässig berechnet werden können, in etwa 4 oder 5 einzelnen Mémoires für die Societät auszuarbeiten.
\par\bigskip
\begin{center}
\pdfbookmark[2]{Gauss an Olbers, 24. Oktober 1810}{orig-pallas-brief-18101024}
\textsc{Gauss} an \textsc{Olbers}, 24. Oktober 1810.
\end{center}
\noindent\hspace*{\parindent}.\quad.\quad.\quad.\quad.\quad Nächstens werde ich bei der Societät die, wie ich glaube, schon einmal gegen Sie erwähnte Arbeit\HistoricalNoteEight{Vgl. Band VI, S. 1.]} über die Pallas vorlesen. Sie werden dann einen umständlichen Bericht darüber in unsern Anzeigen finden. Theoretisches ist auch einiges darin: theils die Entwickelung meiner schon seit mehrern Jahren gebrauchten Methode, aus 4 Oppositionen eine elliptische Bahn zu bestimmen, gleichsam ein Supplement zum 2. Abschnitt des 2. Buchs meiner Theoria; theils die Erklärung eines praktischen Kunstgriffs, wodurch bei der Methode der kleinsten Quadrate das sonst so beschwerliche Eliminiren bedeutend abgekürzt wird.\quad.\quad.\quad.\quad.\quad.\quad Ich werde daher vielleicht bald anfangen, die Störungen eines der neuen Planeten vollständiger zu berechnen. Wüsste ich, dass das Institut die Preisfrage noch einmal prorogirte, so wäre ich nicht abgeneigt, die {\GaussGlyph{26B4}{GaussPallas.pdf}} dazu zu wählen, sonst muss billig die {\GaussGlyph{26B3}{GaussCeres.pdf}} den Vortritt haben, wo auch, weil bald die 8. {\GaussWasy{87}} beobachtet wird, eine grössere Satisfaction zu erwarten ist. Bei der {\GaussGlyph{26B4}{GaussPallas.pdf}} würde ich doch wohl zuerst anfangen, die Elemente als variabel anzusehen und ihre Störungen während 7 Jahren durch Quadraturen zu bestimmen, wozu ich mir Formeln entworfen habe, die mir etwas bequemer scheinen als die \textsc{Laplace}schen. Falls es dann gelingt (wie es nicht anders zu erwarten ist), die 6 bisher beobachteten Oppositionen, die sich gar nicht mehr in Eine Ellipse fügen wollen, gut zu vereinigen, so würde ich nach meiner schon vor 4 oder 5 Jahren entworfenen Methode die Störungen in der sonst üblichen Form, als periodische Störungen der Länge, der Breite und des Radius vector, oder noch besser seines Logarithmen berechnen.\quad.\quad.\quad.\quad.\quad.
\par

\par\bigskip
\SourceLeaf{421}
\begin{center}
\pdfbookmark[2]{Gauss an Olbers, 26. November 1810}{orig-pallas-brief-18101126}
\textsc{Gauss} an \textsc{Olbers}, 26. November 1810.
\end{center}
\noindent\hspace*{\parindent}Ich glaube Ihnen bereits in meinem letzten Briefe geschrieben zu haben, dass ich Willens war, eine Arbeit\HistoricalNoteEight{Vgl. S. 473 dieses Bandes.]} über die Störungen der Pallas durch den Jupiter zu unternehmen, nicht die allgemeine Theorie derselben, sondern nur ihren Betrag seit 1803 bis 1811 zu entwickeln. Die Berechnung dreier Systeme von elliptischen Elementen aus den Oppositionen von 1803, 1804, 1805, 1807 — 1804, 1805, 1807, 1808 — 1805, 1807, 1808, 1809 hatte die starke Einwirkung der Störungen erwiesen; urtheilen Sie selbst nach folgenden Proben:
\begin{center}
\begingroup\footnotesize\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.2}
\begin{tabular}{lccc}
Perihelium 1803\ .\,.\,.\,.\,.\,.\,.\,. & \(121^{0}\,3'11''\) & \(121^{0}\,5'22''\) & \(120^{0}58'\,5''\)\\
\(\varphi\)\ .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & \(14^{0}10'59''\) & \(14^{0}10'\,4''\) & \(14^{0}\,9'37''\)\\
Tägl. mittl. Bewegung.\ .\,.\,. & \(770''{,}214\) & \(770''{,}447\) & \(770''{,}926.\)\\
\end{tabular}\endgroup
\end{center}
\par
\noindent\hspace*{\parindent}Ich wurde neugierig, ob diese sechs Oppositionen sich viel besser vereinigen lassen würden, wenn die Störungen vom Jupiter mit in Betracht gezogen würden. Ich gestehe, dass eine solche an sich nicht angenehme Arbeit so lange, als Eine Ellipse alle Beobachtungen darstellte, zu wenig Interesse für mich gehabt hatte, und dass selbst der Preis von 6000 Francs mich kaum dazu hätte anlocken können. Jetzt habe ich indess jene Arbeit muthig unternommen, und nachdem ich 4 Wochen den grössten Theil meiner disponiblen Zeit dazu angewandt habe, die Hauptsache abgethan, so dass ich, wenn nicht Hauptfehler in meiner Rechnung sind, bald die Früchte davon zu pflücken hoffen darf. Ich habe es am zweckmässigsten gehalten, die Elemente als veränderlich zu betrachten, und ihre täglichen Änderungen durch Jupiter von 50 zu 50 Tagen durch einen Zeitraum von mehr als 8 Jahren zu berechnen. Ich fing damit an, mir selbst Formeln dazu zu entwickeln, oder vielmehr die schon vor mehrern Jahren von mir entwickelten in die möglichst geschmeidige Gestalt zu bringen; denn die \textsc{Laplace}schen hielt ich für viel zu unbequem, und ich hätte bei Anwendung der letztern gewiss zwei- bis dreimal so viel Zeit nöthig gehabt als bei den meinigen. Die Jupitersörter berechnete ich nach den \textsc{Bouvard}schen Tafeln (mit Anwendung eines besondern Kunstgriffs\HistoricalNoteDouble{Vgl. S. 475 dieses Bandes.]}) \SourceLeaf{422}und die Pallasörter nach einem 4. System von Elementen, das an alle Oppositionen sich möglichst genau anschliesst. Jene 61 täglichen Änderungen der einzelnen sechs Elemente habe ich nun endlich heute vollendet, so dass theils noch die mechanische Integration (die nicht viel mehr als Addiren ist), theils die neue Berechnung der Grundelemente, die mit den so sich ergebenden Störungen verbunden die Oppositionen am besten darstellen, übrig bleibt. Diese Störungen sind viel beträchtlicher, als ich dachte, und besonders überwiegend stark im Jahr 1809, wo Jupiter mit der Pallas in heliocentrischer Conjunction war, daher ich glaube, dass meine Ephemeride in der nächsten Opposition sehr viel abweichen wird. \textsc{Harding} hat neulich die Pallas gesucht, weiss aber noch nicht gewiss, ob er sie gefunden hat; sollten Sie sie beobachten, so verbinden Sie mich sehr durch baldige Mittheilung. Die tägliche Bewegung wird jetzt mehr als \(2''\) grösser sein als 1803; der Winkel \(\varphi\), welcher beständig abgenommen hat, wohl \(13'\) kleiner, das Perihel ist auch wohl um \(20'\) oder \(30'\) zurückgegangen etc. Sollte die Übereinstimmung mit den sechs bisherigen Oppositionen und der 7. des nächsten Jahrs zu meiner Satisfaction ausfallen, so unternehme ich vielleicht auch die allgemeine Theorie, obwohl das ungeheuer viele mechanische Rechnen dabei sehr abschreckend ist. Die Störungen durch Jupiter sind so überwiegend, dass man die durch die andern Planeten vorerst noch bei Seite setzen kann.\quad.\quad.\quad.\quad.\quad.
\par
\noindent\hspace*{\parindent}Sollten Sie durch Ihren Wink in Paris eine nochmalige Verlängerung der Preisfrage veranlassen, so würde ich dadurch einen Grund mehr zur Unternehmung der vorhin erwähnten Arbeit haben. Das Gelingen meiner gegenwärtigen wird indess die erste Bedingung sein müssen. In vierzehn Tagen werde ich darüber im Klaren sein, wenigstens in Beziehung auf die bisherigen Beobachtungen; doppelt neugierig werde ich dann auf die demnächstigen sein, wo sich die bei der Conjunction erlittenen Störungen erst in ihrer ganzen Stärke zeigen werden.\quad.\quad.\quad.\quad.\quad.
\par
\noindent\hspace*{\parindent}P. S. Vor Schluss dieses Briefs habe ich noch die Integration der Störung der Neigung vollendet, die am wenigsten beträchtlich ist. Setze ich sie in der 1. Opposition
\begin{center}1803\quad zu\quad \(34^{0}37'47'',\)\end{center}
so ist sie
\SourceLeaf{423}
\begin{center}
\begin{tabular}{lc}
1804 & \(34^{0}37'36''\)\\
1805 & \(34^{0}37'12''\)\\
1807 & \(34^{0}37'25''\)\\
1808 & \(34^{0}37'31''\)\\
1809 & \(34^{0}36'40''\)\\
1811 & \(34^{0}35'\,5''.\)\\
\end{tabular}
\end{center}
\par

\par\bigskip
\begin{center}
\pdfbookmark[2]{Gauss an Olbers, 30. November 1810}{orig-pallas-brief-18101130}
\textsc{Gauss} an \textsc{Olbers}, 30. November 1810.
\end{center}
\noindent\hspace*{\parindent}Ich kann nicht umhin, Ihnen wenigstens mit ein paar Worten zu schreiben, dass ich jetzt beinahe fertig bin mit der Arbeit, über welche ich Ihnen neulich schrieb, und dass sie, wenn mich nicht alles trügt, über alle meine Erwartung befriedigend ausfallen wird. Gestern berechnete ich zuerst aus den 4 ersten Oppositionen die Normalelemente, die mit den vorher integrirten Störungen verbunden jene genau darstellten, und diese wichen von der 5. Opposition \(4'\), von der 6. \(20'\) zu meinem grossen Schrecken ab. Ich entdeckte hiedurch, dass in meine ganze Rechnung ein Fehler eingeschlichen war, indem der Haupttheil der Störung der mittlern Bewegung mit falschem Zeichen genommen war. Heute habe ich nun alles redressirt, und nach den vorläufig leni calamo nur mit den kleinen Tafeln berechneten Normalelementen werden diese
\begin{center}\begingroup\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{lrrrrrr}
bei den 6 Längen & \(8''\) & \(1''\) & \(8''\) & \(0''\) & \(6''\) & \(5''\)\\
bei den 6 Breiten & \(2''\) & \(5''\) & \(6''\) & \(5''\) & \(17''\) & \(3''\)\\
\end{tabular}\endgroup\end{center}
abweichen. Die feinere Politur muss erst noch hinzukommen (die Breite der 5. Opposition war bekanntlich schlecht beobachtet, und ich traute ihr einen Fehler von \(30''\) zu). Die rein elliptischen Elemente, die am \textls[180]{besten} übereinstimmten, differirten
\begin{center}\begingroup\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{lrrrrrr}
in der Länge & \(-111''\) & \(+59''\) & \(+20''\) & \(+86''\) & \(+137''\) & \(-217''\)\\
in der Breite & \(-8''\) & \(-37''\) & \(0''\) & \(+25''\) & \(+29''\) & \(+83''.\)\\
\end{tabular}\endgroup\end{center}
\par
\noindent\hspace*{\parindent}Um Ihnen einige Ideen von den Störungen der Elemente zu geben, setze ich ein paar her:
\begin{center}\begingroup\scriptsize\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.2}
\begin{tabular}{lccccccc}
{\GaussWasy{87}}\ .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & 1803 & 1804 & 1805 & 1807 & 1808 & 1809 & 1811\\
\(\left.\begin{gathered}\text{Motus diurnus}\\\text{medius sider.}\end{gathered}\right\}\) & \(770''{,}721\) & \(770''{,}389\) & \(770''{,}133\) & \(770''{,}497\) & \(770''{,}154\) & \(768''{,}293\) & \(768''{,}860\)\\
\(\varphi\)\ .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & \(14^{0}12'47''\) & \(11'33''\) & \(10'59''\) & \(10'10''\) & \(8'10''\) & \(1'35''\) & \(13^{0}58'57''.\)\\
\end{tabular}\endgroup\end{center}
\par

\par\bigskip
\SourceLeaf{424}
\begin{center}
\pdfbookmark[2]{Gauss an Olbers, 13. December 1810}{orig-pallas-brief-18101213}
\textsc{Gauss} an \textsc{Olbers}, 13. December 1810.
\end{center}
\noindent\hspace*{\parindent}Meine beiden letzten Briefe haben sich mit dem Ihrigen gekreuzt. Ich habe seitdem meine Arbeit über die Störungen der Pallas durch Jupiter vollendet, und eine meine kühnste Erwartung übertreffende Übereinstimmung herausgebracht. Sehen Sie hier die Unterschiede:
\begin{center}\begingroup\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{lrrrrrr}
& 1803 & 1804 & 1805 & 1807 & 1808 & 1809\\
Mittl. Länge & \(+1''{,}3\) & \(-3''{,}8\) & \(+3''{,}9\) & \(-3''{,}3\) & \(+3''{,}2\) & \(-1''{,}4\)\\
Helioc. Breite & \(-1''{,}0\) & \(+4''{,}1\) & \(+6''{,}0\) & \(+3''{,}9\) & \(-16''\) & \(-3''{,}9.\)\\
\end{tabular}\endgroup\end{center}
\par
\noindent\hspace*{\parindent}Bei Berechnung der Störungen hatte ich die Elemente zum Grunde gelegt, die Sie auf den beiliegenden Blättern\HistoricalNoteEight{Band VI, S. 63.]} pag. [1971] als No. IV finden, ich habe angefangen, die ganze Rechnung nochmals zu wiederholen, indem ich den ganzen Zeitraum von 1803—1811 in sieben oder acht Perioden theile und in jeder besondere Elemente zu Grunde lege, wie sie meine erste Rechnung gegeben hat. Aber wie werden Sie mit mir erstaunen, wenn ich Ihnen sage, dass meine Ephemeride im Oct. der M. C., wenn ich mich auf die Resultate der Störungsrechnungen verlassen darf, jetzt über \(1^{0}\) falsch ist? Ich glaube zwar meiner Sache gewiss zu sein, doch bin ich, da die Rechnung so sehr weitläuftig ist, nicht eher ganz ruhig, als bis Pallas wiedergefunden ist, wozu ich jetzt mit Ungeduld günstiges Wetter wünsche. Sollten Sie in Bremen glücklicher sein, so sehen Sie sich auch wohl einmal danach um. Nach den gestörten Elementen sollte die AR den 19. Dec. um \(1^{0}10'\), den 10. Jan. um \(1^{0}40'\) kleiner, die südliche Declination um \(12'\,.\,.\,.\,10'\) grösser sein als in der Ephemeride. In der {\GaussWasy{86}} 1809 mit {\GaussWasy{88}} ist {\GaussGlyph{26B4}{GaussPallas.pdf}} gar zu sehr gestört. Bestätigt sich meine Rechnung auch hier zu meiner Zufriedenheit, so werde ich vielleicht Juno und Vesta auf eine ähnliche Art behandeln.
\par
\noindent\hspace*{\parindent}Die Abhandlung, wovon ich Ihnen hier die Anzeige beilege, wird bald gedruckt werden.\quad.\quad.\quad.\quad.\quad.
\par

\par\bigskip
\SourceLeaf{425}
\begin{center}
\pdfbookmark[2]{Olbers an Gauss, Bremen, 19. December 1810}{orig-pallas-brief-18101219}
\textsc{Olbers} an \textsc{Gauss}, Bremen, 19. December 1810.
\end{center}
\noindent\hspace*{\parindent}\{.\quad.\quad.\quad.\quad.\quad Ich hoffe bald, vielleicht noch diese Woche einen Anlass zu finden, an \textsc{Delambre} zu schreiben und werde, natürlich ohne Sie im geringsten zu compromittiren, zu erfahren suchen, ob nicht der Preistermin für die {\GaussGlyph{26B4}{GaussPallas.pdf}}-Perturbationen noch verlängert werden könne.\}
\par\Needspace{7\baselineskip}\bigskip
\begin{center}
\pdfbookmark[2]{Gauss an Schumacher, Göttingen, 6. Januar 1811}{orig-pallas-brief-18110106}
\textsc{Gauss} an \textsc{Schumacher}, Göttingen, 6. Januar 1811.
\end{center}
\noindent\hspace*{\parindent}.\quad.\quad.\quad.\quad.\quad Auf den Fall, dass das Pariser Institut die Pallasstörungen zum viertenmale zur Preisfrage aufgibt, bin ich nicht ganz abgeneigt, darauf zu reflectiren, da jetzt dieser Gegenstand auch an sich Interesse für mich erhalten hat. Ich zweifle aber, dass jenes geschehen wird. Da Sie dort den Moniteur selbst lesen, so bitte ich Sie, wenn Sie in diesen Tagen etwas darüber darin finden, es mir gütigst mitzutheilen.
\par\bigskip
\begin{center}
\pdfbookmark[2]{Olbers an Gauss, Bremen, 26. Januar 1811}{orig-pallas-brief-18110126}
\textsc{Olbers} an \textsc{Gauss}, Bremen, 26. Januar 1811.
\end{center}
\noindent\hspace*{\parindent}\{.\quad.\quad.\quad.\quad.\quad Mit dem grössten Vergnügen habe ich aus dem Moniteur gesehen, dass der Preis für die Perturbationen der Pallas von 6000 Franken bis zum 1. October 1816, doch in dem Masse prorogirt ist, dass er der ersten, während dieses Zeitraums einlaufenden Schrift, die den Absichten und Forderungen der Preisaufgeber entspricht, ertheilt werden soll. Nun zweifle ich nicht\quad.\quad.\quad., dass Sie nach Ihrer mir so erfreulichen Äusserung die vollständige Auflösung dieser Aufgabe unternehmen.\quad.\quad.\quad.\quad.\quad.\}
\par

\par\Needspace{7\baselineskip}\bigskip
\begin{center}
\pdfbookmark[2]{Schumacher an Gauss, Hamburg, 31. Junius 1811}{orig-pallas-brief-18110631}
\textsc{Schumacher} an \textsc{Gauss}, Hamburg, 31. Junius 1811.
\end{center}
\noindent\hspace*{\parindent}\{Erst jetzt habe ich den Moniteur vom 9. Junius 1811 zu sehen bekommen, und ich eile Ihnen, wenn Sie es noch nicht wissen, das Nähere über die Preise zu schreiben. Auf die Störungen der Pallas sind zwei Abhandlungen eingegangen, wovon die eine gar nicht beachtet wird, die andere aber grandes connaissances en analyse verrät, dennoch aber nicht Genüge gethan hat. Der Termin ist also noch 5 Jahr hinaus verlängert bis zum 1. \SourceLeaf{426}Junius 1816, und das Institut wird die erste in der Zeit einlaufende Abhandlung krönen, welche vollkommen den Bedingungen Genüge leistet. Der Preis ist noch derselbe, nemlich 6000 Francs.\}
\par

\par\Needspace{7\baselineskip}\bigskip
\begin{center}
\pdfbookmark[2]{Gauss an Olbers, Göttingen, 12. August 1811}{orig-pallas-brief-18110812}
\textsc{Gauss} an \textsc{Olbers}, Göttingen, 12. August 1811.
\end{center}
\noindent\hspace*{\parindent}. . . . .\quad Ich habe Ihnen . . . .\ nicht eher geschrieben, um doch noch Einiges über Ihre Pallas hinzusetzen zu können. Einiges, was Sie in einem der nächsten Stücke unserer Gel. Anz. finden werden\HistoricalNoteEight{Band VI, S. 327.]} (ich glaube vom 17. Aug.), übergehe ich, um nur etwas von den allgemeinen Perturbationsresultaten zu erwähnen. Ich habe die Störungen der Neigung und der Länge der Knotenlinie (als das am wenigsten mühsame) in der ersten Rechnung vollendet, auch erstere an den 7 Oppositionen (für welche meine frühern Arbeiten die Elemente geben) geprüft. Anfangs schlechte Übereinstimmung, bis ich fand, dass 2 Gleichungen das unrechte Zeichen hatten. Jetzt stimmen sie zu meiner Zufriedenheit überein. Mit der Prüfung des \(\AscendingNode\) werde ich auch in einigen Tagen fertig werden, dann will ich die Excentricität vornehmen, eine Arbeit von einem Monat etwa. Um Ihnen doch eine Idee von den Resultaten zu geben, füge ich die 40 Störungsgleichungen für die Neigung bei; ich habe bloss beibehalten, was über Eine Secunde ging; auch können vielleicht noch einige kleine Aequatiunculae, die von der 9 fachen und 10 fachen Jupiterslänge abhangen, dazu kommen\HistoricalNoteDouble{Hier folgen die S. 518 dieses Bandes gegebenen Glieder von \(\delta i\).]}.\quad . . . . .
\par
Die 80 Gleichungen für Inclination und \(\AscendingNode\) liessen sich in 40 für die Breite zusammenziehen, ich glaube aber nicht, dass etwas gewonnen wird, denn wenn man die Elemente selbst stören lässt, so kann man ohne Bedenken einerlei gestörte Elemente als mehrere Monate gültig ansehen, und braucht also alle Jahr nur einmal für 6 Elemente die Störungen zu berechnen (vielleicht zusammen etwa 300—400 Gleichungen); dahingegen, wenn man bei den Elementen bloss Secularänderungen anbringt und die periodischen bei Breite, Länge und Radius Vector (zusammen vielleicht gegen 200), diese in einem Jahre doch wohl wenigstens für 6 verschiedene Örter berechnet werden müssten, um interpoliren zu können. Doch kann man dies in der \SourceLeaf{427}Folge machen, wie man will, wenn nur erst alle Störungen \textls[180]{in irgend einer Form} da sind.
\par

\par\Needspace{7\baselineskip}\bigskip
\begin{center}
\pdfbookmark[2]{Olbers an Gauss, Bremen, 5. April 1812}{orig-pallas-brief-18120405}
\textsc{Olbers} an \textsc{Gauss}, Bremen, 5. April 1812.
\end{center}
\noindent\hspace*{\parindent}\{. . . . .\quad Ganz entzückt bin ich über die äusserst merkwürdigen Resultate, die Sie mir aus Ihren tiefsinnigen Untersuchungen über die Pallasbahn mittheilen. Allerdings halte auch ich Ihre Entdeckung, dass \(18\text{\GaussWasy{88}}\) genau \(=7\text{\GaussGlyph{26B4}{GaussPallas.pdf}}\) sei, für eine der merkwürdigsten, die seit langer Zeit im Sonnensystem gemacht worden ist. — Aber wie ist es mit der Ceres? Hat diese eine beträchtliche von \(18\text{\GaussWasy{88}}-7\text{\GaussGlyph{26B3}{GaussCeres.pdf}}\) abhängende Gleichung? Wird sich für diese und die übrigen kleinen Planeten nicht auch ähnliche Gleichungen von der Form \(m\text{\GaussWasy{88}}=n\text{\GaussGlyph{26B3}{GaussCeres.pdf}}\) u. s. w. finden lassen?\quad . . . . .\}
\par\Needspace{7\baselineskip}\bigskip
\begin{center}
\pdfbookmark[2]{Gauss an Bessel, Göttingen, 5. Mai 1812}{orig-pallas-brief-18120505}
\textsc{Gauss} an \textsc{Bessel}, Göttingen, 5. Mai 1812.
\end{center}
\noindent\hspace*{\parindent}. . . . .\ habe ich mich hauptsächlich mit den Pallasstörungen durch Jupiter beschäftigt. Sie werden darüber in Nr. 67 unserer Gelehrten Anzeigen einiges gelesen haben. Ihnen theile ich das merkwürdige daselbst in einer Chiffre niedergelegte Resultat gern mit, doch mit der Bitte, dass es vorerst \textls[180]{ganz unter uns beiden} bleibe. Es besteht darin, dass die mittlern Bewegungen von {\GaussWasy{88}} und {\GaussGlyph{26B4}{GaussPallas.pdf}} in dem \textls[180]{rationalen} Verhältniss \(7:18\) stehen, was sich durch die Einwirkung Jupiters immer \textls[180]{genau} wieder herstellt, wie die Rotationszeit unsers Mondes. Ich habe mit einer zweiten Berechnung der periodischen Störungen bereits einen Anfang gemacht.\quad . . . . .
\par\Needspace{7\baselineskip}\bigskip
\begin{center}
\pdfbookmark[2]{Olrers an Gauss, Paris, 12. Mai 1812}{orig-pallas-brief-18120512}
\textsc{Olrers} an \textsc{Gauss}, Paris, 12. Mai 1812.
\end{center}
\noindent\hspace*{\parindent}\{. . . . .\quad \textsc{Laplace} erkundigt sich sehr umständlich nach Ihnen und Ihrer Arbeit über die Pallas. Er scheint sehr neugierig auf Ihre Methode zu sein, von der ich ihm nichts sagen konnte, auch nichts sagen wollte. Sie können nicht glauben, wie enthusiastisch er und alle Andern . . . . .\ die Hoffnung aufnahmen, Sie . . . . .\ bei einer meiner künftigen Reisen nach Paris zur Begleitung bereden zu können.\quad . . . . .\}
\par

\par\Needspace{7\baselineskip}\bigskip
\begin{center}
\pdfbookmark[2]{Gauss an Olbers, Göttingen, 8. April 1813}{orig-pallas-brief-18130408}
\textsc{Gauss} an \textsc{Olbers}, Göttingen, 8. April 1813.
\end{center}
\SourceLeaf{428}\noindent\hspace*{\parindent}. . . . .\quad Mit den Pallasstörungen bin ich ziemlich vorgerückt; es fehlt jetzt nur noch ein Element, die Epoche. Beim Perihel sind (vom {\GaussWasy{88}} herrührend) 183 Gleichungen, die über \(0''{,}1\) betragen. Wenn die Epoche auch beseitigt ist, unternehme ich vielleicht noch wenigstens eine \textls[180]{Probe} von Tafeln; 800 Gleichungen schrecken freilich ab, aber der Umstand \(7\text{\GaussGlyph{26B4}{GaussPallas.pdf}}=18\text{\GaussWasy{88}}\) (quam proxime) erlaubt eine grosse Abkürzung. Inzwischen beendigt Hr. \textsc{Nicolai} wohl die Störungen durch {\GaussWasy{89}}, und vielleicht unternimmt ein anderer sehr geschickter Schüler von mir, Hr. \textsc{Encke}, die Störungen durch {\raisebox{-0.2ex}{\GaussWasy{26}}}. Erlaubt es Ihre Zeit, so helfen Sie doch auch nächstens die {\GaussGlyph{26B4}{GaussPallas.pdf}} aufsuchen.\quad . . . . .
\par\Needspace{7\baselineskip}\bigskip
\begin{center}
\pdfbookmark[2]{Gauss an Olbers, Göttingen, 2. Julius 1813}{orig-pallas-brief-18130702}
\textsc{Gauss} an \textsc{Olbers}, Göttingen, 2. Julius 1813.
\end{center}
\noindent\hspace*{\parindent}. . . . .\quad Die Störungen der Pallas durch Jupiter, so weit ich sie zu berechnen die Absicht hatte, sind jetzt zum grössten Theil vollendet. Von den numerischen Rechnungen für die bisherigen Oppositionen ist aber noch viel zurück.\quad . . . . .
\par

\par\Needspace{7\baselineskip}\bigskip
\begin{center}
\pdfbookmark[2]{Gauss an Olbers, Göttingen, 23. April 1814}{orig-pallas-brief-18140423}
\textsc{Gauss} an \textsc{Olbers}, Göttingen, 23. April 1814.
\end{center}
\noindent\hspace*{\parindent}. . . . .\quad Wie genau die 9 Pallas-Oppositionen mit meinen Störungsrechnungen übereinstimmen, habe ich Ihnen bereits geschrieben. Indess sind mir doch die Differenzen noch zu gross. Die Störungen durch Saturn und Mars können sie vielleicht noch etwas herunterbringen, aber nach einem gemachten Überschlage doch nicht sehr viel. Es scheint freilich etwas bedenklich, auf Resultate Gewicht zu legen, welche zu finden für jede Opposition gegen 1000 Gleichungen numerisch berechnet werden mussten. Da indessen diese 9000 Rechnungen alle doppelt gerechnet sind, und ich in die Berechnung der Gleichungen selbst die grösste Sorgfalt gelegt habe, so halte ich es für kaum zweifelhaft, dass meine Jupitersmasse noch eine Verbesserung nöthig hat. Den wahren Werth dieser Correction zu finden, müssen nothwendig erst die Störungen durch Saturn und Mars abgestreift werden; jene hat \textsc{Nicolai} beinahe fertig, diese habe ich angefangen. Indess habe ich doch der Ungeduld nicht widerstehen können, zu sehen, wie viel sich (noch ohne Rücksicht der {\GaussWasy{89}}- \SourceLeaf{429}und {\raisebox{-0.2ex}{\GaussWasy{26}}}-Störungen) jene Differenzen herunterbringen lassen, wenn die Jupitersmasse selbst als unbekannte Grösse behandelt wird. Mit grosser Überraschung fand ich, dass die Übereinstimmung dadurch \textls[180]{ganz ausserordentlich} gebessert wird. Sehen Sie hier die Längendifferenzen
\begin{center}
\begingroup\small\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}rrrrrrrrc@{}}
\multicolumn{9}{l}{mit der alten {\GaussWasy{88}}-Masse}\\[2pt]
\(-0''{,}5\)&\(-21''{,}0\)&\(-13''{,}2\)&\(+19''{,}6\)&\(-25''{,}2\)&\(+16''{,}6\)&\(+4''{,}5\)&\(-27''{,}7\)&—\\[4pt]
\multicolumn{9}{l}{mit der verbesserten}\\[2pt]
\(+3{,}5\)&\(-3{,}1\)&\(+2{,}3\)&\(-0{,}5\)&\(+1{,}3\)&\(-5{,}9\)&\(+1{,}9\)&\(-7{,}1\)&—
\end{tabular}\endgroup
\end{center}
\begin{center}
\begingroup\small\setlength{\tabcolsep}{2pt}
\begin{tabular}{@{}cccccccr@{}}
mittlerer&Fehler&ohne&Correction&der&Masse&. . . . . .&\(17''{,}3\)\\
»&»&mit&»&»&»&. . . . . .&\(4{,}3\).
\end{tabular}\endgroup
\end{center}
\par Ich nenne mittlern Fehler die Quadratwurzel aus dem mittlern Werth des Quadrats des Fehlers, d.\,i.\ aus der Summe der Quadrate mit der Anzahl dividirt. Die Summe der Quadrate ist
\begin{center}
\begin{tabular}{@{}lcr@{}}
ohne Correction&. . . . . .&2684\\
mit Correction&. . . . . .&167.
\end{tabular}
\end{center}
\par Auch die Breiten, die übrigens schon ohne die Correction recht gut harmonirten, stimmen mit derselben noch etwas besser unter einander:
\begin{center}
\begin{tabular}{@{}lcccr@{}}
[ohne Correction]&mittlerer&Fehler&. . . . . .&\(5''{,}5\)\\
{}[mit Correction]&»&»&. . . . . .&\(4{,}0\).
\end{tabular}
\end{center}
\par Die Verbesserung der Masse ist \(\frac{1}{43}\) der alten und zwar Vergrösserung. Freilich ist dies Resultat noch precär, aber ich vermuthe, dass sie doch, nachdem {\GaussWasy{89}} und {\raisebox{-0.2ex}{\GaussWasy{26}}} zugezogen sein werden, nicht kleiner als \(\frac{1}{60}\) sein wird. Wie ich höre, hat \textsc{Laplace} selbst in der IV. Ausgabe der Expos. (welche ich noch nicht gesehen habe) die alte Masse nach den Saturnbeobachtungen etwas vergrössert, obwohl nur sehr wenig, ich glaube die Pallas (zumal wenn erst noch mehrere Oppositionen benutzt werden können) muss hier zuverlässigere Resultate geben. Ich wünsche übrigens, dass obige Mittheilung noch unter uns bleibe. Die alte Bestimmung gründete sich bloss auf den 4. Jupiterstrabanten, dessen Abstand \textsc{Laplace} \(8'16''\) setzte; \textsc{Triesnecker} fand \(1\frac{1}{2}''\) mehr, und man müsste noch \(1\frac{1}{2}''\) mehr nehmen, um meine Masse zu finden.
\par

\par\Needspace{7\baselineskip}\bigskip
\begin{center}
\pdfbookmark[2]{Gauss an Bessel, Göttingen, 18. Mai 1814}{orig-pallas-brief-18140518}
\textsc{Gauss} an \textsc{Bessel}, Göttingen, 18. Mai 1814.
\end{center}
\SourceLeaf{430}\noindent\hspace*{\parindent}. . . . .\quad Die Störungen der Pallas durch Jupiter, so weit ich sie berechnen wollte, habe ich vollendet. Die 9 ersten Oppositionen lassen sich mit diesen Störungen allein schon ziemlich gut vereinigen, aber sonderbar genug noch \textls[180]{ungleich} besser, so dass die Fehler im \textls[180]{Durchschnitt} nur \(4''\text{—}5''\) gross werden, \(\BareRoot{\frac{\text{summa quadr. error.}}{\text{multitudo}}}\mathpunct{\raisebox{.45ex}{,}}\) wenn man die Jupitersmasse nicht unbedeutend vergrössert; besser wird sich hierüber urtheilen lassen, wenn erst die Saturnsstörungen mit zugezogen werden, die auch schon vollendet sind. Ich habe jetzt auch die Marsstörungen angefangen, die freilich zwar zahlreich aber fast alle sehr klein sind. Doch ist eine von \(10''\) dabei, die in Zukunft das beste Mittel zur Bestimmung der Marsmasse geben wird.\quad . . . . .
\par

\par\Needspace{7\baselineskip}\bigskip
\begin{center}
\pdfbookmark[2]{Gauss an Olbers, Göttingen, 15. Juni 1814}{orig-pallas-brief-18140615}
\textsc{Gauss} an \textsc{Olbers}, Göttingen, 15. Juni 1814.
\end{center}
\noindent\hspace*{\parindent}. . . . .\quad Mit der Pallas geht es wunderlich. \textsc{Nicolai} hat die numerische Berechnung der Saturnsstörungen für die 9 Oppositionen vollendet; aber die vorherige schöne Übereinstimmung wird dadurch etwas schlechter. Immer aber bleibt die Nothwendigkeit der Vergrösserung der Jupitersmasse entschieden, und wird noch etwas grösser, nemlich \(=\frac{1}{40}\mathpunct{\raisebox{.3ex}{.}}\) Ohne Verbesserung der Jupitersmasse wird die möglich beste Übereinstimmung der Längen wie folgt:
\begin{center}
\begingroup\small\setlength{\arraycolsep}{3pt}
\(\underbrace{\begin{array}{@{}rrrrrrrrr@{}}
-6''{,}7&-27''{,}7&-4''{,}2&+28''{,}7&+31''{,}0&-18''{,}7&-6''{,}5&-33''{,}3&+0''{,}1
\end{array}}\)\par
Summe der Quadrate . . . . . . 4110\par\smallskip
Mittlerer Fehler \(=\BareRoot{\frac{4110}{9}}=21''\).
\endgroup
\end{center}
\par Mit Vergrösserung der Jupitersmasse um \(\frac{1}{40}\) hingegen:
\begin{center}
\begingroup\small\setlength{\arraycolsep}{3pt}
\(\underbrace{\begin{array}{@{}rrrrrrrrr@{}}
-2''{,}3&-9''{,}8&+11''{,}3&+8''{,}5&+5''{,}1&-8''{,}8&-5''{,}7&-5''{,}7&+7''{,}4
\end{array}}\)\par
Summe der Quadrate \(=525\), die sich aber durch eine kleine Nachfeilung noch auf 503 herunterbringen lässt, so dass mittlerer Fehler \(=7''{,}5\) wird.
\endgroup
\end{center}
\par Die Breiten hingegen stimmen sehr schön und noch etwas besser, als vor Zuziehung der {\GaussWasy{89}}-Störungen, nemlich:
\begin{center}
\begingroup\small\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}rrrrrrrrr@{}}
\(+5''{,}8\)&\(-0''{,}1\)&\(-2''{,}0\)&\(-3''{,}2\)&\(-8''{,}5\)\footnotemark&\(-1''{,}7\)&\(-8''{,}2\)&\(+1''{,}2\)&\(-4''{,}3\).
\end{tabular}
\endgroup
\end{center}
\footnotetext{Die schlecht beobachtete {\GaussWasy{87}} in der Breite.}
\par\SourceLeaf{431}Ob bei den Längen vielleicht ein Fehler bei einem Elemente in Hrn. \textsc{Nicolais} Rechnung eingeschlichen ist, will ich nicht entscheiden; sonderbar ist es freilich, dass, wenn ich allen Störungen der Epoche das entgegengesetzte Zeichen gebe, die Übereinstimmung \textls[180]{weit} besser wird, und die Summe der Quadrate der Fehler nur etwa 200 beträgt; ich habe Hrn. \textsc{Nicolai} eine Methode angegeben, dies zu prüfen. Die Marsstörungen werde ich schwerlich früher als binnen \(\frac{1}{2}\) Jahr endigen, ob sie gleich sehr klein sind; mein Eigensinn ist einmal, sie so zu absolviren, dass nichts zu wünschen übrig bleibt.
\par

\par\Needspace{7\baselineskip}\bigskip
\begin{center}
\pdfbookmark[2]{Gauss an Olbers, Göttingen, 25. September 1814}{orig-pallas-brief-18140925}
\textsc{Gauss} an \textsc{Olbers}, Göttingen, 25. September 1814.
\end{center}
\noindent\hspace*{\parindent}. . . . .\quad Meine Beschäftigung mit den Pallasstörungen hat einige Zeit ganz geruht, ich werde aber bald wieder daran gehen, und das Theoretische davon ausarbeiten. Die bevorstehende Opposition scheint sich sehr gut anschliessen zu wollen. Ich bin neugierig, ob der Saturn, wenn diese Opposition dazu gekommen sein wird, noch immer die schöne Harmonie wieder etwas verdirbt.\quad . . . . .
\par

\par\Needspace{7\baselineskip}\bigskip
\begin{center}
\pdfbookmark[2]{Gauss an Olbers, Göttingen, 31. December 1814}{orig-pallas-brief-18141231}
\textsc{Gauss} an \textsc{Olbers}, Göttingen, 31. December 1814.
\end{center}
\noindent\hspace*{\parindent}. . . . .\quad Eine kurze Nachricht über die letzte Pallasopposition haben Sie wahrscheinlich in unsern Gel. Anz. gelesen. Ich habe seitdem die Elemente noch schärfer angepasst und finde folgende Unterschiede:
\begin{center}
\begingroup\small\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}lrrrr@{}}
&\multicolumn{2}{c}{Alte Jupitersmasse \(\left[\frac{1}{1067{,}09}\right]\)}&\multicolumn{2}{c}{Jupitersmasse um \(\frac{1}{64}\) vermehrt}\\[3pt]
&\multicolumn{1}{c}{Mittl. Länge}&\multicolumn{1}{c}{Hel. Br.}&\multicolumn{1}{c}{Mittl. Länge}&\multicolumn{1}{c}{Hel. Br.}\\
I.&\(-2''{,}6\)&\(-5''{,}1\)&\(+4''{,}4\)&\(-3''{,}0\)\\
II.&\(-11{,}2\)&\(-12{,}2\)&\(+1{,}8\)&\(-8{,}5\)\\
III.&\(-17{,}3\)&\(-0{,}5\)&\(-5{,}9\)&\(-3{,}3\)\\
IV.&\(+3{,}2\)&\(-6{,}7\)&\(-10{,}8\)&\(-6{,}1\)\\
V.&\(+22{,}8\)&\(+9{,}0\)&\(+3{,}3\)&\(+11{,}5\)\\
VI.&\(+23{,}8\)&\(-3{,}4\)&\(+1{,}1\)&\(-0{,}5\)\\
VII.&\(+16{,}8\)&\(-7{,}2\)&\(+13{,}2\)&\(-5{,}4\)\\
VIII.&\(-17{,}9\)&\(+4{,}5\)&\(-1{,}2\)&\(+2{,}2\)\\
IX.&\(-9{,}6\)&\(-0{,}1\)&\(-4{,}0\)&\(-0{,}7\)\\
X.&\(-7{,}7\)&\(+2{,}2\)&\(-2{,}0\)&\(+5{,}5\)\\
Summa Quadr.&2284&391&381&325.
\end{tabular}
\endgroup
\end{center}
\par\SourceLeaf{432}Hiebei liegen aber nur die Jupitersstörungen nach derjenigen Rechnung, die ich die \textls[180]{specielle} nenne (von einem Jahre zum andern durch mechanische Quadratur fortgesetzt) [zum Grunde]. Die Berechnung nach meinen allgemeinen Formeln, sowie die der Saturnsstörungen, ist noch nicht vollendet. Darüber gehen jedesmal einige Monate hin. Ich werde nun bald meine Methode ausarbeiten und auf eine oder andere Art bekannt machen, um endlich dieser zwar durch guten Erfolg belohnten, aber an sich gar zu lästigen Arbeit quitt zu werden.
\par

\par\Needspace{7\baselineskip}\bigskip
\begin{center}
\pdfbookmark[2]{Olbers an Gauss, Bremen, 25. Januar 1815}{orig-pallas-brief-18150125}
\textsc{Olbers} an \textsc{Gauss}, Bremen, 25. Januar 1815.
\end{center}
\noindent\hspace*{\parindent}\{. . . . .\quad Hat sich der Contrast, da die Saturnsstörungen die nach Ihrer letzten Mittheilung wieder so vortreffliche Harmonie unter den Pallas-Oppositionen bei etwas vermehrter Jupitersmasse zu verwirren schienen, aufgeklärt? — Ich hoffe doch . . . . . Sie werden Ihre Methode dem Pariser Institut mittheilen. Nur Ihretwegen hat man den Preis so lange offen gelassen. Von Paris höre ich jetzt nichts.\quad . . . . .\}
\par

\par\Needspace{7\baselineskip}\bigskip
\begin{center}
\pdfbookmark[2]{Gauss an Olbers, Göttingen, 8. Januar 1816}{orig-pallas-brief-18160108}
\textsc{Gauss} an \textsc{Olbers}, Göttingen, 8. Januar 1816.
\end{center}
\noindent\hspace*{\parindent}. . . . .\quad Sollte der {\GaussGlyph{26B4}{GaussPallas.pdf}}-Preis nunmehro ausgegeben oder zurückgenommen sein, so würde ich meine Theorie nunmehro entweder stückweise in den Comm. oder auch in einer besondern Schrift herauszugeben denken.\quad . . . . .
\par

\par\Needspace{7\baselineskip}\bigskip
\begin{center}
\pdfbookmark[2]{Gauss an Olbers, Göttingen, 16. Februar 1816}{orig-pallas-brief-18160216}
\textsc{Gauss} an \textsc{Olbers}, Göttingen, 16. Februar 1816.
\end{center}
\noindent\hspace*{\parindent}. . . . .\quad Für Ihre Anzeigen aus der Conn. des tems 1818 bin ich Ihnen sehr verpflichtet. \textsc{Laplaces} Berechnung über die Zuverlässigkeit der Jupitersmasse lasse ich auf sich beruhen, da sie von seiner Störungstheorie abhängt, bei welcher die Genauigkeit der Resultate precär ist. Die neuen Planeten werden uns in Zukunft die Jupitersmasse am genauesten kennen lehren; nach Jahrhunderten werden auch der \textsc{Halley}sche und Ihr Comet beitragen.\quad . . . . .
\par

\par\Needspace{7\baselineskip}\bigskip
\begin{center}
\pdfbookmark[2]{Olbers an Gauss, Bremen, 7. März 1816}{orig-pallas-brief-18160307}
\textsc{Olbers} an \textsc{Gauss}, Bremen, 7. März 1816.
\end{center}
\noindent\hspace*{\parindent}\SourceLeaf{433}\{. . . . .\quad Jetzt eile ich nur, Ihnen wegen der Preisaufgabe zu Paris, wenn Sie es etwa noch nicht erfahren haben sollten, das Nähere zu melden. Der Ausspruch über den Preis wegen der Perturbationen der Planeten, namentlich der Pallas, ist wieder bis zum Jahr 1817 vertagt worden. Doch müssen die Schriften vor dem 1. October 1816 eingesandt sein.
\par Die Preisfrage war: »Die Theorie der Planeten, deren Excentricität und Neigung zu gross sind, als dass wir im Stande wären, ihre Störungen nach den schon bekannten Methoden genau zu berechnen.« Die Klasse verlangt keine numerische Anwendung, sondern nur analytische Formeln, aber so eingerichtet, dass ein geschickter Rechner fähig sei, sie mit Sicherheit entweder auf den Planeten Pallas, oder auf einen andern der neu entdeckten oder noch zu entdeckenden Planeten anzuwenden. — Es waren nur zwei Abhandlungen eingelaufen, deren Verfasser aber die ausgesprochene Absicht der Klasse in der Preis-Ankündigung nicht genug berücksichtigt haben. Beide (besonders der eine) haben noch zu mancherlei analytische Entwickelungen vorbeigelassen, die die Mathematiker noch erst machen müssten, um sie in den Stand zu setzen, die Auflösung des Problems, die sie gegeben haben, verstehen und beurtheilen zu können. Sie haben es zu sehr versäumt, sich bis zu dem Standpunkte des Calculators herabzulassen, der nun wünschen sollte, Tafeln für die Pallas oder irgend einen andern Planeten zu bilden. Die Nachträge, die sie zu verschiedenen Zeiten eingeschickt haben, sind weit entfernt, alle diese Schwierigkeiten zu heben. Da die Klasse aus diesen Nachträgen und aus den eingeschickten Noten der anonymen Verfasser ersehen hat, dass sie nicht Zeit hatten, sich in alle die nothwendigen Entwickelungen einzulassen, und zugleich in Erwägung zieht, dass auch vielleicht andere Mathematiker, die die Fähigkeit und Geschicklichkeit besitzen, diesen schwierigen Gegenstand zu behandeln, aus derselben Ursache abgehalten worden sind, als Preisbewerber aufzutreten, so hat sie die Preisaustheilung noch bis Januar 1817 ausgesetzt. — Der Preis ist doppelt, eine goldene Medaille, 6000 Francs werth.\quad\mbox{. . . . .\}}
\par

\par\SourceLeaf{434}\Needspace{7\baselineskip}\bigskip
\begin{center}
\pdfbookmark[2]{Gauss an Olbers, Göttingen, 24. Julius 1816}{orig-pallas-brief-18160724}
\textsc{Gauss} an \textsc{Olbers}, Göttingen, 24. Julius 1816.
\end{center}
\noindent\hspace*{\parindent}. . . . .\quad Die heurige Pallas-Opposition [XI.] verträgt sich noch immer sehr gut mit meiner Theorie und bestätigt die Nothwendigkeit einer Vergrösserung der Jupitersmasse. Ich finde jetzt \(\frac{\text{\GaussActual{2609}{\ensuremath{\odot}}}}{\text{\GaussWasy{88}}}=1050\) und die wahrscheinliche Ungewissheit dieser Zahl sehr nahe \(=1\); \textsc{Laplace} findet aus der Saturnsbewegung 1070 mit einer etwas grössern Ungewissheit; dieser Unterschied ist also ganz enorm; allein ich glaube nicht, dass man daraus berechtigt ist, auf eine verschiedene affinitas chemica zu schliessen, da \textsc{Laplaces} Resultat sich auf \textls[180]{seine} Saturnstheorie gründet, die nach einer Methode entwickelt ist, deren Zulänglichkeit bezweifelt werden kann. \textls[180]{Meine} Bestimmung der Jupitersmasse wünsche ich übrigens noch nicht bekannt zu sehen. Jede neu hinzugekommene Pallasopposition wird die Genauigkeit vergrössern. Freilich ungeheure Arbeit, da die Rechnung in 14 Tagen für Eine Opposition sich nicht machen lässt. Sehr neugierig bin ich darauf, was für Resultate Juno demnächst geben wird.\quad . . . . .
\par

\par\Needspace{7\baselineskip}\bigskip
\begin{center}
\pdfbookmark[2]{Gauss an Olbers, Göttingen, 15. Februar 1817}{orig-pallas-brief-18170215}
\textsc{Gauss} an \textsc{Olbers}, Göttingen, 15. Februar 1817.
\end{center}
\noindent\hspace*{\parindent}. . . . .\quad Auch habe ich angefangen, für die Pallasstörungen eine Hülfstafel zu berechnen, eine Arbeit von ca. \(\frac{1}{2}\) Million Ziffern, und die ich ohne die thätige Beihülfe einiger jungen Leute, besonders des Hrn. \textsc{Westphal}, garnicht hätte unternehmen können. Mehr als die Hälfte ist schon fertig. Wenn die Tafel ganz vollendet ist, werde ich noch einmal alle Oppositionen auf das sorgfältigste berechnen und dabei auch die Beobachtungen von 1802, die bisher gar nicht mit angewandt waren, zuziehen. Die Anwendung der Wahrscheinlichkeitstheorie gibt \textls[180]{meiner} Bestimmung der {\GaussWasy{88}}-Masse schon jetzt \textls[180]{dieselbe} Zuverlässigkeit, welche die \textsc{Bouvard}sche nach \textsc{Laplaces} Rechnung hat. Die letzte Opposition ist dabei noch nicht einmal zugezogen, sie wird den Werth nur sehr wenig ändern, aber die Zuverlässigkeit bedeutend vergrössern. Noch mehr wird die nächste {\GaussWasy{87}} leisten. Suchen Sie doch auch die {\GaussGlyph{26B4}{GaussPallas.pdf}} so bald wie möglich auf.\quad . . . . .
\par

\par\SourceLeaf{435}\Needspace{7\baselineskip}\bigskip
\begin{center}
\pdfbookmark[2]{Gauss an Olbers, Göttingen, 2. December 1817}{orig-pallas-brief-18171202}
\textsc{Gauss} an \textsc{Olbers}, Göttingen, 2. December 1817.
\end{center}
\noindent\hspace*{\parindent}. . . . .\quad Ich glaube, Ihnen schon einigemale von der Tafel für die Erleichterung der Berechnung des jedesmaligen Betrags der Pallasstörungen geschrieben zu haben. Seitdem ich die Beihülfe des Hrn. \textsc{Westphal} dabei entbehrte, habe ich an dem noch fehlenden Theil derselben nur langsam arbeiten mögen, seit einiger Zeit ist sie jedoch vollendet. Ich habe es nun für nöthig gehalten, die sämmtlichen bisher beobachteten 12 Gegenscheine von neuem mit Hülfe dieser Tafel mit Normalelementen zu vergleichen, die daraus entspringenden 23 Bedingungsgleichungen (in Einem Gegenschein taugt die Breite nichts, da bloss \textsc{David} sehr schlechte Declinationen beobachtete, No. V. von 1808) zu entwickeln und die 7 Correctionen (die der {\GaussWasy{88}}-Masse eingeschlossen) daraus zu bestimmen. Diese mühsame Arbeit habe ich jetzt vorläufig (mit Vorbehalt einer kleinen Nachfeilung) vollendet. Die Übereinstimmung ist in der That zu bewundern, um so mehr, da ich die Saturnsstörungen nicht zugezogen habe, die Hr. \textsc{Nicolai} berechnet hat, und die die Übereinstimmung merklich \textls[180]{schlechter} machen würden. Die Correction der Jupitersmasse \((+\frac{1}{46})\) bestätigt sich nun immer mehr, die Summe der Quadrate der 12 Längenunterschiede, welche ohne diese Verbesserung nicht unter \(4064''\) heruntergebracht werden könnte, wird mit derselben bis auf \(241''\) gebracht, und nach meiner Wahrscheinlichkeitstheorie ist jetzt die Bestimmung der Jupitersmasse aus den Pallasstörungen etwa dreimal so genau, als aus den Saturnsbeobachtungen, aus denen bekanntlich \textsc{Laplace} ein mit dem meinigen in Widerspruch stehendes Resultat abgeleitet hat. Die Zuziehung der \textsc{Nicolai}schen Störungen vom Saturn würde übrigens die Correction der Jupitersmasse nicht abändern. Sehen Sie hier die übriggebliebenen Differenzen:
\begin{center}
\begingroup\small\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}lr r r r r@{}}
&&\multicolumn{1}{c}{Heliocentr.}&\multicolumn{1}{c}{Geocentr.}&\multicolumn{2}{c}{Differenz nach \textsc{Carlinis}}\\
&&\multicolumn{1}{c}{Länge}&\multicolumn{1}{c}{Breite}&\multicolumn{2}{c}{Bestimmung der Oppositionen}\\[3pt]
I.&1803&\(+0''{,}8\)&\(-1''{,}2\)&\(-5''{,}2\)&\(-30''{,}2\)\\
II.&1804&\(+4{,}0\)&\(-11{,}8\)&\(+4{,}5\)&\(-9{,}8\)\\
III.&1805&\(-2{,}1\)&\(-3{,}8\)&\(-3{,}7\)&\(+3{,}9\)\\
IV.&1807&\(-4{,}6\)&\(-2{,}3\)&\(+1{,}1\)&\(-4{,}5\)\\
V.&1808&\(-5{,}0\)&\(-16{,}5\mathpunct{::}\)&&
\end{tabular}
\endgroup
\end{center}
\SourceLeaf{436}
\begin{center}
\begingroup\small\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}lr r r r r@{}}
&&\multicolumn{1}{c}{Heliocentr.}&\multicolumn{1}{c}{Geocentr.}&\multicolumn{2}{c}{Differenz nach \textsc{Carlinis}}\\
&&\multicolumn{1}{c}{Länge}&\multicolumn{1}{c}{Breite}&\multicolumn{2}{c}{Bestimmung der Oppositionen}\\[3pt]
VI.&1809&\(+0''{,}7\)&\(-5''{,}1\)&&\\
VII.&1811&\(+2{,}4\)&\(-6{,}6\)&\(+2{,}9\)&\(+6{,}0\)\\
VIII.&1812&\(+10{,}7\)&\(+4{,}8\)&&\\
IX.&1813&\(-0{,}7\mathpunct{\raisebox{1ex}{.}}\)&\(-0{,}8\)&&\\
X.&1814&\(+1{,}8\)&\(-1{,}1\)&&\\
XI.&1816&\(-2{,}7\)&\(-8{,}5\)&&\\
XII.&1817&\(-6{,}5\)&\(+5{,}0\)&&
\end{tabular}
\endgroup
\end{center}
\par Diese Unterschiede sind um so unbedeutender, da die Bestimmung mehrerer Oppositionen von andern Astronomen, z. B. \textsc{Carlini}, öfters von der meinigen mehr abweicht, als die obigen Differenzen betragen, Da l’appétit vient en mangeant, so denke ich die Oppositionen II und VIII noch einmal aus den Beobachtungen mit Zuziehung meiner osculirenden Elemente berechnen zu lassen. Auch die Beobachtungen von 1802 denke ich noch discutiren zu lassen. Die Längen stimmen jetzt noch besser als die Breiten, was nicht zu verwundern ist, da jene heliocentrisch, diese geocentrisch sind.
\par

\par\Needspace{7\baselineskip}\bigskip
\begin{center}
\pdfbookmark[2]{Gauss an Encke, Göttingen, 25. März 1818}{orig-pallas-brief-18180325}
\textsc{Gauss} an \textsc{Encke}, Göttingen, 25. März 1818.
\end{center}
\noindent\hspace*{\parindent}. . . . .\quad Ihre so oft erprobte Bereitwilligkeit, mir durch Ihre grosse Rechnungsfertigkeit Gefälligkeit zu erweisen, wage ich abermals in Anspruch zu nehmen, hoffend, dass der Gegenstand auch für Sie selbst nicht ohne Interesse sein werde. Meine Tafel für die Störungen der Pallas ist nunmehro ganz vollendet, ihre Bequemlichkeit lässt mir nichts zu wünschen übrig. Ich habe die sämmtlichen bisher beobachteten 12 Oppositionen von 1803 . . . . 1817 von neuem mit Hülfe der Tafel mit den Elementen verglichen, diese nachgefeilt und eine herrliche Übereinstimmung erreicht. Hiebei sind nun die so zahlreichen Beobachtungen von 1802, die aber erst nach der Opposition anfingen, gar nicht genutzt, und ich wäre sehr begierig zu wissen, welche Übereinstimmung meine Elemente in jenem Jahrgange geben; vielleicht wäre es doch thunlich, die Opposition daraus zu erhalten, da die Vergleichung mit Elementen geschehen kann, die der Wahrheit so nahe kommen müssen, dass \SourceLeaf{437}auch etwas entferntere Beobachtungen gebraucht werden dürften. Möchten Sie also nicht die Güte haben:
\begin{quote}
»die scharfe Vergleichung der sämmtlichen Meridianbeobachtungen\\
»der Pallas vom April und Mai 1802 mit den osculirenden Elementen\\
»zu übernehmen?«
\end{quote}
\par Die Elemente selbst sind zufolge meiner Tafeln folgende, wobei Knoten und Perihel sich auf das mittlere Äquinoctium von der Epoche beziehen und als siderisch ruhend zu betrachten sind:
\begin{center}
\begingroup\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lr@{}}
\multicolumn{2}{c}{1802 April 19,49214 Göttinger Zeit}\\[3pt]
Mittlere Länge . . . . . . . . . . . . . .&\(166^0\;44'\;30''{,}43\)\\
Sonnennähe . . . . . . . . . . . . . . . . .&\(121\;12\;17{,}28\)\\
Aufsteigender Knoten . . . . . . . .&\(172\;27\;35{,}19\)\\
Excentricitätswinkel . . . . . . . . . .&\(14\;13\;27{,}83\)\\
Neigung der Bahn . . . . . . . . . . .&\(34\;37\;47{,}88\)\\
Tägl. mittl. tropische Bew. . . . .&\(770''{,}47396\)\\
Logarithm der halben Axe . . . .&\(0{,}442\,2173.\)
\end{tabular}
\endgroup
\end{center}
\noindent Die Epoche der Länge mögen Sie erst so corrigiren, dass\quad . . . . .
\par

\par\Needspace{7\baselineskip}\bigskip
\begin{center}
\pdfbookmark[2]{Gauss an Olbers, Göttingen, 31. März 1818}{orig-pallas-brief-18180331}
\textsc{Gauss} an \textsc{Olbers}, Göttingen, 31. März 1818.
\end{center}
\noindent\hspace*{\parindent}. . . . .\quad Da meine Tafeln [der Störungen], welche Pallas abseiten des Jupiter erleidet, jetzt ganz vollendet und die Elemente allen 12 bisherigen Oppositionen möglichst genau angepasst sind, so habe ich Hrn. \textsc{Encke} ersucht, sämmtliche Beobachtungen von 1802 nach diesen Elementen zu berechnen. Obgleich Sie den Planeten erst etwas nach der Opposition entdeckten, so wird sich jetzt, da die Elemente so scharf bestimmt sind, jene doch vielleicht noch aus den Beobachtungen ableiten lassen.\quad . . . . .
\par

\par\Needspace{7\baselineskip}\bigskip
\begin{center}
\pdfbookmark[2]{Gauss an Schumacher, Göttingen, 17. März 1822}{orig-pallas-brief-18220317}
\textsc{Gauss} an \textsc{Schumacher}, Göttingen, 17. März 1822.
\end{center}
\noindent\hspace*{\parindent}. . . . .\quad Was die Pallastafeln betrifft und die letzten Elemente, so sind alle darauf Bezug habenden Papiere so vereinzelt, dass es mir jetzt platterdings unmöglich ist, mich gleich wieder so hineinzustudiren, dass ich zur \SourceLeaf{438}zuverlässigen Berechnung Anleitung geben könnte. Falls nicht noch etwas dazwischen kommt, was dieses Jahr die Fortsetzung meiner Messungen suspendirt oder verhindert, so müssen die Astronomen sich diesmal helfen so gut sie können.\quad . . . . .
\par

\par\Needspace{7\baselineskip}\bigskip
\begin{center}
\pdfbookmark[2]{Gauss an Gerling, Göttingen, 8. Februar 1834}{orig-pallas-brief-18340208}
\textsc{Gauss} an \textsc{Gerling}, Göttingen, 8. Februar 1834.
\end{center}
\noindent\hspace*{\parindent}. . . . .\quad Ich habe dieser Tage (nach mehrjähriger Unterbrechung) die der Opposition nahe Pallas zu beobachten angefangen, wo \textsc{Enckes} Ephemeride etwa 5 Min. fehlt. Es ist mir dabei ein schmerzlicher Gedanke, dass meine vor mehr als 20 Jahren gemachte Arbeit über die Pallasstörungen ohne Fortsetzung, Entwickelung und Bekanntmachung bisher hat bleiben müssen, auch wahrscheinlich wie vieles Andere einst mit mir untergehen wird. Sie glauben nicht, wie schwer es mir durch so vielfache Zersplitterung der Zeit so wie unter dem Druck so mancher Verhältnisse wird, eine wissenschaftliche Arbeit durchzuführen.\quad . . . . .
\par

\par\Needspace{7\baselineskip}\bigskip
\begin{center}
\pdfbookmark[2]{Encke an Gauss, Berlin, 4. October 1834}{orig-pallas-brief-18341004}
\textsc{Encke} an \textsc{Gauss}, Berlin, 4. October 1834.
\end{center}
\noindent\hspace*{\parindent}\{. . . . .\quad Die Methode der partiellen Störungen, welche Sie mir im Jahr 1811 vorzutragen die Güte hatten, hatten Sie mir damals unter der Äusserung mitgetheilt, dass Sie sie nicht verbreitet zu sehen wünschten, da Sie selbst etwas darüber mittheilen wollten. Ich habe sie seitdem beständig angewandt und bin jetzt durch das Jahrbuch genöthigt, sie auf die vier kleinen Planeten und ausserdem noch auf den Cometen von kurzer Umlaufszeit fortwährend anzuwenden. \textsc{Heiligensteins} Tod hat es auch für die Ceres nothwendig gemacht, was in diesen Ferien geschehen ist. Indessen sehe ich voraus, dass es mir in Zukunft allein nicht mehr möglich sein wird, und dass, selbst wenn ein oder der andere Ihrer Schüler einen oder den andern Planeten übernehmen wollte, mir damit nicht geholfen sein würde, weil ich höchst wahrscheinlich selbst die Arbeiten über den Cometen einem Andern zu übertragen genöthigt sein werde. Ich möchte Sie deswegen ersuchen, mir zu erlauben, diese Mittheilung Ihrer Methoden Jedem machen zu dürfen, dem ich eine solche Arbeit anvertraue, da ohne die freie Mittheilung eine Hülfe nicht möglich ist und noch mehr würden Sie mich beglücken, wenn Sie mir erlauben wollten, etwa in einem Anhange des Jahrbuchs die Methode ausführlich vorzutragen.\quad\mbox{. . . . .\}}
\par

\par\Needspace{7\baselineskip}\bigskip
\begin{center}
\SourceLeaf{439}
\pdfbookmark[2]{Gauss an Encke, Göttingen, 13. October 1834}{orig-pallas-brief-18341013}
\textsc{Gauss} an \textsc{Encke}, Göttingen, 13. October 1834.
\end{center}
\noindent\hspace*{\parindent}. . . . .\quad Was endlich meine Methode der speciellen Perturbationsrechnung anlangt, so lasse ich mir gern gefallen, dass Sie solche öffentlich bekannt machen\HistoricalNoteEight{Vgl. die Aufsätze von \textsc{Encke} in den Berliner Astronomischen Jahrbüchern für 1837 und 1838, speciell die Anmerkung im erstern, S. 251.]}, da ich vorerst noch nicht weiss, wann oder ob ich selbst dazu kommen könnte und durch jenes Expedienz jedenfalls der sonst vielleicht zu besorgende indiscrete Missbrauch der Privat-Mittheilung an andere von selbst wegfällt. Meine Zahlen für die frühern Pallasoppositionen werde ich Ihnen aufsuchen, sowie die Beträge der entsprechenden Elementenstörungen: seit langer Zeit sind aber die darauf bezüglichen Papiere mir nicht durch die Hände gegangen.\quad\mbox{. . . . .}
\par

\par\Needspace{7\baselineskip}\bigskip
\begin{center}
\pdfbookmark[2]{Hansen an Gauss, Gotha, 7. Februar 1843}{orig-pallas-brief-18430207}
\textsc{Hansen} an \textsc{Gauss}, Gotha, 7. Februar 1843.
\end{center}
\noindent\hspace*{\parindent}\{Es gereicht mir zu besonderm Vergnügen Ihnen mit der heutigen Post das Résumé einer Abhandlung übersenden zu können, worin ich ein Verfahren beschrieben habe, um die absoluten Störungen (d. h. die Störungen für die unbestimmte Zeit \(t\)) der Himmelskörper zu berechnen, die sich in Bahnen von beliebiger elliptischer Excentricität und Neigung bewegen. Bekanntlich ist dies eine bis jetzt unaufgelöste Aufgabe, und eine Aufgabe, von welcher man hie und da die Möglichkeit der Auflösung bezweifelt hat. Erstes Beispiel der Anwendung meines Verfahrens ist die Berechnung der Störungen, die der \textsc{Encke}sche Comet vom Saturn erleidet; andere Beispiele werde ich in der Abhandlung selbst, die zum Druck fertig ist, geben. Das Verfahren ist nicht bloss auf Bahnen von grosser Excentricität anwendbar, sondern die Excentricität der Ellipse kann beliebig sein. Namentlich ist die Berechnung der Störungen, die die Pallas vom Jupiter erleidet, nach meinem Verfahren sehr leicht, und diese Störungen werden aus einer mässig grossen Anzahl von Gliedern bestehen, aus einer geringern Anzahl wie die Mondstörungen. Ich habe also hiemit eine anwendbare Auflösung der Aufgabe gegeben, die die Pariser Academie im Jahr 1811 mit doppeltem Preise aufstellte.
\par\SourceLeaf{440}Sie werden in dem Résumé bloss die Darlegung des Verfahrens für den Fall finden, wo der Radius Vector des Cometen kleiner ist wie der des Planeten; der entgegengesetzte Fall ist darin nur kurz angedeutet, aber Sie werden sogleich sehen, wie ich in diesem Falle verfahre.
\par Ich habe schon vor einer Reihe von Jahren ein Verfahren gefunden um die Reihenentwickelung der Störungsfunction durch Hülfe von elliptischen Transcendenten auszuführen. Ich brauche dazu ausser einigen leicht zu findenden Theoremas, und denjenigen die Sie in Ihrer berühmten »Determinatio attractionis etc.« betitelten Abhandlung gegeben haben, das Integral
\[
\frac{1}{2\pi}\int\frac{\alpha+\alpha'\cos T+\alpha''\sin T}{\gamma+\gamma'\cos T+\gamma''\sin T}\frac{\mathrm{d}T}{\BareRoot{(mm\cos T^2+nn\sin T^2)}}\mathpunct{\raisebox{.45ex}{,}}
\]
welches in den Schriften über die elliptischen Transcendenten nicht vorkommt. (Die Bezeichnungen sind die Ihrer angeführten Abhandlung.) Für die Berechnung dieses Integrals habe ich folgende Vorschriften gefunden. Man mache
\[
\begin{gathered}
\alpha''\gamma''=p,\quad(\alpha'\gamma''+\alpha''\gamma')=q,\quad\alpha'\gamma'=r;\\
1+\gamma''\gamma''=p_1,\quad2\gamma'\gamma''=q_1,\quad1+\gamma'\gamma'=r_1,
\end{gathered}
\]
ferner
\[
\begin{aligned}
p'&=2m'm'(p_1r+pr_1)\\
q'&=m'q(mr_1-np_1)+m'q_1(mr-np)\\
r'&=(np+mr)(np_1+mr_1)-n'n'qq_1\\
p_1'&=4m'm'p_1r_1\\
q_1'&=2m'q_1(mr_1-np_1)\\
r_1'&=(np_1+mr_1)^2-n'n'q_1q_1.
\end{aligned}
\]
\par Sind hieraus \(p',\ q',\ r',\ p_1',\ q_1',\ r_1'\) gefunden, so berechne man durch dieselben 6 Ausdrücke mit Zugrundelegung dieser Grössen, die Grössen \(p'',\ q'',\ r'',\ p_1'',\ q_1'',\ r_1''\) und so fort. Diese Grössen convergiren aber sehr rasch nach den Grenzen
\[
p_1^{(\nu)}=r_1^{(\nu)},\quad q_1^{(\nu)}=0,\quad p^{(\nu)}=r^{(\nu)},\quad q^{(\nu)}=0
\]
und wenn diese Grenzen erreicht sind, ist der Werth des obigen Integrals
\[
=\frac{p^{(\nu)}}{p_1^{(\nu)}\mu}\mathpunct{\raisebox{.45ex}{,}}
\]
wo \(\mu\) das medium arithmetico-geometricum aus \(m\) und \(n\) ist. In allen Fällen, \SourceLeaf{441}in welchen ich die vorstehenden Formeln bereits angewandt habe, ist die Convergenz der obigen Grössen zur gemeinschaftlichen Grenze eben so stark, wie die der Grössen \(m\) und \(n\) zu ihrer Grenze \(\mu\). Ich erlaube mir ein aus der Natur entlehntes Beispiel hier anzuführen. Es fand sich
\[
\begin{array}{r@{\,}c@{\,}l@{\quad}r@{\,}c@{\,}l@{\quad}r@{\,}c@{\,}l}
\log m&=&0{,}016\,3851&\log p&=&0{,}368\,2319_n&\log p_1&=&0{,}460\,6912\\
\log n&=&9{,}548\,7463&\log q&=&8{,}438\,7296&\log q_1&=&8{,}821\,2120_n\\
&&&\log r&=&6{,}374\,0322&\log r_1&=&0{,}000\,2522
\end{array}
\]
und hieraus ergab sich
\[
\begin{array}{r@{\,}c@{\,}l@{\quad}r@{\,}c@{\,}l@{\quad}r@{\,}c@{\,}l}
\log m'&=&9{,}842\,6840&\log p'&=&0{,}354\,7552_n&\log p_1'&=&0{,}748\,3714\\
\log n'&=&9{,}782\,5657&\log q'&=&8{,}57727_n&\log q_1'&=&7{,}19751_n\\
&&&\log r'&=&0{,}230\,7606_n&\log r_1'&=&0{,}627\,9994\\\cline{2-3}\cline{5-6}\cline{8-9}
\log m''&=&9{,}813\,6642&\log p''&=&1{,}210\,3355_n&\log p_1''&=&1{,}605\,7592\\
\log n''&=&9{,}812\,6249&\log q''&=&8{,}02648&\log q_1''&=&6{,}95555\\
&&&\log r''&=&1{,}210\,4711_n&\log r_1''&=&1{,}605\,7688\\\cline{2-3}\cline{5-6}\cline{8-9}
\log m'''&=&9{,}813\,1448&\log p'''&=&3{,}044\,5167_n&\log p_1'''&=&3{,}439\,8774\\
\log n'''&=&9{,}813\,1446&\log q'''&=&\text{—}&\log q_1'''&=&5{,}899\\
&&&\log r'''&=&3{,}044\,5171_n&\log r_1'''&=&3{,}439\,8776
\end{array}
\]
so dass man entschieden mit \(p'''\) ausreicht, und schon bei \(p''\) die Rechnung hätte schliessen können, denn \(p'''\) und \(p_1'''\) gibt den Logarithmus des Integrals
\[
=9{,}791\,4947_n
\]
und \(p''\) und \(p_1''\) geben denselben \(=9{,}791\,4946_n\).
\par Diese Berechnung dieses Integrals, obgleich sicher, ist länger wie die Berechnung der beiden andern von \(\mu\) und \(\nu\) (Determinatio attr. etc.) abhängigen Integrale, und dieser Umstand veranlasst mich Sie zu fragen, ob Sie ein einfaches Berechnungsverfahren des oben angeführten Integrals besitzen, so wie zur Bitte, in diesem Falle mir selbiges, mit der Erlaubniss zur angemessenen Bekanntmachung in meiner Abhandlung, gütigst mittheilen zu wollen.\quad\mbox{. . . . .\}}
\par

\par\Needspace{7\baselineskip}\bigskip
\begin{center}
\SourceLeaf{442}
\pdfbookmark[2]{Gauss an Hansen, Göttingen, 11. März 1843}{orig-pallas-brief-18430311}
\textsc{Gauss} an \textsc{Hansen}, Göttingen, 11. März 1843.
\end{center}
\noindent\hspace*{\parindent}Von einer Woche zur andern ist mein Dank für die gefällige Übersendung des Berliner Monatsberichts (der um dieselbe Zeit auch auf gewöhnlichem Wege mir zu Gesicht kam) verschoben, weil ich hoffte einige Zeit zu gewinnen, in den Gegenstand etwas weiter in meiner Antwort eingehen zu können. Leider ist diese Hoffnung getäuscht, und selbst in den bevorstehenden Ferien, für welche sich schon im Voraus so viele Rückstände und neue Abhaltungen gesammelt haben, darf ich mir kaum Hoffnung für einige freie Musse machen.
\par Ich beschränke mich daher darauf, meine Freude darüber auszusprechen, dass Sie bei den Perturbationsrechnungen auf ähnliche Art verfahren, wie ich schon vor mehr als 30 Jahren bei meinen weitumfassenden Rechnungen über die Pallasstörungen zu Werke gegangen bin, in so fern Sie den Gebrauch von Reihen nach den Excentricitäten und Neigungen ganz cassiren. Freilich haben Sie für die Cometenstörungen auch ganz besondere noch andere Untersuchungen nöthig gehabt, zu denen für die Pallas keine Veranlassung sich fand und überhaupt in vielen andern Beziehungen abweichende Wege eingeschlagen. Bei den Störungen der Pallas durch Jupiter brauchte ich die Methode der variabeln Elemente und zwar mit Vorbedacht, denn obgleich man so 6 Elemente zu behandeln hat, während bei dem andern Verfahren nur halb so viele sind, so habe ich doch für den praktischen Gebrauch jenes vorgezogen; man braucht die Rechnung für jedes Jahr nur einmal (für Einen Tag) zu machen, wozu ich eine besondere Hülfstafel construirte, vermittelst welcher in vergleichungsweise sehr kurzer Zeit die Rechnung absolvirt werden kann, obgleich zusammen 801 Gleichungen (1602, wenn die Sinus und Cosinus-Glieder desselben Arguments getrennt gezählt werden; es sind vollständig alle, deren Coëfficient über \(0''{,}1\) geht) berücksichtigt worden\footnote{Es ist wohl unnöthig zu bemerken, dass die Arbeit, von der ich jetzt spreche, \textls[180]{ganz} verschieden ist von der gleichfalls von mir für den ganzen Zeitraum von 1802 bis etwa 1818 oder 1820 fortgeführten Rechnung durch Quadratur; diese nenne ich specielle, jene generelle Rechnung und letztere hat in jener eine bei so ausgedehnten Rechnungen höchst nothwendige Controlle gefunden.}. Durch sehr einfache Mittel kann man dann das Resultat für die ganze \SourceLeaf{443}Beobachtungs-Saison ausreichend machen, ohne der Schärfe etwas zu vergeben. Auch die Störung durch Saturn wurde berechnet und die durch Mars nach einer wesentlich verschiedenen Methode angefangen, aber nicht vollendet. Andere immer weiter sich verzweigende Geschäfte haben mir später gar nicht erlaubt, auf jene Arbeiten wieder zurückzukommen, und es steht dahin, ob in meinem Alter ich Musse und Lust haben werde, mich wieder in die Sachen hineinzuarbeiten, da noch so viele andere Dinge sind, die ich eben so ungern untergehen lassen möchte. Sie sind sehr glücklich, dass Sie in einer äussern Lage sind, wo Sie Ihre Zeit nicht zu versplittern brauchen, und es wird mir jedenfalls zur Beruhigung gereichen, dass dieser Zweig der Astronomie bei Ihnen in den besten Händen ist. Ob ich bei den Marsstörungen etwas mit Ihrer mir angezeigten Integrationsart zusammenhangendes gebraucht habe, kann ich jetzt, wo mir die Sachen seit fast 25 Jahren entfremdet sind, nicht bestimmt ermitteln, möchte es aber fast bezweifeln.\quad\mbox{. . . . .}
\par

\par\Needspace{7\baselineskip}\bigskip
\begin{center}
\pdfbookmark[2]{Gauss an Bessel, Göttingen, 21. März 1843}{orig-pallas-brief-18430321}
\textsc{Gauss} an \textsc{Bessel}, Göttingen, 21. März 1843.
\end{center}
\noindent\hspace*{\parindent}\mbox{. . . . .}\quad Die erste [\textsc{Bessel}sche] Abhandlung über die Jupitersmasse hat bei mir eine Erinnerung geweckt, die mir immer schmerzhaft ist, nemlich an meine alte Arbeit über die Pallasstörungen. Sie ist seit fast einem Vierteljahrhundert mir so fremd geworden, dass es mir schwer wird, mich selbst in den vorhandenen Papieren zu orientiren. Die Nothwendigkeit einer Vergrösserung der \textsc{Laplace}schen Jupitersmasse wurde freilich sogleich erkannt, ich setzte sie anfangs auf \(\frac{48}{47}\), ohne dass ich in diesem Augenblick ausfinden kann, wann ich diese Bestimmung gemacht habe; ich finde aber später, dass aus den ersten 10 Oppositionen, \(-2376\) Tage . . . . . \(+1759{,}5\) Tage (von Anfang 1810 als Epoche gerechnet), die Elemente von Grund aus verbessert sind, und darin u.\,a. auch jener Bruch auf \(\frac{43}{42}\) vergrössert ist. Es fand sich die Summe der Quadrate der übrig bleibenden Fehler (NB. ohne Berücksichtigung anderer Störungen, namentlich der durch Saturn):
\begin{center}
\GaussNewcommand{\arraystretch}{1.3}
\begin{tabular}{@{}lrr@{}}
\textsc{Laplaces} Masse \(\left[\frac{1}{1067{,}09}\right]\) & (Hel.) Länge \(3175{,}69\) & (Hel.) Breite \(348{,}54\) \\
vergrössert um \(\frac{1}{47}\) & \(963{,}78\) & \(318{,}47\) \\
vergrössert um \(\frac{1}{42}\) & \(918{,}46\) & \(322{,}66\).
\end{tabular}
\end{center}
\par\SourceLeaf{444}Dann findet sich noch eine neue Verbesserungsrechnung aller Elemente gestützt auf die ersten 12 Oppositionen, allein in den Papieren, die ich jetzt auffinden kann, ist die Rechnung nicht ganz zu Ende geführt. Eben bei diesem Suchen fand ich aber noch einige ältere Papiere, worauf eine ähnliche Rechnung aus den ersten 9 Oppositionen steht\HistoricalNoteEight{S. 561 dieses Bandes.]}, ohne dass ich darum mit Gewissheit sagen kann, ob nicht noch früher die Correction der Masse gefunden ist. Zugleich aber sehe ich, dass, was oben aus dem Gedächtniss geschrieben war, falsch gewesen ist, nemlich die Störungen durch Saturn sind allerdings mit berücksichtigt. Es ist wohl überflüssig zu bemerken, dass allen diesen Rechnungen diejenige Störungstheorie zum Grunde liegt, die ich die allgemeine nenne, indem danach ihr Betrag für jede beliebige Zeit gefunden wird; es sind dabei zusammen über 800 Gleichungen (wenn man diejenigen, welche Sinus und Cosinus desselben Winkels enthalten, zusammenfasst, ohne diese Zusammenfassung also über 1600), und diese Theorie war mehr als einmal ganz durchgearbeitet, was nöthig war, um erst die mittlern Elemente selbst zu erhalten. Neben dieser generellen Theorie war aber zugleich fortwährend die Rechnung durch Quadraturen fortgeführt, welche für jene eine ganz unentbehrliche Controlle lieferte. --- Das letzte, was sich vorfindet, ist die Berechnung und Vergleichung der 14\textsuperscript{ten} Opposition vom 6. Januar 1820. Ob oder wann ich dazu kommen werde, in diese Arbeiten mich wieder hineinzustudiren und sie zu redigiren und zu publiciren, steht dahin; ohne eine Abänderung meiner äussern Lage, so dass ich völlig frei über meine Zeit schalten kann, wird es schwerlich geschehen, zumal da so viele andere Dinge noch sich präsentiren, die ich eben so ungern untergehen lassen mag, oder richtiger, auf die ich selbst grössern Werth lege.
\par\bigskip\centerline{\rule{3cm}{.4pt}}\par

\clearpage
\SourceLeaf{445}
\fancyhead[L]{\small STÖRUNGEN DER PALLAS. NACHLASS.}
\pdfbookmark[1]{Nachlass. [II.] Exposition d'une nouvelle méthode}{orig-pallas-II-exposition}
\begin{center}
{\Large NACHLASS.\par}
\bigskip
{\large [II.] EXPOSITION\par}
{\large D’UNE NOUVELLE MÉTHODE\par}
DE CALCULER LES PERTURBATIONS PLANÉTAIRES\par
AVEC L’APPLICATION AU CALCUL NUMÉRIQUE\par
DES PERTURBATIONS DU MOUVEMENT DE PALLAS.
\end{center}
\begin{flushright}
\begin{minipage}{.94\textwidth}
\small\raggedright
. . . . . their motions, periods and their laws\\
Give me to scan.\quad \textsc{Thomsons} Autumn 1346.
\par\medskip
See, how associate round their central sun,\\
Their faithful rings the circling planets run\\
Exactly tracing their appointed sphere.\\
\hspace*{1em}Boyle on deity: Elegant Extracts p. 126.
\end{minipage}
\end{flushright}
\noindent\hspace*{\parindent}Le calcul des perturbations planétaires est susceptible de deux formes différentes. Sous l’une de ces formes, on rapporte le mouvement d’une planète à des élémens constans, ou affectés seulement de variations séculaires, en corrigeant le rayon vecteur, la longitude dans l’orbite et la latitude calculées dans cette hypothèse, par des équations périodiques; sous l’autre forme le mouvement est rapporté a une ellipse variable, laquelle dans chaque instant, sans autre correction, représente exactement le mouvement. On connait assez le succès, avec lequel on s’est servi jusqu’ici exclusivement de la première forme pour les perturbations des anciennes planètes. Cependant il est reconnu, que ce succès dépend surtout de plusieurs circonstances favorables, qui ne sont plus les mêmes pour quelques unes des nouvelles planètes, l’orbite de Pallas étant inclinée sur celle de Jupiter de 34 degrés avec une \SourceLeaf{446}excentricité, qui est presque égale à \(\frac{1}{4}\), et l’orbite de Junon, avec une inclinaison très-considérable, étant encore plus excentrique. Dans ces cas les anciennes méthodes ont paru impraticables.
\par Les nouvelles méthodes, qui font l’objet de ce mémoire, présentent originairement les perturbations sous la seconde forme. Il serait en effet facile, de transformer les perturbations des élémens, une fois trouvées, en perturbations des trois coordonnées, si on le jugeait à propos: cependant nous sommes d’avis, qu’on peut bien se dispenser de ce travail, et s’en tenir aux perturbations des élémens. Quoique ces derniers soient au nombre de six, et que les perturbations des trois coordonnées ne semblent exiger dans les applications numériques que la moitié du travail, ce désavantage n’est pas réel toutes les fois qu’il s’agit de calculer plusieurs lieux de la planète séparés par un modique intervalle de tems, puisque dans ce cas, qui est le plus fréquent dans la pratique, on peut fort bien s’en tenir à un seul système d’élémens, tandisque l’autre méthode exigera du moins le calcul des inégalités des coordonnées pour deux époques différentes. La commodité d’une table auxiliaire pour l’équation du centre et pour le rayon vecteur dans une ellipse constante, à laquelle il faut renoncer en rapportant toutes les inégalités aux élémens mêmes, est aussi fort peu de chose, lorsqu’on opère sur une planète sujette à autant d’inégalités comme Pallas, et peut même être compensée par d’autres simplifications de calcul qu’il serait superflu de rappeler ici.
\par\bigskip\centerline{\rule{3cm}{.4pt}}\par

\par\Needspace{18\baselineskip}\bigskip
\pdfbookmark[2]{Section première. Mouvement elliptique.}{orig-pallas-II-section1}
\begin{center}
{\large\bfseries Section première.\par}
\medskip\textit{Mouvement elliptique.}
\end{center}
\begin{flushright}
\begin{minipage}{.94\textwidth}
\small\raggedright
. . . . . Ye other wandring fires that move\\
In mystic dance, not without song, resound\\
His praise, who out of darkness call’d up light.\\
\hspace*{2em}\textsc{Milton}, Paradise lost.
\end{minipage}
\end{flushright}
\pdfbookmark[3]{Exposition, 1}{orig-pallas-II-article1}
\begin{center}\textbf{1.}\end{center}
\noindent\hspace*{\parindent}Soient \(x,y,z\) les coordonnées d’une planète relativement à trois plans perpendiculaires entre eux passant par le centre du soleil; soit de plus \(t\) le tems, \(m\) la somme des masses du soleil et de la planète, \(r\) la distance de la \SourceLeaf{447}planète au soleil. Ainsi en faisant abstraction des perturbations nous aurons
\[
\begin{array}{rl}
1)\quad&0=\dfrac{\mathrm{dd}x}{\mathrm{d}t^2}+\dfrac{mx}{r^3}\\[5pt]
2)\quad&0=\dfrac{\mathrm{dd}y}{\mathrm{d}t^2}+\dfrac{my}{r^3}\\[5pt]
3)\quad&0=\dfrac{\mathrm{dd}z}{\mathrm{d}t^2}+\dfrac{mz}{r^3}\mathpunct{\cdot}
\end{array}
\]
\par Il s’ensuit, que faisant
\[
\begin{array}{rl}
4)\quad&\dfrac{y\mathrm{d}z-z\mathrm{d}y}{\mathrm{d}t}=A\\[5pt]
5)\quad&\dfrac{z\mathrm{d}x-x\mathrm{d}z}{\mathrm{d}t}=B\\[5pt]
6)\quad&\dfrac{x\mathrm{d}y-y\mathrm{d}x}{\mathrm{d}t}=C,
\end{array}
\]
\(A,B,C\) seront des quantités constantes, qui par conséquent dépendront de l’état primitif. On tire de ces équations
\[
\begin{array}{rl}7)\quad&Ax+By+Cz=0.\end{array}
\]
\par L’orbite sera donc dans un plan passant par le centre du soleil. Nous avons de plus
\[
\begin{gathered}
rr=xx+yy+zz\\
r\mathrm{d}r=x\mathrm{d}x+y\mathrm{d}y+z\mathrm{d}z\\
\begin{aligned}
r\mathrm{dd}r+\mathrm{d}r^2&=x\mathrm{dd}x+y\mathrm{dd}y+z\mathrm{dd}z+\mathrm{d}x^2+\mathrm{d}y^2+\mathrm{d}z^2\\
&=\mathrm{d}x^2+\mathrm{d}y^2+\mathrm{d}z^2-\frac{m\mathrm{d}t^2}{r}\mathpunct{\cdot}
\end{aligned}
\end{gathered}
\]
\par Or les équations 4, 5, 6 donnent
\[
\begin{aligned}
(AA+BB+CC)\mathrm{d}t^2
&=(xx+yy+zz)(\mathrm{d}x^2+\mathrm{d}y^2+\mathrm{d}z^2)\\
&\qquad{}-(x\mathrm{d}y+y\mathrm{d}y+z\mathrm{d}z)^2\\
&=rr(\mathrm{d}x^2+\mathrm{d}y^2+\mathrm{d}z^2)-rr\mathrm{d}r^2\\
&=r^3\mathrm{dd}r+mr\mathrm{d}t^2.
\end{aligned}
\]
\par Ainsi en faisant
\[
\frac{AA+BB+CC}{m}=p,\qquad r-p=u,
\]
on aura \(0=\frac{\mathrm{dd}u}{\mathrm{d}t^2}+\frac{u}{r^3}\mathpunct{\raisebox{.45ex}{,}}\) équation analogue aux trois premières. On voit donc qu’en faisant
\[
\begin{array}{rl}
8)\quad&\dfrac{x\mathrm{d}u-u\mathrm{d}x}{\mathrm{d}t}=F\\[5pt]
9)\quad&\dfrac{y\mathrm{d}u-u\mathrm{d}y}{\mathrm{d}t}=G\\[5pt]
10)\quad&\dfrac{z\mathrm{d}u-u\mathrm{d}z}{\mathrm{d}t}=H,
\end{array}
\]
\SourceLeaf{448}\(F,G,H\) seront aussi des quantités constantes, dépendantes de l’état primitif. Combinant ces formules avec 4, 5, 6 on en tire
\[
\begin{array}{rl}
11)\quad&Gz-Hy=A(r-p)\\
12)\quad&Hx-Fz=B(r-p)\\
13)\quad&Fy-Gx=C(r-p).
\end{array}
\]
\par On conclut facilement de ces équations, que les projections de l’orbite et l’orbite elle-même sont des courbes du second ordre, que l’orbite a pour demi-paramètre \(p\), et que le centre du soleil occupe un de ses foyers. Nous remarquerons encore, qu’elles donnent tout de suite une équation de condition entre les six constantes \(A,B,C,F,G,H\)
\[
\begin{array}{rl}14)\quad&AF+BG+CH=0.\end{array}
\]
\par De même on tire des équations 8, 9, 10
\[
\begin{aligned}
&(FF+GG+HH)\mathrm{d}t^2\\
&=(xx+yy+zz)\mathrm{d}u^2-2(x\mathrm{d}x+y\mathrm{d}y+z\mathrm{d}z)u\mathrm{d}u\\
&\qquad{}+(\mathrm{d}x^2+\mathrm{d}y^2+\mathrm{d}z^2)uu\\
&=rr\mathrm{d}r^2-2r\mathrm{d}r\mathpunct{.}(r-p)\mathrm{d}r+(\mathrm{d}x^2+\mathrm{d}y^2+\mathrm{d}z^2)(r-p)^2\\
&=(AA+BB+CC)\left(1-\frac{2p}{r}\right)\mathrm{d}t^2+(\mathrm{d}x^2+\mathrm{d}y^2+\mathrm{d}z^2)pp.
\end{aligned}
\]
\par Donc en faisant
\[
\begin{array}{rl}15)\quad&\dfrac{FF+GG+HH}{AA+BB+CC}=1-\dfrac{p}{a}\mathpunct{\raisebox{.45ex}{,}}\end{array}
\]
on aura
\[
\begin{array}{rl}16)\quad&0=\dfrac{\mathrm{d}x^2+\mathrm{d}y^2+\mathrm{d}z^2}{\mathrm{d}t^2}-\dfrac{2m}{r}+\dfrac{m}{a}\mathpunct{\cdot}\end{array}
\]
\par On aurait pu trouver cette même équation, en multipliant les équations 1, 2, 3 par \(2\mathrm{d}x,\ 2\mathrm{d}y,\ 2\mathrm{d}z\) et intégrant l’aggrégat: le développement précédent a l’avantage de montrer la liaison entre la constante, que cette intégration aurait introduite et celles qu’on avait déjà trouvées.
\par

\par\Needspace{8\baselineskip}\bigskip
\pdfbookmark[3]{Exposition, 2}{orig-pallas-II-article2}
\begin{center}\textbf{2.}\end{center}
\noindent\hspace*{\parindent}Substituant, dans l’équation 16, \(\mathrm{d}x^2+\mathrm{d}y^2+\mathrm{d}z^2=\mathrm{d}r^2+\frac{pm\mathrm{d}t^2}{rr}\mathpunct{\raisebox{.45ex}{,}}\) on trouve \(\frac{\mathrm{d}r^2}{\mathrm{d}t^2}=-\frac{m}{a}+\frac{2m}{r}-\frac{pm}{rr}\mathpunct{\raisebox{.45ex}{;}}\) ainsi dans les points de l’orbite, où \(r\) est un maximum \SourceLeaf{449}ou un minimum, on doit avoir \(\frac{m}{a}-\frac{2m}{r}+\frac{pm}{rr}=0\). Cela donne pour \(r\) deux valeurs, savoir \(r=a+\BareRoot{(aa-ap)}\) et \(r=a-\BareRoot{(aa-ap)}\), d’où il est évident, que \(2a\) est le grand axe, et \(\frac{\BareRoot{(aa-ap)}}{a}\mathpunct{\raisebox{.45ex}{,}}\) laquelle quantité nous ferons \(=e\), l’excentricité. On a donc
\[
\begin{gathered}
p=a(1-ee)\\[4pt]
\mathrm{d}t^2=\frac{arr\mathrm{d}r^2}{m(aaee-(a-r)^2)}\mathpunct{\cdot}
\end{gathered}
\]
\par Pour intégrer cette équation, nous ferons
\[
\begin{array}{rl}17)\quad&a-r=ae\cos E,\end{array}
\]
d’où il s’ensuit
\[
\mathrm{d}t^2=\frac{arr\mathrm{d}E^2}{m}\mathpunct{\raisebox{.45ex}{;}}
\]
donc supposant, ce qui est permis, que \(E\) aille toujours en croissant, il sera
\[
\mathrm{d}t=\BareRoot{\frac{a}{m}}\cdot r\mathrm{d}E=\BareRoot{\frac{a^3}{m}}\cdot(1-e\cos E)\mathrm{d}E.
\]
\par Ainsi en faisant
\[
\begin{array}{rl}
18)\quad&\BareRoot{\dfrac{m}{a^3}}=n\\[6pt]
19)\quad&E-e\sin E-nt=\varepsilon,
\end{array}
\]
l’équation \(n\mathrm{d}t=(1-e\cos E)\mathrm{d}E\) montre que \(\varepsilon\) sera une constante. On voit que \(E\) représente ce que les astronomes nomment l’anomalie excentrique, \(nt+\varepsilon\) l’anomalie moyenne, \(n\) le mouvement moyen dans l’unité du tems, \(\varepsilon\) l’époque de l’anomalie moyenne pour le tems zéro. De plus il est clair que dans le tems d’une révolution \(E\) doit croître de \(360^{0}\) ou de \(2\pi\), \(2\pi\) étant la périphérie du cercle dont le rayon est \(1\): ainsi nommant \(T\) ce tems, on aura
\[
nT=2\pi\qquad\text{ou}\qquad T=2\pi\BareRoot{\frac{a^3}{m}}\mathpunct{\raisebox{.45ex}{,}}
\]
ce qui revient au théorème de \textsc{Kepler}.
\par Par là on a encore la mesure des masses, lorsqu’on a choisi l’unité du tems et de l’espace, savoir
\[
m=\frac{4\pi\pi a^3}{TT}\mathpunct{\cdot}
\]
\par Ainsi choisissant pour l’une le jour solaire moyen et pour l’autre la \SourceLeaf{450}valeur de \(a\) dans l’orbite de la terre, supposant de plus \(T=365{,}2[563835]\), on trouve
\begin{center}
\textit{Somme des masses du soleil et de la terre}\par\nobreak
\mbox{. . . . \(0{,}000295913[0424]\)}
\end{center}
ou en supposant la première \(354710\) fois plus grande que la dernière
\begin{center}
\textit{Masse du soleil} . . . . \(0{,}000295912[2082]\),
\end{center}
dont le logarithme ordinaire est \(6{,}471\;1628\;828-10\).

\par\Needspace{8\baselineskip}\bigskip
\pdfbookmark[3]{Exposition, 3}{orig-pallas-II-article3}
\begin{center}\textbf{3.}\end{center}
\noindent\hspace*{\parindent}La somme des équations 8, 9, 10 multipliées par \(x,y,z\) nous donne
\[
\begin{array}{rl}20)\quad&Fx+Gy+Hz=\dfrac{pr\mathrm{d}r}{\mathrm{d}t}\mathpunct{\cdot}\end{array}
\]
\par Multipliant celle-ci par \(F\), 12 par \(H\), 13 par \(-G\), et ajoutant, il vient
\[
(FF+GG+HH)x=(BH-CG)(r-p)+\frac{Fpr\mathrm{d}r}{\mathrm{d}t}\mathpunct{\raisebox{.45ex}{,}}
\]
ou à cause de \(FF+GG+HH=\left(1-\frac{p}{a}\right)mp=mpee\):
\[
\begin{array}{rl}21)\quad&x=\dfrac{BH-CG}{mpee}(r-p)+\dfrac{Fr\mathrm{d}r}{mee\mathrm{d}t}\mathpunct{\cdot}\end{array}
\]
\par On aura de même
\[
\begin{array}{rl}
22)\quad&y=\dfrac{CF-AH}{mpee}(r-p)+\dfrac{Gr\mathrm{d}r}{mee\mathrm{d}t}\\[6pt]
23)\quad&z=\dfrac{AG-BF}{mpee}(r-p)+\dfrac{Hr\mathrm{d}r}{mee\mathrm{d}t}\mathpunct{\cdot}
\end{array}
\]
\par Or on a
\[
\begin{gathered}
r-p=aee-ae\cos E\\[4pt]
r\mathrm{d}r=aer\sin E\mathbin{.}\mathrm{d}E=\BareRoot{am}\mathbin{.}e\sin E\mathbin{.}\mathrm{d}t;
\end{gathered}
\]
ainsi nous aurons
\[
\begin{array}{rl}
24)\quad&x=\dfrac{a(BH-CG)}{mp}-\dfrac{a(BH-CG)}{mpe}\cos E+\dfrac{\BareRoot{am}\mathbin{.}F}{me}\sin E\\[7pt]
25)\quad&y=\dfrac{a(CF-AH)}{mp}-\dfrac{a(CF-AH)}{mpe}\cos E+\dfrac{\BareRoot{am}\mathbin{.}G}{me}\sin E\\[7pt]
26)\quad&z=\dfrac{a(AG-BF)}{mp}-\dfrac{a(AG-BF)}{mpe}\cos E+\dfrac{\BareRoot{am}\mathbin{.}H}{me}\sin E.
\end{array}
\]
\par Les quatre équations 19, 24, 25, 26 contiennent la solution complète des équations 1, 2, 3.

\SourceLeaf{451}
\par\Needspace{8\baselineskip}\bigskip
\pdfbookmark[3]{Exposition, 4}{orig-pallas-II-article4}
\begin{center}\textbf{4.}\end{center}
\noindent\hspace*{\parindent}Il nous reste encore de développer la liaison entre nos constantes et les élémens dont les astronomes ont coutume de faire usage. Pour cet effet, rapportons à une surface sphérique d’un rayon arbitraire et dont le centre coïncide avec celui du soleil, les neuf directions suivantes: les trois axes des coordonnées; la droite menée du soleil vers la planète; une droite perpendiculaire à celle-ci dans le plan de l’orbite; la droite perpendiculaire à ce plan; la ligne des apsides menée vers le périhélie; la perpendiculaire à celle-ci dans le plan de l’orbite; l’intersection du plan des \(x,y\) avec le plan de l’orbite. Nous dénoterons les points de la surface sphérique, auxquels répondent ces directions, par \(X,Y,Z,L,\Lambda,M,P,\Pi,N\). Ainsi \(X,Y,Z\) seront les pôles des grands cercles qui représentent les trois plans fondamentaux, et nous supposeront ces pôles pris du côté où les coordonnées sont censées positives; \(L\) sera le lieu héliocentrique de la planète et \(\Lambda\) le point du grand cercle de l’orbite avancé davantage que \(L\) de \(90^{0}\); \(P\) le périhélie; \(\Pi\) ce que devient \(\Lambda\) lorsque \(L\) devient \(P\); \(N\) sera le noeud ascendant de l’orbite sur le grand cercle dont \(Z\) est le pôle; enfin \(M\) sera l’un des pôles de l’orbite, et pour ne laisser aucune ambiguïté, nous supposerons que les points \(P,\Pi,M\) soient rangés sur la sphère dans le même ordre que les points \(X,Y,Z\). On voit que pour cet effet il faudra choisir \(M\) du même côté du grand cercle \(XY\) que \(Z\), ou du côté opposé, selon que le mouvement héliocentrique de la planète projeté sur le grand cercle \(XY\) va dans le sens de \(X\) vers \(Y\), ou dans le sens opposé: on nommera le mouvement \textit{direct} dans le premier cas, et \textit{rétrograde} dans le second. Pour distinguer analytiquement ces deux cas, soit \(\beta\) la distance de \(L\) au grand cercle \(XY\), ou plutôt \(\beta=90^{0}-LZ\), \(\lambda\) la longitude de la projection de \(L\) sur ce grand cercle comptée de \(X\) dans le sens de \(X\) vers \(Y\); nous aurons
\[
\begin{aligned}
x&=r\cos\beta\cos\lambda\\
y&=r\cos\beta\sin\lambda\\
z&=r\sin\beta.
\end{aligned}
\]
\par De là on tire \(x\mathrm{d}y-y\mathrm{d}x=rr\cos\beta^2\mathbin{.}\mathrm{d}\lambda\); ainsi dans le cas du mouvement \SourceLeaf{452}direct \(C\) sera positif, et négatif dans le cas du mouvement rétrograde: donc \(C\) et \(\cos ZM\) seront toujours du même signe. Maintenant on a
\[
\begin{array}{rl}
27)\quad&x=r\cos XL\\[4pt]
28)\quad&y=r\cos YL\\[4pt]
29)\quad&z=r\cos ZL
\end{array}
\]
et par un théorème connu
\[
\begin{aligned}
&\cos XL\mathbin{.}\cos XM+\cos YL\mathbin{.}\cos YM+\cos ZL\mathbin{.}\cos ZM\\
&\qquad=\cos LM=0.
\end{aligned}
\]
\par Par conséquent il sera
\[
x\cos XM+y\cos YM+z\cos ZM=0
\]
et puisque évidemment cette équation doit être identique à l’équation 7, les quantités \(A,B,C\) doivent être proportionnelles à \(\cos XM,\cos YM,\cos ZM\). Or par un autre théorème connu on a \(\cos XM^2+\cos YM^2+\cos ZM^2=1\); donc puisque nous venons de faire voir que \(\cos ZM\) et \(C\) sont nécessairement du même signe, et qu’il est de plus \(AA+BB+CC=mp\), nous devons conclure
\[
\begin{array}{rl}
30)\quad&A=\cos XM\mathbin{.}\BareRoot{mp}\\[4pt]
31)\quad&B=\cos YM\mathbin{.}\BareRoot{mp}\\[4pt]
32)\quad&C=\cos ZM\mathbin{.}\BareRoot{mp}.
\end{array}
\]

\par\Needspace{8\baselineskip}\bigskip
\pdfbookmark[3]{Exposition, 5}{orig-pallas-II-article5}
\begin{center}\textbf{5.}\end{center}
\noindent\hspace*{\parindent}Il sera à propos d’insérer ici un lemme, que nous n’avons trouvé nulle part énoncé, et dont on peut souvent faire un usage avantageux:
\par\textit{Soient \(Q,R,Q',R'\) quatre points sur la surface d’une sphère, \(\theta\) l’angle entre les grands cercles \(QR,Q'R'\), en considérant les deux branches qui en partant du point de concours vont dans le sens des directions de \(Q\) vers \(R\) et de \(Q'\) vers \(R'\). Cela posé on a}
\[
\begin{aligned}
&\cos QQ'\mathbin{.}\cos RR'-\cos QR'\mathbin{.}\cos RQ'\\
&\qquad=\cos\theta\mathbin{.}\sin QR\mathbin{.}\sin Q'R'.
\end{aligned}
\]
\par On peut substituer à la place de \(\theta\) l’arc \(SS'\), \(S\) et \(S'\) désignant les pôles des grands cercles \(QR,Q'R'\) semblablement posés par rapport à ces grands \SourceLeaf{453}cercles, c’est à dire que le sens du mouvement de \(Q\) vers \(R\) autour de \(S\) soit le même que le sens du mouvement de \(Q'\) vers \(R'\) autour de \(S'\).
\par Appliquant ce théorème aux formules 27—32, on trouve tout de suite
\[
\begin{array}{rl}
33)\quad&Bz-Cy=\cos X\Lambda\mathbin{.}r\BareRoot{mp}\\[4pt]
34)\quad&Cx-Az=\cos Y\Lambda\mathbin{.}r\BareRoot{mp}\\[4pt]
35)\quad&Ay-Bx=\cos Z\Lambda\mathbin{.}r\BareRoot{mp}.
\end{array}
\]
\par Dans le périhélie on a \(\mathrm{d}r=0\), \(r-p=-ae(1-e)\), \(x=r\cos XP=a(1-e)\cos XP\), \(y=a(1-e)\cos YP\), \(z=a(1-e)\cos ZP\). Les formules 21, 22, 23 deviennent donc
\[
\begin{array}{rl}
36)\quad&CG-BH=mpe\cos XP\\[4pt]
37)\quad&AH-CF=mpe\cos YP\\[4pt]
38)\quad&BF-AG=mpe\cos ZP.
\end{array}
\]
\par En les combinant avec les équations 30, 31, 32, notre lemme nous donne
\[
B(BF-AG)-C(AH-CF)=m^{\frac32}p^{\frac32}e\cos X\Pi.
\]
\par Or la même quantité devient \(=F(AA+BB+CC)-A(AF+BG+CH)=mpF\). Ainsi nous avons
\[
\begin{array}{rl}39)\quad&F=e\BareRoot{mp}\mathbin{.}\cos X\Pi\end{array}
\]
et d’une manière semblable
\[
\begin{array}{rl}
40)\quad&G=e\BareRoot{mp}\mathbin{.}\cos Y\Pi\\[4pt]
41)\quad&H=e\BareRoot{mp}\mathbin{.}\cos Z\Pi.
\end{array}
\]

\par\Needspace{8\baselineskip}\bigskip
\pdfbookmark[3]{Exposition, 6}{orig-pallas-II-article6}
\begin{center}\textbf{6.}\end{center}
\noindent\hspace*{\parindent}Nous désignerons l’arc \(XN\) compté de \(X\) vers \(Y\), par \(\AscendingNode\), et la somme de cet arc avec l’arc \(NL\) compté de \(N\) dans le sens du mouvement par \(v\); cette somme est ce que les astronomes nomment la longitude dans l’orbite. Soit \(\tilde\omega\) ce que devient \(v\) lorsque \(L\) devient \(P\), ou la longitude du périhélie; \(v-\tilde\omega\) sera donc l’arc \(PL\) ou l’anomalie vraie. L’inclinaison de l’orbite sur la branche du grand cercle \(XY\) qui va de \(N\) dans le sens direct sera égale à \(ZM\); nous la désignerons par \(i\). Cela posé les 15 formules précédentes \SourceLeaf{454}peuvent être représentées de la manière suivante:
\[

\]
\par Multipliant les équations 11, 12, 13 par \(A,B,C\) et ajoutant, on trouve
\[
x(BH-CG)+y(CF-AH)+z(AG-BF)=mp(r-p).
\]
\par Or le premier membre de cette équation dévient, moyennant les équations 27—29, 36—38
\[
=-mper\cos PL=-mper\cos(v-\tilde\omega);
\]
ainsi on a
\[
%
\]
\par La différentiation de l’équation 57 donne \(\dfrac{p\mathrm{d}r}{rr\mathrm{d}t}=e\sin(v-\tilde\omega)\mathbin{.}\dfrac{\mathrm{d}v}{\mathrm{d}t}\); \SourceLeaf{455}combinant ce résultat avec l’équation 58 on a
\[
%
\]
\par On peut remarquer que \(\tfrac12rr\mathrm{d}v\) est l’élément de l’aire décrite autour du soleil dans l’élément du tems; or on obtient les projections de cette aire aux trois plans fondamentaux en la multipliant par \(\cos XM\), \(\cos YM\), \(\cos ZM\): donc \(\tfrac12A\mathrm{d}t\), \(\tfrac12B\mathrm{d}t\), \(\tfrac12C\mathrm{d}t\) doivent être égaux à ces mêmes projections, ce qui au reste se vérifie de soi-même.
\par Remarquons enfin qu’on a
\[
\begin{aligned}
r\sin(v-\tilde\omega)&=\BareRoot{\dfrac{p}{m}}\mathbin{.}\dfrac{r\mathrm{d}r}{e\mathrm{d}t}\\
&=\BareRoot{ap}\mathbin{.}\sin E=a\BareRoot{(1-ee)}\mathbin{.}\sin E
\end{aligned}
\]
\[
\begin{aligned}
r+r\cos(v-\tilde\omega)&=\dfrac{p-r(1-e)}{e}\\
&=\dfrac{p-a(1-e)(1-e\cos E)}{e}=a(1-e)(1+\cos E)
\end{aligned}
\]
\[
\begin{aligned}
r-r\cos(v-\tilde\omega)&=\dfrac{-p+r(1+e)}{e}\\
&=\dfrac{-p+a(1+e)(1-e\cos E)}{e}=a(1+e)(1-\cos E).
\end{aligned}
\]
\par Divisant la première de ces équations par la seconde, ou la troisième par la première, il vient
\[
\begin{array}{rl}60)\quad&\operatorname{tang}\tfrac12(v-\tilde\omega)=\BareRoot{\dfrac{1+e}{1-e}}\mathbin{.}\operatorname{tang}\tfrac12E.\end{array}
\]
\par\medskip\begin{center}\rule{.18\textwidth}{.3pt}\end{center}

\par\Needspace{12\baselineskip}\bigskip
\pdfbookmark[2]{Exposition, Section deuxième}{orig-pallas-II-section2}
\begin{center}
{\large\bfseries Section deuxième.\par}
\medskip
\textit{Variations instantanées des élémens, produites par les perturbations.}
\end{center}
\pdfbookmark[3]{Exposition, 7}{orig-pallas-II-article7}
\begin{center}\textbf{7.}\end{center}
\noindent\hspace*{\parindent}Le mouvement elliptique, que nous venons d’expliquer, suppose que les attractions mutuelles du soleil et de la planète soient les seules forces qui agissent. S’il y en a encore d’autres forces qui viennent en considération, le mouvement de la planète autour du soleil devient plus compliqué. Mais quelqu’il soit, on voit que, si ces forces étaient anéanties tout d’un coup, la planète se mouvrait, dès ce moment, dans une section conique, dont les élémens seraient fonctions des quantités qui pour cet instant déterminent le lieu et la vitesse acquise de la planète, c. à d. des six quantités \(x,y,z,\dfrac{\mathrm{d}x}{\mathrm{d}t}\mathpunct{\raisebox{.45ex}{,}}\dfrac{\mathrm{d}y}{\mathrm{d}t}\mathpunct{\raisebox{.45ex}{,}}\dfrac{\mathrm{d}z}{\mathrm{d}t}\mathpunct{\cdot}\) Nous nous bornons au cas où cette section conique est toujours une ellipse, \SourceLeaf{456}et nous la nommerons \textls[80]{ellipse osculatrice}. On voit donc que toutes les équations finies entre les élémens et les quantités \(x,y,z,r,\dfrac{\mathrm{d}x}{\mathrm{d}t}\mathpunct{\raisebox{.45ex}{,}}\dfrac{\mathrm{d}y}{\mathrm{d}t}\mathpunct{\raisebox{.45ex}{,}}\dfrac{\mathrm{d}z}{\mathrm{d}t}\mathpunct{\raisebox{.45ex}{,}}\dfrac{\mathrm{d}r}{\mathrm{d}t}\mathpunct{\raisebox{.45ex}{,}}\) que nous avons développées pour le cas du mouvement purement elliptique, ou plutôt toutes celles qui ont lieu pour ce cas, seront également vraies pour l’ellipse osculatrice. Mais comme les forces perturbatrices ne cessent point d’agir continuellement, l’ellipse osculatrice variera d’un instant à l’autre: ses élémens seront des quantités variables. Cependant si l’on parvient à pouvoir assigner pour chaque instant les valeurs numériques de tous les élémens de l’ellipse osculatrice, le problème de la détermination du mouvement sera résolu: on se servira des mêmes formules comme dans le cas du mouvement non troublé pour calculer non seulement le lieu de la planète, mais aussi sa vitesse et la direction de son mouvement. Cette recherche se réduit à deux problèmes: d’abord nous déterminerons les variations instantanées que prennent les différens élémens par l’action des forces perturbatrices: après cela il faudra intégrer ces expressions différentielles, pour obtenir pour chaque instant les valeurs des élémens variables.

\par\Needspace{8\baselineskip}\bigskip
\pdfbookmark[3]{Exposition, 8}{orig-pallas-II-article8}
\begin{center}\textbf{8.}\end{center}
\noindent\hspace*{\parindent}Nous nous servirons dans cette recherche des mêmes signes, que nous avons introduits dans la première section, non seulement pour les élémens proprement dits mais aussi pour les autres quantités auxiliaires. Ainsi p. e. \(A\) exprimera la valeur de \(\dfrac{y\mathrm{d}z-z\mathrm{d}y}{\mathrm{d}t}\) désormais variable; et on conçoit que toutes les équations finies entre ces quantités \(A,B,C,F,G,H,v,E\) etc., les élémens et les coordonnées \(x,y,z,r\) avec leurs différentielles \(\dfrac{\mathrm{d}x}{\mathrm{d}t}\mathpunct{\raisebox{.45ex}{,}}\dfrac{\mathrm{d}y}{\mathrm{d}t}\mathpunct{\raisebox{.45ex}{,}}\dfrac{\mathrm{d}z}{\mathrm{d}t}\mathpunct{\raisebox{.45ex}{,}}\dfrac{\mathrm{d}r}{\mathrm{d}t}\) seront indépendantes de cette variabilité. Il sera donc permis, de différentier toute équation finie entre les coordonnées \(x,y,z,r\), les élémens et les autres quantités, qui sont constantes dans l’hypothèse elliptique et qu’on peut comprendre aussi sous le nom d’élémens, en n’ayant égard qu’aux différentielles des coordonnées, et puisqu’en retranchant ce résultat de la différentielle complète il reste la différentielle de l’équation proposée, en ne traitant comme variables que les élémens seuls, il est évident, que cette nouvelle différentiation est aussi légitime. Ce théorème remarquable peut quelques fois servir à abréger les calculs, cependant on voit qu’on peut aussi toujours s’en passer.

\par\Needspace{8\baselineskip}\bigskip
\SourceLeaf{457}
\pdfbookmark[3]{Exposition, 9}{orig-pallas-II-article9}
\begin{center}\textbf{9.}\end{center}
\noindent\hspace*{\parindent}Supposons que les perturbations ajoutent aux équations fondamentales les quantités \(\xi,\eta,\zeta\), de sorte que nous ayons
\[
\begin{aligned}
0&=\dfrac{\mathrm{dd}x}{\mathrm{d}t^2}+\dfrac{mx}{r^3}+\xi\\[5pt]
0&=\dfrac{\mathrm{dd}y}{\mathrm{d}t^2}+\dfrac{my}{r^3}+\eta\\[5pt]
0&=\dfrac{\mathrm{dd}z}{\mathrm{d}t^2}+\dfrac{mz}{r^3}+\zeta.
\end{aligned}
\]
\par On voit, que \(\xi,\eta,\zeta\) sont les forces résultantes de la décomposition de toutes celles, qui troublent le mouvement relatif de la planète par rapport au soleil, suivant des directions opposées à celles des trois axes. On peut aussi imaginer ces forces réunies en une seule, dont l’intensité soit \(=\chi\) et la direction parallèle à un rayon de notre sphère mené du centre vers le point de la surface \(Q\). On aura donc
\[
\begin{aligned}
\xi&=-\chi\cos XQ\\
\eta&=-\chi\cos YQ\\
\zeta&=-\chi\cos ZQ.
\end{aligned}
\]
\par Il peut être utile d’introduire au lieu des forces \(\xi,\eta,\zeta\) celles qui naissent de la décomposition de \(\chi\) suivant trois autres directions perpendiculaires entre elles. Supposons d’abord que la première agisse perpendiculairement au plan de l’orbite osculatrice, la seconde dans la direction du rayon vecteur, et par conséquent la troisième perpendiculairement au rayon vecteur dans le plan de l’orbite, ou plus exactement, que ces trois résultantes agissent parallèlement aux trois rayons de la sphère menés vers les points \(M,L,\Lambda\), de sorte qu’elles deviennent
\[
\begin{aligned}
\chi\cos MQ&=-\xi\cos XM-\eta\cos YM-\zeta\cos ZM\\
\chi\cos LQ&=-\xi\cos XL-\eta\cos YL-\zeta\cos ZL\\
\chi\cos\Lambda Q&=-\xi\cos X\Lambda-\eta\cos Y\Lambda-\zeta\cos Z\Lambda.
\end{aligned}
\]
\par Ainsi la première sera
\[
=-\dfrac{A\xi+B\eta+C\zeta}{\BareRoot{mp}}\mathpunct{\raisebox{.45ex}{,}}
\]
\SourceLeaf{458}la seconde
\[
=-\dfrac{x\xi+y\eta+z\zeta}{r}\mathpunct{\raisebox{.45ex}{,}}
\]
la troisième
\[
=-\dfrac{(Bz-Cy)\xi+(Cx-Az)\eta+(Ay-Bx)\zeta}{r\BareRoot{mp}}\mathpunct{\cdot}
\]
Nous désignerons ces trois forces par \(mW,mT,mV\).

\par\Needspace{8\baselineskip}\bigskip
\pdfbookmark[3]{Exposition, 10}{orig-pallas-II-article10}
\begin{center}\textbf{10.}\end{center}
\noindent\hspace*{\parindent}Différentiant les expressions de \(A,B,C\) (4, 5, 6), on trouve
\[
\begin{aligned}
\mathrm{d}A&=(z\eta-y\zeta)\mathrm{d}t\\
\mathrm{d}B&=(x\zeta-z\xi)\mathrm{d}t\\
\mathrm{d}C&=(y\xi-x\eta)\mathrm{d}t.
\end{aligned}
\]
\par On tire des équations 45—47
\[
\begin{aligned}
-B\mathrm{d}A+A\mathrm{d}B&=mp\sin i^2\mathbin{.}\mathrm{d}\AscendingNode\\
AC\mathrm{d}A+BC\mathrm{d}B-(AA+BB)\mathrm{d}C&=(mp)^{\frac32}\sin i\mathbin{.}\mathrm{d}i\\
A\mathrm{d}A+B\mathrm{d}B+C\mathrm{d}C&=\tfrac12m\mathrm{d}p.
\end{aligned}
\]
\par Substituant ici pour \(\mathrm{d}A,\mathrm{d}B,\mathrm{d}C\) les valeurs qu’on vient de trouver, et faisant attention que \(Ax+By+Cz=0\), on obtient
\[
\begin{aligned}
-z(A\xi+B\eta+C\zeta)\mathrm{d}t&=mp\sin i^2\mathbin{.}\mathrm{d}\AscendingNode\\
(Bx-Ay)(A\xi+B\eta+C\zeta)\mathrm{d}t&=(mp)^{\frac32}\sin i\mathbin{.}\mathrm{d}i\\
\{(Cy-Bz)\xi+(Az-Cx)\eta+(Bx-Ay)\zeta\}\mathrm{d}t&=\tfrac12m\mathrm{d}p.
\end{aligned}
\]
\par Donc, substituant pour \(z\) et \(Bx-Ay\) leurs valeurs (éq. 44, 50), et introduisant les forces \(W,V\), on a
\[
\begin{aligned}
\BareRoot m\mathbin{.}r\sin(v-\AscendingNode)\mathbin{.}W\mathrm{d}t&=\BareRoot p\mathbin{.}\sin i\mathbin{.}\mathrm{d}\AscendingNode\\
\BareRoot m\mathbin{.}r\cos(v-\AscendingNode)\mathbin{.}W\mathrm{d}t&=\BareRoot p\mathbin{.}\mathrm{d}i\\
2\BareRoot{mp}\mathbin{.}rV\mathrm{d}t&=\mathrm{d}p.
\end{aligned}
\]
\par Nous désignerons par \(\varphi\) l’angle dont le sinus est égal à l’excentricité \(e\), de sorte que \(\BareRoot p=\BareRoot a\mathbin{.}\cos\varphi\), nous mettrons de plus pour \(m\) sa valeur \(nna^3\). \SourceLeaf{459}De cette manière nous aurons
\[
\begin{array}{rl}
61)\quad&\mathrm{d}\AscendingNode=\dfrac{arW\sin(v-\AscendingNode)}{\cos\varphi\mathbin{.}\sin i}n\mathrm{d}t\\[5pt]
62)\quad&\mathrm{d}i=\dfrac{arW\cos(v-\AscendingNode)}{\cos\varphi}n\mathrm{d}t\\[5pt]
63)\quad&\mathrm{d}p=2aar\cos\varphi\mathbin{.}Vn\mathrm{d}t.
\end{array}
\]
\par En différentiant l’équation 16, on trouve
\[
\xi\mathrm{d}x+\eta\mathrm{d}y+\zeta\mathrm{d}z=-\dfrac{m\mathrm{d}a}{2aa}\mathpunct{\cdot}
\]
\par Or les équations 4, 5, 6 donnent
\[
\begin{aligned}
(Cy-Bz)\mathrm{d}t&=xr\mathrm{d}r-rr\mathrm{d}x\\
(Az-Cx)\mathrm{d}t&=yr\mathrm{d}r-rr\mathrm{d}y\\
(Bx-Ay)\mathrm{d}t&=zr\mathrm{d}r-rr\mathrm{d}z
\end{aligned}
\]
ou bien
\[
\begin{aligned}
\mathrm{d}x&=\dfrac{x\mathrm{d}r}{r}+\dfrac{Bz-Cy}{rr}\mathrm{d}t\\[4pt]
\mathrm{d}y&=\dfrac{y\mathrm{d}r}{r}+\dfrac{Cx-Az}{rr}\mathrm{d}t\\[4pt]
\mathrm{d}z&=\dfrac{z\mathrm{d}r}{r}+\dfrac{Ay-Bx}{rr}\mathrm{d}t.
\end{aligned}
\]
\par Substituant ces valeurs il vient
\[
\begin{aligned}
-\dfrac{m\mathrm{d}a}{2aa}&=(x\xi+y\eta+z\zeta)\dfrac{\mathrm{d}r}{r}\\
&\quad+\{(Bz-Cy)\xi+(Cx-Az)\eta+(Ay-Bx)\zeta\}\dfrac{\mathrm{d}t}{rr}\\[4pt]
&=-mT\mathrm{d}r-\dfrac{m^{\frac32}\BareRoot p}{r}V\mathrm{d}t\\[4pt]
&=-\dfrac{m^{\frac32}e\sin(v-\tilde\omega)}{\BareRoot p}T\mathrm{d}t-\dfrac{m^{\frac32}\BareRoot p}{r}V\mathrm{d}t.
\end{aligned}
\]
\par Nous aurons donc
\[
\begin{array}{rl}
64)\quad&\begin{aligned}[t]\mathrm{d}a&=2a^3\operatorname{tang}\varphi\mathbin{.}\sin(v-\tilde\omega)\mathbin{.}Tn\mathrm{d}t\\&\quad+\dfrac{2a^4\cos\varphi}{r}Vn\mathrm{d}t.\end{aligned}
\end{array}
\]
Puisque \(n=\BareRoot m\mathbin{.}a^{-\frac32}\), on a \(\mathrm{d}n=-\tfrac32\dfrac{n}{a}\mathrm{d}a\), ou bien
\[
\begin{array}{rl}
65)\quad&\begin{aligned}[t]\mathrm{d}n&=-3naa\operatorname{tang}\varphi\mathbin{.}\sin(v-\tilde\omega)\mathbin{.}Tn\mathrm{d}t\\&\quad-\dfrac{3na^3\cos\varphi}{r}Vn\mathrm{d}t.\end{aligned}
\end{array}
\]
\par De plus l’équation \(p=a\cos\varphi^2\) donne \(\mathrm{d}p=\cos\varphi^2\mathbin{.}\mathrm{d}a-2a\cos\varphi\mathbin{.}\sin\varphi\mathbin{.}\mathrm{d}\varphi\); donc, tirant des équations 63, 64 les valeurs de \(\mathrm{d}p,\mathrm{d}a\), on trouve
\SourceLeaf{460}
\[
\begin{aligned}
\mathrm{d}\varphi&=aa\sin(v-\tilde\omega)\mathbin{.}Tn\mathrm{d}t\\
&\quad+\left(\dfrac{a^3\cos\varphi^2}{er}-\dfrac{ar}{e}\right)Vn\mathrm{d}t,
\end{aligned}
\]
ou à cause de \(\dfrac{a\cos\varphi^2}{r}-\dfrac{r}{a}=e(\cos(v-\tilde\omega)+\cos E)\):
\[
\begin{array}{rl}
66)\quad&\begin{aligned}[t]\mathrm{d}\varphi&=aa\sin(v-\tilde\omega)\mathbin{.}Tn\mathrm{d}t\\&\quad+aa(\cos(v-\tilde\omega)+\cos E)Vn\mathrm{d}t.\end{aligned}
\end{array}
\]

\par\Needspace{8\baselineskip}\bigskip
\pdfbookmark[3]{Exposition, 11}{orig-pallas-II-article11}
\begin{center}\textbf{11.}\end{center}
\noindent\hspace*{\parindent}Les équations 42, 43 nous donnent celle-ci:
\[
\dfrac{x}{r}\cos\AscendingNode+\dfrac{y}{r}\sin\AscendingNode=\cos(v-\AscendingNode).
\]
En la différentiant nous trouvons
\[
\begin{aligned}
&\left(\mathrm{d}x-\dfrac{x\mathrm{d}r}{r}\right)\dfrac{\cos\AscendingNode}{r}+\left(\mathrm{d}y-\dfrac{y\mathrm{d}r}{r}\right)\dfrac{\sin\AscendingNode}{r}\\
&\quad-\left(\dfrac{x}{r}\sin\AscendingNode-\dfrac{y}{r}\cos\AscendingNode+\sin(v-\AscendingNode)\right)\mathrm{d}\AscendingNode\\
&\quad+\sin(v-\AscendingNode)\mathbin{.}\mathrm{d}v=0
\end{aligned}
\]
ou après les substitutions convenables
\[
\begin{aligned}
&(Bz-Cy)\dfrac{\cos\AscendingNode}{r^3}\mathrm{d}t+(Cx-Az)\dfrac{\sin\AscendingNode}{r^3}\mathrm{d}t\\
&\quad-(1-\cos i)\sin(v-\AscendingNode)\mathbin{.}\mathrm{d}\AscendingNode+\sin(v-\AscendingNode)\mathbin{.}\mathrm{d}v=0.
\end{aligned}
\]
\par Nous avons donc, en tirant les valeurs de \(Bx-Cy\), \(Cx-Az\) des équations 48, 49,
\[
\begin{array}{rl}
67)\quad&\mathrm{d}v=\dfrac{\BareRoot{mp}}{rr}\mathrm{d}t+(1-\cos i)\mathrm{d}\AscendingNode.
\end{array}
\]
Différentiant l’équation \(\dfrac{p}{r}=1+e\cos(v-\tilde\omega)\), on trouve
\[
\begin{aligned}
\dfrac{\mathrm{d}p}{r}-\dfrac{p\mathrm{d}r}{rr}&=\cos\varphi\mathbin{.}\cos(v-\tilde\omega)\mathbin{.}\mathrm{d}\varphi\\
&\quad-e\sin(v-\tilde\omega)\mathbin{.}\mathrm{d}v+e\sin(v-\tilde\omega)\mathbin{.}\mathrm{d}\tilde\omega.
\end{aligned}
\]
\par Substituant d’abord pour \(\mathrm{d}r\), \(\mathrm{d}v\) leurs valeurs tirées des équations 58, 67, on a
\[
\begin{aligned}
\dfrac{\mathrm{d}p}{r}&=\cos\varphi\mathbin{.}\cos(v-\tilde\omega)\mathbin{.}\mathrm{d}\varphi\\
&\quad+e\sin(v-\tilde\omega)\mathbin{.}(\mathrm{d}\tilde\omega-(1-\cos i)\mathrm{d}\AscendingNode)
\end{aligned}
\]
et ensuite, mettant pour \(\mathrm{d}p\), \(\mathrm{d}\varphi\) leurs valeurs:
\[
\begin{aligned}
&e\sin(v-\tilde\omega)\mathbin{.}(\mathrm{d}\tilde\omega-(1-\cos i)\mathrm{d}\AscendingNode)\\
&\quad=-aa\cos\varphi\mathbin{.}\cos(v-\tilde\omega)\mathbin{.}\sin(v-\tilde\omega)\mathbin{.}Tn\mathrm{d}t\\
&\qquad-aa\cos\varphi\mathbin{.}\cos(v-\tilde\omega)\mathbin{.}(\cos(v-\tilde\omega)+\cos E)Vn\mathrm{d}t\\
&\qquad+2aa\cos\varphi\mathbin{.}Vn\mathrm{d}t.
\end{aligned}
\]
\SourceLeaf{461}
\par Les deux dernières parties, qui contiennent le facteur \(Vn\mathrm{d}t\), deviennent, en mettant \(\dfrac{\cos(v-\tilde\omega)+e}{1+e\cos(v-\tilde\omega)}\) à la place de \(\cos E\):
\[
\begin{aligned}
&=\dfrac{aa\cos\varphi\mathbin{.}\sin(v-\tilde\omega)^2\mathbin{.}(2+e\cos(v-\tilde\omega))}{1+e\cos(v-\tilde\omega)}Vn\mathrm{d}t\\[4pt]
&=\dfrac{ar\sin(v-\tilde\omega)^2\mathbin{.}(2+e\cos(v-\tilde\omega))}{\cos\varphi}Vn\mathrm{d}t.
\end{aligned}
\]
\par Ainsi nous avons
\[
\begin{array}{rl}
68)\quad&\begin{aligned}[t]\mathrm{d}\tilde\omega&=(1-\cos i)\mathrm{d}\AscendingNode-aa\operatorname{cotang}\varphi\mathbin{.}\cos(v-\tilde\omega)\mathbin{.}Tn\mathrm{d}t\\
&\quad+\dfrac{ar\sin(v-\tilde\omega)\mathbin{.}(2+e\cos(v-\tilde\omega))}{e\cos\varphi}Vn\mathrm{d}t.\end{aligned}
\end{array}
\]

\par\Needspace{8\baselineskip}\bigskip
\pdfbookmark[3]{Exposition, 12}{orig-pallas-II-article12}
\begin{center}\textbf{12.}\end{center}
\noindent\hspace*{\parindent}Enfin nommant \(L\) la longitude moyenne répondante au tems \(t\), l’équation \(L-\tilde\omega=E-e\sin E\) donne
\[
\mathrm{d}L=\mathrm{d}\tilde\omega+(1-e\cos E)\mathrm{d}E-\cos\varphi\mathbin{.}\sin E\mathbin{.}\mathrm{d}\varphi.
\]
\par Différentiant l’équation \(\operatorname{tang}\tfrac12E=\BareRoot{\dfrac{1-e}{1+e}}\mathbin{.}\operatorname{tang}\tfrac12(v-\tilde\omega)\), on trouve
\[
\dfrac{\mathrm{d}E}{\sin E}=\dfrac{\mathrm{d}v}{\sin(v-\tilde\omega)}-\dfrac{\mathrm{d}\tilde\omega}{\sin(v-\tilde\omega)}-\dfrac{\mathrm{d}\varphi}{\cos\varphi}\mathpunct{\cdot}
\]
Combinant ces deux équations, mettant pour \(\mathrm{d}v\) sa valeur (éq. 67), et faisant \(1-e\cos E=\dfrac{r}{a}\mathpunct{\raisebox{.45ex}{,}}\) \(\sin E=\dfrac{r\sin(v-\tilde\omega)}{a\cos\varphi}\mathpunct{\raisebox{.45ex}{,}}\) on trouve
\[
\begin{aligned}
\mathrm{d}L&=n\mathrm{d}t+(1-\cos i)\mathrm{d}\AscendingNode\\
&\quad+\left(1-\dfrac{rr}{aa\cos\varphi}\right)(\mathrm{d}\tilde\omega-(1-\cos i)\mathrm{d}\AscendingNode)\\
&\quad-\dfrac{rr\sin(v-\tilde\omega)}{aa\cos\varphi^2}\left(1+\dfrac{a\cos\varphi^2}{r}\right)\mathrm{d}\varphi.
\end{aligned}
\]
Substituons dans cette équation pour \(\mathrm{d}\tilde\omega-(1-\cos i)\mathrm{d}\AscendingNode\) et pour \(\mathrm{d}\varphi\) leurs valeurs, et \(2+e\cos(v-\tilde\omega)\) à la place de \(1+\dfrac{a\cos\varphi^2}{r}\mathpunct{\cdot}\) De cette manière nous avons
\[
\begin{aligned}
\mathrm{d}L&=n\mathrm{d}t+(1-\cos i)\mathrm{d}\AscendingNode\\
&\quad-\left\{\begin{aligned}aa\operatorname{cotang}\varphi\mathbin{.}\cos(v-\tilde\omega)-\dfrac{rr\cos(v-\tilde\omega)}{e}\\
{}+\dfrac{rr\sin(v-\tilde\omega)^2}{\cos\varphi^2}(2+e\cos(v-\tilde\omega))\end{aligned}\right\}Tn\mathrm{d}t\\
&\quad+\dfrac{ar\sin(v-\tilde\omega)\mathbin{.}(2+e\cos(v-\tilde\omega))}{e\cos\varphi}(1-\cos\varphi)Vn\mathrm{d}t.
\end{aligned}
\]
\par La partie de cette formule qui contient le facteur \(Tn\mathrm{d}t\), est encore susceptible de simplification. Car on a
\SourceLeaf{462}
\[
\begin{aligned}
&-\dfrac{rr\cos(v-\tilde\omega)}{e}+\dfrac{rr\sin(v-\tilde\omega)^2}{\cos\varphi^2}(2+e\cos(v-\tilde\omega))\\[4pt]
&\quad=\dfrac{rr}{e\cos\varphi^2}\left(\begin{aligned}2e-(1-2ee)\cos(v-\tilde\omega)\\
{}-2e\cos(v-\tilde\omega)^2-ee\cos(v-\tilde\omega)^3\end{aligned}\right)\\[4pt]
&\quad=\dfrac{rr}{e\cos\varphi^2}(1+e\cos(v-\tilde\omega))\\
&\qquad\{2e-(1+e\cos(v-\tilde\omega))\cos(v-\tilde\omega)\}\\[4pt]
&\quad=\dfrac{rr}{e\cos\varphi^2}\dfrac{a\cos\varphi^2}{r}\left(2e-\dfrac{a\cos\varphi^2\mathbin{.}\cos(v-\tilde\omega)}{r}\right)\\[4pt]
&\quad=2ar-\dfrac{aa\cos\varphi^2\mathbin{.}\cos(v-\tilde\omega)}{e}\mathpunct{\cdot}
\end{aligned}
\]
\par Ainsi notre formule devient
\[
\begin{array}{rl}
69)\quad&\begin{aligned}[t]\mathrm{d}L&=n\mathrm{d}t+(1-\cos i)\mathrm{d}\AscendingNode\\
&\quad-(2ar+aa\cos\varphi\mathbin{.}\operatorname{tang}\tfrac12\varphi\mathbin{.}\cos(v-\tilde\omega))Tn\mathrm{d}t\\
&\quad+\dfrac{ar\operatorname{tang}\tfrac12\varphi\mathbin{.}\sin(v-\tilde\omega)\mathbin{.}(2+e\cos(v-\tilde\omega))}{\cos\varphi}Vn\mathrm{d}t.\end{aligned}
\end{array}
\]

\par\Needspace{8\baselineskip}\bigskip
\pdfbookmark[3]{Exposition, 13}{orig-pallas-II-article13}
\begin{center}\textbf{13.}\end{center}
\noindent\hspace*{\parindent}Suivant l’usage ordinaire, l’époque de longitude moyenne pour le tems \(0\), est \(L-nt\); ainsi suivant cet usage on aurait
\[
\begin{aligned}
&\mathrm{d}(\text{Époque long. m.})=-t\mathrm{d}n+(1-\cos i)\mathrm{d}\AscendingNode\\
&\quad-(2ar+aa\cos\varphi\mathbin{.}\operatorname{tang}\tfrac12\varphi\mathbin{.}\cos(v-\tilde\omega))Tn\mathrm{d}t\\
&\quad+\dfrac{ar\operatorname{tang}\tfrac12\varphi\mathbin{.}\sin(v-\tilde\omega)\mathbin{.}(2+e\cos(v-\tilde\omega))}{\cos\varphi}Vn\mathrm{d}t,
\end{aligned}
\]
où l’on pourrait substituer pour\raisebox{-.45ex}{-} \(\mathrm{d}n\) sa valeur trouvée ci-dessus. Mais de cette manière la variation instantanée de l’époque impliquerait un terme, qui, à cause du facteur \(t\), serait susceptible de croître au delà de toute limite. Pour éviter cet inconvénient, nous définirons l’époque de longitude moyenne par \(L-\int n\mathrm{d}t\), ce qui, comme on voit, revient à la manière ordinaire pour le mouvement elliptique. Nommant donc \(\varepsilon\) l’époque de longitude moyenne pour le tems zéro, nous aurons
\[
\begin{array}{rl}
70)\quad&\begin{aligned}[t]\mathrm{d}\varepsilon&=(1-\cos i)\mathrm{d}\AscendingNode\\
&\quad-(2ar+aa\cos\varphi\mathbin{.}\operatorname{tang}\tfrac12\varphi\mathbin{.}\cos(v-\tilde\omega))Tn\mathrm{d}t\\
&\quad+\dfrac{ar\operatorname{tang}\tfrac12\varphi\mathbin{.}\sin(v-\tilde\omega)\mathbin{.}(2+e\cos(v-\tilde\omega))}{\cos\varphi}Vn\mathrm{d}t,\end{aligned}
\end{array}
\]
et la longitude moyenne pour le tems \(t\) sera déterminée par la formule
\[
\begin{array}{rl}
71)\quad&L=\varepsilon+\int n\mathrm{d}t.
\end{array}
\]

\SourceLeaf{463}
\par\Needspace{8\baselineskip}\bigskip
\pdfbookmark[3]{Exposition, 14}{orig-pallas-II-article14}
\begin{center}\textbf{14.}\end{center}
\noindent\hspace*{\parindent}Si, au lieu des deux forces \(mT\), \(mV\), nous en introduisons deux autres \(mR\), \(mS\), qui agissent également dans le plan de l’orbite, mais, la première dans la direction parallèle, la seconde dans la direction perpendiculaire à la ligne des apsides, ou plus exactement, que ces forces soient parallèles aux rayons de la sphère menés du centre vers les points \(P\), \(\Pi\), nous aurons
\[
\begin{aligned}
mR&=\chi\cos PQ=-\xi\cos XP-\eta\cos YP-\zeta\cos ZP\\
mS&=\chi\cos\Pi Q=-\xi\cos X\Pi-\eta\cos Y\Pi-\zeta\cos Z\Pi,
\end{aligned}
\]
où l’on peut mettre les valeurs des cosinus données par les équations 36—41. Nous aurons aussi
\[
\begin{aligned}
T&=R\cos(v-\tilde\omega)+S\sin(v-\tilde\omega)\\
V&=-R\sin(v-\tilde\omega)+S\cos(v-\tilde\omega).
\end{aligned}
\]
\par Nous ne donnerons ici que les résultats de la substitution de ces valeurs dans les différentes expressions des variations instantanées des élémens, en supprimant les détails des développemens, et en réduisant tout à la forme qui nous paraît la plus commode pour le calcul numérique:
\[
\begin{array}{rl}
72)\quad&\mathrm{d}a=-\dfrac{2a^3\sin(v-\tilde\omega)}{\cos\varphi}Rn\mathrm{d}t+\dfrac{2a^4\cos\varphi\mathbin{.}\cos E}{r}Sn\mathrm{d}t
\end{array}
\]
\[
\begin{array}{rl}
73)\quad&\mathrm{d}n=\dfrac{3aan\sin(v-\tilde\omega)}{\cos\varphi}Rn\mathrm{d}t-\dfrac{3a^3n\cos\varphi\mathbin{.}\cos E}{r}Sn\mathrm{d}t
\end{array}
\]
\[
\begin{array}{rl}
74)\quad&\begin{aligned}[t]\mathrm{d}\varphi&=-aa\cos E\mathbin{.}\sin(v-\tilde\omega)\mathbin{.}Rn\mathrm{d}t\\
&\quad+aa(1+\cos E\mathbin{.}\cos(v-\tilde\omega))Sn\mathrm{d}t\end{aligned}
\end{array}
\]
\[
\begin{array}{rl}
75)\quad&\begin{aligned}[t]\mathrm{d}\tilde\omega&=(1-\cos i)\mathrm{d}\AscendingNode\\
&\quad-aa\operatorname{cotang}\varphi\left(1+\dfrac{r\sin(v-\tilde\omega)^2}{p}\right)Rn\mathrm{d}t\\
&\quad+\dfrac{ar\sin2(v-\tilde\omega)}{\sin2\varphi}Sn\mathrm{d}t\\[4pt]
&=(1-\cos i)\mathrm{d}\AscendingNode-\dfrac{aa}{e}(\cos\varphi+\sin E\mathbin{.}\sin(v-\tilde\omega))Rn\mathrm{d}t\\
&\quad+\dfrac{aa}{e}\sin E\mathbin{.}\cos(v-\tilde\omega)\mathbin{.}Sn\mathrm{d}t\end{aligned}
\end{array}
\]
\[
\begin{array}{rl}
76)\quad&\begin{aligned}[t]\mathrm{d}\varepsilon&=(1-\cos i)\mathrm{d}\AscendingNode\\
&\quad-\left\{\begin{aligned}2ar\cos(v-\tilde\omega)\\
{}+aa\operatorname{tang}\tfrac12\varphi(\cos\varphi+\sin E\mathbin{.}\sin(v-\tilde\omega))\end{aligned}\right\}Rn\mathrm{d}t\\
&\quad-aa\sin E(2\cos\varphi-\operatorname{tang}\tfrac12\varphi\mathbin{.}\cos(v-\tilde\omega))Sn\mathrm{d}t\\[4pt]
&=(1-\cos i)\mathrm{d}\AscendingNode\\
&\quad-\left\{\begin{aligned}2aa\cos E\\
{}-aa\operatorname{tang}\tfrac12\varphi(2+\cos\varphi\mathbin{.}\cos E\mathbin{.}\cos(v-\tilde\omega))\end{aligned}\right\}Rn\mathrm{d}t\\
&\quad-aa\sin E(2\cos\varphi-\operatorname{tang}\tfrac12\varphi\mathbin{.}\cos(v-\tilde\omega))Sn\mathrm{d}t.\end{aligned}
\end{array}
\]

\SourceLeaf{464}
\par\Needspace{8\baselineskip}\bigskip
\pdfbookmark[3]{Exposition, 15}{orig-pallas-II-article15}
\begin{center}\textbf{15.}\end{center}
\noindent\hspace*{\parindent}Les recherches précédentes sont indépendantes de la nature des forces perturbatrices. Supposons maintenant, que celles-ci sont produites par l’action qu’un autre corps exerce tant sur la planète que sur le soleil. Soit \(\mu m\) la masse de ce corps; \(x',y',z'\) ses coordonnées par rapport aux trois plans fondamentaux; \(r'=\BareRoot{(x'x'+y'y'+z'z')}\) sa distance au soleil; \(\rho=\BareRoot{((x'-x)^2+(y-y')^2+(z-z')^2)}\) sa distance à la planète troublée. On aura donc d’après les principes connues
\[
\begin{aligned}
\xi&=\dfrac{\mu mx'}{r'^3}-\dfrac{\mu m(x'-x)}{\rho^3}\\
\eta&=\dfrac{\mu my'}{r'^3}-\dfrac{\mu m(y'-y)}{\rho^3}\\
\zeta&=\dfrac{\mu mz'}{r'^3}-\dfrac{\mu m(z'-z)}{\rho^3}\mathpunct{\cdot}
\end{aligned}
\]
\par En désignant par \(L'\) le lieu héliocentrique de la planète perturbante, nous aurons
\[
\begin{aligned}
x'&=r'\cos XL'\\
y'&=r'\cos YL'\\
z'&=r'\cos ZL';
\end{aligned}
\]
ainsi les formules de l’article 9 donnent (en faisant attention que \(\Lambda L=ML=90^0\)):
\[
\begin{aligned}
T&=\mu\left(\dfrac{1}{\rho^3}-\dfrac{1}{r'^3}\right)r'\cos LL'-\dfrac{\mu r}{\rho^3}\\
V&=\mu\left(\dfrac{1}{\rho^3}-\dfrac{1}{r'^3}\right)r'\cos\Lambda L'\\
W&=\mu\left(\dfrac{1}{\rho^3}-\dfrac{1}{r'^3}\right)r'\cos ML'.
\end{aligned}
\]
Soit \(\beta'\) l’inclinaison du rayon vecteur \(r'\) au plan de l’orbite osculatrice de la planète troublée (prise avec le signe \(+\) du côté où est le pôle \(M\)), et que sa projection sur ce plan fasse, avec la ligne du noeud ascendant du même plan sur le plan des coordonnées \(x,y\), l’angle \(v'-\AscendingNode\), pris dans le sens du mouvement de la planète troublée, de sorte que \(\beta',v'\) puissent être considérées comme latitude et longitude héliocentrique du corps perturbant relativement \SourceLeaf{465}au plan de l’orbite osculatrice de la planète troublée. Il sera facile de voir qu’on a
\[
\begin{aligned}
\cos LL'&=\cos\beta'\cos(v'-v)\\
\cos\Lambda L'&=\cos\beta'\sin(v'-v)\\
\cos ML'&=\sin\beta'.
\end{aligned}
\]
\par Enfin pour réunir ici tout ce dont on a besoin pour le calcul, supposons l’inclinaison du plan, dans lequel se meut le corps perturbant, au plan des coordonnées \(x,y\) égale à \(i'\), et que \(\AscendingNode'\) soit la longitude du noeud ascendant comptée de l’axe des \(x\); de plus soit \(w'-\AscendingNode'\) la distance du lieu héliocentrique \(L'\) à ce même noeud, ou \(w'\) ce qu’on appelle sa longitude vraie dans l’orbite. Qu’on détermine les quantités \(N,\Delta,J\) au moyen des équations suivantes:
\[
\begin{aligned}
\sin\tfrac12J\mathbin{.}\sin\tfrac12(\Delta+N)&=\sin\tfrac12(i'+i)\mathbin{.}\sin\tfrac12(\AscendingNode'-\AscendingNode)\\
\sin\tfrac12J\mathbin{.}\cos\tfrac12(\Delta+N)&=\sin\tfrac12(i'-i)\mathbin{.}\cos\tfrac12(\AscendingNode'-\AscendingNode)\\
\cos\tfrac12J\mathbin{.}\sin\tfrac12(\Delta-N)&=\cos\tfrac12(i'+i)\mathbin{.}\sin\tfrac12(\AscendingNode'-\AscendingNode)\\
\cos\tfrac12J\mathbin{.}\cos\tfrac12(\Delta-N)&=\cos\tfrac12(i'-i)\mathbin{.}\cos\tfrac12(\AscendingNode'-\AscendingNode).
\end{aligned}
\]
\par Cela fait on aura
\[
\begin{aligned}
\operatorname{tang}(v'-\AscendingNode-\Delta)&=\cos J\mathbin{.}\operatorname{tang}(w'-\AscendingNode'-N)\\
\operatorname{tang}\beta'&=\operatorname{tang}J\mathbin{.}\sin(v'-\AscendingNode-\Delta)\\
\sin\beta'&=\sin J\mathbin{.}\sin(w'-\AscendingNode'-N)\\
\rho&=\BareRoot{(rr+r'r'-2rr'\cos\beta'\cos(v'-v))}.
\end{aligned}
\]

\par\Needspace{8\baselineskip}\bigskip
\pdfbookmark[3]{Exposition, 16}{orig-pallas-II-article16}
\begin{center}\textbf{16.}\end{center}
\noindent\hspace*{\parindent}Si au lieu de \(T,V\) on préfère de faire usage de \(R,S\), la forme la plus commode du calcul paraît être de rapporter le lieu tant de la planète perturbante que de la planète troublée à trois plans perpendiculaires entre eux, dont l’un soit le plan même de l’orbite osculatrice de la dernière planète, l’un des autres passant par la ligne d’apsides de cette planète. Soient \(X',Y',Z'\) les coordonnées de la planète perturbante, \(X,Y,0\) celles de la planète troublée, savoir
\SourceLeaf{466}
\[
\begin{aligned}
X'&=r'\cos PL',&\qquad X&=r\cos(v-\tilde\omega)\\
Y'&=r'\cos\Pi L',&Y&=r\sin(v-\tilde\omega)\\
Z'&=r'\cos ML',&&
\end{aligned}
\]
on aura
\[
\begin{gathered}
\rho=\BareRoot{((X'-X)^2+(Y'-Y)^2+Z'Z')}\\[4pt]
\begin{aligned}
\dfrac{R}{\mu}&=\dfrac{X'-X}{\rho^3}-\dfrac{X'}{r'^2}\\
\dfrac{S}{\mu}&=\dfrac{Y'-Y}{\rho^3}-\dfrac{Y'}{r'^3}\\
\dfrac{W}{\mu}&=\dfrac{Z'}{\rho^3}-\dfrac{Z'}{r'^3}\mathpunct{\cdot}
\end{aligned}
\end{gathered}
\]
\par La manière la plus commode de calculer ces coordonnées étant suffisamment connue, il serait superflu de nous y arrêter.
\par Puisque dans toutes les recherches précédentes, les différens arcs sont toujours censés être exprimés en parties du rayon, il est clair que dans toutes les formules homogènes, c. à d. où les arcs ont même dimension des deux côtés, on peut aussi supposer les arcs exprimés en secondes, mais que dans celles, qui ne le sont pas, il faut ajouter le facteur 206265 du côté où les arcs ont une dimension de moins. Ainsi les équations 61, 62, 66, 68, 70, 74, 75, 76 resteront les mêmes, mais dans les équations 63, 64, 65, 72, 73 il faudra diviser la seconde partie par 206265, si tous les arcs sont censés exprimés en secondes. Au contraire, si l’on voulait en excepter l’arc \(n\), et qu’on continuait de l’exprimer en parties du rayon, on devrait multiplier la seconde partie des équations 61, 62, 66 etc. par 206265 tandisque les autres équations 63, 64, 65 etc. resteraient sans changement.
\par\medskip\begin{center}\rule{4em}{.4pt}\end{center}

\par\Needspace{12\baselineskip}\bigskip
\pdfbookmark[2]{Exposition, Section troisième}{orig-pallas-II-section3}
\begin{center}
{\large\bfseries Section troisième.\par}
\medskip
\textit{Méthode de calculer les variations finies des élémens pendant un tems limité.}
\end{center}
\pdfbookmark[3]{Exposition, 17}{orig-pallas-II-article17}
\begin{center}\textbf{17.}\end{center}
\noindent\hspace*{\parindent}La petitesse des masses perturbatrices comparées à la masse du soleil est une circonstance extrêmement favorable dans la théorie des perturbations planétaires. En toute rigueur, il faudrait, dans les calculs des variations \SourceLeaf{467}instantanées de chaque élément, employer les valeurs vraies des élémens qui entrent dans l’expression de ces variations. Cependant vu la petitesse de ces variations mêmes, le résultat sera fort peu différent, si l’on n’emploie que des valeurs approchées des élémens: du moins on obtient de cette manière une première approximation, qu’on pourra corriger dans la suite, si on le juge nécessaire.
\par Ainsi d’abord on déterminera, d’après les méthodes connues, des élémens purement elliptiques qui s’accordent le mieux possible avec les observations. Maintenant s’il ne s’agit que de la théorie du mouvement de la planète pendant un tems limité, on commencera par partager ce tems en plusieurs intervalles égaux, que nous supposerons chacun de \(\theta\) jours. Il sera convenable de choisir la première époque de ces intervalles, laquelle nous désignerons par \(T\), un peu avant le tems pendant lequel on veut calculer le mouvement, et de continuer la série \(T,\ T+\theta,\ T+2\theta,\ T+3\theta\) etc. un peu au delà de ce même tems. On calculera, d’après les formules développées ci-dessus, et sur les élémens approchés, les valeurs numériques des variations instantanées des différens élémens, pour les époques \(T,\ T+\theta,\ T+2\theta\) etc., savoir les valeurs de \(\dfrac{\mathrm{d}i}{\mathrm{d}t},\ \dfrac{\mathrm{d}\AscendingNode}{\mathrm{d}t},\ \dfrac{\mathrm{d}n}{\mathrm{d}t},\ \dfrac{\mathrm{d}\varphi}{\mathrm{d}t},\ \dfrac{\mathrm{d}\tilde\omega}{\mathrm{d}t},\ \dfrac{\mathrm{d}\varepsilon}{\mathrm{d}t}\), car on n’a pas besoin de \(\dfrac{\mathrm{d}a}{\mathrm{d}t}\), la valeur de \(a\) étant toujours liée à celle de \(n\). Reste donc à intégrer ces six différentielles, et de déterminer, par une seconde intégration, le mouvement moyen \(\int n\mathrm{d}t\). Voici la méthode, qui nous paraît être la plus commode pour cet effet.

\par\begingroup
\setlength{\lineskip}{4pt}\setlength{\lineskiplimit}{4pt}
\Needspace{8\baselineskip}\bigskip
\pdfbookmark[3]{Exposition, 18}{orig-pallas-II-article18}
\begin{center}\textbf{18.}\end{center}
\noindent\hspace*{\parindent}Soit \(\mathrm{f}t\) une fonction de \(t\) dont on a les valeurs numériques pour \(t=T,\ t=T+\theta,\ t=T+2\theta,\ t=T+3\theta\) etc. Désignons par \(\mathrm{f}'t\) la différence
\[
\mathrm{f}(t+\tfrac12\theta)-\mathrm{f}(t-\tfrac12\theta),
\]
et de même
\[
\begin{aligned}
\text{par }\mathrm{f}''t&\text{ la différence }\mathrm{f}'(t+\tfrac12\theta)-\mathrm{f}'(t-\tfrac12\theta)\\
\mathrm{f}'''t&\text{ la différence }\mathrm{f}''(t+\tfrac12\theta)-\mathrm{f}''(t-\tfrac12\theta)\\
\mathrm{f}^{\mathrm{IV}}t&\text{ la différence }\mathrm{f}'''(t+\tfrac12\theta)-\mathrm{f}'''(t-\tfrac12\theta)
\end{aligned}
\]
et ainsi de suite.
\par La formation des séries des différences nous fournira les valeurs de \SourceLeaf{468}\(\mathrm{f}'(T+\tfrac12\theta),\ \mathrm{f}'(T+\tfrac32\theta),\ \mathrm{f}'(T+\tfrac52\theta)\) etc., \(\mathrm{f}''(T+\theta),\ \mathrm{f}''(T+2\theta),\ \mathrm{f}''(T+3\theta)\) etc., \(\mathrm{f}'''(T+\tfrac32\theta),\ \mathrm{f}'''(T+\tfrac52\theta)\) etc. etc. Supposons de plus
\[
\begin{gathered}
\begin{aligned}
\mathrm{f}t&=\mathrm{f}^{(-1)}(t+\tfrac12\theta)-\mathrm{f}^{(-1)}(t-\tfrac12\theta)\\
\mathrm{f}^{(-1)}t&=\mathrm{f}^{(-2)}(t+\tfrac12\theta)-\mathrm{f}^{(-2)}(t-\tfrac12\theta)
\end{aligned}\\
\text{etc.}
\end{gathered}
\]
On pourra donner une valeur arbitraire à \(\mathrm{f}^{(-1)}(T-\tfrac12\theta)\), et l’addition successive des valeurs de \(\mathrm{f}t\) donnera les valeurs de \(\mathrm{f}^{(-1)}(T+\tfrac12\theta),\ \mathrm{f}^{(-1)}(T+\tfrac32\theta),\ \mathrm{f}^{(-1)}(T+\tfrac52\theta)\) etc.; de même on donnera une valeur arbitraire à \(\mathrm{f}^{(-2)}(T-\theta)\), et l’addition successive des valeurs de \(\mathrm{f}^{(-1)}t\) donnera les valeurs de \(\mathrm{f}^{(-2)}T,\ \mathrm{f}^{(-2)}(T+\theta),\ \mathrm{f}^{(-2)}(T+2\theta)\) etc. et ainsi de suite.
\par Cela supposé nous aurons
\[
\begin{aligned}
\mathrm{I.}\quad&\int\mathrm{f}t.\,\mathrm{d}t=\alpha+\theta\bigl\{\mathrm{f}^{(-1)}t+\tfrac1{24}\mathrm{f}'t\\
&\qquad-\tfrac{17}{5760}\mathrm{f}'''t+\tfrac{367}{967680}\mathrm{f}^{\mathrm{V}}t\\
&\qquad-\tfrac{27859}{464486400}\mathrm{f}^{\mathrm{VII}}t+\tfrac{1295803}{122624409600}\mathrm{f}^{\mathrm{IX}}t-\text{etc.}\bigr\}
\end{aligned}
\]
\[
\begin{aligned}
\mathrm{II.}\quad&\int\!\int\mathrm{f}t.\,\mathrm{d}t^2=\alpha t+\beta+\theta\theta\bigl\{\mathrm{f}^{(-2)}t+\tfrac1{12}\mathrm{f}t\\
&\qquad-\tfrac1{240}\mathrm{f}''t+\tfrac{31}{60480}\mathrm{f}^{\mathrm{IV}}t\\
&\qquad-\tfrac{289}{3628800}\mathrm{f}^{\mathrm{VI}}t+\tfrac{317}{22809600}\mathrm{f}^{\mathrm{VIII}}t-\text{etc.}\bigr\},
\end{aligned}
\]
\(\alpha\) et \(\beta\) étant des quantités constantes.
\par Les coëfficiens de la première série se trouvent en divisant l’unité par
\[
\begin{aligned}
&1-\tfrac1{24}xx+\tfrac3{640}x^4-\tfrac5{7168}x^6+\text{etc.}\\
&\quad=1-\tfrac18\cdot\tfrac13xx+\dfrac{1.3}{8.16}\cdot\tfrac15\cdot x^4\\
&\qquad\quad-\dfrac{1.3.5}{8.16.24}\cdot\tfrac17\cdot x^6+\dfrac{1.3.5.7}{8.16.24.32}\cdot\tfrac19\cdot x^8-\text{etc.}\\
&\quad=\dfrac{\log(\BareRoot{(1+\tfrac14xx)}+\tfrac12x)}{\tfrac12x}\mathpunct{\cdot}
\end{aligned}
\]
Élevant le quotient au quarré, on aura les coëfficiens de la seconde série. Les puissances plus élevées du quotient donneraient de même les coëfficiens de séries analogues pour exprimer les intégrales \(\int^3\mathrm{f}t.\,\mathrm{d}t^3\) etc., dont nous n’avons pas besoin dans notre recherche.
\par Voici encore deux autres séries, dont on peut faire usage:
\[
\begin{aligned}
\mathrm{III.}\quad&\int\mathrm{f}t.\,\mathrm{d}t=\alpha+\tfrac12\theta\bigl\{\\
&\quad(\mathrm{f}^{(-1)}(t-\tfrac12\theta)+\mathrm{f}^{(-1)}(t+\tfrac12\theta))\\
&\quad-\tfrac1{12}(\mathrm{f}'(t-\tfrac12\theta)+\mathrm{f}'(t+\tfrac12\theta))\\
&\quad+\tfrac{11}{720}(\mathrm{f}'''(t-\tfrac12\theta)+\mathrm{f}'''(t+\tfrac12\theta))\\
&\quad-\tfrac{191}{60480}(\mathrm{f}^{\mathrm{V}}(t-\tfrac12\theta)+\mathrm{f}^{\mathrm{V}}(t+\tfrac12\theta))+\text{etc.}\bigr\}
\end{aligned}
\]
\[
\begin{aligned}
\mathrm{IV.}\quad&\int\!\int\mathrm{f}t.\,\mathrm{d}t^2=\alpha t+\beta+\tfrac12\theta\theta\bigl\{\\
&\quad(\mathrm{f}^{(-2)}(t-\tfrac12\theta)+\mathrm{f}^{(-2)}(t+\tfrac12\theta))\\
&\quad-\tfrac1{24}(\mathrm{f}(t-\tfrac12\theta)+\mathrm{f}(t+\tfrac12\theta))\\
&\quad+\tfrac{17}{1920}(\mathrm{f}''(t-\tfrac12\theta)+\mathrm{f}''(t+\tfrac12\theta))\\
&\quad-\tfrac{367}{193536}(\mathrm{f}^{\mathrm{IV}}(t-\tfrac12\theta)+\mathrm{f}^{\mathrm{IV}}(t+\tfrac12\theta))+\text{etc.}\bigr\}.
\end{aligned}
\]
\SourceLeaf{469}Les coëfficiens de la troisième série se trouvent en divisant \(1-\tfrac18xx+\dfrac{1.3}{8.16}x^4-\dfrac{1.2.5}{8.16.24}x^6+\text{etc.}\) par \(1-\tfrac18\cdot\tfrac13xx+\dfrac{1.3}{8.16}\cdot\tfrac15x^4-\dfrac{1.3.5}{8.16.24}\cdot\tfrac17x^6+\text{etc.}\) ou en développant en série
\[
\dfrac{\tfrac12x}{\BareRoot{(1+\tfrac14xx)}.\log(\BareRoot{(1+\tfrac14xx)}+\tfrac12x)}\mathpunct{\cdot}
\]
De même les coëfficiens de la quatrième série naissent du développement de
\[
\dfrac{\tfrac14xx}{\BareRoot{(1+\tfrac14xx)}.\{\log(\BareRoot{(1+\tfrac14xx)}+\tfrac12x)\}^2}\mathpunct{\cdot}
\]
On a encore plus facilement les coëfficiens de la quatrième série, en multipliant ceux de la première par \(1,\ -1,\ -3,\ -5,\ -7\) etc. On pourrait aussi exprimer d’une manière analogue les intégrales d’un ordre plus élevé.
\par Nous supprimons ici les démonstrations de ces théorèmes, puisqu’elles peuvent être déduites facilement de la théorie des fonctions génératrices, qu’un illustre géomètre vient de donner.
\par\endgroup

\par\Needspace{9\baselineskip}\bigskip
\pdfbookmark[3]{Exposition, 19}{orig-pallas-II-article19}
\begin{center}\textbf{19.}\end{center}
\begingroup
\setlength{\lineskip}{4pt}\setlength{\lineskiplimit}{4pt}
\noindent\hspace*{\parindent}En appliquant ces méthodes d’intégration à nos variations des élémens, on aura, sauf les constantes que l’intégration introduit, les valeurs de \(i,\ \AscendingNode,\ \varphi,\ n,\ \tilde\omega,\ \varepsilon\), pour les époques intermédiaires à celles pour lesquelles on a calculé les variations instantanées, et la valeur de \(\int n\mathrm{d}t\) pour ces époques mêmes, si on se sert des formules I, II; ou vice versâ, si on préfère les formules III, IV. On peut aussi pour l’intégration simple employer la formule III, et pour l’intégration double la formule II; on aura par là tous les élémens pour les mêmes époques. Au reste cela est assés indifférent, puisque ces valeurs des élémens ne doivent servir que pour en déduire, au moyen des méthodes connues d’interpolation, celles qui se rapportent aux époques des différentes observations. Le calcul de ces observations fournira, d’après des méthodes connues, les valeurs des constantes, qui sont au nombre de sept, mais qui se réduisent à six, puisque la constante \(\alpha\) qui résulte de \(\int\dfrac{\mathrm{d}\varepsilon}{\mathrm{d}t}\mathrm{d}t\), et la constante \(\beta\) qui provient de \(\int n\mathrm{d}t\) ou \(\int\!\int\dfrac{\mathrm{d}n}{\mathrm{d}t}\mathrm{d}t^2\), se confondent en une seule.
\par\endgroup

\SourceLeaf{470}
\par\Needspace{9\baselineskip}\bigskip
\pdfbookmark[3]{Exposition, 20}{orig-pallas-II-article20}
\begin{center}\textbf{20.}\end{center}
\begingroup
\setlength{\lineskip}{4pt}\setlength{\lineskiplimit}{4pt}
\noindent\hspace*{\parindent}Les valeurs variables des élémens, qu’on obtient par cette méthode, seront justes aux quantités près de l’ordre du quarré des masses perturbatrices. Si on désire une précision encore plus grande, on n’a qu’à refaire ce même calcul sur les élémens variables qu’on vient de trouver: de cette manière on aura des résultats justes aux quantités près du troisième ordre. Il serait superflu de répéter le calcul encore une fois: on pourra même se permettre dans le second calcul, de supposer. les élémens constans pendant quelque tems, c. à d. d’employer dans le calcul des variations instantanées un même système d’élémens pour plusieurs époques antérieures ou postérieures à celle à laquelle il répond. Généralement on ne changera pas de système, avant que la différence entre ce système et celui qu’il faudrait lui substituer soit devenue assés sensible: par conséquent, plus les variations instantanées des élémens sont petites, plus le nombre des époques sera grand, pour lesquelles il est permis de se servir du même système d’élémens.
\par Il sera un peu plus commode pour la pratique, de multiplier les valeurs de \(\dfrac{\mathrm{d}i}{\mathrm{d}t},\ \dfrac{\mathrm{d}\AscendingNode}{\mathrm{d}t},\ \dfrac{\mathrm{d}\varphi}{\mathrm{d}t},\ \dfrac{\mathrm{d}\tilde\omega}{\mathrm{d}t},\ \dfrac{\mathrm{d}\varepsilon}{\mathrm{d}t}\) par \(\theta\) et celles de \(\dfrac{\mathrm{d}n}{\mathrm{d}t}\) par \(\theta\theta\), avant de former les séries des différences et des sommes: il est superflu, de remarquer qu’il convient d’exprimer d’abord ces quantités en secondes. La grandeur la plus convenables de l’intervalle \(\theta\) dépend en partie de la vitesse du mouvement des planètes perturbante et perturbée, et en partie du degré de précision qu’on veut atteindre. L’auteur calculant d’après cette méthode les perturbations de Pallas produites par Jupiter pendant les années \mbox{1803 . . . . 1816} a choisi l’intervalle de 50 jours: c’est au calculateur intelligent de juger, si, dans d’autres circonstances, il conviendra de diminuer ou d’augmenter cet intervalle. Nous devons supprimer ici plusieurs autres remarques pratiques, qui s’offriront d’elles-mêmes à tout calculateur exercé, qui exécutera des travaux semblables.
\par\endgroup
\begin{center}\rule{0.18\textwidth}{0.35pt}\end{center}

\SourceLeaf{471}
\par\Needspace{12\baselineskip}\bigskip
\pdfbookmark[2]{Exposition, Quatrième Section, Erster Entwurf}{orig-pallas-II-section4-first}
\begin{center}
{\large\bfseries Quatrième Section.\quad [Erster Entwurf.]\par}
\medskip
\textit{Principes de la détermination du mouvement pour un tems illimité.}
\end{center}
\pdfbookmark[3]{Exposition, [21]}{orig-pallas-II-article21}
\begin{center}[\textbf{21.}]\end{center}
\noindent\hspace*{\parindent}L’intégration des variations instantanées des élémens fondée sur leur valeurs numériques ne donne les élémens que pour un tems limité. Pour pouvoir exécuter l’intégration indéfinie il faut auparavant exprimer ces variations en fonctions du tems telles qui soient susceptibles d’intégration; c’est en effet ce qui fait proprement la difficulté du problème. Vu la petitesse des masses perturbatrices comparées à la masse du soleil, nous considérons les variations des élémens, ou généralement les quantités qui contiennent le facteur \(\mu\) comme des quantités très petites du \textit{premier ordre}; celles qui en contiennent le quarré, ou le produit de \(\mu\) en une autre masse perturbatrice seront du second ordre et ainsi de suite. Désormais nous désignerons la vraie valeur de la longitude du noeud (comptée sur l’écliptique fixe) pour un instant indéterminé par \(\AscendingNode+\delta\AscendingNode\), de sorte que \(\AscendingNode\) soit une quantité constante et \(\delta\AscendingNode\) la partie variable du premier ordre; nous en userons de même pour les autres élémens. De là il est évident, que si l’on détermine la variation instantanée d’un élément en calculant toutes les quantités qui entrent dans sa valeur d’après les parties constantes, des élémens, cette variation sera approchée aux quantités du second ordre (exclus.); et généralement, que l’erreur des variations des élémens sera d’un ordre plus élevé d’un degré, que ne l’étaient les valeurs des élémens, qu’on avait employées dans son calcul. De là naît donc la méthode des approximations successives. Mais il faut avouer que toute simple que soit cette méthode dans l’idée, l’exécution en pourrait devenir presque impraticable, s’il fallait seulement calculer \textit{complétement} la seconde approximation. Heureusement pour les besoins de l’astronomie cela n’est nullement nécessaire; on se bornera à la première approximation, en y ajoutant quelques modifications tirées de la considération raisonnée des termes du second ordre.

\par\Needspace{9\baselineskip}\bigskip
\pdfbookmark[3]{Exposition, [22]}{orig-pallas-II-article22}
\begin{center}[\textbf{22.}]\end{center}
\begingroup
\setlength{\lineskip}{4pt}\setlength{\lineskiplimit}{4pt}
\noindent\hspace*{\parindent}Il est évident que les variations instantanées de chaque élément seront les produits de \(\mathrm{d}t\) en des fonctions du tems et des élémens de la planète \SourceLeaf{472}perturbée et de la planète perturbante. Dans la première approximation, tous ces élémens sont supposés constans et le tems n’y entre qu’en tant qu’il se trouve dans les valeurs des longitudes moyennes des deux planètes, lesquelles seront
\[
\begin{aligned}
L&=N+nt\\
L'&=N'+n't,
\end{aligned}
\]
en distinguant par des accens toutes les quantités qui se rapportent à la planète perturbante. De cette manière la variation instantanée de chaque élément aura la forme \(\mathrm{d}t.(\text{fonction de }L\text{ et }L')\). Il est de plus évident que cette fonction sera \textit{périodique} relativement à \(L\text{ et }L'\) parcequ’elle ne changera [pas] de valeur en variant \(L\text{ et }L'\) de \(360^{0}\) ou d’un multiple de \(360^{0}\). Mais on sait que des fonctions de ce genre peuvent être exprimées par une suite composée de termes de la forme \(k\cos(iL+i'L')\) ou \(k\sin(iL+i'L')\), où \(k\) est un coëfficient constant, \(i\) désigne tous les nombres entiers positifs (zéro compris), \(i'\) tous les nombres entiers positifs ou négatifs. Le terme, où \(i=i'=0\), donnera dans l’intégration \(kt\) ce qui est la variation séculaire de l’élément; les autres termes donneront des parties périodiques de la forme \(\dfrac{k}{in+i'n'}\sin(iL+i'L')\). Il faudrait excepter les termes où \(in+i'n'=0\), s’il s’en trouvait, lesquels ajouteraient \(kt\cos(iL+i'L')\) à la variation séculaire, mais il est évident qu’il ne peut y en avoir à moins que les mouvemens moyens n’aient une raison rationelle. Enfin il faut ajouter une constante.
\par\endgroup

\par\Needspace{9\baselineskip}\bigskip
\pdfbookmark[3]{Exposition, [23]}{orig-pallas-II-article23}
\begin{center}[\textbf{23.}]\end{center}
\begingroup
\setlength{\lineskip}{4pt}\setlength{\lineskiplimit}{4pt}
\noindent\hspace*{\parindent}Par cette méthode on déterminera les élémens \(\AscendingNode+\delta\AscendingNode,\ i+\delta i,\ \varphi+\delta\varphi,\ \tilde\omega+\delta\tilde\omega,\ N+\delta N,\ n+\delta n\). Dans le développement de la variation instantanée de \(n+\delta n\) on s’aperçoit que les coëfficiens de tous les termes qui ont \(i=0\) deviennent égaux à zéro, d’où il s’ensuit que ni le mouvement moyen ni le grand axe ne contient une variation séculaire proprement dite, du moins en s’arrêtant à la première puissance de la force perturbatrice: aussi ces élémens ne contiendront pas de termes périodiques indépendants de \(L\). Pour le prouver d’une manière directe, reprenons la formule \(m\mathrm{d}\dfrac{1}{a}\bigl(\text{ou plutôt }m\mathrm{d}\dfrac{1}{a+\delta a}\bigr)=2(\xi\mathrm{d}x+\eta\mathrm{d}y+\zeta\mathrm{d}z)\). On voit facilement qu’en faisant
\[
m\left\{\frac{xx'+yy'+zz'}{r'^{8}}-\frac{1}{\rho}\right\}=\Omega
\]
\SourceLeaf{473}les forces \(\xi,\eta,\zeta\) sont exprimées par les différentielles partielles
\[
\xi=\mu\left(\frac{\mathrm{d}\Omega}{\mathrm{d}x}\right)\mathpunct{\raisebox{.45ex}{,}}\qquad
\eta=\mu\left(\frac{\mathrm{d}\Omega}{\mathrm{d}y}\right)\mathpunct{\raisebox{.45ex}{,}}\qquad
\zeta=\mu\left(\frac{\mathrm{d}\Omega}{\mathrm{d}z}\right)\mathpunct{\cdot}
\]
Ainsi \(\mathrm{d}\dfrac{2\mu}{a+\delta a}\) sera la différentielle de \(m\Omega\) en regardant comme constantes des quantités qui se rapportent à la planète perturbante. Maintenant il est clair que \(\Omega\) est une fonction \textit{périodique} de \(\boldsymbol{L}\) et de \(\boldsymbol{L}'\); en la développant donc en termes de la forme \(k\cos(iL+i'L')\) et \(k\sin(iL+i'L')\), sa différentielle prise en traitant \(L'\) comme constant ne contiendra aucun terme indépendant de \(L\). Et comme on a
\[
\begin{aligned}
n+\delta n&=\BareRoot{m}.(a+\delta a)^{-\frac{3}{2}}\\
\mathrm{d}(n+\delta n)&=-\tfrac{3}{2}\BareRoot{m}.(a+\delta a)^{-\frac{5}{2}}\mathrm{d}(a+\delta a)=\tfrac{3}{2}\BareRoot{\dfrac{m}{a+\delta a}}\cdot\mathrm{d}\frac{1}{a+\delta a}\mathpunct{\raisebox{.45ex}{,}}
\end{aligned}
\]
on aura, en n’ayant égard qu’aux termes du premier ordre,
\[
\mathrm{d}(n+\delta n)=3\frac{\mu}{\BareRoot{ma}}\cdot\mathrm{d}\Omega,
\]
la différentielle \(\mathrm{d}\Omega\) prise relativement à \(L\), d’où il s’ensuit que la variation \(\mathrm{d}(n+\delta n)\) a la forme indiquée ci-dessus.
\par
En supposant que \(\bar n\) est la constante introduite par l’intégration de \(\mathrm{d}(n+\delta n)\), il est clair que ce qui répond au mouvement moyen, c. à d. l’intégrale \(\int n\mathrm{d}t\) sera composée
\begin{enumerate}\setlength{\itemsep}{0pt}\setlength{\parsep}{0pt}
\item[1)] de termes périodiques
\item[2)] d’un terme proportionnel au\raisebox{.45ex}{-} tems, \(=\bar n t\)
\item[3)] d’une partie constante.
\end{enumerate}
\par
En réunissant donc ce mouvement moyen à l’époque variable, qui elle-même sera aussi composée
\begin{enumerate}\setlength{\itemsep}{0pt}\setlength{\parsep}{0pt}
\item[1)] de termes périodiques
\item[2)] d’une variation séculaire que nous désignerons par \(\bar\varepsilon t\)
\item[3)] d’une partie constante,
\end{enumerate}
\noindent la longitude moyenne aura la forme \(\bar L+(\bar n+\bar\varepsilon)t+P\), \(P\) désignant les parties périodiques.
\par
De cette manière il nous reste six termes constans, que nous nommerons les \textit{valeurs moyennes des élémens}. En les réunissant avec les parties \SourceLeaf{474}périodiques et les variations séculaires on aura les valeurs complètes des élémens pour tout instant.
\par
Il conviendra de choisir pour les parties constantes des élémens \(\AscendingNode,\ i,\ \varphi,\ \tilde\omega\), d’après lesquelles on calcule les perturbations, les valeurs moyennes mêmes, c’est à dire les constantes introduites par l’intégration, et pour [celles de] \(L\) et \(n\) les quantités \(\bar L\) et \(\bar n+\bar\varepsilon\). Mais on voit que pour effectuer cela dans la pratique un calcul double sera indispensable. En effet après avoir [fait] le premier calcul, selon des élémens approchés quelconques, on déterminera par des méthodes connues les valeurs qu’il faut donner aux six constantes pour obtenir le meilleur accord avec les observations, et on répétera le calcul une seconde fois, en partant de ces valeurs. À moins que les premières valeurs n’aient été trop loin de la vérité, on ne sera certainement pas dans le cas de faire ce calcul pour la troisième fois.
\par\endgroup

\par\Needspace{9\baselineskip}\bigskip
\pdfbookmark[3]{Exposition, [24]}{orig-pallas-II-article24}
\begin{center}[\textbf{24}].\end{center}
\begingroup
\makeatletter
\def\@makefnmark{\hbox{\normalfont\@thefnmark}}
\makeatother
\noindent\hspace*{\parindent}Dans le cas d’un rapport rationel de \(n\text{ et }n'\), la valeur de \(n+\delta n\) contiendra une partie proportionnelle au tems ou une variation séculaire, et le moyen mouvement \(\int n\mathrm{d}t\) contiendra un terme proportionnel au quarré du tems. On peut s’en tenir pour les besoins actuels de l’astronomie, mais nous verrons que la considération des termes dépendants des puissances supérieures des masses rend une \textit{forme périodique} à cette équation séculaire en apparence. Cela est d’autant plus remarquable, parceque effectivement la théorie des mouvemens de Pallas va nous offrir ce cas\HistoricalNoteEight{Voir p. 557---559.] }.
\par\endgroup

\par\Needspace{9\baselineskip}\bigskip
\pdfbookmark[3]{Exposition, [25]}{orig-pallas-II-article25}
\begin{center}[\textbf{25.}]\end{center}
\begingroup
\noindent\hspace*{\parindent}Nous indiquerons à présent une méthode très simple, de calculer complètement les perturbations de l’ordre du quarré de la force perturbatrice. Soit \(Q\mathrm{d}t\) la variation instantanée d’un élément, p. e. de \(\AscendingNode+\delta\AscendingNode\); \(Q\) dépendra des élémens de la planète perturbée et de la planète perturbante. Si l’on y substitue les valeurs de ces élémens justes au premier ordre des perturbations, il est clair que \(Q\) sera juste au second ordre (inclusiv.). Soient donc \SourceLeaf{475}\(a,\ b,\ c,\ e,\ f,\ g\) les valeurs moyennes des élémens de la planète perturbée, \(a+\Delta a,\ b+\Delta b,\ c+\Delta c,\ e+\Delta e,\ f+\Delta f,\ g+\Delta g\) les valeurs justes au premier ordre; et que \(a',\ b',\ c',\ e',\ f',\ g',\ a'+\Delta a'\) etc. désignent les mêmes quantités pour la planète perturbante. On pourra supposer
\[
\begin{alignedat}{2}
Q=Q^0&{}+\Delta a\cdot\left(\frac{\mathrm{d}Q^0}{\mathrm{d}a}\right)&&{}+\Delta a'\cdot\left(\frac{\mathrm{d}Q^0}{\mathrm{d}a'}\right)\\[3pt]
&{}+\Delta b\cdot\left(\frac{\mathrm{d}Q^0}{\mathrm{d}b}\right)&&{}+\Delta b'\cdot\left(\frac{\mathrm{d}Q^0}{\mathrm{d}b'}\right)\\[3pt]
&{}+\Delta c\cdot\left(\frac{\mathrm{d}Q^0}{\mathrm{d}c}\right)&&{}+\Delta c'\cdot\left(\frac{\mathrm{d}Q^0}{\mathrm{d}c'}\right)\\[3pt]
&\quad\text{etc.}&&\quad\text{etc.,}
\end{alignedat}
\]
\noindent si l’on se borne aux quantités de second ordre. Les quantités \(\Delta a,\allowbreak\ \Delta b,\allowbreak\ \Delta c,\allowbreak\ \Delta e,\allowbreak\ \Delta f,\allowbreak\ \Delta g\) contiennent chacune un terme proportionnel au tems et des fonctions périodiques de \(nt\) et \(n't\) ou .\ .\ .\ .\ .
\par\medskip\begin{center}\rule{.18\linewidth}{.3pt}\end{center}
\endgroup

\par\Needspace{12\baselineskip}\bigskip
\pdfbookmark[2]{Quatrième Section. [Zweiter Entwurf.]}{orig-pallas-II-fourth-second-draft}
\begin{center}{\large\bfseries Quatrième Section. [Zweiter Entwurf.]\par}\medskip
\textit{Développement des fonctions périodiques en séries.}\end{center}
\pdfbookmark[3]{Exposition, Zweiter Entwurf., 21}{orig-pallas-II-second-article21}
\begin{center}\textbf{21.}\end{center}
\begingroup
\noindent\hspace*{\parindent}On appelle fonction périodique d’une variable toute celle qui ne change pas en augmentant la valeur de cette variable d’une quantité constante: cette augmentation de la variable peut être appelée sa période. Une fonction à plusieurs variables peut être périodique relativement à quelques-unes d’entre elles, et non-périodique relativement à d’autres. On peut supposer que les variables relativement auxquelles une fonction est périodique, sont des arcs de cercle, et que la période de chacune est égale à \(360^0\) ou \(2\pi\). En effet si une fonction de \(x,y,z\) etc. ne change pas en augmentant \(x\) de \(a\), \(y\) de \(b\), \(z\) de \(c\) etc., on n’a qu’à introduire à la place des variables \(x,y,z\) etc. celles-ci: \(x'=\frac{2\pi x}{a}\), \(y'=\frac{2\pi y}{b}\), \(z'=\frac{2\pi z}{c}\) etc.
\par
Considérons d’abord la fonction périodique \(\mathrm{X}\) d’une seule variable \(x\), et supposons
\[
\begin{aligned}
\mathrm{X}={}&a+a'\cos x+a''\cos2x+a'''\cos3x+\text{etc.}\\
&{}+\beta'\sin x+\beta''\sin2x+\beta'''\sin3x+\text{etc.}
\end{aligned}
\]
\noindent\SourceLeaf{476}On aura \(a=\frac{\int\mathrm{X}\mathrm{d}x}{2\pi}\), l’intégrale étant prise de \(x=0\) jusqu’à \(x=2\pi\). En effet l’intégration indéfinie nous donne
\[
\begin{aligned}
\int\mathrm{X}\mathrm{d}x={}&\text{Const.}+ax+a'\sin x+\tfrac12a''\sin2x+\tfrac13a'''\sin3x+\text{etc.}\\
&{}-\beta'\cos x-\tfrac12\beta''\cos2x-\tfrac13\beta'''\cos3x-\text{etc.}
\end{aligned}
\]
\noindent et puisque, excepté le terme \(ax\), tous les autres ont la même valeur pour \(x=0\) et pour \(x=2\pi\), la valeur de l’intégrale entre ces limites sera \(2\pi a\). On aura de la même manière
\[
\setlength{\arraycolsep}{4pt}
\begin{array}{lll}
a'=\dfrac{\int\mathrm{X}\cos x\mathrm{d}x}{\pi},&a''=\dfrac{\int\mathrm{X}\cos2x\mathrm{d}x}{\pi},&a'''=\dfrac{\int\mathrm{X}\cos3x\mathrm{d}x}{\pi}\quad\text{etc.}\\[4pt]
\beta'=\dfrac{\int\mathrm{X}\sin x\mathrm{d}x}{\pi},&\beta''=\dfrac{\int\mathrm{X}\sin2x\mathrm{d}x}{\pi},&\beta'''=\dfrac{\int\mathrm{X}\sin3x\mathrm{d}x}{\pi}\quad\text{etc.}
\end{array}
\]
\par\endgroup

\par\Needspace{9\baselineskip}\bigskip
\pdfbookmark[3]{Exposition, Zweiter Entwurf., 22}{orig-pallas-II-second-article22}
\begin{center}\textbf{22.}\end{center}
\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\setlength{\lineskip}{4pt}\setlength{\lineskiplimit}{4pt}
\noindent\hspace*{\parindent}Nous venons de prouver que \textit{s’il existe} une série
\[
\begin{aligned}
&a+a'\cos x+a''\cos2x+a'''\cos3x+\text{etc.}\\
&\quad{}+\beta'\sin x+\beta''\sin2x+\beta'''\sin3x+\text{etc.,}
\end{aligned}
\]
\noindent égale à la fonction \(\mathrm{X}\), les coëfficiens \(a\), \(a'\), \(\beta'\), \(a''\), \(\beta''\) etc. seront conformes aux formules indiquées. Mais comme la possibilité générale d’un tel développement pourrait paraître douteuse, il sera à propos de traiter encore séparément le théorème inverse.
\par
Supposons donc que \(\mathrm{f}x\) exprime une fonction de \(x\), soit périodique ou non, mais dont la valeur reste toujours \textit{finie}, tandisque \(x\) est entre \(0\) et \(2\pi\). Soit, en étendant les intégrales de \(x=0\) jusqu’à \(x=2\pi\),
\[
\begin{gathered}
\int\mathrm{f}x.\mathrm{d}x=2\pi a,\quad\int\mathrm{f}x.\cos x.\mathrm{d}x=\pi a',\\[3pt]
\int\mathrm{f}x.\cos2x.\mathrm{d}x=\pi a'',\quad\int\mathrm{f}x.\cos3x.\mathrm{d}x=\pi a'''\text{etc.}\\[3pt]
\int\mathrm{f}x.\sin x.\mathrm{d}x=\pi\beta',\quad\int\mathrm{f}x.\sin2x.\mathrm{d}x=\pi\beta'',\\[3pt]
\int\mathrm{f}x.\sin3x.\mathrm{d}x=\pi\beta'''\text{etc.}
\end{gathered}
\]
\noindent et cherchons à déterminer la valeur de la série
\[
\tag*{(T)}\begin{aligned}
&a+a'\cos t+a''\cos2t+a'''\cos3t+\text{etc.}\\
&\quad{}+\beta'\sin t+\beta''\sin2t+\beta'''\sin3t+\text{etc.}
\end{aligned}
\]
\noindent Comme évidemment elle est une fonction périodique de \(t\), il sera permis de \SourceLeaf{477}supposer \(t\) entre \(0\) et \(2\pi\): nous verrons ci-après qu’il faut distinguer le cas où \(t\) est entre ces limites exclusivement, de celui où \(t=0\) ou \(=2\pi\).
\par
Considérons d’abord la suite plus générale
\[
\tag*{(U)}\begin{aligned}
&a+a'\tfrac{1-e}{1+e}\cos t+a''\left(\tfrac{1-e}{1+e}\right)^2\cos2t+a'''\left(\tfrac{1-e}{1+e}\right)^3\cos3t+\text{etc.}\\[3pt]
&\quad{}+\beta'\tfrac{1-e}{1+e}\sin t+\beta''\left(\tfrac{1-e}{1+e}\right)^2\sin2t+\beta'''\left(\tfrac{1-e}{1+e}\right)^3\sin3t+\text{etc.}
\end{aligned}
\]
\noindent Remarquons qu’elle est l’intégrale
\[
\begin{aligned}
&\int\frac{1}{2\pi}\mathrm{f}x.\mathrm{d}x.\Bigl(1+2\frac{1-e}{1+e}\cos(x-t)\\[3pt]
&\qquad{}+2\left(\frac{1-e}{1+e}\right)^2\cos2(x-t)+2\left(\frac{1-e}{1+e}\right)^3\cos3(x-t)+\text{etc.}\Bigr),
\end{aligned}
\]
\noindent prise de \(x=0\) jusqu’à \(x=2\pi\). La série sous parenthèse est égale à
\[
\frac{1-\left(\frac{1-e}{1+e}\right)^2}{1+\left(\frac{1-e}{1+e}\right)^2-2\frac{1-e}{1+e}\cos(x-t)}
=\frac{e}{\sin\tfrac12(x-t)^2+ee\cos\tfrac12(x-t)^2},
\]
\noindent comme on peut aisément vérifier par la multiplication. Ainsi on a
\[
{}^{\mathrm{e}}_{\mathrm{e}}\!U=\frac{1}{2\pi}\int\frac{e\mathrm{f}x.\mathrm{d}x}{\sin\tfrac12(x-t)^2+ee\cos\tfrac12(x-t)^2},
\]
\noindent prenant l’intégrale de \(x=0\) jusqu’à \(x=2\pi\). Maintenant introduisons une autre variable \(y\) telle qu’on ait
\[
\operatorname{tang}\tfrac12(x-t)=e\operatorname{tang}\tfrac12y,
\]
\noindent où l’on peut supposer \(\tfrac12y\) dans le même quadrant où est \(\tfrac12(x-t)\) (pourvu que \(e\) soit positif). On aura donc
\[
U=\frac{1}{2\pi}\int\mathrm{f}x.\mathrm{d}y,
\]
\noindent l’intégration étant étendue de la valeur de \(y\) qui répond à \(x=0\) jusqu’à celle qui répond à \(x=2\pi\), c’est à dire, de \(y=\theta-\pi\) jusqu’à \(y=\theta+\pi\), si l’on fait
\[
e\operatorname{cotang}\tfrac12t=\operatorname{tang}\tfrac12\theta
\]
\noindent et qu’on prenne \(\theta\) entre \(-90^0\) et \(+90^0\).
\par
Or on voit que \(T\) est la limite de \(U\), \(e\) décroissant à l’infini. Supposons donc \(e\) infiniment petit, \(\theta\) le sera aussi, du moins si l’on excepte le cas \(t=0\), duquel nous parlerons séparément. Donc puisque la valeur de \(\mathrm{f}x\) est toujours\SourceLeaf{478} finie, la valeur de l’intégrale \(\int\mathrm{f}x.\mathrm{d}y\) prise entre \(y=-\pi\) et \(y=\theta-\pi\) et de même la valeur entre \(y=\pi\) et \(y=\theta+\pi\) sera infiniment petite. De plus il est évident, que pour toutes les valeurs de \(y\) entre \(-\pi\) et \(+\pi\) et dont la différence à ces limites est finie, \(x\) diffère infiniment peu de \(t\), et par conséquent \(\mathrm{f}x\) infiniment peu de \(\mathrm{f}t\). Ainsi l’intégrale \(\int\mathrm{f}x.\mathrm{d}y\) prise de \(y=\theta-\pi\) jusqu’à \(y=\theta+\pi\) différera infiniment peu de la même intégrale prise de \(y=-\pi\) jusqu’à \(y=+\pi\) (la différence est généralement et rigoureusement nulle, toutes les fois que \(\mathrm{f}\) est une fonction périodique), et celle-ci à son tour différera infiniment peu de l’intégrale \(\int\mathrm{f}t.\mathrm{d}y\) prise entre les mêmes limites, c. à d. de \(2\pi\mathrm{f}t\). On a donc \(T=\mathrm{f}t\).
\par
Dans le cas \(t=0\), l’intégration dans la formule \(U=\frac{1}{2\pi}\int\mathrm{f}x.\mathrm{d}y\) doit s’étendre de \(y=0\) jusqu’à \(y=2\pi\). Pour toutes les valeurs de \(y\) entre \(0\) et \(\pi\), dont la distance à ces limites est finie, \(x\) sera infiniment petit; mais pour toutes les valeurs de \(y\) entre \(\pi\) et \(2\pi\), dont la distance à ces limites est finie, \(x\) différera infiniment peu de \(2\pi\). Ainsi l’intégrale \(\int\mathrm{f}x.\mathrm{d}y\) prise de \(y=0\) jusqu’à \(y=\pi\) différera infiniment peu de l’intégrale \(\int\mathrm{f}0.\mathrm{d}y\), c. à d. de \(\pi\mathrm{f}0\); mais prise de \(y=\pi\) jusqu’à \(y=2\pi\) elle différera infiniment peu de \(\int\mathrm{f}2\pi.\mathrm{d}y\), c. à d. de \(\pi\mathrm{f}2\pi\), de sorte qu’on ait \(T=\frac12(\mathrm{f}0+\mathrm{f}2\pi)\). Au reste, lorsque \(\mathrm{f}\) désigne une fonction périodique, ce résultat est compris sous la formule générale \(T=\mathrm{f}t\).
\par\medskip\begin{center}\rule{.24\linewidth}{.3pt}\end{center}
\endgroup

\clearpage
\SourceLeaf{479}
\pdfbookmark[1]{Nachlass III. Specielle Störungen der Pallas durch Jupiter. Erste Rechnung.}{orig-pallas-III}
\fancyhead[L]{\small NACHLASS. STÖRUNGEN DER PALLAS}
\begin{center}
{\Large NACHLASS.\par}
\bigskip
{\large [III. SPECIELLE STÖRUNGEN DER PALLAS DURCH JUPITER. ERSTE RECHNUNG.]\par}
\medskip
[OCTOBER—DECEMBER 1810.]
\end{center}
\par\Needspace{9\baselineskip}\bigskip
\pdfbookmark[2]{Erste Rechnung, [1]}{orig-pallas-III-fragment1}
\begin{center}[1.]\end{center}
\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\setlength{\lineskip}{4pt}\setlength{\lineskiplimit}{4pt}
\noindent\hspace*{\parindent}[Die Rechnung bezieht sich auf die Störungen der Elemente und erstreckt sich über den 3000 Tage umfassenden Zeitraum von 1803 Juni 30 bis 1811 September 16, welcher in 60 Intervalle zu je 50 Tagen eingetheilt wurde, so dass die Rechnungen im Ganzen für 61 Zeitmomente auszuführen waren. Sie stützt sich im Wesentlichen auf Formeln, die mit unerheblichen Modificationen in der »Exposition d’une nouvelle méthode« etc. abgeleitet sind; vgl. Art. 20 dieser Abhandlung (Seite 464 dieses Bandes).
\par
Unter Annahme der Ebene der Pallasbahn als Grundebene wurden die folgenden Bezeichnungen benutzt:
\begin{center}
\begin{tabular}{@{}r@{\ }p{.86\linewidth}@{}}
\(r={}\)&Radius Vector der Pallas\\
\(v={}\)&heliocentrische Länge der Pallas in ihrer Bahn\\
\(E={}\)&excentrische Anomalie der Pallas\\
\(r'={}\)&Radius Vector des Jupiter\\
\(w'={}\)&heliocentrische Länge des Jupiter in seiner Bahn\\
\(v'={}\)&Länge des Jupiter, projicirt auf die Ebene der Pallasbahn\\
\(\beta'={}\)&Breite des Jupiter über der Ebene der Pallasbahn\\
\(\rho={}\)&gegenseitige Entfernung von Pallas und Jupiter\\
\(\mu={}\)&Jupitersmasse in Einheiten der Sonnenmasse\\
\(k={}\)&Constante der Theoria motus
\end{tabular}
\end{center}
\[
\begin{gathered}
\left.
\begin{aligned}
\begin{gathered}a,\ e,\ \varphi,\ \tilde\omega,\ p=a(1-ee),\\ n,\ \varepsilon,\ i,\ \AscendingNode\end{gathered}&=\text{Elemente der Pallasbahn}\\
a',\ e'\ \text{etc.}&=\text{Elemente der Jupitersbahn}
\end{aligned}
\right\}\quad\\
\text{in ihrer gewöhnlichen Bedeutung.}
\end{gathered}
\]
\par
Wenn man zur Abkürzung setzt:
\[
\begin{aligned}
r'\cos\beta'\cos(v-v')&=\xi&\qquad\frac{1}{\rho^{3}}-\frac{1}{r'^{3}}&=\Delta\\
r'\cos\beta'\sin(v-v')&=\eta&&\\
r'\sin\beta'&=\zeta&\frac{\mu k\mathrm{d}t}{\BareRoot{p}}&=(1),
\end{aligned}
\tag*{1)}
\]
\SourceLeaf{480}womit auch \(rr+r'r'-2r\xi=\rho\rho\) wird, so berechnen sich die Grössen \(T,V,W\), welche sich hier von den gleichbezeichneten Grössen in der Exposition Art. 15 (Seite 458) durch die Factoren \(-\dfrac{a}{\cos\varphi}\) resp. \(-\dfrac{ar}{\cos\varphi}\) resp. \(+\dfrac{ar}{\cos\varphi}\) unterscheiden, nach den Formeln:
\[
T=\frac{(1)r}{\rho^{3}}-(1)\Delta\xi,\qquad V=(1)r\Delta\eta,\qquad W=(1)r\Delta\zeta,
\tag*{2)}
\]
und hieraus finden sich die Beträge der momentanen Störungen während des Zeitraums \(\mathrm{d}t\):
\[
\begin{aligned}
\mathrm{d}i&=\cos(v-\AscendingNode).W\\
\mathrm{d}\AscendingNode&=(2)\sin(v-\AscendingNode).W\\
\mathrm{d}n&=(4)\sin(v-\tilde\omega).T+\frac{(5)}{rr}V\\
\mathrm{d}\varphi&=(6)\sin(v-\tilde\omega).T+\frac{(6)(\cos(v-\tilde\omega)+\cos E)}{r}V\\
\mathrm{d}\tilde\omega&=A+(7)\cos(v-\tilde\omega).T\\
&\qquad+(8)\sin(\dot v-\tilde\omega).\left(1+\frac{p}{r}\right)V\\
\mathrm{d}\varepsilon&=A+(9)rT+(10)\cos(v-\tilde\omega).T\\
&\qquad+(11)\sin(v-\tilde\omega).\left(1+\frac{p}{r}\right)V,
\end{aligned}
\tag*{3)}
\]
wo der Kürze halber bezeichnet ist
\[
A=(3)\sin(v-\AscendingNode).W
\]
\[
\begin{aligned}
(2)&=\frac{1}{\sin i}&\qquad(7)&=\frac{p}{e}\\[3pt]
(3)&=\operatorname{tang}\tfrac{1}{2}i&(8)&=-\frac{1}{e}\\[3pt]
(4)&=3aen&(9)&=2\cos\varphi\\[3pt]
(5)&=3apn&(10)&=a\cos\varphi^{2}\operatorname{tang}\tfrac{1}{2}\varphi\\[3pt]
(6)&=-a\cos\varphi&(11)&=-\operatorname{tang}\tfrac{1}{2}\varphi.]
\end{aligned}
\]
\par\endgroup

\par\Needspace{9\baselineskip}\bigskip
\pdfbookmark[2]{Erste Rechnung, [2]}{orig-pallas-III-fragment2}
\begin{center}[2.]\end{center}
\begingroup
\GaussNewcommand{\IIILeaderPoint}{.\kern1.1pt}
\GaussNewcommand{\IIILeaderUpperLeft}{\rlap{\kern-.05em\raisebox{.5ex}{.}}\IIILeaderPoint}
\GaussNewcommand{\IIILeaderUpperRight}{\rlap{\kern.12em\raisebox{.5ex}{.}}\IIILeaderPoint}
\noindent\hspace*{\parindent}[Zur Berechnung der heliocentrischen Pallasörter, d. h. der Grössen \(r\) und \(v\), wurde das Elementensystem zum Grunde gelegt, welches die bisher beobachteten sechs Oppositionen möglichst gut darstellt und welches in der Disquisitio de elementis ellipticis Palladis art. 14 abgeleitet wurde (Band VI S. 24); reducirt auf das mittlere Aquinoctium 1803 Juni 30 (die Präcession in 181 Tagen ist gleich \(24'',\!83\)) ist dieses System das folgende:
\begin{center}
\fontsize{10}{12}\selectfont
\setlength{\tabcolsep}{3pt}

\end{center}
\par
\SourceLeaf{481}
Die heliocentrischen Jupitersörter, zur Berechnung der Grössen \(r',\,v',\,\beta'\), kann man aus den \textsc{Bouvard}schen Tafeln entnehmen. Da indessen die Berechnung von 61 Örtern nach diesen Tafeln eine sehr grosse Mühe erfordern würde, und auch die allergrösste Schärfe in den Jupitersörtern nicht erfordert wird, so kann man sich des folgenden Kunstgriffs*)\HistoricalUnmarkedNote{[*) Vgl. \textsc{Gauss} n \textsc{Olbers} 26. Nov. 1810; S. 415 dieses Bandes.]} bedienen, der im Wesentlichen darin besteht, dass man sich für die erste und zweite Hälfte des in Betracht kommenden Zeitraums von 3000 Tagen je ein elliptisches Elementensystem verschafft, das die Bewegung Jupiters genau genug darstellt.
\par
Dazu entnimmt man aus den \textsc{Bouvard}schen Tafeln die heliocentrischen Örter des Jupiter für die Anfangsepoche 1803 Juni 30 (Paris) \(=1803+181^{d}\), für die Endepoche 1811 September 16 \(=1803+3181^{d}\) und für die in der Mitte liegende Epoche 1807 August 8 \(=1803+1681^{d}\), nemlich:
\begin{center}
\setlength{\tabcolsep}{6pt}
\begin{tabular}{r|c|c|r}
 & helioc. Länge & Breite & \(\log r'\)\\[3pt]
\(1803.\ 181^{d}\) & \(188^{0}\,32'\,23'',\!3\) & \(+1^{0}\,18'\,52'',\!6\) & \(0,7367964\)\\[3pt]
\(1681\) & \(307\quad56\quad19,2\) & \(-0\quad38\quad49,7\) & \(0,7061432\)\\[3pt]
\(3181\) & \(82\quad47\quad10,8\) & \(-0\quad21\quad19,8\) & \(0,7081999.\)
\end{tabular}
\end{center}
\par
Die Reduction auf die Ekliptik beträgt für die drei Örter resp. \(+0'',\!2\), \(-23'',\!4\), \(+14'',\!1\). Es ergeben sich also die den drei Epochen entsprechenden Längen in der Bahn, reducirt auf das mittlere Äquinoctium 1803 Juni 30, wenn man die Präcession in \(3000^{d}\) zu \(411'',\!5\) annimmt, resp. gleich \(188^{0}\,32'\,23'',\!1\), \(307^{0}\,53'\,16'',\!8\), \(82^{0}\,40'\,5'',\!2\).
\par
Aus den beiden Örtern für \(1803.181^{d}\) und \(1803.1681^{d}\) kann nun das Elementensystem I bestimmt werden, das zur Berechnung der Jupitersörter für die erste Hälfte des Zeitraums dient, und aus den beiden letztern Örtern findet sich das Elementensystem II für die zweite Hälfte unseres Zeitraums. Und zwar geben zunächst die heliocentrischen Längen und Breiten nach der in Art. 110 der Theoria motus auseinander gesetzten Methode
\[
\begin{array}{lll}
\text{System \rlap{\kern-.08em\raisebox{1.7ex}{.}}I.}&\AscendingNode'=98^{0}\,23'\,47''&i'=1\quad18\quad53\\[5pt]
\text{System II.}&\AscendingNode'=98^{0}\,22'\,16''&i'=1\quad18\quad49
\end{array}
\]
\par
Ferner ergeben die Längen in der Bahn und die Radien Vectoren nach der in der Theoria motus Artt. 88—96 beschriebenen Methode die übrigen Elemente:
\begin{center}
\fontsize{10}{12}\selectfont
\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}p{.39\linewidth}rr@{}}
 & System I & System II\\[3pt]
\raggedright Epoche der mittlern Länge 1807 August 8 \IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint & \(300^{0}\,45'\,35''\) & \(300^{0}\,38'\,14''\)\\[4pt]
\raggedright Mittlere tägliche siderische Bewegung \IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint & \(299'',\!1063\) & \(299'',\!1053\)\\[4pt]
\raggedright Länge der Sonnennähe \IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint & \(12^{0}\,3'\,14''\) & \(12^{0}\,12'\,17''\)\\[4pt]
\raggedright Logarithm der Excentricität \IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint & \(8,686027\) & \(8,687916\)\\[4pt]
 & \(e=\sin2^{0}\,46'\,54''\) & \(=\sin2^{0}\,47'\,38''\)\\[4pt]
\raggedright Logarithm der halben grossen Axe \IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderUpperLeft\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint & \(0,716256\) & \(0,716257.\)
\end{tabular}
\end{center}
\par
Offenbar muss der Jupitersort für \(1803.1681^{d}\), aus beiden Systemen berechnet, sich als ein und derselbe erweisen.]
\endgroup

\par\Needspace{9\baselineskip}\bigskip
\pdfbookmark[2]{Erste Rechnung, [3]}{orig-pallas-III-fragment3}
\begin{center}[3.]\end{center}
\begingroup
\GaussNewcommand{\IIIthreeSum}[2][4.25pt]{\raisebox{-#1}[0pt][0pt]{\(#2\)}}
\GaussNewcommand{\IIIthreeStroke}{\text{\kern.2em\raisebox{1.1ex}{\rule{.3em}{.2pt}}}}
\GaussNewcommand{\IIIthreeLowPoint}{\text{\kern.02em\raisebox{-.5ex}{.}}}
\GaussNewcommand{\IIIthreeMarkedComma}{\mathord{\text{\rlap{\kern.17em\raisebox{1.1ex}{.}}\rlap{\kern.26em\raisebox{-.1ex}{.}},\kern.35em}}}
\noindent\hspace*{\parindent}[Die Rechnungsvorschriften gestalten sich nun folgendermassen: nachdem man sich die eben erwähnten Elementensysteme für Pallas und Jupiter verschafft hat, ergeben sich die Pallascoordinaten \(r\) und \(v\) ohne Weiteres nach den gewöhnlichen Formeln der elliptischen Bewegung; zur Berechnung der Jupiterscoordinaten \(r'\), \(v'\), \(\beta'\) muss, nachdem man nach den Formeln der elliptischen Bewegung \(r'\) und \(w'\) gefunden hat, noch erst das Elementensystem auf die Pallasebene transformirt werden, indem man nach den Formeln des Art. 15 der Exposition (Seite 459 dieses Bandes) die Grössen \(I\), \(\Delta\), \(N\) berechnet. Da die Werte von \(i'\) und \(\AscendingNode'\) in beiden Systemen I und II sehr wenig verschieden sind, so kann man für beide Systeme dieselben Werte annehmen, die sich aus den Mittelwerthen \(i' = 1^0\,18'\,51''\) und \(\AscendingNode' = 98^0\,23'\,1''\) ergeben, nemlich:
\par
\Needspace{7\baselineskip}
Aufsteigender Knoten der Jupitersbahn auf der Pallasbahn:
\begin{center}

\end{center}
\vspace{7pt}
\endgroup
\end{landscape}
\par
Nach den Formeln des Art. 15 der Exposition ergeben sich dann \(v'\) und \(\beta'\).
\par
Nach den Formeln 1 berechnet man nun die Grössen \(\xi\), \(\eta\), \(\zeta\), \(\rho\), \(\Delta\), (1); der letztere Ausdruck wird in unserm Falle, wenn die Jupitersmasse zu \(\dfrac{1}{1067{,}2865}\), also \(\log \mu = 6{,}9717190-10\), angenommen wird, gleich 2,0130038; \(\mathrm{d}t\) ist gleich 50 zu nehmen. Des Weitern finden sich aus den Formeln 2 die Grössen \(T\), \(V\), \(W\) und aus 3 die momentanen Störungsgrössen \(\mathrm{d}i\), \(\mathrm{d}\AscendingNode\) etc. für jeden Zeitmoment und zwar bereits mit dem Intervall 50 multiplicirt. Die numerischen Werte von \(v\), \(r\), \(\rho\), \(T\), \(V\), \(W\), \(\mathrm{d}i\), \(\mathrm{d}\AscendingNode\) etc., wie sie die Rechnung ergeben hat, finden sich in folgender Tafel; dabei sind statt der Werte von \(\mathrm{d}n\) die von \(50\,\mathrm{d}n = \mathrm{d}n\,\mathrm{d}t\) gegeben, weil dieser Ausdruck zweimal integrirt wird:
\begin{landscape}
\SourceLeaf{483}
\begingroup
\fontsize{9}{10}\selectfont
\setlength{\tabcolsep}{1.5pt}
\GaussNewcommand{\arraystretch}{.76}
\begin{center}

\end{center}
\vspace{7pt}
\endgroup
\end{landscape}
\par
Nach den Vorschriften der Art. 18--19 der Exposition (Seite 462) und zwar nach den Formeln I erhält man die Integrale \(\delta i = \int \mathrm{d}i\), \(\delta\AscendingNode = \int \mathrm{d}\AscendingNode\) etc. und nach der Formel II auch das Doppelintegral \(\int \delta n\,\mathrm{d}t = \int\!\int \mathrm{d}n\,\mathrm{d}t = \int\!\int 50\,\mathrm{d}n\). So ergeben sich die Störungen der Elemente für alle zwischen den Tafelwerthen liegenden Zeitmomente, also für \(1803.206^{\mathrm d}\), \(1803.256^{\mathrm d}\) etc.; nur die Werthe von \(\delta\int n\,\mathrm{d}t = \int \delta n\,\mathrm{d}t\) gelten für die Tafelwerthe selbst. In der Tafel sind die Grössen \(\Sigma\mathrm{d}i\), \(\Sigma\mathrm{d}\AscendingNode\) etc. gegeben, welche den ersten Gliedern der genannten Formeln \(\theta f^{(-1)}t\) resp. \(\theta\theta f^{(-2)}t\) entsprechen und bereits einen sehr genäherten Werth der Störungen geben.
\par
Man kann also die Störungswerthe für jede beliebige Epoche interpoliren, und zwar erhält man für die Zeiten der sechs Oppositionen folgende Störungen der Elemente, wobei (genähert) die Elemente von \(1803+156^{\mathrm d}\) als Normalelemente betrachtet sind, indem die Constanten \(\alpha\) und \(\beta\) in den Formeln I und II der Exposition gleich Null gesetzt sind:
\begin{landscape}
\begingroup
\fontsize{9}{11}\selectfont
\setlength{\tabcolsep}{4pt}
\begin{center}

\end{center}
\vspace{7pt}
\endgroup
\end{landscape}
\endgroup

\begin{landscape}
\pdfbookmark[2]{Erste Rechnung, [4]}{orig-pallas-III-fragment4}
\begin{center}[4.]\end{center}
\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\setlength{\lineskip}{4pt}\setlength{\lineskiplimit}{4pt}
\setlength{\arraycolsep}{3pt}
\GaussNewcommand{\IIIfourDayComma}{\mathord{\rlap{\(^{\mathrm d}\)}{,}\kern.2em}}
\GaussNewcommand{\IIIfourVStroke}{\rlap{\kern.18em\raisebox{.6ex}{\rotatebox{25}{\rule{.25em}{.2pt}}}}}
\GaussNewcommand{\IIIfourPlusMark}{\mathord{+}\text{\rlap{\kern-.1em\raisebox{1.4ex}{\tiny .}}}}
\GaussNewcommand{\IIIfourLowComma}{\mathord{\text{\rlap{\kern.1em\raisebox{-.7ex}{.}},}}}
\GaussNewcommand{\IIIfourLowC}{\mathord{\underset{\smash{\raisebox{.5ex}{\tiny .}}}{c}}}
\noindent\hspace*{\parindent}[Es handelt sich nun darum, die Werthe der Normalelemente zu bestimmen, welche in Verbindung mit diesen Störungen die Oppositionen am besten darstellen, und es soll zu diesem Zwecke im Grossen und Ganzen der in den Art. 5--6 der Disquisitio de elementis ellipticis Palladis (vgl. auch dort das Beispiel in Art. 8) auseinander gesetzten Methode benutzt werden, wo (Band VI, Seite 4) die Beobachtungen der sechs Oppositionen, wie folgt, angegeben sind:
\begin{center}
\begingroup\setlength{\tabcolsep}{8pt}
\endgroup
\end{center}
\noindent und wobei folgende Bezeichnungen eingeführt wurden:
\begin{center}
\SourceLeaf{486}
%
\end{center}
\par
Als genäherte Werthe für die vier Elemente \(i\), \(\AscendingNode\), \(\varphi\), \(\tilde\omega\) bezogen auf das Äquinoctium 1803,0 wurde vorausgesetzt:
\[\begin{aligned}
i&=34^0\,37'\,47''&\qquad\AscendingNode&=172^0\,28'\,32''\\
\varphi&=14\quad12\quad51&\tilde\omega&=121\quad7\quad54.
\end{aligned}\]
\par
Aus den sechs beobachteten heliocentrischen Längen, reducirt auf das eben genannte Äquinoctium:
\[%
\]
und unter Annahme der für die sechs Zeiten mit Berücksichtigung der Störungen folgenden Werte von \(i\) und \(\AscendingNode\), nemlich:
\[%
\]
wurden nach den Formeln:
\[ \operatorname{tang}\delta = \operatorname{tang} i \sin(\alpha-\AscendingNode) \]
\[ \operatorname{tang}(v-\AscendingNode) = \frac{\operatorname{tang}(\alpha-\AscendingNode)}{\cos i} \]
die heliocentrischen Breiten wie folgt, gefunden:
\[%
\]
sowie die Längen in der Bahn:
\[%
\]
\par
Indem man des Weitern die Perihellänge und den Winkel \(\varphi\) nach den obigen Störungswerthen, wie folgt, ansetzt:
\[%
\]
folgen die wahren und die mittlern Anomalien, sowie die mittlern Längen:
\[%
\]
\par
Bringt man an die letztern Werthe die Störungsgrössen \(\delta\int n\,\mathrm{d}t+\delta\varepsilon\) mit umgekehrtem Zeichen an, so erhält man die mittlern Längen von den Störungen befreit, wie folgt:
\[%
\]
und leitet man endlich aus diesen Werthen die Epoche der mittlern Länge für \(1803.156^{\mathrm d}\) ab, indem man die mittlere Bewegung, angenommen zu \(770'',7332\) multiplicirt mit der Zwischenzeit davon in Abzug bringt, so kommt
\[%
\]
\par
\SourceLeaf{487}Diese sechs Werte müssten einander gleich sein, wenn unsere Näherungswerthe für die Normalelemente \(\tilde\omega\), \(\varphi\) und \(n\) die richtigen wären; aus ihren gegenseitigen Abweichungen können nun die Correctionen für die Perihellänge, den Winkel \(\varphi\), die mittlere Bewegung und der wahre Werth für die Epoche der mittlern Länge abgeleitet werden. Sind \(\Delta\tilde\omega\) und \(\Delta\varphi\) die Correctionen für die Grössen \(\tilde\omega\) und \(\varphi\), so ist der corrigirte Werth für die mittlere Länge in jeder der Oppositionen gleich (vgl. Band VI Seite 7 oben)
\[ L_0 + (m+1)\Delta\tilde\omega + n\Delta\varphi, \]
wo die Coefficienten \(m\) und \(n\) dieselbe Bedeutung haben, wie a. a. O. Ist ferner \(\Delta n\) die Correction für die mittlere Bewegung, so wird die corrigirte Epoche der mittlern Länge nach Abzug der Störungen
\[ \varepsilon_0 = (\varepsilon_0) + (m+1)\Delta\tilde\omega + n\Delta\varphi - t\Delta n \tag*{A)}\]
wo \(t\) die seit \(1803.156^{\mathrm d}\) verflossene Zeit und \((\varepsilon_0)\) die oben aus den Beobachtungen gerechneten Werte bedeutet.
\par
Aus diesen sechs Gleichungen kann man zunächst die Epoche eliminiren, indem man das Mittel aus ihnen nimmt, welches den corrigirten Werth der Epoche in der Form:
\[ \varepsilon_0 = \tfrac{1}{6}\Sigma(\varepsilon_0) + \tfrac{1}{6}\Sigma(m+1).\Delta\tilde\omega + \tfrac{1}{6}\Sigma n.\Delta\varphi - \tfrac{1}{6}\Sigma t.\Delta n \tag*{B)}\]
ergibt. Indem man dann jede der vorstehenden Gleichungen A) von diesem Mittel B) abzieht, erhält man sechs Gleichungen, welche nur die Unbekannten \(\Delta\tilde\omega\), \(\Delta\varphi\), \(\Delta n\) enthalten und welche man nach der Methode der kleinsten Quadrate auflöst. Im vorliegenden Falle ergibt die numerische Rechnung, dass \(\Delta\tilde\omega\) und \(\Delta\varphi\) äusserst klein sind, während
\[ \Delta n = +0'',0040 \]
folgt, womit die mittlere Bewegung wird:
\[ n = 770'',7372. \]
\par
Für die Epoche ergibt dann Gleichung B) den Werth:
\[ \varepsilon_0 = 254^{0}\,56'40'',14. \]
\par
Corrigirt man nun die oben gefundenen sechs Werthe von \((\varepsilon_0)\) durch Anbringung der eben gefundenen Correctionen nach den Gleichungen A), so werden diese jetzt:
\[\begin{array}{@{}r@{\;}r|r|r|r|r|r@{}}
\varepsilon_0={}&254^{0}\,56'41'',41 & 56'36'',35 & 56'44'',07 & 56'36'',88 & 56'43'',38 & 56'38'',74
\end{array}\]
so dass also nur die folgenden sehr geringfügigen Abweichungen der mittlern Längen übrig bleiben (vgl. Seite 418 dieses Bandes und Band VI Seite 320)
\[\begin{array}{@{}r@{\;}r|r|r|r|r|r@{}}
&+1'',27 & -3'',79 & +3'',93 & -3'',26 & +3'',24 & -1'',40.
\end{array}\]
\par
Zur Verbesserung der Werte von \(i\) und \(\AscendingNode\) verfährt man, wie folgt: aus den eben gefundenen Werthen von \(n\) ergibt sich für die verschiedenen Oppositionen:
\[\begin{array}{@{}r@{\;}r|r|r|r|r|r@{}}
n={}&770'',7255 & 770'',3928 & 770'',1373 & 770'',5010 & 770'',1580 & 768''\IIIfourLowComma2969
\end{array}\]
hieraus
\[\begin{array}{@{}r@{\;}r|r|r|r|r|r@{}}
p={}&0{,}415\,0673 & 0{,}415\,2715 & 0{,}415\,4043 & 0{,}415\,3194 & 0{,}415\,5755 & 0{,}416\,6936
\end{array}\]
und
\[\begin{array}{@{}r@{\;}r|r|r|r|r|r@{}}
r={}&0{,}523\,2726 & 0{,}515\,5612 & 0{,}353\,3230 & 0{,}449\,2234 & 0{,}537\,0545 & 0{,}472\,2233
\end{array}\]
\SourceLeaf{488}
weiter nach der Formel \(\sin(\beta-\gamma) = \dfrac{R\sin\beta}{r}\):
\[\begin{array}{@{}r@{\;}r|r|r|r|r|r@{}}
\beta-\gamma={}&12^{0}\,45'32'',02 & 4^{0}\,34'41'',98 & 20^{0}\,50'28'',02 & 13^{0}\,56'26'',89 & 10^{0}\,23'37'',27 & 2^{0}\,29'4'',78
\\
\gamma={}&+33\ 41\ \ 3,98 & +10\ 27\ \ 7,82 & -33\ 40\ 26,88 & +28\ 14\ 58,71 & +27\ 20\ 16,43 & -4\ 53\ \ 5,32
\end{array}\]
und hiemit endlich die Differenz
\[\begin{array}{@{}r@{\;}r|r|r|r|r|r@{}}
\gamma-\delta={}&-2'',32 & +2'',10 & +6'',66 & +3'',83 & -17'',53 & -4'',84.
\end{array}\]
\par
Nach Art. 6 der Disquisitio erhält man dann für jede Opposition eine Gleichung der Form:
\[ \IIIfourLowC\Delta\AscendingNode + f\Delta i = \gamma-\delta \]
wo die Grössen \(a\) und \(b\) fortgelassen sind und die \(c\) und \(f\) nahe dieselben numerischen Werthe haben, wie a. a. O.; unsere Gleichungen liefern uns die Correctionen, wenn wir die V. Opposition bei Seite lassen, da sie schlecht beobachtet war:
\[ \Delta\AscendingNode = -2'',5 \quad\text{und}\quad \Delta i = -1'', \]
womit
\[ \AscendingNode = 172^{0}\,28'29'',5 \quad\text{und}\quad i = 34^{0}\,37'46'' \]
wird. Nach Anbringung der hieraus folgenden Correctionen an die obigen Werte von \(\gamma\) bleiben folgende Unterschiede \(\gamma-\delta\) in den geocentrischen Breiten übrig (vgl. Seite 418 dieses Bandes und Band VI Seite 320):
\[\begin{array}{@{}r@{\;}r|r|r|r|r|r@{}}
&-1'',00 & +4'',11 & +5'',99 & +3'',98 & -15'',86 & -3'',34.
\end{array}\]
\par
Dass gefundene System der Normalelemente ist also das folgende:
\[\begin{aligned}
n&=770'',7372\\
\tilde\omega&=121^{0}\,7'54''\\
\varphi&=14\ 12\ 51\\
\log a&=0{,}442\,0669\\
\varepsilon&=254^{0}\,56'40'',14\\
i&=34\ 37\ 46\\
\AscendingNode&=172\ 28\ 29,5.]
\end{aligned}\]
\par\medskip\begin{center}\rule{.45\linewidth}{.3pt}\end{center}
\par\endgroup
\end{landscape}

\clearpage
\SourceLeaf{489}
\pdfbookmark[1]{Nachlass IV. Zweite Rechnung}{orig-pallas-IV}
\begin{center}
{\Large NACHLASS.\par}
\bigskip
[IV. SPECIELLE STÖRUNGEN DER PALLAS DURCH JUPITER. ZWEITE RECHNUNG.]\par
\medskip
[1810 DECEMBER.]\par
\bigskip
[1.]
\end{center}
\begingroup
\GaussNewcommand{\IVoneSum}[2][3.1pt]{\raisebox{-#1}[0pt][0pt]{\(#2\)}}
\GaussNewcommand{\IVoneMarkedComma}{\mathord{\text{\rlap{\kern.15em\raisebox{1.15ex}{\rule{.18em}{.25pt}}},\kern.25em}}}
\GaussNewcommand{\IVoneAboveMinus}{\text{\rlap{\kern.02em\raisebox{.95ex}{\tikz[baseline=0pt,x=1em,y=1ex]{\draw[line width=.15pt](0,.15) .. controls (.07,-.08) and (.16,-.10) .. (.24,0);}}}}}
\GaussNewcommand{\IVoneTrailingStroke}{\text{\kern.02em\raisebox{.5ex}{\rule{.22em}{.25pt}}}}
\noindent\hspace*{\parindent}[Nachdem die vorige erste Rechnung schon genäherte Werthe für die Störungen und für die Normalelemente der Pallas ergeben hat, kann man die ganze Rechnung nochmals wiederholen, indem man den ganzen Zeitraum von 1803 bis 1811 in sieben oder acht Perioden theilt und der Rechnung für jede dieser Perioden besondere Elemente zum Grunde legt, wie sie die erste Rechnung ergeben hat. Diese Perioden sollen anfänglich zu je 500 Tagen, und für die Zeiten, in denen die Störungen beträchtlicher werden, entsprechend kürzer gewählt werden; als in der Mitte dieser Perioden liegende Ruhepunkte nehmen wir demnach die Zeitmomente: \(1803+156^{\rm d}\), \(706^{\rm d}\), \(1206^{\rm d}\), \(1706^{\rm d}\), \(2106^{\rm d}\), \(2406^{\rm d}\), \(2756^{\rm d}\), \(3206^{\rm d}\). Nach den Resultaten der ersten Rechnung ergeben sich dann die Störungsbeträge für unsere acht Ruhepunkte:
\begin{landscape}
\begingroup
\fontsize{9}{11}\selectfont
\setlength{\tabcolsep}{3pt}
\begin{center}

\end{center}
\endgroup
\end{landscape}
\begin{landscape}
\noindent und damit die der Rechnung zum Grunde zu legenden Elemente der Pallas:
\begingroup
\fontsize{9}{11}\selectfont
\setlength{\tabcolsep}{3pt}
\begin{center}
%
\end{center}
\endgroup
\end{landscape}
\par
Mit Hülfe der für den ersten Ruhepunkt gefundenen Elemente berechnet man die Störungen bis \(1803.431^{\text{d}}\), mit Hülfe der für den zweiten gefundenen die von \(1803.481^{\text{d}}\) bis \(1803.931^{\text{d}}\), mit Hülfe der für den dritten geltenden die von \(1803.981^{\text{d}}\) bis \(1803.1431^{\text{d}}\) u.\,s.\,w. Im übrigen erfolgt die Rechnung in     genau derselben Weise wie in der vorstehenden ersten Rechnung. Die sich ergebenden numerischen Werthe findet man in der folgenden Tafel zusammengestellt:
\begin{landscape}
\SourceLeaf{490}
\begingroup
\fontsize{8}{9}\selectfont
\setlength{\tabcolsep}{1.3pt}
\GaussNewcommand{\arraystretch}{.65}
\begin{center}

\end{center}
\vspace{7pt}
\endgroup
\end{landscape}
\par
\begin{landscape}
Die siebente Opposition kann jetzt auch in den Bereich unserer Rechnungen gezogen werden, da aus den neuerdings gemachten Beobachtungen sich folgendes Resultat für dieselbe ergibt (vgl. Band VI Seite 328):
\begingroup
\fontsize{9}{11}\selectfont
\setlength{\tabcolsep}{4pt}
\begin{center}
%
\end{center}
\endgroup
\end{landscape}
\endgroup

\begin{landscape}
\pdfbookmark[2]{Zweite Rechnung, [2]}{orig-pallas-IV-fragment2}
\begin{center}[2.]\end{center}
\begingroup
\setlength{\lineskip}{4pt}\setlength{\lineskiplimit}{4pt}
\setlength{\arraycolsep}{3pt}
\GaussNewcommand{\IVtwoDayComma}{\mathord{\rlap{\(^{\mathrm d}\)}{,}\kern.2em}}
\GaussNewcommand{\IVtwoLowNode}{\mathord{\underset{\smash{\raisebox{.4ex}{\rule{.28em}{.3pt}}}}{\AscendingNode}}}
\GaussNewcommand{\IVtwoBeforeVon}{\makebox[0pt][r]{\raisebox{.05ex}{\tiny .}\kern.12em}}
\noindent\hspace*{\parindent}[Für die einzelnen Oppositionen ergeben sich aus unserer Tafel die folgenden Werte für die Störungen:
\begin{center}
\begingroup\setlength{\tabcolsep}{7pt}
\begin{tabular}{@{}l r|r|r|r|r|r|r|r@{}}
\multicolumn{2}{c|}{\rule[-2pt]{0pt}{10pt}Opposition} & \(\delta i\) & \(\delta\AscendingNode\) & \(50\delta n\) & \(\delta\!\int n\mathrm{d}t\) & \(\delta\varphi\) & \(\delta\tilde\omega\) & \(\delta\varepsilon\)\\
\hline
I. & \(181\IVtwoDayComma02\) & \(-0'',05\) & \(+0'',45\) & \(-0'',601\) & \(-0'',10\) & \(-3'',61\) & \(+0'',02\) & \(+4'',68\)\\
II. & \(608,21\) & \(-11,17\) & \(+17,88\) & \(-17,204\) & \(-71,39\) & \(-77,82\) & \(-75,37\) & \(+39,23\)\\
III. & \(1064,47\) & \(-34,58\) & \(+0,81\) & \(-29,977\) & \(-300,94\) & \(-112,39\) & \(-275,95\) & \(-4,82\)\\
IV. & \(1585,61\) & \(-21,83\) & \(-12,48\) & \(-11,825\) & \(-529,81\) & \(-160,90\) & \(-420,12\) & \(+0,99\)\\
V. & \(2034,89\) & \(-16,26\) & \(-43,55\) & \(-28,115\) & \(-659,68\) & \(-280,59\) & \(-499,69\) & \(+147,52\)\\
VI. & \(2457,68\) & \(-67,39\) & \(-46,12\) & \(-123,425\) & \(-1271,15\) & \(-674,35\) & \(-1325,85\) & \(+10,77\)\\
VII. & \(2974,81\) & \(-152,12\) & \(-163,89\) & \(-94,923\) & \(-2421,91\) & \(-834,09\) & \(-1163,53\) & \(-179,74\)
\end{tabular}\endgroup
\end{center}
\par
Wir nehmen nun als genäherte Werthe für die Normalelemente, welche wieder etwa für \(1803.156^{\mathrm d}\) gelten
\[\begin{aligned}
i&=34^0\,37'\,46'',0&\qquad\varphi&=14^0\,12'\,47'',5\\
\AscendingNode&=172\quad28\quad29,5&\tilde\omega&=121\quad8\quad0
\end{aligned}\]
\[n=770'',7372\]
und berechnen zur Bestimmung ihrer Correctionen aus den beobachteten heliocentrischen Längen, gerade \hypertarget{orig-native-493-cont}{}\label{orig-native-493-cont}wie in der ersten Rechnung, die Werthe der Epoche der mittlern Länge wie folgt:
\begingroup\small
\[
\]
\endgroup
\par
Ferner ergeben sich die Werthe
\[%
\]
\par
Es folgen hieraus die Correctionen der Elemente:
\[\begin{aligned}
\Delta\tilde\omega&=-5'',8\\
\Delta\varphi&=-1,2\\
\Delta n&=-0,0012
\end{aligned}\]
und nach ihrer Anbringung die verbesserten Werthe
\[\begin{aligned}
\tilde\omega&=121^0\,7'\,54'',2&\qquad n&=770'',7360\\
\varphi&=14\quad12\quad46,3&\varepsilon&=254^0\,56'\,38'',19.
\end{aligned}\]
\par
Für die einzelnen Oppositionen erhält man für die Epoche:
\[%
\]
\SourceLeaf{494}\noindent und es bleiben folgende Unterschiede in den mittleren Längen übrig (vgl. Bd. VI S. 329):
\[%
\]
\par
Zur Bestimmung der Correctionen \(\Delta i\) und \(\Delta\AscendingNode\) stellt sich die Rechnung, wie folgt:
\begingroup\small
\[%
\]
\endgroup
\par
Hieraus ergeben sich wieder sieben Gleichungen \IVtwoBeforeVon von der Form
\[c\Delta\AscendingNode+f\Delta i=\gamma-\delta,\]
welche in unserm Falle lauten:
\[\begin{aligned}
+0,9870\,\Delta i+0,1252\,\Delta\AscendingNode&=+1'',64\\
+0,3815\,\Delta i+0,6436\,\Delta\AscendingNode&=-4,04\\
-0,9869\,\Delta i+0,1251\,\Delta\AscendingNode&=-4,10\\
+0,8918\,\Delta i-0,3365\,\Delta\AscendingNode&=-3,78\\
+0,8725\,\Delta i+0,3610\,\Delta\IVtwoLowNode&=-16,87\\
-0,1846\,\Delta i+0,6914\,\Delta\AscendingNode&=+3,50\\
-0,4725\,\Delta i-0,6154\,\Delta\AscendingNode&=-18,14.
\end{aligned}\]
\par
Da bei der Ausführung dieser Rechnung die Beobachtungen der siebenten Opposition noch nicht vorlagen und die Breite der fünften Opposition schlecht beobachtet war, so geben wir das Resultat nur mit Berücksichtigung der vier ersten und der sechsten Gleichung, nemlich
\[\Delta i=-1'',7\qquad\Delta\AscendingNode=-8'',6,\]
wonach die corrigirten Werthe
\[i=34^0\,37'\,44'',3\qquad\AscendingNode=172^0\,28'\,20'',9\]
werden. Nach Anbringung der gefundenen Correctionen bleiben folgende Unterschiede in den geocentrischen Breiten übrig (vgl. Band VI Seite 329):
\[\begin{array}{@{}r|r|r|r|r|r|r@{}}
-1'',08&-10'',20&-3'',52&-2'',39&(-21'',42)&-2'',11&-12'',08.]
\end{array}\]
\begin{center}\rule{.22\linewidth}{.3pt}\end{center}
\endgroup
\end{landscape}

\clearpage
\SourceLeaf{495}
\pdfbookmark[1]{Nachlass V. Allgemeine Störungen der Pallas durch Jupiter. Erste Rechnung.}{orig-pallas-V}
\fancyhead[L]{\small NACHLASS. STÖRUNGEN DER PALLAS}
\begin{center}
{\Large NACHLASS.\par}
\bigskip
{\large [V. ALLGEMEINE STÖRUNGEN DER PALLAS DURCH JUPITER. ERSTE RECHNUNG.]\par}
\medskip
[BEGONNEN 1811 AUGUST.]\par
\end{center}
\par\Needspace{9\baselineskip}\bigskip
\pdfbookmark[2]{Allgemeine Störungen, Erste Rechnung, [1]}{orig-pallas-V-fragment1}
\begin{center}[1.]\end{center}
\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\setlength{\lineskip}{4pt}\setlength{\lineskiplimit}{4pt}
\GaussNewcommand{\VonePallasMarks}{\makebox[.16em][l]{\raisebox{1.35ex}{\rule{.07em}{.07em}}}\kern-.16em\makebox[.16em][l]{\raisebox{-.5ex}{\rule{.14em}{.035em}}}}
\noindent\hspace*{\parindent}[Zur Entwickelung der allgemeinen Theorie der Störungen der Pallas durch Jupiter wurde im Grossen und Ganzen, wie bei der Rechnung der speciellen Störungen, die in der »Exposition etc.« (Seite 449 u. 465 dieses Bandes) auseinander gesetzte Methode angewandt. Da indessen hier beabsichtigt wird, die allgemeine Theorie zu geben und nicht nur die numerischen Werthe der Störungen für einen gewissen Zeitraum zu berechnen, so werden die Gleichungen für die Störungen hier in etwas anderer Form aufgestellt werden müssen als dort. Diese sollen darum hier noch einmal zusammengestellt werden, wobei die Bezeichnungsweise dieselbe bleiben soll, wie bei den frühern Rechnungen (Seite 473 dieses Bandes).
\par
Die Coordinaten von Pallas und Jupiter \(r,v,r',w'\) berechnen sich aus den elliptischen Elementen nach bekannten Formeln; ferner zur Berechnung der gegenseitigen Bahnlage dienen die Formeln (vgl. Seite 459 dieses Bandes):
\[
\begin{aligned}
\sin\tfrac12\mathrm{J}.\sin\tfrac12(\Delta+N)&=\sin\tfrac12(i'+i).\sin\tfrac12(\AscendingNode'-\AscendingNode)\\
\sin\tfrac12\mathrm{J}.\cos\tfrac12(\Delta+N)&=\sin\tfrac12(i'-i).\cos\tfrac12(\AscendingNode'-\AscendingNode)\\
\cos\tfrac12\mathrm{J}.\sin\tfrac12(\Delta-N)&=\cos\tfrac12(i'+i).\sin\tfrac12(\AscendingNode'-\AscendingNode)\\
\cos\tfrac12\mathrm{J}.\cos\tfrac12(\Delta-N)&=\cos\tfrac12(i'-i).\cos\tfrac12(\AscendingNode'-\AscendingNode),
\end{aligned}
\tag*{1)}
\]
aus denen sich
\begin{center}
\begin{tabular}{@{}r@{\,}p{.82\linewidth}@{}}
\(\mathrm{J}={}\)&Neigung beider Bahnebenen,\\
\(\AscendingNode+\Delta={}\)&Länge des Knotens der Jupitersbahn auf der \VonePallasMarks Pallasbahn, gezählt auf der letztern,\\
\(\AscendingNode'+N={}\)&»\quad »\quad »\quad »\quad »\quad »\quad »\quad »\quad »\quad »\quad »\quad erstern
\end{tabular}
\end{center}
ergeben. Weiter hat man zur Berechnung von \(v'\) und \(\beta'\) die Gleichungen
\[
\begin{aligned}
\operatorname{tang}(v'-\AscendingNode-\Delta)&=\cos\mathrm{J}.\operatorname{tang}(w'-\AscendingNode'-N)\\
\operatorname{tang}\beta'&=\operatorname{tang}\mathrm{J}.\sin(v'-\AscendingNode-\Delta)\\
\sin\beta'&=\sin\mathrm{J}.\sin(w'-\AscendingNode'-N),
\end{aligned}
\tag*{2)}
\]
\SourceLeaf{496}von denen eine der beiden letztern zur Controlle dienen kann. Ferner findet sich
\[
\begin{aligned}
\xi&=r'\cos\beta'\cos(v-v')&\quad\rho\rho&=r'r'+rr-2r\xi\\[.4em]
\eta&=r'\cos\beta'\sin(v-v')&\Delta&=\frac{1}{\rho^3}-\frac{1}{r'^3}\\[.4em]
\zeta&=r'\sin\beta'&&\\[.4em]
T&=\frac{\alpha r}{\rho^3}-\alpha\Delta\xi&&\\[.4em]
V&=\alpha r\Delta\eta&\alpha&=\frac{\mu a}{\cos\varphi}\mathpunct{\raisebox{.45ex}{.}}\\[.4em]
W&=\alpha r\Delta\zeta&&
\end{aligned}
\tag*{3)}
\]
Der Werth von \(\alpha\) ist noch mit der Zahl \(206265''\) zu multipliciren, womit man alle Grössen ausgedrückt in Bogensecunden erhält.
\par
Nach den Gleichungen 3, Seite 474, gelten dann für die Störungen der Neigung und der Knotenlänge die Relationen:
\[
\begin{aligned}
\frac{\mathrm{d}i}{n\mathrm{d}t}&=\cos(v-\AscendingNode).W\\[.5em]
\frac{\mathrm{d}\AscendingNode}{n\mathrm{d}t}&=\frac{1}{\sin i}\sin(v-\AscendingNode).W.
\end{aligned}
\tag*{4)}
\]
\par
Für die Störungen des Perihels ergibt eine leichte Transformation der genannten Gleichungen:
\[
\begin{aligned}
\frac{\mathrm{d}\tilde\omega}{n\mathrm{d}t}
&=(1-\cos i)\frac{\mathrm{d}\AscendingNode}{n\mathrm{d}t}
+\frac{p}{e}\cos(v-\tilde\omega).T\\
&\qquad-\frac{1}{e}\{2+e\cos(v-\tilde\omega)\}\sin(v-\tilde\omega).V.
\end{aligned}
\tag*{5)}
\]
\par
Für den halben Parameter \(p\), der an Stelle der Excentricität eingeführt werden soll, ergibt Gleichung 63 der Exposition mit Berücksichtigung der veränderten Bedeutung von \(V\):
\[
\frac{\mathrm{d}p}{n\mathrm{d}t}=-2a\cos\varphi^2.V,
\]
also
\[
\frac{\mathrm{d}\log p}{n\mathrm{d}t}=-2V.
\tag*{6)}
\]
\par
Des Weitern ergeben die Gleichungen 3, Seite 474,
\[
\begin{aligned}
\frac{\mathrm{d}\log\operatorname{hyp} n}{n\mathrm{d}t}
&=3ae\sin(v-\tilde\omega).T+\frac{3aa\cos\varphi^2}{rr}V\\[.7em]
\frac{\mathrm{d}\varepsilon}{n\mathrm{d}t}
&=\operatorname{tang}\tfrac12 i\sin(v-\AscendingNode).W\\
&\quad+\{2r\cos\varphi+p\operatorname{tang}\tfrac12\varphi\cos(v-\tilde\omega)\}T\\
&\quad-\operatorname{tang}\tfrac12\varphi(2+e\cos(v-\tilde\omega))\sin(v-\tilde\omega).V\\[.5em]
&=(1-\cos\varphi)\left(\frac{\mathrm{d}\tilde\omega}{n\mathrm{d}t}
 -(1-\cos i)\frac{\mathrm{d}\AscendingNode}{n\mathrm{d}t}\right)\\
&\quad+(1-\cos i)\frac{\mathrm{d}\AscendingNode}{n\mathrm{d}t}
 +2r\cos\varphi.T.
\end{aligned}
\tag*{7)}
\]
\par
Legt man nun der ganzen Rechnung sowohl für Pallas wie für Jupiter ein elliptisches Elementensystem zum Grunde, so sind offenbar die Grössen \(T,V,W\) ebenso wie die Differentialquotienten der Elemente periodische Functionen der mittlern Anomalien beider Planeten, also der Grössen \(M\) und \(M'\), und lassen sich durch trigonometrische Reihen darstellen nach Vielfachen dieser beiden Argumente. Man kann darum hier die in der Theoria interpolationis methodo nova tractata (Band III, Seite 265) gemachten Untersuchungen benutzen und die Coefficienten dieser Reihen bestimmen, indem man die numerischen Werthe von \(T,V,W\) für eine Reihe von Werthen von \(M\) und \(M'\) berechnet, die je eine ganze Periode umfassen.
\par
\SourceLeaf{497}Zu diesem Zwecke sollen die in der genannten Abhandlung abgeleiteten Formeln in den folgenden Artikeln noch einer Umformung unterworfen werden, durch welche sie für die Lösung der vorliegenden Aufgabe möglichst einfach gestaltet werden.]
\par
\endgroup

\clearpage
\begin{landscape}
\begingroup
\fontsize{9.5}{12}\selectfont
\fancyhead[L]{\small NACHLASS. STÖRUNGEN DER PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\setlength{\lineskip}{4pt}\setlength{\lineskiplimit}{4pt}
\pdfbookmark[2]{Allgemeine Störungen, Erste Rechnung, [2]}{orig-pallas-V-fragment2}
\begin{center}[2.]\end{center}
\GaussNewcommand{\VtwoLowPoint}{\makebox[0pt][l]{\kern-.05em\raisebox{-.4ex}{\rule{.065em}{.065em}}}}
\GaussNewcommand{\VtwoMarkedSin}{\mathop{\mathrm{sin}\text{\llap{\raisebox{-.6ex}{\rule{.06em}{.06em}}\kern.1em}}}}
\GaussNewcommand{\VtwoMarkedL}{\mathord{L\text{\rlap{\kern.06em\raisebox{1.2ex}{\rule{.06em}{.06em}}}}}}
\GaussNewcommand{\VtwoLeader}{\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}}
\par\noindent\hspace*{\parindent}[Sei \(X\) eine Function des Winkels \(x\) von der Form
\[
\begin{aligned} X &= \alpha_0 + \alpha_1\cos x + \alpha_2\cos 2x + \alpha_3\cos 3x + \cdots \\ &\quad + \beta_1\sin x + \beta_2\sin 2x + \beta_3\sin 3x + \cdots \end{aligned}
\]
und seien f\"ur \(\mu\) \"aquidistante Werthe von \(x\), nemlich \(x=0, a, 2a, 3a, \ldots (\mu-1)a\) die entsprechenden Werthe von \(X\), nemlich \(X = A_0, A_1, A_2, \ldots A_{\mu-1}\) gegeben; sei ferner \(\mu a = 360^{0}\), so dass die \(\mu\) Werthe von \(x\) den ganzen Kreisumfang in \(\mu\) gleiche Theile theilen, und nimmt man noch an, dass \(\mu\) eine gerade Zahl sei, so kann man, indem man \(\mu = 2m\) setzt, nach Art.\ 22 der Theoria interpolationis methodo nova tractata (Band III Seite 298) die \(2m\) Coefficienten \(\alpha_0, \alpha_1, \alpha_2 \ldots \alpha_m, \beta_1, \beta_2 \ldots \beta_{m-1}\) bestimmen und so eine angen\"aherte Darstellung der Function \(X\) erhalten.
\par\noindent\hspace*{\parindent}Aus dem in der genannten Abhandlung (Band III, Seite 299) abgeleiteten und dort mit \(T\) bezeichneten Ausdruck erh\"alt man zur Bestimmung der Coefficienten die folgenden Gleichungen:
\[
\begin{aligned}
m\alpha_n &= A_0 + A_1\cos na + A_2\cos 2na + \cdots + A_{\mu-1}\cos(\mu-1)na\\
m\beta_n &= A_1\sin na + A_2\sin 2na + \cdots + A_{\mu-1}\sin(\mu-1)na,
\end{aligned}
\]
wo dem Index \(n\) die Werte \(1, 2 \ldots m-1\) zu ertheilen sind, w\"ahrend
\[
\begin{aligned}
\mu\alpha_0 &= A_0 + A_1 + A_2 + A_3 + \cdots + A_{\mu-1}\\
\mu\alpha_m &= A_0 - A_1 + A_2 - A_3 + \cdots - A_{\mu-1}
\end{aligned}
\]
ist.
\par\noindent\hspace*{\parindent}Diese Gleichungen sind noch bedeutender Vereinfachungen f\"ahig:
\par\noindent\hspace*{\parindent}Es ist \(\cos(\mu-1)na = \cos na\) etc., \(\sin(\mu-1)na = -\sin na\) etc., so dass man schreiben kann:
\[
\begin{aligned}
m\alpha_n &= \tfrac12 B_0 + B_1\cos na + B_2\cos 2na + \cdots + B_{\frac{\mu}{2}-1}\cos\Big(\frac{\mu}{2}-1\Big)na + \tfrac12 B_{\frac{\mu}{2}}\cos\frac{\mu}{2}na\\
m\beta_n &= C_1\sin na + C_2\sin 2na + \cdots + C_{\frac{\mu}{2}-1}\sin\Big(\frac{\mu}{2}-1\Big)na,
\end{aligned}
\]
wo
\[
\begin{gathered}
B_0 = 2A_0,\quad B_1 = A_1+A_{\mu-1},\quad B_2 = A_2+A_{\mu-2},\quad \ldots\quad B_{\frac{\mu}{2}-1} = A_{\frac{\mu}{2}-1}+A_{\frac{\mu}{2}+1},\quad B_{\frac{\mu}{2}} = 2A_{\frac{\mu}{2}}\\[4pt]
C_1 = A_1-A_{\mu-1},\quad C_2 = A_2-A_{\mu-2},\quad \ldots\quad C_{\frac{\mu}{2}-1} = A_{\frac{\mu}{2}-1}-A_{\frac{\mu}{2}+1}.
\end{gathered}
\]
\par\noindent\hspace*{\parindent}Weiter ist
\[
\begin{gathered}
\cos\Big(\frac{\mu}{2}-1\Big)na = \mp\cos na \quad \text{etc.}\\[4pt]
\sin\Big(\frac{\mu}{2}-1\Big)na = \pm\sin na \quad \text{etc.,}
\end{gathered}
\]
wo das obere oder untere Zeichen gilt, je nachdem \(n\) ungerade oder gerade ist.
\SourceLeaf{498}
\par\noindent\hspace*{\parindent}Ist also \textls[140]{sowohl \(n\) wie \(\frac{\mu}{2}=m\) ungerade}, so hat man
\[
\tag*{1)}
\begin{array}{l}
m\alpha_n = \tfrac{1}{2}D_0 + D_1\cos na + D_2\cos 2na + \cdots + D_{\frac{\mu}{4}-\frac{1}{2}}\cos\left(\frac{\mu}{4}-\frac{1}{2}\right)na \\[4pt]
m\beta_n = \phantom{{}={}} E_1\sin na + E_2\sin 2na + \cdots + E_{\frac{\mu}{4}-\frac{1}{2}}\sin\left(\frac{\mu}{4}-\frac{1}{2}\right)na,
\end{array}
\]
wo
\[
\begin{gathered}
D_0 = B_0 - B_{\frac{\mu}{2}}, \quad D_1 = B_1 - B_{\frac{\mu}{2}-1}, \quad D_2 = B_2 - B_{\frac{\mu}{2}-2}, \quad \ldots \quad D_{\frac{\mu}{4}-\frac{1}{2}} = B_{\frac{\mu}{4}-\frac{1}{2}} - B_{\frac{\mu}{4}+\frac{1}{2}}\\[4pt]
E_1 = C_1 + C_{\frac{\mu}{2}-1}, \quad E_2 = C_2 + C_{\frac{\mu}{2}-2}, \quad \ldots \quad E_{\frac{\mu}{4}-\frac{1}{2}} = C_{\frac{\mu}{4}-\frac{1}{2}} + C_{\frac{\mu}{4}+\frac{1}{2}}.
\end{gathered}
\]
\par\noindent\hspace*{\parindent}Ist \textls[140]{\(n\) ungerade und \(\frac{\mu}{2}=m\) gerade}, so hat man:
\[
\tag*{2)}
\begin{array}{l}
m\alpha_n = \tfrac{1}{2}D_0 + D_1\cos na + D_2\cos 2na + \cdots + D_{\frac{\mu}{4}-1}\cos\left(\frac{\mu}{4}-1\right)na \\[4pt]
m\beta_n = \phantom{{}={}} E_1\sin na + E_2\sin 2na + \cdots + E_{\frac{\mu}{4}-1}\sin\left(\frac{\mu}{4}-1\right)na + \tfrac{1}{2}E_{\frac{\mu}{4}}\sin\frac{\mu}{4}na,
\end{array}
\]
wo wieder
\[
\begin{gathered}
D_0 = B_0 - B_{\frac{\mu}{2}}, \quad D_1 = B_1 - B_{\frac{\mu}{2}-1}, \quad \ldots \quad D_{\frac{\mu}{4}-1} = B_{\frac{\mu}{4}-1} - B_{\frac{\mu}{4}+1}\\[4pt]
E_1 = C_1 + C_{\frac{\mu}{2}-1}, \quad \ldots \quad E_{\frac{\mu}{4}-1} = C_{\frac{\mu}{4}-1} + C_{\frac{\mu}{4}+1}, \quad E_{\frac{\mu}{4}} = 2C_{\frac{\mu}{4}}.
\end{gathered}
\]
\par\noindent\hspace*{\parindent}Ist \textls[140]{\(n\) gerade und \(\frac{\mu}{2}=m\) ungerade}, so hat man dagegen:
\[
\tag*{3)}
\begin{array}{l}
m\alpha_n = \tfrac{1}{2}F_0 + F_1\cos na + F_2\cos 2na + \cdots + F_{\frac{\mu}{4}-\frac{1}{2}}\cos\left(\frac{\mu}{4}-\frac{1}{2}\right)na \\[4pt]
m\beta_n = \phantom{{}={}} G_1\sin na + G_2\sin 2na + \cdots + G_{\frac{\mu}{4}-\frac{1}{2}}\sin\left(\frac{\mu}{4}-\frac{1}{2}\right)na,
\end{array}
\]
wo
\[
\begin{gathered}
F_0 = B_0 + B_{\frac{\mu}{2}}, \quad F_1 = B_1 + B_{\frac{\mu}{2}-1}, \quad F_2 = B_2 + B_{\frac{\mu}{2}-2}, \quad \ldots \quad F_{\frac{\mu}{4}-\frac{1}{2}} = B_{\frac{\mu}{4}-\frac{1}{2}} + B_{\frac{\mu}{4}+\frac{1}{2}}\\[4pt]
G_1 = C_1 - C_{\frac{\mu}{2}-1}, \quad G_2 = C_2 - C_{\frac{\mu}{2}-2}, \quad \ldots \quad G_{\frac{\mu}{4}-\frac{1}{2}} = C_{\frac{\mu}{4}-\frac{1}{2}} - C_{\frac{\mu}{4}+\frac{1}{2}}.
\end{gathered}
\]
\par\noindent\hspace*{\parindent}Sind \textls[140]{\(n\) und \(\frac{\mu}{2}=m\) beide gerade}, so ist wieder:
\[
\tag*{4)}
\begin{array}{l}
m\alpha = \tfrac{1}{2}F_0 + F_1\cos na + F_2\cos 2na + \cdots + F_{\frac{\mu}{4}-1}\cos\left(\frac{\mu}{4}-1\right)na + \tfrac{1}{2}F_{\frac{\mu}{4}}\cos\frac{\mu}{4}na \\[4pt]
m\beta_n = \phantom{{}={}} G_1\sin na + G_2\sin 2na + \cdots + G_{\frac{\mu}{4}-1}\sin\left(\frac{\mu}{4}-1\right)na,
\end{array}
\]
wo
\[
\begin{gathered}
F_0 = B_0 + B_{\frac{\mu}{2}}, \quad F_1 = B_1 + B_{\frac{\mu}{2}-1}, \quad \ldots \quad F_{\frac{\mu}{4}-1} = B_{\frac{\mu}{4}-1} + B_{\frac{\mu}{4}+1}, \quad F_{\frac{\mu}{4}} = 2B_{\frac{\mu}{4}}\\[4pt]
G_1 = C_1 - C_{\frac{\mu}{2}-1}, \quad \ldots \quad G_{\frac{\mu}{4}-1} = C_{\frac{\mu}{4}-1} - C_{\frac{\mu}{4}+1}.
\end{gathered}
\]
\par\noindent\hspace*{\parindent}Bei der Anwendung auf die Berechnung der Pallasst\"orungen soll \(\frac{\mu}{2}=m\) stets gerade angenommen werden, und aus diesem Grunde sollen auch nur die beiden Formeln 2 und 4 weiter entwickelt werden:
\par\noindent\hspace*{\parindent}Betrachtet man zun\"achst den
\par\nobreak\smallskip\noindent\hfill\textls[140]{Fall, wo \(n\) ungerade ist,}\hfill\mbox{}\par\nobreak\smallskip\noindent
also die Formel 2, und setzt man dort \(m-n\) statt \(n\), so kommt
\SourceLeaf{499}
\[
\begin{array}{l}
m\alpha_{m-n} = \tfrac{1}{2}D_0 + D_1\cos\left(\frac{\mu}{2}-n\right)a + D_2\cos 2\left(\frac{\mu}{2}-n\right)a + \cdots + D_{\frac{\mu}{4}-1}\cos\left(\frac{\mu}{4}-1\right)\left(\frac{\mu}{2}-n\right)a \\[4pt]
m\beta_{m-n} = \phantom{{}={}} E_1\sin\left(\frac{\mu}{2}-n\right)a + E_2\sin 2\left(\frac{\mu}{2}-n\right)a + \cdots + E_{\frac{\mu}{4}-1}\sin\left(\frac{\mu}{4}-1\right)\left(\frac{\mu}{2}-n\right)a \\[4pt]
\phantom{m\beta_{m-n} = {}} + \tfrac{1}{2}E_{\frac{\mu}{4}}\sin\frac{\mu}{4}\left(\frac{\mu}{2}-n\right)a.
\end{array}
\]
Da aber
\[
\begin{gathered}
\cos\left(\frac{\mu}{2}-n\right)a = -\cos na, \quad \cos 2\left(\frac{\mu}{2}-n\right)a = +\cos 2na, \quad \ldots \quad \cos\left(\frac{\mu}{4}-1\right)\left(\frac{\mu}{2}-n\right)a = \pm\cos\left(\frac{\mu}{4}-1\right)na\\[4pt]
\sin\left(\frac{\mu}{2}-n\right)a = +\sin na, \quad \sin 2\left(\frac{\mu}{2}-n\right)a = -\sin 2na, \quad \VtwoLeader\\[4pt]
\sin\left(\frac{\mu}{4}-1\right)\left(\frac{\mu}{2}-n\right)a = \mp\sin\left(\frac{\mu}{4}-1\right)na, \quad \sin\frac{\mu}{4}\left(\frac{\mu}{2}-n\right)a = \pm\sin\frac{\mu}{4}na,
\end{gathered}
\]
wo das obere oder untere Zeichen gilt, je nachdem \(\frac{\mu}{4}=\frac{m}{2}\) ungerade oder gerade ist, so wird f\"ur \(\frac{\mu}{4}\) ungerade:
\[
\tag*{5)}
\begin{array}{l}
\frac{m}{2}(\alpha_n+\alpha_{m-n}) = \tfrac{1}{2}D_0 + D_2\cos 2na + D_4\cos 4na + \cdots + D_{\frac{\mu}{4}-1}\cos\left(\frac{\mu}{4}-1\right)na \\[4pt]
\frac{m}{2}(\alpha_n-\alpha_{m-n}) = \phantom{{}={}} D_1\cos na + D_3\cos 3na + \cdots + D_{\frac{\mu}{4}-2}\cos\left(\frac{\mu}{4}-2\right)na \\[4pt]
\frac{m}{2}(\beta_n+\beta_{m-n}) = \phantom{{}={}} E_1\sin na + E_3\sin 3na + \cdots + E_{\frac{\mu}{4}-2}\sin\left(\frac{\mu}{4}-2\right)na + \tfrac{1}{2}E_{\frac{\mu}{4}}\sin\frac{\mu}{4}na \\[4pt]
\frac{m}{2}(\beta_n-\beta_{m-n}) = \phantom{{}={}} E_2\sin 2na + E_4\sin 4na + \cdots + E_{\frac{\mu}{4}-1}\sin\left(\frac{\mu}{4}-1\right)na,
\end{array}
\]
und f\"ur \(\frac{\mu}{4}\) gerade:
\[
\tag*{6)}
\begin{array}{l}
\frac{m}{2}(\alpha_n+\alpha_{m-n}) = \tfrac{1}{2}D_0 + D_2\cos 2na + D_4\cos 4na + \cdots + D_{\frac{\mu}{4}-2}\cos\left(\frac{\mu}{4}-2\right)na \\[4pt]
\frac{m}{2}(\alpha_n-\alpha_{m-n}) = \phantom{{}={}} D_1\cos na + D_3\cos 3na + \cdots + D_{\frac{\mu}{4}-1}\cos\left(\frac{\mu}{4}-1\right)na \\[4pt]
\frac{m}{2}(\beta_n+\beta_{m-n}) = \phantom{{}={}} E_1\sin na + E_3\sin 3na + \cdots + E_{\frac{\mu}{4}-1}\sin\left(\frac{\mu}{4}-1\right)na \\[4pt]
\frac{m}{2}(\beta_n-\beta_{m-n}) = \phantom{{}={}} E_2\sin 2na + E_4\sin 4na + \cdots + E_{\frac{\mu}{4}-2}\sin\left(\frac{\mu}{4}-2\right)na + \tfrac{1}{2}E_{\frac{\mu}{4}}\sin\frac{\mu}{4}na.
\end{array}
\]
\par\nobreak\medskip\noindent\hfill\textls[140]{F\"ur den Fall, dass \(n\) gerade ist,}\hfill\mbox{}\par\nobreak\smallskip\noindent
hat man in \VtwoLowPoint der Gleichung 4:
\[
\begin{gathered}
\cos\frac{\mu}{2}na = \mp 1, \quad \cos\left(\frac{\mu}{4}-1\right)na = \mp\cos na \quad \text{etc.}\\[4pt]
\sin\left(\frac{\mu}{4}-1\right)na = \pm\sin na \quad \text{etc.,}
\end{gathered}
\]
wo das obere oder untere Zeichen gilt, je nachdem \(\frac{n}{2}\) ungerade oder gerade ist. Die Gleichungen 4 gehen also in die folgenden \"uber:
\par\noindent\hspace*{\parindent}Wenn sowohl \(\frac{n}{2}\) wie \(\frac{\mu}{4}\) ungerade ist:
\SourceLeaf{500}
\[
\tag*{7)}

\]
wo
\[
\begin{gathered}
K_0 = F_0 + F_{\frac{\mu}{4}}, \quad K_1 = F_1 + F_{\frac{\mu}{4}-1}, \quad \ldots \quad K_{\frac{\mu}{8}-\frac{1}{2}} = F_{\frac{\mu}{8}-\frac{1}{2}} + F_{\frac{\mu}{8}+\frac{1}{2}}\\[4pt]
L_1 = G_1 - G_{\frac{\mu}{4}-1}, \quad \ldots \quad L_{\frac{\mu}{8}-\frac{1}{2}} = G_{\frac{\mu}{8}-\frac{1}{2}} - G_{\frac{\mu}{8}+\frac{1}{2}};
\end{gathered}
\]
wenn \(\frac{n}{2}\) und \(\frac{\mu}{4}\) beide gerade sind:
\[
\tag*{10)}
%
\]
wo
\[
\begin{gathered}
K_0 = F_0 + F_{\frac{\mu}{4}}, \quad K_1 = F_1 + F_{\frac{\mu}{4}-1}, \quad \ldots \quad K_{\frac{\mu}{8}-1} = F_{\frac{\mu}{8}-1} + F_{\frac{\mu}{8}+1}, \quad K_{\frac{\mu}{8}} = 2F_{\frac{\mu}{8}}\\[4pt]
L_1 = G_1 - G_{\frac{\mu}{4}-1}, \quad \ldots \quad L_{\frac{\mu}{8}-1} = G_{\frac{\mu}{8}-1} - G_{\frac{\mu}{8}+1}.
\end{gathered}
\]
\par\noindent\hspace*{\parindent}Die Formeln 7, 8, 9 lassen sich nicht weiter in derselben Weise zusammenziehen; wohl aber die Formel 10, bei der \(\frac{n}{2}\) als gerade vorausgesetzt wurde.
\par\noindent\hspace*{\parindent}Es ist nemlich
wieder:
\[
\begin{gathered}
\cos\frac{\mu}{8}na = \mp 1, \quad \cos\left(\frac{\mu}{8}-1\right)na = \mp\cos na \quad \text{etc.}\\[4pt]
\sin\left(\frac{\mu}{8}-1\right)na = \pm\sin na\mathord{.}\quad \text{etc.,}
\end{gathered}
\]
wo das obere oder untere Zeichen gilt, je nachdem \(\frac{n}{4}\) ungerade oder gerade ist. Hiemit
wird, wenn \(\frac{n}{4}\)
\SourceLeaf{501}
und \(\frac{\mu}{8}\) beide ungerade sind:
\[
\tag*{11)}

\]
wo
\[
\begin{gathered}
P_0 = K_0 + K_{\frac{\mu}{8}}, \quad P_1 = K_1 + K_{\frac{\mu}{8}-1}, \quad \ldots \quad P_{\frac{\mu}{16}-\frac{1}{2}} = K_{\frac{\mu}{16}-\frac{1}{2}} + K_{\frac{\mu}{16}+\frac{1}{2}}\\[4pt]
Q_1 = L_1 - L_{\frac{\mu}{8}-1}, \quad \ldots \quad Q_{\frac{\mu}{16}-\frac{1}{2}} = L_{\frac{\mu}{16}-\frac{1}{2}} - L_{\frac{\mu}{16}+\frac{1}{2}};
\end{gathered}
\]
wenn \(\frac{n}{4}\) und \(\frac{\mu}{8}\) beide gerade sind:
\[
\tag*{14)}
%
\]
wo
\[
\begin{gathered}
P_0 = K_0 + K_{\frac{\mu}{8}}, \quad P_1 = K_1 + K_{\frac{\mu}{8}-1}, \quad \ldots \quad P_{\frac{\mu}{16}-1} = K_{\frac{\mu}{16}-1} + K_{\frac{\mu}{16}+1}, \quad P_{\frac{\mu}{16}} = 2K_{\frac{\mu}{16}}\\[4pt]
Q_1 = L_1 - L_{\frac{\mu}{8}-1}, \quad \ldots \quad Q_{\frac{\mu}{16}-1} = L_{\frac{\mu}{16}-1} - L_{\frac{\mu}{16}+1}.
\end{gathered}
\]
\par\noindent\hspace*{\parindent}Es ist leicht zu \"ubersehen, dass auch Formel 14 sich weiter transformiren l\"asst und das eingeschlagene Verfahren \"uberhaupt beliebig weit fortgesetzt werden kann, je nach dem Werthe von \(\mu\); es soll indessen darauf verzichtet werden, hier noch weitere Transformationen auszuf\"uhren, nicht bloss weil sie ohne Weiteres einzusehen sind, sondern auch weil man f\"ur den hier vorliegenden Zweck nicht weiter zu gehen braucht.]
\par
\endgroup
\end{landscape}

\clearpage
\begin{landscape}
\begingroup
\fontsize{9.5}{12}\selectfont
\fancyhead[L]{\small NACHLASS. STÖRUNGEN DER PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\setlength{\lineskip}{4pt}\setlength{\lineskiplimit}{4pt}
\GaussNewcommand{\VthreeTerminalPair}{\mathord{\text{\makebox[.14em][l]{\raisebox{.75ex}{\rule{.055em}{.16ex}}\kern-.055em\raisebox{-.18ex}{,}}}}}
\GaussNewcommand{\VthreeRaisedPoint}{\mathord{\text{\raisebox{.5ex}{.}}}}
\GaussNewcommand{\VthreeLowDash}{\mathord{\text{\makebox[0pt][l]{\kern-.06em\raisebox{-.32ex}{\rule{.15em}{.045ex}}}}}}
\GaussNewcommand{\VthreeBrokenMark}{\mathord{\text{\makebox[.1em][l]{\raisebox{.8ex}{\rule{.055em}{.22ex}}\kern-.055em\raisebox{-.1ex}{\rule{.08em}{.5ex}}}}}}
\GaussNewcommand{\VthreeLowMark}{\mathord{\text{\makebox[0pt][l]{\kern-.1em\raisebox{-.65ex}{,}}}}}
\GaussNewcommand{\VthreeVerticalMark}{\mathord{\text{\makebox[.1em][l]{\raisebox{-.1ex}{\rule{.08em}{1.1ex}}}}}}
\SourceLeaf{502}
\pdfbookmark[2]{Allgemeine Störungen, Erste Rechnung, [3]}{orig-pallas-V-fragment3}
\begin{center}[3.]\end{center}
\par\noindent\hspace*{\parindent}[Die im vorstehenden Artikel abgeleiteten Formeln sollen nun für die bei der Berechnung der Pallasstörungen angewandten Fälle specialisirt werden, nemlich für \(\mu=12,24,48\), wobei fast überflüssig ist zu bemerken, dass man alle vorkommenden Winkel, welche grösser als \(90^0\) sind, durch solche aus dem ersten Quadranten sofort ersetzt.
\par\noindent\hspace*{\parindent}Es soll zunächst die Specialisirung für \(\mu=48\) ausgeführt werden. Hier wird das grösste vorkommende Vielfache von \(a\) gleich \(11a=82^0 30'\) sein.
\par\noindent\hspace*{\parindent}Man erhält mit Hülfe der Formeln 12 des vorigen Artikels:
\[
\tag*{1)}
\begin{aligned}
24\alpha_4&=\tfrac12 M_0+M_1\cos4a+M_2\cos8a\\
24\beta_4&=N_1\sin4a+N_2\sin8a+\tfrac12 N_3\\[4pt]
24\alpha_{12}&=\tfrac12 M_0-M_2\\
24\beta_{12}&=N_1-\tfrac12 N_3\\[4pt]
24\alpha_{20}&=\tfrac12 M_0-M_1\cos4a+M_2\cos8a\\
24\beta_{20}&=N_1\sin4a-N_2\sin8a+\tfrac12 N_3.
\end{aligned}
\]
\par\noindent\hspace*{\parindent}Ferner aus den Formeln 14:
\[
\tag*{2)}
\begin{aligned}
24\alpha_8&=\tfrac12(P_0-P_3)+(P_1-P_2)\cos8a\\
24\beta_8&=(Q_1+Q_2)\sin8a\VthreeTerminalPair\\[4pt]
24\alpha_{16}&=\tfrac12(P_0+P_3)-(P_1+P_2)\cos8a\\
24\beta_{16}&=(Q_1-Q_2)\sin8a,
\end{aligned}
\]
denen man die beiden:
\[
\begin{aligned}
48\alpha_0&=\tfrac12(P_0+P_3)+(P_1+P_2)\\
48\alpha_{24}&=\tfrac12(P_0-P_3)-(P_1-P_2)]
\end{aligned}
\]
beifügen kann.
\par\noindent\hspace*{\parindent}Ferner ergibt sich aus 8:
\[
\tag*{3)}
\begin{aligned}
24\alpha_2&=\tfrac12 H_0+H_1\cos2a+H_2\cos4a+H_3\cos6a+H_4\cos8a+H_5\cos10a\\
24\beta_2&=\mathrm{J}_1\sin2a+\mathrm{J}_2\sin4a+\mathrm{J}_3\sin6a+\mathrm{J}_4\sin8a+\mathrm{J}_5\sin10a+\tfrac12\mathrm{J}_6\\[4pt]
24\alpha_6&=\tfrac12 H_0-H_4+(H_1-H_3-H_5)\cos6a\\
24\beta_6&=\mathrm{J}_2-\tfrac12\mathrm{J}_6+(\mathrm{J}_1+\mathrm{J}_3-\mathrm{J}_5)\sin6a\\[4pt]
24\alpha_{10}&=\tfrac12 H_0+H_1\cos10a-H_2\cos4a-H_3\cos6a+H_4\cos8a+H_5\cos2a\\
24\beta_{10}&=\mathrm{J}_1\sin10a+\mathrm{J}_2\sin4a-\mathrm{J}_3\sin6a-\mathrm{J}_4\sin8a+\mathrm{J}_5\sin2a+\tfrac12\mathrm{J}_6\\[4pt]
24\alpha_{14}&=\tfrac12 H_0-H_1\cos10a-H_2\cos4a+H_3\cos6a+H_4\cos8a-H_5\cos2a\\
24\beta_{14}&=\mathrm{J}_1\sin10a-\mathrm{J}_2\sin4a-\mathrm{J}_3\sin6a+\mathrm{J}_4\sin8a+\mathrm{J}_5\sin2a-\tfrac12\mathrm{J}_6\\[4pt]
24\alpha_{18}&=\tfrac12 H_0-H_4-(H_1-H_3-H_5)\cos6a\\
24\beta_{18}&=-\mathrm{J}_2+\tfrac12\mathrm{J}_6+(\mathrm{J}_1+\mathrm{J}_3-\mathrm{J}_5)\sin6a\\[4pt]
24\alpha_{22}&=\tfrac12 H_0-H_1\cos2a+H_2\cos4a-H_3\cos6a+H_4\cos8a-H_5\cos10a\\
24\beta_{22}&=\mathrm{J}_1\sin2a-\mathrm{J}_2\sin4a+\mathrm{J}_3\sin6a-\mathrm{J}_4\sin8a+\mathrm{J}_5\sin10a-\tfrac12\mathrm{J}_6.
\end{aligned}
\]
\clearpage\SourceLeaf{503}
\par\noindent\hspace*{\parindent}Endlich aus 6:
\[
\tag*{4)}
\begin{aligned}
12(\alpha_1+\alpha_{23})&=\tfrac12 D_0+D_2\cos2a+D_4\cos4a+D_6\cos6a+D_8\cos8a+D_{10}\cos10a\\
12(\beta_1-\beta_{23})&=E_2\sin2a+E_4\sin4a+E_6\sin6a+E_8\sin8a+E_{10}\sin10a+\tfrac12 E_{12}\\[4pt]
12(\alpha_3+\alpha_{21})&=\tfrac12 D_0-D_8+(D_2-D_6-D_{10})\cos6a\\
12(\beta_3-\beta_{21})&=E_4-\tfrac12 E_{12}+(E_2+E_6-E_{10})\sin6a\\[4pt]
12(\alpha_5+\alpha_{19})&=\tfrac12 D_0+D_2\cos10a-D_4\cos4a-D_6\cos6a+D_8\cos8a+D_{10}\cos2a\\
12(\beta_5-\beta_{19})&=E_2\sin10a+E_4\sin4a-E_6\sin6a-E_8\sin8a+E_{10}\sin2a+\tfrac12 E_{12}\\[4pt]
12(\alpha_7+\alpha_{17})&=\tfrac12 D_0-D_2\cos10a-D_4\cos4a+D_6\cos6a+D_8\cos8a-D_{10}\cos2a\\
12(\beta_7-\beta_{17})&=E_2\sin10a-E_4\sin4a-E_6\sin6a+E_8\sin8a+E_{10}\sin2a-\tfrac12 E_{12}\\[4pt]
12(\alpha_9+\alpha_{15})&=\tfrac12 D_0-D_8-(D_2-D_6-D_{10})\cos6a\VthreeTerminalPair\\
12(\beta_9-\beta_{15})&=-E_4+\tfrac12 E_{12}+(E_2+E_6-E_{10})\sin6a\\[4pt]
12(\alpha_{11}+\alpha_{13})&=\tfrac12 D_0-D_2\cos2a+D_4\cos4a-D_6\cos6a+D_8\cos8a-D_{10}\cos10a\\
12(\beta_{11}-\beta_{13})&=E_2\sin2a-E_4\sin4a+E_6\sin6a-E_8\sin8a+E_{10}\sin10a-\tfrac12 E_{12}
\end{aligned}
\]
und die übrigen, indem man theilweise nochmals ihre Summe resp. Differenz bildet:
\[
\tag*{5)}
\begin{aligned}
12(\alpha_1+\alpha_7-\alpha_{17}-\alpha_{23})&=\VthreeLowDash(D_1+D_7)(\cos a+\cos7a)+(D_5-D_{11})(\cos5a-\cos11a)\\
12(\beta_1-\beta_7-\beta_{17}+\beta_{23})&=(E_1-E_7)(\sin a-\sin7a)+(E_5+E_{11})(\sin5a+\sin11a)\\[4pt]
12(\alpha_1-\alpha_7+\alpha_{17}-\alpha_{23})&=(D_1-D_7)(\cos a-\cos7a)+(D_5+D_{11})(\cos5a+\cos11a)+2D_3\cos3a+2D_9\cos9a\\
12(\beta_1+\beta_7+\beta_{17}+\beta_{23})&=(E_1+E_7)(\sin a+\sin7a)+(E_5-E_{11})(\sin5a-\sin11a)+2E_3\sin3a+2E_9\sin9a\\[4pt]
12(\alpha_3-\alpha_{21})&=(D_1-D_7-D_9)\cos3a+(D_3-D_5-D_{11})\cos9a\\
\VthreeBrokenMark12(\beta_3+\beta_{21})\VthreeLowMark&=(E_1+E_7-E_9)\sin3a+(E_3+E_5-E_{11})\sin9a\\[4pt]
12(\alpha_5+\alpha_{11}-\alpha_{13}-\alpha_{19})&=(D_1-D_7)(\cos5a+\cos11a)-(D_5+D_{11})(\cos a-\cos7a)-2D_3\cos9a+2D_9\cos3a\\
12(\beta_5-\beta_{11}-\beta_{13}+\beta_{19})&=(E_1+E_7)(\sin5a-\sin11a)-(E_5-E_{11})(\sin a+\sin7a)+2E_3\sin9a-2E_9\sin3a\\[4pt]
12(\alpha_5-\alpha_{11}+\alpha_{13}-\alpha_{19})&=(D_1+D_7)(\cos5a-\cos11a)-(D_5-D_{11})(\cos a+\cos7a)\\
12(\beta_5+\beta_{11}+\beta_{13}+\beta_{19})&=(E_1-E_7)(\sin5a+\sin11a)-(E_5+E_{11})(\sin a-\sin7a)\\[4pt]
12(\alpha_9-\alpha_{15})&=-(D_3-D_5-D_{11})\cos3a+(D_1-D_7-D_9)\cos9a\\
\VthreeVerticalMark12(\beta_9+\beta_{15})&=-(E_3+E_5-E_{11})\sin3a+(E_1+E_7-E_9)\sin9a.
\end{aligned}
\]
\par\noindent\hspace*{\parindent}In allen diesen Gleichungen ist \(a=7^0 30'\), welcher Werth aber der grössern Übersichtlichkeit wegen nicht eingesetzt worden ist. Es lassen sich hienach sämmtliche Coefficienten berechnen; die Gleichungen können aber zur numerischen Rechnung noch, wie folgt, vereinfacht werden; es ist nemlich \(\cos2a=\tfrac14(\BareRoot{6}+\BareRoot{2})\), \(\cos4a=\tfrac12\BareRoot{3}\), \(\cos6a=\tfrac12\BareRoot{2}\), \(\cos8a=\tfrac12\), \(\cos10a=\tfrac14(\BareRoot{6}-\BareRoot{2})\); setzt man diese Werthe und die entsprechenden für die Sinus ein, so wird aus 1:
\[
\tag*{I.}
\begin{aligned}
\alpha_{12}&=\frac{M_0-2M_2}{48}&\qquad\beta_{12}&=\frac{2N_1-N_3}{48}\\[6pt]
\alpha_4&=\frac{M_0+M_2}{48}+\frac{M_1}{\BareRoot{768}}&\beta_4&=\frac{N_1+N_3}{48}+\frac{N_2}{\BareRoot{768}}\\[6pt]
\alpha_{20}&=\frac{M_0+M_2}{48}-\frac{M_1}{\BareRoot{768}}\VthreeRaisedPoint&\beta_{20}&=\frac{N_1+N_3}{48}-\frac{N_2}{\BareRoot{768}}\VthreeRaisedPoint
\end{aligned}
\]
\clearpage\SourceLeaf{504}
\par\noindent\hspace*{\parindent}Ferner aus 2:
\[
\tag*{II.}
\begin{aligned}
\alpha^0&=\frac{P_0+P_3}{96}+\frac{P_1+P_2}{48}&&\\[6pt]
\alpha_{16}&=\frac{P_0+P_3}{48}-\frac{P_1+P_2}{48}&\qquad\beta_{16}&=\frac{Q_1-Q_2}{\BareRoot{768}}\\[6pt]
\alpha_8&=\frac{P_0-P_3}{48}+\frac{P_1-P_2}{48}&\beta_8&=\frac{Q_1+Q_2}{\BareRoot{768}}\\[6pt]
\alpha_{24}&=\frac{P_0-P_3}{96}-\frac{P_1-P_2}{48}\VthreeRaisedPoint&&
\end{aligned}
\]
\par\noindent\hspace*{\parindent}Ferner aus 3:
\[
\tag*{III.}
\begin{aligned}
\alpha_6&=\frac{H_0-2H_4}{48}+\frac{H_1-H_3-H_5}{\BareRoot{1152}}&\qquad\beta_6&=\frac{2\mathrm{J}_2-\mathrm{J}_6}{48}+\frac{\mathrm{J}_1+\mathrm{J}_3-\mathrm{J}_5}{\BareRoot{1152}}\\[6pt]
\alpha_{18}&=\frac{H_0-2H_4}{48}-\frac{H_1-H_3-H_5}{\BareRoot{1152}}&\beta_{18}&=-\frac{2\mathrm{J}_2-\mathrm{J}_6}{48}+\frac{\mathrm{J}_1+\mathrm{J}_3-\mathrm{J}_5}{\BareRoot{1152}}\\[6pt]
\alpha_2&=\frac{H_0+H_4}{48}+\frac{H_2}{\BareRoot{768}}+\frac{H_1+H_5}{\BareRoot{1536}}+\frac{H_1-H_5+2H_3}{\BareRoot{4608}}&\beta_2&=\frac{\mathrm{J}_2+\mathrm{J}_6}{48}+\frac{\mathrm{J}_4}{\BareRoot{768}}+\frac{\mathrm{J}_1+\mathrm{J}_5}{\BareRoot{1536}}-\frac{\mathrm{J}_1-\mathrm{J}_5-2\mathrm{J}_3}{\BareRoot{4608}}\\[6pt]
\alpha_{10}&=\frac{H_0+H_4}{48}-\frac{H_2}{\BareRoot{768}}+\frac{H_1+H_5}{\BareRoot{1536}}-\frac{H_1-H_5+2H_3}{\BareRoot{4608}}&\beta_{10}&=\frac{\mathrm{J}_2+\mathrm{J}_6}{48}-\frac{\mathrm{J}_4}{\BareRoot{768}}+\frac{\mathrm{J}_1+\mathrm{J}_5}{\BareRoot{1536}}+\frac{\mathrm{J}_1-\mathrm{J}_5-2\mathrm{J}_3}{\BareRoot{4608}}\\[6pt]
\alpha_{14}&=\frac{H_0+H_4}{48}-\frac{H_2}{\BareRoot{768}}-\frac{H_1+H_5}{\BareRoot{1536}}+\frac{H_1-H_5+2H_3}{\BareRoot{4608}}&\beta_{14}&=-\frac{\mathrm{J}_2+\mathrm{J}_6}{48}+\frac{\mathrm{J}_4}{\BareRoot{768}}+\frac{\mathrm{J}_1+\mathrm{J}_5}{\BareRoot{1536}}+\frac{\mathrm{J}_1-\mathrm{J}_5-2\mathrm{J}_3}{\BareRoot{4608}}\\[6pt]
\alpha_{22}&=\frac{H_0+H_4}{48}+\frac{H_2}{\BareRoot{768}}-\frac{H_1+H_5}{\BareRoot{1536}}-\frac{H_1-H_5+2H_3}{\BareRoot{4608}}&\beta_{22}&=-\frac{\mathrm{J}_2+\mathrm{J}_6}{48}-\frac{\mathrm{J}_4}{\BareRoot{768}}+\frac{\mathrm{J}_1+\mathrm{J}_5}{\BareRoot{1536}}-\frac{\mathrm{J}_1-\mathrm{J}_5-2\mathrm{J}_3}{\BareRoot{4608}}\VthreeRaisedPoint
\end{aligned}
\]
\clearpage
\endgroup
\end{landscape}
\clearpage
\begin{landscape}
\begingroup
\fontsize{9.5}{12}\selectfont
\fancyhead[L]{\small NACHLASS. STÖRUNGEN DER PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\setlength{\lineskip}{4pt}\setlength{\lineskiplimit}{4pt}
\GaussNewcommand{\VthreeRaisedPoint}{\mathord{\text{\raisebox{.5ex}{.}}}}
\GaussNewcommand{\VthreeDZeroMark}{\mathord{\text{\makebox[0pt][l]{\kern-.2em\raisebox{1.25ex}{\rotatebox{10}{\rule{.04em}{.24ex}}}}}}}
\par\noindent\hspace*{\parindent}Weiter aus 4:
\[
\tag*{IV.}
\begin{aligned}
\tfrac12(\alpha_3+\alpha_{21})&=\frac{D_0-2D_8}{48}+\frac{D_2-D_6-D_{10}}{\BareRoot{1152}}&\;\tfrac12(\beta_3-\beta_{21})&=\frac{2E_4-E_{12}}{48}+\frac{E_2+E_6-E_{10}}{\BareRoot{1152}}\\[6pt]
\tfrac12(\alpha_9+\alpha_{15})&=\frac{D_0-2D_8}{48}-\frac{D_2-D_6-D_{10}}{\BareRoot{1152}}&\tfrac12(\beta_9-\beta_{15})&=-\frac{2E_4-E_{12}}{48}+\frac{E_2+E_6-E_{10}}{\BareRoot{1152}}\\[6pt]
\tfrac12(\alpha_1+\alpha_{23})&=\frac{D_0+D_8}{48}+\frac{D_4}{\BareRoot{768}}+\frac{D_2+D_{10}}{\BareRoot{1536}}+\frac{D_2-D_{10}+2D_6}{\BareRoot{4608}}&\tfrac12(\beta_1-\beta_{23})&=\frac{E_4+E_{12}}{48}+\frac{E_8}{\BareRoot{768}}+\frac{E_2+E_{10}}{\BareRoot{1536}}-\frac{E_2-E_{10}-2E_6}{\BareRoot{4608}}\\[6pt]
\tfrac12(\alpha_7+\alpha_{17})&=\frac{D_0+D_8}{48}-\frac{D_4}{\BareRoot{768}}-\frac{D_2+D_{10}}{\BareRoot{1536}}+\frac{D_2-D_{10}+2D_6}{\BareRoot{4608}}&\tfrac12(\beta_7-\beta_{17})&=-\frac{E_4+E_{12}}{48}+\frac{E_8}{\BareRoot{768}}+\frac{E_2+E_{10}}{\BareRoot{1536}}+\frac{E_2-E_{10}-2E_6}{\BareRoot{4608}}\\[6pt]
\tfrac12(\alpha_5+\alpha_{19})&=\frac{D_0+D_8}{48}-\frac{D_4}{\BareRoot{768}}+\frac{D_2+D_{10}}{\BareRoot{1536}}-\frac{D_2-D_{10}+2D_6}{\BareRoot{4608}}&\tfrac12(\beta_5-\beta_{19})&=\frac{E_4+E_{12}}{48}-\frac{E_8}{\BareRoot{768}}+\frac{E_2+E_{10}}{\BareRoot{1536}}+\frac{E_2-E_{10}-2E_6}{\BareRoot{4608}}\\[6pt]
\tfrac12(\alpha_{11}+\alpha_{13})&=\frac{D_0\VthreeDZeroMark+D_8}{48}+\frac{D_4}{\BareRoot{768}}-\frac{D_2+D_{10}}{\BareRoot{1536}}-\frac{D_2-D_{10}+2D_6}{\BareRoot{4608}}&\tfrac12(\beta_{11}-\beta_{13})&=-\frac{E_4+E_{12}}{48}-\frac{E_8}{\BareRoot{768}}+\frac{E_2+E_{10}}{\BareRoot{1536}}-\frac{E_2-E_{10}-2E_6}{\BareRoot{4608}}\VthreeRaisedPoint
\end{aligned}
\]
\clearpage
\endgroup
\end{landscape}
\clearpage
\begin{landscape}
\begingroup
\fontsize{9.5}{12}\selectfont
\fancyhead[L]{\small NACHLASS. STÖRUNGEN DER PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\setlength{\lineskip}{4pt}\setlength{\lineskiplimit}{4pt}
\GaussNewcommand{\VthreeRaisedPoint}{\mathord{\text{\raisebox{.5ex}{.}}}}
\GaussNewcommand{\VthreeUpperMark}{\mathord{\text{\makebox[.15em][l]{\kern.25em\raisebox{1.7ex}{\rule{.11em}{.055ex}}}}}}
\GaussNewcommand{\VthreeFractionLowPoint}{\mathord{\text{\makebox[0pt][l]{\kern-.25em\raisebox{-.1ex}{\rule{.07em}{.05ex}}}}}}
\par\noindent\hspace*{\parindent}Die Gleichungen 5 endlich lassen sich in folgender Weise auf eine für die numerische Rechnung geeignete Form bringen; es ist nemlich
\[
\begin{aligned}
\cos a+\cos7a&=\BareRoot{3}\mathord{.}\cos3a=\BareRoot{3}\mathord{.}\cos22^0 30'&\qquad\sin a+\sin7a&=\sin9a=\sin67^0 30'\\[4pt]
\cos a-\cos7a&=\cos9a=\cos67^0 30'&\sin a-\sin7a&=-\BareRoot{3}\mathord{.}\sin3a=-\BareRoot{3}\mathord{.}\sin22^0 30'\\[4pt]
\cos5a+\cos11a&=\sin9a=\sin67^0 30'&\sin5a+\sin11a&=\BareRoot{3}\mathord{.}\cos3a=\BareRoot{3}\mathord{.}\cos22^0 30'\\[4pt]
\cos5a-\cos11a&=\BareRoot{3}\mathord{.}\sin3a=\BareRoot{3}\mathord{.}\sin22^0 30'&\sin5a-\sin11a&=-\cos9a=-\cos67^0 30'.
\end{aligned}
\]
Setzt man also:
\SourceLeaf{505}
\[
\begin{aligned}
D_1+D_7&=a\cos A&\qquad-E_1+E_7&=a'\sin A'\\
D_5-D_{11}&=a\sin A&E_5+E_{11}&=a'\cos A'\\[6pt]
D_1-D_7-D_9&=b\cos B&E_1+E_7-E_9&=b'\sin B'\\
D_3-D_5-D_{11}&=b\sin B&E_3+E_5-E_{11}&=b'\cos B'\\[6pt]
D_1-D_7+2D_9&=c\cos C&E_1+E_7+2E_9&=c'\sin C'\\
2D_3+D_5+D_{11}&=c\sin C&2E_3-E_5+E_{11}&=c'\cos C',
\end{aligned}
\]
so überzeugt man sich leicht, dass die letztgenannten Formeln in die folgenden übergehen:
\[
\tag*{V.}
\begin{aligned}
24\mathord{.}\tfrac12(\alpha_3-\alpha_{21})&=b\cos(22^0 30'-B)&\qquad24\mathord{.}\tfrac12(\beta_3+\beta_{21})&=b'\cos(B'-22^0 30')\\[4pt]
24\mathord{.}\tfrac12(\alpha_9-\alpha_{15})&=b\sin(22^0 30'-B)&24\mathord{.}\tfrac12(\beta_9+\beta_{15})&=b'\sin(B'-22^0 30')\\[6pt]
\BareRoot{768}\mathord{.}\tfrac14(\alpha_1+\alpha_7-\alpha_{17}-\alpha_{23})&=a\cos(22^0 30'-A)&\BareRoot{768}\mathord{.}\tfrac14(\beta_1-\beta_7-\beta_{17}+\beta_{23})&=a'\cos(22^0 30'-A')\\[4pt]
\BareRoot{768}\mathord{.}\tfrac14(\alpha_5-\alpha_{11}+\alpha_{13}-\alpha_{19})&=a\sin(22^0 30'-A)&\BareRoot{768}\mathord{.}\tfrac14(\beta_5+\beta_{11}+\beta_{13}+\beta_{19})&=a'\sin(22^0 30'-A')\\[6pt]
48\mathord{.}\tfrac14(\alpha_1-\alpha_7+\alpha_{17}-\alpha_{23})&=c\cos(67^0 30'-C)&48\mathord{.}\tfrac14(\beta_1+\beta_7+\beta_{17}+\beta_{23})&=c'\cos(67^0 30'-C')\\[4pt]
48\mathord{.}\tfrac14(\alpha_5+\alpha_{11}-\alpha_{13}-\alpha_{19})&=c\sin(67^0 30'-C)&48\mathord{.}\tfrac14(\beta_5-\beta_{11}-\beta_{13}+\beta_{19})&=c'\sin(67^0 30'-C').
\end{aligned}
\]
\par\noindent\hspace*{\parindent}Für \(\mu=24\), also \(a=15^0\), lassen sich in ganz analoger Weise die folgenden Formeln ableiten:
\[
\begin{aligned}
\alpha_6&=\frac{H_0-2H_2}{24}&\qquad\beta_6&=\frac{2\mathrm{J}_1-\mathrm{J}_3}{24}\VthreeUpperMark\\[6pt]
\alpha_2&=\frac{H_0+H_2}{24}+\frac{H_1}{\BareRoot{192}}&\beta_2&=\frac{\mathrm{J}_1+\mathrm{J}_3}{24}+\frac{\mathrm{J}_2}{\BareRoot{192}}\\[6pt]
\alpha_{10}&=\frac{H_0+H_2}{24}-\frac{H_1}{\BareRoot{192}}&\beta_{10}&=\frac{\mathrm{J}_1+\mathrm{J}_3}{24}-\frac{\mathrm{J}_2}{\BareRoot{192}}\\[6pt]
\alpha_0&=\frac{P_0+2P_1}{48}&&\\[6pt]
\alpha_4&=\frac{M_0+M_1}{24}&\beta_4&=\frac{N_1}{\BareRoot{192}}\\[6pt]
\alpha_8&=\frac{P_0-P_1}{24}&\beta_8&=\frac{Q_1}{\BareRoot{192}}\\[6pt]
\alpha_{12}&=\frac{M_0-2M_1}{48}&&
\end{aligned}
\]
\clearpage
\[
\begin{aligned}
\tfrac12(\alpha_3+\alpha_9)&=\frac{D_0-2D_4}{24}&\tfrac12(\beta_3-\beta_9)&=\frac{2E_2-E_6}{24}\\[6pt]
\tfrac12(\alpha_3-\alpha_9)&=\frac{D_1-D_3-D_5}{\BareRoot{288}}&\tfrac12(\beta_3+\beta_9)&=\frac{E_1+E_3-E_5}{\BareRoot{288}}\\[10pt]
\tfrac12(\alpha_1+\alpha_{11})&=\frac{D_0+D_4}{24}+\frac{D_2}{\BareRoot{192}}&\tfrac12(\beta_1-\beta_{11})&=\frac{E_2+E_6}{24}+\frac{E_4}{\BareRoot{192}}\\[6pt]
\tfrac12(\alpha_5+\alpha_7)&=\frac{D_0+D_4}{24}-\frac{D_2}{\BareRoot{192}}&\tfrac12(\beta_5-\beta_7)&=\frac{E_2+E_6}{24}-\frac{E_4}{\BareRoot{192}}\\[6pt]
\tfrac12(\alpha_1-\alpha_{11})&=\frac{D_1+D_5}{\BareRoot{384}}+\frac{D_1-D_5+2D_3}{\BareRoot{1152}}&\tfrac12(\beta_1+\beta_{11})&=\frac{E_1+E_5}{\BareRoot{384}}-\frac{E_1-E_5-2E_3}{\BareRoot{1152}}\\[6pt]
\tfrac12(\alpha_5-\alpha_7)&=\frac{D_1+D_5}{\BareRoot{384}}-\frac{D_1-D_5+2D_3}{\BareRoot{1152}}&\tfrac12(\beta_5+\beta_7)&=\frac{E_1+E_5}{\BareRoot{384}}+\frac{E_1-E_5-2E_3}{\BareRoot{1152}}\VthreeRaisedPoint
\end{aligned}
\]
\clearpage\SourceLeaf{506}
\par\noindent\hspace*{\parindent}Für \(\mu=12\), also \(a=30^0\), endlich wird:
\[
\begin{aligned}
\alpha_2&=\frac{H_0+H_1}{12}&\qquad\beta_2&=\frac{\mathrm{J}_1}{\BareRoot{48}}\\[6pt]
\alpha_6&=\frac{H_0-2H_1}{24}&&\\[6pt]
\alpha_4&=\frac{K_0-K_1}{12}&\beta_4&=\frac{L_1}{\BareRoot{48}}\\[6pt]
\alpha_0&=\frac{K_0+2K_1}{24}&&\\[6pt]
\alpha_3&=\frac{D_0-2D_2}{12}&\beta_3&=\frac{2E_1-E_3}{12}\VthreeFractionLowPoint\\[6pt]
\tfrac12(\alpha_1+\alpha_5)&=\frac{D_0+D_2}{12}&\tfrac12(\beta_1+\beta_5)&=\frac{E_1+E_3}{12}\\[6pt]
\tfrac12(\alpha_1-\alpha_5)&=\frac{D_1}{\BareRoot{48}}&\tfrac12(\beta_1-\beta_5)&=\frac{E_2}{\BareRoot{48}}\VthreeRaisedPoint\Bigg]
\end{aligned}
\]
\clearpage
\endgroup
\end{landscape}

\clearpage
\begin{landscape}
\begingroup
\fontsize{9.5}{12}\selectfont
\fancyhead[L]{\small NACHLASS. STÖRUNGEN DER PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\setlength{\lineskip}{4pt}\setlength{\lineskiplimit}{4pt}
\setlength{\arraycolsep}{4pt}
\pdfbookmark[2]{Allgemeine Störungen, Erste Rechnung, [4]}{orig-pallas-V-fragment4}
\begin{center}[4.]\end{center}
\par\noindent\hspace*{\parindent}[Die Rechnungsvorschriften des vorigen Artikels sollen durch ein Beispiel erläutert werden, wobei \(\mu=48\), und die Werthe der \(A_0, A_1, A_2\ldots A_{\mu-1}\) vorgegeben seien.]
\begin{center}
\textit{Bestimmung der Coefficienten einer periodischen Function aus 48 Werthen derselben.}\par
\medskip
Die Function ist das \(T\) bei den Störungen der Pallas durch Jupiter\par
Mittlere Anomalie der Pallas \(=270^0\).
\end{center}
\[

\]
\GaussNewcommand{\VfourDots}[1]{\begingroup\count255=#1\relax\loop\mathord{.}\,\advance\count255 by -1\ifnum\count255>0\repeat\endgroup}
\clearpage\SourceLeaf{507}
\par\noindent\hspace*{\parindent}Die Cosinus 4 (8 fach):
\[
%
\]
\par\noindent\hspace*{\parindent}Die ungeraden Cosinus 4 (16 fach):
\[M_0=-181{,}062\qquad M_1=-158{,}089\qquad M_2=-92{,}140\]
\[
%
\]
\par\noindent\hspace*{\parindent}Die ungeraden Cosinus 2 (8 fach):
\[H_0=+217{,}934\quad H_1=+202{,}316\quad H_2=+159{,}137\quad H_3=+105{,}600\quad H_4=+59{,}885\quad H_5=+26{,}325\]
\[
%
\]
\par\noindent\hspace*{\parindent}Die ungeraden Cosinus selbst (4 fach):
\[D_0=+11{,}106\quad D_2=+9{,}888\quad D_4=+5{,}398\quad D_6=-6{,}020\quad D_8=-33{,}443\quad D_{10}=-66{,}957\]
\clearpage\SourceLeaf{508}
\[
%
\]
\par\noindent\hspace*{\parindent}Die übrigen hingegen auf folgende Art:
\[D_1=+10{,}833\quad D_3=+8{,}185\quad D_5=+0{,}986\quad D_7=-17{,}029\quad D_9=-53{,}863\quad D_{11}=-50{,}751\]
\[
%
\]
\par\noindent\hspace*{\parindent}Die ungeraden Sinus 4:
\[N_1=+67{,}371\qquad N_2=+102{,}894\qquad N_3=+111{,}072\]
\[
%
\]
\par\noindent\hspace*{\parindent}Die ungeraden Sinus 2:
\[\mathrm{J}_1=-52{,}750\quad\mathrm{J}_2=-71{,}097\quad\mathrm{J}_3=-60{,}578\quad\mathrm{J}_4=-43{,}565\quad\mathrm{J}_5=-31{,}911\quad\mathrm{J}_6=-28{,}024\]
\[
%
\]
\par\noindent\hspace*{\parindent}Die ungeraden Sinus selbst:
\par\noindent\hspace*{\parindent}Die 2. 4. 6. 8. 10. 12 wie die ungeraden Sinus 2:
\[E_2=+17{,}450\quad E_4=+30{,}136\quad E_6=+29{,}010\quad E_8=-6{,}937\quad E_{10}=-96{,}827\quad E_{12}=-153{,}132\]
\[
%
\]
\clearpage\SourceLeaf{510}
\par\noindent 1. 3. 5. 7. 9. 11 auf folgende Art:
\[E_1=+8{,}961\quad E_3=+24{,}785\quad E_5=+32{,}230\quad E_7=+17{,}353\quad E_9=-46{,}839\quad E_{11}=-138{,}091\]
\[
%
\]
\par\noindent Das ganze Resultat ist also:
\[
%
\]
\clearpage
\endgroup
\end{landscape}

\clearpage
\begin{landscape}
\begingroup
\fontsize{10}{13}\selectfont
\fancyhead[L]{\small NACHLASS. STÖRUNGEN DER PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\setlength{\lineskip}{4pt}\setlength{\lineskiplimit}{4pt}
\setlength{\arraycolsep}{4pt}
\makeatletter\tagsleft@true\makeatother
\GaussNewcommand{\VFivePair}{\mathord{\vcenter{\offinterlineskip\hbox{\rule{.12em}{.12em}}\kern.30em\hbox{\rule{.12em}{.12em}}}}}
\GaussNewcommand{\VFivePoint}{\mathord{.}\mkern5mu}
\GaussNewcommand{\VFiveTenPoints}{\VFivePoint\VFivePoint\VFivePoint\VFivePoint\VFivePoint\VFivePoint\VFivePoint\VFivePoint\VFivePoint\VFivePoint}
\pdfbookmark[2]{Allgemeine Störungen, Erste Rechnung, [5]}{orig-pallas-V-fragment5}
\SourceLeaf{511}
\begin{center}[5.]\end{center}
\par\noindent\hspace*{\parindent}[Handelt es sich darum, eine Function zweier Argumente von der Form
\[
\begin{aligned}
T&=\gamma_{0,0}+\gamma_{1,0}\cos x+\gamma_{2,0}\cos2x+\cdots\\
 &\quad+\delta_{1,0}\sin x+\delta_{2,0}\sin2x+\cdots\\[4pt]
 &\quad+\gamma_{0,1}\cos y+\gamma_{1,1}\cos(x+y)+\gamma_{2,1}\cos(2x+y)+\cdots\\
 &\quad+\delta_{0,1}\sin y+\delta_{1,1}\sin(x+y)+\delta_{2,1}\sin(2x+y)+\cdots\\[4pt]
 &\qquad\qquad\VFivePair+\varepsilon_{1,1}\cos(x-y)+\varepsilon_{2,1}\cos(2x-y)+\cdots\\
 &\qquad\qquad+\zeta_{1,1}\sin(x-y)+\zeta_{2,1}\sin(2x-y)+\cdots\\[4pt]
 &\quad+\gamma_{0,2}\cos2y+\gamma_{1,2}\cos(x+2y)+\gamma_{2,2}\cos(2x+2y)+\cdots\\
 &\quad+\delta_{0,2}\sin2y+\delta_{1,2}\sin(x+2y)+\delta_{2,2}\sin(2x+2y)+\cdots\\[4pt]
 &\qquad\qquad+\varepsilon_{1,2}\cos(x-2y)+\varepsilon_{2,2}\cos(2x-2y)+\cdots\\
 &\qquad\qquad+\zeta_{1,2}\sin(x-2y)+\zeta_{2,2}\sin(2x-2y)+\cdots\\[4pt]
 &\quad+\VFiveTenPoints\VFiveTenPoints\VFiveTenPoints\VFiveTenPoints\VFivePoint\VFivePoint\VFivePoint\VFivePoint\VFivePoint\VFivePoint\VFivePoint
\end{aligned}\tag*{1)}
\]
zu entwickeln, so kann man ebenfalls das in den vorigen Artikeln auseinandergesetzte Verfahren anwenden. Man kann die Function \(T\) in folgender Form schreiben:
\[
\begin{aligned}
T&=\alpha_0+\alpha_1\cos x+\alpha_2\cos2x+\cdots\\
 &\quad+\beta_1\sin x+\beta_2\sin2x+\cdots
\end{aligned}\tag*{2)}
\]
wo die \(\alpha_0,\ \alpha_1,\ \alpha_2\ldots\beta_1,\ \beta_2\ldots\) Functionen von \(y\) allein sind, welche sich wieder in der Form
\[
\begin{aligned}
\alpha_0&=p_{0,0}+p_{0,1}\cos y+p_{0,2}\cos2y+\cdots\\
 &\quad+q_{0,1}\sin y+q_{0,2}\sin2y+\cdots\\[4pt]
\alpha_1&=p_{1,0}+p_{1,1}\cos y+p_{1,2}\cos2y+\cdots\\
 &\quad+q_{1,1}\sin y+\VFivePair q_{1,2}\sin2y+\cdots\\
 &\text{etc.}\\[4pt]
\beta_1&=r_{1,0}+r_{1,1}\cos y+r_{1,2}\cos2y+\cdots\\
 &\quad+s_{1,1}\sin y+s_{1,2}\sin2y+\cdots\\
 &\text{etc.}
\end{aligned}\tag*{3)}
\]
darstellen lassen; die \(p_{0,0},\ p_{0,1},\ldots q_{0,1},\ q_{0,2},\ldots r_{1,0},\ r_{1,1},\ldots s_{1,1},\ s_{1,2},\ldots\) sind constante Coefficienten.

\par\noindent\hspace*{\parindent}Es seien nun für die Werthe \(x=0,\ a,\ 2a,\ldots(\mu-1)a\) und \(y=0,\ a',\ 2a',\ldots(\nu-1)a'\) die zugehörigen Werthe der Function \(T\) gegeben, und zwar sei \(T=A_{0,0}\) für \(x=0,\ y=0\); \(T=A_{1,0}\) für \(x=a,\ y=0\); \(T=A_{2,0}\) für \(x=2a,\ y=0\); \(\ldots T=A_{0,1}\) für \(x=0,\ y=a'\); \(\ldots T=A_{\mu-1,\nu-1}\) für \(x=(\mu-1)a,\ y=(\nu-1)a'\); es seien also im Ganzen \(\mu\nu\) Werthe von \(T\) gegeben; den vorigen Artikeln entsprechend soll auch hier vorausgesetzt werden, dass \(\mu a=\nu a'=360^0\) ist, und dass sowohl \(\mu\) wie \(\nu\) eine gerade Zahl ist. Man bezeichne mit \(T_0\) den Werth, den \(T\) annimmt, wenn \(y=0\) ist, mit \(T_1\) den Werth von \(T\) für \(y=a'\), mit \(T_2\) den für \(y=2a'\), \(\ldots\) mit \(T_{\nu-1}\) den für \(y=(\nu-1)a'\), so dass also \(T_0,\ T_1\) etc. Functionen von \(x\) allein sind, die sich auch wieder in der Form
\SourceLeaf{512}
\[
\begin{aligned}
T_0&=\alpha_{0,0}+\alpha_{1,0}\cos x+\alpha_{2,0}\cos2x+\cdots\\
 &\quad+\beta_{1,0}\sin x+\beta_{2,0}\sin2x+\cdots\\[4pt]
T_1&=\alpha_{0,1}+\alpha_{1,1}\cos x+\alpha_{2,1}\cos2x+\cdots\\
 &\quad+\beta_{1,1}\sin x+\beta_{2,1}\sin2x+\cdots\\[4pt]
 &\VFiveTenPoints\VFiveTenPoints\VFiveTenPoints\VFivePoint\VFivePoint\\[4pt]
T_{\nu-1}&=\alpha_{0,\nu-1}+\alpha_{1,\nu-1}\cos x+\alpha_{2,\nu-1}\cos2x+\cdots\\
 &\quad+\beta_{1,\nu-1}\sin x+\beta_{2,\nu-1}\sin2x+\cdots
\end{aligned}\tag*{4)}
\]
darstellen.

\par\noindent\hspace*{\parindent}Offenbar sind nun \(A_{0,0},\ A_{1,0},\ A_{2,0}\ldots A_{\mu-1,0}\) der Reihe nach die Werthe, welche \(T_0\) annimmt für \(x=0,\ a,\ 2a,\ldots(\mu-1)a\); es lassen sich aus ihnen genau nach den Vorschriften der Artikel [2]---[4] die Coefficienten \(\alpha_{0,0},\ \alpha_{1,0},\ldots\beta_{1,0},\ \beta_{2,0}\ldots\) bestimmen; z.~B. hat man:
\[
\begin{aligned}
\mu\alpha_{0,0}&=A_{0,0}+A_{1,0}+A_{2,0}+\cdots A_{\mu-1,0}\\[4pt]
\frac\mu2\alpha_{1,0}&=A_{0,0}+A_{1,0}\cos a+A_{2,0}\cos2a+\cdots+A_{\mu-1,0}\cos(\mu-1)a\\[4pt]
\frac\mu2\beta_{1,0}&=A_{0,0}+A_{1,0}\sin a+A_{2,0}\sin2a+\cdots+A_{\mu-1,0}\sin(\mu-1)a\\
 &\text{etc.}
\end{aligned}
\]

\par\noindent\hspace*{\parindent}Ebenso sind \(A_{0,1},\ A_{1,1},\ A_{2,1}\ldots A_{\mu-1,1}\) der Reihe nach die Werthe von \(T_1\) für \(x=0,\ a,\ 2a,\ldots(\mu-1)a\), und aus ihnen lassen sich die Coefficienten \(\alpha_{0,1},\ \alpha_{1,1},\ \alpha_{2,1}\ldots\beta_{1,1},\ \beta_{2,1}\ldots\) in derselben Weise bestimmen. Dasselbe Verfahren ist anzuwenden für \(T_2,\ T_3,\ldots T_{\nu-1}\).

\par\noindent\hspace*{\parindent}Nach Ausführung dieser Rechnungen hat man die Ausdrücke 4 für die Functionen \(T_0,\ T_1,\ldots T_{\nu-1}\) vollkommen bestimmt.

\par\noindent\hspace*{\parindent}Des Weiteren sind nun aber die jetzt bekannten Coefficienten \(\alpha_{0,0},\ \alpha_{0,1},\ \alpha_{0,2}\ldots\alpha_{0,\nu-1}\) der Reihe nach die Werthe, welche \(\alpha_0\) annimmt für \(y=0,\ a',\ 2a'\ldots(\nu-1)a'\) und \(\alpha_{1,0},\ \alpha_{1,1},\ \alpha_{1,2},\ldots\alpha_{1,\nu-1}\) die Werthe von \(\alpha_1\) für \(y=0,\ a',\ 2a'\ldots(\nu-1)a'\) etc.; ebenso \(\beta_{1,0},\ \beta_{1,1},\ \beta_{1,2},\ldots\beta_{1,\nu-1}\) die Werthe von \(\beta_1\) für die genannten Werthe von \(y\). Es lassen sich also wieder nach den vorigen Artikeln
\[
\begin{array}{@{}ll@{\quad}l@{\quad}l@{\quad}l@{}}
\text{die}&\text{Coefficienten}&p_{0,0},\ p_{0,1},\ p_{0,2},\ldots q_{0,1},\ q_{0,2}\ldots&\text{aus}&\alpha_{0,0},\ \alpha_{0,1},\ \alpha_{0,2}\ldots\\[4pt]
\text{»}&\text{»}&p_{1,0},\ p_{1,1},\ p_{1,2},\ldots q_{1,1},\ q_{1,2},\ldots&\text{aus}&\alpha_{1,0},\ \alpha_{1,1},\ \alpha_{1,2}\ldots\\[4pt]
\multicolumn{5}{@{}c@{}}{\VFiveTenPoints\VFiveTenPoints\VFiveTenPoints\VFiveTenPoints\VFiveTenPoints\VFivePoint\VFivePoint\VFivePoint\VFivePoint\VFivePoint}\\[4pt]
\text{»}&\text{»}&r_{1\,0},\ r_{1,1},\ r_{1,2},\ldots s_{1,1},\ s_{1,2},\ldots&\text{aus}&\beta_{1,0},\ \beta_{1,1},\ \beta_{1,2}\ldots\\
\multicolumn{5}{c}{\text{etc.}}
\end{array}
\]
bestimmen.

\par\noindent\hspace*{\parindent}Hiemit sind auch die Entwickelungen 3 für die \(\alpha_0,\ \alpha_1,\ \alpha_2,\ldots\beta_1,\ \beta_2,\ldots\) vollkommen bekannt, und indem man diese Werthe in die Reihe 2 für \(T\) einsetzt, erhält man die vollständige Entwickelung der Function \(T\) nach beiden Veränderlichen, wobei man die auftretenden Producte trigonometrischer Functionen in einfache Sinus und Cosinus der Summen und Differenzen umwandelt, um \(T\) in der Form 1 zu erhalten.

\par\noindent\hspace*{\parindent}Es mögen noch die Formeln zur Berechnung von \(\gamma_{0,0},\allowbreak\ \gamma_{1,0},\allowbreak\ \gamma_{2,0},\allowbreak\ldots\delta_{1,0},\allowbreak\ \delta_{2,0},\allowbreak\ldots\varepsilon_{1,1},\allowbreak\ \varepsilon_{2,1},\allowbreak\ldots\zeta_{1,1},\allowbreak\ \zeta_{2,1},\allowbreak\ldots\) aus \(p_{0,0},\allowbreak\ p_{0,1},\allowbreak\ldots q_{0,1},\allowbreak\ q_{0,2},\allowbreak\ldots r_{1,0},\allowbreak\ r_{1,1},\allowbreak\ldots s_{1,1},\allowbreak\ s_{1,2},\allowbreak\ldots\) angeführt werden, obwohl man die Rechnung eben so bequem rein mechanisch ausführt:
\[
\begin{aligned}
\gamma_{0,0}&=p_{0,0},&\gamma_{0,1}&=p_{0,1},&\gamma_{0,2}&=p_{0,2}\quad\text{etc.}\\
&&\delta_{0,1}&=q_{0,1},&\delta_{0,2}&=q_{0,2}\quad\text{etc.}
\end{aligned}
\]
\SourceLeaf{513}
\[
\begin{aligned}
\gamma_{1,0}&=p_{1,0},&\gamma_{1,1}&=\tfrac12(p_{1,1}-s_{1,1}),&\gamma_{1,2}&=\tfrac12(p_{1,2}-s_{1,2})\quad\text{etc.}\\
\delta_{1,0}&=r_{1,0},&\delta_{1,1}&=\tfrac12(r_{1,1}+q_{1,1}),&\delta_{1,2}&=\tfrac12(r_{1,2}+q_{1,2})\quad\text{etc.}\\[8pt]
&&\varepsilon_{1,1}&=\tfrac12(p_{1,1}+s_{1,1}),&\varepsilon_{1,2}&=\tfrac12(p_{1,2}+s_{1,2})\quad\text{etc.}\\
&&\zeta_{1,1}&=\tfrac12(r_{1,1}-q_{1,1}),&\zeta_{1,2}&=\tfrac12(r_{1,2}-q_{1,2})\quad\text{etc.}\\[8pt]
\gamma_{2,0}&=p_{2,0},&\gamma_{2,1}&=\tfrac12(p_{2,1}-s_{2,1}),&\gamma_{2,2}&=\tfrac12(p_{2,2}-s_{2,2})\quad\text{etc.}\\
\delta_{2,0}&=r_{2,0},&\delta_{2,1}&=\tfrac12(r_{2,1}+q_{2\,1}),&\delta_{2,2}&=\tfrac12(r_{2,2}+q_{2,2})\quad\text{etc.}\\[8pt]
&&\varepsilon_{2,1}&=\tfrac12(p_{2,1}+s_{2,1}),&\varepsilon_{2,2}&=\tfrac12(p_{2,2}+s_{2,2})\quad\text{etc.}\\
&&\zeta_{2,1}&=\tfrac12(r_{2,1}-q_{2,1}),&\zeta_{2,2}&=\tfrac12(r_{2,2}-q_{2,2})\quad\text{etc.}
\end{aligned}
\]
\begin{center}u.~s.~w.\end{center}
\par\noindent\hspace*{\parindent}Man vergleiche zu diesem Artikel die Artikel 25---27 der Theoria interpolationis (Band III Seite 303).]
\clearpage
\endgroup
\end{landscape}

\clearpage
\begin{landscape}
\begingroup
\fontsize{10}{13}\selectfont
\fancyhead[L]{\small NACHLASS. STÖRUNGEN DER PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\GaussNewcommand{\VSixPoint}{\mathord{.}\mkern5mu}
\GaussNewcommand{\VSixTenPoints}{\VSixPoint\VSixPoint\VSixPoint\VSixPoint\VSixPoint\VSixPoint\VSixPoint\VSixPoint\VSixPoint\VSixPoint}
\pdfbookmark[2]{Allgemeine Störungen, Erste Rechnung, [6]}{orig-pallas-V-fragment6}
\begin{center}[6.]\end{center}
\par\noindent\hspace*{\parindent}[Es sind nun zunächst die drei Grössen \(T,V,W\) zu berechnen; sie sind, wie schon erwähnt, periodische Functionen der beiden Argumente \(M\) und \(M'\) und können nach den Ausführungen der vorstehenden Artikel entwickelt werden. Man sieht aber, dass man diese Entwickelung in verschiedener Weise vornehmen kann; sind nemlich \(T,V,W\) periodische Functionen von \(M\) und \(M'\), so sind sie es auch von \(M-M'\). Es ist nun aber sofort zu übersehen, dass \(T,V,W\) sich aus Grössen zusammensetzen, welche aus drei verschiedenen Quellen entspringen, nemlich erstens aus den Coordinaten der Pallas, welche periodische Functionen von \(M\), zweitens aus den Coordinaten des Jupiter, welche periodische Functionen von \(M'\) sind; die erstern schreiten ausschliesslich nach Potenzen der Excentricität der Pallas, die letztern ausschliesslich nach solchen der Excentricität des Jupiter und des Quadrats der gegenseitigen Neigung fort. Drittens aber ist ersichtlich, dass durch die Grösse \(\dfrac{1}{\rho^3}\) in den Gleichungen 3 des Art.\,[1] ausserdem die Vielfachen von \(M-M'\) direct eingeführt werden, wodurch ausser den vorgenannten noch eine Entwickelung nach den Potenzen des Verhältnisses der halben grossen Axen beider Planetenbahnen \(\dfrac{a}{a'}\) bedingt wird.
\par\noindent\hspace*{\parindent}Die letztgenannte Grösse \(\dfrac{a}{a'}\) nähert sich nun am meisten der Einheit, während die zu zweit genannten, Excentricität der Jupitersbahn und Quadrat der gegenseitigen Neigung, sehr klein sind. Die Abnahme der Coefficienten wird also am wenigsten stark sein nach den Vielfachen von \(M-M'\), sie wird stärker vor sich gehen nach den Vielfachen von \(M\) und am stärksten nach den Vielfachen von \(M'\).
\par\noindent\hspace*{\parindent}Es ist daher klar, dass man gut thut, die Grössen \(T,V,W\) als Functionen der beiden Argumente \(M-M'\) und \(M\) zu entwickeln, um leicht die grössten Glieder der Entwickelung zu erhalten, und ebenso wird es vortheilhaft sein, wenn man für das Argument \(M-M'\) den Kreisumfang in eine grössere Anzahl Theile theilt und z.\,B.\ \(\mu=48\) nimmt, während für das Argument \(M\) eine Theilung in 12 Theile ausreichen dürfte. Es entspricht das im Grossen und Ganzen der Berücksichtigung der 24.\ Potenzen des Verhältnisses \(\dfrac{a}{a'}\) und der 5.\ Potenzen der Excentricitäten und des Quadrats der gegenseitigen Neigung.
\par\noindent\hspace*{\parindent}Unsere nächste Aufgabe ist also, die Functionen \(T,V,W\) nach den Formeln des Artikels [1] zu berechnen, und zwar für die 48 Werthe \(M-M'=0,\;7^0 30',\;15^0,\;22^0 30',\;30^0\ldots\) und für die 12 Werthe \(M=0,\;30^0,\;60^0\ldots\), im Ganzen also für \(12\times48=576\) Werthe.
\par\noindent\edef\VSixSavedIndent{\the\parindent}\begin{minipage}{\linewidth}\setlength{\parindent}{\VSixSavedIndent}
\par\noindent\hspace*{\parindent}Nimmt man die Elemente der Jupitersbahn nach \textsc{Laplace} für 1805 wie folgt an:
\SourceLeaf{514}
\begin{center}

\end{center}
\end{minipage}\par
\noindent und nimmt man für Pallas das folgende Elementensystem, ebenfalls für 1805, an:
\begin{center}
%
\end{center}
\noindent welches bis auf den Werth von \(\tilde\omega\) das als X.\ bezeichnete Elementensystem (Band VI Seite 297) ist, so findet man zunächst
\[
\begin{aligned}
N&=255^0 53'44''\\
\Delta&=182\quad14\quad34\;,
\end{aligned}
\]
\noindent also:
\begin{center}
Aufsteigender Knoten der Jupitersbahn auf der Pallasbahn

%
\end{center}
\par\noindent\edef\VSixSavedIndent{\the\parindent}\begin{minipage}{\linewidth}\setlength{\parindent}{\VSixSavedIndent}
\noindent und:
\begin{center}
Neigung beider Bahnen \(\VSixPoint\VSixPoint\VSixPoint\VSixPoint\VSixPoint\VSixPoint\VSixPoint\VSixPoint\quad34\quad17\quad14\; .\)
\end{center}
\end{minipage}\par
\par\noindent\hspace*{\parindent}Auf die Einzelheiten der Rechnung einzugehen, wäre überflüssig; es sollen in den folgenden Tabellen nur die Werthe der \(T,V,W\) gegeben werden, welche sich aus den angeführten Zahlen ergeben; es ist nur noch zu bemerken, dass die Jupitersmasse \(\mu=\dfrac{1}{1067{,}09}\), also \(\log\mu=6{,}9717990-10\) angenommen wurde, womit \(\log\alpha=2{,}74198\) wird.
\clearpage
\endgroup
\end{landscape}
\clearpage
\begin{landscape}
\begingroup
\fontsize{8.5}{10.5}\selectfont
\fancyhead[L]{\small NACHLASS. STÖRUNGEN DER PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\SourceLeaf{515}
\begin{center}\(T\)\end{center}
\setlength{\tabcolsep}{2.5pt}
\GaussNewcommand{\arraystretch}{1.08}

\clearpage
\endgroup
\end{landscape}
\clearpage
\begin{landscape}
\begingroup
\fontsize{8.5}{10.5}\selectfont
\fancyhead[L]{\small NACHLASS. STÖRUNGEN DER PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\SourceLeaf{516}
\begin{center}\(V\)\end{center}
\setlength{\tabcolsep}{2.5pt}
\GaussNewcommand{\arraystretch}{1.08}
%
\clearpage
\endgroup
\end{landscape}
\clearpage
\begin{landscape}
\begingroup
\fontsize{8.5}{10.5}\selectfont
\fancyhead[L]{\small NACHLASS. STÖRUNGEN DER PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\SourceLeaf{517}
\begin{center}\(W\)\end{center}
\setlength{\tabcolsep}{2.5pt}
\GaussNewcommand{\arraystretch}{1.08}
%
\clearpage
\endgroup
\end{landscape}
\clearpage
\begin{landscape}
\begingroup
\fontsize{10}{13}\selectfont
\fancyhead[L]{\small NACHLASS. STÖRUNGEN DER PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\SourceLeaf{518}
Es folgt nun die Entwickelung dieser drei Grössen nach Vielfachen von \(M'-M\), wobei unter
Anwendung der Auseinandersetzungen der vorigen Artikel für \(x\) das Argument \(M'-M\) und für \(y\)
das Argument \(M\) zu nehmen ist; für jeden der 12 Werthe \(M=0\), \(30^0\), \(60^0\) \dots\ ist dann
aus den in den Verticalcolumnen der vorstehenden Tafeln angegebenen Werthen die Interpolation
auszuführen, d.\,h. die in Artikel [5] Gleichung 4 mit \(\alpha_{0,0}, \alpha_{1,0}, \alpha_{0,1},
\dots \beta_{1,0}, \beta_{1,1}, \dots\) bezeichneten Coefficienten zu bestimmen. Das Resultat
ist auf der folgenden Tafel zusammengestellt, wobei die in der obersten Horizontalreihe
stehenden Werthe die von \(\alpha_{0,0}, \alpha_{0,1}, \alpha_{0,2}, \dots \alpha_{0,\nu-1}\),
die in der zweiten stehenden die von \(\alpha_{1,0}, \alpha_{1,1}, \alpha_{1,2}, \dots
\alpha_{1,\nu-1}\), also die Coefficienten von \(\cos(M'-M)\), die in der dritten die
Coefficienten von \(\cos 2(M'-M)\) u.\,s.\,w. sind; die in der mit \(\sin(M'-M)\) multiplicirten
Horizontalreihe sind die Werthe der \(\beta_{1,0}, \beta_{1,1}, \beta_{1,2}, \dots
\beta_{1,\nu-1}\) u.\,s.\,w. Die erste Verticalcolumne gibt die Reihe für resp. \(T_0, V_0, W_0\),
die zweite die für \(T_1, V_1, W_1\) u.\,s.\,w.

\fontsize{8.5}{10.5}\selectfont
\setlength{\tabcolsep}{2.5pt}
\GaussNewcommand{\arraystretch}{1.08}
\begin{center}\(T\)\end{center}

\fontsize{10}{13}\selectfont
Es würde sich nicht empfehlen, jetzt auch die Entwickelung von \(T, V, W\) nach Vielfachen von \(M\)
hier gleich anzuschliessen: denn in den Gleichungen 4 des Artikels [1] zur Berechnung der
Differentialquotienten der Elemente sind diese drei Grössen noch mit Factoren multiplicirt,
welche periodische Functionen von \(M\) allein sind; man wird also die Entwickelung nach diesem
letztern Argument nicht erst für \(T, V, W\) vornehmen, sondern gleich für diese
Differentialquotienten selbst; das Argument \(M'-M\) resp. \(M'\) kommt in den genannten Factoren
nicht mehr vor, weshalb die Entwickelung nach diesem ein für alle Mal abgethan ist.]
\clearpage
\endgroup
\end{landscape}

\clearpage
\begin{landscape}
\begingroup
\fontsize{10}{13}\selectfont
\fancyhead[L]{\small NACHLASS. STÖRUNGEN DER PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\GaussNewcommand{\VSevenPoint}{\mathord{.}\mkern5mu}
\GaussNewcommand{\VSevenFivePoints}{\VSevenPoint\VSevenPoint\VSevenPoint\VSevenPoint\VSevenPoint}
\pdfbookmark[2]{Allgemeine Störungen, Erste Rechnung, [7]}{orig-pallas-V-fragment7}
\begin{center}[7.]\end{center}
\par\noindent\hspace*{\parindent}[Es sollen nun die Störungen der Neigung und der Länge der Knotenlinie (das am wenigsten mühsame) bestimmt werden. Nach Artikel [1] ist
\SourceLeaf{520}
\[
\begin{aligned}
\frac{\mathrm{d}i}{n\,\mathrm{d}t}&=W\cos(v-\tilde\omega)\mathord{.}\cos(\tilde\omega-\Omega)-W\sin(v-\tilde\omega)\mathord{.}\sin(\tilde\omega-\Omega)\\
\frac{\sin i\,\mathrm{d}\Omega}{n\,\mathrm{d}t}&=W\sin(v-\tilde\omega)\mathord{.}\cos(\tilde\omega-\Omega)+W\cos(v-\tilde\omega)\mathord{.}\sin(\tilde\omega-\Omega).
\end{aligned}
\]
\par\noindent\hspace*{\parindent}Da \(\tilde\omega-\Omega\) constant angenommen wird, so sind die Grössen \(W\cos(v-\tilde\omega)\) und \(W\sin(v-\tilde\omega)\) nach Vielfachen von \(M\) und \(M'\) zu entwickeln. Hiezu sind aus den numerischen Werthen von \(W\) auf voriger Seite die entsprechenden Werthe dieser beiden Grössen zu berechnen, für welche man also zwei ganz gleich eingerichtete Tafeln erhält. Aus den numerischen Werthen jeder Horizontalreihe dieser Tafeln ist nach den Vorschriften des Artikels [5] je eine Reihe nach Vielfachen von \(M\) herzustellen, welches die Reihen 3 des Artikels [5] sind.
\par\noindent\hspace*{\parindent}Ein Beispiel mag die Rechnung erläutern und zwar soll hiezu die Berechnung der Coefficienten von \(\cos(M'-M)\) in \(W\cos(v-\tilde\omega)\) dienen: Nach der vorigen Seite ist der Werth dieses Coefficienten in \(W\) für \(M\) resp.\ \(=0,\;30^0,\;60^0\) etc.:
\begin{center}
\begingroup\fontsize{8.5}{11}\selectfont\setlength{\tabcolsep}{3pt}

\endgroup
\end{center}
\noindent also die entsprechenden Coefficienten von \(W\cos(v-\tilde\omega)\):
\begin{center}
\begingroup\fontsize{9}{12}\selectfont\setlength{\tabcolsep}{4pt}
%
\endgroup
\end{center}
\par\noindent\hspace*{\parindent}Hiemit stellt sich die Interpolationsrechnung wie folgt, wenn wir diese Coefficienten vorübergehend mit \(A_0,\;A_1,\;A_2\ldots A_{11}\) bezeichnen und auch sonst die Bezeichnungen der Artikel [2]—[3] benutzen
\[
%
\]
\par\noindent\hspace*{\parindent}Es ergibt sich also der Coefficient von \(\cos(M'-M)\) in der Entwickelung von \(W\cos(v-\tilde\omega)\), der der Grösse \(\alpha_1\) in Artikel [5] entspricht, wie folgt:
\SourceLeaf{521}
\[
\begin{aligned}
&-6''{,}699\\
&+10{,}680\cos M&&-4''{,}733\sin M\\
&-5{,}337\cos2M&&+3{,}656\sin2M\\
&+1{,}517\cos3M&&-0{,}279\sin3M\\
&-1{,}584\cos4M&&-1{,}481\sin4M\\
&-0{,}865\cos5M&&+0{,}261\sin5M\\
&+0{,}196\cos6M.
\end{aligned}
\]
\par\noindent In gleicher Weise ergibt sich der Coefficient von \(\sin(M'-M)\):
\[
\begin{aligned}
&+13''{,}541\\
&-16{,}187\cos M&&-1''{,}886\sin M\\
&+11{,}080\cos2M&&+3{,}829\sin2M\\
&+1{,}065\cos3M&&-7{,}255\sin3M\\
&-1{,}831\cos4M&&+1{,}502\sin4M\\
&+0{,}481\cos5M&&+1{,}153\sin5M\\
&+0{,}227\cos6M.
\end{aligned}
\]
\clearpage
\fontsize{9.5}{12}\selectfont
\setlength{\jot}{2pt}
\par\noindent\hspace*{\parindent}Es würde zu weit führen, für alle Coefficienten die Werthe hier aufzuführen; es soll darum nur das Resultat gegeben werden, das man nach der Ausmultiplicirung der Reihen erhält:
\[
W\cos(v-\tilde\omega)=\left\{
\right.
\]
\clearpage
\endgroup
\end{landscape}
\par\noindent\hspace*{\parindent}Die weitere Rechnung wurde folgendermassen ausgeführt: Nimmt man aus den vorstehenden Ausdrücken von \(W\cos(v-\tilde\omega)\) und \(W\sin(v-\tilde\omega)\) ein beliebiges Argument heraus, und zwar sowohl das entsprechende Cosinus- wie das Sinus-Glied und bezeichnet man der Kürze halber dieses Argument vorübergehend mit \(z\), so dass also \(z\) jedenfalls von der Form \(m'M'+mM\) (\(m'\) und \(m\) ganze positive oder negative Zahlen, die Null eingeschlossen) ist, so ist
\[
%
\]
\noindent wo mit \(b,\;b',\;c,\;c'\) die numerischen Coefficienten bezeichnet sind; es ist dann offenbar das hieraus entspringende
\[
\text{Glied in }\frac{\mathrm{d}i}{n\,\mathrm{d}t}=p\cos(z-P)
\]
\noindent und das entsprechende
\[
\text{Glied in }\frac{\sin i\,\mathrm{d}\Omega}{n\,\mathrm{d}t}=p'\cos(z-P'),
\]
\noindent wo
\[
\begin{aligned}
p\cos P&=b\cos(\tilde\omega-\Omega)-c\sin(\tilde\omega-\Omega)\\
p\sin P&=b'\cos(\tilde\omega-\Omega)-c'\sin(\tilde\omega-\Omega)\\
p'\cos P'&=c\cos(\tilde\omega-\Omega)+b\sin(\tilde\omega-\Omega)\\
p'\sin P'&=c'\cos(\tilde\omega-\Omega)+b'\sin(\tilde\omega-\Omega)
\end{aligned}
\]
\SourceLeaf{523}
\noindent gesetzt ist; es entspringt also hieraus
\[
\begin{array}{rcl}
\text{das Glied in }i&=&\dfrac{p}{m'\dfrac{n'}{n}+m}\sin(z-P)\\[8pt]
\text{»\quad »\quad »\quad }\Omega&=&\dfrac{p'}{\left(m'\dfrac{n'}{n}+m\right)\sin i}\sin(z-P').
\end{array}
\]
\noindent Zur leichtern Berechnung von \(p,\;p',\;P,\;P'\) kann man die Hülfsgrössen
\[
\begin{aligned}
q\cos Q&=b&\qquad q'\cos Q'&=b'\\
q\sin Q&=c& q'\sin Q'&=c'
\end{aligned}
\]
\noindent einführen, womit
\[
\begin{aligned}
p\cos P&=q\cos(Q+\tilde\omega-\Omega)&\quad p'\cos P'&=q\sin(Q+\tilde\omega-\Omega)\\
p\sin P&=q'\cos(Q'+\tilde\omega-\Omega)&p'\sin P'&=q'\sin(Q'+\tilde\omega-\Omega)
\end{aligned}
\]
\noindent wird.
\par\noindent\hspace*{\parindent}Das constante Glied in \(W\cos(v-\tilde\omega)\) und \(W\sin(v-\tilde\omega)\) gibt die säcularen Störungen; hier verschwinden die Grössen \(z,\;b',\;c',\;q',\;P,\;P'\) und es wird
\[
\begin{aligned}
p&=q\cos(Q+\tilde\omega-\Omega)\\
p'&=q\sin(Q+\tilde\omega-\Omega),
\end{aligned}
\]
\noindent sowie die jährliche Zunahme
\[
\begin{aligned}
\text{der Neigung}&=pn\mathord{.}\,365{,}25\\
\text{der Länge des Knotens}&=\frac{p'}{\sin i}n\mathord{.}\,365{,}25.
\end{aligned}
\]
\par\noindent\hspace*{\parindent}Als Beispiel mag die Berechnung des vom Argument \(5M'-2M\) abhangenden Gliedes gegeben werden, welches die grosse Gleichung in den Pallasstörungen darstellt; hiebei ist \(\log\sin i=9{,}75453\) und \(\log\dfrac{n'}{n}=9{,}589\,684\):
\begingroup
\GaussNewcommand{\VSevenLogPoint}{\mathord{.}\mkern3mu}
\GaussNewcommand{\VSevenLogFive}{\VSevenLogPoint\VSevenLogPoint\VSevenLogPoint\VSevenLogPoint\VSevenLogPoint}
\begin{center}
\fontsize{9}{12}\selectfont
\setlength{\tabcolsep}{2pt}

\end{center}
\endgroup
\noindent woraus das entsprechende Störungsglied folgt:
\SourceLeaf{524}
\[
\begin{aligned}
\text{in }i&=-105''{,}16\sin(5M'-2M-44^0\,15'\,31'')\\
\text{in }\Omega&=-73{,}14\sin(5M'-2M-214\;21\;9).
\end{aligned}
\]
\par\noindent\hspace*{\parindent}Auf diese Weise ergeben sich schliesslich die Störungen der Neigung und der Länge des Knotens, wie folgt:
\begingroup
\GaussNewcommand{\arraystretch}{1.15}
%
\end{center}
\endgroup

\clearpage
\begin{landscape}
\begingroup
\fontsize{10}{13}\selectfont
\fancyhead[L]{\small NACHLASS. STÖRUNGEN DER PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\pdfbookmark[2]{Allgemeine Störungen, Erste Rechnung, [8]}{orig-pallas-V-fragment8}
\begin{center}[8.]\end{center}
\par\noindent\hspace*{\parindent}[Zur Ermittelung der Störungen des Perihels wurde die Grösse \(\frac{\mathrm{d}\tilde\omega}{n\,\mathrm{d}t}-(1-\cos i)\frac{\mathrm{d}\Omega}{n\,\mathrm{d}t}\) nach der Gleichung 5, Artikel [1], berechnet, nach deren Integration die Störungen des Perihels ohne Weiteres gefunden werden können, sobald diejenigen der Länge des Knotens bekannt sind.
\par\noindent\hspace*{\parindent}Mit Hülfe der in der Tafel auf Seite 512--513 gegebenen Werthe von \(T\) und \(V\) fanden sich die Ausdrücke \(\frac{p}{e}\cos(v-\tilde\omega)\mathord{.}\,T\) und \(\frac{1}{e}\{2+e\cos(v-\tilde\omega)\}\sin(v-\tilde\omega)\mathord{.}\,V\), deren Summe alsdann nach der in den vorstehenden Artikeln angewandten Methode nach den Vielfachen von \(M\) entwickelt werde; das Resultat der Ausmultiplicirung soll der Raumersparniss wegen nicht angegeben werden.
\par\noindent\hspace*{\parindent}Die Integration dieses Ausdrucks geschah in der folgenden Weise: Sei ein Glied desselben \(b\cos z+b'\sin z\), wo \(z\), wie im vorigen Artikel, von der Form \(m'M'+mM\) ist, so lässt sich dieses Glied zusammenziehen in die Form
\[
q\sin(z+Q),
\]
\noindent wo
\[
\begin{aligned}
q\sin Q&=b\\
q\cos Q&=b'.
\end{aligned}
\]
\par\noindent\hspace*{\parindent}Das entsprechende Störungsglied wird dann
\[
-\frac{q}{m'\frac{n'}{n}+m}\cos(z+Q).
\]
\par\noindent\hspace*{\parindent}Für das constante Glied (\(m'=m=0\)) verschwinden \(z\) und \(b'\), \(Q\) wird gleich \(90^0\) und die jährliche Änderung von \(\tilde\omega-(1-\cos i)\Omega\) wird hienach gleich
\[
bn\mathord{.}\,365{,}25.
\]
\par\noindent\hspace*{\parindent}Als Beispiel diene wieder die Berechnung der grossen Gleichung, welche vom Argument \(5M'-2M\) abhängt:
\begingroup
\GaussNewcommand{\VEightPoint}{\mathord{.}\mkern5mu}
\GaussNewcommand{\VEightFive}{\VEightPoint\VEightPoint\VEightPoint\VEightPoint\VEightPoint}
\GaussNewcommand{\VEightComma}{\mathord{,}\mkern5mu}
\begin{center}

\end{center}
\endgroup
\par\noindent\hspace*{\parindent}Die Störungen des Ausdrucks \(\tilde\omega-(1-\cos i)\Omega\) ergaben sich hienach, wie folgt:
\begingroup
\GaussNewcommand{\arraystretch}{1.15}
%
\end{center}
\endgroup
\clearpage
\endgroup
\end{landscape}

\clearpage
\begin{landscape}
\begingroup
\fontsize{10}{13}\selectfont
\fancyhead[L]{\small NACHLASS. STÖRUNGEN DER PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\pdfbookmark[2]{Allgemeine Störungen, Erste Rechnung, [9]}{orig-pallas-V-fragment9}
\begin{center}[9.]\end{center}
\par\noindent\hspace*{\parindent}[Es folgt nun die Berechnung der Störungen des halben Parameters \(p\); zu diesem Zweck ist nur die Integration \(\int Vn\,\mathrm{d}t\) auszuführen. Ganz in derselben Weise, wie bisher verfahren wurde, erhält man durch die Interpolationsrechnung \(V\) nach Vielfachen von \(M\) und \(M'\) entwickelt, und zwar in Bogensecunden ausgedrückt.
\par\noindent\hspace*{\parindent}Um die Störungen des Logarithmen des halben Parameters zu erhalten, ist der gefundene Ausdruck also noch durch \(206265\) zu dividiren; man erhält so für den \textsc{Brigg}ischen Logarithmen des halben Parameters in Einheiten der 7. Decimale:
\[
\frac{\mathrm{d}\log p}{n\,\mathrm{d}t}=-\frac{10000000}{206265}\,2\lambda\mathord{.}\,V,
\]
\noindent wo \(\lambda\) der Modul des \textsc{Brigg}ischen Logarithmensystems ist.
\par\noindent\hspace*{\parindent}Die Integration wird wie im Vorigen ausgeführt und es sei wieder das Beispiel für das Argument \(5M'-2M\) gegeben:
\begingroup
\GaussNewcommand{\VNinePoint}{\mathord{.}\mkern5mu}
\GaussNewcommand{\VNineFive}{\VNinePoint\VNinePoint\VNinePoint\VNinePoint\VNinePoint}
\begin{center}

\end{center}
\endgroup
\par\noindent\hspace*{\parindent}Hiernach ergeben sich die Störungen des Logarithmen des halben Parameters, wie folgt, in Einheiten der 7. Decimale:
\begingroup
\GaussNewcommand{\arraystretch}{1.15}
%
\end{center}
\endgroup
\par\noindent\hspace*{\parindent}Aus dem Werthe des halben Parameters lässt sich auch die Excentricität finden, sobald die halbe grosse Axe bekannt ist; denn es ist \(p=a\cos\varphi^2\). Die Säcularänderung von \(\varphi\) kann schon hier angegeben werden; sie ist jährlich: \(-11''{,}13\), täglich \(-0''{,}03047\).]
\clearpage
\endgroup
\end{landscape}

\clearpage
\begin{landscape}
\begingroup
\fontsize{10}{13}\selectfont
\fancyhead[L]{\small NACHLASS. STÖRUNGEN DER PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\pdfbookmark[2]{Allgemeine Störungen, Erste Rechnung, [10]}{orig-pallas-V-fragment10}
\begin{center}[10.]\end{center}
\par\noindent\hspace*{\parindent}[Zur Entwickelung der Störungen der halben grossen Axe berechnet man die Ausdrücke \(3ae\sin(v-\tilde\omega)\mathord{.}\,T\) und \(\frac{3aa\cos\varphi^2}{rr}\,V\) aus den Tafeln Seite 512—513 und entwickelt ihre Summe nach Vielfachen von \(M\); nach der Ausmultiplicirung erhält man den Ausdruck für \(\frac{\mathrm{d}\log\operatorname{hyp}n}{n\,\mathrm{d}t}\).
\par\noindent\SourceLeaf{529}\hspace*{\parindent}Sodann ist in Einheiten der 7. Decimale
\[
\frac{\mathrm{d}\log a}{n\,\mathrm{d}t}=-\tfrac{2}{3}\lambda\frac{10000000}{206265}\frac{\mathrm{d}\log\operatorname{hyp}n}{n\,\mathrm{d}t}.
\]
\par\noindent\hspace*{\parindent}Die Integration erfolgt, wie im Vorigen. Beispiel:
\begingroup
\GaussNewcommand{\VTenPoint}{\mathord{.}\mkern5mu}
\GaussNewcommand{\VTenFive}{\VTenPoint\VTenPoint\VTenPoint\VTenPoint\VTenPoint}
\begin{center}

\end{center}
\endgroup
\par\noindent\hspace*{\parindent}Die Störungen der halben grossen Axe ergeben sich demnach, wie folgt, wobei das säculare Glied, ebenso wie alle andern vom Argument \(M\) unabhängigen Glieder, verschwindet:
\begingroup
\GaussNewcommand{\arraystretch}{1.15}
%
\endgroup

\clearpage
\endgroup
\end{landscape}

\clearpage
\begin{landscape}
\begingroup
\fontsize{10}{13}\selectfont
\fancyhead[L]{\small NACHLASS. STÖRUNGEN DER PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\pdfbookmark[2]{Allgemeine Störungen, Erste Rechnung, [11]}{orig-pallas-V-fragment11}
\begin{center}[11.]\end{center}
\begingroup
\GaussNewcommand{\VElevenLongitude}{\mathord{\tikz[x=1ex,y=1ex,baseline=0.08ex,line width=.075ex,line cap=round,line join=round]{\draw (.30,1.05) .. controls (.24,.92) and (.02,.76) .. (.04,.62) .. controls (.07,.43) and (.52,.43) .. (.56,.62) .. controls (.58,.76) and (.37,.94) .. (.30,1.05);\draw (.30,.10)--(.30,.67);\draw (.04,.30)--(.56,.30);}}}
\par\noindent\hspace*{\parindent}[Da die mittlere Länge durch die Relation
\[
\VElevenLongitude=\int n\,\mathrm{d}t+\varepsilon
\]
definirt ist, so zerfallen die Störungen der Epoche in zwei Theile, deren ersterer aus \(\int n\,\mathrm{d}t\), letzterer aus \(\varepsilon\) selbst entspringt. Der erstere ergibt sich aus dem vorigen Artikel, indem man die Störungen des Logarithmen der mittlern Bewegung
\[
\frac{\delta n}{n}=\delta\log\operatorname{hyp}n
\]
nochmals integrirt. Für unser Beispiel entnehmen wir dem vorigen Artikel den zum Argument \(5M'-2M\) gehörigen Coefficienten von \(-\delta\log\operatorname{hyp}n\), der dort mit \(*\) bezeichnet ist, worauf sich ergibt:
\endgroup
\begingroup
\GaussNewcommand{\VElevenPoint}{\mathord{.}\mkern5mu}
\GaussNewcommand{\VElevenFive}{\VElevenPoint\VElevenPoint\VElevenPoint\VElevenPoint\VElevenPoint}
\begin{center}

\end{center}
\endgroup
\par\noindent\hspace*{\parindent}Es ergibt sich hieraus für die Störungen des ersten Theils der Epoche, wobei die Coefficienten der Argumente \(5M'-2M\), \(8M'-3M\), \(10M'-4M\) später mit verbessertem Divisor neu berechnet sind:
\begingroup
\GaussNewcommand{\arraystretch}{1.15}
%
\endgroup
\clearpage
\endgroup
\end{landscape}

\clearpage
\begin{landscape}
\begingroup
\fontsize{10}{13}\selectfont
\fancyhead[L]{\small NACHLASS. STÖRUNGEN DER PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\pdfbookmark[2]{Allgemeine Störungen, Erste Rechnung, [12]}{orig-pallas-V-fragment12}
\begin{center}[12.]\end{center}
\par\noindent\hspace*{\parindent}[Zur Berechnung der Störungen des zweiten Theils \(\varepsilon\) der Epoche wird die Integration des Ausdrucks \(2r\cos\varphi\mathord{.}\,T\) erfordert; nachdem dieser durch die Interpolationsrechnung hergestellt ist, ergibt seine Integration den Wert von
\[
\begin{aligned}
&\varepsilon-(1-\cos i)\AscendingNode-(1-\cos\varphi)\{\tilde\omega-(1-\cos i)\AscendingNode\}\\
&\qquad=\varepsilon-(1-\cos\varphi)\tilde\omega-\cos\varphi(1-\cos i)\AscendingNode.
\end{aligned}
\]
\par\noindent Die Integration für unser Beispiel:
\begingroup
\GaussNewcommand{\VTwelvePoint}{\mathord{.}\mkern5mu}
\GaussNewcommand{\VTwelveFive}{\VTwelvePoint\VTwelvePoint\VTwelvePoint\VTwelvePoint\VTwelvePoint}
\begin{center}

\end{center}
\endgroup
\par\noindent\hspace*{\parindent}Die gesammten Störungen ergeben sich, wie folgt:
\[
\delta\varepsilon-(1-\cos i)\delta\AscendingNode-(1-\cos\varphi)\{\delta\tilde\omega-(1-\cos i)\delta\AscendingNode\}=
\]
\begingroup
\GaussNewcommand{\arraystretch}{1.15}
%
\end{center}
\endgroup
aus welchem Ausdruck man \(\delta\varepsilon\) erhält, wenn man \((1-\cos\varphi)\delta\tilde\omega\) und \(\cos\varphi(1-\cos i)\delta\AscendingNode\) hinzufügt. Den säcularen Theil von \(\delta\varepsilon\) kann man bei Seite lassen, wenn man \(n\) dementsprechend ändert.]
\clearpage
\endgroup
\end{landscape}

\clearpage
\begin{landscape}
\begingroup
\fontsize{10}{13}\selectfont
\fancyhead[L]{\small NACHLASS. STÖRUNGEN DER PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\pdfbookmark[2]{Allgemeine Störungen, Erste Rechnung, [13]}{orig-pallas-V-fragment13}
\begin{center}[13.]\end{center}
\par\noindent\hspace*{\parindent}[Es handelt sich nun darum, die mittlern Elemente zu ermitteln, welche, mit den im Vorigen berechneten Störungen verbunden, die Bewegung der Pallas darstellen. Sie werden erhalten, wenn man aus \SourceLeaf{533}den Seite 483---488 mit Hülfe der speciellen Störungen hergeleiteten Resultaten die Elemente der Pallas für die beobachteten sieben Oppositionen herleitet und an diese die nach den vorstehenden Artikeln zu berechnenden Störungen mit umgekehrten Zeichen anbringt.
\par\noindent\hspace*{\parindent}Nach den Seite 486 gegebenen Störungswerthen und unter Benutzung der dort gültigen Normalelemente ergeben sich für die sieben Oppositionen die folgenden osculirenden Elemente:
\begingroup
\small\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.18}
\begin{center}
\begin{tabular}{c|r|r|r|r|r|r}
Opposition&\(n\)&\(\varepsilon\)&\(\varphi\)&\(\tilde\omega\)&\(i\)&\(\AscendingNode\)\\
I&\(770''{,}7240\)&\(254^0\,56'\,42''{,}87\)&\(14^0\,12'\,42''{,}7\)&\(121^0\;7'\,54''{,}2\)&\(34^0\,37'\,44''{,}3\)&\(172^0\,28'\,21''{,}3\)\\
II&\(3919\)&\(57\;17{,}42\)&\(11\;28{,}5\)&\(6\;38{,}8\)&\(33{,}1\)&\(38{,}8\)\\
III&\(1365\)&\(56\;33{,}37\)&\(10\;53{,}9\)&\(3\;18{,}2\)&\(9{,}7\)&\(21{,}7\)\\
IV&\(4995\)&\(56\;39{,}18\)&\(10\;5{,}4\)&\(0\;54{,}1\)&\(22{,}5\)&\(8{,}4\)\\
V&\(1737\)&\(59\;5{,}71\)&\(8\;5{,}7\)&\(120\;59\;34{,}5\)&\(28{,}0\)&\(27\;37{,}3\)\\
VI&\(768{,}2675\)&\(56\;48{,}96\)&\(1\;31{,}9\)&\(45\;48{,}4\)&\(36\;36{,}9\)&\(27\;34{,}8\)\\
VII&\(8375\)&\(53\;38{,}45\)&\(13\;58\;52{,}2\)&\(48\;30{,}7\)&\(35\;12{,}2\)&\(25\;37{,}0\)
\end{tabular}
\end{center}
\endgroup
\par\noindent\hspace*{\parindent}Hier soll nur die Ableitung der halben grossen Axe und der Excentricität als Beispiel gegeben werden.
\par\noindent\hspace*{\parindent}Indem man die folgenden Werthe der mittlern Anomalien für die sieben Oppositionen zum Grunde legt:
\begingroup
\small\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.18}
\begin{center}
\begin{tabular}{@{}lrrrrrrr@{}}
\(M'\)&\(177^0\;3'\,19''\)&\(212^0\,33'\;2''\)&\(250^0\,28'\,46''\)&\(293^0\,45'\,48''\)&\(331^0\;5'\,39''\)&\(6^0\,13'\,25''\)&\(49^0\,11'\,33''\)\\
\(M\)&\(139\;19\;46\)&\(230\;47\;3\)&\(328\;28\;13\)&\(80\;2\;26\)&\(176\;13\;39\)&\(266\;44\;47\)&\(17\;27\;34\)
\end{tabular}
\end{center}
\endgroup
\par\noindent ergeben sich aus den numerischen Werthen des Artikels [10] die Störungen der Logarithmen der halben grossen Axe, wie folgt:
\[
-5648\quad-4381\quad-3424\quad-4729\quad-3516\quad+3776\quad+1683.
\]
\par\noindent Nach den obigen Elementen ist nun
\[
\log a\quad 0{,}442\,0718\quad0{,}442\,1966\quad0{,}442\,2926\quad0{,}442\,1562\quad0{,}442\,2786\quad0{,}442\,9961\quad0{,}442\,7813
\]
\par\noindent also der mittlere Werth der halben grossen Axe:
\[
0{,}442\,6366\quad0{,}442\,6347\quad0{,}442\,6350\quad0{,}442\,6291\quad0{,}442\,6302\quad0{,}442\,6185\quad0{,}442\,6130
\]
\par\noindent also das Mittel
\[
\log a=0{,}442\,6282
\]
\par\noindent und
\[
n=769''{,}2443.
\]
\par\noindent\hspace*{\parindent}Für den Logarithmen des halben Parameters ergeben sich die Störungen:
\[
-10935\quad-8902\quad-7593\quad-8433\quad-5895\quad+5550\quad+5160.
\]
\par\noindent Die obigen Elemente geben \(p=a\cos\varphi^2\):
\[
\log p\quad0{,}415\,0729\quad0{,}415\,2768\quad0{,}415\,4097\quad0{,}415\,3249\quad0{,}415\,5744\quad0{,}416\,7077\quad0{,}416\,6607
\]
\par\noindent woraus der mittlere Werth von \(\log p\) folgt:
\[
0{,}416\,1664\quad0{,}416\,1670\quad0{,}416\,1690\quad0{,}416\,1682\quad0{,}416\,1639\quad0{,}416\,1527\quad0{,}416\,1447
\]
\par\noindent also im Mittel
\[
\log p=0{,}416\,1617.
\]
\SourceLeaf{534}
\par\noindent Zur Bestimmung der Excentricität erhält man aus den gefundenen Werthen von \(a\) und \(p\):
\begingroup
\small\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.18}
\begin{center}
\begin{tabular}{@{}lrrrrrrr@{}}
\(\log\cos\varphi^2\)&\(9{,}973\,5298\)&\(9{,}973\,5323\)&\(9{,}973\,5340\)&\(9{,}973\,5391\)&\(9{,}973\,5337\)&\(9{,}973\,5342\)&\(9{,}973\,5317\)\\
\(\varphi=\)&\(14^0\,4'\,24''{,}5\)&\(22''{,}2\)&\(20''{,}6\)&\(15''{,}7\)&\(20''{,}8\)&\(20''{,}4\)&\(22''{,}7\)
\end{tabular}
\end{center}
\endgroup
\par\noindent im Mittel wird:
\[
\varphi\;(1803)=14^0\,4'\,21''{,}0.
\]
\par\noindent Die jährliche Abnahme von \(\varphi\) beträgt \(11''{,}13\); also erhält man, bezogen auf das Jahr 1810:
\[
\varphi=14^0\,3'\,3''{,}1.]
\]
\begin{center}\rule{.24\linewidth}{.4pt}\end{center}
\clearpage
\endgroup
\end{landscape}

\clearpage
\begin{landscape}
\begingroup
\fontsize{10}{13}\selectfont
\fancyhead[L]{\small NACHLASS. STÖRUNGEN DER PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\SourceLeaf{535}
\pdfbookmark[1]{Nachlass VI. Allgemeine Störungen der Pallas durch Jupiter. Zweite Rechnung.}{orig-pallas-VI-title}
\begin{center}
{\Large NACHLASS.}\par\bigskip
{\large [VI. ALLGEMEINE STÖRUNGEN\\DER PALLAS DURCH JUPITER.\\ZWEITE RECHNUNG.]}\par\bigskip
[1.]
\end{center}
\par\noindent\hspace*{\parindent}[Auf Grund der durch die vorige Rechnung gefundenen Resultate soll nun die ganze Rechnung wiederholt und zugleich schärfer ausgeführt werden, indem zwar für das Argument \(M-M'\) der Kreisumfang wie früher in 48 Theile, für das Argument \(M\) hingegen jetzt in 24 Theile eingetheilt werden soll. Es wird dies der Berücksichtigung der 11. Potenzen der Excentricitäten (und des Quadrats der gegenseitigen Neigung) entsprechen. Das zum Grunde gelegte Elementensystem ist das folgende, bezogen auf den Anfang des Jahrs 1810,
\begingroup
\small\setlength{\tabcolsep}{8pt}\GaussNewcommand{\arraystretch}{1.2}
\begin{center}
\begin{tabular}{@{}lcc@{}}
&\multicolumn{2}{c}{Elemente 1810, Meridian von Göttingen:}\\
&Pallas&Jupiter\\
Motus medius diurn. sid.\enspace .\,.\,.\,.\,.&\(769''{,}16512\)&\(299''{,}12817\)\\
\hspace*{2em}---\hfill tropic.\enspace .\,.&\(769{,}30229\)&\(299{,}26534\)\\
Perihelium\enspace .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.&\(121^0\;8'\,54''{,}50\)&\(11^0\,17'\;5''{,}39\)\\
Angulus excentric.\enspace .\,.\,.\,.\,.\,.\,.\,.\,.&\(14\;3\;2{,}70\)&\(2\;45\;42{,}53\)\\
log. semiax. maior.\enspace .\,.\,.\,.\,.\,.\,.\,.\,.&\(0{,}442\,6423\)&\(0{,}716\,2305\)\\
Nodus ascendens\enspace .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.&\(172^0\,31'\,51''{,}18\)&\(98^0\,30'\,42''{,}62\)\\
Inclinatio\enspace .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.&\(34\;36\;13{,}97\)&\(1\;18\;49{,}28.\)
\end{tabular}
\end{center}
\endgroup
\par\noindent Für die Lage der Bahnen gegen einander fand sich hieraus nach den Formeln 1 Seite 489:
\begin{center}
Neigung beider Bahnen \(34^0\,15'\,45''{,}30.\)
\end{center}
\noindent Aufst. Knoten der {\mdseries\GaussWasy{88}}-Bahn auf der Pallasbahn,\par\nobreak
\noindent\hfill in der Jupitersbahn gezählt, \(\AscendingNode'+N=354^0\,22'\,53''{,}32\)\par\nobreak
\noindent\hfill in der Pallasbahn gezählt, \(\AscendingNode+\Delta=354\;46\;28{,}25.\)
\par\noindent\hspace*{\parindent}Die successive Berechnung der Grössen \(r,v;\ r',w';\ \beta',v';\ \xi,\eta,\zeta;\ T,V,W\) nach den Formeln 2 und 3 Seite 489---490 für 48 Werthe des Arguments \(M-M'\) und für 24 Werthe des Arguments \(M\), im Ganzen also für 1152 Werthe, ergab die Grössen \(T,V,W\) auf der folgenden Tabelle; die Jupitersmasse wurde gleich \(\dfrac{1}{1067{,}09}\) gesetzt.
\par\noindent{\small VII.\hfill 67}
\clearpage
\clearpage
\begingroup
\fontsize{8.5}{10.5}\selectfont
\fancyhead[L]{\small NACHLASS. STÖRUNGEN DER PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\SourceLeaf{536}
\begin{center}\(T\)\end{center}
\setlength{\tabcolsep}{2pt}
\GaussNewcommand{\arraystretch}{1.08}

\clearpage
\endgroup
\clearpage
\begingroup
\fontsize{8.5}{10.5}\selectfont
\fancyhead[L]{\small NACHLASS. STÖRUNGEN DER PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\SourceLeaf{537}
\begin{center}\(T\)\end{center}
\setlength{\tabcolsep}{2pt}
\GaussNewcommand{\arraystretch}{1.08}
%
\begin{flushright}\small 67*\end{flushright}
\clearpage
\endgroup
\clearpage
\begingroup
\fontsize{8.5}{10.5}\selectfont
\fancyhead[L]{\small NACHLASS. STÖRUNGEN DER PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\SourceLeaf{538}
\begin{center}\(V\)\end{center}
\setlength{\tabcolsep}{2pt}
\GaussNewcommand{\arraystretch}{1.08}
%
\clearpage
\endgroup
\clearpage
\begingroup
\fontsize{8.5}{10.5}\selectfont
\fancyhead[L]{\small NACHLASS. STÖRUNGEN DER PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\SourceLeaf{539}
\begin{center}\(V\)\end{center}
\setlength{\tabcolsep}{2pt}
\GaussNewcommand{\arraystretch}{1.08}
%
\clearpage
\endgroup
\clearpage
\begingroup
\fontsize{8.5}{10.5}\selectfont
\fancyhead[L]{\small NACHLASS. STÖRUNGEN DER PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\SourceLeaf{540}
\begin{center}\(W\)\end{center}
\setlength{\tabcolsep}{2pt}
\GaussNewcommand{\arraystretch}{1.08}
%
\clearpage
\endgroup
\clearpage
\begingroup
\fontsize{8.5}{10.5}\selectfont
\fancyhead[L]{\small NACHLASS. STÖRUNGEN DER PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\SourceLeaf{541}
\begin{center}\(W\)\end{center}
\setlength{\tabcolsep}{2pt}
\GaussNewcommand{\arraystretch}{1.08}
%
\clearpage
\endgroup
\clearpage
\begingroup
\fontsize{8.5}{10.5}\selectfont
\fancyhead[L]{\small NACHLASS. STÖRUNGEN DER PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\SourceLeaf{542}
Eben so wie bei der ersten Rechnung erfolgt nun zunächst die Entwickelung einer jeden Verticalcolumne nach Vielfachen von \(M'-M\); das Resultat dieser Interpolationsrechnung gibt die folgende Tafel:

\begin{center}\(T\)\end{center}
\setlength{\tabcolsep}{2pt}
\GaussNewcommand{\arraystretch}{1.08}
%
\clearpage
\endgroup
\clearpage
\begingroup
\fontsize{8.5}{10.5}\selectfont
\fancyhead[L]{\small NACHLASS. STÖRUNGEN DER PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\SourceLeaf{543}
\begin{center}\(T\)\end{center}
\setlength{\tabcolsep}{2pt}
\GaussNewcommand{\arraystretch}{1.08}
%
\noindent VII.\hfill 68\par
\clearpage
\endgroup
\clearpage
\begingroup
\fontsize{8.5}{10.5}\selectfont
\fancyhead[L]{\small NACHLASS. STÖRUNGEN DER PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\SourceLeaf{544}
\begin{center}\(V\)\end{center}
\setlength{\tabcolsep}{2pt}
\GaussNewcommand{\arraystretch}{1.08}
%
\clearpage
\endgroup
\clearpage
\begingroup
\fontsize{8.5}{10.5}\selectfont
\fancyhead[L]{\small NACHLASS. STÖRUNGEN DER PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\SourceLeaf{545}
\begin{center}\(V\)\end{center}
\setlength{\tabcolsep}{2pt}
\GaussNewcommand{\arraystretch}{1.08}
%
\noindent\hfill68\textsuperscript{*}\par
\clearpage
\endgroup
\clearpage
\begingroup
\fontsize{8.5}{10.5}\selectfont
\fancyhead[L]{\small NACHLASS. STÖRUNGEN DER PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\SourceLeaf{546}
\begin{center}\(W\)\end{center}
\setlength{\tabcolsep}{2pt}
\GaussNewcommand{\arraystretch}{1.08}
%
\clearpage
\endgroup
\clearpage
\begingroup
\fontsize{8.5}{10.5}\selectfont
\fancyhead[L]{\small NACHLASS. STÖRUNGEN DER PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\SourceLeaf{547}
\begin{center}\(W\)\end{center}
\setlength{\tabcolsep}{2pt}
\GaussNewcommand{\arraystretch}{1.08}
%
\clearpage
\endgroup
\endgroup
\end{landscape}
\clearpage
\begingroup
\fontsize{10}{13}\selectfont
\fancyhead[L]{\small NACHLASS. STÖRUNGEN DER PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\SourceLeaf{548}
\par\noindent\hspace*{\parindent}Die Störungen selbst wurden nicht nach den Formeln 4---7 (S. 490) der ersten Rechnung ermittelt, sondern in der folgenden etwas veränderten Gestalt, die sich leicht aus jenen ableiten lässt:
\[
\frac{\mathrm{d}i}{n\,\mathrm{d}t}=W\cos(v-\AscendingNode)
\]
\[
\begin{aligned}
(1-\cos i)\frac{\mathrm{d}\AscendingNode}{n\,\mathrm{d}t}
&=\frac{1-\cos i}{\sin i}W\sin(v-\AscendingNode)\\
&=\operatorname{tang}\tfrac12 i\mathbin{.}W\sin(v-\AscendingNode)
\end{aligned}
\]
\[
\begin{aligned}
\frac{\mathrm{d}\tilde\omega}{n\,\mathrm{d}t}
&=(1-\cos i)\frac{\mathrm{d}\AscendingNode}{n\,\mathrm{d}t}
+\frac{a\cos\varphi^2}{\sin\varphi}\cos(v-\tilde\omega)\mathbin{.}T\\
&\qquad-\frac{\sin(v-\tilde\omega)}{\sin\varphi}\left(1+\frac{p}{r}\right)V
\end{aligned}
\]
\[
\begin{aligned}
\frac{\mathrm{d}\varphi}{n\,\mathrm{d}t}
&=-b\sin(v-\tilde\omega)\mathbin{.}T-\frac{b}{r}(\cos v+\cos E)\mathbin{.}V,\\
&\qquad b=a\cos\varphi
\end{aligned}
\]
\[
\frac{\mathrm{d}\log\mathrm{hyp}\,n}{n\,\mathrm{d}t}
=3ae\sin(v-\tilde\omega)\mathbin{.}T+\frac{3bb}{rr}V
\]
\[
\begin{aligned}
\frac{\mathrm{d}\varepsilon}{n\,\mathrm{d}t}
&=(1-\cos i)\frac{\mathrm{d}\AscendingNode}{n\,\mathrm{d}t}\\
&\qquad+\bigl(2r\cos\varphi+p\operatorname{tang}\tfrac12\varphi\mathbin{.}\cos(v-\tilde\omega)\bigr)T\\
&\qquad-\operatorname{tang}\tfrac12\varphi\mathbin{.}\sin(v-\tilde\omega)\mathbin{.}\left(1+\frac{p}{r}\right)V.\biggr]
\end{aligned}
\]
\clearpage
\endgroup

\begin{landscape}
\begingroup
\fontsize{10}{13}\selectfont
\fancyhead[L]{\small NACHLASS. STÖRUNGEN DER PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\par\medskip
\pdfbookmark[2]{Nachlass VI [2]}{orig-pallas-VI-fragment2}
\begin{center}[2.]\end{center}
\par\noindent\hspace*{\parindent}[Zur Berechnung der Störungen der Neigung und der Länge des aufsteigenden Knotens ergaben sich nach den vorstehenden Formeln zunächst Ausdrücke für \(\dfrac{\mathrm{d}i}{n\,\mathrm{d}t}\) und \((1-\cos i)\dfrac{\mathrm{d}\AscendingNode}{n\,\mathrm{d}t}\), welche denen in der Tafel Seite 536---541 für \(T,V,W\) ganz analog sind, und nach Ausführung der Interpolation auch nach dem Argumente \(M\) diese Ausdrücke in integrabler Form ergeben.
\par\noindent\hspace*{\parindent}Die Integration wird hier in derselben Weise ausgeführt, wie auf Seite 519, und ergibt z. B. für das Glied mit dem Argument \(5M'-2M\):
\par
\begingroup\small
\noindent\begin{minipage}[t]{.49\textwidth}
\centering in der Knotenlänge\par\smallskip
\begin{tabular}{@{}lr@{}}
\(b\)\enspace .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.&\(9{,}76072_n\)\\
\(b'\)\enspace .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.&\(9{,}45849_n\)\\
\multicolumn{2}{r}{\(Q=243^0\,29'\,54''\)}\\
\(\sin Q\)\enspace .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.&\(9{,}95178_n\)\\
\(q\)\enspace .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.&\(9{,}80894\)\\
\(2-5\dfrac{n'}{n}\)\enspace .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.&\(8{,}74430\)\\
\hline
&\(1{,}06464\)\\
\(\mathrm{C.}\log(1-\cos i)\)\enspace .\,.\,.\,.\,.\,.\,.\,.&\(0{,}75227\)\\
\hline
&\(1{,}81691\)
\end{tabular}
\par\smallskip\raggedright also das Störungsglied:
\[
+65\overset{\prime\prime}{,}60\cos(5M'-2M+243^0\,29'\,54'')
\]
\end{minipage}\hfill
\begin{minipage}[t]{.49\textwidth}
\centering in der Neigung\par\smallskip
\begin{tabular}{@{}lr@{}}
\(b\)\enspace .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.&\(0{,}61909\)\\
\(b'\)\enspace .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.&\(0{,}61784\)\\
\multicolumn{2}{r}{\(Q=45^0\,4'\,58''\)}\\
\(\sin Q\)\enspace .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.&\(9{,}85011\)\\
\(q\)\enspace .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.&\(0{,}76898\)\\
\(2-5\dfrac{n'}{n}\)\enspace .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.&\(8{,}74430\)\\
\hline
&\(2{,}02468\)
\end{tabular}
\par\smallskip\raggedright also das Störungsglied:
\[
+105\overset{\prime\prime}{,}85\cos(5M'-2M+45^0\,4'\,58'').
\]
\end{minipage}\par
\endgroup
\par\noindent\hspace*{\parindent}Diese gefundenen Ausdrücke für die Störungsglieder lassen sich noch in etwas bequemere Form bringen, indem man anstatt der mittlern Anomalien \(M'\) und \(M\) die mittlern Längen \(\text{\mdseries\GaussWasy{88}}=M'+\tilde\omega'\) und \(\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}=M+\tilde\omega\) einführt und die Cosinusglieder in Sinusglieder verwandelt, wobei man so verfährt, dass sämmtliche Coefficienten positives Vorzeichen erhalten. Man hat also zu setzen (\(m'\) und \(m\) ganze Zahlen):
\[
\begin{aligned}
\cos(m'M'-mM+Q)&=+\sin(m'\text{\mdseries\GaussWasy{88}}-m\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}+Q-m'\tilde\omega'+m\tilde\omega+90^0)\\
\text{resp.}&=-\sin(m'\text{\mdseries\GaussWasy{88}}-m\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}+Q-m'\tilde\omega'+m\tilde\omega-90^0),
\end{aligned}
\]
\noindent je nachdem der Coefficient bei der Integration sich positiv oder negativ ergeben hat.
\clearpage
\endgroup
\end{landscape}
\begingroup
\fancyhead[L]{\small NACHLASS. STÖRUNGEN DER PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\SourceLeaf{549}
\par\noindent\hspace*{\parindent}Hienach erhält man folgendes Resultat für die Störungen des aufsteigenden Knotens:
\begingroup\small
\end{center}
\par\noindent\hspace*{\parindent}Die Störungen der Neigung ergeben sich folgendermassen:
\begingroup\small
%
\end{center}
\clearpage
\endgroup

\begin{landscape}
\begingroup
\fontsize{10}{13}\selectfont
\fancyhead[L]{\small NACHLASS. STÖRUNGEN DER PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\par\medskip
\pdfbookmark[2]{Nachlass VI [3]}{orig-pallas-VI-fragment3}
\begin{center}[3.]\end{center}
\par\noindent\hspace*{\parindent}[Zur Berechnung der Störungen des Perihels sind aus den Werthen von \(T\) und \(V\) (Seite 536---539) die Grössen \(\dfrac{a\cos\varphi^2}{\sin\varphi}\cos(v-\tilde\omega)\mathbin{.}T\) und \(\dfrac{\sin(v-\tilde\omega)}{\sin\varphi}\left(1+\dfrac{p}{r}\right)V\) zu berechnen, womit sich der Ausdruck \(\dfrac{\mathrm{d}\tilde\omega}{n\,\mathrm{d}t}-(1-\cos i)\dfrac{\mathrm{d}\AscendingNode}{n\,\mathrm{d}t}\) ergibt; entwickelt man diesen wieder mit Hülfe der Interpolationsrechnung nach Vielfachen von \(M\), multiplicirt die Producte aus und addirt zu dem Resultat den im vorigen Artikel gefundenen Ausdruck für \((1-\cos i)\dfrac{\mathrm{d}\AscendingNode}{n\,\mathrm{d}t}\), so ergibt sich \(\dfrac{\mathrm{d}\tilde\omega}{n\,\mathrm{d}t}\) in integrabler Form.
\par\noindent\hspace*{\parindent}Die Integration für das Glied mit dem Argument \(5M'-2M\) stellt sich folgendermassen:
\par
\begingroup\small
\noindent\begin{minipage}[c]{.43\textwidth}

\end{minipage}\hfill
\begin{minipage}[c]{.55\textwidth}
also das Störungsglied:
\[
+653\overset{\prime\prime}{,}01\cos(5M'-2M+27^0\,33'\,56'').
\]
\end{minipage}\par
\endgroup
\noindent VII.\hfill 69\par
\clearpage
\endgroup
\end{landscape}
\begingroup
\fancyhead[L]{\small NACHLASS. STÖRUNGEN DER PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\SourceLeaf{552}
\par\noindent\hspace*{\parindent}Das Resultat ist das folgende, wenn, wie im vorigen Artikel, die mittlern Längen statt der mittlern Anomalien eingeführt werden:
\begingroup\small
%
\par\noindent\hfill 69*
\clearpage
\endgroup

\begin{landscape}
\begingroup
\fontsize{10}{13}\selectfont
\fancyhead[L]{\small NACHLASS. STÖRUNGEN DER PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\SourceLeaf{554}
\par\medskip
\pdfbookmark[2]{Nachlass VI [4]}{orig-pallas-VI-fragment4}
\begin{center}[4.]\end{center}
\par\noindent\hspace*{\parindent}[Für die Störungen der Excentricität ergibt sich in ganz derselben Weise mit Hülfe der Formeln Seite 542, nach der Interpolation für das Argument \(M\) und nach der Ausmultiplicirung, \(\dfrac{\mathrm{d}\varphi}{u\mathbin{.}\mathrm{d}t}\) in integrabler Form.
\par\noindent\hspace*{\parindent}Für unser Beispiel ist:
\par
\begingroup\small
\noindent\begin{minipage}[c]{.43\textwidth}

\end{minipage}\hfill
\begin{minipage}[c]{.55\textwidth}
also das Störungsglied:
\[
+213\overset{\prime\prime}{,}24\cos(5M'-2M+118^0\,30'\,12'').
\]
\end{minipage}\par
\endgroup
\clearpage
\endgroup
\end{landscape}
\begingroup
\fancyhead[L]{\small NACHLASS. STÖRUNGEN DER PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\par\noindent\hspace*{\parindent}Das Resultat ist das folgende:
\begingroup\small
%
\clearpage
\endgroup

\begin{landscape}
\begingroup
\fontsize{10}{13}\selectfont
\fancyhead[L]{\small NACHLASS. STÖRUNGEN DER PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\par\medskip
\pdfbookmark[2]{Nachlass VI [5]}{orig-pallas-VI-fragment5}
\begin{center}[5.]\end{center}
\par\noindent\hspace*{\parindent}[Die Störungen der halben grossen Axe ergeben sich genau in derselben Weise, wie in der ersten Rechnung. Unser Beispiel stellt sich hier, wie folgt, wenn constans \(=-\tfrac{2}{8}\lambda\dfrac{10000000}{206265}\) ist, also die 7.\ Decimale als Einheit gewählt wird:
\SourceLeaf{556}
\par
\begingroup\small
\noindent\begin{minipage}[c]{.43\textwidth}
\begin{tabular}{@{}lr@{}}
\(b\)\enspace .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.&\(0{,}95337\)\\
\(b'\)\enspace .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.&\(0{,}52101\)\\
\multicolumn{2}{r}{\(Q=69^0\,43'\,11''\)}\\
\(\sin Q\)\enspace .\,.\,.\,.\,.\,.\,.\,.\,.&\(9{,}97221\)\\
\(q\)\enspace .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.&\(0{,}98116\)\\
\(2-5\dfrac{n'}{n}\)\enspace .\,.\,.\,.\,.\,.&\(8{,}74430\)\\
\hline
\(*\)\enspace .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.&\(2{,}23686\)\\
constans\enspace .\,.\,.\,.\,.\,.\,.&\(1{,}14727_n\)\\
\hline
&\(3{,}38413_n\)
\end{tabular}
\end{minipage}\hfill
\begin{minipage}[c]{.55\textwidth}
also das Störungsglied
\[
-2422\cos(5M'-2M+69^0\,43'\,11'').
\]
\end{minipage}\par
\endgroup
\par\noindent\hspace*{\parindent}Das vollständige Resultat ist zugleich mit den Störungen des ersten Theils der Epoche in der folgenden Notiz gegeben, da die Argumente dort dieselben sind, und zwar ist immer der Sinus des betreffenden Arguments zu nehmen, so dass also z.\ B. das eben berechnete Störungsglied lautet:
\[
+2422\sin(5\text{\mdseries\GaussWasy{88}}-2\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}+165^0\,35'\,33'').]
\]
\clearpage
\endgroup
\end{landscape}

\begin{landscape}
\begingroup
\fontsize{10}{13}\selectfont
\fancyhead[L]{\small NACHLASS. STÖRUNGEN DER PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\par\medskip
\pdfbookmark[2]{Nachlass VI [6]}{orig-pallas-VI-fragment6}
\begin{center}[6.]\end{center}
\par\noindent\hspace*{\parindent}[Die mittlere Länge ist auch hier durch die Relation
\[
\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}=\int n\,\mathrm{d}t+\varepsilon
\]
definirt und der erste Theil \(\int\delta n\,\mathrm{d}t\) der Störungen der Epoche ergibt sich im Anschluss an den vorigen Artikel wie folgt:
\par
\begingroup\small
\noindent\begin{minipage}[c]{.43\textwidth}
\begin{tabular}{@{}lr@{}}
\(*\)\enspace .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.&\(2{,}23686\)\\
\(2-5\dfrac{n'}{n}\)\enspace .\,.\,.\,.\,.\,.&\(8{,}74430\)\\
\hline
&\(3{,}49256\)
\end{tabular}
\end{minipage}\hfill
\begin{minipage}[c]{.55\textwidth}
also das Störungsglied
\[
+3108\overset{\prime\prime}{,}57\sin(5M'-2M+69^0\,43'\,11'').
\]
\end{minipage}\par
\endgroup
\par\noindent\hspace*{\parindent}Es finden sich hienach für diese Störungen die Werthe der folgenden Tabelle, wo die unter der Überschrift \(\delta\int n\,\mathrm{d}t\) gegebenen Coefficienten mit dem Cosinus der zugehörigen Argumente zu verbinden sind. Das obige Glied lautet also: \(-3108\overset{\prime\prime}{,}57\cos(5\text{\mdseries\GaussWasy{88}}-2\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}+165^0\,35'\,33'')\).
\begingroup\small

\endgroup
\clearpage
\endgroup
\end{landscape}

\begin{landscape}
\begingroup
\fontsize{10}{13}\selectfont
\fancyhead[L]{\small NACHLASS. STÖRUNGEN DER PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\par\medskip
\pdfbookmark[2]{Nachlass VI [7]}{orig-pallas-VI-fragment7}
\begin{center}[7.]\end{center}
\par\noindent\hspace*{\parindent}[Zur Berechnung der Störungen des zweiten Theils \(\varepsilon\) der Epoche sind die mit \(T\) und \(V\) multiplicirten Ausdrücke in der Formel für \(\dfrac{\mathrm{d}\varepsilon}{n\,\mathrm{d}t}\) (Seite 542) zu berechnen, wobei bemerkt werden kann, dass der Factor von \(V\) gleich dem entsprechenden Factor von \(V\) in den Perihelstörungen ist, multiplicirt mit \(\sin\varphi\mathbin{.}\operatorname{tang}\tfrac12\varphi\). Nach der Interpolation und der Ausmultiplicirung ergibt sich die Grösse \(\dfrac{\mathrm{d}\varepsilon}{n\,\mathrm{d}t}-(1-\cos i)\dfrac{\mathrm{d}\AscendingNode}{n\,\mathrm{d}t}\), und hieraus \(\dfrac{\mathrm{d}\varepsilon}{n\,\mathrm{d}t}\mathpunct{\cdot}\)
\par\noindent\hspace*{\parindent}Unser Beispiel wird:
\par
\begingroup\small
\noindent\begin{minipage}[c]{.43\textwidth}

\end{minipage}\hfill
\begin{minipage}[c]{.55\textwidth}
also das Störungsglied
\[
+242\overset{\prime\prime}{,}52\cos(5M'-2M+157^0\,22'\,30'').
\]
\end{minipage}\par
\endgroup
\clearpage
\endgroup
\end{landscape}
\begingroup
\fancyhead[L]{\small NACHLASS. STÖRUNGEN DER PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\par\noindent\hspace*{\parindent}Das Resultat ist das folgende:
\SourceLeaf{559}
\begingroup\small
%
\endgroup
\clearpage
\endgroup

\begingroup
\fancyhead[L]{\small NACHLASS. STÖRUNGEN DER PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\par\medskip
\pdfbookmark[2]{Nachlass VI [8]}{orig-pallas-VI-fragment8}
\begin{center}[8.]\end{center}
\par\noindent\hspace*{\parindent}[Die beiden Theile der Störungen der Epoche können in leicht ersichtlicher Weise vereinigt werden, indem man setzt
\[
a\sin(\psi+A)+a'\sin(\psi+A')=b\sin(\psi+B),
\]
wo \(b\), \(B\) aus den Relationen
\[
\begin{aligned}
a+a'\cos(A'-A)&=b\cos(B-A)\\
a'\sin(A'-A)&=b\sin(B-A)
\end{aligned}
\]
zu bestimmen sind. Es ergab sich:
\par
\SourceLeaf{561}
\begingroup\small

\endgroup
\clearpage
\endgroup

\begin{landscape}
\begingroup
\fontsize{10}{13}\selectfont
\fancyhead[L]{\small NACHLASS. STÖRUNGEN DER PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\par\medskip
\SourceLeaf{563}
\pdfbookmark[2]{Nachlass VI [9]}{orig-pallas-VI-fragment9}
\begin{center}[9.]\end{center}
\makeatletter
\providecommand{\VInineHistoricalNote}[1]{\begingroup
\GaussNewcommand{\thefootnote}{*)}
\long\def\@makefntext##1{\noindent [*)\ ##1}
\footnote{#1}\endgroup}
\makeatother
\par\noindent\hspace*{\parindent}[Im Artikel 19 der Exposition ist bereits bemerkt worden, dass Pallas uns den Fall eines rationalen Verhältnisses der mittlern Bewegungen \(n\) und \(n'\) bietet; es verhalten sich nemlich die mittlere Bewegung von Pallas und Jupiter genau wie \(18:7\), so, dass sich dieses Verhältniss immer genau wiederherstellt\VInineHistoricalNote{Vgl. \textsc{Gauss} an \textsc{Bessel}, 5. Mai 1812, S. 421 dieses Bandes und Göttingische gelehrte Anzeigen vom 25. April 1812, Bd. VI, S. 349.]}. In diesem Artikel sollen die von dem Argument \(18\text{\mdseries\GaussWasy{88}}-7\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}\) abhängigen Glieder für die practische Rechnung in säcularer Form gegeben werden, während die strenge Integration, durch welche die periodische Form wiederhergestellt wird, den Gegenstand des nächsten Artikels bilden wird.
\par\noindent\hspace*{\parindent}Aus den obigen numerischen Werthen für \(T,V,W\) erhält man nach Ausführung der Interpolation wie in Artikel 2—7 die von dem genannten Argument abhängigen Glieder
\[
\begin{aligned}
\text{in }\frac{(1-\cos i)\mathrm{d}\AscendingNode}{n\mathrm{d}t}:&\quad
0\overset{\prime\prime}{,}000\cos(18M'-7M)\\
&\qquad+0\overset{\prime\prime}{,}001\sin(18M'-7M)\\[.7ex]
\text{in }\frac{\mathrm{d}\tilde\omega}{n\mathrm{d}t}-\frac{(1-\cos i)\mathrm{d}\AscendingNode}{n\mathrm{d}t}:&\quad
+0\overset{\prime\prime}{,}095\cos(18M'-7M)\\
&\qquad-0\overset{\prime\prime}{,}055\sin(18M'-7M)\\[.7ex]
\text{in }\frac{\mathrm{d}\log\mathrm{hyp}\,n}{n\mathrm{d}t}=-\tfrac32\frac{\mathrm{d}\log\mathrm{hyp}\,a}{n\mathrm{d}t}:&\quad
+0\overset{\prime\prime}{,}012\cos(18M'-7M)\\
&\qquad-0\overset{\prime\prime}{,}027\sin(18M'-7M)\\[.7ex]
\text{in }\frac{\mathrm{d}\varepsilon}{n\mathrm{d}t}-\frac{(1-\cos i)\mathrm{d}\AscendingNode}{n\mathrm{d}t}:&\quad
-0\overset{\prime\prime}{,}039\cos(18M'-7M)\\
&\qquad-0\overset{\prime\prime}{,}021\sin(18M'-7M).
\end{aligned}
\]
\par\noindent\hspace*{\parindent}Indem man die beiden Glieder in \(\cos(18M'-7M)\) und \(\sin(18M'-7M)\) in Eines zusammenzieht und die mittlern Längen einführt durch die Werthe
\[
\begin{aligned}
M'&=\text{\mdseries\GaussWasy{88}}-11^0 17'\quad5\overset{\prime\prime}{,}39\\
M&=\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}-121\quad8\quad54{,}50,
\end{aligned}
\]
erhält man das Glied
\[
\begin{aligned}
\text{in }\tilde\omega:&\quad-0\overset{\prime\prime}{,}1093\int\cos(18\text{\mdseries\GaussWasy{88}}-7\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}+134^0 31'\,38'')\mathrm{d}\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}\\
\text{in }\log a:&\quad+0{,}415\int\cos(18\text{\mdseries\GaussWasy{88}}-7\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}+170^0 56'\,57'')\mathrm{d}\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}\\
&\qquad\text{(in Einheiten der 7. Decimale)}\\
\text{in }\int n\mathrm{d}t:&\quad-0\overset{\prime\prime}{,}02955\iint\cos(18\text{\mdseries\GaussWasy{88}}-7\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}+170^0 56'\,57'')\mathrm{d}\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}^{2}\\
\text{in }\varepsilon:&\quad-0\overset{\prime\prime}{,}0438\int\cos(18\text{\mdseries\GaussWasy{88}}-7\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}+257^0 45'\,45'')\mathrm{d}\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}};
\end{aligned}
\]
die Integration ergibt, für \(18\text{\mdseries\GaussWasy{88}}-7\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}\) den constanten Werth \(125^0 36'\,49''\) gesetzt:
\begin{center}
\begin{tabular}{@{}cccll@{}}
Säcularänderung&von&\(\tilde\omega\)&\(:+0\overset{\prime\prime}{,}0255\)&(jährlich)\\
»&»&\(\log a\)&\(:+0{,}25\)&»\\
&&\multicolumn{3}{l}{(in Einheiten der 7. Decimale)}\\
»&»&\(\varepsilon\)&\(:-0\overset{\prime\prime}{,}0548\)&»\\
\multicolumn{3}{r}{Factor von \(tt\) in \(\int n\mathrm{d}t\)}&\(:-0\overset{\prime\prime}{,}0123\)&»
\end{tabular}
\end{center}
\par\noindent\hspace*{\parindent}Für die Neigung und die Länge des Knotens sind die entsprechenden Glieder sehr klein.]
\clearpage
\endgroup
\end{landscape}

\begin{landscape}
\begingroup
\fontsize{10}{13}\selectfont
\fancyhead[L]{\small NACHLASS. STÖRUNGEN DER PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\par\medskip
\pdfbookmark[2]{Nachlass VI [10]}{orig-pallas-VI-fragment10}
\begin{center}[10.]\end{center}
\par\noindent\hspace*{\parindent}[Zum Behuf der strengen Integration setze man
\[
u=18\text{\mdseries\GaussWasy{88}}-7\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}+A,\qquad
A=\text{constans},\qquad
\int n\mathrm{d}t=\alpha\iint\sin u\,\mathrm{d}\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}^{2}.
\]
\SourceLeaf{564}
\par\noindent\hspace*{\parindent}Da nun
\[
\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}=\int n\mathrm{d}t+\varepsilon,\quad
\text{also}\quad\frac{\mathrm{d}\mathrm{d}\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}}{\mathrm{d}t^2}=\frac{\mathrm{d}n}{\mathrm{d}t},
\]
so erhält man für \(u\) die Gleichung
\[
\frac{\mathrm{d}\mathrm{d}u}{nn\mathrm{d}t^2}=-7\alpha\sin u,
\]
also
\[
\left(\frac{\mathrm{d}u}{n\mathrm{d}t}\right)^2=C+14\alpha\cos u.
\]
\par\noindent\hspace*{\parindent}Hieraus folgt, dass, wenn \(C\) positiv und dem Betrage nach grösser als \(14\alpha\), \(\dfrac{\mathrm{d}u}{\mathrm{d}t}\) nicht verschwindet und \(u\) beständig zu- oder abnimmt. Ist dagegen \(C\) positiv und kleiner als der Betrag von \(14\alpha\), oder ist \(C\) negativ, so ist \(u\) eine periodische Function und oscillirt um \(0\) oder \(180^0\), je nachdem \(\alpha\) positiv oder negativ ist. In letzterm Falle stehen also die mittlern Bewegungen im rationalen Verhältniss und das Verhältniss \(\dfrac{n'}{n}=\tfrac{7}{18}\) stellt sich immer wieder her.
\par\noindent\hspace*{\parindent}Bezeichnet man den Werth von \(u\) zu irgend einer Anfangszeit mit \(U\) und den entsprechenden Werth von \(\dfrac{\mathrm{d}u}{\mathrm{d}\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}}=18\dfrac{n'}{n}-7\) mit \(\mu\), so wird
\[
C=\mu\mu-14\alpha\cos U
\]
und mit den numerischen Werthen
\begin{center}
\begin{tabular}{@{}lll@{}}
\(\alpha=0\overset{\prime\prime}{,}02955\)&\(n'=299\overset{\prime\prime}{,}12817\)&\(18\text{\mdseries\GaussWasy{88}}-7\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}=125^0 36'\,49''\)\\
\(A=80^0 56'\,57''\)&\(n=769{,}16512\)&\(U=206\quad33\quad46\)
\end{tabular}
\end{center}
ergibt sich
\[
\begin{gathered}
\log14\alpha=4{,}30221-10\\
\log\mu=6{,}29314-10
\end{gathered}
\qquad\log C=4{,}26300-10.
\]
Es tritt also hier der Fall der Rationalität der mittlern Bewegungen wirklich ein.
\par\noindent\hspace*{\parindent}Weiter wird
\[
\left(\frac{\mathrm{d}u}{n\mathrm{d}t}\right)^2=(C+14\alpha)\left\{1-\frac{28\alpha}{C+14\alpha}\sin\tfrac12u^2\right\},
\]
und durch die Substitution
\[
\BareRoot{\frac{28\alpha}{C+14\alpha}}\mathpunct{\cdot}\sin\tfrac12u=\sin\psi
\]
\[
\frac{\mathrm{d}u}{n\mathrm{d}t}=\BareRoot{(C+14\alpha)}\mathpunct{.}\cos\psi
\]
ergibt sich
\[
\frac{\mathrm{d}\psi}{n\mathrm{d}t}=\BareRoot{7\alpha}\mathpunct{.}\BareRoot{\left(1-\frac{C+14\alpha}{28\alpha}\sin\psi^2\right)}
\]
also
\[
n\mathrm{d}t=\frac{\mathrm{d}\psi}{\BareRoot{\left(7\alpha-\dfrac{C+14\alpha}{4}\sin\psi^2\right)}}\mathpunct{\cdot}
\]
\par\noindent\hspace*{\parindent}Das Maximum (resp. Minimum) von \(\dfrac{\mathrm{d}u}{n\mathrm{d}t}\) ist
\[
=\BareRoot{(C+14\alpha)}=\BareRoot{\left(28\alpha\sin\frac{U^2}{2}+\mu\mu\right)}.
\]
\SourceLeaf{565}
\par\noindent\hspace*{\parindent}Hienach oscillirt die mittlere Bewegung der Pallas zwischen den Werthen:
\[
\frac{18}{7}n'\pm0\overset{\prime\prime}{,}2153.
\]
\par\noindent\hspace*{\parindent}Das Verhältniss der Periode dieser Oscillation zu einem Pallasumlauf ergibt das Integral, von \(0\) bis \(\dfrac{\pi}{2}\) genommen:
\[
\begin{aligned}
\frac{2}{\pi}\int\frac{\mathrm{d}\psi}{\BareRoot{\left(7\alpha-\dfrac{C+14\alpha}{4}\sin\psi^2\right)}}
&=\frac{1}{M\left(\BareRoot{7\alpha},\BareRoot{\dfrac{14\alpha-C}{4}}\right)}\\[.8ex]
&=\frac{1}{M(\BareRoot{7\alpha},\BareRoot{(7\alpha\cos\tfrac12U^2-\tfrac14\mu\mu)})}\mathpunct{\raisebox{.35ex}{,}}
\end{aligned}
\]
d. i. 1894 Pallasumläufe \(=\) 737 Jupitersumläufe.
\par\noindent\hspace*{\parindent}Das Maximum und Minimum von \(u\) selbst ergibt sich zu:
\[
\pm156^0 1'.\text{]}
\]
\clearpage
\endgroup
\end{landscape}

\begin{landscape}
\begingroup
\fontsize{10}{13}\selectfont
\fancyhead[L]{\small NACHLASS. STÖRUNGEN DER PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\par\medskip
\begingroup\makeatletter\tagsleft@true\makeatother
\pdfbookmark[2]{Nachlass VI [11]}{orig-pallas-VI-fragment11-first}
\begin{center}[11.]\end{center}
\makeatletter
\providecommand{\VIelevenFirstHistoricalNote}[1]{\begingroup
\GaussNewcommand{\thefootnote}{*)}
\long\def\@makefntext##1{\noindent [*)\ ##1}
\footnote{#1}\endgroup}
\makeatother
\par\noindent\hspace*{\parindent}[Zur Vergleichung der Resultate der zweiten Rechnung der generellen Störungen mit den Oppositionen wurde im allgemeinen ebenso verfahren, wie bei den frühern Vergleichungen; es wurden aber die Argumente \(\text{\mdseries\GaussWasy{88}}\) und \(\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}\) für die Störungsgleichungen schärfer, nemlich mit Berücksichtigung der grossen Gleichung für beide Planeten berechnet nach den Formeln
\[
\begin{aligned}
\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}&=47^0 24'\,28\overset{\prime\prime}{,}37+769\overset{\prime\prime}{,}15194t+\text{Grosse Gleichung}\\
\text{\mdseries\GaussWasy{88}}&=25\quad24\quad44{,}12+299{,}12817t+\text{Grosse Gleichung,}
\end{aligned}
\tag*{1)}
\]
wo die Zeit \(t\) von 1810 Januar 0. Mittl. Zeit Göttingen gezählt ist. Die grosse Gleichung für Jupiter wurde aus den \textsc{Bouvard}schen Tafeln entnommen: die der Pallas aber in folgender Weise ermittelt.
\par\noindent\hspace*{\parindent}Setzt man
\[
u=5\text{\mdseries\GaussWasy{88}}-2\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}},
\]
so ist der aus \(\displaystyle\int n\mathrm{d}t\) stammende Theil der grossen Gleichung
\[
\begin{aligned}
\mathrm{f}(u)={}&(3{,}49256)\sin(u+75^0 35'\,33'')\\
&+(1{,}95199)\sin(2u+145\quad56\quad15\phantom{'})\\
&+(0{,}65379)\sin(3u+216\quad46\quad43\phantom{'})
\end{aligned}
\]
und der aus \(\varepsilon\) stammende
\[
\begin{aligned}
\mathrm{F}(u)={}&(2{,}38474)\sin(u+73^0 14'\,52'')\\
&+(1{,}14525)\sin(2u+143\quad9\quad51\phantom{'})\\
&+(0{,}01994)\sin(3u+214\quad17\quad10\phantom{'})
\end{aligned}
\]
oder summirt die grosse Gleichung
\[
\begin{aligned}
\theta={}&(3{,}52516)\sin(u+75^0 25'\,22'')\\
&+(2{,}01491)\sin(2u+145\quad33\quad48\phantom{'})\\
&+(0{,}74446)\sin(3u+216\quad18\quad31\phantom{'}),
\end{aligned}
\tag*{2)}
\]
wo die Zahlen in Klammern Logarithmen sind.
\par\noindent\hspace*{\parindent}Bezeichnet man mit \(u_0\) den Werth, den \(u\) bei Vernachlässigung von \(\theta\) annimmt, und den man also linear aus den mittlern Bewegungen erhält, so lässt sich \(\theta\) nach Vielfachen von \(u_0\) entwickeln. Diese Entwickelung wurde nach der oft angewendeten interpolatorischen Methode ausgeführt, indem in der \SourceLeaf{566}vorstehenden Gleichung zunächst \(u_0\) für \(u\) gesetzt, und \(\theta\) für die 12 Werthe \(0^0,30^0,60^0\,.\,.\,.\,.\,.\,330^0\) von \(u_0\) berechnet wurde; hiemit fanden sich Näherungswerthe für \(u=u_0-2\theta\), mit denen die Berechnung von \(\theta\) wiederholt wurde. Die Interpolation ergab schliesslich:
\[
\begin{aligned}
\theta={}&+3252\overset{\prime\prime}{,}56\cos u_0&&+846\overset{\prime\prime}{,}85\sin u_0\\
&+\phantom{32}51{,}64\cos2u_0&&-\phantom{8}72{,}93\sin2u_0\\
&-\phantom{325}2{,}16\cos3u_0&&-\phantom{84}3{,}15\sin3u_0\\
&+\phantom{325}0{,}16\cos4u_0&&-\phantom{84}0{,}06\sin4u_0.
\end{aligned}
\tag*{3)}
\]
Zur Erleichterung der Rechnung wurde eine Hülfstafel hergestellt, welche \(\theta\) für das Argument \(u_0\) von Grad zu Grad gibt.
\par\noindent\hspace*{\parindent}Für die Argumente ergaben sich hiemit nach 1) die Werthe:
\begin{center}
\begingroup\fontsize{8}{10}\selectfont\setlength{\tabcolsep}{2pt}
\begin{tabular}{@{}lr|r|r|r|r|r|r|r@{}}
Opposition:&I&II&III&IV&V&VI&VII&VIII\\
\(\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}=\)&\(260^0 24'\,10''\)&\(351^0 43'\,15''\)&\(89^0 16'\,43''\)&\(200^0 40'\,50''\)&\(296^0 42'\,38''\)&\(27^0\ 4'\,15''\)&\(137^0 35'\,6''\)&\(238^0 55'\,53''\)\\
\(\text{\mdseries\GaussWasy{88}}=\)&\(188\ 19\ 23\)&\(223\ 49\ 6\)&\(261\ 43\ 46\)&\(305\ 1\ 55\)&\(342\ 21\ 44\)&\(17\ 29\ 31\)&\(60\ 27\ 39\)&\(99\ 52\ 19\)
\end{tabular}
\endgroup
\end{center}
und hiemit die Beträge der allgemeinen Störungen:
\begin{center}
\begingroup\fontsize{8}{10}\selectfont\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}lr|r|r|r|r|r|r|r@{}}
\(\delta\AscendingNode=\)&\(+146\overset{\prime\prime}{,}94\)&\(+164\overset{\prime\prime}{,}75\)&\(+146\overset{\prime\prime}{,}61\)&\(+133\overset{\prime\prime}{,}55\)&\(+104\overset{\prime\prime}{,}15\)&\(+102\overset{\prime\prime}{,}96\)&\(-15\overset{\prime\prime}{,}12\)&\(-52\overset{\prime\prime}{,}83\)\\
\(\delta i=\)&\(+93{,}30\)&\(+81{,}59\)&\(+58{,}26\)&\(+72{,}06\)&\(+77{,}13\)&\(+24{,}20\)&\(-61{,}25\)&\(-76{,}94\)\\
\(\delta\varphi=\)&\(+583{,}52\)&\(+509{,}42\)&\(+474{,}89\)&\(+426{,}91\)&\(+308{,}92\)&\(-78{,}90\)&\(-238{,}71\)&\(-228{,}76\)\\
\(\delta\tilde\omega=\)&\(+344{,}59\)&\(+267{,}36\)&\(+61{,}89\)&\(-88{,}60\)&\(-173{,}50\)&\(-995{,}19\)&\(-844{,}85\)&\(-576{,}78.\)
\end{tabular}
\endgroup
\end{center}
\par\noindent\hspace*{\parindent}Die mittlern Elemente können nun mit Benutzung der Resultate der speciellen Störungen bestimmt werden. Aus den Normalelementen (geltend für 1810)\VIelevenFirstHistoricalNote{Diese Werthe hatte eine Vergleichung der speciellen Störungen mit den ersten 8 Oppositionen ergeben, welche nach der S. 486—488 abgedruckten ausgeführt wurde.]}:
\[
\begin{aligned}
\AscendingNode&=172^0 34'\,12\overset{\prime\prime}{,}40&\qquad\varphi&=14^0 12'\,42\overset{\prime\prime}{,}21\\
i&=34\quad37\quad43{,}09&\tilde\omega&=121\quad13\quad27{,}33
\end{aligned}
\]
folgen nach Anbringung der Störungen S. 486 die osculirenden Elemente:
\begin{center}
\begingroup\fontsize{8}{10}\selectfont\setlength{\tabcolsep}{2pt}

\endgroup
\end{center}
und hieraus nach Abzug der obigen Störungen \(\delta\AscendingNode\), \(\delta i\) etc. die mittlern Elemente:
\begin{center}
\begingroup\fontsize{8}{10}\selectfont\setlength{\tabcolsep}{3pt}
%
\endgroup
\end{center}
Im Mittel also:
\begin{center}
%
\end{center}
\SourceLeaf{567}
Diese Werthe zeigen, wie über Erwarten scharf die Übereinstimmung zwischen den Resultaten der speciellen und der generellen Störungen ist.]
\endgroup
\clearpage
\endgroup
\end{landscape}

\begin{landscape}
\begingroup
\fontsize{10}{13}\selectfont
\fancyhead[L]{\small NACHLASS. STÖRUNGEN DER PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\pdfbookmark[2]{Nachlass VI [11] (zweites)}{orig-pallas-VI-fragment11-second}
\makeatletter
\providecommand{\VIelevenSecondHistoricalNote}[1]{\begingroup%
\GaussNewcommand{\thefootnote}{*)}%
\long\def\@makefntext##1{\noindent [*)\ ##1}%
\footnote{#1}\endgroup}
\makeatother
\par\medskip
\begin{center}[11.]\end{center}
\par\noindent\hspace*{\parindent}[Sobald weitere Oppositionen der Pallas beobachtet waren, wurden auch diese in den Kreis der Berechnungen gezogen und nach Eintritt der IX. Opposition wurde der erste Versuch gemacht\VIelevenSecondHistoricalNote{Siehe den Briefwechsel S. 422---424, 438 dieses Bandes.]}, durch eine Verbesserung der Jupitersmasse die Beobachtungen zu noch besserer Ubereinstimmung zu bringen. Es soll darum hier nur noch die »Berechnung der Pallaselemente aus den neun ersten Oppositionen (mit den \textls[100]{allgemeinen} Jupiterstörungen)« ausführlich gegeben werden, wobei dieselbe Methode, wie bei den frühern Berechnungen der Oppositionen angewandt wurde:
\begin{center}
\textls[100]{Data der Rechnung} (bezogen auf 1810,0).\par\smallskip

\end{center}
\par\noindent\hspace*{\parindent}Vorausgesetzte Normalwerthe:
\[
\begin{aligned}
\AscendingNode&=172^0\,31'\,42\overset{\prime\prime}{,}14 & \qquad\varphi&=\phantom{0}14^0\;\,2'\,52\overset{\prime\prime}{,}72\\
i&=\phantom{0}34\quad 36\quad\phantom{0}9{,}\,01 & \tilde\omega&=121\quad\phantom{0}7\quad 49{,}\,27
\end{aligned}
\qquad\quad n=769\overset{\prime\prime}{,}152
\]
\par\noindent\hspace*{\parindent}Mit den Bezeichnungen und nach den Formeln der Disquisitio de elementis ellipticis Palladis (Bd. VI S. 1; vgl. auch S. 480 dieses Bandes) ergab sich
\SourceLeaf{568}
\begin{center}\begingroup\fontsize{8}{10}\selectfont\setlength{\tabcolsep}{1.5pt}%

\endgroup\end{center}
\par\noindent Hieraus $L$, von den Störungen befreit:
\begin{center}
\begingroup\fontsize{8}{10}\selectfont\setlength{\tabcolsep}{1.5pt}%
%
\endgroup
\end{center}
\par\noindent womit sich für die mittlere Bewegung seit 1810 und für $\varepsilon_0$ ergibt:
\begin{center}
\begingroup\fontsize{8}{10}\selectfont\setlength{\tabcolsep}{1.5pt}%
%
\endgroup
\par\smallskip
Mittel $=47^0\,24'\,29\overset{\prime\prime}{,}42.$
\end{center}
\par\noindent\hspace*{\parindent}In der Länge bleiben hienach folgende Differenzen übrig
\begin{center}
%
\end{center}
\par\noindent Es ist nun
\begin{center}
%
\end{center}
\par\noindent\hspace*{\parindent}Aus diesen Daten können die Gleichungen zur Verbesserung von $n$, $\tilde{\omega}$ und $\varphi$ hingeschrieben werden in der Form A) Seite 481; soll jedoch auch auf Verbesserung der Jupitersmasse Rücksicht genommen werden, so tritt noch ein Glied in $\Delta\mu$ hinzu und sie haben die Form
\par\smallskip\noindent\hspace*{\parindent}A*)\hfill$\varepsilon_0=(\varepsilon_0)+(m+1)\Delta\tilde{\omega}+n\Delta\varphi-t\Delta n+k\Delta\mu,$\hfill\null\par\smallskip
\par\noindent wo offenbar, wenn $\Delta\mu$ in Einheiten der 2. Decimale gewählt wird,
\[100k=-\delta\int ndt-\delta\varepsilon+(m+1)\delta\tilde{\omega}+n\delta\varphi\]
\par\noindent ist. Die Werthe von $k$ sind:
\begin{center}

\end{center}
\par\noindent Das Mittel aus den neun Gleichungen A* wird, wenn $\Delta n$ in Einheiten der 3. Decimale der Secunde genommen wird
\[\varepsilon_0=47^0\,24'\,29\overset{\prime\prime}{,}42+0{,}530\,\Delta n-0{,}221\,\Delta\tilde{\omega}-0{,}016\,\Delta\varphi-36\overset{\prime\prime}{,}61\,\Delta\mu\]
\par\noindent und indem man dieses, zur Elimination von $\varepsilon_0$, von jeder der Gleichungen A* abzieht, erhält man die Gleichungen:
\SourceLeaf{569}
\[
%
\]
\noindent deren Auflösung ergibt:
\[
%
\]
\noindent also
\[
\varphi=14^0 2'\,49\overset{\prime\prime}{,}99,\qquad\tilde{\omega}=121^0 8'\,5\overset{\prime\prime}{,}42,\qquad n=769\overset{\prime\prime}{,}15074.
\]
\noindent Die {\mdseries\GaussWasy{88}}-Masse war zu \(\dfrac{1}{1067{,}09}\) angenommen; ihr verbesserter Werth wäre also \(\dfrac{1}{1042{,}86}\). Für \(\varepsilon\) ergibt sich sodann:
\[
\varepsilon_0=47^0 23'\,5\overset{\prime\prime}{,}22
\]
\noindent und für die einzelnen Oppositionen
\par\smallskip
\begin{center}\fontsize{9}{11}\selectfont $(\varepsilon_0)\quad 47^0 23'\,8\overset{\prime\prime}{,}74\mid 47^0 23'\,2\overset{\prime\prime}{,}11\mid 47^0 23'\,7\overset{\prime\prime}{,}51\mid 47^0 23'\,4\overset{\prime\prime}{,}72\mid 47^0 23'\,6\overset{\prime\prime}{,}48\mid 47^0 22'\,59\overset{\prime\prime}{,}36\mid 47^0 23'\,7\overset{\prime\prime}{,}14\mid 47^0 22'\,58\overset{\prime\prime}{,}13\mid 47^0 23'\,12\overset{\prime\prime}{,}76$\end{center}
\par\smallskip
\noindent also die übrig bleibenden Differenzen in den Längen:
\[
+3\overset{\prime\prime}{,}52\mid -3\overset{\prime\prime}{,}11\mid +2\overset{\prime\prime}{,}29\mid -0\overset{\prime\prime}{,}50\mid +1\overset{\prime\prime}{,}26\mid -5\overset{\prime\prime}{,}86\mid +1\overset{\prime\prime}{,}92\mid -7\overset{\prime\prime}{,}09\mid +7\overset{\prime\prime}{,}54.
\]
Zur Verbesserung der Elemente \(i\) und \AscendingNode{} stellt sich die Rechnung folgendermassen mit Berücksichtigung des Bisherigen:
\par\medskip
\begin{center}\begingroup\fontsize{8}{10}\selectfont\setlength{\arraycolsep}{2pt}%
$
$
\endgroup\end{center}
\par\medskip
Hieraus folgen die neun Gleichungen
\SourceLeaf{570}
\[
%
\]
\noindent Schliesst man die V. Opposition aus, so wird
\[
%
\]
\begin{center}
\rule{.3\linewidth}{.4pt}
\end{center}
\endgroup
\clearpage
\end{landscape}

\begingroup
\fancyhead[L]{\small NACHLASS UND BRIEFWECHSEL}
\clearpage
\SourceLeaf{571}
\pdfbookmark[1]{Nachlass VII. Tafeln für die Störungen der Pallas durch Jupiter}{orig-pallas-nachlass-VII}
\begin{center}
\large NACHLASS UND BRIEFWECHSEL.
\par\bigskip
\Large [VII. TAFELN FÜR DIE STÖRUNGEN\par DER PALLAS DURCH JUPITER.]
\par\medskip
\normalsize [1816 AUGUST---1817 DECEMBER.]
\par\bigskip
[1.]
\par\medskip
\textsc{Gauss} an \textsc{Encke}, Göttingen, 5. August 1816.
\end{center}
\pdfbookmark[2]{[1] Gauss an Encke, 5. August 1816}{orig-pallas-VII-letter1}
\par\noindent\hspace*{\parindent}.\ .\ .\ .\ .\quad Zugleich habe ich noch eine andere Bitte. Die ganze Rechnung
aller Störungen für die Pallas für Eine Opposition ist immer eine Sache von
einem Monat, wegen des Hin- und Herschickens; ich selbst habe (zwar nicht
anhaltend, aber selten hat man dazu auch Lust) diesmal fast 14 Tage an der
einmaligen Rechnung zugebracht. Ich habe die Sache hin und her überlegt,
wie man die Arbeit durch Tafeln abkürzen könnte; und gefunden, dass man
allerdings mit Hülfe einer gewissen Tafel die Arbeit vielleicht in 3 Stunden
abthun könnte. Aber die Berechnung der Tafel wird ungeheure Arbeit
machen. Vor allen Dingen würde nun aber ein Anschlag nöthig sein, wie
\textls[100]{viele} Arbeit, um beurtheilen zu können, ob vielleicht durch 6 oder 8 Rechner
die Sache, wenn auch erst nach Jahren, ausführbar wäre. Zu dem Behuf
schicke ich Ihnen hier die Data zu einer Proberechnung; es liegt mir weniger
an den Resultaten (vorerst wenigstens) als daran, genau zu wissen, wie
viele Zeit Sie etwa dazu gebraucht haben werden. Diese Rechnung möchte
etwa \(\tfrac{1}{100}\) der \textls[100]{ganzen} Arbeit sein.
\par\noindent\hspace*{\parindent}Ich wünsche zu haben die Werthe
\SourceLeaf{572}
\[
\begin{aligned}
\text{1) von }P={}&+359\overset{\prime\prime}{,}834\\
&+54{,}481\cos x &{}+48\overset{\prime\prime}{,}391\sin x\\
&+14{,}295\cos2x &{}-36{,}951\sin2x\\
&+16{,}161\cos3x &{}-8{,}251\sin3x\\
&+6{,}273\cos4x &{}+2{,}923\sin4x\\
&+0{,}162\cos5x &{}+6{,}354\sin5x\\
&-0{,}674\cos6x &{}+3{,}129\sin6x\\
&+1{,}702\cos7x &{}+0{,}899\sin7x\\
&+0{,}922\cos8x &{}-0{,}065\sin8x\\
&+0{,}460\cos9x &{}-0{,}414\sin9x\\
&+0{,}181\cos10x &{}-0{,}326\sin10x\\
&+0{,}063\cos11x &{}-0{,}198\sin11x\\
&+0{,}023\cos12x &{}-0{,}101\sin12x
\end{aligned}
\]
\[
\begin{aligned}
\text{2) von }Q={}&-544\overset{\prime\prime}{,}924\\
&-98{,}084\cos x &{}-6\overset{\prime\prime}{,}178\sin x\\
&+27{,}589\cos2x &{}-10.928\sin2x\\
&+8{,}342\cos3x &{}+4{,}711\sin3x\\
&-0{,}875\cos4x &{}+1{,}294\sin4x\\
&-4{,}480\cos5x &{}-1{,}766\sin5x\\
&-1{,}813\cos6x &{}-1{,}284\sin6x\\
&-0{,}179\cos7x &{}+1{,}643\sin7x\\
&+0{,}434\cos8x &{}+1{,}020\sin8x\\
&+0{,}414\cos9x &{}+0{,}460\sin9x\\
&+0{,}326\cos10x &{}+0{,}181\sin10x\\
&+0{,}198\cos11x &{}+0{,}063\sin11x\\
&+0{,}101\cos12x &{}+0{,}023\sin12x
\end{aligned}
\]
\noindent\hspace*{\parindent}3) von \(\log N\) und \(\psi\), so dass
\[
P=N\cos\psi,\qquad Q=N\sin\psi.
\]
\noindent\(\psi\) wird am Ende auf \textls[100]{Secunden}, \(\log N\) auf 5 Decimalen verlangt. Wünschenswerth
wäre zwar diese Tafel für \(x=0\), \(x=1^0\), \(x=2^0\), \(x=3^0\) etc. bis
\(x=360^0\) zu haben; allein dies wäre eine gar zu furchtbare Arbeit; man
\SourceLeaf{573}
muss sich also mehr beschränken; ich finde dass \textls[100]{allenfalls} man sich begnügen
mag, die Werthe des \(x\) von \(15^0\) zu \(15^0\) wachsen zu lassen, so dass
24 solche Rechnungen zu machen sind. So wünsche ich daher diese Proberechnung
gemacht, wobei übrigens manche Localvortheile zu benutzen sind,
die Sie leicht selbst finden werden und die von
\[
\left.\begin{aligned}
\sin15^0&=\BareRoot{\tfrac{3}{8}}-\BareRoot{\tfrac{1}{8}}\\
\sin45^0&=2\,\mathord{.}\,\BareRoot{\tfrac{1}{8}}
&\qquad\sin60^0&=\BareRoot{\tfrac{3}{4}}\\
\sin75^0&=\BareRoot{\tfrac{3}{8}}+\BareRoot{\tfrac{1}{8}}
\end{aligned}\right\}\ \text{abhangen.}
\]
\noindent\hspace*{\parindent}.\ .\ .\ .\ .
\clearpage
\endgroup

\begin{landscape}
\begingroup
\fontsize{10}{13}\selectfont
\fancyhead[L]{\small NACHLASS UND BRIEFWECHSEL}
\GaussNewcommand{\headrulewidth}{0pt}
\par\medskip
\pdfbookmark[2]{Nachlass VII [2]}{orig-pallas-VII-fragment2}
\begin{center}[2.]\end{center}
\makeatletter
\providecommand{\VIItwoHistoricalNote}[1]{\begingroup
\GaussNewcommand{\thefootnote}{*)}
\long\def\@makefntext##1{\noindent [*)\ ##1}
\footnote{#1}\endgroup}
\makeatother
\par\noindent\hspace*{\parindent}[Um die Berechnung der Störungsbeträge für die einzelnen Oppositionen zu erleichtern, lassen sich in
folgender Weise Tafeln herstellen:
\par\noindent\hspace*{\parindent}Man fasst zunächst die Störungsgleichungen mit den Argumenten
\[
\begin{gathered}
2\text{\mdseries\GaussWasy{88}}-\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}},\quad
\text{\mdseries\GaussWasy{88}},\quad\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}},\quad
\text{\mdseries\GaussWasy{88}}-2\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}},\quad
2\text{\mdseries\GaussWasy{88}}-3\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}\ \text{etc.}\\
3\text{\mdseries\GaussWasy{88}}-2\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}},\quad
4\text{\mdseries\GaussWasy{88}}-3\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}\ \text{etc.,}
\end{gathered}
\]
\noindent in eine Gruppe zusammen. Sie sind, wenn man
\[
2\text{\mdseries\GaussWasy{88}}-\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}=A_1,\qquad
\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}-\text{\mdseries\GaussWasy{88}}=x
\]
\noindent setzt, von der Form
\[
A_1+nx+G^{(n)},
\]
\noindent wo \(n\) die positiven und negativen ganzen Zahlen, Null eingeschlossen, und \(G^{(n)}\) die zugehörige Constante
bedeutet. Man kann setzen:
\begingroup\small
\[
\begin{aligned}
&g\sin(A_1+G)+g'\sin(A_1+x+G')+g''\sin(A_1+2x+G'')+\cdots\\
&\qquad+h'\sin(A_1-x+H')+h''\sin(A_1-2x+H'')+\cdots\\
{}={}&\sin A_1\,\mathord{.}\,(a+a'\cos x+a''\cos2x+\cdots+b'\sin x+b''\sin2x+\cdots)\\
&+\cos A_1\,\mathord{.}\,(c+c'\cos x+c''\cos2x+\cdots+d'\sin x+d''\sin2x+\cdots),
\end{aligned}
\]
\endgroup
\noindent wo
\begingroup\scriptsize
\[
\begin{array}{l l l}
a=g\cos G,&a'=g'\cos G'+h'\cos H',&a''=g''\cos G''+h''\cos H'',\quad\text{etc.}\\
&b'=-g'\sin G'+h'\sin H',&b''=-g''\sin G''+h''\sin H'',\quad\text{etc.}\\
c=g\sin G,&c'=g'\sin G'+h'\sin H',&c''=g''\sin G''+h''\sin H'',\quad\text{etc.}\\
&d'=g'\cos G'-h'\cos H',&d''=g''\cos G''-h''\cos H'',\quad\text{etc.}
\end{array}
\]
\endgroup
\par\noindent\hspace*{\parindent}Bestimmt man nun \(r\) und \(\varphi\) aus den Gleichungen
\[
\begin{aligned}
\left.\begin{aligned}
a+a'\cos x+a''\cos2x+\cdots\\
{}+b'\sin x+b''\sin2x+\cdots
\end{aligned}\right\}&=P=r\cos\varphi\\[1ex]
\left.\begin{aligned}
c+c'\cos x+c''\cos2x+\cdots\\
{}+d'\sin x+d''\sin2x+\cdots
\end{aligned}\right\}&=Q=r\sin\varphi,
\end{aligned}
\]
\SourceLeaf{574}
\noindent so erhält man für die ganze Gruppe den Ausdruck
\begingroup\small
\[
\left.\begin{aligned}
g\sin(A_1+G)+g'\sin(A_1+x+G')+g''\sin(A_1+2x+G'')+\cdots\\
{}+h'\sin(A_1-x+H')+h''\sin(A_1-2x+H'')+\cdots
\end{aligned}\right\}=r\sin(A_1+\varphi).
\]
\endgroup
\par\noindent\hspace*{\parindent}Die \textls[100]{erste Operation}\VIItwoHistoricalNote{Vgl. den folgenden Brief.]} besteht nun in der Berechnung der \(a^{(n)}\), \(b^{(n)}\), \(c^{(n)}\), \(d^{(n)}\) aus den \(g^{(n)}\), \(h^{(n)}\),
\(G^{(n)}\), \(H^{(n)}\); die \textls[100]{zweite} aus der Berechnung von \(P\) und \(Q\) für die Werthe \(x=0^0\), \(15^0\), \(30^0\), etc., und die
\textls[100]{dritte} aus der von \(r\) und \(\varphi\).
\par\noindent\hspace*{\parindent}In derselben Weise sind die übrigen Störungsgleichungen in Gruppen zusammenzufassen, indem man
beständig
\[
x=\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}-\text{\mdseries\GaussWasy{88}},
\]
\noindent dagegen
\begingroup\footnotesize
\[
\begin{array}{l|l|l|l}
A_2=3\text{\mdseries\GaussWasy{88}}-\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}&
A_5=8\text{\mdseries\GaussWasy{88}}-3\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}&
A_8=13\text{\mdseries\GaussWasy{88}}-5\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}&
A_{11}=17\text{\mdseries\GaussWasy{88}}-6\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}\\
A_3=5\text{\mdseries\GaussWasy{88}}-2\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}&
A_6=10\text{\mdseries\GaussWasy{88}}-4\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}&
A_9=15\text{\mdseries\GaussWasy{88}}-6\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}&
A_{12}=20\text{\mdseries\GaussWasy{88}}-8\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}\\
A_4=6\text{\mdseries\GaussWasy{88}}-2\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}&
A_7=11\text{\mdseries\GaussWasy{88}}-4\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}&
A_{10}=16\text{\mdseries\GaussWasy{88}}-6\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}&
A_{13}=21\text{\mdseries\GaussWasy{88}}-8\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}
\end{array}
\]
\endgroup
\noindent setzt.
\par\noindent\hspace*{\parindent}Hienach wurde die als Notiz [4.] abgedruckte Tafel entworfen, welche für jedes der \(A\) die Grössen
\(r\) und \(\varphi\) für das Argument \(x\) in Intervallen von \(15^0\) gibt.
\par\noindent\hspace*{\parindent}Die Gruppe der Störungsgleichungen mit den Argumenten \(\text{\mdseries\GaussWasy{88}}-\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}\), \(2\text{\mdseries\GaussWasy{88}}-2\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}\), \(3\text{\mdseries\GaussWasy{88}}-3\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}\) etc. kann direkt
für das Argument \(x\) berechnet werden, ihre Werthe sind im Beginn der Tafel unter der Uberschrift \(A_0=0\)
gegeben.]
\clearpage
\endgroup
\end{landscape}

\begin{landscape}
\begingroup
\fontsize{10}{13}\selectfont
\fancyhead[L]{\small NACHLASS UND BRIEFWECHSEL}
\GaussNewcommand{\headrulewidth}{0pt}
\par\medskip
\pdfbookmark[2]{Nachlass VII [3]}{orig-pallas-VII-letters3}
\begin{center}[3.]\par\medskip
\textsc{Gauss} an \textsc{Encke}, Göttingen, 7. November 1816.
\end{center}
\par\noindent\hspace*{\parindent}Ihrem gefälligen Anerbieten zu Folge .\ .\ .\ .\ .\ übersende ich Ihnen hier
heute einige Rechnungen für die Pallasstörungen. Zur Erläuterung bemerke
ich zuerst, was noch zu thun ist. Es sind dreierlei Operationen:
\par\noindent\hspace*{\parindent}\textls[100]{Erste Operation} ist bereits ganz abgethan, und ist es daher überflüssig
sie hier näher zu beschreiben.
\par\noindent\hspace*{\parindent}\textls[100]{Zweite Operation} nenne ich die Berechnung von 24 Werthen einer
Function von der Form
\[
\odot)\qquad
\begin{aligned}
&a+a'\cos x+a''\cos2x+a'''\cos3x+\text{etc.}+a^{\mathrm{XII}}\cos12x\\
&\quad+b'\sin x+b''\sin2x+b'''\sin3x+\text{etc.}+b^{\mathrm{XII}}\sin12x
\end{aligned}
\]
\noindent für \(x=0^0\), \(x=15^0\), \(x=30^0\) etc. bis \(x=345^0\). Diese Operation müsste in
allem 126mal gemacht werden, wovon jetzt noch 62 fehlen.
\par\noindent\hspace*{\parindent}\textls[100]{Dritte Operation} nenne ich die 24malige Bestimmung von \(\log r\) und \(\varphi\) aus
\[
\begin{aligned}
r\cos\varphi&=P\\
r\sin\varphi&=Q
\end{aligned}
\]
\SourceLeaf{575}
\noindent wo \(P\) und \(Q\) gegebene (und zwar jede aus der Form \(\odot\) berechnete) Grössen
sind. Diese Operation war in allem 60mal zu machen. Es fehlen jetzt noch 48.
\par\noindent\hspace*{\parindent}Heute schicke ich Ihnen auf 8 Blättchen die Data um 8mal die dritte
Operation zu machen. Jedes \(P\) ergibt sich aus den unten stehenden Zahlen
der Seite, worüber \(\sin A\) steht; jedes \(Q\) aus den Zahlen der andern Seite,
wo \(\cos A\) steht und zwar auf folgende Art. Jedes \(P\) besteht aus zwei Theilen
(die respective aus den cosinus- und sinus-Gliedern entsprungen sind). Diese
zwei Theile finden Sie angegeben und zwar unmittelbar für 13 Werthe in
dieser Ordnung
\providecommand{\VIIthreeStars}[1]{\begin{array}{@{}c@{}}\ast\\\ast\end{array}\;#1}
\begingroup\small
\[
\begin{aligned}
&\begin{array}{c|c|c|c|c|c|c}
\VIIthreeStars{0^0}&\VIIthreeStars{30^0}&\VIIthreeStars{60^0}&\VIIthreeStars{90^0}&\VIIthreeStars{120^0}&\VIIthreeStars{150^0}&\VIIthreeStars{180^0}
\end{array}\\[1ex]
&\begin{array}{c|c|c|c|c|c|}
\VIIthreeStars{15^0}&\VIIthreeStars{45^0}&\VIIthreeStars{75^0}&\VIIthreeStars{105^0}&\VIIthreeStars{135^0}&\VIIthreeStars{165^0}
\end{array}
\end{aligned}
\]
\endgroup
\par\noindent\hspace*{\parindent}Nachher gehts in derselben Ordnung rückwärts, indem immer der zweite
(Sinus-)Theil mit entgegengesetztem Zeichen genommen wird. So ist also z. B.
auf dem ersten Blatt für
\[
\begin{array}{r|r|r}
x&P&Q\\
0^0&+39{,}5723&-24{,}3180\\
15^0&+18{,}4497&-17{,}9717\\
30^0&-1{,}5499&-18{,}3889\\
\vdots&\vdots&\vdots\\
180^0&-6{,}8889&-39{,}1004\\
195^0&-5{,}3849&-40{,}6708\\
210^0&-2{,}6665&-42{,}6184\\
\vdots&\vdots&\vdots
\end{array}
\]
\par\noindent Eine ganze Rechnung der zweiten Operation mache ich auf Einer Octavseite
in dieser Form für
\begingroup\GaussNewcommand{\arraystretch}{1.8}\setlength{\tabcolsep}{13pt}
\begin{center}
\begin{tabular}{|c|c|c|c|c|c|}
\hline
\(0^0\)&\(15^0\)&\(30^0\)&\(45^0\)&\(60^0\)&\(75^0\)\\\hline
\(90^0\)&\(105^0\)&etc.&&&\\\hline
\rule{0pt}{1.8em}&&&&&\\\hline
\rule{0pt}{1.8em}&&&&&\\\hline
\end{tabular}
\end{center}\endgroup
\SourceLeaf{576}
\par\noindent Das erste Carré würde so wie ich die Rechnung mache so aussehen:
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm]
\draw (0,-.75)--(0,2.30)--(3.65,2.30);
\draw (2.65,-.75)--(2.65,2.27);
\draw (.05,.22)--(2.58,.22);
\node[anchor=west,inner sep=0pt] at (.17,1.98) {\(1{,}385\,9278_n\)};
\node[anchor=west,inner sep=0pt] at (.17,1.60) {\(1{,}597\,3913\)};
\node[anchor=west,inner sep=0pt] at (.17,1.22) {\(9{,}930\,4328\)};
\node[anchor=west,inner sep=0pt] at (.17,.84) {\(1{,}666\,9585\)};
\node[anchor=west,inner sep=0pt] at (.17,.46) {\(328.\ 25.\ 42{,}30\)};
\end{tikzpicture}
\end{center}
\par\noindent Ich lasse nemlich \(\log\operatorname{tang}\varphi\) weg. Ist Ihnen dies
nicht bequem, so schreiben Sie es mit hin.
Dieses ganze Detail bitte ich mir dann aus, zur
bequemern Vergleichung, wenn sich irgendwo
Unterschiede zeigen sollten. Dagegen haben Sie
nicht nöthig, mit gar zu ängstlicher Aufmerksamkeit zu rechnen. Die Ihnen gegenwärtig aufgegebenen Rechnungen werden also 4 Octavblätter füllen; ich sehe es nemlich gern, wenn Sie beide Seiten des Papiers benutzen, um nicht gar zu viel
Papiere zu hüten zu haben. — Ich habe übrigens alle Rechnungen mit 7 Decimalen geführt.
\par\noindent\hspace*{\parindent}Die Ihnen hier gesandten 8 Blätter enthalten zugleich vollständig 16 Ausführungen der zweiten Operation in der Form wie ich sie führe. Um sich
darin zu orientiren, wird die aufmerksame Analyse eines solchen Formulars
besser sein als weitläuftige Vorschriften. Ich bemerke nur, dass immer die
obere Hälfte jedes Blattes die Rechnungen für die Cosinustheile enthält, die
untere die für die Sinustheile. Um Ihnen die Entzifferung zu erleichtern,
mag die Seite .\ .\ .\ .\ .\ als Beispiel dienen. Die Formel \(\odot\) war
\[

\end{center}
\par\noindent Für die zwei Theile der Operation, die mit
\tikz[baseline=-.1em,x=1em,y=1em]{\draw (0,0) rectangle (.72,.72);}
\tikz[baseline=-.1em,x=1em,y=1em]{\draw (0,0) rectangle (.72,.72);\draw (.07,.07) rectangle (.65,.65);}
bezeichnet sind, habe ich
immer dieses Formular bei mir liegen:
\begin{center}
%
\end{center}
\par\noindent Das übrige lernt man leicht auswendig.
\par\noindent\hspace*{\parindent}Haben Sie alles herausgebracht, so machen Sie doch einstweilen folgende
zwei Anwendungen: .\ .\ .\ .\ .
\par\medskip
\begin{center}\textsc{Gauss} an \textsc{Encke}, Göttingen, 3. März 1817.\end{center}
\par\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ Vier Elemente, Länge des Perihel, Excentricitätswinkel, Neigung
der Bahn und Länge des Knoten sind nunmehro ganz abgemacht und eingetragen. Was an dem 5. Elemente, der Epoche der Länge, noch zu thun
ist, habe ich mir selbst vorbehalten. Aber bei dem 6., dem Logarithmen
der halben Axe, bin ich so frei Ihre Hülfe nochmals in Anspruch zu nehmen.
\par\noindent .\ .\ .\ .\ .
\clearpage
\endgroup
\end{landscape}

\clearpage
\begingroup
\fancyhead[L]{\small NACHLASS UND BRIEFWECHSEL}
\GaussNewcommand{\headrulewidth}{0pt}
\par\medskip
\SourceLeaf{578}
\pdfbookmark[2]{Nachlass VII [4]}{orig-pallas-VII-fragment4}
\begin{center}[4.]\end{center}
\[
A_0=0
\]
\begingroup\small
\setlength{\tabcolsep}{3pt}
\GaussNewcommand{\arraystretch}{1.12}
\begin{center}

\end{center}
\endgroup
\end{landscape}
\begin{landscape}
\SourceLeaf{583}
\begingroup
\fontsize{8}{10}\selectfont
\setlength{\tabcolsep}{2pt}
\GaussNewcommand{\arraystretch}{1.10}
\delimiterfactor=1000
\delimitershortfall=0pt
\def\GaussVIIcolumn#1{\begin{tabular}[c]{@{}r@{}}#1\end{tabular}}
\[
A_{10}=16\text{\mdseries\GaussWasy{88}}-6\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}
\]
\setbox0=\hbox{\GaussVIIcolumn{
\(0^0\) \\
\(15\) \\
\(30\) \\
\(45\) \\[3pt]
\(60\) \\
\(75\) \\
\(90\) \\
\(105\) \\[3pt]
\(120\) \\
\(135\) \\
\(150\) \\
\(165\) \\[3pt]
\(180\) \\
\(195\) \\
\(210\) \\
\(225\) \\[3pt]
\(240\) \\
\(255\) \\
\(270\) \\
\(285\) \\[3pt]
\(300\) \\
\(315\) \\
\(330\) \\
\(345\)
}}
\begin{center}

\par\medskip
\rule{8em}{0.3pt}
\end{center}
\endgroup
\end{landscape}
\clearpage
\endgroup

\clearpage
\begingroup
\fancyhead[L]{\small NACHLASS UND BRIEFWECHSEL}
\GaussNewcommand{\headrulewidth}{0pt}
\clearpage
\SourceLeaf{584}
\pdfbookmark[1]{Nachlass VIII. Störungen der Pallas durch Saturn}{orig-pallas-nachlass-VIII}
\begin{center}
\large NACHLASS UND BRIEFWECHSEL.
\par\bigskip
\Large [VIII. STÖRUNGEN DER PALLAS\par DURCH SATURN.]
\par\bigskip
\normalsize [1.]
\end{center}
\pdfbookmark[2]{[1]}{orig-pallas-VIII-fragment1}
\begingroup
\small
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\par\noindent\hspace*{\parindent}[Die Störungen durch Saturn wurden von \textsc{Nicolai} im Wesentlichen in derselben Weise
gerechnet, wie die durch Jupiter, indem die störenden Kräfte nach der interpolatorischen
Methode nach Reihen mit den Argumenten \(M\) und \(M'\) entwickelt wurden. Indessen wurden nicht
die drei Grössen \(T,V,W\) als Componenten der störenden Kräfte verwandt, sondern diese
wurden in drei rechtwinklige Componenten \(X,Y,Z\) zerlegt, von denen die erste in die
Richtung der Apsidenlinie der Pallas fällt, die zweite senkrecht dazu in der Bahnebene der
Pallas liegt und die dritte senkrecht zu dieser Bahnebene steht. Sind \(x,y,z,x',y',z'\)
die rechtwinkligen Coordinaten beider Planeten in bezug auf die eben genannten Axen, so sind
diese Componenten
\[
\tag*{1)}
\begin{aligned}
X&=\mu\left(\frac{x'}{r'^3}-\frac{x'-x}{\rho^3}\right)\\[.6em]
Y&=\mu\left(\frac{y'}{r'^3}-\frac{y'-y}{\rho^3}\right)\\[.6em]
Z&=\mu\left(\frac{z'}{r'^3}-\frac{z'-z}{\rho^3}\right)\qquad(z=0)
\end{aligned}
\]
und ihre Beziehungen zu den früher benutzten sind:
\[
\begin{aligned}
\frac{ar}{\cos\varphi}\bigl(Y\cos(v-\tilde\omega)-X\sin(v-\tilde\omega)\bigr)&=V\\[.6em]
\frac{a}{\cos\varphi}\bigl(Y\sin(v-\tilde\omega)+X\cos(v-\tilde\omega)\bigr)&=T\\[.6em]
-\frac{ar}{\cos\varphi}Z&=W.
\end{aligned}
\]
\par\noindent\hspace*{\parindent}Die Störungen der Elemente bestimmen sich dann aus den Gleichungen
\SourceLeaf{585}
\[
\tag*{2)}
\begin{aligned}
\frac{\mathrm{d}i}{\mathrm{d}M}
&=-\frac{ar\cos(v-\AscendingNode)}{\cos\varphi}Z\\[.6em]
\frac{\mathrm{d}\AscendingNode}{\mathrm{d}M}
&=-\frac{ar\sin(v-\AscendingNode)}{\cos\varphi\sin i}Z\\[.6em]
\frac{\mathrm{d}\varphi}{\mathrm{d}M}
&=aa\sin(v-\tilde\omega)\mathord{.}\cos E\mathord{.}X
 -aa\bigl(1+\cos(v-\tilde\omega)\mathord{.}\cos E\bigr)Y\\[.6em]
\frac{\mathrm{d}\tilde\omega}{\mathrm{d}M}
&=\frac{aa}{e}\bigl(\cos\varphi+\sin(v-\tilde\omega)\mathord{.}\sin E\bigr)X
 -\frac{aa\cos(v-\tilde\omega)\sin E}{e}Y+A\\[.6em]
\frac{\mathrm{d}n}{\mathrm{d}M}
&=\frac{3a^3n\cos\varphi\cos E}{r}Y-\frac{3a^3n\sin E}{r}X\\[.6em]
\frac{\mathrm{d}\varepsilon}{\mathrm{d}M}
&=\frac{\mathrm{d}\tilde\omega}{\mathrm{d}M}
 -\frac{rr\left(\dfrac{\mathrm{d}\tilde\omega}{\mathrm{d}M}-A\right)}{aa\cos\varphi}
 -\frac{\sin E(2-ee-e\cos E)}{\cos\varphi}\frac{\mathrm{d}\varphi}{\mathrm{d}M}\\[.6em]
A&=-\frac{ar\,\mathrm{tg}\,\tfrac{1}{2}i\sin(v-\AscendingNode)}{\cos\varphi}Z,
\end{aligned}
\]
welche sich leicht aus den Artikeln 8--12 der Exposition d'une nouvelle méthode, S. 450--455
dieses Bandes, ableiten lassen, und wo die Bezeichnungen die S. 473--474 dieses Bandes
erläuterte Bedeutung haben.]
\par\endgroup
\clearpage
\endgroup

\clearpage
\begingroup
\fancyhead[L]{\small NACHLASS UND BRIEFWECHSEL}
\GaussNewcommand{\headrulewidth}{0pt}
\par\medskip
\Needspace{8\baselineskip}
\pdfbookmark[2]{[2] Nicolai an Gauss, 19. März 1814}{orig-pallas-VIII-letter2}
\begin{center}
[2.]\par\medskip
\textsc{Nicolai} an \textsc{Gauss}, Seeberg, 19. März 1814.
\end{center}
\par\noindent\hspace*{\parindent}\{.\ .\ .\ .\ .\quad Seit kurzem habe ich nun auch wieder die Saturnsstörungen der
Pallas vorgenommen, und ich mache mir das Vergnügen, Ihnen heute drei
vollendete Elemente mitzutheilen. Sie werden Sich vielleicht wundern über
die ziemliche Anzahl der Gleichungen, worüber ich anfangs selbst erstaunte;
allein das meiste ist Quarkzeug, was die Resultate wohl wenig ändern wird.
Indess habe ich \textls[100]{keine einzige} Gleichung vernachlässigt, die bei \(\log a\) mehr
als eine Einheit, und bei den andern Elementen mehr als \(0\overset{\prime\prime}{,}1\) beträgt, so wie
Sie es beim Jupiter gemacht haben. Auch kann ich die Richtigkeit einer
\textls[100]{jeden} Gleichung verbürgen, da ich sie alle zuerst mit grosser Sorgfalt und
Emsigkeit berechnet, und dann noch einmal flüchtig nachgesehen habe. Ich
glaubte dies thun zu müssen, da man, die Interpolationen etwa ausgenommen,
bei der ganzen Rechnung keine Controlle hat.\quad .\ .\ .\ .\ .\quad Noch muss ich bemerken,
dass ich für die Saturnsmasse diejenige angenommen habe, welche
\textsc{Laplace} nach neuern Untersuchungen in der neuesten 4\textsuperscript{ten} Ausgabe seiner
Exposition du Système du monde, welche vor ein paar Wochen hier ankam, gegeben
hat, nemlich \(\frac{1}{3512{,}08}\mathpunct{\raisebox{.45ex}{.}}\) --- Die Rechnung nach dieser andern Methode
\SourceLeaf{586}
scheint mir übrigens bei weitem einfacher und bequemer, als die nach der
erstern; auch ist man ohne Zweifel weit wenigern Irrungen ausgesetzt; nur
vor dem zweiten Theil der Epoche habe ich etwas Furcht. --- Die Säcularänderungen
für Neigung und Knoten, so wie auch die grössern Gleichungen,
stimmen recht gut mit meiner ersten Rechnung. --- Ich sollte nicht denken,
dass des Periheliums so wie auch des 2\textsuperscript{ten} Theils der Epoche wegen die angenommene
Anzahl von zwölf zum Grunde gelegten Pallasörtern zu klein sein
wird; aber wenn ich die Anzahl der Gleichungen für diese beiden Elemente
nach meiner frühern Rechnung mit der für die andern Elemente nach derselben
Rechnung vergleiche, und nun die Menge der Gleichungen für die
letztern erwäge, welche die neue Rechnung gegeben hat, so fürchte ich es
beinahe. Dieserwegen wünschte ich jetzt, dass ich wenigstens 18 Pallasörter
zum Grunde gelegt hätte. Die Folge der Rechnung wird dies alles weiter
ausweisen. Die numerische Berechnung aller Gleichungen für die 9 Oppositionen
wird übrigens auch noch ein kleines Stück Arbeit sein.\quad .\ .\ .\ .\ .
\par\medskip
\Needspace{28\baselineskip}
\begin{center}
\(\operatorname{Log}a\) und erster Theil der Epoche\HistoricalDisplayNoteMark.
\end{center}
\HistoricalDisplayNoteText{Der Ausdruck links gibt die Störungen von \(\log a\) in Einheiten der
7. Decimale; die rechts stehenden Coefficienten geben, mit dem
entsprechenden Cosinus verbunden, die Störungen \(\delta\int n\,\mathrm{d}t\).]}
\begingroup
\small
\GaussNewcommand{\VIIIpallas}{\text{\GaussGlyph{26B4}{GaussPallas.pdf}}}
\GaussNewcommand{\VIIIsaturn}{\text{\GaussWasy{89}}}
\setlength{\arraycolsep}{2pt}
\GaussNewcommand{\arraystretch}{1.25}
\[

\]
\Needspace{10\baselineskip}
\begin{center}
Neigung der Bahn.\par
Jährliche Änderung \(=+0\overset{\prime\prime}{,}16950\)
\end{center}
\[
%
\]
\Needspace{12\baselineskip}
\begin{center}
Länge des aufsteigenden Knotens.\par
Jährliche Änderung \(=-1\overset{\prime\prime}{,}47934\)
\end{center}
\[
%
\]
\endgroup
\clearpage
\endgroup

\clearpage
\begingroup
\fancyhead[L]{\small NACHLASS UND BRIEFWECHSEL}
\GaussNewcommand{\headrulewidth}{0pt}
\par\medskip
\Needspace{8\baselineskip}
\pdfbookmark[2]{[3] Nicolai an Gauss, am Charfreitage 1814}{orig-pallas-VIII-letter3}
\begin{center}
[3.]\par\medskip
\textsc{Nicolai} an \textsc{Gauss}, Seeberg, am Charfreitage 1814.
\end{center}
\par\noindent\hspace*{\parindent}\{.\ .\ .\ .\ .\quad Heute kann ich Ihnen wieder zwei Elemente mittheilen, und in
nächster Woche denke ich die ganze Arbeit zu endigen. Meine Besorgniss
über die zu geringe Anzahl der zum Grunde gelegten Pallasörter ist unge\SourceLeaf{588}gründet gewesen. Es können vielleicht die Gleichungen 14, 19, 20, 25\HistoricalNoteEight{Dies sind die Gleichungen mit den Argumenten:
\(4\text{\GaussGlyph{26B4}{GaussPallas.pdf}}-2\text{\GaussWasy{89}}\),
\(4\text{\GaussGlyph{26B4}{GaussPallas.pdf}}-3\text{\GaussWasy{89}}\),
\(5\text{\GaussGlyph{26B4}{GaussPallas.pdf}}-3\text{\GaussWasy{89}}\),
\(4\text{\GaussGlyph{26B4}{GaussPallas.pdf}}-4\text{\GaussWasy{89}}\).]}
beim Perihelium von der durch jene zu geringe Anzahl entstehenden Unrichtigkeit
etwas afficirt sein; allein die Coefficienten dieser Gleichungen sind
so klein, dass daraus im Allgemeinen keine wesentliche Unrichtigkeit entstehen
kann.\quad .\ .\ .\ .\ .
\par\medskip
\begingroup
\small
\GaussNewcommand{\VIIIpallas}{\text{\GaussGlyph{26B4}{GaussPallas.pdf}}}
\GaussNewcommand{\VIIIsaturn}{\text{\GaussWasy{89}}}
\setlength{\arraycolsep}{2pt}
\GaussNewcommand{\arraystretch}{1.25}
\Needspace{12\baselineskip}
\begin{center}
Excentricitätswinkel.\par
Jährliche Änderung \(=-0\overset{\prime\prime}{,}30592\)
\end{center}
\[

\]
\Needspace{18\baselineskip}
\begin{center}
Länge des Periheliums.\par
Jährliche Änderung \(=+0\overset{\prime\prime}{,}01491\)
\end{center}
\[
%
\]
\endgroup
\clearpage
\endgroup

\clearpage
\begingroup
\fancyhead[L]{\small NACHLASS UND BRIEFWECHSEL}
\GaussNewcommand{\headrulewidth}{0pt}
\par\medskip
\SourceLeaf{589}
\Needspace{8\baselineskip}
\pdfbookmark[2]{[4] Nicolai an Gauss, 22. April 1814}{orig-pallas-VIII-letter4}
\begin{center}
[4.]\par\medskip
\textsc{Nicolai} an \textsc{Gauss}, Seeberg, 22. April 1814.
\end{center}
\par\noindent\hspace*{\parindent}\{.\ .\ .\ .\ .\quad Meinen letzten Brief vom 8. April mit den Störungsformeln für
Excentricität und Perihelium werden Sie bekommen haben; heute kann ich
Ihnen das Ende der Arbeit schicken, nemlich die Gleichungen für den 2\textsuperscript{ten}
Theil der Epoche.\quad .\ .\ .\ .\ .

\par\noindent\hspace*{\parindent}Bei dem analytischen Ausdrucke für \(\mathrm{d}L\) habe ich eine kleine Transformation
in Anwendung gebracht, die ich Ihnen doch zur gütigen Ansicht mittheilen will.

\par\noindent\hspace*{\parindent}Setzt man nemlich die Grösse \(1+\cos v\cos E=u\), so wird
\[
\begin{aligned}
\mathrm{d}\varphi&=-maa\sin v\cos E\mathord{.}\,X+maauY\\
\mathrm{d}\tilde\omega&=A-maa\operatorname{cotang}\varphi\mathord{.}\,(3-u)\mathord{.}\,X
  +\frac{maa}{e}\cos v\sin E\mathord{.}\,Y.
\end{aligned}
\]

\par\noindent\hspace*{\parindent}Wird nun letzteres, mit Ausschluss des \(A\), mit \(1-\dfrac{rr}{aa\cos\varphi}\), ersteres mit
\(-\left(\cos\varphi+\dfrac{r}{a\cos\varphi}\right)\sin E\) multiplicirt, so folgt unmittelbar
\[
\begin{aligned}
\mathrm{d}L={}&A+\frac{m}{e}\bigl\{(rr-aa\cos\varphi)(3-u)+ae(p+r)(2-u)\cos E\bigr\}X\\
 &{}-\frac{m\sin E}{e\cos\varphi}\bigl\{(rr-aa\cos\varphi)\cos v+ae(p+r)u\bigr\}Y.
\end{aligned}
\]

\par\noindent\hspace*{\parindent}Ich habe es nicht versucht, die eingeklammerten Factoren noch mehr zusammenzuziehen,
weil sie mir zur numerischen Berechnung, zumal mit Ihrer
Hülfstafel, bequem genug schienen. Diese Umwandlung und Einführung der
Grösse \(u\) gründet sich übrigens auf eine Eigenschaft der Relation zwischen
der wahren und excentrischen Anomalie, auf welche ich vor Kurzem zufällig
gerieth. Denkt man sich nemlich die Complemente von \(v\) und \(E\) zu \(90^0\)
(oder zu \(450^0\)) als die beiden Seiten eines sphärischen Dreiecks, welche den
Excentricitätswinkel \(\varphi\) einschliessen, so ist die dritte, dem \(\varphi\) gegenüberstehende,
Seite dieses Dreiecks immer constant und zwar ebenfalls \(=\varphi\). Auch die
beiden andern Winkel dieses Dreiecks haben sonderbare Eigenthümlichkeiten;
der der Seite \(\genfrac{}{}{0pt}{0}{90^0}{450^0}-v\) gegenüberstehende ist dieser Seite immer gleich, und
der andere, der Seite \(\genfrac{}{}{0pt}{0}{90^0}{450^0}-E\) entgegengesetzte, ist das Complement von dieser
Seite zu \(180^0\) oder \(=90^0+E\).\quad .\ .\ .\ .\ .

\SourceLeaf{590}
\par\noindent\hspace*{\parindent}Sollten wir bei den Factoren der störenden Kräfte nicht ganz genau
stimmen, so wird dies daher rühren, dass Sie wahrscheinlich die neuesten
mittlern Elemente zum Grunde gelegt haben, ich hingegen diejenigen, welche
die ganz erste Manipelrechnung gegeben hat.
\par\medskip
\Needspace{13\baselineskip}
\begin{center}
Zweiter Theil der Epoche.\par
Jährliche Änderung \(=-1\overset{\prime\prime}{,}31973\)
\end{center}
\begingroup
\small
\GaussNewcommand{\VIIIpallas}{\text{\GaussGlyph{26B4}{GaussPallas.pdf}}}
\GaussNewcommand{\VIIIsaturn}{\text{\GaussWasy{89}}}
\setlength{\arraycolsep}{2pt}
\GaussNewcommand{\arraystretch}{1.25}
\[
\begin{array}{r@{\,}l@{\qquad}r@{\,}l}
0\overset{\prime\prime}{,}45&\sin(\VIIIpallas+180^0\ 35')&+0\overset{\prime\prime}{,}27&\sin(3\VIIIpallas-2\VIIIsaturn+65^0\ 10')\\
+0{,}29&\sin(2\VIIIpallas+181\ 47)&+0{,}30&\sin(3\VIIIsaturn+207\ 41)\\
+1{,}78&\sin(\VIIIsaturn+140\ 25)&+1{,}05&\sin(\VIIIpallas-3\VIIIsaturn+163\ 1)\\
+0{,}32&\sin(\VIIIpallas+\VIIIsaturn+181\ 12)&+0{,}45&\sin(2\VIIIpallas-3\VIIIsaturn+154\ 50)\\
+0{,}41&\sin(\VIIIpallas-\VIIIsaturn+178\ 5)&+0{,}42&\sin(3\VIIIpallas-3\VIIIsaturn+173\ 25)\\
+0{,}11&\sin(2\VIIIpallas-\VIIIsaturn+158\ 28)&+0{,}21&\sin(\VIIIpallas-4\VIIIsaturn+166\ 29)\\
+2{,}01&\sin(2\VIIIsaturn+221\ 24)&+0{,}15&\sin(2\VIIIpallas-4\VIIIsaturn+159\ 55)\\
+3{,}35&\sin(\VIIIpallas-2\VIIIsaturn+124\ 44)&+0{,}11&\sin(3\VIIIpallas-4\VIIIsaturn+156\ 39).\}\\
+2{,}04&\sin(2\VIIIpallas-2\VIIIsaturn+178\ 31)&&
\end{array}
\]
\endgroup
\clearpage
\endgroup

\clearpage
\begingroup
\fancyhead[L]{\small NACHLASS UND BRIEFWECHSEL}
\GaussNewcommand{\headrulewidth}{0pt}
\par\medskip
\Needspace{8\baselineskip}
\pdfbookmark[2]{[5] Nicolai an Gauss, 6. August 1814}{orig-pallas-VIII-letter5}
\begin{center}
[5.]\par\medskip
\textsc{Nicolai} an \textsc{Gauss}, Seeberg, 6. August 1814.
\end{center}
\par\noindent\hspace*{\parindent}\{.\ .\ .\ .\ .\quad Was die Pallasstörungen durch Saturn anbetrifft, so habe ich
zwar noch keine Prüfung durch Berechnung einiger speciellen Störungen vorgenommen
(indem ich seit meinem Wiederhiersein mich fast gar nicht mit
numerischen Rechnungen, sondern dafür mit einigen theoretischen Sachen beschäftigt
habe), dagegen aber den ganzen Gang der Rechnung noch einmal
sorgfältig übersehen, allein ich habe keine Unrichtigkeiten darin bemerkt, wie
ich wohl bei der Sorgfalt, mit der ich bei der ganzen Rechnung verfahren
zu sein mir bewusst war, hätte vorher sagen wollen. Auch mit der Annahme
des Zeichens der Kräfte hat es seine völlige Richtigkeit; indem ich nachher,
ich weiss nicht mehr aus was für einem Grunde, ebenfalls von der Annahme
\(\dfrac{x'-x}{\rho^3}-\dfrac{x'}{r^{\prime3}}\) ausgegangen bin; und Sie werden hoffentlich bei allen Elementen
Ihre Coefficienten mit den meinigen übereinstimmend finden. Noch einen
Beruhigungsgrund für die Richtigkeit meiner Gleichungen schöpfe ich daher,
dass die grössern von ihnen ziemlich gut mit meiner frühern Rechnung, die
\SourceLeaf{591}
doch nach einer ganz verschiedenen Methode geführt war, übereinstimmen.
Indess will ich nächstens ein paar specielle Störungen von einer Opposition
zur andern berechnen, und ich hoffe auch hier eine schöne Übereinstimmung
zu erhalten. Sollte diese nicht erfolgen, so wäre ich dennoch lieber geneigt,
die Schuld auf die numerische Berechnung der Gleichungen, als auf diese
selbst, überzutragen. Wer weiss, ob nicht auch die Marsstörungen die Übereinstimmung
der bisher beobachteten Pallasoppositionen, wenn auch nur etwas,
verschlimmern werden?\quad .\ .\ .\ .\ .\}

\par\medskip
\Needspace{8\baselineskip}
\pdfbookmark[2]{[6] Nicolai an Gauss, 18. März und 17. Julius 1815}{orig-pallas-VIII-letters6}
\begin{center}
[6.]\par\medskip
\textsc{Nicolai} an \textsc{Gauss}, Seeberg, 18. März 1815.
\end{center}
\par\noindent\hspace*{\parindent}\{.\ .\ .\ .\ .\quad Ihren Auftrag, die beiden Theile der Epochenstörung für Pallas
zusammenzuschmelzen, werde ich nächstens in Erfüllung bringen und Ihnen
die Formeln zusenden. Für die Störung durch Jupiter muss dies eine ganz
artige Arbeit gewesen sein.\quad .\ .\ .\ .\ .\}

\par\medskip
\Needspace{6\baselineskip}
\begin{center}
\textsc{Nicolai} an \textsc{Gauss}, Seeberg, 17. Julius 1815.
\end{center}
\par\noindent\hspace*{\parindent}\{Gestern Nachmittag habe ich mich mit der Vereinigung der beiden
Theile der Störung der Epoche der Pallas durch Saturn beschäftigt, und ich
eile, Ihnen die gefundenen Gleichungen mitzutheilen. Diejenigen Gleichungen
im ersten Theile der Epoche, zu denen sich im zweiten keine correspondirenden
fanden, waren sämmtlich unter \(0\overset{\prime\prime}{,}1\), und ich habe sie also unter den
Endgleichungen für die Epoche nicht mit aufgeführt. Bei dieser neuen Form
der Epochenstörung wird nun aber manche kleine Gleichung \textls[100]{über} \(0\overset{\prime\prime}{,}1\) fehlen,
deren secrete Theile gleichwohl \textls[100]{unter} \(0\overset{\prime\prime}{,}1\) sind. Besonders wird dies bei
Ihren Jupitersstörungen häufig der Fall sein. --- Im Laufe dieser Arbeit habe
ich bemerkt, dass, wenn man den ersten Theil der Epochenstörung durch
Addition von \(90^0\) zu dem constanten Winkel ebenfalls wie den zweiten auf
die Form \(a\sin(\varphi+A)\) bringt, alsdann, besonders bei den grössern Gleichungen,
jene constanten Winkel nicht sehr von einander verschieden sind. Ist diese
Erscheinung blosser Zufall, oder hat sie irgend einen theoretischen Grund?
--- und findet etwas Ähnliches auch bei den Jupitersstörungen Statt?\quad .\ .\ .\ .\ .

\SourceLeaf{592}
\par\medskip
\Needspace{13\baselineskip}
\begin{center}
Vollständige Störung der Epoche der Pallas durch Saturn.\par
Jährliche Änderung \(=-1\overset{\prime\prime}{,}31973\)
\end{center}
\begingroup
\small
\GaussNewcommand{\VIIIpallas}{\text{\GaussGlyph{26B4}{GaussPallas.pdf}}}
\GaussNewcommand{\VIIIsaturn}{\text{\GaussWasy{89}}}
\setlength{\arraycolsep}{2pt}
\GaussNewcommand{\arraystretch}{1.25}
\[
\begin{array}{r@{\,}l@{\qquad}r@{\,}l}
0\overset{\prime\prime}{,}83&\sin(\VIIIpallas+175^0\ 20')&+0\overset{\prime\prime}{,}50&\sin(3\VIIIpallas-2\VIIIsaturn+63^0\ 14')\\
+0{,}53&\sin(2\VIIIpallas+182\ 41)&+0{,}30&\sin(3\VIIIsaturn+207\ 41)\\
+1{,}78&\sin(\VIIIsaturn+140\ 25)&+2{,}41&\sin(\VIIIpallas-3\VIIIsaturn+169\ 38)\\
+0{,}47&\sin(\VIIIpallas+\VIIIsaturn+180\ 3)&+0{,}71&\sin(2\VIIIpallas-3\VIIIsaturn+162\ 17)\\
+0{,}61&\sin(\VIIIpallas-\VIIIsaturn+179\ 37)&+0{,}66&\sin(3\VIIIpallas-3\VIIIsaturn+172\ 34)\\
+0{,}18&\sin(2\VIIIpallas-\VIIIsaturn+161\ 42)&+0{,}46&\sin(\VIIIpallas-4\VIIIsaturn+187\ 14)\\
+2{,}01&\sin(2\VIIIsaturn+221\ 24)&+0{,}24&\sin(2\VIIIpallas-4\VIIIsaturn+164\ 16)\\
+7{,}26&\sin(\VIIIpallas-2\VIIIsaturn+124\ 36)&+0{,}15&\sin(3\VIIIpallas-4\VIIIsaturn+161\ 42).\}\\
+3{,}69&\sin(2\VIIIpallas-2\VIIIsaturn+178\ 30)&&
\end{array}
\]
\endgroup
\begin{center}
\rule{0.3\linewidth}{0.4pt}
\end{center}
\clearpage
\endgroup

\clearpage
\begingroup
\fancyhead[L]{\small NACHLASS UND BRIEFWECHSEL}
\GaussNewcommand{\headrulewidth}{0pt}
\clearpage
\SourceLeaf{593}
\pdfbookmark[1]{Nachlass IX. Störungen der Pallas durch Mars}{orig-pallas-nachlass-IX}
\begin{center}
\large NACHLASS.
\par\bigskip
\Large [IX. STÖRUNGEN DER PALLAS\par DURCH MARS.]
\par\bigskip
\normalsize [1.]
\end{center}
\pdfbookmark[2]{[1]}{orig-pallas-IX-fragment1}
\begingroup
\small
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\par\noindent\hspace*{\parindent}[Die Berechnung der Störungen durch Mars wurde im Jahr 1814 nach wesentlich denselben Methoden
begonnen, die schon bei denen durch Jupiter und Saturn zur Anwendung gelangten. Die störenden Kräfte
wurden in rechtwinkligen Coordinaten dargestellt, indem die \(xy\)-Ebene in die Ebene der Pallasbahn, die
\(x\)-Axe in deren Apsidenlinie gelegt wurde. Sie wurden, wie folgt, angesetzt (mit dem entgegengesetzten Vorzeichen,
wie bei Berechnung der Störungen durch Saturn):
\[
\tag*{1)}
\begin{aligned}
\frac{x'-x}{\rho^3}-\frac{x'}{r^{\prime3}}&=\xi,\\[.6em]
\frac{y'-y}{\rho^3}-\frac{y'}{r^{\prime3}}&=\eta,\\[.6em]
\frac{z'}{\rho^3}-\frac{z'}{r^{\prime3}}&=\zeta,
\end{aligned}
\]
womit z.\ B. die Gleichungen für die Störungen des Logarithmen der mittlern Bewegung und des Excentricitätswinkels
(welche allein berechnet worden sind) lauten:
\[
\tag*{2)}
\begin{aligned}
\frac{\mathrm{d}\log\mathrm{hyp}\,n}{\mathrm{d}M}
&=\frac{3\mu a^3\sin E}{r}\xi-\frac{3\mu a^3\cos\varphi\cos E}{r}\eta\\[.6em]
\frac{\mathrm{d}\varphi}{\mathrm{d}M}
&=-\mu aa\sin(v-\tilde\omega)\mathord{.}\cos E\mathord{.}\xi
  +\mu aa(1+\cos(v-\tilde\omega)\cos E)\eta.
\end{aligned}
\]
\par\noindent\hspace*{\parindent}Die für beide Planeten angenommenen Elementensysteme sind, angenähert, die folgenden:
\begin{center}

\end{center}
\par\noindent\hspace*{\parindent}Hieraus ergab sich die Lage der Bahnen gegen einander, wie folgt:
\begin{center}
\begingroup
\scriptsize\setlength{\tabcolsep}{1.1pt}
\GaussNewcommand{\IXmars}{\text{\raisebox{-0.2ex}{\GaussWasy{26}}}}
\GaussNewcommand{\IXpallas}{\text{\GaussGlyph{26B4}{GaussPallas.pdf}}}
%
\endgroup
\end{center}
\par\noindent\hfill74\textsuperscript{*}\par
\SourceLeaf{594}
\par\noindent\hspace*{\parindent}Es erfolgte nun die Berechnung von \(\xi,\eta,\zeta\) für \(M\) resp.\ \(M'=0^0,\ 15^0,\ .\ .\ .\ .\ 345^0\), indem für beide
Anomalien der Umkreis in 24 Theile getheilt wurde, womit sich die Werthe der folgenden Tafeln ergaben.]
\par\endgroup

\clearpage
\begin{landscape}
\begingroup
\scriptsize
\setlength{\tabcolsep}{2pt}
\GaussNewcommand{\arraystretch}{1.12}
\[\frac{x'-x}{\rho^3}\]
\begin{center}
%
\end{center}
\endgroup
\end{landscape}
\clearpage
\endgroup

\clearpage
\begingroup
\fancyhead[L]{\small NACHLASS UND BRIEFWECHSEL}
\GaussNewcommand{\headrulewidth}{0pt}
\clearpage
\SourceLeaf{597}
\pdfbookmark[2]{[2]}{orig-pallas-IX-fragment2}
\begin{center}[2.]\end{center}
\begingroup
\small
\par\noindent\hspace*{\parindent}[Hierauf wurde für jeden Werth von \(M\) die Interpolation nach \(M'\) ausgeführt und zu den so
erhaltenen Entwickelungen der Grössen \(\dfrac{x'-x}{\rho^3}\) etc. nach Vielfachen von \(M'\) die
ebenfalls auf interpolatorischem Wege erhaltenen Reihen:
\[
\begin{aligned}
\frac{x'}{r^{\prime3}}&=+0{,}0000010&&\\
&-0{,}33991\cos M' && +0{,}16616\sin M'\\
&-0{,}06321\cos 2M' && +0{,}03092\sin 2M'\\
&-0{,}00992\cos 3M' && +0{,}00486\sin 3M'\\
&-0{,}00146\cos 4M' && +0{,}00071\sin 4M'\\
&-0{,}00021\cos 5M' && +0{,}00010\sin 5M'\\
&-0{,}00003\cos 6M' && +0{,}00001\sin 6M'
\end{aligned}
\]
\[
\begin{aligned}
\frac{y'}{r^{\prime3}}&=+0{,}0000007&&\\
&-0{,}24476\cos M' && -0{,}31988\sin M'\\
&-0{,}04552\cos 2M' && -0{,}05953\sin 2M'\\
&-0{,}00714\cos 3M' && -0{,}00935\sin 3M'\\
&-0{,}00105\cos 4M' && -0{,}00137\sin 4M'\\
&-0{,}00015\cos 5M' && -0{,}00019\sin 5M'\\
&-0{,}00002\cos 6M' && -0{,}00003\sin 6M'
\end{aligned}
\]
\[
\begin{aligned}
\frac{z'}{r^{\prime3}}&=+0{,}0000003&&\\
&-0{,}09423\cos M' && +0{,}23149\sin M'\\
&-0{,}01752\cos 2M' && +0{,}04308\sin 2M'\\
&-0{,}00275\cos 3M' && +0{,}00676\sin 3M'\\
&-0{,}00040\cos 4M' && +0{,}00099\sin 4M'\\
&-0{,}00006\cos 5M' && +0{,}00014\sin 5M'\\
&-0{,}00001\cos 6M' && +0{,}00002\sin 6M'
\end{aligned}
\]
hinzugefügt, woraus folgt:
\par
\endgroup

\clearpage
\begin{landscape}
\begingroup
\scriptsize
\setlength{\tabcolsep}{2pt}
\GaussNewcommand{\arraystretch}{1.2}
\SourceLeaf{598}
\[\frac{x'-x}{\rho^3}-\frac{x'}{r^{\prime3}}\]
\begin{center}

\end{center}
\par\noindent\hspace*{\parindent}Von den Coefficienten sind hier die Logarithmen gegeben.]
\endgroup
\end{landscape}
\clearpage
\endgroup

\clearpage
\begingroup
\fancyhead[L]{\small NACHLASS UND BRIEFWECHSEL}
\GaussNewcommand{\headrulewidth}{0pt}
\par\medskip
\Needspace{8\baselineskip}
\pdfbookmark[2]{[3]}{orig-pallas-IX-fragment3}
\begin{center}[3.]\end{center}
\begingroup
\small
\GaussNewcommand{\IXmars}{\text{\raisebox{-0.2ex}{\GaussWasy{26}}}}
\GaussNewcommand{\IXpallas}{\text{\GaussGlyph{26B4}{GaussPallas.pdf}}}
\par\noindent\hspace*{\parindent}[Durch Multiplication mit den Factoren der Gleichungen 2) erhält man endlich die Ausdrücke für
\(\frac{\mathrm{d}\log\mathrm{hyp}\,n}{n\,\mathrm{d}t}\) und \(\frac{\mathrm{d}\varphi}{n\,\mathrm{d}t}\); der erstere ergibt, wenn die Integration eben so wie Seite 523---524 ausgeführt wird,
die Störungen des Logarithmen der halben grossen Axe und die des ersten Theils der Epoche, der zweite
die von \(\varphi\). Es fand sich:
\[
\begin{alignedat}{2}
\delta\log a&=1\sin(\IXmars-3\IXpallas+10^0\ 27'\ 49'')
&\mspace{6mu}\delta\!\int n\,\mathrm{d}t&=0\overset{\prime\prime}{,}18\sin(\IXmars-3\IXpallas+280^0\ 27'\ 49'')\\
&\quad+1\sin(\IXmars-2\IXpallas+202\ 20\ 18)
&&\quad+0{,}16\sin(\IXmars-2\IXpallas+292\ 20\ 18)\\
&\quad+6\sin(\IXmars-\IXpallas+90\ 54\ 56)
&&\quad+0{,}28\sin(\IXmars-\IXpallas+180\ 54\ 56)\\
&\quad+11\sin(2\IXmars-5\IXpallas+124\ 17\ 38)
&&\quad+8{,}14\sin(2\IXmars-5\IXpallas+34\ 17\ 38)\\
&\quad+2\sin(2\IXmars-4\IXpallas+162\ 24\ 56)
&&\quad+0{,}12\sin(2\IXmars-4\IXpallas+252\ 24\ 56)\\
&\quad+2\sin(3\IXmars-7\IXpallas+76\ 26\ 28)
&&\quad+0{,}38\sin(3\IXmars-7\IXpallas+166\ 26\ 28)\\
&\quad+2\sin(4\IXmars-10\IXpallas+171\ 18\ 55)
&&\quad+0{,}79\sin(4\IXmars-10\IXpallas+81\ 18\ 55)\\
&\quad+1\sin(5\IXmars-12\IXpallas+120\ 44\ 45)
&&\quad+0{,}28\sin(5\IXmars-12\IXpallas+210\ 44\ 45).
\end{alignedat}
\]
\[
\begin{aligned}
\delta\varphi&=0\overset{\prime\prime}{,}15\sin(\IXmars+335^0\ 22'\ 13'')\\
&\quad+0{,}49\sin(2\IXmars-5\IXpallas+106\ 33\ 27).
\end{aligned}
\]
\begin{center}
\begin{tabular}{@{}lrl@{}}
Säcularer Theil von \(\delta\varphi\): & täglich & \(-0\overset{\prime\prime}{,}000\,0059\)\\
& jährlich & \(-0\overset{\prime\prime}{,}00215\).\\
\end{tabular}
\end{center}
\par\noindent\hspace*{\parindent}\(\delta\log a\) ist in Einheiten der 7. Decimale gegeben, und es sind alle Gleichungen berücksichtigt, welche
den Betrag einer solchen Einheit resp.\ den von \(0\overset{\prime\prime}{,}10\) erreichen.]
\par\smallskip\noindent VII.\hfill 75\par
\par\endgroup

\par\medskip
\SourceLeaf{600}
\Needspace{8\baselineskip}
\pdfbookmark[2]{[4]}{orig-pallas-IX-fragment4}
\begin{center}[4.]\end{center}
\begingroup
\small
\par\noindent\hspace*{\parindent}[Die Reihen, in welche im Vorigen die Grössen \(\frac{x'-x}{\rho^3}\), \(\frac{y'-y}{\rho^3}\), \(\frac{z'-z}{\rho^3}\) entwickelt worden sind,
haben eine so langsame Convergenz, dass trotz der Kleinheit der einzelnen Störungsgleichungen 24 Marsörter
und eben so viele Pallasörter der Rechnung zum Grunde gelegt werden mussten. Man kann aber hier
auch anders verfahren, indem man nemlich die zu entwickelnden Grössen mit einem Factor \(\lambda\) multiplicirt,
der so beschaffen ist, dass einerseits die Entwickelung der Produkte \(\frac{x'-x}{\rho^3}\lambda\) etc. möglichst gut convergirt,
während andererseits die Entwickelung von \(\lambda^{-1}\) zwar langsam convergirt, sich aber leicht mit Hülfe analytischer
Formeln beliebig weit fortsetzen lässt. Man kann dann die Producte \(\frac{x'-x}{\rho^3}\lambda\) etc. interpolatorisch
leicht entwickeln, indem man nur wenige Marsörter zum Grunde legt, und die Entwickelung von \(\lambda^{-1}\) mit
wenig Mühe so weit fortsetzen, wie es nöthig scheint. Die Multiplication beider Entwickelungen gibt hierauf
die gesuchte Entwickelung von \(\frac{x'-x}{\rho^3}\) etc. Auch kann diese Methode zur Controlle der auf rein interpolatorischem
Wege gewonnenen Entwickelungen dienen.
\par\noindent\hspace*{\parindent}Der Factor \(\lambda\) wurde auf folgende Weise bestimmt:]
\par\endgroup
\clearpage
\endgroup

\clearpage
\begingroup
\fancyhead[L]{\small NACHLASS UND BRIEFWECHSEL}
\GaussNewcommand{\headrulewidth}{0pt}
\par\medskip
\Needspace{8\baselineskip}
\pdfbookmark[2]{[5]}{orig-pallas-IX-fragment5}
\begin{center}[5.]\end{center}
\begingroup
\small
\par\noindent\hspace*{\parindent}Für die Entfernung des Mars von der Pallas finden wir allgemein%
\HistoricalNoteEight{Die Zahlen in den Klammern \(\{\ \}\) sind Logarithmen.]}:
\[
\begin{aligned}
\rho\rho={}&rr+\{9{,}442\,6583-10\}r\sin(v+234^0\ 14'\ 37\overset{\prime\prime}{,}09)\\
&+2{,}321\,6384\\
&+\bigl(-0{,}432\,7895+\{0{,}473\,2062\}r\sin(v+54^0\ 14'\ 37\overset{\prime\prime}{,}09)\bigr)
  \mathord{.}\cos E'\\
&+\{0{,}407\,0481\}r\sin(v+332^0\ 32'\ 2\overset{\prime\prime}{,}60)
  \mathord{.}\sin E'\\
&+\{8{,}304\,6988-10\}\cos E^{\prime2}.
\end{aligned}
\]
\par\noindent\hspace*{\parindent}Dies gibt für \(M=30^0\) [--- für diesen Werth der mittlern Anomalie der
Pallas soll die Entwickelung von \(\frac{x'-x}{\rho^3}\) etc. nach Vielfachen von \(M'\) als
Beispiel gegeben werden; sie entspricht den mit \(M=30^0\) überschriebenen Verticalcolumnen
in den Tafeln auf den vorigen Seiten bis auf die dort hinzutretenden Grössen
\(\frac{x'}{r^{\prime3}}\) und \(\frac{y'}{r^{\prime3}}\)]:
\[
\begin{aligned}
{[1]}\quad\rho\rho={}&\{8{,}304\,6988-10\}\bigl(335{,}1002\\
&-\{2{,}502\,7828\}\cos(E'-198^0\ 39'\ 45\overset{\prime\prime}{,}90)+\cos E^{\prime2}\bigr)\\
{[}={}&\{8{,}304\,6988-10\}(A-B\cos(E'-C)+\cos E^{\prime2}).
\end{aligned}
\]
\par\noindent\hspace*{\parindent}Man bestimme nun die Wurzeln \(E'\) der Gleichung \(\rho\rho=0\), welche
\SourceLeaf{601}sämmtlich complex sind, und die dazu gehörigen Werthe von \(M'\) und bezeichne
mit \(\varphi'\) den reellen Theil desjenigen Werths von \(M'\), dessen imaginärer Theil der kleinste ist:]
\par\noindent\hspace*{\parindent}Zur Zerlegung der Grösse
\[
A-B\cos(E'-C)+\cos E^{\prime2}
\]
in die Factoren
\[
[2]\quad(M-\cos(E'-\varphi))\mathord{.}(N-\cos(E'+\varphi))
\]
hat man folgenden Gleichungen Genüge zu leisten:
\[
\begin{aligned}
{[3]}\quad MN&=A+\sin\varphi^2,\\
M\sin2\varphi&=B\sin(\varphi-C),\\
N\sin2\varphi&=B\sin(\varphi+C).
\end{aligned}
\]
In obigem Beispiele wird
\[
\begin{gathered}
\varphi=198^0\ 46'\ 43\overset{\prime\prime}{,}08,\\
\log M=0{,}023\,6709,\qquad
\log N=2{,}501\,6381.
\end{gathered}
\]
\par\noindent\hspace*{\parindent}Man setze nun ferner \(\frac1M=\sin\zeta\) [und man erhält für die gesuchte Wurzel]
\[
[4]\quad\cos(E'-\varphi)=\frac1{\sin\zeta},
\]
[woraus
\[
\sin(E'-\varphi)=i\operatorname{cotang}\zeta
\]
und]
\[
\begin{aligned}
E'-M'={}&[e'\sin E'=]e'\sin(E'-\varphi)\mathord{.}\cos\varphi\\
&+e'\cos(E'-\varphi)\mathord{.}\sin\varphi\\
={}&\frac{e'\sin\varphi}{\sin\zeta}
  +e'\cos\varphi\mathord{.}i\operatorname{cotang}\zeta.
\end{aligned}
\]
\par\noindent\hspace*{\parindent}[Also, indem man] \(\varphi-\frac{e'\sin\varphi}{\sin\zeta}=\varphi'\) [setzt,]
\[
[5]\quad M'-\varphi'=E'-\varphi-e'\cos\varphi\mathord{.}i\operatorname{cotang}\zeta.
\]
\par\noindent\hspace*{\parindent}[Die gesuchte Wurzel der Gleichung 4 hat offenbar
\begin{center}
\begin{tabular}{@{}ll@{}}
den reellen Theil: & \(\varphi\),\\
den imaginären Theil: & \(\operatorname{arc}\cos\frac1{\sin\zeta}\).\\
\end{tabular}
\end{center}
Der gesuchte reelle Theil von \(M'\) wird also nach 5 gleich \(\varphi'\).
\par\noindent\hspace*{\parindent}Aus 5 erhält man]
\par\noindent\hfill75\textsuperscript{*}\par
\SourceLeaf{602}
\[
\begin{aligned}
\cos(M'-\varphi')\bigl[={}&\frac1{\sin\zeta}
 \cos(ie'\cos\varphi\operatorname{cotang}\zeta)\\
&+i\operatorname{cotang}\zeta\mathord{.}
 \sin(ie'\cos\varphi\operatorname{cotang}\zeta)\bigr]\\
={}&\tfrac12c^{e'\cos\varphi\operatorname{cotang}\zeta}\operatorname{tang}\tfrac12\zeta\\
&+\tfrac12c^{-e'\cos\varphi\operatorname{cotang}\zeta}\operatorname{cotang}\tfrac12\zeta,
\end{aligned}
\]
[wo \(c\) die Basis der hyperbolischen Logarithmen ist.
\par\noindent\hspace*{\parindent}Setzt man]
\[
\operatorname{tang}\tfrac12\zeta\mathord{.}c^{e'\cos\varphi\operatorname{cotang}\zeta}
 =\operatorname{tang}\tfrac12\zeta',
\]
so ist
\[
[\cos(M'-\varphi')=\frac1{\sin\zeta'}
\]
und die Gleichung
\[
[6]\quad1-\sin\zeta'\cos(M'-\varphi')=0
\]
hat dieselbe in Frage kommende Wurzel, wie die Gleichung \(\rho\rho=0\). Man wähle also]
\(1-\sin\zeta'\cos(M'-\varphi')\) [als] Factor von \(\rho\rho\), nemlich
\[
\left(\frac1{\sin\zeta'}-\cos(M'-\varphi')\right)^{\frac32}=\lambda.
\]
\par\noindent\hspace*{\parindent}In unserm Beispiele:
\begin{center}
\begingroup
\footnotesize
\setlength{\tabcolsep}{1.5pt}
\GaussNewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}l@{\quad}l@{\quad}l@{}}
\begin{tabular}[t]{@{}l@{\ }r@{}}
\(M\)\enspace .\,.\,.\,.\,.\,.\,.\,.\,.\,. & \(0{,}023\,6709\)\\
\(e'\)\enspace .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & \(4{,}283\,8772\)\\
\(\sin\varphi\)\enspace .\,.\,.\,.\,.\,.\,.\,. & \(9{,}507\,7380_n\)\\
\hline
\multicolumn{2}{@{}l@{}}{\(\log6535\overset{\prime\prime}{,}61=3{,}815\,2861_n\)}\\
\multicolumn{2}{@{}r@{}}{\(\varphi'=200^0\ 35'\ 38\overset{\prime\prime}{,}69\)}\\
\multicolumn{2}{@{}r@{}}{\(\zeta=71\ 15\ 15{,}57\)}\\
\end{tabular}
&
\begin{tabular}[t]{@{}l@{\ }r@{}}
\(\cos\varphi\)\enspace .\,.\,.\,.\,.\,.\,. & \(9{,}976\,2442_n\)\\
\(ke'\)\enspace .\,.\,.\,.\,.\,.\,.\,. & \(8{,}605\,0264\)\\
\(\operatorname{cotang}\zeta\)\enspace .\,.\,.\,. & \(9{,}530\,6736\)\\
\hline
& \(8{,}111\,9442_n\)\\
& \(-0{,}012\,9403\)\\
\(\operatorname{tang}\tfrac12\zeta\)\enspace .\,.\,.\,.\,. & \(9{,}855\,3053\)\\
\hline
\(\operatorname{tang}\tfrac12\zeta'\)\enspace .\,.\,.\,. & \(9{,}842\,3650\)\\
\multicolumn{2}{@{}r@{}}{\(\zeta'=69^0\ 38'\ 44\overset{\prime\prime}{,}22\)}\\
\end{tabular}
&
\begin{tabular}[t]{@{}l@{}}
\\
\\
\(\log\sin\zeta'=9{,}9719987\)\\
\(\displaystyle\frac1{\sin\zeta'}=1{,}0665993\)\\
\end{tabular}
\end{tabular}
\endgroup
\end{center}
\par\endgroup

\clearpage
\endgroup

\clearpage
\begingroup
\fancyhead[L]{\small NACHLASS UND BRIEFWECHSEL}
\GaussNewcommand{\headrulewidth}{0pt}
\par\medskip
\Needspace{8\baselineskip}
\pdfbookmark[2]{[6]}{orig-pallas-IX-fragment6}
\begin{center}[6.]\end{center}
\begingroup
\small
\par\noindent\hspace*{\parindent}Wenn wir jetzt \(\left(\frac{1}{\sin\zeta'}-\cos\psi\right)^{-\frac32}\)
in die Reihe \(A^{(0)}+2A'\cos\psi+2A''\cos2\psi+2A'''\cos3\psi\) etc. verwandeln, so finden wir
\[
\begin{array}{@{}l@{\quad}l@{\quad}l@{}}
A^{(0)}\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}0{,}84080&A^{\mathrm{V}}\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}0{,}33519&A^{\mathrm{X}}\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}9{,}66361\\
A'\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}0{,}77891&A^{\mathrm{VI}}\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}0{,}20648&A^{\mathrm{XI}}\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}9{,}52324\\
A''\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}0{,}68575&A^{\mathrm{VII}}\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}0{,}07434&A^{\mathrm{XII}}\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}9{,}38162\\
A'''\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}0{,}57721&A^{\mathrm{VIII}}\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}9{,}93947&A^{\mathrm{XIII}}\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}9{,}23889\\
A^{\mathrm{IV}}\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}0{,}45934&A^{\mathrm{IX}}\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}9{,}80243&A^{\mathrm{XIV}}\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}9{,}09521
\end{array}
\]
\SourceLeaf{603}
\par\noindent\hspace*{\parindent}Die Produkte von \(\frac{x'-x}{\rho^3}\), \(\frac{y'-y}{\rho^3}\),
\(\frac{z'-z}{\rho^3}\) in jene Grösse [\(\lambda\)] werden [mit Hülfe der
Interpolationsrechnung und wenn man] \(M'-200^0\ 35'\ 38\overset{\prime\prime}{,}69=\psi\)
substituirt, dargestellt durch
\[
\begin{aligned}
{\left[\frac{x'-x}{\rho^3}\lambda=\right]}&\quad(8{,}94640_n)\\
&+(8{,}92305)\cos(\psi-309^0\ 24'\ 15'')\\
&+(7{,}35278)\cos(2\psi-295\ 29\ 24)\\
&+(5{,}91082)\cos(3\psi-93\ 32\ 27)\\
&+(4{,}50000)\cos(4\psi-296\ 3\ 31)
\end{aligned}
\]
\[
\begin{aligned}
{\left[\frac{y'-y}{\rho^3}\lambda=\right]}&\quad(9{,}02925_n)\\
&+(8{,}96770)\cos(\psi-39^0\ 29'\ 23'')\\
&+(7{,}37447)\cos(2\psi-8\ 34\ 22)\\
&+(5{,}88737)\cos(3\psi-165\ 50\ 39)\\
&+(5{,}00000)\cos(4\psi-314\ 29\ 37)
\end{aligned}
\]
\[
\begin{aligned}
{\left[\frac{z'-z}{\rho^3}\lambda=\right]}&\quad(7{,}69425)\\
&+(8{,}79987)\cos(\psi-271^0\ 54'\ 33'')\\
&+(7{,}14295)\cos(2\psi-251\ 37\ 53)\\
&+(5{,}67590)\cos(3\psi-55\ 51\ 49)\\
&+(4{,}55697)\cos(4\psi-153\ 56\ 1)
\end{aligned}
\]
\noindent[wo die Zahlen in Klammern Logarithmen sind, denen \(-10\) beizufügen ist].
\par\noindent\hspace*{\parindent}Die Multiplication [mit
\(\lambda^{-1}=\left(\frac1{\sin\zeta'}-\cos\psi\right)^{-\frac32}\)] gibt,
verwandelt nach \(M'\) und aufgelöset:
\[
\begin{aligned}
{\left[\frac{x'-x}{\rho^3}=\right]}&\quad(9{,}45993_n)\\
&+(9{,}54466)\cos M'       &&+(9{,}44757)\sin M'\\
&+(9{,}16448_n)\cos2M'    &&+(9{,}51903_n)\sin2M'\\
&+(7{,}08889_n)\cos3M'    &&+(9{,}45197)\sin3M'\\
&+(8{,}92892)\cos4M'      &&+(9{,}30092_n)\sin4M'\\
&+(9{,}06522_n)\cos5M'    &&+(9{,}06415)\sin5M'\\
&+(9{,}05166)\cos6M'      &&+(8{,}68506_n)\sin6M'\\
&+(8{,}95782_n)\cos7M'    &&+(7{,}46949)\sin7M'\\
&+(8{,}79925)\cos8M'      &&+(8{,}34536)\sin8M'
\end{aligned}
\]
\SourceLeaf{604}
\[
\begin{aligned}
&+(8{,}56991_n)\cos9M'    &&+(8{,}50109_n)\sin9M'\\
&+(8{,}22969)\cos10M'     &&+(8{,}49485)\sin10M'\\
&+(7{,}53031_n)\cos11M'   &&+(8{,}40768_n)\sin11M'\\
&+(7{,}63370_n)\cos12M'   &&+(8{,}25866)\sin12M'
\end{aligned}
\]
\[
\begin{aligned}
{\left[\frac{y'-y}{\rho^3}=\right]}&\quad(9{,}47668_n)\\
&+(9{,}63967)\cos M'       &&+(8{,}50233)\sin M'\\
&+(9{,}51059_n)\cos2M'    &&+(9{,}02705_n)\sin2M'\\
&+(9{,}33294)\cos3M'      &&+(9{,}18213)\sin3M'\\
&+(9{,}07532_n)\cos4M'    &&+(9{,}20796_n)\sin4M'\\
&+(8{,}64959)\cos5M'      &&+(9{,}16074)\sin5M'\\
&+(7{,}62379)\cos6M'      &&+(9{,}04919_n)\sin6M'\\
&+(8{,}48920_n)\cos7M'    &&+(8{,}88525)\sin7M'\\
&+(8{,}60708)\cos8M'      &&+(8{,}65567_n)\sin8M'\\
&+(8{,}59196_n)\cos9M'    &&+(8{,}32031)\sin9M'\\
&+(8{,}50393)\cos10M'     &&+(7{,}65180_n)\sin10M'\\
&+(8{,}35819_n)\cos11M'   &&+(7{,}69297_n)\sin11M'\\
&+(8{,}15293)\cos12M'     &&+(7{,}95684)\sin12M'
\end{aligned}
\]
\[
\begin{aligned}
{\left[\frac{z'-z}{\rho^3}=\right]}&\quad(8{,}65205)\\
&+(9{,}08688_n)\cos M'    &&+(8{,}98816)\sin M'\\
&+(9{,}16022)\cos2M'      &&+(8{,}82869_n)\sin2M'\\
&+(9{,}13827_n)\cos3M'    &&+(8{,}22448)\sin3M'\\
&+(9{,}04085)\cos4M'      &&+(8{,}37898)\sin4M'\\
&+(8{,}87381_n)\cos5M'    &&+(8{,}67000_n)\sin5M'\\
&+(8{,}61892)\cos6M'      &&+(8{,}72664)\sin6M'\\
&+(8{,}19282_n)\cos7M'    &&+(8{,}68629_n)\sin7M'\\
&+(7{,}21494_n)\cos8M'    &&+(8{,}58000)\sin8M'\\
&+(8{,}03783)\cos9M'      &&+(8{,}41399_n)\sin9M'\\
&+(8{,}15116_n)\cos10M'   &&+(8{,}17837)\sin10M'\\
&+(8{,}13185)\cos11M'     &&+(7{,}82727_n)\sin11M'\\
&+(8{,}03916_n)\cos12M'   &&+(7{,}05565)\sin12M'.
\end{aligned}
\]
\endgroup

\clearpage
\endgroup

\clearpage
\begingroup
\fancyhead[L]{\small NACHLASS UND BRIEFWECHSEL}
\GaussNewcommand{\headrulewidth}{0pt}
\SourceLeaf{605}
\par\medskip
\Needspace{8\baselineskip}
\pdfbookmark[2]{[7]}{orig-pallas-IX-fragment7}
\begin{center}[7.]\end{center}
\begingroup
\small
\par\noindent\hspace*{\parindent}[Die Berechnung der Grössen \(M,N,\varphi\) nach den Gleichungen 3 der
Notiz [5] muss durch Annäherung erfolgen; man kann indessen die Wurzeln der
Gleichung \(\rho\rho=0\) auch auf folgende Weise bestimmen:]
\par\noindent\hspace*{\parindent}Auflösung der Gleichung
\[
a+b\cos2u=\cos(u+D)
\]
\noindent[wo \(u\) für \(E'\) geschrieben ist und die Beziehungen der Constanten \(a,b,D\)
zu denen der Gleichung 1 der Notiz [5] leicht ersichtlich sind]:
\par\noindent\hspace*{\parindent}Man setze
\[
u=x+y,
\]
\noindent also
\[
\begin{aligned}
a+b\cos2x\cos2y-\cos(D+x)\cos y&\\
{}+\sin y(\sin(D+x)-2b\sin2x\cos y)&=0.
\end{aligned}
\]
\par\noindent\hspace*{\parindent}Setzen wir also, was erlaubt ist,
\[
\text{1)}\qquad 2b\sin2x\cos y=\sin(D+x),
\]
\noindent so wird
\[
\text{2)}\qquad b\cos2x\cos2y-\cos(D+x)\cos y+a=0.
\]
\par\noindent\hspace*{\parindent}Die Substitution des Werths von \(\cos y\) aus 1) in 2) gibt
\[
4b\sin2x^2\mathord{.}(a-b\cos2x)=\cos2D-\cos2x,
\]
\noindent also, wenn man \(\cos2x=t\) setzt,
\[
\text{3)}\qquad 4b(1-t)(1+t)(a-bt)=\cos2D-t
\]
\noindent oder entwickelt
\[
\text{4)}\qquad 4bbt^3-4abtt+(1-4bb)t+4ab-\cos2D=0.
\]
\par\noindent\hspace*{\parindent}Die Form 3) ist zur indirecten Auflösung am bequemsten.
\par\noindent\hspace*{\parindent}Nachdem man also \(x\) gefunden hat, kann man \(y\) entweder aus 1) durch
die Formel
\[
\cos y=\frac{\sin(D+x)}{2b\sin2x}
\]
\SourceLeaf{606}
\noindent oder aus 2) durch die Formel
\[
\cos y=\frac{(-a+b\cos2x)\sin2x}{\sin(D-x)}
\]
\noindent bestimmen. Für \(x\) kann man gewiss sein, allemal einen reellen Werth zu
erhalten. Fände man für \(\cos y\) einen Werth grösser als 1, so ist der imaginäre
Werth von \(y\):
\[
y=i\log\mathrm{hyp}\{\cos y+\BareRoot{(\cos y^2-1)}\}.
\]
\noindent Bedeutet \(u\) eine excentrische Anomalie und \(e\) die Excentricität, so ist
die entsprechende mittlere Anomalie
\[
\begin{aligned}
x-e\sin x\cos y+i\{&\log\mathrm{hyp}(\cos y+\BareRoot{(\cos y^2-1)})\\
&-e\cos x\BareRoot{(\cos y^2-1)}\}.
\end{aligned}
\]
\par\noindent\hspace*{\parindent}Sind
\[
a\cos(nM+A),\qquad a'\cos((n+1)M+A')
\]
\noindent zwei auf einander folgende Glieder einer Reihe, die eine unendlich gross
werdende Function vorstellt, wenn \(a+b\cos2u=\cos(u+D)\) würde, so ist
\[
\begin{gathered}
\mathrm{Limes}\,(A-A')=x-e\sin x\cos y\\
\mathrm{Limes}\,\frac a{a'}=\frac{\cos y+\BareRoot{(\cos y^2-1)}}{e\cos x\BareRoot{(\cos y^2-1)}},
\end{gathered}
\]
\noindent wo \(c\) die Basis der hyperbolischen Logarithmen bedeutet. Zur bequemern
Rechnung kann man noch \(\cos y=\frac1{\sin\zeta}\) setzen, wodurch
\[
\mathrm{Limes}\,\frac a{a'}=\frac{\mathrm{cotang}\,\frac12\zeta}{c^{e\cos x\,\mathrm{cotang}\,\zeta}}
\]
\noindent wird.
\par\noindent\hspace*{\parindent}[Man wird also, übereinstimmend mit den vorigen Notizen, für den Factor
\(\lambda=\left(\frac1{\sin\zeta'}-\cos(M'-\varphi')\right)^{\frac32}\) die Werthe annehmen,
die der Wurzel der Gleichung \(\lambda=0\) entsprechen:
\[
\varphi'=x-\frac{e\sin x}{\sin\zeta}=\mathrm{Limes}\,(A-A')
\]
\[
\begin{gathered}
\frac1{\sin\zeta'}=\cos\left(i\log\mathrm{hyp}\,\mathrm{Limes}\,\frac a{a'}\right)\\
\text{oder}\qquad \mathrm{cotang}\,\tfrac12\zeta'=\mathrm{Limes}\,\frac a{a'}\mathpunct{\cdot}\Biggr]
\end{gathered}
\]
\par\medskip\begin{center}\rule{4em}{.4pt}\end{center}
\endgroup

\clearpage
\endgroup

\clearpage
\begingroup
\fancyhead[L]{\small BEMERKUNGEN}
\GaussNewcommand{\headrulewidth}{0pt}
\SourceLeaf{607}
\needspace{6\baselineskip}
\pdfbookmark[1]{Bemerkungen zu den Störungen der Pallas}{orig-pallas-bemerkungen}
\begin{center}\large BEMERKUNGEN.\end{center}
\begingroup
\GaussNewcommand{\BIntroJ}{\text{\mdseries\GaussWasy{88}}}
\GaussNewcommand{\BIntroP}{\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}}

\par\noindent\hspace*{\parindent}Von \textsc{Gauss}’ Untersuchungen über die Störungen der Pallas finden sich im Nachlass fast ausschliesslich
numerische Rechnungen ohne erklärenden Text; diese stehen auf einer grossen Menge einzelner Zettel,
welche im Archiv fünf Kapseln füllen; die Berechnung der Oppositionen und die Vergleichung mit den
Beobachtungen hat \textsc{Gauss} indessen auch vielfach in seinen Handbüchern ausgeführt. Die grosse Menge des
Materials erschwerte die Sichtung wesentlich; doch war es schliesslich möglich, namentlich durch gleichzeitiges
Studium des Briefwechsels, das Ganze in zusammenhängende Form zu bringen.

\par\noindent\hspace*{\parindent}Im Vorstehenden sind die Stellen aus dem Briefwechsel (S.~413—438) vorangestellt, welche den
historischen Verlauf der \textsc{Gauss}schen Untersuchungen klarlegen; über ihren Zusammenhang mit dem später
abgedruckten Text sei Folgendes bemerkt:

\medskip
\par\noindent\hspace*{\parindent}\textsc{Gauss} hatte während der Berechnung der Ceresstörungen den Plan gefasst, eine Tafel herzustellen,
welche die Entwickelung der Störungsfunction für die gesamten bis dahin entdeckten kleinen Planeten
erleichtern sollte; er schreibt darüber an \textsc{Olbers} am 3.~September, 7.~und 29.~October 1805. Auch findet
sich im Handbuch B\,e eine Reihe von Aufzeichnungen über die Methode, die \textsc{Gauss} hier anzuwenden gedachte.
Die Tafel, bei deren Berechnung \textsc{Bessel} half, ist auch vollendet worden und im Nachlass vorhanden.
Da \textsc{Gauss} dann aber bei der Berechnung der Pallasstörungen andere Methoden anwandte, so ist
sie niemals zur Anwendung gekommen, und aus diesem Grunde wurde auch auf ihren Abdruck verzichtet.

\par\noindent\hspace*{\parindent}Die Briefe an \textsc{Olbers} von Januar 1806 bis October 1810 beziehen sich auf Vorarbeiten zur Berechnung
der Störungen und zwar theils auf Untersuchungen über die Genauigkeit, mit der sich die Beobachtungen
bei Anwendung der Methode der kleinsten Quadrate darstellen lassen, theils auf die analytischen
Grundlagen zur Entwickelung der Störungsfunction. Ende October 1810 hat \textsc{Gauss} dann die erste Rechnung
der speciellen Störungen der Pallas (abgedruckt S.~473) begonnen, auf welche sich die Briefe vom
November 1810 beziehen. Der Brief an \textsc{Olbers} vom 13.~December 1810 betrifft die zweite Rechnung der
speciellen Störungen (S.~483), die von August und October 1811 betreffen die erste Rechnung der allgemeinen
Störungen (S.~489). Im April 1812 begann \textsc{Gauss} die zweite Rechnung der allgemeinen Störungen,
die Juli 1813 vollendet wurde. Aus der Zeit von März 1812 bis Januar 1813 haben ausser dem Brief an
\textsc{Bessel} vom 5.~Mai 1812 nur die Briefe von \textsc{Olbers} an \textsc{Gauss} abgedruckt werden können, da die entsprechenden
von \textsc{Gauss} an \textsc{Olbers} verloren gegangen sind; unter den verlorenen befindet sich auch der,
in welchem \textsc{Gauss}, wie im genannten Brief an \textsc{Bessel}, Mittheilung von seiner Entdeckung der Rationalität
der Umlaufszeiten von Pallas und Jupiter macht. \textsc{Gauss} hat diese Entdeckung zuerst also vor der
Ausführung der zweiten Rechnung der allgemeinen Störungen im März oder Anfang April 1812 gemacht,
als er mit dem kleinen Divisor \(18\BIntroJ-7\BIntroP\) noch garnicht gerechnet hatte; es bleibt unklar (vgl. aber das
weiter unten S.~604 Gesagte), in welcher Weise er die Rationalität im speciellen gefunden hat; die Notizen,
\par\smallskip\noindent VII.\hfill 76\par
\noindent\SourceLeaf{608}die sich hierüber im Nachlass fanden und die S.~558 abgedruckt sind, stammen aus späterer Zeit, jedenfalls
\textls[120]{nach} der Ausführung mindestens eines grossen Theils der zweiten Rechnung.

\par\noindent\hspace*{\parindent}Besondere Sorgfalt verwandte \textsc{Gauss} auf die Vergleichung seiner Resultate mit den Beobachtungen,
resp. auf die Bestimmung der Normalelemente, welche in Verbindung mit den gerechneten Störungen die
Beobachtungen möglichst gut darstellten. Man ist somit in der Lage, sich ein sehr gutes Bild darüber
zu machen, wie genau die Beobachtungen mit der Theorie übereinstimmen; die Differenzen zwischen beiden
hat \textsc{Gauss} meist schon selbst publicirt (s.~Band VI); ausserdem findet man sie, ausser bei den Vergleichungen
mit den Oppositionen, auch in den oben abgedruckten Briefstellen. Ausser den im Anschluss an die Bestimmung
der Störungen oben abgedruckten Vergleichungen mit den Oppositionen findet sich im Nachlass
eine sehr grosse Menge solcher Vergleichungen, auch für spätere Oppositionen, theils mit Berücksichtigung
der Saturnstörungen theils ohne diese, theils mit der alten Jupitermasse, theils mit verbesserter.
Am vollständigsten ist eine Vergleichung mit den ersten 10 resp. 12 Oppositionen (1802 bis 1817) im Handbuch
Bf erhalten; sie ist nicht abgedruckt worden, weil sie in der Methode nichts Neues bietet und ihre
Resultate aus dem S.~430 abgedruckten Briefe an \textsc{Olbers} hervorgehen. Diese Vergleichungen mit den Oppositionen
hat \textsc{Gauss} sowohl an seine speciellen Störungen angeschlossen, die er noch bis zum Jahre 1816
fortgesetzt zu haben scheint, als auch an die allgemeinen. Bei der Berechnung der Störungsbeträge aus
den Ausdrücken für die allgemeinen Störungen haben ihm \textsc{Westphal}, \textsc{Encke} und \textsc{Nicolai} wesentliche
Hülfe geleistet; hiezu wurden, so lange die Tafeln (S.~572) noch nicht fertig waren, Gruppen von Störungsgleichungen,
je nach ihrer Grösse, auf Zettelchen zusammengefasst und »Manipel« genannt. Jeder Manipel
(mit Ausnahme des letzten) enthielt zehn Störungsglieder; so lauten z.~B. die ersten Manipel für die
Länge des Perihels folgendermassen:

\needspace{19\baselineskip}
\begin{center}\textit{Länge des Perihels.}\end{center}
\begingroup\small
\setlength{\arraycolsep}{3pt}
\begin{center}\textit{Manipel 1.}\end{center}
\[

\]
\endgroup
\begin{center}\textit{u. s. w.}\end{center}

\par\noindent Für jeden solcher Manipel wurden die einzelnen Störungsglieder berechnet und dann die Beträge der
Manipel addirt, um die Gesammtstörungen eines jeden Elementes zu finden. Specielle Störungen für spätere
Jahre hat auch \textsc{Encke} gerechnet, s.~Berliner Astronomisches Jahrbuch für 1837—38.

\par\noindent\hspace*{\parindent}Die erste Untersuchung über die Jupitermasse ist S.~561 abgedruckt. Der Verlauf von \textsc{Gauss}’ Arbeiten
hierüber ergibt sich aus dem Briefwechsel S.~424—429; auffallend ist, wie genau \textsc{Gauss} den Werth
dieser Grösse zuletzt im Briefe an \textsc{Olbers} vom 24.~Juli 1816 auf \(\frac{1}{1030}\) angibt.

\par\noindent\hspace*{\parindent}Auf die S.~572 abgedruckten Tafeln der Störungen durch Jupiter beziehen sich die Briefe von
\SourceLeaf{609}Februar 1817 bis März 1818; der erste Plan einer solchen Tafel wird bereits im Briefe an \textsc{Olbers} vom
8.~April 1813 erwähnt, in welchem \textsc{Gauss} auch die Absicht ausspricht, die Störungen durch Saturn und
Mars berechnen zu lassen.

\par\noindent\hspace*{\parindent}Über die Ausarbeitung seiner Methode, als deren Beginn wir die »Exposition d’une nouvelle méthode
etc.« anzusehen haben, finden sich Andeutungen in den Briefen vom 12.~December 1813 und vom 25.~September
1814. Dass diese mit der Absicht der Bewerbung um den von der französischen Akademie ausgesetzten
Preis begonnen wurde, geht schon aus ihrer Abfassung in französischer Sprache hervor. Wie sich
dann die Hoffnungen der astronomischen Welt, der Preis möchte \textsc{Gauss} zufallen, durch lange Jahre hinzogen
und doch schliesslich enttäuscht wurden, zeigt der Briefwechsel deutlich genug.
\endgroup
\clearpage
\endgroup

\clearpage
\begingroup
\fancyhead[L]{\small BEMERKUNGEN}
\GaussNewcommand{\headrulewidth}{0pt}
\par\noindent\hspace*{\parindent}Im Einzelnen ist folgendes zu bemerken:

\par\noindent\hspace*{\parindent}Zu [I.]: Die Briefstellen sind nach den Originalen abgedruckt,
mit Ausnahme des ersten Briefes an \textsc{Olbers} vom 3. Januar 1806,
dessen Original sich auf der Pulkowaer Sternwarte befindet und von dem das
Archiv durch Vermittlung von Herrn C. \textsc{Schilling}-Bremen eine Copie besitzt.
Zum Brief von \textsc{Hansen} an \textsc{Gauss} vom 7. Februar 1843 ist zu bemerken,
dass nicht \(\dfrac{p''}{p_1''\mu}\), sondern das Mittel
\(\frac12\left(\dfrac{p''}{p_1''\mu}+\dfrac{r''}{r_1''\mu}\right)\)
die letzterwähnte Zahl \(9{,}791\,4946_n\) ergibt, also nicht
\(\dfrac{p''}{p_1''\mu}\) mit \(\dfrac{p'''}{p_1'''\mu}\) übereinstimmt,
sondern dies Mittel; ich verdanke diese Mittheilung Herrn J. \textsc{Kramer},
der das Beispiel nachgerechnet hat.

\par\noindent\hspace*{\parindent}Zu [II.]: Von der »Exposition d'une nouvelle méthode« etc.
befinden sich im Nachlass zwei unvollendete Entwürfe, von denen nur der erste
das mitabgedruckte Motto trägt. Die ersten drei »Sections« unterscheiden sich
nicht wesentlich in beiden Entwürfen und sind (Seite 439--464) nach dem zweiten
Entwurf abgedruckt. Die »Quatrième Section« dagegen ist in beiden Entwürfen
gänzlich verschieden und darum nach beiden abgedruckt; im ersten Entwurf bricht
sie inmitten eines Satzes ab. Bei den Manuscripten fand sich auf einem Zettel
folgende »L[\textsc{isting}] 1855 Aug. 18« unterzeichnete Bemerkung:
»Diese offenbar ganz druckfertige Abhandlung, welche sich in dem \((3+4)\)ten Bande
von \textsc{Crelles} Journal vorfand, scheint in's Jahr 1806 (spätestens) gesetzt
werden [zu] müssen, insofern die in der »Quatrième Section« enthaltene
Entwickelungsmethode nach \textsc{Gauss}' mündlichen Äusserungen früher als die von
\textsc{Fourier} gegebene vom Dec. 1806 niedergeschrieben war«, mit dem späteren Zusatz:
»\textls[120]{Jedoch} stellt die Stelle Art. 20 »pendant les années 1803 \ldots{} 1816«
die Zeit der Abfassung nach dem letztgenannten Jahre. Noch wäre nicht ohne Interesse,
dem Ursprung der zu Ende Art. 3 angeführten Constanten nachzuspüren.«

\par\noindent\hspace*{\parindent}Aus dem Briefwechsel geht aber hervor, dass jedenfalls der erste
Entwurf etwa 1815 zu setzen ist, der zweite, der den von \textsc{Listing} erwähnten
Gegenstand behandelt, also noch später; \textsc{Gauss} mündliche Äusserungen können sich
nur darauf beziehen, dass er diese Untersuchungen überhaupt schon gemacht,
eventuell an anderer Stelle aufgezeichnet hatte. Von befreundeter Seite erhielt
ich einige interessante Mittheilungen über den \textsc{Gauss}schen Convergenzbeweis,
von denen ich hier nur erwähnen kann, dass \textsc{Poissons} analoger Beweis bereits
1815 im Bulletin der Société philomatique p. 90 im Auszug erschienen ist.
Es wäre nicht unmöglich, dass \textsc{Gauss} diesen Auszug bei der Abfassung des zweiten
Entwurfs gekannt hat und vielleicht gerade dadurch zum Niederschreiben des von ihm
früher gefundenen Beweises veranlasst wurde. \textsc{Gauss} scheint, wie schon erwähnt,
die Ausarbeitung der »Exposition« in der Absicht unternommen zu haben, sie für den
von der Pariser Akademie auf die Störungen der Pallas ausgesetzten Preis
einzusenden, dessen Vertheilung schliesslich bis zum Jahr 1816 hinausgeschoben
worden war (vgl. auch den Brief an \textsc{Olbers} vom 8. Januar 1816, S. 427).
\endgroup

\begingroup
\fancyhead[L]{\small BEMERKUNGEN}
\GaussNewcommand{\headrulewidth}{0pt}
\par\noindent\hspace*{\parindent}Zu [III.]--[IV.]: Die Rechnungen zu den speciellen Störungen finden sich
zum grössten Theil auf Blättern, zum kleinern in Handbüchern. Der gesamte Text
und zum Theil auch die Zahlen haben ergänzt werden müssen. Den Originalen sind
entnommen: S. 473--474 die Formeln, die sich auf den zur zweiten
\par\smallskip\noindent\hfill 76\textsuperscript{*}\par
\noindent\SourceLeaf{610}Rechnung der speciellen Störungen gehörigen Blättern finden,
S. 475--482 mit wenigen Ausnahmen die Zahlen, die theils auf Blättern, theils in
zwei Handbüchern (B\,c und B\,d) verstreut stehen und theilweise ergänzt wurden.
Die Zahlen der zweiten Rechnung, Seite 483--488 finden sich ohne Text,
aber zusammenhängend, auf einem Convolut von Blättern.

\par\noindent\hspace*{\parindent}Zu [V.]: Die Notizen [1.]--[3.] und [5.] haben vollständig frei bearbeitet
werden müssen, da im Nachlass gar keine Angabe über die Rechnungsmethode vorhanden
ist, sondern nur die Blätter mit den Rechnungen, nach deren Entzifferung erst die
Methode klargelegt werden konnte. Der Herausgeber wurde hiebei unterstützt durch
einzelne Vorarbeiten von \textsc{Schering} und \textsc{Schur}, welche bereits einige Blätter
entziffert und die Bedeutung einiger Zahlen angegeben hatten. Aus einigen
Aufzeichnungen \textsc{Scherings} liess sich auch erkennen, dass dieser sich vielleicht
den grössten Theil der Rechnungen klargelegt hatte; leider waren aber diese
Aufzeichnungen zu unvollständig, um bei der Bearbeitung benutzt werden zu können.
Das Rechnungsbeispiel [4.], das in einem Handbuch steht und mit nur unwesentlichen
Änderungen abgedruckt ist, diente als Anhaltspunkt. Die Bearbeitung ist so gehalten,
dass sie sich an die »Theoria interpolationis« Bd. III S. 265, anschliesst, da
dieses wahrscheinlich der von \textsc{Gauss} zunächst eingeschlagene Weg ist.
Die interessante Untersuchung in der »Quatrième Section« der »Exposition«, S. 465
kommt also hier garnicht zur Geltung. Ihr Zusammenhang mit der numerischen
Rechnung liegt aber auf der Hand, wenn die Integrationen zur Bestimmung der
Coefficienten der Reihen durch mechanische Quadratur ausgeführt werden.

\par\noindent\hspace*{\parindent}Von den numerischen Werthen der Notiz [6.] wurden die der Seiten 507--508
nach langem Suchen in einem Heftchen Schedae (A\,n) gefunden, die der Seiten 509--513
stehen auf einzelnen Blättern; sie mussten mehrfach ergänzt werden; in den Tafeln
für \(T\), \(V\), \(W\), S. 509--511 fehlen einige Werthe, auf deren Ergänzung verzichtet wurde.
Die Berechnung der Störungen selbst, Notiz [7.]--[12.], und die Vergleichung mit
den Oppositionen, Notiz [13.], stehen auf einzelnen Blättern. Es wurde nur soviel
abgedruckt, wie nöthig erschien, um eine lückenlose Darstellung zu erhalten.

\par\noindent\hspace*{\parindent}Auf einem der Blätter, welche die Integration der Störungen der Epoche
\(\varepsilon\) enthalten, findet sich folgende kleine Rechnung, wobei die erste der
angegebenen Zahlen die mittlere Bewegung der Pallas ist:
\begingroup
\GaussNewcommand{\BNoteJ}{\text{\mdseries\GaussWasy{88}}}
\GaussNewcommand{\BNoteP}{\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}}
\[
\begin{gathered}
\mathit{769\overset{\prime\prime}{,}202079}\\[3pt]
\textit{das 7-fache}=\mathit{5384\overset{\prime\prime}{,}414553}\\[3pt]
\underline{\mathit{18}\ \textit{m.\,m.}\ \BNoteJ=\mathit{5384{,}392272}}\\[3pt]
\mathit{18}\BNoteJ-\mathit{7}\BNoteP=-\mathit{0{,}022281}\\[3pt]
\BNoteJ\ \textit{sid. in una die}\ \mathit{299\overset{\prime\prime}{,}132904}.
\end{gathered}
\]
\endgroup
\par\noindent Es scheint dies das Einzige zu sein, was auf den ersten Schritt der
\textsc{Gauss}schen Entdeckung der Rationalität beider Umlaufszeiten hinweist; daraus
lässt sich aber weiter nichts schliessen, als dass er eben die Grösse \(18n'-7n\)
als äusserst klein gefunden hatte.

\par\noindent\hspace*{\parindent}Die Werthe der Pallaselemente, die zum Grunde liegen, S. 508, hat
\textsc{Gauss} im Laufe der Rechnung zum Theil etwas verändert angenommen, so hat er
z. B. bei den Integrationen \(\tilde\omega-\AscendingNode=308^0\ 29'\ 23''\).
Einige kleinere Rechenfehler sind verbessert, eine Controlle der Rechnung ist
aber wegen der ungeheuren damit verbundenen Arbeit nicht vorgenommen worden.
\textsc{Gauss} scheint diese erste Rechnung der allgemeinen Störungen mit geringerer
Sorgfalt ausgeführt zu haben.
\clearpage
\endgroup

\clearpage
\begingroup
\fancyhead[L]{\small BEMERKUNGEN}
\GaussNewcommand{\headrulewidth}{0pt}
\begingroup
\GaussNewcommand{\BJournalDay}[1]{{\upshape#1}}
\par\noindent\hspace*{\parindent}Zu [VI.]: Im April 1812 begann \textsc{Gauss} die zweite Rechnung der
allgemeinen Störungen; über den Umfang der einzelnen Rechnungen und die dazu
gebrauchte Zeit hat \textsc{Gauss} die folgenden Tagebuchartigen Notizen auf einem
Zettel geführt, welche, ihres speciellen Interesses wegen, möglichst getreu nach
dem Originale mit Fortlassung nur weniger Zahlen hier abgedruckt sind; die Zeichen
\BJournalDay{☾}, \BJournalDay{♂}, \BJournalDay{☿}, \BJournalDay{♃},
\BJournalDay{♀}, \BJournalDay{♄}, \BJournalDay{☉} be\SourceLeaf{611}deuten, wie üblich, die
Wochentage Montag, Dienstag etc.; durch sie war es möglich, das Jahr zweifellos
festzustellen; die Angaben »fertig Aug. 15« etc. geben nicht das Datum der
wirklichen Vollendung an, sondern den Zeitpunkt, bis zu welchem nach
Vorausberechnung jedesmal der Abschluss der Entwickelung der Störungsfunction
zu erwarten war.

\begin{center}\textit{Journal über die Rechnungen an den Pallasstörungen.}\end{center}
\begingroup\small\itshape
\noindent [1812]
\begin{center}
\begin{tabular}{@{}cll@{}}
\BJournalDay{☉}&April 5.&Präparation der Jupitersörter\\
\BJournalDay{☿}&April 8.&Präparation der Pallasörter\\
\BJournalDay{♃}&April 9.&Tableau für \(\mathit{240}^0\)\\
\multicolumn{3}{@{}l@{}}{\(\left.\begin{array}{cl}
\text{\BJournalDay{♄}}&\textit{April 11.}\\
\text{\BJournalDay{☉}}&\textit{April 12.}\\
\text{\BJournalDay{☾}}&\textit{April 13.}
\end{array}\right\}\ \textit{Interpolation für}\ T,\ V,\ W\)}\\
\BJournalDay{♂}&April 14.&Tableau für \(\mathit{255}^0\)\\
\multicolumn{3}{@{}l@{}}{\(\left.\begin{array}{cl}
\text{\BJournalDay{☿}}&\textit{April 15.}\\
\text{\BJournalDay{♃}}&\textit{April 16.}\\
\text{\BJournalDay{♀}}&\textit{April 17.}
\end{array}\right\}\ \textit{Interpolation für}\ T,\ V,\ W\)}\\
\BJournalDay{♄}&April 18.&\begin{tabular}[t]{@{}l@{}}Für die 22 übrigen Tableaus das\\\quad Netz gezogen.\end{tabular}\\
\BJournalDay{☉}&April 19.&\begin{tabular}[t]{@{}l@{}}Für dieselben die Winkelargumente.\\\quad 6336 Z[iffern].\end{tabular}
\end{tabular}
\end{center}
\noindent\BJournalDay{☾} April 20.—\BJournalDay{☉} April 26.\nobreak\hspace{.2em}\mbox{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}\hfill 12672 Z.\par
\noindent\BJournalDay{☾} April 27.\nobreak\hspace{.2em}\mbox{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}\hfill 1728 Z.\par
\noindent\BJournalDay{♂} April 28.\nobreak\hspace{.2em}\mbox{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}\hfill 2592 Zif.\par
\noindent\BJournalDay{☿} April 29.\nobreak\hspace{.2em}\mbox{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}\hfill 3168 Zif.\par
\noindent\BJournalDay{♃} April 30.\nobreak\hspace{.2em}\mbox{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}\hfill 2592\par
\[
\underbrace{
}_{\textstyle\textit{67536 [Ziffern] in 26 Tagen}}
\]
\begin{center}2598\qquad in 1 Tage\par\smallskip\rule{.25\linewidth}{.3pt}\end{center}
\noindent Das Ganze wird betragen:
\begin{center}
%
\end{center}
\noindent\hangindent=4em\hangafter=1 Jul. 20. Der Erste Anfang mit Störung des Logarithmen der halben grossen Axe.\par
\begin{center}
Diese vollendet Aug. 10. \BJournalDay{☾}\par
In 21 Tagen\qquad 51040 Ziffern\par\smallskip
\rule{.25\linewidth}{.3pt}\par\smallskip
Knoten, Neigung und Excentricität vollendet den\par
25. Novemb. \BJournalDay{☿}\par
107 Tage circa 140000 Ziffern.
\end{center}
\endgroup
\clearpage
\endgroup

\clearpage
\begingroup
\fancyhead[L]{\small BEMERKUNGEN}
\GaussNewcommand{\headrulewidth}{0pt}
\begingroup
\GaussNewcommand{\BVIJ}{\text{\mdseries\GaussWasy{88}}}
\GaussNewcommand{\BVIP}{\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}}
\GaussNewcommand{\BVIsin}{\mathop{\mathit{sin}}}
\par\noindent\hspace*{\parindent}Wirklich vollendet wurde die ganze Rechnung im Juli 1813; s. Brief an
\textsc{Olbers} S. 422.

\par\noindent\hspace*{\parindent}Die Seite 529 abgedruckten Elementensysteme, sowie die Berechnung der
Lage der Bahnen gegen einander stehen im Handbuch Bc, ebenso wie die »Präparation
der Jupiters- und Pallasörter«, d. h. die ebenfalls S. 529 erwähnte Berechnung
der Coordinaten \(r\), \(v\); \(r'\), \(w'\), \(\beta'\), \(v'\).
Die weitere Rechnung ist vollständig auf einer grossen Zahl einzelner Blätter
ausgeführt, denen die Zahlen der Tafeln Seite 530--541, sowie die der
Rechnungsbeispiele für das Argument \(5M'-2M\), Seite 542, 545, 548, 550, 552
entnommen sind. Die schliesslichen Resultate für die Störungen, Seite 543--545,
546--547, 548--549, 550--552 (nur \(\delta\log a\)), 553--554, 555--556,
stehen wieder in dem erwähnten Handbuch; nur die Coefficienten von
\(\delta\int n\,\mathrm{d}t\) haben aus Blättern entnommen werden müssen.
Bei dem Ausdruck für \(\delta\tilde\omega\), Seite 547, sind leider aus Versehen
einige Glieder vergessen worden, die darum hier noch angeführt werden sollen, nemlich:
\[

\]

\par\noindent\hspace*{\parindent}Die numerischen Werthe von Notiz [9.], S. 557, stehen auf den einzelnen
Blättern zwischen den Integrationen für die übrigen Gleichungen; zum Theil
mussten sie ergänzt werden.

\par\noindent\hspace*{\parindent}Besonderes Interesse wird die Notiz [10.] beanspruchen; sie ist aus
einigen ganz kurzen Notizen auf zwei unscheinbaren Zettelchen zusammengestellt,
von denen der eine aus einem Convolut von losen Zetteln
\SourceLeaf{614}stammt, die nach \textsc{Gauss}' Tode sich in seinem Papierkorb vorgefunden haben sollen.
Wenn auch das Aussehen dieses Zettels eine derartige Herkunft wahrscheinlich
macht, so ist doch mit Rücksicht auf den Inhalt kaum anzunehmen, dass er kurz
vor \textsc{Gauss}' Tode in den Papierkorb geworfen wurde; bei den wiederholten
Durchsichten des Nachlasses hat es sich naturgemäss nicht ganz vermeiden lassen,
dass die ursprüngliche Ordnung der einzelnen aufgefundenen Zettel verändert wurde.
Aus welcher Zeit die beiden Zettel stammen, dürfte kaum sicher festzustellen
sein; nach Ausweis des vorstehend abgedruckten »Journal über die Rechnungen an
den Pallasstörungen« konnte \textsc{Gauss} erst in der Zeit zwischen dem 20. Juli
und 10. August 1812 zur Kenntnis des numerischen Werths des Coefficienten
\(\alpha\) (S. 558) gelangt sein, also nach Verfassung des Briefes an
\textsc{Bessel}, S. 422, aber vor Abfassung des Passus in der »Exposition«, S. 472.
Für die Annahme einer spätern Entstehungszeit beider Zettel spricht vielleicht
der Umstand, dass \textsc{Gauss} bei Entnahme der numerischen Werthe aus seinen
frühern Rechnungen ein Versehen begangen hat, indem er die Constante \(A\)
unrichtig ansetzte, nemlich
\[
A=198^0\,39'\,8'',
\]
\noindent womit er findet
\[
\begin{aligned}
U&=324^0\,15'\,57''\\
\log C&=4{,}26300
\end{aligned}
\]
\noindent und für die Periode
\[
1026{,}17\ \text{Pallasumläufe}=399{,}07\ \text{Jupitersumläufe}.
\]

\par\noindent\hspace*{\parindent}Die Grenzen, zwischen denen \(n\) und \(u\) oscilliren (S. 559), hat
\textsc{Gauss} nicht berechnet, mit dem obigen Werthe von \(A\) würde folgen:
\[
\begin{array}{ccccc@{\ }l}
\text{für}&\text{die}&\text{Grenzen}&\text{von}&n:&\dfrac{18}{7}n'\pm0\overset{\prime\prime}{,}07219\\[3pt]
\text{»}&\text{»}&\text{»}&\text{»}&u:&\pm37^0\,35'.
\end{array}
\]
\noindent Beim Abdruck sind die verbesserten Werthe eingesetzt worden. Der Unterschied
ist recht beträchtlich; man muss aber bedenken, dass das ganze Resultat sehr
precär ist, weil der Wert von \(\mu\) und damit der von \(C\) sehr unsicher zu bestimmen ist.

\par\noindent\hspace*{\parindent}In den Originalen befinden sich nur die Gleichungen Seite 558, Zeile 4,
6, 14 von oben und 8, 6, 5, 4, 3 von unten, Seite 559, Zeile 5, sowie die numerischen
Werthe von \(\alpha\), \(A\), \(18\BVIJ-7\BVIP\), \(U\), \(14\alpha\), \(\mu\)
und die Notiz »\textit{1026,17 Pallasumläufe, 399,07 Jupitersumläufe}«.

\par\noindent\hspace*{\parindent}Die Untersuchungen über die Berechnung der Argumente mit Berücksichtigung
der grossen Gleichung, Notiz [11.], finden sich grösstentheils auf Blättern,
sonst im Handbuch Bc; den Blättern sind jedoch nur die Ausdrücke \(\mathrm{f}(u)\)
und \(\mathrm{F}(u)\), Seite 559, und dem Handbuche die beiden Relationen 1) und 3)
entnommen. Die Bearbeitung musste auch hier sehr frei gehalten werden, da aus den
verschiedenen vorhandenen Rechnungen nicht ersichtlich ist, welche Methode
\textsc{Gauss} schliesslich als zweckmässigste angesehen haben mochte. Die ausführliche
Hülfstafel, die Seite 560 erwähnt ist, steht im Handbuch Bc; ihr Abdruck erschien
unnöthig. Die numerischen Werthe zur Vergleichung mit den Oppositionen Seite 560
stehen ebenfalls verstreut im Handbuch Bc; die Störungsbeträge sind hier nach den
oben erwähnten Manipeln berechnet, wobei \textsc{Gauss} von \textsc{Wachter} unterstützt
wurde. Es finden sich aber nur die Rechnungen für die vier S. 560 behandelten Elemente vor.

\par\noindent\hspace*{\parindent}Die Notiz [12.], Seite 561 infolge eines Versehens mit [11.] bezeichnet,
enthält die Vergleichung mit den ersten neun Oppositionen, die \textsc{Gauss} in
seinem Brief an \textsc{Bessel} vom 21. März 1843 (S. 438) erwähnt; auch sie ist auf
Blättern ausgeführt, denen nur die Zahlen entnommen werden konnten; auf diesen
Blättern hat \textsc{Gauss} später noch einige Zahlen hinzugefügt, die sich auf
die zehnte Opposition beziehen. Ausser
\SourceLeaf{615}diesen hier abgedruckten finden sich, wie bereits Eingangs dieser Bemerkungen
erwähnt, noch sehr viele weitere Vergleichungen, auch mit spätern Oppositionen.
\par
\endgroup
\clearpage
\endgroup

\clearpage
\begingroup
\fancyhead[L]{\small BEMERKUNGEN}
\GaussNewcommand{\headrulewidth}{0pt}
\par\noindent\hspace*{\parindent}Zu [VII.]: Die Briefstellen sind nach den Originalen abgedruckt, während
Notiz [2.] gänzlich vom Bearbeiter herrührt. Die ungeheuer umfangreichen
Rechnungen zu diesen Tafeln (vgl. S. 429), sowie die fertige Tafel selbst, bilden
ein Convolut von wohlgeordneten Blättern; viele von ihnen sind nicht von
\textsc{Gauss}' Hand, sondern rühren von \textsc{Encke} und \textsc{Westphal} her.

\par\noindent\hspace*{\parindent}Zu [VIII.]: Über die Störungen der Pallas durch Saturn befindet sich im
Nachlass nichts von \textsc{Gauss}' Hand, sondern nur die Originalbriefe von
\textsc{Nicolai} an \textsc{Gauss}, sowie einige Blätter von \textsc{Nicolai}s Hand;
aus den letztern stammen die Gleichungen 1) und 2) der Notiz [1.], während der
übrige Inhalt dieser Notiz ergänzt wurde. Die in Frage kommenden Briefstellen
sind in Notiz [2.]--[6.] abgedruckt; die Resultate für die Störungen stehen auf
einzelnen Blättern, die ursprünglich den \textsc{Nicolai}schen Briefen beigelegen
haben, jetzt aber im Nachlass den Kapseln mit den Pallasstörungen eingeordnet sind.
Übrigens sind diese Resultate in etwas anderer Ordnung abgedruckt, als sie auf
den Originalblättern stehen; dort sind sie in Manipel geordnet, während für den
Abdruck ihre ursprüngliche natürliche Reihefolge gewählt ist.

\par\noindent\hspace*{\parindent}Die ganze Rechnung dieser Störungen ist in \textsc{Nicolai}s Nachlass
auf der Grossherzoglichen Sternwarte zu Heidelberg erhalten und Herr
\textsc{Valentiner} hat die Freundlichkeit gehabt, sie dem Unterzeichneten zur
Einsicht zu überlassen. Sie trägt die Unterschrift: »Geendigt den
20\textsuperscript{ten} April 1814.« Vielleicht dürfen wir ihre etwas detaillirtere
Veröffentlichung, die in \textsc{Gauss}' Werken wohl nicht angebracht gewesen wäre,
noch von anderer Seite erhoffen. Übrigens hat \textsc{Nicolai} zwei Rechnungen der
Saturnstörungen ausgeführt, von denen die erste sich nur auf die Hauptgleichungen
bezog; ihre Resultate sind ebenfalls im Nachlass vorhanden. Die entsprechenden
Briefe von \textsc{Gauss} an \textsc{Nicolai} scheinen verloren zu sein; wenigstens
theilte mir Herr \textsc{Valentiner} mit, dass in \textsc{Nicolai}s Nachlass sich nur
eine Reihe von Briefen von \textsc{Gauss} aus späterer Zeit (von 1819 ab) vorfindet,
die Herr \textsc{Valentiner} übrigens herausgegeben hat (Briefe von C. F.
\textsc{Gauss} an B. \textsc{Nicolai}, Karlsruhe 1877). Die Briefe von \textsc{Nicolai}
an \textsc{Gauss} scheinen vollzählig erhalten zu sein, sind aber bisher nicht
veröffentlicht worden.

\par\noindent\hspace*{\parindent}Zu [IX.]: Die Formeln und Zahlen der Notiz [1.] finden sich theils im
Handbuch Bc, theils auf Blättern, theils in einem »Astronomische Rechnungen;
Angefangen im März 1814« betitelten Heft, das sonst andere Gegenstände enthält
und darum im Nachlass unter »Beobachtungen und Rechnungen« eingereiht ist.
Die Zahlen der Notizen [2.]--[3.] sind den von \textsc{Gauss} auf einzelnen Blättern
geführten Rechnungen entnommen, welche unvollendet geblieben sind. Die Notiz [4.]
stammt vom Bearbeiter; [5.]--[6.] aus dem erwähnten Heft »Astronomische Rechnungen«,
einzelne Relationen der Notiz [5.] auch von einem einzelnen Blatt; [7.] endlich
aus dem Handbuch Be, wo auf den abgedruckten Text noch ein Rechnungsbeispiel
(für \(M=165^0\)) folgt.

\par\noindent\hspace*{\parindent}Die Notizen [4.]--[7.] betreffen, wie man sieht, einen sehr interessanten
Kunstgriff für die Entwickelung der Störungsfunction, den \textsc{Gauss} aber
schliesslich doch nicht weiter angewandt hat, weil eine wesentliche Ersparniss
im numerischen Rechnen damit nicht erreicht zu werden scheint. Nach dieser
Methode hat \textsc{Gauss} ausser den abgedruckten Werthen für \(M=30^0\) nur noch
die für \(M=15^0\) und \(45^0\) berechnet.

\medskip
\par\noindent\hspace*{\parindent}Man sieht, dass \textsc{Gauss} das gewaltige Problem der Berechnung der
Pallasstörungen innerhalb der Genauigkeitsgrenze der Beobachtungen, an das auch
heute noch der Astronom sich nicht gern heranwagen möchte, fast ganz zu Ende
geführt hat; es fehlen nur einige wenige Störungsgleichungen für den Mars.
Um so mehr zu bedauern war es, dass bis auf den heutigen Tag diese Arbeit
unbekannt geblieben ist, und wie aus den letzten der abgedruckten Briefstellen
hervorgeht, hat \textsc{Gauss} selbst dies auch lebhaft gefühlt.

\par\noindent\hspace*{\parindent}Sehr auffallend ist, dass \textsc{Gauss} in seinem wissenschaftlichen
Tagebuch (oder Notizenjournal, wie er es selbst nennt), das von Herrn
F. \textsc{Klein} in der »Festschrift zur Feier des 150jährigen Bestehens der K. Ge%
\SourceLeaf{616}sellschaft der Wissenschaften zu Göttingen«, 1901 herausgegeben
worden ist, dieser seiner Untersuchung nicht ein einziges Mal Erwähnung thut.
Über die Jahre 1802--1804 steht im Tagebuch die Bemerkung: »\textit{Annis
insequentibus 1802, 1803, 1804 occupationes astronomicae maximam otii partem
abstulerunt, calculi imprimis circa planetarum novorum theoriam instituti.
Unde evenit, quod hisce annis catalogus hicce neglectus est} \mbox{.\ .\ .\ .\ .\ .\ .}«
In diese Jahre fallen \textsc{Gauss}' Arbeiten über das Zweikörperproblem
(Vorbereitung der Theoria motus) und über die Störungen der Ceres. Merkwürdig
ist es aber doch, dass \textsc{Gauss}' Beschäftigung mit astronomischen Rechnungen
stets eine Unterbrechung in der Führung des Tagebuchs hervorrief. Denn auch
im Jahre 1810, als \textsc{Gauss} begann, sich mit der Pallas zu beschäftigen,
beginnt eine grosse Lücke. Am 29. Februar 1812 schreibt er dann: »\textit{Catalogum
praecedentem per fata iniqua iterum interruptum initio anni 1812 resumimus}
\mbox{.\ .\ .\ .\ .}« Er erwähnt dann die Wiederauffindung des »zweiten« Beweises
des Fundamentalsatzes der Algebra, den er im November 1811 gefunden, dann
aber zum Theil wieder aus dem Gedächtniss verloren hatte, da er nichts
aufgezeichnet hatte. Zwischen dieser und der nächsten Notiz vom 26. September
1812, welche sich auf die Anziehung eines Ellipsoides bezieht, liegt die
Entdeckung der Rationalität der mittlern Bewegungen von Pallas und Jupiter;
auch über sie schweigt das Tagebuch vollständig.

\par\noindent\hspace*{\parindent}Dass die \textsc{Gauss}schen Untersuchungen über die Störungen der Pallas
noch heut ein werthvolles Material bilden, liegt auf der Hand; die Reduction
der Störungsausdrücke auf die heutige Epoche möchte man wohl als höchst
wünschenswerth bezeichnen.
\par\nobreak\noindent\hfill\textsc{Brendel}.\par
\nobreak\vspace{3pt}\noindent\makebox[\linewidth]{\rule{.24\linewidth}{.4pt}}\par
\clearpage
\endgroup

\clearpage
\begingroup
\fancyhead[L]{\small THEORIE DER BEWEGUNG DES MONDES.}
\GaussNewcommand{\headrulewidth}{0pt}
\clearpage
\pdfbookmark[0]{Theorie der Bewegung des Mondes}{orig-div-617-0}\hypertarget{orig-div-617-0}{}\zlabel{orig-div-617-0}\SourceLeaf{617}
\begin{center}
\vspace*{.15\textheight}
{\Large\bfseries THEORIE DER BEWEGUNG DES MONDES.\par}
\end{center}
\vspace{.28\textheight}
\par\noindent\hfill 77\textsuperscript{*}\par

\clearpage
\SourceLeaf{619}
\begin{center}
{\large NACHLASS.\par}
\bigskip
{\Large\bfseries THEORIE DER BEWEGUNG DES MONDES.\par}
\bigskip
ERSTER ABSCHNITT.
\medskip

\textit{Fundamentalgleichungen für die Bewegung des Mondes.}
\bigskip

{\large Vorerinnerung.\par}
\end{center}

\par\noindent\hspace*{\parindent}Von den Kräften, die auf die Bewegung des Mondes Einfluss haben, betrachten
wir hier nur die Anziehungskräfte der Erde, der Sonne und des Mondes, welche
wir als in den Schwerpunkten dieser Weltkörper vereinigt ansehen. In der
That sind die Wirkungen der übrigen Planeten so ausserordentlich klein, dass
sie auch den allerfeinsten Beobachtungen gänzlich entgehen; die sphäroidische
Gestalt der Erde, wodurch die letztere Voraussetzung modificirt wird, bringt
auch nur ein Paar Gleichungen von wenigen Secunden hervor. Zudem ist es
nicht schwer, auch von diesen Umständen Rechnung zu tragen, sobald die
Bewegung des Mondes einmal ohne dieselben erörtert ist.

\par\noindent\hspace*{\parindent}Wir werden ausserdem die Bewegung der Erde um die Sonne als elliptisch
annehmen, und die Störungen derselben, durch den Mond und die Planeten, bei
Seite setzen. Wir betrachten mithin auch die Bahn der Erde um die Sonne als
in einer unveränderlichen (d. i. sich selbst beständig parallel bleibenden)
Ebene, und vernachlässigen sowohl das allmähliche Déplacement
\SourceLeaf{620}dieser Ebene selbst, welches die Einwirkung der Planeten hervorbringt,
als die periodischen Ausbeugungen der Erde von derselben, die eine Folge der
Perturbationen der Planeten und des Mondes zugleich sind. Denn alle diese
Umstände erzeugen in der Bewegung des Mondes um die Erde Modificationen, die
für sich unmerklich sind, und ganz füglich einer eignen Untersuchung
aufgespart werden können.

\par\noindent\hspace*{\parindent}Zur Aufsuchung der Fundamentalgleichungen beziehen wir zuvörderst die
Örter des Mondes, der Erde und der Sonne im Weltraum auf drei unveränderliche
Ebenen, die sich in einem ganz willkürlichen oder vielmehr unbestimmt
bleibenden Punkte des Weltraumes unter rechten Winkeln schneiden. Die eine
dieser Ebenen legen wir der Ekliptik parallel und bezeichnen die Entfernungen
des Mondes, der Erde und der Sonne von derselben zu jeder Zeit \(t\) durch
\(z,z',z''\) resp.; diese Abstände betrachten wir als positiv auf der Seite, wo
der Nordpol der Ekliptik liegt, als negativ auf der entgegengesetzten. Die
zweite Ebene legen wir senkrecht auf die vorige, so, dass die
Durchschnittslinie durch den Punkt der Himmelskugel geht, wo der Frühlingspunkt
zu irgend einer bestimmten Zeit \(T\) ist; die Abstände des Mondes, der Erde und
der Sonne von dieser Ebene, positiv auf der Seite genommen, wo der
Sommersonnenwendepunkt liegt, bezeichnen wir mit \(y,y',y''\). Endlich wird die
dritte Ebene senkrecht auf die beiden vorigen sein, und ihre Durchschnittslinie
mit der Erstern durch den Sommersonnenwendepunkt gehen; die Abstände des
Mondes, der Erde und der Sonne von derselben sehen wir auf der Seite des
Frühlingsnachtgleichepunkts als positiv, auf der entgegengesetzten als negativ
an und heissen sie \(x,x',x''\).

\par\noindent\hspace*{\parindent}Nennen wir nunmehr die Abstände der Erde von der Sonne, des Mondes von der
Sonne, des Mondes von der Erde resp. \(R,R',R''\), und die Massen des Mondes, der
Erde und der Sonne resp. \(m,m',m''\), so geben die bekannten Grundsätze der
Dynamik folgende sechs Fundamentalgleichungen
\[
\begin{aligned}
0&=\frac{\mathrm{dd}x}{\mathrm{d}t^2}
  +\frac{m'(x-x')}{R''^3}+\frac{m''(x-x'')}{R'^3}\\[4pt]
0&=\frac{\mathrm{dd}y}{\mathrm{d}t^2}
  +\frac{m'(y-y')}{R''^3}+\frac{m''(x-x'')}{R'^3}\\[4pt]
0&=\frac{\mathrm{dd}z}{\mathrm{d}t^2}
  +\frac{m'(z-z')}{R''^3}+\frac{m''(z-z'')}{R'^3}
\end{aligned}
\]
\SourceLeaf{621}
\[
\begin{aligned}
0&=\frac{\mathrm{dd}x'}{\mathrm{d}t^2}
  +\frac{m(x'-x)}{R''^3}+\frac{m''(x'-x'')}{R^3}\\[4pt]
0&=\frac{\mathrm{dd}y'}{\mathrm{d}t^2}
  +\frac{m(y'-y)}{R''^3}+\frac{m''(y'-y'')}{R^3}\\[4pt]
0&=\frac{\mathrm{dd}z'}{\mathrm{d}t^2}
  +\frac{m(z'-z)}{R''^3}+\frac{m''(z'-z'')}{R^3}
  \mathpunct{\raisebox{.4ex}{.}}
\end{aligned}
\]
\clearpage
\endgroup

\clearpage
\begingroup
\fancyhead[L]{\small THEORIE DER BEWEGUNG DES MONDES.}
\GaussNewcommand{\headrulewidth}{0pt}
\par\noindent Hieraus folgt
\[
\begin{aligned}
0&=\frac{\mathrm{dd}(x-x')}{\mathrm{d}t^2}
  +\frac{(m+m')(x-x')}{R''^3}\\
 &\qquad+m''\left\{\frac{x-x'}{R'^3}
  -(x''-x')\left(\frac{1}{R'^3}-\frac{1}{R^3}\right)\right\}\\[5pt]
0&=\frac{\mathrm{dd}(y-y')}{\mathrm{d}t^2}
  +\frac{(m+m')(y-y')}{R''^3}\\
 &\qquad+m''\left\{\frac{y-y'}{R'^3}
  -(y''-y')\left(\frac{1}{R'^3}-\frac{1}{R^3}\right)\right\}\\[5pt]
0&=\frac{\mathrm{dd}(z-z')}{\mathrm{d}t^2}
  +\frac{(m+m')(z-z')}{R''^3}\\
 &\qquad+m''\left\{\frac{z-z'}{R'^3}
  -(z''-z')\left(\frac{1}{R'^3}-\frac{1}{R^3}\right)\right\}
  \mathpunct{\raisebox{.4ex}{.}}
\end{aligned}
\]

\par\noindent\hspace*{\parindent}Endlich bezeichnen wir Länge des Mondes und der Sonne, vom Mittelpunkt
der Erde gesehen und vom Frühlingsnachtgleichepunkt zur Zeit \(T\)
gezählt, durch \(v\), \(V\), Breite des Mondes durch \(\beta\), und setzen
\(\operatorname{tang}\beta=\theta\), \(R''\cos\beta=r\), \(\frac{1}{r}=p\). Aus
diesen Voraussetzungen folgt leicht
\[
\begin{array}{lll}
x-x'=r\cos v=\dfrac{\cos v}{p},&
y-y'=\dfrac{\sin v}{p},&z-z'=\dfrac{\theta}{p}\\[5pt]
x''-x'=R\cos V,&y''-y'=R\sin V,&
\end{array}
\]
\noindent\(z''-z'=0\) (weil wir die Breite der Sonne \(=0\) voraussetzen).

\par\noindent\hspace*{\parindent}Durch Substitution dieser Werthe in obigen Gleichungen erhalten wir
folgende neue:
\[
\begin{aligned}
0&=-\frac{\cos v\, .\,\mathrm{dd}p}{pp\,\mathrm{d}t^2}
  +\frac{2\cos v\, .\,\mathrm{d}p^2}{p^3\mathrm{d}t^2}
  +\frac{2\sin v\, .\,\mathrm{d}p\mathrm{d}v}{pp\,\mathrm{d}t^2}\\
 &\qquad-\frac{\sin v\, .\,\mathrm{dd}v}{p\,\mathrm{d}t^2}
  -\frac{\cos v\, .\,\mathrm{d}v^2}{p\,\mathrm{d}t^2}
  +\frac{(m+m')pp\cos v}{(1+\theta\theta)^{\frac{3}{2}}}\\
 &\qquad+m''\left\{\frac{\cos v}{pR'^3}
  -R\cos V\left(\frac{1}{R'^3}-\frac{1}{R^3}\right)\right\}\\[6pt]
0&=-\frac{\sin v\, .\,\mathrm{dd}p}{pp\,\mathrm{d}t^2}
  +\frac{2\sin v\, .\,\mathrm{d}p^2}{p^3\mathrm{d}t^2}
  -\frac{2\cos v\, .\,\mathrm{d}p\mathrm{d}v}{pp\,\mathrm{d}t^2}\\
 &\qquad+\frac{\cos v\, .\,\mathrm{dd}v}{p\,\mathrm{d}t^2}
  -\frac{\sin v\, .\,\mathrm{d}v^2}{p\,\mathrm{d}t^2}
  +\frac{(m+m')pp\sin v}{(1+\theta\theta)^{\frac{3}{2}}}\\
 &\qquad+m''\left\{\frac{\sin v}{pR'^3}
  -R\sin V\left(\frac{1}{R'^3}-\frac{1}{R^3}\right)\right\}\\[6pt]
0&=-\frac{\theta\mathrm{dd}p}{pp\,\mathrm{d}t^2}
  +\frac{2\theta\mathrm{d}p^2}{p^3\mathrm{d}t^2}
  -\frac{2\mathrm{d}p\mathrm{d}\theta}{pp\,\mathrm{d}t^2}
  +\frac{\mathrm{dd}\theta}{p\,\mathrm{d}t^2}\\
 &\qquad+\frac{(m+m')pp\theta}{(1+\theta\theta)^{\frac{3}{2}}}
  +\frac{m''\theta}{pR'^3}\mathpunct{\raisebox{.4ex}{.}}
\end{aligned}
\]

\par\noindent\hspace*{\parindent}Die Combination dieser Gleichungen gibt uns folgende:
\[
\begin{aligned}
0&=-\frac{\mathrm{dd}p}{\mathrm{d}t^2}
  +\frac{2\mathrm{d}p^2}{p\,\mathrm{d}t^2}
  -\frac{p\,\mathrm{d}v^2}{\mathrm{d}t^2}
  +\frac{(m+m')p^4}{(1+\theta\theta)^{\frac{3}{2}}}\\
 &\qquad+m''\left\{\frac{p}{R'^3}
  -Rpp\cos(v-V)\left(\frac{1}{R'^3}-\frac{1}{R^3}\right)\right\}
\end{aligned}
\]
\SourceLeaf{622}
\[
\begin{aligned}
0&=-\frac{2\mathrm{d}p\mathrm{d}v}{p\,\mathrm{d}t^2}
  +\frac{\mathrm{dd}v}{\mathrm{d}t^2}
  +m''Rp\sin(v-V)\left(\frac{1}{R'^3}-\frac{1}{R^3}\right)\\[5pt]
0&=\frac{\mathrm{dd}\theta}{\mathrm{d}t^2}
  +\frac{\theta\mathrm{d}v^2}{\mathrm{d}t^2}
  -\frac{2\mathrm{d}p\mathrm{d}\theta}{p\,\mathrm{d}t^2}\\
 &\qquad+m''\theta Rp\cos(v-V)\left(\frac{1}{R'^3}-\frac{1}{R^3}\right)
  \mathpunct{\raisebox{.4ex}{.}}
\end{aligned}
\]

\par\noindent Setzen wir hier wiederum
\(\dfrac{\mathrm{dd}p}{\mathrm{d}t^2}
 =\dfrac{\mathrm{d}v^2}{\mathrm{d}t^2}
 \left(\dfrac{\mathrm{dd}p}{\mathrm{d}v^2}
 -\dfrac{\mathrm{dd}t}{\mathrm{d}v^2}\dfrac{\mathrm{d}p}{\mathrm{d}t}\right)\),
\(\dfrac{\mathrm{dd}v}{\mathrm{d}t^2}
 =-\dfrac{\mathrm{d}v^3}{\mathrm{d}t^3}
 \dfrac{\mathrm{dd}t}{\mathrm{d}v^2}\),
\(\dfrac{\mathrm{dd}\theta}{\mathrm{d}t^2}
 =\dfrac{\mathrm{d}v^2}{\mathrm{d}t^2}
 \left(\dfrac{\mathrm{dd}\theta}{\mathrm{d}v^2}
 -\dfrac{\mathrm{dd}t}{\mathrm{d}v^2}\dfrac{\mathrm{d}\theta}{\mathrm{d}t}\right)\),
nach Gründen der Integralrechnung, und Kürze halber die mittlere Bewegung
des Mondes in der Länge \(=u\), und also
\(\dfrac{\mathrm{d}u}{\mathrm{d}t}=\mathit{Const.}\), [sowie]
\[
\begin{aligned}
m''\frac{\mathrm{d}t^2}{\mathrm{d}u^2}Rp
 \left(\frac{1}{R'^3}-\frac{1}{R^3}\right)\sin 2(v-V)&=\pi\\[5pt]
m''\frac{\mathrm{d}t^2}{\mathrm{d}u^2}Rp
 \left(\frac{1}{R'^3}-\frac{1}{R^3}\right)\cos 2(v-V)&=\omega\\[5pt]
\omega-m''\frac{\mathrm{d}t^2}{\mathrm{d}u^2}\frac{1}{R'^3}&=\psi,
\end{aligned}
\]
\noindent so werden unsere Gleichungen:
\[
\begin{aligned}
0&=\frac{\mathrm{dd}p}{\mathrm{d}v^2}
  -\frac{\mathrm{dd}u}{\mathrm{d}v^2}\frac{\mathrm{d}p}{\mathrm{d}u}
  -\frac{2\mathrm{d}p^2}{p\,\mathrm{d}v^2}+p\\
 &\qquad-\frac{p^4(m+m')}{(1+\theta\theta)^{\frac{3}{2}}}
  \frac{\mathrm{d}t^2}{\mathrm{d}u^2}\frac{\mathrm{d}u^2}{\mathrm{d}v^2}
  +p\psi\frac{\mathrm{d}u^2}{\mathrm{d}v^2}\\[5pt]
0&=\frac{2\mathrm{d}p}{p\,\mathrm{d}v}
  +\frac{\mathrm{dd}u}{\mathrm{d}v^2}\frac{\mathrm{d}v}{\mathrm{d}u}
  -\frac{\mathrm{d}u^2}{\mathrm{d}v^2}\pi\\[5pt]
0&=\frac{\mathrm{dd}\theta}{\mathrm{d}v^2}
  -\frac{\mathrm{dd}u}{\mathrm{d}v^2}\frac{\mathrm{d}\theta}{\mathrm{d}u}
  -\frac{2\mathrm{d}p\mathrm{d}\theta}{p\,\mathrm{d}v^2}
  +\theta+\theta\frac{\mathrm{d}u^2}{\mathrm{d}v^2}\omega.
\end{aligned}
\]

\par\noindent Schaffen wir endlich aus der ersten und dritten Gleichung, mit Hülfe der
zweiten, \(\dfrac{\mathrm{dd}u}{\mathrm{d}v^2}\) weg, so ergeben sich folgende drei
\textls[100]{Fundamentalgleichungen}:
\[
\begin{aligned}
\mathrm{I.}\qquad0&=\frac{\mathrm{dd}p}{\mathrm{d}v^2}+p
 -p^4\frac{\mathrm{d}u^2}{\mathrm{d}v^2}
 \left\{\frac{(m+m')}{(1+\theta\theta)^{\frac{3}{2}}}
 \frac{\mathrm{d}t^2}{\mathrm{d}u^2}\right.\\
 &\hspace{9em}\left.-\frac{\psi}{p^3}
 +\frac{\mathrm{d}p}{p^4\mathrm{d}v}\pi\right\}\\[6pt]
\mathrm{II.}\qquad0&=\frac{\mathrm{dd}u}{\mathrm{d}v^2}\frac{\mathrm{d}v}{\mathrm{d}u}
 +\frac{2\mathrm{d}p}{p\,\mathrm{d}v}
 -\frac{\mathrm{d}u^2}{\mathrm{d}v^2}\pi\\[6pt]
\mathrm{III.}\qquad0&=\frac{\mathrm{dd}\theta}{\mathrm{d}v^2}+\theta
 +\left(\theta\omega-\frac{\mathrm{d}\theta}{\mathrm{d}v}\pi\right)
 \frac{\mathrm{d}u^2}{\mathrm{d}v^2}\mathpunct{\raisebox{.4ex}{.}}
\end{aligned}
\]
\begin{center}\rule{.9in}{.35pt}\end{center}
\clearpage
\endgroup

\clearpage
\begingroup
\fancyhead[L]{\small THEORIE DER BEWEGUNG DES MONDES.}
\GaussNewcommand{\headrulewidth}{0pt}
\SourceLeaf{623}
\section*{ZWEITER ABSCHNITT.}
\begin{center}
\itshape Integration der Fundamentalgleichungen, mit Beiseitesetzung der
Störungskräfte der Sonne.
\end{center}

\par\noindent\hspace*{\parindent}\textls[120]{Lehrsatz aus der Integralrechnung:}

\par\noindent\hspace*{\parindent}Das Integral der Differentialgleichung des zweiten Grades
\[
0=\frac{\mathrm{dd}w}{\mathrm{d}v^2}+\alpha\alpha w+Z,
\]
\noindent wo \(Z\) eine Function von \(v\) und \(\alpha\alpha\) eine beständige
positive Grösse bedeutet, ist
\[
\begin{aligned}
\alpha w&=\cos\alpha v\int\sin\alpha v\mathpunct{.}\,Z\mathrm{d}v
 -\sin\alpha v\int\cos\alpha v\mathpunct{.}\,Z\mathrm{d}v\\
 &\qquad+\mathit{Const.}\sin(\alpha v+\mathit{Const.}).
\end{aligned}
\]

\par\noindent\hspace*{\parindent}Ist also \(Z=a+b\sin\beta v+c\sin\gamma v+\mathrm{etc.}\), so wird
\[
\begin{aligned}
w&=-\frac{a}{\alpha\alpha}+\frac{b}{\beta\beta-\alpha\alpha}\sin\beta v
 +\frac{c}{\gamma\gamma-\alpha\alpha}\sin\gamma v\\
 &\qquad+\mathrm{etc.}+\mathit{Const.}\sin(\alpha v+C.).
\end{aligned}
\]

\par\noindent Oder ist \(Z=a+b\cos\beta v+c\cos\gamma v+\mathrm{etc.}\), so wird
\[
\begin{aligned}
w&=-\frac{a}{\alpha\alpha}+\frac{b}{\beta\beta-\alpha\alpha}\cos\beta v
 +\frac{c}{\gamma\gamma-\alpha\alpha}\cos\gamma v\\
 &\qquad+\mathrm{etc.}+\mathit{Const.}\cos(\alpha v+C.).
\end{aligned}
\]

\par\noindent\hspace*{\parindent}Enthielte hingegen \(Z\) einen Theil \(a\cos\alpha v\), so würde dafür in
\(w\) zu setzen sein: \(-\tfrac12\frac{av\sin\alpha v}{\alpha}
-\tfrac14\frac{a\cos\alpha v}{\alpha\alpha}\), oder für einen Theil
\(a\sin\alpha v\) in \(Z\), käme in \(w\):
\(\tfrac12\frac{av\cos\alpha v}{\alpha}
-\tfrac14\frac{a\sin\alpha v}{\alpha\alpha}\mathpunct{\raisebox{.4ex}{.}}\)
Weiss man also a priori, dass \(w\) keine Cirkelbogen enthalten kann, so darf
auch \(Z\) keinen Sinus oder Cosinus von \(\alpha v\) enthalten.

\par\noindent\hspace*{\parindent}Man bemerkt bei obigen Fundamentalgleichungen, dass jede aus zwei
Theilen besteht, wovon der eine die Grössen \(\pi,\omega,\psi\) als Factor
enthält, der andere von ihnen unabhängig ist. Würde die Bewegung des Mondes
nicht von der Sonne gestört, so würden jene ersten Theile wegfallen, und die
Inte\SourceLeaf{624}gration\marginpar{\scriptsize VII.\quad78} sodann keine Schwierigkeit haben. Auch sieht man nach obigem
Lehrsatze, dass selbst mit Beibehaltung jener ersten Glieder die Integration
von Statten gehen würde, wenn man dieselben durch Functionen von \(v\)
darstellen könnte; allein dies geht nicht an, ohne die Bewegung des Mondes
schon zu kennen. Glücklicher Weise aber sind die Wirkungen der Sonne nicht
sehr beträchtlich; die grösste periodische Gleichung für die Länge des Mondes
beläuft sich nur auf \(1\tfrac13\) Grad, und das Apogäum des Mondes, welches
ohne die Einwirkung der Sonne unverrückt bleiben würde, erhält durch diese
nur eine langsame progressive Bewegung, die sich zur mittlern Bewegung des
Mondes wie 1 zu 118 verhält; die rücklaufende Bewegung des Knoten ist noch
unbeträchtlicher. Diese Umstände, ohne welche die Berechnung der Bewegung
des Mondes die Kräfte der Analyse überschreiten würde, machen es möglich,
sich der wahren Bewegung des Mondes stufenweise zu nähern, indem man
zuvörderst in den von \(\pi,\omega,\psi\) abhängigen Theilen die blosse
elliptische Bewegung des Mondes substituirt, und daraus eine erste genäherte
Bewegung ableitet; diese von neuem in jenen Theilen anstatt der elliptischen
gebraucht, um eine genauere Bestimmung zu erhalten, und diese successiven
Verbesserungen so lange wiederholt, als der Grad der Genauigkeit, den man
sich vorsetzt, erfordert.

\par\noindent\hspace*{\parindent}Nach diesen vorläufigen Bemerkungen nehmen wir also zuerst obige
Gleichungen mit Beiseitesetzung der Grössen \(\pi,\omega,\psi\) vor, um die
elliptische Bewegung zu erhalten, wobei es auch erlaubt ist, solche Grössen,
als von höhern Potenzen der Excentricität und Inclination abhängen, zu
vernachlässigen.

\par\noindent\hspace*{\parindent}Die dritte Gleichung wird hier
\[
\frac{\mathrm{dd}\theta}{\mathrm{d}v^2}+\theta=0,
\]
\noindent wovon das Integral (genau)
\[
\theta=g\sin\lambda,\quad\text{so dass}\quad\lambda=v+\mathit{Const.}
\]
\noindent Dieses zeigt, dass die Bahn des Mondes, vom Mittelpunkt der Erde
gesehen, ein grösster Kreis [ist], dessen Neigung gegen die Ekliptik zur
Tangente \(g\) hat; die Länge des Knoten \(=-\mathit{Const.}\) oder \(\lambda\)
das Argument der Breite\HistoricalNoteEight{Aber nicht in der Bahn des Mondes,
sondern auf der Ekliptik gezählt.]}.

\SourceLeaf{625}
\par\noindent\hspace*{\parindent}Die zweite Gleichung wird
\[
0=\frac{\mathrm{dd}u}{\mathrm{d}v\mathrm{d}u}
 +\frac{2\mathrm{d}p}{p\mathrm{d}v},
\]
\noindent woraus
\[
\log\frac{pp\mathrm{d}u}{\mathrm{d}v}=\log\mathit{Const.},
\]
\noindent also
\[
\frac{pp\mathrm{d}u}{\mathrm{d}v}=\mathit{Const.}=A.
\]
\noindent Hienach wird die erste Gleichung
\[
0=\frac{\mathrm{dd}p}{\mathrm{d}v^2}+p-AAk(1+\theta\theta)^{-\frac32},
\]
\noindent wenn man Kürze halber \(\frac{(m+m')\mathrm{d}t^2}{\mathrm{d}u^2}=k\)
setzt; folglich, obigen Werth von \(\theta\) substituirt, und die höhern
Potenzen von \(g\) vernachlässigt:
\[
0=\frac{\mathrm{dd}p}{\mathrm{d}v^2}+p
-AAk\left(1-\tfrac34gg+\tfrac34gg\cos2\lambda\right).
\]
\noindent Hieraus \(p=AAk(1-\tfrac34gg)(1-e\cos M-\tfrac14gg\cos2\lambda)\).
Also, den beständigen Theil von \(p\) oder \(AAk(1-\tfrac34gg)=h\) gesetzt,
\[
\begin{aligned}
p&=h(1-e\cos M-\tfrac14gg\cos2\lambda)\\[5pt]
\log p&=\log h-\tfrac14ee-e\cos M-\tfrac14ee\cos2M-\tfrac14gg\cos2\lambda\\[5pt]
\log pp\frac{\mathrm{d}u}{\mathrm{d}v}
 &=\log A=\tfrac12\log h-\tfrac12\log k+\tfrac38gg\\[5pt]
\log\frac{\mathrm{d}u}{\mathrm{d}v}
 &=-\tfrac32\log h-\tfrac12\log k+\tfrac12ee+\tfrac38gg\\
 &\qquad+2e\cos M+\tfrac12ee\cos2M+\tfrac12gg\cos2\lambda\\[5pt]
\frac{\mathrm{d}u}{\mathrm{d}v}
 &=h^{-\frac32}k^{-\frac12}(1+\tfrac32ee+\tfrac38gg)\\
 &\qquad(1+2e\cos M+\tfrac32ee\cos2M+\tfrac12gg\cos2\lambda),
\end{aligned}
\]
\noindent folglich
\[
1+ee+\tfrac14gg=hk^{\frac13}
\]
\noindent und
\[
u=v+2e\sin M+\tfrac34ee\sin2M+\tfrac14gg\sin2\lambda,
\]
\noindent wo man alle Grössen vernachlässigt hat, die höhere Potenzen von
\(e\) und \(g\) enthalten. Übrigens ist hier offenbar \(e\) eine durch die
Beobachtungen zu bestimmende Constante (die Excentricität), und \(M\) die
wahre Anomalie\HistoricalNoteEight{Aber nicht in der Bahn des Mondes,
sondern auf der Ekliptik gezählt.]} \(=v-\mathit{Const.}\), so dass
\(\mathit{Const.}\) die unveränderliche Länge der Erdferne [ist].

\par\medskip\noindent\hfill\rule{.19\textwidth}{.3pt}\hfill\mbox{}\par
\noindent\hfill 78\textsuperscript{*}\par
\clearpage
\endgroup

\clearpage
\begingroup
\fancyhead[L]{\small THEORIE DER BEWEGUNG DES MONDES.}
\GaussNewcommand{\headrulewidth}{0pt}
\SourceLeaf{626}
\section*{DRITTER ABSCHNITT.}
\begin{center}
\itshape Erste Annäherung.
\end{center}

\par\noindent\hspace*{\parindent}Das erste, was wir hier zu thun haben, ist die Bestimmung von \(m''\).
Aus der Theorie der elliptischen Bewegung ist bekannt, dass, wenn man die
Bewegung der Erde um die Sonne bloss als Product der Anziehungskräfte dieser
beiden Weltkörper betrachtet, und die mittlere Bewegung der Sonne \(=nu\),
[die] mittlere Entfernung der Erde von der Sonne \(=B\) setzt, sein werde:
\[
m'+m''=nnB^3\frac{\mathrm{d}u^2}{\mathrm{d}t^2};
\]
\noindent also, \(\dfrac{m'}{m''}=\mu\) gesetzt, welches Verhältniss hinreichend genau
bekannt ist \(\left(=\dfrac{1}{365412}\right)\),
\[
m''=nnB^3\frac{\mathrm{d}u^2}{\mathrm{d}t^2}\frac{1}{1+\mu}
\mathpunct{\raisebox{.4ex}{.}}
\]
\noindent Ferner ist
\[
R'=\BareRoot{\left(RR-\frac{2R}{p}\cos(v-V)+\frac{1+\theta\theta}{pp}\right)}
\]
\noindent oder, mit Weglassung der höhern Potenzen von \(\dfrac{1}{R}\) und \(\theta\),
\[
\begin{aligned}
\frac{1}{R'^3}&=\frac{1}{R^3}\left\{1+\frac{3\cos(v-V)}{Rp}\right.\\
&\qquad\left.+\frac{15}{4}\frac{1}{RRpp}(1+\cos2(v-V))
-\frac32\frac{1}{RRpp}\right\}\mathpunct{\raisebox{.4ex}{.}}
\end{aligned}
\]
\noindent Hieraus folgt
\[
\begin{aligned}
\pi&=\frac{nn}{1+\mu}\frac{B^3}{R^3}\left\{\frac32\sin2(v-V)\right.\\
&\qquad\left.+\frac{1}{Rp}\left(\frac38\sin(v-V)+\frac{15}{8}\sin3(v-V)\right)\right\}\\[5pt]
\omega&=\frac{nn}{1+\mu}\frac{B^3}{R^3}\left\{\frac32+\frac32\cos2(v-V)\right.\\
&\qquad\left.+\frac{1}{Rp}\left(\frac{33}{8}\cos(v-V)+\frac{15}{8}\cos3(v-V)\right)\right\}\\[5pt]
\psi&=\frac{nn}{1+\mu}\frac{B^3}{R^3}\left\{\frac12+\frac32\cos2(v-V)\right.\\
&\qquad\left.+\frac{1}{Rp}\left(\frac98\cos(v-V)+\frac{15}{8}\cos3(v-V)\right)\right\}
\mathpunct{\raisebox{.4ex}{.}}
\end{aligned}
\]
\SourceLeaf{627}
\noindent Endlich, wenn man die Sonnenexcentricität \(=\varepsilon\) und die mittlere
Anomalie \(=a\) setzt,
\[
\frac{R}{B}=1+\tfrac12\varepsilon\varepsilon+\varepsilon\cos a
-\tfrac12\varepsilon\varepsilon\cos2a,
\]
\noindent also
\[
\frac{B^3}{R^3}=1+\tfrac32\varepsilon\varepsilon-3\varepsilon\cos a
+\tfrac92\varepsilon\varepsilon\cos2a,
\]
\noindent und
\[
V=nu-2\varepsilon\sin a+\tfrac54\varepsilon\varepsilon\sin2a.
\]

\par\noindent\hspace*{\parindent}Ferner bemerken wir, dass wir bei Substitution der elliptischen Bewegung
in den Theilen \(\sin\lambda\) und \(\cos M\) die Zeichen \(\lambda\), \(M\)
nothwendig unbestimmt beibehalten müssen und nicht \(v-\mathit{Const.}\)
dafür substituiren dürfen. Es könnte nemlich wohl sein, dass die Perturbation
der Sonne dem Knoten und Apogäum eine nicht bloss periodische Bewegung mittheilte,
also \(\lambda\) und \(M\) die Form \(\zeta v-\mathit{Const.}\) bekämen,
so dass \(\zeta\) eine von der Einheit wenig verschiedene Grösse würde.
In diesem Falle würde die Voraussetzung der elliptischen Bewegung durchaus falsch,
wenn man \(\lambda\) anstatt \(=\zeta v-\mathit{Const.}\), \(=v-\mathit{Const.}\)
setzen wollte, weil diese Verschiedenheit sich immer mehr aufhäufen würde.
Wir lassen daher die Argumente \(\lambda\) und \(M\) unbestimmt, oder vielmehr
setzen \(\lambda=\zeta v-\mathit{Const.}\), \(M=\eta v-\mathit{Const.}\),
so dass \(\zeta\), \(\eta\) Coefficienten bedeuten, deren Werth ohne die Perturbation
der Sonne \(=1\) sein würde, jetzt aber so lange unbestimmt bleibt,
bis die Rechnung darüber entscheidet.

\par\noindent\hspace*{\parindent}Setzen wir bei dieser ersten Annäherung in der dritten Gleichung die
Theile, die \(\dfrac{nn}{R}\), \(nn\varepsilon\) und \(nne\) enthalten,
bei Seite, so wird dieselbe
\[
\begin{aligned}
0&=\frac{\mathrm{dd}\theta}{\mathrm{d}v^2}+(1+\tfrac32nn)\theta\\
&\qquad+\tfrac32nn\left(\theta\cos2(v-V)
-\frac{\mathrm{d}\theta}{\mathrm{d}v}\sin2(v-V)\right);
\end{aligned}
\]
\noindent statt \(V\) dürfen wir hier \(nv[+\mathit{Const.}]\) setzen,
folglich wird, wenn wir statt \(v-nv[-\mathit{Const.}]\), \(E\) und statt
\(\theta\), \(g\sin\lambda\) schreiben,
\[
0=\frac{\mathrm{dd}\theta}{\mathrm{d}v^2}+(1+\tfrac32nn)\theta
-\tfrac32nng\sin(2E-\lambda).
\]

\par\noindent\hspace*{\parindent}Diese Gleichung zeigt nun sogleich, dass nicht mehr
\(\lambda=v-\mathit{Const.}\), sondern
\(=v\BareRoot{(1+\tfrac32nn)}-\mathit{Const.}\) zu setzen sei;
also \(\dfrac{\mathrm{d}\lambda}{\mathrm{d}v}=1+\tfrac34nn\), oder dass der
Knoten eine rückwärtsgehende Bewegung habe, sie sich zur mittlern Bewegung
des Mondes wie \(\tfrac34nn:1\) verhalte. Hieraus folgt also der erste genäherte
\SourceLeaf{628}Werth
\[
\theta=g\sin\lambda+(\tfrac38n+\tfrac{3}{32}nn)g\sin(2E-\lambda).
\]

\par\noindent\hspace*{\parindent}Um doch zu sehen, was für numerische Coefficienten diese erste
Annäherung gibt, bemerken wir, dass den Beobachtungen zufolge
\[
\begin{array}{r@{\;}c@{\;}r}
\log n&=&8{,}873\,9096\\
\log nn&=&7{,}747\,8192\\
\log\tfrac34&=&9{,}875\,0613\\\cline{2-3}
&&7{,}622\,8805
\end{array}
\]
\noindent also \(\tfrac34nn=0{,}004\,1964\,35\), da die Beobachtungen geben:
\(\dfrac{\mathrm{d}\lambda}{\mathrm{d}v}=1{,}004\,0218\,706\).

\par\noindent\hspace*{\parindent}Ferner ist \(g\) in Secunden \(=18567\overset{\prime\prime}{,}933\):
\[
\begin{array}{r@{\;}c@{\;}r@{\qquad}r@{\;}c@{\;}r}
\log&=&4{,}268\,7636&&&4{,}268\,7636\\
\log\tfrac38n&=&8{,}447\,9409&\log\tfrac{3}{32}nn&=&6{,}719\,7905\\\cline{2-3}\cline{5-6}
&&2{,}716\,7045&&&0{,}988\,5541\\[3pt]
&&520\overset{\prime\prime}{,}840&&&+9\overset{\prime\prime}{,}740
\end{array}
\]
\noindent also der Coefficient \(=530\overset{\prime\prime}{,}580\), welches nach einer
in der Folge zu erklärenden Reduction genau mit den Beobachtungen übereinstimmt.
\clearpage
\endgroup

\clearpage
\begingroup
\fancyhead[L]{\small THEORIE DER BEWEGUNG DES MONDES.}
\GaussNewcommand{\headrulewidth}{0pt}
\par\noindent\hspace*{\parindent}Die zweite Gleichung wird
\[
\begin{aligned}
0={}&\frac{\mathrm{dd}u}{\mathrm{d}v\,\mathrm{d}u}
+\frac{2\mathrm{d}p}{p\,\mathrm{d}v}
-\tfrac32nn\frac{B^3}{R^3}\frac{\mathrm{d}u^2}{\mathrm{d}v^2}\Bigl\{\sin2E\Bigl[+2\varepsilon\sin(2E+a)\\
&\qquad-2\varepsilon\sin(2E-a)\Bigr]\Bigr\}.
\end{aligned}
\]
\noindent Statt \(\dfrac{B^3}{R^3}\) schreiben wir \(1-3\varepsilon\cos a\)
(wo wir das Apogäum der Sonne als unbeweglich ansehen dürfen, also
\(a=nv-\mathit{Const.}\)); und für \(\dfrac{\mathrm{d}u^2}{\mathrm{d}v^2}\),
\(1+4e\cos M\); folglich
\[
\begin{aligned}
0={}&\frac{\mathrm{dd}u}{\mathrm{d}v\,\mathrm{d}u}
+\frac{2\mathrm{d}p}{p\,\mathrm{d}v}-\tfrac32nn\Bigl\{\sin2E\\
&\qquad+2e\sin(2E+M)+2e\sin(2E-M)\\
&\qquad+\tfrac12\varepsilon\sin(2E+a)-\tfrac72\varepsilon\sin(2E-a)\Bigr\},
\end{aligned}
\]
\noindent folglich
\[
\begin{aligned}
\log\frac{pp\mathrm{d}u}{\mathrm{d}v}={}&\log A-(\tfrac34nn+\tfrac34n^3)\cos2E\\
&-nne\cos(2E+M)-(3nne+6n^3e)\cos(2E-M)\\
&\Bigl[-\tfrac38nn\varepsilon\cos(2E+a)
+\tfrac{21}{8}nn\varepsilon\cos(2E-a)\Bigr].
\end{aligned}
\]
\noindent Die Theile, die \(\varepsilon\) enthalten, lassen wir hier weg, weil diese
Coefficienten auch nach der Integration nur von der 3\textsuperscript{ten} Ordnung sind.
Hieraus also
\SourceLeaf{629}
\[
\begin{aligned}
\frac{pp\mathrm{d}u}{\mathrm{d}v}={}&A\Bigl\{1-\tfrac34nn\cos2E-3nne\cos(2E-M)\\
&-nne\cos(2E+M)\\
&\Bigl[\mathbin{\vcenter{\hbox{\rule{.33em}{.04em}\kern.025em\rule{.33em}{.04em}}}}
\tfrac38nn\varepsilon\cos(2E+a)
+\tfrac{21}{8}nn\varepsilon\cos(2E-a)\Bigr]\Bigr\}.
\end{aligned}
\]
\noindent Ferner wird
\[
\begin{aligned}
\psi={}&nn\Bigl(\tfrac12+\tfrac32\cos2E-\tfrac32\varepsilon\cos a\\
&\Bigl[+\tfrac34\varepsilon\cos(2E+a)-\tfrac{21}{4}\varepsilon\cos(2E-a)\Bigr]\Bigr)
\end{aligned}
\]
\noindent und statt \(p\), \(h(1-e\cos M)\) gesetzt,
\[
\begin{aligned}
\frac{\psi}{p^3}={}&\frac{nn}{h^3}\Bigl\{\tfrac12+\tfrac32e\cos M+\tfrac32\cos2E
-\tfrac32\varepsilon\cos a\\
&+\tfrac94e\cos(2E+M)+\tfrac94\cos(2E-M)\\
&\Bigl[+\tfrac34\varepsilon\cos(2E+a)-\tfrac{21}{4}\varepsilon\cos(2E-a)\Bigr]\Bigr\};
\end{aligned}
\]
\noindent endlich
\[
\pi=\tfrac32nn\sin2E
\]
\[
\frac{\mathrm{d}p}{p^4\,\mathrm{d}v}\pi
=\frac{nn}{h^3}\Bigl\{\tfrac34e\cos(2E-M)-\tfrac34e\cos(2E+M)\Bigr\}.
\]
\noindent Hieraus wird folglich die erste Gleichung:
\[
\begin{aligned}
0={}&\frac{\mathrm{dd}p}{\mathrm{d}v^2}+p-AA\Bigl\{1-\tfrac32nn\cos2E\\
&-6nne\cos(2E-M)-2nne\cos(2E+M)\\
&\Bigl[-\tfrac34nn\varepsilon\cos(2E+a)+\tfrac{21}{4}nn\varepsilon\cos(2E-a)\Bigr]\Bigr\}\\
&\times\Bigl\{k(1-\tfrac34gg+\tfrac34gg\cos2\lambda)\\
&-\frac{nn}{h^3}\Bigl(\tfrac12+\tfrac32e\cos M+\tfrac32\cos2E
-\tfrac32\varepsilon\cos a\\
&+3e\cos(2E+M)+\tfrac32e\cos(2E-M)\\
&\Bigl[+\tfrac34\varepsilon\cos(2E+a)-\tfrac{21}{4}\varepsilon\cos(2E-a)\Bigr)\Bigr]\Bigr\}.
\end{aligned}
\]
\noindent Schreibt man hier statt \(\dfrac1{h^3}\) den oben gefundenen Werth
\(k(1-3ee-\tfrac34gg)\) und vernachlässigt die höhern Potenzen, so wird endlich
\[
\begin{aligned}
0={}&\frac{\mathrm{dd}p}{\mathrm{d}v^2}+p-AAk(1-\tfrac12nn-\tfrac34gg)\\
&\Bigl\{1+\tfrac34gg\cos2\lambda-\tfrac32nne\cos M-3nn\cos2E\\
&+\tfrac32nn\varepsilon\cos a-\tfrac{15}{2}nne\cos(2E-M)-5nne\cos(2E+M)\\
&\Bigl[-\tfrac32nn\varepsilon\cos(2E+a)+\tfrac{21}{2}nn\varepsilon\cos(2E-a)\Bigr]\Bigr\}.
\end{aligned}
\]
\noindent Hier zeigt nun die Integration sogleich eine progressive Bewegung des
Mondsapogäum, da ohne diese \(\dfrac{\mathrm{dd}p}{\mathrm{d}v^2}+p\)
das Glied \(\cos M\) nicht enthalten könnte. Setzt man nemlich
\(\dfrac{\mathrm{d}M}{\mathrm{d}v}=\eta\), so wird die Integration geben
\[
\begin{aligned}
p={}&AAk(1-\tfrac12nn-\tfrac34gg)\Bigl\{1-\tfrac14gg\cos2\lambda
+nn\cos2E+\tfrac32nn\varepsilon\cos a\\
&-\frac{15}{2}nne\frac{\cos(2E-M)}{1-(2-2n-\eta)^2}\\
&+\tfrac58nne\cos(2E+M)-\tfrac32nne\frac{\cos M}{1-\eta\eta}\\
&\Bigl[+\tfrac12nn\varepsilon\cos(2E+a)-\tfrac72nn\varepsilon\cos(2E-a)\Bigr]\Bigr\}\\
&+\mathit{Const.}\cos(v+\mathit{Const.}).
\end{aligned}
\]
\clearpage
\endgroup

\clearpage
\begingroup
\fancyhead[L]{\small THEORIE DER BEWEGUNG DES MONDES.}
\GaussNewcommand{\headrulewidth}{0pt}
\SourceLeaf{630}
\noindent Nun muss hier aber der Coefficient von \(\cos M,\ =-e\) werden,
folglich \(\eta\eta=1-\tfrac32nn\) oder \(\eta=1-\tfrac34nn\).
Übrigens ist dieser Werth von \(\eta\) von dem wahren noch beträchtlich
verschieden, wovon die Ursache im Folgenden vorkommen wird. --- Übrigens
dürfen wir hier \(\mathit{Const.}\cos(v+\mathit{Const.})=0\) setzen,
da in dieser Integralgleichung ohnehin schon 2 arbiträre Grössen vorkommen
(\(e\) und \(M-\eta v\)), welche begreiflich so bestimmt werden können,
dass der Initialzustand genau dargestellt werde. Behielte man den Theil
\(\mathit{Const.}\cos(v+\mathit{Const.})\) bei, so würden bei der zweiten
Verbesserung Cirkelbögen in den Werth von \(p\) kommen, und bei der
3\textsuperscript{ten} sogar Quadrate von Kreisbögen u.~s.~f., obwohl bei
genauerer Untersuchung diese Kreisbögen eigentlich doch wieder nur periodische
Gleichungen geben und mit der Voraussetzung \(\mathit{Const.}=0\) wieder
zusammenfallen. Obige Bemerkung macht indessen diese Entwickelung unnöthig. ---
Wir haben also
\[
 h=AAk(1-\tfrac12nn-\tfrac34gg)
\]
\[
\begin{aligned}
 p={}&h\Bigl\{1-\tfrac14gg\cos2\lambda+nn\cos2E+\tfrac32nn\varepsilon\cos a\\
 &-\tfrac{15}{8}ne\cos(2E-M)+\tfrac58nne\cos(2E+M)-e\cos M\\
 &\qquad\Bigl[+\tfrac12nn\varepsilon\cos(2E+a)
                  -\tfrac72nn\varepsilon\cos(2E-a)\Bigr]\Bigr\}
\end{aligned}
\]
\[
\begin{aligned}
 \log p={}&\log h-\tfrac14ee-\tfrac14gg\cos2\lambda+nn\cos2E
                  +\tfrac32nn\varepsilon\cos a\\
 &-\tfrac{15}{8}ne\cos(2E-M)+\tfrac98nne\cos(2E+M)
                  -e\cos M-\tfrac14ee\cos2M\\
 &\qquad\Bigl[+\tfrac12nn\varepsilon\cos(2E+a)
                  -\tfrac72nn\varepsilon\cos(2E-a)\Bigr]
\end{aligned}
\]
\[
\begin{aligned}
 \log\frac{\mathrm{d}u}{\mathrm{d}v}
   ={}&-\tfrac32\log h-\tfrac12\log k+\tfrac14nn+\tfrac38gg+\tfrac12ee\\
 &-\tfrac{11}{4}nn\cos2E+\tfrac{15}{4}ne\cos(2E-M)
                   -\tfrac{13}{4}nne\cos(2E+M)\\
 &+\tfrac12gg\cos2\lambda+2e\cos M+\tfrac12ee\cos2M-3nn\varepsilon\cos a\\
 &\qquad\Bigl[-\tfrac{11}{8}nn\varepsilon\cos(2E+a)
                   +\tfrac{77}{8}nn\varepsilon\cos(2E-a)\Bigr]
\end{aligned}
\]
\[
\begin{aligned}
 &\frac{\mathrm{d}u}{\mathrm{d}v}h^{\frac32}k^{\frac12}=\\
 &(1+\tfrac14nn+\tfrac38gg+\tfrac32ee)
       \Bigl\{1-\tfrac{11}{4}nn\cos2E\\
 &\qquad+\tfrac{15}{4}ne\cos(2E-M)-6nne\cos(2E+M)\\
 &\qquad+\tfrac12gg\cos2\lambda+2e\cos M
                         +\tfrac32ee\cos2M-3nn\varepsilon\cos a\\
 &\qquad\Bigl[-\tfrac{11}{8}nn\varepsilon\cos(2E+a)
                         +\tfrac{77}{8}nn\varepsilon\cos(2E-a)\Bigr]\Bigr\}.
\end{aligned}
\]
\par\noindent\hspace*{\parindent}Folglich
\[
 h^3k=1+\tfrac12nn+\tfrac34gg+3ee
\]
\SourceLeaf{631}
\noindent und
\[
\begin{aligned}
 u={}&v-\tfrac{11}{8}nn\sin2E+\tfrac{15}{4}ne\sin(2E-M)-2nne\sin(2E+M)\\
 &+\tfrac14gg\sin2\lambda+2e\sin M+\tfrac34ee\sin2M-3n\varepsilon\sin a\\
 &\qquad\Bigl[-\tfrac{11}{16}nn\varepsilon\sin(2E+a)
                    +\tfrac{77}{16}nn\varepsilon\sin(2E-a)\Bigr].
\end{aligned}
\]
\par\noindent\hspace*{\parindent}Um die numerischen Werthe dieser ersten
Annäherung mit den wahren vergleichen zu können, schreiben wir folgende
Rechnungen her:
\[
\begin{array}{r@{\;}c@{\;}r@{\qquad}r@{\;}c@{\;}r}
 \log nn&=&7{,}747\,8192 &e&=&11340^{\prime\prime}\\
 \log1^{\prime\prime}&=&4{,}685\,5749 &\log e&=&4{,}054\,6131\\ \cline{2-3}
 &&3{,}062\,2443 &\log n&=&8{,}873\,9096\\ \cline{5-6}
 \log\frac{11}{8}&=&0{,}138\,3027 &&&2{,}928\,5227\\ \cline{2-3}
 &&3{,}200\,5470 &\log\frac{15}{4}&=&0{,}574\,0313\\ \cline{5-6}
 &&1586\overset{\prime\prime}{,}89 &&&3{,}502\,5540\\
 \multicolumn{2}{r}{\text{nach d. Beob.}}&1928^{\prime\prime}
                  &&&3180\overset{\prime\prime}{,}93\\
 &&&\multicolumn{2}{r}{\text{Beob.}}&4695^{\prime\prime}
\end{array}
\]
\[
\begin{array}{r@{\;}c@{\;}r@{\qquad}r@{\;}c@{\;}r}
 \log e&=&4{,}054\,6131 &\varepsilon&=&0{,}016\,802\\
 \log ee&=&8{,}109\,2262 &\log\varepsilon&=&8{,}225\,3610\\
 &&4{,}685\,5749 &\log n&=&8{,}873\,9096\\ \cline{2-3}\cline{5-6}
 &&2{,}794\,8011 &&&7{,}099\,2706\\
 \log\tfrac34&=&9{,}875\,0613 &\log3&=&0{,}477\,1213\\ \cline{2-3}\cline{5-6}
 &&2{,}669\,8624 &&&7{,}576\,3919\\
 &&467\overset{\prime\prime}{,}59 &&&4{,}685\,5749\\ \cline{5-6}
 &&&&&2{,}890\,8170\\
 &&&&&777\overset{\prime\prime}{,}71\\
 &&&\multicolumn{2}{r}{\text{Beob.}}&690^{\prime\prime}.
\end{array}
\]
\par\begin{center}\rule{.18\linewidth}{.4pt}\end{center}
\clearpage
\endgroup

\clearpage
\begingroup
\fancyhead[L]{\small THEORIE DER BEWEGUNG DES MONDES.}
\GaussNewcommand{\headrulewidth}{0pt}
\fancypagestyle{VIIPrinted626}{
  \fancyhead{}
  \fancyhead[C]{\small NACHLASS.}
  \fancyhead[L]{\small 626}
}
\fancypagestyle{VIIPrinted627}{
  \fancyhead{}
  \fancyhead[C]{\parbox[c]{.75\headwidth}{\centering\small THEORIE DER BEWEGUNG DES MONDES.}}
  \fancyhead[R]{\small 627}
  \fancyfoot[R]{\small 79\textsuperscript{*}}
}
\SourceLeaf{632}\thispagestyle{VIIPrinted626}
\section*{VIERTER ABSCHNITT.}
\begin{center}
\itshape Zweite Annäherung zur Breite.
\end{center}

\par\noindent\hspace*{\parindent}Bei der Berechnung der \textls[120]{Breite} lassen wir in \(\omega\) und \(\pi\) die Theile, die
den Factor \(\dfrac{1}{Rp}\) enthalten, weg und substituiren in dem die Perturbationskräfte
enthaltenden Theile der dritten Gleichung statt \(\theta\) seinen oben gefundenen
Werth \(g\sin\lambda+\tfrac38ng(1+\tfrac14n)\sin(2E-\lambda)\) und für
\(\dfrac{\mathrm{d}\lambda}{\mathrm{d}v}\), \(1+\tfrac34nn\). Hiedurch wird die Gleichung
\[
\begin{aligned}
0={}&\frac{\mathrm{dd}\theta}{\mathrm{d}v^2}
+\theta\left(1+\frac32\frac{nn}{1+\mu}\frac{B^3}{R^3}
\frac{\mathrm{d}u^2}{\mathrm{d}v^2}\right)\\
&+\frac32\frac{nn}{1+\mu}g\frac{B^3}{R^3}\frac{\mathrm{d}u^2}{\mathrm{d}v^2}\Bigl\{\\
&\quad -(1+\tfrac38nn)\sin(2(v-V)-\lambda)
-\tfrac38nn\sin(2(v-V)+\lambda)\\
&\quad -\tfrac38n(1-\tfrac34n)\sin(\lambda+2nv-2V)\\
&\quad +\tfrac38nn\sin(4v-2V-2nv-\lambda)\Bigr\}.
\end{aligned}
\]

\par\noindent\hspace*{\parindent}Nun ist
\[
\begin{aligned}
V&=nu-2\varepsilon\sin a+\tfrac54\varepsilon\varepsilon\sin2a\\
 &=nv-2\varepsilon\sin a+\tfrac54\varepsilon\varepsilon\sin2a+2ne\sin M,
\end{aligned}
\]
\noindent wo die Glieder vom 3\textsuperscript{ten} Grade übergangen sind;
\(a\) bedeutet übrigens \(nu-\mathrm{Apog.}\,\odot\), die mittlere Anomalie der Sonne;
wir werden es aber hier als \(nv-\mathrm{Apog.}\,\odot\) betrachten, da der daraus
entstehende Unterschied nur von dem Grade derjenigen Glieder ist, die wir
hier ohnehin vernachlässigen. Substituirt man diesen Werth von \(V\), so wird
\[
\begin{aligned}
2(v-V)-\lambda={}&2E-\lambda+4\varepsilon\sin a
-\tfrac52\varepsilon\varepsilon\sin2a-4ne\sin M
\end{aligned}
\]
\[
\begin{aligned}
\sin(2(v-V)-\lambda)={}&\sin(2E-\lambda)\mathbin{.}
(1-4\varepsilon\varepsilon+4\varepsilon\varepsilon\cos2a)\\
&+\cos(2E-\lambda)\mathbin{.}
(4\varepsilon\sin a-\tfrac52\varepsilon\varepsilon\sin2a-4ne\sin M)
\end{aligned}
\]
\noindent und hienach unsere Gleichung
\clearpage\SourceLeaf{633}\thispagestyle{VIIPrinted627}
\[
\begin{aligned}
0={}&\frac{\mathrm{dd}\theta}{\mathrm{d}v^2}
+\theta\left(1+\frac32\frac{nn}{1+\mu}\frac{B^3}{R^3}
\frac{\mathrm{d}u^2}{\mathrm{d}v^2}\right)\\
&+\frac32\frac{nn}{1+\mu}g\frac{B^3}{R^3}\frac{\mathrm{d}u^2}{\mathrm{d}v^2}\Bigl\{\\
&\quad -(1+\tfrac38nn-4\varepsilon\varepsilon)\sin(2E-\lambda)
-\tfrac38nn\sin(2E+\lambda)\\
&\quad -\tfrac38n(1-\tfrac34n)\sin\lambda+\tfrac38nn\sin(4E-\lambda)\\
&\quad +2ne\sin(2E+M-\lambda)-2ne\sin(2E-M-\lambda)\\
&\quad -\tfrac34n\varepsilon\sin(\lambda+a)+\tfrac34n\varepsilon\sin(\lambda-a)\\
&\quad -2\varepsilon\sin(2E-\lambda+a)+2\varepsilon\sin(2E-\lambda-a)\\
&\quad -\tfrac34\varepsilon\varepsilon\sin(2E-\lambda+2a)
-\tfrac{13}{4}\varepsilon\varepsilon\sin(2E-\lambda-2a)\Bigr\}.
\end{aligned}
\]
\noindent Ferner ist
\[
\frac{B^3}{R^3}=1+\tfrac32\varepsilon\varepsilon-3\varepsilon\cos a
+\tfrac92\varepsilon\varepsilon\cos2a
\]
\noindent und
\[
\begin{aligned}
\frac{\mathrm{d}u^2}{\mathrm{d}v^2}={}&1+2ee+4e\cos M+5ee\cos2M
-\tfrac{11}{2}nn\cos2E\\
&+\tfrac{15}{2}ne\cos(2E-M)+gg\cos2\lambda;
\end{aligned}
\]
\noindent folglich
\[
\begin{aligned}
\frac{B^3}{R^3}\frac{\mathrm{d}u^2}{\mathrm{d}v^2}
={}&1+2ee+\tfrac32\varepsilon\varepsilon+4e\cos M+5ee\cos2M
-\tfrac{11}{2}nn\cos2E\\
&+\tfrac{15}{2}ne\cos(2E-M)+gg\cos2\lambda
-3\varepsilon\cos a+\tfrac92\varepsilon\varepsilon\cos2a\\
&-6e\varepsilon\cos(M+a)-6e\varepsilon\cos(M-a);
\end{aligned}
\]
\noindent also die Gleichung
\[
\begin{aligned}
0={}&\frac{\mathrm{dd}\theta}{\mathrm{d}v^2}
+\theta\left\{1+\frac32\frac{nn}{1+\mu}(1+2ee+\tfrac32\varepsilon\varepsilon)\right\}\\
&+\frac32\frac{nn}{1+\mu}g(1+2ee+\tfrac32\varepsilon\varepsilon)\times
\end{aligned}
\]
\begingroup\small
\setlength{\arraycolsep}{3pt}\GaussNewcommand{\arraystretch}{1.5}
\[
\begin{array}{r|l@{\qquad}r|l}
\multicolumn{1}{c}{\sin}& &\multicolumn{1}{c}{\sin}&\\
2E-\lambda&-1+\tfrac{19}{8}nn+4\varepsilon\varepsilon
 &\lambda+a&-\tfrac32\varepsilon+\tfrac{3}{16}n\varepsilon\\
2E+\lambda&-\tfrac{25}{8}nn-\tfrac12gg
 &\lambda-a&-\tfrac32\varepsilon+\tfrac{21}{16}n\varepsilon\\
\lambda&-\tfrac38n-\tfrac{79}{32}nn-\tfrac12gg
 &\lambda+2a&+\tfrac94\varepsilon\varepsilon\\
4E-\lambda&+\tfrac{25}{8}nn
 &\lambda-2a&+\tfrac94\varepsilon\varepsilon\\
2E+M-\lambda&-2e+\tfrac{11}{4}ne
 &2E-\lambda+a&-\tfrac12\varepsilon-\tfrac{9}{16}n\varepsilon\\
2E-M-\lambda&-2e-5ne
 &2E-\lambda-a&+\tfrac72\varepsilon-\tfrac{9}{16}n\varepsilon\\
2E-M+\lambda&+\tfrac{15}{4}ne
 &2E-\lambda+2a&0
\end{array}
\]
\endgroup
\SourceLeaf{634}\VIIInlineSourceHead{628}{NACHLASS.}{}
\begingroup\small
\setlength{\arraycolsep}{3pt}\GaussNewcommand{\arraystretch}{1.5}
\[
\begin{array}{r|l@{\qquad}r|l}
\multicolumn{1}{c}{\sin}& &\multicolumn{1}{c}{\sin}&\\
2E-\lambda-2a&-\tfrac{17}{2}\varepsilon\varepsilon
 &4E-M-\lambda&-\tfrac{15}{4}ne\\
M+\lambda&+2e-\tfrac34ne
 &2E-3\lambda&-\tfrac12gg\\
M-\lambda&-2e-3ne
 &2M+\lambda&+\tfrac52ee\\
2E-\lambda+M+a&-e\varepsilon
 &2M-\lambda&-\tfrac52ee\\
2E-\lambda+M-a&+7e\varepsilon
 &3\lambda&+\tfrac12gg\\
2E-\lambda-M+a&-e\varepsilon
 &M+\lambda+a&-3e\varepsilon\\
2E-\lambda-M-a&+7e\varepsilon
 &M+\lambda-a&-3e\varepsilon\\
2E+2M-\lambda&-\tfrac52ee
 &M-\lambda+a&+3e\varepsilon\\
2E-2M-\lambda&-\tfrac52ee
 &M-\lambda-a&+3e\varepsilon.
\end{array}
\]
\endgroup
\noindent Da nach Integration dieser Gleichung das Glied \(\sin\lambda\) den Coefficienten
\(g\) haben muss, so ergibt sich durch eine ähnliche Operation, wie oben beim
Apogäum
\[
\frac{\mathrm{d}\lambda}{\mathrm{d}v}
=\BareRoot{\left\{1+\tfrac32\frac{nn}{1+\mu}
(1+2ee+\tfrac32\varepsilon\varepsilon-\tfrac12gg-\tfrac38n-\tfrac{79}{32}nn)\right\}},
\]
\noindent folglich bis auf die Grössen der 4\textsuperscript{ten} Ordnung
\[
\left[\frac{\mathrm{d}\lambda}{\mathrm{d}v}\right]
=1+\tfrac34\frac{nn}{1+\mu}
(1-\tfrac38n-\tfrac{91}{32}nn+2ee+\tfrac32\varepsilon\varepsilon-\tfrac12gg).
\]
\clearpage
\endgroup

\clearpage
\begingroup
\fancyhead[L]{\small THEORIE DER BEWEGUNG DES MONDES.}
\GaussNewcommand{\headrulewidth}{0pt}
\par\noindent\hspace*{\parindent}Wir wollen nunmehro sehen, wie genau dieser Werth der Bewegung des
Knoten mit den Beobachtungen übereinstimme. Wir bemerken daher, dass
\begingroup\small
\setlength{\arraycolsep}{2pt}
\GaussNewcommand{\arraystretch}{1.15}
\[

\]
\endgroup
\SourceLeaf{635}\VIIInlineSourceHead{}{THEORIE DER BEWEGUNG DES MONDES.}{629}
\begingroup\small
\setlength{\arraycolsep}{2pt}
\GaussNewcommand{\arraystretch}{1.15}
\[
%
\]
\endgroup
\noindent Also der Fehler nur \(\tfrac1{19000}\) des Ganzen.
\par\noindent\hspace*{\parindent}Die Bewegung des Knoten in einem siderischen Jahre findet man, wenn
man diese Grösse mit \(\dfrac{360^\circ}{n}=\dfrac{1296000^{\prime\prime}}{n}\) multiplicirt
\begingroup\small
\setlength{\arraycolsep}{2pt}
\GaussNewcommand{\arraystretch}{1.15}
\[
%
\]
\endgroup
\noindent also der Unterschied \(3\overset{\prime\prime}{,}7\); eine so genaue Übereinstimmung hätte man in der
That kaum erwarten dürfen.
\par\noindent\hspace*{\parindent}Die Integration der Gleichung gibt nunmehro folgenden Werth von \(\theta\):
\[
\theta=g\times
\]
\begingroup\small
\setlength{\arraycolsep}{4pt}
\GaussNewcommand{\arraystretch}{1.3}
\[
%
\]
\endgroup
\clearpage
\endgroup

\clearpage
\begingroup
\fancyhead[L]{\small THEORIE DER BEWEGUNG DES MONDES.}
\GaussNewcommand{\headrulewidth}{0pt}
\par\noindent\hspace*{\parindent}Wir nennen die Grössen \(n\), \(e\), \(\varepsilon\), \(g\), wenn sie in bestimmte Zahlen
multiplicirt sind, Grössen von Einer Dimension; Producte aus zweien solchen
Grössen, Grössen von zwei Dimensionen; Producte aus dreien, Grössen von
drei Dimensionen u.\,s.\,w. Bei der Formel für die Länge, Breite, \(p\) u.\,s.\,f.
nennen wir alle Grössen von Einer Dimension, von zweien, dreien u.\,s.\,w.
Theile der ersten, zweiten, dritten Ordnung u.\,s.\,f. Hier ist sogleich klar,
dass, um die Differentialgleichung des 2\textsuperscript{ten} Grades für \(\theta\) bis auf die Grössen
der 5\textsuperscript{ten} Ordnung incl. genau zu haben, man die Werthe von
\(\dfrac{B^3}{R^3}\), \(\dfrac{\mathrm{d}u^2}{\mathrm{d}v^2}\) bis
auf die zweite Ordnung, den Werth von \(\theta\) aber bis auf die 3\textsuperscript{te} genau haben
müsse. Wir haben aber nur die Theile, deren Argumente \(\lambda\) und \(2E-\lambda\) sind,
angewandt, die resp. von der ersten und zweiten Ordnung sind; es ist also
nothwendig, um jene Differentialgleichung bis auf die 5\textsuperscript{te} Ordnung genau zu
haben, dass wir auch auf die 5 aus der Integration so eben entstandenen
Theile der 3\textsuperscript{ten} Ordnung Rücksicht nehmen. Auf diese Weise wird noch hinzugefügt
\begingroup\small
\setlength{\arraycolsep}{5pt}
\GaussNewcommand{\arraystretch}{1.2}
\[
\begin{array}{l@{\qquad}l}
\multicolumn{1}{c}{\text{vermöge des Theils}}&
\multicolumn{1}{c}{\text{[zur Differentialgleichung}}\\
\multicolumn{1}{c}{\text{[von }\theta\text{:]}}&
\multicolumn{1}{c}{\text{für }\theta\text{:]}}\\
&\multicolumn{1}{c}{\tfrac32nng\times}\\
+\tfrac58eeg\sin(2M-\lambda)&-\tfrac58ee\sin(2E-2M+\lambda)\\
-\tfrac98n\varepsilon g\sin(\lambda+a)&+\tfrac98n\varepsilon\sin(2E-\lambda-a)\\
+\tfrac98n\varepsilon g\sin(\lambda-a)&-\tfrac98n\varepsilon\sin(2E-\lambda+a)\\
+\tfrac38n\varepsilon g\sin(2E-\lambda+a)&-\tfrac38n\varepsilon\sin(\lambda-a)\\
-\tfrac78n\varepsilon g\sin(2E-\lambda-a)&+\tfrac78n\varepsilon\sin(\lambda+a).
\end{array}
\]
\endgroup
\noindent Folglich kommt zu dem Werthe von \(\theta\) noch hinzu:
\[
+g\left\{\tfrac{15}{64}nee\sin(2E-2M+\lambda)\right\}
\]
\SourceLeaf{637}\VIIInlineSourceHead{}{THEORIE DER BEWEGUNG DES MONDES.}{631}
\noindent und es werden die Coefficienten von
\[
\begin{array}{r|l}
\multicolumn{1}{c}{g\times\sin}&\\
\lambda+a&-\tfrac98n\varepsilon\left(1-\tfrac{23}{24}n\right)\\
\lambda-a&+\tfrac98n\varepsilon\left(1-\tfrac18n\right)\\
2E-\lambda+a&+\tfrac38n\varepsilon\left(1+\tfrac{19}{8}n\right)\\
2E-\lambda-a&-\tfrac78n\varepsilon\left(1+\tfrac{65}{56}n\right).
\end{array}
\]
\par\noindent\hspace*{\parindent}Um diese Formel mit den [\textsc{Mayer}schen] Tafeln vergleichen zu können,
sind erst noch verschiedene Reductionen damit vorzunehmen. —

\par\noindent\hspace*{\parindent}I. Müssen wir darin statt \(E\), d.\,i. der Entfernung des Mondes von einer
fingirten mit einer mittlern Geschwindigkeit, die der des Mondes proportional
ist, laufenden Sonne, \(E^{\prime}\), die Entfernung des Mondes von der wahren Sonne
einführen.

\par\noindent\hspace*{\parindent}II. Anstatt \(\lambda\), der Entfernung des Mondes in der Ekliptik von einem
fingirten und mit einer der des Mondes proportionalen Geschwindigkeit
laufenden Knoten, haben wir \(\lambda^{\prime}\), die Entfernung des Mondes in der Bahn
von einem gleichförmig laufenden Knoten in Rechnung zu bringen.

\par\noindent\hspace*{\parindent}III. Gleichfalls statt \(M\) ist \(M^{\prime}\), Entfernung vom gleichförmig vorrückenden
Apogäum und

\par\noindent\hspace*{\parindent}IV. Statt \(a\) ist \(a^{\prime}\), die wirkliche mittlere Anomalie der Sonne zu setzen.

\par\noindent\hspace*{\parindent}Endlich V. ist aus \(\theta\), der Tangente der Breite, die Breite selbst, \(\beta\),
abzuleiten. Zu diesen Endzwecken haben wir folgende Gleichungen:
\[
\begin{aligned}
\text{I.}\quad E={}&E^{\prime}-2\varepsilon\sin a+\tfrac54\varepsilon\varepsilon\sin2a
 +2ne\sin M+\tfrac34nee\sin2M\\
&-\tfrac{11}{8}n^3\sin2E+\tfrac{15}{4}nne\sin(2E-M)
 +\tfrac14ngg\sin2\lambda-3nn\varepsilon\sin a
\end{aligned}
\]
\[
\begin{aligned}
\text{II.}\quad\lambda={}&\lambda^{\prime}
 -\left(\tfrac14gg-\tfrac18g^4\right)\sin2\lambda^{\prime}
 +\tfrac{1}{32}g^4\sin4\lambda\\
&-\zeta\bigl\{2e\sin M+\tfrac34ee\sin2M-\tfrac{11}{8}nn\sin2E\\
&\qquad+\tfrac{15}{4}ne\sin(2E-M)+\tfrac14gg\sin2\lambda-3n\varepsilon\sin a\bigr\}
\end{aligned}
\]
\[
\text{III.}\quad M=M^{\prime}+2e\eta\sin M
\]
\[
\text{IV.}\quad a=a^{\prime}+2ne\sin M
\]
\[
\text{V.}\quad\beta=\theta-\tfrac13\theta^3+\tfrac15\theta^5.
\]
\clearpage
\endgroup

\clearpage
\begingroup
\fancyhead[L]{\small THEORIE DER BEWEGUNG DES MONDES.}
\GaussNewcommand{\headrulewidth}{0pt}
\fancypagestyle{VIIPrinted632}{
  \fancyhead{}
  \fancyhead[C]{\small NACHLASS.}
  \fancyhead[L]{\small 632}
}
\fancypagestyle{VIIPrinted633}{
  \fancyhead{}
}
\SourceLeaf{638}\thispagestyle{VIIPrinted632}
\par\noindent\hspace*{\parindent}Da in dem Werthe von \(\theta\) die Grösse \(M\) in keinen Theilen einer höhern
Ordnung, als die dritte, vorkommt, so sieht man leicht, dass die Reduction
III nur Glieder der sechsten Ordnung hinzufügen würde; daher schlechtweg
\(M=M^{\prime}\) zu schreiben ist. — Nachdem alle Reductionen vorgenommen sind,
findet sich endlich, dass man, um \(\beta\) zu erhalten, in \(\theta\) statt \(E,\lambda,M,a\) resp.
\(E^{\prime},\lambda^{\prime},M^{\prime},a^{\prime}\) schreiben und noch folgende Theile hinzufügen müsse:
\begin{center}
\makebox[.75\linewidth][s]{.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.}\\[4pt]
\makebox[.75\linewidth][s]{.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.}
\end{center}
\par\noindent\hspace*{\parindent}Die \textsc{Mayer}schen Tafeln haben noch etwas Eigenthümliches. Es wird
nemlich darin nicht die wahre Anomalie \(M^{\prime}\), sondern ein gleichsam Mittelding
zwischen wahrer und mittlerer Anomalie, \(M^{\prime\prime}\), gebraucht, und an den
Ort des mittlern Knoten wird eine Verbesserung angebracht, die von \(a\) abhängt
und dazu dient, die Theile, deren Argumente \(a+\lambda\) und \(2a+\lambda\) sind,
wegzuschaffen. Diesem zufolge hat man
\[
\begin{aligned}
M^{\prime}={}&M^{\prime\prime}-2e\sin M^{\prime\prime}
 +\tfrac54ee\sin2M^{\prime\prime}\\
&+\tfrac{11}{8}nn\sin2E^{\prime}-\tfrac14gg\sin2\lambda
\end{aligned}
\]
\[
\lambda^{\prime}=\lambda^{\prime\prime}
 +\left(\tfrac94n\varepsilon-\tfrac{207}{96}nn\varepsilon
 -\tfrac94n^3\varepsilon\right)\sin a
 -\tfrac{27}{32}n\varepsilon\varepsilon\sin2a,
\]
\noindent und sonach wären noch folgende Theile hinzuzufügen:
\begin{center}
\makebox[.75\linewidth][s]{.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.}\\[4pt]
\makebox[.75\linewidth][s]{.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.}
\end{center}
\par\noindent\hspace*{\parindent}Auf diese Weise findet sich mit Weglassung aller Glieder der 5\textsuperscript{ten}
Ordnung, wo sie entweder allein stehen oder wo man ohnehin nicht auf sie
rechnen kann:
\[
\beta=g\times
\]
\begin{landscape}
\begingroup\small
\setlength{\tabcolsep}{3pt}
\GaussNewcommand{\arraystretch}{1.15}

\SourceLeaf{639}\thispagestyle{VIIPrinted633}
\nointerlineskip
\hbox to\linewidth{%
  \hspace*{.125\linewidth}%
  \parbox[c]{.75\linewidth}{\centering\small THEORIE DER BEWEGUNG DES MONDES.}%
  \makebox[.125\linewidth][r]{\small 633}%
}
%
\endgroup
\end{landscape}
\par\noindent\hspace*{\parindent}Diese Formel stimmt mit den Tafeln durchgängig so genau überein, als
man sich auf diese selbst verlassen kann.
\begin{center}
\rule{3cm}{.4pt}
\end{center}
\clearpage
\endgroup

\clearpage
\begingroup
\fancyhead[L]{\small THEORIE DER BEWEGUNG DES MONDES.}
\GaussNewcommand{\headrulewidth}{0pt}
\fancypagestyle{VIIPrinted634}{
  \fancyhead{}
  \fancyhead[L]{\small 634}
  \fancyhead[C]{\small NACHLASS.}
}
\SourceLeaf{640}\thispagestyle{VIIPrinted634}
\begin{center}
\textbf{FÜNFTER ABSCHNITT.}\\[8pt]
\textit{Zweite Annäherung zur Länge.}
\end{center}
\par\noindent\hspace*{\parindent}Wir nehmen zuvörderst die 2\textsuperscript{te} Fundamentalgleichung vor und entwickeln
\[
\begin{aligned}
\frac{\mathrm du^2}{\mathrm dv^2}\pi
={}&\tfrac32nn\frac{\mathrm du^2}{\mathrm dv^2}\frac{B^3}{R^3}
\Bigl\{\sin2(v-V)\\
&+\frac{1}{Rp}\bigl(\tfrac14\sin(v-V)+\tfrac54\sin3(v-V)\bigr)\Bigr\}.
\end{aligned}
\]
\noindent Setzen wir hier \(\dfrac{1}{Rp}\) als eine Constante an und bezeichnen dieselbe durch \(7\),
so lässt sich der zweite Factor dieses Ausdrucks in [die Form bringen:]
\[
\begin{aligned}
&(1-4\varepsilon\varepsilon)\sin2E+\tfrac14\,7\sin E+\tfrac54\,7\sin3E\\
&\quad+2\varepsilon\sin(2E+a)-2\varepsilon\sin(2E-a)\\
&\quad+\tfrac34\varepsilon\varepsilon\sin(2E+2a)+\tfrac{13}{4}\varepsilon\varepsilon\sin(2E-2a)\\
&\quad-2ne\sin(2E+M)+2ne\sin(2E-M)\\
&\quad+\tfrac34nee\sin(2E-2M)+\tfrac14ngg\sin(2E-2\lambda)\\
&\quad\bigl[-\tfrac34nee\sin(2E+2M)-\tfrac14ngg\sin(2E+2\lambda)\bigr];
\end{aligned}
\]
\noindent folglich
\[
\left[\frac{\mathrm du^2}{\mathrm dv^2}\pi\right]
=\tfrac32nn(1+2ee+\tfrac32\varepsilon\varepsilon)\times
\]
\[

\]
\fancypagestyle{VIIPrinted635}{
  \fancyhead[L]{}
  \fancyhead[C]{\small THEORIE DER BEWEGUNG DES MONDES.}
  \fancyhead[R]{\small 635}
}
\clearpage\SourceLeaf{641}\thispagestyle{VIIPrinted635}
\[
%
\]
\noindent Folglich gibt die Integration
\[
\log pp\frac{\mathrm du}{\mathrm dv}=\log A+
\]
\[
%
\right]}
\end{array}
\]
\par\noindent\hspace*{\parindent}Hieraus folgt sogleich der Werth von \(p^4\dfrac{\mathrm du^2}{\mathrm dv^2}\), welchen wir in der ersten
Gleichung zu substituiren haben; er ist nemlich
\[
=A(1+\text{Aequatt. praecc. dupl.}+\tfrac{9}{16}n^4+\tfrac{9}{16}n^4\cos4E).
\]
\noindent Ferner findet sich leicht aus der oben gefundenen Formel für \(\theta\):\par
\vfill
\noindent\hfill80\textsuperscript{*}\par
\clearpage
\endgroup

\clearpage
\begingroup
\fancyhead[L]{\small 636}
\fancyhead[C]{\small NACHLASS.}
\GaussNewcommand{\headrulewidth}{0pt}
\SourceLeaf{642}
\[
\begin{aligned}
&(1+\theta\theta)^{-\frac32}
 =1-\tfrac34gg-\tfrac{27}{256}nngg+\tfrac{45}{64}g^4\\
&\quad{}+(\tfrac34gg-\tfrac{15}{16}g^4)\cos2\lambda
 +\tfrac{15}{64}g^4\cos4\lambda
 -\tfrac{9}{16}ngg(1+\tfrac14n)\cos(2E-2\lambda)\\
&\quad{}-\tfrac{15}{16}ggee\cos(2M-2\lambda)
 -\tfrac{27}{16}ngg\varepsilon\cos(2\lambda+a)
 +\tfrac{27}{16}ngg\varepsilon\cos(2\lambda-a)\\
&\quad{}-\tfrac{9}{16}ngg\varepsilon\cos(2E-2\lambda+a)
 +\tfrac{21}{16}ngg\varepsilon\cos(2E-2\lambda-a)\\
&\quad{}+\tfrac{9}{16}ngg(1+\tfrac14n)\cos2E
 +\tfrac{15}{16}ggee\cos2M\\
&\quad{}+\tfrac{9}{16}ngg\varepsilon\cos(2E+a)
 -\tfrac{21}{16}ngg\varepsilon\cos(2E-a)
 \bigl[-\tfrac{27}{256}nngg\cos(4E-2\lambda\bigr].
\end{aligned}
\]
\noindent Durch Multiplication dieser Theile und Hinzusetzung des Factors \(k\) findet
man \(p^4\dfrac{\mathrm du^2}{\mathrm dv^2}\dfrac{k}{(1+\theta\theta)^{\frac32}}\).
\par\noindent\hspace*{\parindent}Es bleibt also noch zu entwickeln
\[
\begin{aligned}
&nn\frac{B^3}{R^3}\frac{\mathrm du^2}{\mathrm dv^2}
 \Bigl\{\Bigl(\tfrac12+\tfrac32\cos2(v-V)
 +7\bigl(\tfrac98\cos E+\tfrac{15}{8}\cos3E\bigr)\Bigr)p\\
&\qquad-\Bigl(\tfrac32\sin2(v-V)
 +7\bigl(\tfrac38\cos E+\tfrac{15}{8}\cos3E\bigr)\Bigr)
 \frac{\mathrm dp}{\mathrm dv}\Bigr\}\\
&=nnh\frac{B^3}{R^3}\frac{\mathrm du^2}{\mathrm dv^2}
 \Bigl\{\tfrac12\frac{p}{h}+\tfrac98\,7\cos E+\tfrac{15}{8}\,7\cos3E
 +\tfrac32\cos2(v-V)\\
&\qquad-\tfrac32e\cos(2(v-V)-M)-\tfrac{45}{16}ne\cos M
 +\tfrac94nn-\tfrac34nn\cos4E\\
&\qquad-\tfrac{9}{16}gg\cos(2E-2\lambda)
 +\tfrac{3}{16}gg\cos(2E+2\lambda)\Bigr\}.
\end{aligned}
\]
\noindent Die Entwickelung des letzten Factors gibt
\[
\begin{aligned}
&\quad\cos2(v-V)=(1-4\varepsilon\varepsilon)\cos2E
 +2\varepsilon\cos(2E+a)-2\varepsilon\cos(2E-a)\\
&{}+\tfrac34\varepsilon\varepsilon\cos(2E+2a)
 +\tfrac{13}{4}\varepsilon\varepsilon\cos(2E-2a)\\
&\enspace{}-2ne\cos(2E+M)+2ne\cos(2E-M)\\
&\cos(2(v-V)\mathord{.}-M)=\cos(2E-M)
 +2\varepsilon\cos(2E-M+a)\\
&\qquad{}-2\varepsilon\cos(2E-M-a).
\end{aligned}
\]
\noindent Folglich
\[
\begin{aligned}
&\frac{\mathrm du^2}{\mathrm dv^2}
 \Bigl(\psi p-\pi\frac{\mathrm dp}{\mathrm dv}\Bigr)=\\
&nnh\frac{B^3}{R^3}\frac{\mathrm du^2}{\mathrm dv^2}
 \Bigl\{\tfrac12\frac{p}{h}+\tfrac94nn
 +\tfrac32(1-4\varepsilon\varepsilon)\cos2E-\tfrac34nn\cos4E\\
&\quad{}+\tfrac98\,7\cos E+\tfrac{15}{8}\,7\cos3E\\
&\enspace{}-\tfrac{45}{16}ne\cos M-3ne\cos(2E+M)
 -\tfrac32e(1-2n)\cos(2E-M)\\
&\enspace{}+3\varepsilon\cos(2E+a)-3\varepsilon\cos(2E-a)
 +\tfrac98\varepsilon\varepsilon\cos(2E+2a)
 +\tfrac{39}{8}\varepsilon\varepsilon\cos(2E-2a)\\
&\enspace{}-3e\varepsilon\cos(2E-M+a)+3e\varepsilon\cos(2E-M-a)
 +\tfrac{3}{16}gg\cos(2E+2\lambda)\\
&\enspace{}-\tfrac{9}{16}gg\cos(2E-2\lambda\Bigr\}.
\end{aligned}
\]
\clearpage
\endgroup

\clearpage
\begingroup
\fancyhead{}
\GaussNewcommand{\headrulewidth}{0pt}
\fancypagestyle{VIIPrinted637}{
  \fancyhead[C]{\small THEORIE DER BEWEGUNG DES MONDES.}
  \fancyhead[R]{\small 637}
}
\fancypagestyle{VIIPrinted638}{
  \fancyhead[L]{\small 638}
  \fancyhead[C]{\small NACHLASS.}
}
\fancypagestyle{VIIPrinted639}{
  \fancyhead[C]{\small THEORIE DER BEWEGUNG DES MONDES.}
  \fancyhead[R]{\small 639}
}
\SourceLeaf{643}\thispagestyle{VIIPrinted637}
\par\noindent Da nun \(\dfrac{B^3}{R^3}\dfrac{\mathrm du^2}{\mathrm dv^2}\) schon oben entwickelt ist, und
\[
h=AAk(1-\tfrac12nn-\tfrac34gg),
\]
\noindent so wird endlich die erste Gleichung:
\[
\begin{aligned}
0={}&\frac{\mathrm d\mathrm dp}{\mathrm dv^2}+p(1+\tfrac12nn)\\
&+AAk\Bigl\{-(1+\tfrac{9}{16}n^4-\tfrac34gg-\tfrac{27}{256}nngg+\tfrac{45}{64}g^4)\\
&\hspace{42mm}-\tfrac{15}{8}n^4+\tfrac34nn\varepsilon\varepsilon\Bigr\}\\
&+h\times
\end{aligned}
\]
\[

\]
\begingroup
\GaussNewcommand{\thefootnote}{}
\footnotetext{[*) Die links stehenden Glieder entspringen aus \(p^4\dfrac{\mathrm du^2}{\mathrm dv^2}\dfrac{k}{(1+\theta\theta)^{\frac32}}\), die rechts stehenden aus
\(\dfrac{\mathrm du^2}{\mathrm dv^2}\bigl(\pi\psi-\dfrac{\mathrm dp}{\mathrm dv}\pi\bigr)\).]}
\endgroup
\clearpage
\SourceLeaf{644}\thispagestyle{VIIPrinted638}
\[
%
\]
\noindent Hiedurch gibt nun die Integration
\[
p=h(1+
\]
\[
%
\right]
\end{array}
\]
\begin{center}\rule{4cm}{0.4pt}\end{center}

\clearpage
\endgroup

\clearpage
\begingroup
\fancyhead{}
\GaussNewcommand{\headrulewidth}{0pt}
\fancypagestyle{VIIPrinted641}{
  \fancyhead[C]{\parbox[b]{\dimexpr\headwidth-44pt\relax}{\centering\small
    BEMERKUNGEN.\quad THEORIE DER BEWEGUNG DES MONDES.}}
  \fancyhead[R]{\small 641}
}
\SourceLeaf{646}
\needspace{6\baselineskip}
\pdfbookmark[1]{Bemerkungen zur Theorie der Bewegung des Mondes}{orig-moon-bemerkungen}
\begin{center}BEMERKUNGEN ZUR THEORIE DER BEWEGUNG DES MONDES.\end{center}
\small

\par\noindent\hspace*{\parindent}Die vorstehend abgedruckte »Theorie der Bewegung des Mondes«, die auf einem Convolut von
Blättern steht, ist unvollendet geblieben; ausser dem abgedruckten befinden sich im Nachlass noch zwei
frühere weniger ausgeführte Entwürfe. In \textsc{Gauss}’ wissenschaftlichem Tagebuche findet sich unter 1801
August die Notiz: »\textit{Theoriam motus Lunae aggressi sumus}«; die Entstehung des Manuskripts wird man
thatsächlich in diese Zeit setzen müssen; neben der Handschrift und der Darstellungsweise spricht auch der
Umstand für diese frühe Entstehungsperiode, dass die Anomalien vom Apogäum statt vom Perigäum gezählt
sind, vgl. dazu die Ceresstörungen.

\par\noindent\hspace*{\parindent}Das Interesse, das diese \textsc{Gauss}schen Untersuchungen gegenüber den Methoden anderer, auch späterer
Autoren, bieten, concentrirt sich auf die ihm eigene Behandlung der Differentialgleichungen der Mondbewegung.
Die Durchführung der Integration und die Ermittelung der Störungsglieder ist unvollständig
geblieben, nur die Breitenstörungen sind vollständig, und offenbar hat \textsc{Gauss} diese Papiere später nie
wieder zur Hand genommen; auch hat er sich sonst nirgends darüber geäussert, auch nicht in dem 1802
beginnenden Briefwechsel mit \textsc{Olbers}. Im Jahr 1802 erschien auch bereits der dritte Band von \textsc{Laplaces}
Mécanique céleste, enthaltend die Mondtheorie, wodurch \textsc{Gauss}’ begonnene Entwickelungen überholt
wurden. Auch dieser Umstand, sowie der direkte Anschluss an \textsc{Tobias Mayer} spricht für die erwähnte
frühe Abfassungszeit.

\par\noindent\hspace*{\parindent}Die Form, in der sich schliesslich bei \textsc{Gauss} die Störungen darstellen, ist dieselbe wie die \textsc{Plana}sche
(1832), da beide die Divisoren nach Potenzen der Grösse \(n\) (Verhältniss der Umlaufszeiten von Mond und
Sonne) entwickeln.

\par\noindent\hspace*{\parindent}Einige kleine Zusätze und Verbesserungen sind gemacht worden, um die Resultate wenigstens in den
von \textsc{Gauss} zunächst angenommenen Grenzen vollständig und richtig zu geben. So sind bei der Integration
der zweiten Gleichung des dritten Abschnitts, S.~622, die Glieder in \(\varepsilon\sin(2E\pm a)\) hinzugefügt und in
den folgenden Gleichungen beibehalten worden, obwohl sie, wie \textsc{Gauss} bemerkt, dort fortgelassen werden
können, weil sie auch nach den Integrationen nur von der dritten Ordnung sind. Indessen ist ihre Berücksichtigung
für die zweite Annäherung erforderlich, um die Coefficienten der analogen Glieder im Ausdruck
für \(\frac{\mathrm du^2}{\mathrm dv^2}\pi\), S.~634, richtig zu erhalten.

\par\noindent\hspace*{\parindent}Im vierten Abschnitt ist die Differentialgleichung für \(\theta\) bis auf die Glieder 5.~Ordnung einschliesslich
genau; nach der Integration fehlen also naturgemäss die Glieder, welche durch den Divisor \(n\) in die
5.~Ordnung aufrücken, sowie das Glied in \(\sin(2E-\lambda+2a)\), das den Divisor \(nn\) erhält, und dessen
Fehlen \textsc{Gauss} durch einen \(*\) andeutet; es ergibt sich nach \textsc{Plana} zu \(-\frac{9}{32}n\varepsilon\varepsilon\sin(2E-\lambda+2a)\).
Bei der Transformation auf die \textsc{Mayer}sche Form, S.~631---633, sind die Verzeichnisse der hinzutretenden Glieder,
welche übrigens nicht vollständig sind, beim Abdruck fortgelassen worden. Auch ist die Gegenüberstellung
der \textsc{Gauss}schen und \textsc{Mayer}schen Resultate keiner Controllrechnung unterworfen worden.

\clearpage
\SourceLeaf{647}\thispagestyle{VIIPrinted641}
\par\noindent\hspace*{\parindent}Im fünften Abschnitt hat \textsc{Gauss} die Differentialgleichung für \(p\) nur bis zu den Gliedern vierter Ordnung
einschliesslich aufgestellt; bei der Entwickelung des Ausdrucks für \(\sin 2(v-V)\) sind indessen einige
Glieder dritter Ordnung mitgenommen, weil sie bei der Integration kleine Divisoren erhalten; die beiden
Glieder in Klammern sind hier lediglich deswegen hinzugesetzt, weil \textsc{Gauss} bei Aufstellung des darauf
folgenden Ausdrucks sie berücksichtigt hat. Der schliessliche Ausdruck von \(p\) enthält selbstverständlich
die Glieder niederer als 5.~Ordnung nicht, welche bei der Integration aus solchen 5.~Ordnung entstehen;
einzelne dieser Glieder hatte \textsc{Gauss} zwar schon in seinem Manuscript nachträglich hinzugefügt. Da
das aber nur ganz vereinzelt und flüchtig geschehen ist, und auch vielfach noch nicht die richtigen Werthe
gegeben waren, so wurden sie nicht mitabgedruckt; auch sonst fanden sich einige Unrichtigkeiten vor,
die verbessert worden sind; \textsc{Gauss} hat hier offenbar seine Untersuchungen ziemlich plötzlich abgebrochen,
ohne seine Rechnungen bereits geprüft zu haben.
\begin{flushright}\textsc{Brendel}.\end{flushright}
\par\begin{center}\rule{.24\linewidth}{.4pt}\end{center}
\clearpage
\endgroup

\clearpage
\begingroup
\fancyhead[L]{\small BERICHTIGUNGEN UND ZUSÄTZE.}
\GaussNewcommand{\headrulewidth}{0pt}
\SourceLeaf{648}
\needspace{8\baselineskip}
\pdfbookmark[1]{Berichtigungen und Zusätze}{orig-vii-berichtigungen}
\begin{center}\large BERICHTIGUNGEN UND ZUSÄTZE.\end{center}
\begin{center}\rule{.09\linewidth}{.4pt}\end{center}

\par\noindent\hspace*{\parindent}Seite 39, Zeile 5 statt »imaginarium« lies »imaginariam«.

\par\noindent\hspace*{\parindent}Seite 302, Zeile 13 statt »Art. 117« lies »Art. 177«.

\par\noindent\hspace*{\parindent}Seite 547 sind am Schluss des Ausdrucks für \(\delta\tilde{\omega}\) die in den Bemerkungen auf Seite 607 angeführten
Glieder hinzuzufügen.

\par\noindent\hspace*{\parindent}Seite 547, Zeile 13 v. u. statt »\(142^{\circ}\,23^{\prime}\,38^{\prime\prime}\)« lies »\(42^{\circ}\,23^{\prime}\,38^{\prime\prime}\)«.

\par\noindent\hspace*{\parindent}Seite 561, Zeile 3 statt »[11.]« lies »[12.]«.
\par\begin{center}\rule{.24\linewidth}{.4pt}\end{center}
\clearpage
\endgroup

\clearpage
\begingroup
\fancyhead[L]{\small BEMERKUNGEN ZUM SIEBENTEN BANDE.}
\GaussNewcommand{\headrulewidth}{0pt}
\SourceLeaf{649}
\needspace{8\baselineskip}
\pdfbookmark[1]{Bemerkungen zum siebenten Bande}{orig-vii-volume-note}
\begin{center}\large BEMERKUNGEN ZUM SIEBENTEN BANDE.\end{center}
\begin{center}\rule{.09\linewidth}{.4pt}\end{center}

\par\noindent\hspace*{\parindent}Der vorliegende siebente Band von \textsc{Gauss}’ Werken bringt zunächst den Neudruck der Theoria motus.
Dieselbe ist bekanntlich bereits durch \textsc{Schering} im Jahre 1871 im Verlage von F. A. Perthes in einer den
Bänden I--VI der Gesammtausgabe entsprechenden Ausstattung unter Hinzufügung einiger Notizen aus dem
Nachlass neu herausgegeben worden; es schien aber trotzdem geboten, einen solchen Abdruck auch in den
vorliegenden siebenten Band der Gesammtausgabe aufzunehmen, wobei nach genauer Durchsicht noch einige
weitere Incorrectheiten der ersten Ausgabe verbessert werden konnten; auch wurden die numerischen Beispiele
einer genauen Nachrechnung unterzogen und eine grosse Reihe hier neu aufgefundener Fehler verbessert
oder, wo dies nicht möglich war, wenigstens angegeben. Ferner wurde das Werk durch eine
grosse Anzahl darauf bezüglicher neuer Notizen aus dem Nachlass bereichert.

\par\noindent\hspace*{\parindent}Ausserdem bringt der Band den bisher noch unveröffentlichten gesammten theoretisch-astronomischen
Nachlass von \textsc{Gauss}, vor allem \textsc{Gauss}’ Untersuchungen über die Störungen der Pallas, deren Bekanntmachung
von den Fachmännern seit Jahrzehnten mit Spannung erwartet wurde und die auch noch heut
grosses Interesse bieten werden.

\par\noindent\hspace*{\parindent}Zwei kleinere Aufsätze, welche bereits in Band VI aufgenommen wurden, sind wieder mitabgedruckt
worden, weil es der Zusammenhang mit den Nachlassnotizen wünschenswerth erscheinen liess, nemlich die
Aufsätze über den Zodiakus der Himmelskörper, Seite 313, und über die Tafel zur parabolischen Bewegung,
Seite 371.

\par\noindent\hspace*{\parindent}Die Bearbeitung, wie die Redaction, lag in den Händen von Herrn \textsc{Brendel} in Göttingen.

\par\noindent\hspace*{\parindent}Bei der Bearbeitung der Ceres- und der Pallasstörungen wurde eine weitgehende Ergänzung der
Nachlassnotizen durch den Bearbeiter nothwendig; es sind deshalb die Notizen, für die aus dem Nachlass
meist nur einzelne Formeln und Zahlen entnommen werden konnten, in Petit gesetzt. Ebenso wurde des
Raumes wegen der Petitsatz für den Druck der grössern Zahlentabellen gewählt, auch wenn die Zahlen aus
dem Nachlass stammen.

\par\noindent\hspace*{\parindent}Sonst sind stets, wie in den übrigen Bänden, die Einschaltungen des Bearbeiters durch eckige
Klammern [\,], die Notizen aus dem Briefwechsel u. a., die nicht von \textsc{Gauss} herrühren, in geschweifte
Klammern \(\bigl\{\bigr\}\) gesetzt.

\par\noindent\hspace*{\parindent}Weitere den Abdruck der einzelnen Notizen betreffende Hinweise findet man in den Bemerkungen
des Bearbeiters hinter jeder einzelnen Abtheilung.
\begin{flushright}\textsc{F. Klein}.\end{flushright}
\par\begin{center}\rule{.24\linewidth}{.4pt}\end{center}
\noindent\hfill81\textsuperscript{*}\par
\clearpage
\endgroup

\clearpage
\begingroup
\fancyhead[L]{\small INHALT.}
\GaussNewcommand{\headrulewidth}{0pt}
\begingroup
\GaussNewcommand{\ContentsEntry}[4]{\par\begingroup\leftskip=#1\relax\rightskip=0pt plus 1fil\parfillskip=0pt\hangindent=1.5em\hangafter=1\noindent#2\nobreak\hspace{.4em}\mbox{#4}\nobreak\hspace{.5em}\hfill\mbox{#3}\par\endgroup}
\GaussNewcommand{\ContentsPoint}{\hbox to .38em{\hfil.\hfil}}
\GaussNewcommand{\ContentsText}[2]{\par\begingroup\leftskip=#1\relax\hangindent=1.5em\hangafter=1\noindent#2\par\endgroup}
\GaussNewcommand{\ContentsHeading}[1]{\needspace{4\baselineskip}\begin{center}#1\end{center}}
\GaussNewcommand{\ContentsRule}{\begin{center}\rule{.14\linewidth}{.4pt}\end{center}}
\GaussNewcommand{\ContentsJupiter}{\text{\mdseries\GaussWasy{88}}}
\GaussNewcommand{\ContentsPallas}{\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}}
\SourceLeaf{650}
\needspace{10\baselineskip}
\pdfbookmark[1]{Inhalt}{orig-vii-historical-inhalt}
\ContentsHeading{{\Large INHALT.}}
\ContentsHeading{{\large GAUSS WERKE BAND VII.}\\THEORETISCHE ASTRONOMIE.}
\ContentsRule
\ContentsHeading{THEORIA MOTUS CORPORUM COELESTIUM IN SECTIONIBUS\\CONICIS SOLEM AMBIENTIUM.}
\ContentsEntry{1.5em}{Praefatio}{Seite 3}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsText{1.5em}{Liber primus. Relationes generales inter quantitates, per quas corporum coelestium motus circa solem definiuntur.}
\ContentsEntry{3em}{Sectio I. Relationes ad locum simplicem in orbita spectantes}{--- 13}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{3em}{Sectio II. Relationes ad locum simplicem in spatio spectantes}{--- 59}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{3em}{Sectio III. Relationes inter locos plures in orbita}{--- 100}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{3em}{Sectio IV. Relationes inter locos plures in spatio}{--- 148}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsText{1.5em}{Liber secundus. Investigatio orbitarum corporum coelestium ex observationibus geocentricis.}
\ContentsEntry{3em}{Sectio I. Determinatio orbitae e tribus observationibus completis}{--- 155}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{3em}{Sectio II. Determinatio orbitae e quatuor observationibus, quarum duae tantum completae sunt}{--- 222}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{3em}{Sectio III. Determinatio orbitae observationibus quotcunque quam proxime satisfacientis}{--- 236}{}
\ContentsEntry{3em}{Sectio IV. De determinatione orbitarum, habita ratione perturbationum}{--- 258}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Tabulae}{--- 263}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{0pt}{Bemerkungen}{--- 281}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsRule
\ContentsHeading{ZUSÄTZE ZUR THEORIA MOTUS CORPORUM COELESTIUM\\UND ANDERE NACHTRÄGE ZUR ELLIPTISCHEN BEWEGUNG.}
\ContentsText{0pt}{I. Zusätze zur Theoria motus.}
\ContentsText{1.5em}{\textit{Nachlass.}}
\ContentsEntry{1.5em}{Zu Art. 7. Genäherte Formeln für die grösste Mittelpunktsgleichung}{--- 291}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Zu Art. 53. Projection einer Planetenbahn auf die Ekliptik}{--- 291}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}

\SourceLeaf{651}
\needspace{4\baselineskip}
\noindent\hfill INHALT.\hfill 645\par
\ContentsEntry{1.5em}{Zu Art. 70. Zur Berechnung der Parallaxe}{Seite 295}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Zu Art. 76--77. Allgemeine Differentialformeln für die geocentrischen Örter der Planeten}{--- 296}{\ContentsPoint}
\ContentsEntry{1.5em}{Zu Art. 78. Directe Auflösung der Gleichungen \(\sin(P-A)=k\sin(Q-B),\ \sin(P-A')=k'\sin(Q-B')\)}{--- 297}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Zu Art. 88--90. Näherungsformel, um aus \(\sin\frac14\varphi\) den Logarithmen von \(\dfrac{\varphi-\sin\varphi}{\frac43\sin\frac12\varphi^3}\) zu finden; Vorschriften, um den Logar. Sinus eines kleinen Bogens zu finden}{--- 299}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsText{1.5em}{\textit{Veröffentlichungen.}}
\ContentsEntry{1.5em}{Zu Art. 90 und 100. Zur Auflösung der Aufgabe, aus zweien Radiis vectoribus und dem eingeschlossenen Winkel die elliptischen oder hyperbolischen Elemente zu bestimmen}{--- 300}{\ContentsPoint}
\ContentsEntry{1.5em}{Zu Art. 114 und 177. Druckfehler in Dr. \textsc{Gauss}’ Theoria motus etc. vom Senator Bar. \textsc{Oriani}; über das Integral \(\int\limits_0^\infty e^{-tt}\mathrm{d}t=\frac12\BareRoot{\pi}\)}{--- 301}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\kern.38em\ContentsPoint}
\ContentsText{1.5em}{\textit{Nachlass.}}
\ContentsEntry{1.5em}{Zu Art. 138. Criterium des Falls, wo der die geocentrische Bewegung tangirende grösste Kreis durch den Sonnenort geht}{--- 303}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Zu Art. 140. Ableitung einiger Gleichungen dieses Artikels}{--- 304}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsText{1.5em}{\textit{Veröffentlichung.}}
\ContentsEntry{1.5em}{Zu Art. 182--184. Berichtigungen}{--- 307}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsText{1.5em}{\textit{Nachlass.}}
\ContentsEntry{1.5em}{Zu Art. 183. Bestimmung der wahrscheinlichen Fehler der Resultate der Methode der kleinsten Quadrate}{--- 307}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Zusammenhang des Initialzustandes mit den Elementen einer Planetenbahn}{--- 309}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Über die Verbesserung der Elemente eines Planeten durch vier beobachtete Oppositionen}{--- 310}{\ContentsPoint}
\ContentsEntry{1.5em}{Differentialformeln bei Berechnung der Oppositionen}{--- 311}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsText{0pt}{II. Über die Zodiaken der Himmelskörper.}
\ContentsText{1.5em}{\textit{Veröffentlichung.}}
\ContentsEntry{1.5em}{Schreiben des Herrn Geheimen Hofraths \textsc{Gauss} an den Herausgeber der Astronomischen Nachrichten}{--- 313}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsText{1.5em}{\textit{Nachlass.}}
\ContentsEntry{1.5em}{Zodiakus auf der Himmelskugel}{--- 316}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Zodiakus}{--- 319}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{0pt}{Bemerkungen}{--- 322}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsRule
\ContentsHeading{ZUR PARABOLISCHEN BEWEGUNG.}
\ContentsText{0pt}{I. Zur Cometenbahnbestimmung.}
\ContentsText{1.5em}{\textit{Nachlass.}}
\ContentsEntry{1.5em}{Parabolische Bewegung. Zeit durch zwei Radios vectores und Chorde}{--- 325}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Zur Berechnung der Chorde aus der Zeit und der Summe der beiden Radien}{--- 327}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Zur parabolischen Bewegung. Bestimmung der Elemente durch zwei Radios vectores und Chorde}{--- 327}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Verhältniss von Dreieck und Sector zwischen zwei Radiis vectoribus in der parabolischen Bewegung}{--- 329}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}

\SourceLeaf{652}
\needspace{4\baselineskip}
\noindent 646\hfill INHALT.\hfill\mbox{}\par
\ContentsText{1.5em}{\textit{Briefwechsel.}}
\ContentsEntry{1.5em}{Annäherungsformel für die Zwischenzeit: \textsc{Gauss} an \textsc{Olbers} 1815 Januar 7}{Seite 332}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{13em}{\textsc{Gauss} an \textsc{Olbers} 1815 Januar 13}{--- 335}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsText{1.5em}{\textit{Nachlass.}}
\ContentsEntry{1.5em}{Allgemeine Theorie der Berechnung der Cometenbahnen, nebst Anwendung auf den zweiten Cometen des Jahrs 1813}{--- 338}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsText{1.5em}{\textit{Briefwechsel.}}
\ContentsText{1.5em}{Supplement zur Theoria motus corporum coelestium:}
\ContentsEntry{10em}{\textsc{Gauss} an \textsc{Olbers} 1815 Mai 29}{--- 350}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{10em}{\textsc{Gauss} an \textsc{Olbers} 1815 Juni 24}{--- 350}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsText{0pt}{II. Zur Berechnung der wahren Anomalie in der parabolischen Bewegung.}
\ContentsText{1.5em}{\textit{Nachlass.}}
\ContentsEntry{1.5em}{Tabula nova motus parabolici}{--- 351}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsText{1.5em}{\textit{Briefwechsel.}}
\ContentsText{1.5em}{Zur Berechnung der Tafel für die parabolische Bewegung:}
\ContentsEntry{10em}{\textsc{Gauss} an \textsc{Encke} 1815}{--- 368}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{10em}{\textsc{Gauss} an \textsc{Olbers} 1816 Februar 16}{--- 370}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsText{1.5em}{\textit{Veröffentlichung.}}
\ContentsEntry{1.5em}{Schreiben des Herrn Hofraths \textsc{Gauss} an den Herausgeber der Astronomischen Nachrichten 1843 April}{--- 371}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{0pt}{Bemerkungen}{--- 373}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsRule
\ContentsHeading{STÖRUNGEN DER CERES.}
\ContentsText{0pt}{I. Erste Methode.}
\ContentsText{1.5em}{\textit{Briefwechsel:}}
\ContentsEntry{1.5em}{\textsc{Gauss} an \textsc{Olbers} 1802 October 12}{--- 377}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Gauss} an \textsc{Olbers} 1802 October 26}{--- 378}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Gauss} an \textsc{Gerling} 1815 December 28}{--- 378}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsText{1.5em}{\textit{Nachlass.}}
\ContentsEntry{1.5em}{Die Störungen der Planeten}{--- 378}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsText{0pt}{II. Tafeln für die Störungen der Ceres.}
\ContentsText{1.5em}{\textit{Briefwechsel:}}
\ContentsEntry{1.5em}{\textsc{Gauss} an \textsc{Olbers} 1802 December 3}{--- 396}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Gauss} an \textsc{Olbers} 1802 December 21}{--- 396}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Gauss} an \textsc{Olbers} 1803 Januar 4}{--- 397}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Gauss} an \textsc{Olbers} 1803 März 1}{--- 399}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Gauss} an \textsc{Olbers} 1803 April 8}{--- 399}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Gauss} an \textsc{Olbers} 1805 Januar 25}{--- 400}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsText{0pt}{III. Zweite Methode.}
\ContentsEntry{1.5em}{\textit{Briefwechsel:} \textsc{Gauss} an \textsc{Olbers} 1805 Mai 10}{--- 401}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}

\SourceLeaf{653}
\needspace{4\baselineskip}
\noindent\hfill INHALT.\hfill 647\par
\ContentsEntry{1.5em}{\textit{Nachlass:} Ausführung der Rechnung}{Seite 402}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textit{Briefwechsel:} \textsc{Gauss} an \textsc{Olbers} 1805 Juli 2}{--- 407}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{0pt}{Bemerkungen}{--- 410}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsRule
\ContentsHeading{STÖRUNGEN DER PALLAS.}
\ContentsText{0pt}{I. \textit{Briefwechsel:}}
\ContentsEntry{1.5em}{\textsc{Gauss} an \textsc{Olbers} 1806 Januar 3}{--- 413}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Gauss} an \textsc{Olbers} 1810 August 6}{--- 413}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Gauss} an \textsc{Olbers} 1810 October 24}{--- 414}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Gauss} an \textsc{Olbers} 1810 November 26}{--- 415}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Gauss} an \textsc{Olbers} 1810 November 30}{--- 417}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Gauss} an \textsc{Olbers} 1810 December 13}{--- 418}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Olbers} an \textsc{Gauss} 1810 December 19}{--- 419}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Gauss} an \textsc{Schumacher} 1811 Januar 6}{--- 419}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Olbers} an \textsc{Gauss} 1811 Januar 26}{--- 419}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Schumacher} an \textsc{Gauss} 1811 Juni 31}{--- 419}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Gauss} an \textsc{Olbers} 1811 August 12}{--- 420}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Olbers} an \textsc{Gauss} 1812 April 5}{--- 421}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Gauss} an \textsc{Bessel} 1812 Mai 5}{--- 421}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Olbers} an \textsc{Gauss} 1812 Mai 12}{--- 421}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Gauss} an \textsc{Olbers} 1813 April 8}{--- 422}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Gauss} an \textsc{Olbers} 1813 Juli 2}{--- 422}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Gauss} an \textsc{Olbers} 1814 April 23}{--- 422}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Gauss} an \textsc{Bessel} 1814 Mai 18}{--- 424}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Gauss} an \textsc{Olbers} 1814 Juni 15}{--- 424}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Gauss} an \textsc{Olbers} 1814 September 25}{--- 425}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Gauss} an \textsc{Olbers} 1814 December 31}{--- 425}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Olbers} an \textsc{Gauss} 1815 Januar 25}{--- 426}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Gauss} an \textsc{Olbers} 1816 Januar 8}{--- 426}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Gauss} an \textsc{Olbers} 1816 Februar 16}{--- 426}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Olbers} an \textsc{Gauss} 1816 März 7}{--- 427}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Gauss} an \textsc{Olbers} 1816 Juli 24}{--- 428}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Gauss} an \textsc{Olbers} 1817 Februar 15}{--- 428}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Gauss} an \textsc{Olbers} 1817 December 2}{--- 429}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Gauss} an \textsc{Encke} 1818 März 25}{--- 430}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Gauss} an \textsc{Olbers} 1818 März 31}{--- 431}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Gauss} an \textsc{Schumacher} 1822 März 17}{--- 431}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Gauss} an \textsc{Gerling} 1834 Februar 8}{--- 432}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Encke} an \textsc{Gauss} 1834 October 4}{--- 432}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Gauss} an \textsc{Encke} 1834 October 13}{--- 433}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Hansen} an \textsc{Gauss} 1843 Februar 7}{--- 433}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Gauss} an \textsc{Hansen} 1843 März 11}{--- 436}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Gauss} an \textsc{Bessel} 1843 März 21}{--- 437}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}

\SourceLeaf{654}
\needspace{4\baselineskip}
\noindent 648\hfill INHALT.\hfill\mbox{}\par
\ContentsText{0pt}{II. \textit{Nachlass.} Exposition d’une nouvelle méthode de calculer les perturbations planétaires avec l’application au calcul numérique des perturbations du mouvement de Pallas.}
\ContentsEntry{1.5em}{Préface}{Seite 439}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Section I. Mouvement elliptique}{--- 440}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Section II. Variations instantanées des élémens, produites par les perturbations}{--- 449}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Section III. Méthode de calculer les variations finies des élémens pendant un tems limité}{--- 460}{}
\ContentsEntry{1.5em}{Section IV. Erster Entwurf. Principes de la détermination du mouvement pour un tems illimité}{--- 465}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Section IV. Zweiter Entwurf. Développement des fonctions périodiques en séries}{--- 469}{\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsText{0pt}{III. \textit{Nachlass.} Specielle Störungen der Pallas durch Jupiter. Erste Rechnung.}
\ContentsEntry{1.5em}{Ableitung der Formeln}{--- 473}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Zum Grunde gelegte Elementensysteme}{--- 474}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Berechnung der Störungen}{--- 475}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Bestimmung der Normalelemente}{--- 479}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsText{0pt}{IV. \textit{Nachlass.} Specielle Störungen der Pallas durch Jupiter. Zweite Rechnung.}
\ContentsEntry{1.5em}{Berechnung der Störungen}{--- 483}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Bestimmung der Normalelemente}{--- 486}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsText{0pt}{V. \textit{Nachlass.} Allgemeine Störungen der Pallas durch Jupiter. Erste Rechnung.}
\ContentsEntry{1.5em}{Formeln für die Variation der Elemente}{--- 489}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Entwickelung einer periodischen Function in eine Reihe}{--- 491}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Praktische Anwendung des Vorigen}{--- 496}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Rechnungsbeispiel}{--- 500}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Entwickelung einer periodischen Function zweier Veränderlicher}{--- 505}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Berechnung und Entwickelung der störenden Kräfte}{--- 507}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Störungen der Neigung und der Länge des Knoten}{--- 513}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Störungen des Perihels}{--- 519}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Störungen des Logarithmen des halben Parameters}{--- 521}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Störungen des Logarithmen der halben grossen Axe}{--- 522}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Störungen des ersten Theils der Epoche}{--- 524}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Störungen des zweiten Theils der Epoche}{--- 525}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Bestimmung der Normalelemente}{--- 526}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsText{0pt}{VI. \textit{Nachlass.} Allgemeine Störungen der Pallas durch Jupiter. Zweite Rechnung.}
\ContentsEntry{1.5em}{Berechnung und Entwickelung der störenden Kräfte; Formeln für die Variation der Elemente}{--- 529}{}
\ContentsEntry{1.5em}{Störungen der Neigung und der Länge des Knoten}{--- 542}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Störungen des Perihels}{--- 545}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Störungen des Excentricitätswinkels}{--- 548}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Störungen des Logarithmen der halben grossen Axe}{--- 549}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Störungen des ersten Theils der Epoche}{--- 550}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Störungen des zweiten Theils der Epoche}{--- 552}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Vereinigung der Störungen der Epoche}{--- 554}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Praktische Integration der vom Argument \(18\ContentsJupiter-7\ContentsPallas\) abhängenden Gleichungen}{--- 557}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Rationales Verhältniss der Umlaufszeiten von Pallas und Jupiter}{--- 557}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}

\SourceLeaf{655}
\needspace{4\baselineskip}
\noindent\hfill INHALT.\hfill 649\par
\ContentsEntry{1.5em}{Bestimmung der Normalelemente}{Seite 559}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Verbesserung der Jupitermasse}{--- 561}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsText{0pt}{VII. Tafeln für die Störungen der Pallas durch Jupiter.}
\ContentsEntry{1.5em}{\textit{Briefwechsel:} Proberechnung: \textsc{Gauss} an \textsc{Encke} 1816 August 5}{--- 565}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Formeln zur Berechnung der Tafeln}{--- 567}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsText{1.5em}{\textit{Briefwechsel:} Schema für die Ausführung der Rechnungen:}
\ContentsEntry{7em}{\textsc{Gauss} an \textsc{Encke} 1816 November 7 und 1877 März 3}{--- 568}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textit{Nachlass:} Tafeln}{--- 572}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsText{0pt}{VIII. Störungen der Pallas durch Saturn, berechnet von \textsc{Nicolai}.}
\ContentsText{1.5em}{\textit{Nachlass.}}
\ContentsEntry{1.5em}{Formeln für die Variation der Elemente}{--- 578}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsText{1.5em}{\textit{Briefwechsel.}}
\ContentsText{1.5em}{Störungen des Logarithmen der halben grossen Axe, des ersten Theils der Epoche, der Neigung und der Länge des Knoten:}
\ContentsEntry{10em}{\textsc{Nicolai} an \textsc{Gauss} 1814 März 19}{--- 579}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsText{1.5em}{Störungen des Excentricitätswinkels und der Länge des Perihels:}
\ContentsEntry{10em}{\textsc{Nicolai} an \textsc{Gauss} 1814 am Charfreitage}{--- 581}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Störungen des zweiten Theils der Epoche: \textsc{Nicolai} an \textsc{Gauss} 1814 April 22}{--- 583}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Controlle der Rechnungen: \textsc{Nicolai} an \textsc{Gauss} 1814 August 6}{--- 584}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Vereinigung beider Theile der Epoche: \textsc{Nicolai} an \textsc{Gauss} 1815 März 18 und Juli 17}{--- 585}{\ContentsPoint\ContentsPoint}
\ContentsText{0pt}{IX. \textit{Nachlass.} Störungen der Pallas durch Mars.}
\ContentsEntry{1.5em}{Formeln für die Variation der Elemente; Berechnung der störenden Kräfte}{--- 587}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Entwickelung der störenden Kräfte}{--- 591}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Störungen des Logarithmen der halben grossen Axe, des ersten Theils der Epoche und des Excentricitätswinkels}{--- 593}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Über die Convergenz der Reihen für die störenden Kräfte; andere Methode ihrer Entwickelung durch Einführung eines Factors \(\lambda\)}{--- 594}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Bestimmung des Factors \(\lambda\)}{--- 594}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Aufstellung der Reihen für die störenden Kräfte}{--- 596}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Andere Methode zur Bestimmung des Factors \(\lambda\); Auflösung der Gleichung \(a+b\cos2u=\cos(u+D)\)}{--- 599}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{0pt}{Bemerkungen}{--- 601}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsRule
\ContentsHeading{THEORIE DER BEWEGUNG DES MONDES.}
\ContentsText{0pt}{\textit{Nachlass.}}
\ContentsEntry{1.5em}{Erster Abschnitt. Fundamentalgleichungen für die Bewegung des Mondes}{--- 613}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Zweiter Abschnitt. Integration der Fundamentalgleichungen mit Beiseitesetzung der Störungskräfte der Sonne}{--- 617}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\medskip\noindent VII.\hfill 82\par

\SourceLeaf{656}
\needspace{4\baselineskip}
\noindent 650\hfill INHALT.\hfill\mbox{}\par
\ContentsEntry{1.5em}{Dritter Abschnitt. Erste Annäherung}{Seite 620}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Vierter Abschnitt. Zweite Annäherung zur Breite}{--- 626}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Fünfter Abschnitt. Zweite Annäherung zur Länge}{--- 634}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{0pt}{Bemerkungen}{--- 640}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsRule
\ContentsEntry{0pt}{Berichtigungen und Zusätze}{--- 642}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{0pt}{Bemerkungen zum siebenten Bande}{--- 643}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\begin{center}\rule{.28\linewidth}{.4pt}\end{center}
\bigskip
\begin{center}\small Göttingen, Druck der Dieterichschen Univ.-Buchdruckerei (W. Fr. Kaestner).\end{center}
\endgroup

\clearpage
\endgroup

\clearpage
\SourceLeaf{657}
\thispagestyle{empty}
\null
\clearpage
\SourceLeaf{658}
\thispagestyle{empty}
\begingroup
\setlength{\fboxsep}{5pt}
\setlength{\fboxrule}{.8pt}
\noindent\fbox{\begingroup\setlength{\fboxrule}{.35pt}\fbox{%
\begin{minipage}{\dimexpr\linewidth-4\fboxsep-2.3pt\relax}
\footnotesize
\GaussNewcommand{\CatalogueEntry}[2]{\par\begingroup\raggedright\noindent\hangindent=4em\hangafter=1\makebox[4em][r]{#1\quad}#2\par\endgroup}
\begin{center}
{\Large C. F. GAUSS WERKE}\\[.8em]
HERAUSGEGEBEN VON DER KGL. GESELLSCHAFT DER WISSENSCHAFTEN\\
ZU GÖTTINGEN.\\[.6em]
IN COMMISSION BEI B. G. TEUBNER IN LEIPZIG.\\[.6em]
\rule{.2\linewidth}{.3pt}
\end{center}
\begin{center}\large A. AUSGABE AUF DRUCKPAPIER.\end{center}
\CatalogueEntry{Band I.}{DISQUISITIONES ARITHMETICAE. Zweiter Abdruck. 1870. \mbox{Preis Mk. 20.---.}}
\CatalogueEntry{II.}{HÖHERE ARITHMETIK. Zweiter Abdruck. 1876. \mbox{Preis Mk. 20.---.}}
\CatalogueEntry{}{Nachträge zum ersten Abdruck des zweiten Bandes. 1876. \mbox{Preis Mk. 2.---.}}
\CatalogueEntry{III.}{ANALYSIS. Zweiter Abdruck. 1876. \mbox{Preis Mk. 20.---.}}
\CatalogueEntry{IV.}{WAHRSCHEINLICHKEITSRECHNUNG UND GEOMETRIE. Zweiter Abdruck. 1880. \mbox{Preis Mk. 25.---.}}
\CatalogueEntry{V.}{MATHEMATISCHE PHYSIK. Zweiter Abdruck. 1877. \mbox{Preis Mk. 25.---.}}
\CatalogueEntry{VI.}{ASTRONOMISCHE ABHANDLUNGEN UND AUFSÄTZE. 1874. \mbox{Preis Mk. 33.---.}}
\CatalogueEntry{VII.}{THEORIA MOTUS UND THEORETISCH-ASTRONOMISCHER NACHLASS. (Parabolische Bewegung, Störungen der Ceres und der Pallas, Theorie des Mondes.) 1906. \mbox{Preis Mk. 30.---.}}
\CatalogueEntry{VIII.}{ARITHMETIK, ANALYSIS, WAHRSCHEINLICHKEITSRECHNUNG, GEOMETRIE. (Nachträge zu Band I---IV.) 1900. \mbox{Preis Mk. 24.---.}}
\CatalogueEntry{IX.}{GEODÄSIE. (Fortsetzung von Band IV.) 1903. \mbox{Preis Mk. 26.---.}}
\medskip
\noindent Band X nebst einem Generalregister befindet sich in Vorbereitung.\par
\begin{center}\large B. AUSGABE AUF SCHREIBPAPIER.\end{center}
\noindent Band I---VI (nur vollständig abzugeben). \mbox{Preis Mk. 180.---.}\par
\noindent Band VII. \mbox{Preis Mk. 37.---.}\par
\noindent Band VIII. \mbox{Preis Mk. 30.---.}\par
\noindent Band IX. \mbox{Preis Mk. 32.---.}\par
\begin{center}\rule{.2\linewidth}{.3pt}\end{center}
\par\noindent\hspace*{\parindent}Berichte über den Stand der Herausgabe von \textsc{Gauss}’ Werken werden, von 1898
beginnend, alljährlich in den Nachrichten der Kgl. Gesellschaft der Wissenschaften zu
Göttingen (geschäftliche Mittheilungen) veröffentlicht.
\begin{center}
\rule{.54\linewidth}{.4pt}\\[.8em]
{\large\addfontfeatures{LetterSpace=14}GÖTTINGEN}\\[.8em]
GEDRUCKT IN DER DIETERICHSCHEN UNIVERSITÄTS-BUCHDRUCKEREI\\[.6em]
W. FR. KAESTNER.\\[.8em]
\rule{.54\linewidth}{.4pt}
\end{center}
\end{minipage}}\endgroup}
\endgroup

\clearpage
\thispagestyle{empty}
\pdfbookmark[0]{Modern edition: authorship and sources}{orig-modern-edition-notice}\hypertarget{orig-modern-edition-notice}{}\zlabel{orig-modern-edition-notice}
\begingroup
\pagestyle{empty}
\footnotesize\raggedright
\enlargethispage{2\baselineskip}
\setlength{\parindent}{0pt}\setlength{\parskip}{.5\baselineskip}
{\large Modern edition: authorship and sources\par}
Historical author: Carl Friedrich Gauss. The historical editors, correspondents, contributors and issuing institutions retain the attributions printed in the source and reproduced in the historical text. Their writing is not attributed to an AI system.

Source edition: Carl Friedrich Gauss, \emph{Werke}, Band VII, 1906, containing \emph{Theoria motus corporum coelestium in sectionibus conicis solem ambientium}, Hamburg, 1809. Digital witness: \href{https://gdz.sub.uni-goettingen.de/id/PPN236008730}{Göttinger Digitalisierungszentrum, PPN236008730}.

This original-language edition contains the historical titles, complete Praefatio and Contenta, Articles 1--\GaussCurrentLastArticle, the Tabulae part-title and complete Tables I--\GaussCurrentLastTable, Figures 1--\GaussCurrentFigureCount, \GaussCurrentBemerkungenScope, and the Zusätze part-title, Nachlass heading and complete items 1--\GaussCurrentLastZusatz, through [18.], \GaussCurrentZusatzRemarksScope, including Oriani’s corrections, the historical note and reply by Gauss, the ninth and tenth items’ geometric proofs and editable orbital and spherical diagrams, the eleventh item’s historical correction notice, the twelfth item’s determination of probable errors in least-squares results, the thirteenth item’s relations between initial state and orbital elements, the fourteenth item’s correction of planetary elements from four oppositions, the fifteenth item’s differential formulas with a Pallas example, and the sixteenth item’s discussion of celestial zodiacs with Goldschmidt’s Iris table. The part-title Zur parabolischen Bewegung, Nachlass und Briefwechsel heading and complete notes 1--\GaussCurrentLastParabolicNote{} on elapsed time from two radius vectors and their chord, the inverse calculation of the chord, determination of the orbital elements, the triangle-to-sector relation with its logarithm table, and Gauss’s letters to Olbers of 7 and 13 January 1815 with a worked calculation and the subsequent reduction of the cometary-orbit problem, followed by the general theory of cometary-orbit calculation and its full example for the second comet of 1813, and the letters to Olbers of 29 May and to Bessel of 24 June 1815 concerning the proposed supplement and parabolic-motion table, are also included. The Nachlass und Veröffentlichung heading, the second part on the true anomaly in parabolic motion, and explanatory Articles 1--\GaussCurrentLastTabulaNovaArticle{} of Tabula nova motus parabolici are included, completing its explanation, together with \GaussCurrentTabulaNovaTableScope. \GaussCurrentPostTabulaNovaScope{} are also included. \GaussCurrentCeresScope{} are also included. \GaussCurrentPallasScope{} are also included. The second fragment [11] of Nachlass VI, printed pages 561--564, is included; the figures and row labels that the binding hides on printed pages 562 and 563 are described below. The included letter [1] of Nachlass VII begins at the page 565 position and ends on page 567 before [2]. Historical wording, mathematical expressions and notes are retained. Modern fonts and reflow represent content rather than historical type identity. Qualified readings are described in the accompanying README.

AI-transcribed text, AI-produced source comparisons and typesetting, and AI-created editable mathematical drawings: OpenAI GPT-6 Astra (max). This credit concerns the modern encoding and does not replace historical authorship. Pages added and corrected on 9 December 2026. The blank verso of the title leaf (scan page 7) and the second fragment [11] of Nachlass VI (printed page 561 from its heading [11.], and printed pages 562--564) were added. Printed pages 562--564 were AI-transcribed by Claude Opus 5.5 at effort xhigh (Message Batches API, 8 December 2026); the rest of printed page 561 was AI-transcribed, and the added pages were compared line by line with the Göttingen scans and the Toronto copy (Internet Archive, werkehrsgvonderg07gausuoft), by Claude Opus 5.5 at effort max (9 December 2026). The same comparison was made for printed pages 173--183 of Theoria motus and 384--394 of the Störungen der Ceres, which the edition already contained, and the following were corrected there: on page 173, a display of four definitions set as the one line the print has, and the comma-shaped mark under \(\theta''\) in its first denominator; on page 174, the comma after the fraction \(\theta\theta''/2rr'r''\), the bold \(\boldsymbol{x}\) and \(\boldsymbol{y}\), and a speck that had been read as a point in a display; on page 175, a speck that had been read as an accent on methodum; on pages 178 and 183, the round epsilon of the print; on page 179, the turned e that ends substituere, a misprint now kept as printed; on page 182, the parentheses of \(\sin(A''D'-\delta'')\), which the Göttingen image loses; on pages 384, 386 and 394, a speck that had been read as a dot over an equals sign and two specks that had been read as points; on page 386, the Greek \(\alpha\) in \(t-\alpha\); on page 387, the closing point of formula [14]; on pages 391 and 394, the closing points of two displays on the base line, as printed; on page 391, the letterspacing of oben; on page 392, a mark of the Göttingen copy that had been read as a bar over \(\tilde\omega'\); on page 390, the round epsilon in \(v=nt+\varepsilon-2e\sin M\). Three letter forms were then set as printed throughout the volume, after a look at a spread of 43 pages across its sections (listed as form checks in the record of the check): the round epsilon of the print in place of the lunate form at 306 places in 40 parts; the italic capitals of the formulas, which the print sets bold on every page looked at, in every section of the volume, now taken from the bold math italic (upright and Fraktur capitals are unchanged); and the article numbers of Theoria motus (1--192) and of the Exposition d’une nouvelle méthode (1--25, the second draft 21--22), which the print sets bold, while the article numbers of the Tabula nova and the editors’ bracketed numbers stay in roman as printed. A few tables and one display were set slightly tighter so that the wider bold capitals still fit. These changes are AI-produced.

In Tabula nova, Pars II, printed page 359, the final digit of argument 5,354 and the zero in 20,228 at argument 5,294 are qualified readings from incomplete contours. The point above the final 6 of the value at 5,012 records an observed mark without assigning mathematical meaning; its printing intent is uncertain. On printed page 360, the filled superscript mark after 67 in the second block’s first row and the final digit of argument 5,620 are read as zero with support from corresponding forms and the comparison witness; their principal interiors are not fully visible. In Pars III, printed page 367, the seconds digit at argument 32200 is read as 8 from a surviving lower loop and crossing stroke; its upper loop is incomplete and the reading remains qualified. In the Encke letter, printed page 368, a lowered colon represents two vertically separated contours beside the first denominator A. Their punctuation identity and printing intent are uncertain; damaged type or printing/imaging irregularity remain alternatives. No mathematical meaning is assigned to the mark. The comma following the logarithmic interpolation fraction on printed page 369 is represented at its observed fraction-bar height. In the letter of 1 April 1843, the first calculation on printed page 372 reads the dense exponent over q as 3/2 with qualified confidence; the clearer earlier definition supports this reading, while a faint comparison witness does not resolve every stroke. A lowered period after Gleichung on printed page 373 represents a detached point at descender height; its punctuation identity and printing intent remain uncertain. In the editorial Bemerkungen on printed page 374, the comma following the sector-to-triangle fraction is represented at its observed fraction-bar height; its printing intent remains uncertain.
 In Ceres section [2], printed page 378, the first denominator exponent in the definition of R is read as 3 with support from the comparison witness; its dense principal contour also admits a reading of 2 or filled/damaged type. The final prime and closing parenthesis in the second root are qualified readings from bent and fragmentary contours. The raised formula punctuation on printed pages 378–381 represents observed positions without added mathematical meaning; printing intent remains uncertain.
 In Ceres section [3], printed page 382, the two raised commas retain their observed positions. A plus with a detached lower stroke is represented by a normal editable plus without a claim of continuous ink; the cause of the interruption is uncertain. The printed unprimed M in the Delta-w definition is retained.
 In Ceres section [4], the point above the equals sign in the first geometric-mean relation and the low point after P in the C relation retain their observed positions without added mathematical meaning. Their printing intent is uncertain. The raised comma after the limiting P expression and the printed root with following fractional exponent are retained.
 In Ceres section [5], the final M and closing parenthesis of the first integrated product are supplied by the Internet Archive witness, native page 397; the corresponding GDZ expression ends visibly at the preceding 2. The witness parenthesis survives as a lower curved stroke, so its reading is qualified. The printed coefficients 35/24 and 11/8 and the expression 3entM are retained without mathematical emendation.
 In Ceres section [6], the two terminal M letters in the second velocity row are supplied by the Internet Archive witness, native page 399; both endings are lost at the right edge of the GDZ image. The adjacent closing parentheses and final brace are qualified reconstructed readings: surviving fragments, the opening delimiters and the recovered expression support them, but the complete glyph contours are not resolved. Ordinary and Fraktur B, the unprimed e in the fourth velocity result, all 98 leader points and six underlines follow the principal without mathematical emendation.
 In Ceres section [7], the first f coefficient is 1/24, and the integration constants retain the printed primes. One horizontal mark above a primed tilded omega is represented by an additional bar without assigning it mathematical meaning. The a-like Greek alpha reading has moderate character confidence: its low right foot differs from the curled Latin a, while the recovered reading and its pairing with beta provide supporting context. Several omega-primes contact closing-parenthesis contours; modern separate glyphs do not assert separate historical ink. Raised terminal punctuation and twelve individual leader points retain their observed positions.
 In Ceres section [8], a compact detached point below and to the right of the first sine identity is represented by a lowered period; its punctuation identity and printing intent remain uncertain. The terminal point of the complete periodic-latitude formula is represented at fraction-bar height without a multiplication meaning. A small irregular rising contour below the minus in XI is not confidently a separate sign. Incidental ink, damaged type, printing or imaging irregularity remain possible.
 In the Ceres perturbation-table letters, short horizontal strokes above the left of N in Nov. and above the right of n in angezeigten are represented by editable short rules. Raised points between die and VII. and after und before C,D retain their observed positions. These readings have high contour and position confidence but uncertain punctuation identity or printing intent; no additional linguistic or mathematical meaning is assigned. Irregular contours near ist, als, und in the formula array, gehen and Methode are not confidently separate signs. Incidental ink, damaged type, printing or imaging irregularity remain possible. The Ceres, Jupiter, Pallas, opposition and ascending-node symbols retain their distinct identities; modern fonts do not reproduce historical type.
 In the letter of 10 May 1805, the final astronomical symbols are Pallas and Juno, read from their pointed-loop and radiating-star heads with lower crosses. The opening parenthesis before denn survives in separated upper and lower curved strokes; its editable form records the recognizable glyph without asserting continuous ink. A tiny partly hollow angular contour above the left of w in werde is not confidently a separate linguistic sign. Contour and position confidence is high; the cause of the parenthesis interruption and the detached mark's printing intent remain uncertain. Incidental ink, damaged type, printing or imaging irregularity remain possible.
 In section [2] of the second Ceres method, the first reciprocal relation on printed page 403 has the fractional exponent encoded as 8/2 from an 8-like contour, with moderate numeral confidence. The Internet Archive comparison, leaf 413, also appears 8-like but does not resolve every stroke. A filled or damaged 3 is an alternative supported by the preceding mathematical expression and the retained transcription; that contextual inference is not substituted for the qualified visual reading. The two parentheses around S. 381 have interrupted contours. The derivative comma and reciprocal-relation point retain their observed fraction-bar heights. Detached marks below entwickeln and below/right of the final differential are not confidently separate signs. Their printing intent and the cause of interrupted contours remain uncertain; incidental ink, damaged type, printing or imaging irregularity remain possible.
 In section [3] of the second Ceres method, the comma following the constant fraction retains its observed fraction-bar height without added mathematical meaning. A compact oblique mark before vgl in the historical note, a shallow two-winged contour above the first odd-case minus and a compact point well to the right of Formeln are not confidently separate signs. Their contours and positions are clear, but their printing intent remains uncertain; incidental ink, damaged type, printing or imaging irregularity remain possible.
 In section [4] of the second Ceres method, the beta-fraction semicolon retains its observed fraction-bar position. A compact angular contour after the logr-prime table header and a tiny branched contour below the final printed-page405 formula are not confidently separate signs; incidental ink, damaged type, printing or imaging irregularity remain possible. The last first-row expression on the right of the wide printed-page406 table is transcribed through +M without an added closing parenthesis: that character is not confidently resolved at the principal edge, and the faint corresponding edge of the retained Internet Archive witness does not settle it. This is a qualified boundary reading, not a claim of a historical printing error or absence of ink. The wide table uses a landscape page; its shared row associations and both complete braced headers remain intact.
 In section [5] of the second Ceres method, the first opening parenthesis has interrupted curved strokes; the editable glyph represents the recognizable reading without asserting continuous ink. A small flattened angular contour well to the right of the first printed-page407 numerical row is not confidently separate punctuation. Incidental ink, damaged type, printing or imaging irregularity remain possible.
 In the letter of 2 July 1805, interrupted curved contours in formula A and the four-row group in B are represented by recognizable closing parentheses and a grouping brace without asserting continuous ink. Detached angular contours above-left of the i-dot in the +3,59 sine term and below-left of the node in the -4,56 term are not confidently separate signs. Incidental ink, damaged type, printing or imaging irregularity remain possible. All eighteen underlines, eight grouping braces, sixty-four individual leader points and the printed numerical distinctions are retained without mathematical emendation.
 In Brendel’s closing remarks on Ceres, a detached angular contour above the o/r gap in the second occurrence of Correspondenz is not confidently a separate linguistic sign. Incidental ink, damaged type, printing or imaging irregularity remain possible. Brendel’s account of his reconstruction from Gauss’s numerical work is retained in full.

 In the opening Pallas correspondence, the Pallas, Ceres, opposition, conjunction, Jupiter and ascending-node symbols retain their distinct identities. Three hundred and twenty-two individual omission points and all twelve historical notes are retained. A compact detached angular contour below verschiedene and a small irregular contour beside the final s in Kunstgriffs are not confidently separate linguistic signs. Their contours and positions are clear, but their printing intent remains uncertain; incidental ink, damaged type, printing or imaging irregularity remain possible.

 In the letter of 30 November 1810, a compact irregular branched contour between vorher and integrirten is not confidently separate punctuation. Its position and contours are clear, but printing intent remains uncertain; incidental ink, damaged type, printing or imaging irregularity remain possible. The historical account of a sign error is retained without using it to alter the preceding letter’s numerical values.

In the letters of 13 December 1810 and 6 January 1811, a short oblique contour after hier, a thin rising stroke above-left of the date digit 6 and a compact irregular blob above the gap after Pallasstörungen are not confidently separate linguistic signs. Their contours and positions are clear, but printing intent remains uncertain; incidental ink, damaged type, printing or imaging irregularity remain possible.

In the letter of 12 August 1811, a compact irregular contour below the first N in Neigung is not confidently a separate linguistic or mathematical sign. Its contour and position are clear, but printing intent remains uncertain; incidental ink, damaged type, printing or imaging irregularity remain possible. Both ascending-node signs and the letter-spaced phrase in irgend einer Form are retained.

In the letter of 5 April 1812, a detached V-shaped contour above and slightly left of the ordinary i-dot in mir is not confidently an independent linguistic accent. Its contour and position are clear, but printing intent remains uncertain; incidental ink, damaged type, printing or imaging irregularity remain possible. The distinct Jupiter, Pallas and Ceres signs, the letter-spaced phrases in the letter of 5 May 1812 and the printed heading Olrers on 12 May 1812 are retained.

In the letter of 2 July 1813, a detached multicomponent vertical contour before Theil is not confidently a separate linguistic or mathematical sign. Its contour and position are clear, but printing intent remains uncertain; incidental ink, damaged type, printing or imaging irregularity remain possible. The earlier letter of 8 April retains its distinct Jupiter, Pallas, Saturn and Mars signs, decimal-seconds value and letter-spaced Probe.

In the letter of 23 April 1814, detached contours after nothwendig, above beinahe, above the lower longitude-row dash, to the right of the first mean-error value and above the line-end har- in harmonirten are not confidently separate linguistic or mathematical signs. Their contours and positions are clear, but printing intent remains uncertain; incidental ink, damaged type, printing or imaging irregularity remain possible. Both row-end dashes, the fractions 1/43 and 1/60, and all individual table leaders are retained.

In the letters of 18 May and 15 June 1814, the comma after the verbal root fraction and the point after the first mass-correction fraction retain their observed raised positions, without added mathematical meaning. In the June letter, tiny detached contours below entgegengesetzte and the line-break sinn in Eigensinn are not confidently linguistic signs. In the letter of 25 September, two tiny flattened components below neugierig are likewise not confidently punctuation. Contour and position confidence is high; printing intent remains uncertain, and incidental ink, damaged type, printing or imaging irregularity remain possible. Both numerical grouping braces and the historical note’s opposition sign are retained.

In the letter of 31 December 1814, the second table heading is read as a mass increase of 1/64. The first denominator digit is dense and partly joined to the fraction bar in the principal; its identity remains qualified. The Internet Archive comparison, leaf 435, printed page 425, has a recognizable 6 supporting that reading. An 8-like principal contour, filled or damaged type and imaging irregularity remain alternatives. The final 4 is distinct. This reading is not a recalculation of the historical values. In the letter of 8 January 1816, the pointed loop and lower cross identify the printed prize symbol as Pallas.

The letters of 24 July 1816 and 15 February 1817 retain the Sun/Jupiter mass ratio, the opposition sign and the pointed-loop Pallas sign. In the letter of 2 December 1817, the mass correction is read as (+1/46): the principal denominator is dense and partly joined to the fraction bar, while the Internet Archive comparison, leaf 439, printed page 429, shows recognizable 4 and 6. The principal digit identities remain qualified; filled or damaged type and imaging irregularity remain alternatives. This is not a recalculation. The four points after the fifth-row latitude and the high point after the ninth-row longitude are retained; the high point has qualified punctuation identity and printing intent, without added mathematical meaning. Irregular detached contours below the gap before meiner and above the repeated Breite heading are not confidently separate linguistic or mathematical signs. Incidental ink, damaged type and printing or imaging irregularity remain alternatives.

The letter to Encke of 25 March 1818 retains all three upright quotation openers, the seven-row table, 68 individual leader points, four points between 1803 and 1817, and the printed omissions of angle units. A detached shallow stroke below the final t of nicht is not confidently a separate linguistic or mathematical sign. In the letter of 17 March 1822, a small detached angular contour above the receiving word verlässigen is likewise not confidently an accent. Incidental ink, damaged type and printing or imaging irregularity remain alternatives. The letters through 4 October 1834 retain all fifty omission points and the literal brace pair around Encke’s letter.

Hansen is the author of the letter to Gauss of 7 February 1843, including its integral, recurrence relations and numerical example. The second-iteration p1 and r1 double primes have dense joined contours in the principal; the Internet Archive witness, leaf 444, printed page 434, shows two distinct strokes. The principal reading remains qualified, with filled or damaged type and imaging irregularity as alternatives. The commas after the initial integral and the limiting quotient retain their fraction-bar height without additional mathematical meaning. A hooked multicomponent contour before dT, a shallow contour above-left of der and a point above the left part of medium are not confidently separate signs. The letter of 13 October 1834 likewise has detached contours above the gap after gefallen, above ich and below Mittheilung that are not confidently linguistic punctuation. Contours and positions are clear, but printing intent remains uncertain; incidental ink, damaged type and printing or imaging irregularity remain possible. All printed numerical values, both differing final results, the six table rules and the literal braces are retained without recalculation.

In the letter of 11 March 1843, a diagonal extension touches the final n of Von, and a short flattened contour lies above-right of the period after machen. Neither is confidently separate punctuation. The opening parenthesis before der has interrupted curved strokes; its editable form records the recognizable glyph without claiming continuous ink. Contours and positions are clear, but causes and printing intent remain uncertain; damaged type, incidental ink and printing or imaging irregularities remain possible.

In the letter of 21 March 1843, the prose fractions read 48/47 and 43/42; the three numerical comparison rows and the five points in the signed day interval are retained. Gauss’s subsequent statement about the Saturn perturbations remains in its historical position. Two detached contours below and to the right of the closing section rule are not confidently separate ornaments or signs. Their positions are clear, but printing intent remains uncertain; incidental ink, damaged type and printing or imaging irregularities remain possible.

The opening of the Pallas Exposition preserves its English epigraphs and the printed Thomson and Boyle attributions. In the Thomson citation, the second digit of 1346 has a dense principal contour; the reading 3 is supported by the recognizable digit in the Internet Archive witness, leaf 449. Filled or damaged type remains an alternative for the principal contour. The unaccented a after rapporté and the spelling connait are retained. Detached contours below-left of Boyle, above the a in connait, below the receiving naison and below réel are not confidently separate signs; incidental ink, damaged type and printing or imaging irregularities remain possible.

In Article 1 of the Pallas Exposition, the printed xdy term in the squared expression and the u/r cubed term are retained. The exponent after du in the first FF-chain member is read as 2 with moderate principal glyph confidence: its dense contour also permits damaged or filled type and a 3-like reading. The retained transcription and the quadratic expression support 2, but the mathematical inference is not direct ink evidence. Three terminal points and two commas retain their observed fraction-bar heights without added meaning. A low stroke beneath the opening r and detached spots above the AA-chain and far left of equation 14 are not confidently separate signs. Their contours and positions are clear; incidental ink, damaged type and printing or imaging irregularities remain possible.

In Article 2 of the Pallas Exposition, three commas, two semicolons and two terminal points retain their fraction-bar heights without added meaning. A low stepped contour between intégrer and cette, a compact diagonal spot far left of the E in equation 19, and a shallow multicomponent contour between on and aura are not confidently separate signs. Their contours and positions are clear, but printing intent remains uncertain; incidental ink, damaged type and printing or imaging irregularities remain possible. The two mass labels retain four individual points each, and all bracketed digits and the printed grouping of the logarithm are preserved without recalculation.

In Article 3 of the Pallas Exposition, three terminal points and one comma retain their observed fraction-bar heights without added meaning. A small detached multicomponent angular contour far right and slightly below the intermediate quotient is not confidently a separate sign. Its contours and position are clear, but printing intent remains uncertain; incidental ink, damaged type and printing or imaging irregularities remain possible.

In Article 4 of the Pallas Exposition, the printed supposeront and the later supposerons are retained. A compact diagonal contour below-left of soleil, a shallow angular contour above-right of the acute accent in négatif, and a vertical multicomponent contour below-right of the first plus in AA+BB+CC are not confidently separate signs. The acute accent itself is distinct. Contours and positions are clear, but printing intent remains uncertain; incidental ink, damaged type and printing or imaging irregularities remain possible.

In Article 5 of the Pallas Exposition, both fractional exponents in the combination formula read 3/2; the upper digits have dense two-lobed contours. A small detached angular, partly hollow contour below the first grands in the pole-substitution paragraph is not confidently a separate sign. Its contours and position are clear, but printing intent remains uncertain; incidental ink, damaged type and printing or imaging irregularities remain possible.

In Article 6 of the Pallas Exposition, two terminal points retain their observed fraction-bar heights without added meaning. The closing parenthesis after 1-e in the first radius-sum numerator is a qualified reading from a small upright fragment and the surrounding expressions; the faint comparison witness does not resolve its missing curved strokes. Other parenthesis contours survive as separated curved fragments. A detached angular point far right of the final introductory sentence is not confidently a separate sign. Contours and positions are clear, but printing intent and the causes of interruptions remain uncertain; incidental ink, damaged type and printing or imaging irregularities remain possible.

In Articles 7–8 of the Pallas Exposition, nine commas and one terminal point after differential quotients retain their observed fraction-bar positions without added meaning. In Article 7, tiny detached angular marks above-right of Mais and below instant are not confidently separate signs. Contours and positions are clear, but printing intent remains uncertain; incidental ink, damaged type and printing or imaging irregularities remain possible. The spaced phrase ellipse osculatrice retains its emphasis in modern editable type.

In Article 9 of the Pallas Exposition, two commas and one terminal point after the three force fractions retain their fraction-bar positions without added meaning. The minus before zeta cos ZL has an attached descending irregularity; the closing parenthesis after Bx in the final numerator survives as separated curved fragments. Editable minus and parenthesis represent recognizable glyphs without asserting continuous ink. Contours and positions are clear, while causes and printing intent remain uncertain; incidental ink, damaged type and printing or imaging irregularities remain possible.

In Article 10 of the Pallas Exposition, the opening parenthesis before the reference 4, 5, 6 survives as separated upper and lower curved fragments. The energy differential’s terminal point retains its fraction-bar position without added mathematical meaning. The recognizable parenthesis does not assert continuous ink. The exponent glyphs in the fourth-power term of equation 64 and the cubed terms in equation 65 and the following phi differential have dense ink; their observed forms are retained. Incidental ink, damaged type and printing or imaging irregularities remain possible explanations of irregular contours.

In Article 11 of the Pallas Exposition, the opening parenthesis before 1 in the first substituted dp/r relation has separated curved strokes. Its editable form represents the recognizable glyph without asserting continuous ink. A tiny detached oblique contour below the left side of equation 68 is not confidently a separate mathematical sign. Contours and positions are clear, but printing intent and the cause of interruptions remain uncertain; incidental ink, damaged type and printing or imaging irregularities remain possible.

In Article 12 of the Pallas Exposition, three terminal points and two commas are represented at fraction-bar height without added mathematical meaning. Several parentheses and the closing brace in the five-member chain have interrupted curved strokes. The final cosine argument has only partly surviving parentheses: the opening curve remains a qualified contextual reading, and the faint comparison witness does not resolve the missing contours. A tiny detached contour below the first long dL expression is not confidently a separate mathematical sign. Observed positions and contours are clear, but printing intent and the cause of interruptions remain uncertain; incidental ink, damaged type and printing or imaging irregularities remain possible.

In Article 13 of the Pallas Exposition, a short detached, slightly stepped horizontal stroke follows the lower right foot of r in pour. A lowered hyphen represents its observed direction and low position; its identity and printing intent remain uncertain, without an assigned linguistic or mathematical meaning. A small oblique contour above the final integral sign is not confidently a separate mathematical sign. Incidental ink, damaged or extended type and printing or imaging irregularities remain possible.

In Article 15 of the Pallas Exposition, the terminal point after the third force quotient is represented at fraction-bar height without added multiplication meaning. A small partly hollow irregular contour in the whitespace below the final distance formula is not confidently a separate linguistic or mathematical sign. Observed contours and positions are clear, but punctuation identity and printing intent remain qualified; incidental ink, damaged type and printing or imaging irregularities remain possible.

In Article 16 of the Pallas Exposition, exponent 2 in the final denominator of R/mu is a qualified reading of the principal contour. Its lower body is densely filled; the faint comparison witness does not resolve the digit. Exponent 3 remains a contextual alternative. The terminal point after the W quotient is represented at fraction-bar height without added multiplication meaning. Observed contours and positions are clear, while glyph identity and printing intent remain qualified; incidental ink, filled or damaged type and printing or imaging irregularities remain possible.

In Article 17 of the Pallas Exposition, a short detached contour above the gap between d and u in du moins is not confidently a separate linguistic sign. Its position and contour are clear, while printing intent remains uncertain; incidental ink, damaged type and printing or imaging irregularities remain possible.

In Article 18 of the Pallas Exposition, the inner closing parenthesis in the third-derivative pair of series III has interrupted curved strokes; the editable parenthesis represents the recognized glyph without asserting continuous ink. Three terminal quotient points are represented at fraction-bar height without multiplication meaning. Small detached contours below fonction, beyond the third-difference definition and before exprimer are not confidently separate linguistic or mathematical signs. Their contours and positions are clear, while printing intent remains uncertain; incidental ink, damaged type and printing or imaging irregularities remain possible.

In Article 20 of the Pallas Exposition, a low point follows supposer in the principal and the faint comparison scan; its representation as a period does not assert grammatical intent. The accent above omega has a thick, shallow contour with an upturned right end. Its representation by a tilde is a qualified glyph reading; a bar-like interpretation remains possible, and the faint comparison scan does not settle the printing form. A small extension and speck below précision and a detached point below-left of the closing rule are not confidently additional linguistic or mathematical signs. Their visible positions do not establish whether they arose from type, ink, printing or imaging.

In Article [21] of the first draft of the fourth Pallas Exposition section, a compact detached contour above-right of du in longitude du noeud is not confidently a separate linguistic or mathematical sign. Its observed position and irregular boundary do not establish its printing intent; incidental ink, damaged type and printing or imaging irregularity remain possible. The faint comparison witness, leaf 475, printed page 465, does not settle that intent.

In Article [22], five L-prime and closing-parenthesis pairs have touching or merged upper contours. Both glyphs are retained as a qualified reading supported by the explicit primed longitude and the surrounding notation; separated historical ink is not asserted. The opening parenthesis after dt has interrupted curved strokes. Two compact detached contours above-right and below-right of est near the end are not confidently additional linguistic or mathematical signs. Incidental ink, damaged type and printing or imaging irregularities remain possible. The faint comparison witness, leaf 476, printed page 466, does not independently resolve all these contours. The two raised oval zeros after 360 and the baseline point after dt are retained.

In Article [23], the potential denominator exponent is represented as 8 from its dense two-lobed principal contour. This is a qualified glyph reading: an ink-filled or damaged 3 remains possible. The retained earlier transcription reads 3, and the faint comparison scan has a more open 3-like contour; the mathematical context also favors 3, without settling the principal printing form. Three shallow omega accents are represented by tildes, with a bar-like alternative retained. Two L-prime and closing-parenthesis pairs, and the bars adjoining parentheses in the mean-longitude formula, have touching contours; the represented characters do not assert separated ink. The raised hyphen-shaped stroke between au and tems and the incomplete descending comma after seconde fois retain their positions without asserting printing or grammatical intent. A detached contour above-left of loin is not confidently a separate linguistic or mathematical sign. Incidental ink, damaged type and printing or imaging variation remain possible. The four roots are unbarred. Raised commas and the raised terminal point in the force equations are punctuation; the terminal point is not assigned multiplication meaning.

In Article [24], the closing parenthesis in the historical note call has interrupted upper and lower curved strokes. The recognizable character is retained without asserting continuous ink. The note opens with a bracket, asterisk and parenthesis, and closes with a bracket after its terminal point. In the page reference 557–559, the final 9 is a qualified reading of a larger upper loop and dense lower returning contour, supported by the retained earlier transcription; an 8-like appearance remains possible. The extremely faint comparison note does not resolve the digit. Damaged or ink-filled type and printing or imaging variation remain possible.

In Article [25], a small detached stroke above the gap between valeurs and justes is not confidently identifiable as a separate linguistic sign. The faint comparison does not establish its origin; incidental ink, damaged type and printing or imaging variation remain possible. The seven superscripts of Q are read as zero, with several dense or joined contours in the principal. The first draft ends with the printed unfinished sentence, five omission points and a closing rule.

In Article 21 of the second draft, the period 360 retains its raised oval zero. Small detached marks above or just before the opening On aura a on printed page 470 are not confidently identifiable as linguistic accents or a mathematical prime; the variable is read as unprimed a. The faint comparison does not determine their origin. Isolated marks outside the displayed expressions have no established operator meaning. Small gaps in the central coefficient fraction bars are retained as recognizable bars without asserting continuous ink. Incidental ink, damaged type and printing or imaging variation remain possible.

In Article 22 of the second draft, two small dense marks to the upper and lower left of U on printed page 471 are provisionally read as upright e. Their existence and positions are clear; their glyph identity is qualified. The comparison preserves the upper e-like contour but loses much of the lower one. No limiting-value or other mathematical operation is assigned to these marks. Damaged type and printing or imaging variation remain possible. The isolated point well to the right of the T label and the small mark below and to the right of the closing rule have no established operator, label-punctuation or ornament meaning; the faint comparison does not resolve their origin. Baseline product points, repeated ee, the literal placement of powers after the parenthesized trigonometric half-arguments, tang and cotang, and both raised oval zeros after 90 are retained.

In fragment [1] of the first calculation of the special perturbations of Pallas by Jupiter, the rho-denominator exponents in formula groups 1 and 2 are read as 3 with qualification. Both principal contours are densely filled; the comparison witness supplies a clearer 3-like form in group 1 and a faint 3-like fragment in group 2. This reading is also consistent with the mathematical context, but is not an unambiguous direct reading of the principal. The retained reading 2 and the filled, 8-like appearance remain alternatives. A detached point above v in the sine factor of the omega differential is retained in position, without assigning a derivative or other mathematical meaning to it. The faint comparison does not resolve its origin. Damaged type and printing or imaging variation remain possible. Latin w-prime, the ascending-node sign, the shallow omega accents, the unbarred root, baseline product points, repeated-letter products, and the literal power position in cos phi-squared are preserved. Modern fonts and reflow represent the content rather than historical type identity.

In fragment [2] of the first calculation, Aquinoctium in the opening and Äquinoctium in the later reduction paragraph retain their distinct printed forms. The note has only n visible between Gauss and Olbers in both witnesses; the possible missing a is not supplied. The last latitude is read as 19,8 with qualification because the upper loop of 8 is interrupted. The densely filled raised signs after 121 and 14 are read as zero with qualification. Three detached points above table leaders and a point above-left of the first System I label are retained in position, without assigning mathematical or punctuation meaning. The comparison confirms the last-row leader point but does not resolve all the other points. The detached contour above aus and other isolated marks do not confidently establish additional linguistic signs. Damaged type and printing or imaging variation remain possible. Omitted unit marks, the ascending-node signs, and the literal table entries are retained. Modern fonts and reflow represent content rather than historical type identity.

Fragment [3] of the first calculation retains the staggered first sums, the double sums on the main rows, and the extra terminal double sum in its own column. The literal header 1830+, the terminal sum -19,844, and the entry +411 are retained without numerical emendation. The principal supports -285,682 and +64,971 in the cumulative columns; the comparison image is too faint to resolve the latter independently. The inclination ends in 4, and the interrupted digit in -9,144 is supported by the comparison. The first opposition epoch retains a raised d followed by 0 without a supplied decimal point. A detached raised stroke after 25 46 42, a low point following 55,737, and two marks near the comma of 6,362 are represented in position without assigning an operation, unit or punctuation role. The broken contour beside the minus in -2,620 does not confidently establish another sign. Other isolated ink and interrupted contours likewise remain uncertain; damaged type and printing or imaging variation are possible. No closing square bracket is supplied before fragment [4]. Modern fonts and reflow represent content rather than historical type identity.

Fragment [4] retains the separate words auseinander gesetzten, the tangent abbreviation tang, the literal p and r labels, the shared numerical separators, all omitted units, and the closing wording Dass gefundene. Its first observation epoch has a comma beneath the raised d, followed by 019120. The fourth mean anomaly ends in 57,16 and the second corrected epoch in 36,35; the dense final contours do not warrant replacing either 6 by 8. Raised oval units are represented by superscript zero, including filled principal contours supported by open forms in the comparison image. A short stroke after Roman V, a tiny mark above the fourth observed latitude plus, a point below the comma in \(768'',2969\), and a point below c are represented in position without assigning an operation, unit or punctuation meaning. The faint comparison does not independently resolve all these marks. Interrupted parentheses and isolated ink do not confidently establish further signs; damaged type and printing or imaging variation remain possible. Modern fonts and reflow represent content rather than historical type identity.

Nachlass IV, fragment [1], retains the literal 829 in the true-anomaly column and the space without a comma in 0 44746. The faint comparison permits a broken 3 or an 8-like contour for the first digit of 829 and does not establish a silent correction to 329. The fourth reference longitude retains the qualified final-nine reading in 226 38 39,24; its damaged contour also permits a three-like appearance. The first longitude retains a double prime despite its dense second contour. Raised oval units are represented by superscript zero, including the filled first true-anomaly unit supported by an open comparison form. A short stroke above the comma of 0,32129, a curved stroke above the minus of the sum −30,8747, and a short stroke after the last digit of the sum −151,831 are represented in position without assigning another operation or punctuation meaning. Faint comparison printing does not independently resolve these marks; incidental ink, damaged type, printing and imaging variation remain possible. The headers preserve 50dn and d50n in their respective panels, with all staggered sums, initial zeros, supplied and omitted units, and the separate terminal double sum. The continuation on printed page 487 belongs to this fragment and precedes its closing observation in the present reflow. Modern fonts and reflow represent content rather than historical type identity.

Nachlass IV, fragment [2], retains 129 59 40,31 in the fifth omega column and 0,415 2758 in the second p column; the principal and comparison support these readings. The retained earlier transcription has final 6 in the latter value. The first epoch has a comma beneath its raised d, followed by 02; the faint comparison does not independently resolve that comma. Raised oval units are represented by superscript zero, and interrupted parentheses remain recognizable parentheses without asserting continuous ink. A short stroke beneath the node in the fifth equation and a small point immediately before von are represented in position without assigning a mathematical operation or punctuation intent. The faint comparison does not resolve the stroke and does not distinctly reproduce the point. An isolated mark above-left of the final residual list is not confidently a separate textual sign. Incidental ink, damaged type and printing or imaging variation remain possible. All seven numerical columns, omitted units, shared separators, seven equations and terminal residuals retain their historical content. Modern fonts and reflow represent content rather than historical type identity.

Nachlass V, fragment [1], retains the historical spelling Entwickelung, tang, log hyp, the astronomical node symbols, eleven ditto signs and the repeated-letter products. Three heavy denominator exponents in the nine-definition group are read as 3; the faint comparison supports the T-denominator reading more distinctly than the two others, and filled 8-like contours remain a visual alternative. The terminal point after the alpha fraction is represented at fraction-bar height without multiplication meaning. An upper point and a lower short stroke immediately before Pallasbahn are represented in position without assigned linguistic or mathematical meaning; the comparison does not distinctly reproduce them. An isolated point far right of also is not confidently a textual sign. Shallow omega accents and interrupted parentheses are represented by their recognizable glyphs. Incidental ink, damaged type and printing or imaging variation remain possible. Modern fonts and reflow represent content rather than historical type identity.

Nachlass V, fragment [2], retains Werthe and Werte in their respective passages, nemlich, roman J, all half-endpoint factors, fourteen numbered groups and twenty-five baseline leader points. Group 4 has m alpha without an n subscript; the later even-case cosine identity retains mu/2. Neither is silently emended. Three detached points, near der, beneath sin and upper-right of the final L in a definition, are represented in position without assigned linguistic, operational or prime meaning. The faint comparison does not distinctly resolve their printing intent. A baseline point after na before etc. is retained without multiplication meaning. Incidental ink, damaged type and printing or imaging variation remain possible. Modern fonts and landscape reflow represent content rather than historical type identity.

Nachlass V, fragment [3], retains the printed specialisirt, nemlich, roman J, every half and quarter factor, the raised zero in roman II and all unbarred roots. The last coefficient in numbered group 3, beta22, reads minus one-half J6. Four terminal numerators in roman IV read E2 minus E10 minus twice E6. Detached paired marks, low and vertical strokes, the upper-right stroke beside D0 and the upper-right mark beside J3 are represented positionally without assigned prime, linguistic or operational meaning. Raised terminal points and the low point beside E3 have no multiplication meaning. Incidental ink, damaged type and printing or imaging variation remain possible; modern fonts and reflow represent content rather than historical type identity.

Nachlass V, fragment [4], retains the printed numerical values, including the two central one-half factors on page 502, the value 1,68124 in the c/48 line, the order of the B-prime angle on page 504, and the negative zero and final cosine term in the complete series. Unbarred roots, primes, raised zeros, dividing rules, starred references and the observed baseline leader points are retained. The closely spaced third and fourth points in the final c-prime/48 leader have no assigned operational meaning. Qualified isolated contours may reflect ink, damaged type, printing or imaging; modern fonts, spacing and reflow do not reproduce historical type identity.

Nachlass V, fragment [5], retains two detached upper/lower pairs: one before the epsilon row’s plus in group 1 and one between the plus and q12 in group 3. Each pair is represented by two editable components without assigning colon, division or other operational meaning. The last row of group 4 has dense, filled indices read as nu with qualification; the faint comparison does not resolve their original contours. The separated index digits in the coefficient-list r1 0 and in q2 1 of the delta21 relation retain their gaps without supplied commas. A faint or lost comma remains possible. Isolated marks above darum, near mögen and the coefficient examples, beside gamma10 and below zeta21 are not confidently additional linguistic or mathematical signs. Incidental ink, damaged type and printing or imaging variation remain possible. The three baseline leaders retain 47, 32 and 55 individual points. The initial A00 in the sine example, the undoubled p10 and the absence of a plus after the first constant example’s ellipsis are retained. Modern fonts, component shapes, spacing and reflow represent content and position rather than historical type identity.

Nachlass V, fragment [6], retains all three value tables and three coefficient tables, their empty cells, negative zeros, implicit units and the original order of the argument differences. Two commas, in V at 240 degrees and M=210 degrees and in W at 30 degrees and M=120 degrees, are represented below the ordinary baseline. T at 337 degrees 30 minutes and M=330 degrees reads +1,583; V at 352 degrees 30 minutes and M=150 degrees reads -35,255; the sine-2 coefficient of V at M=60 degrees reads -6,280. The last digit of V at 300 degrees and M=330 degrees is read as zero in -9,910, but its open oval does not exclude a damaged 6. W at 135 degrees and M=90 degrees is read as -98,905; the principal has a 3-compatible first contour, while the reprint supports 9. The T cosine-4 coefficient at M=30 degrees is read as +2,039 and the V sine-3 coefficient at M=60 degrees as -7,766; the principal has respectively 3-compatible and closed 8-compatible terminal contours, while the comparison witnesses support the selected digits. The T sine-10 coefficient at M=120 degrees is read as +0,016 from the reprint; the principal has a closed 8-compatible contour and the faint alternative does not resolve 6 versus 8. The alternative +0,018 remains possible as printing intent. The W coefficient readings +10,983, +2,860, +8,783, +8,376, +8,808 and +13,458 retain qualified 8-shaped contours, some broken or S-like. The T cosine-8 coefficient at M=240 degrees retains the visible minus 3, a gap, and 524 without a supplied comma. Dense nu-shaped prose indices are qualified readings. Isolated contours beside the opening elements and within nominally empty table cells are not confidently additional linguistic signs, operators or numbers. Incidental ink, damaged type and printing or imaging variation remain possible. The 164 opening leader points and final closing bracket are retained. Modern fonts, positional components and reflow represent content rather than historical type identity.

Nachlass V, fragment [7], retains the two forty-row expansions of W, their differing arguments, all seventy-eight final periodic terms and the four secular values. The cosine expansion reads -15,476 cos 2M -8,473 sin 2M with unprimed M; the corresponding sine expansion has -1,141 cos 2M prime -14,972 sin 2M prime. The logarithmic example reads log P sin P with an uppercase first P. In the first final node term, the phase retains a raised zero after 123, followed by 56 and 7 seconds, without a supplied minute sign. The closing parenthesis after the argument 2M prime minus 3M consists of three broken aligned contours in the principal; the reprint supports a closing parenthesis. A low point below the gap after M prime in the -2,052 sine term is not confidently an additional linguistic sign or operator. Detached low ink beside the node heading, a far-right contour after the phrase introducing the auxiliary angles, and a short stroke below omega in the logarithmic table likewise remain unassigned. Incidental ink, damaged type and printing or imaging variation remain possible. Filled raised-zero contours remain qualified readings. The three unbarred roots, all 307 leader points, five ditto signs, original implicit units and complete closing bracket are retained. Modern fonts, positional components and reflow represent content rather than historical type identity.

Nachlass V, fragment [8], retains the complete eighty-four-term perihelion series and both pairs of secular values. Its logarithmic table contains 71 individual leader points and a comma-shaped contour after fourteen points in the second run, followed by two further points. The comma represents the observed contour and position without an assigned mathematical or linguistic meaning; the principal and reprint both display it. The phase fields retain their sparse unit marks, including the final seconds mark after zero in the 3M prime plus M row and the fully marked angle in the 11M prime minus 4M row. The first daily secular value is -0,01310 without a supplied seconds mark. The coefficient 6,69, the coefficient -23,34 and the minus before 1,90 remain as printed. Filled raised zeros remain qualified readings. Detached marginal and low contours beside the prose, annual expression and series are not confidently additional operators, accents or punctuation. Incidental ink, damaged type and printing or imaging variation remain possible. Modern fonts and reflow represent content rather than historical type identity.

Nachlass V, fragment [9], retains the complete seventy-term series and the four secular values. In the term with coefficient -15, the phase ending after 43 is represented by one prime followed by two full-height closing parentheses. Both the principal and the reprint support these contours; the contextual reading as seconds followed by one parenthesis is not substituted. The coefficient +37 in the sixth-harmonic term is retained. The positive secular values +117,48 and +0,32163 have no supplied seconds marks. The logarithmic leaders contain eighty individual points; the slightly descending seventh point of the first run is represented as a point, with incidental ink or printing and imaging variation remaining possible. The differential expression retains its negative sign, numerator 10000000, denominator 206265, factor 2 lambda and baseline product point; the prose divisor is 206265. Detached marginal and low contours are not confidently additional punctuation or operators. Sparse angle units, qualified raised zeros and the original position of the exponent in the closing eccentricity relation are retained. Modern fonts and reflow represent content rather than historical type identity.

Nachlass V, fragment [10], retains the complete fifty-nine-term series. Both small factors in the differential equation and the logarithmic row are represented as 2/3. Their heavy denominator contours are compatible with an 8-like filled form in the principal and reprint; the faint alternate scan is compatible with 3 but does not settle the printing intent. The retained transcription and mathematical context support 3 as a qualified reading, not as proof of the printed glyph. The intermediate logarithmic value 2,23410 has neither an n subscript nor an asterisk; the reference to an asterisk in the following fragment does not supply either mark here. Only 8,74966 and 3,38137 carry n subscripts. The low irregular contour between the coefficient 17 and the following cosine is not confidently an additional sign; ink, type, printing and imaging variation remain possible. The first negative series term retains the argument M prime minus 4M without an extra sign. The opening products retain repeated aa and rr, the exponent on varphi, the shallow omega accent and the baseline product point. The seventy-seven individual logarithmic leader points, sparse angle units, printed zero fields, closing period and bracket are retained. Modern fonts and reflow represent content rather than historical type identity.

Nachlass V, fragment [11], retains all fifty-nine negative periodic terms. The opening longitude sign is represented by an editable pointed loop above a cross, with its vertical stroke entering the loop, without assigning a standardized character identity. Its contour is supported by the principal and reprint; the historical type design and printing intent remain qualified. The example retains -3051 with a seconds mark and decimal comma before 00, whereas the corresponding series coefficient is -3121,14. Its closing parenthesis has separated strokes in the principal and a complete contour in the reprint; the lower stroke is not represented as an extra comma. The first logarithmic row has an asterisk and an n subscript on 2,23410; this does not supply either mark to the preceding fragment. The two n subscripts, fifteen individual leader points, logarithmic rule, zero fields, sparse angle units and closing bracket are retained. Modern fonts, reflow and the editable sign represent observed content rather than historical type identity.

Nachlass V, fragment [12], retains both unreduced equations, six node signs and four shallow omega accents, represented by the established editable node sign and tilde-omega. Exact historical type identity and printing intent remain qualified. The thickened left end of the minus in the argument of the +2,26 term does not establish a separate operation; the actual baseline product point in the opening expression is retained. The paired enlarged readings support coefficient -166,00 and phase ending 162 54 33. All sixty-eight periodic terms, forty-two individual logarithmic leader points, six logarithmic decimal values, four n subscripts and the rule are retained. The annual secular value has a seconds mark before its decimal comma; the daily -0,04183 has no seconds mark. The final explanation continues the series paragraph. Modern fonts and reflow represent content rather than historical type identity.

Nachlass V, fragment [13], retains all seven opposition rows and their abbreviated numerical entries without expanding omitted leading fields. The anomaly rows have different unit marking: the second row retains bare spaced number fields. The article reference [10], both perturbation sequences, four logarithmic series and the stated means remain as printed. The node sign and shallow omega accent use the established editable forms; exact historical type identity remains qualified. A detached diagonal contour near the fifth final phi entry, 20 seconds comma 8, has no established mathematical or linguistic meaning and is not encoded as an additional sign; its decimal comma is separately visible. The three final quantities retain their seconds marks before decimal commas, and the period precedes the closing bracket. The terminal rule is editable. Modern fonts and reflow represent content rather than historical type identity.

Nachlass VI, fragment [1], retains the 1810 element system, the source Jupiter mass, sparse angle units and all twelve table halves. The complete-width reprint supplies the rightmost columns clipped in the principal scan, including the recorded incomplete portions of the penultimate column of the first W coefficient table. Values, explicit signs and unsigned zeros retain the source forms without numerical reconstruction. Sparse comma strings in the coefficient tables, including +1,204 in the second T table, carry no added numerical interpretation. The first T value table has the qualified ten readings in its final column supplied by the reprint. In the second T value table, the comma at row 157 degrees 30 minutes, M=285 degrees, is raised. The first V value table retains the raised terminal point at row 150 degrees, M=60 degrees; this point has no assigned multiplication meaning. Its row 337 degrees 30 minutes, M=90 degrees, retains the qualified principal 8 in +34,827 despite the reprint's 5-like contour. The second V table retains the damaged 8 reading in -19,188 at row 135 degrees, M=195 degrees. In the first W value table, +12,429 at row 292 degrees 30 minutes, M=30 degrees, retains its qualified final 9 and single comma. The second W value table retains lowered digit groups 6, 9 and 11 in the M=255 degrees column at rows 307 degrees 30 minutes, 315 degrees and 322 degrees 30 minutes; they are not converted into newly calculated values. Its -9,005 at row 135 degrees, M=270 degrees, and -10,828 at row 307 degrees 30 minutes, M=285 degrees, retain qualified principal readings against different reprint contours.

In the first V coefficient table, -6,730 at cosine 3, M=0 degrees, remains a qualified reading of a damaged digit compared with the reprint. The cluster after +0,094 at sine 5, M=345 degrees, in the second V coefficient table has no established separate sign identity. In the first W coefficient table, the cluster near +6,750 at sine 1, M=15 degrees, and the broken minus at sine 6, M=90 degrees, occur in both witnesses. Neither is numerically reconstructed. In the second W coefficient table, the constant +36,094 retains the complete plus sign; cosine 3, M=195 degrees, retains the principal's compact point in -28.847, while the reprint shows a comma-like tail. No multiplication or decimal intention is assigned to that point. The qualified final 3 readings in +23 at cosine 14, M=300 degrees, and -53 at sine 21, M=240 degrees, remain. Other isolated ink contours do not establish additional operators or punctuation.

The six closing equations preserve all factors, both occurrences of the node term where printed, the complete tang spelling, eight low inter-factor points, repeated bb and rr, and the power after phi in cos phi squared. The short omega accent retains the qualified tilde-omega reading. The broken lower stroke of the final parenthesis in the second equation is represented as a closing parenthesis. Two detached principal contours near the fourth equation have no established separate mathematical or linguistic identity. The final point precedes the tall editorial bracket that closes the opening on printed page 529. Historical signatures VII./67, 67 with asterisk, VII./68 and 68 with raised asterisk remain. Modern fonts, local positioning and reflow represent content and observed positions rather than identical historical type or page layout.

Nachlass VI, fragment [2], retains the two calculation grids, their three rules and 185 explicit leader points. The node example has no terminal point; the inclination example has one. Jupiter and Pallas longitude signs and short omega accents use editable modern font forms without claiming historical type identity. Both series retain 104 sine terms in left-column then right-column order, with the source signs and sparse angle units. Eight column starts carry full angular units; the other terms do not acquire repeated units. The coefficient 8,00 remains literal, and no additional seconds mark follows 2,47. Both node secular values and the daily inclination value carry seconds above their commas; the annual inclination value +4,9604 does not. The closing point and editorial bracket are retained. Detached contours at six series loci have no established additional sign identity: the high point after 18 in the angle 351 34 18; ink below the minus in the 5-Jupiter-minus-6-Pallas term; the contour after the 6-Jupiter-plus-49 23 13 parenthesis; the offset point above sin in the inclination coefficient 2,43; fragments near the opening parentheses of the 0,19 term with angle 214 48 17 and its following term; and the low contour below the minus in the 9-Jupiter-minus-4-Pallas inclination term. Detached marks above the inclination calculation heading, after the reprint node coefficient and beneath the reprint transformation Q are likewise not encoded as extra signs. Ink, type damage and imaging remain alternatives. Modern fonts and reflow represent content and observed positions rather than historical type or page identity.

Nachlass VI, fragment [3], retains the original cos phi squared position, the full p/r factor, the low inter-factor point before T, both node terms and the qualified omega accents. Its integration calculation has six decimal values, 55 explicit leader points and one horizontal rule. The example coefficient +653,01 carries seconds above its comma and retains its terminal point. The 160-term series follows each source left column before its right column. Four column starts carry complete angle units; the remaining terms retain sparse unit marking. The coefficient 1,00 remains literal. The daily secular value has seconds above its comma; the annual value -10,826 has none. Both historical signatures VII./69 and 69 with asterisk remain. In the 13,33 term with angle 38 29 5, the Pallas contour has a short or indistinct lower stem; Pallas remains a qualified glyph reading without a claim of identical historical type. The reprint point after 91 in the 1,13 term, raised trace before 14 in the 1,32 term and angled contour above 1,08 do not establish extra punctuation or units. The principal stroke below-left of the 0,44 leading plus and point above the minus in the 0,63 term likewise have no established additional operator meaning. Broken parentheses, the damaged Jupiter contour in the 72,38 term and the small trace beneath sin in the 0,16 term retain their incidental-contour qualifications. The reprint supports the broken principal 2 in the angle ending 20 12 20. Ink, damaged type, printing and imaging remain alternatives. Modern fonts and reflow represent content rather than historical type or page identity.

Nachlass VI, fragment [4], retains the observed u-shaped denominator and its low point before dt. The grid n has a different contour; the intended historical type, including a possible inverted or damaged n, remains uncertain, and no contextual replacement is made. The integration calculation retains six decimal values, 55 explicit leader points, one horizontal rule and the subscript n. The example coefficient +213,24 has seconds above its comma and retains its terminal point. All 123 sine terms follow the left source column before the right on each leaf. The first four longitude contours are Pallas. Four column starts have full angular units; the other 119 terms retain sparse units. The initial delta phi has no added plus. The daily secular value -0,029556 has seconds above its comma; the annual value -10,795 has none and retains its final point and editorial bracket. The low mark under 37 in the 0,22 term, detached contour beside the plus in the 0,27 term and low stroke between 30 and 5 in the final 0,11 term on printed page 548 do not establish added signs or units. On printed page 549, the low stroke after the 3,14 closing parenthesis, low contour below the 0,70 closing parenthesis, raised mark between sin and the parenthesis in the 0,11 term, and short stroke between 131 and 28 in the 1,64 term remain incidental-contour qualifications. Reprint marks beneath the 2 of 0,92 and beneath the first 2 of 202 on printed page 548 are not added symbols. The isolated principal blob below the result introduction has no established linguistic or mathematical function; its compared reprint region is blank. Interrupted parentheses, fragmented Jupiter tails and irregular digits retain their contour qualifications. Ink, type, printing and imaging remain alternatives. Modern fonts and reflow represent content rather than historical type or page identity.

Nachlass VI, fragment [5], retains the observed two-lobed, 8-shaped denominator in the opening fraction with numerator 2. The higher-resolution reprint detail shows two counters. The retained leaf transcription reads 3; a printed 3 with filled or damaged contours remains an alternative, and the intended historical type is unresolved. The factors lambda and 10000000/206265 remain unchanged. The integration grid preserves eight decimal values, 74 explicit leader points, both horizontal rules, two subscript n markers and the asterisk without an added multiplication meaning. The phrase preceding the cosine example has no added colon. The cosine coefficient is -2422; the closing sine coefficient is +2422, with the actual Jupiter and Pallas longitude signs, all angular units, final point and editorial bracket. Isolated principal ink above the p-region of Beispiel and detached reprint ink near vollständige do not establish additional accents or punctuation. Modern fonts and reflow represent content rather than historical type or page identity; the denominator reading remains qualified.

Nachlass VI, fragment [6], preserves the two paragraphs, integration calculation and all 145 perturbation-table rows in original column-down order. Each of the six original panels retains its headings; full angular units and the seconds mark above the decimal comma occur in its first row, with sparse units preserved in the remaining rows. The right panel on printed page 551, row 13, reads -0,19 in both compared scans; the retained leaf transcription has +0,19. Row 22 ends its angular triple with 5. The initial relation has no terminal point, and the final cosine example remains within its paragraph. Isolated ink above also, near numerical plus signs and a Pallas symbol, near the right-panel value 143, and above a minus sign does not establish additional notation. The interrupted closing parentheses remain parentheses. Modern fonts and reflow represent content without historical type or page identity; incidental printing and imaging intent remains uncertain.

Nachlass VI, fragment [7], retains the ascending-node sign, the low factor point between sin phi and tang one-half phi, and the fraction-height terminal point as punctuation without multiplication meaning. The calculation retains six decimal values, 54 explicit leader points, one rule and two subscript n markers. The positive cosine example +242,52 has seconds above its comma and retains its terminal point. All 146 sine terms follow the left source column before the right on each leaf. Four column starts carry full angular units and coefficient seconds marks; the other 142 terms retain sparse units. The initial delta epsilon has no added plus; the following 145 terms retain their positive signs. The first five longitude contours are Pallas. The footer signatures VII. and 70 remain. The daily secular value -0,06079 has seconds above its comma; the annual value -22,306 has none and retains its point and editorial bracket. On printed page 553, the reprint point after 0,15, the detached reprint plus tip at 5,01 and the principal tail attached to sin at 2,28 remain incidental-contour qualifications. The principal low marginal dash before the positive 0,13 term is absent from the reprint; its origin and intended status are unresolved, and it is not interpreted as a minus. On printed page 554, the reprint point before 328 and raised trace above the plus in the 0,44 term do not establish added mathematical symbols. Broken parentheses and faint specks remain qualified. Ink, type, printing and imaging remain alternatives. Modern fonts and reflow represent content rather than historical type or page identity.

Nachlass VI, fragment [8], retains the combination of the two epoch perturbations, its three written equalities and all 160 sine terms in source column order. The second sine term has Pallas without a multiplier 2 in both images and the retained leaf transcription; no multiplier is supplied. The first coefficient has no added plus, and the following 159 terms retain their positive signs. Four column starts carry coefficient seconds marks and full angular units; the remaining 156 terms retain sparse units. The integral retains upright d and italic n and t. The footer 70* remains. The daily secular value -0,06079 has seconds above its comma; the annual -22,306 has no seconds and retains its point and editorial bracket. Ten incidental contours remain qualified: the principal detached contour beside the second relation's A-prime on page 554; the reprint marginal point beside left row 19, detached plus tip at left row 39, raised trace after the final 14 at right row 13 and speck before 17,07 at right row 35 on page 555; the principal point above the gap between 234 and 3 on that page; the principal raised point between 31 and 18 at left row 9 and dot below 39 at right row 1 on page 556; and the reprint trace above the comma of 0,27 at left row 36 and point above 33 at right row 3 on that page. None establishes an additional mathematical or linguistic sign. Ink, damaged type, printing and imaging remain alternatives. Broken parentheses retain their recognized content without a claim of continuous original ink. Modern fonts and reflow represent content without historical type or page identity.

Nachlass VI, fragment [9], retains four historical paragraphs, all four differential rows and their unreduced left sides, the two epoch rows, four integrated expressions, four secular values and the complete historical footnote. The three node signs have closed lower loops. The second epoch has 121, 8 and 54,50 separated by spaces, without degree or minute marks in either image; the units supplied by the retained transcription are not inserted. Fifteen seconds-above-comma marks, six raised zeros, seven ditto signs, repeated tt, the double integral and the square on the final Pallas symbol remain. The historical note follows its original call after wiederherstellt and retains its brackets and citations to Gauss and Bessel. Six incidental contours remain qualified: the principal speck near [9], raised trace before die after 2–7, detached mark after Glieder, contour above 121 between the epoch rows, upper-right footnote-margin trace, and the reprint low trace beneath the footnote-right text. None establishes an additional linguistic or mathematical sign. Ink, damaged type, printing and imaging remain alternatives. Modern fonts and reflow represent content without historical type or page identity.

Nachlass VI, fragment [10], retains the ratio n prime to n as 7/18 in both images, the later 18/7 factor, the historical value A of 80 raised-zero 56 minutes 57 seconds, and the unmarked U row 206, 33, 46. The unit marks supplied by the retained transcription are not inserted. All three logarithmic minus-ten terms, repeated factors, twelve unbarred roots, original power positions, the complete period chain and its two M argument lists remain. Raised terminal punctuation has no multiplication meaning. Nine principal incidental contours remain qualified: the far-right speck by the first definition, the contour above Betrage, the trace after 49 seconds in the grid, the double trace above the final minus-ten term, the far-right speck beside the maximum, the trace above Das in the period paragraph, the dot below that paragraph, the dot above the first M numerator and the broad mark below the first M. None establishes an additional linguistic or mathematical sign; no index under M is supplied. Ink, damaged type, printing and imaging remain alternatives. Broken reprint parentheses are represented using the corresponding complete principal contours. Modern fonts and reflow represent content without historical type or page identity.

Nachlass VI, the first fragment [11], retains the repeated historical heading, all five tables, sparse angular unit marks and the complete bracketed note at its original call after the 1810 parenthesis. The principal scan and retained transcription support the coefficient 2,38474 in the capital-F series; the reprint's second post-comma digit is faint and broken, with a 5-like appearance. That reprint contour does not independently resolve the reading or printing intent. The node symbols, tilde-omega forms, seven ditto signs, left equation labels and all terminal punctuation retain their observed content. No unit marks are supplied in the sparse rows, including the two osculating values with only raised zeros. The retained transcription's extra stop after the final cosine term is absent from both images and is not included. Ten incidental contours remain qualified outside the historical body: the principal's far-left opening speck, slant by formula 1, low mark between F rows, short trace above the interpolation minus, far-right table-introduction mark, point beside the final node perturbation and trace above the error heading; the reprint's marks after Vergleichung and der and trace above entwickeln. None establishes an additional linguistic or mathematical sign. Ink, damaged type, printing and imaging remain alternatives. Modern fonts and reflow represent content without historical type or page identity.

Nachlass VI, the second fragment [11], printed pages 561--564, was added on 9 December 2026. On printed page 562 the right edge of the large table of the nine oppositions lies in the binding of both witnesses: the Göttingen image ends inside the eighth column, and the Toronto copy shows the ninth column up to the fold, where the last figure of most entries is hidden. These entries are given as far as they are printed: \(\alpha-\)node \(152^0\,50'\,57''{,}2\), \(i\) \(34^0\,35'\,6''{,}8\), \(\delta\) \(+17^0\,27'\,54''{,}4\), \(v-\)node \(148^0\,4'\,48''{,}\), \(v\) \(320^0\,34'\,45''{,}8\), \(\varphi\) \(13^0\,58'\,38''{,}7\), \(v-\tilde\omega\) \(199^0\,33'\,26''{,}2\), \(E\) \(204^0\,52'\,11''{,}5\), \(M\) \(210^0\,41'\,24''{,}2\), \(L\) \(331^0\,42'\,43''{,}8\), and below the table the ninth mean motion \(+283^0\,22'\,52''{,}\) and the ninth \((\varepsilon_0)\) \(47^0\,24'\,35''{,}\) with its hundredths hidden; the ninth \(\mathrm{f}=+0{,}6126\) and \(c=+0{,}5582\) are complete. The page's own figures fix two of the hidden ends, \((\varepsilon_0)=47^0\,24'\,35''{,}10\) and the mean motion \(+283^0\,22'\,52''{,}68\) (from the ninth difference \(+5''{,}68\), the mean \(47^0\,24'\,29''{,}42\) and the ninth \(L\) freed from the perturbations, \(330^0\,47'\,27''{,}78\)); they are not put into the text. On printed page 563 the row labels of the table for the correction of \(i\) and the node lie in the binding gutter of both witnesses, and the text gives only their printed ends: \(-\tilde\omega=\), \(=\), leader points, leader points, \(\sin\beta\) with two points, \(R\sin\beta/r\) with a point, leader points, \(-\gamma=\), \(\gamma=\), \(\gamma-\delta=\). The arithmetic of the table shows the first seven rows to be \(v-\tilde\omega\) and \(\varphi\) with the corrected elements, \(\log a\), \(\log(1+e\cos(v-\tilde\omega))\), \(\log R\sin\beta\), the sum of the two rows before it, and \(\log p\); the printed labels themselves are not supplied. The Springer 1981 reprint, the comparison witness of the neighbouring sections, was not consulted for these pages. Slips of the print are kept as printed: on page 562, the third value of \(L\) freed from the perturbations, 88 31 4,55, has no seconds sign, and equation A*) has \(-t\Delta n\) with the printed values of \(t\), while the mean equation has \(+0{,}530\,\Delta n\); on page 563, the fifth equation prints 9. 36 with a point for the decimal comma, the sixth prints \(-2{,}001\,\Delta\varphi\) where the values of \(n\) on page 562 give \(+2{,}001\), and in the table the third column's 0,442 2999 against 0,415 4107 and the ninth column's 9,624 8216 disagree with the relations of the table in the last place.

Nachlass VII, letter [1] to Encke of 5 August 1816, retains the principal coefficient 10.928 with a baseline point; the reprint shows 10,928 with a comma tail. The visible contours differ, and historical printing or imaging intent remains unresolved. The point in the principal decimal is not assigned multiplication meaning. The separate point after 2 in the sine-of-45 identity retains its baseline product position. All six root signs have no overbar. The source uses psi, and the zero in x=0 has no raised degree-like zero. Both five-point omissions, all four letterspaced words, the sparse seconds-above-comma marks, the 15-degree interval and the 24 calculations are retained. Isolated marks between headings, the slant below JUPITER and detached prose specks do not establish additional linguistic signs. Modern fonts and reflow represent content and relationships without historical type or page identity.

Nachlass VII [2] retains Pallas minus Jupiter in both definitions of x; the retained leaf transcription reverses the second definition. The astronomical symbols, all prime and parenthesized indices, the two baseline product points, three right braces and three vertical rules in the argument grid retain their printed relationships. The final word Uberschrift has no visibly detached umlaut dots in the principal scan or reprint; the retained transcription has Ueberschrift. The historical note remains at its call after erste Operation. Isolated marks above the P/Q expressions, near G-prime, between bestaendig and x, and below the ending do not establish additional linguistic signs. Detached reprint strokes before h-prime and near Argument x likewise remain outside the text. Modern fonts and reflow represent content and relationships without historical type or page identity.

Nachlass VII [3] retains the staggered arguments and paired stars, the empty cells of the calculation grid, the extended rules of the Carré, and the single and double outlines of the calculation forms. The three roots are unbarred. The alpha-shaped character in the forms is represented by alpha; its a-like contour does not establish historical type identity. Partial rules retain their unequal vertical positions. Detached marginal dots, tiny strokes beside the final zeros, interruptions in border ink and the slant beside the forms do not establish additional mathematical or linguistic content. Modern fonts and reflow represent content and positional relationships, not historical type or page identity.

Nachlass VII [4] retains all fourteen tables, their sparse angular units, internal rules and grouping spaces. The shared values in A10 and A13 apply across all twenty-four rows; their braces span the complete columns. In A10, the last mark after 22 in the shared Knoten angle is represented by the single visible prime. A damaged second stroke remains a possible printing explanation. No angular-unit correction is supplied. Irregular patches, detached points and crossing strokes do not establish additional characters. Modern fonts and reflow represent the content and positional relationships without asserting historical type identity.

In Nachlass IX [1], the first table at M-prime 180, M 150 retains the qualified reading +4844. The principal scan has a 1-like final contour and the retained leaf transcription gives +4841; the reprint supplies a clearer 4. In the third table at M-prime 255, M 0, the final digit of -3379 is a qualified 9. Its open or damaged upper contour in both witnesses also permits a 6-like reading. The intended historical digit is not unambiguous. These readings do not result from numerical reconstruction.

The third table preserves the explicit +1,10644. The principal supplies the 2 in -820 at M-prime 240, M 315 and the complete +7320 at M-prime 150, M 330 where the reprint loses parts of the digits. The reprint supplies terminal digits and raised zeros clipped by the principal scan. Detached marks near entries in the three tables do not securely establish additional characters. Sparse decimal prefixes, signs, units and the different introductory and third-table numerators remain as printed. Modern fonts and reflow represent content and relative positions without asserting historical type identity.

In Nachlass IX [2], printed page 592, the constant row of the first coefficient table at M = 345 is read as 9,17751 with a lower n-marker. The principal supplies a clear first fractional digit 1 and the reprint supplies the clipped terminal digits 51 and marker. The reprint's first fractional digit is damaged and can appear 7-like at reduced scale; this is a combined-witness reading. In the sine 5M-prime row, the low sideways contour after 8,03743 at M = 285 is represented by an n rotated ninety degrees counterclockwise, and the low u-shaped contour after 7,56703 at M = 330 by a lower u-shaped glyph. These representations preserve the observed shapes and positions without deciding whether the type was rotated, inverted, a different glyph or affected by printing or imaging. They assert no additional variable or operation.

For the coefficient tables in Nachlass IX [2], the reprint supplies clipped final-column digits and raised zeros. On printed page 593, detached principal ink above the prime in the sine 5M-prime row label and after 8,72090 is absent in the reprint and is not read as additional characters. The principal supplies the legible digit in the reprint-damaged 8,98453. Modern font shapes and page reflow do not identify the original metal type.

In Nachlass IX [3], printed page 593, the principal has a detached jagged stroke between 17 and 38 in the fourth logarithmic phase. It is absent in the reprint and is not confidently identifiable as a separate character or mathematical sign. The three components 124 17 38 are retained without an added point or operation. The modern Mars and Pallas glyphs represent the observed symbols without claiming identity with the original type. The source uses unit marks in the first phase of each expression and unmarked integer triplets in the later phases; this distribution is retained.

In Nachlass IX [5], printed page 596, the numerator of the fractional exponent defining lambda is read as 3, with a qualified identification. The principal and the Springer reprint have a dense, double-lobed, 8-like contour. The faint Toronto scan has an open-left, 3-like contour with incomplete lower strokes. These witnesses support the selected exponent 3/2 without eliminating a literal 8/2, ink-filled or damaged 3, or printing and imaging alternatives. The adjacent negative fractional power and densely printed cube exponents provide comparison, but the mathematical context does not settle the source character. The historical assertion concerning the imaginary part and its inverse cosine is retained as printed. Modern font shapes and reflow do not identify the original type.

In Nachlass IX [6], printed pages 596--597, both negative fractional powers are read as minus 3/2 with a qualified identification of the numerator. On page 596, the principal and the Springer reprint have dense, 8-like contours. On page 597, the principal has a more open-left, 3-like lower contour and a dense upper lobe, while the reprint remains 8-like. This comparison supports the selected reading without resolving the page 596 contour or the related positive exponent in IX [5]. Literal 8, ink-filled or damaged 3, and printing or imaging alternatives remain possible. The mathematical context and retained transcription do not settle the original type. The coefficient-table leaders preserve the observed runs of points, including the faint fifth point after the parenthesized-zero index. Modern fonts, spacing and reflow do not establish historical type identity.

In Nachlass IX [7], printed page 600, the prime after phi in the final cosine factor is read from a descending hook joined to the upper end of the following right parenthesis in both witnesses. The same-leaf A-prime/parenthesis group and the retained transcription support the reading; a damaged or unusually drawn parenthesis without a separately intended prime remains possible. The observed contour and position are clearer than the original type or printing intent. The five root signs have no overbars. The first Limes ratio has e cos x followed by the root in its denominator, with no c base; the following cotang formula has c raised to an exponent. Both printed forms are retained. The terminal point is raised to fraction-bar height and has no multiplication meaning. Modern fonts and reflow represent the content rather than historical type identity. The positive 3/2 exponent here does not settle the related qualified readings in IX [5]--[6].

In the general introduction to the Bemerkungen on the Pallas perturbations, printed page 602, both enlarged printed witnesses read 1/1030 for the stated Jupiter mass. The retained leaf transcription instead gives 1/1050. The principal scan shows a low point after the final Manipel 2 argument, 242 28 11; that point is absent from the reprint. The point is retained without multiplication meaning, while its punctuation or printing intent remains uncertain. Other incidental ink is not treated as additional text. The date 13 December 1810 follows the clearer principal contour. Jupiter and Pallas are represented by editable modern symbol-font glyphs; those shapes and the stacked table blocks do not claim historical type or layout identity. The VII./76 printer signature belongs to the transition from printed page 601 to 602.

In the individual Bemerkungen on Pallas [I.], printed page 603, both enlarged printed witnesses show the denominator index 1 in the repeated p-double-prime ratio after “also nicht”. The retained leaf transcription omits that index. All five printed ratios, their primes and denominator indices are retained, together with the grouped numerical literal 9,791 4946 and its n marker. Modern fonts and reflow represent content rather than historical type identity.

In the individual Bemerkungen on Pallas [V.], printed page 604, the principal has a detached spot below and to the right of the final calculation-row Jupiter sign; the reprint has no corresponding spot. Its identity as a separate sign is not established. Incidental ink, printing or imaging contamination and a possible intentional low point remain alternatives; no multiplication meaning is assigned. The calculation retains all five decimal values, three seconds-above-comma forms and the rule under its third row. Its Jupiter and Pallas signs and the ascending-node sign in the final paragraph are represented with editable modern glyphs, without claiming historical type identity. The printer signature 76* belongs to the transition from printed page 603 to 604 within the joint note [III.]–[IV.].

In the opening calculation journal of Pallas Bemerkung [VI.], printed pages 604--605, the weekday symbols are retained as astronomical glyphs. The May 13 sign has the Mercury contour in both image witnesses; the retained leaf transcription has a Venus placeholder. The three-date braces, underbrace, blank cells, abbreviations and 257 individual points in 24 dot-leader runs follow the printed witnesses. Detached incidental marks near April 20, April 28, May 7--8 and the May 1--20 subtotal are not established as separate signs. Their printing or imaging origin remains uncertain. Modern glyphs, rules, braces, spacing and consecutive table blocks represent the historical content without reproducing historical type identity.

In the continuation of the calculation journal in Pallas Bemerkung [VI.], printed pages 606--607, the readings 13512, 2440, 69980, 259676, 70200 and 2204 are retained from the two image witnesses. The May 27 and November 25 signs have the Mercury contour; the retained leaf transcriptions use Venus placeholders. The blank weekday positions on May 29 and June 17 remain blank. The journal retains 124 individual points in 22 further dot-leader runs, both underbraces, the paired date and angle braces, raised zeros, brackets, abbreviations and concluding prose. Detached incidental marks near May 25, the 315 angle, 250944, the 80-day daily label and the July 13 forecast are not established as separate signs. Modern glyphs, rules, spacing and consecutive table blocks represent the historical content without reproducing historical type identity.

In the concluding paragraphs of Pallas Bemerkung [VI.], printed pages 607--609, the phase 137 75 16 and the differing sine type in the ninth term of the left series are retained. The seconds marks above decimal commas and the sparse angular units follow the source. The italic 399,07 has a comma whose lower contour is split in both image witnesses; it is represented as one comma. The historical editor's corrections and account of the manuscripts remain part of the historical text. Modern planetary glyphs and the sequential arrangement of the two series columns do not reproduce historical type identity.

In Pallas Bemerkung [IX.], printed page 609, the manuscript references Bc and Be follow their respective printed occurrences. The four angular values retain raised zeros. Brendel’s conclusion on printed pages 609--610 preserves both Latin diary quotations, with seven and five omission points, and the upright title Theoria motus. The historical credits to Encke, Westphal, Nicolai, Valentiner, Klein and Brendel remain in their source passages. Modern fonts, reflow and the closing rule represent the content rather than historical type identity or exact printing geometry.

In the Moon-theory opening, the second of the six fundamental equations retains the printed x minus x-double-prime in its final numerator. The twelve distance-denominator powers are transcribed as 3; several clogged contours resemble 8, and the identification of these powers remains qualified by the retained transcription and mathematical context. The opening Zur is upright. The terminal point after the sixth equation is raised to the fraction-bar height as punctuation, with no multiplication meaning. The part-title mark 77 with a raised asterisk remains; its function is not established here. Modern fonts and reflow represent the text rather than historical type identity.

In the conclusion of the first Moon-theory section, printed pages 615--616, the three change-of-variable identities retain both d letters in each dd t numerator. The middle identity has a qualified cubic v power; the retained leaf transcription gives a square. The first combined equation retains its printed time denominator and fourth power of p. The Greek sign in its three corresponding occurrences is psi, and tang is one operator. Cubic R and p powers and the six three-halves powers remain qualified where their contours are clogged or resemble 8. The first substituted x equation has a qualified cubic p denominator against the retained square. Its dp-squared numerator and the squared denominators under dd theta in the substitution and final equation III also have clogged contours; neighboring forms and the retained reading support 2. Ten interior low product points are distinct from the four raised terminal points, which are punctuation without multiplication meaning. The bracketed sowie and the original factor order remain. Modern glyphs, spacing, letterspacing and reflow represent content rather than historical type identity.

In the second Moon-theory section, printed pages 617--619, Greek alpha is distinct from the Latin coefficient a; repeated alpha-alpha, beta-beta and gamma-gamma products retain their form. The three forked Greek signs are psi. The resonance formulas preserve their printed signs, including the absence of a leading plus in the second expression. Its raised terminal point is punctuation without multiplication meaning, distinct from the two interior low product points. The negative three-halves powers and some small coefficient numerators retain clogged or 8-like contours. The definition of k retains the principal squared u denominator against congestion in the reprint. The final k exponent one-third is a qualified principal reading; the retained leaf gives an uncertain one-half. Context does not establish the intended printed glyph. The five logarithm relations preserve their grouping and factor order. Both identical bracketed historical notes are retained at their distinct calls. The VII./78 signature uses editable margin placement at the leaf boundary, and the final 78-star signature and closing rule remain. Modern fonts, spacing and reflow represent content rather than historical type identity.

In the opening of the third Moon-theory section, printed pages 620--622, the final psi coefficient is nine-eighths and the final solar-expansion coefficient is nine-halves, as visible in both scan witnesses. Twelve cubic powers are retained as three; several small superscripts and coefficient numerators have closed, 8-like contours, especially in the reprint. Those clogged positions remain qualified readings rather than determinations of original printing intent. Both root signs have no overbar. The three raised terminal points are punctuation without multiplication meaning. All decimal values are copied without recomputation, including the full 0,004196435 and the observational 1,0040218706. The four seconds marks are placed above their decimal commas. Both unlabelled logarithm results, the unlabelled upper-right entry and the final leading plus remain. The source wording and bracketed signed constants are retained. Detached spots are not treated as additional linguistic signs. Modern fonts, spacing and reflow represent content rather than historical type identity.

In the third Moon-theory section continuation, printed pages 622--623, both occurrences of the term two dp divided by p dv are retained. The denominator p to the fourth power is a qualified principal reading; the reprint does not show a clear exponent there, and the retained editable leaf gives three. The integration denominator retains the principal square against a three-like reprint contour. Eleven cubic powers remain qualified where small type is clogged. Two separated horizontal strokes before the three-eighths coefficient are represented by editable strokes in one operator position, without assigning them the meaning of two negations. The crossed closing delimiter order, the absent e after the second nine-fourths coefficient, all epsilon brackets and the source statement about omitting epsilon terms remain as printed. The passage ends after the integrated formula for p within a continuing historical paragraph. Modern fonts, reflow and stroke dimensions represent content rather than historical type identity.

In the third Moon-theory section ending, printed pages 624--625, the coefficients three-halves in eta-eta, p and log p, and nine-eighths in log p follow both scans rather than the differing retained editable leaf. The three-halves power of h and the final cube of h remain qualified where small type is clogged. The final u expression retains a single n in its solar term and the complete bracketed eleven-sixteenths and seventy-seven-sixteenths coefficients, whose fraction bars touch the small digits. All four numerical comparisons retain their original values, blank labels, short rules and seconds signs above decimal commas. The principal leaf ends with a rule and has no visible VII./79 signature; that signature belongs to the reprint. Modern fonts, fractions, rules and reflow represent content and positions rather than historical type identity.

In the fourth Moon-theory section opening, printed pages 626--628, both scans support nine-halves in the B-cubed/R-cubed expression and its product, and seventy-nine thirty-seconds in the unbarred-root expression; the differing retained editable readings are not adopted. Small cubic exponents and the four five-halves table numerators remain qualified where ink closes or crosses their contours. Touching fraction bars do not remove the complete numerators, denominators or factors. The two products retain low points, and the table retains its angle-column sine headings, four vertical separators, explicit zero and 79-star signature. The principal has no visible terminal mark after M in the first angle expression; a low dash-like mark in the reprint has no assigned operator meaning. Letter-spaced emphasis on Breite is retained. Modern fonts and reflow represent content and positions rather than historical type identity.

In the fourth Moon-theory section, printed pages 628--630, the numerical passage retains the printed digits, grouping, blank calculation labels, units, five rules and seconds marks. The first logarithm on page 629 has no supplied argument; the value 0,004022091 retains its zero. The following table retains thirty-two angle/coefficient pairs, repeated arguments, the single n in the nee term, four angle-column sine headings, four separators and the coefficient asterisk. Thirty-one twenty-fourths, the nine-halves and nine-eighths coefficients follow the scans. Six small cubic exponents remain qualified where ink closes their contours. A short sloping low mark after the angle 2E-lambda+2a in the principal is represented by a comma-shaped mark without mathematical operator meaning; the reprint lacks it. Its possible punctuation, incidental ink, type, printing or imaging origin remains unresolved. Detached low ink after the nee term on page 629 is not confidently a linguistic sign. Modern fonts and reflow represent content and positions rather than historical type identity.

In the fourth Moon-theory section, printed pages 630--631, the correction tables retain their bracketed headings, five and four rows, signs, repeated-letter factors and complete coefficients. The four nine-eighths entries, twenty-three twenty-fourths, sixty-five fifty-sixths and one thirty-second follow the scans. The five reductions retain both sets of Roman numerals, zeta in equation II, eta in III, all primes and the single n in the final term of II. The cubic B and R exponents remain qualified readings against closed, 8-like contours in both images; contextual corroboration does not establish the intended printed glyph. The n and theta cubes have clearer principal contours, with heavier reprint forms. Small digits and fraction-bar contacts retain their qualifications. The detached upper segment in the second correction-row closing parenthesis does not confidently establish an additional prime. Detached table ink and the principal-only tick before Folglich are not confidently linguistic signs; incidental ink, type, printing or imaging remain possible. Modern fonts and reflow represent content rather than historical type identity.

At the close of the fourth Moon-theory section, printed pages 632--633, the two pairs of dotted omission lines each contain thirty-four points per line. The comparison table retains twenty-one rows, the original coefficients and numerical values, four seconds marks above commas, sixteen Id. entries and two blank numerical positions in the first row. Its thirty-eight leader runs contain 363 points; the Mayer entry for M plus lambda retains seven points, a gap, and two points. The cubic exponents remain qualified readings where closed or heavy contours resemble eight; small three/five forms and fraction-bar contacts retain their qualifications. The reprint-only downward stroke at the first equality does not establish a new relation. Detached ink before paragraphs, between rows and below the text is not confidently linguistic. The reprint signature VII./80 is witness-specific and is not part of the principal body. Modern fonts and reflow represent content rather than historical type identity.

In the opening of the fifth Moon-theory section, printed pages 634--635, the sine and cosine tables each contain twenty-five argument/coefficient pairs, including four explicit zero coefficients across the two tables. The seven-shaped character occurs in nine positions; its encoding does not identify it as a planetary symbol. The cubic exponents of B, R and n remain qualified readings where heavy or closed contours resemble eight. Small three/five forms and fraction-bar contacts retain their qualifications. In the cosine table the coefficient for the argument 2E minus twice lambda contains three thirty-seconds, whereas the separate 4E coefficient contains thirty-three thirty-seconds. The bracketed sine argument contains plus twice M and the corresponding cosine argument minus twice M. A small speck above the reprint integration equality does not establish a different relation. Detached ink is not confidently linguistic. Modern fonts and reflow represent content rather than historical type identity.

In the fifth Moon-theory section continuation, printed pages 635--636, both coefficients twenty-seven over two hundred and fifty-six and the fourth-harmonic coefficient fifteen sixty-fourths follow the scans. The distinct constant forty-five sixty-fourths remains. The final expansion has nine-eighths and thirty-nine eighths in its two second-harmonic epsilon terms. The top addition and final expansion retain their printed closing square bracket and brace without supplying an intervening closing parenthesis. A low point after the inner v-minus-V parenthesis occurs in the principal cosine expression and is absent from the reprint; it is represented without multiplication meaning. Its printing or linguistic intent remains uncertain. The epsilon protrusion is not confidently a separate accent. Six B/R cube exponents, two three-halves powers, small three/five forms and fraction-bar contacts retain their qualifications. Six seven-shaped positions carry no asserted planetary identification. Detached ink is not treated as additional text. The 80-star signature remains. Modern fonts and reflow represent content rather than historical type identity.

In the closing tables of the fifth Moon-theory section, printed pages 637--639, the first table contains thirty-five rows, including twelve empty coefficient cells and three explicit zeros. The integrated table contains thirty-five angle/coefficient pairs and one explicit zero. Both final three-row bracket groups and the complete bracketed historical note remain. The first bracket excludes the empty third column. The opening equation has one-half in its p factor. The first table preserves nine sixty-fourths, the three-sixteenths and fifty-seven sixty-fourths terms, seven-sixteenths, Latin e beside epsilon, and two epsilons in the right-hand two-E-minus-a cell. The integrated table preserves five-sixteenths, three-sixteenths, minus seven-halves, and the opposite nine-eighths terms. The final bracket groups retain their distinct repeated-letter factors. The expression p equals h times an opening parenthesis, one and a plus sign has no supplied closing parenthesis or terminal period. Eighteen cubic exponents, including the heavily inked B/R forms, the historical-note three-halves exponent, small three/five forms and fraction-bar contacts retain their qualifications. Six seven-shaped positions carry no asserted planetary identification. Detached low ink, a separator tick and reprint specks are not confidently additional signs. Modern fonts and reflow represent content rather than historical type identity. The five printed sections end here; Gauss's historical manuscript remained unfinished, and its editorial remarks follow separately.

The historical remarks on the Moon theory consist of six paragraphs, the italic Latin diary quotation, Brendel's signature and a closing rule. They retain the two square exponents and upright differentials in du-squared over dv-squared followed by pi, repeated n and epsilon factors, complete sine arguments and the original dates and references. The negative nine thirty-seconds coefficient retains a qualified reading of its first denominator digit: the principal image has a closed, eight-like contour, the reprint is heavily inked and the retained leaf transcription reads thirty-two. The word direkte follows both printed witnesses. The historical spellings Manuskripts and Manuscript occur in their respective paragraphs. The account of the unfinished manuscript and historical editorial intervention is Brendel's. Modern fonts and reflow represent the content; they do not identify the historical type. Detached ink and reprint specks are not confidently separate signs.

The Berichtigungen und Zusätze consist of five historical correction items. They retain delta with a tilde over omega and the correction from 142 degrees 23 minutes 38 seconds to 42 degrees 23 minutes 38 seconds, including all six prime strokes and both degree signs. The corrections remain a separate historical list. F. Klein’s Bemerkungen zum siebenten Bande comprise seven paragraphs, his signature and the printer’s signature 81-star. Both leaves are unnumbered. The square brackets and large empty curly braces are part of Klein’s description of the historical edition. The original spellings and the semicolon after konnten are retained. A principal-only spot below the corrections and marks after solchen and Ausserdem in the volume note have no secure linguistic interpretation; incidental ink, type, printing and imaging remain possible explanations. Modern fonts and reflow represent the content, not historical type identity.

The historical contents retain all 158 original page references, the original headings, correspondence dates, formulae, dotted leaders and printer imprint. These references identify pages of the historical volume. They include material outside the present transcription’s stated scope. The historical dates 1811 Juni 31 and 1877 März 3 are retained as printed. The fraction beginning four-thirds and the cubic exponent in the entry for Articles 88–90 retain the qualified readings of the small printed figures. The integral retains its limits, repeated negative tt, one-half and unbarred root. The planetary symbols, original élémens and tems, and des Knoten are preserved. The principal-only low ink beneath the differential d has no secure interpretation as a separate linguistic sign. Modern fonts and reflow represent the content, not historical type identity.

The final historical publisher catalogue retains both paper editions, all fourteen prices, the printed dates, the statement that Band X and its general index were in preparation, and the full publisher, issuing institution and printer credits. Those statements describe the historical publication. The price 30 for Band VII on printing paper is a qualified reading of a figure with a closed upper loop and open lower curve. The broken figures in 25 for Band IV and 180 for Bands I--VI on writing paper retain their qualified identities. The two frames and four rules are editable; modern fonts and spacing do not reproduce historical type identity.

\Needspace{6\baselineskip}
\par\medskip
{\large Modern edition: comparison witnesses\par}\nopagebreak[4]

For the final publisher catalogue, the principal is the final unnumbered leaf of the 1906 Band VII digitization cited above. The available Springer back-matter sequence ends with the contents and does not provide this catalogue or its preceding blank leaf.

For the historical contents, the comparison witness is the Springer 1981 reprint of Band VII, \href{https://link.springer.com/content/pdf/bbm:978-3-642-92478-1/1}{back matter, printed pages 644–650}. The principal includes the Göttingen printer imprint below the final contents page; that imprint is absent from the retained reprint.

For the historical corrections and Klein’s volume note, the comparison witness is the Springer 1981 reprint of Band VII, \href{https://link.springer.com/content/pdf/bbm:978-3-642-92478-1/1}{back matter, the two unnumbered leaves before the contents}.

For the historical Moon-theory remarks, the comparison witness is the Springer 1981 reprint of Band VII, \href{https://link.springer.com/content/pdf/bbm:978-3-642-92478-1/1}{back matter, the unnumbered remarks opening and printed page 641}.

For the fifth Moon-theory section closing tables, the comparison witness is the Springer 1981 reprint of Band VII, \href{https://link.springer.com/content/pdf/bbm:978-3-642-92478-1/1}{back matter, printed pages 637--639}.

For the fifth Moon-theory section continuation, the comparison witness is the Springer 1981 reprint of Band VII, \href{https://link.springer.com/content/pdf/bbm:978-3-642-92478-1/1}{back matter, printed pages 635--636}.

For the opening of the fifth Moon-theory section, the comparison witness is the Springer 1981 reprint of Band VII, \href{https://link.springer.com/content/pdf/bbm:978-3-642-92478-1/1}{back matter, printed pages 634--635}.

For the fourth Moon-theory section ending and comparison table, the comparison witness is the Springer 1981 reprint of Band VII, \href{https://link.springer.com/content/pdf/bbm:978-3-642-92478-1/1}{back matter, printed pages 632--633}.

For the fourth Moon-theory section correction tables and five reduction equations, the comparison witness is the Springer 1981 reprint of Band VII, \href{https://link.springer.com/content/pdf/bbm:978-3-642-92478-1/1}{back matter, printed pages 630--631}.

For the fourth Moon-theory section numerical passage and continued coefficient table, the comparison witness is the Springer 1981 reprint of Band VII, \href{https://link.springer.com/content/pdf/bbm:978-3-642-92478-1/1}{back matter, printed pages 628--630}.

For the fourth Moon-theory section opening, the comparison witness is the Springer 1981 reprint of Band VII, \href{https://link.springer.com/content/pdf/bbm:978-3-642-92478-1/1}{back matter, printed pages 626--628}.

For the third Moon-theory section ending, the comparison witness is the Springer 1981 reprint of Band VII, \href{https://link.springer.com/content/pdf/bbm:978-3-642-92478-1/1}{back matter, printed pages 624--625}.

For the third Moon-theory section continuation, the comparison witness is the Springer 1981 reprint of Band VII, \href{https://link.springer.com/content/pdf/bbm:978-3-642-92478-1/1}{back matter, printed pages 622--623}.

For the third Moon-theory section opening, the comparison witness is the Springer 1981 reprint of Band VII, \href{https://link.springer.com/content/pdf/bbm:978-3-642-92478-1/1}{back matter, printed pages 620--622}.

For the second Moon-theory section, the comparison witness is the Springer 1981 reprint of Band VII, \href{https://link.springer.com/content/pdf/bbm:978-3-642-92478-1/1}{back matter, printed pages 617--619}.

For the conclusion of the first Moon-theory section, the comparison witness is the Springer 1981 reprint of Band VII, \href{https://link.springer.com/content/pdf/bbm:978-3-642-92478-1/1}{back matter, printed pages 615--616}.

For the Moon-theory part title and opening, the comparison witness is the Springer 1981 reprint of Band VII, \href{https://link.springer.com/content/pdf/bbm:978-3-642-92478-1/1}{back matter, part title, opening page and printed page 615}. Its available sequence omits the intervening blank leaf and printed page 614.

For Pallas Bemerkungen [VII.]--[IX.] and Brendel’s conclusion, the comparison witness is the Springer 1981 reprint of Band VII, \href{https://link.springer.com/content/pdf/bbm:978-3-642-92478-1/1}{back matter, printed pages 609--610}.

For the concluding paragraphs of Pallas Bemerkung [VI.], the comparison witness is the Springer 1981 reprint of Band VII, \href{https://link.springer.com/content/pdf/bbm:978-3-642-92478-1/1}{back matter, printed pages 607--609}.

For the continuation of the calculation journal in Pallas Bemerkung [VI.], the comparison witness is the Springer 1981 reprint of Band VII, \href{https://link.springer.com/content/pdf/bbm:978-3-642-92478-1/1}{back matter, printed pages 606--607}.

For the opening of Pallas Bemerkung [VI.], the comparison witness is the Springer 1981 reprint of Band VII, \href{https://link.springer.com/content/pdf/bbm:978-3-642-92478-1/1}{back matter, printed pages 604--605}.

For the individual Bemerkungen on Pallas [III.]–[V.], the comparison witness is the Springer 1981 reprint of Band VII, \href{https://link.springer.com/content/pdf/bbm:978-3-642-92478-1/1}{back matter, printed pages 603--604}.

For the individual Bemerkungen on Pallas [I.]–[II.], the comparison witness is the Springer 1981 reprint of Band VII, \href{https://link.springer.com/content/pdf/bbm:978-3-642-92478-1/1}{back matter, printed page 603}.

For the general introduction to the Bemerkungen on the Pallas perturbations, the comparison witness is the Springer 1981 reprint of Band VII, \href{https://link.springer.com/content/pdf/bbm:978-3-642-92478-1/1}{back matter, printed pages 601--603}.

For Nachlass IX [7], the equation-solving calculation and limiting ratios, the comparison witness is the Springer 1981 reprint of Band VII, \href{https://link.springer.com/content/pdf/bbm:978-3-642-92478-1/1}{back matter, printed pages 599--600}.

For Nachlass IX [6], the interpolation and coordinate series, the comparison witness is the Springer 1981 reprint of Band VII, \href{https://link.springer.com/content/pdf/bbm:978-3-642-92478-1/1}{back matter, printed pages 596--598}.

For Nachlass IX [5], the factorization and numerical example, the comparison witnesses are the Springer 1981 reprint of Band VII, \href{https://link.springer.com/content/pdf/bbm:978-3-642-92478-1/1}{back matter, printed pages 594--596}, and the University of Toronto copy, \href{https://archive.org/details/werkehrsgvonderg07gausuoft}{printed page 596}, whose faint scan is used for the fractional exponent.

For Nachlass IX [3]–[4], the perturbation expressions and the factor for the series expansions, the comparison witness is the Springer 1981 reprint of Band VII, \href{https://link.springer.com/content/pdf/bbm:978-3-642-92478-1/1}{back matter, printed pages 593--594}.

For Nachlass IX [2], the interpolation series and coefficient tables of the perturbations of Pallas by Mars, the comparison witness is the Springer 1981 reprint of Band VII, \href{https://link.springer.com/content/pdf/bbm:978-3-642-92478-1/1}{back matter, printed pages 591--593}.

For Nachlass IX [1], the introduction and three tables of the perturbations of Pallas by Mars, the comparison witness is the Springer 1981 reprint of Band VII, \href{https://link.springer.com/content/pdf/bbm:978-3-642-92478-1/1}{back matter, printed pages 587--590}.

For Nachlass VIII [5]--[6], Nicolai's letters to Gauss of 6 August 1814, 18 March and 17 July 1815, the comparison witness is the Springer 1981 reprint of Band VII, \href{https://link.springer.com/content/pdf/bbm:978-3-642-92478-1/1}{back matter, printed pages 584--586}.

For Nachlass VIII [4], Nicolai's letter to Gauss of 22 April 1814, the comparison witness is the Springer 1981 reprint of Band VII, \href{https://link.springer.com/content/pdf/bbm:978-3-642-92478-1/1}{back matter, printed pages 583--584}.

For Nachlass VIII [3], Nicolai's letter to Gauss of Good Friday 1814, the comparison witness is the Springer 1981 reprint of Band VII, \href{https://link.springer.com/content/pdf/bbm:978-3-642-92478-1/1}{back matter, printed pages 581--582}.

For Nachlass VIII [2], Nicolai's letter to Gauss of 19 March 1814, the comparison witness is the Springer 1981 reprint of Band VII, \href{https://link.springer.com/content/pdf/bbm:978-3-642-92478-1/1}{back matter, printed pages 579--581}.

For Nachlass VIII [1], the comparison witness is the Springer 1981 reprint of Band VII, \href{https://link.springer.com/content/pdf/bbm:978-3-642-92478-1/1}{back matter, printed pages 578--579}. The bracketed historical introduction belongs to the collected edition and describes Nicolai's computation. Its formulas retain the printed factors and notation. Modern fonts and reflow represent content and positional relationships without asserting historical type identity.

For Nachlass VII [4], the comparison witness is the Springer 1981 reprint of Band VII, \href{https://link.springer.com/content/pdf/bbm:978-3-642-92478-1/1}{back matter, printed pages 572--577}. The tables are compared with the 1906 principal. No independence of historical typesetting is asserted.

For both letters of Nachlass VII [3], the comparison witness is the Springer 1981 reprint of Band VII, \href{https://link.springer.com/content/pdf/bbm:978-3-642-92478-1/1}{back matter, printed pages 568--571}. The letters are compared with the 1906 principal. No independence of historical typesetting is asserted.

For Nachlass VII [2], the comparison witness is the Springer 1981 reprint of Band VII, \href{https://link.springer.com/content/pdf/bbm:978-3-642-92478-1/1}{back matter, printed pages 567--568}. The complete fragment and its historical footnote are compared with the 1906 principal. No independence of historical typesetting is asserted.

For Nachlass VII, letter [1], printed page positions 565--567, the comparison witness is the Springer 1981 reprint of Band VII, \href{https://link.springer.com/content/pdf/bbm:978-3-642-92478-1/1}{back matter, printed pages 565--567}. The principal and reprint supply the comparison for the complete letter, both trigonometric series and the root identities. No independence of historical typesetting is asserted.

For Nachlass VI, the first fragment [11], printed pages 559--561, the comparison witness is the Springer 1981 reprint of Band VII, \href{https://link.springer.com/content/pdf/bbm:978-3-642-92478-1/1}{back matter, printed pages 559--561}. Principal and reprint supply the comparison with eight oppositions, coefficient series, five tables, historical note and concluding sentence. No independence of historical typesetting is asserted.

For Nachlass VI, fragment [10], printed pages 557--559, the comparison witness is the Springer 1981 reprint of Band VII, \href{https://link.springer.com/content/pdf/bbm:978-3-642-92478-1/1}{back matter, printed pages 557--559}. Principal and reprint supply the integration, numerical grid, unmarked U row, period formula and ending. No independence of historical typesetting is asserted.

For Nachlass VI, fragment [9], printed page 557, the comparison witness is the Springer 1981 reprint of Band VII, \href{https://link.springer.com/content/pdf/bbm:978-3-642-92478-1/1}{back matter, printed page 557}. Principal and reprint supply the differential and integrated expressions, secular values, unmarked epoch units and historical note. No independence of historical typesetting is asserted.

For Nachlass VI, fragment [8], printed pages 554–556, the comparison witness is the Springer 1981 reprint of Band VII, \href{https://link.springer.com/content/pdf/bbm:978-3-642-92478-1/1}{back matter, printed pages 554–556}. Principal and reprint supply the combined epoch formula, its full sine series, sparse units and qualified contours. No independence of historical typesetting is asserted.

For Nachlass VI, fragment [7], printed pages 552–554, the comparison witness is the Springer 1981 reprint of Band VII, \href{https://link.springer.com/content/pdf/bbm:978-3-642-92478-1/1}{back matter, printed pages 552–554}. Principal and reprint are compared for the second epoch-part formula, integration calculation, full sine series, sparse units and qualified contours. No independence of historical typesetting is asserted.

For Nachlass VI, fragment [6], printed pages 550–552, the comparison witness is the Springer 1981 reprint of Band VII, \href{https://link.springer.com/content/pdf/bbm:978-3-642-92478-1/1}{back matter, printed pages 550–552}. The complete prose, integration calculation, both examples and six table panels are compared with the principal scan. No independence of historical typesetting is asserted.

For Nachlass VI, fragment [5], printed pages 549–550, the comparison witness is the Springer 1981 reprint of Band VII, \href{https://link.springer.com/content/pdf/bbm:978-3-642-92478-1/1}{back matter, printed pages 549–550}. Principal and reprint are compared for the complete prose, qualified opening fraction, integration grid and both perturbation examples. No independence of historical typesetting is asserted.

For Nachlass VI, fragment [4], printed pages 548–549, the comparison witness is the Springer 1981 reprint of Band VII, \href{https://link.springer.com/content/pdf/bbm:978-3-642-92478-1/1}{back matter, printed pages 548–549}. Principal and reprint are compared for the eccentricity formula, integration calculation, full sine series, sparse units and qualified contours. No independence of historical typesetting is asserted.

For Nachlass VI, fragment [3], printed pages 545–547, the comparison witness is the Springer 1981 reprint of Band VII, \href{https://link.springer.com/content/pdf/bbm:978-3-642-92478-1/1}{back matter, printed pages 545–547}. Principal and reprint are compared for the perihelion formulas, integration calculation, full sine series, sparse units, signatures and qualified contours. No independence of historical typesetting is asserted.

For Nachlass VI, fragment [2], printed pages 542–545, the comparison witness is the Springer 1981 reprint of Band VII, \href{https://link.springer.com/content/pdf/bbm:978-3-642-92478-1/1}{back matter, printed pages 542–545}. Principal and reprint are compared for the calculation grids, longitude signs, both sine series, sparse units and qualified contours. No independence of historical typesetting is asserted.

For Nachlass VI, fragment [1], printed pages 529–542, the comparison witness is the Springer 1981 reprint of Band VII, \href{https://link.springer.com/content/pdf/bbm:978-3-642-92478-1/1}{back matter, printed pages 529–542}. The full-width tables supply material clipped at the principal scan margins. Principal and reprint contours are also compared for damaged digits, displaced punctuation and the closing formulas. No independence of historical typesetting is asserted.

For Nachlass V, fragment [13], printed pages 526–528, the comparison witness is the Springer 1981 reprint of Band VII, \href{https://link.springer.com/content/pdf/bbm:978-3-642-92478-1/1}{back matter, printed pages 526–528}. The principal and reprint are compared for the osculating-elements table, abbreviated numerical fields, logarithmic rows, angle units and the detached contour near the fifth final phi entry. No independence of historical typesetting is asserted.

For Nachlass V, fragment [12], printed pages 525–526, the comparison witness is the Springer 1981 reprint of Band VII, \href{https://link.springer.com/content/pdf/bbm:978-3-642-92478-1/1}{back matter, printed pages 525–526}. The principal and reprint are compared for the node signs, omega accents, logarithmic block and qualified numerical contours. No independence of historical typesetting is asserted.

For Nachlass V, fragment [11], printed pages 524–525, the comparison witness is the Springer 1981 reprint of Band VII, \href{https://link.springer.com/content/pdf/bbm:978-3-642-92478-1/1}{back matter, printed pages 524–525}. It supports the pointed-loop-and-cross longitude sign, the closing parenthesis of the example and the logarithmic block. No independence of historical typesetting is asserted.

For Nachlass V, fragment [10], printed pages 522–524, the comparison witnesses include the Springer 1981 reprint of Band VII, \href{https://link.springer.com/content/pdf/bbm:978-3-642-92478-1/1}{back matter, printed pages 522–524}, and the Internet Archive scan of Band VII, camera leaf 533, printed page 523. The latter is faint and supplies limited local evidence for the two denominator readings, the logarithmic block and the contour beside 17. No independence of historical typesetting is asserted.

For Nachlass V, fragment [9], printed pages 521–522, the comparison witness is the Springer 1981 reprint of Band VII, \href{https://link.springer.com/content/pdf/bbm:978-3-642-92478-1/1}{back matter, printed pages 521–522}. It supports the irregular single-prime and double-parenthesis ending, the coefficient 37 and the logarithmic leader comparison. No independence of historical typesetting is asserted.

For Nachlass V, fragment [8], printed pages 519–521, the comparison witness is the Springer 1981 reprint of Band VII, \href{https://link.springer.com/content/pdf/bbm:978-3-642-92478-1/1}{back matter, printed pages 519–521}. It supports the comma-shaped logarithmic leader, the specified coefficient readings and the complete ending. No independence of historical typesetting is asserted.

For Nachlass V, fragment [7], printed pages 514–519, the comparison witness is the Springer 1981 reprint of Band VII, \href{https://link.springer.com/content/pdf/bbm:978-3-642-92478-1/1}{back matter, printed pages 514–519}. Its complete right-hand panel on printed page 516 supplies the part of the sine expansion clipped in the principal digitization. The remaining pages support comparisons of the coefficients, logarithmic example and final phases. No independence of historical typesetting is asserted.

For Nachlass V, fragment [6], printed pages 509–513, the comparison witness is the Springer 1981 reprint of Band VII, \href{https://link.springer.com/content/pdf/bbm:978-3-642-92478-1/1}{back matter, printed pages 509–513}. It supplies right-hand table columns clipped in the principal digitization and comparisons for qualified digits. The Internet Archive witness cited below, leaves 518–523, printed pages 508–513, supplies additional comparisons; faint, broken and gutter-obscured contours remain unresolved where stated. No independence of historical typesetting is asserted.

For Nachlass V, fragment [3], printed pages 496–500, the comparison witness is the 1906 Band VII digitization at the \href{https://lbezone.hkust.edu.hk/bib/b761099}{Hong Kong University of Science and Technology Library}, images 504–508. Its printed page 498 supplies the complete right-hand endings of roman IV, and printed page 496 supplies the comparison for the one-half coefficient. No independence of historical typesetting is asserted.

Alternative witness for Articles 98, 124 and 179, Table II and the sixth, seventh, eighth, eleventh, thirteenth and fifteenth Zusätze: \href{https://archive.org/details/werkehrsgvonderg07gausuoft}{Internet Archive, \emph{Werke}, volume 7, item werkehrsgvonderg07gausuoft}, Gerstein--University of Toronto digitization; PDF \texttt{werkehrsgvonderg07gausuoft.pdf}, leaves 140--141, printed pages 130--131, for Article 98; leaf 175, printed page 165, for Article 124. For Article 98 this witness supports the qualified exponent reading and comparison of small detached marks. For Article 124 it supplies a comparison for the qualified unprimed reading of \(X\) beside a small detached contour in the principal witness. For Article 179, leaf 255, printed page 245, supplies a faint comparison for the partially surviving exponent parentheses; it does not independently resolve their complete contours. For Table II, leaves 280 and 285, printed pages 270 and 275, support qualified readings in the historical note and two numerical entries. For the sixth Zusatz, leaf 309, printed page 299, supports the qualified opening-fraction reading and the recurrence coefficients. For the seventh Zusatz, leaves 310--311, printed pages 300--301, supply comparisons for the dense nested coefficients and final exponent; their internal contours remain partly unresolved. For the eighth Zusatz, leaf 312, printed page 302, supports the reading of the damaged closing parenthesis and double-prime in the second row of the twelve-term expression. For the eleventh Zusatz, leaf 317, printed page 307, supplies a comparison for the fragmented bracket-shaped contour after und; it does not corroborate the qualified principal reading. For the thirteenth Zusatz, leaf 319, printed page 309, supports the qualified exponent reading 3/2 in the final integral; dense principal contours remain partly unresolved. Leaves 321–322, printed pages 311–312, also support the qualified variable-glyph readings in the fifteenth Zusatz.

For the first parabolic-motion note, leaf 336, printed page 326, supplies a faint comparison for the qualified exponent reading 2 in formula [II]; it does not independently resolve that digit. For the fourth parabolic-motion note, leaf 339, printed page 329, supplies a faint comparison for the qualified first exponent reading 3/2; it does not independently resolve the dense numerator. For the sixth parabolic-motion letter, leaves 345–346, printed pages 335–336, supply comparisons for the initial fraction, root parentheses, later cosine cube, historical-note fractions and the incomplete denominator letter; the latter remains unresolved in this faint witness. For the seventh parabolic-motion note, leaves 352, 355–356 and 359, printed pages 342, 345–346 and 349, supply comparisons for the dense cubic and fractional exponents, the first series coefficient and two damaged negative indices.

For the third explanatory article of Tabula nova motus parabolici, leaf 363, printed page 353, supplies comparisons for the dense fourth powers and fractional range exponents; the latter remain partly unresolved in both witnesses. For the fifth explanatory article, leaves 364–365, printed pages 354–355, supply comparisons for six dense exponent or fractional-denominator readings of 3. These remain qualified readings supported by glyph comparison and mathematical context; the faint alternative does not resolve every contour. For the second numerical part of Tabula nova, leaf 369, printed page 359, supplies comparisons for the fragmentary final digit in argument 5,354 and the fragmentary zero in the value at 5,294; neither is independently resolved in this faint witness. Leaf 370, printed page 360, supplies comparisons for two dense zero marks, the first 9 in the value at 5,524, and the fractional digits at 5,704; the faint images do not independently resolve every contour. For the third numerical part, leaf 377, printed page 367, supplies a faint comparison for the qualified 8 at argument 32200; it does not independently resolve the incomplete upper loop. For the Encke letter, leaf 378, printed page 368, supplies a faint comparison for the two-component mark beside the first denominator A; it does not resolve its printing intent. For the letter of 1 April 1843, leaf 382, printed page 372, supplies the faint exponent comparison.

For Ceres section [2], leaf 388, printed page 378, supports the qualified cubic denominator reading and supplies a comparison for the bent last prime and fragmented closing parenthesis of the second root. The faint comparison images do not independently resolve every contour. For Article 6 of the Pallas Exposition, leaf 457, printed page 449, supplies a faint comparison of the fragmentary closing parenthesis in the first radius-sum numerator; it does not independently resolve the missing curved strokes. For Article 12 of the Pallas Exposition, leaf 466, printed page 456, supplies a faint comparison for the fragmentary parentheses in the final chain quotient; it does not independently resolve the missing contours. For Article 16 of the Pallas Exposition, leaf 470, printed page 460, supplies faint comparisons for the final denominator exponents in the force expressions; it does not resolve the qualified exponent 2 in the R expression. For Nachlass V, fragment [5], leaves 515–517, printed pages 505–507, supply comparisons for the detached pairs and qualified index readings; the faint image on page 506 does not resolve the filled nu contours. Physical independence of the typesetting or image processing is not asserted.

These editions are freely available for study and teaching.

\par\clearpage\endgroup

\clearpage
\endgroup
\clearpage
\markboth{}{}
\pagenumbering{arabic}
\renewcommand{\EdPrefix}{en-}
\pdfbookmark[-1]{Part II. English translation}{en-edition}
\hypertarget{part-en}{}\zlabel{part-en}
\begingroup
\setlength{\parindent}{1.2em}\setlength{\parskip}{0pt plus .3pt}
\setlength{\emergencystretch}{1.4em}
\pagestyle{fancy}\fancyhf{}
\fancyhead[L]{\small THEORIA MOTUS CORPORUM COELESTIUM}
\fancyfoot[C]{\thepage}\GaussNewcommand{\headrulewidth}{.25pt}
\GaussNewcommand{\SourceLeaf}[1]{\hypertarget{native-#1}{}\label{native-#1}}
\GaussNewcommand{\VIIInlineSourceHead}[4]{%
  \par\Needspace{4\baselineskip}\smallskip
  \hbox to\linewidth{#1%
    \makebox[.125\linewidth][l]{\small #2}%
    \parbox[c]{.75\linewidth}{\centering\small #3}%
    \makebox[.125\linewidth][r]{\small #4}%
  }\nopagebreak[4]\smallskip
}
\GaussNewcommand{\thefootnote}{*)}
\widowpenalty=10000\clubpenalty=10000\displaywidowpenalty=10000
\raggedbottom
\GaussNewcommand{\BareRoot}[2][]{\mathord{{}^{#1}\!\surd}#2}
\makeatletter
\GaussNewcommand{\HistoricalNoteEight}[1]{\begingroup
\GaussNewcommand{\thefootnote}{[*)]}
\long\def\@makefntext##1{\noindent [*)\ ##1}
\footnote{#1}\endgroup}
\makeatother
\makeatletter
\GaussNewcommand{\HistoricalDisplayNoteMark}{\begingroup\GaussNewcommand{\thefootnote}{[*)]}\footnotemark\endgroup}\GaussNewcommand{\HistoricalDisplayNoteText}[1]{\begingroup\GaussNewcommand{\thefootnote}{[*)]}\long\def\@makefntext##1{\noindent [*)\ ##1}\footnotetext{#1}\endgroup\ignorespaces}
\makeatother
\providecommand{\AstroSymbols}{}
\GaussNewcommand{\AscendingNode}{\text{\mdseries\GaussWasy{19}}}
\makeatletter
\GaussNewcommand{\HistoricalNoteDouble}[1]{\begingroup
\GaussNewcommand{\thefootnote}{[**)]}
\long\def\@makefntext##1{\noindent [**)\ ##1}
\footnote{#1}\endgroup}
\makeatother
\GaussNewcommand{\HistoricalNoteDoubleUnbracketed}[1]{\begingroup\GaussNewcommand{\thefootnote}{**)}\footnote{#1}\endgroup}
\makeatletter
\GaussNewcommand{\HistoricalUnmarkedNote}[1]{\begingroup
\GaussNewcommand{\thefootnote}{}
\long\def\@makefntext##1{\noindent ##1}
\footnote{#1}\endgroup\ignorespaces}
\makeatother
\GaussNewcommand{\SourceLeaf}[1]{\hypertarget{\EdPrefix native-#1}{}}


\clearpage
\SourceLeaf{002}\pdfbookmark[0]{Works. Volume VII}{en-werke-cover}\hypertarget{en-werke-cover}{}\zlabel{en-werke-cover}
\thispagestyle{empty}
\begin{center}
\vspace*{.8in}
{\Large CARL FRIEDRICH GAUSS}\par\bigskip
{\Huge WORKS}\par\bigskip
{\large VOLUME VII}\par\vspace{.6in}
EDITED\par\medskip
BY THE\par\bigskip
{\small ROYAL SOCIETY OF SCIENCES}\par\medskip
AT\par\bigskip
{\large GÖTTINGEN}\par\vfill
{\small DISTRIBUTED BY B. G. TEUBNER IN LEIPZIG}\par\medskip
1906.
\end{center}
\clearpage
\SourceLeaf{004}\pdfbookmark[1]{Works. Volume VII. (Half Title)}{en-half-title}
\thispagestyle{empty}
\begin{center}\vspace*{2.3in}
{\Large THE WORKS OF CARL FRIEDRICH GAUSS}\par\bigskip
{\large VOLUME VII.}
\end{center}
\clearpage
\SourceLeaf{006}\pdfbookmark[1]{Works. Volume VII. (Illustrated Title Page)}{en-werke-title}
\thispagestyle{empty}
\begin{center}
{\Large CARL FRIEDRICH GAUSS}\par\bigskip
{\Huge WORKS}\par\bigskip
{\large VOLUME VII.}\par\medskip
\includegraphics[height=2.05in]{en_gauss_title_vignette_1870.jpg}\par\medskip
EDITED\par\smallskip
BY THE\par\medskip
{\small ROYAL SOCIETY OF SCIENCES}\par\smallskip
AT\par\medskip
{\large GÖTTINGEN.}\par\vfill
{\small DISTRIBUTED BY B. G. TEUBNER IN LEIPZIG.}\par\medskip
1906.
\end{center}
\clearpage
\SourceLeaf{008}\pdfbookmark[0]{Theory of the Motion of Celestial Bodies}{en-theoria-title}\hypertarget{en-theoria-title}{}\zlabel{en-theoria-title}
\thispagestyle{empty}
\begin{center}
\vspace*{.3in}
{\LARGE THEORY}\par\bigskip
{\Large OF THE MOTION}\par\bigskip
{\Large OF CELESTIAL BODIES}\par\bigskip
IN\par\bigskip
{\small CONIC SECTIONS AROUND THE SUN}\par\bigskip
BY\par\bigskip
{\large CARL FRIEDRICH GAUSS}\par\bigskip
\rule{.6\linewidth}{.3pt}\par\bigskip
{\small PUBLISHED IN HAMBURG BY FRID. PERTHES AND I. H. BESSER}\par\medskip
1809.\par\medskip
\rule{.3\linewidth}{.3pt}\par\bigskip
Sold by
\end{center}
{\footnotesize\noindent
\begin{tabular*}{\linewidth}{@{}l@{\extracolsep{\fill}}l@{}}
\textsc{Paris,} Treuttel \& Würtz. & \textsc{London,} R. H. Evans.\\
\textsc{Stockholm,} A. Wiborg. & \textsc{St Petersburg,} Klostermann.\\
\textsc{Madrid,} Sancha. & \textsc{Florence,} Molini, Landi \& C\raisebox{.2ex}{\scriptsize o}.\\
\end{tabular*}\par\smallskip\noindent
\textsc{Amsterdam,} at the bookshop called Kunst- und Industrie-Comptoir.\par}

\clearpage
\thispagestyle{empty}
\pdfbookmark[0]{Edition and sources}{en-translation-sources}\hypertarget{en-translation-sources}{}\zlabel{en-translation-sources}
\begin{center}\textbf{Edition and Sources}\end{center}
\noindent This English translation contains the historical title pages, the preface, the contents, and all 192 articles of Carl Friedrich Gauss’s \textit{Theoria motus corporum coelestium in sectionibus conicis solem ambientium} (Hamburg, 1809), as printed in his \textit{Werke}, vol.~VII (Göttingen and Leipzig, 1906), together with the three tables, four figures, and Brendel’s historical remarks. It also contains all 18 Additions to the Theoria motus and the historical remarks on them. It also includes the nine notes and letters on cometary orbits and Gauss’s New Table of Parabolic Motion with its complete explanation and all three parts. The letters to Encke, Olbers, and the editor, and Brendel’s remarks conclude the parabolic-motion section. The section on the perturbations of Ceres includes both methods, the letters and tables, and Brendel’s remarks. The section on Pallas contains all 37 letters from the 1906 edition and the complete \textit{Exposition of a New Method for Calculating Planetary Perturbations}, including both drafts of its fourth section. The calculations include both accounts of the special perturbations by Jupiter, the first general calculation, and the second general calculation through the second fragment numbered [11] on pp. 561–564 of the 1906 edition. The second fragment numbered [11] was translated by Claude Opus 5.5 at effort max on 9 December 2026 from the transcription checked against the scan. The row labels of its table on p. 563 lie in the binding gutter of the copies used, and only their printed ends are given; most entries of the ninth column of the large table on p. 562 lack their last figure for the same reason. Nothing is supplied in either place. The tables for Jupiter’s perturbations and the sections on the perturbations by Saturn and Mars follow. Brendel’s remarks accompany the Pallas material. The lunar theory comprises all five sections and Brendel’s remarks. The volume closes with the historical corrections and additions, F. Klein’s note, the historical contents and printer’s imprint, the unnumbered blank leaf, and the publisher’s catalogue. The prices of 25 Mk. (A. IV), 30 Mk. (A. VII), and 180 Mk. (B, Vols. I–VI) follow the qualified readings of the 1906 copy. 
\par\medskip\noindent The historical text follows the copy digitized by the \href{https://gdz.sub.uni-goettingen.de/id/PPN236008730}{Göttinger Digitalisierungszentrum}. The unsigned title vignette uses the same design as the 1906 title leaf. Its reproduction is from the \href{https://commons.wikimedia.org/w/index.php?oldid=1179960952}{1870 second printing of Volume I}, University of California Libraries copy, marked \href{https://creativecommons.org/publicdomain/mark/1.0/}{Public Domain Mark 1.0}.
\par\medskip\noindent AI translation from Latin, German, and French. AI typesetting. On 9 December 2026 the formulas of the original-language edition were compared with the printed pages and corrected by Claude Opus 5.5 at effort max, and the same corrections were made here: the round epsilon and the bold italic capitals of the 1906 print throughout, and its bold article numbers in Theoria motus and the Exposition; on pp. 173–183 and 384–394 of the 1906 edition, the one-line display of Article 132 and the comma-shaped mark under \(\theta''\) in the same article, the bold x and y of Article 134, the parentheses of \(\sin(A''D'-\delta'')\), \(\alpha\) in \(t-\alpha\), the closing points of three formulas, and five specks or marks of the Göttingen copy that had been read as three points, a dot over an equals sign and a bar over \(\tilde\omega'\).

\clearpage
\pdfbookmark[0]{Preface.}{en-praefatio}\hypertarget{en-praefatio}{}\zlabel{en-praefatio}
\begin{center}\Large PREFACE.\end{center}
\medskip
\SourceLeaf{010}Once \textsc{Kepler}'s genius had discovered the laws of planetary motion, there was no lack of means for deriving the elements of each planet from observations. \textsc{Tycho Brahe}, who had raised practical astronomy to a height previously unknown, had observed all the planets for a long succession of years with such care and perseverance that \textsc{Kepler}, the most worthy heir to such a treasure, had only to select the observations that seemed suited to whatever purpose he had in view. The work was also considerably lightened by the mean motions of the planets, which had long since been determined with the greatest precision from the oldest observations.

The astronomers who after \textsc{Kepler} sought to measure the orbits of the planets still more accurately with the aid of more recent or more precise observations enjoyed the same or even greater advantages. There were no longer any wholly unknown elements to determine. The known elements merely needed slight correction and had to be confined within narrower limits.

The principle of universal gravitation discovered by the great \textsc{Newton} opened up a wholly new field. It showed that, with only a slight modification, the same laws that \textsc{Kepler} had found to govern the five planets must necessarily
\SourceLeaf{011}be obeyed by \emph{all} celestial bodies whose motions are governed solely by the force of the Sun. Relying on the evidence of observations, \textsc{Kepler} had declared that the orbit of every planet is an ellipse in which areas are swept out uniformly about the Sun, which occupies one of the foci, and that the periods of revolution in different ellipses are in the ratio of the \(3/2\) powers of their major semiaxes. Starting from the principle of universal gravitation, \textsc{Newton} demonstrated a priori that all bodies governed by the attractive force of the Sun must move in conic sections. The planets show us one kind, namely ellipses. The other kinds, parabolas and hyperbolas, must be regarded as equally possible, provided there are bodies moving at the requisite speeds under the force of the Sun. He also showed that the Sun always occupies one focus of the conic section, that the areas swept out about the Sun by a given body in different intervals are proportional to those intervals, and finally that the areas swept out about the Sun by different bodies in equal intervals are in the ratio of the square roots of the semiparameters of their orbits. The last of these laws, which for elliptical motion is identical to \textsc{Kepler}'s last law, extends to parabolic and hyperbolic motion, to which Kepler's law cannot apply because there are no revolutions. A thread had now been found to guide the way into the previously inaccessible labyrinth of cometary motions. This succeeded so well that a single hypothesis, that the orbits were parabolas, sufficed to account for the motions of all comets that had been observed accurately. The system of universal gravitation had thus secured new and most splendid triumphs for analysis. Comets, which until then had always been untamed or, when they seemed vanquished, had soon become unruly and rebellious again, submitted to the reins. Enemies turned into guests, they continued on their way along the paths traced by calculation, faithfully obeying the same eternal laws as the planets.

Even the determination of parabolic cometary orbits from observations presented far greater difficulties than the determination of the elliptical orbits of planets. This was chiefly because comets were visible for a shorter
\SourceLeaf{012}interval, so the mathematician could not choose observations particularly suited to one purpose or another. He was forced to use those that chance had provided, and the special methods used in calculating planetary orbits could scarcely ever be applied. The great \textsc{Newton} himself, the foremost mathematician of his century, made no secret of the difficulty of the problem, yet, as might be expected, he emerged victorious from this contest too. Many mathematicians after \textsc{Newton} applied themselves to the same problem, with varying success, and so little now remains to be desired.

One should bear in mind, however, how conveniently the difficulty of this problem too is reduced by knowledge of one element of the conic section, since the very assumption that the orbit is parabolic makes the major axis infinitely large. If their positions are disregarded, all parabolas differ from one another solely by the greater or lesser distance of the vertex from the focus, whereas conic sections in general admit infinitely greater variety. There was certainly no sufficient reason to suppose that the trajectories of comets were parabolic with absolute precision. Indeed, it must be considered infinitely improbable that nature should ever have conformed to such an assumption. It was known, however, that near perihelion the phenomena of a celestial body moving in an ellipse or hyperbola whose major axis is very large relative to its parameter differ very little from motion in a parabola with the same distance from vertex to focus, and that the difference becomes smaller as the ratio of axis to parameter increases. Experience had also shown that the residual differences between the observed motion and the motion calculated in a parabolic orbit were scarcely ever greater than could safely be attributed to the errors in the observations themselves, which in this case were usually quite appreciable. Astronomers therefore thought it best to stop at the parabola. They were quite right, since there was no means at all of determining with sufficient certainty whether there were any departures from the parabola or how large they might be. An exception must be made for the famous comet of \textsc{Halley}, which describes a very elongated ellipse and revealed its period to us through observations made on several of its
\SourceLeaf{013}returns to perihelion. Once the major axis is known from the period, the calculation of the remaining elements can scarcely be considered more difficult than the determination of a parabolic orbit. It should also be mentioned that for several other comets observed over a somewhat longer time, astronomers tried to determine the departure from a parabola. All the methods proposed or used for this purpose, however, rest on the assumption that the departure from the parabola is small. In these attempts, the parabola already calculated therefore supplied approximate values for the individual elements, apart from the major axis or the period of revolution that depends on it. These values required only slight correction. It must also be admitted that all these attempts scarcely ever yielded a definite result, with the possible exception of the comet of 1770.

As soon as it was recognized that the motion of the new planet discovered in 1781 could not be reconciled with the parabolic hypothesis, astronomers began to fit a circular orbit to it, a task accomplished by a very easy and simple calculation. As luck would have it, the orbit of this planet was only moderately eccentric, so the elements derived ·from that assumption at least supplied a rough approximation on which the determination of the elliptical elements could then be based. Several other favourable circumstances came into play. The slow motion of the planet and the very small inclination of its orbit to the plane of the ecliptic made the calculations much simpler and made it possible to employ special methods unsuitable in other cases. They also dispelled the fear that the planet, immersed in the Sun's rays, might later elude those who searched for it. Under other circumstances, especially if its light had also been fainter, that fear could certainly have caused concern. A more precise determination of the orbit could therefore safely be postponed until it was possible to choose, from more numerous and more widely separated observations, those that seemed best suited to the purpose.

\SourceLeaf{014}Thus, in all cases in which the orbits of celestial bodies had to be deduced from observations, there were appreciable advantages that suggested or at least permitted the use of special methods. The chief advantage was that hypothetical assumptions had already made it possible to obtain approximate values of some elements before the calculation of the elliptical elements was undertaken. It nevertheless seems rather surprising that the general problem

\begin{quote}\itshape
To determine the orbit of a celestial body, without any hypothetical assumption, from observations covering a short time and consequently allowing no selection suited to the application of special methods
\end{quote}
\noindent was almost entirely neglected until the beginning of this century, or at least was never given serious and adequate treatment. Its difficulty and elegance could certainly have commended it to theorists, even if its great usefulness was still unrecognized by practitioners. The prevailing opinion was that such a complete determination from observations confined to a short interval was \emph{impossible}. This opinion was surely ill-founded, since it has now been established with the greatest certainty that the orbit of a celestial body can already be determined to a sufficient approximation, without any hypothetical assumption, from good observations covering only a few days.

In September 1801, while engaged in quite different work, I had come upon a few ideas that seemed suited to solving the great problem I have just described. In such a situation, to keep from being distracted too much from an investigation we find absorbing, we often let associations of ideas slip away unnoticed, though on closer examination they might have borne the richest fruit. Perhaps the same fate awaited those little ideas of mine, had they not come at a time more favourable to their preservation and development than any one could have chosen. At about that same time, word was on everyone's lips that a new planet had been discovered on 1 January of that year at the Palermo observatory. Soon the observations made by the distinguished astronomer \textsc{Piazzi} from
\SourceLeaf{015}that date to 11 February became public. Surely nowhere in the annals of astronomy do we find so momentous an occasion to demonstrate the importance of this problem as clearly as we could then, in so critical a situation and under such urgent necessity. One could scarcely imagine a more momentous one. All hope of finding that planetary atom again in the sky among countless tiny stars, after nearly a year had elapsed, depended entirely on a sufficiently close approximation to its orbit based on those few observations alone. Could I ever have had a better opportunity to test what my little ideas were worth in practice than by using them then to determine the orbit of Ceres? In those 41 days the planet had traced a geocentric arc of only three degrees, and after a year had elapsed it had to be sought in a region of the sky very far from there. This first application of the method took place in October 1801. The very first clear night on which the planet was sought using the numbers thus obtained\footnote{7 December 1801, by the distinguished de \textsc{Zach}.} returned the fugitive to observation. Three other new planets discovered since then have provided fresh occasions to test and confirm the effectiveness and generality of the method.

Immediately after the recovery of Ceres, several astronomers wished me to publish the methods I had used for those calculations. Several things kept me from complying with these friendly requests at the time. I had other occupations, I wanted to treat the subject more fully at some point, and above all I expected that continued work on the investigation would bring the various parts of the solution to a higher degree of generality, simplicity, and elegance. Since this hope has been fulfilled, I think I have no reason to regret the delay. The methods first employed underwent so many changes, and such great ones, that scarcely a trace of resemblance remains between the way the orbit of Ceres was originally calculated and the procedure
\SourceLeaf{016}set out in this work. Although it was beyond my purpose to write a full account of all these investigations as they gradually took more and more perfect form, on several occasions, especially whenever a problem of some importance was at issue, I thought that some account of the earlier methods should also be retained. In addition to the solutions of the principal problems, I have treated in this work many matters that came to my attention during a fairly long study of the motions of celestial bodies in conic sections and seemed especially worth attending to for their analytical elegance or, above all, for their practical use. I have always given greater care to matters or methods of my own, touching only lightly on familiar ones and only as far as the connection of the subject seemed to require.

The whole work is accordingly divided into two parts. The first book develops the relations between the quantities on which the motions of celestial bodies about the Sun depend according to \textsc{Kepler}'s laws. The first two sections develop the relations for a single position considered on its own, and the third and fourth sections develop those for the comparison of several positions. The first two sections present both the methods in common use and, above all, others that I believe are far preferable in practice, by which one passes from known elements to the phenomena. The latter two deal with many highly important problems that pave the way for the inverse operations. The phenomena themselves are formed by a subtle and intricate interweaving of the elements. The way they are woven together must be understood more thoroughly before one can hope to disentangle the threads and resolve the work into its elements. The first book thus furnishes the instruments and resources with which this arduous task itself is then carried out in the second book. The greater part of the labour then consists in assembling those resources properly, arranging them in a suitable order, and directing them toward the proposed goal.

Most of the more important problems have been illustrated with suitable
\SourceLeaf{017}examples, drawn whenever possible from actual observations. In this way readers will gain greater confidence in the effectiveness of the methods and see more clearly how to use them. I also hope that even those with less experience will be encouraged to study matters that undoubtedly constitute the most fruitful and beautiful part of theoretical astronomy.

I wrote this at Göttingen on 28 March 1809.

\clearpage
\SourceLeaf{018}\pdfbookmark[0]{Contents.}{en-contenta}\hypertarget{en-contenta}{}\zlabel{en-contenta}
\begin{center}
{\Large CONTENTS.}\par\bigskip
{\large BOOK ONE.}\par\medskip
General relations among the quantities that determine the motions of celestial bodies around the Sun.
\end{center}
\noindent\begin{tabular}{@{}p{.18\linewidth}p{.78\linewidth}@{}}
Section I. & \emph{Relations concerning a single position in the orbit.}\\[.4em]
Section II. & \emph{Relations concerning a single position in space.}\\[.4em]
Section III. & \emph{Relations among several positions in the orbit.}\\[.4em]
Section IV. & \emph{Relations among several positions in space.}
\end{tabular}
\begin{center}\bigskip
{\large BOOK TWO.}\par\medskip
Investigation of the orbits of celestial bodies from geocentric observations.
\end{center}
\noindent\begin{tabular}{@{}p{.18\linewidth}p{.78\linewidth}@{}}
Section I. & \emph{Determination of the orbit from three complete observations.}\\[.4em]
Section II. & \emph{Determination of the orbit from four observations, of which only two are complete.}\\[.4em]
Section III. & \emph{Determination of the orbit that fits any number of observations as closely as possible.}\\[.4em]
Section IV. & \emph{On determining orbits while taking perturbations into account.}
\end{tabular}
\par\bigskip\noindent\textsc{Tables.}

\clearpage
\SourceLeaf{019}\pdfbookmark[0]{Book One.}{en-liber-primus}\hypertarget{en-liber-primus}{}\zlabel{en-liber-primus}
\begin{center}
{\Large BOOK ONE.}\par\bigskip
{\large GENERAL RELATIONS AMONG THE QUANTITIES THAT DETERMINE THE MOTIONS OF CELESTIAL BODIES AROUND THE SUN.}\par\bigskip
\pdfbookmark[1]{Section One.}{en-sectio-prima}
{\large SECTION ONE.}\par\medskip
\emph{Relations concerning a single position in the orbit.}\par\bigskip
\pdfbookmark[2]{1.}{en-article-001}\textbf{1.}
\end{center}
In this work we shall consider the motions of celestial bodies only insofar as they are governed by the Sun's attractive force. All secondary planets are therefore excluded from our undertaking, as are the perturbations that the primary planets exert on one another and all rotational motion. We regard the moving bodies themselves as mathematical points and assume that all motions take place according to the following laws, which are therefore to be taken as the basis of all the investigations in this work.

I. The motion of any celestial body always takes place in one and the same plane, which also contains the centre of the Sun.

II. The trajectory described by the body is a conic section with one focus at the centre of the Sun.

III. Motion along this trajectory takes place in such a way that the areas swept out around the Sun in different
\SourceLeaf{020}intervals of time are proportional to those intervals. Thus, when the times and areas are expressed numerically, any area divided by the time in which it is swept out gives a constant quotient.

IV. For different bodies moving around the Sun, the squares of these quotients are in the compound ratio of the parameters corresponding to their orbits and of the respective sums of the Sun's mass and the masses of the moving bodies.

Let $2p$ denote the parameter of the orbit in which the body moves, $\mu$ the quantity of matter in that body (taking the Sun's mass as $=1$), and $\frac{1}{2}g$ the area it sweeps out around the Sun in time $t$. Then $\frac{g}{t\BareRoot{p}\cdot\BareRoot{(1+\mu)}}$ has the same value for all celestial bodies. Since it makes no difference which body we use to determine the value of this number, we shall derive it from the motion of the Earth, whose mean distance from the Sun we shall adopt as the unit of distance. Our unit of time will always be the mean solar day. Further, denoting by $\pi$ the ratio of a circle's circumference to its diameter, the area of the entire ellipse described by the Earth is evidently $\pi\BareRoot{p}$. This must therefore be set $=\frac{1}{2}g$ if the sidereal year is taken for $t$, in which case our constant becomes~$=\frac{2\pi}{t\BareRoot{(1+\mu)}}$. To find the numerical value of this constant, which we shall denote in what follows by $k$, we shall take from the latest determination the sidereal year, or $t=365{,}2563835$, and the mass of the Earth, or $\mu=\frac{1}{354710}=0{,}000\,0028\,192$. This gives

\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[15em][l]{$\log 2\pi$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $0{,}798\,1798\,684$\\[.3em]
\makebox[15em][l]{Compl. $\log t$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $7{,}437\,4021\,852$\\[.3em]
\makebox[15em][l]{Compl. $\log\BareRoot{(1+\mu)}$\hfill .\,.\,.\,.\,.} & $9{,}999\,9993\,878$\\[.3em]
\hline
\makebox[15em][l]{$\log k$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $8{,}235\,5814\,414$\\[.3em]
\multicolumn{1}{c}{$k=$} & $0{,}017\,2020\,9895$
\end{tabular}
\end{center}

\par\Needspace{4\baselineskip}
\SourceLeaf{020b}
\begin{center}
\pdfbookmark[2]{2.}{en-article-002}\textbf{2.}
\end{center}
The laws just stated differ from those discovered by our \textsc{Kepler} only in that they are expressed in a form applicable to every kind of conic section and that account is taken of the action of the moving body on the Sun, on which the factor $\BareRoot{(1+\mu)}$ depends. If we regard these laws as phenomena inferred from innumerable and indisputable observations, geometry will show what action
\SourceLeaf{021}the Sun must exert on the bodies moving around it for these phenomena to occur continually. In this way it is found that the Sun acts on the bodies revolving around it just as if an attractive force, whose strength is inversely proportional to the square of the distance, impelled the bodies towards the centre of the Sun. Conversely, if we start by assuming such an attractive force as a principle, those phenomena follow from it as necessary consequences. Here it will suffice to have stated the laws. There is all the less need to dwell here on their connection with the principle of gravitation, since after the great \textsc{Newton} several authors have treated this subject, among them the distinguished \textsc{Laplace}, who dealt with it in his consummate work, \textit{Mécanique Céleste}, in a manner that left nothing further to be desired.

\begin{center}
\pdfbookmark[2]{3.}{en-article-003}\textbf{3.}
\end{center}

Investigations into the motions of celestial bodies, insofar as they take place in conic sections, by no means require a complete theory of this class of curves. Indeed, a single general equation will suffice as a foundation for everything that follows. It seems most appropriate to choose the very equation that we arrive at as the characteristic equation when we investigate a curve described according to the law of attraction. Thus, if we specify any position of the body in its orbit by its distances $x, y$ from two straight lines drawn in the plane of the orbit and intersecting at right angles at the centre of the Sun, that is, at one of the foci of the curve, and if we further denote the distance of the body from the Sun (always to be taken as positive) by $r$, we shall have a linear equation among $r, x, y$, namely $r+\alpha x+\beta y=\gamma$. Here $\alpha, \beta, \gamma$ denote constant quantities, with $\gamma$ by its nature always positive. If we change the otherwise arbitrary orientation of the straight lines to which the distances $x, y$ are referred, provided they continue to intersect at right angles, the form of the equation and the value of $\gamma$ clearly remain the same, whereas $\alpha$ and $\beta$ take different values. It is evident that the orientation can be chosen so that $\beta$ becomes $=0$ and $\alpha$ is in any case nonnegative. If we then write $\alpha, \gamma$ as $e, p$, respectively, our equation takes the form $r+ex=p$. The line to which the distances $y$ are then referred is called the \emph{line of apsides}, $p$ the \emph{semiparameter}, and $e$ the \emph{eccentricity}. Finally, the conic section is called an \emph{ellipse}, a \emph{parabola}, or a \emph{hyperbola}, according as $e$ is less than, equal to, or greater than unity.

\SourceLeaf{022}It is also readily seen that the position of the line of apsides is completely determined by the conditions given, with the single exception of the case in which both $\alpha$ and $\beta$ were already $=0$. In that case we always have $r=p$, whatever lines the distances $x, y$ are referred to. Since then $e=0$, the curve (which will be a circle) belongs to the class of ellipses by our definition. Its distinctive feature is that the position of the apsides remains entirely arbitrary, if indeed we extend that notion to this case as well.

\par\Needspace{4\baselineskip}
\begin{center}
\SourceLeaf{022b}\pdfbookmark[2]{4.}{en-article-004}\textbf{4.}
\end{center}
In place of the distance $x$, let us now introduce the angle $v$ between the line of apsides and the straight line drawn from the Sun to the position of the body (the \emph{radius vector}). Let this angle be measured from the part of the line of apsides where the distances $x$ are positive, and let it increase in the direction of the body's motion. Thus $x=r\cos v$, and our formula becomes $r=\frac{p}{1+e\cos v}$. We immediately obtain the following conclusions.

I. For $v=0$ the radius vector $r$ attains its minimum value, namely $=\frac{p}{1+e}$. This point is called the \emph{perihelion}.

II. Opposite values of $v$ correspond to equal values of $r$. The line of apsides therefore divides the conic section into two equal parts.

III. In the \emph{ellipse}, $r$ increases continuously from $v=0$ until it reaches its maximum value $\frac{p}{1-e}$ at the \emph{aphelion} for $v=180^{0}$. Beyond aphelion it decreases again in just the way it had increased before, until perihelion is reached again at $v=360^{0}$. The part of the line of apsides bounded on one side by perihelion and on the other by aphelion is called the \emph{major axis}. Thus the semimajor axis, also called the \emph{mean distance}, is $=\frac{p}{1-ee}$. The distance of the midpoint of the axis (the \emph{centre of the ellipse}) from the focus is $\frac{ep}{1-ee}=ea$, with $a$ denoting the semimajor axis.

IV. In the \emph{parabola}, on the other hand, there is strictly speaking no aphelion. The value of $r$ increases without bound as $v$ approaches $+180^{0}$ or $-180^{0}$. For $v=\pm180^{0}$ the value of $r$ becomes infinite, which shows that the line of apsides does not intersect the curve on the side opposite perihelion. Thus, strictly speaking, the curve has neither a major axis nor a centre. In accordance with the usual practice of analysis, however, we extend the formulas found for the ellipse and assign an infinite value to the major axis, placing the centre of the curve at an infinite distance from the focus.

\SourceLeaf{023}V. Finally, in the \emph{hyperbola}, $v$ is confined within still narrower limits, namely between $v = -(180^0-\psi)$ and $v = +(180^0-\psi)$, where $\psi$ denotes the angle with cosine $= \frac{1}{e}\cdot$ Indeed, as $v$ approaches these limits, $r$ increases without bound. If either limit itself were taken for $v$, the value of $r$ would be infinite, which shows that a straight line inclined at an angle of $180^0-\psi$ above or below the line of apsides does not intersect the hyperbola at all. For the values thus excluded, namely from $180^0-\psi$ to $180^0+\psi$, our formula assigns a negative value to $r$. A straight line inclined at such an angle to the line of apsides does not itself intersect the hyperbola, but if extended backwards it meets the other branch. This branch is entirely separate from the first and is known to be convex towards the focus occupied by the Sun. In our investigation, however, which rests on the assumption already stated that $r$ is taken as positive, we shall disregard this other branch of the hyperbola. Only a celestial body on which the Sun exerted a repulsive force according to the same laws, instead of an attractive force, could travel along it. — Strictly speaking, then, there is no aphelion in the hyperbola either. The point of the opposite branch that lies on the line of apsides and corresponds to $v = 180^0$, $r = -\frac{p}{e-1}$ may be regarded as analogous to the aphelion. If, by analogy with the ellipse, we choose to call the value of the expression $\frac{p}{1-ee}$ the semimajor axis of the hyperbola even here, where it is negative, then twice this quantity gives the distance of the point just mentioned from perihelion and indicates that it lies on the opposite side of perihelion from the corresponding point in the ellipse. Similarly, $\frac{ep}{1-ee}$, that is, the distance from the focus to the midpoint between these two points (the centre of the hyperbola), takes a negative value here because of its opposite position.

\par\Needspace{4\baselineskip}
\begin{center}
\SourceLeaf{023b}\pdfbookmark[2]{5.}{en-article-005}\textbf{5.}
\end{center}
The angle $v$ is confined between $-180^0$ and $+180^0$ in the parabola and between $-(180^0-\psi)$ and $+(180^0-\psi)$ in the hyperbola. In the ellipse, however, it traverses the full circle in cycles that repeat indefinitely. We call it the \emph{true anomaly} of the moving body. Until now, nearly all astronomers have been accustomed to measure the true anomaly in the ellipse from aphelion instead of perihelion, contrary to the analogous practice for the parabola and hyperbola, which have no aphelion and where the reckoning therefore had to start from perihelion. In restoring the analogy among all kinds of conic sections,
\SourceLeaf{024}we hesitated all the less because the most recent French astronomers had already set us an example.

It is often convenient to alter the form of the expression $r = \frac{p}{1+e\cos v}$ slightly. The following forms in particular are worth noting.
\[
r = \frac{p}{1+e-2e\sin\frac{1}{2}v^2} = \frac{p}{1-e+2e\cos\frac{1}{2}v^2}
\]
\[
r = \frac{p}{(1+e)\cos\frac{1}{2}v^2+(1-e)\sin\frac{1}{2}v^2}\cdot
\]

In the parabola we therefore have $r = \frac{p}{2\cos\frac{1}{2}v^2}$. For the hyperbola it is particularly convenient to use $r = \frac{p\cos\psi}{2\cos\frac{1}{2}(v+\psi)\cos\frac{1}{2}(v-\psi)}\cdot$

\par\Needspace{4\baselineskip}
\begin{center}
\SourceLeaf{024b}\pdfbookmark[2]{6.}{en-article-006}\textbf{6.}
\end{center}
We now turn to the relation between the motion and \emph{time}. As in Art. 1, we set the area swept out around the Sun in time $t$ $= \frac{1}{2}g$ and the mass of the moving body $= \mu$, taking the mass of the Sun $= 1$. We then have $g = kt\BareRoot{p}.\BareRoot{(1+\mu)}$. The differential of the area is $= \frac{1}{2}rr\,\mathrm{d}v$, which gives $kt\BareRoot{p}.\BareRoot{(1+\mu)}
= \int rr\,\mathrm{d}v$, with the integral taken so as to vanish for $t=0$. The integration must be carried out differently for the different kinds of conic sections. We shall therefore consider them separately, beginning with the ELLIPSE.

The fraction that determines $r$ from $v$ has two terms in its denominator. We shall first remove this inconvenience by introducing a new quantity in place of $v$. To this end we set $\operatorname{tang}\frac{1}{2}v\BareRoot{\frac{1-e}{1+e}}
= \operatorname{tang}\frac{1}{2}E$. The last formula of the preceding article then gives for $r$
\[
r = \frac{p\cos\frac{1}{2}E^2}{(1+e)\cos\frac{1}{2}v^2} = p\left(\frac{\cos\frac{1}{2}E^2}{1+e}+\frac{\sin\frac{1}{2}E^2}{1-e}\right) = \frac{p}{1-ee}(1-e\cos E).
\]
Furthermore, we obtain $\frac{\mathrm{d}E}{\cos\frac{1}{2}E^2} = \frac{\mathrm{d}v}{\cos\frac{1}{2}v^2}\BareRoot{\frac{1-e}{1+e}}$ and hence $\mathrm{d}v = \frac{p\,\mathrm{d}E}{r\BareRoot{(1-ee)}}$. It follows that
\[
rr\,\mathrm{d}v = \frac{r\,\grave{p}\,\mathrm{d}E}{\BareRoot{(1-ee)}} = \frac{pp}{(1-ee)^{\frac{3}{2}}}(1-e\cos E)\,\mathrm{d}E,
\]
and, on integrating,
\[
kt\BareRoot{p}.\BareRoot{(1+\mu)} = \frac{pp}{(1-ee)^{\frac{3}{2}}}(E-e\sin E)+\mathrm{Const.}
\]
If, then, we reckon time from the passage through perihelion, where $v=0$, $E=0$
\SourceLeaf{025}and hence the constant $= 0$, we obtain, since $\frac{p}{1-ee}=a$,
\[
E-e\sin E = \frac{kt\BareRoot{(1+\mu)}}{a^{\frac{3}{2}}}\cdot
\]

In this equation the auxiliary angle $E$, called the \emph{eccentric anomaly}, must be expressed in radians. We may of course continue to express this angle in degrees and their subdivisions, provided that $e\sin E$ and $\frac{kt\BareRoot{(1+\mu)}}{a^{\frac{3}{2}}}$ are expressed in the same way. These quantities will be expressed in seconds of arc if multiplied by $206264{,}806$. We can dispense with multiplying the latter quantity by using $k$ already expressed in seconds of arc and thus substituting $k = 3548^{\prime\prime}{,}18761$ for the value given above. Its logarithm is $= 3{,}550\,0065\,746$. — Expressed in this way, the quantity $\frac{kt\BareRoot{(1+\mu)}}{a^{\frac{3}{2}}}$ is called the \emph{mean anomaly}. It therefore increases in proportion to time, with a daily increment $\frac{k\BareRoot{(1+\mu)}}{a^{\frac{3}{2}}}$, which is called the \emph{mean daily motion}. We shall denote the mean anomaly by $M$.

\par\Needspace{4\baselineskip}
\begin{center}
\SourceLeaf{025b}\pdfbookmark[2]{7.}{en-article-007}\textbf{7.}
\end{center}
Thus, at perihelion the true anomaly, the eccentric anomaly and the mean anomaly are $= 0$.
As the true anomaly then increases, the eccentric and mean anomalies also increase.
The eccentric anomaly remains smaller than the true anomaly and the mean anomaly smaller
than the eccentric anomaly until aphelion, where all three simultaneously become $= 180^0$.
From there to perihelion the eccentric anomaly is always greater than the true anomaly
and the mean anomaly greater than the eccentric anomaly, until all three become $= 360^0$
at perihelion or, equivalently, all are again $= 0$. In general, if the true anomaly $v$ corresponds to the eccentric anomaly $E$ and the
mean anomaly $M$, then it is clear that the true anomaly $360^0-v$ corresponds to the
eccentric anomaly $360^0-E$ and the mean anomaly $360^0-M$. The difference $v-M$ between the true and mean anomalies is called the
\emph{equation of centre}. It is therefore positive from perihelion to aphelion and
negative from aphelion to perihelion, and vanishes at perihelion and aphelion themselves.
Since $v$ and $M$ traverse a full circle from $0$ to $360^0$ in the same time, the time
of one revolution, also called the \emph{orbital period}, is obtained in days by
dividing $360^0$ by the daily motion $\frac{k\BareRoot{(1+\mu)}}{a^{\frac{3}{2}}}$.
It follows that, for different bodies revolving around the Sun, the squares of the
orbital periods are proportional to the cubes of the mean distances insofar as
their masses or, more precisely, the differences between their masses can be neglected.

\par\Needspace{4\baselineskip}
\begin{center}
\SourceLeaf{026}\pdfbookmark[2]{8.}{en-article-008}\textbf{8.}
\end{center}
Let us now collect those relations between the anomalies and the radius vector that
particularly deserve attention. Their derivation can present no difficulty to anyone
even moderately versed in trigonometric analysis. Several of these formulas take a
more elegant form if we introduce in place of $e$ an angle whose sine is $=e$.
Denoting this angle by $\varphi$, we have $\BareRoot{(1-ee)}=\cos\varphi$, \mbox{$\BareRoot{(1+e)}=\cos(45^0-\frac{1}{2}\varphi)\BareRoot{2}$}, $\BareRoot{(1-e)}=\cos(45^0+\frac{1}{2}\varphi)\BareRoot{2}$, $\BareRoot{\frac{1-e}{1+e}}=\operatorname{tang}(45^0-\frac{1}{2}\varphi)$, $\BareRoot{(1+e)}+\BareRoot{(1-e)}=2\cos\frac{1}{2}\varphi$, $\BareRoot{(1+e)}-\BareRoot{(1-e)}=2\sin\frac{1}{2}\varphi$. Here are the principal relations among $a$, $p$, $r$, $e$, $\varphi$, $v$, $E$ and $M$.\HistoricalNoteEight{Manuscript note:]
\[
\begin{gathered}
1=\cos v\cos E+\frac{\sin v\sin E}{\cos\varphi},\\
\cos\varphi=\frac{\sin v\sin E}{1-\cos v\cos E},\\
\sin\varphi=\frac{\cos E-\cos v}{1-\cos v\cos E}\cdot
\end{gathered}
\]
}
\[
\mathrm{I.}\quad p=a\cos\varphi^2
\]
\[
\mathrm{II.}\quad r=\frac{p}{1+e\cos v}
\]
\[
\mathrm{III.}\quad r=a(1-e\cos E)
\]
\[
\mathrm{IV.}\quad \cos E=\frac{\cos v+e}{1+e\cos v},\quad\mathrm{or}\quad\cos v=\frac{\cos E-e}{1-e\cos E}
\]
\[
\begin{aligned}
\mathrm{V.}\quad\sin\frac{1}{2}E&=\BareRoot{\frac{1}{2}(1-\cos E)}\\
&=\sin\frac{1}{2}v\BareRoot{\frac{1-e}{1+e\cos v}}=\sin\frac{1}{2}v\BareRoot{\frac{r(1-e)}{p}}\\
&=\sin\frac{1}{2}v\BareRoot{\frac{r}{a(1+e)}}
\end{aligned}
\]
\[
\begin{aligned}
\mathrm{VI.}\quad\cos\frac{1}{2}E&=\BareRoot{\frac{1}{2}(1+\cos E)}\\
&=\cos\frac{1}{2}v\BareRoot{\frac{1+e}{1+e\cos v}}=\cos\frac{1}{2}v\BareRoot{\frac{r(1+e)}{p}}\\
&=\cos\frac{1}{2}v\BareRoot{\frac{r}{a(1-e)}}
\end{aligned}
\]
\[
\mathrm{VII.}\quad\operatorname{tang}\frac{1}{2}E=\operatorname{tang}\frac{1}{2}v\operatorname{tang}(45^0-\frac{1}{2}\varphi)
\]
\[
\mathrm{VIII.}\quad\sin E=\frac{r\sin v\cos\varphi}{p}=\frac{r\sin v}{a\cos\varphi}
\]
\[
\begin{aligned}
\mathrm{IX.}\quad r\cos v&=a(\cos E-e)\\
&=2a\cos(\frac{1}{2}E+\frac{1}{2}\varphi+45^0)\cos(\frac{1}{2}E-\frac{1}{2}\varphi-45^0)
\end{aligned}
\]
\[
\begin{aligned}
\mathrm{X.}\quad\sin\frac{1}{2}(v-E)&=\sin\frac{1}{2}\varphi\sin v\BareRoot{\frac{r}{p}}\\
&=\sin\frac{1}{2}\varphi\sin E\BareRoot{\frac{a}{r}}
\end{aligned}
\]
\SourceLeaf{027}
\[
\begin{aligned}
\mathrm{XI.}\quad\sin\frac{1}{2}(v+E)&=\cos\frac{1}{2}\varphi\sin v\BareRoot{\frac{r}{p}}\\
&=\cos\frac{1}{2}\varphi\sin E\BareRoot{\frac{a}{r}}
\end{aligned}
\]
\[
\mathrm{XII.}\quad M=E-e\sin E.
\]

\par\Needspace{4\baselineskip}
\begin{center}
\SourceLeaf{027b}\pdfbookmark[2]{9.}{en-article-009}\textbf{9.}
\end{center}
If the perpendicular drawn from any point of the ellipse to the line of apsides is
extended backwards until it meets the circle described about the centre of the ellipse
with radius $a$, the inclination to the line of apsides of the radius corresponding to
the point of intersection (understood in the same way as above for the true anomaly)
will equal the eccentric anomaly, as is readily deduced from equation IX of the
preceding article. It is also clear that $r\sin v$ is the distance of any point of
the ellipse from the line of apsides. Since by equation VIII this distance becomes
$= a\cos\varphi\sin E$, it is greatest for $E = 90^0$, that is, at the centre of the
ellipse. This maximum distance, which is
$= a\cos\varphi = \frac{p}{\cos\varphi} = \BareRoot{ap}$, is called the
\emph{minor semiaxis}. At the focus of the ellipse, that is, for $v = 90^0$, this
distance clearly becomes $= p$, or equal to the semiparameter.

\par\Needspace{4\baselineskip}
\begin{center}
\SourceLeaf{027c}\pdfbookmark[2]{10.}{en-article-010}\textbf{10.}
\end{center}
The equations in Article 8 contain everything needed to compute the eccentric and mean
anomalies from the true anomaly, or the eccentric and true anomalies from the mean
anomaly. Formula VII is commonly used to derive the eccentric anomaly from the true
anomaly. For this purpose, however, equation X is usually preferable, especially when
the eccentricity is not too large, in which case $E$ can be computed more precisely
by X than by VII. Moreover, when equation X is used, the logarithm of the sine of $E$
required in XII is obtained directly from equation VIII. If VII were used, this
logarithm would have to be taken from the tables. Thus, if the logarithm is also
taken from the tables in the former method, the comparison confirms that the calculation
was carried out correctly. Such checks and confirmations of calculations are always
of great value. We shall therefore take constant care to provide for them in all
the methods presented in this work wherever this can conveniently be done.
--- For further illustration, we give a fully worked example.

\Needspace{22\baselineskip}
Let $v = 310^0\,55^{\prime}\,29^{\prime\prime}{,}64$, $\varphi = 14^0\,12^{\prime}\,1^{\prime\prime}{,}87$, and $\log r = 0{,}3307640$ be given. We seek $p$, $a$, $E$ and $M$.

\SourceLeaf{028}
\begin{center}

\end{center}
\footnotetext{The letter $n$ appended to a logarithm indicates that the corresponding number is negative.}

\noindent Hence
\[
\begin{gathered}
\frac{1}{2}(v-E)=-4^0\,58^{\prime}\,22^{\prime\prime}{,}94;\quad v-E=-9^0\,56^{\prime}\,45^{\prime\prime}{,}88;\\
E=320^0\,52^{\prime}\,15^{\prime\prime}{,}52.
\end{gathered}
\]
\noindent We also obtain
\begin{center}
%
\end{center}

\begin{center}
Calculation of $\log\sin E$ by formula VIII.
\end{center}
\begin{center}
%
\end{center}

\noindent Hence
\[
\begin{gathered}
e\sin E\ \mathrm{in\ arcseconds}=-31932^{\prime\prime}{,}14=-8^0\,52^{\prime}\,12^{\prime\prime}{,}14\\
\mathrm{and}\quad M=329^0\,44^{\prime}\,27^{\prime\prime}{,}66.
\end{gathered}
\]
\Needspace{12\baselineskip}
\noindent Using formula VII, the calculation of $E$ would proceed as follows.
\begin{center}
%
\end{center}
This gives $\frac{1}{2}E=160^0\,26^{\prime}\,7^{\prime\prime}{,}76$ and $E=320^0\,52^{\prime}\,15^{\prime\prime}{,}52$, as above.

\par\Needspace{4\baselineskip}
\begin{center}
\SourceLeaf{029}\pdfbookmark[2]{11.}{en-article-011}\textbf{11.}
\end{center}
The inverse problem, widely known as \textsc{Kepler}\emph{'s problem}, is to find the true anomaly and the radius vector from the mean anomaly. It arises far more often in practice. Astronomers usually express the equation of centre as an infinite series in the sines of the angles $M$, $2M$, $3M$, etc., in which each sine coefficient is itself an infinite series in powers of the eccentricity. Several authors have developed this formula for the equation of centre. We have even less reason to dwell on it here because, in our judgement, it is much less suited to practical use than the indirect method, especially if the eccentricity is anything more than very small. We shall therefore explain the indirect method in somewhat greater detail, in the form we find most convenient.

Equation XII, $E = M + e\sin E$, is transcendental and admits no solution by a finite number of direct operations. It must be solved by successive trials, starting from some approximate value of $E$ and correcting it repeatedly by suitable methods until it satisfies the equation exactly, that is, either to the full precision allowed by the tables of sines or at least to the precision sufficient for the purpose at hand. If these corrections follow a reliable and definite rule, there is scarcely any essential difference between such an indirect method and a solution by series, except that the first value of the unknown is to some extent arbitrary in the indirect method. This may more properly be regarded as an advantage, since a well-chosen value can substantially accelerate the corrections. Let $\varepsilon$ be an approximate value of $E$, and let $x$ be the correction still to be added to it (expressed in arcseconds), so that the value $E = \varepsilon + x$ satisfies our equation exactly. Compute $e\sin\varepsilon$ in arcseconds by logarithms. In doing so, note from the tables the change in $\log\sin\varepsilon$ for a change of $1^{\prime\prime}$ in $\varepsilon$, and the change in $\log e\sin\varepsilon$ for a change of one unit in the number $e\sin\varepsilon$. Let these changes, disregarding their signs, be $\lambda$ and $\mu$, respectively. It is hardly necessary to point out that both logarithms are assumed to be given to the same number of decimal places. Now suppose $\varepsilon$ is already close enough to the true value of $E$ that the changes in the logarithm of the sine from $\varepsilon$ to $\varepsilon+x$, and the changes in the logarithm of the number from $e\sin\varepsilon$ to $e\sin(\varepsilon+x)$, can be treated as uniform. We can then plainly set $e\sin(\varepsilon+x) = e\sin\varepsilon \pm \frac{\lambda x}{\mu}$, with the \SourceLeaf{030}upper sign applying in the first and fourth quadrants and the lower in the second and third. Hence, since $\varepsilon+x = M+e\sin(\varepsilon+x)$, we obtain $x = \frac{\mu}{\mu\mp\lambda}(M+e\sin\varepsilon-\varepsilon)$, and the true value of $E$ is given by $\varepsilon+x = M+e\sin\varepsilon \pm \frac{\lambda}{\mu\mp\lambda}(M+e\sin\varepsilon-\varepsilon)$, with the signs determined as described. It is also easy to see that, disregarding the sign, $\mu:\lambda = 1:e\cos\varepsilon$, and therefore that $\mu > \lambda$ always. It follows that in the first and last quadrants $M+e\sin\varepsilon$ lies between $\varepsilon$ and $\varepsilon+x$, whereas in the second and third $\varepsilon+x$ lies between $\varepsilon$ and $M+e\sin\varepsilon$. This rule can make it easier to keep track of the signs. If the assumed value $\varepsilon$ was still too far from the true value for the foregoing assumption to be sufficiently accurate, this method will certainly yield a much closer value. With that value the same operation must be repeated, once more or several times if necessary. It is readily apparent that if the difference between the initial value $\varepsilon$ and the true value is regarded as a first-order quantity, the error in the new value is of the second order. Repeating the operation reduces it to the fourth, eighth, and subsequent orders. Moreover, the smaller the eccentricity, the faster the successive corrections converge.

\par\Needspace{4\baselineskip}
\begin{center}
\SourceLeaf{030b}\pdfbookmark[2]{12.}{en-article-012}\textbf{12.}
\end{center}
A suitable approximate value of $E$ from which to begin the calculation will usually be fairly apparent, especially when the problem is to be solved for several values of $M$ and has already been solved for some of them. If no other aids are available, we at least know that $E$ must lie between the limits $M$ and $M \pm e$ (with the eccentricity $e$ expressed in arcseconds and the upper sign taken in the first and second quadrants, the lower in the third and fourth). Thus, as the initial value of $E$, we may take either $M$ itself or a value obtained by increasing or decreasing it by a rough estimate. It hardly needs saying that, whenever we begin from a fairly inaccurate value, the first calculation calls for no great precision, and that smaller tables such as those prepared by the celebrated \textsc{Lalande} are amply sufficient. Moreover, to simplify the calculation we shall always choose values of $\varepsilon$ whose sines can be taken directly from the tables without interpolation. These can, for example, be values in whole arcminutes or whole multiples of ten arcseconds, depending on whether the tables used proceed by single arcminutes or by ten arcseconds at a time. Anyone can work out how to adapt these directions if the angles are expressed according to the new decimal division.

\par\Needspace{17\baselineskip}
\begin{center}
\SourceLeaf{031}\pdfbookmark[2]{13.}{en-article-013}\textbf{13.}
\end{center}
\emph{Example.} Let the eccentricity be the same as in the example in Article 10, and let
\[
M = 332^0\,28^{\prime}\,54^{\prime\prime}{,}76.
\]
For the eccentricity expressed in arcseconds, $\log e$ is then $4{,}704\,1513$, so that $e=50600^{\prime\prime}=14^0\,3^{\prime}\,20^{\prime\prime}$. Since $E$ must be smaller than $M$ in this case, we set $\varepsilon=326^0$ for the first calculation. From the smaller tables we obtain
\begin{center}
\small
\begin{tabular}{@{}llp{13em}@{}}
\makebox[7em][l]{$\log\sin\varepsilon$\hfill .\,.\,.\,.\,.} & $9{,}74756_n,$ & change per $1^{\prime}$ .\,.\,.\,.\,. $19$, whence $\lambda=0{,}32$\\[.3em]
\makebox[7em][l]{$\log e$ in arcsec\hfill .\,.\,.} & $4{,}70415$ & \\
\cline{1-2}
 & $4{,}45171_n$ &
\end{tabular}
\end{center}
\begin{center}
\small
\begin{tabular}{@{}llp{12em}@{}}
\multicolumn{2}{@{}l}{hence $e\sin\varepsilon=-28295^{\prime\prime}=-7^0\,51^{\prime}\,35^{\prime\prime}$.} & Change in the logarithm per tabular unit, here equivalent to $10$\\
$M+e\sin\varepsilon=$ & $324\ \ 37\ \ 20$ & arcseconds, .\,.\,.\,.\,. $16$, whence $\mu=1{,}6$\\[.3em]
Difference from $\varepsilon$ .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & $1\ \ 22\ \ 40=4960^{\prime\prime}$. &
\end{tabular}
\end{center}
\noindent Hence $\frac{0{,}32}{1{,}28}\times4960^{\prime\prime}=1240^{\prime\prime}=20^{\prime}\,40^{\prime\prime}$. Thus we obtain the corrected value $E$~$=324^0\,37^{\prime}\,20^{\prime\prime}-20^{\prime}\,40^{\prime\prime}=324^0\,16^{\prime}\,40^{\prime\prime}$. With this value we repeat the calculation using the larger tables.
\begin{center}
\begin{tabular}{@{}lll@{}}
\makebox[9em][l]{$\log\sin\varepsilon$\hfill .\,.\,.\,.\,.\,.} & $9{,}766\,3058_n$ & $\lambda=29{,}25$\\[.3em]
\makebox[9em][l]{$\log e$\hfill .\,.\,.\,.\,.\,.\,.\,.} & $4{,}704\,1513$ & \\
\cline{1-2}
 & $4{,}470\,4571_n$ & $\mu=147$
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{@{}ll@{}}
\multicolumn{2}{l}{$e\sin\varepsilon=-29543^{\prime\prime}{,}17=-8^0\,12^{\prime}\,23^{\prime\prime}{,}17$}\\[.3em]
$M+e\sin\varepsilon=$ & $324\ \ 16\ \ 31{,}59$\\[.3em]
Difference from $\varepsilon$ .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & $8{,}41$.
\end{tabular}
\end{center}
\noindent Multiplying this difference by $\frac{\lambda}{\mu-\lambda}=\frac{29{,}25}{117{,}75}$ gives $2^{\prime\prime}{,}09$ and hence the newly corrected value $E=324^0\,16^{\prime}\,31^{\prime\prime}{,}59-2^{\prime\prime}{,}09=324^0\,16^{\prime}\,29^{\prime\prime}{,}50$, accurate to within $0^{\prime\prime}{,}01$.

\par\Needspace{4\baselineskip}
\begin{center}
\SourceLeaf{031b}\pdfbookmark[2]{14.}{en-article-014}\textbf{14.}
\end{center}
The equations in Article 8 provide several methods for deriving the true anomaly and the radius vector from the eccentric anomaly. We shall explain the most useful ones.

\par\Needspace{14\baselineskip}
\SourceLeaf{032}I. In the usual method, $v$ is determined by equation VII, and then $r$ by equation II. Applied to the example in the preceding article, using the value of $p$ given in Article 10, this method gives the following calculation.
\begin{center}
\begin{tabular}{@{}ll@{}}
\multicolumn{2}{l}{$\frac{1}{2}E=162^0\,8^{\prime}\,14^{\prime\prime}{,}75$}\\[.3em]
\makebox[16em][l]{$\log\operatorname{tang}\frac{1}{2}E$\hfill .\,.\,.\,.\,.\,.} & $9{,}508\,2198_n$\\[.3em]
\makebox[16em][l]{$\log\operatorname{tang}(45^0-\frac{1}{2}\varphi)$\hfill .\,.} & $9{,}891\,2427$\\[.3em]
\hline\noalign{\vskip2pt}
\makebox[16em][l]{$\log\operatorname{tang}\frac{1}{2}v$\hfill .\,.\,.\,.\,.\,.\,.} & $9{,}616\,9771_n$\\[.3em]
\multicolumn{2}{l}{$\frac{1}{2}v=157^0\,30^{\prime}\,41^{\prime\prime}{,}50$}\\[.3em]
\multicolumn{2}{l}{$v=315\ \ 1\ \ 23{,}00$}\\[.3em]
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[16em][l]{$\log e$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $9{,}389\,7262$\\[.3em]
\makebox[16em][l]{$\log\cos v$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $9{,}849\,6597$\\[.3em]
\hline
 & $9{,}239\,3859$\\[.3em]
$e\cos v=$ & $0{,}173\,5345$\\[.3em]
\hline
\makebox[16em][l]{$\log p$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $0{,}395\,4837$\\[.3em]
\makebox[16em][l]{$\log(1+e\cos v)$\hfill .\,.\,.\,.\,.} & $0{,}069\,4959$\\[.3em]
\hline
\makebox[16em][l]{$\log r$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $0{,}325\,9878$\\[.3em]
\end{tabular}
\end{center}

II. The following method is shorter when several positions are to be calculated, since the constant logarithms of the quantities $\BareRoot{(a(1+e))}$ and $\BareRoot{(a(1-e))}$ need be computed only once. From equations V and VI we obtain
\[
\begin{gathered}
\sin\frac{1}{2}v\cdot\BareRoot{r}=\sin\frac{1}{2}E\BareRoot{(a(1+e))}\\[.5em]
\cos\frac{1}{2}v\cdot\BareRoot{r}=\cos\frac{1}{2}E\BareRoot{(a(1-e))},
\end{gathered}
\]
from which $\frac{1}{2}v$ and $\log\BareRoot{r}$ are readily determined. In general, whenever we have $P\sin Q=A$ and $P\cos Q=B$, we find $Q$ by the formula $\operatorname{tang}Q=\frac{A}{B}$, and then $P$ by $P=\frac{A}{\sin Q}$ or by $P=\frac{B}{\cos Q}$. The former is preferable when $\sin Q$ is greater than $\cos Q$, the latter when $\cos Q$ is greater than $\sin Q$. Problems that lead to equations of this kind (which will occur very often in this work) usually involve the condition that $P$ must be positive. This immediately settles whether $Q$ should be taken between $0$ and $180^0$ or between $180^0$ and $360^0$. If there is no such condition, the choice is left to us.

\par\Needspace{11\baselineskip}
In our example we have $e=0{,}245\,3162$
\begin{center}

\end{center}

III. We add a third method, which is almost as straightforward as the second. Its precision generally makes it preferable when the utmost accuracy is required. First $r$ is determined by equation III, and then $v$ by X. Our example worked out by this method is as follows.
\begin{center}
%
\end{center}

\par\Needspace{10\baselineskip}
Formula VIII or XI is very convenient for checking the calculation, especially if $v$ and $r$ have been determined by the third method. The calculation is as follows.
\begin{center}
%
\end{center}

\par\Needspace{4\baselineskip}
\begin{center}
\hypertarget{en-native-033-article015}{}\pdfbookmark[2]{15.}{en-article-015}\textbf{15.}
\end{center}
Since the mean anomaly $M$, as we have seen, is completely determined by $v$ and $\varphi$, just as $v$ is by $M$ and $\varphi$, it is clear that if all three quantities are regarded as variables at the same time, their differential variations must satisfy an equation of condition worth deriving. Differentiating \SourceLeaf{034}equation VII of Art. 8 first gives $\frac{\mathrm{d}E}{\sin E}=\frac{\mathrm{d}v}{\sin v}-\frac{\mathrm{d}\varphi}{\cos\varphi}$. Differentiating equation XII in the same way gives $\mathrm{d}M=(1-e\cos E)\mathrm{d}E-\sin E\cos\varphi\,\mathrm{d}\varphi$. Eliminating $\mathrm{d}E$ from these differential equations, we obtain
\[
\mathrm{d}M=\frac{\sin E(1-e\cos E)}{\sin v}\,\mathrm{d}v-\left(\sin E\cos\varphi+\frac{\sin E(1-e\cos E)}{\cos\varphi}\right)\mathrm{d}\varphi
\]
or, substituting for $\sin E$ and $1-e\cos E$ their values from equations VIII and III,
\[
\mathrm{d}M=\frac{r r}{a a\cos\varphi}\,\mathrm{d}v-\frac{r(r+p)\sin v}{a a\cos\varphi^2}\,\mathrm{d}\varphi
\]
or, finally, expressing both coefficients in terms of $v$ and $\varphi$ alone,
\[
\mathrm{d}M=\frac{\cos\varphi^3}{(1+e\cos v)^2}\,\mathrm{d}v-\frac{(2+e\cos v)\sin v\cos\varphi^2}{(1+e\cos v)^2}\,\mathrm{d}\varphi.
\]
Conversely, if we regard $v$ as a function of the quantities $M$ and $\varphi$, the equation takes the form
\[
\mathrm{d}v=\frac{a a\cos\varphi}{r r}\,\mathrm{d}M+\frac{(2+e\cos v)\sin v}{\cos\varphi}\,\mathrm{d}\varphi
\]
or, introducing $E$ in place of $v$\,\raisebox{-.35ex}{.}
\[
\mathrm{d}v=\frac{a a\cos\varphi}{r r}\,\mathrm{d}M+\frac{a a}{r r}(2-e\cos E-e e)\sin E\,\mathrm{d}\varphi.
\]

\par\Needspace{4\baselineskip}
\begin{center}
\hypertarget{en-native-034-article016}{}\pdfbookmark[2]{16.}{en-article-016}\textbf{16.}
\end{center}
To determine the radius vector $r$ completely from $v$ and $\varphi$ or from $M$ and $\varphi$, we also need $p$ or $a$. Its differential will therefore consist of three terms. By differentiating equation II of Art. 8, we obtain
\[
\frac{\mathrm{d}r}{r}=\frac{\mathrm{d}p}{p}+\frac{e\sin v}{1+e\cos v}\,\mathrm{d}v-\frac{\cos\varphi\cos v}{1+e\cos v}\,\mathrm{d}\varphi.
\]
Setting $\frac{\mathrm{d}p}{p}=\frac{\mathrm{d}a}{a}-2\operatorname{tang}\varphi\,\mathrm{d}\varphi$ here (as follows from differentiating equation I) and expressing $\mathrm{d}v$ in terms of $\mathrm{d}M$ and $\mathrm{d}\varphi$ according to the preceding article, we obtain after the requisite simplifications
\[
\frac{\mathrm{d}r}{r}=\frac{\mathrm{d}a}{a}+\frac{a}{r}\operatorname{tang}\varphi\sin v\,\mathrm{d}M-\frac{a}{r}\cos\varphi\cos v\,\mathrm{d}\varphi
\]
or
\[
\mathrm{d}r=\frac{r}{a}\,\mathrm{d}a+a\operatorname{tang}\varphi\sin v\,\mathrm{d}M-a\cos\varphi\cos v\,\mathrm{d}\varphi.
\]

These formulas, like those we derived in the preceding article, are based on the assumption that $v$, $\varphi$ and $M$, or rather $\mathrm{d}v$, $\mathrm{d}\varphi$ and $\mathrm{d}M$, are \SourceLeaf{035}expressed in parts of the radius. If we wish to express the variations of the angles $v$, $\varphi$ and $M$ in arcseconds, we must either divide those parts of the formulas that involve $\mathrm{d}v$, $\mathrm{d}\varphi$ or $\mathrm{d}M$ by $206264{,}8$, or multiply those containing $\mathrm{d}r$, $\mathrm{d}p$ or $\mathrm{d}a$ by the same number. The formulas of the preceding article, which are homogeneous in this respect, therefore require no change.

\par\Needspace{4\baselineskip}
\begin{center}
\hypertarget{en-native-035-article017}{}\pdfbookmark[2]{17.}{en-article-017}\textbf{17.}
\end{center}
It is worth adding a few remarks on finding the \emph{maximum equation of centre}. First, the difference between the eccentric and mean anomalies is plainly greatest at $E=90^0$, where it is $=e$ (to be expressed in degrees and their subdivisions). At this point the radius vector is $=a$, so $v=90^0+\varphi$ and the full equation of centre is therefore $=\varphi+e$. It does not yet attain its maximum, since the difference between $v$ and $E$ can still increase beyond $\varphi$. \emph{This} difference is greatest when $\mathrm{d}(v-E)=0$, or when $\mathrm{d}v=\mathrm{d}E$, the eccentricity clearly being held constant. Under this assumption we have $\frac{\mathrm{d}v}{\sin v}=\frac{\mathrm{d}E}{\sin E}$ in general. Thus at the point where the difference between $v$ and $E$ is greatest, we must have $\sin v=\sin E$. Hence, by equations VIII and III, we have
\[
r=a\cos\varphi
\]
\[
e\cos E=1-\cos\varphi
\]
or
\[
\cos E=+\operatorname{tang}\frac{1}{2}\varphi.
\]
Likewise we find $\cos v=-\operatorname{tang}\frac{1}{2}\varphi$, so we have\footnote{The maxima between aphelion and perihelion may be left aside, since they plainly differ from those between perihelion and aphelion only in sign.}
\[
v=90^0+\operatorname{arc.}\sin\operatorname{tang}\frac{1}{2}\varphi
\]
\[
E=90^0-\operatorname{arc.}\sin\operatorname{tang}\frac{1}{2}\varphi;
\]
It follows further that $\sin E=\BareRoot{(1-\operatorname{tang}\frac{1}{2}\varphi^2)}=\frac{\BareRoot{\cos\varphi}}{\cos\frac{1}{2}\varphi}$, so the full equation of centre at this point becomes
\[
=2\operatorname{arc.}\sin\operatorname{tang}\frac{1}{2}\varphi+2\sin\frac{1}{2}\varphi\cdot\BareRoot{\cos\varphi}
\]
with the second term expressed in degrees and their subdivisions.

Finally, at the point where the full equation of centre itself is greatest, we must have $\mathrm{d}v=\mathrm{d}M$ and hence, by Article 15, $r=a\BareRoot{\cos\varphi}$. It follows that
\SourceLeaf{036}
\[
\cos v=-\frac{1-\cos\varphi^{\frac{3}{2}}}{e}
\]
\[
\cos E=\frac{1-\BareRoot{\cos\varphi}}{e}=\frac{1-\cos\varphi}{e(1+\BareRoot{\cos\varphi})}=\frac{\operatorname{tang}\frac{1}{2}\varphi}{1+\BareRoot{\cos\varphi}},
\]
from which $E$ can be determined with the highest precision. Once $E$ is known, the equation of centre is, by equations X and XII, $=2\operatorname{arc.}\sin\frac{\sin\frac{1}{2}\varphi\sin E}{\BareRoot[4]{\cos\varphi}}+e\sin E$\HistoricalNoteEight{Manuscript note:] $\sin E=\BareRoot{\frac{\cos\varphi+2\BareRoot{\cos\varphi}+\cos\varphi^{\frac{3}{2}}}{(1+\BareRoot{\cos\varphi})(1+\cos\varphi)}},$ Equation of centre $=2\operatorname{arc.}\sin\BareRoot{\left(\frac{1}{1+\cos\varphi}-\frac{\BareRoot[4]{(1-e e)}}{2}\right)}+e\sin E=\operatorname{arc.}\cos\frac{-1+\BareRoot{\cos\varphi}+\cos\varphi+\cos\varphi^{\frac{3}{2}}}{1+\cos\varphi}+e\sin E=\operatorname{arc.}\sin(\operatorname{tg}\frac{1}{2}\varphi^2\operatorname{tg}E)+e\sin E.$}. We shall pass over the expression for the maximum equation of centre as a series in powers of the eccentricity, which several authors have given. As an example, we append a table of the three maxima considered here for Juno, taking the eccentricity from the latest elements to be $=0{,}255\,4996$.
\begin{center}
\footnotesize
\setlength{\tabcolsep}{3pt}
\GaussNewcommand{\arraystretch}{1.3}
\begin{tabular}{|c|c|c|c|c|}
\hline
Maximum & $E\quad\text{·}$ & $E-M$ & $v-E$ & $v-M$\\
\hline
$E-M$ & $90^0\ 0^{\prime}\ 0^{\prime\prime}$ & $14^0\,38^{\prime}\,20^{\prime\prime}{,}57$ & $14^0\,48^{\prime}\,11^{\prime\prime}{,}48$ & $29^0\,26^{\prime}\,32^{\prime\prime}{,}05$\\
$v-E$ & $82\ \ 32\ \ 9$ & $14\ \ 30\ \ 54{,}01$ & $14\ \ 55\ \ 41{,}79$ & $29\ \ 26\ \ 35{,}80$\\
$v-M$ & $86\ \ 14\ \ 40$ & $14\ \ 36\ \ 27{,}39$ & $14\ \ 53\ \ 49{,}57$ & $29\ \ 30\ \ 16{,}96$\\
\hline
\end{tabular}
\end{center}

\par\Needspace{4\baselineskip}
\begin{center}
\hypertarget{en-native-036-article018}{}\pdfbookmark[2]{18.}{en-article-018}\textbf{18.}
\end{center}
In the PARABOLA, the eccentric anomaly, the mean anomaly and the mean motion would all be $=0$. These notions therefore cannot serve here to relate the motion to time. In the parabola, however, we have no need of an auxiliary angle to integrate $r r\,\mathrm{d}v$, for
\[
\begin{aligned}
r r\,\mathrm{d}v&=\frac{p p\,\mathrm{d}v}{4\cos\frac{1}{2}v^4}=\frac{p p\,\mathrm{d}\operatorname{tang}\frac{1}{2}v}{2\cos\frac{1}{2}v^2}\\
&=\frac{1}{2}p p(1+\operatorname{tang}\frac{1}{2}v^2)\,\mathrm{d}\operatorname{tang}\frac{1}{2}v
\end{aligned}
\]
and hence $\int r r\,\mathrm{d}v=\frac{1}{2}p p(\operatorname{tang}\frac{1}{2}v+\frac{1}{3}\operatorname{tang}\frac{1}{2}v^3)+\mathrm{Const.}$ If time is reckoned from the passage through perihelion, the constant is $=0$. We therefore have
\[
\operatorname{tang}\frac{1}{2}v+\frac{1}{3}\operatorname{tang}\frac{1}{2}v^3=\frac{2t k\BareRoot{(1+\mu)}}{p^{\frac{3}{2}}},
\]
\SourceLeaf{037}which gives $t$ in terms of $v$, and $v$ in terms of $t$, as soon as $p$ and $\mu$ are known. In place of $p$, it is customary to give among the parabolic elements the radius vector at perihelion, which is $\frac{1}{2}p$, and to neglect the mass $\mu$ altogether. It is very unlikely that we shall ever be able to determine the mass of a body whose orbit is computed as a parabola. Indeed, according to the best and most recent observations, all comets appear to have so small a density and mass that the mass may be regarded as imperceptible and safely neglected.

\par\Needspace{4\baselineskip}
\begin{center}
\hypertarget{en-native-037-article019}{}\pdfbookmark[2]{19.}{en-article-019}\textbf{19.}
\end{center}
The problem of deriving the time from the true anomaly, and still more the inverse problem, can be solved much more quickly with the aid of a table of the kind found in several astronomical books. By far the most convenient is \textsc{Barker}'s table, which is also appended to the excellent work of the celebrated \textsc{Olbers} (\emph{Abhandlung über die leichteste und bequemste Methode die Bahn eines Cometen zu berechnen}, Weimar 1797.) It gives, for all true anomalies from 0 to $180^0$ at intervals of 5 minutes of arc, the value of the expression $75\operatorname{tang}\frac{1}{2}v+25\operatorname{tang}\frac{1}{2}v^3$ under the name \emph{mean motion}. To find the time corresponding to the true anomaly $v$, divide the mean motion taken from the table with argument $v$ by $\frac{150k}{p^{\frac{3}{2}}}$, a quantity called the \emph{mean daily motion}. Conversely, to compute the true anomaly from the time, multiply the time expressed in days by $\frac{150k}{p^{\frac{3}{2}}}$ to obtain the mean motion, from which the corresponding anomaly can be taken from the table. Clearly, a negative value of $v$ has the same mean motion and time as the corresponding positive value, with both signs reversed. The same table thus serves equally for negative and positive anomalies. If we prefer to replace $p$ by the perihelion distance $\frac{1}{2}p=q$, the mean daily motion is expressed by $\frac{k\BareRoot{2812{,}5}}{q^{\frac{3}{2}}}$, where the constant factor $k\BareRoot{2812{,}5}$ is $=0{,}912\,2790\,61$ and its logarithm is $9{,}960\,1277\,069$. — Once the anomaly $v$ is found, the radius vector is determined by the formula already given above, $r=\frac{q}{\cos\frac{1}{2}v^2}\cdot$

\par\Needspace{4\baselineskip}
\begin{center}
\hypertarget{en-native-037-article020}{}\pdfbookmark[2]{20.}{en-article-020}\textbf{20.}
\end{center}
Differentiating the equation $\operatorname{tang}\frac{1}{2}v+\frac{1}{3}\operatorname{tang}\frac{1}{2}v^3=2t k p^{-\frac{3}{2}}$, with all the quantities $v,t,p$ treated as variables, gives
\[
\frac{\mathrm{d}v}{2\cos\frac{1}{2}v^4}=2k p^{-\frac{3}{2}}\,\mathrm{d}t-3t k p^{-\frac{5}{2}}\,\mathrm{d}p
\]
or
\[
\mathrm{d}v=\frac{k\BareRoot{p}}{r r}\,\mathrm{d}t-\frac{3t k}{2r r\BareRoot{p}}\,\mathrm{d}p.
\]
\SourceLeaf{038}If the variations of the anomaly $v$ are wanted in seconds of arc, both terms of $\mathrm{d}v$ must also be expressed in these units. Thus for $k$ we must take the value $3548^{\prime\prime}{,}188$ given in Article 6. If, in addition, $p$ is replaced by $\frac{1}{2}p=q$, the formula becomes
\[
\mathrm{d}v=\frac{k\BareRoot{2q}}{r r}\,\mathrm{d}t-\frac{3k t}{r r\BareRoot{2q}}\,\mathrm{d}q,
\]
where the required logarithms of the constants are $\log k\BareRoot{2}=3{,}700\,5215\,724$,\\ $\log 3k\BareRoot{\frac{1}{2}}=3{,}876\,6128\,315$.

Differentiation of the equation $r=\frac{p}{2\cos\frac{1}{2}v^2}$ also gives
\[
\frac{\mathrm{d}r}{r}=\frac{\mathrm{d}p}{p}+\operatorname{tang}\frac{1}{2}v\,\mathrm{d}v
\]
or, expressing $\mathrm{d}v$ in terms of $\mathrm{d}t$ and $\mathrm{d}p$,
\[
\frac{\mathrm{d}r}{r}=\left(\frac{1}{p}-\frac{3k t\operatorname{tang}\frac{1}{2}v}{2r r\BareRoot{p}}\right)\mathrm{d}p+\frac{k\BareRoot{p}\operatorname{tang}\frac{1}{2}v}{r r}\,\mathrm{d}t.
\]
The coefficient of $\mathrm{d}p$, upon substituting for $t$ its value in terms of $v$, becomes
\[
\begin{aligned}
&\frac{1}{p}-\frac{3p\operatorname{tang}\frac{1}{2}v^2}{4r r}-\frac{p\operatorname{tang}\frac{1}{2}v^4}{4r r}\\
&\quad=\frac{1}{r}\left(\frac{1}{2}+\frac{1}{2}\operatorname{tang}\frac{1}{2}v^2-\frac{3}{2}\sin\frac{1}{2}v^2-\frac{1}{2}\sin\frac{1}{2}v^2\operatorname{tang}\frac{1}{2}v^2\right)\\
&\quad=\frac{\cos v}{2r};
\end{aligned}
\]
while the coefficient of $\mathrm{d}t$ becomes $=\frac{k\sin v}{r\BareRoot{p}}\cdot$ This gives $\mathrm{d}r=\frac{1}{2}\cos v\,\mathrm{d}p+\frac{k\sin v}{\BareRoot{p}}\,\mathrm{d}t$, or, introducing $q$ in place of $p$,
\[
\mathrm{d}r=\cos v\,\mathrm{d}q+\frac{k\sin v}{\BareRoot{2q}}\,\mathrm{d}t.
\]
The required logarithm of the constant here is $\log k\BareRoot{\frac{1}{2}}=8{,}085\,0664\,436$.

\par\Needspace{4\baselineskip}
\begin{center}
\hypertarget{en-native-038-article021}{}\pdfbookmark[2]{21.}{en-article-021}\textbf{21.}
\end{center}
In the HYPERBOLA, $\varphi$ and $E$ would become imaginary quantities. If we wish to avoid such quantities, we must introduce other auxiliary quantities in their place. We previously denoted the angle whose cosine is $=\frac{1}{e}$ by $\psi$ and found the following expression for the radius vector.
\[
=\frac{p}{2e\cos\frac{1}{2}(v-\psi)\cos\frac{1}{2}(v+\psi)}
\]
The factors in the denominator of this fraction, $\cos\frac{1}{2}(v-\psi)$ and $\cos\frac{1}{2}(v+\psi)$, are equal when $v=0$. The second vanishes at the greatest positive value of $v$, and the first at its most negative value. Thus, if we set $\frac{\cos\frac{1}{2}(v-\psi)}{\cos\frac{1}{2}(v+\psi)}=u$, then $u=1$ at perihelion. It increases without bound as $v$ approaches its limit $180^0-\psi$. Conversely, it keeps decreasing if we suppose that $v$ recedes towards its \SourceLeaf{039}other limit $-(180^0-\psi)$. Thus opposite values of $v$ correspond to reciprocal values of $u$, or, equivalently, to values whose logarithms are negatives of one another.

The quotient $u$ is very convenient as an auxiliary quantity in the hyperbola. The angle whose tangent is $=\operatorname{tang}\frac{1}{2}v\, .\,\BareRoot{\frac{e-1}{e+1}}$ can serve in its place almost as conveniently. Following the analogy with the ellipse, we shall denote this angle by $\frac{1}{2}F$. The following relations among $v$, $r$, $u$, and $F$ are then easily obtained, where we set $a=-b$ so that $b$ is a positive quantity.
\[
\mathrm{I.}\quad b=p\operatorname{cotang}\psi^2
\]
\[
\mathrm{II.}\quad r=\frac{p}{1+e\cos v}=\frac{p\cos\psi}{2\cos\frac{1}{2}(v-\psi)\cos\frac{1}{2}(v+\psi)}
\]
\[
\begin{aligned}
\mathrm{III.}\quad\operatorname{tang}\frac{1}{2}F&=\operatorname{tang}\frac{1}{2}v\, .\,\BareRoot{\frac{e-1}{e+1}}\\
&=\operatorname{tang}\frac{1}{2}v\operatorname{tang}\frac{1}{2}\psi=\frac{u-1}{u+1}
\end{aligned}
\]
\[
\begin{aligned}
\mathrm{IV.}\quad u&=\frac{\cos\frac{1}{2}(v-\psi)}{\cos\frac{1}{2}(v+\psi)}=\frac{1+\operatorname{tang}\frac{1}{2}F}{1-\operatorname{tang}\frac{1}{2}F}\\
&=\operatorname{tang}(45^0+\frac{1}{2}F)
\end{aligned}
\]
\[
\begin{aligned}
\mathrm{V.}\quad\frac{1}{\cos F}&=\frac{1}{2}\left(u+\frac{1}{u}\right)\\
&=\frac{1+\cos\psi\cos v}{2\cos\frac{1}{2}(v-\psi)\cos\frac{1}{2}(v+\psi)}=\frac{e+\cos v}{1+e\cos v}\cdot
\end{aligned}
\]

Subtracting $1$ from both sides of equation V gives
\[
\begin{aligned}
\mathrm{VI.}\quad\sin\frac{1}{2}v\, .\,\BareRoot{r}&=\sin\frac{1}{2}F\, .\,\BareRoot{\frac{p}{(e-1)\cos F}}\\
&=\sin\frac{1}{2}F\, .\,\BareRoot{\frac{(e+1)b}{\cos F}}\\
&=\frac{1}{2}(u-1)\BareRoot{\frac{p}{(e-1)u}}=\frac{1}{2}(u-1)\BareRoot{\frac{(e+1)b}{u}}\cdot
\end{aligned}
\]

Similarly, adding $1$ to both sides gives
\[
\begin{aligned}
\mathrm{VII.}\quad\cos\frac{1}{2}v\, .\,\BareRoot{r}&=\cos\frac{1}{2}F\, .\,\BareRoot{\frac{p}{(e+1)\cos F}}\\
&=\cos\frac{1}{2}F\, .\,\BareRoot{\frac{(e-1)b}{\cos F}}\\
&=\frac{1}{2}(u+1)\BareRoot{\frac{p}{(e+1)u}}=\frac{1}{2}(u+1)\BareRoot{\frac{(e-1)b}{u}}\cdot
\end{aligned}
\]

Dividing VI by VII takes us back to III. Multiplying the two gives
\[
\begin{aligned}
\mathrm{VIII.}\quad r\sin v&=p\operatorname{cotang}\psi\operatorname{tang}F=b\operatorname{tang}\psi\operatorname{tang}F\\
&=\frac{1}{2}p\operatorname{cotang}\psi\, .\,\left(u-\frac{1}{u}\right)=\frac{1}{2}b\operatorname{tang}\psi\, .\,\left(u-\frac{1}{u}\right).
\end{aligned}
\]

Combining equations II and V also readily gives
\[
\mathrm{IX.}\quad r\cos v=b\left(e-\frac{1}{\cos F}\right)=\frac{1}{2}b\left(2e-u-\frac{1}{u}\right)
\]
\[
\mathrm{X.}\quad r=b\left(\frac{e}{\cos F}-1\right)=\frac{1}{2}b\left\{e\left(u+\frac{1}{u}\right)-2\right\}.
\]

\par\Needspace{4\baselineskip}
\begin{center}
\SourceLeaf{040}\pdfbookmark[2]{22.}{en-article-022}\textbf{22.}
\end{center}
Differentiating formula IV gives (with $\psi$ treated as constant)
\[
\begin{aligned}
\frac{\mathrm{d}u}{u}&=\frac{1}{2}\left(\operatorname{tang}\frac{1}{2}(v+\psi)-\operatorname{tang}\frac{1}{2}(v-\psi)\right)\mathrm{d}v\\
&=\frac{r\operatorname{tang}\psi}{p}\,\mathrm{d}v;
\end{aligned}
\]
hence
\[
r r\,\mathrm{d}v=\frac{p r}{u\operatorname{tang}\psi}\,\mathrm{d}u
\]
or, substituting the value of $r$ from X,
\[
r r\,\mathrm{d}v=b b\operatorname{tang}\psi\left\{\frac{1}{2}e\left(1+\frac{1}{u u}\right)-\frac{1}{u}\right\}\mathrm{d}u.
\]
Integrating so that the integral vanishes at perihelion then gives
\[
\begin{aligned}
\int r r\,\mathrm{d}v&=b b\operatorname{tang}\psi\left\{\frac{1}{2}e\left(u-\frac{1}{u}\right)-\log u\right\}\\
&=k t\BareRoot{p}\, .\,\BareRoot{(1+\mu)}=k t\operatorname{tang}\psi\, .\,\BareRoot{b}\, .\,\BareRoot{(1+\mu)}.
\end{aligned}
\]
The logarithm here is hyperbolic. If we choose to use logarithms from the \textsc{Briggs}ian system or, more generally, from a system whose modulus is $=\lambda$, and if we neglect the mass $\mu$ (which we may suppose cannot be determined for a body moving in a hyperbola), the equation takes the following form.
\[
\mathrm{XI.}\quad\begin{gathered}
\frac{1}{2}\lambda e\frac{u u-1}{u}-\log u=\frac{\lambda k t}{b^{\frac{3}{2}}},\\
\text{or, introducing }F\\
\lambda e\operatorname{tang}F-\log\operatorname{tang}(45^0+\frac{1}{2}F)=\frac{\lambda k t}{b^{\frac{3}{2}}}\cdot
\end{gathered}
\]
If we assume that \textsc{Briggs}ian logarithms are used, we have \\
$\log\lambda=9{,}637\,7843\,113$, $\log\lambda k=7{,}873\,3657\,527$, but slightly greater precision can be attained by using hyperbolic logarithms directly. Hyperbolic logarithms of tangents are found in several collections of tables, for example in the one prepared by \textsc{Schulze}, and over a still greater range in the Magnus Canon Triangulorum Logarithmicus of \textsc{Beni. Ursinus}, Colon. 1624, where they are tabulated at intervals of $10^{\prime\prime}$. — Formula XI also shows that reciprocal values of $u$, or opposite values of $F$ and $v$, correspond to opposite values of $t$. Thus equal portions of the hyperbola at equal distances on either side of perihelion are traversed in equal times.

\par\Needspace{4\baselineskip}
\begin{center}
\SourceLeaf{041}\pdfbookmark[2]{23.}{en-article-023}\textbf{23.}
\end{center}
If we choose to use the auxiliary quantity $u$ to find the time from the true anomaly, its value is most readily determined from equation IV. Formula II then gives $p$ from $r$, or $r$ from $p$, immediately and without a further calculation. Once $u$ is known, formula XI gives the quantity $\frac{\lambda k t}{b^{\frac{3}{2}}}$, which is analogous to the mean anomaly in the ellipse. We shall denote it by $N$, and from it we obtain the time elapsed since the passage through perihelion. Since the first part of $N$, namely $\frac{\lambda e(u u-1)}{2u}$, becomes $=\frac{\lambda r\sin v}{b\sin\psi}$ by formula VIII, computing this quantity in both ways can serve to check its accuracy. Alternatively, if desired, $N$ can be expressed without $u$ as follows.
\[
\mathrm{XII.}\quad N=\frac{\lambda\operatorname{tang}\psi\sin v}{2\cos\frac{1}{2}(v+\psi)\cos\frac{1}{2}(v-\psi)}-\log\frac{\cos\frac{1}{2}(v-\psi)}{\cos\frac{1}{2}(v+\psi)}\cdot
\]

Example. Let $e=1{,}261\,8820$, or equivalently $\psi=37^0\,35^{\prime}\,0^{\prime\prime}$, and let $v=18^0\,51^{\prime}\,0^{\prime\prime}$ and $\log r=0{,}033\,3585$. The calculation of $u$, $p$, $b$, $N$, and $t$ then proceeds as follows.
\begin{center}
\footnotesize

\end{tabular}
\end{center}

\par\Needspace{4\baselineskip}
\begin{center}
\SourceLeaf{042}\pdfbookmark[2]{24.}{en-article-024}\textbf{24.}
\end{center}
If we decide to carry out the calculation using hyperbolic logarithms, it is preferable to use the auxiliary quantity $F$, which is determined from equation III. From it we obtain $N$ by formula XI. The semiparameter is calculated from the radius vector, or the radius vector from the semiparameter, by formula VIII. If desired, the second part of $N$ can be found in two ways, namely by the formula $\log\operatorname{hyp}\operatorname{tang}(45^0+\frac{1}{2}F)$ and by $\log\operatorname{hyp}\cos\frac{1}{2}(v-\psi)-\log\operatorname{hyp}\cos\frac{1}{2}(v+\psi)$. It is clear, moreover, that the quantity $N$, with $\lambda=1$ here, is greater in the ratio $1:\lambda$ than it would be with \textsc{Briggs}ian logarithms. Here is our example worked out in this way.
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[18em][l]{$\log\operatorname{tang}\frac{1}{2}\psi$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.} & $9{,}531\,8179$\\[.3em]
\makebox[18em][l]{$\log\operatorname{tang}\frac{1}{2}v$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.} & $9{,}220\,1009$\\[.3em]
\hline
\makebox[18em][l]{$\log\operatorname{tang}\frac{1}{2}F$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.} & $8{,}751\,9188$\\[.3em]
\hline
\makebox[18em][l]{$\log e$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $0{,}101\,0188$\\[.3em]
\makebox[18em][l]{$\log\operatorname{tang}F$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $9{,}054\,3366$\\[.3em]
\hline
 & $9{,}155\,3554$\\[.3em]
$e\operatorname{tang}F=$ & $0{,}143\,0063\,8$\\[.3em]
$\log\operatorname{hyp}\operatorname{tang}(45^0+\frac{1}{2}F)=$ & $0{,}113\,0866\,6$\\[.3em]
\hline
$N=$ & $0{,}029\,9197\,2$
\end{tabular}
\end{center}
\begin{center}
$\frac{1}{2}F=3^0\,13^{\prime}\,58^{\prime\prime}{,}12$
\end{center}
\begin{center}
\begin{tabular}{@{}ll@{}}
C. $\log\operatorname{hyp}\cos\frac{1}{2}(v-\psi)=$ & $0{,}013\,4226\,6$\\[.3em]
C. $\log\operatorname{hyp}\cos\frac{1}{2}(v+\psi)=$ & $0{,}126\,5093\,0$\\[.3em]
\hline
Diff. $=$ & $0{,}113\,0866\,4$\\[.7em]
\hline
\makebox[18em][l]{$\log N$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $8{,}475\,9575$
\end{tabular}
\end{center}
\begin{center}
\footnotesize
\begin{tabular}{@{}ll@{}}
$\left.\begin{array}{ll}
\log k\quad .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. &8{,}235\,5814\\[.3em]
\frac{3}{2}\log b\quad .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. &0{,}903\,0900
\end{array}\right\}$ & \begin{tabular}{@{}ll@{}}
Diff. .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & $7{,}332\,4914$\\[.3em]
\hline
$\log t$ .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & $1{,}143\,4661$\\[.3em]
$t=$ & $13{,}91445$
\end{tabular}
\end{tabular}
\end{center}

\par\Needspace{4\baselineskip}
\begin{center}
\hypertarget{en-native-042-article025}{}\pdfbookmark[2]{25.}{en-article-025}\textbf{25.}
\end{center}
To solve the inverse problem of determining the true anomaly and the radius vector from the time, we start from $N=\lambda kb^{-\frac{3}{2}}t$ and use equation XI to obtain the auxiliary quantity $u$ or $F$. This transcendental equation must be solved by trial, and the work can be shortened by methods analogous to those we explained in Article 11. We shall dispense with a fuller explanation. Hyperbolic motion may occur only very rarely in the heavens, so it seems hardly worth refining the rules for it as carefully as those for elliptic motion. \SourceLeaf{043}Besides, every case that might arise can be dealt with by another method to be given below. Once $F$ or $u$ has been found, $v$ is determined from it by formula III, and then $r$ by either II or VIII. It is even more convenient to obtain $v$ and $r$ together by formulas VI and VII. If desired, one or another of the remaining formulas can be used to check the calculation.

\par\Needspace{4\baselineskip}
\begin{center}
\hypertarget{en-native-043-article026}{}\pdfbookmark[2]{26.}{en-article-026}\textbf{26.}
\end{center}
Example. With $e$ and $b$ as in the preceding example, let $t=65{,}41236$. We seek $v$ and $r$. Using \textsc{Briggs}ian logarithms, we have
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[18em][l]{$\log t$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $1{,}815\,6598$\\[.3em]
\makebox[18em][l]{$\log\lambda kb^{-\frac{3}{2}}$\hfill .\,.\,.\,.\,.\,.\,.\,.} & $6{,}970\,2758$\\[.3em]
\hline
\makebox[18em][l]{$\log N$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $8{,}785\,9356$,
\end{tabular}\\[.25em]
whence $N=0{,}061\,0851\,4$.
\end{center}
We thus find that the equation $N=\lambda e\operatorname{tang}F-\log\operatorname{tang}(45^0+\frac{1}{2}F)$ is satisfied by
\[
F=25^0\,24^{\prime}\,27^{\prime\prime}{,}66,
\]
from which formula III gives
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[18em][l]{$\log\operatorname{tang}\frac{1}{2}F$\hfill .\,.\,.\,.\,.\,.\,.} & $9{,}353\,0120$\\[.3em]
\makebox[18em][l]{$\log\operatorname{tang}\frac{1}{2}\psi$\hfill .\,.\,.\,.\,.\,.\,.} & $9{,}531\,8179$\\[.3em]
\hline
\makebox[18em][l]{$\log\operatorname{tang}\frac{1}{2}v$\hfill .\,.\,.\,.\,.\,.\,.} & $9{,}821\,1941$
\end{tabular}
\end{center}
and hence $\frac{1}{2}v=33^0\,31^{\prime}\,29^{\prime\prime}{,}89$ and $v=67^0\,2^{\prime}\,59^{\prime\prime}{,}78$. We further obtain
\begin{center}
\footnotesize
\begin{tabular}{@{}ll@{}}
$\left.\begin{array}{ll}
\text{C.}\log\cos\frac{1}{2}(v+\psi)\quad .\,.\,. &0{,}213\,7476\\[.3em]
\text{C.}\log\cos\frac{1}{2}(v-\psi)\quad .\,.\,. &0{,}014\,5197
\end{array}\right\}$ & \begin{tabular}{@{}ll@{}}
difference .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & $0{,}199\,2279$\\[.3em]
$\log\operatorname{tang}(45^0+\frac{1}{2}F)$ .\,.\,. & $0{,}199\,2280$
\end{tabular}
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[18em][l]{$\log\frac{p}{2e}$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $9{,}972\,5868$\\[.3em]
\hline
\makebox[18em][l]{$\log r$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $0{,}200\,8541$
\end{tabular}
\end{center}

\par\Needspace{4\baselineskip}
\begin{center}
\hypertarget{en-native-043-article027}{}\pdfbookmark[2]{27.}{en-article-027}\textbf{27.}
\end{center}
If equation IV is differentiated with $u$, $v$, and $\psi$ all treated as variables, we obtain
\[
\begin{aligned}
\frac{\mathrm{d}u}{u}&=\frac{\sin\psi\,\mathrm{d}v+\sin v\,\mathrm{d}\psi}{2\cos\frac{1}{2}(v-\psi)\cos\frac{1}{2}(v+\psi)}\\
&=\frac{r\operatorname{tang}\psi}{p}\,\mathrm{d}v+\frac{r\sin v}{p\cos\psi}\,\mathrm{d}\psi.
\end{aligned}
\]

Differentiating equation XI in the same way gives the following relation between the differential variations of $u$, $\psi$, and $N$
\SourceLeaf{044}
\[
\frac{\mathrm{d}N}{\lambda}=\left\{\frac{1}{2}e\left(1+\frac{1}{uu}\right)-\frac{1}{u}\right\}\mathrm{d}u+\frac{(uu-1)\sin\psi}{2u\cos\psi^2}\,\mathrm{d}\psi
\]
or
\[
\frac{\mathrm{d}N}{\lambda}=\frac{r}{bu}\,\mathrm{d}u+\frac{r\sin v}{b\cos\psi}\,\mathrm{d}\psi.
\]
Eliminating $\mathrm{d}u$ from this with the aid of the preceding equation, we obtain
\[
\frac{\mathrm{d}N}{\lambda}=\frac{rr}{bb\operatorname{tang}\psi}\,\mathrm{d}v+\left(1+\frac{r}{p}\right)\frac{r\sin v}{b\cos\psi}\,\mathrm{d}\psi
\]
or
\[
\begin{aligned}
\mathrm{d}v&=\frac{bb\operatorname{tang}\psi}{\lambda rr}\,\mathrm{d}N-\left(\frac{b}{r}+\frac{b}{p}\right)\frac{\sin v\operatorname{tang}\psi}{\cos\psi}\raisebox{-.6ex}{.}\,\mathrm{d}\psi\\
&=\frac{bb\operatorname{tang}\psi}{\lambda rr}\,\mathrm{d}N-\left(1+\frac{p}{r}\right)\frac{\sin v}{\sin\psi}\,\mathrm{d}\psi.
\end{aligned}
\]

\par\Needspace{4\baselineskip}
\begin{center}
\hypertarget{en-native-044-article028}{}\pdfbookmark[2]{28.}{en-article-028}\textbf{28.}
\end{center}
Differentiating equation X with $r$, $b$, $e$, and $u$ all treated as variables, substituting $\mathrm{d}e=\frac{\sin\psi}{\cos\psi^2}\,\mathrm{d}\psi$, and eliminating $\mathrm{d}u$ by means of the equation relating $\mathrm{d}N$, $\mathrm{d}u$, and $\mathrm{d}\psi$ given in the preceding article, we obtain
\[
\begin{aligned}
\mathrm{d}r&=\frac{r}{b}\,\mathrm{d}b+\frac{bbe(uu-1)}{2\lambda ur}\,\mathrm{d}N\\
&\quad+\frac{b}{2\cos\psi^2}\left\{\left(u+\frac{1}{u}\right)\sin\psi-\left(u-\frac{1}{u}\right)\sin v\right\}\mathrm{d}\psi.
\end{aligned}
\]
The coefficient of $\mathrm{d}N$ becomes $\frac{b\sin v}{\lambda\sin\psi}$ by equation VIII. In the coefficient of $\mathrm{d}\psi$, substituting $u(\sin\psi-\sin v)=\sin(\psi-v)$ and $\frac{1}{u}(\sin\psi+\sin v)=\sin(\psi+v)$ by equation IV gives $\frac{b\sin\psi\cos v}{\cos\psi^2}=\frac{p\cos v}{\sin\psi}$, so that we have
\[
\mathrm{d}r=\frac{r}{b}\,\mathrm{d}b+\frac{b\sin v}{\lambda\sin\psi}\,\mathrm{d}N+\frac{p\cos v}{\sin\psi}\,\mathrm{d}\psi.
\]
Further, when $N$ is regarded as a function of $b$ and $t$, we have $\mathrm{d}N=\frac{N}{t}\,\mathrm{d}t-\frac{3}{2}\cdot\frac{N}{b}\,\mathrm{d}b$. Substituting this value expresses $\mathrm{d}r$, and likewise $\mathrm{d}v$ in the preceding article, in terms of $\mathrm{d}t$, $\mathrm{d}b$, and $\mathrm{d}\psi$. We must also repeat here the earlier remark. To express the variations of the angles $v$ and $\psi$ in arcseconds in place of parts of the radius, we must either divide every term containing $\mathrm{d}v$ or $\mathrm{d}\psi$ by $206264{,}8$, or multiply all the remaining terms by this number.

\par\Needspace{4\baselineskip}
\begin{center}
\SourceLeaf{045}\pdfbookmark[2]{29.}{en-article-029}\textbf{29.}
\end{center}
Since the auxiliary quantities $\varphi$, $E$, and $M$ used for the ellipse take on imaginary values in the hyperbola, it is worth investigating their relation to the real quantities we have used here. We therefore give the principal relations, denoting the imaginary quantity $\BareRoot{-1}$ by $i$.
\[
\sin\varphi=e=\frac{1}{\cos\psi}
\]
\[
\operatorname{tang}(45^0-\frac{1}{2}\varphi)=\BareRoot{\frac{1-e}{1+e}}=i\BareRoot{\frac{e-1}{e+1}}=i\operatorname{tang}\frac{1}{2}\psi
\]
\[
\operatorname{tang}\varphi=\frac{1}{2}\operatorname{cotang}(45^0-\frac{1}{2}\varphi)-\frac{1}{2}\operatorname{tang}(45^0-\frac{1}{2}\varphi)=-\frac{i}{\sin\psi}
\]
\[
\cos\varphi=i\operatorname{tang}\psi
\]
\[
\varphi=90^0+i\log(\sin\varphi+i\cos\varphi)=90^0-i\log\operatorname{tang}(45^0+\frac{1}{2}\psi)
\]
\[
\operatorname{tang}\frac{1}{2}E=i\operatorname{tang}\frac{1}{2}F=\frac{i(u-1)}{u+1}
\]
\[
\frac{1}{\sin E}=\frac{1}{2}\operatorname{cotang}\frac{1}{2}E+\frac{1}{2}\operatorname{tang}\frac{1}{2}E=-i\operatorname{cotang}F
\]
or
\[
\sin E=i\operatorname{tang}F=\frac{i(uu-1)}{2u}
\]
\[
\operatorname{cotang}E=\frac{1}{2}\operatorname{cotang}\frac{1}{2}E-\frac{1}{2}\operatorname{tang}\frac{1}{2}E=-\frac{i}{\sin F}
\]
or
\[
\operatorname{tang}E=i\sin F=\frac{i(uu-1)}{uu+1}
\]
\[
\cos E=\frac{1}{\cos F}=\frac{uu+1}{2u}
\]
\[
iE=\log(\cos E+i\sin E)=\log\frac{1}{u}
\]
or
\[
E=i\log u=i\log\operatorname{tang}(45^0+\frac{1}{2}F)
\]
\[
M=E-e\sin E=i\log u-\frac{ie(uu-1)}{2u}=-\frac{iN}{\lambda}\raisebox{.45ex}{.}
\]
The logarithms in these formulas are hyperbolic.

\par\Needspace{4\baselineskip}
\begin{center}
\SourceLeaf{046}\pdfbookmark[2]{30.}{en-article-030}\textbf{30.}
\end{center}
Since none of the numbers we draw from logarithmic and trigonometric tables admits absolute precision, and each is approximate only to a certain degree, all computations performed with their aid can yield only approximately correct results. In most cases, ordinary tables accurate to the seventh decimal place, i.e. deviating from the true value by no more than half a unit in the seventh place in either direction, provide more than sufficient precision, so that the unavoidable errors are of no consequence whatever. Nevertheless, in particular cases the effect of the errors in the tables may be so greatly magnified that we are compelled to abandon an otherwise optimal method altogether and replace it with another. Such a case can also arise in the computations we have explained thus far. It will therefore be in keeping with our plan to undertake here some investigations into the degree of precision that ordinary tables allow in these computations. Although there is no room here to exhaust a subject of the greatest importance to those engaged in practical computation, we shall pursue the investigation far enough to serve our purpose and in such a way that anyone interested can refine it further and extend it to any other operations.

\par\Needspace{4\baselineskip}
\begin{center}
\hypertarget{en-native-046-article031}{}\pdfbookmark[2]{31.}{en-article-031}\textbf{31.}
\end{center}
Every logarithm, sine, tangent, etc. (or, more generally, every irrational quantity taken from the tables) is subject to an error that can amount to half a unit in the last digit. We shall denote this bound on the error by $\omega$, which in ordinary tables is therefore $=0{,}000\,0000\,5$. If the logarithm, etc. could not be taken directly from the tables and had to be found by interpolation, the error may be somewhat greater still for two reasons. \emph{First}, whenever the proportional part is not an integer (with the last digit taken as the unit), it is customary to use the nearest integer above or below. It is easy to see that the error can in this way be increased to almost twice its former size. We disregard this increase in the error altogether here, since that proportional part can readily have one or two decimal places \SourceLeaf{047}appended to it, and it is evident that, if the proportional part were absolutely exact, the interpolated logarithm would be subject to no greater error than the logarithms given directly in the tables, in so far as the variations of the latter may be regarded as uniform. The \emph{second} increase in error arises because that assumption is not strictly true. We also neglect it, since the effect of second and higher differences is entirely negligible in almost every case (especially if the outstanding tables whose preparation \textsc{Taylor} oversaw are used for the trigonometric quantities), and it can readily be taken into account wherever it happens to be somewhat greater. We shall therefore set the maximum unavoidable table error $=\omega$ in all cases, provided the argument (i.e. the number whose logarithm is sought, or the angle whose sine, etc., is sought) is known with absolute precision. If the argument itself is known only approximately, however, and the greatest error to which it can be subject is assumed to correspond to a variation $\omega'$ in the logarithm, etc. (a variation that can be determined by the method of differentials), the maximum error in the logarithm computed from the tables may rise to $\omega+\omega'$.

Conversely, if the argument corresponding to a given logarithm is computed with the aid of the tables, its maximum error is equal to the change in the argument corresponding to a change $\omega$ in the logarithm when the logarithm is given exactly, or to a change $\omega+\omega'$ in the logarithm when the logarithm itself may be in error by as much as $\omega'$. It will scarcely be necessary to remark that $\omega$ and $\omega'$ must be given the same sign.

If several quantities that are exact only within certain limits are added, the maximum error of the sum will be equal to the sum of the individual maximum errors, all taken with the same sign. Accordingly, in subtracting quantities that are only approximately exact, the maximum error of the difference will likewise be equal to the sum of the individual maximum errors. In multiplying or dividing a quantity that is not absolutely exact, the maximum error is increased or decreased in the same ratio as the quantity itself.

\par\Needspace{4\baselineskip}
\begin{center}
\hypertarget{en-native-047-article032}{}\pdfbookmark[2]{32.}{en-article-032}\textbf{32.}
\end{center}
We now proceed to apply these principles to the most useful of the operations explained above.

I. When formula VII of Article 8 is used to calculate the true anomaly from the eccentric anomaly in elliptic motion, assuming that $\varphi$ and $E$ are known exactly, each of \SourceLeaf{048}$\log\operatorname{tang}(45^0-\frac{1}{2}\varphi)$ and $\log\operatorname{tang}\frac{1}{2}E$ may have an error of $\omega$, and consequently their difference $=\log\operatorname{tang}\frac{1}{2}v$ may have an error of $2\omega$. The maximum error in determining the angle $\frac{1}{2}v$ will therefore be $\frac{3\omega\,\mathrm{d}\frac{1}{2}v}{\mathrm{d}\log\operatorname{tang}\frac{1}{2}v}=\frac{3\omega\sin v}{2\lambda}$, where $\lambda$ denotes the modulus of the logarithms used in this calculation. The error to which the true anomaly $v$ is subject, expressed in arcseconds, is then $=\frac{3\omega\sin v}{\lambda}206265^{\prime\prime}=0^{\prime\prime}{,}0712\sin v$ if \textsc{Briggs}ian logarithms are used to seven decimal places, so that we can always be certain to within $0^{\prime\prime}{,}07$ of the value of $v$. If smaller tables giving only five places are used, the error could reach $7^{\prime\prime}{,}12$.

II. If $e\cos E$ is calculated with the aid of logarithms, an error as large as $\frac{3\omega e\cos E}{\lambda}$ may occur. The quantity $1-e\cos E$, or $\frac{r}{a}$, is therefore subject to the same error. In calculating the logarithm of this quantity, the error may thus reach $(1+\delta)\omega$, where $\delta$ denotes the quantity $\frac{3e\cos E}{1-e\cos E}$ taken as positive. The same upper bound $(1+\delta)\omega$ applies to the possible error in $\log r$, provided that $\log a$ is assumed to be given exactly. Whenever the eccentricity is small, the quantity $\delta$ is always confined within narrow limits. If $e$ differs little from 1, however, $1-e\cos E$ remains very small as long as $E$ is small. In that case $\delta$ can grow to an appreciable magnitude, so formula III of Article 8 would be less suitable. The quantity $\delta$ can also be expressed as $\frac{3(a-r)}{r}=\frac{3e(\cos v+e)}{1-ee}$, a formula that shows still more clearly when the error $(1+\delta)\omega$ can be disregarded.

III. When formula X of Article 8 is used to calculate the true anomaly from the eccentric anomaly, $\log\BareRoot{\frac{a}{r}}$ will be subject to an error of $(\frac{1}{2}+\frac{1}{2}\delta)\omega$, and therefore $\log\sin\frac{1}{2}\varphi\sin E\BareRoot{\frac{a}{r}}$ to an error of $(\frac{5}{2}+\frac{1}{2}\delta)\omega$. Hence the maximum possible error in determining the angle $v-E$ or $v$ is $=\frac{\omega}{\lambda}(7+\delta)\operatorname{tang}\frac{1}{2}(v-E)$, or, expressed in arcseconds if seven decimal places are used, $=(0^{\prime\prime}{,}166+0^{\prime\prime}{,}024\,\delta)\operatorname{tang}\frac{1}{2}(v-E)$. Whenever the eccentricity is moderate, $\delta$ and $\operatorname{tang}\frac{1}{2}(v-E)$ will be small quantities, so this method will allow greater precision than the one we considered in I. The latter method, however, is to be preferred when the eccentricity is very large and approaches unity, since $\delta$ and $\operatorname{tang}\frac{1}{2}(v-E)$ can then attain very considerable values. Our formulas always make it easy to decide which method is to be preferred.

IV. In determining the mean anomaly from the eccentric anomaly by formula XII of Article 8, the error in the quantity $e\sin E$ calculated with the aid of logarithms, and hence also in the anomaly $M$ itself, may reach $\frac{3\omega e\sin E}{\lambda}$. This bound on the error,
\SourceLeaf{049}if desired in arcseconds, must be multiplied by $206265^{\prime\prime}$. It follows readily that in the inverse problem, where $E$ is determined from $M$ by successive trials, $E$ may be in error by $\frac{3\omega e\sin E}{\lambda}\cdot\frac{\mathrm{d}E}{\mathrm{d}M}\cdot206265^{\prime\prime}=\frac{3\omega ea\sin E}{\lambda r}\cdot206265^{\prime\prime}$, even if the equation $E-e\sin E=M$ has been satisfied to the full precision that the tables allow.

Thus the true anomaly calculated from the mean anomaly may be in error for two reasons, assuming the mean anomaly to be given exactly. The first is the error made in calculating $v$ itself from $E$, which, as we have seen, is always of slight consequence. The second is that the value of the eccentric anomaly may itself already be erroneous. The effect of the second cause is given by the product of the error made in $E$ and $\frac{\mathrm{d}v}{\mathrm{d}E}$. This product is $=\frac{3\omega e\sin E}{\lambda}\cdot\frac{\mathrm{d}v}{\mathrm{d}M}\cdot206265^{\prime\prime}=\frac{3\omega ea\sin v}{\lambda r}\cdot206265^{\prime\prime}=\left(\frac{e\sin v+\frac{1}{2}ee\sin 2v}{1-ee}\right)0^{\prime\prime}{,}0712$ if seven places are used. This error, always moderate for small values of $e$, may become very large whenever $e$ differs little from unity, as the following table shows by giving the maximum value of this expression for several values of $e$.

\begin{center}
\begin{tabular}{c|c||c|c||c|c}
$e$ & maximum error & $e$ & maximum error & $e$ & maximum error \\
0,90 & $0^{\prime\prime}{,}42$ & 0,94 & $0^{\prime\prime}{,}73$ & 0,98 & $2^{\prime\prime}{,}28$ \\
0,91 & $0{,}48$ & 0,95 & $0{,}89$ & 0,99 & $4{,}59$ \\
0,92 & $0{,}54$ & 0,96 & $1{,}12$ & 0,999 & $46{,}23$ \\
0,93 & $0{,}62$ & 0,97 & $1{,}50$ & & \\
\end{tabular}
\end{center}

V. In hyperbolic motion, if $v$ is determined by formula III of Article 21 from exactly known values of $F$ and $\psi$, the error may reach $\frac{3\omega\sin v}{\lambda}\cdot206265^{\prime\prime}$. If the calculation is instead performed by the formula $\operatorname{tang}\frac{1}{2}v=\frac{(u-1)\operatorname{cotang}\frac{1}{2}\psi}{u+1}$, with $u$ and $\psi$ known exactly, the error bound will be greater by a third, namely $=\frac{4\omega\sin v}{\lambda}\cdot206265^{\prime\prime}=0^{\prime\prime}{,}09\sin v$ for seven places.

VI. If the quantity $\frac{\lambda kt}{b^{\frac{3}{2}}}=N$ is calculated by formula XI of Article 22 with the aid of \textsc{Briggs}ian logarithms, assuming $e$ and $u$, or $e$ and $F$, to be known exactly, the first part will be subject to an error of $\frac{5(uu-1)e\omega}{2u}$ if calculated in the form $\frac{\lambda e(u-1)(u+1)}{2u}$, to an error of $\frac{3(uu+1)e\omega}{2u}$ if calculated in the form $\frac{1}{2}\lambda eu-\frac{\lambda e}{2u}$, or to an error of $3e\omega\operatorname{tang}F$ if calculated in the form $\lambda e\operatorname{tang}F$, provided that we disregard the error in $\log\lambda$ or $\log\frac{1}{2}\lambda$. In the first case the error can also be expressed as
\SourceLeaf{050}$5e\omega\operatorname{tang}F$, and in the second as $\frac{3e\omega}{\cos F}$. This shows that the error is always smallest in the third case, and that it is greater in the first or the second according as $u$ or $\frac{1}{u}>2$ or $<2$, or according as $\pm F>36^0 52^{\prime}$ or $<36^0 52^{\prime}$. — The second part of $N$, however, will always be subject to an error of $\omega$.

VII. Conversely, it is clear that if $u$ or $F$ is found from $N$ by successive trials, $u$ will be subject to an error of $(1\pm5e\operatorname{tang}F)\omega\frac{\mathrm{d}u}{\mathrm{d}N}$ or $\left(1+\frac{3e}{\cos F}\right)\omega\frac{\mathrm{d}u}{\mathrm{d}N}$, according as the first term in the expression for $N$ is used in factored form or split into parts. The quantity $F$ will be subject to an error of $(1\pm3e\operatorname{tang}F)\omega\frac{\mathrm{d}F}{\mathrm{d}N}$. The upper signs apply after perihelion, the lower signs before perihelion. If we replace $\frac{\mathrm{d}u}{\mathrm{d}N}$ or $\frac{\mathrm{d}F}{\mathrm{d}N}$ here with $\frac{\mathrm{d}v}{\mathrm{d}N}$, we obtain the effect of this error on the determination of $v$. This will therefore be $\frac{bb\operatorname{tang}\psi(1\pm5e\operatorname{tang}F)\omega}{\lambda rr}$ or $\frac{bb\operatorname{tang}\psi(1+3e\operatorname{sec} F)\omega}{\lambda rr}$ if the auxiliary quantity $u$ was used. If $F$ was used, on the other hand, the effect is
\[
\begin{aligned}
&=\frac{bb\operatorname{tang}\psi(1\pm3e\operatorname{tang}F)\omega}{\lambda rr}\\
&=\frac{\omega}{\lambda}\left\{\frac{(1+e\cos v)^2}{\operatorname{tang}\psi^3}\pm\frac{3e\sin v(1+e\cos v)}{\operatorname{tang}\psi^2}\right\}\raisebox{.45ex}{.}
\end{aligned}
\]
We must include the factor $206265^{\prime\prime}$ if the error is to be expressed in arcseconds. Clearly this error can become considerable only when $\psi$ is a small angle, that is, when $e$ is a little greater than 1.

\Needspace{10\baselineskip}
The maximum values of this third expression for several values of $e$, using seven decimal places, are given below.

\begin{center}
\begin{tabular}{c|c}
$e$ & maximum error \\
1,3 & $0^{\prime\prime}{,}34$ \\
1,2 & $0{,}54$ \\
1,1 & $1{,}31$ \\
1,05 & $3{,}36$ \\
1,01 & $34{,}41$ \\
1,001 & $1064{,}65$ \\
\end{tabular}
\end{center}
\noindent To this error arising from an erroneous value of $F$ or $u$, we must add the error determined in V to obtain the total uncertainty in $v$.

VIII. If equation XI of Article 22 is solved with the aid of hyperbolic logarithms, using $F$ as the auxiliary quantity, similar reasoning gives the effect of the possible error in this operation on the determination of $v$
\SourceLeaf{051}
\[
= \frac{(1+e\cos v)^2\,\omega'}{\mathrm{tang}\,\psi^3} \pm \frac{3e\sin v(1+e\cos v)\,\omega}{\lambda\,\mathrm{tang}\,\psi^2},
\]
where $\omega'$ denotes the maximum uncertainty in the tables of hyperbolic logarithms. The second part of this expression is identical to the second part of the expression given in VII. The first part, however, is smaller than the first part of that expression in the ratio $\lambda\omega' : \omega$, that is, in the ratio $1:23$ if we may assume that the table of \textsc{Ursinus} is accurate to eight places throughout, or that $\omega' = 0{,}000\,0000\,05$.

\par\Needspace{4\baselineskip}
\begin{center}
\hypertarget{en-native-051-article033}{}\pdfbookmark[2]{33.}{en-article-033}\textbf{33.}
\end{center}
Thus, in conic sections whose eccentricity differs little from unity, that is, in ellipses and hyperbolas that closely approach a parabola, the methods described above for determining the true anomaly from the time and the time from the true anomaly\footnote{Since the time involves the factor $a^{\frac{3}{2}}$ or $b^{\frac{3}{2}}$, an error made in $M$ or $N$ is magnified all the more, the larger $a=\frac{p}{1-ee}$ or $b=\frac{p}{ee-1}$ is\raisebox{.45ex}{.}} do not allow all the precision one might wish for. Indeed, the inevitable errors grow as the orbit comes to resemble a parabola more closely and would ultimately exceed all bounds. Larger tables giving more than seven figures would reduce this uncertainty. It would nevertheless persist and exceed all bounds as soon as the orbit came too close to a parabola. Furthermore, the methods given above become rather laborious in this case, since some of them call for repeated indirect trials. This difficulty makes the work even more tedious if we use larger tables. It will therefore be worthwhile to develop a special method by which we can avoid this uncertainty and attain sufficient precision in this case with the aid of ordinary tables alone.

\par\Needspace{4\baselineskip}
\begin{center}
\hypertarget{en-native-051-article034}{}\pdfbookmark[2]{34.}{en-article-034}\textbf{34.}
\end{center}
The customary method for remedying these difficulties rests on the following principles. Consider an ellipse or hyperbola with eccentricity $e$, semiparameter $p$, and hence perihelion distance $=\frac{p}{1+e}=q$. \SourceLeaf{052}Let $t$ be the time after perihelion and $v$ the corresponding true anomaly. For the same time in a parabola with semiparameter $=2q$, or perihelion distance $=q$, let $w$ be the corresponding true anomaly, with the mass $\mu$ either neglected in both cases or assumed equal in both. We then clearly have
\[
\int\frac{pp\,\mathrm{d}v}{(1+e\cos v)^2}:\int\frac{4qq\,\mathrm{d}w}{(1+\cos w)^2}=\BareRoot{p}:\BareRoot{2q}
\]
with the integrals starting at $v=0$ and $w=0$, or
\[
\int\frac{(1+e)^{\frac{3}{2}}\mathrm{d}v}{(1+e\cos v)^2\BareRoot{2}}=\int\frac{2\mathrm{d}w}{(1+\cos w)^2}\raisebox{.45ex}{.}
\]
Denoting $\frac{1-e}{1+e}$ by $\alpha$ and $\operatorname{tang}\frac{1}{2}v$ by $\theta$, we obtain for the first integral
\[
\begin{aligned}
={}&\BareRoot{(1+\alpha)}\cdot\{\theta+\tfrac{1}{3}\theta^3(1-2\alpha)-\tfrac{1}{5}\theta^5(2\alpha-3\alpha\alpha)\\
&\qquad+\tfrac{1}{7}\theta^7(3\alpha\alpha-4\alpha^3)-\text{etc.}\},
\end{aligned}
\]
and for the second $=\operatorname{tang}\frac{1}{2}w+\frac{1}{3}\operatorname{tang}\frac{1}{2}w^3$. From this equation it is easy to determine $w$ from $\alpha$ and $v$, and $v$ from $\alpha$ and $w$, with the aid of infinite series. If preferred, we may replace $\alpha$ by $1-e=\frac{2\alpha}{1+\alpha}=\delta$. For $\alpha=0$ or $\delta=0$ we evidently have $v=w$, so these series will take the following form.
\[
\begin{aligned}
w&=v+\delta v^{\prime}+\delta\delta v^{\prime\prime}+\delta^3v^{\prime\prime\prime}+\text{etc.}\\
v&=w+\delta w^{\prime}+\delta\delta w^{\prime\prime}+\delta^3w^{\prime\prime\prime}+\text{etc.},
\end{aligned}
\]
Here $v^{\prime}$, $v^{\prime\prime}$, $v^{\prime\prime\prime}$, etc., are functions of $v$, and $w^{\prime}$, $w^{\prime\prime}$, $w^{\prime\prime\prime}$, etc., are functions of $w$. Whenever $\delta$ is a very small quantity, these series converge rapidly, and a few terms suffice to determine $w$ from $v$ or $v$ from $w$. From $w$ we find $t$, or $w$ from $t$, in the manner explained above for parabolic motion.

\par\Needspace{4\baselineskip}
\begin{center}
\hypertarget{en-native-052-article035}{}\pdfbookmark[2]{35.}{en-article-035}\textbf{35.}
\end{center}
Our \textsc{Bessel} derived analytical expressions for the first three coefficients of the second series, $w^{\prime}$, $w^{\prime\prime}$, $w^{\prime\prime\prime}$, and added a table giving the numerical values of the first two, $w^{\prime}$ and $w^{\prime\prime}$, at each degree of the argument $w$ (\textsc{von Zach} Monatliche Correspondenz, vol. XII. p. 197). A table for the first coefficient $w^{\prime}$ had already been computed by \textsc{Simpson} and is appended to the work of the celebrated \textsc{Olbers} cited above. In most cases this method, with the aid of \textsc{Bessel}'s table, makes it possible to \SourceLeaf{053}determine the true anomaly from the time with sufficient precision. Its remaining shortcomings come down chiefly to the following points.

I. In the inverse problem, namely determining the time from the true anomaly, we have to resort to what amounts to an indirect method and find $w$ from $v$ by trial. To remedy this difficulty, the first series would have to be treated in the same way as the second. It is easy to see that $-v^{\prime}$ is the same function of $v$ as $w^{\prime}$ is of $w$, so that the table for $w^{\prime}$ can also serve for $v^{\prime}$ if the sign alone is changed. A table for $v^{\prime\prime}$ would thus be all that is needed to solve both problems with equal precision.

II. There may indeed be cases where the eccentricity differs so little from unity that the general methods described above appear to give insufficient precision, while the difference is still too large for us safely to neglect the effect of the third and higher powers of $\delta$ in the special method just outlined. In hyperbolic motion particularly, there may be cases in which an error of several arcseconds is unavoidable if we use only ordinary tables giving seven figures, whether we use the general methods or this special method. Though such cases seldom occur in practice, there would surely seem to be something lacking if it took larger tables, which are known to be among the rarer books, to determine the true anomaly to within $0^{\prime\prime}{,}1$ or at least $0^{\prime\prime}{,}2$ in \emph{all} cases. We therefore hope it will be worthwhile to describe a special method we have long used. It also applies even when the eccentricity differs considerably from unity. In this respect at least, it is generally applicable.

\par\Needspace{4\baselineskip}
\begin{center}
\hypertarget{en-native-053-article036}{}\pdfbookmark[2]{36.}{en-article-036}\textbf{36.}
\end{center}
Before we begin to explain this method, it is worth noting that the uncertainty of the general methods given above disappears of itself in orbits that approach a parabola as soon as $E$ or $F$ reaches a considerable magnitude. This occurs only at large distances from the Sun. To show this, we write the greatest possible error in an ellipse, which we found in Article 32, IV as $\frac{3\omega ea\sin v}{\lambda r}\cdot206265^{\prime\prime}$, in the form
\[
\frac{3\omega e\BareRoot{(1-ee)}.\sin E}{\lambda(1-e\cos E)^2}\cdot206265^{\prime\prime},
\]
\SourceLeaf{054}from which it is immediately clear that the error is always confined within narrow bounds as soon as $E$ has reached a considerable value, or as soon as $\cos E$ has moved farther from unity, however great the eccentricity may be.

\Needspace{10\baselineskip}
This will be clearer still from the following table, in which we have computed the maximum numerical value of the formula for certain fixed values (for seven decimal figures).
\begin{center}
\begin{tabular}{r|lr}
$E=10^0$ & maximum error $=$ & $3^{\prime\prime}{,}04$\\
$20$ & & $0{,}76$\\
$30$ & & $0{,}34$\\
$40$ & & $0{,}19$\\
$50$ & & $0{,}12$\\
$60$ & & $0{,}08$
\end{tabular}
\end{center}
\noindent The situation is similar for the hyperbola. This is immediately apparent when we write the expression derived in Article 32, VII in the form
\[
\frac{\omega\cos F.(\cos F+3e\sin F)\BareRoot{(ee-1)}}{\lambda(e-\cos F)^2}206265^{\prime\prime}.
\]
The following table gives the maximum values of this expression for certain fixed values of $F$.
\begin{center}
\begin{tabular}{r|r|r|r}
\hline
$F$ & \multicolumn{2}{c|}{$u$} & maximum error\\
\hline
$10^0$ & $1{,}192$ & $0{,}839$ & $8^{\prime\prime}{,}66$\\
$20$ & $1{,}428$ & $0{,}700$ & $1{,}38$\\
$30$ & $1{,}732$ & $0{,}577$ & $0{,}47$\\
$40$ & $2{,}144$ & $0{,}466$ & $0{,}22$\\
$50$ & $2{,}747$ & $0{,}364$ & $0{,}11$\\
$60$ & $3{,}732$ & $0{,}268$ & $0{,}06$\\
$70$ & $5{,}671$ & $0{,}176$ & $0{,}03$
\end{tabular}
\end{center}
\noindent Thus, whenever $E$ or $F$ exceeds $40^0$ or $50^0$ (a case that will seldom occur in orbits that differ little from a parabola, since celestial bodies travelling in such orbits generally escape our view at such great distances from the Sun), there is no reason to abandon the general method. Moreover, in such a case the series we discussed in Article 34 would also converge too slowly. The fact that the method we are about to explain is chiefly suited to cases where $E$ or $F$ has yet to exceed moderate values can therefore in no way be regarded as a defect.

\par\Needspace{4\baselineskip}
\begin{center}
\SourceLeaf{055}\pdfbookmark[2]{37.}{en-article-037}\textbf{37.}
\end{center}
Let us return to the equation relating the eccentric anomaly to the time in elliptic motion
\[
E-e\sin E=\frac{kt\BareRoot{(1+\mu)}}{a^{\frac{3}{2}}},
\]
where $E$ is assumed to be expressed in parts of the radius. From here on we shall omit the factor $\BareRoot{(1+\mu)}$. If a case should ever arise in which it is possible and worth the effort to take this factor into account, the symbol $t$ would denote the time elapsed since perihelion multiplied by $\BareRoot{(1+\mu)}$, in place of the elapsed time itself. Further, we denote the distance at perihelion by $q$ and introduce, in place of $E$ and $\sin E$, the quantities $E-\sin E$ and $E-\tfrac{1}{10}(E-\sin E)=\tfrac{9}{10}E+\tfrac{1}{10}\sin E$. The attentive reader will see from what follows why we choose these particular quantities. Our equation then takes the following form
\[
(1-e)(\tfrac{9}{10}E+\tfrac{1}{10}\sin E)+(\tfrac{1}{10}+\tfrac{9}{10}e)(E-\sin E)=kt\left(\frac{1-e}{q}\right)^{\frac{3}{2}}.
\]
If $E$ is regarded as a small quantity of the first order, then $\tfrac{9}{10}E+\tfrac{1}{10}\sin E=E-\tfrac{1}{60}E^3+\tfrac{1}{1200}E^5-\text{etc.}$ is a quantity of the first order, whereas $E-\sin E=\tfrac{1}{6} E^3-\tfrac{1}{120}E^5+\tfrac{1}{5040}E^7-\text{etc.}$ is a quantity of the third order. Thus, putting
\[
\frac{6(E-\sin E)}{\frac{9}{10}E+\frac{1}{10}\sin E}=4A,\qquad
\frac{\frac{9}{10}E+\frac{1}{10}\sin E}{2\BareRoot{A}}=B,
\]
we find that $4A=E^2-\tfrac{1}{30}E^4-\tfrac{1}{5040}E^6-\text{etc.}$ is a quantity of the second order and that $B=1+\tfrac{3}{2800}E^4-\text{etc.}$ differs from unity by a quantity of the fourth order. Our equation then becomes
\[
\text{1)}\qquad B\left\{2(1-e)A^{\frac{1}{2}}+\tfrac{2}{15}(1+9e)A^{\frac{3}{2}}\right\}=kt\left(\frac{1-e}{q}\right)^{\frac{3}{2}}.
\]

Ordinary trigonometric tables suffice to calculate $\tfrac{9}{10}E+\tfrac{1}{10}\sin E$ with adequate precision. They give inadequate precision for $E-\sin E$ whenever $E$ is a small angle, so this method would give insufficiently accurate values of $A$ and $B$. A special table would overcome this difficulty by allowing us to use $E$ as the argument and look up either $B$ itself or the logarithm of $B$. Anyone with even a modest knowledge of analysis can readily see how to construct such a table. Using the equation
\[
\frac{9E+\sin E}{20B}=\BareRoot{A}
\]
\SourceLeaf{056}we could also determine $\BareRoot{A}$, and hence $t$ by formula 1), with any desired precision.

Here is a specimen of such a table, which at least shows how slowly $\log B$ increases. It would be superfluous to extend the table, since below we shall describe tables in a much more convenient form.
\begin{center}

\end{center}

\par\Needspace{4\baselineskip}
\begin{center}
\hypertarget{en-native-056-article038}{}\pdfbookmark[2]{38.}{en-article-038}\textbf{38.}
\end{center}
It will be useful to illustrate the preceding article with an example. Let the true anomaly be $=100^0$ and the eccentricity $=0{,}967\,6456\,7$, with $\log q=9{,}765\,6500$. Here is the calculation of $E$, $B$, $A$, and $t$.
\begin{center}
%
\end{center}
\noindent This gives $\tfrac{1}{2}E=8^0\,41^{\prime}\,19^{\prime\prime}{,}32$ and $E=17^0\,22^{\prime}\,38^{\prime\prime}{,}64$. To this value of $E$ corresponds $\log B=0{,}000\,0040$. Further, in parts of the radius we find $E=0{,}303\,2928$ and $\sin E=0{,}298\,6643$. This gives $\tfrac{9}{20}E+\tfrac{1}{20}\sin E=0{,}151\,4150$, whose logarithm is $=9{,}180\,1689$, and consequently $\log A^{\frac{1}{2}}=9{,}180\,1649$. We obtain the following by formula 1) of the preceding article.
\begin{center}
%
\end{center}
\noindent Working the same example by the usual method, we find $e\sin E$ in \SourceLeaf{057}arcseconds to be $=59610^{\prime\prime}{,}79=16^0\,33^{\prime}\,30^{\prime\prime}{,}79$, giving a mean anomaly $=49^{\prime}\,7^{\prime\prime}{,}85=2947^{\prime\prime}{,}85$. From this and $\log k\left(\dfrac{1-e}{q}\right)^{\frac{3}{2}}=1{,}666\,4302$ we obtain $t=63{,}54410$. The difference, here only a $10\,000^{\mathrm{th}}$ of a day, could easily have been three or four times as large if the errors had acted in the same direction.

It is also clear that a table of this kind for $\log B$ suffices by itself to solve the inverse problem with any desired precision. We determine $E$ by repeated trials so that the resulting value of $t$ agrees with the given one. This procedure would be rather laborious, so we shall now show how to arrange the auxiliary table much more conveniently, dispense with unguided trials altogether, and reduce the entire calculation to a neat and rapid algorithm that seems to leave nothing to be desired.

\par\Needspace{4\baselineskip}
\begin{center}
\hypertarget{en-native-057-article039}{}\pdfbookmark[2]{39.}{en-article-039}\textbf{39.}
\end{center}
It is immediately evident that nearly half the work required by those trials could be saved by arranging the table so that $\log B$ can be read off directly with $A$ as the argument. Three operations would then remain. The first is indirect and consists in determining $A$ so that equation 1) of Article 37 is satisfied. The second, determining $E$ from $A$ and $B$, is performed directly by either the equation $E=2B(A^{\frac{1}{2}}+\tfrac{1}{15}A^{\frac{3}{2}})$ or the equation $\sin E=2B(A^{\frac{1}{2}}-\tfrac{3}{5}A^{\frac{3}{2}})$. The third is to determine $v$ from $E$ by equation VII of Article 8. We shall reduce the first operation to a rapid algorithm free of unguided trials. By entering a new quantity $C$ in our table, we shall combine the second and third operations into one. This dispenses with $E$ altogether and gives us an elegant and convenient formula for the radius vector. We shall now take these points in order.

First we shall transform equation 1) so that \textsc{Barker}'s table can be used to solve it. To this end we set $A^{\frac{1}{2}}=\operatorname{tang}\tfrac{1}{2}w\,\mathord{.}\,\BareRoot{\frac{5-5e}{1+9e}}$, which gives
\[
75\operatorname{tang}\tfrac{1}{2}w+25\operatorname{tang}\tfrac{1}{2}w^3=\frac{75kt\BareRoot{(\tfrac{1}{5}+\tfrac{9}{5}e)}}{2Bq^{\frac{3}{2}}}=\frac{\alpha t}{B},
\]
denoting the constant $\frac{75k\BareRoot{(\tfrac{1}{5}+\tfrac{9}{5}e)}}{2q^{\frac{3}{2}}}$ by $\alpha$\HistoricalNoteEight{Manuscript note:] If \textsc{Burckhardt}'s table is used [Connaissance des Temps 1818, see also vol. VI, p. 596], then $\frac{\BareRoot{(\tfrac{1}{10}+\tfrac{9}{10}e)}}{q^{\frac{3}{2}}}=\alpha$.}. Thus, if $B$ were known, $w$ could be taken immediately \SourceLeaf{058}from \textsc{Barker}'s table as the true anomaly corresponding to the mean motion $\frac{\alpha t}{B}$. From $w$ we obtain $A$ by the formula $A=\beta\operatorname{tang}\tfrac{1}{2}w^2$, denoting the constant $\frac{5-5e}{1+9e}$ by $\beta$. Although $B$ only becomes known from $A$ by means of our auxiliary table, its difference from unity is so small that $w$ and $A$ can be expected to be only slightly in error if the divisor $B$ is omitted altogether at first. We shall therefore first find rough values of $w$ and $A$ by setting $B=1$. With the approximate value of $A$ we find $B$ itself from our auxiliary table and use it to repeat the calculation more accurately. In most cases the corrected value of $A$ will give exactly the same value of $B$ as the approximate one, so a further repetition will be superfluous except where the value of $E$ is already quite considerable. It scarcely needs pointing out that if an approximate value of $B$ happens to be known from any other source at the outset (as will always be the case when one or two of several positions close to one another have already been computed), it is preferable to use that value in the first approximation. Anyone practised in calculation will thus very often have no need to repeat it even once. This very rapid approximation is possible because $B$ differs from $1$ only by a quantity of the fourth order, which is moreover multiplied by a very small numerical coefficient. It should now be clear how this advantage was secured by introducing the quantities $E-\sin E$ and $\tfrac{9}{10}E+\tfrac{1}{10}\sin E$ in place of $E$ and $\sin E$.

\par\Needspace{4\baselineskip}
\begin{center}
\hypertarget{en-native-058-article040}{}\pdfbookmark[2]{40.}{en-article-040}\textbf{40.}
\end{center}
For the third operation, namely the determination of the true anomaly, we can dispense with the angle $E$ itself. All we need is $\operatorname{tang}\tfrac{1}{2}E$, or rather $\log\operatorname{tang}\tfrac{1}{2}E$. This operation could readily be combined with the second if our table gave the logarithm of the quantity $\frac{\operatorname{tang}\tfrac{1}{2}E}{\BareRoot{A}}$ directly. This quantity differs from $1$ by a quantity of the second order. We preferred to arrange our table somewhat differently, making it much easier to interpolate even with a smaller table. Writing $T$ for $\operatorname{tang}\tfrac{1}{2}E^2$ for brevity, we can readily transform the value of $A$ given in Article 37, $\frac{15(E-\sin E)}{9E+\sin E}$, into
\[
A=\frac{T-\tfrac{6}{5}T^2+\tfrac{9}{7}T^3-\tfrac{12}{9}T^4+\tfrac{15}{11}T^5-\text{etc.}}{1-\tfrac{6}{15}T+\tfrac{7}{25}T^2-\tfrac{8}{35}T^3+\tfrac{9}{45}T^4-\text{etc.}},
\]
\SourceLeaf{059}where the pattern of the terms is evident. Reversion of the series gives
\[
\begin{aligned}
\frac{A}{T}&=1-\frac{4}{5}A+\frac{8}{175}A^2+\frac{8}{525}A^3\\
&\quad+\frac{1896}{336875}A^4+\frac{28744}{13138125}A^5+\text{etc.}\mbox{\HistoricalDisplayNoteMark}
\end{aligned}
\]
\noindent\HistoricalDisplayNoteText{Manuscript note:]
\[
\begin{aligned}
\log\operatorname{hyp}\frac{A}{T}&=-\frac{4}{5}A-\frac{48}{175}A^2-\frac{104}{875}A^3-\cdot\cdot\cdot\\
&=-\frac{4}{5}T+\frac{64}{175}T^2-\frac{8}{35}T^3+\cdot\cdot\cdot
\end{aligned}
\]
\[
\log\frac{A}{T}=-2Am=-2Tm'
\]
\begin{center}
\begin{tabular}{c|c|c@{\hspace{2em}}c|c}
$A$ & $\log m$ & $\log n$ & $T$ & $\log m'$ \\
$0.000$ & $9.23984$ & $9.63778$ & $0.000$ & $9.23984$ \\
$0.010$ & $9.24134$ & $9.63909$ & $0.010$ & $9.23787$ \\
$0.020$ & $9.24284$ & $9.64041$ & $0.020$ & $9.23591$ \\
$0.030$ & $9.24435$ & $9.64172$ & &
\end{tabular}
\end{center}
\[
\begin{gathered}
\operatorname{tang}\tfrac{1}{2}v=M\gamma\operatorname{tang}\tfrac{1}{2}w,\qquad r=\frac{q\sec\tfrac{1}{2}v^2}{N},\\
\log M=Am,\qquad \log N=An.
\end{gathered}
\]
}
Thus if we put $\frac{A}{T}=1-\frac{4}{5}A+C$, then $C$ is a quantity of the fourth order. By including it in our table we can pass directly from $A$ to $v$ by the formula
\[
\operatorname{tang}\tfrac{1}{2}v=\BareRoot{\frac{1+e}{1-e}}\,\mathord{.}\,\BareRoot{\frac{A}{1-\frac{4}{5}A+C}}=\frac{\gamma\operatorname{tang}\tfrac{1}{2}w}{\BareRoot{(1-\frac{4}{5}A+C)}},
\]
where $\gamma$ denotes the constant $\BareRoot{\frac{5+5e}{1+9e}}\cdot$ This also gives us a very convenient way to calculate the radius vector. Indeed, we have (Article 8, VI)
\[
\begin{aligned}
r&=\frac{q\cos\tfrac{1}{2}E^2}{\cos\tfrac{1}{2}v^2}=\frac{q}{(1+T)\cos\tfrac{1}{2}v^2}\\
&=\frac{(1-\frac{4}{5}A+C)q}{(1+\frac{1}{5}A+C)\cos\tfrac{1}{2}v^2}\cdot
\end{aligned}
\]

\par\Needspace{4\baselineskip}
\begin{center}
\hypertarget{en-native-059-article041}{}\pdfbookmark[2]{41.}{en-article-041}\textbf{41.}
\end{center}
It remains to give a more convenient algorithm for the inverse problem as well, namely to determine the time from the true anomaly. For this purpose we have added a new column for $T$ to our table. First compute $T$ from $v$ by the formula $T=\frac{1-e}{1+e}\operatorname{tang}\tfrac{1}{2}v^2$. With $T$ as argument, take $A$ and $\log B$ from our table, or, more precisely and even more conveniently, take $C$ and $\log B$ and obtain $A$ by the formula $A=\frac{(1+C)T}{1+\frac{4}{5}T}$. Finally, from $A$ and $B$ obtain $t$ by formula 1) of Art. 37. If one wishes to use \textsc{Barker}'s table here as well, it saves less work in this inverse problem. The following is then obtained directly, independently of $A$
\[
\operatorname{tang}\tfrac{1}{2}w=\operatorname{tang}\tfrac{1}{2}v\,\mathord{.}\,\BareRoot{\frac{1+C}{\gamma\gamma(1+\frac{4}{5}T)}},
\]
and hence the time $t$ is obtained by multiplying the mean motion corresponding to the true anomaly $w$ in \textsc{Barker}'s table by $\frac{B}{\alpha}\cdot$

\SourceLeaf{060}
\begin{center}
\pdfbookmark[2]{42.}{en-article-042}\textbf{42.}
\end{center}
We have constructed the table described above over a suitable range and added it to this work (Table I). The first part alone concerns the ellipse. We shall explain the second part, which covers hyperbolic motion, below. The argument of the table, the quantity $A$, runs from $0$ to $0{,}300$ in steps of one thousandth. The quantities $\log B$ and $C$ follow and are to be understood as expressed in $10\,000\,000^{\mathrm{ths}}$, or to seven decimal places, since the leading digits preceding the significant figures have been omitted. Finally, the fourth column shows the quantity $T$ computed first to 5, then to 6 figures. This precision is amply sufficient, since the column serves only to give, for the argument $T$, the corresponding values of $\log B$ and $C$ whenever we wish to determine $t$ from $v$ as in the preceding article. The converse problem, which occurs far more frequently, is to determine $v$ and $r$ from $t$ and can be solved entirely without the aid of $T$. We therefore preferred $A$ as the argument of our table to $T$, which would otherwise have been nearly as suitable and would even have made the table somewhat easier to construct. It is worth noting that all the numbers in the table were originally calculated to ten figures, so the seven figures given here can be relied on throughout. We cannot dwell here on the analytical methods used for this work, since a full explanation of them would take us too far from our purpose. The range of the table is amply sufficient for all cases in which it is advantageous to follow the method described so far. As shown above, beyond the limit $A=0{,}3$, which corresponds to $T=0{,}392374$ or $E=64^0\,8'$, one can conveniently dispense with special methods.

\par\Needspace{4\baselineskip}
\begin{center}
\hypertarget{en-native-060-article043}{}\pdfbookmark[2]{43.}{en-article-043}\textbf{43.}
\end{center}
To illustrate the preceding investigations more fully, we add a complete example of calculating the true anomaly and radius vector from the time, using the numbers of Art. 38 again. We thus set $e=0{,}967\,6456\,7$, $\log q=9{,}765\,6500$, $t=63{,}54400$, from which we first derive the constants $\log\alpha=0{,}305\,2357$, $\log\beta=8{,}221\,7364$, $\log\gamma=0{,}002\,8755$.

\SourceLeaf{061}This gives $\log\alpha t=2{,}108\,3102$, to which the approximate value $w=99^0\,6^{\prime}$ corresponds in \textsc{Barker}'s table. From this we obtain $A=0{,}02292$ and, from our table, $\log B=0{,}000\,0040$. Hence the corrected argument with which to enter \textsc{Barker}'s table is $=\log\dfrac{\alpha t}{B}=2{,}108\,3062$, to which $w=99^0\,6^{\prime}\,13^{\prime\prime}{,}18$ corresponds. The calculation then proceeds as follows.
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[18em][l]{$\log\operatorname{tang}\tfrac{1}{2}w^2$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.} & $0{,}138\,5934$\\[.3em]
\makebox[18em][l]{$\log\beta$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $8{,}221\,7364$\\[.3em]
\hline
\makebox[18em][l]{$\log A$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $8{,}360\,3298$\\[.3em]
$A$\hfill $=$ & $0{,}022\,9260\,8$\\[.3em]
\multicolumn{2}{@{}l@{}}{Hence the same $\log B$ as before}\\[.3em]
$C$\hfill $=$ & $0{,}000\,0242$\\[.3em]
$1-\tfrac{4}{5}A+C$\hfill $=$ & $0{,}981\,6833$\\[.3em]
$1+\tfrac{1}{5}A+C$\hfill $=$ & $1{,}004\,6094$
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[20em][l]{$\log\operatorname{tang}\tfrac{1}{2}w$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $0{,}069\,2967$\\[.3em]
\makebox[20em][l]{$\log\gamma$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $0{,}002\,8755$\\[.3em]
\makebox[20em][l]{$\tfrac{1}{2}\operatorname{Comp.}\log(1-\tfrac{4}{5}A+C)$\hfill .} & $0{,}004\,0143$\\[.3em]
\hline
\makebox[20em][l]{$\log\operatorname{tang}\tfrac{1}{2}v$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $0{,}076\,1865$\\[.3em]
$\tfrac{1}{2}v$\hfill $=$ & $50^0\quad0^{\prime}\quad0^{\prime\prime}$\\[.3em]
$v$\hfill $=$ & $100\quad0\quad0$\\[.3em]
\makebox[20em][l]{$\log q$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $9{,}765\,6500$\\[.3em]
\makebox[20em][l]{$2\operatorname{Comp.}\log\cos\tfrac{1}{2}v$\hfill .\,.\,.\,.\,.\,.} & $0{,}383\,8650$\\[.3em]
\makebox[20em][l]{$\log(1-\tfrac{4}{5}A+C)$\hfill .\,.\,.\,.\,.\,.\,.} & $9{,}991\,9714$\\[.3em]
\makebox[20em][l]{$\mathrm{C.}\log(1+\tfrac{1}{5}A+C)$\hfill .\,.\,.\,.\,.} & $9{,}998\,0028$\\[.3em]
\hline
\makebox[20em][l]{$\log r$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $0{,}139\,4892$
\end{tabular}
\end{center}
\noindent If the factor $B$ had been neglected altogether in this calculation, the true anomaly would have come out too large by only $1^{\prime\prime}$.

\par\Needspace{4\baselineskip}
\begin{center}
\hypertarget{en-native-061-article044}{}\pdfbookmark[2]{44.}{en-article-044}\textbf{44.}
\end{center}
We may deal more briefly with \emph{hyperbolic} motion, since it is treated by a method entirely analogous to the one we have described for elliptic motion. We write the equation between the time $t$ and the auxiliary quantity $u$ in the following form.
\[
\begin{aligned}
&(e-1)\left\{\tfrac{1}{20}\left(u-\frac{1}{u}\right)+\tfrac{9}{10}\log u\right\}\\
&\quad+\left(\tfrac{1}{10}+\tfrac{9}{10}e\right)\left\{\tfrac{1}{2}\left(u-\frac{1}{u}\right)-\log u\right\}=kt\left(\frac{e-1}{q}\right)^{\frac{3}{2}},
\end{aligned}
\]
\noindent The logarithms are hyperbolic. Here $\tfrac{1}{20}\left(u-\dfrac{1}{u}\right)+\tfrac{9}{10}\log u$ is a quantity of the first order and $\tfrac{1}{2}\left(u-\dfrac{1}{u}\right)-\log u$ a quantity of the third order, if $\log u$ is regarded as a small quantity of the first order. Thus, on setting
\[
\begin{aligned}
\frac{6\left\{\tfrac{1}{2}\left(u-\frac{1}{u}\right)-\log u\right\}}{\tfrac{1}{20}\left(u-\frac{1}{u}\right)+\tfrac{9}{10}\log u}&=4A,\\[.7em]
\frac{\tfrac{1}{20}\left(u-\frac{1}{u}\right)+\tfrac{9}{10}\log u}{2\BareRoot{A}}&=B,
\end{aligned}
\]
\noindent\SourceLeaf{062}$A$ is a quantity of the second order, and $B$ differs from unity by a quantity of the fourth order. Our equation then takes the following form
\[
\text{2)}\qquad B\left\{2(e-1)A^{\frac{1}{2}}+\tfrac{2}{15}(1+9e)A^{\frac{3}{2}}\right\}=kt\left(\frac{e-1}{q}\right)^{\frac{3}{2}},
\]
\noindent which is entirely analogous to equation 1) of Art. 37. Further, on setting $\left(\dfrac{u-1}{u+1}\right)^2=T$, we find that $T$ is of the second order and, by the method of infinite series, that
\[
\begin{aligned}
\frac{A}{T}&=1+\tfrac{4}{5}A+\tfrac{8}{175}A^2-\tfrac{8}{525}A^3\\
&\quad+\tfrac{1896}{336875}A^4-\tfrac{28744}{13138125}A^5+\text{etc.}
\end{aligned}
\]
\noindent Accordingly, if we set $\dfrac{A}{T}=1+\tfrac{4}{5}A+C$, then $C$ is a quantity of the fourth order, and $A=\dfrac{(1+C)T}{1-\tfrac{4}{5}T}\mathord{\raisebox{.35ex}{.}}$ Finally, the radius vector follows readily from equation VII of Art. 21.
\[
r=\frac{q}{(1-T)\cos\tfrac{1}{2}v^2}=\frac{(1+\tfrac{4}{5}A+C)q}{(1-\tfrac{1}{5}A+C)\cos\tfrac{1}{2}v^2}\mathord{\raisebox{.35ex}{.}}
\]

\par\Needspace{4\baselineskip}
\begin{center}
\hypertarget{en-native-062-article045}{}\pdfbookmark[2]{45.}{en-article-045}\textbf{45.}
\end{center}
As already noted, the second part of the first table appended to this work concerns hyperbolic motion. For the argument $A$, which is common to both parts of the table, it gives the logarithm of $B$ and the quantity $C$ to seven decimal places, with the leading digits omitted, and the quantity $T$ first to five, then to six figures. Like the first part, this part extends to $A=0{,}300$, which corresponds to $T=0{,}241207$, $u=2{,}930$ or $=0{,}341$, and $F=\pm52^0\,19'$. Extending it further would have been superfluous (Art. 36).

We now give the order of calculation both for determining the time from the true anomaly and for determining the true anomaly from the time. In the first problem, we obtain $T$ by the formula $T=\frac{e-1}{e+1}\operatorname{tang}\tfrac{1}{2}v^2$. From $T$ our table gives $\log B$ and $C$, whence $A=\frac{(1+C)T}{1-\tfrac{4}{5}T}$. Finally, formula 2) of the preceding article gives $t$. In the second problem, first compute the logarithms of the constants
\[
\begin{aligned}
\alpha&=\frac{75k\BareRoot{(\tfrac{1}{5}+\tfrac{9}{5}e)}}{2q^{\frac{3}{2}}}\mbox{\HistoricalDisplayNoteMark}\\[.7em]
\beta&=\frac{5e-5}{1+9e}\\[.7em]
\gamma&=\BareRoot{\frac{5e+5}{1+9e}}\mathord{\raisebox{.35ex}{.}}
\end{aligned}
\]
\noindent\HistoricalDisplayNoteText{Manuscript note concerning a table that \textsc{Gauss} calculated in 1816 for his own use. The table is still unpublished and will be discussed again in this volume:] in our table $\alpha=\frac{k\BareRoot{(\tfrac{1}{5}+\tfrac{9}{5}e)}}{q^{\frac{3}{2}}}\mathord{\raisebox{.35ex}{.}}$}
\SourceLeaf{063}Then determine $A$ from $t$ in exactly the same way as for elliptic motion. The mean motion $\frac{\alpha t}{B}$ corresponds to the true anomaly $w$ in \textsc{Barker}'s table, and we have $A=\beta\operatorname{tang}\tfrac{1}{2}w^2$. First find an approximate value of $A$, either neglecting the factor $B$ or estimating it if the means are available. Our table then supplies an approximate value of $B$ with which to repeat the operation. The new value of $B$ so obtained will hardly ever need a perceptible correction, so another iteration will be unnecessary. Once $A$ has been corrected, take $C$ from the table. This gives
\[
\begin{aligned}
\operatorname{tang}\tfrac{1}{2}v&=\frac{\gamma\operatorname{tang}\tfrac{1}{2}w}{\BareRoot{(1+\tfrac{4}{5}A+C)}},\\[.7em]
r&=\frac{(1+\tfrac{4}{5}A+C)q}{(1-\tfrac{1}{5}A+C)\cos\tfrac{1}{2}v^2}\mathord{\raisebox{.35ex}{.}}
\end{aligned}
\]
It follows that the formulas for elliptic and hyperbolic motion agree exactly if we treat $\beta$, $A$, and $T$ as negative quantities in hyperbolic motion.

\par\Needspace{4\baselineskip}
\begin{center}
\hypertarget{en-native-063-article046}{}\pdfbookmark[2]{46.}{en-article-046}\textbf{46.}
\end{center}
It will be helpful to illustrate hyperbolic motion with a few examples as well. For this purpose we return to the numbers in Articles 23 and 26.

I. We are given $e=1{,}261\,8820$, $\log q=0{,}020\,1657$, $v=18^0\,51^{\prime}\,0^{\prime\prime}$. We seek $t$. We have
\begin{center}

\end{center}

\SourceLeaf{064}II. Keeping $e$ and $q$ as before, we are given $t=65{,}41236$. We seek $v$ and $r$. For the logarithms of the constants we obtain
\begin{center}
%
\end{center}
\noindent We also obtain $\log\alpha t=1{,}791\,4943$. From \textsc{Barker}’s table we then obtain the approximate value $w=70^0\,31^{\prime}\,44^{\prime\prime}$, and hence $A=0{,}052983$. In our table, this value of $A$ corresponds to $\log B=0{,}000\,0207$. This gives $\log\dfrac{\alpha t}{B}=1{,}791\,4736$ and the corrected value $w=70^0\,31^{\prime}\,36^{\prime\prime}{,}86$. The remaining steps of the calculation are as follows.
\begin{center}
%
\end{center}
\noindent The values we found above (Article 26), $v=67^0\,2^{\prime}\,59^{\prime\prime}{,}78$, $\log r=0{,}200\,8541$, are less accurate. The result should properly have been $v=67^0\,3^{\prime}\,0^{\prime\prime}{,}00$, since the value of $t$ had been calculated from the larger tables using this value.
\begin{center}
\rule{7em}{.4pt}
\end{center}

\clearpage
\SourceLeaf{065}\pdfbookmark[1]{Section II.}{en-sectio-secunda}
\begin{center}
{\large SECTION II.}\par\medskip
\emph{Relations concerning a single position in space.}\par\bigskip
\hypertarget{en-native-065-article047}{}\pdfbookmark[2]{47.}{en-article-047}\textbf{47.}
\end{center}
In Section I we dealt with the motion of celestial bodies in their orbits without considering how those orbits are situated in space. To determine this orientation so that we can relate the positions of a celestial body to any other points in space, we evidently need both the orientation of the plane in which the orbit lies relative to a known plane (for example, the plane of the Earth’s orbit, the \emph{ecliptic}) and the position of the apsides in that plane. This is most conveniently treated by spherical trigonometry. We imagine a spherical surface of arbitrary radius with the Sun at its center. On it any plane passing through the Sun traces a great circle, and any straight line drawn from the Sun marks a point. For planes or straight lines that do not pass through the Sun itself, we draw parallel planes and lines through the Sun and regard the corresponding great circles and points on the sphere as representing the original planes and lines as well. We may also suppose the sphere to have what is called an infinitely large radius, in which case parallel planes and lines are represented in the same way.

Unless the plane of the orbit coincides with the plane of the ecliptic, the great circles corresponding to those planes (which we shall also simply call the orbit and the ecliptic) intersect at two points called \emph{nodes}. At one node the body, as seen from the Sun, passes from the southern region across the ecliptic into the northern region. At the other it returns from the northern to the southern region. The former is called the \emph{ascending node}, and the latter the \emph{descending node}. We specify the positions of the nodes on the ecliptic by their distance from the mean
\SourceLeaf{066}vernal equinox (their \emph{longitude}), reckoned in the order of the zodiacal signs. In Fig.~1, let $\AscendingNode$ be the ascending node, $A\AscendingNode B$ a part of the ecliptic, and $C\AscendingNode D$ a part of the orbit. Let the Earth and the celestial body move in the directions from $A$ toward $B$ and from $C$ toward $D$. It is clear that the spherical angle that $\AscendingNode D$ makes with $\AscendingNode B$ can increase from $0$ to $180^0$. Beyond this, $\AscendingNode$ would cease to be the ascending node. We call this angle the \emph{inclination of the orbit} to the ecliptic. Once the orientation of the orbital plane is determined by the longitude of the node and the inclination of the orbit, all that is still needed is the distance of perihelion from the ascending node. We reckon it in the direction of motion itself, and therefore take it to be negative or between $180^0$ and $360^0$ whenever perihelion lies south of the ecliptic. We also note the following expressions. The longitude of any point on the circle of the orbit is reckoned from the point that lies as far back from the ascending node along the orbit as the vernal equinox lies back from that same node along the ecliptic. Hence the \emph{longitude of perihelion} is the sum of the longitude of the node and the distance of perihelion from the node. The \emph{true longitude} of the body \emph{in the orbit} is the sum of the true anomaly and the longitude of perihelion. Finally, the sum of the mean anomaly and the longitude of perihelion is called the \emph{mean longitude}. This last expression can evidently apply only to elliptical orbits.

\par\Needspace{4\baselineskip}
\begin{center}
\hypertarget{en-native-066-article048}{}\pdfbookmark[2]{48.}{en-article-048}\textbf{48.}
\end{center}
Thus, to specify the position of a celestial body in space at any instant, we must know the following quantities for an elliptical orbit.

I. The mean longitude at some arbitrarily chosen instant, called the \emph{epoch}. The longitude itself is sometimes also given this name. The epoch is usually chosen at the beginning of a year, namely noon on 1 January in a leap year or noon on the preceding 31 December in a common year.

II. The mean motion over a specified interval of time, for example one mean solar day or $365$, $365\tfrac{1}{4}$, or $36525$ days.

III. The semimajor axis. It could indeed be omitted whenever the body's mass is either known or can be neglected, since the mean motion already determines the semimajor axis (art. 7). For convenience, however, both are customarily always given.

IV. The eccentricity.

V. The longitude of the perihelion.

\SourceLeaf{067}VI. The longitude of the ascending node.

VII. The inclination of the orbit.

These seven quantities are called the \emph{elements} of the body's motion.

For a parabola or a hyperbola, the time of passage through perihelion takes the place of the first element. For II, we give the quantities analogous to the daily mean motion for these kinds of conic sections (see art. 19 and, for hyperbolic motion, the quantity $\lambda k b^{-\frac{3}{2}}$ in art. 23). For a hyperbola, the remaining elements. can likewise be retained. For a parabola, where the major axis is infinite and the eccentricity $=1$, only the distance at perihelion is given in place of elements III and IV.

\par\Needspace{4\baselineskip}
\begin{center}
\hypertarget{en-native-067-article049}{}\pdfbookmark[2]{49.}{en-article-049}\textbf{49.}
\end{center}
In ordinary usage the inclination of the orbit, which we measure from $0$ to $180^0$, extends only to $90^0$. If the angle between the orbit and the arc $\AscendingNode B$ (Fig. 1) exceeds a right angle, the angle between the orbit and the arc $\AscendingNode A$ (which adds to the former angle to give $180^0$) is taken as the inclination of the orbit. In that case, it must be added that the motion is \emph{retrograde} (as when $E\AscendingNode F$ represents part of the orbit in our figure), to distinguish it from the other case, in which the motion is called \emph{direct}. Longitude in the orbit is then usually measured so that at $\AscendingNode$ it agrees with the longitude of this point on the ecliptic, and \emph{decreases} in the direction $\AscendingNode F$. Thus the starting point from which longitudes are measured opposite to the motion lies as far along $\AscendingNode F$ from $\AscendingNode$ as the vernal equinox lies from the same $\AscendingNode$ along $\AscendingNode A$. Hence in this case the longitude of the perihelion is the longitude of the node minus the distance of the perihelion from the node\raisebox{.4ex}{.} Either convention can thus be readily converted into the other. We have preferred ours so that we can dispense with the distinction between direct and retrograde motion and always use the same formulas for both, since ordinary usage very often requires two sets of rules.

\par\Needspace{4\baselineskip}
\begin{center}
\hypertarget{en-native-067-article050}{}\pdfbookmark[2]{50.}{en-article-050}\textbf{50.}
\end{center}
The simplest way to determine the position of any point on the surface of the celestial sphere relative to the ecliptic is to give its distance from the ecliptic (its \emph{latitude}) and the distance from the equinox to the point where the perpendicular dropped from the given point meets the ecliptic (its \emph{longitude}). Latitude is measured on either side of the ecliptic up to
\SourceLeaf{068}$90^0$ and is taken as positive in the northern region and negative in the southern region. Let the longitude $\lambda$ and latitude $\beta$ correspond to the heliocentric position of a celestial body, that is, to the projection onto the celestial sphere of the straight line drawn from the Sun to the body. Let $u$ be the distance of the heliocentric position from the ascending node (called the \emph{argument of latitude}), $i$ the inclination of the orbit, and $\AscendingNode$ the longitude of the ascending node. Then $i$, $u$, $\beta$, and $\lambda-\AscendingNode$ are parts of a right-angled spherical triangle and satisfy the following relations, which can readily be shown to hold without any restriction.
\[
\begin{array}{rl}
\mathrm{I.}&\operatorname{tang}(\lambda-\AscendingNode)=\cos i\operatorname{tang}u\\[4pt]
\mathrm{II.}&\operatorname{tang}\beta=\operatorname{tang}i\sin(\lambda-\AscendingNode)\\[4pt]
\mathrm{III.}&\sin\beta=\sin i\sin u\\[4pt]
\mathrm{IV.}&\cos u=\cos\beta\cos(\lambda-\AscendingNode).
\end{array}
\]
When $i$ and $u$ are given, $\lambda-\AscendingNode$ can be determined from them by equation I, and then $\beta$ by II or III, provided that $\beta$ is not too close to $\pm90^0$. Formula IV may be used, if desired, to check the calculation. Formulas I and IV also show that $\lambda-\AscendingNode$ and $u$ always lie in the same quadrant whenever $i$ is between $0$ and $90^0$. By contrast, $\lambda-\AscendingNode$ and $360^0-u$ lie in the same quadrant whenever $i$ is between $90^0$ and $180^0$, or, in ordinary usage, whenever the motion is retrograde. The ambiguity that remains when $\lambda-\AscendingNode$ is determined from the tangent by formula I is thus resolved automatically.

The following formulas are readily derived by combining the preceding ones.
\[
\begin{array}{rl}
\mathrm{V.}&\sin(u-\lambda+\AscendingNode)=2\sin\tfrac{1}{2}i^2\sin u\cos(\lambda-\AscendingNode)\\[4pt]
\mathrm{VI.}&\sin(u-\lambda+\AscendingNode)=\operatorname{tang}\tfrac{1}{2}i\sin\beta\cos(\lambda-\AscendingNode)\\[4pt]
\mathrm{VII.}&\sin(u-\lambda+\AscendingNode)=\operatorname{tang}\tfrac{1}{2}i\operatorname{tang}\beta\cos u\\[4pt]
\mathrm{VIII.}&\sin(u+\lambda-\AscendingNode)=2\cos\tfrac{1}{2}i^2\sin u\cos(\lambda-\AscendingNode)\\[4pt]
\mathrm{IX.}&\sin(u+\lambda-\AscendingNode)=\operatorname{cotang}\tfrac{1}{2}i\sin\beta\cos(\lambda-\AscendingNode)\\[4pt]
\mathrm{X.}&\sin(u+\lambda-\AscendingNode)=\operatorname{cotang}\tfrac{1}{2}i\operatorname{tang}\beta\cos u.
\end{array}
\]
In ordinary usage, the angle $u-\lambda+\AscendingNode$ whenever $i$ is below $90^0$, or $u+\lambda-\AscendingNode$ whenever $i$ is above $90^0$, is called the \emph{reduction to the ecliptic}. It is the difference between the heliocentric longitude $\lambda$ and the longitude in the orbit, which in that convention is $\AscendingNode\pm u$ (in ours, $\AscendingNode+u$). Whenever
\SourceLeaf{069}the inclination is either small or differs little from $180^0$, this reduction can be treated as a quantity of the second order. In this case it is preferable to compute $\beta$ first by formula III and then $\lambda$ by VII or X, which gives greater precision than using formula I.

If a perpendicular is dropped from the position of the celestial body in space to the plane of the ecliptic, the distance of the point of intersection from the Sun is called the \emph{curtate distance}. Denoting this by $r'$ and the radius vector by $r$, we have
\[
\begin{array}{rl}
\mathrm{XI.}&r'=r\cos\beta.
\end{array}
\]

\par\medskip
\hypertarget{en-native-069-article051}{}\pdfbookmark[2]{51.}{en-article-051}
\begin{center}\textbf{51.}\end{center}
As an example, we shall carry further the calculation begun in Articles 13 and 14, for which the planet Juno supplied the numerical data. We previously found the true anomaly to be $315^0\,1^{\prime}\,23^{\prime\prime}{,}02$ and the logarithm of the radius vector to be $0{,}325\,9877$. Now let $i=13^0\,6^{\prime}\,44^{\prime\prime}{,}10$, with the distance of perihelion from the node $=241^0\,10^{\prime}\,20^{\prime\prime}{,}57$, so that $u=196^0\,11^{\prime}\,43^{\prime\prime}{,}59$. Finally, let $\AscendingNode=171^0\,7^{\prime}\,48^{\prime\prime}{,}73$. This gives
\begin{center}

\end{center}
\noindent The calculation using formulas III and VII would proceed as follows.
\begin{center}
%
\end{center}

\SourceLeaf{070}\hypertarget{en-native-070-article052}{}\pdfbookmark[2]{52.}{en-article-052}
\begin{center}\textbf{52.}\end{center}
Treating $i$ and $u$ as variables, we obtain by differentiating equation III of Article 50
\[
\operatorname{cotang}\beta\,\mathrm{d}\beta=\operatorname{cotang}i\,\mathrm{d}i+\operatorname{cotang}u\,\mathrm{d}u
\]
or
\[
\mathrm{XII.}\quad\mathrm{d}\beta=\sin(\lambda-\AscendingNode)\,\mathrm{d}i+\sin i\cos(\lambda-\AscendingNode)\,\mathrm{d}u.
\]
Similarly, by differentiating equation I we obtain
\[
\mathrm{XIII.}\quad\mathrm{d}(\lambda-\AscendingNode)=-\operatorname{tang}\beta\cos(\lambda-\AscendingNode)\,\mathrm{d}i+\frac{\cos i}{\cos\beta^2}\,\mathrm{d}u.
\]
Finally, differentiating equation XI gives
\[
\mathrm{d}r^{\prime}=\cos\beta\,\mathrm{d}r-r\sin\beta\,\mathrm{d}\beta
\]
or
\[
\begin{aligned}
\mathrm{XIV.}\quad\mathrm{d}r^{\prime}={}&\cos\beta\,\mathrm{d}r-r\sin\beta\sin(\lambda-\AscendingNode)\,\mathrm{d}i\\
&{}-r\sin\beta\sin i\cos(\lambda-\AscendingNode)\,\mathrm{d}u.
\end{aligned}
\]
In this last equation, either the terms in $\mathrm{d}i$ and $\mathrm{d}u$ must be divided by $206265^{\prime\prime}$ or the remaining terms must be multiplied by this number, if the changes in $i$ and $u$ are taken to be expressed in arcseconds.

\par\medskip
\hypertarget{en-native-070-article053}{}\pdfbookmark[2]{53.}{en-article-053}
\begin{center}\textbf{53.}\end{center}
The position of any point in space is most conveniently determined by its distances from three planes that intersect at right angles. Taking the plane of the ecliptic as one of the planes and denoting by $z$ the distance of the celestial body from it, counted as positive on the north side and negative on the south side, we clearly have
\[
z=r'\operatorname{tang}\beta=r\sin\beta=r\sin i\sin u.
\]
The other two planes, which we also assume to pass through the Sun, project great circles onto the celestial sphere. These cut the ecliptic at right angles, so their poles lie on the ecliptic itself and are $90^0$ apart. For either plane, we call the pole on whose side distances are counted as positive the \textit{positive pole}. Let $N$ and $N+90^0$ be the longitudes of the positive poles, and denote the distances from the corresponding planes by $x$ and $y$, respectively. \SourceLeaf{071}It is then easy to see that
\[
\begin{aligned}
x&=r'\cos(\lambda-N)\\
&=r\cos\beta\cos(\lambda-\AscendingNode)\cos(N-\AscendingNode)\\
&\quad+r\cos\beta\sin(\lambda-\AscendingNode)\sin(N-\AscendingNode)\\[.4em]
y&=r'\sin(\lambda-N)\\
&=r\cos\beta\sin(\lambda-\AscendingNode)\cos(N-\AscendingNode)\\
&\quad-r\cos\beta\cos(\lambda-\AscendingNode)\sin(N-\AscendingNode),
\end{aligned}
\]
which become
\[
\begin{aligned}
x&=r\cos(N-\AscendingNode)\cos u+r\cos i\sin(N-\AscendingNode)\sin u\\
y&=r\cos i\cos(N-\AscendingNode)\sin u-r\sin(N-\AscendingNode)\cos u.
\end{aligned}
\]
Thus, if the positive pole of the plane corresponding to $x$ is placed at the ascending node itself, so that $N=\AscendingNode$, we obtain the simplest expressions for the coordinates $x$, $y$, and $z$
\[
\begin{aligned}
x&=r\cos u\\
y&=r\cos i\sin u\\
z&=r\sin i\sin u.
\end{aligned}
\]
If this assumption does not hold, the formulas given above nevertheless take an almost equally convenient form when we introduce four auxiliary quantities $a$, $b$, $A$, and $B$, determined so that\HistoricalNoteEight{Manuscript note, for which see p. 69, line 7:]
\[
\begin{aligned}
-\cos\AscendingNode'&=a\sin A\\
\cos i'\sin\AscendingNode'&=a\cos A\\
-\sin\AscendingNode'&=b\sin B\\
-\cos i'\cos\AscendingNode'&=b\cos B.
\end{aligned}
\]
}
\[
\begin{aligned}
\cos(N-\AscendingNode)&=a\sin A\\
\cos i\sin(N-\AscendingNode)&=a\cos A\\
-\sin(N-\AscendingNode)&=b\sin B\\
\cos i\cos(N-\AscendingNode)&=b\cos B
\end{aligned}
\]
(see Article 14, II). It is then clear that
\[
\begin{aligned}
x&=ra\sin(u+A)\\
y&=rb\sin(u+B)\\
z&=r\sin i\sin u.
\end{aligned}
\]

\par\medskip
\SourceLeaf{072}\pdfbookmark[2]{54.}{en-article-054}
\begin{center}\textbf{54.}\end{center}
The relations of the motion to the ecliptic explained in the preceding articles clearly hold just as well even if any other plane is substituted for the ecliptic, provided the orientation of the orbital plane relative to that plane is known. The terms longitude and latitude must then be dropped. This gives rise to the problem of \textit{deriving the orientation of the orbital plane relative to a new plane from the known orientations of both planes relative to the ecliptic.} Let $n\AscendingNode$, $\AscendingNode\AscendingNode'$, and $n\AscendingNode'$ be arcs of the great circles that the plane of the ecliptic, the orbital plane, and the new plane project onto the celestial sphere (Fig. 2). To specify without ambiguity the inclination of the second circle to the third and the position of the ascending node, one of the two directions along the third circle must be chosen to correspond to the direction on the ecliptic that follows the order of the signs of the zodiac. In our figure let it be the direction from $n$ toward $\AscendingNode'$. Further, of the two hemispheres separated by the circle $n\AscendingNode'$, one must be regarded as corresponding to the northern hemisphere and the other to the southern. The two hemispheres are already distinguished by the rule that the one on the right when one proceeds along the circle in the order of the signs\footnote{That is, on the \textit{inner} surface of the sphere, which our figure represents.} is always regarded as northern. Thus in our figure $\AscendingNode$, $n$, and $\AscendingNode'$ are the ascending nodes of the second circle on the first, the third on the first, and the second on the third, respectively. The inclinations of the second to the first, the third to the first, and the second to the third are $180^0-n\AscendingNode\AscendingNode'$, $\AscendingNode n\AscendingNode'$, and $n\AscendingNode'\AscendingNode$, respectively. Our problem therefore depends on solving a spherical triangle in which the remaining parts are to be found from one side and its adjacent angles. We omit the usual rules given for this case in spherical trigonometry, since they are already well known. It is more convenient to use a different method, based on certain equations that one would seek in vain in our trigonometry books. We shall use the following equations frequently. Let $a$, $b$, and $c$ denote the sides of the spherical triangle and $A$, $B$, and $C$ the respective opposite angles.\HistoricalNoteDouble{Manuscript note:] If two triangles have the two sides $b$ and $c$ in common, then
\[
\begin{aligned}
\mathrm{I.}\quad&\frac{\sin\frac{1}{2}(a'-a)}{\sin\frac{1}{2}(A'-A)}=\frac{\sin b\sin\frac{1}{2}(C'+C)}{\cos\frac{1}{2}(B'-B)}=\frac{\sin c\sin\frac{1}{2}(B'+B)}{\cos\frac{1}{2}(C'-C)}\\[.5em]
\mathrm{II.}\quad&-\frac{\sin\frac{1}{2}(a'+a)}{\sin\frac{1}{2}(A'-A)}=\frac{\sin b\cos\frac{1}{2}(C'+C)}{\sin\frac{1}{2}(B'-B)}=\frac{\sin c\cos\frac{1}{2}(B'+B)}{\sin\frac{1}{2}(C'-C)}\\[.5em]
\mathrm{III.}\quad&-\frac{\sin\frac{1}{2}(a'-a)}{\sin\frac{1}{2}(A'+A)}=\frac{\sin b\sin\frac{1}{2}(C'-C)}{\cos\frac{1}{2}(B'+B)}=\frac{\sin c\sin\frac{1}{2}(B'-B)}{\cos\frac{1}{2}(C'+C)}\\[.5em]
\mathrm{IV.}\quad&\frac{\sin\frac{1}{2}(a'+a)}{\sin\frac{1}{2}(A'+A)}=\frac{\sin b\cos\frac{1}{2}(C'-C)}{\sin\frac{1}{2}(B'+B)}=\frac{\sin c\cos\frac{1}{2}(B'-B)}{\sin\frac{1}{2}(C'+C)}\cdot
\end{aligned}
\]
}
\SourceLeaf{073}
\[
\mathrm{I.}\quad\frac{\sin\frac{1}{2}(b-c)}{\sin\frac{1}{2}a{,}}=\frac{\sin\frac{1}{2}(B-C)}{\cos\frac{1}{2}A}
\]
\[
\mathrm{II.}\quad\frac{\sin\frac{1}{2}(b+c)}{\sin\frac{1}{2}a}=\frac{\cos\frac{1}{2}(B-C)}{\sin\frac{1}{2}A}
\]
\[
\mathrm{III.}\quad\frac{\cos\frac{1}{2}(b-c)}{\cos\frac{1}{2}a}=\frac{\sin\frac{1}{2}(B+C)}{\cos\frac{1}{2}A}
\]
\[
\mathrm{IV.}\quad\frac{\cos\frac{1}{2}(b+c)}{\cos\frac{1}{2}a}=\frac{\cos\frac{1}{2}(B+C)}{\sin\frac{1}{2}A}\cdot
\]
Although for brevity we must omit the proof of these propositions here, anyone can readily verify them for triangles in which neither the sides nor the angles exceed $180^0$. If, however, the spherical triangle is conceived in the greatest generality, with neither its sides nor its angles subject to any limits (which offers many substantial advantages, though it requires some preliminary explanation), cases may arise in which the sign must be changed in all the preceding equations. But the original signs are clearly restored as soon as one of the angles or one of the sides is increased or decreased by $360^0$. The signs as given may therefore always be safely retained, whether the remaining parts are to be determined from a side and its adjacent angles or from an angle and its adjacent sides. For our formulas will always yield either the values sought themselves or values differing from the true ones by $360^0$ and therefore equivalent to them. We reserve a fuller explanation of this matter for another occasion. For now, however, it can readily be verified by rigorous induction, that is, by a complete enumeration of all cases, that the rules we shall base on these formulas, both for solving our problem and on other occasions, hold generally in every case.

\par\medskip
\hypertarget{en-native-073-article055}{}\pdfbookmark[2]{55.}{en-article-055}
\begin{center}\textbf{55.}\end{center}
As above, let us denote the longitude of the ascending node of the orbit on the ecliptic by $\AscendingNode$ and the inclination by $i$. Let the longitude of the ascending node of the new plane on the ecliptic be denoted by $n$ and its inclination by $\varepsilon$. Let the distance of the ascending node of the orbit on the new plane from the ascending node of the new plane on the ecliptic (the arc $n\AscendingNode'$ in Fig. 2) be denoted by $\AscendingNode'$, and the inclination of the orbit to the new plane by $i'$. Finally, let the arc from $\AscendingNode$ to $\AscendingNode'$ in the direction of motion be denoted by $\Delta$. Our spherical triangle then has sides $\AscendingNode-n$, $\AscendingNode'$, and $\Delta$, with opposite angles $i'$, $180^0-i$, and $\varepsilon$. The formulas of the preceding article then give
\SourceLeaf{074}
\[
\sin\tfrac{1}{2}i'\sin\tfrac{1}{2}(\AscendingNode'+\Delta) = \sin\tfrac{1}{2}(\AscendingNode-n)\sin\tfrac{1}{2}(i+\varepsilon)
\]
\[
\sin\tfrac{1}{2}i'\cos\tfrac{1}{2}(\AscendingNode'+\Delta) = \cos\tfrac{1}{2}(\AscendingNode-n)\sin\tfrac{1}{2}(i-\varepsilon)
\]
\[
\cos\tfrac{1}{2}i'\sin\tfrac{1}{2}(\AscendingNode'-\Delta) = \sin\tfrac{1}{2}(\AscendingNode-n)\cos\tfrac{1}{2}(i+\varepsilon)
\]
\[
\cos\tfrac{1}{2}i'\cos\tfrac{1}{2}(\AscendingNode'-\Delta) = \cos\tfrac{1}{2}(\AscendingNode-n)\cos\tfrac{1}{2}(i-\varepsilon).
\]
The first two equations give $\frac{1}{2}(\AscendingNode'+\Delta)$ and
$\sin\frac{1}{2}i'$. The remaining two give $\frac{1}{2}(\AscendingNode'-\Delta)$ and $\cos\frac{1}{2}i'$.
From $\frac{1}{2}(\AscendingNode'+\Delta)$ and $\frac{1}{2}(\AscendingNode'-\Delta)$ we obtain $\AscendingNode'$ and
$\Delta$. From $\sin\frac{1}{2}i'$ or $\cos\frac{1}{2}i'$ we can determine
$i'$ (agreement between the two determinations provides a check on the calculation). The ambiguity of whether to take $\frac{1}{2}(\AscendingNode'+\Delta)$ and
$\frac{1}{2}(\AscendingNode'-\Delta)$ between $0$ and $180^0$ or between $180^0$ and $360^0$
is resolved by choosing them so that both $\sin\frac{1}{2}i'$ and $\cos\frac{1}{2}i'$ are positive,
since by the nature of the problem $i'$ must be less than $180^0$.

\par\Needspace{14\baselineskip}\medskip
\hypertarget{en-native-074-article056}{}\pdfbookmark[2]{56.}{en-article-056}
\begin{center}\textbf{56.}\end{center}
It is worth illustrating the preceding rules with an example. Let $\AscendingNode=172^0\,28^{\prime}\,13^{\prime\prime}{,}7$ and $i=34^0\,38^{\prime}\,1^{\prime\prime}{,}1$. Further, let the new plane be parallel to the equator, so that $n=180^0$. Let the angle $\varepsilon$, the obliquity of the ecliptic, be $=23^0\,27^{\prime}\,55^{\prime\prime}{,}8$. We thus have
\begin{center}

\end{center}
\noindent We therefore obtain $\frac{1}{2}i'=5^0\,51^{\prime}\,56^{\prime\prime}{,}445$, $i'=11^0\,43^{\prime}\,52^{\prime\prime}{,}89$,\hfil\break $\AscendingNode'=338^0\,30^{\prime}\,50^{\prime\prime}{,}44$, $\Delta=-14^0\,52^{\prime}\,12^{\prime\prime}{,}42$. Moreover, the point $n$ on the celestial sphere clearly corresponds- to the autumnal equinox. Thus the distance of the ascending node of the orbit on the equator from the vernal equinox (its \textit{right ascension}) is $158^0\,30^{\prime}\,50^{\prime\prime}{,}44$.

\SourceLeaf{075}To illustrate Article 53 we shall carry this example further and develop formulas for the coordinates relative to three planes passing through the Sun. Let one plane be parallel to the equator and let the positive poles of the other two have right ascensions $0^0$ and $90^0$. Let the distances from these planes be $z$, $x$, and $y$, respectively. If the distances on the celestial sphere from the heliocentric position to the points $\AscendingNode$ and $\AscendingNode'$ are further denoted by $u$ and $u'$, respectively, then $u'=u-\Delta=u+14^0\,52^{\prime}\,12^{\prime\prime}{,}42$, and the quantities represented in Article 53 by $i$, $N-\AscendingNode$, and $u$ are here $i'$, $180^0-\AscendingNode'$, and $u'$. The formulas given there thus yield
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[18em][l]{$\log a\sin A$\hfill .\,.\,.\,.} & $9{,}968\,7197_n$\\[.3em]
\makebox[18em][l]{$\log a\cos A$\hfill .\,.\,.\,.} & $9{,}554\,6380_n$\\[.3em]
\hline
whence $A=$ & $248^0\,55^{\prime}\,22^{\prime\prime}{,}97$\\[.3em]
\makebox[18em][l]{$\log a$\hfill .\,.\,.\,.\,.\,.} & $9{,}998\,7923$
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[18em][l]{$\log b\sin B$\hfill .\,.\,.\,.} & $9{,}563\,8058$\\[.3em]
\makebox[18em][l]{$\log b\cos B$\hfill .\,.\,.\,.} & $9{,}959\,5519_n$\\[.3em]
\hline
whence $B=$ & $158^0\,5^{\prime}\,54^{\prime\prime}{,}97$\\[.3em]
\makebox[18em][l]{$\log b$\hfill .\,.\,.\,.\,.\,.} & $9{,}992\,0848$
\end{tabular}
\end{center}
\noindent We thus have
\[
\begin{aligned}
x&=ar\sin(u'+248^0\,55^{\prime}\,22^{\prime\prime}{,}97)\\
&=ar\sin(u+263^0\,47^{\prime}\,35^{\prime\prime}{,}39)\\[.4em]
y&=br\sin(u'+158\quad5\quad54{,}97)\\
&=br\sin(u+172\quad58\quad7{,}39)\\[.4em]
z&=cr\sin u'\\
&=cr\sin(u+14\quad52\quad12{,}42),
\end{aligned}
\]
where $\log c=\log\sin i'=9{,}308\,1870$.

Another solution to the problem treated here is found in \textsc{von Zach}'s \textit{Monatliche Correspondenz}, vol. IX, p. 385\HistoricalNoteEight{May 1804. Vol. VI, p. 94.]}.

\par\medskip
\hypertarget{en-native-075-article057}{}\pdfbookmark[2]{57.}{en-article-057}
\begin{center}\textbf{57.}\end{center}
The distance of a celestial body from any plane passing through the Sun can thus be reduced to the form $kr\sin(v + K)$, where $v$ denotes the true anomaly, $k$ is the sine of the inclination of the orbit to this plane, and $K$ is the distance of perihelion from the ascending node of the orbit in that plane. Insofar as the orientation of the orbital plane, the position of the line of apsides in it, and the orientation of the reference plane for the distances can be regarded as constant, $k$ and $K$ will also be constant. This method will more often be used, however, in cases that rule out at least the third assumption, even if we neglect the perturbations that always affect the first two to some extent. This happens whenever the distances are referred to the
\SourceLeaf{076}equator or to a plane intersecting the equator at right angles at a given right ascension. The orientation of the equator changes owing to the precession of the equinoxes and also to nutation if we are considering the true position in place of the mean. In this case, therefore, $k$ and $K$ will also be subject to changes, which are of course slow.
These changes can be calculated by differential formulas that are easily derived. For brevity, it will suffice here to give the differential changes in $i'$, $\AscendingNode'$,
$\Delta$ insofar as they depend on changes in $\AscendingNode - n$
and $\varepsilon$.
\[
\mathrm{d}i' = \sin\varepsilon \sin\AscendingNode'\, \mathrm{d}(\AscendingNode - n) - \cos\AscendingNode'\, \mathrm{d}\varepsilon
\]
\[
\mathrm{d}\AscendingNode' = \frac{\sin i \cos\Delta}{\sin i'}\, \mathrm{d}(\AscendingNode - n) + \frac{\sin\AscendingNode'}{\operatorname{tang} i'}\, \mathrm{d}\varepsilon
\]
\[
\mathrm{d}\Delta = \frac{\sin\varepsilon \cos\AscendingNode'}{\sin i'}\, \mathrm{d}(\AscendingNode - n) + \frac{\sin\AscendingNode'}{\sin i'}\, \mathrm{d}\varepsilon.
\]
Moreover, when the sole aim is to calculate several positions of a celestial body with respect to such changing planes over a moderate interval of time, such as one year, it will usually be most convenient to calculate the quantities $a$, $A$, $b$, $B$, $c$, $C$ directly at two epochs bracketing those positions. Their changes for each of the specified times can then be found from these values by simple interpolation.

\par\Needspace{6\baselineskip}\medskip
\hypertarget{en-native-076-article058}{}\pdfbookmark[2]{58.}{en-article-058}
\begin{center}\textbf{58.}\end{center}
Our formulas for the distances from given planes involve $v$ and $r$. Whenever these quantities have to be determined first from the time, some of the operations can be shortened further, appreciably reducing the work. A very simple formula gives the distances directly from the eccentric anomaly in the ellipse, or from the auxiliary quantity $F$ or $u$ in the hyperbola. This entirely dispenses with calculating the true anomaly and the radius vector. The expression $kr\sin(v+K)$ is transformed as follows.

I. \textit{For the ellipse}, retaining the notation of article 8, it becomes
\[
ak\cos\varphi\cos K\sin E+ak\sin K(\cos E-e).
\]
Thus, if we determine $l$, $L$, $\lambda$ by the equations
\[
\begin{aligned}
ak\sin K&=l\sin L\\
ak\cos\varphi\cos K&=l\cos L\\
-eak\sin K&=-el\sin L=\lambda,
\end{aligned}
\]
\SourceLeaf{077}our expression becomes $l\sin(E+L)+\lambda$, where $l$, $L$, $\lambda$ will be constant insofar as $k$, $K$, $e$ can be regarded as constant. Otherwise the remarks in the preceding article apply equally to the calculation of their changes.

As an example, we give the transformation of the expression for $x$ found in article 56, setting the longitude of perihelion $=121^0\,17^{\prime}\,34^{\prime\prime}{,}4$, $\varphi=14^0\,13^{\prime}\,31^{\prime\prime}{,}97$, and $\log a=0{,}442\,3790$. The distance of perihelion from the ascending node in the ecliptic is thus $=308^0\,49^{\prime}\,20^{\prime\prime}{,}7=u-v$. Hence $K=212^0\,36^{\prime}\,56^{\prime\prime}{,}09$. We therefore have
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[13em][l]{$\log ak$\hfill .\,.\,.\,.\,.\,.\,.} & $0{,}441\,1713$\\[.3em]
\makebox[13em][l]{$\log\sin K$\hfill .\,.\,.\,.\,.} & $9{,}731\,5887_n$\\[.3em]
\makebox[13em][l]{$\log ak\cos\varphi$\hfill .\,.\,.} & $0{,}427\,6456$\\[.3em]
\makebox[13em][l]{$\log\cos K$\hfill .\,.\,.\,.\,.} & $9{,}925\,4698_n$
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[13em][l]{$\log l\sin L$\hfill .\,.\,.\,.} & $0{,}172\,7600_n$\\[.3em]
\makebox[13em][l]{$\log l\cos L$\hfill .\,.\,.\,.} & $0{,}353\,1154_n$\\[.3em]
\hline
hence $L=$ & $213^0\,25^{\prime}\,51^{\prime\prime}{,}31$\\[.3em]
\makebox[13em][l]{$\log l$\hfill .\,.\,.\,.\,.\,.\,.\,.} & $0{,}431\,6627$\\[.3em]
\makebox[13em][l]{$\log\lambda$\hfill .\,.\,.\,.\,.\,.\,.\,.} & $9{,}563\,2352$\\[.3em]
$\lambda=$ & $+0{,}365\,7929$
\end{tabular}
\end{center}

II. In the hyperbola, the formula $kr\sin(v+K)$ becomes, by article 21,
\[
\lambda+\mu\operatorname{tang}F+\nu\operatorname{secans}F,
\]
if we set
\[
ebk\sin K=\lambda,\qquad bk\operatorname{tang}\psi\cos K=\mu,\qquad -bk\sin K=\nu;
\]
the same expression can evidently also be reduced to the form $\frac{n\sin(F+N)+\nu}{\cos F}$. If, in place of $F$, we use the auxiliary quantity $u$, the expression $kr\sin(v+K)$ becomes $\alpha+\beta u+\frac{\gamma}{u}$ by article 21, where $\alpha$, $\beta$, $\gamma$ are determined by the formulas
\[
\begin{aligned}
\alpha&=\lambda=ebk\sin K\\
\beta&=\tfrac{1}{2}(\nu+\mu)=-\tfrac{1}{2}ebk\sin(K-\psi)\\
\gamma&=\tfrac{1}{2}(\nu-\mu)=-\tfrac{1}{2}ebk\sin(K+\psi).
\end{aligned}
\]

III. In the parabola, where the true anomaly is derived directly from the time, all that remains is to substitute the value of the radius vector. If we denote the distance at perihelion by $q$, the expression $kr\sin(v+K)$ becomes $=\frac{qk\sin(v+K)}{\cos\tfrac{1}{2}v^2}\mathord{\cdot}$

\par\medskip
\SourceLeaf{078}\pdfbookmark[2]{59.}{en-article-059}
\begin{center}\textbf{59.}\end{center}
The rules for determining distances from planes passing through the Sun can clearly also be applied to the distances of the Earth. Here, however, usually only the simplest cases arise. Let $R$ be the distance of the Earth from the Sun, $L$ the heliocentric longitude of the Earth (which differs by $180^0$ from the geocentric longitude of the Sun), and $X$, $Y$, $Z$ the distances of the Earth from three planes intersecting at right angles at the Sun. We now consider the following cases.

I. If the plane for the distances $Z$ is the ecliptic itself, and the longitudes of the poles of the other planes, from which the distances are $X$, $Y$, are $N$ and $N+90^0$ respectively, then
\[
X=R\cos(L-N),\qquad Y=R\sin(L-N),\qquad Z=0.
\]

II. If the plane for the distances $Z$ is parallel to the equator, and the right ascensions of the poles of the other planes, from which the distances are $X$, $Y$, are $0$ and $90^0$ respectively, we have, with the obliquity of the ecliptic denoted by $\varepsilon$,
\[
X=R\cos L,\qquad Y=R\cos\varepsilon\sin L,\qquad Z=R\sin\varepsilon\sin L.
\]
The distinguished \textsc{de Zach} and \textsc{de Lambre}, editors of the most recent solar tables, have begun to take the latitude of the Sun into account. This quantity, produced by the perturbations of the other planets and the Moon, can scarcely reach one arcsecond. We denote the heliocentric latitude of the Earth, which always agrees in magnitude with the Sun's latitude and has the opposite sign, by $B$. We then have
\[
\begin{array}{@{}l|l@{}}
\text{in case I.}&\text{in case II.}\\[.4em]
X=R\cos B\cos(L-N)&X=R\cos B\cos L\\[.4em]
Y=R\cos B\sin(L-N)&Y=R\cos B\cos\varepsilon\sin L-R\sin B\sin\varepsilon\\[.4em]
Z=R\sin B&Z=R\cos B\sin\varepsilon\sin L+R\sin B\cos\varepsilon.
\end{array}
\]
Here $\cos B$ can always safely be replaced by $1$, and the angle $B$ expressed in parts of the radius can be used for $\sin B$.

The coordinates thus obtained refer to the \textit{center} of the Earth. Let $\xi$, $\eta$, $\zeta$ be the distances of any point on the Earth's \textit{surface} from three planes passing through the Earth's center and parallel to those passing through the Sun. The distances of that point from the \SourceLeaf{079}planes passing through the Sun will clearly be $X+\xi$, $Y+\eta$, $Z+\zeta$. The values of the coordinates $\xi$, $\eta$, $\zeta$ are readily determined in both cases as follows. Let $\rho$ be the radius of the terrestrial globe (or the sine of the mean horizontal parallax of the Sun). Let $\lambda$ be the longitude of the point on the celestial sphere onto which the line drawn from the Earth's center to the point on its surface is projected, $\beta$ its latitude, $\alpha$ its right ascension, and $\delta$ its declination. Then
\[
\begin{array}{@{}l|l@{}}
\text{in case I.}&\text{in case II.}\\[.4em]
\xi=\rho\cos\beta\cos(\lambda-N)&\xi=\rho\cos\delta\cos\alpha\\[.4em]
\eta=\rho\cos\beta\sin(\lambda-N)&\eta=\rho\cos\delta\sin\alpha\\[.4em]
\zeta=\rho\sin\beta&\zeta=\rho\sin\delta.
\end{array}
\]
That point on the celestial sphere clearly coincides with the zenith of the site on the surface if the Earth is treated as a sphere. Its right ascension will therefore agree with the right ascension of the midheaven, or the sidereal time converted into degrees, and its declination with the elevation of the pole. If taking the spheroidal shape of the Earth into account were worth the effort, one would use for $\delta$ the \textit{corrected} elevation of the pole and for $\rho$ the true distance of the site from the Earth's center. Both are obtained by known rules. From $\alpha$ and $\delta$ the longitude and latitude $\lambda$ and $\beta$ are obtained by the known rules that will also be given below. It is also evident that $\lambda$ agrees with the longitude of the \textit{nonagesimal point}, and $90^0-\beta$ with its altitude.

\par\medskip
\hypertarget{en-native-079-article060}{}\pdfbookmark[2]{60.}{en-article-060}
\begin{center}\textbf{60.}\end{center}
Let $x$, $y$, $z$ denote the distances of the celestial body from three planes intersecting at right angles at the Sun, and $X$, $Y$, $Z$ the distances of the Earth (whether of its center or of a point on its surface) from the same planes. Clearly, $x-X$, $y-Y$, $z-Z$ will be the distances of the celestial body from three planes through the Earth parallel to those planes. These distances have the same relation to the distance of the body from the Earth and to its \textit{geocentric position}\footnote{In the broader sense. Strictly speaking, this expression refers to the case in which the line is drawn from the \textit{center} of the Earth.}, that is, the point on the celestial sphere onto which the line drawn from the Earth to the body is projected, as $x$, $y$, $z$ have to its distance from the Sun and its heliocentric position. Let $\Delta$ be the distance of the celestial body from the Earth. Imagine a perpendicular drawn on the celestial \SourceLeaf{080}sphere from the geocentric position to the great circle corresponding to the plane for the distances $z$. Let $a$ be the distance of the point of intersection from the positive pole of the great circle corresponding to the plane for the distances $x$. Finally, let $b$ be the length of the perpendicular, or the distance of the geocentric position from the great circle corresponding to the distances $z$. Then $b$ is the geocentric latitude or declination, according as the plane for the distances $z$ is the ecliptic or the equator. Similarly, $a+N$ is the geocentric longitude or right ascension if $N$ denotes the longitude of the pole of the plane for the distances $x$ in the former case, or its right ascension in the latter. We therefore have
\[
\begin{aligned}
x-X&=\Delta\cos b\cos a\\
y-Y&=\Delta\cos b\sin a\\
z-Z&=\Delta\sin b.
\end{aligned}
\]
The first two equations give $a$ and $\Delta\cos b$. The latter quantity (which must be taken positive), combined with the third equation, gives $b$ and $\Delta$.

\par\Needspace{6\baselineskip}\medskip
\hypertarget{en-native-080-article061}{}\pdfbookmark[2]{61.}{en-article-061}
\begin{center}\textbf{61.}\end{center}
We have given a very simple method for determining the geocentric position of a celestial body with respect to the ecliptic or the equator, with or without the effect of parallax and likewise with or without the effect of nutation. As far as nutation is concerned, the whole difference lies in whether we adopt the mean or the true position of the equator. In the former case we therefore reckon longitudes from the mean equinox, and in the latter from the true equinox. The mean obliquity of the ecliptic must likewise be used in the former case and the true obliquity in the latter. It is clear, moreover, that the more shortcuts are introduced into the calculation of the coordinates, the more preliminary operations must be performed. Thus the advantage of the method explained above, which derives the coordinates directly from the eccentric anomaly, will be most apparent when many geocentric positions have to be determined. When only one position or very few positions are to be calculated, however, it would by no means be worth undertaking the work of calculating so many auxiliary quantities. In such a case it is better to retain the usual method, which derives the true anomaly and the radius vector from the eccentric anomaly. These give the heliocentric position with respect to the ecliptic, from which we obtain the geocentric longitude \SourceLeaf{081}and latitude, and from these, finally, the right ascension and declination. For completeness, we shall also briefly explain the last two operations.

\par\Needspace{6\baselineskip}\medskip
\hypertarget{en-native-081-article062}{}\pdfbookmark[2]{62.}{en-article-062}
\begin{center}\textbf{62.}\end{center}
Let the celestial body have heliocentric longitude $\lambda$ and latitude $\beta$, geocentric longitude $l$ and latitude $b$, and distances $r$ from the Sun and $\Delta$ from the Earth. Finally, let the Earth have heliocentric longitude $L$ and latitude $B$, and distance $R$ from the Sun. Since we do not assume $B=0$, our formulas also apply when the heliocentric positions and the geocentric position are referred to any other plane in place of the ecliptic. We need only drop the names longitude and latitude. Moreover, parallax can be taken into account at once, provided only that the heliocentric position of the Earth is referred directly to a point on its surface in place of its center. Let us further set $r\cos\beta=r'$, $\Delta\cos b=\Delta'$, $R\cos B=R'$. Now refer the positions in space of the celestial body and the Earth to three planes, of which one is the ecliptic and the second and third have their poles at longitudes $N$ and $N+90^0$. The following equations result at once
\[
\begin{gathered}
r'\cos(\lambda-N)-R'\cos(L-N)=\Delta'\cos(l-N)\\
r'\sin(\lambda-N)-R'\sin(L-N)=\Delta'\sin(l-N)\\
r'\operatorname{tang}\beta-R'\operatorname{tang}B=\Delta'\operatorname{tang}b,
\end{gathered}
\]
where the angle $N$ is entirely arbitrary. The first and second equations immediately give $l-N$ and $\Delta'$, from which the third yields $b$. From $b$ and $\Delta'$ we obtain $\Delta$. To make the calculation as convenient as possible, we now choose the arbitrary angle $N$ in the following three ways.

I. Setting $N=L$, we put $\frac{r'}{R'}\sin(\lambda-L)=P$ and $\frac{r'}{R'}\cos(\lambda-L)-1=Q$. We then find $l-L$, $\frac{\Delta'}{R'}$, and $b$ by the formulas
\[
\begin{gathered}
\operatorname{tang}(l-L)=\frac{P}{Q}\\[.5em]
\frac{\Delta'}{R'}=\frac{P}{\sin(l-L)}=\frac{Q}{\cos(l-L)}\\[.5em]
\operatorname{tang}b=\frac{\frac{r'}{R'}\operatorname{tang}\beta-\operatorname{tang}B}{\frac{\Delta'}{R'}}\mathord{\cdot}
\end{gathered}
\]

\SourceLeaf{082}II. Setting $N=\lambda$, we put $\frac{R'}{r'}\sin(\lambda-L)=P$ and $1-\frac{R'}{r'}\cos(\lambda-L)=Q$. We then have
\[
\begin{gathered}
\operatorname{tang}(l-\lambda)=\frac{P}{Q}\\[.5em]
\frac{\Delta'}{r'}=\frac{P}{\sin(l-\lambda)}=\frac{Q}{\cos(l-\lambda)}\\[.5em]
\operatorname{tang}b=\frac{\operatorname{tang}\beta-\frac{R'}{r'}\operatorname{tang}B}{\frac{\Delta'}{r'}}\mathord{\cdot}
\end{gathered}
\]

III. Setting $N=\frac12(\lambda+L)$, we find $l$ and $\Delta'$ by the equations
\[
\begin{gathered}
\operatorname{tang}\{l-\tfrac12(\lambda+L)\}=\frac{r'+R'}{r'-R'}\operatorname{tang}\tfrac12(\lambda-L)\\[.5em]
\Delta'=\frac{(r'+R')\sin\frac12(\lambda-L)}{\sin(l-\frac12(\lambda+L))}=\frac{(r'-R')\cos\frac12(\lambda-L)}{\cos(l-\frac12(\lambda+L))}
\end{gathered}
\]
and then $b$ by the equation given above. The logarithm of the fraction $\frac{r'+R'}{r'-R'}$ is readily calculated by setting $\frac{R'}{r'}=\operatorname{tang}\zeta$, which gives $\frac{r'+R'}{r'-R'}=\operatorname{tang}(45^0+\zeta)$. In this form method III is somewhat shorter than I and II for determining $l$. For the remaining operations, however, we consider I and II preferable to III.

\par\Needspace{6\baselineskip}\medskip
\hypertarget{en-native-082-article063}{}\pdfbookmark[2]{63.}{en-article-063}
\begin{center}\textbf{63.}\end{center}
As an example, we continue the calculation in Article 51 beyond the heliocentric position. Let the heliocentric longitude of the Earth corresponding to that position be $24^0\,19^{\prime}\,49^{\prime\prime}{,}05=L$, and let $\log R=9{,}998\,0979$. We set the latitude $B$ $=0$. We therefore have $\lambda-L=-17^0\,24^{\prime}\,20^{\prime\prime}{,}07$, $\log R'=\log R$, so by Method II we obtain
\begin{center}

\end{center}
\SourceLeaf{083}\noindent By Method III, $\log\operatorname{tang}\zeta=9{,}672\,9813$ gives $\zeta=25^0\,13^{\prime}\,6^{\prime\prime}{,}31$, and hence
\begin{center}
%
\right\}
\quad\text{hence }l=352^0\,34^{\prime}\,22^{\prime\prime}{,}225
\]

\par\Needspace{6\baselineskip}\medskip
\hypertarget{en-native-083-article064}{}\pdfbookmark[2]{64.}{en-article-064}
\begin{center}\textbf{64.}\end{center}
We add the following observations on the problem of Article 62.

I. If in the second equation given there we set $N=\lambda$, $N=L$, $N=l$, we obtain $R'\sin(\lambda-L)=\Delta'\sin(l-\lambda)$, $r'\sin(\lambda-L)=\Delta'\sin(l-L)$, $r'\sin(l-\lambda)=R'\sin(l-L)$. The first or the second equation is convenient for checking the calculation when Method I or II of Article 62 has been used. In our example we thus have
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[13em][l]{$\log\sin(\lambda-L)$\hfill .\,.\,.} & $9{,}475\,8653_n$\\[.3em]
\makebox[13em][l]{$\log\frac{\Delta'}{r'}$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.} & $9{,}754\,6117$\\[.3em]
\hline
& $9{,}721\,2536_n$\\[.3em]
\makebox[13em][l]{$\log\sin(l-L)$\hfill .\,.\,.} & $9{,}721\,2536_n$
\end{tabular}
\end{center}
\begin{center}
$l-L=-31^0\,45^{\prime}\,26^{\prime\prime}{,}82$
\end{center}

II. The Sun and the two points in the plane of the ecliptic that are the projections of the positions of the celestial body and the Earth form a plane triangle with sides $\Delta'$, $R'$, $r'$ and opposite angles either $\lambda-L$, $l-\lambda$, $180^0-l+L$, or $L-\lambda$, $\lambda-l$, $180^0-L+l$. The relations given in I follow directly from this principle.

III. The Sun, the true position of the celestial body in space, and the true position of the Earth form another triangle, whose sides are $\Delta$, $R$, $r$. If we denote the respective opposite angles by $S$, $T$, $180^0-S-T$, we have $\frac{\sin S}{\Delta}=\frac{\sin T}{R}=\frac{\sin(S+T)}{r}\cdot$ The plane of this triangle traces a great circle on the celestial sphere. The heliocentric position of the Earth, the heliocentric position of the celestial body, and its geocentric position lie on this circle in such a way that the distances of the second from the first, the third from the second, and the third from the first, reckoned in the same direction, are respectively $S$, $T$, $S+T$.

\SourceLeaf{084}IV. The following differential equations follow either from the known differential variations of the parts of a plane triangle or just as easily from the formulas of Article 62.
\[
\mathrm{d}l=\frac{r'\cos(\lambda-l)}{\Delta'}\,\mathrm{d}\lambda+\frac{\sin(\lambda-l)}{\Delta'}\,\mathrm{d}r'
\]
\[
\mathrm{d}\Delta'=-r'\sin(\lambda-l)\,\mathrm{d}\lambda+\cos(\lambda-l)\,\mathrm{d}r'
\]
\[
\begin{aligned}
\mathrm{d}b={}&\frac{r'\cos b\sin b\sin(\lambda-l)}{\Delta'}\,\mathrm{d}\lambda
+\frac{r'\cos b^2}{\Delta'\cos\beta^2}\,\mathrm{d}\beta\\
&+\frac{\cos b^2}{\Delta'}(\operatorname{tang}\beta-\cos(\lambda-l)\operatorname{tang}b)\,\mathrm{d}r',
\end{aligned}
\]
\noindent Here, if the changes in the angles are expressed in arcseconds, the terms containing $\mathrm{d}r'$, $\mathrm{d}\Delta'$ must be multiplied by $206265^{\prime\prime}$, or the remaining terms divided by $206265^{\prime\prime}$.

V. The inverse problem of determining the heliocentric position from the geocentric one is entirely analogous to the problem developed above, so it would be superfluous to dwell on it further. All the formulas of Article 62 also apply to that problem, provided we interchange all the quantities relating to the heliocentric position of the celestial body with their counterparts for the geocentric position and substitute, for $L$, $B$ respectively, $L+180^0$, $-B$, or equivalently take the geocentric position of the Sun in place of the heliocentric position of the Earth.

\par\Needspace{6\baselineskip}\medskip
\hypertarget{en-native-084-article065}{}\pdfbookmark[2]{65.}{en-article-065}
\begin{center}\textbf{65.}\end{center}
When only a very few geocentric positions are to be determined from given elements, it is scarcely worth using all the devices described above that allow us to pass directly from the eccentric anomaly to geocentric longitude and latitude, or even to right ascension and declination. The resulting savings would be swallowed up by the number of auxiliary quantities that must first be calculated. Yet combining the reduction to the ecliptic with the calculation of geocentric longitude and latitude will always yield an appreciable saving. For if the ecliptic itself is taken as the plane for coordinate $z$, and the poles of the planes for coordinates $x$, $y$ are placed at longitudes $\AscendingNode$, $90^0+\AscendingNode$, the coordinates are very easily determined without the need for any auxiliary quantities. In fact, we have
\SourceLeaf{085}
\[

\]
\Needspace{12\baselineskip}
\noindent Whenever $B=0$, we have $R'=R$, $Z=0$. Using these formulas, we work out our example with the following numbers, starting from $L-\AscendingNode=213^0\,12^{\prime}\,0^{\prime\prime}{,}32$
\begin{center}
%
\end{center}

\par\Needspace{6\baselineskip}\medskip
\hypertarget{en-native-085-article066}{}\pdfbookmark[2]{66.}{en-article-066}
\begin{center}\textbf{66.}\end{center}
From the longitude and latitude of any point on the celestial sphere we derive its right ascension and declination by solving the spherical triangle formed by that point and the north poles of the ecliptic and equator. Let $\varepsilon$ be the obliquity of the ecliptic, $l$ the longitude, $b$ the latitude, $\alpha$ the right ascension, and $\delta$ the declination. The sides of the triangle will be $\varepsilon$, $90^0-b$, $90^0-\delta$. We may take $90^0+\alpha$, $90^0-l$ as the angles opposite the second and third sides (provided we take the notion of a spherical triangle in its full generality). We shall set the third angle, opposite side $\varepsilon$, $=90^0-E$. By the formulas of Article 54 we then have
\SourceLeaf{086}
\[
\begin{aligned}
\sin(45^0-\tfrac12\delta)\sin\tfrac12(E+\alpha)&=\sin(45^0+\tfrac12 l)\sin(45^0-\tfrac12(\varepsilon+b))\\[.5em]
\sin(45^0-\tfrac12\delta)\cos\tfrac12(E+\alpha)&=\cos(45^0+\tfrac12 l)\cos(45^0-\tfrac12(\varepsilon-b))\\[.5em]
\cos(45^0-\tfrac12\delta)\sin\tfrac12(E-\alpha)&=\cos(45^0+\tfrac12 l)\sin(45^0-\tfrac12(\varepsilon-b))\\[.5em]
\cos(45^0-\tfrac12\delta)\cos\tfrac12(E-\alpha)&=\sin(45^0+\tfrac12 l)\cos(45^0-\tfrac12(\varepsilon+b)).
\end{aligned}
\]
\noindent The first two equations give $\tfrac12(E+\alpha)$ and $\sin(45^0-\tfrac12\delta)$. The last two give $\tfrac12(E-\alpha)$ and $\cos(45^0-\tfrac12\delta)$. From $\tfrac12(E+\alpha)$ and $\tfrac12(E-\alpha)$ we obtain $\alpha$ along with $E$. Either $\sin(45^0-\tfrac12\delta)$ or $\cos(45^0-\tfrac12\delta)$ gives $45^0-\tfrac12\delta$ and hence $\delta$, and the agreement of the two results serves to check the calculation. Determining the angles $\tfrac12(E+\alpha)$, $\tfrac12(E-\alpha)$ from their tangents is free of ambiguity, since both the sine and the cosine of the angle $45^0-\tfrac12\delta$ must come out positive.

The differential changes in $\alpha$, $\delta$ are found from the changes in $l$, $b$ by known principles as follows.
\[
\begin{aligned}
\mathrm{d}\alpha&=\frac{\sin E\cos b}{\cos\delta}\,\mathrm{d}l-\frac{\cos E}{\cos\delta}\,\mathrm{d}b\\[.6em]
\mathrm{d}\delta&=\cos E\cos b\,\mathrm{d}l+\sin E\,\mathrm{d}b.
\end{aligned}
\]

\par\medskip
\hypertarget{en-native-086-article067}{}\pdfbookmark[2]{67.}{en-article-067}
\begin{center}\textbf{67.}\end{center}
Another method for solving the problem of the preceding article is derived from the equations\HistoricalNoteEight{Manuscript note:]
\[
\begin{aligned}
\sin\alpha\cos\delta&=-\sin\varepsilon\sin b+\cos\varepsilon\cos b\sin l\\[.35em]
\cos\alpha\cos\delta&=\cos b\cos l\\[.35em]
\sin\delta&=\cos\varepsilon\sin b+\sin\varepsilon\cos b\sin l.
\end{aligned}
\]
}
\[
\begin{aligned}
\cos\varepsilon\sin l&=\sin\varepsilon\operatorname{tang}b+\cos l\operatorname{tang}\alpha\\[.4em]
\sin\delta&=\cos\varepsilon\sin b+\sin\varepsilon\cos b\sin l\\[.4em]
\cos b\cos l&=\cos\alpha\cos\delta
\end{aligned}
\]
Let the auxiliary angle $\theta$ be determined by the equation
\[
\operatorname{tang}\theta=\frac{\operatorname{tang}b}{\sin l},
\]
and we have
\[
\begin{aligned}
\operatorname{tang}\alpha&=\frac{\cos(\varepsilon+\theta)\operatorname{tang}l}{\cos\theta}\\[.6em]
\operatorname{tang}\delta&=\sin\alpha\operatorname{tang}(\varepsilon+\theta),
\end{aligned}
\]
\SourceLeaf{087}To check the calculation, we may add to these equations
\[
\cos\delta=\frac{\cos b\cos l}{\cos\alpha}\quad\text{or}\quad
\cos\delta=\frac{\cos(\varepsilon+\theta)\cos b\sin l}{\cos\theta\sin\alpha}\cdot
\]
The ambiguity in determining $\alpha$ by the second equation is removed by the fact that $\cos\alpha$ and $\cos l$ must have the same sign.

This method is less convenient if, in addition to $\alpha$ and $\delta$, we also need $E$. The most convenient formula for determining this angle is then $\cos E=\frac{\sin\varepsilon\cos\alpha}{\cos b}=\frac{\sin\varepsilon\cos l}{\cos\delta}\cdot$ But this formula cannot give $E$ accurately whenever $\pm\cos E$ differs little from unity. It also leaves it ambiguous whether $E$ is to be taken between $0$ and $180^0$ or between $180^0$ and $360^0$. The first drawback is seldom of any consequence, especially since the utmost precision in the value of $E$ is unnecessary for calculating the differential ratios. The ambiguity, however, is easily removed by the equation $\cos b\cos\delta\sin E=\cos\varepsilon-\sin b\sin\delta$, which shows that $E$ must be taken between $0$ and $180^0$ or between $180^0$ and $360^0$ according as $\cos\varepsilon$ is greater or less than $\sin b\sin\delta$. Clearly we need not even make this check whenever either of the angles $b$, $\delta$ does not exceed the limit $66^0\,32'$, for then $\sin E$ will always be positive. The same equation can also be used in the case indicated above to determine $E$ more accurately if it seems worth the trouble.

\par\Needspace{6\baselineskip}\medskip
\hypertarget{en-native-087-article068}{}\pdfbookmark[2]{68.}{en-article-068}
\begin{center}\textbf{68.}\end{center}
The solution of the inverse problem, namely the determination of longitude and latitude from right ascension and declination, is based on the same spherical triangle. The formulas given above are thus adapted to this purpose simply by interchanging $b$ with $\delta$ and $l$ with $-\alpha$. Since these formulas are frequently used, it is worth giving them here as well.

By the method of Article 66 we have
\[
\begin{aligned}
\sin(45^0-\tfrac12 b)\sin\tfrac12(E-l)&=\cos(45^0+\tfrac12\alpha)\sin(45^0-\tfrac12(\varepsilon+\delta))\\[.5em]
\sin(45^0-\tfrac12 b)\cos\tfrac12(E-l)&=\sin(45^0+\tfrac12\alpha)\cos(45^0-\tfrac12(\varepsilon-\delta))\\[.5em]
\cos(45^0-\tfrac12 b)\sin\tfrac12(E+l)&=\sin(45^0+\tfrac12\alpha)\sin(45^0-\tfrac12(\varepsilon-\delta))\\[.5em]
\cos(45^0-\tfrac12 b)\cos\tfrac12(E+l)&=\cos(45^0+\tfrac12\alpha)\cos(45^0-\tfrac12(\varepsilon+\delta)).
\end{aligned}
\]

Following the other method of Article 67, we determine the \SourceLeaf{088}auxiliary angle $\zeta$ by the equation
\[
\operatorname{tang}\zeta=\frac{\operatorname{tang}\delta}{\sin\alpha},
\]
\noindent and obtain
\[
\begin{aligned}
\operatorname{tang}l&=\frac{\cos(\zeta-\varepsilon)\operatorname{tang}\alpha}{\cos\zeta}\\[.5em]
\operatorname{tang}b&=\sin l\operatorname{tang}(\zeta-\varepsilon).
\end{aligned}
\]
\noindent To check the calculation we may add
\[
\cos b=\frac{\cos\delta\cos\alpha}{\cos l}=\frac{\cos(\zeta-\varepsilon)\cos\delta\sin\alpha}{\cos\zeta\sin l}\cdot
\]
\noindent To determine $E$ we use the following equations, as in the preceding article.
\[
\begin{aligned}
\cos E&=\frac{\sin\varepsilon\cos\alpha}{\cos b}=\frac{\sin\varepsilon\cos l}{\cos\delta}\\[.5em]
\cos b\cos\delta\sin E&=\cos\varepsilon-\sin b\sin\delta.
\end{aligned}
\]

The differential changes in $l$, $b$ are given by the following formulas.
\[
\begin{aligned}
\mathrm{d}l&=\frac{\sin E\cos\delta}{\cos b}\,\mathrm{d}\alpha+\frac{\cos E}{\cos b}\,\mathrm{d}\delta\\[.5em]
\mathrm{d}b&=-\cos E\cos\delta\,\mathrm{d}\alpha+\sin E\,\mathrm{d}\delta.
\end{aligned}
\]

\par\Needspace{6\baselineskip}\medskip
\hypertarget{en-native-088-article069}{}\pdfbookmark[2]{69.}{en-article-069}
\begin{center}\textbf{69.}\end{center}
As an example, we calculate the longitude and latitude from the right ascension $355^0\,43'\,45''{,}30=\alpha$, the declination $-8^0\,47'\,25''=\delta$, and the obliquity of the ecliptic $23^0\,27'\,59''{,}26=\varepsilon$. Thus $45^0+\tfrac12\alpha=222^0\,51'\,52''{,}65$, $45^0-\tfrac12(\varepsilon+\delta)=37^0\,39'\,42''{,}87$, $45^0-\tfrac12(\varepsilon-\delta)=28^0\,52'\,17''{,}87$, giving
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[21em][l]{$\log\cos(45^0+\tfrac12\alpha)$\hfill .\,.\,.\,.\,.\,.\,.} & $9{,}865\,0820_n$\\[.3em]
\makebox[21em][l]{$\log\sin(45^0-\tfrac12(\varepsilon+\delta))$\hfill .\,.\,.} & $9{,}786\,0418$\\[.3em]
\makebox[21em][l]{$\log\cos(45^0-\tfrac12(\varepsilon+\delta))$\hfill .\,.\,.} & $9{,}898\,5222$\\[.3em]
\makebox[21em][l]{$\log\sin(45^0+\tfrac12\alpha)$\hfill .\,.\,.\,.\,.\,.\,.} & $9{,}832\,6803_n$\\[.3em]
\makebox[21em][l]{$\log\sin(45^0-\tfrac12(\varepsilon-\delta))$\hfill .\,.\,.} & $9{,}683\,8112$\\[.3em]
\makebox[21em][l]{$\log\cos(45^0-\tfrac12(\varepsilon-\delta))$\hfill .\,.\,.} & $9{,}942\,3572$\\[.3em]
\hline
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[24em][l]{$\log\sin(45^0-\tfrac12 b)\sin\tfrac12(E-l)$\hfill .\,.\,.} & $9{,}651\,1238_n$\\[.3em]
\makebox[24em][l]{$\log\sin(45^0-\tfrac12 b)\cos\tfrac12(E-l)$\hfill .\,.\,.} & $9{,}775\,0375_n$\\[.3em]
\end{tabular}
\end{center}
\noindent from which we obtain $\tfrac12(E-l)=216^0\,56'\,5''{,}39$ and $\log\sin(45^0-\tfrac12 b)=9{,}872\,3171$.
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[24em][l]{$\log\cos(45^0-\tfrac12 b)\sin\tfrac12(E+l)$\hfill .\,.\,.} & $9{,}516\,4915_n$\\[.3em]
\makebox[24em][l]{$\log\cos(45^0-\tfrac12 b)\cos\tfrac12(E+l)$\hfill .\,.\,.} & $9{,}763\,6042_n$\\[.3em]
\end{tabular}
\end{center}
\noindent from which we obtain $\tfrac12(E+l)=\grave{2}09^0\,30'\,49''{,}94$ and $\log\cos(45^0-\tfrac12 b)=9{,}823\,9669$.

\SourceLeaf{089}We thus obtain $E=426^0\,26'\,55''{,}33$, $l=-7^0\,25'\,15''{,}45$, or equivalently $E=66^0\,26'\,55''{,}33$, $l=352^0\,34'\,44''{,}55$. For the angle $45^0-\tfrac12 b$ we obtain $48^0\,10'\,58''{,}11$ from the logarithm of the sine, $48^0\,10'\,58''{,}17$ from the logarithm of the cosine, and $48^0\,10'\,58''{,}14$ from the tangent, whose logarithm is the difference of the other two logarithms. Hence $b=-6^0\,21'\,56''{,}28$.

With the other method the calculation proceeds as follows.
\begin{center}

\end{center}
\noindent We have two ways to calculate the angle $E$.
\begin{center}
%
\end{center}
\noindent Hence $E=66^0\,26'\,55''{,}35$.

\par\Needspace{6\baselineskip}\medskip
\hypertarget{en-native-089-article070}{}\pdfbookmark[2]{70.}{en-article-070}
\begin{center}\textbf{70.}\end{center}
To cover all that is needed for calculating geocentric positions, we must still add a few remarks on \emph{parallax} and \emph{aberration}. We have already described a method above by which the position affected by parallax, that is, the position corresponding to any point on the Earth's surface, can be determined directly and very easily. Since, however, in the usual method given in Article 62 and the following articles, the geocentric position is ordinarily referred to the center of the Earth, in which case it is said to be free from parallax, we must add a special method for determining parallax, the difference between the two positions.

\SourceLeaf{090}Let the geocentric longitude and latitude of a celestial body with respect to the center of the Earth be $\lambda$, $\beta$, and with respect to any point on the Earth's surface be $l$, $b$. Let the body's distance from the Earth's center be $r$ and from the point on the surface be $\Delta$. Finally, let the longitude $L$ and latitude $B$ on the celestial sphere correspond to the zenith of this point, and denote the Earth's radius by $R$. It is already evident that all the equations of Article 62 apply here as well. They can be considerably simplified, however, since $R$ here represents a quantity that is almost vanishingly small compared with $r$ and $\Delta$. Clearly the same equations also hold if $\lambda$, $l$, $L$ represent right ascensions in place of longitudes, and $\beta$, $b$, $B$ declinations in place of latitudes. In this case $l-\lambda$, $b-\beta$ are the parallaxes in right ascension and declination, while in the former case they are the parallaxes in longitude and latitude. If $R$ is now treated as a quantity of the first order, then $l-\lambda$, $b-\beta$, $\Delta-r$ are of the same order. Neglecting higher orders, we readily obtain the following from the formulas of Article 62.
\[
\begin{aligned}
\mathrm{I.}\quad l-\lambda&=\frac{R\cos B\sin(\lambda-L)}{r\cos\beta}\\[.5em]
\mathrm{II.}\quad b-\beta&=\frac{R\cos B\cos\beta}{r}\{\operatorname{tang}\beta\cos(\lambda-L)-\operatorname{tang}B\}\\[.5em]
\mathrm{III.}\quad \Delta-r&=-R\cos B\sin\beta\{\operatorname{cotang}\beta\cos(\lambda-L)+\operatorname{tang}B\}.
\end{aligned}
\]
\noindent Taking the auxiliary angle $\theta$ so that $\operatorname{tang}\theta=\dfrac{\operatorname{tang}B}{\cos(\lambda-L)}$, we obtain the following forms of equations II and III.
\[
\begin{aligned}
\mathrm{II.}\quad b-\beta&=\frac{R\cos B\cos(\lambda-L)\sin(\beta-\theta)}{r\cos\theta}=\frac{R\sin B\sin(\beta-\theta)}{r\sin\theta}\\[.5em]
\mathrm{III.}\quad \Delta-r&=-\frac{R\cos B\cos(\lambda-L)\cos(\beta-\theta)}{\cos\theta}=-\frac{R\sin B\cos(\beta-\theta)}{\sin\theta}\,\cdot
\end{aligned}
\]
\noindent To obtain $l-\lambda$ and $b-\beta$ in arcseconds in I and II, we evidently take $R$ to be the mean solar parallax expressed in arcseconds. In III we take $R$ to be the same parallax divided by $206265''$. Finally, whenever the inverse problem calls for determining the position free from parallax from the position affected by it, we may use in place of $r$, $\lambda$, $\beta$ the quantities $\Delta$, $l$, $b$ without loss of precision in the values of the parallaxes.

\emph{Example.} Let the right ascension of the Sun for the center of the Earth be $220^0\,46'\,44''{,}65=\lambda$, its declination $-15^0\,49'\,43''{,}94=\beta$, and its distance $0{,}9904311=r$. At a site on the Earth's surface, let the sidereal time expressed in degrees be $78^0\,20'\,38''=L$, the \SourceLeaf{091}elevation of the pole at the site $45^0\,27'\,57''=B$, and the mean solar parallax $8''{,}6=R$. The problem is to find the position of the Sun as seen from the site and its distance from that site.
\begin{center}

\end{center}

\par\Needspace{6\baselineskip}\medskip
\hypertarget{en-native-091-article071}{}\pdfbookmark[2]{71.}{en-article-071}
\begin{center}\textbf{71.}\end{center}
The aberration of the fixed stars, and also that part of the aberration of planets and comets which is due solely to the Earth's motion, arises because the \emph{tube} moves with the Earth as a whole while a ray of light traverses its optical axis. The observed position of a celestial body (also called its apparent position or its position affected by aberration) is determined by the orientation of the optical axis of a telescope placed so that the light ray issuing from the body reaches both ends of that axis along its path. This orientation differs from the true orientation of the light ray in space. Let us distinguish the two instants $t$ and $t'$ at which the ray reaches the front end (the center of the objective lens) and the rear end (the focus of the objective lens), respectively. Let the positions of these ends in space be $a$ and $b$ at the first instant and $a'$ and $b'$ at the second. Clearly the straight line $ab'$ gives the true orientation of the ray in space, whereas the straight line $ab$ or $a'b'$ corresponds to the apparent position (the two lines may be regarded as parallel). It is also readily \SourceLeaf{092}seen that the apparent position does not depend on the length of the tube. The difference in orientation between the straight lines $b'a$ and $ba$ is the aberration that occurs for fixed stars. We pass over the method of calculating it here, taking it as known. For wandering stars, however, this difference is still short of the full aberration. The planet itself changes position while the ray it emitted travels to the Earth, so the orientation of that ray does not correspond to the true geocentric position at the time of observation. Suppose that the light ray entering the tube at time $t$ left the planet at time $T$. Let the planet's position in space at time $T$ be denoted by $P$ and at time $t$ by $p$. Finally, let $A$ be the position of the front end of the tube's axis at time $T$. The following is then clear.
\par $1^{\mathrm{o}}$ The straight line $AP$ gives the true position of the planet at time $T$.
\par $2^{\mathrm{o}}$ The straight line $ap$ gives the true position at time $t$.
\par $3^{\mathrm{o}}$ The straight line $ba$ or $b'a'$ gives the apparent position at time $t$ or $t'$ (the difference between the times may be regarded as infinitely small).
\par $4^{\mathrm{o}}$ The straight line $b'a$ gives the same apparent position freed from the aberration of the fixed stars.

Now the points $P$, $a$, and $b'$ lie on a straight line, and the segments $Pa$ and $ab'$ are proportional to the time intervals $t-T$ and $t'-t$, since light travels at a uniform speed. Owing to the immense speed of light, the interval $t'-T$ is always very small. During it the Earth's motion may be assumed to be along a straight line at a uniform speed. Thus $A$, $a$, and $a'$ also lie on a straight line, and the segments $Aa$ and $aa'$ are likewise proportional to the intervals $t-T$ and $t'-t$. It follows readily that the straight lines $AP$ and $b'a'$ are parallel, and hence that the first and third positions are identical.

The time $t-T$ is the product of the distance $Pa$ and $493^{\mathrm{s}}$, the time light takes to traverse the mean distance of the Earth from the Sun, which we adopted as the unit of distance. In this calculation the distance $Pa$ may also be replaced by $PA$ or $pa$, since the difference can be of no consequence.

From these principles follow three methods of determining the apparent position of a planet or comet for any time $t$. Different circumstances favor different methods.

I. Subtract from the given time the time light takes to travel from the planet to the Earth. This gives the reduced time $T$, for which the true position computed in the usual way will be identical to the apparent position for $t$. To compute the \SourceLeaf{093}time reduction $t-T$, we must know the distance from the Earth. Convenient means of finding it will usually be available, for example from an ephemeris, even one calculated only roughly. Otherwise, a preliminary calculation of the true distance for time $t$ in the usual way, dispensing with excessive precision, will suffice.

II. Compute the true position and the distance for the given time $t$, then derive the time reduction $t-T$ from the distance, and from this, with the aid of the daily motion (in longitude and latitude or in right ascension and declination), reduce the true position to time $T$.

III. Compute the heliocentric position of the Earth for time $t$ and the heliocentric position of the planet for time $T$. Then combine the two in the usual way to obtain the geocentric position of the planet. Adding the aberration of the fixed stars (found by the known method or taken from tables) gives the required apparent position.

The second method, which is commonly used, has the advantage over the others that determining the distance never requires a double calculation. Its disadvantage is that it can be used only if several neighboring positions are calculated or are already known from observations. Otherwise the daily motion could not be taken as given.

The disadvantage of the first and third methods disappears entirely whenever several neighboring positions are to be calculated. Once the distances for some of them are known, the immediately succeeding distances can be inferred very conveniently and with sufficient precision by the usual means. If the distance is known, the first method will generally be preferable to the third because it has no need of the aberration of the fixed stars. If we must resort to a double calculation, the third method has the advantage that at least the Earth's position is retained in the second calculation.

The requirements for the inverse problem now suggest themselves, for example when the true position is to be derived from the apparent position. In method I you leave the position itself unchanged, but convert the time $t$, to which the given position corresponds as an apparent position, to the reduced time $T$, to which the same position will correspond as a true position. In method II you retain the time $t$ and add to the given position the motion during the interval $t-T$, as if reducing the position to time $t+(t-T)$. In method III, after freeing the given position from the aberration of the fixed stars, you \SourceLeaf{094}regard it as the true position for time $T$. The true position of the Earth corresponding to time $t$ must be retained as if it belonged to the reduced time. The usefulness of the third method will become clearer in Book Two.

For completeness, we note that the position of the Sun is affected by aberration just as the position of a planet is. Since both the distance from the Earth and the daily motion are nearly constant, the aberration itself always takes an almost constant value equal to the mean motion of the Sun in $493^{\mathrm{s}}$, hence $=20''{,}25$. Subtract this quantity from the true longitude to obtain the apparent longitude. The exact value of the aberration is proportional to the product of the distance and the daily motion, or equivalently inversely proportional to the distance. Hence this mean value would have to be decreased at apogee by $0''{,}34$ and increased at perigee by the same amount. Our solar tables already include the constant aberration $-20''{,}25$. To obtain the true longitude one must add $20''{,}25$ to the tabulated longitude.

\par\Needspace{6\baselineskip}\medskip
\hypertarget{en-native-094-article072}{}\pdfbookmark[2]{72.}{en-article-072}
\begin{center}\textbf{72.}\end{center}
Several problems that frequently arise in determining the orbits of planets and comets will conclude this section. First we return to parallax. We showed how to remove it from the observed position in Article 70. Such a reduction to the center of the Earth presupposes that the distance of the planet from the Earth is known at least approximately, and is impossible whenever the orbit of the observed planet is still entirely unknown. Even in this case, however, we can at least attain the same end for which the reduction to the center of the Earth is undertaken. When this center lies, or is assumed to lie, in the plane of the ecliptic, several formulas become simpler and neater than if the observation were referred to a point outside the plane of the ecliptic. In this respect, then, it makes no difference whether the observation is reduced to the center of the Earth or to any other point in the plane of the ecliptic. Now if we choose for this purpose the intersection of the plane of the ecliptic with the straight line drawn from the planet to the actual place of observation, it is evident that the observation itself requires no reduction at all, since the planet is seen in the same way from every point of that line\footnote{If the utmost precision were wanted, we would have to add to or subtract from the given time the interval it takes light to travel from the actual place of observation to the fictitious one, or from the latter to the former, when dealing with positions affected by aberration. This difference can scarcely be of any consequence unless the latitude is very small.}. We may therefore \SourceLeaf{095}use this point as a fictitious place of observation in place of the actual one. We determine the location of that point as follows.

Let the longitude, latitude, and distance of the celestial body be $\lambda$, $\beta$, and $\Delta$, all referred to the actual place of observation on the surface of the Earth, whose zenith has longitude $l$ and latitude $b$. Let $\pi$ be the radius of the Earth, $L$ the heliocentric longitude of the Earth's center, $B$ its latitude, and $R$ its distance from the Sun. Finally, let $L'$ be the heliocentric longitude of the fictitious place, $R'$ its distance from the Sun, and $\Delta+\delta$ its distance from the celestial body. The following equations, in which $N$ denotes an arbitrary angle, are then readily derived.
\[
\begin{aligned}
R'\cos(L'-N)+\delta\cos\beta\cos(\lambda-N)
  &=R\cos B\cos(L-N)\\
  &\quad+\pi\cos b\cos(l-N)\\
R'\sin(L'-N)+\delta\cos\beta\sin(\lambda-N)
  &=R\cos B\sin(L-N)\\
  &\quad+\pi\cos b\sin(l-N)\\
\delta\sin\beta&=R\sin B+\pi\sin b.
\end{aligned}
\]
Thus, setting
\[
\begin{aligned}
\mathrm{I.}\qquad &(R\sin B+\pi\sin b)\operatorname{cotang}\beta=\mu,
\end{aligned}
\]
we have
\[
\begin{aligned}
\mathrm{II.}\qquad R'\cos(L'-N)&=R\cos B\cos(L-N)\\
 &\quad+\pi\cos b\cos(l-N)-\mu\cos(\lambda-N)\\
\mathrm{III.}\qquad R'\sin(L'-N)&=R\cos B\sin(L-N)\\
 &\quad+\pi\cos b\sin(l-N)-\mu\sin(\lambda-N)\\
\mathrm{IV.}\qquad \delta&=\frac{\mu}{\cos\beta}\mathpunct{\cdot}
\end{aligned}
\]

Equations II and III determine $R'$ and $L'$, and IV determines the interval (in seconds $=493\delta$) to be added to the time of observation.

These equations are exact and general. They can also be used when the equator is substituted for the plane of the ecliptic and $L$, $L'$, $l$, and $\lambda$ denote right ascensions, and $B$, $b$, and $\beta$ declinations. In the case chiefly of interest here, namely when the fictitious place is to lie in the ecliptic, the smallness of $B$, $\pi$, and $L'-L$ allows us to simplify the preceding formulas somewhat further. We can take for $\pi$ the mean solar parallax, $B$ for $\sin B$, $1$ for $\cos B$ and $\cos(L'-L)$, and $L'-L$ for $\sin(L'-L)$. Setting $N=L$ thus gives the preceding formulas the following form.
\[
\begin{aligned}
\mathrm{I.}\qquad \mu&=(RB+\pi\sin b)\operatorname{cotang}\beta\\
\mathrm{II.}\qquad R'&=R+\pi\cos b\cos(l-L)-\mu\cos(\lambda-L)\\
\mathrm{III.}\qquad L'-L&=\frac{\pi\cos b\sin(l-L)-\mu\sin(\lambda-L)}{R'}\mathpunct{\cdot}
\end{aligned}
\]
\SourceLeaf{096}Strictly speaking, $B$, $\pi$, and $L'-L$ are to be expressed here in parts of the radius. But if those angles are expressed in arcseconds, it is clear that equations I and III can be retained unchanged and that the following must be substituted for II.
\[
R'=R+\frac{\pi\cos b\cos(l-L)-\mu\cos(\lambda-L)}{206265''}\mathpunct{\cdot}
\]
In formula III, moreover, the denominator $R'$ may always be replaced by $R$ without appreciable error. With the angles expressed in arcseconds, the time reduction becomes
\[
=\frac{493^{\mathrm{s}}\mathpunct{.}\mu}{206265''\mathpunct{.}\cos\beta}\mathpunct{\cdot}
\]

\par\Needspace{6\baselineskip}\medskip
\hypertarget{en-native-096-article073}{}\pdfbookmark[2]{73.}{en-article-073}
\begin{center}\textbf{73.}\end{center}
Example. Let $\lambda=354^0\,44'\,54''$, $\beta=-4^0\,59'\,32''$, $l=24^0\,29'$, $b=46^0\,53'$, $L=12^0\,28'\,54''$, $B=+0''{,}49$, $R=0{,}9988839$, $\pi=8''{,}60$. Here is the calculation.
\begin{center}

\end{center}
\noindent This gives $R'=R+0{,}000\,3856=0{,}999\,2695$. Next we have
\begin{center}
%
\end{center}
\noindent \SourceLeaf{097}This gives $L'=L-22''{,}39$. Finally we have
\begin{center}
%
\end{center}
\noindent hence the time reduction is $=-0^{\mathrm{s}}{,}186$ and is thus of no consequence.

\par\Needspace{6\baselineskip}\medskip
\hypertarget{en-native-097-article074}{}\pdfbookmark[2]{74.}{en-article-074}
\begin{center}\textbf{74.}\end{center}
Another problem, \emph{to derive the heliocentric position of a celestial body in its orbit from its geocentric position and the orientation of its orbital plane}, is akin to the preceding one in that it too depends on the intersection of the straight line drawn between the Earth and the celestial body with a plane whose position is given. The solution is most conveniently obtained from the formulas of Article 65, where the symbols had the following meanings.

$L$ is the longitude of the Earth, and $R$ is its distance from the Sun. We set the latitude $B$ $=0$ (since the case in which it is not $=0$ can readily be reduced to this one by Article 72), so that $R'=R$. Here $l$ is the geocentric longitude of the celestial body, $b$ its latitude, $\Delta$ its distance from the Earth, $r$ its distance from the Sun, $u$ the argument of latitude, $\AscendingNode$ the longitude of the ascending node, and $i$ the inclination of the orbit. We thus have the equations
\[
\begin{aligned}
\mathrm{I.}\quad r\cos u-R\cos(L-\AscendingNode)&=\Delta\cos b\cos(l-\AscendingNode)\\[.5em]
\mathrm{II.}\quad r\cos i\sin u-R\sin(L-\AscendingNode)&=\Delta\cos b\sin(l-\AscendingNode)\\[.5em]
\mathrm{III.}\quad r\sin i\sin u&=\Delta\sin b.
\end{aligned}
\]
\noindent If we multiply equation I by $\sin(L-\AscendingNode)\sin b$, II by $-\cos(L-\AscendingNode)\sin b$, and III by $-\sin(L-l)\cos b$, and add the products, we obtain
\[
\begin{aligned}
&\cos u\sin(L-\AscendingNode)\sin b\\
&\quad-\sin u\cos i\cos(L-\AscendingNode)\sin b\\
&\quad-\sin u\sin i\sin(L-l)\cos b=0,
\end{aligned}
\]
\noindent whence
\[
\mathrm{IV.}\quad \operatorname{tang}u=\frac{\sin(L-\AscendingNode)\sin b}{\cos i\cos(L-\AscendingNode)\sin b+\sin i\sin(L-l)\cos b}\mathpunct{\cdot}
\]
\noindent \SourceLeaf{098}Now multiplying I by $\sin(l-\AscendingNode)$ and II by $-\cos(l-\AscendingNode)$ and adding the products gives
\[
\mathrm{V.}\quad r=\frac{R\sin(L-l)}{\sin u\cos i\cos(l-\AscendingNode)-\cos u\sin(l-\AscendingNode)}\mathpunct{\cdot}
\]
\noindent The ambiguity in determining $u$ from equation IV is resolved by equation III itself. It shows that $u$ must be taken between $0$ and $180^0$ or between $180^0$ and $360^0$, according as the latitude $b$ is positive or negative. If, however, $b=0$, equation V shows that we must take $u=0$ or $u=180^0$, according as $\sin(L-l)$ and $\sin(l-\AscendingNode)$ have different signs or the same sign.

The numerical calculation with formulas IV and V can be shortened in various ways by introducing auxiliary angles. For example,
\[
\begin{aligned}
\text{setting}\quad &\frac{\operatorname{tang}b\cos(L-\AscendingNode)}{\sin(L-l)}=\operatorname{tang}A,\\[.4em]
\text{gives}\quad &\operatorname{tang}u=\frac{\sin A\operatorname{tang}(L-\AscendingNode)}{\sin(A+i)}
\end{aligned}
\]
\[
\begin{aligned}
\text{setting}\quad &\frac{\operatorname{tang}i\sin(L-l)}{\cos(L-\AscendingNode)}=\operatorname{tang}B,\\[.4em]
\text{gives}\quad &\operatorname{tang}u=\frac{\cos B\sin b\operatorname{tang}(L-\AscendingNode)}{\sin(B+b)\cos i}\mathpunct{\cdot}
\end{aligned}
\]
\noindent Similarly, equation V takes a neater form if we introduce an angle whose tangent is $=\cos i\operatorname{tang}u$ or $=\dfrac{\operatorname{tang}(l-\AscendingNode)}{\cos i}$. Just as we obtained formula V by combining equations I and II, we obtain the following formula by combining equations II and III
\[
r=\frac{R\sin(L-\AscendingNode)}{\sin u(\cos i-\sin i\sin(l-\AscendingNode)\operatorname{cotang}b)}
\]
\noindent and likewise by combining equations I and III we obtain
\[
r=\frac{R\cos(L-\AscendingNode)}{\cos u-\sin u\sin i\cos(l-\AscendingNode)\operatorname{cotang}b}\mathpunct{\cdot}
\]
\noindent Both formulas, like V, can be simplified by introducing auxiliary angles. The solutions derived from the preceding results are collected and illustrated by an example in \textsc{von Zach}’s \emph{Monatliche Correspondenz Vol. V. p. 540}\HistoricalNoteEight{June 1802. Vol. VI. p. 87.]}, so we omit further elaboration here. — If, besides $u$ and $r$, the distance $\Delta$ is also desired, it can be determined from equation III.

\par\Needspace{6\baselineskip}\medskip
\SourceLeaf{099}\hypertarget{en-native-099-article075}{}\pdfbookmark[2]{75.}{en-article-075}
\begin{center}\textbf{75.}\end{center}
Another solution to the preceding problem rests on the observation in Article 64, III that the heliocentric position of the Earth, the geocentric position of the celestial body, and its heliocentric position all lie on one and the same great circle of the sphere. Let these positions in Fig.~3 be $T$, $G$, and $H$, respectively. Let $\AscendingNode$ be the position of the ascending node, $\AscendingNode T$ and $\AscendingNode H$ parts of the ecliptic and the orbit, and $GP$ the perpendicular drawn from $G$ to the ecliptic, which will therefore be $=b$. From this and the arc $PT=L-l$ we determine the angle $T$ and the arc $TG$. In the spherical triangle $\AscendingNode HT$ we are then given the angle $\AscendingNode=i$, the angle $T$, and the side $\AscendingNode T=L-\AscendingNode$, from which we find the two remaining sides $\AscendingNode H=u$ and $TH$. Finally we have $HG=TG-TH$ and $r=\frac{R\sin TG}{\sin HG}$, $\Delta=\frac{R\sin TH}{\sin HG}\mathpunct{\cdot}$

\par\Needspace{6\baselineskip}\medskip
\hypertarget{en-native-099-article076}{}\pdfbookmark[2]{76.}{en-article-076}
\begin{center}\textbf{76.}\end{center}
In Article 52 we showed how to express the differential variations in the heliocentric longitude and latitude and in the curtate distance in terms of variations in the argument of latitude $u$, the inclination $i$, and the radius vector $r$. Later (Article 64, IV) we deduced from them the variations in the geocentric longitude and latitude, $l$ and $b$. Combining these formulas therefore gives $\mathrm{d}l$ and $\mathrm{d}b$ in terms of $\mathrm{d}u$, $\mathrm{d}i$, $\mathrm{d}\AscendingNode$, and $\mathrm{d}r$. It will be worth showing, however, how in this calculation too we can dispense with reducing the heliocentric position to the ecliptic, just as in Article 65 we derived the geocentric position directly from the heliocentric position in the orbit. To make the formulas simpler, we shall neglect the Earth's latitude, since it certainly cannot have any appreciable effect in the differential formulas. We then have the following formulas, in which for brevity we write $\omega$ for $l-\AscendingNode$ and, as above, $\Delta'$ for $\Delta\cos b$.
\[
\begin{aligned}
\Delta'\cos\omega &= r\cos u - R\cos(L-\AscendingNode) &&= \xi\\
\Delta'\sin\omega &= r\cos i\sin u - R\sin(L-\AscendingNode) &&= \eta\\
\Delta'\operatorname{tang}b &= r\sin i\sin u &&= \zeta,
\end{aligned}
\]
\noindent Differentiating these formulas gives
\SourceLeaf{100}\[
\begin{aligned}
\cos\omega\mathbin{.}\mathrm{d}\Delta' - \Delta'\sin\omega\mathbin{.}\mathrm{d}\omega &= \mathrm{d}\xi\\
\sin\omega\mathbin{.}\mathrm{d}\Delta' + \Delta'\cos\omega\mathbin{.}\mathrm{d}\omega &= \mathrm{d}\eta\\
\operatorname{tang}b\mathbin{.}\mathrm{d}\Delta' + \frac{\Delta}{\cos b}\mathrm{d}b &= \mathrm{d}\zeta.
\end{aligned}
\]
\noindent Elimination then gives
\[
\begin{aligned}
\mathrm{d}\omega &= \frac{-\sin\omega\mathbin{.}\mathrm{d}\xi+\cos\omega\mathbin{.}\mathrm{d}\eta}{\Delta'}\\
\mathrm{d}b &= \frac{-\cos\omega\sin b\mathbin{.}\mathrm{d}\xi-\sin\omega\sin b\mathbin{.}\mathrm{d}\eta+\cos b\mathbin{.}\mathrm{d}\zeta}{\Delta}\mathpunct{\cdot}
\end{aligned}
\]

On making the appropriate substitutions for $\xi$, $\eta$, and $\zeta$ in these formulas, we obtain $\mathrm{d}\omega$ and $\mathrm{d}b$ in terms of $\mathrm{d}r$, $\mathrm{d}u$, $\mathrm{d}i$, and $\mathrm{d}\AscendingNode$. Then, since $\mathrm{d}l=\mathrm{d}\omega+\mathrm{d}\AscendingNode$, the partial derivatives of $l$ and $b$ are as follows.
\[
\mathrm{I.}\quad \Delta'\left(\frac{\mathrm{d}l}{\mathrm{d}r}\right) = -\sin\omega\cos u + \cos\omega\sin u\cos i
\]
\[
\mathrm{II.}\quad \frac{\Delta'}{r}\left(\frac{\mathrm{d}l}{\mathrm{d}u}\right) = \sin\omega\sin u + \cos\omega\cos u\cos i
\]
\[
\mathrm{III.}\quad \frac{\Delta'}{r}\left(\frac{\mathrm{d}l}{\mathrm{d}i}\right) = -\cos\omega\sin u\sin i
\]
\[
\begin{aligned}
\mathrm{IV.}\quad \left(\frac{\mathrm{d}l}{\mathrm{d}\AscendingNode}\right) &= 1+\frac{R}{\Delta'}\cos(L-\AscendingNode-\omega)\\
& = 1+\frac{R}{\Delta'}\cos(L-l)
\end{aligned}
\]
\[
\begin{aligned}
\mathrm{V.}\quad \Delta\left(\frac{\mathrm{d}b}{\mathrm{d}r}\right) &= -\cos\omega\cos u\sin b\\
& - \sin\omega\sin u\cos i\sin b + \sin u\sin i\cos b
\end{aligned}
\]
\[
\begin{aligned}
\mathrm{VI.}\quad \frac{\Delta}{r}\left(\frac{\mathrm{d}b}{\mathrm{d}u}\right) &= \cos\omega\sin u\sin b\\
& - \sin\omega\cos u\cos i\sin b + \cos u\sin i\cos b
\end{aligned}
\]
\[
\mathrm{VII.}\quad \frac{\Delta}{r}\left(\frac{\mathrm{d}b}{\mathrm{d}i}\right) = \sin\omega\sin u\sin i\sin b + \sin u\cos i\cos b
\]
\[
\begin{aligned}
\mathrm{VIII.}\quad \frac{\Delta}{R}\left(\frac{\mathrm{d}b}{\mathrm{d}\AscendingNode}\right) &= \sin b\sin(L-\AscendingNode-\omega)\\
& = \sin b\sin(L-l).
\end{aligned}
\]
\noindent Formulas IV and VIII are here already in the form most convenient for calculation. Straightforward substitutions bring formulas I, III, and V to the following neater form.
\[
\mathrm{I}^{*}.\quad \left(\frac{\mathrm{d}l}{\mathrm{d}r}\right) = \frac{R}{r\Delta'}\sin(L-l)
\]
\[
\mathrm{III}^{*}.\quad \left(\frac{\mathrm{d}l}{\mathrm{d}i}\right) = -\cos\omega\operatorname{tang}b
\]
\[
\begin{aligned}
\mathrm{V}^{*}.\quad \left(\frac{\mathrm{d}b}{\mathrm{d}r}\right) &= -\frac{R}{r\Delta}\cos(L-l)\sin b\\
& = -\frac{R}{r\Delta'}\cos(L-l)\sin b\cos b.
\end{aligned}
\]

\SourceLeaf{101}Finally, the remaining formulas II, VI, and VII can also be simplified by introducing certain auxiliary angles. The most convenient way to do so is as follows. Let the auxiliary angles $M$ and $N$ be determined by the formulas
\[
\begin{gathered}
\operatorname{tang}M = \frac{\operatorname{tang}\omega}{\cos i},\\
\operatorname{tang}N = \sin\omega\operatorname{tang}i = \operatorname{tang}M\cos\omega\sin i.
\end{gathered}
\]
\noindent This also gives
\[
\begin{aligned}
\frac{\cos M^2}{\cos N^2}&=\frac{1+\operatorname{tang}N^2}{1+\operatorname{tang}M^2}\\
&=\frac{\cos i^2+\sin\omega^2\sin i^2}{\cos i^2+\operatorname{tang}\omega^2}=\cos\omega^2:
\end{aligned}
\]
\noindent Since we are free to resolve the ambiguity that remains when $M$ and $N$ are determined by their tangents, we can clearly do so in such a way that $\dfrac{\cos M}{\cos N}=+\cos\omega$ and hence $\dfrac{\sin N}{\sin M}=+\sin i$. With this choice, formulas II, VI, and VII take the following forms.
\[
\mathrm{II}^{*}.\quad \left(\frac{\mathrm{d}l}{\mathrm{d}u}\right) = \frac{r\sin\omega\cos(M-u)}{\Delta'\sin M}
\]
\[
\begin{aligned}
\mathrm{VI}^{*}.\quad \left(\frac{\mathrm{d}b}{\mathrm{d}u}\right)&=\frac{r}{\Delta}\left\{\cos\omega\sin i\cos(M-u)\cos(N-b)\right.\\
&\qquad\left.+\sin(M-u)\sin(N-b)\right\}
\end{aligned}
\]
\[
\mathrm{VII}^{*}.\quad \left(\frac{\mathrm{d}b}{\mathrm{d}i}\right) = \frac{r\sin u\cos i\cos(N-b)}{\Delta\cos N}\mathpunct{\cdot}
\]
\noindent The transformations of formulas II and VII will give the reader no trouble. For formula VI, however, some explanation is in order. First, substituting $M-(M-u)$ for $u$ in formula VI gives
\[
\begin{aligned}
\frac{\Delta}{r}\left(\frac{\mathrm{d}b}{\mathrm{d}u}\right) = {}&\cos(M-u)\left\{\cos\omega\sin M\sin b\right.\\
&\qquad\left.-\sin\omega\cos i\cos M\sin b+\sin i\cos M\cos b\right\}\\
&-\sin(M-u)\left\{\cos\omega\cos M\sin b\right.\\
&\qquad\left.+\sin\omega\cos i\sin M\sin b-\sin i\sin M\cos b\right\}.
\end{aligned}
\]
\noindent Now $\cos\omega\sin M =\allowbreak \cos i^2\cos\omega\sin M +\allowbreak \sin i^2\cos\omega\sin M =\allowbreak \sin\omega\cos i\cos M +\allowbreak \sin i^2\cos\omega\sin M$, so the first part of this expression becomes
\[
\begin{aligned}
&\sin i\cos(M-u)\left\{\sin i\cos\omega\sin M\sin b + \cos M\cos b\right\}\\
&= \sin i\cos(M-u)\left\{\cos\omega\sin N\sin b + \cos\omega\cos N\cos b\right\}\\
&= \cos\omega\sin i\cos(M-u)\cos(N-b).
\end{aligned}
\]
\noindent Similarly, $\cos N =\allowbreak \cos\omega^2\cos N +\allowbreak \sin\omega^2\cos N =\hfil\penalty-10000 \cos\omega\cos M +\allowbreak \sin\omega\cos i\sin M$, so the second part of the expression becomes
\[
-\sin(M-u)\left\{\cos N\sin b - \sin N\cos b\right\} = \sin(M-u)\sin(N-b).
\]
\noindent Expression VI\textsuperscript{*} follows immediately.

\SourceLeaf{102}The auxiliary angle $M$ can also be used to transform formula I. Introducing it gives the form
\[
\mathrm{I}^{**}.\quad \left(\frac{\mathrm{d}l}{\mathrm{d}r}\right) = -\frac{\sin\omega\sin(M-u)}{\Delta'\sin M},
\]
\noindent Comparing this with formula I\textsuperscript{*} gives
\[
-R\sin(L-l)\sin M = r\sin\omega\sin(M-u);
\]
\noindent Hence formula II\textsuperscript{*} too can be given a slightly simpler form still, namely
\[
\mathrm{II}^{**}.\quad \left(\frac{\mathrm{d}l}{\mathrm{d}u}\right) = -\frac{R}{\Delta'}\sin(L-l)\operatorname{cotang}(M-u).
\]

To put formula VI\textsuperscript{*} in a still more compact form, we need to introduce a new auxiliary angle. This can be done in either of two ways, by setting $\operatorname{tang}P=\dfrac{\operatorname{tang}(M-u)}{\cos\omega\sin i}$ or $\operatorname{tang}Q=\dfrac{\operatorname{tang}(N-b)}{\cos\omega\sin i}$. This gives
\[
\begin{aligned}
\mathrm{VI}^{**}.\quad \left(\frac{\mathrm{d}b}{\mathrm{d}u}\right) &= \frac{r\sin(M-u)\cos(N-b-P)}{\Delta\sin P}\\
& = \frac{r\sin(N-b)\cos(M-u-Q)}{\Delta\sin Q}\mathpunct{\cdot}
\end{aligned}
\]
\noindent Furthermore, the auxiliary quantities $M$, $N$, $P$, and $Q$ are more than mere formal devices. It would be easy to identify what corresponds to each of them on the celestial sphere. Indeed, several of the preceding equations could be expressed still more elegantly in this way, in terms of arcs or angles on the sphere. There is all the less reason to dwell on these here, however, since they cannot make the formulas given above superfluous in the actual numerical calculation.

\par\Needspace{6\baselineskip}\medskip
\hypertarget{en-native-102-article077}{}\pdfbookmark[2]{77.}{en-article-077}
\providecommand{\DailyMotionSign}{\mathord{\text{\itshape 7}}}
\begin{center}\textbf{77.}\end{center}
Combining what was developed in the preceding article with what we presented in Arts. 15, 16, 20, 27 and 28 for the several kinds of conic section gives us everything needed to calculate the differential changes in the geocentric position resulting from changes in the individual elements. To illustrate these rules more fully, we shall return to the example discussed above in Arts. 13, 14, 51, 63 and 65. First, following the preceding article, we shall express $\mathrm{d}l$ and $\mathrm{d}b$ in terms of $\mathrm{d}r$, $\mathrm{d}u$, $\mathrm{d}i$ and $\mathrm{d}\AscendingNode$. The calculation proceeds as follows.
\begin{center}

\end{center}
\par
Combining these values gives
\[
\begin{aligned}
\mathrm{d}l={}&+0{,}20589\,\mathrm{d}r+1{,}66073\,\mathrm{d}u-0{,}11152\,\mathrm{d}i+1{,}70458\,\mathrm{d}\AscendingNode\\
\mathrm{d}b={}&+0{,}03665\,\mathrm{d}r-0{,}42895\,\mathrm{d}u-0{,}47335\,\mathrm{d}i-0{,}04806\,\mathrm{d}\AscendingNode.
\end{aligned}
\]
We will hardly need to repeat here what we have already pointed out several times. Either the changes $\mathrm{d}l$, $\mathrm{d}b$, $\mathrm{d}u$, $\mathrm{d}i$ and $\mathrm{d}\AscendingNode$ must be expressed in parts of the radius, or the coefficients of $\mathrm{d}r$ itself must be multiplied by $206265''$ if those changes are taken to be expressed in arcseconds.
\par
Denote the longitude of perihelion (in our example $52^0\,18'\,9''{,}30$) by $\Pi$ and the true anomaly by $v$. The longitude in the orbit is then $=u+\AscendingNode=v+\Pi$, so that $\mathrm{d}u=\mathrm{d}v+\mathrm{d}\Pi-\mathrm{d}\AscendingNode$. Substituting this value in the preceding formulas expresses $\mathrm{d}l$ and $\mathrm{d}b$ in terms of $\mathrm{d}r$, $\mathrm{d}v$, $\mathrm{d}\Pi$, $\mathrm{d}\AscendingNode$ and $\mathrm{d}i$. \SourceLeaf{104}It therefore remains only to express $\mathrm{d}r$ and $\mathrm{d}v$ in terms of the differential changes in the elliptic elements, following Arts. 15 and 16\footnote{Everyone will readily see that the symbol $M$ in the following calculation ceases to denote our auxiliary angle and again denotes the mean anomaly, as in Section I.}.
\par
In our example, in Art. 14, we had $\log\frac{r}{a}=9{,}90355=\log\left(\frac{\mathrm{d}r}{\mathrm{d}a}\right)$.
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[17em][l]{$\log\frac{aa}{rr}$\hfill .\,.\,.\,.\,.\,.} & $0{,}19290$\\[.4em]
\makebox[17em][l]{$\log\cos\varphi$\hfill .\,.\,.\,.} & $9{,}98652$\\[.4em]
\hline\noalign{\vskip .3em}
\makebox[17em][l]{$\log\left(\frac{\mathrm{d}v}{\mathrm{d}M}\right)$\hfill .\,.\,.\,.} & $0{,}17942$\\[.4em]
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{@{}ll@{}}
$2-e\cos E=$ & $1{,}80085$\\[.4em]
$ee=$ & $0{,}06018$\\[.4em]
\hline\noalign{\vskip .3em}
 & $1{,}74067$\\[.4em]
\makebox[17em][l]{$\log$\hfill .\,.\,.\,.\,.\,.\,.\,.} & $0{,}24072$\\[.4em]
\makebox[17em][l]{$\log\frac{aa}{rr}$\hfill .\,.\,.\,.\,.\,.} & $0{,}19290$\\[.4em]
\makebox[17em][l]{$\log\sin E$\hfill .\,.\,.\,.} & $9{,}76634_n$\\[.4em]
\hline\noalign{\vskip .3em}
\makebox[17em][l]{$\log\left(\frac{\mathrm{d}v}{\mathrm{d}\varphi}\right)$\hfill .\,.\,.\,.\,.} & $0{,}19996_n$\\[.4em]
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[17em][l]{$\log a$\hfill .\,.\,.\,.\,.\,.\,.} & $0{,}42244$\\[.4em]
\makebox[17em][l]{$\log\operatorname{tang}\varphi$\hfill .\,.\,.} & $9{,}40320$\\[.4em]
\makebox[17em][l]{$\log\sin v$\hfill .\,.\,.\,.\,.} & $9{,}84931_n$\\[.4em]
\hline\noalign{\vskip .3em}
\makebox[17em][l]{$\log\left(\frac{\mathrm{d}r}{\mathrm{d}M}\right)$\hfill .\,.\,.\,.} & $9{,}67495_n$\\[.4em]
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[17em][l]{$\log a$\hfill .\,.\,.\,.\,.\,.\,.} & $0{,}42244$\\[.4em]
\makebox[17em][l]{$\log\cos\varphi$\hfill .\,.\,.\,.} & $9{,}98652$\\[.4em]
\makebox[17em][l]{$\log\cos v$\hfill .\,.\,.\,.} & $9{,}84966$\\[.4em]
\hline\noalign{\vskip .3em}
\makebox[17em][l]{$\log\left(\frac{\mathrm{d}r}{\mathrm{d}\varphi}\right)$\hfill .\,.\,.\,.\,.} & $0{,}25862_n$\\[.4em]
\end{tabular}
\end{center}
\noindent From this we obtain
\[
\begin{aligned}
\mathrm{d}v&=+1{,}51154\,\mathrm{d}M-1{,}58475\,\mathrm{d}\varphi\\
\mathrm{d}r&=-0{,}47310\,\mathrm{d}M-1{,}81393\,\mathrm{d}\varphi+0{,}80085\,\mathrm{d}a,
\end{aligned}
\]
and substituting these values in the preceding formulas gives
\[
\begin{aligned}
\mathrm{d}l={}&+2{,}41287\,\mathrm{d}M-3{,}00531\,\mathrm{d}\varphi+0{,}16488\,\mathrm{d}a\\
 &+1{,}66073\,\mathrm{d}\Pi-0{,}11152\,\mathrm{d}i+0{,}04385\,\mathrm{d}\AscendingNode\\
\mathrm{d}b={}&-0{,}66572\,\mathrm{d}M+0{,}61331\,\mathrm{d}\varphi+0{,}02935\,\mathrm{d}a\\
 &-0{,}42895\,\mathrm{d}\Pi-0{,}47335\,\mathrm{d}i+0{,}38089\,\mathrm{d}\AscendingNode.
\end{aligned}
\]
\par
Suppose that the time corresponding to the computed position is $n$ days from the epoch, and denote the mean longitude at the epoch by $N$ and the daily motion by $\DailyMotionSign$. Then $M=N+n\DailyMotionSign-\Pi$, and hence $\mathrm{d}M=\mathrm{d}N+n\,\mathrm{d}\DailyMotionSign-\mathrm{d}\Pi$. In our example, the time corresponding to the computed position is October $17{,}41501$, 1804, reckoned at the Paris meridian. If, then, the beginning of 1805 is taken as the epoch, $n=-74{,}58499$. The mean longitude established for that epoch \SourceLeaf{105}was $=41^0\,52'\,21''{,}68$ and the daily motion $=824''{,}7990$. Substituting the value of $\mathrm{d}M$ in the formulas just obtained gives the following differential changes in the geocentric position in terms of changes in the elements alone.
\[
\begin{aligned}
\mathrm{d}l={}&+2{,}41287\,\mathrm{d}N-179{,}96\,\mathrm{d}\DailyMotionSign-0{,}75214\,\mathrm{d}\Pi\\
 &-3{,}00531\,\mathrm{d}\varphi+0{,}16488\,\mathrm{d}a-0{,}11152\,\mathrm{d}i+0{,}04385\,\mathrm{d}\AscendingNode\\
\mathrm{d}b={}&-0{,}66572\,\mathrm{d}N+49{,}65\,\mathrm{d}\DailyMotionSign+0{,}23677\,\mathrm{d}\Pi\\
 &+0{,}61331\,\mathrm{d}\varphi+0{,}02935\,\mathrm{d}a-0{,}47335\,\mathrm{d}i+0{,}38089\,\mathrm{d}\AscendingNode.
\end{aligned}
\]
\par
If the mass of the celestial body is either neglected or at least regarded as known, $\DailyMotionSign$ and $a$ will depend on each other, so either $\mathrm{d}\DailyMotionSign$ or $\mathrm{d}a$ can be eliminated from our formulas. Indeed, Art. 6 gives $\DailyMotionSign a^{\frac{3}{2}}=k\BareRoot{(1+\mu)}$, so we have $\frac{\mathrm{d}\DailyMotionSign}{\DailyMotionSign}=-\frac{3}{2}\frac{\mathrm{d}a}{a}$. In this formula, if $\mathrm{d}\DailyMotionSign$ is to be expressed in parts of the radius, $\DailyMotionSign$ must be expressed in the same way. Thus in our example we have
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[17em][l]{$\log\DailyMotionSign$\hfill .\,.\,.\,.\,.} & $2{,}91635$\\[.4em]
\makebox[17em][l]{$\log1''$\hfill .\,.\,.\,.} & $4{,}68557$\\[.4em]
\makebox[17em][l]{$\log\frac{3}{2}$\hfill .\,.\,.\,.\,.} & $0{,}17609$\\[.4em]
\makebox[17em][l]{$\mathrm{C.}\log a$\hfill .\,.\,.} & $9{,}57756$\\[.4em]
\hline\noalign{\vskip .3em}
\makebox[17em][l]{$\log\frac{\mathrm{d}\DailyMotionSign}{\mathrm{d}a}$\hfill .\,.\,.\,.} & $7{,}35557_n$\\[.4em]
\end{tabular}
\end{center}
\noindent or $\mathrm{d}\DailyMotionSign=-0{,}0022676\,\mathrm{d}a$, and $\mathrm{d}a=-440{,}99\,\mathrm{d}\DailyMotionSign$. Substituting this value in our formulas brings us to their final form.
\[
\begin{aligned}
\mathrm{d}l={}&+2{,}41287\,\mathrm{d}N-252{,}67\,\mathrm{d}\DailyMotionSign-0{,}75214\,\mathrm{d}\Pi\\
 &-3{,}00531\,\mathrm{d}\varphi-0{,}11152\,\mathrm{d}i+0{,}04385\,\mathrm{d}\AscendingNode\\
\mathrm{d}b={}&-0{,}66572\,\mathrm{d}N+36{,}71\,\mathrm{d}\DailyMotionSign+0{,}23677\,\mathrm{d}\Pi\\
 &+0{,}61331\,\mathrm{d}\varphi-0{,}47335\,\mathrm{d}i+0{,}38089\,\mathrm{d}\AscendingNode.
\end{aligned}
\]
In deriving these formulas we assumed that all the changes $\mathrm{d}l$, $\mathrm{d}b$, $\mathrm{d}N$, $\mathrm{d}\DailyMotionSign$, $\mathrm{d}\Pi$, $\mathrm{d}\varphi$, $\mathrm{d}i$ and $\mathrm{d}\AscendingNode$ were expressed in parts of the radius. By the homogeneity of all the terms, however, the same formulas clearly still hold if all those changes are expressed in arcseconds.
\begin{center}\rule{7em}{.4pt}\end{center}

\clearpage
\SourceLeaf{106}\pdfbookmark[1]{Section III.}{en-sectio-tertia}
\begin{center}
{\large SECTION III.}\par\medskip
\emph{Relations among several positions in the orbit.}\par\bigskip
\hypertarget{en-native-106-article078}{}\pdfbookmark[2]{78.}{en-article-078}\textbf{78.}
\end{center}
Comparing two or more positions of a celestial body, both in its orbit and in space, yields so many elegant propositions that they could easily fill an entire volume. An exhaustive treatment of this rich subject lies outside our purpose. Our chief aim is to draw from it ample means for solving the important problem of determining unknown orbits from observations. We therefore leave aside what lies too far from our purpose and develop with all the more care everything that can contribute to it in any way. Before beginning the investigation itself, we give some trigonometric propositions that are frequently useful and to which we shall have to return repeatedly.
\par
I. Let $A$, $B$, and $C$ be arbitrary angles. Then
\[
\begin{aligned}
\sin A\sin(C-B)+\sin B\sin(A-C)+\sin C\sin(B-A)&=0\\
\cos A\sin(C-B)+\cos B\sin(A-C)+\cos C\sin(B-A)&=0.
\end{aligned}
\]
\par
II. Suppose two quantities $p$ and $P$ are to be determined from equations such as
\[
\begin{aligned}
p\sin(A-P)&=a\\
p\sin(B-P)&=b
\end{aligned}
\]
In general this is done by means of the formulas
\SourceLeaf{107}
\[
\begin{aligned}
p\sin(B-A)\sin(H-P)&=b\sin(H-A)-a\sin(H-B)\\
p\sin(B-A)\cos(H-P)&=b\cos(H-A)-a\cos(H-B),
\end{aligned}
\]
where $H$ is an arbitrary angle. From these formulas we obtain (Article 14, II) the angle $H-P$ and $p\sin(B-A)$, and from these, $P$ and $p$. It is usual to require that $p$ be positive. This resolves the ambiguity in determining $H-P$ from its tangent. In the absence of that condition, either choice is permissible. To make the calculation as convenient as possible, we take the arbitrary angle $H$ to be $=A$, $=B$, or $=\tfrac{1}{2}(A+B)$. In the first case, the equations for determining $P$ and $p$ are
\[
\begin{aligned}
p\sin(A-P)&=a\\
p\cos(A-P)&=\frac{b-a\cos(B-A)}{\sin(B-A)}\mathpunct{\cdot}
\end{aligned}
\]
The equations in the second case are entirely analogous. In the third case they are
\[
\begin{aligned}
p\sin(\tfrac{1}{2}A+\tfrac{1}{2}B-P)&=\frac{b+a}{2\cos\tfrac{1}{2}(B-A)}\\
p\cos(\tfrac{1}{2}A+\tfrac{1}{2}B-P)&=\frac{b-a}{2\sin\tfrac{1}{2}(B-A)}\mathpunct{\cdot}
\end{aligned}
\]
\par
If we therefore introduce the auxiliary angle $\zeta$, whose tangent is $=\frac{a}{b}$, we obtain $P$ by the formula
\[
\operatorname{tang}(\tfrac{1}{2}A+\tfrac{1}{2}B-P)=\operatorname{tang}(45^0+\zeta)\operatorname{tang}\tfrac{1}{2}(B-A)
\]
and then $p$ by one of the preceding formulas, using
\[
\begin{aligned}
\tfrac{1}{2}(b+a)&=\sin(45^0+\zeta)\BareRoot{\frac{ab}{\sin2\zeta}}\\
&=\frac{a\sin(45^0+\zeta)}{\sin\zeta\BareRoot{2}}=\frac{b\sin(45^0+\zeta)}{\cos\zeta\BareRoot{2}}\\[.4em]
\tfrac{1}{2}(b-a)&=\cos(45^0+\zeta)\BareRoot{\frac{ab}{\sin2\zeta}}\\
&=\frac{a\cos(45^0+\zeta)}{\sin\zeta\BareRoot{2}}=\frac{b\cos(45^0+\zeta)}{\cos\zeta\BareRoot{2}}\mathpunct{\cdot}
\end{aligned}
\]
\par
III. Suppose $p$ and $P$ are to be determined from the equations
\[
\begin{aligned}
p\cos(A-P)&=a\\
p\cos(B-P)&=b,
\end{aligned}
\]
Everything set out in II would apply at once if $A$ and $B$ were everywhere replaced there by $90^0+A$ and $90^0+B$. For greater convenience in using them, we give the resulting formulas explicitly. The general formulas are
\SourceLeaf{108}
\[
\begin{aligned}
p\sin(B-A)\sin(H-P)&=-b\cos(H-A)+a\cos(H-B)\\
p\sin(B-A)\cos(H-P)&=b\sin(H-A)-a\sin(H-B).
\end{aligned}
\]
For $H=A$ these thus become
\[
\begin{aligned}
p\sin(A-P)&=\frac{a\cos(B-A)-b}{\sin(B-A)}\\
p\cos(A-P)&=a.
\end{aligned}
\]
For $H=B$ they take a similar form. For $H=\tfrac{1}{2}(A+B)$ they become
\[
\begin{aligned}
p\sin(\tfrac{1}{2}A+\tfrac{1}{2}B-P)&=\frac{a-b}{2\sin\tfrac{1}{2}(B-A)}\\
p\cos(\tfrac{1}{2}A+\tfrac{1}{2}B-P)&=\frac{a+b}{2\cos\tfrac{1}{2}(B-A)}\mathpunct{\raisebox{.45ex}{,}}
\end{aligned}
\]
so that on introducing the auxiliary angle $\zeta$, whose tangent is $=\frac{a}{b}$, we have
\[
\operatorname{cotang}(\tfrac{1}{2}A+\tfrac{1}{2}B-P)=\operatorname{cotang}(\zeta-45^0)\operatorname{tang}\tfrac{1}{2}(B-A).
\]
\par
If, moreover, we wish to determine $p$ directly from $a$ and $b$ without first calculating the angle $P$, we have the formula
\[
p\sin(B-A)=\BareRoot{(aa+bb-2ab\cos(B-A))}
\]
both in the present problem and in II.

\medskip
\hypertarget{en-native-108-article079}{}\pdfbookmark[2]{79.}{en-article-079}
\begin{center}\textbf{79.}\end{center}
Completely determining a conic section in its plane requires \emph{three} quantities, namely the position of perihelion, the eccentricity, and the semiparameter. If these are to be derived from given quantities that depend on them, there must be enough data to form three mutually independent equations. Each radius vector given in magnitude and position supplies one equation. Determining the orbit therefore requires three radius vectors given in magnitude and position. If there are only two, either one element must itself already be given, or at least some other quantity from which a third equation can be formed. This gives rise to various problems, which we shall now consider in turn.
\par
Let $r$, $r'$ be two radius vectors that make angles $N$, $N'$ with an arbitrary straight line drawn from the Sun in the plane of the orbit, the angles being reckoned in the direction of motion. Let \SourceLeaf{109}$\Pi$ be the angle that the radius vector at perihelion makes with the same line, so that the true anomalies corresponding to the radius vectors $r$, $r'$ are $N-\Pi$, $N'-\Pi$. Finally, let $e$ be the eccentricity and $p$ the semiparameter. We then have the equations
\[
\begin{aligned}
\frac{p}{r}&=1+e\cos(N-\Pi)\\
\frac{p}{r'}&=1+e\cos(N'-\Pi),
\end{aligned}
\]
from which the other two quantities can be determined if one of $p$, $e$, $\Pi$ is given as well.
\par
Suppose first that the semiparameter $p$ is given. The quantities $e$ and $\Pi$ can clearly be determined from the equations
\[
\begin{aligned}
e\cos(N-\Pi)&=\frac{p}{r}-1\\
e\cos(N'-\Pi)&=\frac{p}{r'}-1
\end{aligned}
\]
by applying Lemma III of the preceding article. We thus have
\[
\begin{aligned}
\operatorname{tang}(N-\Pi)&=\operatorname{cotang}(N'-N)-\frac{r(p-r')}{r'(p-r)\sin(N'-N)}\\[5pt]
\operatorname{tang}(\tfrac12N+\tfrac12N'-\Pi)&=\frac{(r'-r)\operatorname{cotang}\tfrac12(N'-N)}{r'+r-\dfrac{2rr'}{p}}\mathpunct{\cdot}
\end{aligned}
\]

\medskip
\hypertarget{en-native-109-article080}{}\pdfbookmark[2]{80.}{en-article-080}
\begin{center}\textbf{80.}\end{center}
If the angle $\Pi$ is given, $p$ and $e$ are determined by the equations
\[
\begin{aligned}
p&=\frac{rr'(\cos(N-\Pi)-\cos(N'-\Pi))}{r\cos(N-\Pi)-r'\cos(N'-\Pi)}\\[4pt]
e&=\frac{r'-r}{r\cos(N-\Pi)-r'\cos(N'-\Pi)}\mathpunct{\cdot}
\end{aligned}
\]
The common denominator in these formulas can be put in the form $a\cos(A-\Pi)$ with $a$ and $A$ independent of $\Pi$. Indeed, if $H$ denotes an arbitrary angle, we have
\[
\begin{aligned}
&r\cos(N-\Pi)-r'\cos(N'-\Pi)\\
&\quad=(r\cos(N-H)-r'\cos(N'-H))\cos(H-\Pi)\\
&\qquad-(r\sin(N-H)-r'\sin(N'-H))\sin(H-\Pi),
\end{aligned}
\]
and thus the denominator is $=a\cos(A-\Pi)$ if $a$ and $A$ are determined by the equations
\SourceLeaf{110}
\[
\begin{aligned}
r\cos(N-H)-r'\cos(N'-H)&=a\cos(A-H)\\
r\sin(N-H)-r'\sin(N'-H)&=a\sin(A-H).
\end{aligned}
\]
This gives
\[
\begin{aligned}
p&=\frac{2rr'\sin\tfrac12(N'-N)\sin(\tfrac12N+\tfrac12N'-\Pi)}{a\cos(A-\Pi)}\\[4pt]
e&=\frac{r'-r}{a\cos(A-\Pi)}\mathpunct{\cdot}
\end{aligned}
\]
These formulas are particularly convenient whenever $p$ and $e$ are to be calculated for several values of $\Pi$ while $r$, $r'$, $N$, and $N'$ are held fixed. — For calculating the auxiliary quantities $a$ and $A$, the angle $H$ may be chosen arbitrarily. It is convenient to set $H=\tfrac12(N+N')$. The equations for these quantities then become
\[
\begin{aligned}
(r'-r)\cos\tfrac12(N'-N)&=-a\cos(A-\tfrac12N-\tfrac12N')\\
(r'+r)\sin\tfrac12(N'-N)&=-a\sin(A-\tfrac12N-\tfrac12N').
\end{aligned}
\]
Having thus determined the angle $A$ from the equation
\[
\operatorname{tang}(A-\tfrac12N-\tfrac12N')=\frac{r'+r}{r'-r}\operatorname{tang}\tfrac12(N'-N),
\]
we immediately have
\[
e=-\frac{\cos(A-\tfrac12N-\tfrac12N')}{\cos\tfrac12(N'-N)\cos(A-\Pi)}\mathpunct{\cdot}
\]
The calculation of the logarithm of $\dfrac{r'+r}{r'-r}$ can be shortened by the device already explained several times.

\par\Needspace{6\baselineskip}\medskip
\hypertarget{en-native-110-article081}{}\pdfbookmark[2]{81.}{en-article-081}
\begin{center}\textbf{81.}\end{center}
If the eccentricity $e$ is given, the angle $\Pi$ is found from the equation
\[
\cos(A-\Pi)=-\frac{\cos(A-\tfrac12N-\tfrac12N')}{e\cos\tfrac12(N'-N)}
\]
once the auxiliary angle $A$ satisfying the equation
\[
\operatorname{tang}(A-\tfrac12N-\tfrac12N')=\frac{r'+r}{r'-r}\operatorname{tang}\tfrac12(N'-N)
\]
has been determined. The ambiguity that remains in determining the angle $A-\Pi$ from its cosine is inherent in the problem, which may therefore have two distinct solutions. Which to adopt and which to reject must be decided from other information. For this purpose at least an approximate value of \SourceLeaf{111}$\Pi$ must already be known. — Once $\Pi$ has been found, $p$ is calculated either by the formulas
\[
p=r(1+e\cos(N-\Pi))=r'(1+e\cos(N'-\Pi))
\]
or by the formula
\[
p=\frac{2rr'e\sin\tfrac12(N'-N)\sin(\tfrac12N+\tfrac12N'-\Pi)}{r'-r}\mathpunct{\cdot}
\]

\par\Needspace{6\baselineskip}\medskip
\hypertarget{en-native-111-article082}{}\pdfbookmark[2]{82.}{en-article-082}
\begin{center}\textbf{82.}\end{center}
Suppose finally that three radius vectors $r$, $r'$, $r''$ are given that make angles $N$, $N'$, $N''$ with an arbitrary straight line drawn from the Sun in the plane of the orbit. Retaining the other notation, we then have the equations
\[
\begin{aligned}
&\frac{p}{r}=1+e\cos(N-\Pi)\\[4pt]
\mathrm{I.}\qquad&\frac{p}{r'}=1+e\cos(N'-\Pi)\\[4pt]
&\frac{p}{r''}=1+e\cos(N''-\Pi),
\end{aligned}
\]
from which $p$, $\Pi$, and $e$ can be obtained in several ways. To calculate $p$ before the other quantities, multiply the three equations I respectively by $\sin(N''-N')$, $-\sin(N''-N)$, and $\sin(N'-N)$. Adding the products and applying Lemma I of Article 78 gives
\[
p=\frac{\sin(N''-N')-\sin(N''-N)+\sin(N'-N)}{\dfrac1r\sin(N''-N')-\dfrac1{r'}\sin(N''-N)+\dfrac1{r''}\sin(N'-N)}\mathpunct{\cdot}
\]
This expression deserves closer examination. The numerator clearly becomes
\[
\begin{aligned}
&=2\sin\tfrac12(N''-N')\cos\tfrac12(N''-N')\\
&\qquad-2\sin\tfrac12(N''-N')\cos(\tfrac12N''+\tfrac12N'-N)\\
&=4\sin\tfrac12(N''-N')\sin\tfrac12(N''-N)\sin\tfrac12(N'-N).
\end{aligned}
\]
If we further set
\[
\begin{aligned}
r'r''\sin(N''-N')&=n\\
rr''\sin(N''-N)&=n'\\
rr'\sin(N'-N)&=n'',
\end{aligned}
\]
it is clear that $\tfrac12n$, $\tfrac12n'$, and $\tfrac12n''$ are the areas of the triangles formed by the second and third radius vectors, by the first and third, and by the first and second, respectively. From this it is easy to see that in the new formula
\SourceLeaf{112}
\[
p=\frac{4\sin\tfrac12(N''-N')\sin\tfrac12(N''-N)\sin\tfrac12(N'-N)\mathbin{.}rr'r''}{n-n'+n''}
\]
the denominator is twice the area of the triangle with vertices at the endpoints of the three radius vectors, that is, at the three positions of the celestial body in space. Whenever these positions are close to one another, this area will always be very small, indeed of the third order if $N'-N$, $N''-N'$ are regarded as small quantities of the first order. It also follows that if one or more of the quantities $r$, $r'$, $r''$, $N$, $N'$, $N''$ are affected by errors, however slight, a very large error can result in the determination of $p$. Thus this method of finding the dimensions of the orbit can never yield high precision unless the three heliocentric positions are separated by considerable distances.

Once the semiparameter $p$ has been found, $e$ and $\Pi$ are determined by combining any two of equations I according to the method of Article 79.

\par\Needspace{6\baselineskip}\medskip
\hypertarget{en-native-112-article083}{}\pdfbookmark[2]{83.}{en-article-083}
\begin{center}\textbf{83.}\end{center}
If we prefer to begin solving the same problem by calculating the angle $\Pi$, we use the following method. Of equations I we subtract the third from the second, the third from the first, and the second from the first. This gives the following three new equations.
\[
\begin{aligned}
&\frac{\dfrac1{r'}-\dfrac1{r''}}{2\sin\tfrac12(N''-N')}=\frac{e}{p}\sin(\tfrac12N'+\mathpunct{\cdot}\tfrac12N''-\Pi)\\[6pt]
\mathrm{II.}\qquad&\frac{\dfrac1r-\dfrac1{r''}}{2\sin\tfrac12(N''-N)}=\frac{e}{p}\sin(\tfrac12N+\tfrac12N''-\Pi)\\[6pt]
&\frac{\dfrac1r-\dfrac1{r'}}{2\sin\tfrac12(N'-N)}=\frac{e}{p}\sin(\tfrac12N+\tfrac12N'-\Pi).
\end{aligned}
\]
Any two of these equations give $\Pi$ and $\dfrac{e}{p}$ by Lemma II of Article 78. From these values we also obtain $e$ and $p$ using any one of equations I. If we adopt the third solution given in Article 78, II, combining the first and third of equations II gives the following algorithm. Determine the auxiliary angle $\zeta$ from the equation
\[
\operatorname{tang}\zeta=\frac{\dfrac{r'}r-1}{1-\dfrac{r'}{r''}}\cdot\frac{\sin\tfrac12(N''-N')}{\sin\tfrac12(N'-N)}\mathpunct{\raisebox{.45ex}{,}}
\]
\SourceLeaf{113}and then we have
\[
\operatorname{tang}(\tfrac14N+\tfrac12N'+\tfrac14N''-\Pi)=\operatorname{tang}(45^0+\zeta)\operatorname{tang}\tfrac14(N''-N).
\]
Interchanging the second position with either the first or the third gives two other entirely analogous solutions. Since this method gives less convenient formulas for $\dfrac{e}{p}$, it is preferable to obtain $e$ and $p$ from two of equations I by the method of Article 80. The ambiguity in determining $\Pi$ from the tangent of the angle $\tfrac14N+\tfrac12N'+\tfrac14N''-\Pi$ must be resolved so that $e$ is positive. The values obtained for $e$ are clearly opposite when the values chosen for $\Pi$ differ by $180^0$. The sign of $p$, however, is independent of this ambiguity. The value of $p$ can be negative only if the three given points lie on the part of the hyperbola turned away from the Sun. This case is contrary to the laws of nature and lies outside our discussion here.

What would result from applying the first method of Article 78, II, after more laborious substitutions, can in the present case be obtained more conveniently as follows. Multiply the first of equations II by $\cos\tfrac12(N''-N')$ and the third by $\cos\tfrac12(N'-N)$, then subtract the latter product from the former. Applying Lemma I of Article 78 appropriately\footnote{Specifically, in the second formula set $A=\tfrac12(N''-N')$, $B=\tfrac12N+\tfrac12N''-\Pi$, $C=\tfrac12(N-N'')$.} then yields the equation
\[
\begin{aligned}
&\tfrac12\left(\dfrac1{r'}-\dfrac1{r''}\right)\operatorname{cotang}\tfrac12(N''-N')-\tfrac12\left(\dfrac1r-\dfrac1{r'}\right)\operatorname{cotang}\tfrac12(N'-N)\\[4pt]
&\qquad=\frac{e}{p}\sin\tfrac12(N''-N)\cos(\tfrac12N+\tfrac12N''-\Pi).
\end{aligned}
\]
Combining this equation with the second of equations II gives $\Pi$ and $\dfrac{e}{p}$, with $\Pi$ given by the formula
\[
\begin{aligned}
&\operatorname{tang}(\tfrac12N+\tfrac12N''-\Pi)\\[4pt]
&\qquad=\frac{\dfrac{r'}r-\dfrac{r'}{r''}}{\left(1-\dfrac{r'}{r''}\right)\operatorname{cotang}\tfrac12(N''-N')-\left(\dfrac{r'}r-1\right)\operatorname{cotang}\tfrac12(N'-N)}\mathpunct{\cdot}
\end{aligned}
\]
Two other entirely analogous formulas can also be derived from this one by interchanging the second position with either the first or the third.

\par\Needspace{6\baselineskip}\medskip
\hypertarget{en-native-113-article084}{}\pdfbookmark[2]{84.}{en-article-084}
\begin{center}\textbf{84.}\end{center}
Since two radius vectors given in magnitude and position, together with one orbital element, suffice to determine the entire orbit, the \SourceLeaf{114}\emph{time} in which the celestial body moves from one radius vector to the other can also be determined from these data, provided that we either neglect the mass of the body or at least regard it as known. We shall adhere to the former assumption, to which the latter is easily reduced. Conversely, it is clear that two radius vectors given in magnitude and position, together with the time in which the celestial body traverses the intervening space, determine the entire orbit. This problem ranks among the most important in the theory of the motion of celestial bodies. It is rather difficult to solve, since the expression for the time in terms of the elements is transcendental and, moreover, quite complicated. This makes it all the more deserving of the utmost care. The solution to be given later seems to leave nothing further to be desired. We therefore hope that our readers will welcome our decision to save from oblivion the solution we often used before that one presented itself. It is always worthwhile to approach more difficult problems in several ways and to retain a good method even when we prefer a better one. We begin by explaining this earlier method.

\par\Needspace{6\baselineskip}\medskip
\hypertarget{en-native-114-article085}{}\pdfbookmark[2]{85.}{en-article-085}
\begin{center}\textbf{85.}\end{center}
We shall retain the symbols $r$, $r'$, $N$, $N'$, $p$, $e$, $\Pi$ with the same meanings as above. We denote the difference $N'-N$ by $\Delta$ and the time in which the celestial body moves from the earlier position to the later one by $t$. It is clear that if an approximate value of any one of the quantities $p$, $e$, $\Pi$ is known, the other two can be determined from it. The methods explained in the first section then give the time corresponding to the motion from the first position to the second. If this equals the prescribed time $t$, the assumed value of $p$, $e$, or $\Pi$ is the true one, and the orbit itself has already been found. Otherwise, repeating the calculation with another value differing slightly from the first will show how much the time changes for a small change in the value of $p$, $e$, or $\Pi$. Simple interpolation then gives a corrected value. If the calculation is repeated with that value, the resulting time will either agree exactly with the prescribed time or differ very little from it. With further corrections, we can therefore certainly attain as close an agreement as the logarithmic and trigonometric tables permit.

The problem is thus reduced to showing how, when the orbit is still entirely unknown, at least an approximate value of one of the quantities $p$, $e$, $\Pi$ can be \SourceLeaf{115}determined. We shall now give a method that yields the value of $p$ so precisely that for small values of $\Delta$ no further correction is needed. The first calculation then determines the entire orbit as precisely as the ordinary tables permit. We shall hardly ever need to use this method except for moderate values of $\Delta$. Given the intricacy of the problem, determining a still entirely unknown orbit can scarcely be attempted except with observations that are fairly close together or, more precisely, with observations between which the heliocentric motion is fairly small.

\par\Needspace{6\baselineskip}\medskip
\hypertarget{en-native-115-article086}{}\pdfbookmark[2]{86.}{en-article-086}
\begin{center}\textbf{86.}\end{center}
Let $v-\Pi$ be the true anomaly and denote the undetermined or variable radius vector corresponding to it by $\rho$. The area of the sector swept out by the celestial body in the time $t$ is $=\tfrac12\int\rho\rho\,\mathrm{d}v$, with the integral taken from $v=N$ to $v=N'$. Thus, taking $k$ in the sense of Art. 6, we have $kt\BareRoot{p}=\int\rho\rho\,\mathrm{d}v$. Now, if $\varphi x$ denotes any function of $x$, the formulas developed by \textsc{Cotes} are known to give successively closer approximations to the integral $\int\varphi x\mathbin{.}\mathrm{d}x$ taken from $x=u$ to $x=u+\Delta$. These formulas are
\[
\begin{gathered}
\begin{aligned}
&\tfrac12\Delta\{\varphi u+\varphi(u+\Delta)\}\\[4pt]
&\tfrac16\Delta\{\varphi u+4\varphi(u+\tfrac12\Delta)+\varphi(u+\Delta)\}\\[4pt]
&\tfrac18\Delta\{\varphi u+3\varphi(u+\tfrac13\Delta)+3\varphi(u+\tfrac23\Delta)+\varphi(u+\Delta)\}
\end{aligned}\\[4pt]
\text{etc.}
\end{gathered}
\]
\noindent For our purpose the first two formulas will suffice.

The first formula thus gives, in our problem, $\int\rho\rho\,\mathrm{d}v=\tfrac12\Delta(rr+r'r')=\dfrac{\Delta rr'}{\cos2\omega}$ if we set $\dfrac{r'}r=\operatorname{tang}(45^0+\omega)$. The first approximate value of $\BareRoot{p}$ will therefore be $=\dfrac{\Delta rr'}{kt\cos2\omega}$, which we set $=3a$.

The second formula gives the more accurate result $\int\rho\rho\,\mathrm{d}v=\tfrac16\Delta(rr+r'r'+4RR)$, where $R$ denotes the radius vector corresponding to the intermediate anomaly $\tfrac12N+\tfrac12N'-\Pi$. Expressing $p$ in terms of $r$, $R$, $r'$, $N$, $N+\tfrac12\Delta$, $N+\Delta$ by means of the formula given in Art. 82, we find
\[
p=\frac{4\sin\tfrac14\Delta^2\sin\tfrac12\Delta}{\left(\dfrac1r+\dfrac1{r'}\right)\sin\tfrac12\Delta-\dfrac1R\sin\Delta}\mathpunct{\raisebox{.45ex}{,}}
\]
\SourceLeaf{116}and hence
\[
\begin{aligned}
\frac{\cos\tfrac12\Delta}{R}&=\tfrac12\left(\frac1r+\frac1{r'}\right)-\frac{2\sin\tfrac14\Delta^2}{p}\\[4pt]
&=\frac{\cos\omega}{\BareRoot{(rr'\cos2\omega)}}-\frac{2\sin\tfrac14\Delta^2}{p}\mathpunct{\cdot}
\end{aligned}
\]
Thus, setting
\[
\frac{2\sin\tfrac14\Delta^2\BareRoot{(rr'\cos2\omega)}}{\cos\omega}=\delta,
\]
we obtain
\[
R=\frac{\cos\tfrac12\Delta\mathbin{.}\BareRoot{(rr'\cos2\omega)}}{\cos\omega\mathbin{.}\left(1-\dfrac{\delta}{p}\right)}\mathpunct{\raisebox{.45ex}{,}}
\]
from which we obtain the second approximate value of $\BareRoot{p}$
\[
\BareRoot{p}=a+\frac{2a\cos\tfrac12\Delta^2\cos2\omega^2}{\cos\omega^2\left(1-\dfrac{\delta}{p}\right)^2}=a+\frac{\varepsilon}{\left(1-\dfrac{\delta}{p}\right)^2}\mathpunct{\raisebox{.45ex}{,}}
\]
if we set $2a\left(\dfrac{\cos\tfrac12\Delta\cos2\omega}{\cos\omega}\right)^2=\varepsilon$. Writing $\pi$ for $\BareRoot{p}$, we can thus determine $\pi$ from the equation $(\pi-a)\left(1-\dfrac{\delta}{\pi\pi}\right)^2=\varepsilon$, which, when expanded, would be of the fifth degree. Let $\pi=q+\mu$, where $q$ is an approximate value of $\pi$ and $\mu$ is a very small quantity whose square and higher powers may be neglected.

This substitution gives
\[
\begin{aligned}
&(q-a)\left(1-\frac{\delta}{qq}\right)^2\\[4pt]
&\quad+\mu\left\{\left(1-\frac{\delta}{qq}\right)^2+\frac{4\delta(q-a)}{q^3}\left(1-\frac{\delta}{qq}\right)\right\}=\varepsilon,
\end{aligned}
\]
or
\[
\mu=\frac{\varepsilon q^5-(qq-aq)(qq-\delta)^2}{(qq-\delta)(q^3+3\delta q-4a\delta)}\mathpunct{\raisebox{.45ex}{,}}
\]
and hence
\[
\pi=\frac{\varepsilon q^5+(qq-\delta)(aqq+4\delta q-5a\delta)q}{(qq-\delta)(q^3+3\delta q-4a\delta)}\mathpunct{\cdot}
\]
In our problem we already have an approximate value of $\pi$, namely $=3a$. Substituting this value for $q$ in the preceding formula gives the corrected value
\[
\pi=\frac{243a^4\varepsilon+3a(9aa-\delta)(9aa+7\delta)}{(9aa-\delta)(27aa+5\delta)}\mathpunct{\cdot}
\]
With $\dfrac{\delta}{27aa}=\beta$ and $\dfrac{\varepsilon}{(1-3\beta)a}=\gamma$, the formula therefore takes the form $\pi=\dfrac{a(1+\gamma+21\beta)}{1+5\beta}$. The following five formulas contain all the operations needed to solve the problem.
\[
\begin{aligned}
\mathrm{I.}\qquad&\frac{r'}{r}=\operatorname{tang}(45^0+\omega)\\[6pt]
\mathrm{II.}\qquad&\frac{\Delta rr'}{3kt\cos2\omega}=a
\end{aligned}
\]
\SourceLeaf{117}
\[
\begin{aligned}
\mathrm{III.}\qquad&\frac{2\sin\tfrac14\Delta^2\BareRoot{(rr'\cos2\omega)}}{27aa\cos\omega}=\beta\\[6pt]
\mathrm{IV.}\qquad&\frac{2\cos\tfrac12\Delta^2\cos2\omega^2}{(1-3\beta)\cos\omega^2}=\gamma\\[6pt]
\mathrm{V.}\qquad&\frac{a(1+\gamma+21\beta)}{1+5\beta}=\BareRoot{p}.
\end{aligned}
\]

If we are willing to give up some of the precision of these formulas, we can develop still simpler expressions. Specifically, setting $\cos\omega$ and $\cos2\omega=1$ and expanding the value of $\BareRoot{p}$ in a series in powers of $\Delta$, we obtain the following after neglecting fourth and higher powers.
\[
\BareRoot{p}=a\left(3-\tfrac12\Delta\Delta+\frac{\Delta\Delta\BareRoot{rr'}}{18aa}\right),
\]
Here $\Delta$ must be expressed in parts of the radius. Setting $\dfrac{\Delta rr'}{kt}=\BareRoot{p'}$ therefore gives
\[
\mathrm{VI.}\qquad p=p'\left(1-\tfrac13\Delta\Delta+\frac{\Delta\Delta\BareRoot{rr'}}{3p'}\right).
\]
Similarly, expanding $\BareRoot{p}$ in a series in powers of $\sin\Delta$ and setting $\dfrac{rr'\sin\Delta}{kt}=\BareRoot{p''}$, we obtain
\[
\mathrm{VII.}\qquad\BareRoot{p}=\left(1+\frac{\sin\Delta^2\BareRoot{rr'}}{6p''}\right)\BareRoot{p''}
\]
or
\[
\mathrm{VIII.}\qquad p=p''+\tfrac13\sin\Delta^2\BareRoot{rr'}.
\]
Formulas VII and VIII agree with those given by the distinguished \textsc{Euler} in \textit{Theoria motus planetarum et cometarum} [p. 56]. Formula VI agrees with the one used in \textit{Recherches et calculs sur la vraie orbite elliptique de la comète de 1769}, p. 80.

\par\Needspace{6\baselineskip}\medskip
\hypertarget{en-native-117-article087}{}\pdfbookmark[2]{87.}{en-article-087}
\begin{center}\textbf{87.}\end{center}
The following examples illustrate how to use the preceding rules and also allow us to assess the degree of accuracy.

I. Let $\log r=0{,}330\,7640$, $\log r'=0{,}322\,2239$, $\Delta=7^0\,34'\,53''{,}73=27293''{,}73$, and $t=21{,}93391$ days. This gives $\omega=-33'\,47''{,}90$, and the calculation continues as follows.
\SourceLeaf{118}
\begin{center}

\end{center}
\noindent This value of $\log p$ differs from the true value by scarcely one unit in the seventh decimal place. In this example formula VI gives $\log p=0{,}395\,4822$, formula VII gives $0{,}395\,4780$, and finally formula VIII gives $0{,}395\,4754$.

II. Let $\log r=0{,}428\,2792$, $\log r'=0{,}406\,2033$, $\Delta=62^0\,55'\,16''{,}64$, and $t=259{,}88477$ days. This gives $\omega=-1^0\,27'\,20''{,}14$, $\log a=9{,}748\,2348$, $\beta=0{,}045\,3511\,4$, $\gamma=1{,}681\,121$, $\log\BareRoot{p}=0{,}219\,8013$, and $\log p=0{,}439\,6026$. The last value is $211$ units too small in the seventh decimal place. The true value in this example is $0{,}439\,6237$. Formula VI gives $0{,}436\,8730$, formula VII gives $0{,}415\,9824$, and finally formula VIII gives $0{,}405\,1103$. The last two values here differ so much from the true value that they cannot even serve as approximations.

\par\Needspace{6\baselineskip}\medskip
\hypertarget{en-native-118-article088}{}\pdfbookmark[2]{88.}{en-article-088}
\begin{center}\textbf{88.}\end{center}
The exposition of the \textit{second} method will give us occasion to work out a great many new and elegant relations. Since these relations take different forms for the different kinds of conic section, each kind must be treated separately. We shall begin with the ELLIPSE.

\SourceLeaf{119}Let $v$ and $v'$ be the true anomalies at the two positions, with $v$ referring to the earlier position. Let $E$ and $E'$ be the corresponding eccentric anomalies, and $r$ and $r'$ the corresponding radius vectors. Further, let $p$ be the semiparameter, $e=\sin\varphi$ the eccentricity, $a$ the semimajor axis, and $t$ the time taken to move from the first position to the second. Finally, let us set $v'-v=2f$, $v'+v=2F$, $E'-E=2g$, $E'+E=2G$, and $a\cos\varphi=\dfrac{p}{\cos\varphi}=b$. Combining formulas V and VI of Art. 8 now readily gives the following equations.
\[
\begin{aligned}
\mathrm{1)}\qquad&b\sin g=\sin f\mathbin{.}\BareRoot{rr'}\\[4pt]
\mathrm{2)}\qquad&b\sin G=\sin F\mathbin{.}\BareRoot{rr'}
\end{aligned}
\]
\[
\begin{aligned}
p\cos g={}&\{\cos\tfrac12v\cos\tfrac12v'\mathbin{.}(1+e)\\[3pt]
&\quad+\sin\tfrac12v\sin\tfrac12v'\mathbin{.}(1-e)\}\BareRoot{rr'}
\end{aligned}
\]
or
\[
\mathrm{3)}\qquad p\cos g=(\cos f+e\cos F)\BareRoot{rr'}
\]
and similarly
\[
\mathrm{4)}\qquad p\cos G=(\cos F+e\cos f)\BareRoot{rr'}.
\]
Combining equations 3 and 4 then gives
\[
\begin{aligned}
\mathrm{5)}\qquad&\cos f\mathbin{.}\BareRoot{rr'}=(\cos g-e\cos G)a\\[4pt]
\mathrm{6)}\qquad&\cos F\mathbin{.}\BareRoot{rr'}=(\cos G-e\cos g)a.
\end{aligned}
\]
From formula III of Art. 8 we obtain
\[
\begin{aligned}
\mathrm{7)}\qquad r'-r&=2ae\sin g\sin G\\[4pt]
r'+r&=2a-2ae\cos g\cos G\\[4pt]
&=2a\sin g^2+2\cos f\cos g\mathbin{.}\BareRoot{rr'},
\end{aligned}
\]
hence
\[
\mathrm{8)}\qquad a=\frac{r+r'-2\cos f\cos g\mathbin{.}\BareRoot{rr'}}{2\sin g^2}\mathpunct{\cdot}
\]
Let us set
\[
\mathrm{9)}\qquad\frac{\BareRoot{\dfrac{r'}r}+\BareRoot{\dfrac{r}{r'}}}{2\cos f}=1+2l,
\]
then we have
\[
\mathrm{10)}\qquad a=\frac{2(l+\sin\tfrac12g^2)\cos f\mathbin{.}\BareRoot{rr'}}{\sin g^2}
\]
and also $\BareRoot{a}=\pm\dfrac{\BareRoot{(2(l+\sin\tfrac12g^2)\cos f\mathbin{.}\BareRoot{rr'})}}{\sin g}\mathpunct{\raisebox{.45ex}{,}}$ where the upper or lower sign is to be taken according as $\sin g$ is positive or negative. Formula XII of Art. 8 \SourceLeaf{120}gives us the equation
\[
\begin{aligned}
\frac{kt}{a^{3/2}}&=E'-e\sin E'-E+e\sin E\\[4pt]
&=2g-2e\sin g\cos G\\[4pt]
&=2g-\sin2g+2\cos f\sin g\frac{\BareRoot{rr'}}a\mathpunct{\cdot}
\end{aligned}
\]
If we now substitute for $a$ in this equation its value from equation 10 and, for brevity, set
\[
\mathrm{11)}\qquad\frac{kt}{2^{3/2}\cos f^{3/2}(rr')^{3/4}}=m,
\]
then, after simplifying, we obtain
\[
\mathrm{12)}\qquad\pm m=(l+\sin\tfrac12g^2)^{1/2}+(l+\sin\tfrac12g^2)^{3/2}\left(\frac{2g-\sin2g}{\sin g^3}\right),
\]
where the upper or lower sign is to be placed before $m$ according as $\sin g$ is positive or negative.

Whenever the heliocentric motion is between $180^0$ and $360^0$, or more generally whenever $\cos f$ is negative, the quantity $m$ determined by formula 11 would be imaginary and $l$ would be negative. To avoid this, we adopt the following equations in place of equations 9 and 11 in this case.
\[
\begin{aligned}
\mathrm{9^*)}\qquad&\frac{\BareRoot{\dfrac{r'}r}+\BareRoot{\dfrac{r}{r'}}}{2\cos f}=1-2L\\[8pt]
\mathrm{11^*)}\qquad&\frac{kt}{2^{3/2}(-\cos f)^{3/2}(rr')^{3/4}}=M,
\end{aligned}
\]
From these we obtain the following in place of equations 10 and 12.
\[
\begin{aligned}
\mathrm{10^*)}\qquad a&=\frac{-2(L-\sin\tfrac12g^2)\cos f\mathbin{.}\BareRoot{rr'}}{\sin g^2}\\[8pt]
\mathrm{12^*)}\qquad\pm M&=-(L-\sin\tfrac12g^2)^{1/2}+(L-\sin\tfrac12g^2)^{3/2}\left(\frac{2g-\sin2g}{\sin g^3}\right),
\end{aligned}
\]
Here the choice of sign is made in the same way as before.

\par\Needspace{6\baselineskip}\medskip
\hypertarget{en-native-120-article089}{}\pdfbookmark[2]{89.}{en-article-089}
\begin{center}\textbf{89.}\end{center}
We now have two tasks. The first is to find the unknown $g$ as conveniently as possible from the transcendental equation 12, which admits no direct solution. The second is to deduce the elements themselves from the angle $g$ once it has been found. Before taking up these tasks, we shall describe a transformation \SourceLeaf{121}that simplifies the calculation of the auxiliary quantity $l$ or $L$ and gives a more elegant form to several formulas that will be developed later.

Specifically, we introduce the auxiliary angle $\omega$ determined by the formula
\[
\BareRoot[4]{\dfrac{r'}{r}}=\operatorname{tang}(45^0+\omega)
\]
and obtain
\[
\begin{aligned}
\BareRoot{\dfrac{r'}{r}}+\BareRoot{\dfrac{r}{r'}}
&=2+\{\operatorname{tang}(45^0+\omega)-\operatorname{cotang}(45^0+\omega)\}^2\\[4pt]
&=2+4\operatorname{tang}2\omega^2;
\end{aligned}
\]
from which we have
\[
\begin{aligned}
l&=\frac{\sin\tfrac12f^2}{\cos f}+\frac{\operatorname{tang}2\omega^2}{\cos f}\mathpunct{\raisebox{.45ex}{,}}\\[6pt]
L&=-\frac{\sin\tfrac12f^2}{\cos f}-\frac{\operatorname{tang}2\omega^2}{\cos f}\mathpunct{\cdot}
\end{aligned}
\]

\par\Needspace{6\baselineskip}\medskip
\hypertarget{en-native-121-article090}{}\pdfbookmark[2]{90.}{en-article-090}
\begin{center}\textbf{90.}\end{center}
We first consider the case in which the solution of equation 12 gives a value of $g$ small enough that $\dfrac{2g-\sin 2g}{\sin g^3}$ can be expanded in a series in powers of $\sin\tfrac12 g$. Denote this expression by $X$. Its numerator becomes
\[
=\dfrac{32}{3}\sin\tfrac12 g^3-\dfrac{16}{5}\sin\tfrac12 g^5-\dfrac47\sin\tfrac12 g^7-\text{etc.}
\]
The denominator becomes
\[
=8\sin\tfrac12 g^3-12\sin\tfrac12 g^5+3\sin\tfrac12 g^7+\text{etc.}
\]
Hence $X$ takes the form
\[
\dfrac43+\dfrac85\sin\tfrac12 g^2+\dfrac{64}{35}\sin\tfrac12 g^4+\text{etc.}
\]
To find the rule governing the successive coefficients, we differentiate the equation $X\sin g^3=2g-\sin 2g$, which gives
\[
3X\cos g\sin g^2+\sin g^3\dfrac{\mathrm{d}X}{\mathrm{d}g}=2-2\cos 2g=4\sin g^2;
\]
Further, setting $\sin\tfrac12 g^2=x$ gives $\dfrac{\mathrm{d}x}{\mathrm{d}g}=\tfrac12\sin g$, from which we obtain
\[
\dfrac{\mathrm{d}X}{\mathrm{d}x}=\dfrac{8-6X\cos g}{\sin g^2}=\dfrac{4-3X(1-2x)}{2x(1-x)}\mathpunct{\raisebox{.45ex}{,}}
\]
and therefore
\[
(2x-2xx)\dfrac{\mathrm{d}X}{\mathrm{d}x}=4-(3-6x)X.
\]
\SourceLeaf{122}If we therefore set
\[
X=\tfrac43(1+\alpha x+\beta xx+\gamma x^3+\delta x^4+\text{etc.}),
\]
we obtain the equation
\[
\begin{gathered}
\tfrac83\{\alpha x+(2\beta-\alpha)xx+(3\gamma-2\beta)x^3+(4\delta-3\gamma)x^4+\text{etc.}\}
\\[4pt]
=(8-4\alpha)x+(8\alpha-4\beta)xx+(8\beta-4\gamma)x^3+(8\gamma-4\delta)x^4+\text{etc.},
\end{gathered}
\]
which must be an identity. It follows that $\alpha=\tfrac65$, $\beta=\tfrac87\alpha$, $\gamma=\tfrac{10}{9}\beta$, $\delta=\tfrac{12}{11}\gamma$ etc. The rule for the successive coefficients is evident. We therefore have
\[
\begin{aligned}
X={}&\tfrac43+\dfrac{4\mathbin{.}6}{3\mathbin{.}5}x+\dfrac{4\mathbin{.}6\mathbin{.}8}{3\mathbin{.}5\mathbin{.}7}xx+\dfrac{4\mathbin{.}6\mathbin{.}8\mathbin{.}10}{3\mathbin{.}5\mathbin{.}7\mathbin{.}9}x^3
\\[4pt]
&+\dfrac{4\mathbin{.}6\mathbin{.}8\mathbin{.}10\mathbin{.}12}{3\mathbin{.}5\mathbin{.}7\mathbin{.}9\mathbin{.}11}x^4+\text{etc.}
\end{aligned}
\]

This series can be transformed into the following continued fraction.
\[
X=\cfrac{\tfrac43}{1-\cfrac{\tfrac65x}{1+\cfrac{\tfrac{2}{5\mathbin{.}7}x}{1-\cfrac{\tfrac{5\mathbin{.}8}{7\mathbin{.}9}x}{1-\cfrac{\tfrac{1\mathbin{.}4}{9\mathbin{.}11}x}{1-\cfrac{\tfrac{7\mathbin{.}10}{11\mathbin{.}13}x}{1-\cfrac{\tfrac{3\mathbin{.}6}{13\mathbin{.}15}x}{1-\cfrac{\tfrac{9\mathbin{.}12}{15\mathbin{.}17}x}{1-\text{etc.}}}}}}}}}
\]
The rule governing the coefficients $\tfrac65$, $-\tfrac{2}{5\mathbin{.}7}$, $\tfrac{5\mathbin{.}8}{7\mathbin{.}9}$, $\tfrac{1\mathbin{.}4}{9\mathbin{.}11}$ etc. is evident. The $n^{\mathrm{th}}$ term of this series for even $n$ is $=\dfrac{(n-3)n}{(2n+1)(2n+3)}$, and for odd $n$ it is $=\dfrac{(n+2)(n+5)}{(2n+1)(2n+3)}$. To develop this subject further\HistoricalNoteEight{See Vol. III, p. 135.]} would take us too far from our purpose. If we now set
\[
\cfrac{x}{1+\cfrac{\tfrac{2}{5\mathbin{.}7}x}{1-\cfrac{\tfrac{5\mathbin{.}8}{7\mathbin{.}9}x}{1-\cfrac{\tfrac{1\mathbin{.}4}{9\mathbin{.}11}x}{1-\text{etc.}}}}}=x-\xi,
\]
\SourceLeaf{123}we obtain $X=\dfrac{1}{\frac34-\frac{9}{10}(x-\xi)}\mathpunct{\raisebox{.45ex}{,}}$ and $\xi=x-\frac56+\frac{10}{9X}\mathpunct{\raisebox{.45ex}{,}}$ or
\[
\xi=\dfrac{\sin g^3-\frac34(2g-\sin 2g)(1-\frac65\sin\frac12 g^2)}{\frac{9}{10}(2g-\sin 2g)}\mathpunct{\cdot}
\]

The numerator of this expression is of the seventh order and the denominator of the third order, so that $\xi$ is of the fourth order, if $g$ is taken as a quantity of the first order, or $x$ as one of the second order. It follows that this formula is unsuitable for the accurate numerical calculation of $\xi$ whenever $g$ is an angle of no great size. For this purpose, the following formulas are convenient in that case. They differ in the order of the numerators in the fractional coefficients, and the first is readily derived from the assumed value of $x-\xi$\footnote{The derivation of the second presupposes certain less obvious transformations, to be explained on another occasion [Vol. III, p. 137].
\par [Manuscript note:] We obtain
\[
\xi=\dfrac{2}{35}xx\dfrac{1+\frac{2\mathbin{.}8}{9}x+\frac{3\mathbin{.}8\mathbin{.}10}{9\mathbin{.}11}xx+\frac{4\mathbin{.}8\mathbin{.}10\mathbin{.}12}{9\mathbin{.}11\mathbin{.}13}x^3+\text{etc.}}{1+\frac65x+\frac{6\mathbin{.}8}{5\mathbin{.}7}xx+\frac{6\mathbin{.}8\mathbin{.}10}{5\mathbin{.}7\mathbin{.}9}x^3+\text{etc.}}\mathpunct{\cdot}
\]
Thus, setting $1+\frac{2\mathbin{.}8}{9}x+\frac{3\mathbin{.}8\mathbin{.}10}{9\mathbin{.}11}xx+\text{etc.}=A$ gives $\xi=\dfrac{\frac{2}{35}Axx(1-\frac65x)}{1-\frac{12}{175}Axx}\mathpunct{\cdot}$ We also have
\[
A=(1-x)^{-\frac32}\left(1+\frac{1\mathbin{.}5}{2\mathbin{.}9}x+\frac{1\mathbin{.}3\mathbin{.}5\mathbin{.}7}{2\mathbin{.}4\mathbin{.}9\mathbin{.}11}xx+\text{etc.}\right).
\]
}:
\[
\mathrm{13)}\qquad \xi=\cfrac{\tfrac{2}{35}xx}{1+\tfrac{2}{35}x-\cfrac{\tfrac{40}{63}x}{1-\cfrac{\tfrac{4}{99}x}{1-\cfrac{\tfrac{70}{143}x}{1-\cfrac{\tfrac{18}{195}x}{1-\cfrac{\tfrac{108}{255}x}{1-\text{etc.}}}}}}}
\]
or
\[
\xi=\cfrac{\tfrac{2}{35}xx}{1-\tfrac{18}{35}x-\cfrac{\tfrac{4}{63}x}{1-\cfrac{\tfrac{40}{99}x}{1-\cfrac{\tfrac{18}{143}x}{1-\cfrac{\tfrac{70}{195}x}{1-\cfrac{\tfrac{40}{255}x}{1-\text{etc.}}}}}}}
\]
\SourceLeaf{124}In the third table appended to this work, for all values of $x$ from 0 to 0,3 in steps of one thousandth, we find the corresponding values of $\xi$ calculated to seven decimal places. The table shows at a glance how small $\xi$ is for moderate values of $g$. For example, for $E'-E=10^0$, or $g=5^0$, where $x=0{,}00190$, we have $\xi=0{,}000\ 0002$. It would have been superfluous to extend the table farther, since its last entry $x=0{,}3$ corresponds to $g=66^0 25'$ or $E'-E=132^0 50'$. The third column of the table, which contains values of $\xi$ corresponding to negative values of $x$, will be explained in its place below.

\par\Needspace{6\baselineskip}\medskip
\hypertarget{en-native-124-article091}{}\pdfbookmark[2]{91.}{en-article-091}
\begin{center}\textbf{91.}\end{center}
In the case under consideration, the upper sign in equation 12 must clearly be taken. Introducing the quantity $\xi$ puts this equation in the form
\[
m=(l+x)^{\frac12}+\dfrac{(l+x)^{\frac32}}{\frac34-\frac{9}{10}(x-\xi)}\mathpunct{\cdot}
\]
Thus, by setting $\BareRoot{(l+x)}=\dfrac{m}{y}\mathpunct{\raisebox{.45ex}{,}}$ and
\[
\mathrm{14)}\qquad \dfrac{mm}{\frac56+l+\xi}=h,
\]
and carrying out the reductions, we obtain
\[
\mathrm{15)}\qquad h=\dfrac{(y-1)yy}{y+\frac13}\mbox{\HistoricalDisplayNoteMark}.
\]
\noindent\HistoricalDisplayNoteText{Manuscript note:]
\[
y-1=\dfrac{l+x}{\frac34-\frac{9}{10}(x-\xi)}
\]
\[
y=1+\frac{10}{9}h-\frac{110}{81}hh+\frac{2410}{729}h^3-\text{etc.}
\]
\[
yy=1+\frac{20}{9}h-\frac{40}{27}hh+\frac{2620}{729}h^3-\text{etc.}
\]
\[
\dfrac{1}{yy}=1-\frac{20}{9}h+\frac{520}{81}hh-\frac{5140}{243}h^3+\text{etc.}
\]
}If we may therefore regard $h$ as known, the cubic equation determines $y$, and then we have
\[
\mathrm{16)}\qquad x=\dfrac{mm}{yy}-l.
\]
Although $h$ involves the still unknown quantity $\xi$, we may neglect it in the \SourceLeaf{125}first approximation and take $h$ to be $\dfrac{mm}{\frac56+l}\mathpunct{\raisebox{.45ex}{,}}$ since $\xi$ is certainly always very small in the case under consideration. Equations 15 and 16 then give $y$ and $x$. From $x$, Table III gives $\xi$, with which formula 14 gives the corrected value of $h$. Repeating the same calculation with this value gives corrected values of $y$ and $x$. These generally differ so little from their previous values that $\xi$, taken again from Table III, has the same value as before. Otherwise the calculation must be repeated until this value ceases to change. As soon as $x$ has been found, $g$ is obtained from the formula $\sin\tfrac12 g^2=x$.

These rules apply to the first case, where $\cos f$ is positive. In the other case, where it is negative, we set $\BareRoot{(L-x)}=\dfrac{M}{Y}$ and
\[
\mathrm{14}^{\ast}\mathrm{)}\qquad \dfrac{MM}{L-\frac56-\xi}=H,
\]
so that equation $12^{\ast}$, after reduction, becomes
\[
\mathrm{15}^{\ast}\mathrm{)}\qquad H=\dfrac{(Y+1)YY}{Y-\frac13}\mathpunct{\cdot}
\]
This cubic equation thus determines $Y$ from $H$, and $x$ is in turn obtained from the equation
\[
\mathrm{16}^{\ast}\mathrm{)}\qquad x=L-\dfrac{MM}{YY}\mathpunct{\cdot}
\]
For the first approximation we take $H$ to have the value $\dfrac{MM}{L-\frac56}\mathpunct{\raisebox{.45ex}{;}}$ using the value of $x$ obtained from it by equations $15^{\ast}$ and $16^{\ast}$, we take $\xi$ from Table III. Formula $14^{\ast}$ then gives the corrected value of $H$, with which we repeat the calculation in the same way. Finally, from $x$ we determine the angle $g$ in the same way as in the first case.

\par\Needspace{6\baselineskip}\medskip
\hypertarget{en-native-125-article092}{}\pdfbookmark[2]{92.}{en-article-092}
\begin{center}\textbf{92.}\end{center}
Although equations 15 and $15^{\ast}$ can have three real roots in certain cases, there will never be any doubt as to which one to take in our problem. Since $h$ is clearly positive, it follows readily from the theory of equations that equation 15 has just one positive root together with either two imaginary or two negative roots. Since $y=\dfrac{m}{\BareRoot{(l+x)}}$ must be positive, clearly no uncertainty \SourceLeaf{126}remains here. As for equation $15^{\ast}$, we first note that $L$ must be greater than 1. This is easily proved by writing the equation given in Art. 89 in the form $L=1+\dfrac{\cos\tfrac12 f^2}{-\cos f}+\dfrac{\operatorname{tang}2\omega^2}{-\cos f}$. Further, substituting in equation $12^{\ast}$ for $M$ the expression $Y\BareRoot{(L-x)}$ gives $Y+1=(L-x)X$, and hence
\[
\begin{aligned}
Y+1>(1-x)X>{}&\tfrac43+\dfrac{4}{3\mathbin{.}5}x+\dfrac{4\mathbin{.}6}{3\mathbin{.}5\mathbin{.}7}xx
\\[4pt]
&+\dfrac{4\mathbin{.}6\mathbin{.}8}{3\mathbin{.}5\mathbin{.}7\mathbin{.}9}x^3+\text{etc.}>\tfrac43,
\end{aligned}
\]
and consequently $Y>\tfrac13$. Thus, if we set $Y=\tfrac13+Y'$, then $Y'$ must be positive, and equation $15^{\ast}$ becomes
\[
Y'^3+2Y'Y'+(1-H)Y'+\tfrac{4}{27}-\tfrac29H=0,
\]
which, as the theory of equations readily shows, cannot have more than one positive root. It follows that equation $15^{\ast}$ has exactly one root greater than $\tfrac13$\footnote{Provided that we assume the problem really admits a solution.}, and this is the only root we take for our problem\nobreak\HistoricalNoteDouble{Manuscript note:] Equation $15^{\ast}$ has
\par 1) One real negative root, along with two imaginary roots, when $H$ lies between the limits 0 and $\dfrac{+1+\BareRoot{5}}{6}$.
\par 2) Three real roots, one of them positive, when $H$ lies between $\dfrac{+1-\BareRoot{5}}{6}$ and 0.
\par 3) One real positive root and two imaginary roots when $H$ lies between $-\infty$ and $\dfrac{+1-\BareRoot{5}}{6}\mathpunct{\cdot}$
\par 4) Three real roots, one of them negative, when $H$ lies between $\dfrac{+1+\BareRoot{5}}{6}$ and $+\infty$.
\par Clearly, then, only case 4 can apply here, in which there are two positive roots. One of them is always less than $\dfrac{-1+\BareRoot{5}}{6}\mathpunct{\raisebox{.45ex}{,}}$ and the other is greater, so only the latter can be admissible.
\par From the procedure indicated in the text, it is clear that the last equation could have two positive roots only if $1-H$ were negative and $\tfrac{4}{27}-\tfrac29H$ positive at the same time. This is clearly impossible, since $\tfrac{4}{27}-\tfrac29H=\tfrac29(1-H)-\tfrac{2}{27}$.
}.

\par\Needspace{6\baselineskip}\medskip
\hypertarget{en-native-126-article093}{}\pdfbookmark[2]{93.}{en-article-093}
\begin{center}\textbf{93.}\end{center}
To make the solution of equation 15 as convenient as possible in the cases most frequent in practice, we append a special table (Table II) at the end of this work. For values of $h$ from 0 to 0,6, it gives the corresponding logarithms of $yy$, computed with the greatest care to seven decimal places. The argument $h$ increases from 0 to 0,04 in steps of one ten-thousandth, so the second differences of $\log yy$ are made to \SourceLeaf{127}vanish. Thus simple interpolation suffices in this part of the table. Since the table would have become very large had it used the same spacing throughout, from $h=0{,}04$ to the end it had to proceed in steps of one thousandth only. In this latter part we must therefore take account of the second differences if we wish to avoid errors of a few units in the seventh digit. In practice, however, smaller values of $h$ are by far the most frequent.

Both equation 15, when $h$ exceeds the limit of the table, and equation $15^{\ast}$ can be solved without difficulty by the indirect method or by other sufficiently well-known methods. It is also worth noting that a small value of $g$ can occur together with a negative value of $\cos f$ only in very eccentric orbits, as will be apparent from equation 20, to be given below in Art. 95\footnote{This equation shows that, if $\cos f$ is negative, $\varphi$ must certainly be greater than $90^0-g$.}.

\par\Needspace{6\baselineskip}\medskip
\hypertarget{en-native-127-article094}{}\pdfbookmark[2]{94.}{en-article-094}
\begin{center}\textbf{94.}\end{center}
The treatment of equations 12 and $12^{\ast}$ explained in Arts. 91, 92, and 93 rests on the assumption that the angle $g$ is not too large and is certainly below the limit $66^0\,25'$, beyond which we do not extend Table III. When this assumption does not hold, those equations need no such elaborate treatment. They can always be solved \textit{without changing their form}, very reliably and conveniently, by trial. \textit{Reliably}, because the value of the expression $\dfrac{2g-\sin 2g}{\sin g^3}\mathpunct{\raisebox{.45ex}{,}}$ in which $2g$ is of course to be expressed in parts of the radius, can be computed from trigonometric tables \textit{with full precision} for larger values of $g$, which is impossible while $g$ is a small angle. \textit{Conveniently}, because heliocentric positions separated by so large an interval will scarcely ever be used to determine an orbit that is still entirely unknown, and from any knowledge of the orbit an approximate value of $g$ follows almost effortlessly by equation 1 or 3 of Art. 88. Finally, from the approximate value of $g$ a few trials will always yield the corrected value, satisfying equation 12 or $12^{\ast}$ to any desired precision. Moreover, whenever the two given heliocentric positions span more than one complete revolution, we must bear in mind that the eccentric anomaly will have completed just as many full revolutions, so that the angles $E'-E$ and $v'-v$ both \SourceLeaf{128}lie either between 0 and $360^0$ or between corresponding multiples of a full revolution. Thus $f$ and $g$ both lie either between 0 and $180^0$ or between corresponding multiples of a half revolution. Finally, if the orbit were entirely unknown, and it were therefore uncertain whether the celestial body, in passing from the first radius vector to the second, had traversed only part of a revolution or had in addition completed one or more full revolutions, our problem might in some cases admit several different solutions. We pass over this case here, as it will scarcely ever occur in practice.

\par\Needspace{10\baselineskip}\medskip
\hypertarget{en-native-128-article095}{}\pdfbookmark[2]{95.}{en-article-095}
\begin{center}\textbf{95.}\end{center}
We turn to the second task, determining the elements once the angle $g$ has been found. The semimajor axis is obtained immediately from formulas 10 and $10^{\ast}$. The following formulas may also be used in their place.
\[
\begin{aligned}
\mathrm{17)}\qquad a&=\dfrac{2mm\cos f\mathpunct{.}\BareRoot{rr'}}{yy\sin g^2}=\dfrac{kktt}{4yyrr'\cos f^2\sin g^2}\\[6pt]
\mathrm{17}^{\ast}\mathrm{)}\qquad a&=\dfrac{-2MM\cos f\mathpunct{.}\BareRoot{rr'}}{YY\sin g^2}=\dfrac{kktt}{4YYrr'\cos f^2\sin g^2}\mathpunct{\cdot}
\end{aligned}
\]
The semiminor axis $b=\BareRoot{ap}$ is obtained from equation 1, which, when combined with the preceding equations, gives
\[
\begin{aligned}
\mathrm{18)}\qquad p&=\left(\dfrac{yrr'\sin 2f}{kt}\right)^2\\[6pt]
\mathrm{18}^{\ast}\mathrm{)}\qquad p&=\left(\dfrac{Yrr'\sin 2f}{kt}\right)^2\mathpunct{\cdot}
\end{aligned}
\]
The area of the elliptic sector bounded by the two radius vectors and the elliptic arc is $=\frac12 kt\BareRoot{p}$, and the area of the triangle bounded by the same radius vectors and the chord is $=\frac12 rr'\sin 2f$. Hence the ratio of the sector to the triangle is $y:1$ or $Y:1$. This observation is of the greatest importance and also illustrates equations 12 and $12^{\ast}$ very neatly. It is clear from this that the terms $m$, $(l+x)^{\frac12}$, $X(l+x)^{\frac32}$ in equation 12 and in equation $12^{\ast}$ the terms $M$, $(L-x)^{\frac12}$, $X(L-x)^{\frac32}$ are proportional, respectively, to the area of the sector (between the radius vectors and the elliptic arc), the area of the triangle (between the radius vectors and the chord), and the area of the segment (between the arc and the chord). Clearly the first area equals either the sum or the difference of the other two, according as $v'-v$ lies between 0 and $180^0$ or between $180^0$ and $360^0$. If $v'-v$ is greater than $360^0$, the area of the entire ellipse must be counted in the area of the \SourceLeaf{129}sector and in that of the segment once for each complete revolution in the motion.

Since $b$ is $=a\cos\varphi$, combining equations 1, 10, and $10^{\ast}$ further gives
\[
\begin{aligned}
\mathrm{19)}\qquad \cos\varphi&=\dfrac{\sin g\operatorname{tang}f}{2(l+\sin\frac12 g^2)}\\[6pt]
\mathrm{19}^{\ast}\mathrm{)}\qquad \cos\varphi&=\dfrac{-\sin g\operatorname{tang}f}{2(L-\sin\frac12 g^2)}\mathpunct{\raisebox{.45ex}{,}}
\end{aligned}
\]
Substituting for $l$ and $L$ their values from Art. 89 then gives
\[
\mathrm{20)}\qquad \cos\varphi=\dfrac{\sin f\sin g}{1-\cos f\cos g+2\operatorname{tang}2\omega^2}\mathpunct{\cdot}
\]
This formula is unsuitable for the accurate calculation of the eccentricity when it is small. The following, more suitable formula is easily derived from it.
\[
\mathrm{21)}\qquad \operatorname{tang}\tfrac12\varphi^2=\dfrac{\sin\frac12(f-g)^2+\operatorname{tang}2\omega^2}{\sin\frac12(f+g)^2+\operatorname{tang}2\omega^2}\mathpunct{\raisebox{.45ex}{,}}
\]
It can also be given the following form by multiplying the numerator and denominator by $\cos 2\omega^2$.
\[
\mathrm{22)}\qquad \operatorname{tang}\tfrac12\varphi^2=\dfrac{\sin\frac12(f-g)^2+\cos\frac12(f-g)^2\sin 2\omega^2}{\sin\frac12(f+g)^2+\cos\frac12(f+g)^2\sin 2\omega^2}\mathpunct{\cdot}
\]
With either formula (using, if desired, auxiliary angles whose tangents are $\dfrac{\operatorname{tang}2\omega}{\sin\frac12(f-g)}\mathpunct{\raisebox{.45ex}{,}}$ $\dfrac{\operatorname{tang}2\omega}{\sin\frac12(f+g)}$ for the former, or $\dfrac{\sin 2\omega}{\operatorname{tang}\frac12(f-g)}\mathpunct{\raisebox{.45ex}{,}}$ $\dfrac{\sin 2\omega}{\operatorname{tang}\frac12(f+g)}$ for the latter), the angle $\varphi$ can always be determined with full precision.

The following formula may be used to determine the angle $G$. It follows directly by combining equations 5 and 7 with the unnumbered equation that follows the latter.
\[
\mathrm{23)}\qquad \operatorname{tang}G=\dfrac{(r'-r)\sin g}{(r'+r)\cos g-2\cos f\mathpunct{.}\BareRoot{rr'}}\mathpunct{\raisebox{.45ex}{,}}
\]
Introducing $\omega$ readily gives
\[
\mathrm{24)}\qquad \operatorname{tang}G=\dfrac{\sin g\sin 2\omega}{\cos 2\omega^2\sin\frac12(f-g)\sin\frac12(f+g)+\sin 2\omega^2\cos g}\mathpunct{\cdot}
\]
The remaining ambiguity is easily resolved with equation 7, which shows that $G$ must be taken between 0 and $180^0$ or between $180^0$ and $360^0$ according as the numerator in these two formulas is positive or negative.

\SourceLeaf{130}Combining equation 3 with the equations below, which come directly from equation II of Art. 8,
\[
\begin{aligned}
\dfrac1r-\dfrac1{r'}&=\dfrac{2e}{p}\sin f\sin F\\[6pt]
\dfrac1r+\dfrac1{r'}&=\dfrac2p+\dfrac{2e}{p}\cos f\cos F,
\end{aligned}
\]
readily gives the following formula.
\[
\mathrm{25)}\qquad \operatorname{tang}F=\dfrac{(r'-r)\sin f}{2\cos g\mathpunct{.}\BareRoot{rr'}-(r'+r)\cos f}\mathpunct{\raisebox{.45ex}{,}}
\]
Introducing the angle $\grave{\omega}$ into it gives
\[
\mathrm{26)}\qquad \operatorname{tang}F=\dfrac{\sin f\sin 2\omega}{\cos 2\omega^2\sin\frac12(f-g)\sin\frac12(f+g)-\sin 2\omega^2\cos f}\mathpunct{\cdot}
\]
The ambiguity is resolved here in the same way as before. — Once the angles $F$ and $G$ have been found, we have $v=F-f$, $v'=F+f$, from which the position of the perihelion will be \raisebox{.45ex}{.}known. We also have $E=G-g$, $E'=G+g$. Finally, the mean motion during the time $t$ is $=\dfrac{kt}{a^{\frac32}}=2g-2e\cos G\sin g$. The agreement of these expressions serves to check the calculation. The epoch of the mean anomaly corresponding to the instant midway between the two given instants is $G-e\sin G\cos g$ and may be transferred to any other time at will. It is somewhat more convenient still to compute the mean anomalies for the two given instants by the formulas $E-e\sin E$ and $E'-e\sin E'$, and to check the calculation by comparing their difference with $\dfrac{kt}{a^{\frac32}}$.

\par\Needspace{6\baselineskip}\medskip
\hypertarget{en-native-130-article096}{}\pdfbookmark[2]{96.}{en-article-096}
\begin{center}\textbf{96.}\end{center}
The equations given in the preceding article are so elegant that they seem to leave nothing further to be desired. Nevertheless, some other formulas can be derived by which the orbital elements are determined still more elegantly and conveniently. The derivation of these formulas, however, is a little more involved.

We take up again the following equations from Art. 8, giving them new numbers for convenience.
\[
\mathrm{I.}\qquad \sin\tfrac12 v\mathpunct{.}\BareRoot{\dfrac{r}{a}}=\sin\tfrac12 E\mathpunct{.}\BareRoot{(1+e)}
\]
\SourceLeaf{131}
\[
\begin{aligned}
\mathrm{II.}\qquad \cos\tfrac12 v\mathpunct{.}\BareRoot{\dfrac{r}{a}}&=\cos\tfrac12 E\mathpunct{.}\BareRoot{(1-e)}\\[6pt]
\mathrm{III.}\qquad \sin\tfrac12 v'\mathpunct{.}\BareRoot{\dfrac{r'}{a}}&=\sin\tfrac12 E'\mathpunct{.}\BareRoot{(1+e)}\\[6pt]
\mathrm{IV.}\qquad \cos\tfrac12 v'\mathpunct{.}\BareRoot{\dfrac{r'}{a}}&=\cos\tfrac12 E'\mathpunct{.}\BareRoot{(1-e)}.
\end{aligned}
\]
We multiply I by $\sin\frac12(F+g)$ and II by $\cos\frac12(F+g)$. Adding the products gives
\[
\begin{aligned}
\cos\tfrac12(f+g)\mathpunct{.}\BareRoot{\dfrac{r}{a}}&=\sin\tfrac12 E\sin\tfrac12(F+g)\mathpunct{.}\BareRoot{(1+e)}\\[4pt]
&\quad+\cos\tfrac12 E\cos\tfrac12(F+g)\mathpunct{.}\BareRoot{(1-e)}
\end{aligned}
\]
or, since $\BareRoot{(1+e)}=\cos\frac12\varphi+\sin\frac12\varphi$ and $\BareRoot{(1-e)}=\cos\frac12\varphi-\sin\frac12\varphi$,
\[
\begin{aligned}
\cos\tfrac12(f+g)\mathpunct{.}\BareRoot{\dfrac{r}{a}}&=\cos\tfrac12\varphi\cos(\tfrac12 F-\tfrac12 G+g)\\[4pt]
&\quad-\sin\tfrac12\varphi\cos\tfrac12(F+G).
\end{aligned}
\]
In exactly the same way, multiplying III by $\sin\frac12(F-g)$ and IV by $\cos\frac12(F-g)$ and adding the products gives
\[
\begin{aligned}
\cos\tfrac12(f+g)\mathpunct{.}\BareRoot{\dfrac{r'}{a}}&=\cos\tfrac12\varphi\cos(\tfrac12 F-\tfrac12 G-g)\\[4pt]
&\quad-\sin\tfrac12\varphi\cos\tfrac12(F+G).
\end{aligned}
\]
Subtracting the preceding equation from this one gives
\[
\cos\tfrac12(f+g)\mathpunct{.}\left(\BareRoot{\dfrac{r'}{a}}-\BareRoot{\dfrac{r}{a}}\right)=2\cos\tfrac12\varphi\sin g\sin\tfrac12(F-G)
\]
or, on introducing the auxiliary angle $\omega$,
\[
\begin{aligned}
\mathrm{27)}\qquad &\cos\tfrac12(f+g)\operatorname{tang}2\omega\\[4pt]
&=\sin\tfrac12(F-G)\cos\tfrac12\varphi\sin g\mathpunct{.}\BareRoot[4]{\dfrac{aa}{rr'}}\mathpunct{\cdot}
\end{aligned}
\]
By exactly similar transformations, which we leave the experienced reader to work out, we find
\[
\begin{aligned}
\mathrm{28)}\qquad &\dfrac{\sin\frac12(f+g)}{\cos 2\omega}\\[4pt]
&=\cos\tfrac12(F-G)\cos\tfrac12\varphi\sin g\mathpunct{.}\BareRoot[4]{\dfrac{aa}{rr'}}\\[8pt]
\mathrm{29)}\qquad &\cos\tfrac12(f-g)\operatorname{tang}2\omega\\[4pt]
&=\sin\tfrac12(F+G)\sin\tfrac12\varphi\sin g\mathpunct{.}\BareRoot[4]{\dfrac{aa}{rr'}}\\[8pt]
\mathrm{30)}\qquad &\dfrac{\sin\frac12(f-g)}{\cos 2\omega}\\[4pt]
&=\cos\tfrac12(F+G)\sin\tfrac12\varphi\sin g\mathpunct{.}\BareRoot[4]{\dfrac{aa}{rr'}}\mathpunct{\cdot}
\end{aligned}
\]
Since the left-hand sides of these four equations are known quantities, from 27 and 28 we determine $\frac12(F-G)$ and $\cos\frac12\varphi\sin g\mathpunct{.}\BareRoot[4]{\dfrac{aa}{rr'}}=P$, and likewise from 29 and 30 we determine $\frac12(F+G)$ and $\sin\frac12\varphi\sin g\mathpunct{.}\BareRoot[4]{\dfrac{aa}{rr'}}=Q$. The ambiguity in \SourceLeaf{132}determining the angles $\frac12(F-G)$ and $\frac12(F+G)$ is to be resolved so that $P$ and $Q$ have the same sign as $\sin g$. From $P$ and $Q$ we then derive $\frac12\varphi$ and $\sin g\mathpunct{.}\BareRoot[4]{\dfrac{aa}{rr'}}=R$. From $R$ we can deduce $a=\dfrac{RR\BareRoot{rr'}}{\sin g^2}\mathpunct{\raisebox{.45ex}{,}}$ and $p=\dfrac{\sin f^2\BareRoot{rr'}}{RR}\mathpunct{\raisebox{.45ex}{,}}$ unless we prefer to use that quantity, which must come out $=\pm\BareRoot{\{2(l+\sin\frac12 g^2)\cos f\}}$, $=\pm\BareRoot{\{-2(L-\sin\frac12 g^2)\cos f\}}$, solely to check the calculation. In that case $a$ and $p$ are most conveniently determined by the formulas
\[
b=\dfrac{\sin f\mathpunct{.}\BareRoot{rr'}}{\sin g}\mathpunct{\raisebox{.45ex}{,}}\qquad a=\dfrac{b}{\cos\varphi}\mathpunct{\raisebox{.45ex}{,}}\qquad p=b\cos\varphi.
\]
Several equations from Arts. 88 and 95 may also be used at will to check the calculation. To these we add the following.
\[
\begin{aligned}
\dfrac{2\operatorname{tang}2\omega}{\cos 2\omega}\BareRoot{\dfrac{rr'}{aa}}&=e\sin G\sin g\\[6pt]
\dfrac{2\operatorname{tang}2\omega}{\cos 2\omega}\BareRoot{\dfrac{pp}{rr'}}&=e\sin F\sin f\\[6pt]
\dfrac{2\operatorname{tang}2\omega}{\cos 2\omega}&=\operatorname{tang}\varphi\sin G\sin f=\operatorname{tang}\varphi\sin F\sin g.
\end{aligned}
\]
Finally, the mean motion and the epoch of the mean anomaly are found in the same way as in the preceding article.

\par\Needspace{6\baselineskip}\medskip
\hypertarget{en-native-132-article097}{}\pdfbookmark[2]{97.}{en-article-097}
\begin{center}\textbf{97.}\end{center}
To illustrate the method developed from Art. 88 onward, we return to the two examples of Art. 87. It scarcely needs pointing out that the meaning assigned so far to the auxiliary angle $\omega$ should be distinguished from the one the same symbol had in Arts. 86 and 87.

I. In the first example we have $f=3^0\,47'\,26''{,}865$ and furthermore
\[
\begin{gathered}
\log\dfrac{r'}r=9{,}991\,4599,\qquad
\log\operatorname{tang}(45^0+\omega)=9{,}997\,8649\,75,\\
\omega=-8'\,27''{,}006.
\end{gathered}
\]
\noindent Hence, by Art. 89,

\begin{center}

\end{center}

\noindent\SourceLeaf{133}and consequently $l=0{,}001\,1205\,691$, $\tfrac56+l=0{,}834\,4539$. Further, we obtain $\log kt=9{,}576\,6974$

\begin{center}
%
\end{center}

\noindent The approximate value is therefore $h=0{,}002\,2504\,7$, to which $\log yy=0{,}002\,1633$ corresponds in our Table II. Thus we have $\log\dfrac{mm}{yy}=7{,}271\,5132$, or $\dfrac{mm}{yy}=0{,}001\,8685\,87$, which by formula 16 gives $x=0{,}000\,7480\,179$. Since Table III shows $\xi$ to be entirely negligible, the values found for $h$, $y$, and $x$ require no correction. We then determine the elements as follows.

\begin{center}
%
\end{center}

\Needspace{9\baselineskip}
\begin{center}\small To check the calculation\end{center}

\begin{center}
%
\end{center}

\noindent The mean daily motion is therefore $=824''{,}7990$. The mean motion in the time $t=18091''{,}07=5^0\,1'\,31''{,}07$.

\begin{center}
%
\end{center}

\[
\begin{aligned}
e\sin E&=-31932''{,}14=-8^0\,52'\,12''{,}14\\
e\sin E'&=-27455{,}08=-7\quad37\quad35{,}08
\end{aligned}
\]
\Needspace{8\baselineskip}
\begin{center}Hence the mean anomaly\end{center}

\begin{center}
%
\end{center}

II. In the second example we obtain $f=31^0\,27'\,38''{,}32$, $\omega=-21'\,50''{,}565$, $l=0{,}086\,3565\,9$, $\log mm=9{,}353\,0651$, and the quotient $\dfrac{mm}{\frac56+l}$ gives the approximate value $h=0{,}245\,1454$. To this corresponds $\log yy=0{,}172\,2663$ in Table II, from which we deduce $\dfrac{mm}{yy}=0{,}151\,6347\,7$ and $x=0{,}065\,2781\,8$. The latter yields $\xi=0{,}000\,2531$ from Table III. Using this value gives the corrected values $h=0{,}245\,0779$, $\log yy=0{,}172\,2303$, $\dfrac{mm}{yy}=0{,}151\,6473\,5$, $x=0{,}065\,2907\,6$, and $\xi=0{,}000\,2532$. If we repeated the calculation with this value of $\xi$, which differs from the previous one by just one unit in the seventh decimal place, $h$, $\log yy$, and $x$ would show no appreciable change. The value found for $x$ is therefore already the true one, and we may proceed at once to determine the elements. We shall pass over that step here, since it proceeds exactly as in the preceding example.

III. It will also be useful to illustrate the other case, in which $\cos f$ is negative, with an example. Let $v'-v=224^0\,0'\,0''$, or $f=112^0\,0'\,0''$, and let $\log r=0{,}139\,4892$, $\log r'=0{,}397\,8794$, and $t=206{,}80919$ days. Here we find $\omega=+4^0\,14'\,43''{,}82$, $L=1{,}894\,2298$, $\log MM=0{,}672\,4333$, and as a first approximation $\log H=0{,}646\,7603$. Solving equation $15^*$ then gives $Y=1{,}591\,432$, and hence $x=0{,}037\,037$, to which $\xi=0{,}000\,0801$ corresponds in Table III. \SourceLeaf{135}This gives the corrected values $\log H=0{,}646\,7931$, $Y=1{,}591\,5107$, $x=0{,}037\,2195$, and $\xi=0{,}000\,0809$. Repeating the calculation with this value of $\xi$ gives $x=0{,}037\,2213$. This value requires no further correction, since it leaves $\xi$ unchanged. We then find $\tfrac12 g=11^0\,7'\,25''{,}40$ and hence, just as in example I,

\begin{center}
\begin{tabular}{@{}ll@{}}
$\tfrac12(F-G)=$ & $3^0\,33'\,53''{,}62$\\[.3em]
$\tfrac12(F+G)=$ & $8\quad26\quad6{,}38$\\[.3em]
$F=$ & $12\quad0\quad0{,}00$\\[.3em]
$v=$ & $-100\quad0\quad0{,}00$\\[.3em]
$v'=$ & $+124\quad0\quad0{,}00$\\[.3em]
$G=$ & $4\quad52\quad12{,}76$\\[.3em]
$E=$ & $-17\quad22\quad38{,}04$\\[.3em]
$E'=$ & $+27\quad7\quad3{,}56$\\[.3em]
\end{tabular}
\end{center}

\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[17em][l]{$\log P=\log R\cos\tfrac12\varphi$\hfill .\,.\,.\,.} & $9{,}970\,0508$\\[.3em]
\makebox[17em][l]{$\log Q=\log R\sin\tfrac12\varphi$\hfill .\,.\,.\,.} & $9{,}858\,0553$\\[.3em]
$\tfrac12\varphi=$ & $37^0\,41'\,34''{,}27$\\[.3em]
$\varphi=$ & $75\quad23\quad8{,}54$\\[.3em]
\makebox[17em][l]{$\log R$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $0{,}071\,7097$\\[.3em]
\end{tabular}
\end{center}

\Needspace{6\baselineskip}
\begin{center}\small As a check on the calculation we obtain\end{center}

\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[17em][l]{$\log\dfrac M Y\BareRoot{(-2\cos f)}$\hfill .\,.\,.\,.\,.\,.\,.} & $0{,}071\,7097$\\[.3em]
\end{tabular}
\end{center}

\noindent In orbits of such high eccentricity the angle $\varphi$ can be computed a little more accurately by formula $19^*$, which in our example gives $\varphi=75^0\,23'\,8''{,}57$. The eccentricity $e$ is also determined more precisely by the formula $1-2\sin(45^0-\tfrac12\varphi)^2$ than by $\sin\varphi$. The former gives $e=0{,}967\,6463\,0$.

Further, formula 1 gives $\log b=0{,}657\,6611$, whence $\log p=0{,}0595967$, $\log a=1{,}255\,7255$, and for the logarithm of the distance at perihelion we obtain
\[
\begin{aligned}
{}={}&\log\dfrac p{1+e}=\log(a(1-e))\\
{}={}&\log(b\operatorname{tang}(45^0-\tfrac12\varphi))=9{,}765\,6496.
\end{aligned}
\]

For orbits so closely resembling a parabola, it is usual to specify the time of passage through perihelion in place of the epoch of the mean anomaly. Once the elements are known, the intervals between this time and the times corresponding to the two given positions can be determined by the method given in Art. 41. Their difference or sum, according as perihelion lies outside or between the two given positions, serves to check the calculation, since it must agree with the time $t$. — The numbers in this third example were based on the elements assumed in the example of Arts. 38 and 43. Indeed, that very example supplied our first position. The slight differences in the elements obtained here arose solely from the limited precision of the logarithmic and trigonometric tables.

\par\Needspace{6\baselineskip}\medskip
\SourceLeaf{136}\pdfbookmark[2]{98.}{en-article-098}
\begin{center}\textbf{98.}\end{center}
The solution of our problem for the ellipse, developed in the preceding articles, could also be extended to the parabola and the hyperbola. We would regard the parabola as an ellipse in which $a$ and $b$ were infinite quantities, $\varphi=90^0$, and finally $E$, $E'$, $g$, and $G=0$. We would likewise regard the hyperbola as an ellipse in which $a$ were negative and $b$, $E$, $E'$, $g$, $G$, and $\varphi$ were imaginary. We prefer, however, to dispense with these assumptions\raisebox{.45ex}{.} and to treat the problem separately for each of the two kinds of conic section. The striking analogy among all three kinds will then become apparent of itself.

For the PARABOLA we retain the symbols $p$, $v$, $v'$, $F$, $f$, $r$, $r'$, and $t$ with the same meanings as above. From the theory of parabolic motion we have
\[
\begin{aligned}
\mathrm{1)}\qquad&\BareRoot{\dfrac p{2r}}=\cos\tfrac12(F-f)\\[.7em]
\mathrm{2)}\qquad&\BareRoot{\dfrac p{2r'}}=\cos\tfrac12(F+f)
\end{aligned}
\]
\[
\begin{aligned}
\frac{2kt}{p^{\frac32}}&=\operatorname{tang}\tfrac12(F+f)-\operatorname{tang}\tfrac12(F-f)\\
&\quad+\tfrac13\operatorname{tang}\tfrac12(F+f)^3-\tfrac13\operatorname{tang}\tfrac12(F-f)^3\\[.5em]
&=\{\operatorname{tang}\tfrac12(F+f)-\operatorname{tang}\tfrac12(F-f)\}\\
&\quad\Bigl\{1+\operatorname{tang}\tfrac12(F+f)\operatorname{tang}\tfrac12(F-f)\\
&\qquad+\tfrac13(\operatorname{tang}\tfrac12(F+f)-\operatorname{tang}\tfrac12(F-f))^2\Bigr\}\\[.5em]
&=\frac{2\sin f\,\mathpunct{.}\BareRoot{rr'}}p
\left\{\frac{2\cos f\,\mathpunct{.}\BareRoot{rr'}}p+\frac{4\sin f^2rr'}{3pp}\right\},
\end{aligned}
\]
\noindent whence
\[
\mathrm{3)}\qquad kt=\frac{2\sin f\cos f\,\mathpunct{.}\,rr'}{\BareRoot{p}}+\frac{4\sin f^3(rr')^{\frac32}}{3p^{\frac32}}\mathpunct{\cdot}
\]
\noindent Further, multiplying equations 1 and 2 gives
\[
\mathrm{4)}\qquad \frac p{\BareRoot{rr'}}=\cos F+\cos f,
\]
\noindent and adding their squares gives
\[
\mathrm{5)}\qquad \frac{p(r+r')}{2rr'}=1+\cos F\cos f.
\]
\noindent Eliminating $\cos F$ from these equations gives
\[
\mathrm{6)}\qquad p=\frac{2rr'\sin f^2}{r+r'-2\cos f\,\mathpunct{.}\BareRoot{rr'}}\mathpunct{\cdot}
\]
\noindent If we therefore adopt equations 9 and $9^*$ of Art. 88 here as well, the former for \SourceLeaf{137}positive $\cos f$ and the latter for negative values, we have
\[
\begin{aligned}
\mathrm{7)}\qquad&p=\frac{\sin f^2\BareRoot{rr'}}{2l\cos f}\\[.6em]
\mathrm{7^*)}\qquad&p=\frac{\sin f^2\BareRoot{rr'}}{-2L\cos f}\mathpunct{\raisebox{.45ex}{,}}
\end{aligned}
\]
\noindent Substituting these values in equation 3 and retaining the symbols $m$ and $M$ with the meanings assigned by equations 11 and $11^*$ of Art. 88 gives
\[
\begin{aligned}
\mathrm{8)}\qquad&m=l^{\frac12}+\tfrac43l^{\frac32}\\[.5em]
\mathrm{8^*)}\qquad&M=-L^{\frac12}+\tfrac43L^{\frac32}.
\end{aligned}
\]
\noindent These equations agree with 12 and $12^*$ of Art. 88 when we set $g=0$ there. It follows that if two heliocentric positions for which a parabola is a solution are treated as if the orbit were elliptical, applying the instructions of Art. 91 must immediately give $x=0$. Conversely, if those instructions give $x=\mathpunct{\raisebox{.65ex}{.}}0$, it is easy to see that the supposed ellipse turns out to be a parabola, since equations 1, 16, 17, 19, and 20 give $b=\infty$, $a=\infty$, and $\varphi=90^0$. It is then very easy to finish determining the elements. For $p$ we may use either equation 7 of this article or equation 18 of Art. 95\footnote{It is also clear from this that $y$ and $Y$ express the same ratios in the parabola as in the ellipse. See Art. 95.}. For $F$, equations 1 and 2 of this article give $\operatorname{tang}\tfrac12 F=\dfrac{\BareRoot{r'}-\BareRoot{r}}{\BareRoot{r'}+\BareRoot{r}}\operatorname{cotang}\tfrac12 f=\sin2\omega\operatorname{cotang}\tfrac12 f$, provided the auxiliary angle has the same meaning as in Art. 89.

We also observe here that if we substitute in equation 3 for $p$ its value from equation 6, we obtain the familiar equation
\[
kt=\tfrac13(r+r'+\cos f\,\mathpunct{.}\BareRoot{rr'})(r+r'-2\cos f\,\mathpunct{.}\BareRoot{rr'})^{\frac12}\BareRoot{2}.
\]

\par\Needspace{6\baselineskip}\medskip
\hypertarget{en-native-137-article099}{}\pdfbookmark[2]{99.}{en-article-099}
\begin{center}\textbf{99.}\end{center}
For the HYPERBOLA we likewise retain the symbols $p$, $v$, $v'$, $f$, $F$, $r$, $r'$, and $t$ with the same meanings. For the semimajor axis $a$, which is negative here, we write $-\alpha$. As in Art. 21 and the following articles, we set the eccentricity $e$ $=\dfrac1{\cos\psi}\mathpunct{\cdot}$ We set the auxiliary quantity there denoted by $u$ $=\dfrac Cc$ for the first position and $=Cc$ for the second. It follows readily that $c$ is always greater than 1, \SourceLeaf{138}but, other things being equal, differs less from 1 the closer the two given positions are to each other. We take the sixth and seventh equations developed in Art. 21 and put them in a slightly different form here.
\[
\begin{aligned}
\mathrm{1)}\qquad&\cos\tfrac12v=\tfrac12\left(\BareRoot{\dfrac Cc}+\BareRoot{\dfrac cC}\right)\BareRoot{\dfrac{(e-1)\alpha}r}\\[.8em]
\mathrm{2)}\qquad&\sin\tfrac12v=\tfrac12\left(\BareRoot{\dfrac Cc}-\BareRoot{\dfrac cC}\right)\BareRoot{\dfrac{(e+1)\alpha}r}\\[.8em]
\mathrm{3)}\qquad&\cos\tfrac12v'=\tfrac12\left(\BareRoot{Cc}+\BareRoot{\dfrac1{Cc}}\right)\BareRoot{\dfrac{(e-1)\alpha}{r'}}\\[.8em]
\mathrm{4)}\qquad&\sin\tfrac12v'=\tfrac12\left(\BareRoot{Cc}-\BareRoot{\dfrac1{Cc}}\right)\BareRoot{\dfrac{(e+1)\alpha}{r'}}\mathpunct{\cdot}
\end{aligned}
\]
\noindent From these we immediately obtain the following equations.
\[
\begin{aligned}
\mathrm{5)}\qquad&\sin F=\tfrac12\alpha\left(C-\dfrac1C\right)\BareRoot{\dfrac{ee-1}{rr'}}\\[.8em]
\mathrm{6)}\qquad&\sin f=\tfrac12\alpha\left(c-\dfrac1c\right)\BareRoot{\dfrac{ee-1}{rr'}}\\[.8em]
\mathrm{7)}\qquad&\cos F=\left(e\left(c+\dfrac1c\right)-\left(C+\dfrac1C\right)\right)\dfrac\alpha{2\BareRoot{rr'}}\\[.8em]
\mathrm{8)}\qquad&\cos f=\left(e\left(C+\dfrac1C\right)-\left(c+\dfrac1c\right)\right)\dfrac\alpha{2\BareRoot{rr'}}\mathpunct{\cdot}
\end{aligned}
\]
\noindent Further, equation X of Art. 21 gives
\[
\begin{aligned}
\frac r\alpha&=\tfrac12e\left(\frac Cc+\frac cC\right)-1\\[.6em]
\frac{r'}\alpha&=\tfrac12e\left(Cc+\frac1{Cc}\right)-1,
\end{aligned}
\]
\noindent and hence
\[
\begin{aligned}
\mathrm{9)}\qquad&\frac{r'-r}\alpha=\tfrac12e\left(C-\frac1C\right)\left(c-\frac1c\right)\\[.6em]
\mathrm{10)}\qquad&\frac{r'+r}\alpha=\tfrac12e\left(C+\frac1C\right)\left(c+\frac1c\right)-2.
\end{aligned}
\]
\noindent Combining this equation 10 with equation 8 gives
\[
\mathrm{11)}\qquad\alpha=\frac{r'+r-\left(c+\dfrac1c\right)\cos f\,\mathpunct{.}\BareRoot{rr'}}{\tfrac12\left(c-\dfrac1c\right)^2}\mathpunct{\cdot}
\]
\noindent As in the ellipse, we therefore set $\dfrac{\BareRoot{\dfrac{r'}r}+\BareRoot{\dfrac r{r'}}}{2\cos f}=1+2l$ or $=1-2L$, \SourceLeaf{139}according as $\cos f$ is positive or negative. This gives
\[
\begin{aligned}
\mathrm{12)}\qquad&\alpha=\frac{8\left(l-\tfrac14\left(\BareRoot c-\BareRoot{\dfrac1c}\right)^2\right)\cos f\,\mathpunct{.}\BareRoot{rr'}}{\left(c-\dfrac1c\right)^2}\\[1em]
\mathrm{12^*)}\qquad&\alpha=\frac{-8\left(L+\tfrac14\left(\BareRoot c-\BareRoot{\dfrac1c}\right)^2\right)\cos f\,\mathpunct{.}\BareRoot{rr'}}{\left(c-\dfrac1c\right)^2}\mathpunct{\cdot}
\end{aligned}
\]
\noindent As in the ellipse, the quantity $l$ or $L$ is calculated with the aid of the auxiliary angle $\omega$. Finally, using hyperbolic logarithms, we obtain from equation XI of Art. 22
\[
\begin{aligned}
\frac{kt}{\alpha^{\frac32}}&=\tfrac12e\left(Cc-\frac1{Cc}-\frac Cc+\frac cC\right)-\log Cc+\log\frac Cc\\[.6em]
&=\tfrac12e\left(C+\frac1C\right)\left(c-\frac1c\right)-2\log c
\end{aligned}
\]
\noindent or, eliminating $C$ with the aid of equation 8,
\[
\frac{kt}{\alpha^{\frac32}}=\frac{\left(c-\dfrac1c\right)\cos f\,\mathpunct{.}\BareRoot{rr'}}\alpha\mathpunct{\raisebox{-1ex}{.}}+\tfrac12\left(cc-\frac1{cc}\right)-2\log c.
\]
\noindent In this equation we substitute for $\alpha$ its value from 12 or $12^*$. We then introduce the symbol $m$ or $M$ with the meaning assigned by formulas 11 and $11^*$ of Art. 88. Finally, for brevity, we write
\[
\begin{gathered}
\tfrac14\left(\BareRoot c-\BareRoot{\frac1c}\right)^2=z,\\[.6em]
\frac{cc-\dfrac1{cc}-4\log c}{\tfrac14\left(c-\dfrac1c\right)^3}=Z,
\end{gathered}
\]
\noindent This gives the equations
\[
\begin{aligned}
\mathrm{13)}\qquad&m=(l-z)^{\frac12}+(l-z)^{\frac32}Z\\[.6em]
\mathrm{13^*)}\qquad&M=-(L+z)^{\frac12}+(L+z)^{\frac32}Z,
\end{aligned}
\]
\noindent which involve only one unknown, $z$, since $Z$ is evidently a function of $z$ given by the following formula.
\[
Z=\frac{(1+2z)\BareRoot{(z+zz)}-\log(\BareRoot{1+z}+\BareRoot z)}{2(z+zz)^{\frac32}}\mathpunct{\cdot}
\]

\par\Needspace{6\baselineskip}\medskip
\SourceLeaf{140}\pdfbookmark[2]{100.}{en-article-100}
\begin{center}\textbf{100.}\end{center}
In solving equation 13 or $13^*$, we shall first consider separately the case in which $z$ is small enough for $Z$ to be expressed by a rapidly converging series in powers of $z$. We have
\[
\begin{gathered}
(1+2z)\BareRoot{(z+zz)}=z^{\frac12}+\tfrac52z^{\frac32}+\tfrac78z^{\frac52}-\cdots,\\[.5em]
\log(\BareRoot{(1+z)}+\BareRoot z)=z^{\frac12}-\tfrac16z^{\frac32}+\tfrac3{40}z^{\frac52}-\cdots,
\end{gathered}
\]
\noindent Thus the numerator of $Z=\tfrac83z^{\frac32}+\tfrac45z^{\frac52}-\cdots$ and the denominator $=2z^{\frac32}+3z^{\frac52}+\cdots$, whence $Z=\tfrac43-\tfrac85z+\cdots$. To find the rule governing the series, we differentiate the equation
\[
2(z+zz)^{\frac32}Z=(1+2z)\BareRoot{(z+zz)}-\log(\BareRoot{(1+z)}+\BareRoot z),
\]
\noindent which after simplification gives
\[
2(z+zz)^{\frac32}\frac{\mathrm dZ}{\mathrm dz}+3Z(1+2z)\BareRoot{(z+zz)}=4\BareRoot{(z+zz)}
\]
\noindent or
\[
(2z+2zz)\frac{\mathrm dZ}{\mathrm dz}=4-(3+6z)Z,
\]
\noindent from which, by reasoning similar to that in Art. 90, we obtain
\[
\begin{aligned}
Z={}&\tfrac43-\frac{4\mathpunct{.}6}{3\mathpunct{.}5}z+\frac{4\mathpunct{.}6\mathpunct{.}8}{3\mathpunct{.}5\mathpunct{.}7}zz\\[.5em]
&-\frac{4\mathpunct{.}6\mathpunct{.}\overset{\mkern2mu .}{8}\mathpunct{.}10}{3\mathpunct{.}5\mathpunct{.}7\mathpunct{.}9}z^3+\frac{4\mathpunct{.}6\mathpunct{.}8\mathpunct{.}10\mathpunct{.}12}{3\mathpunct{.}5\mathpunct{.}7\mathpunct{.}9\mathpunct{.}11}z^4-\text{etc.}
\end{aligned}
\]
\noindent It is thus clear that $Z$ depends on $-z$ in exactly the same way as $X$ depended on $x$ above for the ellipse. So if we set
\[
Z=\frac1{\tfrac34+\tfrac9{10}(z+\zeta)}\mathpunct{\raisebox{.45ex}{,}}
\]
\noindent then $\zeta$ is determined by $-z$ in the same way as $\xi$ was determined above by $x$, so that we have
\[
\mathrm{14)}\qquad\zeta=\cfrac{\tfrac2{35}zz}{1-\tfrac2{35}z+\cfrac{\tfrac{40}{63}z}{1+\cfrac{\tfrac4{99}z}{1+\cfrac{\tfrac{70}{143}z}{1+\text{etc.}}}}}
\]
\noindent or
\[
\zeta=\cfrac{\tfrac2{35}zz}{1+\tfrac{18}{35}z+\cfrac{\tfrac4{63}z}{1+\cfrac{\tfrac{40}{99}z}{1+\cfrac{\tfrac{18}{143}z}{1+\text{etc.}}}}}
\]
\noindent\SourceLeaf{141}The values of $\zeta$ were calculated in this way from $z=0$ to $z=0{,}3$ in steps of one thousandth. The third column of Table III gives these values.

\par\Needspace{6\baselineskip}\medskip
\hypertarget{en-native-141-article101}{}\pdfbookmark[2]{101.}{en-article-101}
\begin{center}\textbf{101.}\end{center}
If we introduce the quantity $\zeta$ and set $\BareRoot{(l-z)}=\dfrac my$ or $\BareRoot{(L+z)}=\dfrac MY$, and also set
\[
\mathrm{15)}\qquad\frac{mm}{\tfrac56+l+\zeta}=h
\]
\noindent or
\[
\mathrm{15^*)}\qquad\frac{MM}{L-\tfrac56-\zeta}=H,
\]
\noindent then equations 13 and $13^*$ take the form
\[
\begin{aligned}
\mathrm{16)}\qquad&\frac{(y-1)yy}{y+\tfrac19}=h\\[.6em]
\mathrm{16^*)}\qquad&\frac{(Y+1)YY}{Y-\tfrac19}=H,
\end{aligned}
\]
\noindent and thus become identical to those obtained for the ellipse (15 and $15^*$, Art. 91). Hence, insofar as $h$ or $H$ can be treated as known, $y$ or $Y$ can be deduced, and we then have
\[
\begin{aligned}
\mathrm{17)}\qquad&z=l-\frac{mm}{yy}\\[.6em]
\mathrm{17^*)}\qquad&z=\frac{MM}{YY}-L.
\end{aligned}
\]
\noindent It follows that all the operations prescribed above for the ellipse apply equally to the hyperbola, up to the step of using the approximate value of $h$ or $H$ to obtain $y$ or $Y$. The quantity $\dfrac{mm}{yy}-l$ or $L-\dfrac{MM}{YY}$, which had to be positive for the ellipse and $=0$ for the parabola, must then be negative for the hyperbola. This criterion therefore determines the kind of conic section. From the value of $z$ thus found, our table gives $\zeta$, which yields a corrected value of $h$ or $H$. The calculation must be repeated with this value until everything agrees exactly.
\par
Once the true value of $z$ has been found, $c$ could be deduced from it by the formula $c=1+2z+2\BareRoot{(z+zz)}$. With the applications that follow also in view, it is preferable to introduce the auxiliary angle $n$, to be determined by the equation $\operatorname{tang}2n=2\BareRoot{(z+zz)}$. This gives $c=\operatorname{tang}2n+\BareRoot{(1+\operatorname{tang}2n^2)}=\operatorname{tang}(45^0+n)$.

\par\Needspace{6\baselineskip}\medskip
\SourceLeaf{142}\pdfbookmark[2]{102.}{en-article-102}
\begin{center}\textbf{102.}\end{center}
Since $y$ must be positive in the hyperbola just as in the ellipse, the solution of equation 16 is unambiguous here as well\footnote{It scarcely needs mentioning that our Table II can be used to solve this equation for the hyperbola just as for the ellipse, as long as $h$ remains within its limits.}. Equation $16^*$, however, requires a slightly different argument here than for the ellipse. The theory of equations readily shows that for a positive value of $H$\HistoricalNoteDoubleUnbracketed{The quantity $H$ can evidently become negative only if $\zeta>\tfrac16$. Such a value of $\zeta$ would correspond to a value of $z$ greater than $2{,}684$, far beyond the limits of this method.} this equation, if it has any positive real root at all, has one negative root and two positive roots. The two positive roots are either equal, with both $=\tfrac16\BareRoot5-\tfrac16=0{,}20601$, or one is greater and the other smaller than this limit. We now show that in our problem the larger root must always be taken. The problem rests on the assumption that $z$ is small and, at any rate, no greater than $0{,}3$, so that the third table can still be used. If in equation $13^*$ we replace $M$ with $Y\BareRoot{(L+z)}$, we obtain
\[
Y+1=(L+z)Z>(1+z)Z,
\]
\noindent or
\[
Y>\tfrac13-\frac4{3\mathpunct{.}5}z+\frac{4\mathpunct{.}6}{3\mathpunct{.}5\mathpunct{.}7}zz-\frac{4\mathpunct{.}6\mathpunct{.}8}{3\mathpunct{.}5\mathpunct{.}7\mathpunct{.}9}z^3+\text{etc.},
\]
\noindent from which it readily follows that for values of $z$ as small as we assume here, we must always have $Y>0{,}20601$. Indeed, we find by calculation that equality of $(1+z)Z$ with this limit would require $z=0{,}79858$. Such large values of $z$ lie well beyond the intended scope of our method.

\par\Needspace{6\baselineskip}\medskip
\hypertarget{en-native-142-article103}{}\pdfbookmark[2]{103.}{en-article-103}
\begin{center}\textbf{103.}\end{center}
Whenever $z$ takes a larger value beyond the limits of Table III, equations 13 and $13^*$ can always be solved safely and conveniently by trial in their original form, for reasons similar to those we explained for the ellipse in Art. 94. In such a case one may \SourceLeaf{143}assume that the orbital elements are known at least roughly. An approximate value of $n$ is then obtained at once from the formula $\operatorname{tang}2n=\dfrac{\sin f\mathpunct{.}\BareRoot{rr'}}{\alpha\BareRoot{(ee-1)}}$, which follows directly from equation 6 of Art. 99. From $n$ we obtain $z$ by the formula $z=\dfrac{1-\cos2n}{2\cos2n}=\dfrac{\sin n^2}{\cos2n}$. Starting with the approximate value of $z$, a few trials give the value that satisfies equation 13 or $13^*$ exactly. Those equations can also be written in the form
\[
\begin{aligned}
m={}&\left(l-\frac{\sin n^2}{\cos2n}\right)^{\frac12}\\[.6em]
&+2\left(l-\frac{\sin n^2}{\cos2n}\right)^{\frac32}\frac{\dfrac{\operatorname{tang}2n}{\cos2n}-\log\operatorname{hyp}\operatorname{tang}(45^0+n)}{\operatorname{tang}2n^3}
\end{aligned}
\]
\[
\begin{aligned}
M={}&-\left(L+\frac{\sin n^2}{\cos2n}\right)^{\frac12}\\[.6em]
&+2\left(L+\frac{\sin n^2}{\cos2n}\right)^{\frac32}\frac{\dfrac{\operatorname{tang}2n}{\cos2n}-\log\operatorname{hyp}\operatorname{tang}(45^0+n)}{\operatorname{tang}2n^3}
\end{aligned}
\]
\noindent and in this way, by dispensing with $z$, we can find the true value of $n$ directly.

\par\Needspace{6\baselineskip}\medskip
\hypertarget{en-native-143-article104}{}\pdfbookmark[2]{104.}{en-article-104}
\begin{center}\textbf{104.}\end{center}
It remains to determine the elements themselves from $z$, $n$, or $c$. Setting
\[
\alpha\BareRoot{(ee-1)}=\beta,
\]
\noindent we obtain from equation 6 of Art. 99
\[
\mathrm{18)}\qquad\beta=\frac{\sin f\mathpunct{.}\BareRoot{rr'}}{\operatorname{tang}2n}\mathpunct{\cdot}
\]
\noindent Combining this formula with 12 and $12^*$ of Art. 99 gives
\[
\begin{aligned}
\mathrm{19)}\qquad&\BareRoot{(ee-1)}=\operatorname{tang}\psi=\frac{\operatorname{tang}f\operatorname{tang}2n}{2(l-z)}\\[.6em]
\mathrm{19^*)}\qquad&\operatorname{tang}\psi=-\frac{\operatorname{tang}f\operatorname{tang}2n}{2(L+z)},
\end{aligned}
\]
\noindent From these formulas the eccentricity can be calculated conveniently and accurately. Dividing $\beta$ by $\BareRoot{(ee-1)}$ gives $\alpha$, and multiplying them gives $p$. Thus we have
\[
\begin{aligned}
\alpha&=\frac{2(l-z)\cos f\mathpunct{.}\BareRoot{rr'}}{\operatorname{tang}2n^2}
=\frac{2mm\cos f\mathpunct{.}\BareRoot{rr'}}{yy\operatorname{tang}2n^2}\\[.7em]
&=\frac{kktt}{4yyrr'\cos f^2\operatorname{tang}2n^2}\\[.7em]
&=\frac{-2(L+z)\cos f\mathpunct{.}\BareRoot{rr'}}{\operatorname{tang}2n^2}
=\frac{-2MM\cos f\mathpunct{.}\BareRoot{rr'}}{YY\operatorname{tang}2n^2}\\[.7em]
&=\frac{kktt}{4YYrr'\cos f^2\operatorname{tang}2n^2}
\end{aligned}
\]
\[
\begin{aligned}
p&=\frac{\sin f\mathpunct{.}\operatorname{tang}f\mathpunct{.}\BareRoot{rr'}}{2(l-z)}
=\frac{yy\sin f\mathpunct{.}\operatorname{tang}f\mathpunct{.}\BareRoot{rr'}}{2mm}\\[.7em]
&=\left(\frac{yrr'\sin2f}{kt}\right)^2\\[.7em]
&=\frac{-\sin f\mathpunct{.}\operatorname{tang}f\mathpunct{.}\BareRoot{rr'}}{2(L+z)}
=\frac{-YY\sin f\mathpunct{.}\operatorname{tang}f\mathpunct{.}\BareRoot{rr'}}{2MM}\\[.7em]
&=\left(\frac{Yrr'\sin2f}{kt}\right)^2\mathpunct{\cdot}
\end{aligned}
\]
\noindent\SourceLeaf{144}The third and sixth expressions for $p$, which are identical to formulas 18 and $18^*$ of Art. 95, show that what was stated there about the meaning of the quantities $y$, $Y$ also applies to the hyperbola.
\par
Combining equations 6 and 9 of Art. 99 yields
\[
(r'-r)\BareRoot{\frac{ee-1}{rr'}}=e\sin f\mathpunct{.}\left(C-\frac1C\right);
\]
\noindent so that, introducing $\psi$ and $\omega$ and setting $C=\operatorname{tang}(45^0+N)$, we get
\[
\mathrm{20)}\qquad\operatorname{tang}2N=\frac{2\sin\psi\operatorname{tang}2\omega}{\sin f\cos2\omega}\mathpunct{\cdot}
\]
\noindent Once $C$ has been found in this way, we obtain for both positions the values of the quantity denoted by $u$ in Art. 21. Equation III of Art. 21 then gives
\[
\begin{aligned}
\operatorname{tang}\tfrac12v&=\frac{C-c}{(C+c)\operatorname{tang}\tfrac12\psi}\\[.6em]
\operatorname{tang}\tfrac12v'&=\frac{Cc-1}{(Cc+1)\operatorname{tang}\tfrac12\psi}
\end{aligned}
\]
\noindent or, replacing $C$, $c$ with the angles $N$, $n$,
\[
\begin{aligned}
\mathrm{21)}\qquad&\operatorname{tang}\tfrac12v=\frac{\sin(N-n)}{\cos(N+n)\operatorname{tang}\tfrac12\psi}\\[.6em]
\mathrm{22)}\qquad&\operatorname{tang}\tfrac12v'=\frac{\sin(N+n)}{\cos(N-n)\operatorname{tang}\tfrac12\psi}\mathpunct{\cdot}
\end{aligned}
\]
\noindent From this we determine the true anomalies $v$, $v'$. Comparing their difference with $2f$ also serves to check the calculation.
\par
Finally, formula XI of Art. 22 readily gives the time interval from perihelion to the time corresponding to the first position as
\[
=\frac{\alpha^{\frac32}}k\left\{\frac{2e\cos(N+n)\sin(N-n)}{\cos2N\cos2n}-\log\operatorname{hyp}\frac{\operatorname{tang}(45^0+N)}{\operatorname{tang}(45^0+n)}\right\}
\]
\noindent and similarly gives the time interval from perihelion to the time corresponding to the second position as
\[
=\frac{\alpha^{\frac32}}k\left\{\begin{aligned}&\frac{2e\cos(N-n)\sin(N+n)}{\cos2N\cos2n}\\[.5em]&-\log\operatorname{hyp}\operatorname{tang}(45^0+N)\operatorname{tang}(45^0+n)\end{aligned}\right\}.
\]
\noindent If, then, the first time is set $=T-\tfrac12t$ and the second is therefore $=T+\tfrac12t$, we obtain
\[
\mathrm{23)}\qquad T=\frac{\alpha^{\frac32}}k\left\{\frac{e\operatorname{tang}2N}{\cos2n}-\log\operatorname{hyp}\operatorname{tang}(45^0+N)\right\},
\]
\noindent\SourceLeaf{145}which gives the time of passage through perihelion. Finally,
\[
\mathrm{24)}\qquad t=\frac{2\alpha^{\frac32}}k\left\{\frac{e\operatorname{tang}2n}{\cos2N}-\log\operatorname{hyp}\operatorname{tang}(45^0+n)\right\},
\]
\noindent This equation may, if desired, be used as a final check on the calculation.

\par\Needspace{6\baselineskip}\medskip
\hypertarget{en-native-145-article105}{}\pdfbookmark[2]{105.}{en-article-105}
\begin{center}\textbf{105.}\end{center}
To illustrate these rules, we shall work out an example from two positions calculated in Arts. 23, 24, 26, and 46 using the same hyperbolic elements. Let $v'-v=48^0\,12'\,0''$ or $f=24^0\,6'\,0''$, $\log r=0{,}033\,3585$, $\log r'=0{,}200\,8541$, and $t=51{,}49788$ days. We find $\omega=2^0\,45'\,28''{,}47$, $l=0{,}057\,9603\,9$, and $\frac{mm}{\tfrac56+l}$, giving the approximate value $h=0{,}064\,4371$. Then, using Table II, we find $\log yy=0{,}056\,0848$, $\frac{mm}{yy}=0{,}050\,4745\,4$, and $z=0{,}007\,4858\,5$, to which Table III assigns $\zeta=0{,}000\,0032$. This gives the corrected value $h=0{,}064\,4369\,1$, as well as $\log yy=0{,}056\,0846$, $\frac{mm}{yy}=0{,}050\,4745\,6$, and $z=0{,}007\,4858\,3$. These values require no further correction, since $\zeta$ does not change as a result. The calculation of the elements then proceeds as follows.

\begin{center}

\end{center}

\noindent The passage through perihelion is therefore $13{,}91444$ days from the time corresponding to the first position and $65{,}41232$ days from the time corresponding to the second position. — The small differences between the elements found here and those from which the given positions were calculated must be attributed to the limited precision of the tables.

\par\Needspace{6\baselineskip}\medskip
\hypertarget{en-native-146-article106}{}\pdfbookmark[2]{106.}{en-article-106}
\begin{center}\textbf{106.}\end{center}
In discussing the most remarkable relations concerning the motion of celestial bodies along conic sections, we must mention the elegant expression for the time in terms of the semimajor axis, the sum $r+r'$, and the chord joining the two positions. For the parabola, this formula appears to have been discovered first \SourceLeaf{147}by the celebrated \textsc{Euler} (Miscell. Berolin. T. VII p. 20), who subsequently neglected it and did not extend it to the ellipse and the hyperbola. Those who attribute the formula to the distinguished \textsc{Lambert} are therefore mistaken, although this geometer deserves credit for independently recovering the forgotten expression and extending it to the other conic sections. Several geometers have already treated the subject, but attentive readers will find the following exposition worthwhile. We begin with elliptic motion.
\par
First of all, note that the angle $2f$ described about the Sun (Art. 88, from which we also take the remaining notation) may be assumed to be less than $360^0$. Clearly, if this angle is increased by 360 degrees, the time increases by the duration of one revolution, or $\dfrac{a^{\frac32}\mathpunct{.}360^0}{k}=a^{\frac32}\times365{,}25$ days. Now if we denote the chord by $\rho$, it is evident that
\[
\rho\rho=(r'\cos v'-r\cos v)^2+(r'\sin v'-r\sin v)^2
\]
\noindent and thus, by equations VIII and IX of Art. 8,
\[
\begin{aligned}
\rho\rho&=aa(\cos E'-\cos E)^2+aa\cos\varphi^2(\sin E'-\sin E)^2\\[.6em]
&=4aa\sin g^2(\sin G^2+\cos\varphi^2\cos G^2)\\[.6em]
&=4aa\sin g^2(1-ee\cos G^2).
\end{aligned}
\]
\noindent Let us introduce an auxiliary angle $h$ such that $\cos h=e\cos G$. To remove all ambiguity, we take $h$ between 0 and $180^0$, so that $\sin h$ is positive. Since $g$ likewise lies between the same limits (if $2g$ reached or exceeded $360^0$, the motion about the Sun would reach or exceed a complete revolution), it follows directly from the preceding equation that
\[
\rho=2a\sin g\sin h,
\]
\noindent provided that the chord is taken to be positive. Since we also have
\[
r+r'=2a(1-e\cos g\cos G)=2a(1-\cos g\cos h),
\]
\noindent it is evident that setting $h-g=\delta$, $h+g=\varepsilon$ gives
\[
\begin{aligned}
\mathrm{1)}\qquad&r+r'-\rho=2a(1-\cos\delta)=4a\sin\tfrac12\delta^2\\[.6em]
\mathrm{2)}\qquad&r+r'+\rho=2a(1-\cos\varepsilon)=4a\sin\tfrac12\varepsilon^2.
\end{aligned}
\]
\par
Finally, we have
\[
kt=a^{\frac32}(2g-2e\sin g\cos G)=a^{\frac32}(2g-2\sin g\cos h),
\]
\noindent\SourceLeaf{148}or
\[
\mathrm{3)}\qquad kt=a^{\frac32}(\varepsilon-\sin\varepsilon-(\delta-\sin\delta)).
\]
\par
According to equations 1 and 2, the angles $\delta$ and $\varepsilon$ can therefore be determined from $r+r'$, $\rho$, and $a$. Using equation 3, the time $t$ can accordingly be determined from the same quantities. If preferred, the formula may be written as follows.
\[
\begin{aligned}
kt=a^{\frac32}\Biggl\{&\operatorname{arc}\cos\frac{2a-(r+r')-\rho}{2a}\\[.6em]
&-\sin\operatorname{arc}\cos\frac{2a-(r+r')-\rho}{2a}\\[.6em]
&-\operatorname{arc}\cos\frac{2a-(r+r')+\rho}{2a}\\[.6em]
&+\sin\operatorname{arc}\cos\frac{2a-(r+r')+\rho}{2a}\Biggr\}\mathpunct{\cdot}
\end{aligned}
\]
\noindent The determination of the angles $\delta$, $\varepsilon$ from their cosines leaves an ambiguity that must be examined more closely. Clearly, $\delta$ must lie between $-180^0$ and $+180^0$, and $\varepsilon$ between 0 and $360^0$. Even within these limits, each angle seems to admit two determinations, so that the resulting time would admit four. But from equation 5 of Art. 88 we have
\[
\cos f\mathpunct{.}\BareRoot{rr'}=a(\cos g-\cos h)=2a\sin\tfrac12\delta\sin\tfrac12\varepsilon:
\]
\noindent Now $\sin\tfrac12\varepsilon$ is necessarily positive. We conclude that $\cos f$ and $\sin\tfrac12\delta$ must have the same sign, so that $\delta$ is to be taken between 0 and $180^0$ or between $-180^0$ and 0 according as $\cos f$ is positive or negative, that is, according as the heliocentric motion $2f$ is below or above $180^0$. It is also evident that for $2f=180^0$ we must have $\delta=0$. In this way $\delta$ is fully determined. The determination of the angle $\varepsilon$ necessarily remains ambiguous, so that \textit{two} values always result for the time. Deciding which is the true value requires information from elsewhere. The reason is readily seen. Through two given points one can draw \textit{two} different ellipses, both having a focus at the same given point and the same semimajor axis\footnote{Draw a circle of radius $2a-r$ centered at the first position and another of radius $2a-r'$ centered at the second. The other focus of the ellipse evidently lies at an intersection of these circles. Since there are always two intersections in the general case, two different ellipses result.}. Evidently the motion from the first position to the second takes unequal times on these ellipses.

\par\Needspace{6\baselineskip}\medskip
\SourceLeaf{149}\pdfbookmark[2]{107.}{en-article-107}
\begin{center}\textbf{107.}\end{center}
Let $\chi$ denote any arc between $-180^0$ and $+180^0$, and $s$ the sine of the arc $\tfrac12\chi$. It is well known that
\[
\tfrac12\chi=s+\tfrac13\cdot\tfrac12s^3+\tfrac15\cdot\frac{1\mathpunct{.}3}{2\mathpunct{.}4}s^5+\tfrac17\cdot\frac{1\mathpunct{.}3\mathpunct{.}5}{2\mathpunct{.}4\mathpunct{.}6}s^7+\text{etc.}
\]
\noindent We also have
\[
\tfrac12\sin\chi=s\BareRoot{(1-ss)}=s-\tfrac12s^3-\frac{1\mathpunct{.}1}{2\mathpunct{.}4}s^5-\frac{1\mathpunct{.}1\mathpunct{.}3}{2\mathpunct{.}4\mathpunct{.}6}s^7-\text{etc.}
\]
\noindent and therefore
\[
\begin{aligned}
\chi-\sin\chi=4\Bigl(&\tfrac13s^3+\tfrac15\cdot\tfrac12s^5\\[.5em]
&+\tfrac17\cdot\frac{1\mathpunct{.}3}{2\mathpunct{.}4}s^7+\tfrac19\cdot\frac{1\mathpunct{.}3\mathpunct{.}5}{2\mathpunct{.}4\mathpunct{.}6}s^9+\text{etc.}\Bigr).
\end{aligned}
\]
\noindent In this series we substitute for $s$ first $\tfrac12\BareRoot{\dfrac{r+r'-\rho}{a}}$ and then $\tfrac12\BareRoot{\dfrac{r+r'+\rho}{a}}$, and multiply the results by $a^{\frac32}$. This gives the following two series, respectively,
\[
\begin{aligned}
&\tfrac16(r+r'-\rho)^{\frac32}+\tfrac1{80}\cdot\frac1a(r+r'-\rho)^{\frac52}\\[.5em]
&\qquad+\tfrac3{1792}\cdot\frac1{aa}(r+r'-\rho)^{\frac72}+\tfrac5{18432}\cdot\frac1{a^3}(r+r'-\rho)^{\frac92}+\text{etc}
\end{aligned}
\]
\[
\begin{aligned}
&\tfrac16(r+r'+\rho)^{\frac32}+\tfrac1{80}\cdot\frac1a(r+r'+\rho)^{\frac52}\\[.5em]
&\qquad+\tfrac3{1792}\cdot\frac1{aa}(r+r'+\rho)^{\frac72}+\tfrac5{18432}\cdot\frac1{a^3}(r+r'+\rho)^{\frac92}+\text{etc.,}
\end{aligned}
\]
\noindent whose sums we denote by $T$ and $U$. Since $2\sin\tfrac12\delta=\pm\BareRoot{\dfrac{r+r'-\rho}{a}}$, with the upper or lower sign according as $2f$ is below or above $180^0$, it is readily seen that $a^{\frac32}(\delta-\sin\delta)=\pm T$, with the sign determined in the same way. Similarly, if we take for $\varepsilon$ the smaller value, which is below $180^0$, we have $a^{\frac32}(\varepsilon-\sin\varepsilon)=U$. Taking the other value, which adds to the first to give $360^0$, clearly gives $a^{\frac32}(\varepsilon-\sin\varepsilon)=a^{\frac32}\mathpunct{.}360^0-U$. We thus obtain two values for the time $t$
\[
\frac{U\mp T}{k}\qquad\text{and}\qquad\frac{a^{\frac32}\mathpunct{.}360^0}{k}-\frac{U\pm T}{k}\mathpunct{\cdot}
\]

\par\Needspace{6\baselineskip}\medskip
\hypertarget{en-native-149-article108}{}\pdfbookmark[2]{108.}{en-article-108}
\begin{center}\textbf{108.}\end{center}
If the parabola is regarded as an ellipse whose major axis is infinitely large, the expression for the time found in the preceding article becomes $\dfrac1{6k}\{(r+r'+\rho)^{\frac32}\mp(r+r'-\rho)^{\frac32}\}$. Since this derivation of the formula may perhaps seem open to some doubts, we give another derivation that is independent of the ellipse.
\par\SourceLeaf{150}
Setting for brevity
\[
\operatorname{tang}\tfrac12v=\theta,\qquad\operatorname{tang}\tfrac12v'=\theta',
\]
\noindent we obtain
\[
\begin{aligned}
r&=\tfrac12p(1+\theta\theta),&r'&=\tfrac12p(1+\theta'\theta'),\\[.6em]
\cos v&=\frac{1-\theta\theta}{1+\theta\theta},&\cos v'&=\frac{1-\theta'\theta'}{1+\theta'\theta'},\\[.6em]
\sin v&=\frac{2\theta}{1+\theta\theta},&\sin v'&=\frac{2\theta'}{1+\theta'\theta'}\mathpunct{\cdot}
\end{aligned}
\]
\noindent This gives
\[
\begin{aligned}
r'\cos v'-r\cos v&=\tfrac12p(\theta\theta-\theta'\theta')\\[.6em]
r'\sin v'-r\sin v&=p(\theta'-\theta),
\end{aligned}
\]
\noindent and hence
\[
\rho\rho=\tfrac14pp(\theta'-\theta)^2(4+(\theta'+\theta)^2).
\]
\noindent It is readily seen that
\[
\theta'-\theta=\frac{\sin f}{\cos\tfrac12v\cos\tfrac12v'},
\]
\noindent is a positive quantity. Setting
\[
\BareRoot{(1+\tfrac14(\theta'+\theta)^2)}=\eta,
\]
\noindent then gives
\[
\rho=p(\theta'-\theta)\eta.
\]
\noindent We also have
\[
r+r'=\tfrac12p(2+\theta\theta+\theta'\theta')=p(\eta\eta+\tfrac14(\theta'-\theta)^2):
\]
\noindent and therefore
\[
\begin{aligned}
\frac{r+r'+\rho}{p}&=(\eta+\tfrac12(\theta'-\theta))^2\\[.6em]
\frac{r+r'-\rho}{p}&=(\eta-\tfrac12(\theta'-\theta))^2.
\end{aligned}
\]
\HistoricalUnmarkedNote{[Manuscript note:] $\eta$ is the cosecant of the angle between the chord and the axis\\
$\tfrac12(\theta'+\theta)$ is its cotangent\\
$\dfrac{r'-r}{\rho}$ is its cosine $=\cos\psi$
\[
\begin{aligned}
p&=\tfrac12\sin\psi^2\{r+r'+\BareRoot{((r+r')^2-\rho\rho)}\}\\[.6em]
&=(r'+r)\frac{\rho\rho-(r'-r)^2}{\rho\rho}\Bigl\{1-\tfrac14\frac{\rho\rho}{(r'+r)^2}\\[.6em]
&\qquad-\tfrac1{16}\frac{\rho^4}{(r'+r)^4}-\cdots\Bigr\}.
\end{aligned}
\]}
\par
The first equation gives at once
\[
+\BareRoot{\frac{r+r'+\rho}{p}}=\eta+\tfrac12(\theta'-\theta),
\]
\noindent since $\eta$ and $\theta'-\theta$ are positive quantities. Now $\tfrac12(\theta'-\theta)$ is less \SourceLeaf{151}or greater than $\eta$, according as
\[
\eta\eta-\tfrac14(\theta'-\theta)^2=1+\theta\theta'=\frac{\cos f}{\cos\tfrac12v\cos\tfrac12v'}
\]
\noindent is positive or negative. From the second equation we must therefore conclude that
\[
\pm\BareRoot{\frac{r+r'-\rho}{p}}=\eta-\tfrac12(\theta'-\theta),
\]
\noindent where the upper or lower sign is to be taken according as the angle swept out about the Sun is below $180^0$ or above $180^0$.
\par
From the equation following the second in Article 98, we also have
\[
\begin{aligned}
\frac{2kt}{p^{\frac32}}&=(\theta'-\theta)(1+\theta\theta'+\tfrac13(\theta'-\theta)^2)\\[.6em]
&=(\theta'-\theta)(\eta\eta+\tfrac1{12}(\theta'-\theta)^2)\\[.6em]
&=\tfrac13(\eta+\tfrac12(\theta'-\theta))^3-\tfrac13(\eta-\tfrac12(\theta'-\theta))^3,
\end{aligned}
\]
\begingroup\postdisplaypenalty=10000
\noindent from which it follows directly that
\[
kt=\tfrac16\{(r+r'+\rho)^{\frac32}\mp(r+r'-\rho)^{\frac32}\}
\]
\noindent with the upper or lower sign according as $2f$ is below or above $180^0$.\endgroup
\HistoricalUnmarkedNote{[Manuscript note:] The mean time between two positions on a parabola is given by the formula
\[
\begin{aligned}
&\frac1{2k\BareRoot{18}}\Biggl\{-\Biggl(\frac{r'-r}{\BareRoot{\frac{r'+r+\rho}{2}}\mp\BareRoot{\frac{r'+r-\rho}{2}}}\Biggr)^3\\[.8em]
&\qquad+\frac{3(r'r'-rr)}{\BareRoot{\frac{r'+r+\rho}{2}}\mp\BareRoot{\frac{r'+r-\rho}{2}}}\Biggr\}\\[.8em]
&=-\frac1{3k}\Biggl(\frac{r'-r}{\BareRoot{(r'+r+\rho)}\mp\BareRoot{(r'+r-\rho)}}\Biggr)^3\\[.8em]
&\qquad+\frac1{2k}\frac{r'r'-rr}{\BareRoot{(r'+r+\rho)}\mp\BareRoot{(r'+r-\rho)}}\mathpunct{\cdot}
\end{aligned}
\]
\par\noindent Perihelion distance $=\dfrac{\rho\rho-(r'-r)^2}{4\{r'+r\mp\BareRoot{((r'+r)^2-\rho\rho)}\}}\mathpunct{\cdot}$}

\par\Needspace{6\baselineskip}\medskip
\hypertarget{en-native-151-article109}{}\pdfbookmark[2]{109.}{en-article-109}
\begin{center}\textbf{109.}\end{center}
If we use the symbols $\alpha$, $C$, and $c$ for the hyperbola in the same sense as in Article 99, equations VIII and IX of Article 21 give
\[
\begin{aligned}
r'\cos v'-r\cos v&=-\tfrac12\left(c-\frac1c\right)\left(C-\frac1C\right)\alpha\\[.7em]
r'\sin v'-r\sin v&=\tfrac12\left(c-\frac1c\right)\left(C+\frac1C\right)\alpha\BareRoot{(ee-1)},
\end{aligned}
\]
\noindent and hence
\[
\rho=\tfrac12\alpha\left(c-\frac1c\right)\BareRoot{\left(ee\left(C+\frac1C\right)^2-4\right)}.
\]
\noindent\SourceLeaf{152}Let $\gamma$ be the quantity determined by the equation $\gamma+\dfrac1\gamma=e\left(C+\dfrac1C\right)$. Since it is clear that \emph{two} mutually reciprocal values satisfy it, we take the one greater than 1. This gives
\[
\rho=\tfrac12\alpha\left(c-\frac1c\right)\left(\gamma-\frac1\gamma\right)\mathpunct{\cdot}
\]
\noindent Furthermore,
\[
\begin{aligned}
r+r'&=\tfrac12\alpha\left(e\left(c+\frac1c\right)\left(C+\frac1C\right)-4\right)\\[.7em]
&=\tfrac12\alpha\left(\left(c+\frac1c\right)\left(\gamma+\frac1\gamma\right)-4\right),
\end{aligned}
\]
\noindent and hence
\[
\begin{aligned}
r+r'+\rho&=\alpha\left(\BareRoot{c\gamma}-\BareRoot{\frac1{c\gamma}}\right)^2\\[.7em]
r+r'-\rho&=\alpha\left(\BareRoot{\frac\gamma c}-\BareRoot{\frac c\gamma}\right)^2\mathpunct{\cdot}
\end{aligned}
\]
\noindent If we therefore set
\[
\BareRoot{\frac{r+r'+\rho}{4\alpha}}=m,\qquad\BareRoot{\frac{r+r'-\rho}{4\alpha}}=n,
\]
\noindent we must have $\BareRoot{c\gamma}-\BareRoot{\dfrac1{c\gamma}}=2m$. To decide whether $\BareRoot{\dfrac\gamma c}-\BareRoot{\dfrac c\gamma}$ is $=+2n$ or $=-2n$, we must determine whether $\gamma$ is greater or less than $c$. It follows readily from equation 8 of Article 99 that the former case occurs whenever $2f$ is below $180^0$ and the latter whenever $2f$ is above $180^0$. Finally, from the same article we have
\[
\begin{aligned}
\frac{kt}{\alpha^{\frac32}}&=\tfrac12\left(\gamma+\frac1\gamma\right)\left(c-\frac1c\right)-2\log c\\[.8em]
&=\tfrac12\left(c\gamma-\frac1{c\gamma}\right)-\tfrac12\left(\frac\gamma c-\frac c\gamma\right)-\log c\gamma+\log\frac\gamma c\\[.8em]
&=2m\BareRoot{(1+mm)}\mp2n\BareRoot{(1+nn)}\\[.5em]
&\qquad-2\log\bigl(\BareRoot{(1+mm)}+m\bigr)\pm2\log\bigl(\BareRoot{(1+nn)}+n\bigr)
\end{aligned}
\]
\noindent where the lower signs always apply to the case $2f>180^0$. Now
\[
\log\bigl(\BareRoot{(1+mm)}+m\bigr)
\]
\noindent readily expands into the following series
\[
m-\tfrac13\cdot\tfrac12m^3+\tfrac15\cdot\frac{1\mathpunct{.}3}{2\mathpunct{.}4}m^5-\tfrac17\cdot\frac{1\mathpunct{.}3\mathpunct{.}5}{2\mathpunct{.}4\mathpunct{.}6}m^7+\text{etc.}
\]
\noindent This follows directly from $\mathrm d\log\bigl(\BareRoot{(1+mm)}+m\bigr)=\dfrac{\mathrm dm}{\BareRoot{(1+mm)}}\mathpunct{\cdot}$ We thus obtain
\[
\begin{aligned}
&2m\BareRoot{(1+mm)}-2\log\bigl(\BareRoot{(1+mm)}+m\bigr)\\[.6em]
&\qquad=4\left(\tfrac13m^3-\tfrac15\cdot\tfrac12m^5+\tfrac17\cdot\frac{1\mathpunct{.}3}{2\mathpunct{.}4}m^7-\text{etc.}\right)
\end{aligned}
\]
\noindent\SourceLeaf{153}and likewise an entirely similar formula if $m$ is interchanged with $n$. Finally, if we set
\[
\begin{aligned}
T={}&\tfrac16(r+r'-\rho)^{\frac32}-\tfrac1{80}\cdot\frac1\alpha(r+r'-\rho)^{\frac52}\\[.6em]
&+\tfrac3{1792}\cdot\frac1{\alpha\alpha}(r+r'-\rho)^{\frac72}-\tfrac5{18432}\cdot\frac1{\alpha^3}(r+r'-\rho)^{\frac92}+\text{etc.}
\end{aligned}
\]
\[
\begin{aligned}
U={}&\tfrac16(r+r'+\rho)^{\frac32}-\tfrac1{80}\cdot\frac1\alpha(r+r'+\rho)^{\frac52}\\[.6em]
&+\tfrac3{1792}\cdot\frac1{\alpha\alpha}(r+r'+\rho)^{\frac72}-\tfrac5{18432}\cdot\frac1{\alpha^3}(r+r'+\rho)^{\frac92}+\text{etc.,}
\end{aligned}
\]
\noindent it follows that $kt=U\mp T$. These expressions coincide exactly with those given in Article 107 if $a$ there is replaced by $-\alpha$.
\par
For both the ellipse and the hyperbola, these series are especially convenient in practice when $a$ or $\alpha$ takes a very large value, that is, when the conic section closely resembles a parabola. In such a case they could also be used to solve the problem treated above (Articles 85--105). Since in our judgment they do not offer the brevity of the solution given above even then, we do not dwell on a fuller exposition of this method.
\par\bigskip\begin{center}\rule{.23\linewidth}{.35pt}\end{center}

\clearpage
\SourceLeaf{154}\pdfbookmark[1]{Section IV.}{en-sectio-quarta}
\begin{center}
{\large SECTION IV.}\par\medskip
\emph{Relations among several positions in space.}\par\bigskip
\hypertarget{en-native-154-article110}{}\pdfbookmark[2]{110.}{en-article-110}\textbf{110.}
\end{center}
The relations considered in this section are independent of the nature of the orbit and rest solely on the assumption that all points of the orbit lie in the same plane as the Sun. Here we touch only on some of the simplest relations and reserve the more complicated and specialized ones for Book Two.

Two positions of a celestial body in space completely determine the orientation of the orbital plane, provided the two positions and the Sun do not lie on the same straight line. Since the position of a point in space can be specified in two principal ways, two problems arise.

We first suppose that the two positions are given by their heliocentric longitudes and latitudes, denoted respectively by $\lambda$, $\lambda'$, $\beta$, and $\beta'$. The distances from the Sun do not enter the calculation. If $\AscendingNode$ denotes the longitude of the ascending node and $i$ the inclination of the orbit to the ecliptic, we then have
\[
\begin{aligned}
\operatorname{tang}\beta&=\operatorname{tang}i\sin(\lambda-\AscendingNode)\\
\operatorname{tang}\beta'&=\operatorname{tang}i\sin(\lambda'-\AscendingNode).
\end{aligned}
\]
Finding the unknowns $\AscendingNode$ and $\operatorname{tang}i$ here reduces to the problem considered in Article 78, II. Following the first solution, we have
\[
\begin{aligned}
\operatorname{tang}i\sin(\lambda-\AscendingNode)&=\operatorname{tang}\beta\\
\operatorname{tang}i\cos(\lambda-\AscendingNode)&=\frac{\operatorname{tang}\beta'-\operatorname{tang}\beta\cos(\lambda'-\lambda)}{\sin(\lambda'-\lambda)};
\end{aligned}
\]
\SourceLeaf{155}Following the third solution, however, we find $\AscendingNode$ from the equation
\[
\operatorname{tang}(\tfrac12\lambda+\tfrac12\lambda'-\underset{\rule{.45em}{.35pt}}{\AscendingNode})=\frac{\sin(\beta'+\beta)\operatorname{tang}\tfrac12(\lambda'-\lambda)}{\sin(\beta'-\beta)}
\]
This is somewhat more convenient if the angles $\beta$ and $\beta'$ are given directly instead of by the logarithms of their tangents. To determine $i$, we must use one of the formulas
\[
\operatorname{tang}i=\frac{\operatorname{tang}\beta}{\sin(\lambda-\AscendingNode)}=\frac{\operatorname{tang}\beta'}{\sin(\lambda'-\AscendingNode)}\mathpunct{\cdot}
\]
The ambiguity in determining the angle $\lambda-\AscendingNode$ or $\tfrac12\lambda+\tfrac12\lambda'-\AscendingNode$ from its tangent must be resolved so that $\operatorname{tang}i$ is positive or negative according as the motion projected onto the ecliptic is direct or retrograde. This uncertainty can therefore be removed only when it is known which way the celestial body traveled from the first position to the second. Otherwise the ascending node cannot be distinguished from the descending node.

Once the angles $\AscendingNode$ and $i$ have been found, the arguments of latitude $u'$ and $u$ are obtained from the formulas
\[
\operatorname{tang}u=\frac{\operatorname{tang}(\lambda-\AscendingNode)}{\cos i},\qquad
\operatorname{tang}u'=\frac{\operatorname{tang}(\lambda'-\AscendingNode)}{\cos i},
\]
The arguments are to be taken in the first or second semicircle according as the corresponding latitudes are northern or southern. To these formulas we add the following, one or another of which may be used, if desired, to check the calculation.
\[
\begin{aligned}
\cos u&=\cos\beta\cos(\lambda-\AscendingNode),&\quad \cos u'&=\cos\beta'\cos(\lambda'-\AscendingNode),\\[3pt]
\sin u&=\frac{\sin\beta}{\sin i},&\sin u'&=\frac{\sin\beta'}{\sin i},
\end{aligned}
\]
\[
\begin{aligned}
\sin(u'+u)&=\frac{\sin(\lambda+\lambda'-2\AscendingNode)\cos\beta\cos\beta'}{\cos i},\\[3pt]
\sin(u'-u)&=\frac{\sin(\lambda'-\lambda)\cos\beta\cos\beta'}{\cos i}\mathpunct{\cdot}
\end{aligned}
\]

\par\Needspace{6\baselineskip}\medskip
\hypertarget{en-native-155-article111}{}\pdfbookmark[2]{111.}{en-article-111}
\begin{center}\textbf{111.}\end{center}
We next suppose that the two positions are given by their distances from three planes intersecting at right angles at the Sun. Let these distances be denoted by $x$, $y$, and $z$ for the first position and by $x'$, $y'$, and $z'$ for the second. Suppose that the third plane is the ecliptic itself and that the positive poles of the first and second planes lie at longitudes $N$ and $90^0+N$. Then, by Article 53, if the two radius vectors are denoted
\SourceLeaf{156}by $r$ and $r'$, we have
\[
\begin{aligned}
x&=r\cos u\cos(N-\AscendingNode)+r\sin u\sin(N-\AscendingNode)\cos i\\
y&=r\sin u\cos(N-\AscendingNode)\cos i-r\cos u\sin(N-\AscendingNode)\\
z&=r\sin u\sin i\\
x'&=r'\cos u'\cos(N-\AscendingNode)+r'\sin u'\sin(N-\AscendingNode)\cos i\\
y'&=r'\sin u'\cos(N-\AscendingNode)\cos i-r'\cos u'\sin(N-\AscendingNode)\\
z'&=r'\sin u'\sin i.
\end{aligned}
\]
It follows that
\[
\begin{aligned}
zy'-yz'&=rr'\sin(u'-u)\sin(N-\AscendingNode)\sin i\\
xz'-zx'&=rr'\sin(u'-u)\cos(N-\AscendingNode)\sin i\\
xy'-yx'&=rr'\sin(u'-u)\cos i.
\end{aligned}
\]
Combining the first and second formulas gives $N-\AscendingNode$ and $rr'\sin(u'-u)\sin i$. From these and the third formula we obtain $i$ and $rr'\sin(u'-u)$.

If the position corresponding to the coordinates $x'$, $y'$, and $z'$ is taken to be the later one, $u'$ must be greater than $u$. If it is also known whether the angle swept out about the Sun between the first and second positions is less or greater than two right angles, $rr'\sin(u'-u)\sin i$ and $rr'\sin(u'-u)$ must be positive in the first case and negative in the second. Then $N-\AscendingNode$ is determined unambiguously, and the sign of $xy'-yx'$ decides whether the motion is direct or retrograde. Conversely, if the direction of motion is known, the sign of $xy'-yx'$ determines whether $u'-u$ is to be taken as less or greater than $180^0$. If both the direction of motion and the character of the angle swept out about the Sun are wholly unknown, it is clear that the ascending node cannot be distinguished from the descending node.

It is readily seen that, just as $\cos i$ is the cosine of the inclination of the orbital plane to the third plane, so $\sin(N-\AscendingNode)\sin i$ and $\cos(N-\AscendingNode)\sin i$ are the cosines of its inclinations to the first and second planes, respectively. Also, $rr'\sin(u'-u)$ expresses twice the area of the triangle enclosed by the two radius vectors, and $zy'-yz'$, $xz'-zx'$, and $xy'-yx'$ express twice the areas of the projections of the same triangle onto the respective planes.

Finally, it is clear that any other plane can serve as the third plane in place of the ecliptic, provided that all quantities defined by their relations to the ecliptic are referred in the same way to whichever third plane is chosen.

\par\Needspace{6\baselineskip}\medskip
\SourceLeaf{157}\pdfbookmark[2]{112.}{en-article-112}
\begin{center}\textbf{112.}\end{center}
Let $x''$, $y''$, and $z''$ be the coordinates of a third position, $u''$ its argument of latitude, and $r''$ its radius vector. We denote the quantities
\[
r'r''\sin(u''-u'),\qquad rr''\sin(u''-u),\qquad rr'\sin(u'-u),
\]
which are twice the areas of the triangles enclosed by the second and third radius vectors, the first and third, and the first and second, by $n$, $n'$, and $n''$, respectively. We then have expressions for $x''$, $y''$, and $z''$ like those given in the preceding article for $x$, $y$, and $z$ and for $x'$, $y'$, and $z'$. With the aid of Lemma I of Article 78, the following equations are readily derived.
\[
\begin{aligned}
0&=nx-n'x'+n''x''\\
0&=ny-n'y'+n''y''\\
0&=nz-n'z'+n''z''.
\end{aligned}
\]
Let $\alpha$, $\alpha'$, and $\alpha''$ be the geocentric longitudes of the celestial body corresponding to those three positions, $\beta$, $\beta'$, and $\beta''$ its geocentric latitudes, and $\delta$, $\delta'$, and $\delta''$ its distances from the Earth projected onto the ecliptic. Further, let $L$, $L'$, and $L''$ be the corresponding heliocentric longitudes of the Earth and $B$, $B'$, and $B''$ its latitudes. We do not set these latitudes $=0$, so that parallax can be taken into account and any other plane can be adopted in place of the ecliptic, if desired. Finally, let $D$, $D'$, and $D''$ be the Earth's distances from the Sun projected onto the ecliptic. If $x$, $y$, and $z$ are now expressed in terms of $L$, $B$, $D$, $\alpha$, $\beta$, and $\delta$, and the coordinates pertaining to the second and third positions are expressed in the same way, the preceding equations take the following form.
\[
\begin{aligned}
1)\quad 0&=n(\delta\cos\alpha+D\cos L)-n'(\delta'\cos\alpha'+D'\cos L')\\
&\qquad+n''(\delta''\cos\alpha''+D''\cos L'')\\[.5ex]
2)\quad 0&=n(\delta\sin\alpha+D\sin L)-n'(\delta'\sin\alpha'+D'\sin L')\\
&\qquad+n''(\delta''\sin\alpha''+D''\sin L'')\\[.5ex]
3)\quad 0&=n(\delta\operatorname{tang}\beta+D\operatorname{tang}B)-n'(\delta'\operatorname{tang}\beta'+D'\operatorname{tang}B')\\
&\qquad+n''(\delta''\operatorname{tang}\beta''+D''\operatorname{tang}B'').
\end{aligned}
\]
If $\alpha$, $\beta$, $D$, $L$, and $B$, together with the analogous quantities for the other two positions, are regarded as known, and the equations are divided by $n$, $n'$, or $n''$, five unknowns remain. Two of these can therefore be eliminated, or the remaining three can be determined from any two of these unknowns. In this way the three equations lead to many important conclusions, of which we shall develop a few particularly noteworthy ones here.

\par\Needspace{6\baselineskip}\medskip
\SourceLeaf{158}\pdfbookmark[2]{113.}{en-article-113}
\begin{center}\textbf{113.}\end{center}
To avoid being overwhelmed by the length of the formulas, we use the following abbreviations. First, we denote the quantity
\[
\operatorname{tang}\beta\sin(\alpha''-\alpha')+\operatorname{tang}\beta'\sin(\alpha-\alpha'')+\operatorname{tang}\beta''\sin(\alpha'-\alpha)
\]
by $(0.1.2)$. If the longitude and latitude corresponding to any geocentric position in that expression are replaced by the longitude and latitude corresponding to any of the Earth's three heliocentric positions, we replace the number for the former in the symbol $(0.1.2)$ with the Roman numeral for the latter. Thus, for example, the symbol $(0.1.\mathrm{I})$ represents the quantity
\[
\operatorname{tang}\beta\sin(L'-\alpha')+\operatorname{tang}\beta'\sin(\alpha-L')+\operatorname{tang}B'\sin(\alpha'-\alpha)
\]
and the symbol $(0.\mathrm{O}.2)$ represents
\[
\operatorname{tang}\beta\sin(\alpha''-L)+\operatorname{tang}B\sin(\alpha-\alpha'')+\operatorname{tang}\beta''\sin(L-\alpha).
\]
We change the symbol in the same way if, in the first expression, we replace \emph{two} geocentric pairs of longitude and latitude with any two heliocentric pairs for the Earth. If two pairs of longitude and latitude entering the same expression are merely interchanged, the corresponding numbers in the symbol must also be interchanged. The value itself then remains unchanged, merely passing from positive to negative or from negative to positive. For example, $(0.1.2)=-(0.2.1)=(1.2.0)=-(1.0.2)=(2.0.1)=-(2.1.0)$. All quantities arising in this way therefore reduce to the following 19
\[
\begin{aligned}
&(0.1.2)\\
&(0.1.\mathrm{O}),\ (0.1.\mathrm{I}),\ (0.1.\mathrm{II}),\\
&(0.\mathrm{O}.2),\ (0.\mathrm{I}.2),\ (0.\mathrm{II}.2),\\
&(\mathrm{O}.1.2),\ (\mathrm{I}.1.2),\ (\mathrm{II}.1.2)\\
&(0.\mathrm{O}.\mathrm{I}),\ (0.\mathrm{O}.\mathrm{II}),\ (0.\mathrm{I}.\mathrm{II}),\\
&(1.\mathrm{O}.\mathrm{I}),\ (1.\mathrm{O}.\mathrm{II}),\ (1.\mathrm{I}.\mathrm{II}),\\
&(2.\mathrm{O}.\mathrm{I}),\ (2.\mathrm{O}.\mathrm{II}),\ (2.\mathrm{I}.\mathrm{II}),
\end{aligned}
\]
to which a twentieth is added, $(\mathrm{O}.\mathrm{I}.\mathrm{II})$.
\par
It is readily shown that each of these expressions, when multiplied by the product of the cosines of the three latitudes entering it, equals six times the volume of the pyramid whose vertex is at the Sun and whose base is the triangle formed by the three points on the celestial sphere corresponding to the positions entering the expression, with the radius of the sphere set $=1$. Thus, whenever these three \SourceLeaf{159}positions lie on the same great circle, the value of the expression must be $=0$. This always occurs for the three heliocentric positions of the Earth whenever we disregard parallaxes and the Earth's latitudes arising from perturbations, that is, whenever we place the Earth in the plane of the ecliptic itself. With this assumption, we always have $(\mathrm{O}.\mathrm{I}.\mathrm{II})=0$. This equation is an identity if the ecliptic itself was taken as the third plane. Moreover, whenever $B$ and $B'$ vanish and $B''=0$, all these expressions except the first become much simpler. Each from the second through the tenth consists of two terms, and each from the eleventh through the nineteenth consists of a single term.

\par\Needspace{6\baselineskip}\medskip
\hypertarget{en-native-159-article114}{}\pdfbookmark[2]{114.}{en-article-114}
\begin{center}\textbf{114.}\end{center}
By multiplying equation 1 by $\sin\alpha''\operatorname{tang}B''-\sin L''\operatorname{tang}\beta''$, equation 2 by $\cos L''\operatorname{tang}\beta''-\cos\alpha''\operatorname{tang}B''$, and equation 3 by $\sin(L''-\alpha'')$, and adding the products, we obtain
\[
\begin{aligned}
0={}&n\{(0.2.\mathrm{II})\delta+(\mathrm{O}.2.\mathrm{II})D\}\\
&-n'\{(1.2.\mathrm{II})\delta'+(\mathrm{I}.2.\mathrm{II})D'\}
\end{aligned}\tag*{4)}
\]
and similarly, or more conveniently by simply permuting the positions,
\[
\begin{aligned}
0={}&n\{(0.1.\mathrm{I})\delta+(\mathrm{O}.1.\mathrm{I})D\}\\
&+n''\{(2.1.\mathrm{I})\delta''+(\mathrm{II}.1.\mathrm{I})D''\}
\end{aligned}\tag*{5)}
\]
\[
\begin{aligned}
0={}&n'\{(1.0.\mathrm{O})\delta'+(\mathrm{I}.0.\mathrm{O})D'\}\\
&-n''\{(2.0.\mathrm{O})\delta''+(\mathrm{II}.0.\mathrm{O})D''\}.
\end{aligned}\tag*{6)}
\]
Thus, if the ratio of the quantities $n$, $n'$ is given, equation 4 lets us use $\delta$ to determine $\delta'$, or obtain $\delta$ from $\delta'$. The same holds for equations 5 and 6. Combining equations 4, 5, and 6 gives the equation
\[
\begin{aligned}
&\frac{(0.2.\mathrm{II})\delta+(\mathrm{O}.2.\mathrm{II})D}{(0.1.\mathrm{I})\delta+(\mathrm{O}.1.\mathrm{I})D}\\[.6em]
&\qquad\times\frac{(1.0.\mathrm{O})\delta'+(\mathrm{I}.0.\mathrm{O})D'}{(1.2.\mathrm{II})\delta'+(\mathrm{I}.2.\mathrm{II})D'}\\[.6em]
&\qquad\times\frac{(2.1.\mathrm{I})\delta''+(\mathrm{II}.1.\mathrm{I})D''}{(2.0.\mathrm{O})\delta''+(\mathrm{II}.0.\mathrm{O})D''}=-1,
\end{aligned}\tag*{7)}
\]
which allows us to determine the third distance of the celestial body from the Earth from two such distances. It can be shown, however, that equation 7 becomes an identity and is therefore unsuitable for determining one distance from the other two whenever $B=B'=B''=0$ and
\[
\left.\begin{aligned}
&\operatorname{tang}\beta'\operatorname{tang}\beta''\sin(L-\alpha)\sin(L''-L')\\
&+\operatorname{tang}\beta''\operatorname{tang}\beta\sin(L'-\alpha')\sin(L-L'')\\
&+\operatorname{tang}\beta\operatorname{tang}\beta'\sin(L''-\alpha'')\sin(L'-L)
\end{aligned}\right\}=0.
\]
\par
The following formula is free of this difficulty and is \SourceLeaf{160}readily derived from equations 1, 2, and 3.
\[
\begin{aligned}
&(0.1.2)\delta\delta'\delta''+(\mathrm{O}.1.2)D\delta'\delta''\\
&+(0.\mathrm{I}.2)D'\delta\delta''+(0.1.\mathrm{II})D''\delta\delta'\\
&+(0.\mathrm{I}.\mathrm{II})D'D''\delta+(\mathrm{O}.1.\mathrm{II})DD''\delta'\\
&+(\mathrm{O}.\mathrm{I}.2)DD'\delta''+(\mathrm{O}.\mathrm{I}.\mathrm{II})DD'D''=0.
\end{aligned}\tag*{8)}
\]
\par
By multiplying equation 1 by $\sin\alpha'\operatorname{tang}\beta''-\sin\alpha''\operatorname{tang}\beta'$, equation 2 by $\cos\alpha''\operatorname{tang}\beta'-\cos\alpha'\operatorname{tang}\beta''$, and equation 3 by $\sin(\alpha''-\alpha')$, and adding the products, we obtain
\[
\begin{aligned}
0={}&n\{(0.1.2)\delta+(\mathrm{O}.1.2)D\}\\
&-n'(\mathrm{I}.1.2)D'+n''(\mathrm{II}.1.2)D''
\end{aligned}\tag*{9)}
\]
and likewise
\[
\begin{aligned}
0={}&n(0.\mathrm{O}.2)D-n'\{(0.1.2)\delta'+(0.\mathrm{I}.2)D'\}\\
&+n''(0.\mathrm{II}.2)D''
\end{aligned}\tag*{10)}
\]
\[
\begin{aligned}
0={}&n(0.1.\mathrm{O})D-n'(0.1.\mathrm{I})D'\\
&+n''\{(0.1.2)\delta''+(0.1.\mathrm{II})D''\}.
\end{aligned}\tag*{11)}
\]
Given the ratio among the quantities $n$, $n'$, $n''$, we can use these equations to derive the distances $\delta$, $\delta'$, $\delta''$. This conclusion, however, holds only in general and admits an exception whenever $(0.1.2)=0$. In this case, it can be shown that equations 9, 10, and 11 yield only a necessary relation among the quantities $n$, $n'$, $n''$, and that each of the three yields the same relation. The analogous restrictions on equations 4, 5, and 6 will readily occur to the experienced reader.
\par
Finally, all the conclusions developed here are useless whenever the orbital plane coincides with the ecliptic. For if $\beta$, $\beta'$, $\beta''$, $B$, $B'$, $B''$ are all $=0$, equation 3 is an \emph{identity}, and hence so are all the equations that follow it.
\par\bigskip\begin{center}\rule{.23\linewidth}{.35pt}\end{center}

\clearpage
\SourceLeaf{161}\pdfbookmark[0]{Book Two.}{en-liber-secundus}\hypertarget{en-liber-secundus}{}\zlabel{en-liber-secundus}
\begin{center}
{\Large BOOK TWO.}\par\bigskip
{\large INVESTIGATION OF THE ORBITS OF CELESTIAL BODIES FROM GEOCENTRIC OBSERVATIONS.}\par\bigskip
\rule{3em}{.3pt}\par\bigskip
\pdfbookmark[1]{Section One.}{en-liber-secundus-sectio-prima}
{\large SECTION ONE.}\par\medskip
\emph{Determination of the orbit from three complete observations.}\par\bigskip
\hypertarget{en-native-161-article115}{}\pdfbookmark[2]{115.}{en-article-115}\textbf{115.}
\end{center}
A complete determination of the motion of a celestial body in its orbit requires \emph{seven} elements. This number is reduced by one, however, if the body's mass is either known or neglected. It will scarcely be possible to avoid neglecting it when determining a hitherto entirely unknown orbit, since all quantities of the order of the perturbations must be set aside until the masses on which they depend are known from other sources. In the present investigation, therefore, we neglect the body's mass and reduce the number of elements to six. It is then clear that to determine an unknown orbit we require as many quantities that depend on the elements and are independent of one another. These quantities must come from positions of the celestial body observed from Earth. Since each such position supplies two data, namely longitude and latitude or right ascension and declination, the simplest course is to use \emph{three geocentric positions}, which in general will suffice to determine the six unknown elements. This problem is to be regarded as the \SourceLeaf{162}most important in this work and will therefore be treated with the utmost care in this section.

In the special case, however, in which the orbital plane coincides with the ecliptic and hence all latitudes, both heliocentric and geocentric, vanish by their nature, the three vanishing geocentric latitudes can no longer be regarded as three independent data. The problem would then remain indeterminate, and infinitely many orbits could satisfy the three geocentric positions. In such a case, therefore, four geocentric longitudes must be given to determine the four remaining unknown elements (the inclination of the orbit and the longitude of the node having dropped out). Although on the principle of indiscernibles there is no reason to expect such a case ever to occur in nature, it is easy to suppose that the problem, which becomes absolutely indeterminate for an orbit that coincides exactly with the plane of the ecliptic, must remain virtually indeterminate \emph{for orbits very slightly inclined to the ecliptic}, owing to the limited precision of the observations. In this situation even the slightest errors in the observations can completely upset the determination of the unknowns. To provide for this case as well, we must choose six different data. To this end we shall show in the second section how to determine the unknown orbit from four observations, two of which are complete while the other two lack latitudes or declinations.

Finally, since all our observations are only approximations to the truth owing to the imperfection of our instruments and senses, an orbit based on just the six strictly necessary data may still be liable to considerable errors. To reduce these errors as far as possible and thus attain the greatest possible precision, our only course is to collect as many of the most precise observations as possible and refine the elements so that they agree as closely as possible with all of them, without requiring exact agreement with any particular observations. In the third section we shall show how to obtain such agreement according to the principles of the calculus of probability, as close as possible everywhere even if nowhere exact.

In this way the determination of orbits, insofar as celestial bodies move in them according to \textsc{Kepler}'s laws, will be brought to every degree of perfection one could desire. The final refinement can only be undertaken \SourceLeaf{163}once the perturbations that the other planets introduce into the motion have also been taken into account in the calculation. In the fourth section we shall briefly indicate how these perturbations should be taken into account insofar as it seems relevant to our purpose.

\par\medskip
\begin{center}\hypertarget{en-native-163-article116}{}\pdfbookmark[2]{116.}{en-article-116}\textbf{116.}\end{center}
Before undertaking to determine an orbit from geocentric observations, we must apply certain reductions to them for nutation, precession, parallax, and aberration if the utmost precision is required. These small corrections can be neglected in a rougher calculation.

Observations of planets and comets are usually given in apparent right ascensions and declinations, that is, referred to the apparent position of the equator. Since this position varies because of nutation and precession and therefore differs from one observation to another, it is advisable first to introduce a fixed plane in place of the variable one. For this purpose we may adopt either the equator in its mean position for some epoch or the ecliptic. The latter plane is usually used, but the former also has particular advantages that deserve attention.

Whenever the plane of the equator is chosen, the observations must first be corrected for nutation and then reduced to an arbitrary epoch by applying precession. This operation is exactly the same as the one by which the mean position of a fixed star for a given epoch is derived from its observed position, and therefore needs no explanation here. If we decide to adopt the plane of the ecliptic, two methods are available. We may use the mean obliquity to deduce the longitudes and latitudes from right ascensions and declinations corrected for nutation and precession, in which case the resulting longitudes will already be referred to the mean equinox. Or, more conveniently, we may use the apparent obliquity to compute the longitudes and latitudes from apparent right ascensions and declinations and then correct the longitudes for nutation and precession.

The positions of the Earth corresponding to the individual observations are computed from the solar tables. They must clearly be referred to the same plane as the observations of the celestial body. Accordingly, nutation is neglected in computing the longitude of the Sun. This longitude is then reduced by applying precession to the \SourceLeaf{164}fixed epoch and increased by 180 degrees. If it seems worthwhile to take the Sun's latitude into account, we give it the opposite sign. This gives the heliocentric position of the Earth. If the equator has been chosen as the fundamental plane, this position can be transformed into right ascension and declination by means of the mean obliquity.

\par\medskip
\begin{center}\hypertarget{en-native-164-article117}{}\pdfbookmark[2]{117.}{en-article-117}\textbf{117.}\end{center}
The position of the Earth computed in this way from the tables must be referred to the center of the Earth, whereas the observed position of the celestial body is referred to a point on the Earth's surface. There are three ways to remedy this discrepancy. The observation can be reduced to the center of the Earth, that is, corrected for parallax. Or the heliocentric position of the Earth can be reduced to the actual place of observation by properly applying parallax to the position of the Sun computed from the tables. Finally, both positions can be transferred to some third point, which is most conveniently taken to be the intersection of the line of sight with the plane of the ecliptic. The observation itself is then retained as made. We showed how to reduce the position of the Earth to this point in Article 72. The first method can be used only if the distance of the celestial body from the Earth is known at least approximately. It is then quite convenient, especially when the observation is made on the meridian itself, where only the declination is affected by parallax. It is preferable, however, to apply this reduction directly to the observed position before undertaking the transformations in the preceding article. If the distance from the Earth is still entirely unknown, we must resort to the second or third method. The second is used whenever the equator is taken as the fundamental plane, and the third is preferred whenever all positions are to be referred to the ecliptic.

\par\medskip
\begin{center}\hypertarget{en-native-164-article118}{}\pdfbookmark[2]{118.}{en-article-118}\textbf{118.}\end{center}
If the distance of the celestial body from the Earth corresponding to a given observation is already approximately known, the observation can be corrected for the effect of \emph{aberration} in several ways, based on the different methods given in Article 71. Let $t$ be the actual time of observation. Let $\theta$ be the interval in which light travels from the celestial body to the Earth, found by multiplying $493^{\mathrm{s}}$ by the distance. Let $l$ be the observed position and $l'$ the same position reduced to time $t+\theta$ by means of the daily geocentric motion. Let \SourceLeaf{165}$l''$ be the position $l$ corrected for the part of aberration that planets have in common with the fixed stars. Let $L$ be the true position of the Earth corresponding to time $t$ (that is, the tabular position increased by $20''{,}25$). Finally, let ${}'L$ be the true position of the Earth corresponding to time $t-\theta$. We then have the following.
\par I. $l$ is the true position of the celestial body as seen from ${}'L$ at time $t-\theta$
\par II. $l'$ is the true position of the celestial body as seen from $L$ at time $t$
\par III. $l''$ is the true position of the celestial body as seen from $L$ at time $t-\theta$.
\par\noindent Method I thus retains the observed position as it stands and substitutes the fictitious time $t-\theta$ for the actual time, computing the Earth's position for that same time. Method II changes only the observation, but the change requires the daily motion as well as the distance. Method III applies a correction to the observation that is independent of the distance and substitutes the fictitious time $t-\theta$ for the actual time, while retaining the Earth's position corresponding to the actual time. The first of these methods is by far the most convenient whenever the distance is already known well enough for the time correction $\theta$ to be computed with sufficient precision.

If this distance is still entirely unknown, however, none of these methods can be applied directly. The first gives the geocentric position of the celestial body, but the time and the position of the Earth, which depend on the unknown distance, are missing. In the second we have the latter two but lack the geocentric position. In the third we have the geocentric position of the celestial body and the position of the Earth, but lack the time to be used with them.

What, then, should we do in our problem if, in such a case, the solution is required to be exact with respect to aberration as well? The simplest course is certainly to determine the orbit at first with aberration neglected. Since aberration can never produce a considerable effect, the distances will certainly follow from this calculation with enough precision to correct the observations for aberration by one of the methods just described and repeat the determination of the orbit more accurately. For this purpose, the third method is far preferable to the others. In the first method, all operations that depend on the Earth's position must be started again from the beginning. In the second (which cannot even be applied unless there are enough observations to derive the daily motion), all operations that depend on the geocentric position of the celestial body must be carried out anew. In the third, by contrast, if the first calculation was already based on geocentric positions corrected for the aberration of the fixed stars, all preliminary operations that depend on the \SourceLeaf{166}Earth's position and the geocentric position of the celestial body can be carried over unchanged to the new calculation. Indeed, this method even lets us include aberration in the very first calculation if the method used to determine the orbit is such that the values of the distances are obtained before the corrected times need to be introduced into the calculation. There will then be no need for a second calculation on account of aberration, as will become clearer when we treat our problem more fully.

\par\medskip
\begin{center}\hypertarget{en-native-166-article119}{}\pdfbookmark[2]{119.}{en-article-119}\textbf{119.}\end{center}
It would be easy to use the connection between the data and the unknowns of our problem to reduce its formulation to six equations, or even fewer, since one or another unknown could be eliminated quite conveniently. But the connection is so complicated that these equations would become extremely intractable. A separation of the unknowns that ultimately yields an equation containing just one unknown may, generally speaking\footnote{Whenever the observations are so close together that the time intervals may be treated as infinitesimal quantities, such a separation does succeed, and the whole problem reduces to solving an algebraic equation of the seventh or eighth degree.}, be regarded as impossible. Still less can the complete solution of the problem be achieved by direct operations alone.

We can, however, reduce our problem in various ways to solving \emph{two} equations $X=0$, $Y=0$, in which only two unknowns $x$, $y$ remain coupled. The unknowns $x$, $y$ need not be two of the elements themselves. They may be quantities related to the elements in any way, provided that the elements can readily be derived from them once they have been found. It is also clearly unnecessary to express $X$, $Y$ as explicit functions of $x$, $y$. It suffices for a system of equations to relate them in such a way that we can pass from given values of $x$, $y$ to the corresponding values of $X$, $Y$.

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{en-native-166-article120}{}\pdfbookmark[2]{120.}{en-article-120}\textbf{120.}\end{center}
Since the nature of the problem allows us to reduce it only to two equations involving two unknowns together, the chief point is first to \emph{choose} these unknowns and to \SourceLeaf{167}\emph{arrange} the equations suitably. The aim is for $X$ and $Y$ to depend on $x,y$ as simply as possible and for the elements themselves to follow from the values found for the unknowns as conveniently as possible. We must then consider how to obtain values of the unknowns that satisfy the equations without unduly laborious calculations. If this had to be done by what amount to blind trials, it would require a vast and scarcely tolerable effort, nearly as great an effort as astronomers have nevertheless often undertaken when determining the orbits of comets by what they call the indirect method. In such a task the labor is considerably reduced by the fact that rough calculations suffice for the first trials until approximate values of the unknowns have been reached. Once an approximate determination is available, the task can always be completed by reliable and efficient methods. We explain them here before proceeding farther.

The equations $X=0$, $Y=0$ are of course satisfied exactly when $x,y$ are given their true values. If values different from the true ones are substituted for $x,y$, then $X$ and $Y$ take values different from $0$. The closer the substituted values are to the true ones, the smaller the resulting values of $X,Y$ must be. When the differences from the true values are very small, we may suppose the changes in $X,Y$ to be approximately proportional to the change in $x$ if $y$ is held fixed, or to the change in $y$ if $x$ is held fixed. If we therefore denote the true values of $x,y$ respectively by $\xi,\eta$, the values of $X,Y$ corresponding to the assumptions $x=\xi+\lambda$, $y=\eta+\mu$ can be written in the form $X=\alpha\lambda+\beta\mu$, $Y=\gamma\lambda+\delta\mu$. The coefficients $\alpha,\beta,\gamma,\delta$ may be regarded as constant while $\lambda$ and $\mu$ remain very small. It follows that if for three sets of values of $x,y$ differing little from the true ones we determine the corresponding values of $X,Y$, the true values of $x,y$ can be derived from them to the extent that this assumption is admissible. Let us set
\[
\begin{array}{rlllll}
\text{for}\quad & x=a, & y=b & \text{we have}\quad & X=A, & Y=B\\
& x=a', & y=b' && X=A', & Y=B'\\
& x=a'', & y=b'' && X=A'', & Y=B''
\end{array}
\]
then
\[
\begin{aligned}
A&=\alpha(a-\xi)+\beta(b-\eta),\\
B&=\gamma(a-\xi)+\delta(b-\eta)\\
A'&=\alpha(a'-\xi)+\beta(b'-\eta),\\
B'&=\gamma(a'-\xi)+\delta(b'-\eta)\\
A''&=\alpha(a''-\xi)+\beta(b''-\eta),\\
B''&=\gamma(a''-\xi)+\delta(b''-\eta).
\end{aligned}
\]
\SourceLeaf{168}Eliminating $\alpha,\beta,\gamma,\delta$ gives
\[
\begin{aligned}
\xi&=\frac{a(A'B''-A''B')+a'(A''B-AB'')+a''(AB'-A'B)}{A'B''-A''B'+A''B-AB''+AB'-A'B}\\[6pt]
\eta&=\frac{b(A'B''-A''B')+b'(A''B-AB'')+b''(AB'-A'B)}{A'B''-A''B'+A''B-AB''+AB'-A'B}
\end{aligned}
\]
or in a form more convenient for calculation
\[
\begin{aligned}
\xi&=a+\frac{(a'-a)(A''B-AB'')+(a''-a)(AB'-A'B)}{A'B''-A''B'+A''B-AB''+AB'-A'B}\\[6pt]
\eta&=b+\frac{(b'-b)(A''B-AB'')+(b''-b)(AB'-A'B)}{A'B''-A''B'+A''B-AB''+AB'-A'B}\mathpunct{\cdot}
\end{aligned}
\]
In these formulas we may also interchange $a,b,A,B$ with $a',b',A',B'$ or with $a'',b'',A'',B''$.

The common denominator of all these expressions, which can also be put in the form $(A'-A)(B''-B)-(A''-A)(B'-B)$, becomes
\[
=(\alpha\delta-\beta\gamma)\{(a'-a)(b''-b)-(a''-a)(b'-b)\}:
\]
It follows that $a,a',a'',b,b',b''$ must be chosen so as to avoid $\dfrac{a''-a}{b''-b}=\dfrac{a'-a}{b'-b}\mathpunct{\raisebox{.45ex}{,}}$ for otherwise the method would be inapplicable and would give fractional values for $\xi$ and $\eta$ whose numerators and denominators vanish simultaneously. It is also clear that if $\alpha\delta-\beta\gamma=0$, the same defect makes the method entirely unusable, however $a,a',a'',b,b',b''$ are chosen. In such a case we would have to assume for the values of $X$ a form such as $\alpha\lambda+\beta\mu+\varepsilon\lambda\lambda+\zeta\lambda\mu+\theta\mu\mu$ and a similar form for the values of $Y$. Analysis would then supply methods analogous to the preceding one for finding the true values from the values of $X,Y$ calculated for four sets of values of $x,y$. This would make the calculation very laborious. Moreover, it can be shown that in this case the nature of the problem prevents the orbit from being determined with the necessary precision. The difficulty can only be avoided by obtaining new, more suitable observations, so we shall pass over the matter here.

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{en-native-168-article121}{}\pdfbookmark[2]{121.}{en-article-121}\textbf{121.}\end{center}
Whenever approximate values of the unknowns are already available, we can therefore \SourceLeaf{169}derive the true values from them by the method just explained with all the precision desired. First we calculate the values of $X,Y$ corresponding to those approximate values $a,b$. If these do not already vanish of their own accord, we repeat the calculation with another pair of values $a',b'$ that differ little from the first, and then with a third pair $a'',b''$, unless by chance $X$ and $Y$ vanished with the second pair. We then obtain the true values by the formulas of the preceding article, insofar as the assumption on which those formulas rest does not differ perceptibly from the truth. To judge this more accurately, we repeat the calculation of the values of $X,Y$ with those corrected values. If this shows that the equations $X=0$, $Y=0$ are still unsatisfied, the calculation will certainly yield much smaller values of $X,Y$ than the first three hypotheses did. The resulting orbital elements will accordingly be far more accurate than those corresponding to the first hypotheses. If we wish to go further, it is best to discard the hypothesis that produced the largest differences and combine the other two with the fourth. We thus form a fifth pair of values of $x,y$ following the preceding article. In the same way, if it seems worthwhile, we may proceed to a sixth hypothesis and so on, until the equations $X=0$, $Y=0$ are satisfied as accurately as the logarithmic and trigonometric tables permit. It will very rarely be necessary, however, to go beyond the fourth pair of values unless the initial hypotheses were too far from the truth.

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{en-native-169-article122}{}\pdfbookmark[2]{122.}{en-article-122}\textbf{122.}\end{center}
The values assigned to the unknowns in the second and third hypotheses are to some extent arbitrary, provided they do not differ too much from those in the first hypothesis and we take care that the ratio $(a''-a):(b''-b)$ does not approach equality with $(a'-a):(b'-b)$. We therefore usually set $a'=a$, $b''=b$. This has two advantages. The formulas for $\xi,\eta$ become a little simpler still, and one part of the first calculation remains the same in the second hypothesis, while another part remains the same in the third.

There is, however, a case in which other considerations favor departing from this practice. Suppose that $X$ has the form $X'-x$ and that $Y$ has the form $Y'-y$, and that the nature of the problem is such that the functions $X',Y'$ are very little affected by moderate errors in the values of $x,y$. That is, $\left(\dfrac{\mathrm{d}X'}{\mathrm{d}x}\right)\mathpunct{\raisebox{.45ex}{,}}$ $\left(\dfrac{\mathrm{d}X'}{\mathrm{d}y}\right)\mathpunct{\raisebox{.45ex}{,}}$ $\left(\dfrac{\mathrm{d}Y'}{\mathrm{d}x}\right)\mathpunct{\raisebox{.45ex}{,}}$ and $\left(\dfrac{\mathrm{d}Y'}{\mathrm{d}y}\right)$ are very small quantities. It is then clear that the differences \SourceLeaf{170}between the values of those functions corresponding to $x=\xi$, $y=\eta$ and the values obtained from $x=a$, $y=b$ may be regarded as being, so to speak, of a higher order than the differences $\xi-a$, $\eta-b$. The former values are $X'=\xi$, $Y'=\eta$, and the latter are $X'=a+A$, $Y'=b+B$. It follows that $a+A$, $b+B$ are much more accurate values of $x,y$ than $a,b$. If we base the second hypothesis on these values, the equations $X=0$, $Y=0$ are very often already satisfied so accurately that there is no need to go any further. Otherwise we form the third hypothesis from the second in the same way by setting $a''=a'+A'=a+A+A'$, $b''=b'+B'=b+B+B'$. If this still proves insufficiently precise, we finally obtain a fourth hypothesis in accordance with Article 120.

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{en-native-170-article123}{}\pdfbookmark[2]{123.}{en-article-123}\textbf{123.}\end{center}
In the foregoing we supposed that approximate values of the unknowns $x,y$ were already available from some source. Whenever the approximate dimensions of the entire orbit are known, perhaps derived by earlier calculations from other observations and now to be corrected by new ones, that condition can be met without difficulty, whatever meaning we assign to the unknowns. In the initial determination of an orbit that is still entirely unknown, however, the choice of unknowns matters a great deal. This is by far the most difficult problem. The unknowns must be chosen judiciously so that their approximate values can be obtained from the nature of the problem itself. This succeeds best whenever the three observations used to investigate the orbit cover a heliocentric motion of the celestial body that is not too large. We should therefore always use such observations for the initial determination, which can then be corrected as desired with observations farther apart. It is easy to see that the closer together the observations we use, the more their unavoidable errors disturb the calculation. It follows that the observations for the initial determination must be chosen with care. We must ensure, \emph{first}, that they are not too close together and, \emph{second}, that they are not too far apart. If the observations were too close together, the elements that satisfy them could indeed be calculated with the greatest ease, but little reliance could be placed on the elements themselves. Errors might even distort them so severely that they could not even serve as an approximation. If the observations were too far apart, we would lack the means for an approximate determination of the unknowns. We could then derive \SourceLeaf{171}only a very crude approximation, which would require many more hypotheses, or an entirely unsuitable one, which would make the most tedious trials unavoidable. Judging these limits of the method well is learned better through frequent practice than through rules. The examples given below will show that elements of considerable precision can already be derived from observations of Juno that are only 22 days apart and cover a heliocentric motion of $7^0 35'$. Conversely, our method can still be applied with excellent results to observations of Ceres that are 260 days apart and cover a heliocentric motion of $62^0 55'$. With four hypotheses, or rather four successive approximations, it produces elements that agree very well with the observations.

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{en-native-171-article124}{}\pdfbookmark[2]{124.}{en-article-124}\textbf{124.}\end{center}
We now enumerate the most suitable methods based on the preceding principles. Their main features were set out in Book One and need only be adapted here to our present purpose.

The simplest method seems to be to take as $x,y$ the distances of the celestial body from the Earth at two observations, or rather either the logarithms of those distances or the logarithms of the distances projected onto the ecliptic or the equator. From these we obtain, by Article 64, V, the heliocentric positions and the corresponding distances from the Sun. Then, by Article 110, we find the orientation of the orbital plane and the heliocentric longitudes in the orbit. From these, together with the corresponding radius vectors and times, we obtain all the remaining elements by solving the problem treated at length in Articles 85–105. These elements clearly represent the two observations exactly, whatever values were assigned to $x,y$. If we now use these elements to compute the geocentric position at the time of the third observation, its agreement or disagreement with the observed position will determine whether the assumed values were the true ones or differed from them. This gives two comparisons, and we may take one difference, in longitude or right ascension, as $X$, and the other, in latitude or declination, as $Y$. Unless, therefore, the values of these differences $X,Y$ come out $=0$ of their own accord, the true values of $x,y$ may be found by the method described in Articles 120 and following. In itself the choice of which two of the three observations to start from is arbitrary. It is generally preferable, however, to use the first and last, apart from the special case we shall discuss presently.

\SourceLeaf{172}This method is preferable to most of those to be explained later because it admits of the most general application. An exception must be made when the two extreme observations cover a heliocentric motion of 180, 360, or 540 degrees, and so on. In that case the orientation of the orbital plane cannot be determined from two heliocentric positions (Article 110). It is likewise inadvisable to apply the method whenever the heliocentric motion between the two extreme observations differs very little from $180^0$ or $360^0$, and so on. In such a case the orientation of the orbit cannot be determined accurately. More precisely, the slightest changes in the assumed values of the unknowns would produce such large changes in the orientation of the orbit, and hence also in the values of $X,Y$, that the latter could no longer be regarded as proportional to the former. A remedy is available, however. In such a case we start from the first and middle observations or from the middle and last, taking as $X,Y$ the differences between calculation and observation at the third or first position, respectively. If, however, the second position were about 180 degrees from the first and the third about 180 degrees from the second, the difficulty could not be removed in this way. It is better to leave such observations out of the calculation of the elements, since by the nature of the case they afford no accurate determination at all of the orientation of the orbit.

The method also makes it easy to estimate how much the elements change if the two extreme positions are held fixed and the middle one is varied slightly. In this way we can form some judgment of the degree of precision to be attributed to the elements found.

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{en-native-172-article125}{}\pdfbookmark[2]{125.}{en-article-125}\textbf{125.}\end{center}
With a slight modification of the preceding method we obtain a \emph{second} one. Starting from the distances at two observations, we determine all the elements just as before. For the third observation, the calculation from these elements goes only as far as the heliocentric position in the orbit, leaving the geocentric position uncomputed. We also derive the same heliocentric position from the observed geocentric position and the orientation of the orbital plane by solving the problem treated in Articles 74 and 75. These two determinations, which differ unless the true values of $x,y$ happen to have been assumed, supply $X,Y$. We take as $X$ the difference between the two values of the longitude in the orbit and as $Y$ the \SourceLeaf{173}difference between the two values of the radius vector, or rather of its logarithm. The same cautions apply to this method as were noted in the preceding article. We must add a further one. The heliocentric position in the orbit cannot be derived from the geocentric position whenever the position of the Earth coincides with either node of the orbit. This method is therefore inapplicable in that case. We should also avoid it when the position of the Earth is very close to either node, because the assumption that small variations of $x,y$ give rise to proportional variations of $X,Y$ would be too inaccurate, for a reason similar to the one noted in the preceding article. Here again we may seek a remedy by exchanging the middle position with one of the two extreme positions whose corresponding position of the Earth lies farther from the nodes, unless the Earth happens to have been in the vicinity of the nodes at all three observations.

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{en-native-173-article126}{}\pdfbookmark[2]{126.}{en-article-126}\textbf{126.}\end{center}
The preceding method leads directly to a \emph{third}. As before, let the distances of the celestial body from the Earth at the first and last observations be used to determine the corresponding longitudes in the orbit together with the radius vectors. With the aid of the orientation of the orbital plane supplied by this calculation, let the longitude in the orbit and the radius vector be found from the middle observation. Then let the remaining elements be computed from these three heliocentric positions by solving the problem treated in Articles 82 and 83. This operation is independent of the times of observation. In this way the three mean anomalies and the daily motion become known, from which we can calculate the intervals of time between the first and second observations and between the second and third. The differences of these intervals from the true ones are taken as $X$ and $Y$.

This method would be less suitable whenever the heliocentric motion covers only a small arc. In such a case this determination of the orbit depends on quantities of the third order, as we already pointed out in Article 82, and therefore does not admit of sufficient precision. The slightest variations in the values of $x,y$ could produce very large variations in the elements, and hence also in the values of $X,Y$, and the latter could not be assumed proportional to the former. Whenever, however, the three positions span a considerable heliocentric motion, the method will certainly work very well, provided it is unaffected by the exceptions \SourceLeaf{174}explained in the preceding articles, which clearly must be taken into account here as well.

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{en-native-174-article127}{}\pdfbookmark[2]{127.}{en-article-127}\textbf{127.}\end{center}
Once the three heliocentric positions have been found by the method described in the preceding
article, we can also proceed as follows. By solving the problem treated in Articles 85–105,
determine the remaining elements first from the first and second positions with their corresponding
time interval, and then in the same way from the second and third positions with their corresponding
time interval. This gives two values for each element, and any two of the differences between these
values may be taken for $X$ and $Y$. A considerable advantage of this method is that in the initial
hypotheses we may omit all the remaining elements except the two chosen to determine $X$ and $Y$.
The others need only be determined in the final calculation, based on the corrected values of $x,y$,
using just the first combination, just the second, or, as is generally preferable, the combination
of the first and third positions. The choice of the two elements is generally arbitrary and allows a
great variety of solutions. For example, we may pair the logarithm of the semiparameter with the
logarithm of the semimajor axis, either of those logarithms with the eccentricity, or any one of
these three elements with the longitude of perihelion. If the orbit turns out to be elliptic, we may
also pair any one of these four elements with the eccentric anomaly corresponding to the middle
position in each calculation. Formulas 27–30 in Article 96 then make the calculation particularly
straightforward. In special cases this choice calls for some care. For example, in orbits that
approach a parabola, the semimajor axis $a$ or its logarithm would be less suitable, since their
excessive variations could hardly be regarded as proportional to the variations in $x,y$. In such a
case it would be more appropriate to choose $\dfrac{1}{a}\mathpunct{\cdot}$ We need spend little time on these precautions,
since the fifth method, to be explained in the next article, surpasses the four presented so far in
almost every case.

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{en-native-174-article128}{}\pdfbookmark[2]{128.}{en-article-128}\textbf{128.}\end{center}
Let us denote the three radius vectors, found as in Articles 125 and 126, by $r,r',r''$. Let the
heliocentric angular motion in the orbit from the second position to the \SourceLeaf{175}third be $2f$, from the
first to the third $2f'$, and from the first to the second $2f''$, so that $f'=f+f''$. Further, let
\[
r'r''\sin2f=n,\qquad rr''\sin2f'=n',\qquad rr'\sin2f''=n'';
\]
and denote the products obtained by multiplying the constant $k$ (Article 2) by the time intervals
from the second
observation to the third, from the first to the third, and from the first to the second respectively by $\theta,\theta',\theta''$. Begin the two calculations of the elements, as in the preceding article, first
from $r,r',f''$ and $\theta''$, and then from $r',r'',f,\theta$. In both calculations, stop short of the elements themselves
as soon as you have found the quantity that expresses the ratio of the elliptic sector to the
triangle and was denoted above (Article 91) by $y$ or $-Y$. Let the value of this quantity be $\eta''$
in the first calculation and $\eta$ in the second. Formula 18 in Article 95 thus gives two values for
the semiparameter $p$
\[
\BareRoot{p}=\frac{\eta''n''}{\theta''}\qquad\text{and}\qquad
\BareRoot{p}=\frac{\eta n}{\theta}\mathpunct{\cdot}
\]
Article 82 further gives a third value
\[
p=\frac{4rr'r''\sin f\sin f'\sin f''}{n-n'+n''}\mathpunct{\raisebox{.45ex}{,}}
\]
and all three values should clearly agree if the true values of $x,y$ were taken from the outset. We
should therefore have
\[
\frac{\theta''}{\theta}=\frac{\eta''n''}{\eta n}
\]
\[
\begin{aligned}
n-n'+n''&=\frac{4\theta\theta''rr'r''\sin f\sin f'\sin f''}{\eta\eta''nn''}\\[5pt]
&=\frac{n'\theta\theta''}{2\eta\eta''rr'r''\cos f\cos f'\cos f''}\mathpunct{\cdot}
\end{aligned}
\]
Unless these equations already happen to be satisfied in the first calculation, we may therefore set
\[
\begin{aligned}
X&=\log\frac{\eta n\theta''}{\eta''n''\theta}\\[5pt]
Y&=n-n'+n''-\frac{n'\theta\theta''}{2\eta\eta''rr'r''\cos f\cos f'\cos f''}\mathpunct{\cdot}
\end{aligned}
\]

This method is as generally applicable as the second method, explained in Article 125. The great
advantage of this fifth method is that the initial hypotheses require the calculation to proceed
only about halfway toward determining the elements themselves. Moreover, as soon as the calculation
has reached the point where we can foresee that the new hypothesis will differ from the truth by no
appreciable amount, it will suffice to determine the elements themselves in that hypothesis from
just $r,r',f'',\theta''$, from $r',r'',f,\theta$, or, preferably, from $r,r'',f',\theta'$.

\SourceLeaf{176}\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{en-native-176-article129}{}\pdfbookmark[2]{129.}{en-article-129}\textbf{129.}\end{center}
The five methods explained so far lead directly to five more. The sole difference is that for
$x$ and $y$ we take the inclination of the orbit and the longitude of the ascending node in place of
the distances from Earth. The new methods proceed as follows.

I. From $x$ and $y$ and the two outer geocentric positions, determine the heliocentric longitudes in
the orbit and the radius vectors according to Articles 74 and 75. Use these and the corresponding
times to determine all the remaining elements, then derive from those elements the geocentric
position at the time of the middle observation. The differences of its longitude and latitude from
those of the observed position give $X$ and $Y$.

The four remaining methods share a first step. From the orientation of the orbital plane and the
geocentric positions, compute all three heliocentric longitudes in the orbit and the corresponding
radius vectors. Then proceed as follows.

II. Determine the remaining elements from the two outer positions alone and the corresponding times.
Using these elements, calculate the longitude in the orbit and the radius vector at the time of the
middle observation. The differences of these quantities from the values found earlier, that is, the
values derived from the geocentric position, give $X,Y$.

III. Alternatively, derive the remaining dimensions of the orbit from all three heliocentric
positions (Articles 82 and 83), without using the times in that calculation. Then find the time
intervals that should have elapsed in the orbit thus obtained between the first and second
observations and between the second and third. The differences of these intervals from the true ones
give $X,Y$.

IV. Calculate the remaining elements twice, first by combining the first position with the second,
then by combining the second with the third, using the corresponding time intervals. Compare the two
sets of elements and take any two of the differences for $X,Y$.

V. Finally, we may carry the same two calculations only as far as the values of the quantity denoted
by $y$ in Article 91, and then adopt the expressions given in the preceding article for $X,Y$.

The last four methods can be used safely if Earth's positions at all three observations are
sufficiently far from the nodes of the orbit. \SourceLeaf{177}The first method requires this condition to hold
only for the two outer observations, or more precisely, because the middle position may replace
either outer one, it requires that at most one of Earth's three positions lie near the nodes.

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{en-native-177-article130}{}\pdfbookmark[2]{130.}{en-article-130}\textbf{130.}\end{center}
The ten methods explained from Article 124 onward rest on the assumption that approximate
values are already available for the celestial body's distances from Earth or for the orientation of
the orbital plane. This requirement clearly presents no difficulty when the task is to use more
widely separated observations to correct orbital dimensions whose approximate values are already
known, for example, from an earlier calculation based on other observations. The question remains
how to begin the first calculation when all the dimensions of the orbit are still entirely unknown.
This is by far the most important and difficult case of our problem, as one might expect from the
analogous problem in the theory of comets. It is well known how long that problem vexed
mathematicians and how many fruitless attempts it prompted. If the solution follows the procedure
explained from Article 119 onward, it must clearly satisfy the following conditions for our problem
to count as correctly solved. \emph{First}, the quantities $x,y$ must be chosen so that approximate
values for them can be obtained from the very nature of the problem, at least as long as the
heliocentric motion of the celestial body between observations is not too large. \emph{Second},
small variations in the quantities $x,y$ must produce variations that are not too large in the
quantities derived from them. Otherwise, any errors in the assumed values of the former might
prevent us from treating the latter as approximations. \emph{Third} and finally, we require that the
operations by which we proceed step by step from the quantities $x,y$ to $X,Y$ should not be too
lengthy.

These conditions provide a criterion for judging the merits of any method, which repeated use will
reveal still more clearly. The method we are now about to explain, which may in a sense be regarded
as the most important part of this work, satisfies these conditions so well that it seems to
\SourceLeaf{178}leave nothing further to be desired. Before explaining it in the form most convenient for
practical use, we will give some preliminary considerations to clarify and open up an approach that
might otherwise seem somewhat obscure and less readily apparent.

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{en-native-178-article131}{}\pdfbookmark[2]{131.}{en-article-131}\textbf{131.}\end{center}
Article 114 showed that if the ratios among the quantities denoted there and in Article 128 by
$n,n',n''$ are known, the celestial body's distances from Earth can be determined by very simple formulas.
If, then, we took for $x,y$ the quotients $\dfrac{n}{n'},\ \dfrac{n''}{n'}$, and the heliocentric motion between observations were
not very large, the approximate values $\dfrac{\theta}{\theta'},\ \dfrac{\theta''}{\theta'}$ would immediately suggest themselves, with the symbols
$\theta,\theta',\theta''$ understood as in Article 128. A straightforward solution to our problem would thus seem to
follow by deriving two distances from Earth from $x$ and $y$, and then proceeding according to one
of the five methods in Articles 124–128. Indeed, if we likewise take the symbols $\eta,\eta''$ in the sense
of Article 128 and by analogy denote by $\eta'$ the quotient of the area of the sector enclosed by two
radius vectors and the area of the triangle between them, we obtain
\[
\frac{n}{n'}=\frac{\theta}{\theta'}\cdot\frac{\eta'}{\eta}\mathpunct{\raisebox{.45ex}{,}}\qquad
\frac{n''}{n'}=\frac{\theta''}{\theta'}\cdot\frac{\eta'}{\eta''}\mathpunct{\raisebox{.45ex}{,}}
\]
and if $n,n',n''$ are regarded as small quantities of the first order, it is easy to see that $\eta-1,\eta'-1,\eta''-1$ are
generally of the second order, and hence that the approximate values for $x,y$, namely $\dfrac{\theta}{\theta'},\ \dfrac{\theta''}{\theta'}$, differ
from the true ones only by quantities of the second order. On closer examination, however, this
method proves entirely unsuitable, for reasons we shall explain briefly. It is easy to see that the
quantity $(0.1.2)$, by which the distances are multiplied in formulas 9, 10, and 11 of Article 114, is of
at least the third order. In equation 9, for example, the quantities $(\mathrm{O}.1.2)$, $(\mathrm{I}.1.2)$, and $(\mathrm{II}.1.2)$ are of the
first order. It follows readily that a second-order error in the values of $\dfrac{n}{n'},\ \dfrac{n''}{n'}$ produces an error of
order $0$ in the values of the distances. Thus, in ordinary language, the resulting distances would
be affected by a finite error even when the time intervals are infinitely small. Neither these
distances nor the remaining quantities to be derived from them could be regarded even as
approximations, and the method would fail to satisfy the second condition of the preceding article.

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{en-native-179}{}\hypertarget{en-native-179-article132}{}\pdfbookmark[2]{132.}{en-article-132}\textbf{132.}\end{center}
For brevity, let us put
\[
(0.1.2)=a,\qquad (0.\mathrm{I}.2)D'=-b,\qquad (0.\mathrm{O}.2)D=c,\qquad (0.\mathrm{II}.2)D''=d,
\]
so that equation 10 of Article 114 becomes
\[
a\delta'=b+c\cdot\frac{n}{n'}+d\cdot\frac{n''}{n'}\mathpunct{\raisebox{.45ex}{,}}
\]
where the coefficients $c$ and $d$ will be of the first order and the difference $c-d$ is readily shown
to be of the second order. It follows that the value of $\dfrac{cn+dn''}{n+n''}$ obtained from the approximate assumption
$n:n''=\theta:\theta''$ has an error of only the fourth order, or even only the fifth whenever the middle observation is
separated from the two outer ones by equal intervals. This error is
\[
=\frac{c\theta+d\theta''}{\theta+\theta_{,}''}
-\frac{cn+dn''}{n+n''}
=\frac{\theta\theta''(d-c)(\eta''-\eta)}{(\theta+\theta'')(\eta''\theta+\eta\theta'')}\mathpunct{\raisebox{.45ex}{,}}
\]
where the denominator is of the second order, and one factor in the numerator, $\theta\theta''(d-c)$, is of the
fourth order, while the other, $\eta''-\eta$, is of the second order or, in the special case just mentioned,
of the third. Writing the equation in the form
\[
a\delta'=b+\frac{cn+dn''}{n+n''}\cdot\frac{n+n''}{n'}\mathpunct{\raisebox{.45ex}{,}}
\]
shows that, given the assumption that $n,n''$ are proportional to $\theta,\theta''$, the defect in the
method proposed in the preceding article arises only from the \textit{further} assumption
that $n'$ is proportional to $\theta'$. This replaces the factor $\dfrac{n+n''}{n'}$ with the less accurate value $\dfrac{\theta+\theta''}{\theta'}=1$,
from which the true value
\[
=1+\frac{\theta\theta''}{2\eta\eta''rr'r''\cos f\cos f'\cos f''}
\]
differs by a quantity of the second order (Article 128).

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{en-native-179-article133}{}\pdfbookmark[2]{133.}{en-article-133}\textbf{133.}\end{center}
Since the cosines of the angles $f,f',f''$, like the quantities $\eta,\eta''$, differ from unity by a
quantity of the second order, an error of the fourth order is incurred if we replace $\dfrac{n+n''}{n'}$ with
the approximate value $1+\dfrac{\theta\theta''}{2rr'r''}$. Therefore, if in place of the equation in Article 114 we use
\[
a\delta'=b+\frac{c\theta+d\theta''}{\theta'}\left(1+\frac{\theta\theta''}{2rr'r''}\right)\mathpunct{\raisebox{.45ex}{,}}
\]
\hypertarget{en-native-180}{}the resulting error in the value of the distance $\delta'$ will be of the second order when the
outer observations are equidistant from the middle one and of the first order in the other
cases. This new form of the equation is unsuitable for determining $\delta'$, however, because it
contains the still unknown quantities $r,r',r''$.
\par
In general, the quantities $\dfrac{r}{r'}\mathpunct{\raisebox{.45ex}{,}}\;\dfrac{r''}{r'}$ differ from unity by quantities of the first order, and the
same is true of the product $\dfrac{rr''}{r'r'}$. In the special case already mentioned several times, it is
easy to see that this product differs from unity by a quantity of the second order only.
Moreover, whenever the orbit is an ellipse of small eccentricity, so that the eccentricity can
be regarded as a quantity of the first order, the difference of $\dfrac{rr''}{r'r'}$ from unity can be
assigned to an order one step higher still. The error thus clearly remains of the same order as
before if we replace $\dfrac{\theta\theta''}{2rr'r''}$ in our equation with $\dfrac{\theta\theta''}{2r'^3}\mathpunct{\raisebox{.45ex}{,}}$ giving it the following form
\[
a\delta'=b+\frac{c\theta+d\theta''}{\theta'}\left(1+\frac{\theta\theta''}{2r'^3}\right)\mathpunct{\cdot}
\]
This equation still contains the unknown quantity $r'$. It can clearly be eliminated, since it
depends only on $\delta'$ and known quantities. If the equation were then arranged in proper order,
it would be of the \textit{eighth} degree.

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{en-native-180-article134}{}\pdfbookmark[2]{134.}{en-article-134}\textbf{134.}\end{center}
From the preceding discussion it will now be clear why in our method we take for $\boldsymbol{x},\boldsymbol{y}$,
respectively, the quantities
\[
\frac{n''}{n}=P\qquad\text{and}\qquad
2\left(\frac{n+n''}{n'}-1\right)r'^3=Q
\]
It is clear, \textit{first}, that if $P$ and $Q$ are regarded as known, $\delta'$ can be
determined from them by the equation
\[
a\delta'=b+\frac{c+dP}{1+P}\left(1+\frac{Q}{2r'^3}\right)
\]
and then $\delta$ and $\delta''$ by equations 4 and 6 of Article 114, since we have
\[
\frac{n}{n'}=\frac{1}{1+P}\left(1+\frac{Q}{2r'^3}\right)\mathpunct{\raisebox{.45ex}{,}}\qquad
\frac{n''}{n'}=\frac{P}{1+P}\left(1+\frac{Q}{2r'^3}\right)\mathpunct{\cdot}
\]
\textit{Second}, it is clear that in the first hypothesis, for the quantities $P,Q$ whose exact
values are
\hypertarget{en-native-181}{}
\[
\frac{\theta''}{\theta}\cdot\frac{\eta}{\eta''}\mathpunct{\raisebox{.45ex}{,}}\qquad
\frac{r'r'\theta\theta''}{rr''\eta\eta''\cos f\cos f'\cos f''}\mathpunct{\raisebox{.45ex}{,}}
\]
the approximate values $\dfrac{\theta''}{\theta}\mathpunct{\raisebox{.45ex}{,}}\;\theta\theta''$ are available at once. This hypothesis will introduce errors of
the first order into the determination of $\delta'$ and hence also of $\delta,\delta''$, or errors of the
second order in the special case mentioned several times. Although these conclusions can
generally be relied on with complete confidence, they may lose their force in one particular
case. This case arises whenever the quantity $(0.1.2)$, which is generally of the third order,
happens to become $=0$ or is so small that it must be assigned to a higher order. This occurs
whenever the geocentric motion on the celestial sphere exhibits a point of inflection near the
middle position. Finally, it is clear that our method requires the heliocentric motion over the
interval covered by the three observations to be sufficiently small. The very complicated nature
of the problem makes this restriction unavoidable. Nor need it be considered a disadvantage,
since one will always wish to undertake the first determination of the unknown orbit of a new
celestial body as soon as possible. Moreover, the restriction can be understood fairly broadly,
as the examples given below will show.

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{en-native-181-article135}{}\pdfbookmark[2]{135.}{en-article-135}\textbf{135.}\end{center}
The preceding investigations were presented so that the principles on which our method rests
and, so to speak, its very core might be seen more clearly. The treatment itself, however, will
present the method in an entirely different form, which after very frequent use we can recommend
as the most convenient of the several forms we have tried. Since determining an unknown orbit
from three observations always comes down to a few successive hypotheses, or rather successive
approximations, it will be a considerable gain if we can arrange the calculation so that from
the outset we can separate from the hypotheses themselves as many operations as possible that
depend on a combination of known quantities alone, independently of $P$ and $Q$. These
preliminary operations, common to each hypothesis, then clearly need to be performed only once,
and the hypotheses themselves are reduced to as few operations as possible. It will be equally
important if we can avoid carrying each hypothesis as far as the elements themselves and reserve
their calculation for the \hypertarget{en-native-182}{}final hypothesis. In both respects our method, which we now begin
to explain, appears to leave nothing to be desired.

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{en-native-182-article136}{}\pdfbookmark[2]{136.}{en-article-136}\textbf{136.}\end{center}
First of all, we must join the three heliocentric positions of the Earth on the celestial sphere
$A,A'\;A''$ (Fig. 4) to the three corresponding geocentric positions of the celestial body $B,B',B''$ by
great circles. We must then calculate both the orientation of these great circles with respect
to the ecliptic (assuming that we adopt the ecliptic as the fundamental plane) and the position
of the points $B,B',B''$ on them. Let $\alpha,\alpha',\alpha''$ be the three geocentric longitudes of the celestial body,
$\beta,\beta',\beta''$ its latitudes, and $l,l',l''$ the heliocentric longitudes of the Earth, whose latitudes we set
$=0$ (Articles 117, 72). Let $\gamma,\gamma',\gamma''$ further denote the inclinations to the ecliptic of the great
circles drawn from $A,A',A''$ to $B,B',B''$, respectively. To follow a fixed rule in determining these
inclinations, we shall always measure them with respect to the part of the ecliptic that extends
from the points $A,A',A''$ in the order of the signs of the zodiac. We thus reckon them from $0$
to $360^0$, or equivalently from $0$ to $180^0$ on the northern side and from $0$ to $-180^0$
on the southern side. We denote the arcs $AB,A'B',A''B''$, which we can always take between $0$ and
$180^0$, by $\delta,\delta',\delta''$. To determine $\gamma,\delta$ we thus have the formulas
\[
\begin{aligned}
1)\quad&\operatorname{tang}\gamma=\frac{\operatorname{tang}\beta}{\sin(\alpha-l)}\\[.7ex]
2)\quad&\operatorname{tang}\delta=\frac{\operatorname{tang}(\alpha-l)}{\cos\gamma}\mathpunct{\raisebox{.45ex}{,}}
\end{aligned}
\]
to which, if desired, the following may be added as a check on the calculation
\[
\sin\delta=\frac{\sin\beta}{\sin\gamma}\mathpunct{\raisebox{.45ex}{,}}\qquad
\cos\delta=\cos\beta\cos(\alpha-l).
\]
There are clearly entirely analogous formulas for determining $\gamma',\delta',\gamma'',\delta''$. If we had $\beta=0$ together
with either $\alpha-l=0$ or $=180^0$, i.\,e. if the celestial body were at opposition or conjunction and
at the same time on the ecliptic, $\gamma$ would be indeterminate. We assume that this case occurs
in none of the three observations.

If the equator has been adopted as the fundamental plane in place of the ecliptic, determining
the orientation of the three great circles with respect to the equator requires, besides the
inclinations, the right ascensions of the intersections with the \hypertarget{en-native-183}{}equator. Besides the
distances of the points $B,B',B''$ from these intersections, we must also calculate the distances of
the points $A,A',A''$ from them. As these calculations depend on the problem treated in Article 110,
we do not pursue the derivation of the formulas here.

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{en-native-183-article137}{}\pdfbookmark[2]{137.}{en-article-137}\textbf{137.}\end{center}
The \emph{second} task is to determine the relative orientation of those three great circles.
Their relative orientation depends on the positions of their mutual intersections and on their
inclinations. If we wish to express these relationships unambiguously in clear and general
terms, so that we need no separate figures for the various cases, a few preliminary explanations
are needed. \emph{First}, on every great circle we must distinguish its two opposite
\emph{directions} in some way. We do so by regarding one as forward or positive and the other as
backward or negative. Since this choice is in itself entirely arbitrary, we establish a fixed
rule by always taking the directions from $A,A',A''$ toward $B,B',B''$ as positive. Thus, for example, if
the intersection of the first circle with the second is specified by a positive distance from
the point $A$, the distance is understood to be taken from $A$ toward $B$ (as for $D''$ in
our figure). If the distance were negative, it would have to be taken on the other side of
$A$. \emph{Second}, the two hemispheres into which every great circle divides the whole sphere
must likewise be distinguished by suitable names. We call the hemisphere to the right of an
observer following the great circle in the forward direction on the inner surface of the sphere
the \emph{upper} hemisphere, and the other the \emph{lower} hemisphere. The upper region thus
corresponds to the northern hemisphere relative to the ecliptic or equator, and the lower region
to the southern hemisphere.

With these conventions understood, we can readily distinguish \emph{both} intersections of two
great circles from one another. At one intersection the first circle passes from the lower
region of the second into its upper region, or equivalently the second passes from the upper
region of the first into its lower region. At the other intersection the reverse holds. The
choice of intersections in our problem is in itself entirely arbitrary. To follow a fixed rule
here too, we shall always choose those intersections ($D,D',D''$ in Fig. 4) where, respectively, the
third circle $A''B''$ passes into the upper region of the second $A'B'$, the third into the upper
region of the first $AB$, and the second into the upper region of the first. The positions of
these intersections are determined by \hypertarget{en-native-184}{}their distances from the points $A'$ and $A''$,
$A$ and $A''$, $A$ and $A'$, which we denote simply by $A'D,A''D,AD',A''D',AD'',A'D''$. The mutual inclinations
of the circles are then the angles at these respective intersections $D,D',D''$ between the portions
of the intersecting circles that lie in the forward direction. These inclinations, always taken
between $0$ and $180^0$, are denoted by $\varepsilon,\varepsilon',\varepsilon''$. Determining these nine unknown quantities from
the known ones plainly depends on the same problem we treated in Article 55. We therefore have
the following equations
\[
\begin{aligned}
3)\quad&\sin\tfrac12\varepsilon\sin\tfrac12(A'D+A''D)=\sin\tfrac12(l''-l')\sin\tfrac12(\gamma''+\gamma')\\[.5ex]
4)\quad&\sin\tfrac12\varepsilon\cos\tfrac12(A'D+A''D)=\cos\tfrac12(l''-l')\sin\tfrac12(\gamma''-\gamma')\\[.5ex]
5)\quad&\cos\tfrac12\varepsilon\sin\tfrac12(A'D-A''D)=\sin\tfrac12(l''-l')\cos\tfrac12(\gamma''+\gamma')\\[.5ex]
6)\quad&\cos\tfrac12\varepsilon\cos\tfrac12(A'D-A''D)=\cos\tfrac12(l''-l')\cos\tfrac12(\gamma''-\gamma').
\end{aligned}
\]
Equations 3 and 4 give $\tfrac12(A'D+A''D)$ and $\sin\tfrac12\varepsilon$, and the other two give $\tfrac12(A'D-A''D)$ and $\cos\tfrac12\varepsilon$. From these
we obtain $A'D,A''D$ and $\varepsilon$. The ambiguity in determining the arcs $\tfrac12(A'D+A''D)$, $\tfrac12(A'D-A''D)$ from their
tangents is resolved by the condition that $\sin\tfrac12\varepsilon$ and $\cos\tfrac12\varepsilon$ must be positive. The agreement
between $\sin\tfrac12\varepsilon$ and $\cos\tfrac12\varepsilon$ serves to check the whole calculation.

The quantities $AD',A''D',\varepsilon',AD'',A'D'',\varepsilon''$ are determined in exactly the same way. There is no need to copy out the
eight equations for this calculation, since they follow directly from equations 3---6 by making
the replacements
\begingroup\postdisplaypenalty=10000
\[
\begin{array}{r c|c|c|c|c|c}
 & A'D & A''D & \varepsilon & l''-l' & \gamma'' & \gamma'\\
\text{with} & AD' & A''D' & \varepsilon' & l''-l & \gamma'' & \gamma\\
\text{or with} & AD'' & A'D'' & \varepsilon'' & l'-l & \gamma' & \gamma
\end{array}
\]
respectively.\endgroup

The relations between the sides and angles of the spherical triangle formed by the points $D,D',D''$
provide a further check on the whole calculation. They yield the following equations, which hold
whatever the positions of these points
\[
\frac{\sin(AD'-AD'')}{\sin\varepsilon}=\frac{\sin(A'D-A'D'')}{\sin\varepsilon'}=\frac{\sin(A''D-A''D')}{\sin\varepsilon''}\mathpunct{\cdot}
\]

Finally, if the equator has been chosen \hypertarget{en-native-185}{}as the fundamental plane in place of the ecliptic,
the calculation changes only in that we must replace the heliocentric positions of the Earth
$A,A',A''$ with the points where the circles $AB,A'B',A''B''$ intersect the equator. Thus for $l,l',l''$ we take
the right ascensions of these intersections, and for $A'D$ the distance of the point $D$
from the second intersection, etc.

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{en-native-185-article138}{}\pdfbookmark[2]{138.}{en-article-138}\textbf{138.}\end{center}
The \emph{third} task is now to join the first and last geocentric positions of the celestial
body, i.\,e. the points $B,B''$, by a great circle and determine its intersection with the great
circle $A'B'$. Let $B^*$ be this intersection, $\delta'-\sigma$ its distance from the point $A'$, $\alpha^*$ its
longitude, and $\beta^*$ its latitude. Since $B,B^*,B''$ lie on the same great circle, we have the
familiar equation
\[
\begin{aligned}
0={}&\operatorname{tang}\beta\sin(\alpha''-\alpha^*)-\operatorname{tang}\beta^*\sin(\alpha''-\alpha)\\
&+\operatorname{tang}\beta''\sin(\alpha^*-\alpha),
\end{aligned}
\]
which, on substituting $\operatorname{tang}\gamma'\sin(\alpha^*-l')$ for $\operatorname{tang}\beta^*$, takes the following form
\[
\begin{aligned}
0={}&\cos(\alpha^*-l')\{\operatorname{tang}\beta\sin(\alpha''-l')-\operatorname{tang}\beta''\sin(\alpha-l')\}\\
&-\sin(\alpha^*-l')\{\operatorname{tang}\beta\cos(\alpha''-l')\\
&\qquad+\operatorname{tang}\gamma'\sin(\alpha''-\alpha)-\operatorname{tang}\beta''\cos(\alpha-l')\}.
\end{aligned}
\]
Hence, since $\operatorname{tang}(\alpha^*-l')=\cos\gamma'\operatorname{tang}(\delta'-\sigma)$, we have
\[
\begin{gathered}
\operatorname{tang}(\delta'-\sigma)=\\[.4ex]
\frac{\operatorname{tang}\beta\sin(\alpha''-l')-\operatorname{tang}\beta''\sin(\alpha-l')}{\begin{gathered}\cos\gamma'(\operatorname{tang}\beta\cos(\alpha''-l')-\operatorname{tang}\beta''\cos(\alpha-l'))\\+\sin\gamma'\sin(\alpha''-\alpha)\end{gathered}}\mathpunct{\cdot}
\end{gathered}
\]

From this we derive the following formulas, which are better suited to numerical calculation.
Set
\[
\begin{aligned}
7)\quad&\operatorname{tang}\beta\sin(\alpha''-l')-\operatorname{tang}\beta''\sin(\alpha-l')=S\\[.5ex]
8)\quad&\operatorname{tang}\beta\cos(\alpha''-l')-\operatorname{tang}\beta''\cos(\alpha-l')=T\sin t\\[.5ex]
9)\quad&\sin(\alpha''-\alpha)=T\cos t
\end{aligned}
\]
(Article 14, II) to obtain
\[
10)\quad\operatorname{tang}(\delta'-\sigma)=\frac{S}{T\sin(t+\gamma')}\mathpunct{\cdot}
\]
The ambiguity in determining the arc $\delta'-\sigma$ from its tangent arises because the great circles
$A'B',BB''$ intersect at \emph{two} points. For $B^*$ we shall always \hypertarget{en-native-186}{}choose the intersection
nearest to the point $B'$, so that $\sigma$ always lies between the limits $-90^0$ and $+90^0$.
This removes the ambiguity. The value of the arc $\sigma$ (which depends on the \emph{curvature}
of the geocentric motion) will then usually be fairly small, and in general will be of the
second order if the time intervals are regarded as quantities of the first order.

The changes to the calculation when the equator is chosen as the fundamental plane in place of
the ecliptic follow directly from the remark in the preceding article.

It is also clear that the position of the point $B^*$ would remain indeterminate if the circles
$BB'',A'B'$ coincided altogether. We exclude this case, in which the four points $A',B,B',B''$ would lie on
the same great circle, from our investigation. When choosing observations, it is also advisable
to avoid cases in which the four points lie close to a single great circle. In such a case even
the smallest errors in the observations would have too great an effect on the position of the
point $B^*$, which is important in the operations that follow, and its position could not be
determined with the required precision. --- It is likewise clear that the point $B^*$ remains
indeterminate whenever the points $B,B''$ coincide\footnote{Or when they are opposite each other.
We do not discuss this case because our method should not be extended to observations spanning
so long an interval.}, in which case the orientation of the circle $BB''$ itself would be
indeterminate. We therefore also exclude this case. For reasons similar to those just given, we
must also avoid observations in which the first and last geocentric positions fall at points of
the sphere close to each other.

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{en-native-186-article139}{}\pdfbookmark[2]{139.}{en-article-139}\textbf{139.}\end{center}
Let $C,C',C''$ be the three heliocentric positions of the celestial body on the celestial sphere.
They lie respectively on the great circles $AB,A'B',A''B''$, between $A$ and $B$, $A'$ and $B'$,
$A''$ and $B''$ (Article 64, III). Moreover, the points $C,C',C''$ lie on the same great circle,
namely the one traced on the celestial sphere by the plane of the orbit. We denote by $r,r',r''$ the
three distances of the celestial body from the Sun, by $\rho,\rho',\rho''$ its distances from the Earth, and
by $R,R',R''$ the distances of the Earth from the Sun. Further, we set the arcs $C'C'',CC'',CC'$ respectively
$=2f,2f',2f''$, and
\[
r'r''\sin2f=n,\qquad rr''\sin2f'=n',\qquad rr'\sin2f''=n''.
\]
\hypertarget{en-native-187}{}We therefore have
\[
\begin{gathered}
f'=f+f''\\[.4ex]
AC+CB=\delta,\qquad A'C'+C'B'=\delta',\\[.4ex]
A''C''+C''B''=\delta'',
\end{gathered}
\]
and also
\[
\begin{aligned}
\frac{\sin\delta}{r}&=\frac{\sin AC}{\rho}=\frac{\sin CB}{R}\\[.7ex]
\frac{\sin\delta'}{r'}&=\frac{\sin A'C'}{\rho'}=\frac{\sin C'B'}{R'}\\[.7ex]
\frac{\sin\delta''}{r''}&=\frac{\sin A''C''}{\rho''}=\frac{\sin C''B''}{R''}\mathpunct{\cdot}
\end{aligned}
\]

It is clear from this that as soon as the positions of the points $C,C',C''$ are known, the
quantities $r,r',r'',\rho,\rho',\rho''$ can be determined. We shall now show how these positions can be obtained from
the quantities
\[
\frac{n''}{n}=P,\qquad 2\left(\frac{n+n''}{n'}-1\right)r'^3=Q
\]
which we have already said are the starting point of our method.

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{en-native-187-article140}{}\pdfbookmark[2]{140.}{en-article-140}\textbf{140.}\end{center}
First, observe that if $N$ is any point on the great circle $CC'C''$ and the distances of the points $C,C',C''$ from $N$ are reckoned in the same direction, from $C$ towards $C''$, so that in general
\[
NC''-NC'=2f,\qquad NC''-NC=2f',\qquad NC'-NC=2f'',
\]
then we have the equation
\[
\text{I.}\qquad 0=\sin2f\sin NC-\sin2f'\sin NC'+\sin2f''\sin NC''.
\]
Now suppose that $N$ is taken at the intersection of the great circles $BB^*B''$, $CC'C''$, as the ascending node of the former on the latter. Let $\mathfrak{C},\mathfrak{C}',\mathfrak{C}'',\mathfrak{D},\mathfrak{D}',\mathfrak{D}''$ denote, in the order given, the distances of the points $C,C',C'',D,D',D''$ from the great circle $BB^*B''$, taken as positive on one side and negative on the opposite side. Clearly $\sin\mathfrak{C},\sin\mathfrak{C}',\sin\mathfrak{C}''$ are then proportional respectively to $\sin NC,\sin NC',\sin NC''$, so that equation I takes the form
\[
0=\sin2f\sin\mathfrak{C}-\sin2f'\sin\mathfrak{C}'+\sin2f''\sin\mathfrak{C}''
\]
or, on multiplying by $rr'r''$,
\hypertarget{en-native-188}{}
\[
\text{II.}\qquad 0=nr\sin\mathfrak{C}-n'r'\sin\mathfrak{C}'+n''r''\sin\mathfrak{C}''.
\]
Furthermore, $\sin\mathfrak{C}$ is plainly to $\sin\mathfrak{D}'$ as the sine of the distance of $C$ from $B$ is to the sine of the distance of $D'$ from $B$, with both distances measured in the same direction. Thus we have
\[
-\sin\mathfrak{C}=\frac{\sin\mathfrak{D}'\sin CB}{\sin(AD'-\delta)}\mathpunct{\raisebox{.45ex}{,}}
\]
and in exactly the same way we obtain
\[
\begin{aligned}
-\sin\mathfrak{C}&=\frac{\sin\mathfrak{D}''\sin CB}{\sin(AD''-\delta)}\\[.8ex]
-\sin\mathfrak{C}'&=\frac{\sin\mathfrak{D}\sin C'B^*}{\sin(A'D-\delta'+\sigma)}
=\frac{\sin\mathfrak{D}''\sin C'B^*}{\sin(A'D''-\delta'+\sigma)}\\[.8ex]
-\sin\mathfrak{C}''&=\frac{\sin\mathfrak{D}\sin C''B''}{\sin(A''D-\delta'')}
=\frac{\sin\mathfrak{D}'\sin C''B''}{\sin(A''D'-\delta'')}\mathpunct{\cdot}
\end{aligned}
\]
Dividing equation II by $r''\sin\mathfrak{C}''$ gives
\[
\begin{aligned}
0={}&n\cdot\frac{r\sin CB}{r''\sin C''B''}\cdot\frac{\sin(A''D'-\delta'')}{\sin(AD'-\delta)}\\[.8ex]
&-n'\cdot\frac{r'\sin C'B^*}{r''\sin C''B''}\cdot\frac{\sin(A''D-\delta'')}{\sin(A'D-\delta'+\sigma)}+n''.
\end{aligned}
\]
If we now denote the arc $C'B'$ by $z$, substitute for $r,r',r''$ their values from the preceding article, and for brevity set
\[
\begin{aligned}
11)\quad&\frac{R\sin\delta\sin(A''D'-\delta'')}{R''\sin\delta''\sin(AD'-\delta)}=a\\[.8ex]
12)\quad&\frac{R'\sin\delta'\sin(A''D-\delta'')}{R''\sin\delta''\sin(A'D-\delta'+\sigma)}=b,
\end{aligned}
\]
our equation takes the form
\[
\text{III.}\qquad 0=an-bn'\cdot\frac{\sin(z-\sigma)}{\sin z}+n''.
\]
The coefficient $b$ can also be computed by the following formula, which is easily derived from the equations just given.
\[
13)\qquad a\cdot\frac{R'\sin\delta'\sin(AD''-\delta)}{R\sin\delta\sin(A'D''-\delta'+\sigma)}=b.
\]
It is worth using both formulas 12 and 13 to check the calculation.\HistoricalUnmarkedNote{[Manuscript note:] For Fig. 4: Let $P$ be the pole of the great circle $CC'C''$. Then
\[
\begin{aligned}
&\left(\frac{n''\cos BP}{N''\sin\beta}-1\right)\sin A'D''.\sin B'D\\[.7ex]
&\qquad=\left(\frac{n\cos B''P}{N\sin\beta''}-1\right)\sin A'D.\sin B'D''
\end{aligned}
\]
[where $N,N''$ are twice the areas of the triangles between the radius vectors of the Earth.]}
\hypertarget{en-native-189}{}Whenever $\sin(A'D''-\delta'+\sigma)$ is greater than $\sin(A'D-\delta'+\sigma)$, the latter formula will be less affected by the unavoidable errors of the tables than the former and should therefore be preferred if a small discrepancy attributable to those errors appears in the values of $b$. Conversely, the former formula is more reliable whenever $\sin(A'D''-\delta'+\sigma)$ is less than $\sin(A'D-\delta'+\sigma)$. If preferred, a suitable mean of the two values can be adopted.

The following formulas can also be used to check the calculation. We omit their derivation for brevity, although it is fairly straightforward.
\[
\begin{aligned}
0&=\frac{a\sin(l''-l')}{R}-\frac{b\sin(l''-l)}{R'}\cdot\frac{\sin(\delta'-\sigma)}{\sin\delta'}+\frac{\sin(l'-l)}{R''}\\[.8ex]
b&=\frac{R'\sin\delta'}{R''\sin\delta''}\cdot\frac{U\cos\beta\cos\beta''}{\sin(AD'-\delta)\sin\varepsilon'}\mathpunct{\raisebox{.45ex}{,}}
\end{aligned}
\]
Here $U$ denotes the quotient $\frac{S}{\sin(\delta'-\sigma)}=\frac{T\sin(t+\gamma')}{\cos(\delta'-\sigma)}$ (Article 138, equation 10).

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{en-native-189-article141}{}\pdfbookmark[2]{141.}{en-article-141}\textbf{141.}\end{center}
From $P=\dfrac{n''}{n}$ and equation III of the preceding article it follows that
\[
(n+n'')\frac{P+a}{P+1}=bn'\frac{\sin(z-\sigma)}{\sin z}\mathpunct{\raisebox{.45ex}{;}}
\]
From this and from $Q=2\left(\dfrac{n+n''}{n'}-1\right)r'^3$ and $r'=\dfrac{R'\sin\delta'}{\sin z}$ we obtain
\[
\sin z+\frac{Q\sin z^4}{2R'^3\sin\delta'^3}=b\frac{P+1}{P+a}\sin(z-\sigma)
\]
or
\[
\begin{aligned}
\frac{Q\sin z^4}{2R'^3\sin\delta'^3}&=\left(b\frac{P+1}{P+a}-\cos\sigma\right)\sin(z-\sigma)\\[.5ex]
&\quad-\sin\sigma\cos(z-\sigma).
\end{aligned}
\]
Hence, if for brevity we set
\[
\tag*{14)}\frac{1}{2R'^3\sin\delta'^3\sin\sigma}=c
\]
and introduce an auxiliary angle $\omega$ such that
\[
\operatorname{tang}\omega=\frac{\sin\sigma}{b\dfrac{P+1}{P+a}-\cos\sigma}\mathpunct{\raisebox{.45ex}{,}}
\]
we obtain the equation
\[
\tag*{IV.}cQ\sin\omega\sin z^4=\sin(z-\omega-\sigma),
\]
\SourceLeaf{190}from which the unknown $z$ must be determined. To compute the angle $\omega$ more easily, it is convenient to write the preceding formula for $\operatorname{tang}\omega$ in the form
\[
\operatorname{tang}\omega=\frac{(P+a)\operatorname{tang}\sigma}{P\left(\dfrac{b}{\cos\sigma}-1\right)+\left(\dfrac{b}{\cos\sigma}-a\right)}\mathpunct{\cdot}
\]
Therefore, on setting
\[
\tag*{15)}\frac{\dfrac{b}{\cos\sigma}-a}{\dfrac{b}{\cos\sigma}-1}=d
\]
\[
\tag*{16)}\frac{\operatorname{tang}\sigma}{\dfrac{b}{\cos\sigma}-1}=e
\]
we obtain the following very simple formula for determining $\omega$
\[
\operatorname{tang}\omega=\frac{e(P+a)}{P+d}\mathpunct{\cdot}
\]
We regard the calculation of the quantities $a,b,c,d,e$ by formulas 11–16, which depends only on the given quantities, as the fourth task. For $b,c,e$, only their logarithms will be needed.

There is a special case in which these rules require some modification. Whenever the great circle $BB''$ coincides with $A''B''$, so that the points $B,B^\ast$ coincide respectively with $D',D$, the quantities $a,b$ would take infinite values. In this case, if we set
\[
\frac{R\sin\delta\sin(A'D''-\delta'+\sigma)}{R'\sin\delta'\sin(AD''-\delta)}=\pi,
\]
we obtain, in place of equation III, $0=\pi n-\dfrac{n'\sin(z-\sigma)}{\sin z}\mathpunct{\raisebox{.45ex}{,}}$ and by setting
\[
\operatorname{tang}\omega=\frac{\pi\sin\sigma}{P+(1-\pi\cos\sigma)}
\]
we obtain the same equation IV.

Similarly, in the special case where $\sigma=0$, $c$ becomes infinite and $\omega=0$, so that the factor $c\sin\omega$ in equation IV appears indeterminate. It is in fact determinate, and its value is
\[
=\frac{P+a}{2R'^3\sin\delta'^3(b-1)(P+d)}\mathpunct{\raisebox{.45ex}{,}}
\]
as a moment's consideration shows. Thus in this case
\[
\sin z=R'\sin\delta'\;\BareRoot[3]{\frac{2(b-1)(P+d)}{Q(P+a)}}\mathpunct{\cdot}
\]

\SourceLeaf{191}
\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{en-native-191-article142}{}\pdfbookmark[2]{142.}{en-article-142}\textbf{142.}\end{center}
Equation IV, which would be of the eighth degree if expanded, is most readily solved by trial in its present form. The theory of equations also readily shows (we forgo a fuller development here for brevity) that this equation admits either two or four solutions in real values\HistoricalNoteEight{Manuscript note:] $z$ has at least two real values, since the values of $G\sin z^4-\sin(z+H)$ for $z=0$ and for $z=180^0$ have opposite signs. $z$ has no more than 4 real values, since $\dfrac{\sin(z+A)}{\sin z^4}$ has just one maximum and one minimum between $z=0$ and $z=180^0$, and likewise between $z=180^0$ and $360^0$. This occurs precisely when $2\operatorname{tang}z=-3\operatorname{cotang}A\pm\BareRoot{(9\operatorname{cotang}A^2-16)}=8\operatorname{tang}(z+A)$. —
\par\indent The solution of the equation $a\sin z^4=\sin(z-A)$ can be reduced to an elegant construction. Set $\operatorname{cotang}z=x$, so that $\sin z=\dfrac{1}{\BareRoot{(1+xx)}}\mathpunct{\cdot}$ Hence the equation
\[
\frac{1}{(1+xx)^{\frac{3}{2}}}=\frac{\cos A}{a}-\frac{\sin A}{a}x.
\]
The problem is thus to find the intersection of the curve $y=\dfrac{1}{(1+xx)^{\frac{3}{2}}}$ with the straight line $y=\dfrac{\cos A}{a}-\dfrac{\sin A}{a}x$.
\par\noindent\textsc{Binet}, \textit{Ecole polyt. Cah. 20. p. 285.}}. In the former case one value of $\sin z$ will be positive, and the negative one must be rejected, because by the nature of the problem $r'$ cannot be negative. In the latter case, either one value of $\sin z$ will be positive and the other three negative — so there can be no doubt which to adopt — or three will be positive and one negative. In this last case, any positive values for which $z$ is greater than $\delta'$ must also be rejected, because another essential condition of the problem requires $\rho'$, and therefore also $\sin(\delta'-z)$, to be positive.

When the observations are separated by moderate intervals of time, the last case will usually occur, so that three positive values of $\sin z$ satisfy the equation. Besides the true solution there is usually one in which $z$ differs little from $\delta'$, sometimes exceeding it and sometimes falling short. This phenomenon is explained as follows. The analytical treatment of our problem rests solely on the condition that the three positions of the celestial body in space must lie \textit{on} straight lines whose positions are determined by the absolute position of the Earth and the \SourceLeaf{192}observed position. Now the nature of the problem requires those positions to lie on \textit{those} parts of the straight lines \textit{from which} light reaches the Earth. The analytical equations, however, do not recognise this restriction and must include equally all sets of positions consistent with \textsc{Kepler}'s laws, whether they lie on these lines on one side of the Earth or the other, or coincide with the Earth itself. This last case will certainly satisfy our problem, since the Earth itself moves in accordance with those laws. It follows that the equations must include a solution in which the points $C,C',C''$ coincide with the points $A,A',A''$ (insofar as we neglect the very small changes that perturbations and parallax introduce into the Earth's elliptical positions). Equation IV would therefore always admit the solution $z=\delta'$ if the true values corresponding to the Earth's positions were taken for $P$ and $Q$. If, however, those quantities are assigned values that differ little from the true ones (as may always be assumed when the time intervals are short), there must necessarily be a solution of equation IV that comes close to $z=\delta'$.

Usually, when equation IV admits three solutions with positive values of $\sin z$, the third (besides the true one and the one just discussed) will give a value of $z$ greater than $\delta'$, and hence will be analytically possible but physically impossible. In that event there can be no doubt which to adopt. Yet the equation may admit two distinct admissible solutions, so that two entirely different orbits can satisfy our problem. In such a case the true orbit will easily be distinguished from the false one as soon as other observations farther removed in time can be examined.

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{en-native-192-article143}{}\pdfbookmark[2]{143.}{en-article-143}\textbf{143.}\end{center}
As soon as the angle $z$ has been found, $r'$ is given at once by the equation
\[
r'=\frac{R'\sin\delta'}{\sin z}\mathpunct{\cdot}
\]
Further, from equations $P=\dfrac{n''}{n}$ and III we obtain
\[
\frac{n'r'}{n}=\frac{(P+a)R'\sin\delta'}{b\sin(z-\sigma)}
\]
\[
\frac{n'r'}{n''}=\frac{1}{P}\cdot\frac{n'r'}{n}\mathpunct{\cdot}
\]

\SourceLeaf{193}We now treat the formulas for determining the positions of the points $C,C''$ from the position of $C'$ in a way that makes their general validity immediately clear, even for cases that Fig. 4 does not show. We observe that the sine of the distance of $C'$ from the great circle $CB$ (the distance being taken as positive in the upper region and negative in the lower) equals the product of $\sin\varepsilon''$ and the sine of the distance of $C'$ from $D''$ measured in the forward direction, and is therefore $=-\sin\varepsilon''\sin C'D''=-\sin\varepsilon''\sin(z+A'D''-\delta')$. Likewise, the sine of the distance of $C''$ from the same great circle is $=-\sin\varepsilon'\sin C''D'$. These sines are plainly as $\sin CC'$ to $\sin CC''$, or as $\dfrac{n''}{rr'}$ to $\dfrac{n'}{rr''}\mathpunct{\raisebox{.45ex}{,}}$ or as $n''r''$ to $n'r'$. Thus, on setting $C''D'=\zeta''$, we have
\[
\tag*{V.}r''\sin\zeta''=\frac{n'r'}{n''}\cdot\frac{\sin\varepsilon''}{\sin\varepsilon'}\sin(z+A'D''-\delta').
\]
In exactly the same way, on setting $CD'=\zeta$, we obtain
\[
\tag*{VI.}r\sin\zeta=\frac{n'r'}{n}\cdot\frac{\sin\varepsilon}{\sin\varepsilon'}\sin(z+A'D-\delta')
\]
\[
\tag*{VII.}r\sin(\zeta+AD''-AD')=r''P\cdot\frac{\sin\varepsilon}{\sin\varepsilon''}\sin(\zeta''+A''D-A''D').
\]
By combining equations V and VI with the following equations taken from Article 139,
\[
\tag*{VIII.}r''\sin(\zeta''-A''D'+\delta'')=R''\sin\delta''
\]
\[
\tag*{IX.}r\sin(\zeta-AD'+\delta)=R\sin\delta,
\]
the quantities $\zeta,\zeta'',r,r''$ can be derived according to the rule in Article 78. To make this calculation easier, we give the formulas themselves here. Set
\[
\tag*{17)}\frac{R\sin\delta}{\sin(AD'-\delta)}=\varkappa
\]
\[
\tag*{18)}\frac{R''\sin\delta''}{\sin(A''D'-\delta'')}=\varkappa''
\]
\[
\tag*{19)}\frac{\cos(AD'-\delta)}{R\sin\delta}=\lambda
\]
\[
\tag*{20)}\frac{\cos(A''D'-\delta'')}{R''\sin\delta''}=\lambda''.
\]
The calculation of these quantities, or rather of their logarithms, is still independent of $P$ and $Q$ and is to be regarded as the \emph{fifth} and last of what may be called the preliminary operations. It is conveniently carried out at once with the calculation of $a,b$, that is, with the fourth task, where $a=\dfrac{\varkappa}{\varkappa''}\mathpunct{\cdot}$ — If we then \SourceLeaf{194}set
\[
\begin{aligned}
\frac{n'r'}{n}\cdot\frac{\sin\varepsilon}{\sin\varepsilon'}\cdot\sin(z+A'D-\delta')&=p\\[.5ex]
\frac{n'r'}{n''}\cdot\frac{\sin\varepsilon''}{\sin\varepsilon'}\cdot\sin(z+A'D''-\delta')&=p''\\[.5ex]
\varkappa(\lambda p-1)&=q\\[.5ex]
\varkappa''(\lambda''p''-1)&=q''
\end{aligned}
\]
we obtain $\zeta$ and $r$ from $r\sin\zeta=p$, $r\cos\zeta=q$, and $\zeta''$ and $r''$ from $r''\sin\zeta''=p''$, $r''\cos\zeta''=q''$. There can be no ambiguity here in determining $\zeta$ and $\zeta''$, since $r$ and $r''$ must necessarily turn out to be positive. The completed calculation can be checked by equation VII if desired.

There are, however, two cases in which a different method must be followed. Whenever the point $D'$ coincides with $B$ or is opposite it on the sphere, that is, whenever $AD'-\delta=0$ or $=180^0$, equations VI and IX must necessarily be identical, giving $\varkappa=\infty$, $\lambda p-1=0$, and hence an indeterminate $q$. In this case $\zeta''$ and $r''$ are determined as described above, and then $\zeta$ and $r$ must be found by combining equation VII with VI or IX. We forgo reproducing the formulas themselves, which can be taken from Article 78. We merely note that the same method is preferable even when $AD'-\delta$ is neither $=0$ nor $=180^0$ but is a very small arc, because the earlier method would then lack the required precision. In particular, we combine equation VII with VI or IX according as $\sin(AD''-AD')$ is greater or less than $\sin(AD''-\delta)$.

Likewise, when the point $D'$ or its opposite coincides with $B''$ or is only a little way from it, determining $\zeta'',r''$ by the preceding method would be either impossible or unreliable. In that case $\zeta$ and $r$ are determined by that method, and then $\zeta''$ and $r''$ are found by combining equation VII with V or VIII, according as $\sin(A''D-A''D')$ is greater or less than $\sin(A''D-\delta'')$. There is, however, no need to fear \emph{simultaneous} coincidence or near coincidence of $D'$ with the points $B,B''$ or their opposites. We have already excluded the case in which $B$ coincides with $B''$ or is very close to it from our discussion above in Article 138.

\par\Needspace{6\baselineskip}\medskip
\SourceLeaf{195}\begin{center}\hypertarget{en-native-195-article144}{}\pdfbookmark[2]{144.}{en-article-144}\textbf{144.}\end{center}
Once the arcs $\zeta,\zeta''$ have been found, the positions of $C,C''$ are given, and the distance $CC''=2f'$ can be determined from $\zeta,\zeta''$ and $\varepsilon'$. Let $u,u''$ be the inclinations of the great circles $AB,A''B''$ to the great circle $CC''$ (in Fig. 4 these are the angles $C''CD'$ and $180^{0}-CC''D'$ respectively). We then have the following equations, exactly analogous to equations 3—6 of Article 137.
\[
\begin{aligned}
\sin f'\sin\tfrac12(u''+u)&=\sin\tfrac12\varepsilon'\sin\tfrac12(\zeta+\zeta'')\\
\sin f'\cos\tfrac12(u''+u)&=\cos\tfrac12\varepsilon'\sin\tfrac12(\zeta-\zeta'')\\
\cos f'\sin\tfrac12(u''-u)&=\sin\tfrac12\varepsilon'\cos\tfrac12(\zeta+\zeta'')\\
\cos f'\cos\tfrac12(u''-u)&=\cos\tfrac12\varepsilon'\cos\tfrac12(\zeta-\zeta'').
\end{aligned}
\]
The first two give $\tfrac12(u''+u)$ and $\sin f'$, and the last two give $\tfrac12(u''-u)$ and $\cos f'$. From $\sin f'$ and $\cos f'$ we obtain $f'$. The angles $\tfrac12(u''+u)$ and $\tfrac12(u''-u)$ are used only in the final hypothesis to determine the position of the plane of the orbit, and may be omitted in the initial hypotheses.

In exactly the same way, $f$ could be derived from $\varepsilon,C'D$ and $C''D$, and $f''$ from $\varepsilon'',CD'',C'D''$. But the following formulas are much more convenient for this purpose.
\[
\begin{aligned}
\sin2f&=r\sin2f'\cdot\frac{n}{n'r'}\\
\sin2f''&=r''\sin2f'\cdot\frac{n''}{n'r'}\mathpunct{\raisebox{.45ex}{,}}
\end{aligned}
\]
Here the logarithms of $\dfrac{n}{n'r'}\mathpunct{\raisebox{.45ex}{,}}$ $\dfrac{n''}{n'r'}$ are already available from the preceding calculations. Finally, the entire calculation has a further check, since we must have $2f+2f''=2f'$. Any difference that does appear can certainly be of no consequence if all the operations have been carried out as accurately as possible. Sometimes, however, even when the calculation is carried out throughout to seven decimal places, it can amount to a few tenths of an arcsecond. If it seems worthwhile, we can very easily distribute the difference between $2f,2f''$ so that the logarithms of the sines are both increased or both decreased by the same amount. This satisfies the equation $P=\dfrac{r\sin2f''}{r''\sin2f}=\dfrac{n''}{n}$ to the full precision allowed by the tables. When $f$ and $f''$ differ little, it suffices to distribute the difference equally between $2f$ and $2f''$.

\par\Needspace{6\baselineskip}\medskip
\SourceLeaf{196}\begin{center}\hypertarget{en-native-196-article145}{}\pdfbookmark[2]{145.}{en-article-145}\textbf{145.}\end{center}
Once the positions of the celestial body on its orbit have been determined in this way, we shall begin two calculations of the elements, one by combining the second position with the third and the other by combining the first with the second, in each case using the corresponding time interval. Before undertaking this operation, however, the time intervals themselves need a correction if we have decided to allow for aberration by the third method of Article 118. In that case the actual times must be replaced by fictitious ones that are earlier by $493\rho,493\rho',493\rho''$ seconds, respectively. To compute the distances $\rho,\rho',\rho''$, we have the formulas
\[
\begin{aligned}
\rho&=\frac{R\sin(AD'-\zeta)}{\sin(\zeta-AD'+\delta)}=\frac{r\sin(AD'-\zeta)}{\sin\delta}\\[3pt]
\rho'&=\frac{R'\sin(\delta'-z)}{\sin z}=\frac{r'\sin(\delta'-z)}{\sin\delta'}\\[3pt]
\rho''&=\frac{R''\sin(A''D'-\zeta'')}{\sin(\zeta''-A''D'+\delta'')}=\frac{r''\sin(A''D'-\zeta'')}{\sin\delta''}\mathpunct{\cdot}
\end{aligned}
\]

If, however, the observations had already been corrected for aberration at the outset by the first or second method of Article 118, this calculation would be omitted. There would then be no need to determine the values of the distances $\rho,\rho',\rho''$, except perhaps to check whether those on which the calculation of the aberrations was based were sufficiently accurate. Finally, the entire calculation is of course also to be omitted if we have chosen to disregard aberration altogether.

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{en-native-196-article146}{}\pdfbookmark[2]{146.}{en-article-146}\textbf{146.}\end{center}
For the calculation of the elements in the first combination we use $r',r'',2f$ and the corrected time interval between the second and third observations. We denote the product of this interval with the quantity $k$ (Art. 1) by $\theta$. In the second combination we use $r,r',2f''$ and the interval between the first and second observations, setting its product with $k$ $=\theta''$. In each case the method set out in Arts.$^{\prime}$ 88—105 need be followed only as far as the quantity denoted there by $y$. We denote its value in the former combination by $\eta$ and in the latter by $\eta''$. Then set
\[
\frac{\theta''\eta}{\theta\eta''}=P',\qquad
\frac{r'r'\theta\theta''}{rr''\eta\eta''\cos f\cos f'\cos f''}=Q',
\]
\SourceLeaf{197}It is clear that if the values of the quantities $P,Q$ on which the entire calculation thus far was based were themselves correct, we must have \mbox{$P'=P,Q'=Q$}. Conversely, it is easy to see that if we obtain $P'=P,Q'=Q$, the two calculations of the elements, when both are carried through to the end, will yield exactly equal numbers. These will therefore represent all three observations exactly and fully satisfy the problem. Whenever $P'=P,Q'=Q$ does not hold, take $P'-P,Q'-Q$ for $X$ and $Y$ if $P$ and $Q$ were taken for $x$ and $y$. It will be more convenient still to set $\log P=x$, $\log Q=y$, $\log P'-\log P=X$, $\log Q'-\log Q=Y$.
The calculation must then be repeated with other values of $x,y$.

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{en-native-197-article147}{}\pdfbookmark[2]{147.}{en-article-147}\textbf{147.}\end{center}
Strictly speaking, here as in the ten methods presented above, we could choose at will what new values of $x$ and $y$ to assume in the second hypothesis, provided they satisfy the general conditions explained above. Yet being able to start at once from more accurate values is clearly a great advantage, so it would be unwise in this method to choose the second values at random. From the very nature of the problem it is easy to see that if the first values of $P,Q$ are affected by small errors, $P',Q'$ will give much more accurate values, provided the heliocentric motion is moderate. We shall therefore always adopt $P',Q'$ as the second values of $P,Q$, or $\log P',\log Q'$ as the second values of $x,y$, if $\log P,\log Q$ were assumed to designate the first.

In this second hypothesis all the preliminary operations given by formulas 1—20 are retained unchanged, and the calculation is repeated in exactly the same way. First determine the angle $\omega$, then $z,r',\dfrac{n'r'}{n}\mathpunct{\raisebox{.45ex}{,}}$ $\dfrac{n'r'}{n''}$
$\zeta,r,\zeta'',r'',f',f,f''$. From the greater or smaller difference between the new values of these quantities and the first ones it is easy to judge whether it is worth recalculating the correction of the times for aberration as well. If it is not, the time intervals and hence the quantities $\theta$ and $\theta''$ remain as before. Finally, from $f,r',r''$; $f'',r,r'$ and the time intervals, obtain $\eta,\eta''$ and hence new values of $P',Q'$. These will usually differ from those given by the first hypothesis much less than those in turn differ from the first values of $P,Q$. The second values of $X,Y$ will thus be much
\SourceLeaf{198}smaller than the first. The second values of $P',Q'$ are adopted as the third values of $P,Q$, and the calculation is repeated with them.
Thus just as the second hypothesis yielded more accurate numbers than the first, the third will in turn yield more accurate ones than the second. The third values of $P',Q'$ could be adopted as the fourth values of $P,Q$, and the calculations repeated until a hypothesis is reached in which $X$ and $Y$ can be treated as vanishing. But whenever the third hypothesis still seems insufficient, it is preferable to derive the values of $P,Q$ to be adopted in the fourth hypothesis from the first three by the method explained in Arts. 120, 121. In this way the approximation is obtained more rapidly, and there will seldom be any need to proceed to a fifth hypothesis.

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{en-native-198-article148}{}\pdfbookmark[2]{148.}{en-article-148}\textbf{148.}\end{center}
Whenever the elements to be derived from three observations are still entirely unknown (the case to which our method is particularly suited), in the first hypothesis we take for $P$ and $Q$ the approximate values $\dfrac{\theta''}{\theta}$ and $\theta\theta''$, as already noted. Here $\theta$ and $\theta''$ are provisionally derived from the uncorrected time intervals. Expressing the ratios of these intervals to the corrected ones by $\mu:1$ and $\mu'':1$ respectively, we have in the first hypothesis
\[
\begin{aligned}
X&=\log\mu-\log\mu''+\log\eta-\log\eta''\\
Y&=-\log\mu-\log\mu''-\log\eta-\log\eta''\\
&\quad+\mathrm{Comp.}\log\cos f+\mathrm{Comp.}\log\cos f'\\
&\quad+\mathrm{Comp.}\log\cos f''+2\log r'-\log r-\log r''.
\end{aligned}
\]
The logarithms of the quantities $\mu,\mu''$ are insignificant compared with the remaining terms. The two positive quantities $\log\eta$ and $\log\eta''$ cancel one another to some extent in $X$, especially when the time intervals are nearly equal. Thus $X$ takes a small value, sometimes positive and sometimes negative. In $Y$, on the other hand, the negative terms $\log\eta$ and $\log\eta''$ do offset the positive terms $\mathrm{Comp.}\log\cos f$, $\mathrm{Comp.}\log\cos f'$, $\mathrm{Comp.}\log\cos f''$ to some extent, though less fully, for the latter usually exceed the former appreciably. In general nothing can be determined about the sign of $\log\dfrac{r'r'}{rr''}$.

Whenever the heliocentric motion between the observations is moderate, it will seldom be necessary to proceed to a fourth hypothesis. Usually the third and often
\SourceLeaf{199}even the second will give sufficient precision, and sometimes we can be content with the numbers resulting from the first hypothesis itself. It is always helpful to consider how precise the observations are. It would be a thankless task to aim for a precision in the calculation a hundred or a thousand times greater than the observations allow. In such matters, frequent practice sharpens judgment better than rules, and experienced calculators will readily acquire a sense of when to stop.

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{en-native-199-article149}{}\pdfbookmark[2]{149.}{en-article-149}\textbf{149.}\end{center}
Only in the last hypothesis are the elements themselves calculated, either from $f,r',r''$ or from $f'',r,r'$, by completing one of the two calculations that in the preceding hypotheses needed to be taken only as far as $\eta$ or $\eta''$. If we choose to complete both, the agreement of the resulting numbers will provide a further check on the entire work. It is preferable, however, as soon as $f,f',f''$ have been found, to derive the elements from the combination of the first and third positions alone, that is, from $f',r,r''$ and the time interval. Finally, as a further check on the calculation, determine the middle position in the orbit from the elements found.

In this way we obtain the dimensions of the conic section, namely the eccentricity, the semimajor axis or the semiparameter, and the position of perihelion relative to the heliocentric positions $C,C',C''$, as well as the mean motion and the mean anomaly for an arbitrary epoch if the orbit is elliptical, or the time of passage through perihelion if the orbit is hyperbolic or parabolic. It remains to determine the positions of the heliocentric points in the orbit relative to the ascending node, the position of that node relative to the equinoctial point, and the inclination of the orbit to the ecliptic (or equator). All this can be accomplished by solving a single spherical triangle. Let $\AscendingNode$ be the longitude of the ascending node, $i$ the inclination of the orbit, and $g$ and $g''$ the arguments of latitude in the first and third observations. Finally, let $l-\AscendingNode=h$, $l''-\AscendingNode=h''$. With $\AscendingNode$ denoting the ascending node in the fourth figure, the sides of triangle $\AscendingNode AC$ are $AD'-\zeta,g,h$, and the angles respectively opposite them are $i,180^{0}-\gamma,u$.
Thus we have
\SourceLeaf{200}
\[
\begin{aligned}
\sin\tfrac12i\sin\tfrac12(g+h)&=\sin\tfrac12(AD'-\zeta)\sin\tfrac12(\gamma+u)\\
\sin\tfrac12i\cos\tfrac12(g+h)&=\cos\tfrac12(AD'-\zeta)\sin\tfrac12(\gamma-u)\\
\cos\tfrac12i\sin\tfrac12(g-h)&=\sin\tfrac12(AD'-\zeta)\cos\tfrac12(\gamma+u)\\
\cos\tfrac12i\cos\tfrac12(g-h)&=\cos\tfrac12(AD'-\zeta)\cos\tfrac12(\gamma-u).
\end{aligned}
\]

The first two equations give $\tfrac12(g+h)$ and $\sin\tfrac12i$, and the remaining two $\tfrac12(g-h)$ and $\cos\tfrac12i$. From $g$ we obtain the position of perihelion relative to the ascending node, and from $h$ the position of the node in the ecliptic. Finally we obtain $i$, with the sine and cosine providing a check on each other. We can achieve the same result with the triangle $\AscendingNode A''C''$, for which we need only change the symbols $g,h,A,\zeta,\gamma,u$ to $g'',h'',A'',\zeta'',\gamma'',u''$ in the preceding formulas. As a further check on the entire work it is worth carrying out the calculation in both ways. If there are any slight differences between the values of $i,\AscendingNode$ and of the longitude of perihelion in the orbit, it is appropriate to take the mean values. These differences will seldom reach $0''{,}1$ or $0''{,}2$ if all the calculations have been carried out accurately to seven decimal places.

Whenever the equator is adopted as the fundamental plane in place of the ecliptic, the sole difference in the calculation is that the points $A,A''$ must be replaced by the intersections of the equator with the great circles $AB,A''B''$.

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{en-native-200-article150}{}\pdfbookmark[2]{150.}{en-article-150}\textbf{150.}\end{center}
We now illustrate this method with several examples worked out in detail. They will also show very clearly how widely it applies and how readily and quickly it always leads to the desired result\footnote{It is a misuse of words to call one method \textit{more or less exact} than another. A method can count as solving the problem only if it at least makes it possible to attain any degree of precision. Hence one method surpasses another only insofar as the \textit{same} degree of precision can be reached more quickly and with less labor by one, and more slowly and with more labor by the other.}.

The new planet Juno will furnish our \textit{first} example. For this purpose we choose the following observations, made at Greenwich and communicated to us by the distinguished \textsc{Maskelyne}.
\SourceLeaf{201}
\begin{center}
\small\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.2}

\end{center}

From the solar tables we obtain the following for the same times
\begin{center}
\footnotesize\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.2}
%
\end{center}

We shall set up the calculation as though the orbit were still entirely unknown. We must therefore transfer the parallax to the positions of the Earth, since we cannot remove it from the positions of Juno. First we reduce the observed positions themselves from the equator to the ecliptic, using the apparent obliquity. This gives the following values.
\begin{center}
\small\setlength{\tabcolsep}{6pt}\GaussNewcommand{\arraystretch}{1.2}
%
\end{center}

\Needspace{14\baselineskip}
We now combine this calculation with the determination of the longitude and latitude of the zenith at the observing site for the three observations. The right ascension agrees with Juno's right ascension (because the observations were made on the meridian itself), and the declination equals the altitude of the pole $=51^{0}\,28'\,39''$.
Thus we obtain
\begin{center}
\small\setlength{\tabcolsep}{6pt}\GaussNewcommand{\arraystretch}{1.2}
%
\end{center}
\noindent\SourceLeaf{202}Following the rules given in Art. 72, we now determine the fictitious positions of the Earth in the plane of the ecliptic itself, at which the celestial body would have appeared just as it did at the actual positions of observation. Taking the mean solar parallax $=8''{,}6$ gives
\begin{center}
\small\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.2}
%
\end{center}
\noindent The time reduction is included only to show that it is entirely imperceptible.

Next all the longitudes, both of the planet and of the Earth, must be reduced to the mean vernal equinox for a chosen epoch, for which we adopt the beginning of 1805. After subtracting the nutation, we therefore still have to add the precession, which for the three observations is $11''{,}87$, $10''{,}23$, $8''{,}86$ respectively. We must thus add $-3''{,}56$ for the first observation, $-5''{,}28$ for the second, and $-6''{,}74$ for the third.

Finally, Juno's longitudes and latitudes must be corrected for the aberration of the fixed stars. By the known rules we find that $19''{,}12$, $17''{,}11$, $14''{,}82$ are to be subtracted from the respective longitudes, and $0''{,}53$, $1''{,}18$, $1''{,}75$ are to be added to the respective latitudes. This addition reduces the absolute values, since southern latitudes are treated as negative.

\par\Needspace{6\baselineskip}\medskip
\hypertarget{en-native-202-article151}{}\pdfbookmark[2]{151.}{en-article-151}
\begin{center}\textbf{151.}\end{center}
After duly applying all these reductions, we obtain the following true data for the problem.
\begin{center}
\footnotesize\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.3}

\end{center}

\Needspace{15\baselineskip}
\SourceLeaf{203}From these, the calculations in Arts. 136, 137 yield the following numbers
\begin{center}
\footnotesize\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.3}
%
\end{center}

Further, by Art. 138 we have
\begin{center}
%
\end{center}
\noindent\SourceLeaf{204}Hence it follows
\begin{center}
%
\end{center}
\noindent Formula 13 would give $\log b=9{,}861\,3531$. We prefer the value above, since $\sin(A'D-\delta'+\sigma)$ is greater than $\sin(A'D''-\delta'+\sigma)$.

Further, by Art. 141 we obtain
\begin{center}
%
\end{center}
\noindent Hence we obtain $d=-1{,}362\,5052$, $\log e=8{,}392\,9518_n$.

\Needspace{12\baselineskip}
Finally, by the formulas of Art. 143 we obtain
\begin{center}
%
\end{center}

\par\Needspace{6\baselineskip}\medskip
\hypertarget{en-native-204-article152}{}\pdfbookmark[2]{152.}{en-article-152}
\begin{center}\textbf{152.}\end{center}
With the preliminary calculations thus completed, we proceed to the first hypothesis. The (uncorrected) time interval between the second and third observations is $9{,}971\,192$ days, and between the first and second $11{,}963\,241$ days. The logarithms of these numbers are $0{,}998\,7471$ and $1{,}077\,8489$, whence $\log\theta=9{,}234\,3285$, $\log\theta''=9{,}313\,4303$. Thus for the \textit{first hypothesis} we set
\[
\begin{aligned}
x&=\log P=0{,}079\,1018\\
y&=\log Q=8{,}547\,7588.
\end{aligned}
\]
This gives $P=1{,}199\,7804$, $P+a=1{,}554\,1396$, $P+d=-0{,}162\,7248$.
\SourceLeaf{205}
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[18em][l]{$\log e$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $8{,}392\,9518_n$\\[.3em]
\makebox[18em][l]{$\log(P+a)$\hfill .\,.\,.\,.\,.} & $0{,}191\,4900$\\[.3em]
\makebox[18em][l]{C. $\log(P+d)$\hfill .\,.\,.} & $0{,}788\,5463_n$\\[.3em]
\hline
\makebox[18em][l]{$\log\operatorname{tang}\omega$\hfill .\,.\,.\,.\,.} & $9{,}372\,9881$\\[.3em]
\hline
\end{tabular}
\end{center}
\noindent whence $\omega=+13^0\,16'\,51''{,}89$, $\omega+\sigma=+13^0\,40'\,5''{,}01$.
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[18em][l]{$\log Q$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.} & $8{,}547\,7588$\\[.3em]
\makebox[18em][l]{$\log c$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $2{,}690\,7847$\\[.3em]
\makebox[18em][l]{$\log\sin\omega$\hfill .\,.\,.\,.\,.\,.\,.} & $9{,}361\,2147$\\[.3em]
\hline
\makebox[18em][l]{$\log Qc\sin\omega$\hfill .\,.\,.} & $0{,}599\,7582$\\[.3em]
\end{tabular}
\end{center}
\noindent After a few trials we find that the equation $Qc\sin\omega\sin z^4=\sin(z-13^0\,40'\,5''{,}01)$ is satisfied by the value $z=14^0\,35'\,4''{,}90$, whence $\log\sin z=9{,}401\,0744$, $\log r'=0{,}325\,1340$. Besides this solution the equation admits three others, namely
\[
\begin{aligned}
z&=32^0\quad2'\,28''\\
z&=137\quad27\quad59\\
z&=193\quad4\quad18.
\end{aligned}
\]
The third must be rejected because $\sin z$ turns out negative. The second must be rejected because $z$ is greater than $\delta'$. The first corresponds to the approximation to the Earth's orbit discussed in Art. 142.

\Needspace{15\baselineskip}
Further, by Art. 143 we have
\begin{center}

\end{center}
\noindent This gives $\log p=9{,}927\,0735_n$, $\log p''=0{,}022\,6459_n$ and then $\log q=0{,}293\,0977_n$, $\log q''=0{,}258\,0086_n$, from which we obtain
\SourceLeaf{206}
\begin{center}
%
\end{center}
\noindent Finally, by Art. 144 we obtain
\[
\begin{aligned}
\tfrac12(u''+u)&=205^0\,18'\,10''{,}53\\
\tfrac12(u''-u)&=-3\quad14\quad2{,}02\\
f'&=3\quad48\quad14{,}66
\end{aligned}
\]
\begin{center}
%
\end{center}
\noindent Here the sum $2f+2f''$ differs from $2f'$ by only $0''{,}01$.

To correct the times for aberration, we now calculate the distances $\rho,\rho',\rho''$ by the formulas of Art. 145 and then multiply the time $493^{\mathrm{s}}$ or $0^{\mathrm{d}}{,}005\,706$ by these distances. The calculation is as follows.
\begin{center}
%
\end{center}
\noindent Thus the corrected logarithms of the quantities $\theta,\theta''$ are $9{,}234\,3153$ and $9{,}313\,4223$. Beginning the determination of the elements from $f,r',r'',\theta$ gives $\log\eta=0{,}000\,2285$, and $f'',r,r',\theta''$ likewise gives \mbox{$\log\eta''=0{,}000\,3191$}. We omit this calculation here, since it was explained in detail in Book One, Sect. III.

\SourceLeaf{207}Lastly, by Art. 146 we have
\begin{center}
%
\end{center}
\noindent Thus the first hypothesis yields $X=-0{,}000\,0854$, $Y=-0{,}000\,1607$.

\par\Needspace{6\baselineskip}\medskip
\hypertarget{en-native-207-article153}{}\pdfbookmark[2]{153.}{en-article-153}
\begin{center}\textbf{153.}\end{center}
In the \textit{second hypothesis} we shall assign to $P$, $Q$ the very values that we found for $P'$, $Q'$ in the first. We shall therefore set
\[
\begin{aligned}
x&=\log P=0{,}079\,0164\\
y&=\log Q=8{,}5475981.
\end{aligned}
\]

Since the computation is to be carried out here in exactly the same way as in the first hypothesis, it will suffice to give its principal results:
\begin{center}
\small
\setlength{\tabcolsep}{6pt}
\begin{tabular}{@{}r|r@{}}
$\omega=13^0\,15'\,38''{,}13$ & $\zeta''=210^0\,8'\,24''{,}98$\\[.5em]
$\omega+\sigma=13\;\;38\;\;51{,}25$ & $\log r=0{,}330\,7676$\\[.5em]
$\log Qc\sin\omega=0{,}598\,9389$ & $\log r''=0{,}322\,2280$\\[.5em]
$z=14^0\,33'\,19''{,}00$ & $\tfrac12(u''+u)=205^0\,22'\,15''{,}58$\\[.5em]
$\log r'=0{,}325\,9918$ & $\tfrac12(u''-u)=-3\;\;14\;\;4{,}79$\\[.7em]
$\log\dfrac{n'r'}{n}=0{,}667\,5193$ & $2f'=7\;\;34\;\;53{,}32$\\[.7em]
$\log\dfrac{n'r'}{n''}=0{,}588\,5029$ & $2f=3\;\;29\;\;0{,}18$\\[.5em]
$\zeta=203^0\,16'\,38''{,}16$ & $2f''=4\;\;5\;\;53{,}12$
\end{tabular}
\end{center}

It would hardly be worth recomputing the reductions of the times for aberration, since they differ by scarcely $2^{\mathrm{s}}$ from those we obtained in the first hypothesis.

Further computations give $\log\eta=0{,}000\,2270$, $\log\eta''=0{,}000\,3173$, from which we derive
\SourceLeaf{208}
\[
\begin{aligned}
\log P'&=0{,}079\,0167,&\qquad X&=+0{,}000\,0003\\
\log Q'&=8{,}5476110,&\qquad Y&=+0{,}000\,0129.
\end{aligned}
\]
This shows how much more accurate the second hypothesis is than the first.

\par\Needspace{6\baselineskip}\medskip
\hypertarget{en-native-208-article154}{}\pdfbookmark[2]{154.}{en-article-154}
\begin{center}\textbf{154.}\end{center}
To leave nothing wanting, we shall construct a \textit{third hypothesis}, again adopting the values of $P',Q'$ obtained in the second hypothesis as the values of $P,Q$. Thus, setting
\[
\begin{aligned}
x&=\log P=0{,}079\,0167\\
y&=\log Q=8{,}547\,6110,
\end{aligned}
\]
we obtain the following principal results of the computation:
\begin{center}\small\setlength{\tabcolsep}{6pt}
\begin{tabular}{@{}r|r@{}}
$\omega=13^{0}\,15'\,38''{,}39$ & $\zeta''=210^{0}\,8'\,25''{,}65$\\[.5em]
$\omega+\sigma=13\quad38\quad51{,}51$ & $\log r=0{,}330\,7640$\\[.5em]
$\log Qc\sin\omega=0{,}598\,9542$ & $\log r''=0{,}322\,2239$\\[.5em]
$z=14^{0}\,33'\,19''{,}50$ & $\tfrac12(u''+u)=205^{0}\,22'\,14''{,}57$\\[.5em]
$\log r'=0{,}325\,9878$ & $\tfrac12(u''-u)=-3\quad14\quad4{,}78$\\[.5em]
$\log\dfrac{n'r'}{n}=0{,}667\,5154$ & $2f'=7\quad34\quad53{,}73$\\[.7em]
$\log\dfrac{n'r'}{n''}=0{,}588\,4987$ & $2f=3\quad29\quad0{,}39$\\[.7em]
$\zeta=203^{0}\,16'\,38''{,}41$ & $2f''=4\quad5\quad53{,}34$
\end{tabular}
\end{center}

All these numbers differ so little from those furnished by the second hypothesis that we may safely conclude that the third hypothesis requires no further correction\footnote{If the computation were carried through to the end as in the preceding hypotheses, it would give $X=0$, $Y=-0{,}000\,0003$. The latter value may be regarded as vanishing and scarcely exceeds the uncertainty that always attaches to the last decimal digit.}. We may therefore proceed to determine the elements themselves from $2f',r,r'',\theta'$. We omit the details here, since this determination has already been given in full as an example in Article~97. It remains only to compute the position of the orbital plane according to Article~149 and transfer the epoch to the beginning of 1805. This computation is to be based on the following numbers:
\SourceLeaf{209}
\[
\begin{aligned}
AD'-\zeta&=9^{0}\,55'\,51''{,}41\\
\tfrac12(\gamma+u)&=202\quad18\quad13{,}855\\
\tfrac12(\gamma-u)&=-6\quad18\quad5{,}495,
\end{aligned}
\]
from which we derive
\[
\begin{aligned}
\tfrac12(g+h)&=196^{0}\,43'\,14''{,}62\\
\tfrac12(g-h)&=-4\quad37\quad24{,}41\\
\tfrac12i&=6\quad33\quad22{,}05.
\end{aligned}
\]
Thus $h=201^{0}\,20'\,39''{,}03$, and hence $\AscendingNode=l-h=171^{0}\,7'\,48''{,}73$. Further, $g=192^{0}\,5'\,50''{,}21$. Since the true anomaly for the first observation was found in Article~97 to be $=310^{0}\,55'\,29''{,}64$, the distance of the perihelion from the ascending node in the orbit is $=241^{0}\,10'\,20''{,}57$, and the longitude of the perihelion $=52^{0}\,18'\,9''{,}30$. Finally, the inclination of the orbit is $=13^{0}\,6'\,44''{,}10$. --- If we prefer to start the same computation from the third position, we have
\[
\begin{aligned}
A''D'-\zeta''&=24^{0}\,18'\,35''{,}25\\
\tfrac12(\gamma''+u'')&=196\quad24\quad54{,}98\\
\tfrac12(\gamma''-u'')&=-5\quad43\quad14{,}81.
\end{aligned}
\]
This gives
\[
\begin{aligned}
\tfrac12(g''+h'')&=211^{0}\,24'\,32''{,}44\\
\tfrac12(g''-h'')&=-11\quad43\quad48{,}49\\
\tfrac12i&=6\quad33\quad22{,}05,
\end{aligned}
\]
and hence the longitude of the ascending node $=l''-h''=171^{0}\,7'\,48''{,}72$, the longitude of the perihelion $=52^{0}\,18'\,9''{,}30$, and the inclination of the orbit $=13^{0}\,6'\,44''{,}10$, all just as before.

The interval from the last observation to the beginning of 1805 is $64{,}614\,102$ days. The corresponding mean heliocentric motion is $53293''{,}65=14^{0}\,48'\,13''{,}65$. Thus the epoch of mean anomaly for the beginning of 1805 on the Paris meridian is $=349^{0}\,34'\,12''{,}38$, and the epoch of mean longitude $=41^{0}\,52'\,21''{,}68$.

\par\Needspace{6\baselineskip}\medskip
\hypertarget{en-native-209-article155}{}\pdfbookmark[2]{155.}{en-article-155}
\begin{center}\textbf{155.}\end{center}
To show more clearly the precision of the elements we have found, we shall compute the middle position from them. For Oct.\ $17{,}415\,011$ the mean anomaly is found to be $=332^{0}\,28'\,54''{,}76$, whence the true anomaly $315^{0}\,1'\,23''{,}02$ and $\log r'=0{,}325\,9877$ (see \SourceLeaf{210}the examples in Articles 13, 14). This true anomaly should equal the true anomaly at the first observation increased by the angle $2f''$, or that at the third observation diminished by the angle $2f$, i.\ e.\ $=315^{0}\,1'\,22''{,}98$. The logarithm of the radius vector, in turn, should be $=0{,}325\,9878$: the differences may be disregarded. If the computation for the middle observation is continued as far as the geocentric position, the resulting numbers differ from the observation by only a few hundredths of a second of arc (Article 63). Such differences are, as it were, absorbed by the unavoidable errors arising from the limited precision of the tables.

We have treated the preceding example with the utmost precision to show how easily a solution of the highest accuracy can be obtained by our method. In practice it will rarely be necessary to follow this example so meticulously: it will generally suffice to use \textit{six} decimal digits throughout. In our example the second hypothesis would already have afforded no less precision, and the first would have afforded more than enough. We think readers will welcome a comparison between the elements obtained from the third hypothesis and those that would result if the second or even the first hypothesis were used in the same way for the same purpose. We present these three sets of elements in the following table:
\begin{center}
\begingroup\footnotesize\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.2}
\begin{tabular}{|p{1.35in}|r|r|r|}\hline
& from hypothesis III & from hypothesis II & from hypothesis I\\\hline
{\raggedright Epoch of mean long.\ 1805\par} & $41^{0}\,52'\,21''{,}68$ & $41^{0}\,52'\,18''{,}40$ & $42^{0}\,12'\,37''{,}83$\\
mean daily motion & $824''{,}7990$ & $824''{,}7978$ & $823''{,}5026$\\
perihelion & $52^{0}\,18'\,9''{,}30$ & $52^{0}\,18'\,6''{,}66$ & $52^{0}\,41'\,9''{,}81$\\
$\varphi$ & $14\quad12\quad1{,}87$ & $14\quad11\quad59{,}94$ & $14\quad24\quad27{,}49$\\
log.\ of semimajor axis & $0{,}422\,4389$ & $0{,}422\,4394$ & $0{,}422\,8944$\\
ascending node & $171^{0}\,7'\,48''{,}73$ & $171^{0}\,7'\,49''{,}15$ & $171^{0}\,5'\,48''{,}86$\\
inclination of orbit & $13\quad6\quad44{,}10$ & $13\quad6\quad45{,}12$ & $13\quad2\quad37{,}50$\\\hline
\end{tabular}\endgroup
\end{center}

Computing the heliocentric position in the orbit for the middle observation with the second set of elements gives an error in the logarithm of the radius vector $=0$ and an error in the longitude in the orbit $=0''{,}03$. Computing that position with the set derived from the first hypothesis gives an error in the logarithm of the radius vector $=0{,}000\,0002$ and an error in the longitude in the orbit $=1''{,}31$. Continuing the computation to the geocentric position gives
\SourceLeaf{211}
\begin{center}
\begingroup\small\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.2}
\begin{tabular}{|l|r|r|}\hline
& from hypothesis II & from hypothesis I\\\hline
Geocentric longitude & $352^{0}\,34'\,22''{,}26$ & $352^{0}\,34'\,19''{,}97$\\
error & $0{,}14$ & $2{,}15$\\
geocentric latitude & $-6\quad21\quad55{,}06$ & $-6\quad21\quad54{,}47$\\
error & $0{,}01$ & $0{,}60$\\\hline
\end{tabular}\endgroup
\end{center}

\par\Needspace{6\baselineskip}\medskip
\hypertarget{en-native-211-article156}{}\pdfbookmark[2]{156.}{en-article-156}
\begin{center}\textbf{156.}\end{center}
We shall take our \textit{second} example from Pallas. We excerpt the following observations made in Milan from the scholarly correspondence of the distinguished \textsc{de Zach}, Vol.\ XIV. p.\ 90.
\begin{center}
\begingroup\footnotesize\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.2}
\begin{tabular}{|l|r|l|}\hline
Milan mean time & App.\ right asc. & App.\ decl.\\\hline
1805 Nov.\ 5.\ $14^{\mathrm h}\,14^{\mathrm m}\,4^{\mathrm s}$ & $78^{0}\,20'\,37''{,}8$ & $27^{0}\,16'\,56''{,}7$ S.\\
\hspace{2.4em}Dec.\ 6.\ $11\quad51\quad27$ & $73\quad8\quad48{,}8$ & $32\quad52\quad44{,}3$\\
1806 Jan.\ 15.\ $8\quad50\quad36$ & $67\quad14\quad11{,}1$ & $28\quad38\quad8{,}1$\\\hline
\end{tabular}\endgroup
\end{center}

Here we shall take the equator as the fundamental plane in place of the ecliptic and carry out the computation as though the orbit were still wholly unknown. First we take the following from the solar tables for the given times:
\begin{center}
\begingroup\footnotesize\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.2}
\begin{tabular}{|l|r|r|r|}\hline
& \shortstack{Sun's longitude from\\mean equinox} & Distance from Earth & \shortstack{Sun's\\latitude}\\\hline
Nov.\ 5 & $223^{0}\,14'\,7''{,}61$ & $0{,}990\,4311$ & $+0''{,}59$\\
Dec.\ 6 & $254\quad28\quad42{,}59$ & $0{,}984\,6753$ & $+0{,}12$\\
Jan.\ 15 & $295\quad5\quad47{,}62$ & $0{,}983\,8153$ & $-0{,}19$\\\hline
\end{tabular}\endgroup
\end{center}

By adding the precessions $+7''{,}59$, $+3''{,}36$, $-2''{,}11$, we reduce the longitudes of the Sun to the beginning of 1806. Then, using the mean obliquity $23^{0}\,27'\,53''{,}53$ and taking due account of the latitudes, we derive the right ascensions and declinations. We thus find
\SourceLeaf{212}
\begin{center}
\begingroup\small\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.2}
\begin{tabular}{|l|r|l|}\hline
& Sun's right ascension & Sun's declination\\\hline
Nov.\ 5 & $220^{0}\,46'\,44''{,}65$ & $15^{0}\,49'\,43''{,}94$ S.\\
Dec.\ 6 & $253\quad9\quad23{,}26$ & $22\quad33\quad39{,}45$\\
Jan.\ 15 & $297\quad2\quad51{,}11$ & $21\quad8\quad12{,}98$\\\hline
\end{tabular}\endgroup
\end{center}

These positions are referred to the center of the Earth and must therefore be reduced to the place of observation by adding the parallax, since the planet's positions cannot be freed from parallax. The right ascensions of the zenith to be used in this computation agree with the right ascensions of the planet (since the observations were made on the meridian itself), while the declination in every case is the altitude of the pole $=45^{0}\,28'$. This gives the following numbers:
\begin{center}
\begingroup\footnotesize\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.2}
\begin{tabular}{|l|r|l|r|}\hline
& Earth's right asc. & Earth's declination & Log.\ dist.\ from Sun\\\hline
Nov.\ 5 & $40^{0}\,46'\,48''{,}51$ & $15^{0}\,49'\,48''{,}59$ N. & $9{,}995\,8375$\\
Dec.\ 6 & $73\quad9\quad23{,}26$ & $22\quad33\quad42{,}83$ & $9{,}993\,3099$\\
Jan.\ 15 & $117\quad2\quad46{,}09$ & $21\quad8\quad17{,}29$ & $9{,}992\,9259$\\\hline
\end{tabular}\endgroup
\end{center}

The observed positions of Pallas must be freed from nutation and the aberration of the fixed stars, and then reduced to the beginning of 1806 by adding the precession. Under these headings the following corrections must be applied to the observed positions:
\begin{center}
\begingroup\footnotesize\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.2}
\begin{tabular}{|l|r|r||r|r||r|r|}\hline
& \multicolumn{2}{c||}{Observation I} & \multicolumn{2}{c||}{Observation II} & \multicolumn{2}{c|}{Observation III}\\\hline
& R.\ asc. & Decl. & R.\ asc. & Decl. & R.\ asc. & Decl.\\\hline
Nutation & $-12''{,}86$ & $-3''{,}08$ & $-12''{,}21$ & $-3''{,}42$ & $-13''{,}06$ & $-3''{,}75$\\
aberration & $-18{,}13$ & $-9{,}89$ & $-22{,}68$ & $-1{,}63$ & $-15{,}60$ & $+9{,}76$\\
precession & $+5{,}43$ & $+0{,}62$ & $+2{,}25$ & $+0{,}39$ & $-1{,}51$ & $-0{,}33$\\\hline
sum & $-25{,}56$ & $-12{,}35$ & $-32{,}64$ & $-4{,}66$ & $-30{,}17$ & $+5{,}68$\\\hline
\end{tabular}\endgroup
\end{center}

This gives the following positions of Pallas, on which the computation is to be based:
\begin{center}
\begingroup\small\setlength{\tabcolsep}{6pt}\GaussNewcommand{\arraystretch}{1.2}
\begin{tabular}{|r|r|r|}\hline
Paris mean time & Right asc. & Declination\\\hline
Nov.\ $5{,}574\,074$ & $78^{0}\,20'\,12''{,}24$ & $-27^{0}\,17'\,9''{,}05$\\
$36{,}475\,035$ & $73\quad8\quad16{,}16$ & $-32\quad52\quad48{,}96$\\
$76{,}349\,444$ & $67\quad13\quad40{,}93$ & $-28\quad38\quad2{,}42$\\\hline
\end{tabular}\endgroup
\end{center}

\par\Needspace{6\baselineskip}\medskip
\SourceLeaf{213}\hypertarget{en-native-213-article157}{}\pdfbookmark[2]{157.}{en-article-157}
\begin{center}\textbf{157.}\end{center}
We shall now first determine the positions of the great circles drawn from the heliocentric positions of the Earth to the geocentric positions of the planet. We suppose the characters $\mathfrak A,\mathfrak A',\mathfrak A''$ assigned to the intersections of these circles with the equator, or, if one prefers, to their ascending nodes, and denote the distances of the points $B,B',B''$ from those intersections by $\Delta,\Delta',\Delta''$. In most of the operations we must now replace $A,A',A''$ by $\mathfrak A,\mathfrak A',\mathfrak A''$, and $\delta,\delta',\delta''$ by $\Delta,\Delta',\Delta''$. The attentive reader will readily see, even without our pointing it out, where $A,A',A'',\delta,\delta',\delta''$ must be retained.

\Needspace{15\baselineskip}
Carrying out the computation, we now find
\begin{center}
\begingroup\footnotesize\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.25}
\endgroup
\end{center}

In the computation of Article 138, for $l'$ we shall use the right ascension of the point $\mathfrak A'$. Thus we find
\begin{center}%
\end{center}
\noindent Hence $t=189^0\,2'\,48''{,}83$, $\log T=9{,}290\,2527$. Further, we have $t+\gamma'=279^0\,3'\,52''{,}02$,
\begin{center}%
\end{center}
\noindent whence $\Delta'-\sigma=208^0\,1'\,55''{,}64$, and $\sigma=4^0\,50'\,53''{,}32$.

In the formulas of Article 140 for $a$, $b$ and $\dfrac b a$ we must retain $\sin\delta$, $\sin\delta'$, $\sin\delta''$ themselves, and likewise in the formulas of Article 142. For these computations we have
\SourceLeaf{214}
\begin{center}\begingroup\footnotesize\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.3}
%
\endgroup\end{center}
\noindent From this we obtain
\[
\begin{aligned}
\log\varkappa&=0{,}921\,1850&\log\lambda&=0{,}081\,2057_n\\
\log\varkappa''&=0{,}811\,2762&\log\lambda''&=0{,}031\,9691_n\\
\log a&=0{,}109\,9088,&a&=+1{,}287\,9790\\
\log b&=0{,}181\,0404&&\\
\log\frac b a&=0{,}071\,1314&&
\end{aligned}
\]
\noindent which gives $\log b=0{,}181\,0402$. Between these two nearly equal values we shall adopt the mean $\log b=0{,}181\,0403$. Finally we obtain
\[
\begin{aligned}
\log c&=1{,}045\,0295\\
d&=+0{,}448\,9906\\
\log e&=9{,}210\,2894,
\end{aligned}
\]
\noindent which completes the preliminary computations.

The time interval between the second and third observations is $39{,}874\,409$ days, and between the first and second, $30{,}900\,961$ days. This gives $\log\theta=9{,}836\,2757$, $\log\theta''=9{,}725\,5533$. We therefore set \textit{for the first hypothesis}
\[
\begin{aligned}
x=\log P&=9{,}889\,2776\\
y=\log Q&=9{,}561\,8290.
\end{aligned}
\]
\noindent The principal results of the computation are then as follows:
\[
\begin{aligned}
\omega+\sigma&=20^0\,8'\,46''{,}72\\
\log Qc\sin\omega&=0{,}028\,2028.
\end{aligned}
\]
\noindent This gives the true value $z=21^0\,11'\,24''{,}30$, and $\log r'=0{,}350\,9379$. In this case the three remaining values of $z$ satisfying equation IV of Article 141 are
\[
\begin{aligned}
z&=63^0\,40'\,50''\\
z&=101\quad12\quad58\\
z&=199\quad24\quad7,
\end{aligned}
\]
\noindent\SourceLeaf{215}of which the first is to be regarded as an approximation to the orbit of the Earth. Its deviation is of course much greater here than in the preceding example, because the interval of time is too long. --- Further computation gives the following numbers:
\begin{center}\begingroup\footnotesize\setlength{\tabcolsep}{6pt}\GaussNewcommand{\arraystretch}{1.3}
\begin{tabular}{ll}
$\zeta=195^0\,12'\,2''{,}48$ & $\zeta''=196^0\,57'\,50''{,}78$\\
$\log r=0{,}364\,7022$ & $\log r''=0{,}335\,5758$\\
$\tfrac12(u''+u)=266^0\,47'\,50''{,}47$ & $\tfrac12(u''-u)=-43^0\,39'\,5''{,}33$
\end{tabular}\endgroup\end{center}
\[
\begin{aligned}
2f'&=22^0\,32'\,40''{,}86\\
2f&=13\quad5\quad41{,}17\\
2f''&=9\quad27\quad0{,}05.
\end{aligned}
\]
\noindent We shall apportion the difference between $2f'$ and $2f+2f''$, which here is $0''{,}36$, to $2f$ and $2f''$ by setting $2f=13^0\,5'\,40''{,}96$, $2f''=9^0\,26'\,59''{,}90$.

\Needspace{17\baselineskip}
The times must now be corrected for aberration. In the formulas of Article 145 we must put $AD'-\zeta=\mathfrak AD'-\Delta+\delta-\zeta$, $A''D'-\zeta''=\mathfrak A''D'-\Delta''+\delta''-\zeta''$. We therefore have
\begin{center}\begin{tabular}{ll}
$\log r$ .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & $0{,}36470$\\
$\log\sin(AD'-\zeta)$ .\,.\,. & $9{,}76462$\\
$\mathrm C.\log\sin\delta$ .\,.\,.\,.\,.\,.\,. & $0{,}07918$\\
$\log\mathrm{const.}$ .\,.\,.\,.\,.\,.\,.\,. & $7{,}75633$\\\hline
& $7{,}96483$\\
reduction of time\ $=$ & $0{,}009222$
\end{tabular}\end{center}
\begin{center}\begin{tabular}{ll}
$\log r'$ .\,.\,.\,.\,.\,. & $0{,}35094$\\
$\log\sin(\delta'-z)$ & $9{,}75038$\\
$\mathrm C.\log\sin\delta'$ . & $0{,}08431$\\
& $7{,}75633$\\\hline
& $7{,}94196$\\
& $0{,}008749$
\end{tabular}\end{center}
\begin{center}\begin{tabular}{ll}
$\log r''$ .\,.\,.\,.\,.\,.\,.\,.\,.\,. & $0{,}33558$\\
$\log\sin(A''D'-\zeta'')$ & $9{,}84220$\\
$\mathrm C.\log\sin\delta''$ .\,.\,.\,.\,. & $0{,}02932$\\
& $7{,}75633$\\\hline
& $7{,}96343$\\
& $0{,}009192$
\end{tabular}\end{center}
\noindent This gives
\begin{center}\begin{tabular}{r|r|r}
Corrected times & intervals & logarithms\\
Nov.\ $5{,}564\,852$ & &\\
& $30{,}901\,434$ & $1{,}489\,9785$\\
$36{,}466\,286$ & &\\
& $39{,}873\,966$ & $1{,}60\overset{.}{0}\,6894$\\
$76{,}340\,252$ & &
\end{tabular}\end{center}
\noindent from which we derive the corrected logarithms of the quantities $\theta,\theta''$, respectively $9{,}836\,2708$ and $9{,}725\,5599$. Beginning the computation of the elements from $r',r'',2f,\theta$ gives $\log\eta=0{,}003\,1921$, just as from $r,r',2f'',\theta''$ we obtain $\log\eta''=0{,}001\,7300$. This yields $\log P'=9{,}890\,7512$, $\log Q'=9{,}571\,2864$, and hence
\[X=+0{,}001\,4736,\qquad Y=+0{,}009\,4574.\]

The principal results of the \textit{second hypothesis}, in which we set
\SourceLeaf{216}
\[
\begin{aligned}
x=\log P&=9{,}890\,7512\\
y=\log Q&=9{,}571\,2864,
\end{aligned}
\]
\Needspace{14\baselineskip}
\noindent are as follows:
\begin{center}\begingroup\footnotesize\setlength{\tabcolsep}{6pt}\GaussNewcommand{\arraystretch}{1.3}
\begin{tabular}{r|r}
$\omega+\sigma=20^0\,8'\,0''{,}87$ & $\log r''=0{,}336\,9708$\\
$\log Qc\sin\omega=0{,}037\,3071$ & $\tfrac12(u''+u)=267^0\,6'\,10''{,}75$\\
$z=21^0\,12'\,6''{,}09$ & $\tfrac12(u''-u)=-43\quad39\quad4{,}00$\\
$\log r'=0{,}350\,7110$ & $2f'=22\quad32\quad8{,}69$\\
$\zeta=195^0\,16'\,59''{,}90$ & $2f=13\quad1\quad54{,}65$\\
$\zeta''=196\quad52\quad40{,}63$ & $2f''=9\quad30\quad14{,}38$\\
$\log r=0{,}363\,0642$ &
\end{tabular}\endgroup\end{center}
\noindent The difference $0''{,}34$ between $2f'$ and $2f+2f''$ is to be divided so that $2f=13^0\,1'\,54''{,}45$, $2f''=9^0\,30'\,14''{,}24$.

If it seems worth recomputing the corrections of the times here, we shall find $0{,}009\,169$ for the first observation, $0{,}008\,742$ for the second, and $0{,}009\,236$ for the third, and hence the corrected times Nov.\ $5{,}564\,905$, Nov.\ $36{,}466\,293$, Nov.\ $76{,}340\,208$. This gives
\[
\begin{aligned}
\log\theta&=9{,}836\,2703,&\log\theta''&=9{,}725\,5594\\
\log\eta&=0{,}003\,1790,&\log\eta''&=0{,}001\,7413\\
\log P'&=9{,}890\,7268,&\log Q'&=9{,}571\,0593.
\end{aligned}
\]
\noindent In this way the second hypothesis therefore yields
\[X=-0{,}000\,0244,\qquad Y=-0{,}000\,2271.\]

Finally, in the \textit{third hypothesis}, in which we set
\[
\begin{aligned}
x=\log P&=9{,}890\,7268\\
y=\log Q&=9{,}571\,0593,
\end{aligned}
\]
\noindent the principal results of the computation are as follows:
\begin{center}\begingroup\footnotesize\setlength{\tabcolsep}{6pt}\GaussNewcommand{\arraystretch}{1.3}
\begin{tabular}{r|r}
$\omega+\sigma=20^0\,8'\,1''{,}62$ & $\log r''=0{,}336\,9536$\\
$\log Qc\sin\omega=0{,}037\,0857$ & $\tfrac12(u''+u)=267^0\,5'\,53''{,}09$\\
$z=21^0\,12'\,4''{,}60$ & $\tfrac12(u''-u)=-43\quad39\quad4{,}19$\\
$\log r'=0{,}350\,7191$ & $2f'=22\quad32\quad7{,}67$\\
$\zeta=195^0\,16'\,54''{,}08$ & $2f=13\quad1\quad57{,}42$\\
$\zeta''=196\quad52\quad44{,}45$ & $2f''=9\quad30\quad10{,}55$\\
$\log r=0{,}363\,0960$ &
\end{tabular}\endgroup\end{center}
\noindent\SourceLeaf{217}The difference $0''{,}30$ will here be divided so that $2f=13^0\,1'\,57''{,}25$, $2f''=9^0\,30'\,10''{,}42$\footnote{This rather large difference, nearly equal in all the hypotheses, arose chiefly because $\sigma$ had been found \underline{n}early two hundredths of a second of arc too small and the logarithm of $b$ a few units too large.}.

Since all these numbers differ very little from those furnished by the second hypothesis, we may now safely conclude that the third hypothesis will require no further correction and that a new hypothesis is therefore superfluous. We may accordingly proceed now to compute the elements from $2f',\theta',r,r''$. Since the computation consists of operations already explained in full above, it will suffice to give the resulting elements here for the benefit of those who wish to carry it out on their own:
\begin{center}\begingroup\footnotesize\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.3}
\begin{tabular}{ll}
\shortstack[l]{Right ascension of the ascending\\node on the equator\quad .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $158^0\,40'\,38''{,}93$\\
Inclination of the orbit to the equator\quad .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & $11\quad42\quad49{,}13$\\
\shortstack[l]{Distance of the perihelion\\from that ascending node\quad .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $323\quad14\quad56{,}92$\\
Mean anomaly for epoch 1806\quad .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & $335\quad4\quad13{,}05$\\
Mean (sidereal) daily motion\quad .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & $770''{,}2663$\\
Angle $\varphi$\quad .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & $14^0\,9'\,3''{,}91$\\
Logarithm of the semimajor axis\quad .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & $0{,}442\,2438$.
\end{tabular}\endgroup\end{center}

\par\Needspace{6\baselineskip}\medskip
\hypertarget{en-native-217-article158}{}\pdfbookmark[2]{158.}{en-article-158}
\begin{center}\textbf{158.}\end{center}
The two preceding examples have afforded no occasion yet to use the method of Article~120: the successive hypotheses converged so rapidly that we could have stopped at the second, and the third differed scarcely perceptibly from the truth. We shall in fact always have this advantage and be able to dispense with a fourth hypothesis whenever the heliocentric motion is moderate and the three radius vectors are not too unequal, especially if the time intervals also differ little from one another. The further the conditions of the problem depart from these circumstances, however, the more the first assumed values of the quantities $P$, $Q$ will differ from the true ones and the more slowly the subsequent values will converge to the true ones. In such a case the first three hypotheses are still to be worked out as shown by the two preceding examples (with the sole difference that in the third hypothesis, just as in the first and second, we must compute the
\SourceLeaf{218}
quantities $\eta$, $\eta''$, $P'$, $Q'$, $X$, $Y$ instead of the elements themselves). The last values of $P'$, $Q'$ are then no longer to be taken as the new values of $P$, $Q$ in the fourth hypothesis. These new values are instead to be obtained by the method of Article~120 by combining the first three hypotheses. It will very rarely be necessary then to proceed to a fifth hypothesis according to the directions in Article~121. --- We shall now illustrate these computations too with an example, which will also show how widely applicable our method is.

\par\Needspace{6\baselineskip}\medskip
\hypertarget{en-native-218-article159}{}\pdfbookmark[2]{159.}{en-article-159}
\begin{center}\textbf{159.}\end{center}
For the \emph{third} example we choose the following observations of Ceres. The
first was made at Bremen by the distinguished \textsc{Olbers}, the second at Göttingen by the distinguished \textsc{Harding}, and the third at Lilienthal by the distinguished \textsc{Bessel}:
\begin{center}\begingroup\footnotesize\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.3}
\begin{tabular}{|c|c|c|}
\hline
\shortstack{Local mean time\\of observation} & Right asc. & North decl. \\
\hline
1805 Sept. 5. $13^{\mathrm h}$ $8^{\mathrm m}$ $54^{\mathrm s}$ & $95^0\,59'\,25''$ & $22^0\,21'\,25''$ \\
1806 Jan. 17. $10$ $58$ $51$ & $101\quad18\quad40{,}6$ & $30\quad21\quad22{,}3$ \\
1806 May 23. $10$ $23$ $53$ & $121\quad56\quad7$ & $28\quad2\quad45$ \\
\hline
\end{tabular}
\endgroup\end{center}

The preceding two examples have already amply illustrated the methods for taking
parallax and aberration into account when the distances from the Earth are regarded
as entirely unknown. In this third example we therefore dispense with the extra
work and take approximate distances from the scholarly correspondence of the
distinguished de \textsc{Zach} (Vol. XI p. 284) to correct the observations for the effects of parallax and aberration. The following table gives these distances
together with the reductions derived from them:
\begin{center}\begingroup\footnotesize\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.3}
\begin{tabular}{l|c|c|c}
Distance of Ceres from the Earth & $2{,}899$ & $1{,}638$ & $2{,}964$ \\
\shortstack[l]{time taken for light\\to reach the Earth} & $23^{\mathrm m}49^{\mathrm s}$ & $13^{\mathrm m}28^{\mathrm s}$ & $24^{\mathrm m}21^{\mathrm s}$ \\
reduced time of observation & $12^{\mathrm h}45^{\mathrm m}5^{\mathrm s}$ & $10^{\mathrm h}45^{\mathrm m}23^{\mathrm s}$ & $9^{\mathrm h}59^{\mathrm m}32^{\mathrm s}$ \\
sidereal time in degrees & $355^0\,55'$ & $97^0\,59'$ & $210^0\,41'$ \\
parallax in right ascension & $+1''{,}90$ & $+0''{,}22$ & $-1''{,}97$ \\
parallax in declination & $-2{,}08$ & $-1{,}90$ & $-2{,}04$ \\
\end{tabular}
\endgroup\end{center}

\SourceLeaf{219}Thus, after correction for parallax and aberration and reduction of the times
to the Paris meridian, the data of the problem are as follows:
\begin{center}\begingroup\footnotesize\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.3}
\begin{tabular}{|c|c|c|}
\hline
 & Right asc. & Declination \\
\hline
1805 Sept. 5. $12^{\mathrm h}$ $19^{\mathrm m}$ $14^{\mathrm s}$ & $95^0\,59'\,23''{,}10$ & $22^0\,21'\,27''{,}08$ \\
1806 Jan. 17. $10$ $15$ $2$ & $101\quad18\quad40{,}38$ & $30\quad21\quad24{,}20$ \\
1806 May 23. $9$ $33$ $18$ & $121\quad56\quad8{,}97$ & $28\quad2\quad47{,}04$ \\
\hline
\end{tabular}
\endgroup\end{center}

From these right ascensions and declinations we derived the longitudes and
latitudes, using the obliquities of the ecliptic $23^0\,27'\,55''{,}90$, $23^0\,27'\,54''{,}59$,
$23^0\,27'\,53''{,}27$. The longitudes were then corrected for nutation, which was respectively
$+17''{,}31$, $+17''{,}88$, $+18''{,}00$, and afterward reduced to the beginning of 1806 by applying the precession $+15''{,}98$, $-2''{,}39$, $-19''{,}68$. Finally, for the reduced times
we took the positions of the Sun from the tables. In the longitudes, nutation was
omitted, while precession was added just as for the longitudes of Ceres. The latitude
of the Sun was neglected altogether. This gave the following numbers for use in the calculation:
\begin{center}\begingroup\footnotesize\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.3}

\endgroup\end{center}

The preliminary calculations explained in Arts. 136---143 now give the following:
\begin{center}\begingroup\footnotesize\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.3}
%
\endgroup\end{center}

The time interval between the first and second observations is
$133{,}91375$ days, and that between the second and third is $125{,}97102$ days. Hence $\log\theta = 0{,}335\,8520$,
$\log\theta'' = 0{,}362\,4066$, $\log\dfrac{\theta''}{\theta} = 0{,}026\,5546$, $\log\theta\theta'' = 0{,}698\,2586$. In the following table we give the principal quantities
for the first three hypotheses formed in succession:
\begin{center}\begingroup\footnotesize\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.3}
%
\endgroup\end{center}
\SourceLeaf{221}

We now denote the three values of $X$ by $A$, $A'$, $A''$, and the three values of $Y$
by $B$, $B'$, $B''$. We let the quotients obtained by dividing $A'B''-A''B'$, $A''B-AB''$,
$AB'-A'B$ by their sum be $k$, $k'$, $k''$, respectively, so that $k+k'+k''=1$. Finally, we denote the values of $\log P'$ and $\log Q'$ in the third
hypothesis by $M$ and $N$ (these would be the new values of $x$, $y$ if the fourth
hypothesis were to be derived from the third in the same way as the third was
derived from the second). From the formulas of Art. 120 it follows readily that the corrected value of $x$ is
$=M-k(A'+A'')-k'A''$ and that the other corrected value is given by $y = N-k(B'+B'')-k'B''$.
Calculation gives the former $=0{,}025\,6331$ and the latter $=0{,}750\,9143$. On these corrected values we now base the \emph{fourth hypothesis}, whose principal quantities are as follows:
\begin{center}\begingroup\footnotesize\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.3}
\begin{tabular}{r|r}
$\omega + \sigma=7^0\,14'\,45''{,}247$ & $\log r''=0{,}406\,2033$\\
$\log Qc\sin\omega=1{,}209\,4284_n$ & $\tfrac12(u''+u)=262^0\,57'\,38''{,}78$\\
$z=7^0\,2'\,12''{,}736$ & $\tfrac12(u''-u)=273\quad29\quad20{,}73$\\
$\log r'=0{,}413\,2817$ & $2f'=62\quad55\quad16{,}64$\\
$\zeta=160^0\,22'\,45''{,}38$ & $2f=31\quad19\quad1{,}49$\\
$\zeta''=262\quad15\quad3{,}90$ & $2f''=31\quad36\quad15{,}20$\\
$\log r=0{,}428\,2792$ & \\
\end{tabular}
\endgroup\end{center}

Between $2f'$ and $2f+2f''$ there is a difference of $0''{,}05$, which we distribute by setting
$2f=31^0\,19'\,1''{,}47$, $2f''=31^0\,36'\,15''{,}17$. If the elements themselves are now determined from the two
outer positions, the following numbers result:
\begin{center}\begingroup\footnotesize\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.3}
\begin{tabular}{ll}
True anomaly at the first position\quad .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & $289^0\,7'\,39''{,}75$\\
True anomaly at the third position\quad .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & $352\quad2\quad56{,}39$\\
Mean anomaly at the first position\quad .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & $297\quad41\quad35{,}65$\\
Mean anomaly at the third position\quad .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & $353\quad15\quad22{,}49$\\
Mean daily sidereal motion\quad .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & $769''{,}6750$\\
Mean anomaly at the beginning of 1806\quad .\,.\,.\,.\,.\,.\,.\,.\,.\,. & $322^0\,35'\,52''{,}51$\\
Angle $\varphi$\quad .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & $4\quad37\quad57{,}78$\\
Logarithm of the semimajor axis\quad .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & $0{,}442\,4661$.
\end{tabular}
\endgroup\end{center}

Computing the heliocentric position from these elements for the time of the middle observation, we find the mean anomaly $326^0\,19'\,25''{,}72$, the logarithm of the radius
vector $0{,}413\,2825$, and the true anomaly $320^0\,43'\,54''{,}87$. The latter should differ from the \SourceLeaf{222} true anomaly at the first position by $2f''$, or from the true anomaly at the
third position by $2f$, and should therefore be $=320^{0}\,43'\,54''{,}92$, just as the
logarithm of the radius vector should be $=0{,}413\,2817$. The difference of $0''{,}05$ in the true anomaly
and that of eight units in this logarithm may be regarded as insignificant.

If the fourth hypothesis were carried through in the same way as the three preceding ones,
it would give $X=0$, $Y=-0{,}000\,0168$, from which the following corrected values of $x$, $y$
would be obtained
\[
\begin{aligned}x &= \log P = 0{,}025\,6331 \\ &\quad\text{(the same as in the fourth hypothesis)}
\\
y &= \log Q = 0{,}750\,8973.
\end{aligned}
\]
\noindent If a fifth hypothesis were based on these values, the solution would attain the utmost
precision the tables allow, but the resulting elements would scarcely differ perceptibly
from those given by the fourth hypothesis.

\Needspace{19\baselineskip}
To obtain the complete elements, it only remains to compute the orientation of
the orbital plane. The rules of Art. 149 give
\begin{center}\begingroup\footnotesize\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.3}
\begin{tabular}{ll}\multicolumn{2}{c}{from the first position}\\
$g$\quad .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & $354^0\,9'\,44''{,}22$\\
$h$\quad .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & $261\quad56\quad6{,}94$\\
$i$\quad .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & $10\quad37\quad33{,}02$\\
$\AscendingNode$\quad .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & $80\quad58\quad49{,}06$\\
Distance of perihelion from the ascending node & $65\quad2\quad4{,}47$\\
Longitude of perihelion\quad .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & $146\quad0\quad53{,}53$\\
\noalign{\smallskip}\multicolumn{2}{c}{from the third position}\\
$g''$\quad .\,.\,.\,.\,. & $57^0\,5'\,0''{,}91$\\
$h''$\quad .\,.\,.\,.\,. & $161\quad0\quad1{,}61$\\
.\,.\,.\,.\,.\,.\,. & $10\quad37\quad33{,}00$\\
.\,.\,.\,.\,.\,.\,. & $80\quad58\quad49{,}10$\\
.\,.\,.\,.\,.\,.\,. & $65\quad2\quad4{,}52$\\
.\,.\,.\,.\,.\,.\,. & $146\quad0\quad53{,}62$.
\end{tabular}
\endgroup\end{center}
\noindent Taking the mean, we therefore set $i=10^{0}\,37'\,33''{,}01$, $\AscendingNode=80^{0}\,58'\,49''{,}08$,
longitude of perihelion $=146^{0}\,0'\,53''{,}57$. Finally, the mean longitude for the beginning
of 1806 will be $=108^{0}\,36'\,46''{,}08$.

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{en-native-222-article160}{}\pdfbookmark[2]{160.}{en-article-160}\textbf{160.}\end{center}
In setting out the method to which the preceding investigations were devoted, we encountered certain special cases in which it cannot be applied, at least in the form in which we presented it. We found that this difficulty arises:

\SourceLeaf{223}\noindent\emph{first}, whenever one of the three geocentric positions coincides either with the corresponding heliocentric position of the Earth or with the opposite point (the latter case can evidently occur only when the celestial body has passed between the Sun and the Earth),

\noindent\emph{second}, whenever the first geocentric position of the celestial body coincides with the third,

\noindent\emph{third}, whenever all three geocentric positions lie on the same great circle as the Earth's second heliocentric position.

In the first case the position of one of the great circles $AB$, $A'B'$, $A''B''$ will remain indeterminate. In the second and third cases the position of the point $B^*$ will remain indeterminate. The methods explained above for determining the heliocentric positions from the geocentric ones when the quantities $P$, $Q$ are regarded as known therefore cease to work in these cases. There is, however, an essential distinction. In the first case the difficulty is due to the method alone, while in the second and third it is due to the nature of the problem itself. In the first case the determination can certainly be made if the method is suitably modified. In the second and third it is altogether impossible, and the heliocentric positions will remain indeterminate. It will be worth examining these relations briefly. An exhaustive treatment would be of little use, especially since an exact determination of the orbit is impossible in all these special cases, where even the slightest observational errors would have an enormous effect on it. The same difficulty will still arise whenever the observations approximate one of these cases without corresponding to it exactly. This must therefore be borne in mind when selecting observations. Particular care must be taken to avoid any position in which the celestial body is both near a node and near opposition or conjunction. One must also avoid sets of observations in which, at the last observation, the celestial body has returned nearly to the same geocentric position as at the first, and finally those in which the great circle drawn from the Earth's middle heliocentric position to the body's middle geocentric position makes a very acute angle with the direction of geocentric motion and, as it were, grazes the first and third positions.

\par\Needspace{6\baselineskip}\medskip
\SourceLeaf{224}\begin{center}\hypertarget{en-native-224-article161}{}\pdfbookmark[2]{161.}{en-article-161}\textbf{161.}\end{center}
We divide the \emph{first case} into three subcases.

I. If the point $B$ coincides with $A$ or with the opposite point, then we have $\delta=0$ or $=180^0$. The quantities $\gamma$, $\varepsilon'$, $\varepsilon''$ and the points $D'$, $D''$ will be indeterminate, while $\gamma'$, $\gamma''$, $\varepsilon$ and the points $D$, $B^*$ will be determinate. The point $C$ necessarily coincides with $A$. By reasoning analogous to that in Article 140 we readily obtain the following equation.
\[
0=n'\frac{\sin(z-\sigma)}{\sin z}\cdot\frac{R'\sin\delta'}{R''\sin\delta''}
\cdot\frac{\sin(A''D-\delta'')}{\sin(A'D-\delta'+\sigma)}-n''.
\]
Everything set out in Articles 141, 142 may therefore be carried over to this case, provided we set $a=0$ and determine $b$ by equation 12 itself in Article 140. The quantities $z$, $r'$, $\dfrac{n'r'}{n}\mathpunct{\raisebox{.45ex}{,}}$
$\dfrac{n'r'}{n''}$ will be computed just as above. Once $z$ and hence the position of the point $C'$ are known, we can determine the position of the great circle $CC'$, its intersection with the great circle $A''B''$, namely the point $C''$, and therefore the arcs $CC'$, $CC''$, $C'C''$ or $2f''$, $2f'$, $2f$. This finally gives
\[
r=\frac{n'r'}{n}\cdot\frac{\sin2f}{\sin2f'}\mathpunct{\raisebox{.45ex}{,}}\qquad
r''=\frac{n'r'}{n''}\cdot\frac{\sin2f''}{\sin2f'}\mathpunct{\cdot}
\]

II. If the point $B''$ coincides with $A''$ or with the opposite point, everything we have just set out may be carried over, provided we interchange everything relating to the first position with what relates to the third.

III. The case in which $B'$ coincides either with $A'$ or with the opposite point must be treated somewhat differently. Here the point $C'$ will coincide with $A'$. The quantities $\gamma'$, $\varepsilon$, $\varepsilon''$ and the points $D$, $D''$, $B^*$ will be indeterminate. We can, however, determine the intersection of the great circle $BB''$ with the ecliptic\footnote{More generally, with the great circle $AA''$. For brevity, we consider here only the case in which the ecliptic is taken as the fundamental plane.}, and we set its longitude $=l'+\pi$. By reasoning similar to that developed in Article 140 we obtain the equation
\[
0=n\frac{R\sin\delta\sin(A''D'-\delta'')}{R''\sin\delta''\sin(AD'-\delta)}
+n'r'\frac{\sin\pi}{R''\sin(l''-l'-\pi)}+n''.
\]
Let us denote the coefficient of $n$, which is the same as $a$ in Article 140, by the same \SourceLeaf{225}symbol $a$, and the coefficient of $n'r'$ by $\beta$. We may also determine $a$ itself here by the following formula.
\[
a=-\frac{R\sin(l'+\pi-l)}{R''\sin(l''-l'-\pi)}
\]
Thus we have $0=an+\beta n'r'+n''$. If we combine this equation with
\[
P=\frac{n''}{n}\mathpunct{\raisebox{.45ex}{,}}\qquad
Q=2\left(\frac{n+n''}{n'}-1\right)r'^3,
\]
we obtain
\[
\frac{\beta(P+1)}{P+a}r'^4+r'^3+\tfrac12Q=0,
\]
from which we can derive the distance $r'$ except when $\beta=0$. In that case all that would follow is $P=-a$. Even outside the case $\beta=0$ (which would bring us to the third case, to be considered in the next article), $\beta$ will always be a very small quantity, so $P$ must differ little from $-a$. It is therefore evident that the determination of the coefficient $\dfrac{\beta(P+1)}{P+a}$ becomes very uncertain, so $r'$ cannot be determined with any precision.

Furthermore, we have $\dfrac{n'r'}{n}=-\dfrac{P+a}{\beta}\mathpunct{\raisebox{.45ex}{,}}$
$\dfrac{n'r'}{n''}=-\dfrac{P+a}{\beta P}\mathpunct{:}$ then, much as in Article 143, we readily derive the equations
\[
\begin{aligned}
r\sin\zeta&=\frac{n'r'}{n}\cdot\frac{\sin\gamma''}{\sin\varepsilon'}\sin(l''-l')\\[.5em]
r''\sin\zeta''&=-\frac{n'r'}{n''}\cdot\frac{\sin\gamma}{\sin\varepsilon'}\sin(l'-l)\\[.5em]
r\sin(\zeta-AD')&=r''P\frac{\sin\gamma''}{\sin\gamma}\sin(\zeta''-A''D'),
\end{aligned}
\]
Combining these with equations VIII and IX of Article 143 allows us to determine the quantities $r$, $\zeta$, $r''$, $\zeta''$. The remaining steps of the calculation agree with those described above.

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{en-native-225-article162}{}\pdfbookmark[2]{162.}{en-article-162}\textbf{162.}\end{center}
In the \emph{second} case, in which $B''$ coincides with $B$, $D'$ will also coincide with them or with the opposite point. Thus $AD'-\delta$ and $A''D'-\delta''$ will be either $=0$ or $=180^0$, so from the equations in Article 143 we derive
\SourceLeaf{226}\[
\frac{n'r'}{n}=\pm\frac{\sin\varepsilon'}{\sin\varepsilon}\cdot
\frac{R\sin\delta}{\sin(z+A'D-\delta')}
\]
\[
\frac{n'r'}{n''}=\pm\frac{\sin\varepsilon'}{\sin\varepsilon''}\cdot
\frac{R''\sin\delta''}{\sin(z+A'D''-\delta')}
\]
\[
\begin{aligned}
&R\sin\delta\sin\varepsilon''\sin(z+A'D''-\delta')\notag\\
&\qquad=PR''\sin\delta''\sin\varepsilon\sin(z+A'D-\delta').
\end{aligned}
\]
It is clear from this that $z$ can be determined independently of $Q$ by $P$ alone (unless we happen to have $A'D''=A'D$ or $=A'D\pm180^0$, in which case we would arrive at the third case). Once $z$ is found, $r'$ will also be known. The values of the quantities $\dfrac{n'r'}{n}\mathpunct{\raisebox{.45ex}{,}}$
$\dfrac{n'r'}{n''}$ then give $\dfrac{n}{n'}$ and $\dfrac{n''}{n'}\mathpunct{\raisebox{.45ex}{;}}$ from these we finally also obtain $Q=2\left(\dfrac{n}{n'}+\dfrac{n''}{n'}-1\right)r'^3$. Clearly $P$ and $Q$ cannot therefore be regarded as independent data. They will supply only a single datum or else be inconsistent. The positions of the points $C$, $C''$ will remain arbitrary in this case, provided they are taken on the same great circle as $C'$.

In the \emph{third} case, in which $A'$, $B$, $B'$, $B''$ lie on the same great circle, $D$ and $D''$ will coincide respectively with the points $B''$, $B$ or with the opposite points. Hence, by combining equations VII, VIII, IX of Article 143, we find
\[
P=\frac{R\sin\delta\sin\varepsilon''}{R''\sin\delta''\sin\varepsilon}
=\frac{R\sin(l'-l)}{R''\sin(l''-l')}\mathpunct{\cdot}
\]
In this case, then, the value of $P$ is already given by the data of the problem itself, and the positions of the points $C$, $C'$, $C''$ will remain indeterminate.

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{en-native-226-article163}{}\pdfbookmark[2]{163.}{en-article-163}\textbf{163.}\end{center}
The method we have set out since Article 136 is adapted chiefly to the first determination of a hitherto entirely unknown orbit. It can also be used with equal success, however, when an already approximately known orbit is to be corrected using three observations however far apart. In such a case it is advisable to make certain changes. Whenever the observations cover a very large heliocentric motion, we can no longer take $\dfrac{\theta''}{\theta}$ and $\theta\theta''$ as approximate values of the quantities $P$, $Q$. Much more accurate values can instead be derived from the approximately known elements. From those elements we can thus readily calculate the heliocentric positions in the orbit for the times of the three observations. If we denote the true anomalies by $v$, $v'$, $v''$, the radius vectors by $r$, $r'$, $r''$, and the semiparameter by \SourceLeaf{227}$p$, we obtain the following approximate values.
\[
\begin{aligned}
P&=\frac{r\sin(v'-v)}{r''\sin(v''-v')}\mathpunct{\raisebox{.45ex}{,}}\\[.6em]
Q&=\frac{4r'^4\sin\frac12(v'-v)\sin\frac12(v''-v')}{p\cos\frac12(v''-v)}\mathpunct{\cdot}
\end{aligned}
\]
\noindent We thus base the first hypothesis on these values, and the second and third on values slightly varied at will. It would be inappropriate here to adopt $P'$ and $Q'$ as new values (as we did above), since we can no longer assume that these values will be more accurate. In this way all three hypotheses can most conveniently be worked out \emph{at once}. The fourth will then be formed according to the directions in Article 120. We would have no objection, however, if someone found one or another of the ten methods set out in Articles 124---129 at least nearly as convenient in such a case, if not more so, and therefore preferred to use it.
\par\bigskip\begin{center}\rule{.23\linewidth}{.35pt}\end{center}

\clearpage
\SourceLeaf{228}\pdfbookmark[1]{Section Two.}{en-liber-secundus-sectio-secunda}
\begin{center}
{\large SECTION TWO.}\par\medskip
\emph{Determination of the orbit from four observations, of which only two are complete.}\par\bigskip
\hypertarget{en-native-228-article164}{}\pdfbookmark[2]{164.}{en-article-164}\textbf{164.}
\end{center}
At the very beginning of Book Two (Article 115), we stated that the problem treated in the preceding section applies only to orbits whose inclination neither vanishes nor is too small, and that the determination of slightly inclined orbits must necessarily be based on four observations. Four complete observations, however, are equivalent to eight equations, and there are only six unknowns, so the problem would be overdetermined. The latitudes (or declinations) must therefore be set aside in two of the observations so that the remaining data can be satisfied exactly. This gives rise to the problem to which this section is devoted. The solution we give here is applicable to slightly inclined orbits and can be used with equal success for orbits of any degree of inclination. Here, too, as in the problem of the preceding section, we must distinguish the case in which the approximate dimensions of the orbit are already known from the first determination of a hitherto entirely unknown orbit. We shall begin with the former.

\begin{center}\hypertarget{en-native-228-article165}{}\pdfbookmark[2]{165.}{en-article-165}\textbf{165.}\end{center}
The following appears to be the simplest method of fitting an already approximately known orbit to four observations. Let $x$, $y$ be the approximate distances of the \SourceLeaf{229}celestial body from the Earth at the two complete observations. From these distances compute the corresponding heliocentric positions and hence the elements themselves. Then use these elements to compute the geocentric longitudes or right ascensions for the two remaining observations. If these happen to agree with the observed values, the elements need no further correction. Otherwise, note the differences $X$, $Y$ and repeat the same calculation twice, changing the values of $x$, $y$ slightly. This will give three sets of values of the quantities $x$, $y$ and the differences $X$, $Y$. By following the directions in Article 120, we derive from these the corrected values of $x$, $y$, to which the values $X=0$, $Y=0$ correspond. A similar calculation based on this fourth set will yield elements that duly represent all four observations.

If a choice is possible, it is preferable to retain as complete those observations from which the orientation of the orbit can be determined with the greatest precision, hence the first and last observations whenever they cover a heliocentric motion of $90$ degrees or less. If the observations are of unequal precision, however, set aside the latitudes or declinations of those you suspect to be less accurate.

\Needspace{6\baselineskip}
\begin{center}\hypertarget{en-native-229-article166}{}\pdfbookmark[2]{166.}{en-article-166}\textbf{166.}\end{center}
For the first determination of a hitherto entirely unknown orbit from four observations, we must necessarily use positions that do not cover too large a heliocentric motion, since otherwise we would lack the means to form a first approximation readily. The method we are about to give, however, has so wide a scope that observations covering a heliocentric motion of $30$ or $40$ degrees can be used without hesitation, provided the distances from the Sun are not too unequal. Whenever we have a choice, it is helpful to take nearly equal time intervals between the first and second observations, the second and third, and the third and fourth. There is no need for undue concern in this respect either, as the example below will show. Its time intervals are $48$, $55$ and $59$ days, and its heliocentric motion exceeds $50^0$.

Furthermore, our solution requires the second and third observations to be complete, so the latitudes or declinations in the first and last observations are \SourceLeaf{230}neglected. We did point out above that, for the sake of greater precision, it is usually preferable to fit the elements to the first and last complete observations and to the longitudes or right ascensions of the intermediate ones. In the first determination of an orbit, however, we need not regret forgoing this advantage. Obtaining an approximation as readily as possible is of far greater importance. The loss falls mainly on the longitude of the node and the inclination of the orbit, has scarcely any perceptible effect on the remaining elements, and can easily be made good later.

For brevity we shall present the method by referring all positions to the ecliptic, and accordingly assume that four longitudes and two latitudes are given. Since our formulas also take the latitude of the Earth into account, however, they can readily be carried over to the case in which the equator is taken as the fundamental plane, provided right ascensions and declinations are substituted for longitudes and latitudes.

As for nutation, precession, parallax, and aberration, everything we explained in the preceding section applies here as well. Unless the approximate distances from the Earth are already known from another source, so that method I of Article 118 can be used for aberration, the observed positions will initially be corrected only for the aberration of the fixed stars. The times will then be corrected as soon as the distances can be determined approximately in the course of the calculation, as will become clearer below.

\par\Needspace{14\baselineskip}\medskip
\begin{center}\hypertarget{en-native-230-article167}{}\pdfbookmark[2]{167.}{en-article-167}\textbf{167.}\end{center}
Before explaining the solution, we give a list of the principal symbols. We shall use
\par\noindent
\begin{tabular}{@{}ll@{}}
$t,\ t',\ t'',\ t'''$ & the times of the four observations\\
$a,\ a',\ a'',\ a'''$ & the geocentric longitudes of the celestial body\\
$\beta,\ \beta',\ \beta'',\ \beta'''$ & its latitudes\\
$r,\ r',\ r'',\ r'''$ & the distances from the Sun\\
$\rho,\ \rho',\ \rho'',\ \rho'''$ & the distances from the Earth\\
$l,\ l',\ l'',\ l'''$ & the heliocentric longitudes of the Earth\\
$B,\ B',\ B'',\ B'''$ & the heliocentric latitudes of the Earth\\
$R,\ R',\ R'',\ R'''$ & the distances of the Earth from the Sun
\end{tabular}
\par\noindent\SourceLeaf{231}
$(n01),\ (n12),\ (n23),\ (n02),\ (n13)$ for twice the areas of the triangles formed respectively
by the Sun and the first and second,
second and third, third and fourth, first and third, and second and fourth positions of the celestial body
\par\noindent
$\dfrac{1}{(\eta01)}\mathpunct{\raisebox{.45ex}{,}}\quad
\dfrac{1}{(\eta12)}\mathpunct{\raisebox{.45ex}{,}}\quad
\dfrac{1}{(\eta23)}$ for the quotients obtained by dividing the areas
\newline
$\frac12(n01),\ \frac12(n12),\ \frac12(n23)$
by the areas of the corresponding sectors
\[
P'=\frac{(n12)}{(n01)}\mathpunct{\raisebox{.45ex}{,}}\qquad
P''=\frac{(n12)}{(n23)}
\]
\[
\begin{aligned}
Q'&=\left(\frac{(n01)+(n12)}{(n02)}-1\right)r'^3,\\[.5em]
Q''&=\left(\frac{(n12)+(n23)}{(n13)}-1\right)r''^3
\end{aligned}
\]
\noindent $v,\ v',\ v'',\ v'''$ for the longitudes of the celestial body in its orbit, reckoned from an arbitrary point.
\par
Finally, for the second and third observations we shall denote the heliocentric positions of the Earth on
the celestial sphere by $A'$, $A''$, the geocentric positions of the celestial body
by $B'$, $B''$, and its heliocentric positions by $C'$, $C''$.
\par
With these conventions, our first task, as in the problem of the preceding section
(Article 136), will be to determine the orientation of the great circles $A'C'B'$,
$A''C''B''$, whose inclinations to the ecliptic we denote by $\gamma'$, $\gamma''$. In the same
calculation we also determine the arcs $A'B'=\delta'$, $A''B''=\delta''$. From this
it clearly follows that
\[
\begin{aligned}
r'&=\surd(\rho'\rho'+2\rho'R'\cos\delta'+R'R')\\
r''&=\surd(\rho''\rho''+2\rho''R''\cos\delta''+R''R''),
\end{aligned}
\]
\noindent or, setting $\rho'+R'\cos\delta'=x'$, $\rho''+R''\cos\delta''=x''$,
$R'\sin\delta'=a'$, $R''\sin\delta''=a''$, we have
\[
\begin{aligned}
r'&=\surd(x'x'+a'a')\\
r''&=\surd(x''x''+a''a'').
\end{aligned}
\]

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{en-native-231-article168}{}\pdfbookmark[2]{168.}{en-article-168}\textbf{168.}\end{center}
Combining equations 1 and 2 of Article 112 gives the following equations in the notation used here.
\[
\begin{aligned}
0={}&(n12)R\cos B\sin(l-a)\\
&-(n02)\bigl(\rho'\cos\beta'\sin(a'-a)+R'\cos B'\sin(l'-a)\bigr)\\
&+(n01)\bigl(\rho''\cos\beta''\sin(a''-a)+R''\cos B''\sin(l''-a)\bigr)
\end{aligned}
\]
\SourceLeaf{232}
\[
\begin{aligned}
0={}&(n23)\bigl(\rho'\cos\beta'\sin(a'''-a')+R'\cos B'\sin(a'''-l')\bigr)\\
&-(n13)\bigl(\rho''\cos\beta''\sin(a'''-a'')+R''\cos B''\sin(a'''-l'')\bigr)\\
&+(n12)R'''\cos B'''\sin(a'''-l''').
\end{aligned}
\]

If we set
\[
\begin{gathered}
\frac{R'\cos B'\sin(l'-a)}{\cos\beta'\sin(a'-a)}-R'\cos\delta'=b'\\[.7em]
\frac{R\cos B\sin(l-a)}{\cos\beta''\sin(a''-a)}=\lambda\\[.7em]
\frac{R''\cos B''\sin(a'''-l'')}{\cos\beta''\sin(a'''-a'')}-R''\cos\delta''=b''\\[.7em]
\frac{R'''\cos B'''\sin(a'''-l''')}{\cos\beta'\sin(a'''-a')}=\lambda'''\\[.7em]
\frac{R'\cos B'\sin(a'''-l')}{\cos\beta'\sin(a'''-a')}-R'\cos\delta'=\varkappa'\\[.7em]
\frac{\cos\beta'\sin(a'-a)}{\cos\beta''\sin(a''-a)}=\mu'\\[.7em]
\frac{R''\cos B''\sin(l''-a)}{\cos\beta''\sin(a''-a)}-R''\cos\delta''=\varkappa''\\[.7em]
\frac{\cos\beta''\sin(a'''-a'')}{\cos\beta'\sin(a'''-a')}=\mu''
\end{gathered}
\]
and carry out the necessary reductions, these equations take the form
\[
\begin{gathered}
\frac{\mu'(1+P')(x'+b')}{1+\dfrac{Q'}{(x'x'+a'a')^{\frac32}}}=x''+\varkappa''+\lambda P'\\[1em]
\frac{\mu''(1+P'')(x''+b'')}{1+\dfrac{Q''}{(x''x''+a''a'')^{\frac32}}}=x'+\varkappa'+\lambda'''P'',
\end{gathered}
\]
or, if we further set
\[
\begin{gathered}
-\varkappa''-\lambda P'=c',\qquad\mu'(1+P')=d'\\[.5em]
-\varkappa'-\lambda'''P''=c'',\qquad\mu''(1+P'')=d'',
\end{gathered}
\]
they take the form
\[
\tag*{I.}x''=c'+\frac{d'(x'+b')}{1+\dfrac{Q'}{(x'x'+a'a')^{\frac32}}}
\]
\[
\tag*{II.}x'=c''+\frac{d''(x''+b'')}{1+\dfrac{Q''}{(x''x''+a''a'')^{\frac32}}}\mathpunct{\cdot}
\]
These two equations enable us to determine $x'$ and $x''$ from \newline $a',b',c',d',Q',a'',b'',c'',d'',Q''$. If we had to eliminate $x'$ or $x''$ from them, we would arrive at an equation of very high degree\HistoricalNoteEight{Manuscript note:] of degree $64^{\mathrm{ti}}$.}. Indirect methods, however, yield the values of the unknowns $x',x''$ fairly \SourceLeaf{233}readily without changing the form of these equations. In most cases we can already obtain approximate values of the unknowns by initially neglecting $Q'$ and $Q''$. This gives
\[
\begin{gathered}
x'=\frac{c''+d''(b''+c')+d'd''b'}{1-d'd''}\\[.6em]
x''=\frac{c'+d'(b'+c'')+d'd''b''}{1-d'd''}\mathpunct{\cdot}
\end{gathered}
\]
As soon as an approximate value of either unknown is available, values that satisfy the equations exactly can be found very easily. Let $\xi'$ be an approximate value of $x'$ that gives $x''=\xi''$ when substituted in equation I. Likewise, let substituting $x''=\xi''$ in equation II give $x'=X'$. Repeat the same operations with $x'$ in I set to a different value $\xi'+\nu'$ to obtain $x''=\xi''+\nu''$. Substituting this value in II gives $x'=X'+N'$. Then the corrected value of $x'$ is
\[
=\xi'+\frac{(\xi'-X')\nu'}{N'-\nu'}=\frac{\xi'N'-X'\nu'}{N'-\nu'}\mathpunct{\raisebox{.45ex}{,}}
\]
and the corrected value of $x''$
\[
=\xi''+\frac{(\xi'-X')\nu''}{N'-\nu'}\mathpunct{\cdot}
\]
If it seems worthwhile, the same operations are repeated with the corrected value of $x'$ and another value differing slightly from it, until values of $x',x''$ are obtained that satisfy equations I and II exactly. In any case, anyone with even moderate practice in analysis will find ways to shorten the calculation.

In these operations the irrational quantities $(x'x'+a'a')^{\frac32}$, $(x''x''+a''a'')^{\frac32}$ can be calculated conveniently by introducing the arcs $z',z''$, whose tangents are respectively $\dfrac{a'}{x'}\mathpunct{\raisebox{.45ex}{,}}$ $\dfrac{a''}{x''}\mathpunct{\raisebox{.45ex}{,}}$ whence
\[
\begin{gathered}
\surd(x'x'+a'a'\mathpunct{\raisebox{-.5ex}{.}})=r'=\frac{a'}{\sin z'}=\frac{x'}{\cos z'}\\[.6em]
\surd(x''x''+a''a'')=r''=\frac{a''}{\sin z''}=\frac{x''}{\cos z''}\mathpunct{\cdot}
\end{gathered}
\]
These auxiliary arcs, which must be taken between $0$ and $180^0$ so that $r',r''$ are positive, are evidently identical with the arcs $C'B'$, $C''B''$. Thus this procedure gives $r'$ and $r''$ as well as the positions of the points $C',C''$.

This determination of the quantities $x',x''$ requires that\newline $a',a'',b',b'',c',c'',d',d'',Q',Q''$ be known. The first four of these quantities are obtained from the data of the problem, while the next four depend on $P',P''$. The \SourceLeaf{234}quantities $P',P'',Q',Q''$ cannot yet be determined exactly. We do, however, have
\[
\tag*{III.}P'=\frac{t''-t'}{t'-t}\cdot\frac{(\eta01)}{(\eta12)}
\]
\[
\tag*{IV.}P''=\frac{t''-t'}{t'''-t''}\cdot\frac{(\eta23)}{(\eta12)}
\]
\[
\tag*{V.}\begin{aligned}
Q'={}&\tfrac12kk(t'-t)(t''-t')\cdot\frac{r'r'}{rr''}\cdot{}\\[.5em]
&\frac{1}{(\eta01)(\eta12)\cos\tfrac12(v'-v)\cos\tfrac12(v''-v)\cos\tfrac12(v''-v')}
\end{aligned}
\]
\[
\tag*{VI.}\begin{aligned}
Q''={}&\tfrac12kk(t''-t')(t'''-t'')\cdot\frac{r''r''}{r'r'''}\cdot{}\\[.5em]
&\frac{1}{(\eta12)(\eta23)\cos\tfrac12(v''-v')\cos\tfrac12(v'''-v')\cos\tfrac12(v'''-v'')}\mathpunct{\raisebox{.45ex}{,}}
\end{aligned}
\]
so we immediately have the approximate values
\[
\begin{gathered}
P'=\frac{t''-t'}{t'-t}\mathpunct{\raisebox{.45ex}{,}}\qquad P''=\frac{t''-t'}{t'''-t''}\\[.6em]
Q'=\tfrac12kk(t'-t)(t''-t'),\qquad Q''=\tfrac12kk(t''-t')(t'''-t''),
\end{gathered}
\]
on which the first calculation will be based.

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{en-native-234-article169}{}\pdfbookmark[2]{169.}{en-article-169}\textbf{169.}\end{center}
Once the calculation in the preceding article is complete, the first task is to determine the arc $C'C''$. The most convenient way to do this is first to find, as in Article 137, the intersection $D$ of the great circles $A'C'B'$, $A''C''B''$ and their mutual inclination $\varepsilon$. Then from $\varepsilon$, $C'D=z'+B'D$, and $C''D=z''+B''D$, using the same formulas we gave in Article 144, we find $C'C''=v''-v'$ as well as the angles $(u',u'')$ at which the great circles $A'B'$, $A''B''$ intersect the great circle $C'C''$.

Once the arc $v''-v'$ has been found, $v'-v$ and $r$ are obtained by combining the equations
\[
r\sin(v'-v)=\frac{r''\sin(v''-v')}{P'}
\]
\[
r\sin(v'-v+v''-v')=\frac{1+P'}{P'}\cdot\frac{r'\sin(v''-v')}{1+\dfrac{Q'}{r'^3}}
\]
and similarly $r'''$ and $v'''-v''$ by combining these equations
\[
r'''\sin(v'''-v'')=\frac{r'\sin(v''-v')}{P''}
\]
\[
r'''\sin(v'''-v''+v''-v')=\frac{1+P''}{P''}\cdot\frac{r''\sin(v''-v')}{1+\dfrac{Q''}{r''^3}}\mathpunct{\cdot}
\]
\SourceLeaf{235}All the numbers found in this way would be exact if it had been possible to start with the true values of $P',P'',Q',Q''$. We would then determine the orientation of the orbital plane, as in Article 149, either from $A'C',u'$ and $\gamma'$ or from $A''C'',u''$ and $\gamma''$, and the dimensions of the orbit itself either from $r',r'',t',t''$ and $v''-v'$ or, more accurately, from $r,r''',t,t'''$ and $v'''-v$. In the first calculation, however, we shall pass over all this and concentrate on obtaining better approximations to the quantities $P',P'',Q',Q''$. We shall achieve this by applying the method explained from Article 88 onward, so that
\begin{center}
\begin{tabular}{@{}llll@{}}
from & $r,\ r',\ v'-v,\ t'-t$ & we obtain & $(\eta01)$\\
& $r',\ r'',\ v''-v',\ t''-t'$ & . . . . . . . . & $(\eta12)$\\
& $r'',\ r''',\ v'''-v'',\ t'''-t''$ & . . . . . . . . & $(\eta23)$.
\end{tabular}
\end{center}
We shall substitute these quantities and the values of $r,r',r'',r''',\cos\tfrac12(v'-v)$, etc., in formulas III—VI. This yields values of $P',Q',P'',Q''$ much more accurate than those on which the first hypothesis was based. We therefore form the second hypothesis with these values. Carrying it through in exactly the same way as the first gives still more accurate values of $P',Q',P'',Q''$ and thus leads to a third hypothesis. These operations are repeated until the values of $P',Q',P'',Q''$ appear to require no further correction. Frequent practice soon teaches one how to judge this correctly. When the heliocentric motion is small, the first hypothesis generally already gives those values with sufficient accuracy. If, however, the motion covers a larger arc, and if, in addition, the time intervals differ appreciably from one another, several successive hypotheses will be needed. In such a case the initial hypotheses require little precision in calculation. Finally, in the last hypothesis we determine the elements themselves as just indicated.

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{en-native-235-article170}{}\pdfbookmark[2]{170.}{en-article-170}\textbf{170.}\end{center}
In the first hypothesis we must use the uncorrected times $t,t',t'',t'''$, since the distances from the Earth cannot yet be calculated. As soon as approximate values of the quantities $x',x''$ are known, however, we can also determine those distances approximately. Since the formulas for $\rho$ and $\rho'''$ are somewhat more complicated here, it is advisable to put off calculating the time correction until the distances have been found with sufficient precision, to avoid having to \SourceLeaf{236}repeat the calculation. It is therefore convenient to base this operation on the values of $x',x''$ yielded by the penultimate hypothesis, so that only the last hypothesis starts from the corrected times and values of $P',P'',Q',Q''$. The formulas to be used for this purpose are as follows.
\[
\tag*{VII.}
\rho'=x'-R'\cos\delta'
\]
\[
\tag*{VIII.}
\rho''=x''-R''\cos\delta''
\]
\[
\tag*{IX.}
\begin{aligned}
\rho\cos\beta={}&-R\cos B\cos(a-l)\\
&+\frac{1+P'}{P'\left(1+\dfrac{Q'}{r'^3}\right)}\bigl(\rho'\cos\beta'\cos(a'-a)+R'\cos B'\cos(l'-a)\bigr)\\
&-\frac{1}{P'}\bigl(\rho''\cos\beta''\cos(a''-a)+R''\cos B''\cos(l''-a)\bigr)
\end{aligned}
\]
\[
\tag*{X.}
\begin{aligned}
\rho\sin\beta={}&-R\sin B\\
&+\frac{1+P'}{P'\left(1+\dfrac{Q'}{r'^3}\right)}\bigl(\rho'\sin\beta'+R'\sin B'\bigr)\\
&-\frac{1}{P'}\bigl(\rho''\sin\beta''+R''\sin B''\bigr)
\end{aligned}
\]
\[
\tag*{XI.}
\begin{aligned}
\rho'''\cos\beta'''={}&-R'''\cos B'''\cos(a'''-l''')\\
&+\frac{1+P''}{P''\left(1+\dfrac{Q''}{r''^3}\right)}\bigl(\rho''\cos\beta''\cos(a'''-a'')\\
&\qquad{}+R''\cos B''\cos(a'''-l'')\bigr)\\
&-\frac{1}{P''}\bigl(\rho'\cos\beta'\cos(a'''-a')+R'\cos B'\cos(a'''-l')\bigr)
\end{aligned}
\]
\[
\tag*{XII.}
\begin{aligned}
\rho'''\sin\beta'''={}&-R'''\sin B'''\\
&+\frac{1+P''}{P''\left(1+\dfrac{Q''}{r''^3}\right)}\bigl(\rho''\sin\beta''+R''\sin B''\bigr)\\
&-\frac{1}{P''}\bigl(\rho'\sin\beta'+R'\sin B'\bigr).
\end{aligned}
\]
Formulas IX—XII follow readily from equations 1, 2, 3 of Article 112, provided the symbols used there are duly converted to those used here. The formulas plainly become much simpler if $B,B',B''$ vanish. Combining formulas IX and X gives both $\rho$ and $\beta$, and similarly combining XI and XII gives $\rho'''$ as well as $\beta'''$. Comparing these latitudes with the observed latitudes (which do not enter the calculation), if given, shows how precisely the latitudes of the first and last observations can be represented by the six elements fitted to the remaining data.

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{en-native-236-article171}{}\pdfbookmark[2]{171.}{en-article-171}\textbf{171.}\end{center}
To illustrate this investigation, it will be appropriate to take an example from \emph{Vesta}, which has the smallest inclination to the \SourceLeaf{237}ecliptic of all the planets discovered most recently\footnote{Nevertheless, this inclination is still large enough for the orbit to be determined with sufficient confidence and accuracy on the basis of \emph{three} observations: indeed, the first elements, which had been derived in this way from observations only 19 days apart (see \textsc{von Zach} Monatl. Corresp. Vol. XV. p. 595), already come very close to those that will be derived here from four observations 162 days apart.}. We choose the following observations made in Bremen, Paris, Lilienthal and Milan by the distinguished astronomers \textsc{Olbers}, \textsc{Bouvard}, \textsc{Bessel} and \textsc{Oriani}:
\begin{center}
\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}
\begin{tabular}{|l|c|l|}
\hline
\shortstack{Local mean time\\of observation} & Right ascension & Declination\\\hline
1807 March 30. $12^{\mathrm h}33^{\mathrm m}17^{\mathrm s}$ & $183^0\,52'\,40''{,}8$ & $11^0\,54'\,27''$ N.\\
\phantom{1807 }May 17. $8\quad16\quad5$ & $178\quad36\quad42{,}3$ & $11\quad39\quad46{,}8$ —\\
\phantom{1807 }July 11. $10\quad30\quad19$ & $189\quad49\quad7{,}7$ & $3\quad9\quad10{,}1$ —\\
\phantom{1807 }Sept. 8. $7\quad22\quad16$ & $212\quad50\quad3{,}4$ & $8\quad38\quad17{,}0$ S.\\\hline
\end{tabular}\endgroup
\end{center}
\Needspace{12\baselineskip}
For the same times we find from the tables of the Sun's motions
\begin{center}
\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}
\begin{tabular}{|l|c|c|c|c|c|}
\hline
& \shortstack{Sun's long. from\\app. equinox} & Nutation & \shortstack{Distance from\\Earth} & \shortstack{Latitude of\\the Sun} & \shortstack{Apparent obliquity\\of the ecliptic}\\\hline
March 30 & $9^0\,21'\,59''{,}5$ & $+16''{,}8$ & $0{,}999\,6448$ & $+0''{,}23$ & $23^0\,27'\,50''{,}82$\\
May 17 & $55\quad56\quad20{,}0$ & $+16{,}2$ & $1{,}0119789$ & $-0{,}63$ & $49{,}83$\\
July 11 & $108\quad34\quad53{,}3$ & $+17{,}3$ & $1{,}0165795$ & $-0{,}46$ & $49{,}19$\\
Sept. 8 & $165\quad8\quad57{,}1$ & $+16{,}7$ & $1{,}0067421$ & $+0{,}29$ & $49{,}26$\\\hline
\end{tabular}\endgroup
\end{center}

The observed positions of the planet were then converted to longitudes and latitudes using the apparent obliquity of the ecliptic, corrected for nutation and the aberration of the fixed stars, and finally reduced to the beginning of 1807 by removing precession, after which the fictitious positions of the Earth were derived from the positions of the Sun following the instructions of Art. 72 (to account for parallax), and their longitudes were referred to the same epoch by removing nutation and precession; finally, the times were counted from the beginning of the year and reduced to the Paris meridian. This gave the following numbers:
\begin{center}
\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2.5pt}
\endgroup
\end{center}

\SourceLeaf{238}From this we deduce
\[
%
\]
Having completed these preliminary calculations, we proceed to the \emph{first hypothesis}. From the
time intervals we obtain
\[
%
\]
and from these the first approximate values
\[
%
\]
and further from these
\[
%
\]
With these values, after a few trials, the following solution of equations I. II
is obtained:
\[
%
\]
From $z'$, $z''$ and $\varepsilon$ we obtain $C'C'' = v''-v' = 17^{0}7'5''$: from this
$v'-v$, $r$, $v'''-v''$, $r'''$ are to be determined by the following equations:
\[
%
\]
from which we obtain
\SourceLeaf{239}
\[
%
\]
Finally we find
\[
\begin{gathered}
\log(\eta 01) = 0{,}00426, \\ \log(\eta 12) = 0{,}00599, \\ \log(\eta 23) = 0{,}00711,
\end{gathered}
\]
and from this the corrected values of $P'$, $P''$, $Q'$, $Q''$:
\[
%
\]
on which the \emph{second hypothesis} is to be based. Its principal results
are as follows:
\[
%
\]
\[
\begin{gathered}
\log(\eta 01) = 0{,}004\,359, \\ \log(\eta 12) = 0{,}006\,102, \\ \log(\eta 23) = 0{,}007\,280.
\end{gathered}
\]
This gives the values of $P'$, $P''$, $Q'$, $Q''$ corrected once more:
\[
%
\]
if we use these to proceed to the \emph{third hypothesis}, the following numbers
result:
\[
%
\]
\[
\begin{gathered}
\log(\eta 01) = 0{,}004\,363, \\ \log(\eta 12) = 0{,}006\,106, \\ \log(\eta 23) = 0{,}007\,290.
\end{gathered}
\]
\SourceLeaf{240}
If the distances from the Earth are now calculated following the instructions of the preceding article,
we obtain:
\[
%
\]
From this we find
\[
%
\]
which gives the values of the quantities $P'$, $P''$, $Q'$, $Q''$ corrected once more
\[
%
\]
Finally, if the \emph{fourth hypothesis} is formed with these new values, the following numbers
result:
\[
%
\]
These numbers differ so little from those supplied by the third hypothesis
that we can now safely proceed to determine the elements themselves.
We first determine the orientation of the orbital plane. Following the instructions of Art.\ 149
we find, from $\gamma'$, $u'$ and $A'C' = \delta'-z'$, the inclination of the orbit
$= 7^{0}8'14''{,}8$, the longitude of the ascending node $103^{0}16'37''{,}2$, and the argument
of latitude in the second observation $94^{0}36'4''{,}9$, \SourceLeaf{241}and hence the longitude in the orbit $197^{0}52'42''{,}1$; likewise from $\gamma''$, $u''$
and $A''C'' = \delta''-z''$ we obtain the inclination of the orbit $= 7^{0}8'14''{,}8$,
the longitude of the ascending node $103^{0}16'37''{,}5$, and the argument of latitude in
the third observation $111^{0}44'9''{,}7$, and hence the longitude in the orbit
$215^{0}0'47''{,}2$. Hence the longitude in the orbit for the first observation will be
$183^{0}30'50''{,}2$, and for the fourth $233^{0}51'56''{,}7$. If the dimensions of the orbit are now determined from $t'''-t$,
$r$, $r'''$ and $v'''-v = 50^{0}21'6''{,}5$,
we obtain:
\begin{center}
\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}lr@{}}
True anomaly for the first position . . . . . . . . . . . . . . . . . & $293^{0}33'43''{,}7$ \\
True anomaly for the fourth position . . . . . . . . . . . . . . . . . & $343\ \ 54\ \ 50{,}2$ \\
Hence the longitude of perihelion . . . . . . . . . . . . . . . . . . . . . . . & $249\ \ 57\ \ \ 6{,}5$ \\
Mean anomaly for the first position . . . . . . . . . . . . . . . . & $302\ \ 33\ \ 32{,}6$ \\
Mean anomaly for the fourth position . . . . . . . . . . . . . . . & $346\ \ 32\ \ 25{,}2$ \\
Mean daily sidereal motion . . . . . . . . . . . . . . . . . & $978''{,}7216$ \\
Mean anomaly for the beginning of 1807 . . . . . . . . . . . & $278^{0}13'39''{,}1$ \\
Mean longitude for the same epoch . . . . . . . . . . . . & $168\ \ 10\ \ 45{,}6$ \\
Angle $\varphi$ . . . . . . . . . . . . . . . . . . . . . . . . . . . . . . . . . . & $5\ \ \ 2\ \ 58{,}1$ \\
Logarithm of the semimajor axis . . . . . . . . . . . . . . . . . . & $0{,}372\,898.$
\end{tabular}\endgroup
\end{center}

If the geocentric positions of the planet are calculated from these elements for the corrected times $t$, $t'$, $t''$, $t'''$,
the four longitudes agree with $a$, $a'$,
$a''$, $a'''$, and the two intermediate latitudes with $\beta'$, $\beta''$, to within
one tenth of a second of arc; the first and last latitudes, however,
come out as $12^{0}26'43''{,}7$ and $4^{0}20'40''{,}1$, the former too low by $22''{,}4$
and the latter too high by $18''{,}5$. However, if the remaining elements are held fixed
and only the inclination of the orbit is increased by $6''$ and the longitude of the node decreased by $4' 40''$,
the errors, distributed among all the latitudes, will be reduced to a few
seconds of arc, and the longitudes will be affected by only very slight errors,
which will themselves be reduced almost to nothing if, in addition,
the epoch of longitude is decreased by $2''$.
\par\medskip\begin{center}\rule{.24\linewidth}{.35pt}\end{center}

\clearpage
\SourceLeaf{242}\pdfbookmark[1]{Section Three.}{en-liber-secundus-sectio-tertia}
\begin{center}
{\large SECTION THREE.}\par\medskip
\emph{Determination of an orbit satisfying any number of observations as nearly as possible.}\par\bigskip
\hypertarget{en-native-242-article172}{}\pdfbookmark[2]{172.}{en-article-172}\textbf{172.}
\end{center}
If the astronomical observations and the other numbers on which the computation of orbits rests had absolute precision, the elements, whether based on three observations or on four, would likewise be obtained immediately with absolute exactness (insofar, of course, as the motion is assumed to follow \textsc{Kepler}'s laws exactly), and so further observations could only confirm them, never correct them. But since all our measurements and observations are only approximations to the truth, and the same must hold for all computations based on them, the highest aim of all computations concerning concrete phenomena must be to approach the truth as closely as possible. This can be achieved only by suitably combining \emph{more} observations than are strictly required to determine the unknown quantities. We can undertake this task only once an approximate orbit has been found. It must then be corrected so that it satisfies all the observations \emph{as exactly as possible}. Although this expression may seem somewhat vague, we will give below the principles by which the problem can be solved rigorously and methodically.

It can be worth seeking the highest precision only when we are, so to speak, putting the finishing touches on the determination of the orbit. On the other hand, as long as there is hope that new observations will soon give \SourceLeaf{243}occasion for further corrections, it is advisable to relax the demand for the utmost precision to a greater or lesser extent according to circumstances, if this considerably shortens the computations. We shall try to provide for both cases.

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{en-native-243-article173}{}\pdfbookmark[2]{173.}{en-article-173}\textbf{173.}\end{center}
It is especially important that each geocentric position of the celestial body on which we intend to base the orbit should come from several observations, if possible, combined so that any errors cancel one another as far as possible, rather than from an isolated observation. Observations only a few days apart --- or even 15 or 20 days apart, as circumstances warrant --- should therefore yield a single position for the computation rather than as many distinct positions. This position is, so to speak, a mean of them all and thus admits of far greater precision than the individual observations considered separately. This procedure rests on the following principles.

The geocentric places of the celestial body calculated from approximate elements should differ little from the true places, and the differences between them should change only very slowly, so that over a few days they may be regarded as practically constant, or at least their variations may be regarded as proportional to the times. If, therefore, the observations were free of all error, the differences between the places observed at times $t$, $t'$, $t''$, $t'''$ etc. and those computed from the elements, i.\,e. the differences between observed and computed longitudes and latitudes, or between observed and computed right ascensions and declinations, would be practically equal or at least would increase or decrease uniformly and very slowly. Let the observed right ascensions at those times be, e.\,g., $a$, $a'$, $a''$, $a'''$ etc., and the computed ones $a+\delta$, $a'+\delta'$, $a''+\delta''$, $a'''+\delta'''$ etc.; then the differences $\delta$, $\delta'$, $\delta''$, $\delta'''$ etc. will differ from the true deviations due to the elements only insofar as the observations themselves are erroneous: if those deviations can be regarded as constant for all these observations, the quantities $\delta$, $\delta'$, $\delta''$, $\delta'''$ etc. will give as many different determinations of the same magnitude. It will therefore be appropriate to take the arithmetic mean of those determinations as its correct value, insofar as there is no reason to prefer one \SourceLeaf{244}or another. If, however, the individual observations do not appear to merit the same degree of precision, let us suppose that their respective degrees of precision are to be reckoned proportional to the numbers $e$, $e'$, $e''$, $e'''$ etc., i.\,e. that errors inversely proportional to these numbers could have been made in the observations with equal ease; then, according to principles to be given below, the most probable mean value will no longer be the simple arithmetic mean, but
\[
=\frac{ee\delta+e'e'\delta'+e''e''\delta''+e'''e'''\delta'''+\text{etc.}}
{ee+e'e'+e''e''+e'''e'''+\text{etc.}}\mathpunct{\cdot}
\]
Taking this mean value $=\Delta$, we may take as the true right ascensions, respectively, $a+\delta-\Delta$, $a'+\delta'-\Delta$, $a''+\delta''-\Delta$, $a'''+\delta'''-\Delta$ etc., and it will then be immaterial which one we use in the computation. If, however, the observations are separated by too great an interval of time, or if sufficiently approximate elements of the orbit are not yet known, so that their deviations cannot be treated as constant for all the observations, it is easy to see that the only difference is that the mean deviation so found must be referred to a certain mean time, rather than assumed to be common to all the observations. This mean time must be derived from the individual times in the same way that $\Delta$ is derived from the individual deviations, and is therefore in general the time
$\frac{eet+e'e't'+e''e''t''+e'''e'''t'''+\text{etc.}}{ee+e'e'+e''e''+e'''e'''+\text{etc.}}\mathpunct{\cdot}$
If we wish to attain the utmost precision, we must therefore compute the geocentric place for that same time from the elements and then remove the mean error $\Delta$ from it, to obtain the most accurate position possible: in most cases, however, it will amply suffice to refer the mean error to the observation nearest the mean time. What we have said here about right ascensions applies equally to declinations, or, if preferred, to longitudes and latitudes: it will always be better, however, to compare the right ascensions and declinations computed from the elements directly with those observed; for this gives us not only a quicker computation, especially if we use the methods set out in arts.\ 53---60, but also the advantage that incomplete observations can be used. Moreover, if everything were referred to longitudes and latitudes, an observation made correctly in right ascension and poorly in declination (or the reverse) might be spoiled in both coordinates and so become entirely useless. --- The degree of precision to be assigned to the mean so found will, according to principles to be explained shortly, be $=\surd(ee+e'e'+e''e''+e'''e'''+\text{etc.})$, so that four or nine equally \SourceLeaf{245}accurate observations are required if the mean is to have twice or three times the precision, and so forth.

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{en-native-245-article174}{}\pdfbookmark[2]{174.}{en-article-174}\textbf{174.}\end{center}
If the orbit of a celestial body has been determined according to the methods given in the preceding sections from three or four geocentric positions, each of which was derived from several observations as directed in the preceding article. that orbit will, as it were, occupy the middle ground among all these observations, and no trace of a pattern will remain in the differences between the observed and calculated places that could be removed or appreciably diminished by correcting the elements. Whenever the entire set of observations covers an interval of time that is not too long, we can in this way obtain the desired agreement of the elements with all the observations, provided the three or four so-called normal positions are judiciously chosen. In determining the orbits of comets or new planets whose observations do not yet extend beyond one year, this method will generally take us as far as the nature of the matter allows. Whenever, therefore, the orbit to be determined is inclined at a considerable angle to the ecliptic, it will generally be based on three observations chosen as far apart as possible: if, however, we happen to encounter in this way one of the cases excluded above (arts.\ 160---162), or if the inclination of the orbit appears too small, we shall prefer a determination from four positions, again taken as far apart as possible.

When a longer series of observations covering several years is already available, more normal positions can be derived from it: we should therefore make poor provision for the highest precision if we selected only three or four positions to determine the orbit and disregarded all the others entirely. On the contrary, if we aim at the utmost precision in such a case, we will endeavor to collect and use as many carefully determined positions as possible. We will then have more data than are required for determining the unknowns: but all these data will be subject to errors, however small, so that in general it is impossible to satisfy them all exactly. Now there is no reason to regard any particular six of these data as absolutely exact, and according to the principles of probability we must instead assume that greater or smaller errors are equally possible in \SourceLeaf{246}all of them without distinction; furthermore, speaking generally, slight errors occur more often than serious ones: clearly, then, an orbit that satisfies six data exactly but deviates more or less from the rest must be judged less consistent with the principles of the calculus of probabilities than one that differs somewhat from those six as well but agrees so much better with the rest. The investigation of the orbit with the \emph{greatest} probability in the strict sense will depend on knowing the law by which the probability of errors decreases as they grow larger: knowledge of this law, however, depends on so many vague or doubtful considerations --- physiological ones among them --- which cannot be subjected to calculation, that such a law can scarcely, if at all, be properly specified in any case in practical astronomy. Nevertheless, the investigation of the connection between this law and the most probable orbit, which we shall now undertake in full generality, is by no means to be regarded as idle speculation.

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{en-native-246-article175}{}\pdfbookmark[2]{175.}{en-article-175}\textbf{175.}\end{center}
To this end we will pass from our particular problem to a very general inquiry, most fruitful in every. application of calculation to natural philosophy. Let $V$, $V'$, $V''$ etc. be functions of the unknowns $p$, $q$, $r$, $s$ etc., let $\mu$ be the number of those functions and $\nu$ the number of unknowns, and suppose that direct observations have yielded the following values of the functions: $V=M$, $V'=M'$, $V''=M''$ etc. Generally speaking, finding the values of the unknowns will thus be an indeterminate, determinate, or overdetermined problem, according as $\mu<\nu$, $\mu=\nu$, or $\mu>\nu$\footnote{If in the third case the functions $V$, $V'$, $V''$ etc. were such that $\mu+1-\nu$ or more of them could be regarded as functions of the others, the problem would still be overdetermined with respect to these functions, but indeterminate with respect to the quantities $p$, $q$, $r$, $s$ etc.: their values could not be determined even if absolutely exact values of the functions $V$, $V'$, $V''$ etc. were given: but we shall exclude this case from our inquiry.}.
We shall discuss only the last case, in which clearly an exact representation of all the observations would be possible only if they were all absolutely free of errors. Since this does not happen in nature, every system of values of the unknowns $p$, $q$, $r$, $s$ etc. must be regarded as possible if it yields values of the \SourceLeaf{247}functions $M-V$, $M'-V'$, $M''-V''$ etc. no greater than the limits of the errors that could have been made in these observations: this must by no means be understood to imply that these possible systems all have the same degree of probability.

Let us first suppose that the circumstances were such in all the observations that there is no reason to suspect that one is less exact than another, or, in other words, that errors of the same size are to be regarded as equally probable in each. The probability to be assigned to any error $\Delta$ will accordingly be expressed by a function of $\Delta$ itself, which we shall denote by $\varphi\Delta$. Even if we cannot specify this function precisely, we can at least say that its value must be greatest for $\Delta=0$, that it will generally be the same for values of $\Delta$ equal in magnitude and opposite in sign, and finally that it vanishes if $\Delta$ is taken as the greatest error or a greater value. Strictly speaking, therefore, $\varphi\Delta$ must be classed among the discontinuous functions, and if for practical purposes we allow ourselves to substitute an analytic function for it, that function must be such that on either side of $\Delta=0$ it converges, as it were asymptotically, to $0$, so that beyond that limit it may be regarded as actually vanishing. Further, the probability that the error lies between the limits $\Delta$ and $\Delta+\mathrm{d}\Delta$, which are separated by the infinitely small difference $\mathrm{d}\Delta$, is to be expressed by $\varphi\Delta\, .\,\mathrm{d}\Delta$; hence in general the probability that the error lies between $D$ and $D'$ will be given by the integral $\int\varphi\Delta\, .\,\mathrm{d}\Delta$, taken from $\Delta=D$ to $\Delta=D'$. This integral, taken from the extreme negative value of $\Delta$ to its greatest positive value, or more generally from $\Delta=-\infty$ to $\Delta=+\infty$, must necessarily be $=1$.

Suppose, then, that a certain determinate system of values of the quantities $p$, $q$, $r$, $s$ etc. holds. The probability that the observation will yield the value of $V$ as $M$ will be expressed by $\varphi(M-V)$, once we have substituted in $V$ the corresponding values for $p$, $q$, $r$, $s$ etc.; similarly $\varphi(M'-V')$, $\varphi(M''-V'')$ etc. will express the probabilities that the observations will yield for the functions $V'$, $V''$ etc. the values $M'$, $M''$ etc. Accordingly, since all the observations may be regarded as independent events, the product
\[
\varphi(M-V)\, .\,\varphi(M'-V')\, .\,\varphi(M''-V'')\, .\,\text{etc.}=\Omega
\]
will express the expectation or probability that all these values will result from the observations together.

\Needspace{6\baselineskip}
\begin{center}\SourceLeaf{248}\pdfbookmark[2]{176.}{en-article-176}\textbf{176.}\end{center}
Just as, for any fixed values of the unknowns, each system of values of the functions $V$, $V'$, $V''$ etc. has a definite probability before the observation is made, so conversely, once definite values of the functions have been obtained from the observations, a definite probability will attach to each system of values of the unknowns from which they could have arisen: clearly, the systems for which the event that did occur was more to be expected must be regarded as the more probable. The estimation of this probability rests on the following theorem:

\emph{If, under a hypothesis $H$, the probability of a given event $E$ is $=h$, while under another hypothesis $H'$, which excludes the first and is in itself equally probable, the probability of the same event is $=h'$: then I say that, when the event $E$ has actually occurred, the probability that $H$ was the true hypothesis will be to the probability that $H'$ was the true hypothesis as $h$ is to $h'$}\HistoricalNoteEight{Manuscript note:] If the hypotheses $H$, $H'$ had in themselves (i.\,e. before $E$ occurred or before it became known that it had occurred), unequal probabilities $\mu$, $\mu'$, then we would have to assign them, after the occurrence of $E$, probabilities proportional to the products $\mu h$, $\mu' h'$.}.

To prove this, suppose that by distinguishing all the circumstances on which it depends whether $H$ or $H'$ or some other hypothesis holds, and whether the event $E$ or another event must occur, we obtain a system of distinct cases, each of which in itself (i.\,e. as long as it is uncertain whether the event $E$ or another event will occur) is to be regarded as equally probable, and that these cases are distributed as follows,
\begin{center}
\small
\begin{tabular}{c|c|c}
\shortstack{so that among them\\there are} & \shortstack{in which the hypothesis\\must hold} & \shortstack{under such conditions\\that the event must be} \\
\hline
$m$ & $H$ & $E$ \\
$n$ & $H$ & different from $E$ \\
$m'$ & $H'$ & $E$ \\
$n'$ & $H'$ & different from $E$ \\
$m''$ & different from $H$ and $H'$ & $E$ \\
$n''$ & different from $H$ and $H'$ & different from $E$
\end{tabular}
\end{center}
Then we have $h=\dfrac{m}{m+n}\mathpunct{\raisebox{.45ex}{,}}$ $h'=\dfrac{m'}{m'+n'}\mathpunct{\raisebox{.45ex}{;}}$ further, before the event was known, the probability of \SourceLeaf{249}hypothesis $H$ was $=\dfrac{m+n}{m+n+m'+n'+m''+n''}\mathpunct{\raisebox{.45ex}{,}}$ but after the event is known, when the cases $n$, $n'$, $n''$ cease to be possible, the probability of the same hypothesis will be $=\dfrac{m}{m+m'+m''}\mathpunct{\raisebox{.45ex}{;}}$ similarly the probability of hypothesis $H'$ before and after the event is expressed, respectively, by $\dfrac{m'+n'}{m+n+m'+n'+m''+n''}$ and $\dfrac{m'}{m+m'+m''}\mathpunct{:}$ since, therefore, the hypotheses $H$ and $H'$ are assumed equally probable before the event is known, we will have $m+n=m'+n'$, from which the truth of the theorem follows immediately.

Now insofar as we assume that, apart from the observations $V=M$, $V'=M'$, $V''=M''$ etc., no other data for determining the unknowns are available, and thus that all systems of values of these unknowns were equally probable before those observations, the probability of any particular system after those observations is clearly proportional to $\Omega$ itself. This is to be understood in the sense that the probability that the values of the unknowns lie respectively between the infinitely close limits $p$ and $p+\mathrm{d}p$, $q$ and $q+\mathrm{d}q$, $r$ and $r+\mathrm{d}r$, $s$ and $s+\mathrm{d}s$ etc., is expressed by $\lambda\Omega\,\mathrm{d}p\,\mathrm{d}q\,\mathrm{d}r\,\mathrm{d}s$ etc., where $\lambda$ is a constant quantity independent of $p$, $q$, $r$, $s$ etc. And clearly $\dfrac{1}{\lambda}$ will be the value of the integral of order $\nu^{ti}$: $\int^{\nu}\Omega\,\mathrm{d}p\,\mathrm{d}q\,\mathrm{d}r\,\mathrm{d}s\, .\, .\, .\, .$, each of the variables $p$, $q$, $r$, $s$ etc. ranging from $-\infty$ to $+\infty$.

\Needspace{6\baselineskip}
\begin{center}\hypertarget{en-native-249-article177}{}\pdfbookmark[2]{177.}{en-article-177}\textbf{177.}\end{center}
It follows immediately that the most probable system of values of the quantities $p$, $q$, $r$, $s$ etc. will be the one in which $\Omega$ attains its maximum value, and must therefore be found from the $\nu$ equations $\frac{\mathrm{d}\Omega}{\mathrm{d}p}=0$, $\frac{\mathrm{d}\Omega}{\mathrm{d}q}=0$, $\frac{\mathrm{d}\Omega}{\mathrm{d}r}=0$, $\frac{\mathrm{d}\Omega}{\mathrm{d}s}=0$ etc. On setting $M-V=v$, $M'-V'=v'$, $M''-V''=v''$ etc., and $\frac{\mathrm{d}\varphi\Delta}{\varphi\Delta\,.\,\mathrm{d}\Delta}=\varphi'\Delta$, these equations take the following form:
\[
\begin{gathered}
\frac{\mathrm{d}v}{\mathrm{d}p}\varphi'v+
\frac{\mathrm{d}v'}{\mathrm{d}p}\varphi'v'+
\frac{\mathrm{d}v''}{\mathrm{d}p}\varphi'v''+\text{etc.}=0\\
\frac{\mathrm{d}v}{\mathrm{d}q}\varphi'v+
\frac{\mathrm{d}v'}{\mathrm{d}q}\varphi'v'+
\frac{\mathrm{d}v''}{\mathrm{d}q}\varphi'v''+\text{etc.}=0\\
\frac{\mathrm{d}v}{\mathrm{d}r}\varphi'v+
\frac{\mathrm{d}v'}{\mathrm{d}r}\varphi'v'+
\frac{\mathrm{d}v''}{\mathrm{d}r}\varphi'v''+\text{etc.}=0\\
\frac{\mathrm{d}v}{\mathrm{d}s}\varphi'v+
\frac{\mathrm{d}v'}{\mathrm{d}s}\varphi'v'+
\frac{\mathrm{d}v''}{\mathrm{d}s}\varphi'v''+\text{etc.}=0\\
\text{etc.}
\end{gathered}
\]

A fully determinate solution of the problem can thus be derived by elimination as soon as the nature of the function $\varphi'$ is known. Since it cannot be determined a priori, we shall approach the matter from the other side and inquire upon which \SourceLeaf{250}function, tacitly taken as a basis, the familiar principle whose merit is generally recognized actually rests. It is customary to regard as an axiom the assumption that, if a quantity has been determined by several direct observations made under the same circumstances and with equal care, the arithmetic mean of all the observed values gives the most probable value, if not with absolute rigor, at least approximately, so that it is always safest to adhere to it. Setting $V=V'=V''=\text{etc.}=p$, we must therefore have in general $\varphi'(M-p)+\varphi'(M'-p)+\varphi'(M''-p)+\text{etc.}=0$ if we substitute for $p$ the value $\frac{1}{\mu}(M+M'+M''+\text{etc.})$, whatever positive integer $\mu$ represents. Supposing then that $M'=M''=\text{etc.}=M-\mu N$, we shall have in general, i.\,e. for every positive integer value of $\mu$, $\varphi'(\mu-1)N=(1-\mu)\varphi'(-N)$, from which it is easy to infer that $\frac{\varphi'\Delta}{\Delta}$ must in general be a constant quantity, which we shall denote by $k$. Hence $\log\varphi\Delta=\tfrac12 k\Delta\Delta+\text{Const.}$, or, denoting the base of the hyperbolic logarithms by $e$ and supposing $\text{Const.}=\log\varkappa$,
\[
\varphi\Delta=\varkappa e^{\frac12 k\Delta\Delta}.
\]
Further, it is easy to see that $k$ must necessarily be negative if $\Omega$ is actually to attain a maximum, so we shall set $\tfrac12 k=-hh$; and since, by the elegant theorem first discovered by the illustrious \textsc{Laplace}, the integral $\int e^{-hh\Delta\Delta}\mathrm{d}\Delta$, taken from $\Delta=-\infty$ to $\Delta=+\infty$, becomes $=\frac{\BareRoot{\pi}}{h}\mathpunct{\raisebox{.45ex}{,}}$ (denoting by $\pi$ the semicircumference of a circle whose radius is $1$), our function becomes
\[
\varphi\Delta=\frac{h}{\BareRoot{\pi}}e^{-hh\Delta\Delta}.
\]

\Needspace{6\baselineskip}
\begin{center}\hypertarget{en-native-250-article178}{}\pdfbookmark[2]{178.}{en-article-178}\textbf{178.}\end{center}
The function just obtained certainly cannot express the probabilities of errors with complete rigor. Since possible errors are always confined within definite bounds, the probability of larger errors ought always to become $=0$, whereas our formula always gives a finite value. This defect, which every analytic function must have by its nature, is of no consequence for any practical application. The value of our function decreases so rapidly once $h\Delta$ has attained a substantial value that it can safely be regarded as equivalent to $0$. Moreover, the nature of the problem will never permit the limits of the errors themselves to be assigned with absolute rigor.

\SourceLeaf{251}The constant $h$ may also be regarded as a measure of the precision of the observations. Suppose the probability of an error $\Delta$ is expressed in one set of observations by $\frac{h}{\BareRoot{\pi}}e^{-hh\Delta\Delta}$ and in another set of more or less precise observations by $\frac{h'}{\BareRoot{\pi}}e^{-h'h'\Delta\Delta}$. The expectation that the error in an observation of the first set lies between the limits $-\delta$ and $+\delta$ is expressed by the integral $\int\frac{h}{\BareRoot{\pi}}e^{-hh\Delta\Delta}\,\mathrm{d}\Delta$, taken from $\Delta=-\delta$ to $\Delta=+\delta$. Similarly, the expectation that the error in an observation of the second set remains within the limits $-\delta'$ and $+\delta'$ is expressed by the integral $\int\frac{h'}{\BareRoot{\pi}}e^{-h'h'\Delta\Delta}\,\mathrm{d}\Delta$, taken from $\Delta=-\delta'$ to $\Delta=+\delta'$. The two integrals are clearly equal whenever $h\delta=h'\delta'$. If, for example, $h'=2h$, an error of twice the size in the first set can occur just as readily as an error of half that size in the second. In ordinary usage the observations of the second set are then said to have twice the precision.

\Needspace{6\baselineskip}
\begin{center}\hypertarget{en-native-251-article179}{}\pdfbookmark[2]{179.}{en-article-179}\textbf{179.}\end{center}
We shall now develop the consequences of this law. It is clear that for the product $\Omega=h^\mu\pi^{-\frac{1}{2}\mu}e^{-hh(vv+v'v'+v''v''+\mathord{.}\,\mathord{.})}$ to be a maximum, the sum $vv+v'v'+v''v''+\mathord{.}\,\mathord{.}$ must be a minimum. \emph{The most probable set of values for the unknowns $p$, $q$, $r$, $s$ etc. is therefore the one for which the squares of the differences between the observed and computed values of the functions $V$, $V'$, $V''$ etc. give the least sum,} provided that the same degree of precision is to be assumed in all observations.

This principle, which finds frequent use in all applications of mathematics to natural philosophy, should have the force of an axiom everywhere, with the same right as the arithmetic mean of several observed values of a single quantity is taken as its most probable value.

The principle can now readily be extended to observations of \emph{unequal} precision. Suppose that the measure of precision of the observations by which $V=M$, $V'=M'$, $V''=M''$ etc. were found is expressed respectively by $h$, $h'$, $h''$ etc., that is, that errors inversely proportional to these quantities could have occurred equally readily in those observations. This is plainly the same as if observations of equal precision (whose measure is $=1$) had yielded the values of the functions $hV$, $h'V'$, $h''V''$ etc. directly as $=hM$, $h'M'$, $h''M''$ etc. \SourceLeaf{252}The most probable set of values for the quantities $p$, $q$, $r$, $s$ etc. is therefore the one for which the sum $hhvv+h'h'v'v'+h''h''v''v''+\text{etc.}$, that is, \emph{the sum of the squares of the differences between the values actually observed and the computed values, each difference multiplied by the number that measures the degree of precision, is a minimum.} Accordingly, the functions $V$, $V'$, $V''$ etc. need not even refer to homogeneous quantities. They can also represent heterogeneous quantities (for example, seconds of arc and seconds of time), provided that we can estimate the ratio of the errors that could have occurred equally readily in the respective observations.

\Needspace{6\baselineskip}
\begin{center}\hypertarget{en-native-252-article180}{}\pdfbookmark[2]{180.}{en-article-180}\textbf{180.}\end{center}
The principle set out in the preceding article also has the advantage that the numerical determination of the unknowns reduces to a very straightforward algorithm whenever the functions $V$, $V'$, $V''$ etc. are linear. Suppose that
\[
\begin{gathered}
M-V=v=-m+ap+bq+cr+ds+\text{etc.}\\
M'-V'=v'=-m'+a'p+b'q+c'r+d's+\text{etc.}\\
M''-V''=v''=-m''+a''p+b''q+c''r+d''s+\text{etc.}\\
\text{etc.,}
\end{gathered}
\]
and let us set
\[
\begin{gathered}
av+a'v'+a''v''+\text{etc.}=P\\
bv+b'v'+b''v''+\text{etc.}=Q\\
cv+c'v'+c''v''+\text{etc.}=R\\
dv+d'v'+d''v''+\text{etc.}=S\\
\text{etc.}
\end{gathered}
\]
Then the $\nu$ equations of Article 177 from which the values of the unknowns are to be determined are clearly
\[
P=0,\qquad Q=0,\qquad R=0,\qquad S=0\quad\text{etc.,}
\]
provided we suppose the observations to be equally good, the case to which we showed in the preceding article how to reduce the others. There are thus as many linear equations as there are unknowns to be determined, and their values can be found by ordinary elimination.

Let us now see whether this elimination is always possible, or whether the \SourceLeaf{253}solution can sometimes be indeterminate or even impossible. From the theory of elimination we know that the second or third case occurs when, after omitting one of the equations $P=0$, $Q=0$, $R=0$, $S=0$ etc., we can form from the others an equation either identical to the omitted one or inconsistent with it. Equivalently, this happens when we can assign a linear function
\[
\alpha P+\beta Q+\gamma R+\delta S+\text{etc.,}
\]
which is identically $=0$ or at least independent of all the unknowns $p$, $q$, $r$, $s$ etc. Suppose, then, that $\alpha P+\beta Q+\gamma R+\delta S+\text{etc.}=\varkappa$. We have the identity
\[
\begin{aligned}
&(v+m)v+(v'+m')v'+(v''+m'')v''+\text{etc.}\\
&\qquad=pP+qQ+rR+sS+\text{etc.}
\end{aligned}
\]
If we now suppose that the substitutions $p=\alpha x$, $q=\beta x$, $r=\gamma x$, $s=\delta x$ etc. turn the functions $v$, $v'$, $v''$ etc. respectively into $-m+\lambda x$, $-m'+\lambda'x$, $-m''+\lambda''x$ etc., we clearly have the identity
\[
\begin{aligned}
&(\lambda\lambda+\lambda'\lambda'+\lambda''\lambda''+\text{etc.})xx\\
&\qquad-(\lambda m+\lambda'm'+\lambda''m''+\text{etc.})x=\varkappa x,
\end{aligned}
\]
that is, $\lambda\lambda+\lambda'\lambda'+\lambda''\lambda''+\text{etc.}=0$, $\varkappa+\lambda m+\lambda'm'+\lambda''m''+\text{etc.}=0$. It follows necessarily that $\lambda=0$, $\lambda'=0$, $\lambda''=0$ etc. and $\varkappa=0$. Hence all the functions $V$, $V'$, $V''$ etc. are such that their values stay the same if the quantities $p$, $q$, $r$, $s$ etc. are given any increments or decrements proportional to the numbers $\alpha$, $\beta$, $\gamma$, $\delta$ etc. We have already observed above that cases of this kind fall outside our inquiry, since it is clear that the unknowns could not be determined even if the true values of the functions $V$, $V'$, $V''$ etc. were given.

We can readily reduce all remaining cases in which the functions $V$, $V'$, $V''$ etc. are nonlinear to the case considered here. Let $\pi$, $\chi$, $\rho$, $\sigma$ etc. denote approximate values of the unknowns $p$, $q$, $r$, $s$ etc. (which we readily obtain if from the $\mu$ equations $V=M$, $V'=M'$, $V''=M''$ etc. we at first use only $\nu$). In place of the unknowns we introduce new ones $p'$, $q'$, $r'$, $s'$ etc., putting $p=\pi+p'$, $q=\chi+q'$, $r=\rho+r'$, $s=\sigma+s'$ etc. The values of these new unknowns will clearly be so small that we may neglect their squares and products, so that the equations at once become linear. If, contrary to expectation, the completed calculation yields values of the unknowns $p'$, $q'$, $r'$, $s'$ etc. \SourceLeaf{254}so large that it seems unsafe to have neglected the squares and products, the difficulty can readily be remedied by repeating the same operation, taking, in place of $\pi$, $\chi$, $\rho$, $\sigma$ etc., the corrected values of $p$, $q$, $r$, $s$ etc.

\Needspace{6\baselineskip}
\begin{center}\hypertarget{en-native-254-article181}{}\pdfbookmark[2]{181.}{en-article-181}\textbf{181.}\end{center}
Thus whenever there is only one unknown $p$, and the values of the functions $ap+n$, $a'p+n'$, $a''p+n''$, etc. that serve to determine it have been found to be $=M$, $M'$, $M''$, etc., respectively, by observations of equal accuracy, the most probable value of $p$ will be
\[
=\frac{am+a'm'+a''m''+\text{etc.}}{aa+a'a'+a''a''+\text{etc.}}=A,
\]
where we write $m$, $m'$, $m''$, etc. for $M-n$, $M'-n'$, $M''-n''$, etc., respectively.

To estimate the degree of precision to be expected in this value, we shall suppose that the probability of an error $\Delta$ in the observations is expressed by $\frac{h}{\BareRoot{\pi}}e^{-hh\Delta\Delta}$. Hence the probability that the true value of $p$ is $=A+p'$ will be proportional to the function
\[
e^{-hh((ap-m)^2+(a'p-m')^2+(a''p-m''^2+\text{etc.})},
\]
when $p$ is replaced by $A+p'$. The exponent of this function can be reduced to the form $-hh(aa+a'a'+a''a''+\text{etc.})(pp-2pA+B)$, where $B$ is independent of $p$. The function itself will therefore be proportional to
\[
e^{-hh(aa+a'a'+a''a''+\text{etc.})p'p'}.
\]
It is thus clear that the value $A$ should be assigned the same degree of precision as if it had been found by a direct observation whose precision was to that of the original observations as $h\BareRoot{(aa+a'a'+a''a''+\text{etc.})}$ to $h$, or as $\BareRoot{(aa+a'a'+a''a''+\text{etc.})}$ to $1$.

\Needspace{6\baselineskip}
\begin{center}\hypertarget{en-native-254-article182}{}\pdfbookmark[2]{182.}{en-article-182}\textbf{182.}\end{center}
Before investigating what degree of precision to assign to the values of the unknowns when there are several of them, we must examine more closely the function $vv+v'v'+v''v''+\text{etc.}$, which we shall denote by $W$.

I. Let us set $\tfrac12\frac{\mathrm{d}W}{\mathrm{d}p}=p'
=\lambda+\alpha p+\beta q+\gamma r+\delta s+\text{etc.}$ and $W-\frac{p'p'}{\alpha}=W'$. \SourceLeaf{255}Then clearly $p'=P$, and since $\frac{\mathrm{d}W'}{\mathrm{d}p}=\frac{\mathrm{d}W}{\mathrm{d}p}
-\frac{2p'}{\alpha}\cdot\frac{\mathrm{d}p'}{\mathrm{d}p}=0$, the function $W'$ will be independent of $p$. The coefficient $\alpha=aa+a'a'+a''a''+\text{etc.}$ will clearly always be a positive quantity.

II. Similarly, we set $\tfrac12\cdot\frac{\mathrm{d}W'}{\mathrm{d}q}=q'
=\lambda'+\beta'q+\gamma'r+\delta's+\text{etc.}$ and $W'-\frac{q'q'}{\beta'}=W''$. We then have $q'=\tfrac12\cdot\frac{\mathrm{d}W}{\mathrm{d}q}
-\frac{p'}{\alpha}\cdot\frac{\mathrm{d}p'}{\mathrm{d}q}
=Q-\frac{\beta}{\alpha}\cdot p'$ and $\frac{\mathrm{d}W''}{\mathrm{d}q}=0$, so the function $W''$ will be independent of both $p$ and $q$. This would fail if it were possible to have $\beta'=0$. But clearly $W'$ is obtained from $vv+v'v'+v''v''+\text{etc.}$ by eliminating $p$ from $v$, $v'$, $v''$, etc. with the aid of the equation $p'=0$. Hence $\beta'$ will be the sum of the coefficients of $qq$ in $vv$, $v'v'$, $v''v''$, etc. after that elimination. The individual coefficients are themselves squares and can all vanish at once only in the case excluded above, where the unknowns remain undetermined. Thus $\beta'$ must be a positive quantity.

III. Setting in turn $\tfrac12\cdot\frac{dW''}{dr}=r'
=\lambda''+\gamma''r+\delta''s+\text{etc.}$ and $W''-\frac{r'r'}{\gamma''}=W'''$, we obtain $r'=R-\frac{\gamma}{\alpha}p'-\frac{\gamma'}{\beta'}q'$, and $W'''$ is independent of $p$, $q$, and $r$. We can also prove, as in II, that the coefficient $\gamma''$ must be positive. Indeed, it is easy to see that $\gamma''$ is the sum of the coefficients of $rr$ in $vv$, $v'v'$, $v''v''$, etc. after $p$ and $q$ have been eliminated with the aid of the equations $p'=0$, $q'=0$ from $v$, $v'$, $v''$, etc.

IV. Setting in the same way $\tfrac12\frac{dW'''}{ds}=s'
=\lambda'''+\delta'''s+\text{etc.}$ and $W^{\mathrm{IV}}=W'''-\frac{s's'}{\delta'''}$, we obtain $s'=S-\frac{\delta}{\alpha}p'-\frac{\delta'}{\beta'}q'-\frac{\delta''}{\gamma''}r'$. Then $W^{\mathrm{IV}}$ is independent of $p$, $q$, $r$, $s$, and $\delta'''$ is a positive quantity.

V. If there are further unknowns besides $p$, $q$, $r$, $s$, we can proceed in the same way and finally obtain
\[
W=\frac{1}{\alpha}p'p'+\frac{1}{\beta'}q'q'+\frac{1}{\gamma''}r'r'
+\frac{1}{\delta'''}s's'+\text{etc.}+\text{Const.},
\]
where all the coefficients $\alpha$, $\beta'$, $\gamma''$, $\delta'''$, etc. are positive quantities.

VI. Now the probability of a system of specified values for the quantities $p$, $q$, $r$, $s$, etc. is proportional\HistoricalNoteEight{Manuscript note:] \emph{Equal} [to the product] of the function[\quad\raisebox{.65ex}{.}
\[
e^{-hh\left(\frac{1}{\alpha}p'p'+\frac{1}{\beta'}q'q'+\frac{1}{\gamma''}r'r'+\frac{1}{\delta'''}s's'+\text{etc.}\right)}
\]
and the constant factor]
$\frac{h^\nu\BareRoot{(\alpha\beta'\gamma''\delta'''\ldots)}}{(\BareRoot{\pi})^\nu}e^{-hh\,\text{Const.}}$,
where Const. denotes the last, constant part of $W$.}
 to the function $e^{-hhW}$. Hence,
\SourceLeaf{256}if the value of $p$ is left undetermined, the probability of a system of specified values for the remaining quantities will be proportional to the integral $\int e^{-hhW}\mathrm{d}p$ taken from $p=-\infty$ to $p=+\infty$. By the theorem of the celebrated \textsc{Laplace}, this becomes
\[
=h^{-1}\alpha^{-\frac12}\pi^{\frac12}
e^{-hh\left(\frac{1}{\beta'}q'q'+\frac{1}{\gamma''}r'r'+\frac{1}{\delta'''}s's'+\text{etc.}\right)};
\]
so this probability will be proportional to the function $e^{-hhW'}$.
Similarly, if $q$ is also treated as undetermined, the probability of a system of specified values for $r$, $s$, etc. will be proportional to the integral $\int e^{-hhW'}\mathrm{d}q$ taken from $q=-\infty$ to $q=+\infty$, which becomes
\[
=h^{-1}{\beta'}^{-\frac12}\pi^{\frac12}
e^{-hh\left(\frac{1}{\gamma''}r'r'+\frac{1}{\delta'''}s's'+\text{etc.}\right)},
\]
so that it is proportional to the function $e^{-hhW''}$. In exactly the same way, if $r$ is also treated as undetermined, the probability of specified values for the remaining quantities $s$, etc. will be proportional to the function $e^{-hhW'''}$, and so on. Let us suppose that there are four unknowns, since the same conclusion will hold if there are more or fewer. The most probable value of $s$ will then be
$=-\frac{\lambda'''}{\delta'''}\mathpunct{\raisebox{.45ex}{,}}$
and the probability that this value differs from the true value by $\sigma$ will be proportional to the function $e^{-hh\delta'''\sigma\sigma}$. We conclude that the measure of the relative precision to be assigned to this determination is expressed by $\BareRoot{\delta'''}$ if we set the measure of precision to be assigned to the original observations $=1$.

\Needspace{6\baselineskip}
\begin{center}\hypertarget{en-native-256-article183}{}\pdfbookmark[2]{183.}{en-article-183}\textbf{183.}\end{center}
The method of the preceding article gives a convenient expression for the measure of precision only for the unknown assigned the last place in the elimination. To avoid this inconvenience, it will be useful to express the coefficient $\delta'''$ in another way. From the equations
\[
\begin{aligned}
P&=p'\\
Q&=q'+\frac{\beta}{\alpha}p'\\
R&=r'+\frac{\gamma'}{\beta'}q'+\frac{\gamma}{\alpha}p'\\
S&=s'+\frac{\delta''}{\gamma''}r'+\frac{\delta'}{\beta'}q'+\frac{\delta}{\alpha}p'
\end{aligned}
\]
it follows that $p'$, $q'$, $r'$, $s'$ can be expressed in terms of $P$, $Q$, $R$, $S$ as follows
\SourceLeaf{257}
\[
\begin{aligned}
p'&=P\\
q'&=Q+\mathfrak{A}P\\
r'&=R+\mathfrak{B}'Q+\mathfrak{A}'P\\
s'&=S+\mathfrak{C}''R+\mathfrak{B}''Q+\mathfrak{A}''P,
\end{aligned}
\]
where $\mathfrak{A}$, $\mathfrak{A}'$, $\mathfrak{B}'$, $\mathfrak{A}''$, $\mathfrak{B}''$, $\mathfrak{C}''$ are determinate quantities. Hence we shall have (restricting the number of unknowns to four)
\[
s=-\frac{\lambda'''}{\delta'''}+\frac{\mathfrak{A}''}{\delta'''}P
+\frac{\mathfrak{B}''}{\delta'''}Q+\frac{\mathfrak{C}''}{\delta'''}R
+\frac{1}{\delta'''}S.
\]
We draw the following conclusion. The most probable values of the unknowns $p$, $q$, $r$, $s$, etc. are to be derived by elimination from the equations $P=0$, $Q=0$, $R=0$, $S=0$, etc. If we regard $P$, $Q$, $R$, $S$, etc. for the moment as undetermined, the same elimination procedure will clearly express the unknowns in linear form in terms of $P$, $Q$, $R$, $S$, etc., giving
\[
\begin{gathered}
\begin{aligned}
p&=L+AP+BQ+CR+DS+\text{etc.}\\
q&=L'+A'P+B'Q+C'R+D'S+\text{etc.}\\
r&=L''+A''P+B''Q+C''R+D''S+\text{etc.}\\
s&=L'''+A'''P+B'''Q+C'''R+D'''S+\text{etc.}
\end{aligned}\\
\text{etc.}
\end{gathered}
\]
Once this is done, the most probable values of $p$, $q$, $r$, $s$, etc. will clearly be $L$, $L'$, $L''$, $L'''$, etc., respectively. The measures of precision to be assigned to these determinations will be expressed respectively by
$\BareRoot{\dfrac{1}{A}}\mathpunct{\raisebox{.45ex}{,}}$
$\BareRoot{\dfrac{1}{B'}}\mathpunct{\raisebox{.45ex}{,}}$
$\BareRoot{\dfrac{1}{C''}}\mathpunct{\raisebox{.45ex}{,}}$
$\BareRoot{\dfrac{1}{D'''}}$, etc., with the precision of the original observations set $=1$. What we have already proved about the determination of the unknown $s$ (for which $\dfrac{1}{\delta'''}$ corresponds to $D'''$) can be extended to all the others simply by permuting the unknowns.%
\HistoricalUnmarkedNote{[Manuscript note:] If the degrees of precision of the quantities $a$, $b$, $c$, etc. are $\alpha$, $\beta$, $\gamma$, etc., the degree of precision of the quantity $x=a+b+c+\text{etc.}$ will be $\dfrac{1}{\BareRoot{\left(\dfrac{1}{\alpha\alpha}+\dfrac{1}{\beta\beta}+\dfrac{1}{\gamma\gamma}+\text{etc.}\right)}}\mathpunct{\cdot}$}

\Needspace{6\baselineskip}
\begin{center}\hypertarget{en-native-257-article184}{}\pdfbookmark[2]{184.}{en-article-184}\textbf{184.}\end{center}
To illustrate the preceding investigations by an example, suppose that observations presumed to have equal precision have yielded
\[
\begin{aligned}
p-q+2r&=3\\
3p+2q-5r&=5\\
4p+q+4r&=21,
\end{aligned}
\]
\SourceLeaf{258}and that a fourth observation, to which only half that precision is to be assigned, has yielded
\[
-2p+6q+6r=28.
\]
We shall therefore replace the last equation by
\[
-p+3q+3r=14
\]
and suppose that it came from an observation of the same precision as the preceding ones. This gives
\[
\begin{aligned}
P&=27p+6q-88\\
Q&=6p+15q+r-70\\
R&=q+54r-107,
\end{aligned}
\]
and hence by elimination
\[
\begin{aligned}
19899p&=49154+809P-324Q+6R\\
737q&=2617-12P+54Q-R\\
6633r&=12707+2P-9Q+123R.
\end{aligned}
\]
Thus the most probable values of the unknowns will be
\[
\begin{aligned}
p&=2{,}470\\
q&=3{,}551\\
r&=1{,}916,
\end{aligned}
\]
and the relative precision to be assigned to these determinations, with the precision of the original observations set $=1$, will be
\[
\begin{aligned}
\text{for }p\quad .\,.\,.\,.\quad &\BareRoot{\frac{19899}{809}}=4{,}96\\[4pt]
\text{for }q\quad .\,.\,.\,.\quad &\BareRoot{\frac{737}{54}}=3{,}69\\[4pt]
\text{for }r\quad .\,.\,.\,.\quad &\BareRoot{\frac{2211}{41}}=7{,}34.
\end{aligned}
\]

\Needspace{6\baselineskip}
\begin{center}\hypertarget{en-native-258-article185}{}\pdfbookmark[2]{185.}{en-article-185}\textbf{185.}\end{center}
The subject we have dealt with so far could give rise to several elegant analytical investigations. We shall refrain from dwelling on them here for fear of being drawn too far from our purpose. For the same reason we must reserve for another occasion an account of the techniques by which the numerical calculation can be reduced to a more efficient algorithm. We may add one observation here. Whenever the number of \SourceLeaf{259}given functions or equations is considerable, the calculation becomes somewhat more troublesome, chiefly because the coefficients by which the original equations must be multiplied to obtain $P$, $Q$, $R$, $S$, etc. usually involve unwieldy decimal fractions. If in this case it does not seem worthwhile to carry out these multiplications as accurately as possible with the aid of logarithmic tables, in most cases it will suffice to replace these multipliers by others that are more convenient for calculation and differ little from them. This latitude can produce appreciable errors only when the measure of precision in the determination of the unknowns turns out to be much smaller than the precision of the original observations.

\Needspace{6\baselineskip}
\begin{center}\hypertarget{en-native-259-article186}{}\pdfbookmark[2]{186.}{en-article-186}\textbf{186.}\end{center}
Moreover, the principle that the squares of the differences between the observed and calculated quantities should yield the smallest possible sum can also be considered in the following way, independently of the calculus of probability.

Whenever the number of unknowns equals the number of independent observed quantities, we can determine the unknowns so as to satisfy the observations exactly. But when the former number is smaller than the latter, absolutely exact agreement cannot be obtained insofar as the observations lack absolute precision. In this case we must therefore strive for the best possible agreement, or to make the differences as small as possible. There is, however, something inherently vague about this notion. A system of values for the unknowns that makes \emph{all} the respective differences smaller than another is undoubtedly to be preferred to it. Even so, the choice between two systems, one of which gives better agreement for some observations and the other for others, is in a sense left to our discretion. Clearly, innumerable different principles can be proposed that satisfy the former condition. Denote the differences between observation and calculation by $\Delta$, $\Delta'$, $\Delta''$, etc. The former condition is satisfied when $\Delta\Delta+\Delta'\Delta'+\Delta''\Delta''+\text{etc.}$ is a minimum (which is our principle). It is also satisfied when $\Delta^4+\Delta'^4+\Delta''^4+\text{etc.}$ or $\Delta^6+\Delta'^6+\Delta''^6+\text{etc.}$ or, more generally, the sum of powers with any even exponent attains a minimum. Of all these principles, however, ours is the simplest, since the others would lead us to extremely complicated calculations. Moreover, our principle, which we have used since 1795, has recently also been put forward by the distinguished \textsc{Legendre} in his work \emph{Nouvelles méthodes pour la
\SourceLeaf{260}détermination des orbites des comètes, Paris} 1806. Several other properties of this principle are set out there, which we omit here for brevity.

If we adopted a power with an infinitely large even exponent, we would be led to the system in which the largest differences are made as small as possible.

To solve linear equations whose number exceeds the number of unknown quantities, the celebrated \textsc{Laplace} uses another principle that the distinguished \textsc{Boscovich} had already proposed, whereby the differences themselves, all taken with positive sign, are to yield the smallest sum. It is easy to show that a system of values for the unknowns derived from this principle alone must necessarily\footnote{Except in special cases where the solution remains in some measure undetermined.} satisfy exactly as many of the given equations as there are unknowns. The remaining equations thus enter into consideration only insofar as they \emph{help decide the choice}. Thus if, for example, the equation $V=M$ is among those that are not satisfied, the system of values found by that principle would remain unchanged even if, instead of $M$, any other value $N$ had been observed, provided only that, with $n$ denoting the calculated value, the differences $M-n$ and $N-n$ have the same sign. The celebrated \textsc{Laplace}, however, modifies this principle somewhat by adding a new condition. He requires that the sum of the differences themselves, with their signs unaltered, should become $=0$. As a result, the number of equations exactly satisfied becomes one less than the number of unknown quantities. Even so, our previous observation still holds, provided there are at least two unknowns.

\Needspace{6\baselineskip}
\begin{center}\hypertarget{en-native-260-article187}{}\pdfbookmark[2]{187.}{en-article-187}\textbf{187.}\end{center}
We return from these general investigations to the particular problem for
which we undertook them. Before we can determine an orbit as accurately
as possible from more observations than are strictly necessary, we must
already have an approximate determination that agrees fairly closely with
all the given observations. The quantities sought in the problem are the
corrections still to be applied to these approximate elements to obtain the
closest possible agreement. Since we may suppose that these corrections
will be so \SourceLeaf{261}small that their squares and products may be
neglected, the resulting changes in the calculated geocentric positions of
the celestial body can be found using the differential formulas given in
Section II of Book One. The positions calculated from the corrected elements
we seek will therefore be expressed as linear functions of the corrections
to the elements. Comparing them with the observed positions according to
the principles set out above will yield the most probable values. These
operations are so simple that they need no further illustration. It is clear
that any number of observations may be used, however far apart they are.
--- The same method may also be used to correct the \emph{parabolic} orbits of
comets when a longer series of observations is available and the closest
possible agreement is required.

\Needspace{6\baselineskip}
\begin{center}\hypertarget{en-native-261-article188}{}\pdfbookmark[2]{188.}{en-article-188}\textbf{188.}\end{center}
The preceding method is chiefly suited to cases where the highest precision
is desired. Very often, however, one may readily give up a little precision
if this considerably shortens the calculation, especially when the observations
do not yet cover a long interval and one is therefore not yet aiming at what
might be called a definitive determination of the orbit. In such cases the
following method can be used to considerable advantage.

From the full set of observations, select two complete positions $L$ and $L'$
and calculate the distances of the celestial body from the Earth at the
corresponding times from the approximate elements. Then form three hypotheses
for these distances. Retain the calculated values in the first, change the
first distance in the second hypothesis, and change the second distance in
the third. Each change may be chosen at will in proportion to the uncertainty
presumed to remain in the corresponding distance. Under the three hypotheses
shown in the following table,
\begin{center}
\begingroup
\setlength{\tabcolsep}{4pt}
\GaussNewcommand{\arraystretch}{1.3}
\begin{tabular}{|l|c|c|c|}
\hline
 & Hyp. I & Hyp. II & Hyp. III\\
\hline
Distance\footnotemark\ corresponding to the first position & $D$ & $D+\delta$ & $D$\\
Distance corresponding to the second position & $D'$ & $D'$ & $D'+\delta'$\\
\hline
\end{tabular}
\endgroup
\end{center}
\footnotetext{It is even more convenient to use the logarithms of the curtate distances in place of the distances themselves.}
\noindent\SourceLeaf{262}calculate three sets of elements from the two
positions $L,L'$ by the methods explained in Book One. Then calculate from
each set the geocentric positions of the celestial body corresponding to the
times of all the remaining observations. Denote them as follows, with each
longitude and latitude, or right ascension and declination, denoted separately.
\begin{center}
\begin{tabular}{@{}l@{\quad}l@{\quad}l@{\quad}l@{\quad}l@{}}
\makebox[12.8em][l]{in the first set\hfill .\,.\,.\,.\,.\,.} & $M$, & $M'$, & $M''$ & etc.\\[.3em]
\makebox[12.8em][l]{in the second set\hfill .\,.\,.\,.\,.} & $M+a$, & $M'+a'$, & $M''+a''$ & etc.\\[.3em]
\makebox[12.8em][l]{in the third set\hfill .\,.\,.\,.\,.\,.\,.} & $M+\beta$, & $M'+\beta'$, & $M''+\beta''$ & etc.
\end{tabular}
\end{center}
\noindent Further, let the corresponding observed positions be
\begin{center}
\begin{tabular}{@{}l@{\quad}l@{\quad}l@{\quad}l@{\quad}l@{}}
\makebox[12.8em][l]{observed positions\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $N$, & $N'$, & $N''$ & etc.
\end{tabular}
\end{center}

Now, insofar as small changes in the distances $D,D'$ produce proportional
changes in the individual elements and in the geocentric positions calculated
from them, we may assume that the geocentric positions calculated from a
fourth set of elements based on the distances $D+x\delta,D'+y\delta'$ from
the Earth will be $M+ax+\beta y,M'+a'x+\beta'y,M''+a''x+\beta''y$ etc.,
respectively. Following the preceding investigations, determine $x,y$ so
that these quantities agree as closely as possible with the corresponding
$N,N',N''$ etc., taking into account the relative precision of the observations.
The corrected set of elements itself can be derived in the same way from
$L,L'$ and the distances $D+x\delta,D'+y\delta'$, or by simple interpolation
from the first three sets of elements according to the known rules.

\Needspace{6\baselineskip}
\begin{center}\hypertarget{en-native-262-article189}{}\pdfbookmark[2]{189.}{en-article-189}\textbf{189.}\end{center}
This method differs from the preceding one only in that it fits two geocentric
positions exactly and the remaining positions as closely as possible. The
other method gives no observation preference over the others and distributes
the errors among them all as far as possible\rlap{\raisebox{1.4ex}{\rule{.6em}{.35pt}}}.
The method of the preceding article is therefore inferior to the earlier one
only insofar as the errors in the remaining positions can be appreciably
reduced by allowing the positions $L,L'$ to take on some of the error.
Usually, however, a suitable choice of observations $L,L'$ can easily keep
this difference from becoming important. Care must \SourceLeaf{263}be taken to
choose observations for $L,L'$ that are both exceptionally precise and such
that the elements derived from them and the distances are not unduly affected
by small changes in the geocentric positions themselves. It would therefore
be unwise to choose observations separated by a short interval of time or
observations corresponding to heliocentric positions that are nearly opposite
or nearly coincident.
\begin{center}\rule{3cm}{.4pt}\end{center}

\clearpage
\SourceLeaf{264}
\begin{center}
{\large SECTION IV.}\par\medskip
\pdfbookmark[1]{On determining orbits while taking perturbations into account.}{en-liber-ii-sectio-iv}
\textit{On determining orbits while taking perturbations into account.}
\end{center}
\Needspace{6\baselineskip}
\begin{center}\hypertarget{en-native-264-article190}{}\pdfbookmark[2]{190.}{en-article-190}\textbf{190.}\end{center}
The perturbations that the motions of planets undergo through the action of
the other planets are so small and slow that they become perceptible only
after a longer interval. Over a shorter time --- or even over one or more
complete revolutions, depending on the circumstances --- the motion will
differ so little from motion along a perfect ellipse traced exactly according
to \textsc{Kepler}'s laws that the observations cannot reveal the deviation.
As long as this is the case, it would hardly be worth calculating the
perturbations prematurely. It suffices to fit a conic section, an osculating
one as it were, to the observations. Once the planet has been accurately
observed for a longer time, however, the effect of the perturbations will
eventually become apparent to such an extent that purely elliptic motion
can no longer reconcile all the observations exactly. Complete and lasting
agreement can then be obtained only by duly combining the perturbations
with the elliptic motion.

Determining the elliptic elements that must be combined with the perturbations
to represent the observations accurately presupposes knowledge of those
perturbations. Conversely, an accurate theory of perturbations requires
that the elements already be known approximately. The nature of the problem
precludes a perfectly accurate solution of this difficult task at the first
attempt. The highest degree of precision in the perturbations and the elements
can be reached only by repeatedly correcting them in turn. The first theory
of perturbations will therefore be based on the purely elliptic
\SourceLeaf{265}elements fitted approximately to the observations. We then
seek a new orbit that, when combined with these perturbations, fits the
observations as closely as possible. If it differs considerably from the
previous orbit, the perturbations must be worked out again on this basis.
These alternating corrections are repeated until the observations, the
elements, and the perturbations agree as closely as possible.

\Needspace{6\baselineskip}
\begin{center}\hypertarget{en-native-265-article191}{}\pdfbookmark[2]{191.}{en-article-191}\textbf{191.}\end{center}
Developing the theory of perturbations from given elements falls outside
our purpose. Here we need only show how to correct an approximate orbit so
that, when combined with given perturbations, it fits the observations as
closely as possible. The simplest way to do so is by a method analogous to
those we explained in Arts.~124, 165, 188. For the times of all the observations
we intend to use for this purpose, which may number three, four, or more
as the circumstances require, calculate the numerical values of the
perturbations from their equations, for the longitudes in the orbit, the
radius vectors, and the heliocentric latitudes. Take the arguments for this
calculation from the approximate elliptic elements on which the theory of
perturbations was based. Then select two of the observations and calculate
the distances from the Earth for them from the same approximate elements.
These distances form the first hypothesis. The second and third hypotheses
are formed by slightly changing the distances. Under each hypothesis,
determine the heliocentric positions and the distances from the Sun from
the two geocentric positions. Once the perturbations have been removed from
the latitudes, use the heliocentric positions to derive the longitude of the
ascending node, the inclination of the orbit, and the longitudes in the orbit.
In this calculation the method of Art.~110 requires some modification if
it seems worthwhile to take account of the secular variation of the
longitude of the node and of the inclination. Let $\beta,\beta'$ denote
the heliocentric latitudes with the periodic perturbations removed,
$\lambda,\lambda'$ the heliocentric longitudes, $\AscendingNode,\AscendingNode+\Delta$
the longitudes of the ascending node, and $i,i+\delta$ the inclinations of
the orbit. It is convenient to write the equations in the following form.
\[
\begin{gathered}
\mathrm{tang}\,\beta=\mathrm{tang}\,i\sin(\lambda-\AscendingNode)\\
\frac{\mathrm{tang}\,i}{\mathpunct{.}\mathrm{tang}(i+\delta)}\mathrm{tang}\,\beta'
=\mathrm{tang}\,i\sin(\lambda'-\Delta-\AscendingNode).
\end{gathered}
\]
\SourceLeaf{266}Here the value of $\frac{\mathrm{tang}\,i}{\mathrm{tang}(i+\delta)}$
is obtained to all the precision required by substituting an approximate
value for $i$. Then $i$ and $\AscendingNode$ can be found by the usual methods.

Next subtract the sums of the perturbations from the two longitudes in
the orbit and from the two radius vectors to obtain the purely elliptic
values. The effect of the secular variations in the position of perihelion
and in the eccentricity on the longitude in the orbit and the radius vector
is to be determined by the differential formulas of Section~I of Book One.
It must be included with the periodic perturbations at once if the
observations are far enough apart for this effect to be worth taking into
account. From these corrected longitudes in the orbit and radius vectors,
together with the corresponding times, determine the remaining elements.
Finally, calculate the geocentric positions for all the remaining
observations from these elements. Compare them with the observed positions
in the manner explained in Art.~188 to find the set of distances that yields
elements fitting all the remaining observations as closely as possible.

\Needspace{6\baselineskip}
\begin{center}\hypertarget{en-native-266-article192}{}\pdfbookmark[2]{192.}{en-article-192}\textbf{192.}\end{center}
The method explained in the preceding article is chiefly suited to the
\emph{first} determination of an orbit that includes perturbations. As soon
as both the mean elliptic elements and the equations of the perturbations
are already known approximately, the most accurate determination, with
the aid of as many observations as possible, is most conveniently carried
out by the method of Art. 187, which needs no special explanation here.
If there are enough observations of the highest quality and they cover a
long interval of time, this method can in many cases also serve to determine
more accurately the masses of the perturbing planets, at least the larger
ones. If the mass assumed for a perturbing planet in calculating the
perturbations still seems insufficiently certain, introduce a further
unknown $\mu$ in addition to the six unknowns depending on the corrections
to the elements. Take the ratio of the corrected mass to the assumed mass
to be $1+\mu$ to $1$. We may then assume that the perturbations themselves
change in the same ratio. This evidently gives rise in each calculated
position to a new linear term that contains $\mu$ and can be worked out
without difficulty. Comparing the calculated positions with the observed
positions according to the \SourceLeaf{267}principles set out above will yield
the correction $\mu$ along with the corrections to the elements. Indeed, the
masses of \emph{several} planets can be determined more accurately in this
way, provided that they exert sufficiently large perturbations.
There is no doubt that the motions of the new planets, especially Pallas
and Juno, which undergo such large perturbations from Jupiter, will in a
few decades yield a highly accurate determination of Jupiter's mass by this
method. It may even be possible someday to determine the mass of one or
another of these new planets from the perturbations it exerts on
the others.
\begin{center}\rule{3cm}{.4pt}\end{center}

\clearpage
\SourceLeaf{269}\pdfbookmark[0]{Tables}{en-tabulae}\hypertarget{en-tabulae}{}\zlabel{en-tabulae}
\thispagestyle{empty}
\vspace*{2.5in}
\begin{center}{\Large T A B L E S.}\end{center}
\clearpage
\SourceLeaf{270}
\begingroup
\centering
\fontsize{9}{9}\selectfont
\setlength{\tabcolsep}{6pt}
\GaussNewcommand{\arraystretch}{1}
\setlength{\parskip}{0pt}
\textbf{TABLE I.}\quad (see Arts. 42, 45).
\par\vspace{7pt}
\par
\endgroup
\HistoricalUnmarkedNote{[Manuscript note:] Approximately, we have \(y=\dfrac{1}{(1-\frac{4}{3}h)^{\frac{5}{6}}}\mathpunct{\cdot}\)}
\clearpage
\SourceLeaf{277}
\begingroup
\centering
\fontsize{9}{9}\selectfont
\setlength{\tabcolsep}{8pt}
\GaussNewcommand{\arraystretch}{1}
\setlength{\parskip}{0pt}
\textbf{TABLE II.}
\par\vspace{7pt}
%
\par
\endgroup

\clearpage
\phantomsection\pdfbookmark[0]{Remarks}{en-bemerkungen}\hypertarget{en-bemerkungen}{}\zlabel{en-bemerkungen}
\SourceLeaf{287}
\begin{center}\large REMARKS.\end{center}
In the foregoing reprint of the Theoria motus, particular care has been taken to correct
all typographical errors and other inaccuracies. In addition to those already generally
known, many newly discovered ones have been taken into account. The numerical examples
were recalculated, which also revealed a considerable number of places that needed
correction. Very often the numerical values obtained using modern logarithm tables
differed by one or two units in the last place. In most cases this is probably because
the older tables used to calculate these examples gave no decimal places in their
tables of proportional parts (cf. the discussion in Art. 31). In some cases these small
discrepancies lead to larger differences as the calculation proceeds. For example, on
page 35 the quantity $N$ was found to be 0,012\,9939, only one unit in the seventh
decimal place less than the value given by \textsc{Gauss}. Since \textsc{Gauss} also
gives the corresponding logarithm to seven places, however, the difference here is
33 units in the last place (namely $\log N = 8{,}113\,7396$), and the final result is
$t = 13{,}91438$ instead of $13{,}91448$. Similarly, the last digits in the example on
the right-hand side of page 36 and elsewhere are uncertain. Since these differences
fall within the limits of precision of the calculation, no changes were made in such
cases. The same applies to all other insignificant differences found in the last
decimal places.

The places where a correction was made are listed below. Corrections already noted in
the German edition (»Theorie der Bewegung der Himmelskörper etc.«, by C.\,F.
\textsc{Gauss}, translated into German by C. \textsc{Haase}, Hannover 1865), as well as
changes in the spelling and grammar of the text alone, are generally omitted to keep
the list from becoming excessively long. The typographical errors in the tables,
however, have all been listed. An appended G. means that \textsc{Gauss} himself pointed
out the error in question.

\begingroup
\GaussNewcommand{\BM}[2]{\raisebox{0pt}[\dimexpr\height+1.25pt\relax]{\parbox[c]{#1}{\centering\strut #2\strut}}}
\GaussNewcommand{\BN}[1]{\raisebox{0pt}[\dimexpr\height+1.25pt\relax]{\parbox[c]{90pt}{\raggedright\strut #1\strut}}}
\GaussNewcommand{\BS}[1]{

\end{landscape}

\begin{landscape}
A number of other inaccuracies were left uncorrected because correcting them would have required changes to all the figures that followed. In such cases only the subsequent calculation was checked for correctness using the uncorrected values. The relevant places are listed below.

\fontsize{10}{12.5}\selectfont
%
\end{landscape}\endgroup

\hypertarget{en-native-291-remarks}{}\pdfbookmark[1]{Remarks on individual passages}{en-bemerkungen-remarks}
For page 45, line 1, there is a note by \textsc{Gauss} in his own copy saying that
$\omega'$ should stand there in place of $\omega$. However, $\omega$ is correct if
only the second term in equation XI, Art. 22, is calculated using hyperbolic logarithms
and the first ($e\operatorname{tang} F$) is calculated using Briggsian logarithms.
If \textls[150]{both} terms are calculated using hyperbolic logarithms, $\omega'$ must
be used and $\lambda$ must then be dropped from the denominator.

The following particular points should be noted about the numerical examples. Besides
Art. 150---155, the figures in Art. 10, 13, 14, 51, 63---65, 69, 77, 87\,I, 97\,I and
the calculation of the Sun's position in Art. 73 concern the planet \textls[150]{Juno}.
Besides Art. 156---157, Art. 56 and 58 and the calculation of the Sun's position in
Art. 70 concern the planet \textls[150]{Pallas}. Besides Art. 159, Art. 87\,II and 97\,II
concern the planet \textls[150]{Ceres}. The examples in Art. 38, 43, 97\,III also go
together for an ellipse of large eccentricity, and those in Art. 23, 24, 26, 46, 105
for a hyperbola.

On Art. 150---155. \textsc{Maskelyne} communicated the observations of Juno in a letter
to \textsc{Gauss} of 8 May 1805. \textsc{Gauss} took the positions of the Sun, the
nutation, and the obliquity of the ecliptic from \textsc{Zach}'s solar tables. A
detailed check of these values (page 195, lines 8---10) was dispensed with, as their
exact accuracy is immaterial to working through the examples and they could not have
been changed in view of the subsequent calculation. On page 195, line 8, however,
$53''{,}72$ was changed to $53''{,}71$ in the first position of the Sun to bring what
follows into agreement with it. The values of the constants that \textsc{Gauss} used
to reduce the observations are given below.
\[
\begin{aligned}
\text{Precession}&=50''{,}11\\
\text{Aberration}&=20''{,}00\\
\text{Paris-Greenwich longitude difference}&=9^{\mathrm m}20^{\mathrm s}{,}8.
\end{aligned}
\]

Some values of the elements (page 204) differed slightly when the calculation was
checked. The limit of precision with which they can be determined depends on how
precisely the quantity $x = \sin\tfrac12 g^2$ is known. Under the first hypothesis,
the \SourceLeaf{292}check gave
\[
\tfrac12 g = 1^0 34' 10''{,}046 \qquad x = 0{,}000\,7501\,446
\]
and from this the following values were obtained.
\[
\begin{aligned}
\text{Epoch} &= 42^0 12' 39''{,}89 \\
\text{Mean motion} &= 823''{,}4987 \\
\text{Perihelion} &= 52^0 41' 13''{,}24 \\
\varphi &= 14\ 24\ 28{,}58 \\
\text{Logarithm of the semimajor axis} &= 0{,}422\,8958 \\
\text{Ascending node} &= 171^0 5' 48''{,}84 \\
\text{Inclination} &= 13^0 2' 37''{,}50.
\end{aligned}
\]

The values given by \textsc{Gauss} seem to be based on the assumption
\[
\tfrac12 g = 1^0 34' 10''{,}056 \qquad x = 0{,}000\,7501\,474
\]
The differences thus fall below the attainable limit of precision. Under the second
hypothesis they were found to be even smaller. Under the third, \textsc{Gauss}'s
values were obtained exactly, except at the places noted in the list of errors.

On Art. 156---157. The declination of the third observation of Pallas is given in
\textsc{Zach}'s Monatlicher Correspondenz, at the place already cited, as
$-28^0 38' 8''{,}3$. The positions of the Sun on page 205, lines 5---7 from the bottom,
were left unchecked. \textsc{Gauss} presumably calculated the nutation using his own
tables, specifically the manuscript tables entered in a notebook (B\,b). Those tables
were preparatory work for the ones printed in the Monatlichen Correspondenz (see
Vol. VI, page 123) and differ from the printed ones only in the values of the constants.
The nutation was found to be correct except for the third value ($13''{,}68$ instead
of $12''{,}20$), and the aberration, calculated with the constant $20''{,}00$, except
for the third and fourth values ($21''{,}51$ and $1''{,}63$ instead of $23''{,}68$ and
$1''{,}31$). \textsc{Gauss} calculated the precession using the values $m = 45''{,}93$,
$n = 20''{,}02$. Here the third position differs ($2''{,}55$ instead of $2''{,}25$).
These differences could only partly be taken into account in the reprint (see the
list of errors).

Some of the elements on page 211 were also found to differ slightly, within the limits
of precision of the calculation as a whole. One example is the perihelion from the node,
$323^0 44' 56''{,}64$.

On Art. 159. The observation time for the first position of Ceres is given as
$13^{\mathrm h} 8^{\mathrm m} 47^{\mathrm s}$ in \textsc{Olbers}'s letter to \textsc{Gauss}
of 8 September 1805. The reduction is based on the differences in longitude Bremen-Paris
$= 25^{\mathrm m} 51^{\mathrm s}$, Göttingen-Paris $= 30^{\mathrm m} 21^{\mathrm s}$, and
Lilienthal-Paris $= 26^{\mathrm m} 14^{\mathrm s}$ given in \textsc{Zach}, Tabulae motuum
Solis, Supplementum, Gotha 1804. On page 213 the values for the obliquity of the ecliptic,
precession, and nutation in lines 8---11 and the positions of the Sun in lines 9 and 8
from the bottom were left unchecked. On page 214, more substantial inaccuracies were
found in the figures for hypothesis II, and only some of them could be corrected. The
values of $\omega+\sigma$, $\log Qc\sin\omega$, and $z$ were corrected. The value of $r'$
that follows then comes out as given by \textsc{Gauss}, so it was probably calculated
using the correct value of $z$ that has been put in. From here onward, however, the
calculation was correctly carried through using the incorrect value from the old edition
($z = 7^0 2' 32''{,}870$). On page 215 the calculation is correct as far as
$\log r' = 0{,}413\,2817$. From here, however, \textsc{Gauss} seems to have used the
incorrect values $\log\dfrac{n'r'}{n} = 0{,}662\,0412$ (instead of $0{,}662\,0380$) and
$\log\dfrac{n'r'}{n''} = 0{,}636\,4081$ (instead of $0{,}636\,4049$). The subsequent
calculation correctly follows from those values. When recalculated, the values for
the true anomalies, the angle $\varphi$, and the semimajor axis on page 215, lines
11, 10, 5, 4 from the bottom, also differed slightly, both with the
\SourceLeaf{293}
value $x = 0{,}065\,29078$ given in Art. 97 of the old edition and with the corrected
value $x = 0{,}065\,29076$. The values given by \textsc{Gauss} would correspond to
$g = 29^0 36' 31''{,}975$ ($x = 0{,}065\,290798$).

On Art. 171. For the first observation of \textls[150]{Vesta}, \textsc{Olbers} gives
the right ascension as $183^0 52' 37''$ in his letter to \textsc{Gauss} of 5 April 1807.
On page 231, the positions of the Sun in lines 12---15 and the derivation of the
figures in lines 9---6 from the bottom from the observations were left unchecked.
On page 235, the values of the elements appear to have been calculated with
$g = 23^0 34' 22''{,}34$ ($x = 0{,}041\,7240$). The figures on page 235, lines 7 to 2
from the bottom, were also left unchecked.

All the handwritten remarks that \textsc{Gauss} entered in his own copy of the
Theoria motus have been inserted as footnotes on pages 20, 30, 52, 53, 56, 65, 66,
80, 117---118, 120, 144, 145, 183, 226, 242, 249, 251, 270. In the note on page 118,
last line, $\dfrac{17420}{729}$ was corrected to $\dfrac{15420}{729} =
\dfrac{5120}{243}$, and on page 185, line 7 from the bottom,
$-3 \pm \BareRoot{(9-16\operatorname{cotang} A^2)}$ was corrected to
$-3\operatorname{cotang} A \pm \BareRoot{(9\operatorname{cotang} A^2-16)}$.
Expanding the expression in the footnote on p. 270 gives
$y = 1 + \dfrac{10}{9}h + \dfrac{110}{81}hh + \cdots$. A sign error was therefore
probably made (cf. p. 118), and a possible intended reading is
$y = \left(1+\dfrac{32}{9}h\right)^{\frac{5}{16}}$. For page 144, compare the remarks
on \textsc{Ivory}'s method for determining cometary orbits in \textsc{Gauss}'s letter
to \textsc{Olbers} of 31 December 1814.

The following further points may be noted.

On Art. 32\,IV. The maximum error in the true anomaly occurs at the value of $v$
determined by the equation
\begin{center}
$\cos v + e\cos 2v = 0$\quad or\quad \mbox{$\cos v = \dfrac1e\left\{ -\tfrac14 + \BareRoot{\left(\tfrac1{16}+\tfrac12 ee\right)}\right\}$}
.
\end{center}
For all the values of $e$ given on page 43, $v$ is approximately $60^0$.

On Art. 32\,VII. In the hyperbolic case, the maximum error in $F$ occurs when
$\cos F + \tfrac13\sin 2F - e\cos 2F = 0$. The values of $F$ corresponding to the
table on page 44 are given below.

\begin{center}
\begin{tabular}{c|c}
$e$ & $F$ \\
\hline
$1{,}3$ & $14^0 46'$ \\
$1{,}2$ & $11\ 16$ \\
$1{,}1$ & $6\ 41$ \\
$1{,}05$ & $3\ 44$ \\
$1{,}01$ & $0\ 50$ \\
$1{,}001$ & $0\ 5$ \\
\end{tabular}
\end{center}

On Art. 36. The maximum error in the elliptical case occurs when $1-2ee+e\cos E = 0$,
and in the hyperbolic case when $ee(1+6\sin F)+e(\cos F-3\operatorname{tang} F) = 2+3\sin F$.
Thus the values of $e$ corresponding to the tables on page 48 are given below.

\begin{center}
\begin{minipage}[t]{.42\linewidth}\centering
Ellipse\par\smallskip
\begin{tabular}{c|c}
$E$ & $e$ \\
\hline
$10^0$ & $0{,}99494$ \\
$20$ & $0{,}98003$ \\
$30$ & $0{,}95602$ \\
$40$ & $0{,}92409$ \\
$50$ & $0{,}88583$ \\
$60$ & $0{,}83534$ \\
\end{tabular}
\end{minipage}\hfill
\begin{minipage}[t]{.42\linewidth}\centering
Hyperbola\par\smallskip
\begin{tabular}{c|c}
$F$ & $e$ \\
\hline
$10^0$ & $1{,}00508$ \\
$20$ & $1{,}02094$ \\
$30$ & $1{,}04993$ \\
$40$ & $1{,}09754$ \\
$50$ & $1{,}17671$ \\
$60$ & $1{,}32007$ \\
$70$ & $1{,}63435$ \\
\end{tabular}
\end{minipage}
\end{center}
\SourceLeaf{294}
\textsc{Gauss}'s preparatory work for the Theoria motus is found chiefly in the notebooks
designated B\,b, B\,c, B\,d, and the tables in notebook B\,b, pp. 30, 31, 35. For the
composition of the manuscript and the preparations for printing, see the correspondence
with \textsc{Olbers} (W. \textsc{Olbers}, sein Leben und seine Werke, edited by C.
\textsc{Schilling}, Vol. II).

\begin{flushright}
\textsc{Brendel}.
\end{flushright}

\begin{center}
\rule{0.3\linewidth}{0.4pt}
\end{center}

\clearpage
\thispagestyle{empty}
\SourceLeaf{295}\pdfbookmark[0]{Additions to the Theoria motus}{en-zusaetze-title}\hypertarget{en-zusaetze-title}{}\zlabel{en-zusaetze-title}
\vspace*{1.6in}
\begin{center}
{\LARGE ADDITIONS\par}
\bigskip
{\large TO THE\par}
\bigskip
{\large THEORIA MOTUS CORPORUM COELESTIUM\par}
\bigskip
{\large AND\par}
\bigskip
{\Large OTHER SUPPLEMENTS\par}
\medskip
{\large ON ELLIPTIC MOTION.\par}
\end{center}
\clearpage
\SourceLeaf{297}\pdfbookmark[0]{Posthumous papers and publications}{en-nachlass-veroeffentlichungen}\hypertarget{en-nachlass-veroeffentlichungen}{}\zlabel{en-nachlass-veroeffentlichungen}
\begin{center}
{\large POSTHUMOUS PAPERS AND PUBLICATIONS.\par}
\bigskip
\pdfbookmark[1]{1. On Art. 7.}{en-zusatz-001}[1. On Art. 7.]
\medskip

Approximate formulas for the maximum equation of centre.
\end{center}
\[
e=\sin\varphi
\]
\[
\begin{aligned}
\mathrm{I.}\quad &[v-M=]\ \varphi+e+\frac{3}{8}(\varphi-e),\\
&\text{gives: }2e+\frac{11}{48}e^3+\frac{33}{320}e^5,\\
&\text{Error: }-\frac{71}{5120}e^5.
\end{aligned}
\]
\[
\begin{aligned}
\mathrm{II.}\quad &[v-M=]\ e+2\operatorname{arc}\sin\BareRoot{(\sin\frac{1}{2}\varphi\operatorname{tang}\frac{1}{2}\varphi)},\\
&\text{gives: }2e+\frac{11}{48}e^3+\frac{297}{2560}e^5;\\
&\text{Error: }-\frac{5}{5120}e^5.
\end{aligned}
\]
\begin{center}\rule{.3\linewidth}{.4pt}\end{center}

\needspace{10\baselineskip}
\begin{center}
\pdfbookmark[1]{2. On Art. 53. Projection of a planetary orbit onto the ecliptic.}{en-zusatz-002}
[2. On Art. 53.]
\medskip

Projection of a planetary orbit onto the ecliptic.
\end{center}
\noindent \(e,\varphi,a,i,\AscendingNode,E\) with their usual meanings\\
\(\tilde\omega\) perihelion\\
\(g=\tilde\omega-\AscendingNode\)\\
\(\lambda\) hel[iocentric] l[ong]itude\\
\(\rho\) curtate distance [from the Sun].

[For the rectangular coordinates in the plane of the ecliptic, taking the line of nodes as the axis of abscissae, we have, by Arts. 53 and 58 of the Theoria motus corporum coelestium]
\[
\begin{aligned}
\text{[1]}\quad &a\cos g(\cos E-e)-a\cos\varphi\sin g\sin E\\
&\qquad=\rho\cos(\lambda-\AscendingNode)\\
&a\cos i\sin g(\cos E-e)+a\cos\varphi\cos i\cos g\sin E\\
&\qquad=\rho\sin(\lambda-\AscendingNode).
\end{aligned}
\]

[Put
\[
[2]\quad\begin{aligned}
a\cos g&=\alpha\cos\varepsilon\cos\gamma-\beta\sin\varepsilon\sin\gamma\\
a\cos\varphi\sin g&=\alpha\sin\varepsilon\cos\gamma+\beta\cos\varepsilon\sin\gamma\\
a\cos i\sin g&=\alpha\cos\varepsilon\sin\gamma+\beta\sin\varepsilon\cos\gamma\\
a\cos\varphi\cos i\cos g&=-\alpha\sin\varepsilon\sin\gamma+\beta\cos\varepsilon\cos\gamma,]
\end{aligned}
\]
\SourceLeaf{298}[thus] determine \(\alpha,\beta,\gamma,\varepsilon\) by the equations
\[
[3]\quad\begin{aligned}
a(1-\cos\varphi\cos i)\cos g&=(\alpha-\beta)\cos(\gamma-\varepsilon)\\
a(\cos i-\cos\varphi)\sin g&=(\alpha-\beta)\sin(\gamma-\varepsilon)\\
a(1+\cos\varphi\cos i)\cos g&=(\alpha+\beta)\cos(\gamma+\varepsilon)\\
a(\cos i+\cos\varphi)\sin g&=(\alpha+\beta)\sin(\gamma+\varepsilon),
\end{aligned}
\]
[then we obtain
\[
\begin{aligned}
&\alpha(\cos(E+\varepsilon)-e\cos\varepsilon)\cos\gamma\\
&\qquad-\beta(\sin(E+\varepsilon)-e\sin\varepsilon)\sin\gamma
=\rho\cos(\lambda-\AscendingNode)\\
&\alpha(\cos(E+\varepsilon)-e\cos\varepsilon)\sin\gamma\\
&\qquad+\beta(\sin(E+\varepsilon)-e\sin\varepsilon)\cos\gamma
=\rho\sin(\lambda-\AscendingNode)
\end{aligned}
\]
or]
\[
[4]\quad\begin{aligned}
\alpha\cos(E+\varepsilon)-\alpha e\cos\varepsilon&=\rho\cos(\lambda-\gamma-\AscendingNode)\\
\beta\sin(E+\varepsilon)-\beta e\sin\varepsilon&=\rho\sin(\lambda-\gamma-\AscendingNode).
\end{aligned}
\]

Here \(\alpha,\beta\) are the two principal semiaxes of the projected ellipse;
\(-\alpha e\cos\varepsilon,\allowbreak -\beta e\sin\varepsilon\) the coordinates of its centre,
[\(\rho\cos(\lambda-\gamma-\AscendingNode),\allowbreak\rho\sin(\lambda-\gamma-\AscendingNode)\) the rectangular coordinates of the planet,] taking as the axis of abscissae the [parallel] to the axis \(2\alpha\) [drawn through the Sun]; \(\gamma+\AscendingNode\) its inclination to the equinoctial line.

The following auxiliary quantities may also be introduced in the calculation:
\[
\cos i=\operatorname{tang}k,\qquad
\cos\varphi=\operatorname{tang}l,\qquad
\frac{a}{\cos k\cos l}=c;
\]
then
\[
[5]\quad\begin{aligned}
a(1-\cos\varphi\cos i)&=c\cos(k+l)\\
a(\cos i-\cos\varphi)&=c\sin(k-l)\\
a(1+\cos\varphi\cos i)&=c\cos(k-l)\\
a(\cos i+\cos\varphi)&=c\sin(k+l).
\end{aligned}
\]

Example. Juno. Elements for 1810.
\[
\begin{aligned}
\varphi&=14^0\,45'\,35''\\
\log a&=0{,}42648\\
\text{trop. daily mot.}&=813''{,}5165\quad\text{sid.}=813''{,}379\\
i&=13^0\,4'\,12''\\
\AscendingNode&=171\quad7\quad48\\
\tilde\omega&=53\quad10\quad52
\end{aligned}
\]
\[
\begin{gathered}
\text{Epoch [of mean longitude] }1810=95^0\,33'\,50'',\\
g=242^0\,3'\,4''
\end{gathered}
\]
\SourceLeaf{299}
\[

\]

[The heliocentric coordinates can therefore now be calculated by the formula
\[
\begin{aligned}
&\rho\cos(\lambda-28^0\,38'\,2'')\\
&\qquad=-0{,}60923+(0{,}41974)\cos(E+24^0\,32'\,12'')\\
&\rho\sin(\lambda-28\quad38\quad2)\\
&\qquad=-0{,}27022+(0{,}40725)\sin(E+24\quad32\quad12)
\end{aligned}
\]
as soon as the eccentric anomaly is known.

The numbers in parentheses denote logarithms.]
\begin{center}\rule{.3\linewidth}{.4pt}\end{center}

The main steps in solving the inverse problem of finding a planetary orbit itself from the projections of the orbit and its focus are as follows:

\SourceLeaf{300}Let \(\alpha\) be the semimajor, \(\beta\) the semiminor axis of the projected ellipse; further, measured from the centre of the ellipse, relative to an arbitrary axis of abscissae
\begin{center}
\begin{tabular}{@{}lcl@{}}
\(P\)&.\ .\ .\ .&direction of \(\alpha\)\\
\(Q\)&.\ .\ .\ .&\begin{minipage}[t]{.75\linewidth}direction of the line to the focus, whose length \(=\delta\).\end{minipage}
\end{tabular}
\end{center}

Put
\[
[6]\quad\operatorname{tang}(R-P)\,.\,\operatorname{tang}(Q-P)
=-\frac{\beta\beta}{\alpha\alpha}\mathpunct{\raisebox{.45ex}{,}}
\]
[so that \(R\) is the direction of the diameter conjugate to the line to the focus; if \(q\) denotes the semidiameter passing through the focus and \(r\) its conjugate, then]
\[
[7]\quad\begin{aligned}
\BareRoot{\left\{\frac{\cos(Q-P)^2}{\alpha\alpha}+
\frac{\sin(Q-P)^2}{\beta\beta}\right\}}&=\frac{1}{q}\\
\BareRoot{\left\{\frac{\cos(R-P)^2}{\alpha\alpha}+
\frac{\sin(R-P)^2}{\beta\beta}\right\}}&=\frac{1}{r}\mathpunct{\raisebox{.45ex}{,}}
\end{aligned}
\]
therefore
\[
[8]\quad\frac{qq}{rr}=-\frac{\sin2(R-P)}{\sin2(Q-P)}\mathpunct{\cdot}
\]

[The eccentricity of the ellipse is]
\[
[9]\quad e=\frac{\delta}{q}\mathpunct{\cdot}
\]

[By introducing the angle \(\varepsilon\), also used above, which represents the eccentric anomaly corresponding to the radius vector \(q\) in the projected ellipse, the endpoints of the conjugate radius vectors \(q\) and \(r\) can be expressed in rectangular coordinates, now referred to the axis \(2\alpha\) as the axis of abscissae, as follows:
\[
\begin{aligned}
q\cos(Q-P)&=\alpha\cos\varepsilon,&
r\cos(R-P)&=-\alpha\sin\varepsilon,\\
q\sin(Q-P)&=\beta\sin\varepsilon,&
r\sin(R-P)&=\beta\cos\varepsilon;
\end{aligned}
\]
if from these we derive the rectangular coordinates referred to the line of nodes as the axis of abscissae, by rotating through the angle \(\gamma=P-\AscendingNode\), then, in view of equations 2, we have:]
\[
[10]\quad\begin{aligned}
q\cos(Q-\AscendingNode)&=a\cos g,\\
\frac{r}{\BareRoot{(1-ee)}}\cos(R-\AscendingNode)&=-a\sin g\\
q\sin(Q-\AscendingNode)&=a\cos i\sin g,\\
\frac{r}{\BareRoot{(1-ee)}}\sin(R-\AscendingNode)&=a\cos i\cos g,
\end{aligned}
\]
\SourceLeaf{301}[from which we readily derive]
\[
[11]\quad\frac{qq}{rr}(1-ee)
=-\frac{\sin2(R-\AscendingNode)}{\sin2(Q-\AscendingNode)}\mathpunct{\cdot}
\]

[Further we find]
\[
[12]\quad\begin{aligned}
qq+\frac{rr}{1-ee}&=aa(1+\cos i^2)\\
\frac{qr}{\BareRoot{(1-ee)}}\sin(R-Q)&=aa\cos i\\
\frac{qr}{\BareRoot{(1-ee)}}\cos(R-Q)&=-\tfrac{1}{2}aa\sin i^2\sin2g\\
qq-\frac{rr}{1-ee}&=aa\sin i^2\cos2g.
\end{aligned}
\]

[In a similar way we derive
\[
\begin{aligned}
\frac{qr}{\BareRoot{(1-ee)}}\cos(Q+R-2\AscendingNode)
&=-\tfrac{1}{2}aa(1+\cos i^2)\sin2g\\
\frac{qr}{\BareRoot{(1-ee)}}\sin(Q+R-2\AscendingNode)
&=aa\cos i\cos2g,
\end{aligned}
\]
therefore, in view of equations 12:]
\[
[13]\quad\begin{aligned}
&aa\sin i^2\cos(Q+R-2\AscendingNode)\\
&\qquad=\left(qq+\frac{rr}{1-ee}\right)\cos(R-Q)\\
&aa\sin i^2\sin(Q+R-2\AscendingNode)\\
&\qquad=\left(qq-\frac{rr}{1-ee}\right)\sin(R-Q).
\end{aligned}
\]

[The equations derived contain everything needed to solve the problem and can be used in various ways; if \(\alpha,\beta,P,Q,\delta\) are given, one can, for example, determine \(R\) from 6, \(q\) and \(r\) from 7, \(e\) from 9; then \(\AscendingNode,a,i,g\) are found from 13 and 10. The position of the axis of abscissae from which the directions \(P,Q,R,\AscendingNode\) are measured remains entirely arbitrary.]
\begin{center}\rule{.3\linewidth}{.4pt}\end{center}

\needspace{9\baselineskip}
\begin{center}
\pdfbookmark[1]{3. On Art. 70.}{en-zusatz-003}
[3. On Art. 70.]
\end{center}
The angle \(N\) in the equations of Art. 62 is arbitrary, so put \(N=\lambda\); with \(r'=r\cos\beta\), \(R'=R\cos B\), \(\Delta'=\Delta\cos b\), these become:
\[
\begin{aligned}
1)\quad&r\cos\beta-R\cos B\cos(L-\lambda)=\Delta\cos b\cos(l-\lambda)\\
2)\quad&R\cos B\sin(\lambda-L)=\Delta\cos b\sin(l-\lambda)\\
3)\quad&r\sin\beta-R\sin B=\Delta\sin b.
\end{aligned}
\]

\SourceLeaf{302}From 2 and 3 we obtain
\[
\operatorname{tang}(l-\lambda)=\frac{R\cos B\sin(\lambda-L)}{r\cos\beta-R\cos B\cos(\lambda-L)}\,\mathpunct{\vcenter{\hbox{\rule{.45em}{.35pt}}}}
\]
or approximately
\[
4)\quad l-\lambda=\frac{R\cos B\sin(\lambda-L)}{r\cos\beta}\mathpunct{\cdot}
\]

Further, from 1 and 3 we obtain
\[
\begin{aligned}
&R\cos B\sin\beta\cos(\lambda-L)-R\sin B\cos\beta\\
&\qquad=\Delta(\sin b\cos\beta-\cos b\sin\beta\cos(l-\lambda))
\end{aligned}
\]
or
\[
\begin{aligned}
5)\quad&\frac{R\cos B\cos\beta(\operatorname{tang}\beta\cos(\lambda-L)-\operatorname{tang}B)}{r}\\
&\qquad=\frac{\Delta}{r}(\sin(b-\beta)+2\cos b\sin\beta\sin\tfrac12(l-\lambda)^2)
\end{aligned}
\]
or approximately
\[
=b-\beta.
\]
\begin{center}\rule{.18\textwidth}{.35pt}\end{center}

\needspace{12\baselineskip}
\begin{center}
\pdfbookmark[1]{4. On Art. 76–77.}{en-zusatz-004}
[4. On Art. 76–77.]\par
General differential formulas for the geocentric positions of the planets.
\end{center}
\noindent
\(l\) geocentric longitude of the planet,\\
\hfill \(l-\AscendingNode=\eta\)\\
\(L\) heliocentric longitude of the Earth\\
\(u\) argument of latitude\\
\(b\) geocentric latitude\\{}
[\(v\) true anomaly\\
\(\tilde\omega\) longitude of perihelion\\
\(\DailyMotionSign\) mean daily motion\\
Ep. mean longitude at the epoch\\
\(n\) time elapsed since the epoch in days.]
\[
\begin{aligned}
1.\quad&a\operatorname{tang}\varphi\sin v=\alpha=\left(\frac{\mathrm{d}r}{\mathrm{d}M}\right)\\
2.\quad&-a\cos\varphi\cos v=\alpha'=\left(\frac{\mathrm{d}r}{\mathrm{d}\varphi}\right)\\
3.\quad&\frac{aa\cos\varphi}{rr}=\beta=\left(\frac{\mathrm{d}v}{\mathrm{d}M}\right)\\
4.\quad&\frac{aa\sin E}{rr}(2-ee-e\cos E)=\beta'=\left(\frac{\mathrm{d}v}{\mathrm{d}\varphi}\right)
\end{aligned}
\]
\[
5.\quad\frac{\operatorname{tang}\eta}{\cos i}=\operatorname{tang}M
\]
\[
\begin{aligned}
6.\quad&\sin\eta\operatorname{tang}i=\operatorname{tang}N;\\
&\cos N=\frac{\cos M}{\cos\eta}\mathpunct{\raisebox{.45ex}{,}}\quad\sin N=\sin M\sin i
\end{aligned}
\]
\[
\begin{aligned}
7.\quad&\frac{\operatorname{tang}(M-u)}{\cos\eta\sin i}=\operatorname{tang}P\\
8.\quad&\frac{R}{\Delta'}\sin(L-l)=x
\end{aligned}
\]
\SourceLeaf{303}
\[
\begin{aligned}
9.\quad&\frac{x}{r}=A=\left(\frac{\mathrm{d}l}{\mathrm{d}r}\right)\\
10.\quad&-x\operatorname{cotang}(M-u)=B=\left(\frac{\mathrm{d}l}{\mathrm{d}u}\right)\\
11.\quad&-\cos\eta\operatorname{tang}b=C=\left(\frac{\mathrm{d}l}{\mathrm{d}i}\right)\\
12.\quad&\frac{R}{\Delta'}\cos(L-l)=y\\
13.\quad&1+y=D=\left(\frac{\mathrm{d}l}{\mathrm{d}\AscendingNode}\right)
\end{aligned}
\]
\[
\begin{aligned}
14.\quad&-\frac{y\sin b\cos b}{r}=A'=\left(\frac{\mathrm{d}b}{\mathrm{d}r}\right)\\
15.\quad&\frac{r\sin(M-u)\cos(N-b-P)}{\Delta\sin P}=B'=\left(\frac{\mathrm{d}b}{\mathrm{d}u}\right)\\
16.\quad&\frac{r\sin u\cos i\cos(N-b)}{\Delta\cos N}=C'=\left(\frac{\mathrm{d}b}{\mathrm{d}i}\right)\\
17.\quad&x\sin b\cos b=D'=\left(\frac{\mathrm{d}b}{\mathrm{d}\AscendingNode}\right)
\end{aligned}
\]
\[
\begin{aligned}
18.\quad&A\alpha+B\beta=E\\
19.\quad&A'\alpha+B'\beta=E'\\
20.\quad&A\alpha'+B\beta'=F\\
21.\quad&A'\alpha'+B'\beta'=F'
\end{aligned}
\]
\[
\begin{aligned}
\mathrm{d}l={}&E\,\mathrm{d}\mathrm{Ep.}+\left(nE-\frac{2rA}{3\DailyMotionSign}\right)\mathrm{d}\DailyMotionSign+(B-E)\,\mathrm{d}\tilde\omega\\
&+F\,\mathrm{d}\varphi+C\,\mathrm{d}i+(D-B)\,\mathrm{d}\AscendingNode
\end{aligned}
\]
\[
\begin{aligned}
\mathrm{d}b={}&E'\,\mathrm{d}\mathrm{Ep.}+\left(nE'-\frac{2rA'}{3\DailyMotionSign}\right)\mathrm{d}\DailyMotionSign+(B'-E')\,\mathrm{d}\tilde\omega\\
&+F'\,\mathrm{d}\varphi+C'\,\mathrm{d}i+(D'-B')\,\mathrm{d}\AscendingNode.
\end{aligned}
\]
\begin{center}\rule{.18\textwidth}{.35pt}\end{center}

\needspace{9\baselineskip}
\begin{center}
\pdfbookmark[1]{5. On Art. 78 II.}{en-zusatz-005}
[5. On Art. 78 II.]
\end{center}
Direct solution of the equations
\[
\begin{aligned}
1)\quad&\sin(P-A)=k\sin(Q-B)\\
2)\quad&\sin(P-A')=k'\sin(Q-B')
\end{aligned}
\]
[where \(A,A',B,B',k,k'\) are given quantities and \(P,Q\) are to be determined].

It follows that
\[
\begin{aligned}
\operatorname{tang}\tfrac12(P+Q-A-B)&=\frac{k+1}{k-1}\operatorname{tang}\tfrac12(P-Q-A+B)\\
\operatorname{tang}\tfrac12(P+Q-A'-B')&=\frac{k'+1}{k'-1}\operatorname{tang}\tfrac12(P-Q-A'+B')
\end{aligned}
\]
or, if we put
\[
\begin{aligned}
\tfrac12(P+Q-A-B)&=x, &\tfrac12(P-Q-A+B)&=y\\
\tfrac12(A+B-A'-B')&=\alpha, &\tfrac12(A-B-A'+B')&=\beta\\
\frac{k+1}{k-1}&=m, &\frac{k'+1}{k'-1}&=n
\end{aligned}
\]
we have:
\[
\begin{aligned}
3)\quad&\operatorname{tang}x=m\operatorname{tang}y\\
4)\quad&\operatorname{tang}(x+\alpha)=n\operatorname{tang}(y+\beta)
\end{aligned}
\]
\SourceLeaf{304}
or in imaginary form
\[
\frac{e^{ix}-e^{-ix}}{e^{ix}+e^{-ix}}=m\frac{e^{iy}-e^{-iy}}{e^{iy}+e^{-iy}}
\]
[and analogously for equation 4] or
\[
e^{2ix}=\frac{(1+m)e^{iy}+(1-m)e^{-iy}}{(1-m)e^{iy}+(1+m)e^{-iy}}
\]
and
\[
e^{2i(x+\alpha)}=\frac{(1+n)e^{i(y+\beta)}+(1-n)e^{-i(y+\beta)}}{(1-n)e^{i(y+\beta)}+(1+n)e^{-i(y+\beta)}}\mathpunct{\raisebox{.45ex}{;}}
\]
consequently
\[
\begin{aligned}
&\bigl((1+m)e^{iy}+(1-m)e^{-iy}\bigr)\bigl((1-n)e^{i(y+\beta)}+(1+n)e^{-i(y+\beta)}\bigr)e^{i\alpha}\\
={}&\bigl((1-m)e^{iy}+(1+m)e^{-iy}\bigr)\bigl((1+n)e^{i(y+\beta)}+(1-n)e^{-i(y+\beta)}\bigr)e^{-i\alpha}
\end{aligned}
\]
or, expanding and dividing by 2:
\[
\begin{aligned}
&e^{i(2y+\beta)}\bigl((m-n)\cos\alpha+i(1-mn)\sin\alpha\bigr)\\
&\quad-e^{-i(2y+\beta)}\bigl((m-n)\cos\alpha-i(1-mn)\sin\alpha\bigr)\\
={}&2i\bigl\{(m+n)\cos\alpha\sin\beta-(1+mn)\sin\alpha\cos\beta\bigr\}.
\end{aligned}
\]

Thus, if we introduce the auxiliary quantities \(g,G,h,H\), so that
\[
\begin{aligned}
(m-n)\cos\alpha&=g\cos G, &(m+n)\cos\alpha&=h\cos H\\
(1-mn)\sin\alpha&=g\sin G, &(1+mn)\sin\alpha&=h\sin H,
\end{aligned}
\]
this equation becomes
\[
5)\quad g\sin(2y+\beta+G)=h\sin(\beta-H),
\]
from which the two values of \(y\) are obtained. The corresponding values of \(x\) are then found from (3) or (4).

We may also put
\[
\begin{aligned}
(k'-k)\cos\alpha&=g^*\cos G, &(kk'-1)\cos\alpha&=h^*\cos H\\
-(k'+k)\sin\alpha&=g^*\sin G, &(kk'+1)\sin\alpha&=h^*\sin H
\end{aligned}
\]
and then have
\[
g^*\sin(2y+\beta+G)=h^*\sin(\beta-H).
\]
[Moreover, here
\[
\begin{aligned}
g^*&=\tfrac12(k-1)(k'-1)g\\
h^*&=\tfrac12(k-1)(k'-1)h.]
\end{aligned}
\]
\begin{center}\rule{.18\textwidth}{.35pt}\end{center}

\SourceLeaf{305}
\needspace{9\baselineskip}
\begin{center}
\pdfbookmark[1]{6. On Art. 88–90.}{en-zusatz-006}
[6. On Art. 88–90.]
\end{center}
To determine, from \(\sin\tfrac14\varphi\), the logarithm of \(\frac{\varphi-\sin\varphi}{\tfrac43\sin\tfrac12\varphi^3}\), use the following approximate formula
\[
\log\left(\frac{1}{\sin\tfrac14\varphi^2}+\tfrac{2}{35}\right)-\log\left(\frac{1}{\sin\tfrac14\varphi^2}-\tfrac87\right).
\]

This gives too large a value for the required logarithm: the following table gives the correction to be subtracted in the 7\textsuperscript{th} decimal place.
\begin{center}
\begingroup\GaussNewcommand{\arraystretch}{.7}

\endgroup
\end{center}
\begin{center}\rule{.22\textwidth}{.35pt}\end{center}

Rules for finding the logarithm of the sine of a small arc.
\[
\begin{aligned}
\log\sin n''&=\log\sin\varphi\\
&=\log\varphi-k\bigl(\tfrac16\varphi\varphi+\tfrac1{180}\varphi^4+\tfrac1{2835}\varphi^6+\tfrac1{37800}\varphi^8+\text{etc.}\bigr)
\end{aligned}
\]

Form the quantities \(%
\) according to the following rule
\[
\begin{aligned}
\lambda&=2\log n+8{,}230\,7828-20&\lambda&=\log\mu\\
\lambda'&=\lambda+\tfrac15\mu&\lambda'&=\log\mu'\\
\lambda''&=\lambda'+\tfrac{59}{210}(\mu'-\mu)&\lambda''&=\log\mu''\\
\lambda'''&=\lambda''+\tfrac{169}{590}(\mu''-\mu')&\lambda'''&=\log\mu'''
\end{aligned}
\]
\noindent and so on,
\SourceLeaf{306}
then
\[
\log\sin\varphi=4{,}685\,5749-10+\log n-\mu^{\infty}
\]

Example: \(\varphi=37^0\,6'=133560''\).
\begin{center}
%
\end{center}
.... In accordance with your wish, I also append a small addition to my Theoria motus corporum coelestium.

To solve the important problem of determining the elliptic or hyperbolic elements from two radius vectors and the included angle, I have made very advantageous use of an auxiliary quantity, \(\xi\) for the ellipse and \(\zeta\) for the hyperbola, for which I appended a table to that work. This table is calculated from a continued fraction given there, whose complete derivation, however, is not given there, and whose theoretical development, which is connected with other investigations, I have not yet had occasion to present. Many will therefore be glad to find another method indicated here, by which that auxiliary quantity could have been calculated just as conveniently.

We have (Art. 90)
\[
\xi=x-\tfrac56+\frac{10}{9X}=\frac{xX-\tfrac56X+\tfrac{10}{9}}{X}\mathpunct{\cdot}
\]

\SourceLeaf{307}
The numerator of this fraction is readily transformed, on substituting for \(X\) the series given there, into
\[
\begin{aligned}
&\tfrac8{105}xx\Bigl(1+\frac{2.8}{9}x+\frac{3.8.10}{9.11}xx+\frac{4.8.10.12}{9.11.13}x^3\\
&\qquad+\frac{5.8.10.12.14}{9.11.13.15}x^4+\text{etc.}\Bigr).
\end{aligned}
\]

If, therefore, we set the series
\[
1+\frac{2.8}{9}x+\frac{3.8.10}{9.11}xx+\ldots=A,
\]
we obtain
\[
\begin{aligned}
xX-\tfrac56X+\tfrac{10}{9}&=\tfrac8{105}Axx\\[.5ex]
X&=\frac{\tfrac43\bigl(1-\tfrac{12}{175}Axx\bigr)}{1-\tfrac65x}\\[.5ex]
\xi&=\frac{\tfrac2{35}Axx\bigl(1-\tfrac65x\bigr)}{1-\tfrac{12}{175}Axx}\mathpunct{\raisebox{.45ex}{,}}
\end{aligned}
\]
by which formula \(\xi\) can always be calculated conveniently and reliably. For \(\zeta\), one need only put \(z\) in place of \(x\).

I only add that \(A\) can be calculated still more conveniently by the following formula
\[
\begin{aligned}
A=(1-x)^{-\frac32}\Bigl(&1+\frac{1.5}{2.9}x+\frac{1.3.5.7}{2.4.9.11}xx\\
&+\frac{1.3.5.5.7.9}{2.4.6.9.11.13}x^3+\text{etc.}\Bigr);
\end{aligned}
\]
but the derivation of this series from the preceding one rests on grounds that cannot be developed here\HistoricalNoteEight{Cf. Volume III p. 209.]}.
\begin{center}\rule{.18\textwidth}{.35pt}\end{center}

\needspace{12\baselineskip}
\begin{center}
\pdfbookmark[1]{8. On Art. 114 and 177.}{en-zusatz-008}
[8. On Art. 114 and 177.]
\end{center}
\begin{center}
\{Misprints in Dr. \textsc{Gauss}' Theoria motus corporum coelestium etc. Hamburgi 1809, by Senator Bar. \textsc{Oriani}.\}
\end{center}
\begin{center}
\begin{tabular}{c}\hline
\small Monatliche Correspondenz Volume XXI, pp. 282--283, March 1810.\\\hline
\end{tabular}
\end{center}
\{.... For equation 7 [art. 114] to be an identity, the coefficients of \(\delta\delta'\delta''\), \(D\delta'\delta''\), \(DD'\delta''\) etc. must be \(=0\); but after the appropriate reductions the coefficient of \(\delta\delta'\delta''\) is
\SourceLeaf{308}
\[
(0.1.2)=\left\{\begin{aligned}
&\operatorname{tang}\beta'\operatorname{tang}\beta\,\sin(L''-\alpha'')\sin(L'-L)\\
&+\operatorname{tang}\beta'\operatorname{tang}B\,\sin(L''-\alpha'')\sin(L'-\alpha)\\
&+\operatorname{tang}\beta\operatorname{tang}\beta''\sin(L'-\alpha')\sin(L-L'')\\
&+\operatorname{tang}B\operatorname{tang}\beta''\sin(L'-\alpha')\sin(\alpha-L'')\\
&+\operatorname{tang}\beta''\operatorname{tang}\beta'\sin(L-\alpha)\sin(L''-L')\\
&+\operatorname{tang}\beta''\operatorname{tang}B'\sin(L-\alpha)\sin(L''-\alpha')\\
&+\operatorname{tang}B'\operatorname{tang}\beta\,\sin(L''-\alpha'')\sin(\alpha'-L)\\
&+\operatorname{tang}B'\operatorname{tang}B\,\sin(L''-\alpha'')\sin(\alpha'-\alpha)\\
&+\operatorname{tang}\beta\operatorname{tang}B''\sin(L'-\alpha')\sin(L-\alpha'')\\
&+\operatorname{tang}B\operatorname{tang}B''\sin(L'-\alpha')\sin(\alpha-\alpha'')\\
&+\operatorname{tang}B''\operatorname{tang}\beta'\sin(L-\alpha)\sin(\alpha''-L')\\
&+\operatorname{tang}B''\operatorname{tang}B'\sin(L-\alpha)\sin(\alpha''-\alpha').
\end{aligned}\right.
\]
Hence, if we have only
\[
\left.\begin{aligned}
&\operatorname{tang}\beta'\operatorname{tang}\beta\,\sin(L''-\alpha'')\sin(L'-L)\\
&+\operatorname{tang}\beta\operatorname{tang}\beta''\sin(L'-\alpha')\sin(L-L'')\\
&+\operatorname{tang}\beta''\operatorname{tang}\beta'\sin(L-\alpha)\sin(L''-L')
\end{aligned}\right\}=0,
\]
the same coefficient does not become \(=0\), but it is further required that
\[
B=0,\qquad B'=0,\qquad B''=0.\}
\]
\begin{center}\rule{.25\textwidth}{.35pt}\end{center}

\{The elegant theorem attributed [art. 117] to the illustrious \textsc{Laplace} was in fact first discovered by \textsc{Leonardo Eulero}. For in Comment. Acad. Petropol. Tom. XVI\HistoricalNoteEight{Manuscript remark by \textsc{Gauss}:] \textls[150]{This} theorem is not found in the cited work, but the following is found on p. 101: \(\int_0^1\BareRoot{\left(\log\frac1x\right)}\mathrm{d}x=\tfrac12\BareRoot{\pi}.\) If we put \(x=e^{-tt}\) here, we obtain \(\int_0^\infty2tte^{-tt}\mathrm{d}t=\tfrac12\BareRoot{\pi}.\) But \(2tte^{-tt}\mathrm{d}t=-\mathrm{d}(te^{-tt})+e^{-tt}\mathrm{d}t\) and \(te^{-tt}=0\) both for \(t=0\) and for \(t=\infty\), so \(\int_0^\infty e^{-tt}\mathrm{d}t=\tfrac12\BareRoot{\pi}.\)} \textsc{Eulerus} shows that the integral \(-\int\frac{\mathrm{d}x}{\BareRoot{\left(\log\frac1x\right)}}\), taken from \(x=1\) to \(x=0\), is \(=\BareRoot{\pi}\), where \(\pi\) is the semicircumference of a circle drawn with radius \(=1\). Now, on putting \(x=e^{-tt}\), we have
\[
\frac{-\mathrm{d}x}{\BareRoot{\left(\log\frac1x\right)}}=2e^{-tt}\mathrm{d}t.
\]

Therefore the integral \(\int e^{-tt}\mathrm{d}t\) from \(t=0\) to \(t=\infty\) will be \(=\tfrac12\BareRoot{\pi}\), and consequently the same integral from \(t=-\infty\) to \(t=+\infty\) will become \(=\BareRoot{\pi}.\)\}
\begin{center}\rule{.25\textwidth}{.35pt}\end{center}

\SourceLeaf{309}
\begin{center}
\begin{tabular}{c}\hline
\small Monatliche Correspondenz. Volume XXI. P. 280. March 1810.\\\hline
\end{tabular}
\end{center}
I am much obliged to Mr. \textsc{Oriani} for noting the misprints in my Theoria. He is quite right that on p. 129 [Art. 114] I forgot to add that \(B,B',B''=0\) must be assumed if the condition equation under which equation 7 is unusable is to have the form given there. It is, moreover, clear that even if \(B,B',B''=0\) does not hold, equation 7 can still be unusable, namely if the expression of 12 terms developed by \textsc{Oriani} happens to become \(=0\) or very small.

It had already occurred to me earlier that \textsc{Euler} had found the theorem from which the beautiful theorem I attributed to \textsc{Laplace} can very easily be derived, but the passage on p. 212 [Art. 177] had already been printed; I did not wish to put this among the errata, however, because \textsc{Laplace} was at least the first to state the above theorem in the form used there. ....
\begin{center}\rule{.18\textwidth}{.35pt}\end{center}

\needspace{10\baselineskip}
\begin{center}
\pdfbookmark[1]{9. On Art. 138.}{en-zusatz-009}
[9. On Art. 138.]
\end{center}
The criterion for the case in which the great circle tangent to the geocentric motion passes through the position of the Sun can be related very elegantly to the heliocentric positions.

Let
\begin{center}
\begin{tabular}{@{}l@{\quad}p{.79\linewidth}@{}}
\(R,r\)&be the distances from the Sun for the Earth and the planet;\\
\(L,l\)&the longitudes of the Earth and the planet, the latter in its orbit and both reckoned from the ascending node;\\
\(E,e\)&the eccentricities;\\
\(V,v\)&the true anomalies;\\
\(P,p\)&the semiparameters;
\end{tabular}
\end{center}
then the equation
\[
\frac{r\sin l}{\BareRoot{p}}=\frac{R\sin L}{\BareRoot{P}}
\quad\text{or}\quad
\frac{\BareRoot{p}\mathbin{.}\sin l}{1+e\cos v}=\frac{\BareRoot{P}\mathbin{.}\sin L}{1+E\cos V}
\]
contains the criterion for that case.

\SourceLeaf{310}
The proof rests on the following figure:
\begin{center}
\begin{tikzpicture}[x=.35pt,y=-.35pt,line width=.6pt,line cap=round,line join=round]
\path[use as bounding box] (1640,600) rectangle (2440,1010);
\draw (1665,818)..controls(1720,816)and(1790,816)..(1855,817)..controls(2040,815)and(2260,840)..(2371,865);
\draw (1678,952)..controls(1755,951)and(1820,946)..(1887,937)..controls(2070,927)and(2260,886)..(2371,865);
\draw (1796,632)--(1855,817)--(1887,937);
\fill (1796,632) circle[radius=2.5pt];
\fill (1800,816.5) circle[radius=2.5pt];
\fill (1835,944) circle[radius=2.5pt];
\node[inner sep=0pt,font=\fontsize{10}{11}\selectfont] at (1822,632) {\(\mathsf{B}\)};
\node[inner sep=0pt,font=\fontsize{10}{11}\selectfont] at (1805,781) {\(\mathsf{C}'\)};
\node[inner sep=0pt,font=\fontsize{10}{11}\selectfont] at (1870,782) {\(\mathsf{C}\)};
\node[inner sep=0pt,font=\fontsize{10}{11}\selectfont] at (2081,785) {\(\mathsf{l}\)};
\node[inner sep=0pt,font=\fontsize{10}{11}\selectfont] at (1833,982) {\(\mathsf{A}'\)};
\node[inner sep=0pt,font=\fontsize{10}{11}\selectfont] at (1890,980) {\(\mathsf{A}\)};
\node[inner sep=0pt,font=\fontsize{10}{11}\selectfont] at (2075,951) {\(\mathsf{L}\)};
\node[inner sep=0pt,font=\fontsize{10}{11}\selectfont] at (2400,872) {\(\AscendingNode\)};
\end{tikzpicture}
\end{center}

\(A\) the position of the Earth, \(B\) the geocentric, \(C\) the heliocentric position of the planet; \(A',C'\) the positions of \(A\) and \(C\) after an infinitely small interval \(\mathrm{d}t\).

Thus we have
\[
AA'=\mathrm{d}L,\qquad CC'=\mathrm{d}l.
\]
By the nature of the problem, the two new positions must be equally distant from the plane through the Sun, the Earth and the planet (the plane represented by \(ACB\)). These distances are \(R\mathrm{d}L\sin A\) and \(r\mathrm{d}l\sin C\); now, since \(\sin A:\sin C=\sin l:\sin L\), we obtain \(\dfrac{R\mathrm{d}L}{\sin L}=\dfrac{r\mathrm{d}l}{\sin l}\mathpunct{\raisebox{.45ex}{,}}\) or, since \(RR\mathrm{d}L:rr\mathrm{d}l=\BareRoot{P}:\BareRoot{p}\):
\[
\frac{\BareRoot{P}}{R\sin L}=\frac{\BareRoot{p}}{r\sin l}\mathpunct{\raisebox{.45ex}{,}}
\]
which is the equation above.
\begin{center}\rule{.18\textwidth}{.35pt}\end{center}

\needspace{10\baselineskip}
\begin{center}
\pdfbookmark[1]{10. On Art. 140.}{en-zusatz-010}
[10. On Art. 140.]
\end{center}
I. Let \(\mathfrak{A},\mathfrak{A}',\mathfrak{A}''\) be the distances of the three points \(A,A',A''\) from the great circle \(BB^*B''\); \(h\) the inclination of this great circle to the ecliptic, and \(H\) the longitude of its ascending node on the ecliptic. We then have
\[
\begin{aligned}
\sin\mathfrak{A}&=\sin h\sin(l-H)\\
\sin\mathfrak{A}'&=\sin h\sin(l'-H)\\
\sin\mathfrak{A}''&=\sin h\sin(l''-H),
\end{aligned}
\]
from which, with the aid of Lemma I in Art. 78, it readily follows that:
\[
\begin{aligned}
1)\quad &\sin\mathfrak{A}\sin(l''-l')+\sin\mathfrak{A}'\sin(l-l'')\\
&\qquad+\sin\mathfrak{A}''\sin(l'-l)=0.
\end{aligned}
\]

II. Let \(B,B^*,B''\) further be the angles which the great circle \(BB^*B''\) makes with \(AB,A'B^*,A''B''\), so that
\[
\begin{aligned}
\sin\mathfrak{A}&=\sin\delta\sin B\\
\sin\mathfrak{A}'&=\sin(\delta'-\sigma)\sin B^*\\
\sin\mathfrak{A}''&=\sin\delta''\sin B''.
\end{aligned}
\]

\SourceLeaf{311}
Equation 1 accordingly takes the following form:
\[
\begin{aligned}
2)\quad &\sin\delta\sin B\sin(l''-l')\\
&\quad+\sin(\delta'-\sigma)\sin B^*\sin(l-l'')\\
&\quad+\sin\delta''\sin B''\sin(l'-l)=0.
\end{aligned}
\]

III. We further have
\[
\left.\begin{aligned}
A''D'-\delta''&=B''D'\\
AD'-\delta&=BD'\\
\frac{\sin B''D'}{\sin BD'}&=\frac{\sin B}{\sin B''}
\end{aligned}\right\}
\quad\text{consequently}\quad a=\frac{R\sin\delta\sin B}{R''\sin\delta''\sin B''}
\]
and
\[
3)\qquad \sin\delta\sin B=\frac{aR''\sin\delta''\sin B''}{R}\mathpunct{\raisebox{.45ex}{,}}
\]
as well as
\[
\left.\begin{aligned}
A''D-\delta''&=B''D\\
A'D-\delta'+\sigma&=B^*D\\
\frac{\sin B''D}{\sin B^*D}&=\frac{\sin B^*}{\sin B''}
\end{aligned}\right\}
\quad\text{consequently}\quad b=\frac{R'\sin\delta'\sin B^*}{R''\sin\delta''\sin B''}
\]
and
\[
4)\qquad \sin B^*=\frac{bR''\sin\delta''\sin B''}{R'\sin\delta'}\mathpunct{\cdot}
\]

Substituting these values from 3, 4 into 2 gives an equation which, on closer examination, is found to be identical with the first equation at the end of Art. 140.

IV. To prove the other formula, let \(P\) be the pole of the ecliptic, \(H\) the point of the ecliptic whose longitude was denoted above by the same letter, thus lying on one great circle with \(BB''\),
\[
\begin{aligned}
\text{thus}\qquad HP&=90^0\\
BP&=90^0-\beta\\
B''P&=90^0-\beta''\\
BHP&=90^0-h\\
BPB''&=\alpha''-\alpha;
\end{aligned}
\]
\begin{center}
\begin{tikzpicture}[x=.25pt,y=-.25pt,line width=.6pt,line cap=round,line join=round]
\path[use as bounding box] (1850,2220) rectangle (2310,2885);
\draw (2151,2266)..controls(2060,2365)and(1970,2470)..(1929,2590);
\draw (1929,2590)..controls(1965,2635)and(2017,2685)..(2066,2723)..controls(2125,2770)and(2200,2810)..(2253,2828);
\draw (2253,2828)..controls(2260,2640)and(2215,2425)..(2151,2266);
\draw (2151,2266)..controls(2110,2395)and(2083,2575)..(2066,2723);
\node[inner sep=0pt,font=\fontsize{10}{11}\selectfont] at (2180,2262) {\(\mathsf{P}\)};
\node[inner sep=0pt,font=\fontsize{10}{11}\selectfont] at (1898,2598) {\(\mathsf{B}''\)};
\node[inner sep=0pt,font=\fontsize{10}{11}\selectfont] at (2056,2753) {\(\mathsf{B}\)};
\node[inner sep=0pt,font=\fontsize{10}{11}\selectfont] at (2253,2858) {\(\mathsf{H}\)};
\end{tikzpicture}
\end{center}
\[
\sin HB''P=\frac{\cos\beta\sin(\alpha''-\alpha)}{\sin BB''}\quad\text{(in triangle }BPB''\text{)}
\]
\[
\sin HB''P=\frac{\cos h}{\cos\beta''}\quad\text{(in triangle }HB''P\text{),}
\]
consequently
\[
5)\qquad \sin(\alpha''-\alpha)=\frac{\sin BB''\mathbin{.}\cos h}{\cos\beta\cos\beta''}\mathpunct{\cdot}
\]

Now, by Art. 138, (7),
\[
S=\operatorname{tang}\beta\sin(\alpha''-l')-\operatorname{tang}\beta''\sin(\alpha-l'),
\]
\SourceLeaf{312}
hence, since it is readily seen that
\[
\operatorname{tang}\beta=\operatorname{tang}h\sin(\alpha-H),\quad\operatorname{tang}\beta''=\operatorname{tang}h\sin(\alpha''-H):
\]
\[
\begin{aligned}
S=\operatorname{tang}h\{&\sin(\alpha''-l')\sin(\alpha-H)\\
&-\sin(\alpha-l')\sin(\alpha''-H)\}
\end{aligned}
\]
or, since by Lemma I Art. 78 (if \(A,B,C\ldots\ \alpha-l',\alpha''-l',H-l'\) are substituted there, the latter for the former) we have identically
\[
\begin{aligned}
&\sin(\alpha-H)\sin(\alpha''-l')+\sin(H-\alpha'')\sin(\alpha-l')\\
&\qquad+\sin(\alpha''-\alpha)\sin(H-l')=0:
\end{aligned}
\]
\[
S=\operatorname{tang}h\sin(\alpha''-\alpha)\sin(l'-H),
\]
or, substituting the value from 5 for \(\sin(\alpha''-\alpha)\),
\[
6)\qquad S=\frac{\sin h\sin(l'-H)\sin BB''}{\cos\beta\cos\beta''}=\frac{\sin\mathfrak{A}'\sin BB''}{\cos\beta\cos\beta''}\mathpunct{\cdot}
\]

V. We further have
\[
\sin\mathfrak{A}'=\sin AB^*\mathbin{.}\sin B^*=\sin(\delta'-\sigma)\sin B^*.
\]

Thus (end of Art. 140)
\[
U=\frac{S}{\sin(\delta'-\sigma)}=\frac{\sin B^*\sin BB''}{\cos\beta\cos\beta''}
\]
or, since
\[
\sin BB'':\sin BD'=\sin\varepsilon':\sin B'',
\]
that is,
\[
\sin BB''=\frac{\sin(AD'-\delta)\sin\varepsilon'}{\sin B''}:
\]
\[
U=\frac{\sin(AD'-\delta)\sin\varepsilon'\sin B^*}{\cos\beta\cos\beta''\sin B''}
\]
or
\[
\frac{\sin B^*}{\sin B''}=\frac{U\cos\beta\cos\beta''}{\sin(AD'-\delta)\sin\varepsilon'}\mathpunct{\cdot}
\]

Substituting this in the above equation \(b=\dfrac{R'\sin\delta'\sin B^*}{R''\sin\delta''\sin B''}\) gives
\[
b=\frac{R'\sin\delta'}{R''\sin\delta''}\cdot\frac{U\cos\beta\cos\beta''}{\sin(AD'-\delta)\sin\varepsilon'}\mathpunct{\raisebox{.45ex}{,}}
\]
which is identical with the equation at the end of Art. 140.
\begin{center}\rule{.18\textwidth}{.35pt}\end{center}

\needspace{12\baselineskip}
\SourceLeaf{313}
\begin{center}
\pdfbookmark[1]{11. On Art. 182–184.}{en-zusatz-011}
[11. On Art. 182--184.]
\end{center}
\begin{center}
\small
\rule{\textwidth}{.35pt}\par
Zeitschrift für Astronomie, edited by B. \textsc{von Lindenau} and J. G. F. \textsc{Bohnenberger}.\par
First volume. Issue for March and April 1816.\par
\rule{\textwidth}{.35pt}
\end{center}
I take this opportunity also to announce a correction to be made on pp. 218 and] 219 [pp. 250--252 of this volume] of the Theoria Motus Corporum Coelestium. Read as follows
\[
\begin{aligned}
&\text{p. 218 l. 3 instead of}\quad e^{-\frac{hh\sigma\sigma}{\delta'''}}\quad\text{. . . .}\quad e^{-hh\delta'''\sigma\sigma}\\[5pt]
&\phantom{\text{p. 218 }}\text{l. 4 instead of}\quad\BareRoot{\frac{1}{\delta'''}}\quad\text{. . . . . .}\quad\BareRoot{\delta'''}\\[5pt]
&\text{p. 219 l. 8 instead of}\quad\BareRoot{A},\BareRoot{B'},\BareRoot{C''},\BareRoot{D'''}\\[4pt]
&\qquad\text{in the same order}\quad
\frac{1}{\BareRoot{A}}\mathpunct{\raisebox{.45ex}{,}}\quad
\frac{1}{\BareRoot{B'}}\mathpunct{\raisebox{.45ex}{,}}\quad
\frac{1}{\BareRoot{C''}}\mathpunct{\raisebox{.45ex}{,}}\quad
\frac{1}{\BareRoot{D'''}}\mathpunct{\cdot}
\end{aligned}
\]

This inaccuracy arose because different notation had been used earlier in the investigation, and its replacement had been overlooked at the indicated places. The numerical example, as can be seen, is calculated in accordance with the corrected expressions, but an error of calculation was made in it. Specifically, the equation on p. 219, line 5 from the bottom, must be
\[
6633r=12707+2P-9Q+123R,
\]
consequently the precision of \(r\) on p. 220
\[
=\BareRoot{\frac{2211}{41}}=7{,}34.
\]

Mr. \textsc{Nicolai} drew my attention to these corrections, for which I here express my most grateful thanks to him.
\begin{center}\rule{.18\textwidth}{.35pt}\end{center}

\needspace{10\baselineskip}
\begin{center}
\pdfbookmark[1]{12. On Art. 183.}{en-zusatz-012}
[12. On Art. 183.]
\end{center}
\begin{center}
Determination of the probable errors of the results\\
of the method of least squares.
\end{center}
Suppose that the algorithm taught in vol. I of the G[öttinger] C[ommenta\-tiones: Disquisitio de elementis ellipticis Palladis, Werke, Volume VI, pp. 21--22] leads to the following equations for determining the unknown \SourceLeaf{314}quantities \(p,q,r,s\)
\[
\begin{aligned}
\relax[A=]\;0&=\lambda+\alpha p+\beta q+\gamma r+\delta s\\
[B=]\;0&=\lambda'\phantom{+\alpha p}+\beta'q+\gamma'r+\delta's\\
[C=]\;0&=\lambda''\phantom{+\alpha p+\beta q}+\gamma''r+\delta''s\\
[D=]\;0&=\lambda'''\phantom{+\alpha p+\beta q+\gamma r}+\delta'''s.
\end{aligned}
\]

Determine \(\pi,\chi,\rho,\sigma\) by the equations
\[
\begin{aligned}
&\alpha\pi=\text{Prob. obs. error}\\
&\beta\pi+\beta'\chi=0\\
&\gamma\pi+\gamma'\chi+\gamma''\rho=0\\
&\delta\pi+\delta'\chi+\delta''\rho+\delta'''\sigma=0,
\end{aligned}
\]
then the probable error of \(p\) is:
\[
\BareRoot{(\alpha\pi\pi+\beta'\chi\chi+\gamma''\rho\rho+\delta'''\sigma\sigma)}.
\]
Still more elegantly as follows: let elimination from the equations
\[
\begin{aligned}
\alpha p+\beta q+\gamma r+\delta s&=u\\
\beta'q+\gamma'r+\delta's&=u'\\
\gamma''r+\delta''s&=u''\\
\delta'''s&=u'''
\end{aligned}
\]
give
\[
\begin{aligned}
p&=p^0u+p'u'+p''u''+p'''u'''\\
q&=\phantom{p^0u+{}}q'u'+q''u''+q'''u'''\\
r&=\phantom{p^0u+p'u'+{}}r''u''+r'''u'''\\
s&=\phantom{p^0u+p'u'+p''u''+{}}s'''u''';
\end{aligned}
\]
then the most probable values are
\[
\begin{aligned}
-p&=p^0\lambda+p'\lambda'+p''\lambda''+p'''\lambda'''\\
-q&=\phantom{p^0\lambda+{}}q'\lambda'+q''\lambda''+q'''\lambda'''\\
-r&=\phantom{p^0\lambda+p'\lambda'+{}}r''\lambda''+r'''\lambda'''\\
-s&=\phantom{p^0\lambda+p'\lambda'+p''\lambda''+{}}s'''\lambda'''
\end{aligned}
\]
and the probable errors of these determinations, setting the probable error of the observations \(=1\):
\SourceLeaf{315}
\[
\begin{aligned}
\text{for }p\;\text{. . . . .}\quad&\BareRoot{(\alpha p^0p^0+\beta'p'p'+\gamma''p''p''+\delta'''p'''p''')}\\[5pt]
\text{» }q\;\text{. . . . .}\quad&\BareRoot{(\beta'q'q'+\gamma''q''q''+\delta'''q'''q''')}\\[5pt]
\text{» }r\;\text{. . . . .}\quad&\BareRoot{(\gamma''r''r''+\delta'''r'''r''')}\\[5pt]
\text{» }s\;\text{. . . . .}\quad&s'''\BareRoot{\delta'''}=\BareRoot{\frac{1}{\delta'''}}\\[10pt]
\text{» }r\;\text{. . . . .}\quad&\BareRoot{\left(\frac{1}{\gamma''}+\frac{\delta''\delta''}{\gamma''\gamma''\delta'''}\right)}\mathpunct{\cdot}
\end{aligned}
\]
\begin{center}\rule{.18\textwidth}{.35pt}\end{center}

\needspace{12\baselineskip}
\begin{center}
\pdfbookmark[1]{13. Initial state and elements of a planetary orbit}{en-zusatz-013}
[13.]
\end{center}
\begin{center}
Relation of the initial state to the elements [of a planetary orbit].
\end{center}
\begin{center}
\begin{tabular}{@{}ll@{}}
\(r\) . . . . . . . . . . . & Radius vector\\
\(v\) . . . . . . . . . . . & Longitude in the orbit\\
\(\lambda\) . . . . . . . . . . . & Longitude on the ecliptic\\
\(\beta\) . . . . . . . . . . . & Latitude\\
\(\AscendingNode\) . . . . . . . . . . . & Longitude of the ascending node\\
\(i\) . . . . . . . . . . . & Inclination of the orbit\\
\(e=\sin\varphi\) . . . . & Eccentricity\\
\(p\) . . . . . . . . . . . & semiparameter\\
\(\omega\) . . . . . . . . . . & Perihelion\\
\(t\) . . . . . . . . . . . & Time\\
\(k\) . . . . . . . . . . & Constant \(=\BareRoot{\odot}\)
\end{tabular}
\end{center}
\[
\begin{aligned}
1)\quad&\operatorname{tang}\beta=\operatorname{tang}i\sin(\lambda-\AscendingNode)\\[6pt]
2)\quad&\frac{\mathrm{d}\beta}{\cos\beta^2\,\mathrm{d}\lambda}=\operatorname{tang}i\cos(\lambda-\AscendingNode)\\[6pt]
3)\quad&\frac{rr\,\mathrm{d}v}{k\,\mathrm{d}t}=\BareRoot{p}
\end{aligned}\qquad\begin{aligned}
4)\quad&\frac{r^3\mathrm{d}v^2}{\odot\,\mathrm{d}t^2}-1=e\cos(v-\omega)\\[6pt]
5)\quad&\frac{rr\,\mathrm{d}r\,\mathrm{d}v}{\odot\,\mathrm{d}t^2}=e\sin(v-\omega)\\[6pt]
6)\quad&\frac{2}{r}-\frac{rr\,\mathrm{d}v^2+\mathrm{d}r^2}{\odot\,\mathrm{d}t^2}=\frac{1}{a}
\end{aligned}
\]
\[
\begin{aligned}
7)\quad&2\operatorname{Arc\,tang}\left\{\BareRoot{\frac{1-e}{1+e}}\cdot\operatorname{tg}\tfrac12(v-\omega)\right\}\\[5pt]
&\quad-\frac{e\BareRoot{(1-ee)}\mathord{.}\sin(v-\omega)}{1+e\cos(v-\omega)}-k\int\frac{\mathrm{d}t}{a^{\frac32}}=\varepsilon-\omega.
\end{aligned}
\]
\begin{center}\rule{.18\textwidth}{.35pt}\end{center}

\needspace{10\baselineskip}
\SourceLeaf{316}
\begin{center}
\pdfbookmark[1]{14. Correction of the elements from four oppositions}{en-zusatz-014}
[14.]
\end{center}
\begin{center}
\{On correcting the elements of a planet\\from four observed oppositions.\}
\end{center}
If the elements of a planet are already known so accurately that the adopted values differ very little from the true ones, and observations of four oppositions are available, the elements can be corrected more readily and simply than if the four given positions of the planet had been chosen arbitrarily. The theory of this investigation has already been set out in the paper »Disquisitio de elementis ellipticis Palladis«. Here follow a few practical remarks applicable to the calculation of oppositions and the like in general.

First the epoch must be corrected. Calculate the geocentric longitude and latitude of the planet from any observation, preferably one belonging to one of the middle oppositions. From these, using the radius vector obtained by the known formulas from the unchanged epoch, calculate the heliocentric longitude and latitude, and from these the longitude in the orbit. After applying the perturbations to this longitude (if formulas for them are already available), derive the mean anomaly from it. Comparison with the mean anomaly obtained from the unchanged epoch gives the change in the epoch. If no observations are given and only the calculated longitudes and latitudes at the time of the four oppositions are available, one of these longitudes must be chosen. It is better, however, to make the observations oneself than to rely on other people's calculations.

Now calculate the four oppositions provisionally using the epoch corrected in this way and keeping the other elements unchanged. Earlier calculations can be used here with sufficient accuracy. The most convenient procedure for calculating an opposition is as follows.

If observations from several places are available, select the observations from the place that supplied the most. From the stated times of transit across the meridian, determine the times of culmination of the planet at two-day intervals throughout the period covered by all the observations. In a preliminary calculation for a day in the middle of the observation period, determine the distance of the planet from the Earth, and from this the time it takes light to travel from the planet to the Earth. This time must be subtracted from the times of culmination, thereby allowing for aberration. Now derive the mean anomaly from the corrected epoch by subtracting the longitude of perihelion at the time of the epoch. From this, using the daily tropical motion, determine the mean anomalies for the chosen days, and from these the right ascensions and declinations. To allow for nutation, use the true longitude of the node, obtained by adding the nutation in longitude (\textsc{Bohnenberger}'s Astron. p. 672) to the mean longitude given by the elements. Apply the parallax according to the method explained in the Theoria motus Corpor. Coel. art. 59 or 70. It is easy to see, moreover, why the calculation is carried out at two-day intervals even when no observations were made on some of those days. Differences provide a very convenient check on the calculation, so that no error can escape notice, and precise interpolation then gives the calculations for \textls[150]{all} days.

Compare the right ascensions and declinations thus obtained with those observed and determine from them the mean deviations in right ascension and in declination. By adding these deviations to the calculated values, derive the geocentric longitude for the day of opposition, which is very soon found by \SourceLeaf{317}comparing the observations with the calculated solar longitudes. Determine the same longitude at a time differing by an arbitrary amount (say a few hours) from the time previously assumed, and then use interpolation to find the instant at which the longitudes of the Sun and the planet differ by exactly \(180^{0}\). In the calculation for the Sun, moreover, find the \textls[150]{true} longitude at the time of culmination corrected for the aberration of the planet, that is, add the Sun's aberration to the longitude obtained from the tables, which already includes it.

If only a few observations are available (say up to six), one may also calculate the right ascensions and declinations for the observation days alone, if that seems preferable.

In the preliminary calculation of the oppositions one may, if necessary, neglect aberration, nutation and parallax. If the oppositions are to be calculated only once, these must be taken into account.

From the longitudes and latitudes found at the time of the four oppositions, derive the corrections to the individual elements by the method given in the paper de Elementis Palladis.

\par\medskip\begin{center}\rule{.22\textwidth}{.3pt}\end{center}

\needspace{10\baselineskip}
\hypertarget{en-native-317-zusatz15}{}
\begin{center}
\pdfbookmark[1]{15. Differential formulas for calculating oppositions}{en-zusatz-015}
[15.]
\end{center}
\begin{center}
Differential formulas for calculating oppositions.
\end{center}
\begin{center}
\begin{tabular}{@{}ll@{}}
\(\lambda\) & calculated heliocentric longitude\\
\(\lambda^{\prime}\) & observed heliocentric longitude\\
\(\omega\) & perihelion\\
\(v\) & true anomaly\\
\(E\) & eccentric anomaly\\
\(e=\sin\varphi\) & eccentricity\\[5pt]
\(r\) & radius vector\\
\(a\) & semimajor axis\\
\(i\) & inclination of the orbit\\
\(\AscendingNode\) & node\\
\(\vartheta\) & heliocentric latitude\\
\(\beta\) & geocentric latitude\\[5pt]
\(n\) & days since the epoch\\
\(\mathord{7}\) & daily motion
\end{tabular}
\end{center}
\[
\begin{aligned}
\frac{\sin2(\lambda-\AscendingNode)}{\sin2(v+\omega-\AscendingNode)}&=A,\\[5pt]
\frac{Aaa\cos\varphi}{rr}&=B,\\[5pt]
\frac{Aaa\sin E(2-ee-e\cos E)}{rr}&=C,
\end{aligned}
\]
\[
\begin{aligned}
\mathrm{d}\lambda={}&B\mathord{.}\mathrm{dEp.}+nB\mathord{.}\mathrm{d}\mathord{7}+(A-B)\mathrm{d}\omega+C\mathord{.}\mathrm{d}\varphi\\
&+(1-A)\mathrm{d}\AscendingNode-\tfrac12\operatorname{tang}i\sin2(\lambda-\AscendingNode)\mathrm{d}i;
\end{aligned}
\]
\[
\frac{\sin\beta\sin(\beta-\vartheta)}{\sin\vartheta}=D,\qquad
\sin\beta\cos(\beta-\vartheta)\cos\vartheta=\mathrm{E},
\]
\[
\frac{Da\operatorname{tang}\varphi\sin v}{r}=F,\qquad
\frac{Da\cos\varphi\cos v}{r}=G,
\]
\[
\begin{aligned}
\mathrm{d}\beta={}&-F\mathord{.}\mathrm{dEp.}+\left(\frac{2D}{3\mathord{7}}-nF\right)\mathrm{d}\mathord{7}+F\mathord{.}\mathrm{d}\omega+G\mathord{.}\mathrm{d}\varphi\\
&-\frac{\mathrm{E}}{\operatorname{tang}(\lambda^{\prime}-\AscendingNode)}\mathrm{d}\AscendingNode
+\frac{\mathrm{E}}{\sin i\cos i}\mathrm{d}i.
\end{aligned}
\]
\SourceLeaf{318}
\Needspace{9\baselineskip}
\begin{center}
Example. Opposition of Pallas in 1807.
\end{center}
[With the values in Disquisitio de elementis ellipticis Palladis \mbox{art. 2. 3. 8}
\begin{center}

\end{center}
[and the readily obtained
\[
E=93^{0}\,46^{\prime}\,4^{\prime\prime}\qquad \log r=0{,}44916
\]
the calculation gives:]
\begin{center}
\GaussNewcommand{\arraystretch}{1.4}
%
\end{center}
\[
\begin{aligned}
\mathrm{d}\lambda={}&0{,}99584\,\mathrm{dEp.}+1579{,}03\,\mathrm{d}\mathord{7}+2{,}00486\,\mathrm{d}\varphi\\
&+0{,}06456\,\mathrm{d}\omega-0{,}06040\,\mathrm{d}\AscendingNode-0{,}33750\,\mathrm{d}i
\end{aligned}
\]
\[
\begin{aligned}
\mathrm{d}\beta={}&-0{,}08089\,\mathrm{dEp.}-67{,}22\,\mathrm{d}\mathord{7}-0{,}09970\,\mathrm{d}\varphi\\
&+0{,}08089\,\mathrm{d}\omega-0{,}46359\,\mathrm{d}\AscendingNode+1{,}22803\,\mathrm{d}i.
\end{aligned}
\]
\par\medskip\begin{center}\rule{.22\textwidth}{.3pt}\end{center}

\needspace{12\baselineskip}
\SourceLeaf{319}
\pdfbookmark[1]{16. On the Zodiacs of Celestial Bodies}{en-zusatz-016}
\begin{center}
[On the Zodiacs of Celestial Bodies.]
\end{center}

\begin{center}
[16.]
\end{center}

\par\noindent\rule{\textwidth}{.3pt}\par

\noindent\small Astronomische Nachrichten. Vol. XXVII. No. 625. Page 1. January 29, 1848.\normalsize

\par\noindent\rule{\textwidth}{.3pt}\par

\begin{center}
Letter from Privy Court Councillor \textsc{Gauss} to the Editor.

Göttingen, November 23, 1847.
\end{center}

The second set of elements of Iris, published in No. 615 of the A.\,N. and calculated by Prof. \textsc{Goldschmidt} immediately after September 19\textsuperscript{th}, continued to agree well with the observations in the following two months (on November 17\textsuperscript{th} and 18\textsuperscript{th} the difference from Mr. \textsc{Rümker}'s meridian observation was \(16^{\prime\prime}\) in R.A.\ and \(2^{\prime\prime}\) in declination). We are therefore justified in regarding these elements as already a very close approximation, and I accordingly asked Prof. \textsc{Goldschmidt} to use them to calculate the zodiac of Iris. I give the result of this work below, as it may help in searching earlier observations for the same object.

In taking up again on this occasion the paper\HistoricalNoteEight{Vol. VI, p. 106.]} in which, 44 years ago, I gave the general method of determining the boundaries of such a zodiac, I see that I already indicated the exceptional cases in which the region of the celestial sphere where a celestial body orbiting the Sun according to \textsc{Kepler}'s laws can appear geocentrically has either no boundary at all or only one, although in the former case the method gives one closed
\SourceLeaf{320}curve and in the latter two such curves. I also raised the question there of what the curves obtained by calculation actually mean in such exceptional cases. At the time I confined myself to these hints, since a fuller treatment would have been a hors d’oeuvre there, and I also wished to leave others the pleasure of working on a mathematical problem that I considered far from uninteresting. In the long interval since then the question has entirely slipped my mind, but as I have heard of no one else taking it up, I shall use this opportunity to give at least the essentials needed to answer it.

A geocentric position of the planet (or comet) in question is obtained by combining a point of its orbit with a point of the Earth's orbit, but one and the same geocentric position can also arise from two, three, or four different combinations. To make the construction clear, pass a plane through the Sun perpendicular to the straight line representing a given geocentric position on the celestial sphere, and project both the Earth's orbit and the planet's orbit orthographically onto that plane. Both projections are ellipses, or more generally conic sections, which will intersect either nowhere, twice, or four times. A tangency is to be regarded as the coalescence of two intersections. Each intersection represents a geocentric position that either coincides with the given position or lies opposite to it on the celestial sphere. This depends on whether the point of the planet's orbit or the point of the Earth's orbit is higher, the two points having the same projection. The upper side of the plane of projection is taken to be the side on which the given geocentric position lies.

It follows that an arbitrary point on the celestial sphere, taken as a possible geocentric position, can correspond to no combination at all, to one combination, or to two, three, or four combinations. For a given planet, the entire surface of the celestial sphere is thus divided into regions. The curves determined by my method are, generally speaking, simply the dividing curves between two regions of the sphere, where the points on one side can be geocentric positions in two more ways than those on the
\SourceLeaf{321}other side. The points on the dividing curves mark the transition, that is, they can be geocentric positions in one more way than the points on one side and in one fewer way than the points on the other. One can also give a criterion for deciding a priori on which side of the dividing curve there are two more solutions than on the other, a matter on which I will not dwell at present\HistoricalNoteEight{See Note 17.]}.

All the planets known thus far have orbits such that the dividing curves found by the theory are always actual boundaries. There are two dividing curves that partition the celestial sphere into three regions. Two are isolated regions into which no geocentric positions fall at all. The third, a belt between them, contains all the geocentric positions. Each point within the belt can be a geocentric position in two ways and each point on the boundary in one way.

One can, however, imagine hypothetical orbits\HistoricalNoteDouble{See Note 18.]} (several cometary orbits may fall into this case, though I have made no investigation of the matter so far) for which two boundaries again divide the celestial sphere into three parts. One part contains no geocentric positions at all, another contains the geocentric positions that occur in two ways, and the third contains the points that can be geocentric positions in four different ways.

There is still more variety if one dividing curve crosses itself once or twice, forming a single or a double loop. In the first case it will cut off two regions from the belt-shaped part, and in the second case three, in which there are 4 and 0 or 4, 0, 4 solutions, respectively.

An orbit that interlocks with the Earth's orbit like a link in a chain is different again. In such a case there is only one connected boundary curve, and thus two distinct regions. The points in one part can be geocentric positions in one way and those in the other in three ways.

\needspace{29\baselineskip}
\SourceLeaf{322}
\begin{center}
Zodiac of Iris.
\end{center}
\begingroup\small
\setlength{\tabcolsep}{7pt}
\GaussNewcommand{\arraystretch}{1.15}
\begin{center}

\end{center}
\endgroup
\par\medskip\begin{center}\rule{.22\textwidth}{.3pt}\end{center}

\needspace{10\baselineskip}
\hypertarget{en-native-322-zusatz17}{}
\pdfbookmark[1]{17. Zodiac on the celestial sphere}{en-zusatz-017}
\begin{center}
[17.]

Zodiac on the celestial sphere.

Oct. 28, 1847.
\end{center}

For every point on the celestial sphere, there may be no combination, one combination, or more than one combination that makes one planet visible at that point from the other, that is, there is a definite number of solutions. Each time a limit line is crossed, the number of solutions changes by 2. As long as the limit line is not encountered along any given path on the celestial sphere, however, the number of solutions remains unchanged. The question now is how to distinguish the side of the limit with two more solutions from the other side with two fewer. The following considerations serve this purpose.

1. Let \(p\) be a point of the planetary orbit from which the points of the other orbit are projected onto the celestial sphere, \(P\) the \SourceLeaf{323}corresponding point of the other orbit, and \(\Pi\) the point on the line of nodes where the tangents to the two planetary orbits at \(p\) and \(P\) intersect. Further, let
\[
p\Pi=n,\qquad P\Pi=N,\qquad pP=\Delta,
\]
\(S\) be any other fixed point on the line of nodes (for example, the Sun). The three figures are to be imagined in three different planes: I in the plane through \(\Pi pP\), II in the plane through \(\Pi Sp\), and III in the plane through \(\Pi SP\). We further denote by
\begin{quote}
\noindent \(p,P\) the angles of planes II and III with I,\\
\(q,Q\) the angles \(p\Pi S,P\Pi S\),\\
\(u,U\) the angles \(\Pi pP,\Pi Pp\),\\
\(r,R\) the radii of curvature of the two orbits at \(p\) and \(P\).
\end{quote}

Now let \(p^{\prime},P^{\prime}\) be two other corresponding points, with \(\Pi^{\prime}\) the associated point on the line of nodes. Assume \(\Pi\Pi^{\prime}=\delta\) to be infinitesimal. Then the perpendiculars from \(p^{\prime},P^{\prime}\) to \(pP\) are:
\[
p^{*}p^{\prime}=\frac{\delta r\sin q\sin u}{n}\mathpunct{\raisebox{.45ex}{\normalfont,}}\qquad
P^{*}P^{\prime}=\frac{\delta R\sin Q\sin U}{N}\mathpunct{\cdot}
\]

Further, let \(p^{\prime\prime},P^{\prime\prime}\) be two other points on the tangents \(p\Pi,P\Pi\), such that \(p^{\prime\prime}P^{\prime\prime}\) is parallel to \(pP\) and \(\frac{pp^{\prime\prime}}{p\Pi}=\frac{PP^{\prime\prime}}{P\Pi}=\omega\) is infinitesimal. Let a plane through \(p^{\prime\prime}P^{\prime\prime}\) perpendicular to I meet the curves at \(p^{\prime\prime\prime},P^{\prime\prime\prime}\), and let \(p^{\mathrm{IV}},P^{\mathrm{IV}}\) be the feet of the perpendiculars from \(p^{\prime\prime\prime},P^{\prime\prime\prime}\) to I. We then have
\[
\begin{aligned}
p^{\prime\prime\prime}p^{\mathrm{IV}}&=p^{\prime\prime}p^{\prime\prime\prime}\mathord{.}\sin p=\frac{nn\omega\omega}{2r}\sin p\\[5pt]
P^{\prime\prime\prime}P^{\mathrm{IV}}&=P^{\prime\prime}P^{\prime\prime\prime}\mathord{.}\sin P=\frac{NN\omega\omega}{2R}\sin P\\[5pt]
p^{\prime\prime\prime}p^{\mathrm{IV}}\mathord{.}p^{*}p^{\prime}&=\frac{\delta\omega\omega n\sin p\sin q\sin u}{2}\\[5pt]
P^{\prime\prime\prime}P^{\mathrm{IV}}\mathord{.}P^{*}P^{\prime}&=\frac{\delta\omega\omega N\sin P\sin Q\sin U}{2}\mathpunct{\cdot}
\end{aligned}
\]

But it is easy to see that \(n\sin u=N\sin U\) is the perpendicular from \(\Pi\) to \(pP\). Furthermore, \(\sin p\sin q=\sin P\sin Q={}\) sine of the angle that the line \(\Pi S\) makes with plane I and hence with the perpendicular just mentioned. We easily conclude that \(n\sin p\sin q\sin u=N\sin P\sin Q\sin U\) is simply the shortest distance between the straight lines \(pP,\Pi S\).

\SourceLeaf{324}The final result is therefore
\[
p^{\prime\prime\prime}p^{\mathrm{IV}}\mathord{.}p^{*}p^{\prime}=P^{\prime\prime\prime}P^{\mathrm{IV}}\mathord{.}P^{*}P^{\prime}.
\]
If, therefore, \(p^{\prime\prime\prime}p^{\mathrm{IV}}>P^{\prime\prime\prime}P^{\mathrm{IV}}\), then \(p^{*}p^{\prime}<P^{*}P^{\prime}\), and conversely. The first inequality indicates that a straight line drawn parallel to \(p^{\prime\prime\prime}P^{\prime\prime\prime}\) from \(p\), on the one hand, and \(S\), on the other, lie on opposite sides of I. The second indicates that the projections onto the celestial sphere of the two straight lines \(p^{\prime}P^{\prime}\) and \(pP^{\prime}\) (the latter lying only a 2\textsuperscript{nd}-order infinitesimal away from the limit line) lie on the same side of the projection of \(pP\).

The desired criterion is easily derived from this and can be stated as follows:

[Let] \(B\) [be the] outer planetary orbit as seen on the celestial sphere from the Sun. This great circle divides the celestial sphere into two halves (1) and (2). Let (1) be the half in which the heliocentric position of the inner planet appears. The region with two more solutions then lies with respect to a segment \(LL^{\prime}\) of the limit in the same way as (1) lies with respect to \(B\), taking corresponding senses as forward along \(LL^{\prime}\) and \(B\). This assumes that the planet in the outer orbit is the one being observed. In the opposite case the relation is reversed.

In symbols the criterion can be expressed more generally as follows:

Let \(l,l^{\prime}\) be two points on a limit infinitely close to one another, \(p,p^{\prime}\) the corresponding heliocentric positions of the planet from which [the observation is made], \(P,P^{\prime}\) those of the planet being observed, and \(a\) a point near \(ll^{\prime}\) on the side with two more solutions than the other. Then, if the congruence sign \(\equiv\) [denotes] the same orientation and a prefixed \(-\) sign denotes the opposite orientation, we have:
\[
ll^{\prime}a\equiv PP^{\prime}p\equiv-pp^{\prime}P.
\]
\begin{center}\rule{.22\textwidth}{.3pt}\end{center}

\needspace{10\baselineskip}
\SourceLeaf{325}
\pdfbookmark[1]{18. Zodiac[u]s}{en-zusatz-018}
\begin{center}
[18.]

Zodiac[u]s.
\end{center}

[To obtain an example of the case in which two limits divide the celestial sphere into several regions, with some regions containing no geocentric positions at all, others containing points that can be geocentric positions in two ways, and still others containing points that can be geocentric positions in four ways, choose the following for the]
\[
\begin{aligned}
\text{Outer orbit}\quad &k=1&\qquad e&=0\\
\text{Inner orbit}\quad &k^{\prime}=0{,}8&g^{\prime}&=270^{0}
\end{aligned}
\qquad [i=90^{0}]
\]
[where the notation is the same as in the paper »Über die Grenzen der geocentrischen Örter etc.« Vol. VI p. 106. We then have the]
\[
\begin{aligned}
\text{Formulas:}\qquad &\cos t^{\prime}=\frac{k^{\prime}}{k}\cos t\\[5pt]
&r^{\prime}=\frac{k^{\prime}}{1-e^{\prime}\sin t^{\prime}}\\[5pt]
&r^{\prime}\cos t^{\prime}-k\cos t=\Delta\cos\alpha\cos\beta\\[5pt]
&-k\sin t=\Delta\sin\alpha\cos\beta\\[5pt]
&r^{\prime}\sin t^{\prime}=\Delta\sin\beta.
\end{aligned}
\]

[In this case there are two separate limit lines that can cross themselves, and the] critical point [occurs for]
\[
\sin t^{\prime}=\BareRoot[3]{\frac{1-\dfrac{k^{\prime}k^{\prime}}{kk}}{e^{\prime}}}\mathpunct{\cdot}
\]
[Four types of limits are to be distinguished here, for which the following numbers give examples:]
\begin{center}
Orbit I.\\[3pt]
Critical point \(t=90^{0}\)\\
\(e^{\prime}=0{,}36\)\\
\(\log e^{\prime}=9{,}55630\)\par\smallskip

\end{center}

[The calculation has been carried out only for the northern limit line, and for that line] therefore, in the symmetric configuration, the transition [from one type to another can be represented by the following figures:]
\SourceLeaf{327}
\begin{center}
%
\end{center}

[The north pole of the inner orbit is to be imagined at the center of the figures. The numbers in the figures denote the number of ways in which the respective regions of the celestial sphere can be geocentric positions.]
\begin{center}\rule{.22\textwidth}{.3pt}\end{center}

\clearpage
\SourceLeaf{328}
\pdfbookmark[1]{Remarks on the Supplements}{en-zusaetze-bemerkungen}
\begin{center}
\textbf{REMARKS.}
\end{center}

Notes [2], [4], [5], [13], [15] are found in a notebook, [3], [9], [10], [17], [18] on loose sheets, [1] and [12] in \textsc{Gauss}'s copies of the Berliner Astronomisches Jahrbuch for 1805 and 1818, and [6] in \textsc{Gauss}'s copy of \textsc{Vega}, log.-trig. Handbuch, Leipzig, 1797. Notes [7], [8], [11], [16] have already been published in the places indicated. Note [14] is taken from a notebook entitled »Abhandlungen von \textsc{Carl Friedrich Gauss}, Erstes Heft«, which was kindly made available by Professor \textsc{Jacobi} in Göttingen and comes from the papers of \textsc{Wilhelm Weber}. The name inscription »\textsc{J. H. Westphal}, Danzig 1818« is found inside the binding. In addition to some copies of papers by \textsc{Gauss}, the notebook contains notes of the same kind as Note [14], which appear to derive from lectures or other oral communications by \textsc{Gauss}.

The second part of Note [6] has also been included, although it has no direct connection with Articles 88---90. Compare Vol. VIII, p. 128.

The formulas in Note [15] are already found in the Disquisitio de elementis ellipticis Palladis (Vol. VI, pp. 17---18). Here they are put into a form more suited to numerical calculation. The result of the numerical example is also found there on p. 19. The discrepancy in the value of \(C\) arises because an arithmetic error in Note [15] was corrected for publication.

The loose sheets in the papers contain further individual derivations and calculations concerning the limits of the geocentric positions of celestial bodies (zodiac, Notes [16]---[18]). Preparing them for publication proved impracticable because they were too fragmentary.

Minor changes to the original text had to be made in several places.
\begin{flushright}
\textsc{Brendel}.
\end{flushright}
\begin{center}
\rule{0.3\linewidth}{0.4pt}
\end{center}

\clearpage
\thispagestyle{empty}
\SourceLeaf{329}\pdfbookmark[0]{On Parabolic Motion}{en-parabolische-bewegung}\hypertarget{en-parabolische-bewegung}{}\zlabel{en-parabolische-bewegung}
\vspace*{1.6in}
\begin{center}
{\Large ON PARABOLIC MOTION.\par}
\end{center}
\clearpage
\fancyhead[L]{\small ON PARABOLIC MOTION}
\SourceLeaf{331}\pdfbookmark[1]{Posthumous Papers and Correspondence}{en-parabolisch-nachlass}
\begin{center}
{\large POSTHUMOUS PAPERS AND CORRESPONDENCE.\par}
\bigskip
[I. On the Determination of Cometary Orbits.]\par
\medskip
\pdfbookmark[2]{1. Parabolic Motion. Time from Two Radius Vectors and the Chord.}{en-parabolisch-001}[1.]\par
\medskip
Parabolic motion.\par
\medskip

Time from two radius vectors and the chord.
\medskip

[Notation as in Theoria motus corporum coelestium, Article~108.]
\end{center}
\[
\begin{aligned}
r&=\tfrac{1}{2}p(1+\theta\theta),\qquad r'=\tfrac{1}{2}p(1+\theta'\theta')\\
\rho&=p(\theta'-\theta)\eta,\qquad \eta=\tfrac{1}{2}\BareRoot{(4+(\theta'+\theta)^2)}
\end{aligned}
\]
\[
r'+r=\tfrac{1}{4}p(4+2\theta\theta+2\theta'\theta')=\tfrac{1}{4}p(4\eta\eta+(\theta'-\theta)^2)
\]
\[
r'+r+\rho=\tfrac{1}{4}p(2\eta+\theta'-\theta)^2,\qquad
r'+r-\rho=\tfrac{1}{4}p(2\eta-\theta'+\theta)^2.
\]

If, then, we set
\[
\BareRoot{(r'+r+\rho)}=m,\qquad \pm\BareRoot{(r'+r-\rho)}=n,
\]
taking the upper or lower sign according as the motion amounts to less or more than \(180^0\), we have
\[
\begin{aligned}
m&=\BareRoot{p}\,.(\eta+\tfrac{1}{2}\theta'-\tfrac{1}{2}\theta)\\
&=\frac{\rho}{(\theta'-\theta)\BareRoot{p}}+\frac{(\theta'-\theta)\BareRoot{p}}{2}\\[.5ex]
n&=\BareRoot{p}\,.(\eta-\tfrac{1}{2}\theta'+\tfrac{1}{2}\theta)\\
&=\frac{\rho}{(\theta'-\theta)\BareRoot{p}}-\frac{(\theta'-\theta)\BareRoot{p}}{2}\mathpunct{\cdot}
\end{aligned}
\]
Hence
\[
m-n=(\theta'-\theta)\BareRoot{p};
\]
furthermore,
\[
r'-r=\tfrac{1}{2}p(\theta'-\theta)(\theta'+\theta),
\]
so that
\[
\frac{2(r'-r)}{m-n}=(\theta'+\theta)\BareRoot{p},
\]
\SourceLeaf{332}[which gives]
\[
\begin{aligned}
\theta\BareRoot{p}&=\frac{2(r'-r)-(m-n)^2}{2(m-n)}\\[.5ex]
\theta'\BareRoot{p}&=\frac{2(r'-r)+(m-n)^2}{2(m-n)}\mathpunct{\cdot}
\end{aligned}
\]

We also have
\[
\begin{aligned}
\rho\rho&=pp(\theta'-\theta)^2\eta\eta\\
&=pp(\theta'-\theta)^2+\tfrac{1}{4}pp(\theta'-\theta)^2(\theta'+\theta)^2\\
&=pp(\theta'-\theta)^2+(r'-r)^2
\end{aligned}
\]
[or, since \(2\rho=mm-nn\),]
\[
\frac{\rho\rho-(r'-r)^2}{(m-n)^2}=p=\frac{(mm-nn)^2-4(r'-r)^2}{4(m-n)^2}\mathpunct{\cdot}
\]

[If \(t\) and \(t'\) are the respective times elapsed since the passage through perihelion, we thus have]
\[
\begin{aligned}
t&=\frac{p^{\frac{3}{2}}}{6k}(3\theta+\theta^3)=\frac{p}{2k}\theta\BareRoot{p}+\frac{1}{6k}(\theta\BareRoot{p})^3\\[.5ex]
&=\frac{1}{48k(m-n)^3}\Bigl\{(2(r'-r)-(m-n)^2)^3\\
&\qquad-3(2(r'-r)-(m-n)^2)(4(r'-r)^2-(mm-nn)^2)\Bigr\}\\[.5ex]
&=\frac{1}{12k(m-n)^3}\Bigl\{-4(r'-r)^3+3(r'-r)(m-n)^2(mm+nn)\\
&\qquad-(m-n)^4(mm+mn+nn)\Bigr\}
\end{aligned}
\]
[and similarly]
\[
\begin{aligned}
t'&=\frac{1}{12k(m-n)^3}\Bigl\{-4(r'-r)^3+3(r'-r)(m-n)^2(mm+nn)\\
&\qquad+(m-n)^4(mm+mn+nn)\Bigr\}.
\end{aligned}
\]

Hence
\[
\begin{aligned}
\mathrm{[I]}\quad&t'-t=\frac{1}{6k}(m^3-n^3)\\[1ex]
\mathrm{[II]}\quad&\tfrac{1}{2}(t'+t)=\frac{1}{6k}\left\{-2\left(\frac{r'-r}{m-n}\right)^2+\frac{3(r'r'-rr)}{m-n}\right\}\mathpunct{\cdot}
\end{aligned}
\]

The latter formula alone is more easily obtained as follows:
\[
\begin{aligned}
&\tfrac{1}{2}(t'+t)=\frac{p^{\frac{3}{2}}}{12k}(\theta'+\theta)(3+\theta'\theta'-\theta'\theta+\theta\theta)\\
&\qquad=\frac{p^{\frac{3}{2}}}{12k}(\theta'+\theta)\left(\frac{3(r'+r)}{p}-\tfrac{1}{2}(\theta'+\theta)^2\right)\\[.5ex]
&\qquad=\frac{r'+r}{4k}\cdot\frac{2(r'-r)}{m-n}-\frac{1}{24k}\left(\frac{2(r'-r)}{m-n}\right)^3\\[.5ex]
\mathrm{[II^{*}]}\quad&\qquad=\frac{1}{2k}\cdot\frac{r'r'-rr}{m-n}-\frac{1}{3k}\left(\frac{r'-r}{m-n}\right)^3\mathpunct{\cdot}
\end{aligned}
\]
\begin{center}\rule{.3\linewidth}{.4pt}\end{center}

\clearpage
\SourceLeaf{333}\pdfbookmark[2]{2. Calculating the Chord from the Time}{en-parabolisch-002}
\begin{center}
[2.]\par
\medskip
On calculating the chord \(\rho\) from the time \(=T\;[=t'-t]\), a[nd the] sum of the two rad[ii] \(=r+r'\).
\end{center}
\[
6kT=(r+r'+\rho)^{\frac{3}{2}}-(r+r'-\rho)^{\frac{3}{2}}.
\]

Let
\[
\frac{\BareRoot{\left(1+\frac{\rho}{r+r'}\right)}-\BareRoot{\left(1-\frac{\rho}{r+r'}\right)}}{\BareRoot{8}}=\sin\psi
\]
\[
\frac{1-\BareRoot{\left(1-\frac{\rho\rho}{(r+r')^2}\right)}}{4}=\sin\psi^2
\]
\[
\frac{1+\BareRoot{\left(1-\frac{\rho\rho}{(r+r')^2}\right)}}{2}=\cos2\psi
\]
\[
\frac{\BareRoot{\left(1+\frac{\rho}{r+r'}\right)}+\BareRoot{\left(1-\frac{\rho}{r+r'}\right)}}{2}=\BareRoot{\cos2\psi}
\]
\[
\mathrm{[I]}\qquad \frac{\rho}{\BareRoot{8}\,.(r+r')}=\sin\psi\,.\BareRoot{\cos2\psi}.
\]

[Also, if we set temporarily \(t=\BareRoot{\left(1+\frac{\rho}{r+r'}\right)}\) and \(u=\BareRoot{\left(1-\frac{\rho}{r+r'}\right)}\),]
\[
\begin{aligned}
6kT&=(r+r')^{\frac{3}{2}}(t-u)(tt+tu+uu)\\
&=(r+r')^{\frac{3}{2}}(t-u)\left(3-\frac{(t-u)^2}{2}\right)
\end{aligned}
\]
[hence, since] \(\frac{t-u}{\BareRoot{8}}=\sin\psi\):
\[
\mathrm{[II]}\qquad \frac{3}{\BareRoot{2}}\frac{kT}{(r+r')^{\frac{3}{2}}}=\sin3\psi.
\]
[Once \(\psi\) has been found from equation II, \(\rho\) follows from equation I.]
\begin{center}\rule{.3\linewidth}{.4pt}\end{center}

\clearpage
\pdfbookmark[2]{3. Determination of the Elements}{en-parabolisch-003}
\begin{center}
[3.]\par
\medskip
On parabolic motion.\par
\medskip
[Determination of the elements from two radius vectors \(r\), \(r'\) and the chord \(\rho\).]
\end{center}

Let
\[
\mathrm{[1]}\qquad \frac{r'-r}{\rho}=\sin\psi,\qquad \frac{\rho}{r'+r}=\sin\varphi.
\]
\SourceLeaf{334}[Using the notation of the Theoria motus, Articles 98 and 108, we have
\[
\begin{gathered}
\frac{p(r'+r)}{2rr'}=1+\cos f\cos F,\qquad
\frac{p(r'-r)}{2rr'}=\sin f\sin F\\
\frac{pp}{rr'}=(\cos f+\cos F)^2;
\end{gathered}
\]
hence
\[
\begin{gathered}
\frac{r'+r}{2p}=\frac{1+\cos f\cos F}{(\cos f+\cos F)^2}\mathpunct{\raisebox{.45ex}{,}}\\
\frac{r'-r}{2p}=\frac{\sin f\sin F}{(\cos f+\cos F)^2}
\end{gathered}
\]
or, since
\[
p=\frac{\rho}{\eta(\theta'-\theta)}\mathpunct{\raisebox{.45ex}{,}}
\]
where
\[
\begin{gathered}
\eta\eta=1+\tfrac14(\theta'+\theta)^2=\frac{1+\cos f^2+2\cos f\cos F}{(\cos f+\cos F)^2}\mathpunct{\raisebox{.45ex}{,}}\\
\theta'-\theta=\frac{2\sin f}{\cos f+\cos F}\mathpunct{\raisebox{.45ex}{,}}
\end{gathered}
\]
we obtain
\[
\begin{gathered}
\frac{\rho}{r'+r}=\sin\varphi=\frac{\sin f\BareRoot{(1+\cos f^2+2\cos f\cos F)}}{1+\cos f\cos F}\\
\frac{r'-r}{\rho}=\sin\psi=\frac{\sin F}{\BareRoot{(1+\cos f^2+2\cos f\cos F)}}\mathpunct{\cdot}
\end{gathered}
\]

From this we obtain
\[
\begin{gathered}
\cos\varphi=\frac{\cos f(\cos f+\cos F)}{1+\cos f\cos F}\mathpunct{\raisebox{.45ex}{,}}\\
\cos\psi=\frac{\cos f+\cos F}{\BareRoot{(1+\cos f^2+2\cos f\cos F)}}\mathpunct{\raisebox{.45ex}{,}}
\end{gathered}
\]
hence]
\[
\mathrm{[2]}\qquad \cos\psi\,\mathrm{tang}\,\varphi=\mathrm{tang}\,f
\]
[from which \(f\) is found.

Furthermore,
\[
\begin{gathered}
\sin\varphi\sin\psi=\frac{\sin f\sin F}{1+\cos f\cos F}\\
\sin\varphi\cos\psi=\frac{\sin f(\cos f+\cos F)}{1+\cos f\cos F}\mathpunct{\raisebox{.25ex}{;}}
\end{gathered}
\]
from which we obtain
\[
\begin{gathered}
\sin\varphi\sin(F-\psi)=\cos f\sin\varphi\sin\psi=\sin f\,\mathrm{tang}\,\psi\cos\varphi\\
\sin\varphi\cos(F-\psi)=\sin f.
\end{gathered}
\]

These equations themselves, or the following equations derived from them,]
\[
\mathrm{tang}\,\psi\cos\varphi=\mathrm{tang}\,(F-\psi)
\]
or
\[
\begin{gathered}
\sin f\sin\psi\,\mathrm{tang}\,\tfrac12\varphi=\sin(2\psi-F)\\
\sin f\sin\psi\,\mathrm{cotang}\,\tfrac12\varphi=\sin F
\end{gathered}
\]
\SourceLeaf{335}[serve to determine \(F\).] The true anomalies [are then] \(F-f\) and \(F+f\).

[We also have
\[
\frac{r'+r}{2p}=\frac{\sin f}{\sin F}\frac{\mathrm{tang}\,\psi}{\sin\varphi\cos\psi}=\frac{\mathrm{tang}\,\tfrac12\varphi}{\sin\varphi\cos\psi^2}\mathpunct{\raisebox{.45ex}{,}}
\]
hence]
\[
q=\left[\frac p2=\right]\tfrac12(r'+r)\cos\tfrac12\varphi^2\,.\cos\psi^2,
\]
[from which \(q\) is known.

To calculate the times elapsed since the passage through perihelion, we have, in the notation of Note 1,
\[
\begin{aligned}
mm&=2(r'+r)\cos(45^0-\tfrac12\varphi)^2\\
nn&=2(r'+r)\sin(45^0-\tfrac12\varphi)^2\\
mn&=(r'+r)\cos\varphi
\end{aligned}
\]
hence
\[
\begin{aligned}
m+n&=2\BareRoot{(r'+r)}\,.\cos\tfrac12\varphi\\
m-n&=2\BareRoot{(r'+r)}\,.\sin\tfrac12\varphi.
\end{aligned}
\]
Now, since
\[
r'-r=(r'+r)\sin\psi\sin\varphi,
\]
we obtain]
\[
\tfrac12(t'+t)=\frac{(r'+r)^{\frac32}\sin\psi\cos\tfrac12\varphi}{6k}(3-2\sin\psi^2\cos\tfrac12\varphi^2).
\]
\begin{center}\rule{.3\linewidth}{.4pt}\end{center}

\clearpage
\pdfbookmark[2]{4. Ratio of Triangle and Sector}{en-parabolisch-004}
\begin{center}
[4.]\par
\medskip
[Ratio of the triangle and the sector between two radius vectors in parabolic motion.]
\end{center}

[From the preceding results we find
\[
\begin{aligned}
m^3-n^3&=2^{\frac32}(r'+r)^{\frac32}\bigl(\cos(45^0-\tfrac12\varphi)^3-\sin(45^0-\tfrac12\varphi)^3\bigr)\\
&=2(r'+r)^{\frac32}\sin\tfrac12\varphi\,.(2+\cos\varphi),
\end{aligned}
\]
hence]
\[
2k(t'-t)=\rho\BareRoot{(r'+r)}\frac{2+\cos\varphi}{3\cos\tfrac12\varphi}\mathpunct{\cdot}
\]

[This gives the sector swept out in the time \(t'-t\)
\[
=\frac{k\BareRoot q}{\BareRoot2}(t'-t)=\frac{\rho(r'+r)}4\frac{2+\cos\varphi}3\cos\psi.
\]

\SourceLeaf{336}For the triangle between \(r\) and \(r'\) we have
\[
\begin{aligned}
&=\tfrac14\BareRoot{\bigl((r'+r+\rho)(r'+r-\rho)(\rho+r'-r)(\rho-r'+r)\bigr)}\\
&=\frac{\rho(r'+r)}4\cos\varphi\cos\psi;
\end{aligned}
\]
hence]
\[
\frac{\mathrm{Sector}}{\mathrm{Triangle}}=\frac{2+\cos\varphi}{3\cos\varphi}\mathpunct{\cdot}
\]
\begin{center}\rule{.3\linewidth}{.4pt}\end{center}

[Expanding the equation \(6k(t'-t)=(r'+r+\rho)^{\frac32}-(r'+r-\rho)^{\frac32}\) gives]
\[
\begin{gathered}
\begin{aligned}
2k(t'-t)=\rho\BareRoot{(r'+r)}\,.\bigl\{1&-\tfrac1{24}a-\tfrac1{128}aa-\tfrac3{1024}a^3\\
&-\bigl[\tfrac{143}{98304}a^4\bigr]\mathrm{etc.}\bigr\}
\end{aligned}\\
\frac{\mathrm{Sector}}{\mathrm{Triangle}}=1+\tfrac13a+\tfrac14aa+\tfrac5{24}a^3+\tfrac{35}{192}a^4+\mathrm{etc.},
\end{gathered}
\]
where \(a=\dfrac{\rho\rho}{(r'+r)^2}\ [=\sin\varphi^2].\)

If we set \(\dfrac{4kk(t'-t)^2}{(r'+r)^3}=\beta,\) we obtain
\[
\beta=a-\tfrac1{12}aa-\tfrac1{72}a^3-\tfrac1{192}a^4-\tfrac1{384}a^5-\mathrm{etc.}
\]
Consequently,
\[
\frac{\mathrm{Triangle}}{\mathrm{Sector}}=1-\tfrac13\beta-\tfrac16\beta\beta-\tfrac19\beta^3-\tfrac{55}{648}\beta^4-\mathrm{etc.}
\]
\begin{center}\rule{.3\linewidth}{.4pt}\end{center}

[The series above in the expression for \(2k(t'-t)\) can be approximated very closely by]
\[
\BareRoot[10]{(1-\tfrac5{12}a)}.
\]
\begin{center}\rule{.3\linewidth}{.4pt}\end{center}

[If we set
\[
\begin{gathered}
\frac{\rho}{r'+r}=\biggr]x=\sin\varphi,\\
\left[\frac{\rho\BareRoot{(r'+r)}}{2k(t'-t)}=\right]y=\frac{3\cos\tfrac12\varphi}{2+\cos\varphi}\mathpunct{\raisebox{.45ex}{,}}
\end{gathered}
\]
we have]
\[
(1+x)^{\frac32}-(1-x)^{\frac32}=\frac{3x}y\mathpunct{\cdot}
\]

[To solve this equation, we can construct a table of the following form.]
\SourceLeaf{337}
\[
\setlength{\arraycolsep}{5pt}
\GaussNewcommand{\arraystretch}{1.08}
\begin{array}{r|r||r|r||r|r||r|r}
\hline
\log x&\log y&\log x&\log y&\log x&\log y&\log x&\log y\\
\hline\hline
-10&&-10&&-10&&-10&\\
8{,}22&0{,}00000&9{,}00&0{,}00018&9{,}32&0{,}00080&9{,}64&0{,}00360\\
8{,}23&1&9{,}01&19&9{,}33&84&9{,}65&377\\
8{,}45&1&9{,}02&20&9{,}34&87&9{,}66&396\\
8{,}46&2&9{,}03&21&9{,}35&92&9{,}67&416\\
8{,}57&2&9{,}04&22&9{,}36&96&9{,}68&436\\
8{,}58&3&9{,}05&23&9{,}37&101&9{,}69&458\\
8{,}64&3&9{,}06&24&9{,}38&105&9{,}70&481\\
8{,}65&4&9{,}07&25&9{,}39&110&9{,}71&505\\
8{,}69&4&9{,}08&26&9{,}40&116&9{,}72&530\\
8{,}70&5&9{,}09&27&9{,}41&121&9{,}73&557\\
8{,}74&5&9{,}10&29&9{,}42&127&9{,}74&585\\
8{,}75&6&9{,}11&30&9{,}43&133&9{,}75&615\\
8{,}77&6&9{,}12&32&9{,}44&140&9{,}76&647\\
8{,}78&7&9{,}13&33&9{,}45&146&9{,}77&680\\
8{,}80&7&9{,}14&35&9{,}46&153&9{,}78&715\\
8{,}81&8&9{,}15&36&9{,}47&161&9{,}79&752\\
8{,}83&8&9{,}16&38&9{,}48&168&9{,}80&791\\
8{,}84&9&9{,}17&40&9{,}49&176&9{,}81&833\\
8{,}85&9&9{,}18&42&9{,}50&185&9{,}82&877\\
8{,}86&10&9{,}19&44&9{,}51&194&9{,}83&924\\
8{,}88&10&9{,}20&46&9{,}52&203&9{,}84&973\\
8{,}89&11&9{,}21&48&9{,}53&213&9{,}85&1026\\
8{,}90&11&9{,}22&50&9{,}54&223&9{,}86&1082\\
8{,}91&12&9{,}23&53&9{,}55&234&9{,}87&1142\\
8{,}92&13&9{,}24&55&9{,}56&245&9{,}88&1205\\
8{,}93&13&9{,}25&58&9{,}57&257&9{,}89&1273\\
8{,}94&14&9{,}26&60&9{,}58&270&9{,}90&1346\\
8{,}95&14&9{,}27&63&9{,}59&283&\text{—}&\text{—}\\
8{,}96&15&9{,}28&66&9{,}60&297&\text{—}&\text{—}\\
8{,}97&16&9{,}29&69&9{,}61&311&\text{—}&\text{—}\\
8{,}98&17&9{,}30&73&9{,}62&327&\text{—}&\text{—}\\
8{,}99&0{,}00017&9{,}31&0{,}00076&9{,}63\mathpunct{\cdot}&0{,}00343&0{,}00&0{,}02558
\end{array}
\]
\begin{center}\rule{.3\linewidth}{.4pt}\end{center}

\clearpage
\SourceLeaf{338}
\pdfbookmark[2]{5. Gauss to Olbers, 7 January 1815}{en-parabolisch-005}
\begin{center}
[5.]\par
\medskip
\textsc{Gauss} to \textsc{Olbers}, Göttingen, 7 January 1815.
\end{center}
\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .\par
In my previous letter I gave you the approximation formula for the time interval
\[
t''-t=3mk\BareRoot{(r+r'')}\,.\BareRoot[10]{\left(1-\tfrac5{12}\frac{kk}{(r+r'')^2}\right)}\text{\begingroup\GaussNewcommand{\thefootnote}{[*]}\footnotemark\endgroup}
\]
\HistoricalDisplayNoteText{Here, unlike in the preceding notes, \(k\) denotes the chord and \(\frac1{6m}\) the constant previously denoted by \(k\), cf. p. 330.]}
and said that it was sufficiently accurate in most cases. I should have said that in practice it would always be more than accurate enough. As long as \(k<\tfrac12(r+r'')\), the error does not yet affect the 5\textsuperscript{th} decimal place. It is a pleasure to see how easily the trials for \(u\) can be carried out with it. Each trial requires only 8 lookups, 3 in the logarithm tables, 4 in the sine tables and one in my auxiliary table for logarithms of sums and differences. To have as little as possible to write, I set \(r\BareRoot{\frac{12}5}=s\) and \(r''\BareRoot{\frac{12}5}=s''\). If one also sets \(\frac{k}{s+s''}=\sin Q\), this gives
\[
\frac{t''-t}{m\BareRoot[4]{\frac{135}4}}=\frac{k\BareRoot{(s+s'')}}{\BareRoot[5]{\sec Q}}\mathpunct{\cdot}
\]

The entire preliminary calculation thus reduces to the following.
\[
\begin{aligned}
\frac{bB}{u+c}&=\operatorname{tang}\theta,&\frac{b''B''}{u+c''}&=\operatorname{tang}\theta'',&\frac Au&=\operatorname{tang}\eta\\[5pt]
\frac{B\BareRoot{\frac{12}5}}{\sin\theta}&=s,&\frac{B''\BareRoot{\frac{12}5}}{\sin\theta''}&=s'',&\frac A{\sin\eta}&=\frac u{\cos\eta}=k.
\end{aligned}
\]

\SourceLeaf{339}\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .\par
The extraordinary ease of these trials makes it fairly immaterial what value of \(u\) one starts with. Still, one can proceed somewhat methodically here too. To avoid groping entirely in the dark, I determine the first value of \(u\) as follows. I set
\[
\frac{\BareRoot[6]{(A^4BB'')}}{\left(\frac{t''-t}{m\BareRoot{18}}\right)^{\frac23}}=\sin P,
\]
\[
u=-\tfrac16(c+c'')+\cos P\cdot\left(\frac{t''-t}{m\BareRoot{18}}\right)^{\frac23}\cdot\BareRoot[6]{(bb'')},
\]
which of course can only be a very rough approximation. The reasoning behind this formula is as follows. At first I disregard \(\BareRoot[5]{\sec Q}\). I set
\[
\tfrac12(r+r'')=\BareRoot{\left\{\left(\frac{u+\frac12(c+c'')}{\BareRoot{(bb'')}}\right)^2+\BareRoot{(BB'')}^2\right\}}
\]
and, what is of course even bolder,
\[
k^{\frac23}\left(\frac{r+r''}2\right)^{\frac13}=\BareRoot{\left\{\left(\frac{u+\frac16(c+c'')}{\BareRoot[3]{(\BareRoot{(bb'')})}}\right)^2+\left(A^{\frac23}(\BareRoot{(BB'')})^{\frac13}\right)^2\right\}}.
\]
After carrying out the calculation with this first value of \(u\), I obtain the error in \(\log\frac{t''-t}{m\BareRoot[4]{\frac{135}4}}\mathpunct{\cdot}\) Now I do not make the second hypothesis at random. I consider that, for moderate time intervals, a change in \(u\) always affects \(\log k\) much more strongly than \(\tfrac12\log(r+r'')\), to say nothing of \(\sec Q\). I therefore assign the whole error of the first hypothesis to \(\log k\), and for the second hypothesis I start from the modified value of \(\log k\), in order to determine \(u\) from it by means of the formulas
\[
\frac Ak=\sin\eta,\qquad u=k\cos\eta
\]
Once I have also worked through this hypothesis and determined its error, I find the third value of \(u\) by interpolation, and the problem is then as good as solved. Here is the application to the example in my paper.

The formula above gives
\[
\mathrm{I.}\quad u=0{,}15599.
\]

The time interval gives \(\log\frac{t''-t}{m\BareRoot[4]{\frac{135}4}}=9{,}77932\). From this value \SourceLeaf{340}of \(u\), however, for which \(\log k=9{,}36029\), the result for the same quantity is \(9{,}65406\), which is too small by 12526 units in the fifth place. So for the second hypothesis I take \(\log k=9{,}48555\), whence
\[
\mathrm{II.}\quad u=0{,}25561.
\]

The error of this hypothesis is \(+1598\), for it gives \(9{,}79530\). From this I find by interpolation that the second \(u\) needs a correction of \(-0{,}01127\), giving
\[
\mathrm{III.}\quad u=0{,}24434.
\]

The error of this hypothesis is \(+67\). Interpolating again between II and III therefore gives
\[
\mathrm{IV.}\quad u=0{,}24385,
\]
which is correct to within one unit in the last place. My paper gives \(0{,}24388\), but there the calculation uses the exact formula, which is less reliable than the approximation formula when one uses only five decimal places. Here is the fourth trial worked out in full. The red\HistoricalNoteEight{The numbers written in red ink in the original are underlined here.]} numbers are the same in all the trials, and the meaning of each number is given alongside it.
\begingroup
\small
\setlength{\arraycolsep}{5pt}
\GaussNewcommand{\arraystretch}{1.35}
\[
\begin{array}{rrr@{\quad}l}
0{,}24385&&&u\\
\underline{0{,}31365}&&&c\\
\underline{0{,}95443}&&&c''\\
\underline{9{,}74351}&\underline{9{,}91066}&\underline{9{,}22527}&bB,\ b''B'',\ A\\
9{,}74624&0{,}07856&9{,}38712&u+c,\ u+c'',\ u\\
\underline{0{,}17717}&\underline{0{,}05049}&9{,}91567&B\BareRoot{\frac{12}5},\ B''\BareRoot{\frac{12}5},\ \cos\eta\\
9{,}84812&9{,}74970&&\sin\theta,\ \sin\theta''\\
0{,}32905&&&s\\
0{,}30079&&&s''\\
0{,}28713&&&\text{\footnotemark}\\
0{,}61618&&&s+s''
\end{array}
\]
\[
\left.\begin{array}{r}9{,}47145\\0{,}30809\\-22\end{array}\right\}
9{,}77932\ \text{perfectly exact}
\qquad
\left.\begin{array}{l}k\\\BareRoot{(s+s'')}\\-\BareRoot[5]{\sec Q}\end{array}\right\}\text{Result}
\]
\endgroup
\footnotetext{From the second column of my auxiliary table, looking up the difference between the logarithms of \(s\) and \(s''\) in the first.}

\SourceLeaf{341}\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .\par
I would add that the first of the assumptions made above for the first approximation is entirely \textls[150]{legitimate} for moderate time intervals. Insofar as \(r\), \(r''\) are similar functions of quantities that vary according to the law of continuity, one can regard the arithmetic mean \(\tfrac12(r+r'')\) as approximately the same function of the respective means. Extending this to \(k\) can of course be too bold in some cases, but the attempt is harmless in any case. If one forgoes this last liberty, \(u\) is to be determined by the following equation
\[
\BareRoot[4]{(bb'')}\cdot\frac{t''-t}{m\BareRoot{18}}=\BareRoot{(uu+AA)}\,.\BareRoot[4]{\left\{\bigl(u+\tfrac12(c+c'')\bigr)^2+bb''BB''\right\}},
\]
which, when expanded, would rise to degree 6, but can easily be solved by trial. This will probably always give a genuinely usable approximation. In our example it gives \(u=0{,}2382\), as you see already very close to the true value. It is probably best to calculate only one or two digits of \(u\) by means of this equation and then proceed directly to the accurate trials.
\par\medskip\noindent\makebox[\linewidth]{\rule{.18\linewidth}{.35pt}}\par

\clearpage
\pdfbookmark[2]{6. Gauss to Olbers, 13 January 1815}{en-parabolisch-006}
\begin{center}
[6.]\par
\medskip
\textsc{Gauss} to \textsc{Olbers}, Göttingen, 13 January 1815.
\end{center}
\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .\par
I have continued working on the theory of cometary orbits throughout this week and have arrived at a further simplification that seems to leave me with nothing more to wish for. I find the following expression for the time interval
\[
t''-t=3mk\BareRoot{(r+r'')}\cdot\BareRoot{\left(1-\frac{27m^4k^6}{4(t''-t)^4}\right)}\mathpunct{\raisebox{.45ex}{,}}
\]
which is sufficiently accurate in all cases that occur in practice. Strictly speaking, the last square root ought to be an infinite series, which, if I set \(\frac{27m^4k^6}{4(t''-t)^4}=x\) for brevity, becomes in my expansion \(=\BareRoot{(1-x-2x^3-8x^4-\ldots)}\), so that fortunately the second term is missing. Even if \(k=\tfrac12(r+r'')\), \(x\) would be only about \(\frac1{47}\), so the error, \SourceLeaf{342}if one confines oneself to \(\BareRoot{(1-x)}\), would be only about \(\frac1{100000}\) of the whole\HistoricalNoteEight{In a copy of the German translation of the paper “Observationes Cometae secundi A. 1813 etc.” there is the handwritten remark:] NB. The series \(1-z-2z^3-8z^4-45z^5-272z^6-\ldots\) converges as long as \(z<\frac{27}{256}\). At this limit, to which \(k=r+r''\) corresponds, its value is \(=\frac89\).}. I now apply the above formula as follows. I set
\[
u=A\operatorname{tang}Q,
\]
which gives
\[
k=\frac A{\cos Q}\quad\text{and}\quad\rho=\frac{g\cos(Q-\varphi)}{h\cos Q}\mathpunct{\cdot}
\]

Thus one has
\[
\begin{aligned}
(t''-t)^2\cos Q^2={}&9mmAA\left(1-\frac{27m^4A^6}{4(t''-t)^4\cos Q^6}\right)\\[4pt]
&\quad\Biggl\{\BareRoot{\left(BB+\left(\frac{A\operatorname{tang}Q+c}{b}\right)^2\right)}\\[4pt]
&\qquad+\BareRoot{\left(B''B''+\frac{A\operatorname{tang}Q+c''}{b''}\right)^2}\Biggr\}
\end{aligned}
\]
or, introducing the following notation,
\[
\begin{gathered}
\frac{9mmAAB}{(t''-t)^2}=\delta,\qquad\frac{9mmAAB''}{(t''-t)^2}=\delta'',\\[5pt]
\frac A{bB}=\varepsilon,\qquad\frac A{b''B''}=\varepsilon'',\\[5pt]
\frac c{bB}=\eta,\qquad\frac{c''}{b''B''}=\eta'',\qquad\frac{27m^4A^6}{4(t''-t)^4}=\omega,
\end{gathered}
\]
one obtains
\[
\begin{aligned}
\frac{\cos Q^2}{1-\dfrac\omega{\cos Q^6}}={}&\delta\BareRoot{\bigl(1+(\varepsilon\operatorname{tang}Q+\eta)^2\bigr)}\\[4pt]
&+\delta''\BareRoot{\bigl(1+(\varepsilon''\operatorname{tang}Q+\eta'')^2\bigr)}.
\end{aligned}
\]

One could hardly wish for anything simpler. One could still introduce two auxiliary angles \(\vartheta\), \(\vartheta''\) by setting
\[
\begin{aligned}
\delta\varepsilon&=\lambda\sin\vartheta, &\delta''\varepsilon''&=\lambda''\sin\vartheta''\\
\delta\eta&=\lambda\cos\vartheta, &\delta''\eta''&=\lambda''\cos\vartheta''
\end{aligned}
\]
in which case the equation would become
\[
\begin{aligned}
\frac{\cos Q^3}{1-\dfrac\omega{\cos Q^6}}={}&\BareRoot{\bigl(\delta\delta\cos Q^2+\lambda\lambda\cos(Q-\vartheta)^2\bigr)}\\[4pt]
&+\BareRoot{\bigl(\delta''\delta''\cos Q^2+\lambda''\lambda''\cos(Q-\vartheta'')^2\bigr)}.
\end{aligned}
\]

One could go even further and, by known transformations, give the equation the following form.
\[
\begin{aligned}
\frac{\cos Q^3}{1-\dfrac\omega{\cos Q^6}}={}&\mu\BareRoot{\bigl(1+\nu\nu\cos(Q+\pi)^2\bigr)}\\[4pt]
&+\mu''\BareRoot{\bigl(1+\nu''\nu''\cos(Q+\pi'')^2\bigr)}.
\end{aligned}
\]

\SourceLeaf{343}But the gain\footnote{It would consist \textls[150]{only} in being able to judge at once the maximum and minimum values of the two radical expressions. Thus, by neglecting \(\omega\) at first, one would obtain \textls[150]{bounds} for \(\cos Q^3\) and consequently for \(Q\). The calculation of each trial still requires 7 lookups, whichever form one chooses.} would be too slight to repay the trouble of these transformations. The equation is always perfectly exact as soon as the denominator on the left-hand side is replaced by the series
\[
1-\frac\omega{\cos Q^6}-\frac{2\omega^3}{\cos Q^{18}}-\frac{8\omega^4}{\cos Q^{24}}-\text{etc.}
\]

The problem has thus been reduced to one equation with seven known quantities, and I do not believe it can be reduced to a smaller number.

The general problem arises when the middle position is incompletely known and one knows only some great circle on which it lies. The problem at hand is in fact only the particular case in which this great circle passes through the middle position of the \(\odot\). One must resort to the general problem whenever this position of the \(\odot\) is close to the direction of the geoc[entric] motion. I have now worked through this general problem in an analogous way and carefully calculated a model example\HistoricalNoteEight{See the following note.]}. By the nature of the matter the work here is much more involved. I end up with two equations with 11\HistoricalNoteDoubleUnbracketed{Each trial requires 11 lookups.} known quantities, and I also doubt that it is possible to make this number smaller. If, after all the shortcuts, calculating a cometary orbit in the first case now takes at least 1 hour (as it does roughly for me), the other case might easily take 2—3 hours.
\par\medskip\noindent\makebox[\linewidth]{\rule{.18\linewidth}{.35pt}}\par

\clearpage
\SourceLeaf{344}
\pdfbookmark[2]{7. General Theory of Calculating Cometary Orbits}{en-parabolisch-007}
\begin{center}
[7.]\par\medskip
General theory of calculating cometary orbits\par
[with an application to the second comet of 1813].
\end{center}
\begin{center}\small
\setlength{\tabcolsep}{3pt}
\begin{tabular}{c|c|c}
Observation times & Observed longitudes & Observed latitudes\\\hline
\(t=[1813\ \text{April}]\ 7{,}55002\)&\(\alpha=271^{0}\,16'\,38''\)&\(\beta=+29^{0}\,2'\,0''\)\\
\(t'=\text{»}\quad\text{»}\quad14{,}54694\)&\(\alpha'=266\quad27\quad22\)&\(\beta'=+22\quad52\quad18\)\\
\(t''=\text{»}\quad\text{»}\quad21{,}59931\)&\(\alpha''=256\quad48\quad8\)&\(\beta''=+\ 9\quad53\quad12\)
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{c|c}
\shortstack{Longitudes of the Sun}&\shortstack{Logarithms of distances\\from the Earth}\\\hline
\(\odot=17^{0}\,47'\,41''\)&\(\log R=0{,}00091\)\\
\(\odot'=24\quad38\quad45\)&\(\log R'=0{,}00175\)\\
\(\odot''=31\quad31\quad25\)&\(\log R''=0{,}00260\)
\end{tabular}
\end{center}
\noindent[\(r,r',r''\) the distances from the Sun,\par
\noindent\(\rho,\rho',\rho''\) the distances from the Earth.]
\begin{center}Preliminary operations:\end{center}
[We have
\[
\begin{aligned}
rr&=\rho\rho-2\rho R\cos\beta\cos(\alpha-\odot)+RR\\
r''r''&=\rho''\rho''-2\rho''R''\cos\beta''\cos(\alpha''-\odot'')+R''R'';
\end{aligned}
\]
if we set, as in the paper »Observationes cometae secundi A. MDCCCXIII« etc.]
\[
\begin{array}{l@{\quad}l}
[\mathrm{I}]&\begin{aligned}
\cos\psi&=\cos\beta\cos(\alpha-\odot),& A&=R\sin\psi\\
\cos\psi''&=\cos\beta''\cos(\alpha''-\odot''),& A''&=R''\sin\psi'',
\end{aligned}
\end{array}
\]
[then we obtain
\[
\begin{aligned}
rr&=(\rho-R\cos\psi)^2+AA\\
r''r''&=(\rho''-R''\cos\psi'')^2+A''A''.
\end{aligned}
\]

If a great circle is drawn through the first and third geocentric positions, intersecting the ecliptic at the point \(N\) at an angle of inclination \(J\), then, with \(N\) also denoting the longitude of that point, we have
\SourceLeaf{345}
\[
\begin{aligned}
\operatorname{tang}J\sin(\alpha-N)&=\operatorname{tang}\beta\\
\operatorname{tang}J\sin(\alpha''-N)&=\operatorname{tang}\beta'';
\end{aligned}
\]
\(J\) and \(N\) can, from the formulas (cf. Theoria motus corporum coelestium, Art. 78),]
\[
\begin{array}{l@{\quad}l}
[\mathrm{II}]&\begin{aligned}
\operatorname{tang}J\sin(\alpha-N)&=\operatorname{tang}\beta\\
\operatorname{tang}J\cos(\alpha-N)&=\frac{\operatorname{tang}\beta''-\operatorname{tang}\beta\cos(\alpha''-\alpha)}{\sin(\alpha''-\alpha)}
\end{aligned}
\end{array}
\]
[be calculated.

Reckoning longitudes from the point \(N\), we have for the chord between the first and third positions
\[
\begin{aligned}
\text{chord}^2={}&\bigl\{\rho''\cos\beta''\cos(\alpha''-N)-\rho\cos\beta\cos(\alpha-N)\\
&\qquad{}-R''\cos(\odot''-N)+R\cos(\odot-N)\bigr\}^2\\
&+\bigl\{\rho''\cos\beta''\sin(\alpha''-N)-\rho\cos\beta\sin(\alpha-N)\\
&\qquad{}-R''\sin(\odot''-N)+R\sin(\odot-N)\bigr\}^2\\
&+\{\rho''\sin\beta''-\rho\sin\beta\}^2.
\end{aligned}
\]

Let us set
\[
\begin{aligned}
R''\cos(\odot''-N)-R\cos(\odot-N)&=f\cos(F-N)\\
R''\sin(\odot''-N)-R\sin(\odot-N)&=f\sin(F-N)
\end{aligned}
\]
and let \(K,K''\) denote the distances of the first and third geocentric positions from the point \(N\). Then we have
\[
\begin{aligned}
\cos\beta\cos(\alpha-N)&=\cos K,\\
\cos\beta\sin(\alpha-N)&=\cos J\sin K,\\
\sin\beta&=\sin J\sin K\\
\cos\beta''\cos(\alpha''-N)&=\cos K'',\\
\cos\beta''\sin(\alpha''-N)&=\cos J\sin K'',\\
\sin\beta''&=\sin J\sin K'',
\end{aligned}
\]
which gives
\[
\begin{aligned}
\text{chord}^2={}&(\rho''\cos K''-\rho\cos K-f\cos(F-N))^2\\
&+(\rho''\cos J\sin K''-\rho\cos J\sin K-f\sin(F-N))^2\\
&+(\rho''\sin J\sin K''-\rho\sin J\sin K)^2.
\end{aligned}
\]

The quantities \(f,F,K,K''\) can, from the formulas,]
\[

\]
\SourceLeaf{346}
[be calculated, and we can also set]
\[
%
\]

[If we now draw through the middle geocentric position a great circle that intersects at right angles the great circle through the two outer positions, and call \(Q\) the longitude of the point where this circle intersects the ecliptic, we have]
\[
%
\]

[In our example we obtain]
\[
%
\\\hline
\cos(\alpha-N)&\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}&9{,}97041\\
\operatorname{tang}J&\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}&0{,}19183\\
\sin J&\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}&9{,}92487\\
\cos J&\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}&9{,}73304\\
\multicolumn{2}{r}{\alpha-N=}&20^{0}\,54'\,32''
\end{array}
\]
\[

\]

The instructions so far are general. We must now decide which of the observational data to leave out. Imagine two great circles drawn through the middle geocentric position. It does in fact lie on both at once. Since we have too many data, however, we shall give up one condition and retain only the requirement that it lie on \textls[150]{one} given great circle. This circle is in itself entirely arbitrary. Drawing it through the [middle] position of the Sun gives the most convenient calculation, though sometimes with insufficient accuracy. In general, let it intersect the ecliptic at the point whose longitude \(=P\). If we set \(P=N\), the calculation represents only the curvature of the apparent orbit of the comet, leaving its change in speed unrepresented. If we set \(P=Q\), the reverse holds, and this will generally give the most accurate result.

We now have, if we take \(n,n',n'',k\) in the sense of the Th[eoria] M[otus] C[orporum] C[oelestium] and let \(\rho,\rho''\) denote the true distances of the comet [from the Earth] [and if we reckon the longitudes from the still entirely arbitrary point \(P\), by Art. 112 of the aforementioned
\SourceLeaf{348}Theoria
\[
\begin{aligned}
&n\rho\cos\beta\sin(\alpha-P)-n'\rho'\cos\beta'\sin(\alpha'-P)\\
&\qquad{}+n''\rho''\cos\beta''\sin(\alpha''-P)\\
&\quad=nR\sin(\odot-P)-n'R'\sin(\odot'-P)+n''R''\sin(\odot''-P)\\
&n\rho\sin\beta-n'\rho'\sin\beta'+n''\rho''\sin\beta''=0
\end{aligned}
\]
and hence, to establish a relation between \(\rho\) and \(\rho''\),] the perfectly exact equation
\[

\]

We may now set without hesitation [cf. Arts. 133 and 134 of the Theoria motus]
\[
\begin{aligned}
\frac{n''}{n}&=\frac{t'-t}{t''-t'}\\
n'&=(n+n'')\left(1-\frac{4kk(t'-t)(t''-t')}{(r+r'')^3}\right)
\end{aligned}
\]
[or
\[
\frac{n'}{n}=\frac{t''-t}{t''-t'}-\frac{4kk(t''-t)(t'-t)}{(r+r'')^3}\Biggr]\mathpunct{\cdot}
\]
Thus we have
\[
%
\]
if we set
\[
%
\]

Here, however, we may conveniently assume \(\mu=\dfrac{1}{(R+R'')^3}\) or \(\mu=\dfrac{1}{8R'^3}\) [for equations VII and VIII also hold, the latter approximately, if we replace all the data relating to the comet with the corresponding data for the Earth. In this case \(\rho\) and \(\rho''\) vanish and the above approximate value results.

Our example gives, if we take \(P=272^{0}\,40'\,21''\):]
\SourceLeaf{349}
\[
%
\]

The remaining preliminary calculations are as follows:

[Let us set
\[
\begin{aligned}
M\sin K''+M''\sin K&=h\sin H\\
M\cos K''+M''\cos K&=h\cos H,
\end{aligned}
\]
or, more conveniently for calculation,]
\[
%
\\\hline
[\cos(H-K)]&\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}&9{,}97892_n\\
h&\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}&0{,}09621\\
\multicolumn{2}{r}{H-K=}&197^{0}\,42'\,23''\\
\multicolumn{2}{r}{H=}&232\quad56\quad42\\
\multicolumn{2}{r}{H-K''=}&221\quad10\quad0.
\end{array}
\]

\SourceLeaf{350}
[The expression for the chord now takes the following form when we replace \(\rho''\) with its value from VIII:
\[
\begin{aligned}
\text{chord}^2={}&\Bigl\{\frac{\rho}{M''}h\cos H+g\cos G\\
&\qquad{}+\frac{\cos K''}{M''}\left(\mu-\frac{1}{(r+r'')^3}\right)\Bigr\}^2\\
&+\Bigl\{\frac{\rho}{M''}h\cos J\sin H+\frac{g\sin G}{\cos J}\\
&\qquad{}+\frac{\cos J\sin K''}{M''}\left(\mu-\frac{1}{(r+r'')^3}\right)\Bigr\}^2\\
&+\Bigl\{\frac{\rho}{M''}h\sin J\sin H\\
&\qquad{}+\frac{\sin J\sin K''}{M''}\left(\mu-\frac{1}{(r+r'')^3}\right)\Bigr\}^2\\
={}&\frac{\rho\rho hh}{M''M''}+gg+gg\operatorname{tang}J^2\sin G^2\\
&+\frac{1}{M''M''}\left(\mu-\frac{1}{(r+r'')^3}\right)^2\\
&+\frac{2\rho gh}{M''}\cos(H-G)\\
&+\frac{2\rho h}{M''M''}\left(\mu-\frac{1}{(r+r'')^3}\right)\cos(H-K'')\\
&+\frac{2g}{M''}\left(\mu-\frac{1}{(r+r'')^3}\right)\cos(G-K'')
\end{aligned}
\]
or, if we put \(\cos(G-K'')=\cos(H-G)\cos(H-K'')+\sin(H-G)\sin(H-K'')\) and carry out a few straightforward transformations:
\[
\begin{aligned}
\text{chord}^2={}&\Bigl\{\frac{\rho h}{M''}+g\cos(H-G)\\
&\qquad{}+\frac{\cos(H-K'')}{M''}\left(\mu-\frac{1}{(r+r'')^3}\right)\Bigr\}^2\\
&+(f\sin J\sin(F-N))^2\\
&+\Bigl\{g\sin(H-G)\\
&\qquad{}+\frac{\sin(H-K'')}{M''}\left(\mu-\frac{1}{(r+r'')^3}\right)\Bigr\}^2\mathpunct{\cdot}\Bigr]
\end{aligned}
\]
Next we have the following expressions [if we set
\[
\begin{aligned}
-u={}&\frac{\rho h}{M''}+g\cos(H-G)\\
&+\frac{\cos(H-K'')}{M''}\left(\mu-\frac{1}{(r+r'')^3}\right)\\
={}&-\frac{\rho''h}{M}+g\cos(H-G)\\
&-\frac{\cos(H-K)}{M}\left(\mu-\frac{1}{(r+r'')^3}\right)
\end{aligned}
\]
and note that \(\dfrac{\sin(H-K'')}{M''}=-\dfrac{\sin(K''-K)}{h}\) holds]:
\[

\]

\SourceLeaf{351}
[Numerically, equations 1—5 take the following form:]
\[
%
\]

To these we must add the following formulas
\[
%
\]

[Indeed, if we expand the well-known equation, cf. vol. VI, p. 33,
\SourceLeaf{352}
\[
(r+r''+\text{chord})^{\frac{3}{2}}-(r+r''-\text{chord})^{\frac{3}{2}}=\frac{t''-t}{m}
\]
in powers of the quantity \(\dfrac{\text{chord}}{r+r''}\mathpunct{\raisebox{.45ex}{,}}\) we obtain
\[
\begin{aligned}
\frac{t''-t}{3m}={}&(r+r'')^{\frac{3}{2}}\frac{\text{chord}}{r+r''}\Bigl\{1-\frac{1}{24}\left(\frac{\text{chord}}{r+r''}\right)^2\\
&\qquad{}-\frac{1}{8\mathord{.}16}\left(\frac{\text{chord}}{r+r''}\right)^4\\
&\qquad{}-\frac{3}{16\mathord{.}64}\left(\frac{\text{chord}}{r+r''}\right)^6-\mathord{.}\,\mathord{.}\,\mathord{.}\Bigr\}
\end{aligned}
\]
and if we set
\[
\frac{\text{chord}}{r+r''}=\BareRoot{\frac{12}{5}}\mathord{.}\operatorname{tang}W,
\]
then we have
\[
\begin{aligned}
\frac{t''-t}{m}={}&(r+r'')^{\frac{3}{2}}\BareRoot{\frac{108}{5}}\operatorname{tang}W\Bigl\{1-\frac{1}{10}\operatorname{tang}W^2\\
&\qquad{}-\frac{9}{200}\operatorname{tang}W^4-\mathord{.}\,\mathord{.}\,\mathord{.}\Bigr\};
\end{aligned}
\]
but we have
\[
\BareRoot[5]{\cos W}=1-\frac{1}{10}\operatorname{tang}W^2+\frac{11}{200}\operatorname{tang}W^4-\mathord{.}\,\mathord{.}\,\mathord{.}\Bigr\},
\]
so, approximately,
\[
\frac{t''-t}{m\BareRoot{\dfrac{108}{5}}}=(r+r'')^{\frac{3}{2}}\operatorname{tang}W\BareRoot[5]{\cos W},
\]
which gives equations 6 and 7.]
\[
\begin{array}{l@{\;}l@{\;}r}
m&\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}&0{,}986\,2673\\
\BareRoot{\dfrac{108}{5}}&\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}&0{,}667\,2269\\[3pt]\hline
&&1{,}653\,4942\\
t''-t&\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}&1{,}147\,6544\\\hline
&&0{,}505\,8398
\end{array}
\]
\[
\begin{array}{l@{\;}l@{\;}r}
&\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}&0{,}986\,2673\\
\BareRoot[4]{\dfrac{135}{4}}&\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}&0{,}382\,0684\\[3pt]\hline
&&1{,}368\,3357\\
&\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}&1{,}147\,6544\\\hline
&&0{,}220\,6813
\end{array}
\]
\[
\begin{array}{l@{\quad}l}
[6]&\displaystyle r+r''=\frac{(9{,}66277)}{\left(\dfrac{\operatorname{tang}W}{\BareRoot[5]{\sec W}}\right)^{\frac{2}{3}}}\mathpunct{\raisebox{.45ex}{,}}\\[8pt]
[7]&\displaystyle\text{chord}=(9{,}85288)\operatorname{tang}W^{\frac{1}{3}}\mathord{.}\sec W^{\frac{2}{15}}.
\end{array}
\]

Starting from an assumed value of \(W\), we calculate the chord and \(r+r''\) from formulas 6 and 7, then the value of \(u\) from formula 5, and finally the second value of \(r+r''\) from 3 and 4.

The following formula is even more convenient
\[
\begin{array}{l@{\quad}l}
[8]&\begin{aligned}
\text{chord}&=\frac{\dfrac{t''-t}{3m}}{\BareRoot{(r+r'')}\mathord{.}\BareRoot[14]{\left(1-\dfrac{(t''-t)^2}{\dfrac{108}{7}mm(r+r'')^3}\right)}}\\[5pt]
&=\frac{(9{,}68427)}{\BareRoot{(r+r'')}\mathord{.}\BareRoot[14]{\left(1-\dfrac{(9{,}1344484)}{(r+r'')^3}\right)}}
\end{aligned}
\end{array}
\]
\SourceLeaf{353}
[from which we calculate the chord using an assumed value of \(r+r''\), whereupon, as before, equation 5 gives the value of \(u\) and 3 and 4 give the second value of \(r+r''\).

We obtain equation 8 by reverting the above series, which gives
\[
\begin{aligned}
\text{chord}={}&\frac{t''-t}{3m\BareRoot{(r+r'')}}\Bigl\{1+\frac{1}{2\mathord{.}108}\left(\frac{t''-t}{m(r+r'')^{\frac{3}{2}}}\right)^2\\
&\qquad{}+\frac{15}{8\mathord{.}108^2}\left(\frac{t''-t}{m(r+r'')^{\frac{3}{2}}}\right)^4\\
&\qquad{}+\frac{177}{16\mathord{.}108^3}\left(\frac{t''-t}{m(r+r'')^{\frac{3}{2}}}\right)^6+\mathord{.}\,\mathord{.}\,\mathord{.}\Bigr\}
\end{aligned}
\]
and since
\[
\begin{aligned}
\frac{1}{\BareRoot[14]{\left(1-\dfrac{(t''-t)^2}{\dfrac{108}{7}mm(r+r'')^3}\right)}}
&=1+\frac{1}{2\mathord{.}108}\left(\frac{t''-t}{m(r+r'')^{\frac{3}{2}}}\right)^2\\
&\quad{}+\frac{15}{8\mathord{.}108^2}\left(\frac{t''-t}{m(r+r'')^{\frac{3}{2}}}\right)^4\\
&\quad{}+\frac{145}{16\mathord{.}108^3}\left(\frac{t''-t}{m(r+r'')^{\frac{3}{2}}}\right)^6+\mathord{.}\,\mathord{.}\,\mathord{.},
\end{aligned}
\]
equation 8 follows, giving a still closer approximation than equations 6 and 7.]
\Needspace{6\baselineskip}
\begin{center}Numerical calculation.\end{center}
Assumed value \(\log(r+r'')=0{,}42622\).
\[

\]
\noindent As assumed, we obtain \(r+r''\quad\mathord{.}\,\mathord{.}\,\mathord{.}\quad0{,}42622\).
\SourceLeaf{354}
\[
%
\]

We also give the complete calculation of the elements [cf. vol. VI, pp. 34—36]:
\[
\alpha-\odot=253^{0}\,28'\,57''
\]
\[
%
}_{\textstyle[\text{Mean }T=]\ 49{,}3742}}\\[4pt]
\multicolumn{2}{c}{[=\text{ May }19{,}3742.]}
\end{array}
\]
\par\medskip\centerline{\rule{.18\linewidth}{.4pt}}\medskip

\clearpage
\SourceLeaf{356}
\pdfbookmark[2]{8. Gauss to Olbers, 29 May 1815}{en-parabolisch-008}
\begin{center}
[8.]\par
\medskip
\textsc{Gauss} to \textsc{Olbers}, Göttingen, 29 May 1815.
\end{center}
\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .\quad I am somewhat inclined to publish my theoretical investigations into the calculation of cometary orbits in general someday in a separate work, as a supplement to my Th. M. C. C. It might run to perhaps 6—8 sheets, and I would then add a table for parabolic motion arranged in a new way, somewhat easier to use than \textsc{Barker}'s. This might take up another 3 sheets. The groundwork has already been laid, and Mr. \textsc{Encke} has helped me with it.\quad .\ .\ .\ .\ .
\par\medskip
\begin{center}\rule{.18\textwidth}{.4pt}\end{center}
\medskip
\pdfbookmark[2]{9. Gauss to Bessel, 24 June 1815}{en-parabolisch-009}
\begin{center}
[9.]\par
\medskip
\textsc{Gauss} to \textsc{Bessel}, Göttingen, 24 June 1815.
\end{center}
\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .\quad I am half inclined to bring out a supplement to the Theoria motus corporum coelestium for parabolic orbits before long. I have several theoretical additions for it that are of some consequence. I also intend to include a new table for parabolic motion, arranged even more conveniently than \textsc{Barker}'s. Its calculation has already progressed so far that I no longer use any other table myself.\quad .\ .\ .\ .\ .
\par\medskip
\begin{center}\rule{.22\textwidth}{.4pt}\end{center}

\clearpage
\SourceLeaf{357}\pdfbookmark[1]{Posthumous Papers and Publication}{en-parabolisch-veroeffentlichung}
\begin{center}
{\large POSTHUMOUS PAPERS AND PUBLICATION.\par}
\bigskip
\pdfbookmark[2]{II. On the Calculation of the True Anomaly in Parabolic Motion}{en-parabolisch-anomalie}
\textbf{[II. On the Calculation of the True Anomaly in Parabolic Motion.]}\par
\bigskip
\pdfbookmark[3]{1. New Table of Parabolic Motion}{en-tabula-nova}
\textbf{[1. New Table of Parabolic Motion.]}\par
\medskip
\textbf{Explanation of the New Table of Parabolic Motion.}
\end{center}
\medskip
\pdfbookmark[4]{1.}{en-tabula-nova-001}
\begin{center}1.\end{center}
\noindent\hspace*{\parindent}As in Arts. 18–20 of Theoria Motus, we shall denote by \(q\) the distance from the Sun at perihelion, by \(v\) the true anomaly, by \(t\) the time elapsed since passage through perihelion, and finally by [\(k\)] the constant \(3548''{,}188\) (Art. [6]). Since, in the parabolic motion of a comet whose mass we neglect, the angular velocity expressed in arcseconds is in general
\[
\frac{\mathrm{d}v}{\mathrm{d}t}=\frac{k\BareRoot{2}}{q^{\frac32}}\cos\tfrac12v^4,
\]
we shall set for brevity
\[
\frac{k\BareRoot{2}}{q^{\frac32}}=A,
\]
so that \(A\) represents the angular velocity at perihelion, which it will be convenient to add to the parabolic elements of any comet. Now
\[
\log k\BareRoot{2}=3{,}700\ 5216.
\]
\par\medskip
\pdfbookmark[4]{2.}{en-tabula-nova-002}
\begin{center}2.\end{center}
\noindent\hspace*{\parindent}The relation between the true anomaly and the time is expressed by the formula
\SourceLeaf{358}
\[
\operatorname{tang}\tfrac12v+\tfrac13\operatorname{tang}\tfrac12v^3
=\frac{At}{2\mathpunct{.}206265''}=\frac{\pi}{1296000''}At
\]
where \(\pi\) denotes half the circumference of a circle of unit radius. The time is thus obtained directly from the true anomaly. For the inverse calculation, \textsc{Cardano}'s rule, with the introduction of two auxiliary angles \(P\), \(Q\), supplies the following formulas:
\[
\operatorname{tang}P=\frac{4\mathpunct{.}206265''}{3At}=\frac{864000''}{\pi At}
\]
\[
\operatorname{tang}Q=\BareRoot[3]{\operatorname{tang}\tfrac12P}
\]
\[
\operatorname{tang}\tfrac12v=2\operatorname{cotang}2Q.
\]
\par\medskip
\pdfbookmark[4]{3.}{en-tabula-nova-003}
\begin{center}3.\end{center}
\noindent\hspace*{\parindent}But since the latter problem occurs very frequently, it would be tedious always to resort to these formulas or to indirect methods. Astronomers therefore generally use an auxiliary table for this purpose. The usual table gives, for the argument
\[
\frac{t}{q^{\frac32}}=\frac{At}{k\BareRoot{2}}
\]
the true anomaly. The celebrated \textsc{Burckhardt} adopted the logarithm of that quantity\footnote{Connaiss. des tems 1816.}. The argument of \textsc{Barker}'s table is the true anomaly, beside which the corresponding value of the quantity
\[
\frac{k\pi\BareRoot{2}\mathpunct{.}t}{17280''\mathpunct{.}q^{\frac32}}=\frac{\pi At}{17280''}
\]
is given. In the new table appended to this work (which had already been constructed when the table of the celebrated \textsc{Burckhardt} was published), we took the logarithm of the quantity \(At\) as the argument, proceeding in steps of one thousandth of a unit. Since in parabolic motion the value of \(At\) increases from \(0\) to infinity, the table evidently could not have been made complete at either end in this way. We therefore took the quantity \(At\) itself as the argument at the beginning of the table, proceeding by hundreds up to the value \(40000\), to which the true anomaly \(11^0\ 2'\ 32''\) corresponds. The logarithms then run from \(4{,}6\) to \(8{,}2\), to which limits the anomalies \(10^0\ 59'\ 26''\) and \(169^0\ 0'\ 15''\) correspond.
\par
\SourceLeaf{359}
Larger anomalies will very rarely be needed. Nevertheless, to make the table complete at both ends, we added a third part, in which we took as the argument the quantity
\[
\BareRoot[3]{\frac{B}{t}}\mathpunct{\raisebox{.45ex}{,}}
\]
where
\[
B=\frac{1296000^4}{3\pi^4A}=\frac{1296000^4}{3\pi^4k\BareRoot{2}}q^{\frac32}.
\]
\par
This argument decreases from \(40000\) to \(0\), to which the anomalies \(168^0\ 49'\ 9''\) and \(180^0\) correspond. To find the logarithm of the constant \(B\), we give the following logarithms
\[
\log\frac{1296000^4}{3\pi^4}=[22{,}461\ 8207]
\]
\[
\log\frac{1296000^4}{3\pi^4k\BareRoot{2}}=[18{,}761\ 2991.]
\]
\par
Thus the range of application of the first part of the table extends
\[
\begin{array}{rll}
\text{from}&t=0&\text{to }[t=]\ 7{,}971\,q^{\frac32}\\
\text{that of the second part from}&t=7{,}934\,q^{\frac32}&\text{to }t=31585\,q^{\frac32}\\
\text{that of the third part from}&t=30061\,q^{\frac32}&\text{to infinity.}
\end{array}
\]
\par
We also note that the entire table was originally calculated to hundred-thousandths of an arcsecond of anomaly, so that the second digit could always be relied upon.
\par\medskip
\pdfbookmark[4]{4.}{en-tabula-nova-004}
\begin{center}4.\end{center}
\noindent\hspace*{\parindent}It will be worth considering the beginning and end of our table separately and expanding the anomaly in a series proceeding in powers of the argument.
\par
Let us set
\[
\operatorname{tang}\tfrac12v=\theta
\]
\[
\frac{At}{206265''}=\alpha
\]
and then we shall have
\[
\theta=\tfrac12\alpha-\tfrac13\theta^3.
\]
From this we obtain, with the aid of \textsc{Lagrange}'s theorem, in general
\SourceLeaf{360}
\[
\begin{aligned}
\theta^n={}&\left(\frac{\alpha}{2}\right)^n-\frac{n}{3}\left(\frac{\alpha}{2}\right)^{n+2}
+\frac{n\mathpunct{.}n+5}{3\mathpunct{.}6}\left(\frac{\alpha}{2}\right)^{n+4}\\
&-\frac{n\mathpunct{.}+n+7\mathpunct{.}n+8}{3\mathpunct{.}6\mathpunct{.}9}\left(\frac{\alpha}{2}\right)^{n+6}\\
&+\frac{n\mathpunct{.}n+9\mathpunct{.}n+10\mathpunct{.}n+11}{3\mathpunct{.}6\mathpunct{.}9\mathpunct{.}12}\left(\frac{\alpha}{2}\right)^{n+8}-\text{etc.}
\end{aligned}
\]
Substituting this expression for the individual powers \(\theta^n\) in the series
\[
v=2\theta-\tfrac23\theta^3+\tfrac25\theta^5-\tfrac27\theta^7+\text{etc.}
\]
we have
\[
\begin{aligned}
v={}&\alpha-\tfrac13\cdot\tfrac14\left(1+\tfrac33\right)\alpha^3\\
&+\tfrac15\cdot\tfrac1{16}\left(1+\tfrac53+\tfrac{5\mathpunct{.}6}{3\mathpunct{.}6}\right)\alpha^5\\
&-\tfrac17\cdot\tfrac1{64}\left(1+\tfrac73+\tfrac{7\mathpunct{.}8}{3\mathpunct{.}6}+\tfrac{7\mathpunct{.}8\mathpunct{.}9}{3\mathpunct{.}6\mathpunct{.}9}\right)\alpha^7\\
&+\tfrac19\cdot\tfrac1{256}\Bigl(1+\tfrac93+\tfrac{9\mathpunct{.}10}{3\mathpunct{.}6}+\tfrac{9\mathpunct{.}10\mathpunct{.}11}{3\mathpunct{.}6\mathpunct{.}9}\\
&\hspace{5em}+\tfrac{9\mathpunct{.}10\mathpunct{.}11\mathpunct{.}12}{3\mathpunct{.}6\mathpunct{.}9\mathpunct{.}12}\Bigr)\alpha^9-\text{etc.,}
\end{aligned}
\]
where the pattern of the series is evident. On determining the numerical values of the coefficients we obtain
\[
\begin{aligned}
v={}&\alpha-\tfrac16\alpha^3+\tfrac{13}{240}\alpha^5-\tfrac{43}{2016}\alpha^7\\
&+\tfrac{191}{20736}\alpha^9-\tfrac{479}{114048}\alpha^{11}+\text{etc.}
\end{aligned}
\]
\par
Here \(v\) must evidently be regarded as an arc expressed in units of the radius. If it is wanted in arcseconds, the series must be multiplied by \(206265''\), so that it becomes
\[
v=At-\tfrac16\frac{(At)^3}{206265^2}+\tfrac{13}{240}\frac{(At)^5}{206265^4}-\text{etc.}
\]
Small anomalies therefore differ little from the corresponding arguments.
\par
Moreover, the expression given above for \(\theta^n\) also supplies an elegant series for the radius vector \(r\), for we obtain
\[
\begin{aligned}
r={}&q(1+\theta\theta)\\
={}&q\Bigl(1+\tfrac14\alpha\alpha-\tfrac13\cdot\frac{\alpha^4}{8}+\frac{7}{3\mathpunct{.}6}\frac{\alpha^6}{32}\\
&-\frac{9\mathpunct{.}10}{3\mathpunct{.}6\mathpunct{.}9}\frac{\alpha^8}{128}
+\frac{11\mathpunct{.}12\mathpunct{.}13}{3\mathpunct{.}6\mathpunct{.}9\mathpunct{.}12}\frac{\alpha^{10}}{512}\\
&-\frac{13\mathpunct{.}14\mathpunct{.}15\mathpunct{.}16}{3\mathpunct{.}6\mathpunct{.}9\mathpunct{.}12\mathpunct{.}15}\frac{\alpha^{12}}{2048}+\text{etc.}\Bigr).
\end{aligned}
\]
It can be shown that both series converge as long as \(\alpha<\tfrac43\), or equivalently \(v<61^0\ 35'\ 45''{,}4\).
\par

\par\medskip
\pdfbookmark[4]{5.}{en-tabula-nova-005}
\begin{center}5.\end{center}
\noindent\hspace*{\parindent}On setting the argument of the third part of our table, namely the quantity
\[
\BareRoot[3]{\frac{B}{t}}=206265''\mathpunct{.}\beta=\frac{648000''}{\pi}\beta,
\]
we obtain
\[
\theta+\tfrac13\theta^3=\frac{8}{3\beta^3}\mathpunct{\raisebox{.45ex}{,}}
\]
\SourceLeaf{361}which, on setting \(\dfrac{1}{\theta^3}=\eta\), we can write as
\[
\eta=\frac{\beta^3}{8}+\frac{3\beta^3}{8}\eta^{\frac23}.
\]
Applying \textsc{Lagrange}'s theorem to this equation, we find in general
\[
\begin{aligned}
\eta^{\frac n3}=\frac{1}{\theta^n}={}&\left(\frac{\beta}{2}\right)^n+n\left(\frac{\beta}{2}\right)^{n+2}
+\frac{n\mathpunct{.}n+1}{1\mathpunct{.}2}\left(\frac{\beta}{2}\right)^{n+4}\\
&+\frac{n\mathpunct{.}n\mathpunct{.}n+3}{1\mathpunct{.}2\mathpunct{.}3}\left(\frac{\beta}{2}\right)^{n+6}\\
&+\frac{n\mathpunct{.}n-1\mathpunct{.}n+2\mathpunct{.}n+5}{1\mathpunct{.}2\mathpunct{.}3\mathpunct{.}4}\left(\frac{\beta}{2}\right)^{n+8}\\
&+\frac{n\mathpunct{.}n-2\mathpunct{.}n+1\mathpunct{.}n+4\mathpunct{.}n+7}{1\mathpunct{.}2\mathpunct{.}3\mathpunct{.}4\mathpunct{.}5}\left(\frac{\beta}{2}\right)^{n+10}+\text{etc.,}
\end{aligned}
\]
where the pattern of the series is readily apparent. Hence
\[
\begin{aligned}
2\operatorname{arc.}\operatorname{tang}\frac1\theta
={}&\frac2\theta-\frac2{3\theta^3}+\frac2{5\theta^5}-\frac2{7\theta^7}+\text{etc.}\\
={}&\beta-\tfrac13\cdot\tfrac14\left(1-\tfrac31\right)\beta^3
+\tfrac15\cdot\tfrac1{16}\left(1-\tfrac51+\tfrac{5\mathpunct{.}2}{1\mathpunct{.}2}\right)\beta^5\\
&-\tfrac17\cdot\tfrac1{64}\left(1-\tfrac71+\tfrac{7\mathpunct{.}4}{1\mathpunct{.}2}-\tfrac{7\mathpunct{.}4\mathpunct{.}1}{1\mathpunct{.}2\mathpunct{.}3}\right)\beta^7\\
&+\tfrac19\cdot\tfrac1{256}\Bigl(1-\tfrac91+\tfrac{9\mathpunct{.}6}{1\mathpunct{.}2}-\tfrac{9\mathpunct{.}6\mathpunct{.}3}{1\mathpunct{.}2\mathpunct{.}3}\\
&\hspace{5em}+\tfrac{9\mathpunct{.}6\mathpunct{.}3\mathpunct{.}0}{1\mathpunct{.}2\mathpunct{.}3\mathpunct{.}4}\Bigr)\beta^9-\text{etc.}
\end{aligned}
\]
\par
This series gives the amount by which the anomaly falls short of \(180^0\), expressed in units of the radius, and the pattern of the coefficients is sufficiently clear. Namely, the coefficient of the power \(\beta^{2m+1}\) will in general be
\[
\begin{aligned}
&\pm\frac{1}{2m+1}\times\frac{1}{2^{2m}}\times\text{the sum of the first }m+1\text{ terms}\\
&\text{of the series arising from the expansion of the binomial }(1-3)^{\frac{2m+1}{3}}\text{.}
\end{aligned}
\]
On determining the numerical values, we have, in units of the radius,
\[
\begin{aligned}
v={}&\pi-\beta-\tfrac16\beta^3-\tfrac1{80}\beta^5+\tfrac5{672}\beta^7+\tfrac1{288}\beta^9\\
&+\tfrac7{16896}\beta^{11}-\tfrac{113}{479232}\beta^{13}-\tfrac1{7680}\beta^{15}\text{etc.,}
\end{aligned}
\]
and hence in arcseconds
\[
v=180^0-\BareRoot[3]{\frac{B}{t}}-\tfrac16\frac{B}{t}\frac1{206265^2}
-\tfrac1{80}\left(\frac{B}{t}\right)^{\frac53}\frac1{206265^4}+\text{etc.}
\]
\par
This shows why we chose the quantity \(\BareRoot[3]{\frac{B}{t}}\) in particular as the argument of the third part of the table. The argument thus agrees approximately with the amount by which the anomaly falls short of \(180^0\).
\par
For the radius vector we obtain, on setting \(n=-2\),
\SourceLeaf{362}
\[
\begin{aligned}
r={}&q\Biggl(\left(\frac2\beta\right)^2-1+\left(\frac\beta2\right)^2
+\frac{-2\mathpunct{.}-2\mathpunct{.}+1}{1\mathpunct{.}2\mathpunct{.}3}\left(\frac\beta2\right)^4+\ast\\
&+\frac{-2\mathpunct{.}-4\mathpunct{.}-1\mathpunct{.}+2\mathpunct{.}+5}{1\mathpunct{.}2\mathpunct{.}3\mathpunct{.}4\mathpunct{.}5}\left(\frac\beta2\right)^8\\
&+\frac{-2\mathpunct{.}-5\mathpunct{.}-2\mathpunct{.}+1\mathpunct{.}+4\mathpunct{.}+7}{1\mathpunct{.}2\mathpunct{.}3\mathpunct{.}4\mathpunct{.}5\mathpunct{.}6}\left(\frac\beta2\right)^{10}+\ast+\text{etc.}\Biggr)
\end{aligned}
\]
\[
\begin{aligned}
={}&q\Biggl(\left(\frac2\beta\right)^2-1+\left(\frac\beta2\right)^2
+\frac{1\mathpunct{.}2\mathpunct{.}2}{1\mathpunct{.}2\mathpunct{.}3}\left(\frac\beta2\right)^4+\ast\\
&-\frac{1\mathpunct{.}2\mathpunct{.}2\mathpunct{.}4\mathpunct{.}5}{1\mathpunct{.}2\mathpunct{.}3\mathpunct{.}4\mathpunct{.}5}\left(\frac\beta2\right)^8\\
&-\frac{1\mathpunct{.}2\mathpunct{.}2\mathpunct{.}4\mathpunct{.}5\mathpunct{.}7}{1\mathpunct{.}2\mathpunct{.}3\mathpunct{.}4\mathpunct{.}5\mathpunct{.}6}\left(\frac\beta2\right)^{10}+\ast\\
&+\frac{1\mathpunct{.}2\mathpunct{.}2\mathpunct{.}4\mathpunct{.}5\mathpunct{.}7\mathpunct{.}8\mathpunct{.}11}{1\mathpunct{.}2\mathpunct{.}3\mathpunct{.}4\mathpunct{.}5\mathpunct{.}6\mathpunct{.}7\mathpunct{.}8}\left(\frac\beta2\right)^{14}\\
&+\frac{1\mathpunct{.}2\mathpunct{.}2\mathpunct{.}4\mathpunct{.}5\mathpunct{.}7\mathpunct{.}8\mathpunct{.}10\mathpunct{.}13}{1\mathpunct{.}2\mathpunct{.}3\mathpunct{.}4\mathpunct{.}5\mathpunct{.}6\mathpunct{.}7\mathpunct{.}8\mathpunct{.}9}\left(\frac\beta2\right)^{16}+\ast\\
&-\frac{1\mathpunct{.}2\mathpunct{.}2\mathpunct{.}4\mathpunct{.}5\mathpunct{.}7\mathpunct{.}8\mathpunct{.}10\mathpunct{.}11\mathpunct{.}14\mathpunct{.}17}{1\mathpunct{.}2\mathpunct{.}3\mathpunct{.}4\mathpunct{.}5\mathpunct{.}6\mathpunct{.}7\mathpunct{.}8\mathpunct{.}9\mathpunct{.}10\mathpunct{.}11}\left(\frac\beta2\right)^{20}-\text{etc.}\Biggr)
\end{aligned}
\]
or
\[
\begin{aligned}
[r]={}&q\Biggl[\Biggl(\left(\frac2\beta\right)^2-1+\left(\frac\beta2\right)^2
+\frac23\left(\frac\beta2\right)^4-\frac23\left(\frac\beta2\right)^8\\
&-\frac79\left(\frac\beta2\right)^{10}+\frac{11}{9}\left(\frac\beta2\right)^{14}+\frac{130}{81}\left(\frac\beta2\right)^{16}
-\frac{238}{81}\left(\frac\beta2\right)^{20}-\ldots\Biggr)\Biggr].
\end{aligned}
\]
\par
Moreover, both series will converge as long as \(\beta<\BareRoot[3]{4}\), or equivalently as long as the true anomaly is greater [than] \(61^0\ 35'\ 45''{,}4\).
\par\medskip
\begin{center}\rule{.18\textwidth}{.35pt}\end{center}

\clearpage
\SourceLeaf{363}\pdfbookmark[2]{New Table of Parabolic Motion, Part I}{en-tabula-nova-pars-I}
\begingroup
\centering
\fontsize{9}{9}\selectfont
\setlength{\tabcolsep}{3pt}
\GaussNewcommand{\arraystretch}{.9}
\setlength{\parskip}{0pt}
\textbf{[PART I OF THE NEW TABLE OF PARABOLIC MOTION.]}
\par\vspace{7pt}
\par
\endgroup
\clearpage

\clearpage
\SourceLeaf{364}\pdfbookmark[2]{New Table of Parabolic Motion, Part II}{en-tabula-nova-pars-II}
\begingroup
\centering
\fontsize{8.4}{9}\selectfont
\setlength{\tabcolsep}{1.25pt}
\GaussNewcommand{\arraystretch}{.9}
\setlength{\parskip}{0pt}
\textbf{[PART II OF THE NEW TABLE OF PARABOLIC MOTION.]}
\par\vspace{7pt}
%
\par
\endgroup
\clearpage

\clearpage
\SourceLeaf{365}\pdfbookmark[2]{New Table of Parabolic Motion, Part II, 359}{en-tabula-nova-pars-II-359}
\begingroup
\centering
\fontsize{8.4}{9}\selectfont
\setlength{\tabcolsep}{1.25pt}
\GaussNewcommand{\arraystretch}{.9}
\setlength{\parskip}{0pt}
\textbf{[PART II OF THE NEW TABLE OF PARABOLIC MOTION.]}
\par\vspace{7pt}
%
\par
\endgroup
\clearpage

\clearpage
\SourceLeaf{366}\pdfbookmark[2]{New Table of Parabolic Motion, Part II, 360}{en-tabula-nova-pars-II-360}
\begingroup
\centering
\fontsize{8.4}{9}\selectfont
\setlength{\tabcolsep}{1.25pt}
\GaussNewcommand{\arraystretch}{.9}
\setlength{\parskip}{0pt}
\textbf{[PART II OF THE NEW TABLE OF PARABOLIC MOTION.]}
\par\vspace{7pt}
%
\par
\endgroup
\clearpage

\clearpage
\SourceLeaf{367}\pdfbookmark[2]{New Table of Parabolic Motion, Part II, 361}{en-tabula-nova-pars-II-361}
\begingroup
\centering
\fontsize{8.4}{9}\selectfont
\setlength{\tabcolsep}{1pt}
\GaussNewcommand{\arraystretch}{.9}
\setlength{\parskip}{0pt}
\textbf{[PART II OF THE NEW TABLE OF PARABOLIC MOTION.]}
\par\vspace{7pt}
%
\par
\endgroup
\clearpage

\clearpage
\SourceLeaf{368}\pdfbookmark[2]{New Table of Parabolic Motion, Part II, 362}{en-tabula-nova-pars-II-362}
\begingroup
\centering
\fontsize{8.4}{9}\selectfont
\setlength{\tabcolsep}{.2pt}
\GaussNewcommand{\arraystretch}{.9}
\setlength{\parskip}{0pt}
\textbf{[PART II OF THE NEW TABLE OF PARABOLIC MOTION.]}
\par\vspace{7pt}
%
\par
\endgroup
\clearpage

\clearpage
\SourceLeaf{369}\pdfbookmark[2]{New Table of Parabolic Motion, Part II, 363}{en-tabula-nova-pars-II-363}
\begingroup
\centering
\fontsize{8.4}{9}\selectfont
\setlength{\tabcolsep}{.75pt}
\GaussNewcommand{\arraystretch}{.9}
\setlength{\parskip}{0pt}
\textbf{[PART II OF THE NEW TABLE OF PARABOLIC MOTION.]}
\par\vspace{7pt}
%
\par
\endgroup
\clearpage

\clearpage
\SourceLeaf{370}\pdfbookmark[2]{New Table of Parabolic Motion, Part II, 364}{en-tabula-nova-pars-II-364}
\begingroup
\centering
\fontsize{8.4}{9}\selectfont
\setlength{\tabcolsep}{.2pt}
\GaussNewcommand{\arraystretch}{.9}
\setlength{\parskip}{0pt}
\textbf{[PART II OF THE NEW TABLE OF PARABOLIC MOTION.]}
\par\vspace{7pt}
%
\par
\endgroup
\clearpage

\clearpage
\SourceLeaf{372}\pdfbookmark[2]{New Table of Parabolic Motion, Part II, 366}{en-tabula-nova-pars-II-366}
\begingroup
\centering
\fontsize{9}{9}\selectfont
\setlength{\tabcolsep}{.2pt}
\GaussNewcommand{\arraystretch}{.9}
\setlength{\parskip}{0pt}
\textbf{[PART II OF THE NEW TABLE OF PARABOLIC MOTION.]}
\par\vspace{7pt}
%
\par
\endgroup
\clearpage

\clearpage
\SourceLeaf{373}\pdfbookmark[2]{New Table of Parabolic Motion, Part III, 367}{en-tabula-nova-pars-III-367}
\begingroup
\centering
\fontsize{9}{9}\selectfont
\setlength{\tabcolsep}{.75pt}
\GaussNewcommand{\arraystretch}{.9}
\setlength{\parskip}{0pt}
\textbf{[PART III OF THE NEW TABLE OF PARABOLIC MOTION.]}
\par\vspace{7pt}
%
\par
\endgroup
\clearpage

\clearpage
\SourceLeaf{374}
\pdfbookmark[2]{3. Gauss to Encke and Olbers}{en-tabula-nova-brief-003}
\begingroup
\makeatletter
\GaussNewcommand{\LetterThreeFirstNote}[1]{\begingroup\GaussNewcommand{\thefootnote}{*)}\long\def\@makefntext##1{\noindent [*)\ ##1}\footnote{#1}\endgroup}
\makeatother
\begin{center}
[3.]\par\medskip
\textsc{Gauss} to [\textsc{Encke}, Göttingen 1815\LetterThreeFirstNote{Cf. \textsc{Gauss} to \textsc{Olbers}, 29 May 1815, p. 350.]}.]\par\medskip
{\bfseries [On calculating the preceding table for parabolic motion.]}
\end{center}
\noindent\hspace*{\parindent}Solution of the equation
\[
\alpha\,\mathrm{tang}\,\tfrac12v+\beta\,\mathrm{tang}\,\tfrac12v^3=A,
\]
where \(A\) is given by its logarithm and
\[
\begin{aligned}
\alpha&=2\mathpunct{.}206265&&\text{and exactly}\quad\log\alpha=5{,}61545\ 51288\ 4044\\
\beta&=\tfrac23\mathpunct{.}206265&&\phantom{\text{and exactly}\quad}\log\beta=5{,}13833\ 38741\ 2078.
\end{aligned}
\]
Let \(V\) be the angle, in whole multiples of \(20\) arcseconds, that is closest to \(v\). Calculate
\[
\frac{\alpha\,\mathrm{tang}\,\tfrac12V}{\mathord{\text{\raisebox{-.35ex}{\(\scriptstyle:\)}}}A}
+\frac{\beta\,\mathrm{tang}\,\tfrac12V^3}{A}=m,
\]
which will differ very little from 1. Then we have
\[
v=V+(1-m)A\cos\tfrac12\left(\frac{v+V}{2}\right)^4;
\]
To evaluate this formula, use for \(v\) the value given by \textsc{Barker}'s table\HistoricalNoteDoubleUnbracketed{If necessary, the calculation can be repeated with the improved value obtained from the formula.}, entering it with \(\dfrac{75}{2\mathpunct{.}206265}\cdot A\) (or with the logarithm of this quantity). Here
\[
\log\frac{75}{2\mathpunct{.}206265}=6{,}259\ 6061\,[-10].
\]
\par\medskip
\noindent\hspace*{2\parindent}Example. \(\log A=6{,}166.\)
\par
\noindent\hspace*{\parindent}Here \textsc{Barker}'s table gives
\[
v=120^0\ 37'\ 18''{,}67,
\]
so we set
\[
\begin{aligned}
V&=120\ \ 37\ \ 20\\
\tfrac14(V+v)&=\phantom1 60\ \ 18\ \ 39{,}6675
\end{aligned}
\]
\SourceLeaf{375}
\[
\begin{array}{l@{\;}l@{\;}l}
\mathrm{tang}\,\tfrac12V & .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & 0{,}24402\ 38664\\[3pt]
\dfrac{\alpha}{A} & .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & 9{,}44945\ 51288\\[3pt]\hline
&&9{,}69347\ 89952
\end{array}
\]
\[
\begin{array}{l@{\;}l@{\;}l}
\mathrm{tang}\,\tfrac12V^3 & .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & 0{,}73207\ 15992\\[3pt]
\dfrac{\beta}{A} & .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & 8{,}97233\ 38741\\[3pt]\hline
&&9{,}70440\ 54733
\end{array}
\]
\[
\begin{array}{r@{\;}l}
\text{Number}&0{,}49371\ 80388\ 54\\
.\,.\,.\,.\,.\,.\,.\,.\,.&0{,}50629\ 71390\ 22\\\hline
m=&1{,}00001\ 51778\ 76
\end{array}
\]
\[
\begin{array}{l@{\;}l@{\;}l@{\quad}l}
1-m & .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. &5{,}181\ 2109_n&\\[3pt]
\multicolumn{2}{r}{4\log\cos\dfrac{v+V}{4}=}&8{,}779\ 4436&\\[3pt]
A & .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.&6{,}166\ 0000&\\\cline{1-3}
&&0{,}126\ 6545_n&\text{Number }-1''{,}33861.
\end{array}
\]
Thus
\[
v=120^0\ 37'\ 18''{,}66139.
\]
Repeating the calculation with \(\dfrac{v+V}{4}=60^0\ 18'\ 34''{,}665\) does not change the result.
\par
\noindent\hspace*{\parindent}For a logarithm \(l\), the following procedure finds the corresponding number \(m\). Let \(L\) be the closest logarithm in the tables and \(M\) the corresponding number. Then we have
\[
m=M+\frac{(l-L)\BareRoot{(mM)}}{k}\mathpunct{\text{\raisebox{.45ex}{,}}}
\]
where \(k\) is the modulus of the \textsc{Briggs}ian logarithms and \(\log\dfrac1k=0{,}362\ 2157.\)
\par\nobreak
\noindent\hspace*{2\parindent}Example.
\[
\begin{array}{r@{\;}l@{\;}l}
l&.\,.\,.\,.\,.&9{,}69347\ 90052\\
L&.\,.\,.\,.&9{,}69348\ 07203\\
&&0{,}.\,.\,.\,.\,.\,17151
\end{array}
\qquad M=0{,}49372
\]
\[
\begin{array}{l@{\;}l@{\;}l}
l-L&.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.&4{,}234\ 2894_n\\[3pt]
\multicolumn{2}{r}{\tfrac12\log(mM)=}&9{,}693\ 4799\\[3pt]
\dfrac1k&.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.&0{,}362\ 2157\\[3pt]\hline
&&4{,}289\ 9850_n
\end{array}
\]
\[
\begin{array}{r@{\;}l}
\text{Number}&-0{,}.\,.\,.\,.\,.\,19497\ 8\\\hline
m=&0{,}49371\ 80502\ 2.
\end{array}
\]
\par
\noindent\hspace*{\parindent}You could now begin (so as to be able to \SourceLeaf{376}use this example as well) by proceeding forward from \(\log A=6{,}166\), which falls approximately in the middle of the table, setting
\[
\begin{aligned}
\log A&=6{,}230\\
\log A&=6{,}294\\
\log A&=6{,}358\quad\text{etc.}
\end{aligned}
\]
while I work backward as I find the time. You can borrow \textsc{Vega}'s Thesaurus Logarithmorum from the library for this, as I am using my own copy for the work. You will easily be able to work out the reasons for these instructions yourself. Please return this sheet to me soon, as I have kept no copy.\hfill G.
\par\medskip
\begin{center}\rule{.22\textwidth}{.4pt}\end{center}
\Needspace{8\baselineskip}
\pdfbookmark[3]{Gauss to Olbers, 16 February 1816}{en-tabula-nova-brief-003-olbers}
\begin{center}\textsc{Gauss} to \textsc{Olbers}, Göttingen, 16 February 1816.\end{center}
\noindent\hspace*{\parindent}.\ .\ .\ .\ .\quad I cannot tell for certain from your letter whether \textsc{Burckhardt}'s new table is printed in the C[onn.] d[es] t[ems] or merely announced there. In the former case, please send me a couple of consecutive entries. I myself began a very similar table in my spare time and have already completed the greater part of it. There is probably still some difference in the arrangement, however. I have calculated the table throughout to one 100000th of an arcsecond so as always to give the hundredths with certainty (with a few exceptions). My arguments increase by 0,001 at each step, but they differ from the logarithms of the days in \textsc{Lacaille}'s table by a constant chosen so that for infinitely small anomalies the numbers corresponding to the logarithms equal the anomalies themselves in arcseconds. For the first \(11^0\) I give the numbers themselves, so that interpolation can easily be done by inspection, as the difference always deviates very little from 100. Here are some samples\unskip\nobreak\HistoricalNoteEight{\textsc{Gauss} gives three samples, of which only the first is printed here.]}:
\[
\GaussNewcommand{\arraystretch}{.65}
\begin{array}{r@{\qquad}r@{\qquad}l}
\text{Argum.}&&\\[4pt]
8000&2^0\ 13'\ 18''{,}00&\\
&&99''{,}92\\
8100&14\ \ 57{,}92&\\
&&99{,}92\\
8200&16\ \ 37{,}84&\\
&&99{,}92\\
8300&18\ \ 17{,}76&\\
&&99{,}92.\\
8400&19\ \ 57{,}68&
\end{array}
\]
\par
\SourceLeaf{377}
\noindent\hspace*{\parindent}.\ .\ .\ .\ .\quad The table will extend to about \(167^0\) or \(169^0\), and the final portion up to \(180^0\) will again use a different arrangement with the same convenience as at the beginning. This makes the table entirely complete and allows it to be used to advantage for cubic equations in other contexts. So far the table has been calculated for only half of the arguments. A convenient method of interpolation that requires scarcely anything beyond writing will fill in the rest, so that the table as a whole will contain a little over 4000 entries. The difference \(348''{,}58\) is the maximum. I already used this table to advantage for your comet last year.\quad .\ .\ .\ .\ .
\par\medskip
\begin{center}\rule{.22\textwidth}{.4pt}\end{center}
\endgroup

\clearpage
\hypertarget{en-native-377-letter4}{}\label{en-native-377-letter4}
\pdfbookmark[2]{4. Gauss to the Editor, 1 April 1843}{en-tabula-nova-brief-004}
\begin{center}
[4.]\par\medskip
\rule{\linewidth}{.4pt}\par
{\small Astronomische Nachrichten. Vol. XX. No. 474. Page 299. 13 April 1843.}\par
\rule{\linewidth}{.4pt}\par\medskip
Letter from Court Councillor \textsc{Gauss} to the Editor.\par
Göttingen, 1 April 1843.
\end{center}
\noindent\hspace*{\parindent}To compute a position at a given time from the elements, I like to use \textsc{Burckhardt}'s table to calculate the anomaly. But it extends only to \(163^0\ 45'\), and is therefore insufficient for the comet's present position according to Mr. \textsc{Galle}'s elements. \textsc{Barker}'s table covers the whole range, but at large anomalies the laborious interpolation makes it very inconvenient. In such cases I usually apply a special procedure, an account of which you may be pleased to have. If \(M\) is the number with which (or, for larger values, with whose logarithm) one would have to enter \textsc{Barker}'s table, so that \(M=\dfrac{\text{elapsed time}}{nq^{\frac32}}\), where \(\log n=0{,}039\ 8723\), then I set \(\log\dfrac{MM}{16875}=3P\) and use my small logarithmic table, taking \(A\) and \(B\) in the senses used there, to satisfy the equation \(3A+2B=3P\), which can always be done very quickly when \(P\) is large. If \(a\) is then the number corresponding to the logarithm \(A\), setting the anomaly \(=v\) gives
\[
\mathrm{tang}\,\tfrac12v=\BareRoot{(3a)}\qquad\text{or}\qquad\log\mathrm{tang}\,\tfrac12v=\tfrac12(A+\log3).
\]
\SourceLeaf{378}
The logarithm of the radius vector is also very easily calculated by entering the first column again with \(A+\log3\), or [setting] \(A+\log3=A^*\) and the corresponding quantity in the second column \(=B^*\), so that the logarithm of the radius vector is immediately \(=A^*+B^*+\log q\).
\par
\noindent\hspace*{\parindent}The indirect solution of that equation is somewhat easier, at least for the first trials, and can be done almost by inspection in the form \(C=P+\tfrac13B\). One can first look up \(P\) in the third column, or set \(P=C'\) and the corresponding quantity in the second column \(=B'\), then take \(P+\tfrac13B'=C''\) and the corresponding quantity from the second column of the table \(=B''\), then (where necessary) take \(P+\tfrac13B''=C'''\) and the corresponding \(B'''\), and so on. The calculation very quickly ceases to change. If the accuracy provided by five-place logarithms is insufficient, \textsc{Matthiessen}'s table (which I otherwise dislike using because of the quite unnecessary and ill-judged economy of its printing) can be used to advantage here. I prefer to do this only after using the smaller table to determine the two entries between which the final value of \(A\) falls, and I then prefer to use the equation in its original form \(3A+2B=3P\).
\par
\noindent\hspace*{\parindent}If, for example, the anomaly is to be determined for February \(48{,}33333\), or for the time \(20^{\mathrm T}{,}87663\) after perihelion, then according to \textsc{Galle}'s elements we have
\[
\begin{array}{l@{\;}l@{\;}l}
q^{\frac32}&.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.&7{,}080\ 9490\\[3pt]
n\BareRoot{16875}&.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.&2{,}153\ 4942\\[3pt]\hline
\multicolumn{2}{r}{\text{Const. logarithm}=}&9{,}234\ 4432
\end{array}
\]
\[
\begin{array}{r@{\;}l@{\;}l}
20{,}87663&.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.&1{,}319\ 6604\\[3pt]
&&9{,}234\ 4432\\[3pt]\cline{3-3}
&&2{,}085\ 2172\\[3pt]
\multicolumn{2}{r}{\text{Thus }3P=}&4{,}170\ 4344\\[3pt]
\multicolumn{2}{r}{P=}&1{,}390\ 1448.
\end{array}
\]
\par
\noindent\hspace*{\parindent}The small tables then give
\[
\begin{aligned}
B'&=0{,}01806&\qquad C''&=1{,}39616\\[3pt]
B''&=0{,}01781&C'''&=1{,}39608,
\end{aligned}
\]
At this point the calculation has already settled and gives \(A=1{,}37827\). \textsc{Matthiessen}'s table gives the more precise value \(A=1{,}378\ 2739.\) The rest of the calculation is then
\SourceLeaf{379}
\[
\begin{array}{r@{\;}l@{\;}l@{\quad}l}
\multicolumn{2}{r}{A=}&1{,}378\ 2739&\\[3pt]
3&.\,.\,.\,.\,.\,.\,.&0{,}477\ 1213&\\[3pt]\cline{1-3}
&&1{,}855\ 3952&\\[3pt]
&&0{,}927\ 6976&=\log\mathrm{tang}\ 83^0\ 15'\ 49''{,}53\\[3pt]
\multicolumn{3}{r}{\text{and the true anomaly}=}&166\ \ 31\ \ 39{,}06.
\end{array}
\]
\par
\noindent\hspace*{\parindent}Furthermore, the corresponding values are
\[
\begin{array}{r@{\;}l@{\;}l}
\multicolumn{2}{r}{A^*=}&1{,}855\ 3952\\[3pt]
\multicolumn{2}{r}{B^*=}&0{,}006\ 0170\\[3pt]
q&.\,.\,.\,.&8{,}053\ 9660\\[3pt]\hline
\multicolumn{2}{r}{\text{Logarithm of the radius vector}=}&9{,}915\ 3782.
\end{array}
\]
\par
\noindent\hspace*{\parindent}It is evident, moreover, that this method is simply an indirect solution of the familiar cubic equation\raisebox{-.35ex}{.} relating the tangent of half the anomaly to the area of the sector. It is also evident that my logarithmic table, or \textsc{Matthiessen}'s for more accurate calculations, can be used in much the same way to find very conveniently all the real roots of \textls[80]{any algebraic equation that has at most three nonzero terms}, as I recently showed for the quadratic equation in the latest edition of \textsc{Vega}'s logarithmic table.
\par\medskip
\begin{center}\rule{.2\linewidth}{.4pt}\end{center}

\par\bigskip
\hypertarget{en-native-379-parabolic-remarks}{}\label{en-native-379-parabolic-remarks}
\pdfbookmark[2]{Remarks on parabolic motion}{en-parabolic-bemerkungen}
\begin{center}\textsc{Remarks.}\end{center}
\begingroup\small
\noindent\hspace*{\parindent}In the first volume of »Zeitschrift für Astronomie, herausgegeben von \textsc{Lindenau} und \textsc{Bohnenberger}«, the introduction drafted by \textsc{Lindenau} in November 1815 contains on p. 46 the remark »\textsc{Gauss} has recently reworked nearly the whole theory of comets and drawn up new tables, and we can expect an original work by him on the subject that will likely leave nothing to be desired.« The final words are a turn of phrase frequently used by \textsc{Gauss}, so they were probably taken from a letter from \textsc{Gauss} to \textsc{Lindenau}. This is consistent with the letter to \textsc{Olbers} of 13 Jan. 1815, p. 335, where the same turn of phrase occurs. In a letter to \textsc{Schumacher} of 21 Nov. 1825, \textsc{Gauss} says, »The wish I have always had in my work, to bring it to such a degree of perfection that nothing further could be desired, of course makes it extraordinarily difficult for me.« See also \textsc{Schumacher}'s reply of 2 Dec. 1825. That \textsc{Gauss} worked on determining the orbits of comets especially in December 1814 and January 1815 is also evident from the correspondence with \textsc{Olbers} (pp. 332 and 350), while the paper on this subject printed in Vol. VI, p. 25 ff., had already been presented to the Göttingen Society in September 1813.
\par
\SourceLeaf{380}
\noindent\hspace*{\parindent}Pages 325–370 collect all the notes on this subject found among his papers. Notes [1] and [2] are in notebooks, [3] is on a cover page of a copy of »\textsc{Lambert}, insigniores orbitae cometarum proprietates, Augustae Vindelicorum 1761«, and [4] was compiled from entries in the aforementioned book and a notebook. The footnote on p. 336 comes from the wrapper of a copy of the German translation of the aforementioned paper printed in Vol. VI, p. 25 ff. This copy also contains many other notes on the subject (e.g. a derivation of the formula \(\dfrac{\text{Sector}}{\text{Triangle}}=\dfrac{2+\cos\varphi}{3\cos\varphi}\mathpunct{\text{\raisebox{.45ex}{,}}}\) different from the one given on pp. 329–330), but their content is covered by the printed notes and passages from letters. Besides the table printed on p. 331, there are indications of further auxiliary tables that \textsc{Gauss} intended to draw up to solve the equations that arise.
\par
\noindent\hspace*{\parindent}Curiously, little of the ingenuity employed in the aforementioned notes reappears in note [7], which seems to date from January 1815 and probably contains the »model example« mentioned in the letter to \textsc{Olbers} of 13 January 1815 (p. 337). This note is in a notebook. The notation is readily understood, although it differs in part from that of the paper of September 1813. A computational error also slipped into this note. \textsc{Gauss} had found (cf. p. 341) the value of \(Q\) to be \(272^0\ 40'\ 21''\) instead of \(294^0\ 31'\ 57''\), and later noticed the error himself. He had intended to continue calculating the example with \(P=Q\), because this choice of \(P\) gives the greatest precision (cf. p. 341). Owing to the computational error, however, the rest of the calculation was performed with \(P=272^0\ 40'\ 21''\) (p. 342) and was retained in that form in this edition, since \(P\) can be chosen arbitrarily and the departure from the correct value of \(Q\) is not very substantial.
\par
\noindent\hspace*{\parindent}For the table of parabolic motion printed on pp. 351–367, compare the footnote in the Theoria motus on p. 56 of this volume. As Gauss himself states (p. 353), he calculated this table to 5 decimal places of the arcsecond and intended to print it at intervals of \(\frac1{1000}\) in the argument \(\log(At)\) and to 2 decimal places of the arcsecond. For this reason, the 3rd decimal place has been retained in this edition, so that the interpolation (cf. p. 371) can be performed with the precision \textsc{Gauss} wanted for the interval he intended.
\par
\noindent\hspace*{\parindent}The table is found in a notebook in the form in which it is printed, and in part also in a bundle of loose sheets. In the former it bears the inscription »Completed Feb. 25, 1816«, and in the latter »Completed 1816 Feb. 21.«
\par
\noindent\hspace*{\parindent}The letter printed after the table, which was found among the papers, was evidently addressed to \textsc{Encke}, who helped with the calculations here. It is of particular interest because it shows the whole technique that \textsc{Gauss} used to calculate his tables.
\par
\noindent\hspace*{\parindent}It is striking, moreover, that the article published in 1843 and printed on p. 371 no longer makes any mention of \textsc{Gauss}'s own table.
\par\smallskip
\hfill\textsc{Brendel}.
\par\endgroup\bigskip
\begin{center}\rule{.27\linewidth}{.4pt}\end{center}

\clearpage
\thispagestyle{empty}
\SourceLeaf{381}\pdfbookmark[0]{Perturbations of Ceres}{en-ceres}\hypertarget{en-ceres}{}\zlabel{en-ceres}
\vspace*{1.6in}
\begin{center}{\Large PERTURBATIONS OF CERES.\par}\end{center}
\clearpage
\fancyhead[L]{\small PERTURBATIONS OF CERES}
\SourceLeaf{383}\pdfbookmark[1]{Correspondence and Posthumous Papers}{en-ceres-briefwechsel}
\begin{center}
{\large CORRESPONDENCE AND POSTHUMOUS PAPERS.\par}
\bigskip
[I. FIRST METHOD.]\par
[OCTOBER—DECEMBER 1802.]\par
\bigskip
\pdfbookmark[2]{1. Letters, 12 and 26 October 1802; 28 December 1815}{en-ceres-001}[1.]\par
\medskip
\textsc{Gauss} to \textsc{Olbers}, Braunschweig, 12 October 1802.
\end{center}
\noindent\hspace*{\parindent}.\quad.\quad.\quad.\quad.\quad I have begun working to improve the orbit of {\GaussGlyph{26B3}{GaussCeres.pdf}}. First I calculated the perturbations from set VII of the elements, taking into account only the first power of the eccentricity for now, since the arc is still too small to repay the considerable labour of calculating the higher powers. I find some considerable differences from \textsc{Oriani}'s results. I have already obtained a new orbit with these perturbations and in turn redetermined the perturbations from this new orbit. In all I have 54 equations. With these perturbations, which are not \textls[180]{very} different from the first, I shall calculate a new orbit tomorrow or the day after, and then send you the result as a whole. The perturbations found in longitude are:
\begin{center}
\begingroup\footnotesize\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.25}
\begin{tabular}{l|c|c|c|c|c}
 & 1801 Jan. 1 & Feb. 11 & Dec. 7 & 1802 Mar. 17 & May 24\\
\hline
by the 1st form. & \(-428''{,}72\) & \(-358''{,}23\) & \(+646''{,}91\) & \(+954''{,}39\) & \(+1083''{,}37\)\\
»\quad »\quad 2nd\quad » & \(-415{,}82\) & \(-346{,}12\) & \(+641{,}41\) & \(+945{,}31\) & \(+1069{,}42\)\\
\end{tabular}\endgroup
\end{center}
\par
\noindent\hspace*{\parindent}In latitude the difference is quite insignificant, and I have yet to finish with the radius vector. — In the time it takes me to calculate the numerical value from the perturbation formulas, I could get more than one orbit determination \SourceLeaf{384}done. I hope, however, to be able to represent all the observations available so far almost exactly throughout, and can thus expect very good agreement even next year. — For Ceres we can probably still obtain usable convergence for the perturbations, and I have already sketched out some ideas for conveniently shortening and condensing the tables, but for {\GaussGlyph{26B4}{GaussPallas.pdf}} the theory will surely still require a kind of revolution.\quad.\quad.\quad.\quad.\quad.
\par\bigskip
\begin{center}\textsc{Gauss} to \textsc{Olbers}, Braunschweig, 26 October 1802.\end{center}
\noindent\hspace*{\parindent}.\quad.\quad.\quad.\quad.\quad I have finished the calculations concerning {\GaussGlyph{26B3}{GaussCeres.pdf}} mentioned in my last letter.\quad.\quad.\quad.\quad.\quad.
\par\medskip
\begin{center}\rule{.27\linewidth}{.4pt}\end{center}
\par\bigskip
\Needspace{8\baselineskip}
\begin{center}\textsc{Gauss} to \textsc{Gerling}, Göttingen, 28 December 1815.\end{center}
\noindent\hspace*{\parindent}.\quad.\quad.\quad.\quad.\quad I myself had worked out how to arrange the calculation of perturbations by the usual procedure in 1802, when I applied it to Ceres. My papers, however, are of course in such a state that I alone could use them. Nevertheless, the instructions of \textsc{Laplace} in the Mec. Cel. Vol. I, or those of \textsc{Schubert} B. 3, must agree with it in essentials.\quad.\quad.\quad.\quad.\quad.
\par\medskip
\begin{center}\rule{.27\linewidth}{.4pt}\end{center}

\par\bigskip
\hypertarget{en-native-384-ceres2}{}
\begin{center}
\pdfbookmark[2]{2. The Perturbations of the Planets}{en-ceres-002}[2.]\par
\medskip
\textls[120]{The Perturbations of the Planets.}
\end{center}
\[
\begin{gathered}
\left.\begin{array}{c}x,y,z\\x',y',z'\end{array}\right\}
\text{ coordinates of the }
\left\{\begin{array}{l}\text{perturbed planet}\\\text{perturbing planet}\end{array}\right\},\\[4pt]
\mu=\frac{\text{mass of the perturbing pl.}}{\text{mass of the Sun}}
\end{gathered}
\]
\[
\begin{gathered}
r=\BareRoot{(xx+yy+zz)},\qquad
r'r'=\BareRoot{(x'x'+y'y'+z'z')},\\
\mathfrak{R}=\text{dist[ance] of the two planets [from each other]}
\end{gathered}
\]
\noindent\(m,A\) mean [longitude] and [mean] distance of any plan[et from the Sun]
\[
\begin{aligned}
R&=\frac{xx'+yy'+zz'}{r'^{3}}-\frac{1}{\mathfrak{R}}\\
 &=\frac{r}{r'r'}\cos(\text{ang. dist. of planets})-\frac{1}{\mathfrak{R}}\mathpunct{\cdot}
\end{aligned}
\]
\SourceLeaf{385}
\par\medskip
\noindent\hspace*{\parindent}\textls[120]{Fundamental equations:}
\[
\begin{aligned}
0&=\frac{\mathrm{d}\mathrm{d}x}{\mathrm{d}m^{2}}+\frac{xA^{3}}{r^{3}}+\mu A^{3}\left(\frac{\mathrm{d}R}{\mathrm{d}x}\right)\\[4pt]
0&=\frac{\mathrm{d}\mathrm{d}y}{\mathrm{d}m^{2}}+\frac{yA^{3}}{r^{3}}+\mu A^{3}\left(\frac{\mathrm{d}R}{\mathrm{d}y}\right)\\[4pt]
0&=\frac{\mathrm{d}\mathrm{d}z}{\mathrm{d}m^{2}}+\frac{zA^{3}}{r^{3}}+\mu A^{3}\left(\frac{\mathrm{d}R}{\mathrm{d}z}\right)
\end{aligned}
\]
\[
\begin{aligned}
[1]\quad 0&=\frac{\mathrm{d}r^{2}+rr\mathrm{d}v^{2}}{\mathrm{d}m^{2}}-\frac{2A^{3}}{r}+\frac{A^{3}}{a}+2\mu A^{3}\int\partial R\\[6pt]
[2]\quad 0&=\frac{\mathrm{d}r^{2}+r\mathrm{d}\mathrm{d}r}{\mathrm{d}m^{2}}-\frac{\mathrm{d}r^{2}+rr\mathrm{d}v^{2}}{\mathrm{d}m^{2}}\\
&\qquad+\frac{A^{3}}{r}+\mu A^{3}r\left(\frac{\mathrm{d}R}{\mathrm{d}r}\right)\\[6pt]
[3]\quad 0&=\frac{r\mathrm{d}\mathrm{d}r+\mathrm{d}r^{2}}{\mathrm{d}m^{2}}-\frac{A^{3}}{r}+\frac{A^{3}}{a}\\
&\qquad+2\mu A^{3}\int\partial R+\mu A^{3}r\left(\frac{\mathrm{d}R}{\mathrm{d}r}\right)\mathpunct{\cdot}
\end{aligned}
\]
\par
\noindent\hspace*{\parindent}We set
\[
2\mu A^{3}\int\partial R+\mu A^{3}r\left(\frac{\mathrm{d}R}{\mathrm{d}r}\right)=Q;
\]
[the expression \(\partial R\) is to be understood as varying only the coordinates of the perturbed planet in the differentiation.
\par
\noindent\hspace*{\parindent}If \(\delta r\) denotes the perturbations of \(r\), then equation 3 gives, on neglecting the 2nd powers of the perturbing mass]
\[
[4]\qquad 0=\frac{\mathrm{d}\mathrm{d}(r\delta r)}{\mathrm{d}m^{2}}+\frac{A^{3}}{r^{3}}r\delta r+Q.
\]
\par
\noindent\hspace*{\parindent}[To introduce the true longitude \(v\) as the independent variable,] the full equation is thus written, with \(\delta r=\rho\),
\[
\begin{aligned}
[5]\quad 0&=\frac{r\mathrm{d}\mathrm{d}\rho+2\mathrm{d}r\mathrm{d}\rho+\rho\mathrm{d}\mathrm{d}r}{\mathrm{d}m^{2}}\\
&\qquad-(r\mathrm{d}\rho+\rho\mathrm{d}r)\frac{\mathrm{d}\mathrm{d}m}{\mathrm{d}m^{3}}+\frac{A^{3}}{r^{3}}r\rho+Q.
\end{aligned}
\]
\par
\noindent\hspace*{\parindent}Now, setting the eccentric[ity] of the perturbed pl.\(=e\) and \(\BareRoot{(1-ee)}=\gamma\), we have [to the same degree of accuracy]
\[
rr\mathrm{d}v=\gamma A^{\frac32}a^{\frac12}\mathrm{d}m
\]
and, treating \(\mathrm{d}v\) as constant,
\[
2r\mathrm{d}r\mathrm{d}v=\gamma A^{\frac32}a^{\frac12}\mathrm{d}\mathrm{d}m
\]
[so equation 5 becomes]
\[
[6]\qquad 0=\frac{r\mathrm{d}\mathrm{d}\rho+\rho\mathrm{d}\mathrm{d}r-\frac{2\rho}{r}\mathrm{d}r^{2}}{\mathrm{d}m^{2}}+\frac{A^{3}}{r^{3}}r\rho+Q.
\]
\par
\noindent\hspace*{\parindent}Finally, we have [again to the same degree of accuracy]
\SourceLeaf{386}
\[
\begin{gathered}
\frac{\mathrm{d}\mathrm{d}\dfrac1r}{\mathrm{d}v^{2}}+\frac1r=\frac1{a\gamma\gamma}\qquad\text{or}\\[4pt]
\frac{\mathrm{d}v^{2}}{r}-\frac{\mathrm{d}\mathrm{d}r}{rr}+\frac{2\mathrm{d}r^{2}}{r^{3}}=\frac{\mathrm{d}v^{2}}{a\gamma\gamma}\mathpunct{\cdot}
\end{gathered}
\]
\par
\noindent\hspace*{\parindent}Thus
\[
[7]\qquad 0=\frac{r\mathrm{d}\mathrm{d}\rho+r\rho\mathrm{d}v^{2}-\frac{rr\rho}{a\gamma\gamma}\mathrm{d}v^{2}}{\mathrm{d}m^{2}}+\frac{A^{3}}{r^{3}}r\rho+Q
\]
or [since the third and fourth terms on the right cancel]
\[
0=\frac{\mathrm{d}\mathrm{d}\rho}{\mathrm{d}v^{2}}+\rho+\frac{\mathrm{d}m^{2}}{\mathrm{d}v^{2}}\frac{Q}{r}
\]
or
\[
[8]\qquad 0=\frac{\mathrm{d}\mathrm{d}\rho}{\mathrm{d}v^{2}}+\rho+\frac{r^{3}Q}{A^{3}a\gamma\gamma}\mathpunct{\cdot}
\]
\par
\noindent\hspace*{\parindent}It follows at once that
\[
\rho=\cos v\int\frac{r^{3}Q}{A^{3}a\gamma\gamma}\sin v\,\mathrm{d}v-\sin v\int\frac{r^{3}Q}{A^{3}a\gamma\gamma}\cos v\,\mathrm{d}v
\]
or [since \(rr\mathrm{d}v=\gamma aa\mathrm{d}(nt)\)]
\[
*\quad\rho=\left\{\begin{aligned}&\cos v\int rQ\sin v\,\mathrm{d}(nt)\\[-2pt]&-\sin v\int rQ\cos v\,\mathrm{d}(nt)\end{aligned}\right\}\frac{a}{A^{3}\BareRoot{(1-ee)}}\mathpunct{\cdot}
\]
\par\medskip
\begin{center}\rule{.27\linewidth}{.4pt}\end{center}
\par
\noindent\hspace*{\parindent}[Further, it follows from equations 1 and 3 that]
\[
\begin{aligned}
0&=\frac{\frac32\mathrm{d}r^{2}-\frac12rr\mathrm{d}v^{2}+2r\mathrm{d}\mathrm{d}r}{\mathrm{d}m^{2}}-\frac{A^{3}}{r}+\frac32\frac{A^{3}}{a}\\
&\qquad+3\mu A^{3}\int\partial R+2\mu A^{3}r\left(\frac{\mathrm{d}R}{\mathrm{d}r}\right)
\end{aligned}
\]
[thus, after introducing \(\rho\) and \(\delta v\), cancelling the unperturbed values, and neglecting the 2nd powers of the perturbations,]
\[
\begin{aligned}
0&=\frac{3\mathrm{d}r\mathrm{d}\rho-rr\mathrm{d}v\mathrm{d}(\delta v)-r\rho\mathrm{d}v^{2}+2\rho\mathrm{d}\mathrm{d}r+2r\mathrm{d}\mathrm{d}\rho}{\mathrm{d}m^{2}}\\
&\qquad+\frac{A^{3}\rho}{rr}+3\mu A^{3}\int\partial R+2\mu A^{3}r\left(\frac{\mathrm{d}R}{\mathrm{d}r}\right)\\[6pt]
[9]\quad&=\frac{\mathrm{d}(\rho\mathrm{d}r+2r\mathrm{d}\rho)-rr\mathrm{d}v\mathrm{d}(\delta v)-r\rho\mathrm{d}v^{2}+\rho\mathrm{d}\mathrm{d}r}{\mathrm{d}m^{2}}\\
&\qquad+\frac{A^{3}\rho}{rr}+3\mu A^{3}\int\partial R+2\mu A^{3}r\left(\frac{\mathrm{d}R}{\mathrm{d}r}\right)\mathpunct{\cdot}
\end{aligned}
\]
\par
\noindent\hspace*{\parindent}Now, by the above equation [2, to sufficient accuracy,]
\[
0=\frac{-r\mathrm{d}v^{2}+\mathrm{d}\mathrm{d}r}{\mathrm{d}m^{2}}+\frac{A^{3}}{rr}\mathpunct{\text{\raisebox{.45ex}{,}}}
\]
so
\[
\begin{aligned}
[10]\quad 0&=\frac{\mathrm{d}(\rho\mathrm{d}r+2r\mathrm{d}\rho)-rr\mathrm{d}v\mathrm{d}(\delta v)}{\mathrm{d}m^{2}}\\
&\qquad+3\mu A^{3}\int\partial R+2\mu A^{3}r\left(\frac{\mathrm{d}R}{\mathrm{d}r}\right)\mathpunct{\cdot}
\end{aligned}
\]
\par
\noindent\hspace*{\parindent}Consequently
\[
\begin{aligned}
*\quad\delta v&=\frac{\rho\mathrm{d}r+2r\mathrm{d}\rho}{aa\BareRoot{(1-ee)}\mathord{.}\mathrm{d}(nt)}\\
&\quad+\frac{3\mu a\int\!\int\partial R\mathord{.}\mathrm{d}(nt)+2\mu a\int r\left(\frac{\mathrm{d}R}{\mathrm{d}r}\right)\mathrm{d}(nt)}{\BareRoot{(1-ee)}}\mathpunct{\cdot}
\end{aligned}
\]
\par\medskip
\begin{center}\rule{.27\linewidth}{.4pt}\end{center}
\SourceLeaf{387}
\par
\noindent\hspace*{\parindent}Finally, if we take the original orbit of the [perturbed] planet as the fundamental plane in which the coordinates \(x,y\) lie and set \(z=r\theta\), then
\[
0=\frac{\mathrm{d}\mathrm{d}(r\theta)}{\mathrm{d}m^{2}}+\frac{A^{3}\theta}{rr}+\mu A^{3}\left(\frac{\mathrm{d}R}{\mathrm{d}z}\right)\mathpunct{\text{\raisebox{.45ex}{,}}}
\]
which [equation] can be integrated in the same way as [4] above, hence
\[
*\quad\theta=\left\{\begin{aligned}&\cos v\int r\left(\frac{\mathrm{d}R}{\mathrm{d}z}\right)\sin v\mathord{.}\mathrm{d}(nt)\\[2pt]&-\sin v\int r\left(\frac{\mathrm{d}R}{\mathrm{d}z}\right)\cos v\mathord{.}\mathrm{d}(nt)\end{aligned}\right\}\frac{\mu a}{\BareRoot{(1-ee)}}\mathpunct{\cdot}
\]
\par
\noindent\hspace*{\parindent}[\(\theta\) denotes the latitude, or the sine of the latitude, above the unperturbed orbital plane, taken as fixed.] Thus
\[
\begin{gathered}
\text{the hel[iocentric] latitude is increased by }\\[2pt]
\frac{\cos(\mathrm{incl.})}{\cos(\mathrm{hel.\ lat.})}\theta\\[6pt]
\text{the hel[iocentric] longitude is decreased by }\\[2pt]
\frac{\theta\sin(\mathrm{incl.})\cos(\mathrm{arg.\ lat.})}{\cos(\mathrm{hel.\ lat.})^{2}}\mathpunct{\cdot}
\end{gathered}
\]
\par\medskip
\begin{center}\rule{.27\linewidth}{.4pt}\end{center}

\begingroup
\setlength{\abovedisplayskip}{8pt plus2pt minus1pt}
\setlength{\belowdisplayskip}{8pt plus2pt minus1pt}
\setlength{\abovedisplayshortskip}{4pt plus2pt}
\setlength{\belowdisplayshortskip}{6pt plus2pt minus1pt}
\par\bigskip
\hypertarget{en-native-387-ceres3}{}
\begin{center}\pdfbookmark[2]{3. Expansion of the Disturbing Function}{en-ceres-003}[3.]\end{center}
\noindent\hspace*{\parindent}[The equations above for the perturbations \(\rho=\delta r\) and \(\delta v\) can be written as follows if \(V\) denotes the true anomaly of Ceres and the quantity \(Q\) is defined somewhat differently,]
\[
\begin{aligned}
{}[11]\quad\delta r=\frac{\mu a}{\BareRoot{(1-ee)}}\Big\{&\cos V\int rQ\sin V\mathord{.}\,n\mathrm{d}t\\
&-\sin V\int rQ\cos V\mathord{.}\,n\mathrm{d}t\Big\}
\end{aligned}
\]
\[
\begin{aligned}
{}[12]\quad\delta v=\frac{1}{\BareRoot{(1-ee)}}\Big\{&\frac{2r\mathrm{d}\rho+\rho\mathrm{d}r}{aan\mathrm{d}t}+3\mu a\iint\partial R\mathord{.}\,n\mathrm{d}t\\
&+2\mu a\int r\left(\frac{\mathrm{d}R}{\mathrm{d}r}\right)n\mathrm{d}t\Big\},
\end{aligned}
\]
\noindent[where]
\[Q=2\int\partial R+r\left(\frac{\mathrm{d}R}{\mathrm{d}r}\right)\]
\[
R=\frac{r\cos w}{r'r'}-\frac{1}{\mathfrak{R}}\qquad
[\mathfrak{R}=\BareRoot{(rr+r'r'-2rr'\cos w)};
\]
\noindent\(w\) is the angle enclosed by the two radius vectors.

For the expansion of the disturbing function, we have (cf. \textsc{Laplace}, Méc. cél. Tome I. p. 263):]
\[
\begin{aligned}
&\frac{a}{a'a'}\cos w-\frac{1}{\BareRoot{(aa+a'a'-2aa'\cos w)}}\\
&\qquad=\tfrac12 A^{(0)}+A^{(1)}\cos w+A^{(2)}\cos2w+\cdot\cdot\cdot\\
&\qquad=\Sigma\tfrac12 A^{(i)}\cos iw,
\end{aligned}
\]
\noindent[where \(i\) ranges over all positive and negative integers, including zero.
\SourceLeaf{388}

If we set
\[
\begin{gathered}
r=a(1+\Delta r),\qquad r'=a'(1+\Delta r'),\\
w=D+\Delta w,\qquad D=\text{\GaussGlyph{26B3}{GaussCeres.pdf}}-\text{\GaussWasy{88}},
\end{gathered}
\]
\noindent where \(\text{\GaussGlyph{26B3}{GaussCeres.pdf}}=nt+\varepsilon\) and \(\text{\GaussWasy{88}}=n't+\varepsilon'\) are the mean longitudes of Ceres and Jupiter, then (\textsc{Laplace}, loc. cit., p. 264), neglecting the squares of both the eccentricities and the mutual inclination, we have:
\[
\begin{aligned}
R={}&\Sigma\tfrac12 A^{(i)}\cos iD+\tfrac12\Delta r\mathord{.}\,\Sigma a\left(\frac{\mathrm{d}A^{(i)}}{\mathrm{d}a}\right)\cos iD\\
&+\tfrac12\Delta r'\mathord{.}\,\Sigma a'\left(\frac{\mathrm{d}A^{(i)}}{\mathrm{d}a'}\right)\cos iD-\tfrac12\Delta w\mathord{.}\,\Sigma iA^{(i)}\sin iD.
\end{aligned}
\]

To the same accuracy, if \(M\) and \(M'\) are the mean anomalies reckoned from aphelion, we have:]
\[
\begin{gathered}
r=a(1+e\cos M),\qquad [r'=a'(1+e'\cos M'),]\\
w=D-2e\sin M+2e'\sin M'
\end{gathered}
\]
\[
\begin{gathered}
{}[\Delta r=e\cos M,\qquad\Delta r'=e'\cos M',\\
\Delta w=-2e\sin M+2e'\sin M;
\end{gathered}
\]
\noindent thus, since \(A^{(-i)}=A^{(i)}\):]
\[
\begin{aligned}
R={}&\Sigma\tfrac12 A^{(i)}\cos iD\\
&+\tfrac12 e\Sigma a\left(\frac{\mathrm{d}A^{(i)}}{\mathrm{d}a}\right)\cos(iD+M)-e\Sigma iA^{(i)}\cos(iD+M)\\
&+\tfrac12 e'\Sigma a'\left(\frac{\mathrm{d}A^{(i)}}{\mathrm{d}a'}\right)\cos(iD+M')+e'\Sigma iA^{(i)}\cos(iD+M').
\end{aligned}
\]

[Since
\[
\begin{gathered}
\partial R=\left(\frac{\mathrm{d}R}{\mathrm{d}r}\right)\mathrm{d}r+\left(\frac{\mathrm{d}R}{\mathrm{d}V}\right)\mathrm{d}V\qquad\text{and}\\
\left(\frac{\mathrm{d}R}{\mathrm{d}V}\right)=\left(\frac{\mathrm{d}R}{\mathrm{d}w}\right)=\left(\frac{\mathrm{d}R}{\mathrm{d}D}\right)\text{\raisebox{.45ex}{,}}\qquad
\left(\frac{\mathrm{d}R}{\mathrm{d}r}\right)=\left(\frac{\mathrm{d}R}{\mathrm{d}a}\right)\text{\raisebox{.45ex}{,}}
\end{gathered}
\]
\noindent where the latter derivative is to be understood as allowing \(a\) to vary only where it occurs in the coefficients \(A^{(i)}\), we obtain:
\[
\begin{aligned}
\left(\frac{\mathrm{d}R}{\mathrm{d}r}\right)={}&\Sigma\tfrac12\left(\frac{\mathrm{d}A^{(i)}}{\mathrm{d}a}\right)\cos iD\\
&+\tfrac12 e\Sigma\left\{a\left(\frac{\mathrm{d}\mathrm{d}A^{(i)}}{\mathrm{d}a^2}\right)-2i\left(\frac{\mathrm{d}A^{(i)}}{\mathrm{d}a}\right)\right\}\cos(iD+M)\\
&+\tfrac12 e'\Sigma\left\{a'\left(\frac{\mathrm{d}\mathrm{d}A^{(i)}}{\mathrm{d}a\,\mathrm{d}a'}\right)+2i\left(\frac{\mathrm{d}A^{(i)}}{\mathrm{d}a}\right)\right\}\cos(iD+M')
\end{aligned}
\]
\[
\begin{aligned}
\left(\frac{\mathrm{d}R}{\mathrm{d}V}\right)={}&-\Sigma\tfrac12 iA^{(i)}\sin iD\\
&-\tfrac12 e\Sigma i\left\{a\left(\frac{\mathrm{d}A^{(i)}}{\mathrm{d}a}\right)-2iA^{(i)}\right\}\sin(iD+M)\\
&-\tfrac12 e'\Sigma i\left\{a'\left(\frac{\mathrm{d}A^{(i)}}{\mathrm{d}a'}\right)+2iA^{(i)}\right\}\sin(iD+M').
\end{aligned}
\]

Thus we obtain:]
\[
\begin{aligned}
r\frac{\mathrm{d}R}{\mathrm{d}r}={}&\tfrac12\Sigma a\left(\frac{\mathrm{d}A^{(i)}}{\mathrm{d}a}\right)\cos iD\\
&+\tfrac12 ea\Sigma\left\{a\left(\frac{\mathrm{d}\mathrm{d}A^{(i)}}{\mathrm{d}a^2}\right)-(2i-1)\left(\frac{\mathrm{d}A^{(i)}}{\mathrm{d}a}\right)\right\}\cos(iD+M)\\
&+\tfrac12 e'a\Sigma\left\{a'\left(\frac{\mathrm{d}\mathrm{d}A^{(i)}}{\mathrm{d}a\,\mathrm{d}a'}\right)+2i\left(\frac{\mathrm{d}A^{(i)}}{\mathrm{d}a}\right)\right\}\cos(iD+M')
\end{aligned}
\]
\SourceLeaf{389}
\noindent[and because \(\mathrm{d}r=-ae\sin M\mathord{.}\,n\mathrm{d}t\), \(\mathrm{d}V=(1-2e\cos M)n\mathrm{d}t\):
\[
\begin{aligned}
\frac{\partial R}{n\mathrm{d}t}={}&-\tfrac12\Sigma iA^{(i)}\sin iD\\
&-\tfrac12 e\Sigma(i+1)\left\{a\left(\frac{\mathrm{d}A^{(i)}}{\mathrm{d}a}\right)-2iA^{(i)}\right\}\sin(iD+M)\\
&-\tfrac12 e'\Sigma i\left\{a'\left(\frac{\mathrm{d}A^{(i)}}{\mathrm{d}a'}\right)+2iA^{(i)}\right\}\sin(iD+M')
\end{aligned}
\]
\noindent and from this, if we set
\[\theta=\frac{n'}{n}\]
\noindent we obtain:]
\[
\begin{aligned}
2\int\partial R={}&2g+\Sigma\frac{1}{1-\theta}A^{(i)}\cos iD\\
&+e\Sigma\frac{i+1}{i+1-i\theta}\left\{a\left(\frac{\mathrm{d}A^{(i)}}{\mathrm{d}a}\right)-2iA^{(i)}\right\}\cos(iD+M)\\
&+e'\Sigma\frac{i}{i-(i-1)\theta}\left\{a'\left(\frac{\mathrm{d}A^{(i)}}{\mathrm{d}a'}\right)+2iA^{(i)}\right\}\cos(iD+M')
\end{aligned}
\]
\noindent[where \(g\) is a constant still to be chosen arbitrarily.

If we therefore set:]
\[
\begin{aligned}
2\int\partial R={}&2g+\Sigma\alpha^{(i)}\cos iD+\Sigma e\beta^{(i)}\cos(iD+M)\\
&+\Sigma e'\gamma^{(i)}\cos((i+1)D+M')
\end{aligned}
\]
\[
\begin{aligned}
{}[13]\quad Q={}&2g+\Sigma\mathfrak{A}^{(i)}\cos iD+\Sigma e\mathfrak{B}^{(i)}\cos(iD+M)\\
&+\Sigma e'\mathfrak{C}^{(i)}\cos((i+1)D+M'),
\end{aligned}
\]
\noindent[then the constants occurring here have the following values:]
\[
\begin{gathered}
\alpha^{(i)}=\frac{i}{h}A^{(i)},\qquad[\alpha^{(0)}=0,]\qquad\mathfrak{A}^{(i)}=\alpha^{(i)}+\tfrac12 B^{(i)},\\[4pt]
\beta^{(i)}=\frac{i+1}{h+1}(B^{(i)}-2iA^{(i)}),\qquad\mathfrak{B}^{(i)}=\beta^{(i)}+\tfrac12 C^{(i)}-iB^{(i)},\\[4pt]
\gamma^{(i)}=\frac{i+1}{h+1}({}'B^{(i+1)}+2(i+1)A^{(i+1)}),\\
\mathfrak{C}^{(i)}=\gamma^{(i)}+\tfrac12{}'C^{(i+1)}+(i+1)B^{(i+1)},
\end{gathered}
\]
\noindent[where we have set:]
\[
\begin{gathered}
a\left(\frac{\mathrm{d}A^{(i)}}{\mathrm{d}a}\right)=B^{(i)},\qquad a'\left(\frac{\mathrm{d}A^{(i)}}{\mathrm{d}a'}\right)={}'B^{(i)},\\[4pt]
a\left(\frac{\mathrm{d}B^{(i)}}{\mathrm{d}a}\right)=C^{(i)},\qquad a\left(\frac{\mathrm{d}{}'B^{(i)}}{\mathrm{d}a}\right)={}'C^{(i)},\qquad h=i(1-\theta).
\end{gathered}
\]

[Moreover, we also have]
\[A^{(i)}+B^{(i)}+{}'B^{(i)}=0,\qquad B^{(i)}+C^{(i)}+{}'C^{(i)}=0.\]

Hence
\[
\begin{gathered}
\gamma^{(i)}=\frac{i+1}{h+1}\{-B^{(i+1)}+(2i+1)A^{(i+1)}\},\\
\mathfrak{C}^{(i)}=\gamma^{(i)}-\tfrac12 C^{(i+1)}+(i+\tfrac12)B^{(i+1)},
\end{gathered}
\]
\noindent[so that the coefficients \({}'B^{(i)}\) and \({}'C^{(i)}\) need not be calculated separately].
\par\medskip\noindent\rule{\linewidth}{.4pt}

\endgroup

\par\bigskip
\hypertarget{en-native-390}{}
\begin{center}\pdfbookmark[2]{4. Calculation of the coefficients}{en-ceres-004}[4.]\end{center}
\noindent\hspace*{\parindent}[The coefficients \(A^{(i)}, B^{(i)}, C^{(i)}\) and so on are calculated as follows:]

Set
\[
\frac{1}{\BareRoot{(aa+a'a'-2aa'\cos w)}}=\tfrac12P^{(0)}+P'\cos w+P''\cos2w+\text{etc.}
\]
\[
\frac{1}{\BareRoot{(aa+a'a'-2aa'\cos w)}^{\frac32}}=\tfrac12Q^{(0)}+Q'\cos w+Q''\cos2w+\text{etc.}
\]
\noindent[and then, by analogy with the expansions given by \textsc{Laplace}, loc. cit., pp. 268—269, we have the recurrence formulas:]
\[
0=(i-\tfrac12)P^{(i-1)}-i\left(\frac a{a'}+\frac{a'}a\right)P^{(i)}+(i+\tfrac12)P^{(i+1)}
\]
\[
0=(i+\tfrac12)Q^{(i-1)}-i\left(\frac a{a'}+\frac{a'}a\right)Q^{(i)}+(i-\tfrac12)Q^{(i+1)}
\]
\[
\tfrac12\left(\frac a{a'}-\frac{a'}a\right)^2Q^{(i)}=\left(\frac a{a'}+\frac{a'}a\right)(i+\tfrac12)P^{(i)}-2(i+\tfrac12)P^{(i+1)},
\]
\noindent[from which all \(P^{(i)}\) and \(Q^{(i)}\) can be calculated once the first two coefficients \(P^{(0)}\) and \(P'\) have been found. A special method yields these more quickly than the usual series given by \textsc{Laplace}, loc. cit., pp. 271—272:]

Set
\[
\tfrac12(a+a')=x,\qquad\pm\tfrac12(a-a')=y
\]
\noindent[where in our case, \(a<a'\), the lower sign is to be taken], and form the sequences
\[
\begin{gathered}
x,\ x',\ x''\quad\text{etc.}\\
y,\ y',\ y''\quad\text{etc.}\\
z,\ z',\ z''\quad\text{etc.}
\end{gathered}
\]
\noindent as follows:
\[
\begin{aligned}
x'&=\tfrac12(x+y),&y'&=\BareRoot{(xy)},\\
x''&=\tfrac12(x'+y'),&y''&=\BareRoot{(x'y')}\\
&\text{etc.}&&\text{etc.}
\end{aligned}
\]
\[
z=xx-yy=aa',
\]
\[
\begin{aligned}
z'&=x'x'-y'y'=\left(\frac z{4x'}\right)^2\\
&=\tfrac14aa\ \text{or}\ \tfrac14a'a',\ \text{according as}\ a<\text{or}>a',
\end{aligned}
\]
\[
\begin{gathered}
z''=x''x''-y''y''=\left(\frac{z'}{4x''}\right)^2\\
[\text{etc.}].
\end{gathered}
\]

\hypertarget{en-native-391}{}Then
\[
P^{(0)}=\frac1{x^{(\infty)}}=\frac1{y^{(\infty)}}\mathpunct{\text{\raisebox{.45ex}{,}}}
\]
\refstepcounter{footnote}
\[
\begin{aligned}
P'&=\frac{2P^{(0)}}z\left(z'+2z''+4z'''+8z^{\mathrm{IV}}+\text{etc.}\right)\\
&=\frac{P^{(0)}}2\frac{a'}a\hyperlink{en-ceres4-note}{\text{[*)]}}\left(1+\frac{2z''}{z'}+\frac{4z'''}{z'}+\text{etc.}\right).
\end{aligned}
\]
\begingroup
\makeatletter
\long\def\@makefntext#1{\noindent[*)] #1}
\makeatother
\footnotetext{\hypertarget{en-ceres4-note}{}or \(\frac a{a'}\), the smaller in the numerator and the larger in the denominator.}
\endgroup

[For our] example [the elements labeled VII give]
\[
a=2{,}76996\,44796,\qquad\log a=0{,}44247\,42000
\]
\noindent[and]
\[
a'=5{,}20277\,80000,\qquad\log a'=0{,}71623\,52952
\]
\[
\begin{array}{r@{\;}l@{\qquad}r@{\;}l}
x&=3{,}98637\,12398&\log=&0{,}60057\,77409\\
y&=1{,}21640\,67602&&0{,}08507\,88250\\\hline
x'&=2{,}60138\,90000&\log=&0{,}41520\,52995\\
y'&=2{,}20205\,56130&&0{,}34282\,82829\\\hline
x''&=2{,}40172\,23065&\log=&0{,}38052\,27916\\
y''&=2{,}39340\,82913&&0{,}37901\,67912\\\hline
x'''&=2{,}39756\,52989&\log=&0{,}37977\,04442\\
y'''&=2{,}39756\,16953&&0{,}37976\,97914\\\hline
\left.\begin{gathered}x^{\mathrm{IV}}\\y^{\mathrm{IV}}\end{gathered}\right\}&=2{,}39756\,39971&\log=&0{,}37977\,01178
\end{array}
\]
\[
[\text{thus}]\quad\log P^{(0)}=9{,}62022\,98822.
\]

[Furthermore]
\[
\log P'=9{,}06314\,11941.
\]

Let \(\frac a{a'}+\frac{a'}a=u\). [Then the recurrence formulas above give]
\[
\begin{aligned}
P''&=-\tfrac13P^{(0)}+\tfrac23uP'\\
P'''&=-\tfrac35P'+\tfrac45uP''\\
P^{\mathrm{IV}}&=-\tfrac57P''+\tfrac67uP'''\\
P^{\mathrm{V}}&=-\tfrac79P'''+\tfrac89uP^{\mathrm{IV}}\\
&\text{etc.}
\end{aligned}
\]
\[
\left[\begin{aligned}
\left(\frac{a'}a-\frac a{a'}\right)^2Q^{(0)}&=uP^{(0)}-2P'\\
\left(\frac{a'}a-\frac a{a'}\right)^2Q'&=2P^{(0)}-uP'
\end{aligned}\right]
\]
\[
\begin{aligned}
Q''&=-3Q^{(0)}+2uQ'\\
Q'''&=-\tfrac53Q'+\tfrac43uQ''\\
Q^{\mathrm{IV}}&=-\tfrac75Q''+\tfrac65uQ'''\\
&\text{etc.}
\end{aligned}
\]
\noindent[from which the calculation gives:]
\hypertarget{en-native-392}{}
\[
\begin{array}{r@{\;}l@{\qquad}r@{\;}l}
P^{(0)}&=0{,}417\,0901&Q^{(0)}&=0{,}427\,3906\\
P'&=0{,}113\,6488&Q'&=0{,}306\,6070\\
P''&=0{,}046\,8318&Q''&=0{,}196\,0930\\
P'''&=0{,}020\,9281&Q'''&=0{,}119\,2794\\
P^{\mathrm{IV}}&=0{,}009\,7925&Q^{\mathrm{IV}}&=0{,}070\,5238\\
P^{\mathrm{V}}&=0{,}004\,7063&Q^{\mathrm{V}}&=0{,}040\,9390\\
P^{\mathrm{VI}}&=0{,}002\,3019&Q^{\mathrm{VI}}&=0{,}023\,4617\\
P^{\mathrm{VII}}&=0{,}001\,1400&Q^{\mathrm{VII}}&=0{,}013\,3179.
\end{array}
\]

[For the calculation of the \(A^{(i)}\) and their derivatives, one readily finds the following formulas, which can be obtained from \textsc{Laplace}'s expansions, loc. cit., p. 270:]
\[
A^{(i)}=-P^{(i)}\qquad[\text{but}]\qquad A^{(1)}=-P'+\frac a{a'a'}
\]
\[
B^{(i)}=\tfrac12P^{(i)}-\tfrac12\left(\frac{a'}a-\frac a{a'}\right)Q^{(i)}
\]
\[
B^{(1)}=\tfrac12P'-\tfrac12\left(\frac{a'}a-\frac a{a'}\right)Q'+\frac a{a'a'}
\]
\[
C^{(i)}=-iiP^{(i)}-\frac a{a'}Q^{(i)}
\]
\[
C^{(1)}=-P'-\frac a{a'}Q'+\frac a{a'a'}
\]
\[
\begin{gathered}
A^{(i)}+B^{(i)}+{}'B^{(i)}=0\\
B^{(i)}+C^{(i)}+{}'C^{(i)}=0.
\end{gathered}
\]
\begin{center}\rule{.18\linewidth}{.3pt}\end{center}

\par\bigskip
\hypertarget{en-native-392-ceres5}{}
\begin{center}\pdfbookmark[2]{5. Integration of the perturbation equations}{en-ceres-005}[5.]\end{center}
\noindent\hspace*{\parindent}[The right-hand sides of equations 11 and 12 for \(\delta r\) and \(\delta v\) can be calculated as follows.] Let [in general]
\[
\text{a term of }Q=A\cos\{(kn-k'n')t-\alpha\}=A\cos\psi,
\]
\noindent[and set] approximately [that is, neglecting the 2nd powers of the eccentricities:]
\[V=M-2e\sin M,\]
\[\sin V=\sin M-e\sin2M,\]
\[\cos V=\cos M+e-e\cos2M,\]
\[r=a(1+e\cos M),\]
\[r\sin V=a(\sin M-\tfrac12e\sin2M),\]
\[r\cos V=a(\cos M+\tfrac32e-\tfrac12e\cos2M),\]
\noindent then [the corresponding \hypertarget{en-native-393}{}term in] \(rQ\sin V\) is
\[
\begin{aligned}
={}&\tfrac12aA\{\sin(M+\psi)+\sin(M-\psi)\}\\
&-\tfrac14eaA\{\sin(2M+\psi)+\sin(2M-\psi)\}
\end{aligned}
\]
\noindent term in] \(rQ\cos V\)
\[
\begin{aligned}
={}&\tfrac12aA\{\cos(M+\psi)+\cos(M-\psi)\}+\tfrac32eaA\cos\psi\\
&-\tfrac14eaA\{\cos(2M+\psi)+\cos(2M-\psi)\}.
\end{aligned}
\]

After integration
\[
\begin{gathered}
{}[\text{term in }\cos V\int rQ\sin V\mathord{.}\,n\mathrm{d}t=]\\[1ex]
\left\{\begin{aligned}
&-\frac{\tfrac12aA\cos(M+\psi)}{1+k-k'\theta}-\frac{\tfrac12aA\cos(M-\psi)}{1-k+k'\theta}\\
&+\frac{\tfrac14eaA\cos(2M+\psi)}{2+k-k'\theta}+\frac{\tfrac14eaA\cos(2M-\psi)}{2-k+k'\theta}
\end{aligned}\right\}\\[1ex]
(\cos M+e-e\cos2M)
\end{gathered}
\]
\[
\begin{gathered}
{}[\text{term in }-\sin V\int rQ\cos V\mathord{.}\,n\mathrm{d}t=]\\[1ex]
\left\{\begin{aligned}
&-\frac{\tfrac12aA\sin(M+\psi)}{1+k-k'\theta}-\frac{\tfrac12aA\sin(M-\psi)}{1-k+k'\theta}\\
&-\frac{\tfrac32eaA\sin\psi}{k-k'\theta}\\
&+\frac{\tfrac14eaA\sin(2M+\psi)}{2+k-k'\theta}+\frac{\tfrac14eaA\sin(2M-\psi)}{2-k+k'\theta}
\end{aligned}\right\}\\[1ex]
(\sin M-e\sin2M).
\end{gathered}
\]

From this follows [by 11] the corresponding
\[
\begin{gathered}
{}[14]\quad\text{term in }\delta r=\\[1ex]
\frac{\mu aaA}{\BareRoot{(1-ee)}}\left\{\begin{aligned}
&-\frac{\cos\psi}{1-(k-k'\theta)^2}+\frac{\tfrac14e\cos(M+\psi)}{2+k-k'\theta}\\
&+\frac{(k-k'\theta)e\cos(M+\psi)}{1-(k-k'\theta)^2}+\frac{\tfrac34e\cos(M+\psi)}{k-k'\theta}\\
&+\frac{\tfrac14e\cos(M-\psi)}{2-k+k'\theta}-\frac{(k-k'\theta)e\cos(M-\psi)}{1-(k-k'\theta)^2}\\
&-\frac{\tfrac34e\cos(M-\psi)}{k-k'\theta}
\end{aligned}\right\}.
\end{gathered}
\]

[This formula has an exception when one of the denominators vanishes, first when \(\psi=0\) and thus \(k=k'=0\). In that case substitute
\[
-\frac{\mu aaA}{\BareRoot{(1-ee)}}(1-\tfrac14e\cos M+\tfrac32ent\sin M);
\]
\noindent and second,] for \(\psi=nt-\text{constant}\) [so that \(k=1\), \(k'=0\)], [this term] becomes
\[
\begin{gathered}
=\frac{\mu aaA}{\BareRoot{(1-ee)}}\\[1ex]
\left\{\begin{aligned}
&-\tfrac14\cos\psi-\tfrac12nt\sin\psi\\
&\left[\begin{aligned}
&+\tfrac7{12}e\cos(M+\psi)+\tfrac12ent\sin(M+\psi)\\
&-\tfrac14e\cos(M-\psi)+\tfrac12ent\sin(M-\psi)
\end{aligned}\right]
\end{aligned}\right\}
\end{gathered}
\]
\noindent[where \(M-\psi\) is a constant.

Expression 12 for \(\delta v\) can be written as follows:]
\[
\begin{aligned}
{}[15]\quad\delta v=\frac1{\BareRoot{(1-ee)}}\Bigg\{&\frac{2\BareRoot{\frac ra}\,\mathrm{d}\left(\rho\BareRoot{\frac ra}\right)}{an\mathrm{d}t}\\
&+2\mu a\int Qn\mathrm{d}t-\mu a\iint\partial Rn\mathrm{d}t\Bigg\}
\end{aligned}
\]

[First calculate the first term in the braces:] the contribution of [the part of \(Q\) equal to] \(A\cos\psi\) to \(\rho\) \hypertarget{en-native-394}{}[is to be taken from equation 14. Multiplying it by] \(\BareRoot{\frac ra}=1+\tfrac12e\cos M\) [gives the corresponding part of \(\frac\rho a\BareRoot{\frac ra}\)]=
\[
\begin{gathered}
\frac{\mu aA}{\BareRoot{(1-ee)}}\\[1ex]
\left\{\begin{aligned}
&-\frac{\cos\psi}{1-(k-k'\theta)^2}\\
&+\left(\frac{\tfrac14}{2+k-k'\theta}+\frac{k-k'\theta-\tfrac14}{1-(k-k'\theta)^2}+\frac{\tfrac34}{k-k'\theta}\right)e\cos(M+\psi)\\
&+\left(\frac{\tfrac14}{2-k+k'\theta}-\frac{k-k'\theta+\tfrac14}{1-(k-k'\theta)^2}-\frac{\tfrac34}{k-k'\theta}\right)e\cos(M-\psi)
\end{aligned}\right\},
\end{gathered}
\]
\noindent hence [the corresponding part of] \(2\frac{\mathrm{d}\left(\frac\rho a\BareRoot{\frac ra}\right)}{n\mathrm{d}t}=\)
\[
\begin{gathered}
\frac{\mu aA}{\BareRoot{(1-ee)}}\\[1ex]
\left\{\begin{aligned}
&\frac{2(k-k'\theta)}{1-(k-k'\theta)^2}\sin\psi\\
&-\left(\frac{\tfrac12(1+k-k'\theta)}{2+k-k'\theta}+\frac{2(k-k'\theta)-\tfrac12}{1-k+k'\theta}+\frac{\tfrac32(1+k-k'\theta)}{k-k'\theta}\right)\\
&\hfill e\sin(M+\psi)\\
&-\left(\frac{\tfrac12(1-k+k'\theta)}{2-k+k'\theta}-\frac{2(k-k'\theta)+\tfrac12}{1+k-k'\theta}-\frac{\tfrac32(1-k+k'\theta)}{k-k'\theta}\right)\\
&\hfill e\sin(M-\psi)
\end{aligned}\right\}.
\end{gathered}
\]

[It follows that the corresponding part of \(\frac{2\BareRoot{\frac ra}\,\mathrm{d}\left(\rho\BareRoot{\frac ra}\right)}{an\mathrm{d}t}\) equals the preceding expression, to which] multiplication by \(\BareRoot{\frac ra}\) adds the following on the right-hand side:
\[
\frac{\mu aA}{\BareRoot{(1-ee)}}\left\{\begin{aligned}
&\tfrac12\frac{k-k'\theta}{1-(k-k'\theta)^2}e\sin(M+\psi)\\
&-\tfrac12\frac{k-k'\theta}{1-(k-k'\theta)^2}e\sin(M-\psi)
\end{aligned}\right\}.
\]

[The last two expressions again have an exception, first when \(\psi=\text{constant}\). The term in \(\frac{2\BareRoot{\frac ra}\,\mathrm{d}\left(\rho\BareRoot{\frac ra}\right)}{an\mathrm{d}t}\) then becomes
\[
-\frac{\mu aA}{\BareRoot{(1-ee)}}\{\tfrac52e\sin M+3entM\}
\]
\noindent and second,] for \(\psi=nt-\text{constant}\) [the calculation gives this term in] \(\frac{2\BareRoot{\frac ra}\,\mathrm{d}\left(\rho\BareRoot{\frac ra}\right)}{an\mathrm{d}t}=\)
\[
\begin{gathered}
\frac{\mu aA}{\BareRoot{(1-ee)}}\\[1ex]
\left\{\begin{aligned}
&-\tfrac12\sin\psi-nt\cos\psi\\
&\left[\begin{aligned}
&-\tfrac{35}{24}e\sin(M+\psi)+\tfrac{11}8e\sin(M-\psi)\\
&+\tfrac54ent\cos(M+\psi)-\tfrac14ent\cos(M-\psi)
\end{aligned}\right]
\end{aligned}\right\}.
\end{gathered}
\]
\noindent[The rest of \(\delta v\) is readily formed.]
\par\medskip\centerline{\rule{.28\linewidth}{.35pt}}\par

\par\bigskip
\hypertarget{en-native-395}{}
\begin{center}\pdfbookmark[2]{6. Secular perturbations}{en-ceres-006}[6.]\end{center}
\noindent\hspace*{\parindent}[We can now form all the terms that make up \(\delta r\) and \(\delta v\) by substituting the individual parts of \(Q\) from 13 into equation 14.] This gives the following parts of \(\delta r\)
\[
\begin{gathered}
1)\quad\text{from }2g+\mathfrak A^{(0)}\quad .\, .\, .\, .\, .\, .\, .\, .\, .\, .\, .\, .\\[.5ex]
-aa(2g+\mathfrak A^{(0)})\{1-\tfrac14e\cos M+\underline{\tfrac32ent\sin M\}}
\end{gathered}
\]
\[
\begin{gathered}
2)\quad\text{from }\mathfrak A^{(i)}\cos iD\quad .\, .\, .\, .\, .\, .\, .\, .\, .\, .\, .\, .\, .\, .\\[.5ex]
aa\mathfrak A^{(i)}\left\{\begin{aligned}
&\frac1{hh-1}\cos iD\\
&+\tfrac14e\left(\frac1{h+2}-\frac{4h}{hh-1}+\frac3h\right)\cos(iD+M)\\
&-\tfrac14e\left(\frac1{h-2}-\frac{4h}{hh-1}+\frac3h\right)\cos(iD-M)
\end{aligned}\right\}
\end{gathered}
\]
\[
\begin{gathered}
3)\quad\text{from }e\mathfrak B^{(0)}\cos M\quad .\, .\, .\, .\, .\, .\, .\, .\, .\, .\, .\\[.5ex]
-eaa\mathfrak B^{(0)}\{\tfrac14\cos M+\underline{\tfrac12nt\sin M}\}
\end{gathered}
\]
\[
\begin{gathered}
4)\quad\text{from }e'\mathfrak C^{(0)}\cos(D+M')\quad .\, .\, .\, .\, .\\[.5ex]
-e'aa\mathfrak C^{(0)}\{\tfrac14\cos(D+M')+\underline{\tfrac12nt\sin(D+M')}\}
\end{gathered}
\]
\[
\begin{gathered}
5)\quad\text{from }e\mathfrak B^{(i)}\cos(iD+M)\quad .\, .\, .\, .\, .\, .\, .\\[.5ex]
eaa\mathfrak B^{(i)}\cdot\frac1{hh+2h}\cos(iD+M)
\end{gathered}
\]
\[
\begin{gathered}
6)\quad\text{from }e'\mathfrak C^{(i)}\cos((i+1)D+M')\quad .\, .\\[.5ex]
e'aa\mathfrak C^{(i)}\cdot\frac1{hh+2h}\cos((i+1)D+M').
\end{gathered}
\]

[The sum of all these parts, which are still to be multiplied by the perturbing mass \(\mu\), is \(\delta r\), where in 2, 5, and 6 \(i\) takes all positive and negative integer values, with zero excluded.

In turn, [we obtain] the parts of \(\delta v\) [arising from the first term of equation 15 as follows:]
\[
\begin{gathered}
1)\quad\text{from }2g+A^{(0)}\quad .\, .\, .\, .\, .\, .\, .\, .\, .\, .\, .\, .\\[.5ex]
-a(2g+\mathfrak A^{(0)})\{\tfrac52e\sin M+\underline{3ent\cos M\}}
\end{gathered}
\]
\[
\begin{gathered}
2)\quad\text{from }\mathfrak A^{(i)}\cos iD\quad .\, .\, .\, .\, .\, .\, .\, .\, .\, .\, .\, .\\[.5ex]
-a\mathfrak A^{(i)}\left\{\begin{aligned}
&\frac{2h}{hh-1}\sin iD\\
&+\left(\frac{\tfrac12(h+1)}{h+2}-\frac{2hh+h-\tfrac12}{hh-1}+\frac{\tfrac32(h+1)}h\right)e\sin(iD+M)\\
&-\left(\frac{\tfrac12(h-1)}{h-2}-\frac{2hh-h-\tfrac12}{hh-1}+\frac{\tfrac32(h-1)}h\right)e\sin(iD-M)
\end{aligned}\right\}
\end{gathered}
\]
\[
\begin{gathered}
3)\quad\text{from }e\mathfrak B^{(0)}\cos M\quad .\, .\, .\, .\, .\, .\, .\, .\, .\, .\, .\\[.5ex]
-\tfrac12ea\mathfrak B^{(0)}\{\sin M+\underline{2nt\cos M}\}
\end{gathered}
\]
\[
\begin{gathered}
4)\quad\text{from }e'\mathfrak C^{(0)}\cos(D+M')\quad .\, .\, .\, .\, .\\[.5ex]
-\tfrac12ea\mathfrak C^{(0)}\{\sin(D+M')+\underline{2nt\cos(D+M')}\}
\end{gathered}
\]
\[
\begin{gathered}
5)\quad\text{from }e\mathfrak B^{(i)}\cos(iD+M)\quad .\, .\, .\, .\, .\\[.5ex]
-2ea\mathfrak B^{(i)}\frac{h+1}{hh+2h}\sin(iD+M)
\end{gathered}
\]
\[
\begin{gathered}
6)\quad\text{from }e'\mathfrak C^{(i)}\cos((i+1)D+M')\quad .\, .\\[.5ex]
-2e'a\mathfrak C^{(i)}\frac{h+1}{hh+2h}\sin((i+1)D+M').
\end{gathered}
\]

The parts still to be added [from the last two terms of 15] are:
\hypertarget{en-native-396}{}
\[
\begin{aligned}
&a(3g+2\mathfrak A^{(0)})nt+\Sigma\frac{a(2\mathfrak A^{(i)}-\tfrac12\alpha^{(i)})}h\sin iD\\
&+(2\mathfrak B^{(0)}-\tfrac12\beta^{(0)})ea\sin M+\Sigma\frac{2\mathfrak B^{(i)}-\tfrac12\beta^{(i)}}{h+1}ea\sin(iD+M)\\
&+(2\mathfrak C^{(0)}-\tfrac12\gamma^{(0)})e'a\sin(D+M')\\
&\qquad+\Sigma\frac{2\mathfrak C^{(i)}-\tfrac12\gamma^{(i)}}{h+1}e'a\sin((i+1)D+M'),
\end{aligned}
\]
\noindent[The coefficient \(\alpha^{(0)}\) has been left aside here because the constant part of \(\int\partial R\) has been denoted by \(g\). Here too, all terms are still to be multiplied by \(\mu\).]

[We shall now carry out a few suitable transformations:

In \(\delta v\) we found the term \(a(3g+2\mathfrak A^{(0)})nt\), which can be made to vanish by a suitable choice of \(g\), so that \(n\) does indeed represent the mean motion.] It follows that
\[g=-\tfrac13a\left(\frac{\mathrm{d}A^{(0)}}{\mathrm{d}a}\right)\mathpunct{\cdot}\]

[Next, the secular terms in \(\delta r\) and \(\delta v\) are to be converted into secular perturbations of the eccentricity and the aphelion. By the formulas above we have
\[
\begin{gathered}
\text{the secular part of }\delta r\text{ is}\\[.5ex]
\tfrac14aa(B^{(0)}-2\mathfrak B^{(0)})ent\sin M-\tfrac12aa\mathfrak C^{(0)}e'nt\sin(D+M')\\[1ex]
\text{»}\qquad\text{»}\qquad\text{»}\qquad\text{»}\quad\delta v\quad\text{»}\\[.5ex]
\tfrac12a(\mathfrak B^{(0)}-2\mathfrak B^{(0)})ent\cos M-a\mathfrak C^{(0)}e'nt\cos(D+M')
\end{gathered}
\]
\noindent and since \(D=M-M'+\tilde\omega-\tilde\omega'\), we have
\[
\begin{gathered}
\text{the former equal to}\\[.5ex]
\begin{aligned}
&\tfrac14aa\left(B^{(0)}-2\mathfrak B^{(0)}-2\frac{e'}e\mathfrak C^{(0)}\cos(\tilde\omega-\tilde\omega')\right)ent\sin M\\
&\hfill-\tfrac12aa\mathfrak C^{(0)}\sin(\tilde\omega-\tilde\omega')e'nt\cos M
\end{aligned}
\end{gathered}
\]
\[
\begin{gathered}
\text{the latter equal to}\\[.5ex]
\begin{aligned}
&\tfrac12a\left(B^{(0)}-2\mathfrak B^{(0)}-2\frac{e'}e\mathfrak C^{(0)}\cos(\tilde\omega-\tilde\omega')\right)ent\cos M\\
&\hfill+a\mathfrak C^{(0)}\sin(\tilde\omega-\tilde\omega')e'nt\sin M.
\end{aligned}
\end{gathered}
\]

But from the relations
\[r=a(1+e\cos M)\qquad v=nt+\varepsilon-2e\sin M\]
\noindent we obtain
\[
\begin{aligned}
\delta r&=a\cos M\mathord{.}\,\delta e+ae\sin M\mathord{.}\,\delta\tilde\omega\\
\delta v&=-2\sin M\mathord{.}\,\delta e+2e\cos M\mathord{.}\,\delta\tilde\omega;
\end{aligned}
\]
\noindent\hypertarget{en-native-397}{}and therefore
\[
\begin{aligned}
\delta e&=\tfrac12e'a\mathfrak C^{(0)}nt\sin(\tilde\omega'-\tilde\omega)\\
\delta\tilde\omega&=\tfrac14a\left(B^{(0)}-2\mathfrak B^{(0)}-2\frac{e'}e\mathfrak C^{(0)}\cos(\tilde\omega'-\tilde\omega)\right)nt.]
\end{aligned}
\]
\par\medskip\centerline{\rule{.28\linewidth}{.35pt}}\par

\par\bigskip
\begin{center}\pdfbookmark[2]{7. Secular and periodic perturbations}{en-ceres-007}[7.]\end{center}
\noindent\hspace*{\parindent}From the formulas above we now obtain

I) Secular increase in eccentricity \(=\tfrac12e'a\mathfrak C^{(0)}nt\sin(\tilde\omega'-\tilde\omega)\). [Now] \(\mathfrak C^{(0)}=\tfrac12Q''\), so the increase \(=\tfrac14e'aQ''nt\sin(\tilde\omega'-\tilde\omega)\)
\[
\begin{array}{cc}
\text{For Ceres:}&\text{[For Jupiter:]}\\[.5ex]
\tilde\omega=352^{0}\,58'\,0''&\tilde\omega'=191^{0}\,10'\,20''\\[.5ex]
\log n\ \text{[daily]}=2{,}886\,2959&\log e'=8{,}681\,3317\,[-10]
\end{array}
\]
[and from this we find
\[
\text{annual decrease in eccentricity]}\quad0{,}00000\,59089.
\]

II) Secular increase in the longitude of aphelion:
\[
=\frac a4\left(B^{(0)}-2\mathfrak B^{(0)}-2\frac{e'}e\mathfrak C^{(0)}\cos(\tilde\omega'-\tilde\omega)\right)nt.
\]
Now
\[
B^{(0)}-2\mathfrak B^{(0)}=Q',
\]
so that increase is
\[
=\frac a4\left(Q'-\frac{e'}eQ''\cos(\tilde\omega'-\tilde\omega)\right)nt.
\]

For Ceres, annual motion of the apsides \(=+70''{,}1503.\)

After these secular changes in eccentricity and aphelion, the equations underlined above in red\refstepcounter{footnote}\hyperlink{en-ceres7-note}{[*)]}\begingroup
\makeatletter
\long\def\@makefntext#1{\noindent[*) #1}
\makeatother
\footnotetext{\hypertarget{en-ceres7-note}{}Page 389, where they were also underlined in the printed edition.]}
\endgroup{} drop out entirely.

III) The constant part of \(\delta r\) is \(=[-aa(2g+\mathfrak A^{(0)})=]+\tfrac16aaB^{(0)}\)
\[
\text{[thus]}\quad=-0{,}000\,9475.
\]

IV) The coefficient of \(\cos iD\) [in \(\delta r\)] becomes (because \(i\) previously took both positive and negative values and is now restricted to positive values)
\[
\left[\frac{2aa\mathfrak A^{(i)}}{hh-1}=\right]\frac{2aa}{hh-1}\left(\frac ihA^{(i)}+\tfrac12B^{(i)}\right).
\]

\hypertarget{en-native-398}{}[In our case, \(\log n'=2{,}475\,8562\),] we obtain \(\log\theta=9{,}589\,5603\) [and with it the part of \(\delta r\):]
\[
\begin{aligned}
&+0{,}001\,0304\cos D&&-0{,}000\,0350\cos5D\\
&-0{,}003\,8023\cos2D&&-0{,}000\,0128\cos6D\\
&-0{,}000\,4206\cos3D&&-0{,}000\,0050\cos7D.\\
&-0{,}000\,1077\cos4D
\end{aligned}
\]

V) In \(\delta v\) the coefficient of \(\sin iD\) becomes
\[
\begin{aligned}
&-\frac{4ai(1-\theta)}{ii(1-\theta)^2-1}\left(\frac1{1-\theta}A^{(i)}+\tfrac12B^{(i)}\right)\\
&+\frac a{i(1-\theta)}\left(\frac{3A^{(i)}}{1-\theta}+2B^{(i)}\right)
\end{aligned}
\]
[and so in our case the corresponding terms are:]
\[
\begin{aligned}
&-231''{,}94\sin D&&+3''{,}05\sin5D\\
&+496{,}68\sin2D&&+1{,}07\sin6D\\
&+44{,}15\sin3D&&+0{,}41\sin7D.\\
&+10{,}07\sin4D
\end{aligned}
\]

VI) The following analysis serves to find the [terms depending on] \(M\) and \(M'+D\). [So far, the constants of integration contained in equation 11 have been left out of account in \(\delta v\). They may be chosen arbitrarily, since they combine with the elliptic elements \(e\) and \(\tilde\omega\), and are to be determined so that the terms depending on \(M\) and \(D+M'=M+\tilde\omega-\tilde\omega'\) vanish in \(\delta v\). If the constants of integration \(f_1\) and \(f_1'\) are introduced so that the constant of \(\int rQ\sin V\mathord{.}\,n\,\mathrm{d}t\) equals \(aaef_1+aae'f_1'\cos(\tilde\omega-\tilde\omega')\) and that arising from \(\int rQ\cos V\mathord{.}\,n\,\mathrm{d}t\) equals \(aae'f_1'\sin(\tilde\omega-\tilde\omega')\), then, neglecting the second powers of the eccentricities, the corresponding part of \(\delta r\) is
\[
\alpha)\qquad aaef_1\cos M+aae'f_1'\cos(M+\tilde\omega-\tilde\omega')
\]
and this gives rise in \(\delta v\) to the part
\[
\beta)\qquad-2aef_1\sin M-2ae'f_1'\sin(M+\tilde\omega-\tilde\omega').]
\]

Let the [complete set of \(M\)- and \(D+M'\)-dependent] terms, including those [\(\alpha\)] arising from the constants, be
\hypertarget{en-native-399}{}
\[
\text{in }\delta r\ .\, .\, .\, .\quad aaef\cos M+aae'f'\cos(M+\tilde\omega-\tilde\omega')
\]
[so that
\[
\begin{aligned}
f&=f_1-\tfrac1{24}B^{(0)}-\tfrac14\mathfrak B^{(0)}\\
f'&=f_1'-\tfrac14\mathfrak C^{(0)}.
\end{aligned}
\]

This makes the entire part depending on the two arguments
\[
\begin{aligned}
\text{in }\delta v\ .\, .\, .\, .\quad&-2a\{f-\tfrac16B^{(0)}-\tfrac12\mathfrak B^{(0)}+\tfrac14\beta^{(0)}\}e\sin M\\
&-2a\{f'-\tfrac12\mathfrak C^{(0)}+\tfrac14\gamma^{(0)}\}e'\sin(M+\tilde\omega-\tilde\omega').]
\end{aligned}
\]
Determine \(f,f'\) so that the sum of these quantities vanishes in \(\delta v\). This leaves
\[
\begin{aligned}
\text{in }\delta r\ .\, .\, .\, .\quad&aae(\tfrac12\mathfrak B^{(0)}-\tfrac14\beta^{(0)}+\tfrac16B^{(0)})\cos M\\
&+aae'(\tfrac12\mathfrak C^{(0)}-\tfrac14\gamma^{(0)})\cos(M+\tilde\omega-\tilde\omega')
\end{aligned}
\]
or
\[
\begin{aligned}
&aae(\tfrac5{12}B^{(0)}+\tfrac14C^{(0)})\cos M\\
&+aae'(\tfrac14A'-\tfrac14C')\cos(M+\tilde\omega-\tilde\omega')
\end{aligned}
\]
[and numerically]
\[
-0{,}000\,0526\cos M\qquad+0{,}000\,0141\cos(M+\tilde\omega-\tilde\omega').
\]

[These two terms can be combined into one. If we temporarily denote them by
\[
b_1\cos M+b_2\cos(M+\tilde\omega-\tilde\omega')
\]
and determine the constants \(c\) and \(C\) from the equations
\[
\begin{aligned}
c\cos C&=b_1+b_2\cos(\tilde\omega-\tilde\omega')\\
c\sin C&=b_2\sin(\tilde\omega-\tilde\omega'),
\end{aligned}
\]
they take the form
\[
c\cos(M+C),
\]
numerically] \(-0{,}000\,0633\cos(M+25^{0}\,56'\,46'').\)

VII) In \(\delta r\) the coefficient of \(\cos(iD+M)\), [which] \(aaeE^{(i)}\) [may denote], is given by
\[
\begin{aligned}
aaeE^{(i)}&=aae\left\{\frac{\mathfrak B^{(i)}}{hh+2h}+\tfrac12\mathfrak A^{(i)}\left(\frac1{h+2}-\frac{4h}{hh-1}+\frac3h\right)\right\}\\
&=\frac{aae}{h(h+2)}\left\{\begin{aligned}
&\tfrac12C^{(i)}-\tfrac12B^{(i)}-\frac{3A^{(i)}}{1-\theta}\\
&-2\mathfrak A^{(i)}\left(\frac{3+ih(h-1)}{hh-1}\right)
\end{aligned}\right\}\mathpunct{\cdot}
\end{aligned}
\]

VIII) In \(\delta r\) the coefficient of \(\cos((i+1)D+M')\), [which] \(aae'D^{(i)}\) \hypertarget{en-native-400}{}[may denote], is given by
\[
\begin{aligned}
aae'D^{(i)}&=\frac{aae'\mathfrak C^{(i)}}{hh+2h}\\
&=\frac{aae'}{hh+2h}\left\{\begin{aligned}
&\frac{i+1}{h+1}\bigl((2i+1)A^{(i+1)}-B^{(i+1)}\bigr)\\
&+(i+\tfrac12)B^{(i+1)}-\tfrac12C^{(i+1)}
\end{aligned}\right\}.
\end{aligned}
\]

[Here too, the arguments \(iD+M\) and \((i+1)D+M'\) differ only by constant quantities. The terms can also be combined into a single term. If, proceeding as in VI, we set]
\[
\alpha\genfrac{}{}{0pt}{1}{\sin}{\cos}(x-A)+\beta\genfrac{}{}{0pt}{1}{\sin}{\cos}(x-B)
=f\genfrac{}{}{0pt}{1}{\sin}{\cos}(x-A+z),
\]
[then \(f\) and \(z\) are determined from
\[
\begin{aligned}
\beta\sin(A-B)&=f\sin z\\
\alpha+\beta\cos(A-B)&=f\cos z.]
\end{aligned}
\]

IX) In \(\delta v\) the coefficient of \(\sin(iD+M)\) becomes
\[
\begin{aligned}
&=ae\left\{\begin{aligned}
&-2(h+1)E^{(i)}+\frac{2\mathfrak B^{(i)}-\tfrac12\beta^{(i)}}{h+1}\\
&-(2h+1)\frac{\mathfrak A^{(i)}}{hh-1}
\end{aligned}\right\}\\
&=\frac{ae}{h+1}\left\{\begin{aligned}
&-2E^{(i)}-2\mathfrak A^{(i)}\frac{\tfrac12i(h-1)-3}{hh-1}\\
&+\frac{(i+1)A^{(i)}}{1-\theta}
\end{aligned}\right\}\mathpunct{\cdot}
\end{aligned}
\]

X) In \(\delta v\) the coefficient of \(\sin((i+1)D+M')\) becomes
\[
\begin{aligned}
&=ae'\left\{-2(h+1)D^{(i)}+\frac{2\mathfrak C^{(i)}-\tfrac12\gamma^{(i)}}{h+1}\right\}\\
&=\frac{ae'}{h+1}\left\{\begin{aligned}
&-2D^{(i)}\\
&-\tfrac12\frac{i+1}{h+1}\bigl((2i+1)A^{(i+1)}-B^{(i+1)}\bigr)
\end{aligned}\right\}\mathpunct{\cdot}
\end{aligned}
\]
\par\medskip\centerline{\rule{.23\textwidth}{.35pt}}\medskip

\par\bigskip
\begin{center}\pdfbookmark[2]{8. Perturbations in latitude}{en-ceres-008}[8.]\end{center}
\noindent\hspace*{\parindent}[The formulas for the perturbations in latitude were derived similarly. Note 2 used the unperturbed orbital plane as the fixed fundamental plane. Here the ecliptic served as the fixed fundamental plane. Let] \(I,I'\) be the tangents of the inclinations and \(N,N'\) the asc[ending] nodes \(\AscendingNode\), [and] set
\[
\begin{gathered}
I\sin(v'-N)-I'\sin(v'-N')=\mathfrak I\sin(v'-\mathfrak N)\\[.7ex]
[I\cos(v'-N)-I'\cos(v'-N')=\mathfrak I\cos(v'-\mathfrak N)]
\end{gathered}
\]
then:

\SourceLeaf{401}XI) Secular motion of the node
\[
=-\tfrac14antQ'\frac{\mathfrak I}{I}\cos(N-\mathfrak N).
\]

XII) Secular increase in inclination
\[
=-\tfrac14antQ'\mathfrak I\sin(N-\mathfrak N).
\]

XIII) Periodic equations of latitude
\[
\begin{aligned}
&=\frac{a\mathfrak I}{1-\theta\theta}\left(\frac a{a'a'}-\tfrac12Q^{(0)}\right)\sin(v'-\mathfrak N)\\[.7ex]
&\quad+\frac{a\mathfrak I}{2(1-\theta)}\left\{\begin{aligned}
&\sum_{2}^{\infty}\frac{Q^{(i)}}{i+1-(i-1)\theta}\frac{\sin(iD+v'-\mathfrak N)}{i-1}\\[.7ex]
&-\sum_{1}^{\infty}\frac{Q^{(i)}}{i-1-(i+1)\theta}\frac{\sin(iD-v'+\mathfrak N)}{i+1}
\end{aligned}\right\}\mathpunct{\cdot}
\end{aligned}
\]

[The complete numerical results of the preceding derivations are published in \textsc{Zach}'s Monatliche Correspondenz, vol. VI, pp. 492—498.\refstepcounter{footnote}\hyperlink{en-ceres8-note}{\textsuperscript{*)}}]\begingroup
\makeatletter
\long\def\@makefntext#1{\noindent[*) #1}
\makeatother
\footnotetext{\hypertarget{en-ceres8-note}{}Vol. VI, pp. 227—230.]}
\endgroup{}
\par\medskip\centerline{\rule{.24\linewidth}{.4pt}}\medskip

\clearpage
\SourceLeaf{402}\pdfbookmark[1]{II. Tables for the Perturbations of Ceres}{en-ceres-tables-letters}
\begin{center}
{\large CORRESPONDENCE.\par}
\bigskip
[II. TABLES FOR THE PERTURBATIONS OF CERES.]\par
\bigskip
\textsc{Gauss} to \textsc{Olbers}, Braunschweig, 3 December 1802.
\end{center}
\noindent\hspace*{\parindent}.\quad.\quad.\quad.\quad.\quad I am now computing a table for the perturbations that the \rlap{\kern.02em\raisebox{1.02em}{\rule{.2em}{.25pt}}}Nov. issue of the M. C. r\rlap{\kern.35em\raisebox{1.02em}{\rule{.2em}{.25pt}}}eports for {\GaussGlyph{26B3}{GaussCeres.pdf}}. For part of it I am using an arrangement that differs from the usual one. The tables for the perturbations in longitude and radius vector that depend only on \(\text{\GaussGlyph{26B3}{GaussCeres.pdf}}-\text{\GaussWasy{88}}\), and those for latitude, are already finished. I will write to you about it in more detail soon.\quad.\quad.\quad.\quad.\quad.

\begin{center}
\textsc{Gauss} to \textsc{Olbers}, Braunschweig, 21 December 1802.
\end{center}
\noindent\hspace*{\parindent}.\quad.\quad.\quad.\quad.\quad My now completed tables\refstepcounter{footnote}\hyperlink{en-ceresII-note}{[*)]}\begingroup
\makeatletter\long\def\@makefntext#1{\noindent[*) #1}\makeatother
\footnotetext{\hypertarget{en-ceresII-note}{}Vol. VI, pp. 235—243.]}
\endgroup{} for the perturbations of {\GaussGlyph{26B3}{GaussCeres.pdf}} by {\GaussWasy{88}} will go to \textsc{Zach} this week. If they are still too extensive for the M. C., I will get you a copy. I can describe the arrangement to you in a few words. For longitude, first, all the equations whose argument is a multiple of \(\text{\GaussGlyph{26B3}{GaussCeres.pdf}}-\text{\GaussWasy{88}}\) make up one table. The sum of all the remaining equations that depend on the first power of the eccentricity can be expressed by \(A\sin(B-\text{\GaussGlyph{26B3}{GaussCeres.pdf}})\), so that \(A\) and \(B\) are functions only of \(\text{\GaussGlyph{26B3}{GaussCeres.pdf}}-\text{\GaussWasy{88}}\). A second table gives these quantities \(A\) and \(B\) for every value of \(\text{\GaussGlyph{26B3}{GaussCeres.pdf}}-\text{\GaussWasy{88}}\), degree by degree. In the same way there are 2 tables for the radius vector and one for the latitude, 5 tables in all, whereas one would otherwise need 40 tables for all the equations I have used, or still some 30 \SourceLeaf{403}if one omitted those that do not reach \(2''\). For me at least it is \textls[180]{far} easier to do these simple trigonometric calculations than to form so many arguments, consult so many tables and perform so many additions. My table could easily be made still easier to use by replacing \(A\) in the table with \(\log A\), for example. Alternatively, one could choose a constant quantity \(=2M\), no smaller than any value of \(A\), and set \(\frac{A}{M}=\cos C\). The sum of the equations that depend on the eccentricity would then be
\[
=M\sin(B-C-\text{\GaussGlyph{26B3}{GaussCeres.pdf}})+M\sin(B+C-\text{\GaussGlyph{26B3}{GaussCeres.pdf}}).
\]
For each value of \(\text{\GaussGlyph{26B3}{GaussCeres.pdf}}-\text{\GaussWasy{88}}\), one would then enter the values of \(B-C\) and \(B+C\) in the table and add a table giving \(M\sin\varphi\) for all values of \(\varphi\). — Incidentally, I have used, in place of the angles \(B\), the following values for
\[
\begin{array}{@{}l@{\quad}l@{}}
\text{longitude}\quad\text{.\ .\ .\ .}&B-2(\text{\GaussGlyph{26B3}{GaussCeres.pdf}}-\text{\GaussWasy{88}})\\[3pt]
\left.\begin{array}{@{}l@{}}\text{the R. V.}\\\text{latitude}\end{array}\right\}\ \text{.\ .\ .}&B-3(\text{\GaussGlyph{26B3}{GaussCeres.pdf}}-\text{\GaussWasy{88}})
\end{array}
\]
or given the sum of the equations the form
\[
\begin{array}{@{}l@{\quad}l@{}}
\text{for longitude}\ \text{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}&A\sin(B'+\text{\GaussGlyph{26B3}{GaussCeres.pdf}}-2\text{\GaussWasy{88}})\\[4pt]
\text{for the R. V. and lat.}\ \text{.\ .\ .\ .}&A\sin(B'+2\text{\GaussGlyph{26B3}{GaussCeres.pdf}}-3\text{\GaussWasy{88}})
\end{array}
\]
in my table.

This \(B'\) thus always remains within certain bounds as \(\text{\GaussGlyph{26B3}{GaussCeres.pdf}}-\text{\GaussWasy{88}}\) runs through all its values, whereas \(B\) would make one or two revolutions during one period of \(\text{\GaussGlyph{26B3}{GaussCeres.pdf}}-\text{\GaussWasy{88}}\).\quad.\quad.\quad.\quad.\quad.

\begin{center}
\textsc{Gauss} to \textsc{Olbers}, Braunschweig, 4 January 1803.
\end{center}
\noindent\hspace*{\parindent}.\quad.\quad.\quad.\quad.\quad I have already made many calculations with my provisional tables for the {\GaussGlyph{26B3}{GaussCeres.pdf}} perturbations .\quad.\quad.\quad.\quad and found their exceptional \textls[180]{convenience} borne out. But I am still not quite satisfied with the VIII. set of elements printed in the Nov. issue of the M. C. For these I had used meridian observations alone. These were represented very well by that set, and much better than by the\,\raisebox{.65ex}{.} VII. set. But now that the perturbation calculations, so \SourceLeaf{404}laborious without tables, no longer pose an obstacle, I have also compared \textsc{Oriani}'s latest observations with those elements and, to my surprise, found the error appreciably larger than with the VII. elements. The right ascensions all agree fairly well, but the declinations are quite consistently about \(40''\) too small. I therefore put the error in longitude for 5 Aug. at \(+18''\), and the error in latitude at \(-37''\) on average. The error of the VII. elements is only about half as large. It seems to me that this confirms an opinion I expressed some time ago. The uncertainty resulting from the still insufficient span of the observations may for now impair predictions of the future motion more than neglecting the perturbations. I therefore intend to refine the elements further and fit them as closely as possible to all the available observations. I would in any event have to make nearly all the calculations this requires in this year, 1803, to make use of future observations. The work is therefore well spent, though it is hardly necessary for recovering the body in the eastern sky. For that purpose, I think, the ephemerides calculated by \textsc{Triesnecker} and \textsc{Bode} will be sufficiently accurate. — What chiefly still prevents great precision in the elements is the short span of \textsc{Piazzi}'s observations from 1801. For an accurate determination, when as here the mean motion cannot be derived from observations far apart in time, it is \textls[180]{essential} to have 4 observations \(A,B,C,D\), all sufficiently far apart, and if possible to make the interval \(B,C\) much larger than \(A,B\) and\,\raisebox{.8ex}{.} \(C,D\). For this one has no choice but to take as \(A\) and \(B\) the first and last of \textsc{Piazzi}'s observations, which are only 41 days apart. One can therefore expect a much greater degree of accuracy when one needs only one of \textsc{Piazzi}'s observations for \(A\) (which one of course makes more accurate than a single observation by comparing it with the neighboring ones), that is, in 1803,
\[\textstyle
\text{when }\left\{\begin{array}{c}A\\B\\C\\D\end{array}\right\}
\text{ from }\left\{\begin{array}{ll}
1801&\\
1802&\text{(or \textsc{Zach}'s obs. of 7 Dec. 1801)}\\
1802&\\
1803&
\end{array}\right.
\]
\SourceLeaf{405}can be taken. But one can only hope for really high accuracy after the {\GaussWasy{87}} of 1804, when one can take \(A,B,C,D\) from as many different years. In 1806, when one can use 4 oppositions, we will hopefully know the orbit of {\GaussGlyph{26B3}{GaussCeres.pdf}} almost as accurately as those of the other planets, with the possible exception of the mean motion. With {\GaussGlyph{26B4}{GaussPallas.pdf}}, everything will take one year longer. — But if we find one of the two again in an older observation, a hope we have yet to give up, everything will of course proceed much faster.\quad.\quad.\quad.\quad.\quad.

\begin{center}
\textsc{Gauss} to \textsc{Olbers}, Braunschweig, 1 March 1803.
\end{center}
\noindent\hspace*{\parindent}.\quad.\quad.\quad.\quad.\quad I would have sent you my tables for the perturbations of {\GaussGlyph{26B3}{GaussCeres.pdf}} long ago, had von \textsc{Zach} not written to me that everything would appear in the February issue of the M. C. As there will not have been enough room in that issue, you will receive them with my next letter. I have also computed with little effort the other tables needed for the motion of {\GaussGlyph{26B3}{GaussCeres.pdf}}, to minutes only, really just for my own use in examining the Histoire Céleste that I received very recently. I have already looked through it and made a few quick trials. But I almost despair of finding {\GaussGlyph{26B3}{GaussCeres.pdf}} in it, although I came across several days on which the difference in declination was only a few degrees. I will send you this table too before long. Both tables are only provisional, however. After this year's observations are complete, we will have far more accurate elements, and it will then be worth the effort to compute and tabulate the perturbations more accurately and completely.\quad.\quad.\quad.\quad.\quad.

\begin{center}
\textsc{Gauss} to \textsc{Olbers}, Braunschweig, 8 April 1803.
\end{center}
\noindent\hspace*{\parindent}.\quad.\quad.\quad.\quad.\quad I am sending you herewith the long-promised small tables for {\GaussGlyph{26B3}{GaussCeres.pdf}} and {\GaussGlyph{26B4}{GaussPallas.pdf}}. You will receive the one still outstanding for {\GaussGlyph{26B4}{GaussPallas.pdf}} shortly.\quad.\quad.\quad.\quad.\quad.

Only this year will I be able to apply to the further improvement of the {\GaussGlyph{26B3}{GaussCeres.pdf}} elements the method that can then be used for continued refinement. Until now it was too early for that. As this \SourceLeaf{406}method is in my opinion a significant part of the whole, I intend to take up the treatment of the whole once I have tested this part in \textls[180]{practice} and, as usually happens, perfected it in practice.\quad.\quad.\quad.\quad.\quad.

\begin{center}
\textsc{Gauss} to \textsc{Olbers}, Braunschweig, 25 January 1805.
\end{center}
\noindent\hspace*{\parindent}.\quad.\quad.\quad.\quad.\quad My new elements for Ceres .\quad.\quad.\quad.\quad.\quad are as follows.
\begin{center}
\begingroup\small\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.25}
\begin{tabular}{r r r r}
 & Epoch & Aphelion & Eccentricity\\
1801 & \(77^0\ 17'\ \ 0''{,}1\) & \(326^0\ 19'\ 59''\) & \(0{,}078\ 4929\)\\
1802 & \(155\ \ 27\ \ 34{,}2\) & \(22\ \ \ 0\) & \(4871\)\\
1803 & \(233\ \ 38\ \ \ 8{,}3\) & \(24\ \ \ 2\) & \(4814\)\\
1804 & \(312\ \ \ 1\ \ 33{,}5\) & \(26\ \ \ 3\) & \(4757\)\\
1805 & \(30\ \ 12\ \ \ 7{,}7\) & \(28\ \ \ 4\) & \(4700\)
\end{tabular}\endgroup
\end{center}
\begin{center}
\begingroup\footnotesize\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.25}
\begin{tabular}{l@{\quad}r}
Logarithm of the semimajor axis .\ .\ .\ .\ . & \(0{,}442\ 0004\)\\
Daily tropical motion .\ .\ .\ .\ .\ .\ .\ .\ .\ . & \(771''{,}0524\)\\
\(\AscendingNode\) 1801 .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ . & \(80^0\ 54'\ 46''\)\\
Inclination 1801 .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ . & \(10^0\ 38'\ 13''\).
\end{tabular}\endgroup
\end{center}

These elements, which must still be used together with my old perturbation tables, are based on the 3 {\GaussWasy{87}} and \textsc{Piazzi}'s observations from 1801. Yet the \textls[180]{latitudes} in the 4 years cannot be represented by the secular change found for \(\AscendingNode\) and inclination (I already noticed the former last year). To reconcile the observations with my perturbation tables I must assign
\begin{center}
\begin{tabular}{l l l}
to the node & \(0''{,}243\) & daily displacement\\
to the inclination & \(0''{,}025\) & daily decrease
\end{tabular}
\end{center}
, both much larger than the calculation gives. No doubt this is simply due to the incompleteness of the periodic equations for the radius vector and the latitude, and will become clear in a more elaborate calculation of the perturbations.
\par\medskip\begin{center}\rule{.22\linewidth}{.4pt}\end{center}

\clearpage
\SourceLeaf{407}\pdfbookmark[1]{III. Second Method. May–July 1805}{en-ceres-second-method}
\begin{center}
{\large CORRESPONDENCE AND POSTHUMOUS PAPERS.\par}
\bigskip
[III. SECOND METHOD.]\par
[MAY—JULY 1805.]\par
\bigskip
[1.]\par
\medskip
\textsc{Gauss} to \textsc{Olbers}, Braunschweig, 10 May 1805.
\end{center}
\noindent\hspace*{\parindent}.\quad.\quad.\quad.\quad.\quad In the end I abandoned the method by which I had begun to calculate the perturbations of {\GaussGlyph{26B3}{GaussCeres.pdf}}. The sheer amount of mechanical, lifeless calculation I saw ahead of me put me off. Even if Mr. \textsc{Bessel} and Mr. von \textsc{Lindenau}\quad.\quad.\quad.\quad.\quad had taken on all the calculations I could have entrusted to others, I would still have had more left to do than my patience could endure.

I have, however, already devised another method that can take me just as far and requires far less work, though of a more intricate kind. I have already made considerable headway in applying it to Ceres, although for now on a more restricted plan, since I go only as far as the 5th powers of the eccentricities of {\GaussWasy{88}} and {\GaussGlyph{26B3}{GaussCeres.pdf}}. The method appeals to me all the more because it allows me to put to good use a number of rather deep investigations, which I undertook some time ago, into special kinds of transcendental functions. I shall try to give you some idea of it in [the] future. I also hope to arrange things so that outside help will considerably lighten my work. In my present calculation for {\GaussGlyph{26B3}{GaussCeres.pdf}}, it is too late for this (for I have already made too much \SourceLeaf{408}progress in the very part where I could use help). It will be possible when I repeat the calculation, as I shall need to do, since the extended perturbation equations will undoubtedly entail considerable changes in the elements themselves. I could also use such help if I eventually undertake this work for {\GaussGlyph{26B4}{GaussPallas.pdf}} and {\GaussGlyph{26B5}{GaussJuno.pdf}}, where it will be considerably more extensive.\quad.\quad.\quad.\quad.\quad.
\par\medskip
\begin{center}\rule{.30\linewidth}{.4pt}\end{center}

\par\bigskip\Needspace{9\baselineskip}
\pdfbookmark[2]{Second Method, [2]}{en-ceres-second-2}
\begin{center}[2.]\end{center}
\begingroup\small
\noindent\hspace*{\parindent}[For calculating the perturbations in latitude, the unperturbed orbit of Ceres is to be taken as the fundamental plane. We must therefore first calculate the relative orientation of the orbits of {\GaussGlyph{26B3}{GaussCeres.pdf}} and {\GaussWasy{88}}\refstepcounter{footnote}\hyperlink{en-ceresIII2-note}{\textsuperscript{*)}}\begingroup
\makeatletter\long\def\@makefntext#1{\noindent[*) #1}\makeatother
\footnotetext{\hypertarget{en-ceresIII2-note}{}See Article 15 of Exposition d’une nouvelle méthode de calculer les perturbations planétaires, printed below, or the somewhat fuller account in the calculation of the perturbations of Pallas.]}
\endgroup{}.

If we take \(N\) and \(N'\) to be the longitudes of the ascending nodes of the two orbits and assume
\[
\begin{array}{@{}r@{\;}l@{\qquad}r@{\;}l@{}}
i=&10^{0}37'54''&i'=&1^{0}18'51''\\
N=&80\ 57\ 43&N'=&98\ 26\ 27,
\end{array}
\]
we obtain
\[
\text{Mutual inclination of the two orbits}=\mathrm{J}=9^{0}23'11'',\qquad \log\sin\mathrm{J}=9{,}2124316,
\]
and for the longitude of the ascending node of the {\GaussGlyph{26B3}{GaussCeres.pdf}} orbit on the {\GaussWasy{88}} orbit we have
\[
\begin{array}{@{}c@{\;}c@{\;}c@{\;}l@{\quad}l@{}}
\text{measured}&\text{in}&\text{the}&\text{{\GaussGlyph{26B3}{GaussCeres.pdf}} orbit:}&78^{0}32'26''\\
\text{»}&\text{»}&\text{»}&\text{{\GaussWasy{88}} orbit:}&\AscendingNode=78^{0}34'38''.
\end{array}
\]

If in equation \(*\) for \(\theta\) (p. 381) we replace the longitude \(v\) with the true anomaly \(V\), we obtain
\[
\theta=\frac{\mu a}{\BareRoot{(1-ee)}}
\left\{\begin{aligned}
&\cos V\!\int r\left(\frac{\mathrm{d}R}{\mathrm{d}z}\right)\sin V.n\,\mathrm{d}t\\
&-\sin V\!\int r\left(\frac{\mathrm{d}R}{\mathrm{d}z}\right)\cos V.n\,\mathrm{d}t
\end{aligned}\right\}.
\]
Now (cf. p. 378) we have
\[
\begin{gathered}
\left(\frac{\mathrm{d}R}{\mathrm{d}z}\right)=z'\left(\frac{1}{r'^{3}}-\frac{1}{\mathfrak{R}^{3}}\right)\mathpunct{\raisebox{.45ex}{,}}\qquad
\mathfrak{R}=\BareRoot{(rr+r'r'-2rr'\cos w)}.
\end{gathered}
\]

Let \(l\) and \(b\) denote the heliocentric longitude and latitude of Ceres, referred to the {\GaussWasy{88}} orbit as the fundamental plane, and let \(v'\) denote the true longitude of {\GaussWasy{88}} in its orbit. Then
\[
\cos w=\cos b\cos(v'-l).
\]

Set
\[
\begin{array}{@{}l@{\qquad}l@{}}
l=v+\delta&D=\text{\GaussWasy{88}}-\text{\GaussGlyph{26B3}{GaussCeres.pdf}}\\
v=\text{\GaussGlyph{26B3}{GaussCeres.pdf}}+\varepsilon&\alpha=\varepsilon+\delta,\\
v'=\text{\GaussWasy{88}}+\varepsilon'&
\end{array}
\]
where \(v\) is the true longitude of {\GaussGlyph{26B3}{GaussCeres.pdf}} in its orbit, \(\delta\) is the reduction of this longitude to the {\GaussWasy{88}} orbit up to sign, {\GaussGlyph{26B3}{GaussCeres.pdf}} and {\GaussWasy{88}} are the mean longitudes, and \(\varepsilon=\text{Eq. of centre {\GaussGlyph{26B3}{GaussCeres.pdf}}}\) and \(\varepsilon'=\text{Eq. of centre {\GaussWasy{88}}}\). We then obtain
\[
\cos w=\cos b\cos(D+\varepsilon'-\alpha).
\]
\SourceLeaf{409}Hence
\[
\frac{1}{\mathfrak{R}^{3}}=\frac{1}{(rr+r'r'-2rr'\cos b\cos(D+\varepsilon'-\alpha))^{\frac{8}{2}}}\mathpunct{\cdot}
\]

We can expand this expression into the series
\[
\frac{2}{\mathfrak{R}^{3}}=\tfrac12 Q+Q'\cos(D+\varepsilon'-\alpha)+Q''\cos2(D+\varepsilon'-\alpha)+\ldots
\]
and write
\[
\begin{aligned}
1)\quad\frac{2}{\mathfrak{R}^{3}}-\frac{2}{r'^{3}}={}&\tfrac12 Q^{(0)}+Q'\cos(D+\varepsilon'-\alpha)\\
&+Q''\cos2(D+\varepsilon'-\alpha)+\ldots
\end{aligned}
\]
where the \(Q^{(i)}\) are functions of \(r\), \(r'\) and \(\cos b\), with \(Q^{(0)}=Q-\frac{4}{r'^{3}}\).

We also have
\[
z'=r'\sin\mathrm{J}\sin(v'-\AscendingNode)=r'\sin\mathrm{J}\sin(\text{\GaussWasy{88}}+\varepsilon'-\AscendingNode);
\]
so that the expression for \(\theta\) becomes
\[
\begin{aligned}
2)\,\theta={}&-\frac{\mu a\sin\mathrm{J}}{4\BareRoot{(1-ee)}}\Biggl\{\pm\genfrac{}{}{0pt}{}{\cos}{\sin}V\!\int rr'\genfrac{}{}{0pt}{}{\sin}{\cos}V.\\
&\left\{\begin{array}{@{}l@{\,}l@{}}
Q'\sin(\text{\GaussGlyph{26B3}{GaussCeres.pdf}}+\alpha-\AscendingNode)&\\[3pt]
+Q^{(0)}\sin(D+\text{\GaussGlyph{26B3}{GaussCeres.pdf}}+\varepsilon'-\AscendingNode)&-Q''\sin(D-\text{\GaussGlyph{26B3}{GaussCeres.pdf}}+\varepsilon'-2\alpha+\AscendingNode)\\[3pt]
+Q'\sin(2D+\text{\GaussGlyph{26B3}{GaussCeres.pdf}}+2\varepsilon'-\alpha-\AscendingNode)&-Q'''\sin(2D-\text{\GaussGlyph{26B3}{GaussCeres.pdf}}+2\varepsilon'-3\alpha+\AscendingNode)\\[3pt]
+Q''\sin(3D+\text{\GaussGlyph{26B3}{GaussCeres.pdf}}+3\varepsilon'-2\alpha-\AscendingNode)&-Q^{\mathrm{V}}\sin(3D-\text{\GaussGlyph{26B3}{GaussCeres.pdf}}+3\varepsilon'-4\alpha+\AscendingNode)\\[3pt]
+\ldots&-\ldots
\end{array}\right\}n\,\mathrm{d}t
\end{aligned}
\]
where the abbreviations \(\displaystyle\pm\genfrac{}{}{0pt}{}{\cos}{\sin}\) and, correspondingly, \(\displaystyle\genfrac{}{}{0pt}{}{\sin}{\cos}\) are understood to stand for the sum of these \textls[180]{two} terms.]
\par\endgroup
\begin{center}\rule{.30\linewidth}{.4pt}\end{center}

\par\bigskip\Needspace{9\baselineskip}
\pdfbookmark[2]{Second Method, [3]}{en-ceres-second-3}
\begin{center}[3.]\end{center}
\begingroup\small
\noindent\hspace*{\parindent}[The expression under the integral sign is a periodic function of the two arguments {\GaussGlyph{26B3}{GaussCeres.pdf}} and {\GaussWasy{88}}, or of the corresponding mean anomalies \(M\) and \(M'\), and can be expanded in a series in their multiples. This expansion was carried out separately for each term by the method laid out in Theoria interpolationis methodo nova tractata\refstepcounter{footnote}\hyperlink{en-ceresIII3-note}{\textsuperscript{*)}}\begingroup
\makeatletter\long\def\@makefntext#1{\noindent[*) #1}\makeatother
\footnotetext{\hypertarget{en-ceresIII3-note}{}Volume III, p. 265. See also the expansions in the treatment of the perturbations of Pallas.]}
\endgroup{} and will be given here as an example for the term
\[
3)\quad \mathrm{const.}\,rr'Q''\sin(3D+\text{\GaussGlyph{26B3}{GaussCeres.pdf}}+3\varepsilon'-2\alpha-\AscendingNode),\qquad
\text{where }\mathrm{const.}=\frac{\mu a\sin\mathrm{J}}{4\BareRoot{(1-ee)}.\sin i}\mathpunct{\raisebox{.45ex}{,}}
\]
\[
\text{numerically}\qquad\log\mathrm{const.}=2{,}073\ 9541\text{ in arcseconds,}
\]
For this expansion the circumference was divided into 10 parts, and the numerical values of the functions to be expanded were calculated for \(M\) or \(M'=\pm18^{0},\ \pm54^{0},\ \pm90^{0},\ \pm126^{0},\ \pm162^{0}\), with \(M\) and \(M'\) reckoned from aphelion. To use the formulas given below in Article 2 of the first calculation of the general perturbations of Pallas, set \(m=90^{0}-M\) for the moment. If we wish to expand a function \(T\) into the series
\SourceLeaf{410}
\[
\begin{aligned}
T={}&\begin{aligned}[t]&\alpha_0+\alpha_1\cos m+\alpha_2\cos2m+\ldots\\&+\beta_1\sin m+\beta_2\sin2m+\ldots\end{aligned}\\[4pt]
={}&\begin{aligned}[t]&\alpha_0-\beta_1\cos M-\alpha_2\cos2M+\ldots\\&+\alpha_1\sin M-\beta_2\sin2M-\ldots\end{aligned}
\end{aligned}
\]
and are given
\[
\begin{aligned}
\text{for the values }m={}&0,\ 36^{0},\ 72^{0},\ \ldots\ 288^{0},\ 324^{0}\\
T={}&A_0,\ A_1,\ A_2,\ \ldots\ A_8,\ A_9
\end{aligned}
\]
then by the formulas derived in the passage just cited we have
\[
10\alpha_0=A_0+A_2+A_4+A_6+A_8-(A_1+A_3+A_5+A_7+A_9)
\]
\[
\left.\begin{aligned}
5\alpha_n={}&A_0-A_5+(A_1+A_9-A_4-A_6)\cos na\\
&+(A_2+A_8-A_3-A_7)\cos2na\\[3pt]
5\beta_n={}&(A_1-A_9+A_4-A_6)\sin na\\
&+(A_2-A_8+A_3-A_7)\sin2na
\end{aligned}\right\}\quad n\text{ odd}
\]
\[
\left.\begin{aligned}
5\alpha_n={}&A_0+A_5+(A_1+A_9+A_4+A_6)\cos na\\
&+(A_2+A_8+A_3+A_7)\cos2na\\[3pt]
5\beta_n={}&(A_1-A_9-A_4+A_6)\sin na\\
&+(A_2-A_8-A_3+A_7)\sin2na
\end{aligned}\right\}\quad n\text{ even}
\]
\[
a=36^{0}.
\]

The term 3) to be expanded was then decomposed as follows
\[
\begin{aligned}
&rr'Q''\sin(3D+\text{\GaussGlyph{26B3}{GaussCeres.pdf}}+3\varepsilon'-2\alpha-\AscendingNode)=\\
&\quad r'\cos3\varepsilon'\left\{\begin{aligned}&r\cos2\alpha.\,Q''\sin(3D+\text{\GaussGlyph{26B3}{GaussCeres.pdf}}-\AscendingNode)\\&-r\sin2\alpha.\,Q''\cos(3D+\text{\GaussGlyph{26B3}{GaussCeres.pdf}}-\AscendingNode)\end{aligned}\right\}\\[4pt]
&\quad+r'\sin3\varepsilon'\left\{\begin{aligned}&r\cos2\alpha.\,Q''\cos(3D+\text{\GaussGlyph{26B3}{GaussCeres.pdf}}-\AscendingNode)\\&+r\sin2\alpha.\,Q''\sin(3D+\text{\GaussGlyph{26B3}{GaussCeres.pdf}}-\AscendingNode)\end{aligned}\right\}
\end{aligned}
\]
and for the expressions \(\displaystyle r\genfrac{}{}{0pt}{}{\cos}{\sin}2\alpha.\,Q''\) the values at all pairs
\[
M\text{ or }M'=\pm18^{0},\ \pm54^{0},\ \pm90^{0},\ \pm126^{0},\ \pm162^{0}
\]
were calculated first.]
\par\endgroup
\begin{center}\rule{.30\linewidth}{.4pt}\end{center}

\clearpage
\par\bigskip\Needspace{9\baselineskip}
\pdfbookmark[2]{Second Method, [4]}{en-ceres-second-4}
\begin{center}[4.]\end{center}
\begingroup\small
\noindent\hspace*{\parindent}[To calculate the \(Q^{(i)}\), we use the method already applied on p. 385. Set
\[
4)\qquad \mathfrak{R}\mathfrak{R}=\frac{rr'\cos b}{\beta}(1+\beta\beta-2\beta\cos(D+\varepsilon'-\alpha)),
\]
where
\[
\beta=\frac{\BareRoot{(rr+r'r'+2rr'\cos b)}-\BareRoot{(rr+r'r'-2rr'\cos b)}}{\BareRoot{(rr+r'r'+2rr'\cos b)}+\BareRoot{(rr+r'r'-2rr'\cos b)}}\mathpunct{\raisebox{.45ex}{;}}
\]
Thus for a pair of values of \(M,M'\), we first calculate the quantities \(r,r',\cos b\) and hence \(\beta\). The corresponding values of the \(Q^{(i)}\) are then obtained by the procedure given on p. 385, with the necessary modifications arising from the form of equations 1 and 4. The quantity \(\alpha\) is also calculated by known formulas. In this way, taking
\[
\begin{aligned}
\log a&=0{,}442\ 0004&\log a'&=0{,}716\ 2304\\
\log e&=8{,}894\ 7674&\log e'&=8{,}682\ 7554
\end{aligned}
\]
\[
\text{Aphelion}=\tilde\omega=326^{0}\,24'\,2''
\]
\SourceLeaf{411}we obtain in our example, for instance for \(M'=\pm18^{0}\),
\[
\log r'=0{,}735\ 7693\qquad \varepsilon'=-1^{0}\,36'\,46''{,}36
\]
\begingroup\footnotesize\setlength{\arraycolsep}{2pt}
\[

\]
\endgroup
from which the interpolation formulas above give
\[
\begin{aligned}
\mathrm{const.}\,r\cos2\alpha.\,Q''={}&1{,}1961+0{,}3761\cos M\ .\ .\ .\ .\\
&\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\\
\mathrm{const.}\,r\sin2\alpha.\,Q''={}&.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\\
&\quad-0{,}3770\sin M-\ldots,
\end{aligned}
\]
where only the largest terms have been calculated. The same calculation must be carried out for the remaining values of \(M'\). Keeping only the largest terms gives
\[
%
\]
and from this
\[
%
\]

For the quantity
\[
\begin{aligned}
&\mathrm{const.}\,r\cos2\alpha.\,Q''\cos(3D+\text{\GaussGlyph{26B3}{GaussCeres.pdf}}-\AscendingNode)\\
&+\mathrm{const.}\,r\sin2\alpha.\,Q''\sin(3D+\text{\GaussGlyph{26B3}{GaussCeres.pdf}}-\AscendingNode)
\end{aligned}
\]
the same values apply as above, with the corresponding cosines in place of \(\sin(3D+\text{\GaussGlyph{26B3}{GaussCeres.pdf}}-\AscendingNode)\) and \(\sin(3D+\text{\GaussGlyph{26B3}{GaussCeres.pdf}}-\AscendingNode+M)\).

\SourceLeaf{412}Finally, the preceding expressions must be multiplied by \(r'\cos3\varepsilon'\) and \(r'\sin3\varepsilon'\), respectively. This gives
\begingroup\footnotesize\setlength{\arraycolsep}{4pt}
\[

\]
\endgroup
and from this
\begin{landscape}
\begingroup\footnotesize\setlength{\arraycolsep}{5pt}
\[
%
\]
\endgroup
\end{landscape}

Interpolating next with respect to the argument \(M'\) gives the principal terms of the expansion
\[
\begin{aligned}
&r'\cos3\varepsilon'\left\{\begin{aligned}&\mathrm{const.}\,r\cos2\alpha.\,Q''\sin(3D+\text{\GaussGlyph{26B3}{GaussCeres.pdf}}-\AscendingNode)\\&-\mathrm{const.}\,r\sin2\alpha.\,Q''\cos(3D+\text{\GaussGlyph{26B3}{GaussCeres.pdf}}-\AscendingNode)\end{aligned}\right\}=\\
&\quad(8''{,}2112-2''{,}1246\cos M')\sin(3D+\text{\GaussGlyph{26B3}{GaussCeres.pdf}}-\AscendingNode)\\
&\quad+(2''{,}6312-0''{,}7243\cos M')\sin(3D+\text{\GaussGlyph{26B3}{GaussCeres.pdf}}-\AscendingNode+M)
\end{aligned}
\]
\[
\begin{aligned}
&r'\sin3\varepsilon'\left\{\begin{aligned}&\mathrm{const.}\,r\cos2\alpha.\,Q''\cos(3D+\text{\GaussGlyph{26B3}{GaussCeres.pdf}}-\AscendingNode)\\&+\mathrm{const.}\,r\sin2\alpha.\,Q''\sin(3D+\text{\GaussGlyph{26B3}{GaussCeres.pdf}}-\AscendingNode)\end{aligned}\right\}=\\
&\quad-2''{,}3726\sin M'.\cos(3D+\text{\GaussGlyph{26B3}{GaussCeres.pdf}}-\AscendingNode)\\
&\quad-0''{,}7592\sin M'.\cos(3D+\text{\GaussGlyph{26B3}{GaussCeres.pdf}}-\AscendingNode+M)
\end{aligned}
\]

The sum of these two expressions gives the expansion of term 3).]
\par\endgroup
\begin{center}\rule{.30\linewidth}{.4pt}\end{center}

\par\bigskip\Needspace{9\baselineskip}
\pdfbookmark[2]{Second Method, [5]}{en-ceres-second-5}
\begin{center}[5.]\end{center}
\begingroup\small
\noindent\hspace*{\parindent}[Once all terms of expression 2) have been reduced in this way to the form
\[
A\sin(iD\pm\text{\GaussGlyph{26B3}{GaussCeres.pdf}}\mp\AscendingNode+kM-k'M')
\]
the corresponding term is
\[
\begin{aligned}
&5)\qquad\text{term in }\frac{\theta}{\sin i}=\\
&\quad-A\cos V\int\sin V.\sin(iD\pm\text{\GaussGlyph{26B3}{GaussCeres.pdf}}\mp\AscendingNode+kM-k'M')\,n\,\mathrm{d}t\\
&\quad+A\sin V\int\cos V.\sin(iD\pm\text{\GaussGlyph{26B3}{GaussCeres.pdf}}\mp\AscendingNode+kM-k'M')\,n\,\mathrm{d}t.
\end{aligned}
\]

The next step is to expand \(\displaystyle\genfrac{}{}{0pt}{}{\sin}{\cos}V\) in multiples of \(M\). This, too, can be done by interpolation. The result was
\[
\begin{aligned}
\cos V&=0{,}07848+0{,}99308\cos M-0{,}07784\cos2M\quad\text{etc.}\\
\sin V&=\phantom{0{,}07848+}0{,}99461\sin M-0{,}07792\sin2M\quad\text{etc.}
\end{aligned}
\]

Once the products with these quantities under the integral signs in 5) have been expanded, the integration can be carried out directly. Multiplying again by \(\cos V\) and \(\sin V\), respectively, gives the corresponding term in \(\theta\). The term 3) used as an example above thus gave
\SourceLeaf{413}
\[
\begin{aligned}
&-27''{,}47\sin(3D+\text{\GaussGlyph{26B3}{GaussCeres.pdf}}-\AscendingNode)\\
&-\phantom{2}4''{,}56\sin(3D+\text{\GaussGlyph{26B3}{GaussCeres.pdf}}-\AscendingNode+M)\\
&+\phantom{2}2''{,}26\sin(3D+\text{\GaussGlyph{26B3}{GaussCeres.pdf}}-\AscendingNode-M)\\
&+\phantom{2}2''{,}81\sin(3D+\text{\GaussGlyph{26B3}{GaussCeres.pdf}}-\AscendingNode+M').
\end{aligned}
\]

The full numerical results are given in the following letter, which also shows how terms whose arguments differ only by constants were combined into a single term.]
\par\endgroup
\begin{center}\rule{.30\linewidth}{.4pt}\end{center}

\par\bigskip\Needspace{9\baselineskip}
\pdfbookmark[2]{Second Method, [6], Olbers, 2 July 1805}{en-ceres-second-6}
\begin{center}[6.]\par\medskip
\textsc{Gauss} to \textsc{Olbers}, Braunschweig, 2 July 1805.
\end{center}
\noindent\hspace*{\parindent}. . . . .\quad Unfortunately, I have yet to finish my calculation of the perturbations of {\GaussGlyph{26B3}{GaussCeres.pdf}}. I have not always worked on it steadily, and it has also cost me far more effort than I expected, in places perhaps more than was necessary. But one learns how best to use a method only by applying it. I had started with the perturbations in latitude. In my first calculation I had left out everything that depended on the eccentricities. \textsc{Oriani} had included just one term. I have now retained all the equations I found exceeding \(1''\), including a couple that depend on the product of the eccentricities and are thus of order 3 (since the inclination enters all the latitude equations in any case). In a sense I have already reaped the fruits of this work. You will recall that since 1803 I have complained that the latitudes at the {\GaussWasy{87}} of 1803 could no longer be reconciled with those of 1801 using the motion of the \(\AscendingNode\) found from theory, and that I was forced to advance the \(\AscendingNode\) by \(3'\) in 1803. Similarly, at the {\GaussWasy{87}} of 1804 the latitude did not agree with that of 1802. The inclination had to be reduced far more than the theory indicated.

With my latest elements, I had to assign the \(\AscendingNode\) a daily tropical motion of \(0''{,}241\) and the inclination a daily decrease of \(0''{,}0243\) to reconcile the observations, so that
\begin{center}\small

\end{center}

\SourceLeaf{414}To my great delight, this is now unnecessary, and the observations agree quite well with the new latitude equations and secular motions. The remaining differences of a few arcseconds, small in themselves, can readily be explained by the fact that the radius vectors used still need correction, since the perturbation equations have yet to be applied in full. Here are the perturbations in latitude.
\begin{center}\small
%
\par\smallskip
\(\AscendingNode\) Longitude of the ascending node of {\GaussGlyph{26B3}{GaussCeres.pdf}} on the {\GaussWasy{88}} orbit \(=78^{0}\,35'\)
\end{center}
\begin{center}\small
%
\]
\endgroup

Compare this with \textsc{Oriani}'s calculation in the Dec. 1802 issue of the M. C. He omitted all the equations underlined in red\HistoricalNoteEight{The underlines have been reproduced in print.]}. The numerical value is
\begin{center}\small
\setlength{\tabcolsep}{6pt}
%
\end{center}

It is clear from this that neglecting equations B made the use of A alone entirely worthless.
\begin{center}\rule{.30\linewidth}{.4pt}\end{center}

\par\bigskip\Needspace{8\baselineskip}
\pdfbookmark[1]{Perturbations of Ceres: Remarks}{en-ceres-bemerkungen}
\SourceLeaf{416}
\begin{center}REMARKS.\end{center}
\begingroup\small
\noindent\hspace*{\parindent}Note [2] of section I comes from a booklet entitled Schedae, and notes [3]---[7] from a notebook. The fragmentary state of the originals required a rather free editorial treatment. The notebook also contains the first numerical calculation of the perturbations using the formulas given in [7]. Its results are printed in \textsc{Zach}'s Monatliche Correspondenz, vol. VI (Werke, vol. VI, p. 225). On the basis of these perturbations, \textsc{Gauss} again improved the elements (vol. VI, p. 228 and note [1]), and then recalculated the perturbations with the improved elements. This latter calculation is found on several leaves stitched together under the title »Praktische Anweisung zur Berechnung der Störungen«. They also contain at the beginning a collection of the formulas used, including those for the perturbations in latitude (note [8]). \textsc{Gauss} had set the latter aside in the first calculation. Their derivation could not be located. The results of the second calculation are printed in \textsc{Zach}'s Monatliche Correspondenz, vol. VI (Werke, vol. VI, pp. 228---229). \textsc{Gauss} took Jupiter's mass to be \(\dfrac{1}{1067{,}09}\) (following \textsc{Laplace}).

The passages from letters printed under II refer to the tables that \textsc{Gauss} prepared in connection with the calculations just mentioned and published in \textsc{Zach}'s Monatliche Correspondenz, vol. VII (Werke, vol. VI, pp. 235---243).

In the interval between the two letters to \textsc{Olbers} of 25 January and 10 May 1805 (or earlier), \textsc{Gauss} began to extend his first method to the second powers of the eccentricities. The beginning of these expansions is also found in the notebook already mentioned. \textsc{Gauss} soon abandoned them because of their length, and the calculation was then made by the second method presented under III. See in this connection the letter to \textsc{Olbers} of 10 May 1805.

In this second method, \textsc{Gauss} already applied the expansion of the disturbing function by interpolation later used by \textsc{Hansen} (cf. \textsc{Gauss} to \textsc{Hansen}, 11 March 1843). The method also underlies the later calculation of the perturbations of Pallas. Only the numerical calculations could be found in the same notebook, and the expansions were reconstructed from them. As notes [2]---[5] were therefore written entirely afresh, they are printed in small type. The only material from the original is the values of \(N\), \(\sin J\), \(\AscendingNode\), and the explanation of the meanings of \(\alpha,\varepsilon,\varepsilon'\) on p. 402, equation 2) and the value of the constant in equation 3) on p. 403, and the numerical values on pp. 405---407, with the exception of those on p. 405, lines 9---5 from the bottom, and of the coefficients of \(\cos(3D+\text{\GaussGlyph{26B3}{GaussCeres.pdf}}-\AscendingNode+M)\) on p. 406, lines 11---15, which were supplied by the editor. Here \textsc{Gauss} calculated only the perturbations in latitude. Only the very beginning of the application to the perturbations of the radius vector and longitude was found, and \textsc{Gauss} then turned to the perturbations of Pallas. The results are given in the letter to \textsc{Olbers} of 2 July 1805. They did not appear in print at the time.

On the whole, \textsc{Gauss}'s work on Ceres has the character of preliminary work for his extensive investigations of Pallas, which helps explain why certain points are treated more fully there than here.

See also the individual communications on the progress of \textsc{Gauss}'s investigations already printed in vol. VI. Minor inaccuracies were corrected in several places.
\par\nobreak\smallskip
{\raggedleft\textsc{Brendel}.\par}
\nobreak\smallskip
{\centering\rule{.38\linewidth}{.4pt}\par}
\endgroup

\clearpage
\thispagestyle{empty}
\SourceLeaf{417}\pdfbookmark[0]{Perturbations of Pallas}{en-pallas}\hypertarget{en-pallas}{}\zlabel{en-pallas}
\vspace*{1.6in}
\begin{center}{\Large PERTURBATIONS OF PALLAS.\par}\end{center}
\clearpage
\fancyhead[L]{\small PERTURBATIONS OF PALLAS}
\SourceLeaf{419}\pdfbookmark[1]{I. Correspondence}{en-pallas-briefwechsel}
\begin{center}
{\large [I. CORRESPONDENCE.]\par}
\bigskip
\pdfbookmark[2]{Gauss to Olbers, 3 January 1806}{en-pallas-brief-18060103}
\textsc{Gauss} to \textsc{Olbers}, Braunschweig, 3 January 1806.
\end{center}
\noindent\hspace*{\parindent}.\quad.\quad.\quad.\quad.\quad Some chance circumstances led me a while ago to begin working out various investigations on the theory of interpolation\HistoricalNoteEight{See vol. III, p. 265.]}. I thought I could fit this into one or a couple of sheets. It has now grown to 4, which might fill 8 in print. It is precisely the latter, larger half that I find essential and very useful in my method for calculating perturbations. I would therefore like an opportunity to have that paper printed somewhere beforehand.\quad.\quad.\quad.\quad.\quad.
\par\bigskip
\begin{center}
\pdfbookmark[2]{Gauss to Olbers, 6 August 1810}{en-pallas-brief-18100806}
\textsc{Gauss} to \textsc{Olbers}, Göttingen, 6 August 1810.
\end{center}
\noindent\hspace*{\parindent}.\quad.\quad.\quad.\quad.\quad I have begun writing a paper\HistoricalNoteDouble{See vol. VI, p. 1.]} for the Society on my calculations concerning Pallas. Besides the numerical results, it will contain my method for determining a planetary orbit from 4 oppositions (more precisely, the elliptic elements from 4 longitudes in the orbit), as well as the shortcuts I use in the method of least squares. These may be of some interest to you. If the deadline for the Paris prize problem were 4 months further away, I might still enter now. As things stand, the time is too short, and for 10 months I have had neither the inclination nor the courage for any \SourceLeaf{420}somewhat lengthy, sustained work. Even so, I now intend, in some 4 or 5 separate memoirs for the Society, to work out all parts of the method by which I believe the perturbations of Pallas can be calculated efficiently.
\par\bigskip
\begin{center}
\pdfbookmark[2]{Gauss to Olbers, 24 October 1810}{en-pallas-brief-18101024}
\textsc{Gauss} to \textsc{Olbers}, 24 October 1810.
\end{center}
\noindent\hspace*{\parindent}.\quad.\quad.\quad.\quad.\quad Soon I shall read to the Society the paper\HistoricalNoteEight{See vol. VI, p. 1.]} on Pallas that I believe I once mentioned to you. You will then find a detailed account of it in our Anzeigen. It also contains some theory. I develop my method, already in use for several years, for determining an elliptical orbit from 4 oppositions, a kind of supplement to the 2nd section of the 2nd book of my Theoria. I also explain a practical device that considerably shortens the otherwise laborious elimination in the method of least squares.\quad.\quad.\quad.\quad.\quad.\quad I may therefore soon start calculating the perturbations of one of the new planets more fully. If I knew that the Institute would extend the deadline for the prize problem once more, I should be inclined to choose {\GaussGlyph{26B4}{GaussPallas.pdf}}. Otherwise {\GaussGlyph{26B3}{GaussCeres.pdf}} must rightly take precedence. Its 8th {\GaussWasy{87}} will soon be observed, so that a more satisfactory result can be expected there too. With {\GaussGlyph{26B4}{GaussPallas.pdf}} I should probably begin by treating the elements as variable and determining their perturbations over 7 years by quadratures. For this I have devised formulas that seem to me somewhat more convenient than \textsc{Laplace}'s. If I then succeed, as I expect to, in reconciling the 6 oppositions observed so far, which can no longer be fitted into a single ellipse at all, I should use the method I devised 4 or 5 years ago to calculate the perturbations in the usual form, as periodic perturbations of the longitude, latitude and radius vector, or better still of its logarithm.\quad.\quad.\quad.\quad.\quad.
\par

\par\bigskip
\SourceLeaf{421}
\begin{center}
\pdfbookmark[2]{Gauss to Olbers, 26 November 1810}{en-pallas-brief-18101126}
\textsc{Gauss} to \textsc{Olbers}, 26 November 1810.
\end{center}
\noindent\hspace*{\parindent}I believe I already wrote to you in my last letter that I intended to undertake a study\HistoricalNoteEight{See p. 473 of this volume.]} of the perturbations of Pallas by Jupiter. I meant to work out their magnitude for the years from 1803 to 1811 alone, leaving aside their general theory. The calculation of three sets of elliptic elements from the oppositions of 1803, 1804, 1805, 1807 — 1804, 1805, 1807, 1808 — 1805, 1807, 1808, 1809 showed how strong the effect of the perturbations was. Judge for yourself from the following samples:
\begin{center}
\begingroup\footnotesize\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.2}
\begin{tabular}{lccc}
Perihelion 1803\ .\,.\,.\,.\,.\,.\,.\,. & \(121^{0}\,3'11''\) & \(121^{0}\,5'22''\) & \(120^{0}58'\,5''\)\\
\(\varphi\)\ .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & \(14^{0}10'59''\) & \(14^{0}10'\,4''\) & \(14^{0}\,9'37''\)\\
Mean daily motion.\ .\,.\,. & \(770''{,}214\) & \(770''{,}447\) & \(770''{,}926.\)\\
\end{tabular}\endgroup
\end{center}
\par
\noindent\hspace*{\parindent}I became curious whether these six oppositions could be reconciled much better if Jupiter's perturbations were taken into account. I confess that work of this kind, unpleasant in itself, had held too little interest for me as long as a single ellipse represented all the observations, and even the prize of 6000 francs could hardly have tempted me to it. I have now taken heart and set about the work. After devoting most of my available time to it for 4 weeks, I have finished the main part, so that, unless my calculations contain major errors, I may hope soon to reap the fruits. I thought it most convenient to treat the elements as variable and to compute their daily changes due to Jupiter at intervals of 50 days for a period of more than 8 years. I began by developing formulas of my own, or rather by putting those I had developed several years ago into the most manageable form I could. I found \textsc{Laplace}'s far too cumbersome and would certainly have needed two or three times as long with his as with mine. I calculated Jupiter's positions from \textsc{Bouvard}'s tables (using a particular device\HistoricalNoteDouble{See p. 475 of this volume.]}) \SourceLeaf{422}and the positions of Pallas from a 4th set of elements fitted as closely as possible to all the oppositions. Today I have at last finished those 61 daily changes for each of the six elements. There remain the mechanical integration (little more than addition) and the fresh calculation of the fundamental elements which, combined with the resulting perturbations, best represent the oppositions. These perturbations are much more considerable than I thought, and particularly strong in 1809, when Jupiter was in heliocentric conjunction with Pallas. I therefore expect my ephemeris to be considerably off at the next opposition. \textsc{Harding} recently looked for Pallas but is still unsure whether he found it. If you observe it, I would be much obliged if you would let me know promptly. The daily motion will now be more than \(2''\) greater than in 1803. The angle \(\varphi\), which has steadily decreased, will probably be \(13'\) smaller, and the perihelion has probably also receded by \(20'\) or \(30'\), etc. If the agreement with the six previous oppositions and the 7th next year proves satisfactory to me, I may also undertake the general theory, although the immense amount of mechanical computation it entails is very discouraging. Jupiter's perturbations are so predominant that those of the other planets may be left aside for the time being.\quad.\quad.\quad.\quad.\quad.
\par
\noindent\hspace*{\parindent}If, by putting in a word in Paris, you should bring about a further extension of the deadline for the prize problem, that would give me one more reason to undertake the work just mentioned. The success of my present work must, however, be the first condition. In a fortnight I shall know where I stand, at least with respect to the observations already made. I shall then be doubly curious about the forthcoming ones, which will first show the full strength of the perturbations suffered at the conjunction.\quad.\quad.\quad.\quad.\quad.
\par
\noindent\hspace*{\parindent}P. S. Before closing this letter I have also completed the integration of the perturbation of the inclination, which is the least considerable. If I set the inclination for the 1st opposition
\begin{center}in 1803\quad at\quad \(34^{0}37'47'',\)\end{center}
then it is
\SourceLeaf{423}
\begin{center}
\begin{tabular}{lc}
1804 & \(34^{0}37'36''\)\\
1805 & \(34^{0}37'12''\)\\
1807 & \(34^{0}37'25''\)\\
1808 & \(34^{0}37'31''\)\\
1809 & \(34^{0}36'40''\)\\
1811 & \(34^{0}35'\,5''.\)\\
\end{tabular}
\end{center}
\par

\par\bigskip
\begin{center}
\pdfbookmark[2]{Gauss to Olbers, 30 November 1810}{en-pallas-brief-18101130}
\textsc{Gauss} to \textsc{Olbers}, 30 November 1810.
\end{center}
\noindent\hspace*{\parindent}I cannot help writing to you at least a few words to say that I have nearly finished the work I wrote to you about recently and that, unless I am entirely mistaken, it will turn out more satisfactorily than I could have hoped. Yesterday I first calculated from the first 4 oppositions the normal elements that, combined with the previously integrated perturbations, reproduced those oppositions exactly. To my great alarm, they differed from the 5th opposition by \(4'\) and from the 6th by \(20'\). This led me to discover an error that had crept into my entire calculation. I had taken the principal part of the perturbation of the mean motion with the wrong sign. Today I put everything right. With the normal elements computed preliminarily in a rough calculation using only the small tables, the differences will be
\begin{center}\begingroup\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{lrrrrrr}
in the 6 longitudes & \(8''\) & \(1''\) & \(8''\) & \(0''\) & \(6''\) & \(5''\)\\
in the 6 latitudes & \(2''\) & \(5''\) & \(6''\) & \(5''\) & \(17''\) & \(3''\)\\
\end{tabular}\endgroup\end{center}
Further refinement is still needed (the latitude of the 5th opposition was, as you know, poorly observed, and I thought it might be off by \(30''\)). The purely elliptic elements that agreed \textls[180]{best} differed
\begin{center}\begingroup\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{lrrrrrr}
in longitude & \(-111''\) & \(+59''\) & \(+20''\) & \(+86''\) & \(+137''\) & \(-217''\)\\
in latitude & \(-8''\) & \(-37''\) & \(0''\) & \(+25''\) & \(+29''\) & \(+83''.\)\\
\end{tabular}\endgroup\end{center}
\par
\noindent\hspace*{\parindent}To give you some idea of the perturbations of the elements, I set down a couple here:
\begin{center}\begingroup\scriptsize\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.2}
\begin{tabular}{lccccccc}
{\GaussWasy{87}}\ .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & 1803 & 1804 & 1805 & 1807 & 1808 & 1809 & 1811\\
\(\left.\begin{gathered}\text{Mean sidereal}\\\text{daily motion}\end{gathered}\right\}\) & \(770''{,}721\) & \(770''{,}389\) & \(770''{,}133\) & \(770''{,}497\) & \(770''{,}154\) & \(768''{,}293\) & \(768''{,}860\)\\
\(\varphi\)\ .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & \(14^{0}12'47''\) & \(11'33''\) & \(10'59''\) & \(10'10''\) & \(8'10''\) & \(1'35''\) & \(13^{0}58'57''.\)\\
\end{tabular}\endgroup\end{center}
\par

\par\bigskip
\SourceLeaf{424}
\begin{center}
\pdfbookmark[2]{Gauss to Olbers, 13 December 1810}{en-pallas-brief-18101213}
\textsc{Gauss} to \textsc{Olbers}, 13 December 1810.
\end{center}
\noindent\hspace*{\parindent}My last two letters crossed yours. Since then I have finished my work on the perturbations of Pallas by Jupiter and obtained agreement beyond my boldest expectations. Here are the differences:
\begin{center}\begingroup\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{lrrrrrr}
& 1803 & 1804 & 1805 & 1807 & 1808 & 1809\\
Mean long. & \(+1''{,}3\) & \(-3''{,}8\) & \(+3''{,}9\) & \(-3''{,}3\) & \(+3''{,}2\) & \(-1''{,}4\)\\
Helioc. lat. & \(-1''{,}0\) & \(+4''{,}1\) & \(+6''{,}0\) & \(+3''{,}9\) & \(-16''\) & \(-3''{,}9.\)\\
\end{tabular}\endgroup\end{center}
\par
\noindent\hspace*{\parindent}In calculating the perturbations I used the elements that appear in the enclosed sheets\HistoricalNoteEight{Vol. VI, p. 63.]} on p. [1971] as No. IV. I have begun to repeat the entire calculation once more, dividing the period from 1803 to 1811 into seven or eight periods and using for each the particular elements given by my first calculation. But how astonished you will be, as I am, when I tell you that my ephemeris in the October issue of the M. C. is now more than \(1^{0}\) off, if I can rely on the results of the perturbation calculations! I believe I am sure of my ground, but the calculation is so lengthy that I shall have no real peace of mind until Pallas is found again. I am now impatient for favorable weather. If you are luckier in Bremen, you might look for it there too. According to the perturbed elements, the R.A. on 19 Dec. should be smaller by \(1^{0}10'\), on 10 Jan. by \(1^{0}40'\), and the southerly declination should be greater by \(12'\,.\,.\,.\,10'\) than in the ephemeris. At the {\GaussWasy{86}} in 1809 with {\GaussWasy{88}}, {\GaussGlyph{26B4}{GaussPallas.pdf}} was perturbed very severely. If my calculations are confirmed to my satisfaction here too, I may treat Juno and Vesta similarly.
\par
\noindent\hspace*{\parindent}The paper whose notice I enclose will soon be printed.\quad.\quad.\quad.\quad.\quad.
\par

\par\bigskip
\SourceLeaf{425}
\begin{center}
\pdfbookmark[2]{Olbers to Gauss, Bremen, 19 December 1810}{en-pallas-brief-18101219}
\textsc{Olbers} to \textsc{Gauss}, Bremen, 19 December 1810.
\end{center}
\noindent\hspace*{\parindent}\{.\quad.\quad.\quad.\quad.\quad I hope soon, perhaps this very week, to find an opportunity to write to \textsc{Delambre}, and I shall of course try to learn, without compromising you in the least, whether the deadline for the prize problem on the perturbations of {\GaussGlyph{26B4}{GaussPallas.pdf}} might yet be extended.\}
\par\Needspace{7\baselineskip}\bigskip
\begin{center}
\pdfbookmark[2]{Gauss to Schumacher, Göttingen, 6 January 1811}{en-pallas-brief-18110106}
\textsc{Gauss} to \textsc{Schumacher}, Göttingen, 6 January 1811.
\end{center}
\noindent\hspace*{\parindent}.\quad.\quad.\quad.\quad.\quad If the Paris Institute sets the perturbations of Pallas as a prize problem for the fourth time, I am not entirely disinclined to consider taking it up, since the subject has now become of interest to me in its own right. I doubt, however, that this will happen. Since you read the Moniteur yourself there, I ask you to be so kind as to let me know if you come across anything on the subject in its pages over the next few days.
\par\bigskip
\begin{center}
\pdfbookmark[2]{Olbers to Gauss, Bremen, 26 January 1811}{en-pallas-brief-18110126}
\textsc{Olbers} to \textsc{Gauss}, Bremen, 26 January 1811.
\end{center}
\noindent\hspace*{\parindent}\{.\quad.\quad.\quad.\quad.\quad It gave me the greatest pleasure to see from the Moniteur that the deadline for the 6000-franc prize for the perturbations of Pallas has been extended until 1 October 1816, with the provision that the prize shall be awarded to the first paper received during this period that meets the intentions and requirements of those who set the prize problem. Now I have no doubt\quad.\quad.\quad. that, after your remark, which gave me such pleasure, you will undertake the complete solution of this problem.\quad.\quad.\quad.\quad.\quad.\}
\par

\par\Needspace{7\baselineskip}\bigskip
\begin{center}
\pdfbookmark[2]{Schumacher to Gauss, Hamburg, 31 June 1811}{en-pallas-brief-18110631}
\textsc{Schumacher} to \textsc{Gauss}, Hamburg, 31 June 1811.
\end{center}
\noindent\hspace*{\parindent}\{I have only now seen the Moniteur of 9 June 1811, and I hasten to write to you with more details about the prizes, if you have not already heard. Two papers on the perturbations of Pallas have been submitted. One is given no consideration at all, while the other shows considerable expertise in analysis, yet has failed to meet the requirements. The deadline has therefore been extended by a further 5 years, until 1 \SourceLeaf{426}June 1816, and the Institute will award the prize to the first paper received within that time that meets the conditions in full. The prize remains the same, namely 6000 francs.\}
\par

\par\Needspace{7\baselineskip}\bigskip
\begin{center}
\pdfbookmark[2]{Gauss to Olbers, Göttingen, 12 August 1811}{en-pallas-brief-18110812}
\textsc{Gauss} to \textsc{Olbers}, Göttingen, 12 August 1811.
\end{center}
\noindent\hspace*{\parindent}. . . . .\quad I waited to write to you . . . .\ so that I could add something more about your Pallas. I pass over some things that you will find in one of the next issues of our Gel. Anz.\HistoricalNoteEight{Vol. VI, p. 327.]} (I believe the one dated 17 Aug.), so as to mention only some of the general perturbation results. In the first calculation I finished working out the perturbations of the inclination and of the longitude of the line of nodes (the least laborious part), and I also checked the former at the 7 oppositions (for which my earlier work gives the elements). Poor agreement at first, until I found that 2 equations had the wrong sign. They now agree to my satisfaction. I shall also finish checking the \(\AscendingNode\) in a few days, and then I intend to tackle the eccentricity, about a month's work. To give you some idea of the results, I enclose the 40 perturbation equations for the inclination. I have retained only what exceeded one arcsecond. A few small correction terms depending on 9 times and 10 times Jupiter's longitude might still be added\HistoricalNoteDouble{The terms of \(\delta i\) given on p. 518 of this volume follow here.]}.\quad . . . . .
\par
The 80 equations for inclination and \(\AscendingNode\) could be combined into 40 for latitude, but I do not think anything is gained, for if one allows the elements themselves to be perturbed, one can without hesitation treat the same perturbed elements as valid for several months. One therefore needs to calculate the perturbations for 6 elements only once a year (perhaps about 300—400 equations in all). If, however, one applies only secular changes to the elements and applies the periodic changes to latitude, longitude and radius vector (perhaps close to 200 in all), these would presumably have to be calculated for at least 6 different positions in a year to allow interpolation. But in the \SourceLeaf{427}future one can proceed as one wishes, provided one first has all the perturbations \textls[180]{in some form}.
\par

\par\Needspace{7\baselineskip}\bigskip
\begin{center}
\pdfbookmark[2]{Olbers to Gauss, Bremen, 5 April 1812}{en-pallas-brief-18120405}
\textsc{Olbers} to \textsc{Gauss}, Bremen, 5 April 1812.
\end{center}
\noindent\hspace*{\parindent}\{. . . . .\quad I am absolutely delighted by the exceedingly remarkable results you tell me of from your profound investigations of the orbit of Pallas. I too certainly consider your discovery that \(18\text{\GaussWasy{88}}\) is exactly \(=7\text{\GaussGlyph{26B4}{GaussPallas.pdf}}\) one of the most remarkable made in the solar system in a long time. — But what of Ceres? Does it have an appreciable equation depending on \(18\text{\GaussWasy{88}}-7\text{\GaussGlyph{26B3}{GaussCeres.pdf}}\)? Might similar equations of the form \(m\text{\GaussWasy{88}}=n\text{\GaussGlyph{26B3}{GaussCeres.pdf}}\), etc., be found for it and the other small planets as well?\quad . . . . .\}
\par\Needspace{7\baselineskip}\bigskip
\begin{center}
\pdfbookmark[2]{Gauss to Bessel, Göttingen, 5 May 1812}{en-pallas-brief-18120505}
\textsc{Gauss} to \textsc{Bessel}, Göttingen, 5 May 1812.
\end{center}
\noindent\hspace*{\parindent}. . . . .\ I have been occupied chiefly with the perturbations of Pallas by Jupiter. You will have read something about them in No. 67 of our Gelehrten Anzeigen. I am glad to tell you the remarkable result set down there in cipher, but ask that for the time being it remain \textls[180]{entirely between the two of us}. It is that the mean motions of {\GaussWasy{88}} and {\GaussGlyph{26B4}{GaussPallas.pdf}} stand in the \textls[180]{rational} ratio \(7:18\), which is continually restored \textls[180]{exactly} by Jupiter's action, as with the rotation period of our Moon. I have already begun a second calculation of the periodic perturbations.\quad . . . . .
\par\Needspace{7\baselineskip}\bigskip
\begin{center}
\pdfbookmark[2]{Olrers to Gauss, Paris, 12 May 1812}{en-pallas-brief-18120512}
\textsc{Olrers} to \textsc{Gauss}, Paris, 12 May 1812.
\end{center}
\noindent\hspace*{\parindent}\{. . . . .\quad \textsc{Laplace} asks in great detail about you and your work on Pallas. He seems very curious about your method, about which I could tell him nothing, nor did I wish to. You cannot imagine how enthusiastically he and all the others . . . . .\ welcomed the hope of persuading you . . . . .\ to accompany me on one of my future journeys to Paris.\quad . . . . .\}
\par

\par\Needspace{7\baselineskip}\bigskip
\begin{center}
\pdfbookmark[2]{Gauss to Olbers, Göttingen, 8 April 1813}{en-pallas-brief-18130408}
\textsc{Gauss} to \textsc{Olbers}, Göttingen, 8 April 1813.
\end{center}
\SourceLeaf{428}\noindent\hspace*{\parindent}. . . . .\quad I have made quite some progress with the perturbations of Pallas. Only one element remains, the epoch. For the perihelion there are (from {\GaussWasy{88}}) 183 equations that exceed \(0''{,}1\). Once the epoch is dealt with as well, I may perhaps still undertake at least a \textls[180]{trial} set of tables. 800 equations are admittedly daunting, but the circumstance that \(7\text{\GaussGlyph{26B4}{GaussPallas.pdf}}=18\text{\GaussWasy{88}}\) (as closely as possible) allows a considerable shortcut. In the meantime Mr \textsc{Nicolai} will probably finish the perturbations by {\GaussWasy{89}}, and perhaps another very able pupil of mine, Mr \textsc{Encke}, will undertake the perturbations by {\raisebox{-0.2ex}{\GaussWasy{26}}}. If your time permits, please also help look for {\GaussGlyph{26B4}{GaussPallas.pdf}} soon.\quad . . . . .
\par\Needspace{7\baselineskip}\bigskip
\begin{center}
\pdfbookmark[2]{Gauss to Olbers, Göttingen, 2 July 1813}{en-pallas-brief-18130702}
\textsc{Gauss} to \textsc{Olbers}, Göttingen, 2 July 1813.
\end{center}
\noindent\hspace*{\parindent}. . . . .\quad The perturbations of Pallas by Jupiter, so far as I intended to calculate them, are now mostly finished. Much of the numerical calculation for the oppositions to date, however, is still outstanding.\quad . . . . .
\par

\par\Needspace{7\baselineskip}\bigskip
\begin{center}
\pdfbookmark[2]{Gauss to Olbers, Göttingen, 23 April 1814}{en-pallas-brief-18140423}
\textsc{Gauss} to \textsc{Olbers}, Göttingen, 23 April 1814.
\end{center}
\noindent\hspace*{\parindent}. . . . .\quad I have already written to you about how closely the 9 oppositions of Pallas agree with my perturbation calculations. Still, the differences remain too large for my liking. The perturbations by Saturn and Mars may perhaps reduce them a little further, but from a rough estimate I have made, the reduction will be slight. It does seem somewhat questionable to give weight to results whose determination required numerical calculation of about 1000 equations for each opposition. Yet all 9000 of these calculations were done twice, and I took the greatest care in calculating the equations themselves. I therefore consider it hardly doubtful that my value for Jupiter's mass still needs correction. To find the true value of that correction, it is essential first to remove the perturbations by Saturn and Mars. \textsc{Nicolai} has nearly finished the former, and I have begun the latter. Still, I could not resist my impatience to see how far those differences could be reduced (still without taking the perturbations by {\GaussWasy{89}} \SourceLeaf{429}and {\raisebox{-0.2ex}{\GaussWasy{26}}} into account) if Jupiter's mass itself were treated as an unknown quantity. To my great surprise I found that the agreement improves to a \textls[180]{quite extraordinary} degree. Here are the differences in longitude
\begin{center}
\begingroup\small\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}rrrrrrrrc@{}}
\multicolumn{9}{l}{with the old mass of {\GaussWasy{88}}}\\[2pt]
\(-0''{,}5\)&\(-21''{,}0\)&\(-13''{,}2\)&\(+19''{,}6\)&\(-25''{,}2\)&\(+16''{,}6\)&\(+4''{,}5\)&\(-27''{,}7\)&—\\[4pt]
\multicolumn{9}{l}{with the corrected mass}\\[2pt]
\(+3{,}5\)&\(-3{,}1\)&\(+2{,}3\)&\(-0{,}5\)&\(+1{,}3\)&\(-5{,}9\)&\(+1{,}9\)&\(-7{,}1\)&—
\end{tabular}\endgroup
\end{center}
\begin{center}
\begingroup\small\setlength{\tabcolsep}{2pt}
\begin{tabular}{@{}cccccccr@{}}
mean&error&without&correction&of the&mass&. . . . . .&\(17''{,}3\)\\
»&»&with&»&»&»&. . . . . .&\(4{,}3\).
\end{tabular}\endgroup
\end{center}
\par By mean error I mean the square root of the mean value of the square of the error, i.\,e.\ of the sum of the squares divided by their number. The sum of the squares is
\begin{center}
\begin{tabular}{@{}lcr@{}}
without correction&. . . . . .&2684\\
with correction&. . . . . .&167.
\end{tabular}
\end{center}
\par The latitudes, too, which already agreed quite well without the correction, agree a little better with one another after applying it:
\begin{center}
\begin{tabular}{@{}lcccr@{}}
[without correction]&mean&error&. . . . . .&\(5''{,}5\)\\
{}[with correction]&»&»&. . . . . .&\(4{,}0\).
\end{tabular}
\end{center}
\par The correction to the mass is \(\frac{1}{43}\) of the old value, and is an increase. This result is admittedly still uncertain, but I suspect that, once {\GaussWasy{89}} and {\raisebox{-0.2ex}{\GaussWasy{26}}} have been taken into account, it will still be at least \(\frac{1}{60}\). I hear that \textsc{Laplace} himself, in edition IV of the Expos. (which I have yet to see), increased the old mass somewhat on the basis of the observations of Saturn, though only very slightly. I believe that Pallas (especially if more oppositions can first be used) must yield more reliable results here. I should like the above communication to remain between us for the present. The old determination was based solely on the 4th satellite of Jupiter, whose distance \textsc{Laplace} took as \(8'16''\). \textsc{Triesnecker} found \(1\frac{1}{2}''\) more, and one would have to add another \(1\frac{1}{2}''\) to obtain my value for the mass.
\par

\par\Needspace{7\baselineskip}\bigskip
\begin{center}
\pdfbookmark[2]{Gauss to Bessel, Göttingen, 18 May 1814}{en-pallas-brief-18140518}
\textsc{Gauss} to \textsc{Bessel}, Göttingen, 18 May 1814.
\end{center}
\SourceLeaf{430}\noindent\hspace*{\parindent}. . . . .\quad I have completed the perturbations of Pallas by Jupiter, so far as I wished to calculate them. The first 9 oppositions can already be reconciled fairly well with these perturbations alone, but, strangely enough, \textls[180]{incomparably} better still, so that the errors \textls[180]{average} only \(4''\text{—}5''\), \(\BareRoot{\frac{\text{sum of squared errors}}{\text{number}}}\mathpunct{\raisebox{.45ex}{,}}\) if Jupiter's mass is increased by an appreciable amount. This can be judged better once the perturbations by Saturn, which have also been completed, are taken into account. I have now also begun the perturbations by Mars, which are admittedly numerous but nearly all very small. There is one of \(10''\), however, which in future will provide the best means of determining the mass of Mars.\quad . . . . .
\par

\par\Needspace{7\baselineskip}\bigskip
\begin{center}
\pdfbookmark[2]{Gauss to Olbers, Göttingen, 15 June 1814}{en-pallas-brief-18140615}
\textsc{Gauss} to \textsc{Olbers}, Göttingen, 15 June 1814.
\end{center}
\noindent\hspace*{\parindent}. . . . .\quad Things are going strangely with Pallas. \textsc{Nicolai} has finished the numerical calculation of the perturbations by Saturn for the 9 oppositions, but it makes the previous fine agreement somewhat worse. The need to increase Jupiter's mass nevertheless remains certain, and the increase becomes a little greater, namely \(=\frac{1}{40}\mathpunct{\raisebox{.3ex}{.}}\) Without correcting Jupiter's mass, the best possible agreement in longitude is as follows:
\begin{center}
\begingroup\small\setlength{\arraycolsep}{3pt}
\(\underbrace{\begin{array}{@{}rrrrrrrrr@{}}
-6''{,}7&-27''{,}7&-4''{,}2&+28''{,}7&+31''{,}0&-18''{,}7&-6''{,}5&-33''{,}3&+0''{,}1
\end{array}}\)\par
Sum of the squares . . . . . . 4110\par\smallskip
Mean error \(=\BareRoot{\frac{4110}{9}}=21''\).
\endgroup
\end{center}
\par With Jupiter's mass increased by \(\frac{1}{40}\), however:
\begin{center}
\begingroup\small\setlength{\arraycolsep}{3pt}
\(\underbrace{\begin{array}{@{}rrrrrrrrr@{}}
-2''{,}3&-9''{,}8&+11''{,}3&+8''{,}5&+5''{,}1&-8''{,}8&-5''{,}7&-5''{,}7&+7''{,}4
\end{array}}\)\par
Sum of the squares \(=525\), which by a slight refinement can be reduced further to 503, so that the mean error becomes \(=7''{,}5\).
\endgroup
\end{center}
\par The latitudes, on the other hand, agree very well and still a little better than before the perturbations by {\GaussWasy{89}} were included, as follows:
\begin{center}
\begingroup\small\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}rrrrrrrrr@{}}
\(+5''{,}8\)&\(-0''{,}1\)&\(-2''{,}0\)&\(-3''{,}2\)&\(-8''{,}5\)\footnotemark&\(-1''{,}7\)&\(-8''{,}2\)&\(+1''{,}2\)&\(-4''{,}3\).
\end{tabular}
\endgroup
\end{center}
\footnotetext{The {\GaussWasy{87}} poorly observed in latitude.}
\par\SourceLeaf{431}I leave open whether an error may have crept into one of the elements in Mr \textsc{Nicolai}'s calculation of the longitudes. It is certainly strange that if I reverse the sign of all the perturbations of the epoch, the agreement becomes \textls[180]{far} better and the sum of the squares of the errors is only about 200. I have suggested a way for Mr \textsc{Nicolai} to check this. I shall hardly finish the perturbations by Mars in less than \(\frac{1}{2}\) year, although they are very small. I am bent on completing them in such a way that nothing is left to be desired.
\par

\par\Needspace{7\baselineskip}\bigskip
\begin{center}
\pdfbookmark[2]{Gauss to Olbers, Göttingen, 25 September 1814}{en-pallas-brief-18140925}
\textsc{Gauss} to \textsc{Olbers}, Göttingen, 25 September 1814.
\end{center}
\noindent\hspace*{\parindent}. . . . .\quad My work on the perturbations of Pallas has been entirely at a standstill for some time, but I shall soon return to it and work out the theory. The coming opposition looks likely to fit in very well. I am curious whether Saturn will once again spoil that fine agreement a little even after this opposition has been included.\quad . . . . .
\par

\par\Needspace{7\baselineskip}\bigskip
\begin{center}
\pdfbookmark[2]{Gauss to Olbers, Göttingen, 31 December 1814}{en-pallas-brief-18141231}
\textsc{Gauss} to \textsc{Olbers}, Göttingen, 31 December 1814.
\end{center}
\noindent\hspace*{\parindent}. . . . .\quad You have probably read a brief notice about the latest opposition of Pallas in our Gel. Anz. Since then I have fitted the elements more closely still and find the following differences:
\begin{center}
\begingroup\small\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}lrrrr@{}}
&\multicolumn{2}{c}{Old mass of Jupiter \(\left[\frac{1}{1067{,}09}\right]\)}&\multicolumn{2}{c}{Mass of Jupiter increased by \(\frac{1}{64}\)}\\[3pt]
&\multicolumn{1}{c}{Mean long.}&\multicolumn{1}{c}{Hel. lat.}&\multicolumn{1}{c}{Mean long.}&\multicolumn{1}{c}{Hel. lat.}\\
I.&\(-2''{,}6\)&\(-5''{,}1\)&\(+4''{,}4\)&\(-3''{,}0\)\\
II.&\(-11{,}2\)&\(-12{,}2\)&\(+1{,}8\)&\(-8{,}5\)\\
III.&\(-17{,}3\)&\(-0{,}5\)&\(-5{,}9\)&\(-3{,}3\)\\
IV.&\(+3{,}2\)&\(-6{,}7\)&\(-10{,}8\)&\(-6{,}1\)\\
V.&\(+22{,}8\)&\(+9{,}0\)&\(+3{,}3\)&\(+11{,}5\)\\
VI.&\(+23{,}8\)&\(-3{,}4\)&\(+1{,}1\)&\(-0{,}5\)\\
VII.&\(+16{,}8\)&\(-7{,}2\)&\(+13{,}2\)&\(-5{,}4\)\\
VIII.&\(-17{,}9\)&\(+4{,}5\)&\(-1{,}2\)&\(+2{,}2\)\\
IX.&\(-9{,}6\)&\(-0{,}1\)&\(-4{,}0\)&\(-0{,}7\)\\
X.&\(-7{,}7\)&\(+2{,}2\)&\(-2{,}0\)&\(+5{,}5\)\\
Sum of sq.&2284&391&381&325.
\end{tabular}
\endgroup
\end{center}
\par\SourceLeaf{432}Here, however, only the perturbations by Jupiter as calculated by what I call the \textls[180]{special} calculation (carried forward from one year to the next by mechanical quadrature) [are taken as the basis]. The calculation by my general formulas, as well as that of the perturbations by Saturn, is still unfinished. It takes several months each time. I shall soon work out my method and make it known in one way or another, so as finally to be rid of a task whose good results have rewarded me, but which in itself is all too burdensome.
\par

\par\Needspace{7\baselineskip}\bigskip
\begin{center}
\pdfbookmark[2]{Olbers to Gauss, Bremen, 25 January 1815}{en-pallas-brief-18150125}
\textsc{Olbers} to \textsc{Gauss}, Bremen, 25 January 1815.
\end{center}
\noindent\hspace*{\parindent}\{. . . . .\quad Has the discrepancy been cleared up, given that the perturbations by Saturn seemed to disrupt the excellent agreement among the oppositions of Pallas, which according to your last communication had been restored when Jupiter's mass was slightly increased? — I do hope . . . . . you will communicate your method to the Paris Institute. The prize was kept open so long solely on your account. I hear nothing from Paris at present.\quad . . . . .\}
\par

\par\Needspace{7\baselineskip}\bigskip
\begin{center}
\pdfbookmark[2]{Gauss to Olbers, Göttingen, 8 January 1816}{en-pallas-brief-18160108}
\textsc{Gauss} to \textsc{Olbers}, Göttingen, 8 January 1816.
\end{center}
\noindent\hspace*{\parindent}. . . . .\quad If the {\GaussGlyph{26B4}{GaussPallas.pdf}} prize has by now been awarded or withdrawn, I would now consider publishing my theory either in instalments in the Comm. or in a separate work.\quad . . . . .
\par

\par\Needspace{7\baselineskip}\bigskip
\begin{center}
\pdfbookmark[2]{Gauss to Olbers, Göttingen, 16 February 1816}{en-pallas-brief-18160216}
\textsc{Gauss} to \textsc{Olbers}, Göttingen, 16 February 1816.
\end{center}
\noindent\hspace*{\parindent}. . . . .\quad I am much obliged for the information you sent from the Conn. des tems 1818. I shall leave \textsc{Laplace}'s calculation of the reliability of the value for Jupiter's mass aside, since it depends on his theory of perturbations, in which the accuracy of the results is uncertain. In future the new planets will give us the most accurate knowledge of Jupiter's mass. After centuries have passed, \textsc{Halley}'s comet and yours will also contribute.\quad . . . . .
\par

\par\Needspace{7\baselineskip}\bigskip
\begin{center}
\pdfbookmark[2]{Olbers to Gauss, Bremen, 7 March 1816}{en-pallas-brief-18160307}
\textsc{Olbers} to \textsc{Gauss}, Bremen, 7 March 1816.
\end{center}
\noindent\hspace*{\parindent}\SourceLeaf{433}\{. . . . .\quad For now I hasten only to give you further details of the Paris prize problem, in case you have not yet heard. The decision on the prize for the perturbations of the planets, especially Pallas, has again been postponed until 1817. The papers must, however, be submitted before 1 October 1816.
\par The prize question was: »The theory of planets whose eccentricity and inclination are too great for us to be able to calculate their perturbations accurately by the methods already known.« The Class asks for no numerical application, only analytical formulas, but arranged in such a way that a skilled calculator can apply them with confidence either to the planet Pallas or to another of the planets newly discovered or still to be discovered. — Only two papers were received, and their authors paid insufficient attention to the aim the Class had stated in the prize announcement. Both (especially one of them) still passed over too many analytical developments, which mathematicians would first have to carry out to be able to understand and assess the solution of the problem they have given. They have been too remiss in coming down to the level of the calculator who might now wish to construct tables for Pallas or some other planet. The supplements they submitted at various times are far from removing all these difficulties. From these supplements and the notes submitted by the anonymous authors, the Class saw that they had not had time to undertake all the necessary developments. It also considers that the same cause may have kept other mathematicians with the ability and skill to treat this difficult subject from entering for the prize, and has therefore postponed the award until January 1817. — The prize is double, a gold medal worth 6000 francs.\quad\mbox{. . . . .\}}
\par

\par\SourceLeaf{434}\Needspace{7\baselineskip}\bigskip
\begin{center}
\pdfbookmark[2]{Gauss to Olbers, Göttingen, 24 July 1816}{en-pallas-brief-18160724}
\textsc{Gauss} to \textsc{Olbers}, Göttingen, 24 July 1816.
\end{center}
\noindent\hspace*{\parindent}. . . . .\quad This year's opposition of Pallas [XI.] still agrees very well with my theory and confirms the need to increase Jupiter's mass. I now find \(\frac{\text{\GaussActual{2609}{\ensuremath{\odot}}}}{\text{\GaussWasy{88}}}=1050\) and the probable uncertainty in this number very nearly \(=1\); \textsc{Laplace} finds 1070 from Saturn's motion, with a somewhat greater uncertainty; this difference is thus enormous; but I do not believe one is entitled to infer a different chemical affinity from it, since \textsc{Laplace}'s result rests on \textls[180]{his} theory of Saturn, developed by a method whose adequacy may be doubted. Incidentally, I do not yet wish \textls[180]{my} determination of Jupiter's mass to be made known. Each additional opposition of Pallas will increase the accuracy. An enormous amount of work, to be sure, since the calculation for a single opposition cannot be done in 14 days. I am very curious to see what results Juno will yield soon.\quad . . . . .
\par

\par\Needspace{7\baselineskip}\bigskip
\begin{center}
\pdfbookmark[2]{Gauss to Olbers, Göttingen, 15 February 1817}{en-pallas-brief-18170215}
\textsc{Gauss} to \textsc{Olbers}, Göttingen, 15 February 1817.
\end{center}
\noindent\hspace*{\parindent}. . . . .\quad I have also begun to calculate an auxiliary table for the perturbations of Pallas, a task of about \(\frac{1}{2}\) million digits that I could never have undertaken without the active assistance of some young people, especially Mr. \textsc{Westphal}. More than half is already finished. When the table is complete, I will calculate all the oppositions once again with the utmost care and include the observations from 1802, which have so far been left out altogether. Applying probability theory already gives \textls[180]{my} determination of the mass of {\GaussWasy{88}} the \textls[180]{same} reliability as \textsc{Bouvard}'s has according to \textsc{Laplace}'s calculation. The last opposition has not even been taken into account yet, and it will change the value only very slightly but considerably increase its reliability. The next {\GaussWasy{87}} will do even more. Please also look for {\GaussGlyph{26B4}{GaussPallas.pdf}} as soon as possible.\quad . . . . .
\par

\par\SourceLeaf{435}\Needspace{7\baselineskip}\bigskip
\begin{center}
\pdfbookmark[2]{Gauss to Olbers, Göttingen, 2 December 1817}{en-pallas-brief-18171202}
\textsc{Gauss} to \textsc{Olbers}, Göttingen, 2 December 1817.
\end{center}
\noindent\hspace*{\parindent}. . . . .\quad I believe I have already written to you a few times about the table for making it easier to calculate the amount of Pallas's perturbations on each occasion. Since losing Mr. \textsc{Westphal}'s assistance with it, I have felt inclined to work only slowly on the part that remained, but the table has been complete for some time now. I considered it necessary to use this table to compare all 12 oppositions observed so far once again with normal elements, to derive the resulting 23 equations of condition (in one opposition the latitude is of no use, since only \textsc{David} observed declinations, and his observations were very poor, No. V. of 1808), and to determine the 7 corrections from them (including the one to the mass of {\GaussWasy{88}}). I have now provisionally completed this laborious work (subject to a little refinement). The agreement is indeed astonishing, all the more so because I have not included the perturbations due to Saturn that Mr. \textsc{Nicolai} calculated and that would make the agreement noticeably \textls[180]{worse}. The correction to Jupiter's mass \((+\frac{1}{46})\) is now increasingly confirmed. The sum of the squares of the 12 differences in longitude, which could not be brought below \(4064''\) without this correction, is brought down to \(241''\) with it, and according to my theory of probability the determination of Jupiter's mass from the perturbations of Pallas is now about three times as accurate as that from the observations of Saturn, from which, as is well known, \textsc{Laplace} derived a result that conflicts with mine. Including \textsc{Nicolai}'s perturbations due to Saturn would, incidentally, leave the correction to Jupiter's mass unchanged. Here are the remaining differences:
\begin{center}
\begingroup\small\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}lr r r r r@{}}
&&\multicolumn{1}{c}{Heliocentr.}&\multicolumn{1}{c}{Geocentr.}&\multicolumn{2}{c}{Difference according to \textsc{Carlini}'s}\\
&&\multicolumn{1}{c}{longitude}&\multicolumn{1}{c}{latitude}&\multicolumn{2}{c}{determination of the oppositions}\\[3pt]
I.&1803&\(+0''{,}8\)&\(-1''{,}2\)&\(-5''{,}2\)&\(-30''{,}2\)\\
II.&1804&\(+4{,}0\)&\(-11{,}8\)&\(+4{,}5\)&\(-9{,}8\)\\
III.&1805&\(-2{,}1\)&\(-3{,}8\)&\(-3{,}7\)&\(+3{,}9\)\\
IV.&1807&\(-4{,}6\)&\(-2{,}3\)&\(+1{,}1\)&\(-4{,}5\)\\
V.&1808&\(-5{,}0\)&\(-16{,}5\mathpunct{::}\)&&
\end{tabular}
\endgroup
\end{center}
\SourceLeaf{436}
\begin{center}
\begingroup\small\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}lr r r r r@{}}
&&\multicolumn{1}{c}{Heliocentr.}&\multicolumn{1}{c}{Geocentr.}&\multicolumn{2}{c}{Difference according to \textsc{Carlini}'s}\\
&&\multicolumn{1}{c}{longitude}&\multicolumn{1}{c}{latitude}&\multicolumn{2}{c}{determination of the oppositions}\\[3pt]
VI.&1809&\(+0''{,}7\)&\(-5''{,}1\)&&\\
VII.&1811&\(+2{,}4\)&\(-6{,}6\)&\(+2{,}9\)&\(+6{,}0\)\\
VIII.&1812&\(+10{,}7\)&\(+4{,}8\)&&\\
IX.&1813&\(-0{,}7\mathpunct{\raisebox{1ex}{.}}\)&\(-0{,}8\)&&\\
X.&1814&\(+1{,}8\)&\(-1{,}1\)&&\\
XI.&1816&\(-2{,}7\)&\(-8{,}5\)&&\\
XII.&1817&\(-6{,}5\)&\(+5{,}0\)&&
\end{tabular}
\endgroup
\end{center}
\par These differences are all the less significant because the determinations of several oppositions by other astronomers, e.g. \textsc{Carlini}, often differ from mine by more than the differences above, As appetite comes with eating, I intend to have oppositions II and VIII calculated once again from the observations using my osculating elements. I also intend to have the observations of 1802 analyzed. The longitudes now agree even better than the latitudes, which is no surprise, since the former are heliocentric and the latter geocentric.
\par

\par\Needspace{7\baselineskip}\bigskip
\begin{center}
\pdfbookmark[2]{Gauss to Encke, Göttingen, 25 March 1818}{en-pallas-brief-18180325}
\textsc{Gauss} to \textsc{Encke}, Göttingen, 25 March 1818.
\end{center}
\noindent\hspace*{\parindent}. . . . .\quad I venture once more to call upon your readiness, so often demonstrated, to oblige me with your great skill in computation. I hope that the subject will also be of some interest to you yourself. My table for the perturbations of Pallas is now quite complete. Its ease of use leaves me nothing to desire. With the aid of the table I have compared all 12 oppositions observed so far, from 1803 . . . . 1817, with the elements once again, refined the latter, and obtained splendid agreement. In doing so I made no use at all of the numerous observations from 1802, which only began after the opposition, and I am very eager to know how closely my elements agree with the observations from that year. It may yet be possible to derive the opposition from them, since the comparison can be made with elements that must come so close to the truth that \SourceLeaf{437}even observations somewhat farther removed can be used. Would you therefore be so good as
\begin{quote}
»to compare precisely all the meridian observations\\
»of Pallas from April and May 1802 with the\\
»osculating elements?«
\end{quote}
\par My tables give the following elements. The node and perihelion are referred to the mean equinox of the epoch and are to be regarded as fixed relative to the stars.
\begin{center}
\begingroup\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lr@{}}
\multicolumn{2}{c}{1802 April 19,49214 Göttingen time}\\[3pt]
Mean longitude . . . . . . . . . . . . . .&\(166^0\;44'\;30''{,}43\)\\
Perihelion . . . . . . . . . . . . . . . . .&\(121\;12\;17{,}28\)\\
Ascending node . . . . . . . .&\(172\;27\;35{,}19\)\\
Angle of eccentricity . . . . . . . . . .&\(14\;13\;27{,}83\)\\
Inclination of the orbit . . . . . . . . . . .&\(34\;37\;47{,}88\)\\
Daily mean tropical motion . . . .&\(770''{,}47396\)\\
Logarithm of the semimajor axis . . . .&\(0{,}442\,2173.\)
\end{tabular}
\endgroup
\end{center}
\noindent You may first correct the epoch of longitude so that\quad . . . . .
\par

\par\Needspace{7\baselineskip}\bigskip
\begin{center}
\pdfbookmark[2]{Gauss to Olbers, Göttingen, 31 March 1818}{en-pallas-brief-18180331}
\textsc{Gauss} to \textsc{Olbers}, Göttingen, 31 March 1818.
\end{center}
\noindent\hspace*{\parindent}. . . . .\quad Since my tables [of the perturbations] that Pallas undergoes from Jupiter are now quite complete and the elements have been fitted as closely as possible to all 12 oppositions to date, I have asked Mr. \textsc{Encke} to calculate all the observations from 1802 using these elements. Although you discovered the planet only some time after the opposition, it may still be possible to derive the opposition from the observations now that the elements have been determined so precisely.\quad . . . . .
\par

\par\Needspace{7\baselineskip}\bigskip
\begin{center}
\pdfbookmark[2]{Gauss to Schumacher, Göttingen, 17 March 1822}{en-pallas-brief-18220317}
\textsc{Gauss} to \textsc{Schumacher}, Göttingen, 17 March 1822.
\end{center}
\noindent\hspace*{\parindent}. . . . .\quad As for the tables for Pallas and the latest elements, all the papers relating to them are so scattered that it is quite impossible for me just now to study them again closely enough to give directions for a \SourceLeaf{438}reliable computation. Unless something else intervenes to suspend or prevent the continuation of my measurements this year, the astronomers will have to manage as best they can on this occasion.\quad . . . . .
\par

\par\Needspace{7\baselineskip}\bigskip
\begin{center}
\pdfbookmark[2]{Gauss to Gerling, Göttingen, 8 February 1834}{en-pallas-brief-18340208}
\textsc{Gauss} to \textsc{Gerling}, Göttingen, 8 February 1834.
\end{center}
\noindent\hspace*{\parindent}. . . . .\quad I have begun in the last few days (after a break of several years) to observe Pallas as it approaches opposition. \textsc{Encke}'s ephemeris is off by about 5 min. It is painful to think that my work on the perturbations of Pallas, which I did more than 20 years ago, has thus far had to remain without continuation, development, or publication, and will probably perish with me one day, like so much else. You would scarcely believe how hard it is for me to carry a scientific work through when my time is so divided and I am under the pressure of so many circumstances.\quad . . . . .
\par

\par\Needspace{7\baselineskip}\bigskip
\begin{center}
\pdfbookmark[2]{Encke to Gauss, Berlin, 4 October 1834}{en-pallas-brief-18341004}
\textsc{Encke} to \textsc{Gauss}, Berlin, 4 October 1834.
\end{center}
\noindent\hspace*{\parindent}\{. . . . .\quad When you were kind enough to present to me your method of partial perturbations in 1811, you communicated it with the remark that you did not wish it to be circulated, as you intended to publish something about it yourself. I have used it continually since then, and the yearbook now requires me to keep applying it to the four minor planets and also to the short-period comet. \textsc{Heiligenstein}'s death has made it necessary for Ceres as well, which has been done during this recess. I foresee, however, that I shall no longer be able to manage on my own, and that even if one or another of your pupils were willing to take on one planet or another, this would not help me, since I shall most probably be obliged to entrust even the work on the comet to someone else. I should therefore like to ask your permission to communicate your methods to anyone to whom I entrust such work, since I can get no help without being free to communicate them. I would be still more delighted if you would allow me to present the method in detail, perhaps in an appendix to the yearbook.\quad\mbox{. . . . .\}}
\par

\par\Needspace{7\baselineskip}\bigskip
\begin{center}
\SourceLeaf{439}
\pdfbookmark[2]{Gauss to Encke, Göttingen, 13 October 1834}{en-pallas-brief-18341013}
\textsc{Gauss} to \textsc{Encke}, Göttingen, 13 October 1834.
\end{center}
\noindent\hspace*{\parindent}. . . . .\quad Finally, as for my method of calculating special perturbations, I gladly consent to your making it public\HistoricalNoteEight{Cf. \textsc{Encke}'s papers in the Berliner Astronomischen Jahrbüchern for 1837 and 1838, especially the note in the former, p. 251.]}, since I do not yet know when or whether I myself might get to it, and this expedient will in any case of itself do away with the indiscreet misuse of private communication to others that might otherwise be feared. I shall find for you my figures for the earlier oppositions of Pallas, together with the magnitudes of the corresponding perturbations of the elements. The papers relating to them have, however, not passed through my hands for a long time.\quad\mbox{. . . . .}
\par

\par\Needspace{7\baselineskip}\bigskip
\begin{center}
\pdfbookmark[2]{Hansen to Gauss, Gotha, 7 February 1843}{en-pallas-brief-18430207}
\textsc{Hansen} to \textsc{Gauss}, Gotha, 7 February 1843.
\end{center}
\noindent\hspace*{\parindent}\{It gives me particular pleasure to be able to send you by today's post the summary of a paper in which I have described a procedure for calculating the absolute perturbations (i.e. the perturbations for an undetermined time \(t\)) of celestial bodies moving in orbits of arbitrary elliptic eccentricity and inclination. As is well known, this problem has remained unsolved until now, and some have doubted whether it could be solved at all. The first example of the application of my procedure is the calculation of the perturbations that \textsc{Encke}'s comet undergoes from Saturn. I shall give other examples in the paper itself, which is ready for printing. The procedure applies to orbits of large eccentricity, and indeed the eccentricity of the ellipse can be arbitrary. In particular, the perturbations that Pallas undergoes from Jupiter are very easy to calculate by my procedure, and they will consist of a moderately large number of terms, fewer than the perturbations of the Moon. I have thus given a practicable solution to the problem that the Paris Academy set in 1811 with a double prize.
\par\SourceLeaf{440}In the summary you will find only the exposition of the procedure for the case in which the radius vector of the comet is smaller than that of the planet. The opposite case is only briefly indicated there, but you will see at once how I proceed in that case.
\par Some years ago I found a procedure for expanding the disturbing function in series by means of elliptic transcendents. For this, besides a few easily found theorems and those you gave in your celebrated paper entitled »Determinatio attractionis etc.«, I need the integral
\[
\frac{1}{2\pi}\int\frac{\alpha+\alpha'\cos T+\alpha''\sin T}{\gamma+\gamma'\cos T+\gamma''\sin T}\frac{\mathrm{d}T}{\BareRoot{(mm\cos T^2+nn\sin T^2)}}\mathpunct{\raisebox{.45ex}{,}}
\]
which does not occur in the writings on elliptic transcendents. (The notation is that of your cited paper.) I have found the following rules for calculating this integral. Set
\[
\begin{gathered}
\alpha''\gamma''=p,\quad(\alpha'\gamma''+\alpha''\gamma')=q,\quad\alpha'\gamma'=r;\\
1+\gamma''\gamma''=p_1,\quad2\gamma'\gamma''=q_1,\quad1+\gamma'\gamma'=r_1,
\end{gathered}
\]
and then
\[
\begin{aligned}
p'&=2m'm'(p_1r+pr_1)\\
q'&=m'q(mr_1-np_1)+m'q_1(mr-np)\\
r'&=(np+mr)(np_1+mr_1)-n'n'qq_1\\
p_1'&=4m'm'p_1r_1\\
q_1'&=2m'q_1(mr_1-np_1)\\
r_1'&=(np_1+mr_1)^2-n'n'q_1q_1.
\end{aligned}
\]
\par Once \(p',\ q',\ r',\ p_1',\ q_1',\ r_1'\) have been found from these expressions, use the same 6 expressions, taking these quantities as the basis, to calculate \(p'',\ q'',\ r'',\ p_1'',\ q_1'',\ r_1''\), and so on. These quantities converge very rapidly to the limits
\[
p_1^{(\nu)}=r_1^{(\nu)},\quad q_1^{(\nu)}=0,\quad p^{(\nu)}=r^{(\nu)},\quad q^{(\nu)}=0
\]
and when these limits are reached, the value of the above integral is
\[
=\frac{p^{(\nu)}}{p_1^{(\nu)}\mu}\mathpunct{\raisebox{.45ex}{,}}
\]
where \(\mu\) is the arithmetic-geometric mean of \(m\) and \(n\). In all cases \SourceLeaf{441}in which I have already applied the preceding formulas, the above quantities converge to their common limit just as rapidly as \(m\) and \(n\) converge to their limit \(\mu\). Let me give an example taken from nature. I found
\[
\begin{array}{r@{\,}c@{\,}l@{\quad}r@{\,}c@{\,}l@{\quad}r@{\,}c@{\,}l}
\log m&=&0{,}016\,3851&\log p&=&0{,}368\,2319_n&\log p_1&=&0{,}460\,6912\\
\log n&=&9{,}548\,7463&\log q&=&8{,}438\,7296&\log q_1&=&8{,}821\,2120_n\\
&&&\log r&=&6{,}374\,0322&\log r_1&=&0{,}000\,2522
\end{array}
\]
which gave
\[
\begin{array}{r@{\,}c@{\,}l@{\quad}r@{\,}c@{\,}l@{\quad}r@{\,}c@{\,}l}
\log m'&=&9{,}842\,6840&\log p'&=&0{,}354\,7552_n&\log p_1'&=&0{,}748\,3714\\
\log n'&=&9{,}782\,5657&\log q'&=&8{,}57727_n&\log q_1'&=&7{,}19751_n\\
&&&\log r'&=&0{,}230\,7606_n&\log r_1'&=&0{,}627\,9994\\\cline{2-3}\cline{5-6}\cline{8-9}
\log m''&=&9{,}813\,6642&\log p''&=&1{,}210\,3355_n&\log p_1''&=&1{,}605\,7592\\
\log n''&=&9{,}812\,6249&\log q''&=&8{,}02648&\log q_1''&=&6{,}95555\\
&&&\log r''&=&1{,}210\,4711_n&\log r_1''&=&1{,}605\,7688\\\cline{2-3}\cline{5-6}\cline{8-9}
\log m'''&=&9{,}813\,1448&\log p'''&=&3{,}044\,5167_n&\log p_1'''&=&3{,}439\,8774\\
\log n'''&=&9{,}813\,1446&\log q'''&=&\text{—}&\log q_1'''&=&5{,}899\\
&&&\log r'''&=&3{,}044\,5171_n&\log r_1'''&=&3{,}439\,8776
\end{array}
\]
so that \(p'''\) is certainly sufficient and the calculation could already have been stopped at \(p''\), since \(p'''\) and \(p_1'''\) give the logarithm of the integral
\[
=9{,}791\,4947_n
\]
and \(p''\) and \(p_1''\) give the same logarithm \(=9{,}791\,4946_n\).
\par The computation of this integral, though reliable, takes longer than the computation of the other two integrals, which depend on \(\mu\) and \(\nu\) (Determinatio attr. etc.). This leads me to ask whether you possess a simple procedure for computing the integral cited above, and, if you do, whether you would kindly communicate it to me with permission to publish it appropriately in my paper.\quad\mbox{. . . . .\}}
\par

\par\Needspace{7\baselineskip}\bigskip
\begin{center}
\SourceLeaf{442}
\pdfbookmark[2]{Gauss to Hansen, Göttingen, 11 March 1843}{en-pallas-brief-18430311}
\textsc{Gauss} to \textsc{Hansen}, Göttingen, 11 March 1843.
\end{center}
\noindent\hspace*{\parindent}From one week to the next I have put off thanking you for kindly sending me the Berliner Monatsbericht (which came to my attention through the usual channels at about the same time), because I hoped to find some time to go a little further into the subject in my reply. Unfortunately that hope has been disappointed, and even in the coming holidays, for which so much unfinished business and so many new demands have already accumulated, I can scarcely hope for any leisure.
\par I shall therefore confine myself to expressing my pleasure that in your perturbation calculations you proceed in much the same way as I did more than 30 years ago in my extensive calculations of the perturbations of Pallas, in that you dispense altogether with the use of series in the eccentricities and inclinations. Of course, for the perturbations of comets you also needed quite distinct investigations for which there was no occasion in the case of Pallas, and on the whole you took different paths in many other respects. For the perturbations of Pallas due to Jupiter I deliberately used the method of variable elements. Although this entails treating 6 elements, whereas the other procedure has only half as many, I preferred the former for practical use. The calculation need be made only once for each year (for a single day). For this purpose I constructed a special auxiliary table with which the calculation can be completed in a very short time by comparison, although in all 801 equations were taken into account (1602 if the sine and cosine terms of the same argument are counted separately. Every one whose coefficient exceeds \(0''{,}1\) is included)\footnote{It is probably unnecessary to remark that the work of which I am now speaking is \textls[180]{entirely} different from the calculation by quadrature which I also carried through for the entire period from 1802 to about 1818 or 1820. I call this the special calculation and the other the general calculation, and the latter found in the former a check of the utmost necessity for calculations of such scope.}. Very simple means then suffice to make the result adequate for the whole \SourceLeaf{443}observing season without any sacrifice of precision. The perturbation due to Saturn was also calculated, and that due to Mars was begun by a substantially different method, but was left unfinished. Other occupations, which kept branching out, later left me no opportunity at all to return to that work. It remains to be seen whether at my age I shall have the leisure and inclination to immerse myself in these matters again, since there are still so many other things that I would be just as reluctant to let go to waste. You are very fortunate to be in circumstances where you need not spread yourself thin, and it will in any event give me peace of mind that this branch of astronomy is in the best of hands with you. Whether I used anything in the perturbations due to Mars that was connected with the method of integration you indicated to me, I cannot now determine with certainty, having been away from these matters for nearly 25 years, but I am inclined to doubt it.\quad\mbox{. . . . .}
\par

\par\Needspace{7\baselineskip}\bigskip
\begin{center}
\pdfbookmark[2]{Gauss to Bessel, Göttingen, 21 March 1843}{en-pallas-brief-18430321}
\textsc{Gauss} to \textsc{Bessel}, Göttingen, 21 March 1843.
\end{center}
\noindent\hspace*{\parindent}\mbox{. . . . .}\quad The first paper [by \textsc{Bessel}] on Jupiter's mass stirred in me a memory that is always painful to me, namely of my old work on the perturbations of Pallas. It has grown so unfamiliar to me over nearly a quarter of a century that I find it difficult even to find my way through the surviving papers. Of course, the need to increase \textsc{Laplace}'s value for Jupiter's mass was recognized at once. I initially set it at \(\frac{48}{47}\), although I cannot at this moment discover when I made that determination. In a later calculation, however, I find that the elements were thoroughly improved on the basis of the first 10 oppositions, \(-2376\) days . . . . . \(+1759{,}5\) days (reckoned from the beginning of 1810 as the epoch), and that in doing so, inter\,alia, that fraction was also increased to \(\frac{43}{42}\). The sum of the squares of the remaining errors was found to be (NB. without taking other perturbations into account, in particular those due to Saturn):
\begin{center}
\GaussNewcommand{\arraystretch}{1.3}
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}lrr@{}}
\textsc{Laplace}'s mass \(\left[\frac{1}{1067{,}09}\right]\) & (Hel.) longitude \(3175{,}69\) & (Hel.) latitude \(348{,}54\) \\
increased by \(\frac{1}{47}\) & \(963{,}78\) & \(318{,}47\) \\
increased by \(\frac{1}{42}\) & \(918{,}46\) & \(322{,}66\).
\end{tabular}
\end{center}
\par\SourceLeaf{444}There is then another calculation to improve all the elements on the basis of the first 12 oppositions, but in the papers I can now find the calculation has not been carried through to the end. While searching, however, I found some older papers containing a similar calculation from the first 9 oppositions\unskip\nobreak\HistoricalNoteEight{p. 561 of this volume.]}, though this still does not allow me to say with certainty whether the correction to the mass was found earlier still. At the same time I see that what I wrote above from memory was wrong. The perturbations due to Saturn were indeed taken into account. It is probably superfluous to remark that all these calculations are based on the theory of perturbations that I call the general theory, since it gives the amount of the perturbations for any time whatever. In all there are more than 800 equations (if those that contain the sine and cosine of the same angle are combined, hence more than 1600 without this combination), and this theory had been worked through in full more than once, as was necessary in order first to obtain the mean elements themselves. Alongside this general theory the calculation by quadratures was continually carried on, and it provided an absolutely indispensable check on the theory. --- The last thing I find is the calculation and comparison of the 14\textsuperscript{th} opposition of 6 January 1820. Whether or when I shall get around to studying this work again and editing and publishing it remains to be seen. Without a change in my circumstances that would leave me entirely free to dispose of my time, it will hardly happen, particularly since so many other things still present themselves that I am just as reluctant to let go to waste, or more accurately, to which I myself attach greater value.
\par\bigskip\centerline{\rule{3cm}{.4pt}}\par

\clearpage
\SourceLeaf{445}
\fancyhead[L]{\small PERTURBATIONS OF PALLAS. POSTHUMOUS PAPERS.}
\pdfbookmark[1]{Posthumous papers. [II.] Exposition of a new method}{en-pallas-II-exposition}
\begin{center}
{\Large POSTHUMOUS PAPERS.\par}
\bigskip
{\large [II.] EXPOSITION\par}
{\large OF A NEW METHOD\par}
FOR CALCULATING PLANETARY PERTURBATIONS\par
WITH AN APPLICATION TO THE NUMERICAL CALCULATION\par
OF THE PERTURBATIONS OF THE MOTION OF PALLAS.
\end{center}
\begin{flushright}
\begin{minipage}{.94\textwidth}
\small\raggedright
. . . . . their motions, periods and their laws\\
Give me to scan.\quad \textsc{Thomsons} Autumn 1346.
\par\medskip
See, how associate round their central sun,\\
Their faithful rings the circling planets run\\
Exactly tracing their appointed sphere.\\
\hspace*{1em}Boyle on deity: Elegant Extracts p. 126.
\end{minipage}
\end{flushright}
\noindent\hspace*{\parindent}The calculation of planetary perturbations can take two different forms. In one form, the motion of a planet is referred to constant elements or to elements subject only to secular variations. The radius vector, longitude in the orbit, and latitude calculated on this assumption are then corrected by periodic equations. In the other form, the motion is referred to a variable ellipse, which represents the motion exactly at each instant without further correction. The success with which the first form alone has hitherto been used for the perturbations of the previously known planets is well known. It is recognized, however, that this success depends chiefly on several favorable circumstances that no longer hold in the same way for some of the new planets. The orbit of Pallas is inclined by 34 degrees to that of Jupiter and has an \SourceLeaf{446}eccentricity almost equal to \(\frac{1}{4}\), and the orbit of Juno, with a very considerable inclination, is still more eccentric. In these cases the old methods have appeared impracticable.
\par The new methods that form the subject of this memoir give the perturbations directly in the second form. It would indeed be easy to convert the perturbations of the elements, once found, into perturbations of the three coordinates if it were considered appropriate. In our view, however, this work can be dispensed with and the perturbations of the elements alone used. Although there are six of these elements and the perturbations of the three coordinates seem to require only half as much work in numerical applications, this disadvantage disappears whenever several positions of the planet separated by a modest interval of time are to be calculated. In that case, the most frequent in practice, a single set of elements will suffice, whereas the other method will require the inequalities of the coordinates to be calculated for at least two different epochs. The convenience of an auxiliary table for the equation of centre and the radius vector in a fixed ellipse must be given up when all the inequalities are referred to the elements themselves. This is also of very little consequence when working with a planet subject to as many inequalities as Pallas, and can even be offset by other simplifications in the calculation that it would be superfluous to recall here.
\par\bigskip\centerline{\rule{3cm}{.4pt}}\par

\par\Needspace{18\baselineskip}\bigskip
\pdfbookmark[2]{First section. Elliptic motion.}{en-pallas-II-section1}
\begin{center}
{\large\bfseries First section.\par}
\medskip\textit{Elliptic motion.}
\end{center}
\begin{flushright}
\begin{minipage}{.94\textwidth}
\small\raggedright
. . . . . Ye other wandring fires that move\\
In mystic dance, not without song, resound\\
His praise, who out of darkness call’d up light.\\
\hspace*{2em}\textsc{Milton}, Paradise lost.
\end{minipage}
\end{flushright}
\pdfbookmark[3]{Exposition, 1}{en-pallas-II-article1}
\begin{center}\textbf{1.}\end{center}
\noindent\hspace*{\parindent}Let \(x,y,z\) be the coordinates of a planet with respect to three mutually perpendicular planes passing through the center of the Sun. Let \(t\) be the time, \(m\) the sum of the masses of the Sun and the planet, and \(r\) the distance of the \SourceLeaf{447}planet from the Sun. Disregarding perturbations, we then have
\[
\begin{array}{rl}
1)\quad&0=\dfrac{\mathrm{dd}x}{\mathrm{d}t^2}+\dfrac{mx}{r^3}\\[5pt]
2)\quad&0=\dfrac{\mathrm{dd}y}{\mathrm{d}t^2}+\dfrac{my}{r^3}\\[5pt]
3)\quad&0=\dfrac{\mathrm{dd}z}{\mathrm{d}t^2}+\dfrac{mz}{r^3}\mathpunct{\cdot}
\end{array}
\]
\par It follows that if we set
\[
\begin{array}{rl}
4)\quad&\dfrac{y\mathrm{d}z-z\mathrm{d}y}{\mathrm{d}t}=A\\[5pt]
5)\quad&\dfrac{z\mathrm{d}x-x\mathrm{d}z}{\mathrm{d}t}=B\\[5pt]
6)\quad&\dfrac{x\mathrm{d}y-y\mathrm{d}x}{\mathrm{d}t}=C,
\end{array}
\]
\(A,B,C\) will be constant quantities and will therefore depend on the initial state. From these equations we obtain
\[
\begin{array}{rl}7)\quad&Ax+By+Cz=0.\end{array}
\]
\par The orbit therefore lies in a plane passing through the center of the Sun. We also have
\[
\begin{gathered}
rr=xx+yy+zz\\
r\mathrm{d}r=x\mathrm{d}x+y\mathrm{d}y+z\mathrm{d}z\\
\begin{aligned}
r\mathrm{dd}r+\mathrm{d}r^2&=x\mathrm{dd}x+y\mathrm{dd}y+z\mathrm{dd}z+\mathrm{d}x^2+\mathrm{d}y^2+\mathrm{d}z^2\\
&=\mathrm{d}x^2+\mathrm{d}y^2+\mathrm{d}z^2-\frac{m\mathrm{d}t^2}{r}\mathpunct{\cdot}
\end{aligned}
\end{gathered}
\]
\par Now equations 4, 5, 6 give
\[
\begin{aligned}
(AA+BB+CC)\mathrm{d}t^2
&=(xx+yy+zz)(\mathrm{d}x^2+\mathrm{d}y^2+\mathrm{d}z^2)\\
&\qquad{}-(x\mathrm{d}y+y\mathrm{d}y+z\mathrm{d}z)^2\\
&=rr(\mathrm{d}x^2+\mathrm{d}y^2+\mathrm{d}z^2)-rr\mathrm{d}r^2\\
&=r^3\mathrm{dd}r+mr\mathrm{d}t^2.
\end{aligned}
\]
\par Thus if we set
\[
\frac{AA+BB+CC}{m}=p,\qquad r-p=u,
\]
we obtain \(0=\frac{\mathrm{dd}u}{\mathrm{d}t^2}+\frac{u}{r^3}\mathpunct{\raisebox{.45ex}{,}}\) an equation analogous to the first three. We therefore see that if we set
\[
\begin{array}{rl}
8)\quad&\dfrac{x\mathrm{d}u-u\mathrm{d}x}{\mathrm{d}t}=F\\[5pt]
9)\quad&\dfrac{y\mathrm{d}u-u\mathrm{d}y}{\mathrm{d}t}=G\\[5pt]
10)\quad&\dfrac{z\mathrm{d}u-u\mathrm{d}z}{\mathrm{d}t}=H,
\end{array}
\]
\SourceLeaf{448}\(F,G,H\) will also be constant quantities, depending on the initial state. Combining these formulas with 4, 5, 6 gives
\[
\begin{array}{rl}
11)\quad&Gz-Hy=A(r-p)\\
12)\quad&Hx-Fz=B(r-p)\\
13)\quad&Fy-Gx=C(r-p).
\end{array}
\]
\par From these equations we readily conclude that the projections of the orbit and the orbit itself are curves of the second order, that the orbit has semiparameter \(p\), and that the center of the Sun occupies one of its foci. We note also that they immediately give an equation of condition relating the six constants \(A,B,C,F,G,H\)
\[
\begin{array}{rl}14)\quad&AF+BG+CH=0.\end{array}
\]
\par Similarly, from equations 8, 9, 10 we obtain
\[
\begin{aligned}
&(FF+GG+HH)\mathrm{d}t^2\\
&=(xx+yy+zz)\mathrm{d}u^2-2(x\mathrm{d}x+y\mathrm{d}y+z\mathrm{d}z)u\mathrm{d}u\\
&\qquad{}+(\mathrm{d}x^2+\mathrm{d}y^2+\mathrm{d}z^2)uu\\
&=rr\mathrm{d}r^2-2r\mathrm{d}r\mathpunct{.}(r-p)\mathrm{d}r+(\mathrm{d}x^2+\mathrm{d}y^2+\mathrm{d}z^2)(r-p)^2\\
&=(AA+BB+CC)\left(1-\frac{2p}{r}\right)\mathrm{d}t^2+(\mathrm{d}x^2+\mathrm{d}y^2+\mathrm{d}z^2)pp.
\end{aligned}
\]
\par Therefore if we set
\[
\begin{array}{rl}15)\quad&\dfrac{FF+GG+HH}{AA+BB+CC}=1-\dfrac{p}{a}\mathpunct{\raisebox{.45ex}{,}}\end{array}
\]
we obtain
\[
\begin{array}{rl}16)\quad&0=\dfrac{\mathrm{d}x^2+\mathrm{d}y^2+\mathrm{d}z^2}{\mathrm{d}t^2}-\dfrac{2m}{r}+\dfrac{m}{a}\mathpunct{\cdot}\end{array}
\]
\par We could have obtained this same equation by multiplying equations 1, 2, 3 by \(2\mathrm{d}x,\ 2\mathrm{d}y,\ 2\mathrm{d}z\) and integrating the sum. The preceding derivation has the advantage of showing the relation between the constant that this integration would have introduced and those already found.
\par

\par\Needspace{8\baselineskip}\bigskip
\pdfbookmark[3]{Exposition, 2}{en-pallas-II-article2}
\begin{center}\textbf{2.}\end{center}
\noindent\hspace*{\parindent}Substituting in equation 16 the expression \(\mathrm{d}x^2+\mathrm{d}y^2+\mathrm{d}z^2=\mathrm{d}r^2+\frac{pm\mathrm{d}t^2}{rr}\mathpunct{\raisebox{.45ex}{,}}\) we find \(\frac{\mathrm{d}r^2}{\mathrm{d}t^2}=-\frac{m}{a}+\frac{2m}{r}-\frac{pm}{rr}\mathpunct{\raisebox{.45ex}{;}}\) thus at the points of the orbit where \(r\) is a maximum \SourceLeaf{449}or minimum, we must have \(\frac{m}{a}-\frac{2m}{r}+\frac{pm}{rr}=0\). This gives two values for \(r\), namely \(r=a+\BareRoot{(aa-ap)}\) and \(r=a-\BareRoot{(aa-ap)}\). It is evident from this that \(2a\) is the major axis and \(\frac{\BareRoot{(aa-ap)}}{a}\mathpunct{\raisebox{.45ex}{,}}\) which we shall set \(=e\), is the eccentricity. We thus have
\[
\begin{gathered}
p=a(1-ee)\\[4pt]
\mathrm{d}t^2=\frac{arr\mathrm{d}r^2}{m(aaee-(a-r)^2)}\mathpunct{\cdot}
\end{gathered}
\]
\par To integrate this equation, we set
\[
\begin{array}{rl}17)\quad&a-r=ae\cos E,\end{array}
\]
from which it follows that
\[
\mathrm{d}t^2=\frac{arr\mathrm{d}E^2}{m}\mathpunct{\raisebox{.45ex}{;}}
\]
so, on the permissible assumption that \(E\) always increases, we have
\[
\mathrm{d}t=\BareRoot{\frac{a}{m}}\cdot r\mathrm{d}E=\BareRoot{\frac{a^3}{m}}\cdot(1-e\cos E)\mathrm{d}E.
\]
\par Thus if we set
\[
\begin{array}{rl}
18)\quad&\BareRoot{\dfrac{m}{a^3}}=n\\[6pt]
19)\quad&E-e\sin E-nt=\varepsilon,
\end{array}
\]
the equation \(n\mathrm{d}t=(1-e\cos E)\mathrm{d}E\) shows that \(\varepsilon\) will be a constant. We see that \(E\) represents what astronomers call the eccentric anomaly, \(nt+\varepsilon\) the mean anomaly, \(n\) the mean motion in the unit of time, and \(\varepsilon\) the epoch of the mean anomaly at time zero. Further, it is clear that in the time of one revolution \(E\) must increase by \(360^{0}\) or by \(2\pi\), with \(2\pi\) being the circumference of a circle of radius \(1\). Thus if \(T\) denotes this time, we have
\[
nT=2\pi\qquad\text{or}\qquad T=2\pi\BareRoot{\frac{a^3}{m}}\mathpunct{\raisebox{.45ex}{,}}
\]
which amounts to \textsc{Kepler}’s theorem.
\par This also gives us a measure of the masses once we have chosen the units of time and space, namely
\[
m=\frac{4\pi\pi a^3}{TT}\mathpunct{\cdot}
\]
\par Thus, choosing the mean solar day as one unit and the \SourceLeaf{450}value of \(a\) in the Earth’s orbit as the other, and further assuming \(T=365{,}2[563835]\), we find
\begin{center}
\textit{Sum of the masses of the Sun and the Earth}\par\nobreak
\mbox{. . . . \(0{,}000295913[0424]\)}
\end{center}
or, assuming the former to be \(354710\) times as great as the latter
\begin{center}
\textit{Mass of the Sun} . . . . \(0{,}000295912[2082]\),
\end{center}
whose common logarithm is \(6{,}471\;1628\;828-10\).

\par\Needspace{8\baselineskip}\bigskip
\pdfbookmark[3]{Exposition, 3}{en-pallas-II-article3}
\begin{center}\textbf{3.}\end{center}
\noindent\hspace*{\parindent}The sum of equations 8, 9, 10, each multiplied by the corresponding one of \(x,y,z\), gives us
\[
\begin{array}{rl}20)\quad&Fx+Gy+Hz=\dfrac{pr\mathrm{d}r}{\mathrm{d}t}\mathpunct{\cdot}\end{array}
\]
\par Multiplying this equation by \(F\), equation 12 by \(H\), and equation 13 by \(-G\), and adding, we obtain
\[
(FF+GG+HH)x=(BH-CG)(r-p)+\frac{Fpr\mathrm{d}r}{\mathrm{d}t}\mathpunct{\raisebox{.45ex}{,}}
\]
or, since \(FF+GG+HH=\left(1-\frac{p}{a}\right)mp=mpee\),
\[
\begin{array}{rl}21)\quad&x=\dfrac{BH-CG}{mpee}(r-p)+\dfrac{Fr\mathrm{d}r}{mee\mathrm{d}t}\mathpunct{\cdot}\end{array}
\]
\par Similarly we have
\[
\begin{array}{rl}
22)\quad&y=\dfrac{CF-AH}{mpee}(r-p)+\dfrac{Gr\mathrm{d}r}{mee\mathrm{d}t}\\[6pt]
23)\quad&z=\dfrac{AG-BF}{mpee}(r-p)+\dfrac{Hr\mathrm{d}r}{mee\mathrm{d}t}\mathpunct{\cdot}
\end{array}
\]
\par Now we have
\[
\begin{gathered}
r-p=aee-ae\cos E\\[4pt]
r\mathrm{d}r=aer\sin E\mathbin{.}\mathrm{d}E=\BareRoot{am}\mathbin{.}e\sin E\mathbin{.}\mathrm{d}t;
\end{gathered}
\]
thus we obtain
\[
\begin{array}{rl}
24)\quad&x=\dfrac{a(BH-CG)}{mp}-\dfrac{a(BH-CG)}{mpe}\cos E+\dfrac{\BareRoot{am}\mathbin{.}F}{me}\sin E\\[7pt]
25)\quad&y=\dfrac{a(CF-AH)}{mp}-\dfrac{a(CF-AH)}{mpe}\cos E+\dfrac{\BareRoot{am}\mathbin{.}G}{me}\sin E\\[7pt]
26)\quad&z=\dfrac{a(AG-BF)}{mp}-\dfrac{a(AG-BF)}{mpe}\cos E+\dfrac{\BareRoot{am}\mathbin{.}H}{me}\sin E.
\end{array}
\]
\par The four equations 19, 24, 25, 26 contain the complete solution of equations 1, 2, 3.

\SourceLeaf{451}
\par\Needspace{8\baselineskip}\bigskip
\pdfbookmark[3]{Exposition, 4}{en-pallas-II-article4}
\begin{center}\textbf{4.}\end{center}
\noindent\hspace*{\parindent}It remains to develop the relation between our constants and the elements astronomers customarily use. For this purpose, let us refer the following nine directions to a spherical surface of arbitrary radius whose center coincides with the center of the Sun. These are the three coordinate axes, the line drawn from the Sun toward the planet, a line perpendicular to it in the plane of the orbit, the line perpendicular to that plane, the line of apsides directed toward perihelion, the perpendicular to it in the plane of the orbit, and the intersection of the plane of \(x,y\) with the plane of the orbit. We shall denote the points of the spherical surface corresponding to these directions by \(X,Y,Z,L,\Lambda,M,P,\Pi,N\). Thus \(X,Y,Z\) will be the poles of the great circles that represent the three fundamental planes, and we suppose that these poles are taken on the side where the coordinates are considered positive. Let \(L\) be the heliocentric position of the planet, \(\Lambda\) the point on the great circle of the orbit that is ahead of \(L\) by \(90^{0}\), \(P\) the perihelion, and \(\Pi\) the point to which \(\Lambda\) moves when \(L\) becomes \(P\). Let \(N\) be the ascending node of the orbit on the great circle whose pole is \(Z\). Finally, \(M\) will be one of the poles of the orbit. To avoid ambiguity, we suppose that the points \(P,\Pi,M\) are arranged on the sphere in the same order as the points \(X,Y,Z\). We see that for this purpose \(M\) must be chosen on the same side of the great circle \(XY\) as \(Z\), or on the opposite side, according as the heliocentric motion of the planet projected onto the great circle \(XY\) goes in the direction from \(X\) toward \(Y\) or in the opposite direction. We call the motion \textit{direct} in the first case and \textit{retrograde} in the second. To distinguish these two cases analytically, let \(\beta\) be the distance of \(L\) from the great circle \(XY\), or more precisely \(\beta=90^{0}-LZ\), and let \(\lambda\) be the longitude of the projection of \(L\) onto this great circle, measured from \(X\) in the direction from \(X\) toward \(Y\). We have
\[
\begin{aligned}
x&=r\cos\beta\cos\lambda\\
y&=r\cos\beta\sin\lambda\\
z&=r\sin\beta.
\end{aligned}
\]
\par From this we obtain \(x\mathrm{d}y-y\mathrm{d}x=rr\cos\beta^2\mathbin{.}\mathrm{d}\lambda\). Thus in the case of \SourceLeaf{452}direct motion \(C\) will be positive, and in the case of retrograde motion it will be negative. Hence \(C\) and \(\cos ZM\) will always have the same sign. Now we have
\[
\begin{array}{rl}
27)\quad&x=r\cos XL\\[4pt]
28)\quad&y=r\cos YL\\[4pt]
29)\quad&z=r\cos ZL
\end{array}
\]
and by a known theorem
\[
\begin{aligned}
&\cos XL\mathbin{.}\cos XM+\cos YL\mathbin{.}\cos YM+\cos ZL\mathbin{.}\cos ZM\\
&\qquad=\cos LM=0.
\end{aligned}
\]
\par Consequently we have
\[
x\cos XM+y\cos YM+z\cos ZM=0
\]
and since this equation must evidently be identical to equation 7, the quantities \(A,B,C\) must be proportional to \(\cos XM,\cos YM,\cos ZM\). By another known theorem we have \(\cos XM^2+\cos YM^2+\cos ZM^2=1\). Now we have just shown that \(\cos ZM\) and \(C\) necessarily have the same sign, and in addition \(AA+BB+CC=mp\). We must therefore conclude
\[
\begin{array}{rl}
30)\quad&A=\cos XM\mathbin{.}\BareRoot{mp}\\[4pt]
31)\quad&B=\cos YM\mathbin{.}\BareRoot{mp}\\[4pt]
32)\quad&C=\cos ZM\mathbin{.}\BareRoot{mp}.
\end{array}
\]

\par\Needspace{8\baselineskip}\bigskip
\pdfbookmark[3]{Exposition, 5}{en-pallas-II-article5}
\begin{center}\textbf{5.}\end{center}
\noindent\hspace*{\parindent}It will be appropriate to insert here a lemma whose statement we have found nowhere and which can often be put to good use.
\par\textit{Let \(Q,R,Q',R'\) be four points on the surface of a sphere, and let \(\theta\) be the angle between the great circles \(QR,Q'R'\), taking the two branches that extend from their point of intersection in the directions from \(Q\) toward \(R\) and from \(Q'\) toward \(R'\). Then we have}
\[
\begin{aligned}
&\cos QQ'\mathbin{.}\cos RR'-\cos QR'\mathbin{.}\cos RQ'\\
&\qquad=\cos\theta\mathbin{.}\sin QR\mathbin{.}\sin Q'R'.
\end{aligned}
\]
\par We can replace \(\theta\) by the arc \(SS'\), where \(S\) and \(S'\) denote the poles of the great circles \(QR,Q'R'\), with the poles situated in the same way with respect to these great \SourceLeaf{453}circles. That is, the sense of motion from \(Q\) toward \(R\) about \(S\) is the same as the sense of motion from \(Q'\) toward \(R'\) about \(S'\).
\par Applying this theorem to formulas 27—32, we find at once
\[
\begin{array}{rl}
33)\quad&Bz-Cy=\cos X\Lambda\mathbin{.}r\BareRoot{mp}\\[4pt]
34)\quad&Cx-Az=\cos Y\Lambda\mathbin{.}r\BareRoot{mp}\\[4pt]
35)\quad&Ay-Bx=\cos Z\Lambda\mathbin{.}r\BareRoot{mp}.
\end{array}
\]
\par At perihelion we have \(\mathrm{d}r=0\), \(r-p=-ae(1-e)\), \(x=r\cos XP=a(1-e)\cos XP\), \(y=a(1-e)\cos YP\), \(z=a(1-e)\cos ZP\). Thus formulas 21, 22, 23 become
\[
\begin{array}{rl}
36)\quad&CG-BH=mpe\cos XP\\[4pt]
37)\quad&AH-CF=mpe\cos YP\\[4pt]
38)\quad&BF-AG=mpe\cos ZP.
\end{array}
\]
\par If we combine them with equations 30, 31, 32, our lemma gives
\[
B(BF-AG)-C(AH-CF)=m^{\frac32}p^{\frac32}e\cos X\Pi.
\]
\par Now the same quantity becomes \(=F(AA+BB+CC)-A(AF+BG+CH)=mpF\). Thus we have
\[
\begin{array}{rl}39)\quad&F=e\BareRoot{mp}\mathbin{.}\cos X\Pi\end{array}
\]
and similarly
\[
\begin{array}{rl}
40)\quad&G=e\BareRoot{mp}\mathbin{.}\cos Y\Pi\\[4pt]
41)\quad&H=e\BareRoot{mp}\mathbin{.}\cos Z\Pi.
\end{array}
\]

\par\Needspace{8\baselineskip}\bigskip
\pdfbookmark[3]{Exposition, 6}{en-pallas-II-article6}
\begin{center}\textbf{6.}\end{center}
\noindent\hspace*{\parindent}We shall denote the arc \(XN\), measured from \(X\) toward \(Y\), by \(\AscendingNode\), and the sum of this arc and the arc \(NL\), measured from \(N\) in the direction of motion, by \(v\). This sum is what astronomers call the longitude in the orbit. Let \(\tilde\omega\) be the value that \(v\) takes when \(L\) becomes \(P\), that is, the longitude of perihelion. Then \(v-\tilde\omega\) will be the arc \(PL\), or the true anomaly. The inclination of the orbit to the branch of the great circle \(XY\) that extends from \(N\) in the direct sense will be equal to \(ZM\). We shall denote it by \(i\). With these conventions, the preceding 15 formulas \SourceLeaf{454}can be written in the following form.
\[

\]
\par Multiplying equations 11, 12, 13 by \(A,B,C\) and adding, we find
\[
x(BH-CG)+y(CF-AH)+z(AG-BF)=mp(r-p).
\]
\par Now by means of equations 27—29, 36—38 the left-hand side of this equation becomes
\[
=-mper\cos PL=-mper\cos(v-\tilde\omega);
\]
thus we have
\[
%
\]
\par Likewise, equation 20, by means of 27—29, 39—41, gives
\[
er\BareRoot{mp}\mathbin{.}\cos\Pi L=\dfrac{pr\mathrm{d}r}{\mathrm{d}t}
\]
or, since
\[
\Pi L=v-\tilde\omega-90^{0}:
\]
\[
%
\]
\par Differentiating equation 57 gives \(\dfrac{p\mathrm{d}r}{rr\mathrm{d}t}=e\sin(v-\tilde\omega)\mathbin{.}\dfrac{\mathrm{d}v}{\mathrm{d}t}\). \SourceLeaf{455}Combining this result with equation 58, we have
\[
%
\]
\par We may observe that \(\tfrac12rr\mathrm{d}v\) is the element of area swept out about the Sun in the element of time. The projections of this area onto the three fundamental planes are obtained by multiplying it by \(\cos XM\), \(\cos YM\), \(\cos ZM\). Thus \(\tfrac12A\mathrm{d}t\), \(\tfrac12B\mathrm{d}t\), \(\tfrac12C\mathrm{d}t\) must equal these same projections, which can in any case be verified directly.
\par Finally, let us note that
\[
\begin{aligned}
r\sin(v-\tilde\omega)&=\BareRoot{\dfrac{p}{m}}\mathbin{.}\dfrac{r\mathrm{d}r}{e\mathrm{d}t}\\
&=\BareRoot{ap}\mathbin{.}\sin E=a\BareRoot{(1-ee)}\mathbin{.}\sin E
\end{aligned}
\]
\[
\begin{aligned}
r+r\cos(v-\tilde\omega)&=\dfrac{p-r(1-e)}{e}\\
&=\dfrac{p-a(1-e)(1-e\cos E)}{e}=a(1-e)(1+\cos E)
\end{aligned}
\]
\[
\begin{aligned}
r-r\cos(v-\tilde\omega)&=\dfrac{-p+r(1+e)}{e}\\
&=\dfrac{-p+a(1+e)(1-e\cos E)}{e}=a(1+e)(1-\cos E).
\end{aligned}
\]
\par Dividing the first of these equations by the second, or the third by the first, gives
\[
\begin{array}{rl}60)\quad&\operatorname{tang}\tfrac12(v-\tilde\omega)=\BareRoot{\dfrac{1+e}{1-e}}\mathbin{.}\operatorname{tang}\tfrac12E.\end{array}
\]
\par\medskip\begin{center}\rule{.18\textwidth}{.3pt}\end{center}

\par\Needspace{12\baselineskip}\bigskip
\pdfbookmark[2]{Exposition, Second Section}{en-pallas-II-section2}
\begin{center}
{\large\bfseries Second Section.\par}
\medskip
\textit{Instantaneous variations of the elements produced by perturbations.}
\end{center}
\pdfbookmark[3]{Exposition, 7}{en-pallas-II-article7}
\begin{center}\textbf{7.}\end{center}
\noindent\hspace*{\parindent}The elliptic motion that we have just explained presupposes that the mutual attractions of the Sun and the planet are the only forces acting. If still other forces have to be taken into account, the motion of the planet about the Sun becomes more complicated. But whatever that motion may be, it is clear that if these forces were suddenly extinguished, from that moment the planet would move along a conic section whose elements would be functions of the quantities that determine the position and the velocity acquired by the planet at that instant, that is, of the six quantities \(x,y,z,\dfrac{\mathrm{d}x}{\mathrm{d}t}\mathpunct{\raisebox{.45ex}{,}}\dfrac{\mathrm{d}y}{\mathrm{d}t}\mathpunct{\raisebox{.45ex}{,}}\dfrac{\mathrm{d}z}{\mathrm{d}t}\mathpunct{\cdot}\) We confine ourselves to the case in which this conic section is always an ellipse, \SourceLeaf{456}and we shall call it the \textls[80]{osculating ellipse}. We thus see that all the finite equations between the elements and the quantities \(x,y,z,r,\dfrac{\mathrm{d}x}{\mathrm{d}t}\mathpunct{\raisebox{.45ex}{,}}\dfrac{\mathrm{d}y}{\mathrm{d}t}\mathpunct{\raisebox{.45ex}{,}}\dfrac{\mathrm{d}z}{\mathrm{d}t}\mathpunct{\raisebox{.45ex}{,}}\dfrac{\mathrm{d}r}{\mathrm{d}t}\mathpunct{\raisebox{.45ex}{,}}\) that we developed for purely elliptic motion, or more precisely all those that hold in that case, will also hold for the osculating ellipse. But since the perturbing forces continue to act without interruption, the osculating ellipse will vary from one instant to the next. Its elements will be variable quantities. If, however, we succeed in assigning numerical values to all the elements of the osculating ellipse at each instant, the problem of determining the motion will be solved. We shall use the same formulas as in the case of unperturbed motion to calculate the position of the planet as well as its velocity and the direction of its motion. This investigation reduces to two problems. First we shall determine the instantaneous variations undergone by the several elements under the action of the perturbing forces. Then we must integrate these differential expressions to obtain the values of the variable elements at each instant.

\par\Needspace{8\baselineskip}\bigskip
\pdfbookmark[3]{Exposition, 8}{en-pallas-II-article8}
\begin{center}\textbf{8.}\end{center}
\noindent\hspace*{\parindent}In this investigation we shall use the same symbols that we introduced in the first section, both for the elements proper and for the other auxiliary quantities. Thus, for example, \(A\) will denote the now variable value of \(\dfrac{y\mathrm{d}z-z\mathrm{d}y}{\mathrm{d}t}\). We see that all the finite equations relating these quantities \(A,B,C,F,G,H,v,E\) etc., the elements, and the coordinates \(x,y,z,r\) together with their differentials \(\dfrac{\mathrm{d}x}{\mathrm{d}t}\mathpunct{\raisebox{.45ex}{,}}\dfrac{\mathrm{d}y}{\mathrm{d}t}\mathpunct{\raisebox{.45ex}{,}}\dfrac{\mathrm{d}z}{\mathrm{d}t}\mathpunct{\raisebox{.45ex}{,}}\dfrac{\mathrm{d}r}{\mathrm{d}t}\) will be independent of this variability. We may therefore differentiate any finite equation relating the coordinates \(x,y,z,r\), the elements, and the other quantities that are constant under the elliptic hypothesis and may also be included under the name of elements, considering only the differentials of the coordinates. Subtracting this result from the complete differential leaves the differential of the given equation when the elements alone are treated as variable. This latter differentiation is therefore evidently legitimate as well. This remarkable theorem may sometimes shorten the calculations, although it is clear that we can always dispense with it.

\par\Needspace{8\baselineskip}\bigskip
\SourceLeaf{457}
\pdfbookmark[3]{Exposition, 9}{en-pallas-II-article9}
\begin{center}\textbf{9.}\end{center}
\noindent\hspace*{\parindent}Let us suppose that the perturbations add the quantities \(\xi,\eta,\zeta\) to the fundamental equations, so that we have
\[
\begin{aligned}
0&=\dfrac{\mathrm{dd}x}{\mathrm{d}t^2}+\dfrac{mx}{r^3}+\xi\\[5pt]
0&=\dfrac{\mathrm{dd}y}{\mathrm{d}t^2}+\dfrac{my}{r^3}+\eta\\[5pt]
0&=\dfrac{\mathrm{dd}z}{\mathrm{d}t^2}+\dfrac{mz}{r^3}+\zeta.
\end{aligned}
\]
\par We see that \(\xi,\eta,\zeta\) are the forces obtained by resolving, along directions opposite to those of the three axes, all the forces that perturb the planet's motion relative to the Sun. We can also imagine these forces combined into a single force whose magnitude is \(=\chi\) and whose direction is parallel to a radius of our sphere drawn from the center toward the point \(Q\) on the surface. We then have
\[
\begin{aligned}
\xi&=-\chi\cos XQ\\
\eta&=-\chi\cos YQ\\
\zeta&=-\chi\cos ZQ.
\end{aligned}
\]
\par In place of the forces \(\xi,\eta,\zeta\), it may be useful to introduce those obtained by resolving \(\chi\) along three other mutually perpendicular directions. Let us first suppose that the first acts perpendicular to the plane of the osculating orbit, the second in the direction of the radius vector, and consequently the third perpendicular to the radius vector in the plane of the orbit, or, more precisely, that these three components act parallel to the three radii of the sphere drawn toward the points \(M,L,\Lambda\), so that they become
\[
\begin{aligned}
\chi\cos MQ&=-\xi\cos XM-\eta\cos YM-\zeta\cos ZM\\
\chi\cos LQ&=-\xi\cos XL-\eta\cos YL-\zeta\cos ZL\\
\chi\cos\Lambda Q&=-\xi\cos X\Lambda-\eta\cos Y\Lambda-\zeta\cos Z\Lambda.
\end{aligned}
\]
\par Thus the first will be
\[
=-\dfrac{A\xi+B\eta+C\zeta}{\BareRoot{mp}}\mathpunct{\raisebox{.45ex}{,}}
\]
\SourceLeaf{458}the second
\[
=-\dfrac{x\xi+y\eta+z\zeta}{r}\mathpunct{\raisebox{.45ex}{,}}
\]
the third
\[
=-\dfrac{(Bz-Cy)\xi+(Cx-Az)\eta+(Ay-Bx)\zeta}{r\BareRoot{mp}}\mathpunct{\cdot}
\]
We shall denote these three forces by \(mW,mT,mV\).

\par\Needspace{8\baselineskip}\bigskip
\pdfbookmark[3]{Exposition, 10}{en-pallas-II-article10}
\begin{center}\textbf{10.}\end{center}
\noindent\hspace*{\parindent}Differentiating the expressions for \(A,B,C\) (4, 5, 6), we find
\[
\begin{aligned}
\mathrm{d}A&=(z\eta-y\zeta)\mathrm{d}t\\
\mathrm{d}B&=(x\zeta-z\xi)\mathrm{d}t\\
\mathrm{d}C&=(y\xi-x\eta)\mathrm{d}t.
\end{aligned}
\]
\par From equations 45—47 we obtain
\[
\begin{aligned}
-B\mathrm{d}A+A\mathrm{d}B&=mp\sin i^2\mathbin{.}\mathrm{d}\AscendingNode\\
AC\mathrm{d}A+BC\mathrm{d}B-(AA+BB)\mathrm{d}C&=(mp)^{\frac32}\sin i\mathbin{.}\mathrm{d}i\\
A\mathrm{d}A+B\mathrm{d}B+C\mathrm{d}C&=\tfrac12m\mathrm{d}p.
\end{aligned}
\]
\par Substituting here the values just found for \(\mathrm{d}A,\mathrm{d}B,\mathrm{d}C\), and noting that \(Ax+By+Cz=0\), we obtain
\[
\begin{aligned}
-z(A\xi+B\eta+C\zeta)\mathrm{d}t&=mp\sin i^2\mathbin{.}\mathrm{d}\AscendingNode\\
(Bx-Ay)(A\xi+B\eta+C\zeta)\mathrm{d}t&=(mp)^{\frac32}\sin i\mathbin{.}\mathrm{d}i\\
\{(Cy-Bz)\xi+(Az-Cx)\eta+(Bx-Ay)\zeta\}\mathrm{d}t&=\tfrac12m\mathrm{d}p.
\end{aligned}
\]
\par Thus, using the values of \(z\) and \(Bx-Ay\) (eqs. 44, 50) and introducing the forces \(W,V\), we have
\[
\begin{aligned}
\BareRoot m\mathbin{.}r\sin(v-\AscendingNode)\mathbin{.}W\mathrm{d}t&=\BareRoot p\mathbin{.}\sin i\mathbin{.}\mathrm{d}\AscendingNode\\
\BareRoot m\mathbin{.}r\cos(v-\AscendingNode)\mathbin{.}W\mathrm{d}t&=\BareRoot p\mathbin{.}\mathrm{d}i\\
2\BareRoot{mp}\mathbin{.}rV\mathrm{d}t&=\mathrm{d}p.
\end{aligned}
\]
\par We shall denote by \(\varphi\) the angle whose sine equals the eccentricity \(e\), so that \(\BareRoot p=\BareRoot a\mathbin{.}\cos\varphi\). We shall also substitute for \(m\) its value \(nna^3\). \SourceLeaf{459}In this way we shall have
\[
\begin{array}{rl}
61)\quad&\mathrm{d}\AscendingNode=\dfrac{arW\sin(v-\AscendingNode)}{\cos\varphi\mathbin{.}\sin i}n\mathrm{d}t\\[5pt]
62)\quad&\mathrm{d}i=\dfrac{arW\cos(v-\AscendingNode)}{\cos\varphi}n\mathrm{d}t\\[5pt]
63)\quad&\mathrm{d}p=2aar\cos\varphi\mathbin{.}Vn\mathrm{d}t.
\end{array}
\]
\par Differentiating equation 16, we find
\[
\xi\mathrm{d}x+\eta\mathrm{d}y+\zeta\mathrm{d}z=-\dfrac{m\mathrm{d}a}{2aa}\mathpunct{\cdot}
\]
\par Now equations 4, 5, 6 give
\[
\begin{aligned}
(Cy-Bz)\mathrm{d}t&=xr\mathrm{d}r-rr\mathrm{d}x\\
(Az-Cx)\mathrm{d}t&=yr\mathrm{d}r-rr\mathrm{d}y\\
(Bx-Ay)\mathrm{d}t&=zr\mathrm{d}r-rr\mathrm{d}z
\end{aligned}
\]
or
\[
\begin{aligned}
\mathrm{d}x&=\dfrac{x\mathrm{d}r}{r}+\dfrac{Bz-Cy}{rr}\mathrm{d}t\\[4pt]
\mathrm{d}y&=\dfrac{y\mathrm{d}r}{r}+\dfrac{Cx-Az}{rr}\mathrm{d}t\\[4pt]
\mathrm{d}z&=\dfrac{z\mathrm{d}r}{r}+\dfrac{Ay-Bx}{rr}\mathrm{d}t.
\end{aligned}
\]
\par Substituting these values gives
\[
\begin{aligned}
-\dfrac{m\mathrm{d}a}{2aa}&=(x\xi+y\eta+z\zeta)\dfrac{\mathrm{d}r}{r}\\
&\quad+\{(Bz-Cy)\xi+(Cx-Az)\eta+(Ay-Bx)\zeta\}\dfrac{\mathrm{d}t}{rr}\\[4pt]
&=-mT\mathrm{d}r-\dfrac{m^{\frac32}\BareRoot p}{r}V\mathrm{d}t\\[4pt]
&=-\dfrac{m^{\frac32}e\sin(v-\tilde\omega)}{\BareRoot p}T\mathrm{d}t-\dfrac{m^{\frac32}\BareRoot p}{r}V\mathrm{d}t.
\end{aligned}
\]
\par We shall therefore have
\[
\begin{array}{rl}
64)\quad&\begin{aligned}[t]\mathrm{d}a&=2a^3\operatorname{tang}\varphi\mathbin{.}\sin(v-\tilde\omega)\mathbin{.}Tn\mathrm{d}t\\&\quad+\dfrac{2a^4\cos\varphi}{r}Vn\mathrm{d}t.\end{aligned}
\end{array}
\]
Since \(n=\BareRoot m\mathbin{.}a^{-\frac32}\), we have \(\mathrm{d}n=-\tfrac32\dfrac{n}{a}\mathrm{d}a\), or
\[
\begin{array}{rl}
65)\quad&\begin{aligned}[t]\mathrm{d}n&=-3naa\operatorname{tang}\varphi\mathbin{.}\sin(v-\tilde\omega)\mathbin{.}Tn\mathrm{d}t\\&\quad-\dfrac{3na^3\cos\varphi}{r}Vn\mathrm{d}t.\end{aligned}
\end{array}
\]
\par Furthermore, the equation \(p=a\cos\varphi^2\) gives \(\mathrm{d}p=\cos\varphi^2\mathbin{.}\mathrm{d}a-2a\cos\varphi\mathbin{.}\sin\varphi\mathbin{.}\mathrm{d}\varphi\). Using the values of \(\mathrm{d}p,\mathrm{d}a\) from equations 63, 64, we therefore find
\SourceLeaf{460}
\[
\begin{aligned}
\mathrm{d}\varphi&=aa\sin(v-\tilde\omega)\mathbin{.}Tn\mathrm{d}t\\
&\quad+\left(\dfrac{a^3\cos\varphi^2}{er}-\dfrac{ar}{e}\right)Vn\mathrm{d}t,
\end{aligned}
\]
or, since \(\dfrac{a\cos\varphi^2}{r}-\dfrac{r}{a}=e(\cos(v-\tilde\omega)+\cos E)\),
\[
\begin{array}{rl}
66)\quad&\begin{aligned}[t]\mathrm{d}\varphi&=aa\sin(v-\tilde\omega)\mathbin{.}Tn\mathrm{d}t\\&\quad+aa(\cos(v-\tilde\omega)+\cos E)Vn\mathrm{d}t.\end{aligned}
\end{array}
\]

\par\Needspace{8\baselineskip}\bigskip
\pdfbookmark[3]{Exposition, 11}{en-pallas-II-article11}
\begin{center}\textbf{11.}\end{center}
\noindent\hspace*{\parindent}Equations 42, 43 give the following equation:
\[
\dfrac{x}{r}\cos\AscendingNode+\dfrac{y}{r}\sin\AscendingNode=\cos(v-\AscendingNode).
\]
Differentiating it, we find
\[
\begin{aligned}
&\left(\mathrm{d}x-\dfrac{x\mathrm{d}r}{r}\right)\dfrac{\cos\AscendingNode}{r}+\left(\mathrm{d}y-\dfrac{y\mathrm{d}r}{r}\right)\dfrac{\sin\AscendingNode}{r}\\
&\quad-\left(\dfrac{x}{r}\sin\AscendingNode-\dfrac{y}{r}\cos\AscendingNode+\sin(v-\AscendingNode)\right)\mathrm{d}\AscendingNode\\
&\quad+\sin(v-\AscendingNode)\mathbin{.}\mathrm{d}v=0
\end{aligned}
\]
or, after the appropriate substitutions,
\[
\begin{aligned}
&(Bz-Cy)\dfrac{\cos\AscendingNode}{r^3}\mathrm{d}t+(Cx-Az)\dfrac{\sin\AscendingNode}{r^3}\mathrm{d}t\\
&\quad-(1-\cos i)\sin(v-\AscendingNode)\mathbin{.}\mathrm{d}\AscendingNode+\sin(v-\AscendingNode)\mathbin{.}\mathrm{d}v=0.
\end{aligned}
\]
\par Thus, taking the values of \(Bx-Cy\), \(Cx-Az\) from equations 48, 49, we have
\[
\begin{array}{rl}
67)\quad&\mathrm{d}v=\dfrac{\BareRoot{mp}}{rr}\mathrm{d}t+(1-\cos i)\mathrm{d}\AscendingNode.
\end{array}
\]
Differentiating the equation \(\dfrac{p}{r}=1+e\cos(v-\tilde\omega)\), we find
\[
\begin{aligned}
\dfrac{\mathrm{d}p}{r}-\dfrac{p\mathrm{d}r}{rr}&=\cos\varphi\mathbin{.}\cos(v-\tilde\omega)\mathbin{.}\mathrm{d}\varphi\\
&\quad-e\sin(v-\tilde\omega)\mathbin{.}\mathrm{d}v+e\sin(v-\tilde\omega)\mathbin{.}\mathrm{d}\tilde\omega.
\end{aligned}
\]
\par First substituting for \(\mathrm{d}r\), \(\mathrm{d}v\) their values from equations 58, 67, we have
\[
\begin{aligned}
\dfrac{\mathrm{d}p}{r}&=\cos\varphi\mathbin{.}\cos(v-\tilde\omega)\mathbin{.}\mathrm{d}\varphi\\
&\quad+e\sin(v-\tilde\omega)\mathbin{.}(\mathrm{d}\tilde\omega-(1-\cos i)\mathrm{d}\AscendingNode)
\end{aligned}
\]
and then, substituting their values for \(\mathrm{d}p\), \(\mathrm{d}\varphi\):
\[
\begin{aligned}
&e\sin(v-\tilde\omega)\mathbin{.}(\mathrm{d}\tilde\omega-(1-\cos i)\mathrm{d}\AscendingNode)\\
&\quad=-aa\cos\varphi\mathbin{.}\cos(v-\tilde\omega)\mathbin{.}\sin(v-\tilde\omega)\mathbin{.}Tn\mathrm{d}t\\
&\qquad-aa\cos\varphi\mathbin{.}\cos(v-\tilde\omega)\mathbin{.}(\cos(v-\tilde\omega)+\cos E)Vn\mathrm{d}t\\
&\qquad+2aa\cos\varphi\mathbin{.}Vn\mathrm{d}t.
\end{aligned}
\]
\SourceLeaf{461}
\par The last two terms, which contain the factor \(Vn\mathrm{d}t\), become, on substituting \(\dfrac{\cos(v-\tilde\omega)+e}{1+e\cos(v-\tilde\omega)}\) for \(\cos E\):
\[
\begin{aligned}
&=\dfrac{aa\cos\varphi\mathbin{.}\sin(v-\tilde\omega)^2\mathbin{.}(2+e\cos(v-\tilde\omega))}{1+e\cos(v-\tilde\omega)}Vn\mathrm{d}t\\[4pt]
&=\dfrac{ar\sin(v-\tilde\omega)^2\mathbin{.}(2+e\cos(v-\tilde\omega))}{\cos\varphi}Vn\mathrm{d}t.
\end{aligned}
\]
\par Thus we have
\[
\begin{array}{rl}
68)\quad&\begin{aligned}[t]\mathrm{d}\tilde\omega&=(1-\cos i)\mathrm{d}\AscendingNode-aa\operatorname{cotang}\varphi\mathbin{.}\cos(v-\tilde\omega)\mathbin{.}Tn\mathrm{d}t\\
&\quad+\dfrac{ar\sin(v-\tilde\omega)\mathbin{.}(2+e\cos(v-\tilde\omega))}{e\cos\varphi}Vn\mathrm{d}t.\end{aligned}
\end{array}
\]

\par\Needspace{8\baselineskip}\bigskip
\pdfbookmark[3]{Exposition, 12}{en-pallas-II-article12}
\begin{center}\textbf{12.}\end{center}
\noindent\hspace*{\parindent}Finally, let \(L\) denote the mean longitude corresponding to the time \(t\). The equation \(L-\tilde\omega=E-e\sin E\) gives
\[
\mathrm{d}L=\mathrm{d}\tilde\omega+(1-e\cos E)\mathrm{d}E-\cos\varphi\mathbin{.}\sin E\mathbin{.}\mathrm{d}\varphi.
\]
\par Differentiating the equation \(\operatorname{tang}\tfrac12E=\BareRoot{\dfrac{1-e}{1+e}}\mathbin{.}\operatorname{tang}\tfrac12(v-\tilde\omega)\), we find
\[
\dfrac{\mathrm{d}E}{\sin E}=\dfrac{\mathrm{d}v}{\sin(v-\tilde\omega)}-\dfrac{\mathrm{d}\tilde\omega}{\sin(v-\tilde\omega)}-\dfrac{\mathrm{d}\varphi}{\cos\varphi}\mathpunct{\cdot}
\]
Combining these two equations, substituting for \(\mathrm{d}v\) its value (eq. 67), and setting \(1-e\cos E=\dfrac{r}{a}\mathpunct{\raisebox{.45ex}{,}}\) \(\sin E=\dfrac{r\sin(v-\tilde\omega)}{a\cos\varphi}\mathpunct{\raisebox{.45ex}{,}}\) we find
\[
\begin{aligned}
\mathrm{d}L&=n\mathrm{d}t+(1-\cos i)\mathrm{d}\AscendingNode\\
&\quad+\left(1-\dfrac{rr}{aa\cos\varphi}\right)(\mathrm{d}\tilde\omega-(1-\cos i)\mathrm{d}\AscendingNode)\\
&\quad-\dfrac{rr\sin(v-\tilde\omega)}{aa\cos\varphi^2}\left(1+\dfrac{a\cos\varphi^2}{r}\right)\mathrm{d}\varphi.
\end{aligned}
\]
In this equation let us substitute their values for \(\mathrm{d}\tilde\omega-(1-\cos i)\mathrm{d}\AscendingNode\) and for \(\mathrm{d}\varphi\), and \(2+e\cos(v-\tilde\omega)\) in place of \(1+\dfrac{a\cos\varphi^2}{r}\mathpunct{\cdot}\) In this way we obtain
\[
\begin{aligned}
\mathrm{d}L&=n\mathrm{d}t+(1-\cos i)\mathrm{d}\AscendingNode\\
&\quad-\left\{\begin{aligned}aa\operatorname{cotang}\varphi\mathbin{.}\cos(v-\tilde\omega)-\dfrac{rr\cos(v-\tilde\omega)}{e}\\
{}+\dfrac{rr\sin(v-\tilde\omega)^2}{\cos\varphi^2}(2+e\cos(v-\tilde\omega))\end{aligned}\right\}Tn\mathrm{d}t\\
&\quad+\dfrac{ar\sin(v-\tilde\omega)\mathbin{.}(2+e\cos(v-\tilde\omega))}{e\cos\varphi}(1-\cos\varphi)Vn\mathrm{d}t.
\end{aligned}
\]
\par The part of this formula containing the factor \(Tn\mathrm{d}t\) can be simplified further. For we have
\SourceLeaf{462}
\[
\begin{aligned}
&-\dfrac{rr\cos(v-\tilde\omega)}{e}+\dfrac{rr\sin(v-\tilde\omega)^2}{\cos\varphi^2}(2+e\cos(v-\tilde\omega))\\[4pt]
&\quad=\dfrac{rr}{e\cos\varphi^2}\left(\begin{aligned}2e-(1-2ee)\cos(v-\tilde\omega)\\
{}-2e\cos(v-\tilde\omega)^2-ee\cos(v-\tilde\omega)^3\end{aligned}\right)\\[4pt]
&\quad=\dfrac{rr}{e\cos\varphi^2}(1+e\cos(v-\tilde\omega))\\
&\qquad\{2e-(1+e\cos(v-\tilde\omega))\cos(v-\tilde\omega)\}\\[4pt]
&\quad=\dfrac{rr}{e\cos\varphi^2}\dfrac{a\cos\varphi^2}{r}\left(2e-\dfrac{a\cos\varphi^2\mathbin{.}\cos(v-\tilde\omega)}{r}\right)\\[4pt]
&\quad=2ar-\dfrac{aa\cos\varphi^2\mathbin{.}\cos(v-\tilde\omega)}{e}\mathpunct{\cdot}
\end{aligned}
\]
\par Thus our formula becomes
\[
\begin{array}{rl}
69)\quad&\begin{aligned}[t]\mathrm{d}L&=n\mathrm{d}t+(1-\cos i)\mathrm{d}\AscendingNode\\
&\quad-(2ar+aa\cos\varphi\mathbin{.}\operatorname{tang}\tfrac12\varphi\mathbin{.}\cos(v-\tilde\omega))Tn\mathrm{d}t\\
&\quad+\dfrac{ar\operatorname{tang}\tfrac12\varphi\mathbin{.}\sin(v-\tilde\omega)\mathbin{.}(2+e\cos(v-\tilde\omega))}{\cos\varphi}Vn\mathrm{d}t.\end{aligned}
\end{array}
\]

\par\Needspace{8\baselineskip}\bigskip
\pdfbookmark[3]{Exposition, 13}{en-pallas-II-article13}
\begin{center}\textbf{13.}\end{center}
\noindent\hspace*{\parindent}Under the usual convention, the epoch of mean longitude for time \(0\) is \(L-nt\), and this would give
\[
\begin{aligned}
&\mathrm{d}(\text{Epoch of mean long.})=-t\mathrm{d}n+(1-\cos i)\mathrm{d}\AscendingNode\\
&\quad-(2ar+aa\cos\varphi\mathbin{.}\operatorname{tang}\tfrac12\varphi\mathbin{.}\cos(v-\tilde\omega))Tn\mathrm{d}t\\
&\quad+\dfrac{ar\operatorname{tang}\tfrac12\varphi\mathbin{.}\sin(v-\tilde\omega)\mathbin{.}(2+e\cos(v-\tilde\omega))}{\cos\varphi}Vn\mathrm{d}t,
\end{aligned}
\]
where for\raisebox{-.45ex}{-} \(\mathrm{d}n\) one could substitute the value found above. In this form, however, the instantaneous variation in the epoch would contain a term that could grow without bound because of the factor \(t\). To avoid this difficulty, we shall define the epoch of mean longitude by \(L-\int n\mathrm{d}t\), which, as is clear, agrees with the usual convention for elliptic motion. Denoting the epoch of mean longitude for time zero by \(\varepsilon\), we then have
\[
\begin{array}{rl}
70)\quad&\begin{aligned}[t]\mathrm{d}\varepsilon&=(1-\cos i)\mathrm{d}\AscendingNode\\
&\quad-(2ar+aa\cos\varphi\mathbin{.}\operatorname{tang}\tfrac12\varphi\mathbin{.}\cos(v-\tilde\omega))Tn\mathrm{d}t\\
&\quad+\dfrac{ar\operatorname{tang}\tfrac12\varphi\mathbin{.}\sin(v-\tilde\omega)\mathbin{.}(2+e\cos(v-\tilde\omega))}{\cos\varphi}Vn\mathrm{d}t,\end{aligned}
\end{array}
\]
and the mean longitude for time \(t\) will be determined by the formula
\[
\begin{array}{rl}
71)\quad&L=\varepsilon+\int n\mathrm{d}t.
\end{array}
\]

\SourceLeaf{463}
\par\Needspace{8\baselineskip}\bigskip
\pdfbookmark[3]{Exposition, 14}{en-pallas-II-article14}
\begin{center}\textbf{14.}\end{center}
\noindent\hspace*{\parindent}If, in place of the two forces \(mT\), \(mV\), we introduce two others \(mR\), \(mS\) that also act in the plane of the orbit, the first parallel to the line of apsides and the second perpendicular to it, or, more precisely, if these forces are parallel to the radii drawn from the centre of the sphere to the points \(P\), \(\Pi\), we have
\[
\begin{aligned}
mR&=\chi\cos PQ=-\xi\cos XP-\eta\cos YP-\zeta\cos ZP\\
mS&=\chi\cos\Pi Q=-\xi\cos X\Pi-\eta\cos Y\Pi-\zeta\cos Z\Pi,
\end{aligned}
\]
where we can substitute the values of the cosines given by equations 36—41. We also have
\[
\begin{aligned}
T&=R\cos(v-\tilde\omega)+S\sin(v-\tilde\omega)\\
V&=-R\sin(v-\tilde\omega)+S\cos(v-\tilde\omega).
\end{aligned}
\]
\par We give here only the results of substituting these values in the various expressions for the instantaneous variations in the elements. We omit the details of the derivations and reduce everything to the form that seems most convenient for numerical calculation.
\[
\begin{array}{rl}
72)\quad&\mathrm{d}a=-\dfrac{2a^3\sin(v-\tilde\omega)}{\cos\varphi}Rn\mathrm{d}t+\dfrac{2a^4\cos\varphi\mathbin{.}\cos E}{r}Sn\mathrm{d}t
\end{array}
\]
\[
\begin{array}{rl}
73)\quad&\mathrm{d}n=\dfrac{3aan\sin(v-\tilde\omega)}{\cos\varphi}Rn\mathrm{d}t-\dfrac{3a^3n\cos\varphi\mathbin{.}\cos E}{r}Sn\mathrm{d}t
\end{array}
\]
\[
\begin{array}{rl}
74)\quad&\begin{aligned}[t]\mathrm{d}\varphi&=-aa\cos E\mathbin{.}\sin(v-\tilde\omega)\mathbin{.}Rn\mathrm{d}t\\
&\quad+aa(1+\cos E\mathbin{.}\cos(v-\tilde\omega))Sn\mathrm{d}t\end{aligned}
\end{array}
\]
\[
\begin{array}{rl}
75)\quad&\begin{aligned}[t]\mathrm{d}\tilde\omega&=(1-\cos i)\mathrm{d}\AscendingNode\\
&\quad-aa\operatorname{cotang}\varphi\left(1+\dfrac{r\sin(v-\tilde\omega)^2}{p}\right)Rn\mathrm{d}t\\
&\quad+\dfrac{ar\sin2(v-\tilde\omega)}{\sin2\varphi}Sn\mathrm{d}t\\[4pt]
&=(1-\cos i)\mathrm{d}\AscendingNode-\dfrac{aa}{e}(\cos\varphi+\sin E\mathbin{.}\sin(v-\tilde\omega))Rn\mathrm{d}t\\
&\quad+\dfrac{aa}{e}\sin E\mathbin{.}\cos(v-\tilde\omega)\mathbin{.}Sn\mathrm{d}t\end{aligned}
\end{array}
\]
\[
\begin{array}{rl}
76)\quad&\begin{aligned}[t]\mathrm{d}\varepsilon&=(1-\cos i)\mathrm{d}\AscendingNode\\
&\quad-\left\{\begin{aligned}2ar\cos(v-\tilde\omega)\\
{}+aa\operatorname{tang}\tfrac12\varphi(\cos\varphi+\sin E\mathbin{.}\sin(v-\tilde\omega))\end{aligned}\right\}Rn\mathrm{d}t\\
&\quad-aa\sin E(2\cos\varphi-\operatorname{tang}\tfrac12\varphi\mathbin{.}\cos(v-\tilde\omega))Sn\mathrm{d}t\\[4pt]
&=(1-\cos i)\mathrm{d}\AscendingNode\\
&\quad-\left\{\begin{aligned}2aa\cos E\\
{}-aa\operatorname{tang}\tfrac12\varphi(2+\cos\varphi\mathbin{.}\cos E\mathbin{.}\cos(v-\tilde\omega))\end{aligned}\right\}Rn\mathrm{d}t\\
&\quad-aa\sin E(2\cos\varphi-\operatorname{tang}\tfrac12\varphi\mathbin{.}\cos(v-\tilde\omega))Sn\mathrm{d}t.\end{aligned}
\end{array}
\]

\SourceLeaf{464}
\par\Needspace{8\baselineskip}\bigskip
\pdfbookmark[3]{Exposition, 15}{en-pallas-II-article15}
\begin{center}\textbf{15.}\end{center}
\noindent\hspace*{\parindent}The preceding investigations are independent of the nature of the perturbing forces. Suppose now that they arise from the action of another body on both the planet and the Sun. Let \(\mu m\) be the mass of this body, \(x',y',z'\) its coordinates with respect to the three fundamental planes, \mbox{\(r'=\BareRoot{(x'x'+y'y'+z'z')}\)} its distance from the Sun, and \(\rho=\BareRoot{((x'-x)^2+(y-y')^2+(z-z')^2)}\) its distance from the perturbed planet. By known principles, we then have
\[
\begin{aligned}
\xi&=\dfrac{\mu mx'}{r'^3}-\dfrac{\mu m(x'-x)}{\rho^3}\\
\eta&=\dfrac{\mu my'}{r'^3}-\dfrac{\mu m(y'-y)}{\rho^3}\\
\zeta&=\dfrac{\mu mz'}{r'^3}-\dfrac{\mu m(z'-z)}{\rho^3}\mathpunct{\cdot}
\end{aligned}
\]
\par Denoting the heliocentric position of the perturbing planet by \(L'\), we have
\[
\begin{aligned}
x'&=r'\cos XL'\\
y'&=r'\cos YL'\\
z'&=r'\cos ZL';
\end{aligned}
\]
so the formulas of Article 9 give the following, taking into account that \(\Lambda L=ML=90^0\)
\[
\begin{aligned}
T&=\mu\left(\dfrac{1}{\rho^3}-\dfrac{1}{r'^3}\right)r'\cos LL'-\dfrac{\mu r}{\rho^3}\\
V&=\mu\left(\dfrac{1}{\rho^3}-\dfrac{1}{r'^3}\right)r'\cos\Lambda L'\\
W&=\mu\left(\dfrac{1}{\rho^3}-\dfrac{1}{r'^3}\right)r'\cos ML'.
\end{aligned}
\]
Let \(\beta'\) be the inclination of the radius vector \(r'\) to the plane of the osculating orbit of the perturbed planet (taken with the sign \(+\) on the side of the pole \(M\)). Let the projection of the radius vector onto this plane form, with the line of this plane's ascending node in the \(x,y\) coordinate plane, the angle \(v'-\AscendingNode\), reckoned in the direction of motion of the perturbed planet. Then \(\beta',v'\) can be regarded as the heliocentric latitude and longitude of the perturbing body relative \SourceLeaf{465}to the plane of the osculating orbit of the perturbed planet. It is easy to see that
\[
\begin{aligned}
\cos LL'&=\cos\beta'\cos(v'-v)\\
\cos\Lambda L'&=\cos\beta'\sin(v'-v)\\
\cos ML'&=\sin\beta'.
\end{aligned}
\]
\par Finally, to gather here everything needed for the calculation, suppose that the plane in which the perturbing body moves is inclined to the \(x,y\) coordinate plane by \(i'\), and let \(\AscendingNode'\) be the longitude of the ascending node measured from the \(x\) axis. Let \(w'-\AscendingNode'\) be the distance of the heliocentric position \(L'\) from that same node, so that \(w'\) is what is called its true longitude in the orbit. Determine \(N,\Delta,J\) from the following equations.
\[
\begin{aligned}
\sin\tfrac12J\mathbin{.}\sin\tfrac12(\Delta+N)&=\sin\tfrac12(i'+i)\mathbin{.}\sin\tfrac12(\AscendingNode'-\AscendingNode)\\
\sin\tfrac12J\mathbin{.}\cos\tfrac12(\Delta+N)&=\sin\tfrac12(i'-i)\mathbin{.}\cos\tfrac12(\AscendingNode'-\AscendingNode)\\
\cos\tfrac12J\mathbin{.}\sin\tfrac12(\Delta-N)&=\cos\tfrac12(i'+i)\mathbin{.}\sin\tfrac12(\AscendingNode'-\AscendingNode)\\
\cos\tfrac12J\mathbin{.}\cos\tfrac12(\Delta-N)&=\cos\tfrac12(i'-i)\mathbin{.}\cos\tfrac12(\AscendingNode'-\AscendingNode).
\end{aligned}
\]
\par This done, we have
\[
\begin{aligned}
\operatorname{tang}(v'-\AscendingNode-\Delta)&=\cos J\mathbin{.}\operatorname{tang}(w'-\AscendingNode'-N)\\
\operatorname{tang}\beta'&=\operatorname{tang}J\mathbin{.}\sin(v'-\AscendingNode-\Delta)\\
\sin\beta'&=\sin J\mathbin{.}\sin(w'-\AscendingNode'-N)\\
\rho&=\BareRoot{(rr+r'r'-2rr'\cos\beta'\cos(v'-v))}.
\end{aligned}
\]

\par\Needspace{8\baselineskip}\bigskip
\pdfbookmark[3]{Exposition, 16}{en-pallas-II-article16}
\begin{center}\textbf{16.}\end{center}
\noindent\hspace*{\parindent}If instead of \(T,V\) we prefer to use \(R,S\), the most convenient form of the calculation seems to be to refer the positions of both the perturbing and perturbed planets to three mutually perpendicular planes. One is the plane of the osculating orbit of the perturbed planet, and one of the other two passes through its line of apsides. Let \(X',Y',Z'\) be the coordinates of the perturbing planet and \(X,Y,0\) those of the perturbed planet, given by
\SourceLeaf{466}
\[
\begin{aligned}
X'&=r'\cos PL',&\qquad X&=r\cos(v-\tilde\omega)\\
Y'&=r'\cos\Pi L',&Y&=r\sin(v-\tilde\omega)\\
Z'&=r'\cos ML',&&
\end{aligned}
\]
and we have
\[
\begin{gathered}
\rho=\BareRoot{((X'-X)^2+(Y'-Y)^2+Z'Z')}\\[4pt]
\begin{aligned}
\dfrac{R}{\mu}&=\dfrac{X'-X}{\rho^3}-\dfrac{X'}{r'^2}\\
\dfrac{S}{\mu}&=\dfrac{Y'-Y}{\rho^3}-\dfrac{Y'}{r'^3}\\
\dfrac{W}{\mu}&=\dfrac{Z'}{\rho^3}-\dfrac{Z'}{r'^3}\mathpunct{\cdot}
\end{aligned}
\end{gathered}
\]
\par The most convenient way of computing these coordinates is sufficiently well known that there is no need to dwell on it here.
\par In all the preceding investigations, the various arcs are understood to be expressed in units of the radius. In all homogeneous formulas, where the arcs have the same dimension on both sides, they may therefore also be expressed in arcseconds. In formulas that are inhomogeneous, the factor 206265 must be introduced on the side where the arcs have one dimension less. Thus equations 61, 62, 66, 68, 70, 74, 75, 76 remain the same, whereas in equations 63, 64, 65, 72, 73 the right-hand side must be divided by 206265 if all the arcs are understood to be expressed in arcseconds. If, however, one were to exempt the arc \(n\) and continue to express it in units of the radius, the right-hand side of equations 61, 62, 66, etc. would have to be multiplied by 206265, while the other equations 63, 64, 65, etc. would remain unchanged.
\par\medskip\begin{center}\rule{4em}{.4pt}\end{center}

\par\Needspace{12\baselineskip}\bigskip
\pdfbookmark[2]{Exposition, Third section}{en-pallas-II-section3}
\begin{center}
{\large\bfseries Third section.\par}
\medskip
\textit{Method for calculating the finite variations in the elements over a limited period.}
\end{center}
\pdfbookmark[3]{Exposition, 17}{en-pallas-II-article17}
\begin{center}\textbf{17.}\end{center}
\noindent\hspace*{\parindent}The smallness of the perturbing masses compared with the mass of the Sun is an extremely favourable circumstance in the theory of planetary perturbations. Strictly speaking, in calculating the \SourceLeaf{467}instantaneous variations in each element, one would have to use the true values of the elements that enter into the expression for those variations. Given how small these variations themselves are, however, the result will differ very little if only approximate values of the elements are used. One obtains at least a first approximation in this way, which can be corrected later if deemed necessary.
\par First, then, one determines by the known methods purely elliptic elements that agree with the observations as closely as possible. Now, if only the theory of the planet's motion over a limited time is at issue, one begins by dividing this time into several equal intervals, each of which we shall take to be \(\theta\) days. It will be convenient to choose the first epoch of these intervals, which we shall denote by \(T\), a little before the period for which the motion is to be calculated, and to continue the series \(T,\ T+\theta,\ T+2\theta,\ T+3\theta\) etc. a little beyond that period. Using the formulas developed above and the approximate elements, one calculates the numerical values of the instantaneous variations in the different elements at the epochs \(T,\ T+\theta,\ T+2\theta\) etc., namely the values of \(\dfrac{\mathrm{d}i}{\mathrm{d}t},\ \dfrac{\mathrm{d}\AscendingNode}{\mathrm{d}t},\ \dfrac{\mathrm{d}n}{\mathrm{d}t},\ \dfrac{\mathrm{d}\varphi}{\mathrm{d}t},\ \dfrac{\mathrm{d}\tilde\omega}{\mathrm{d}t},\ \dfrac{\mathrm{d}\varepsilon}{\mathrm{d}t}\). There is no need for \(\dfrac{\mathrm{d}a}{\mathrm{d}t}\), since the value of \(a\) is always linked to that of \(n\). It remains, then, to integrate these six differentials and to determine the mean motion \(\int n\mathrm{d}t\) by a second integration. The following method seems to us the most convenient for this purpose.

\par\begingroup
\setlength{\lineskip}{4pt}\setlength{\lineskiplimit}{4pt}
\Needspace{8\baselineskip}\bigskip
\pdfbookmark[3]{Exposition, 18}{en-pallas-II-article18}
\begin{center}\textbf{18.}\end{center}
\noindent\hspace*{\parindent}Let \(\mathrm{f}t\) be a function of \(t\) whose numerical values are given for \(t=T,\ t=T+\theta,\ t=T+2\theta,\ t=T+3\theta\) etc. Let us denote by \(\mathrm{f}'t\) the difference
\[
\mathrm{f}(t+\tfrac12\theta)-\mathrm{f}(t-\tfrac12\theta),
\]
and similarly
\[
\begin{aligned}
\text{by }\mathrm{f}''t&\text{ the difference }\mathrm{f}'(t+\tfrac12\theta)-\mathrm{f}'(t-\tfrac12\theta)\\
\mathrm{f}'''t&\text{ the difference }\mathrm{f}''(t+\tfrac12\theta)-\mathrm{f}''(t-\tfrac12\theta)\\
\mathrm{f}^{\mathrm{IV}}t&\text{ the difference }\mathrm{f}'''(t+\tfrac12\theta)-\mathrm{f}'''(t-\tfrac12\theta)
\end{aligned}
\]
and so on.
\par Forming the series of differences gives us the values of \SourceLeaf{468}\(\mathrm{f}'(T+\tfrac12\theta),\ \mathrm{f}'(T+\tfrac32\theta),\ \mathrm{f}'(T+\tfrac52\theta)\) etc., \(\mathrm{f}''(T+\theta),\ \mathrm{f}''(T+2\theta),\ \mathrm{f}''(T+3\theta)\) etc., \(\mathrm{f}'''(T+\tfrac32\theta),\ \mathrm{f}'''(T+\tfrac52\theta)\) etc. etc. Let us suppose further that
\[
\begin{gathered}
\begin{aligned}
\mathrm{f}t&=\mathrm{f}^{(-1)}(t+\tfrac12\theta)-\mathrm{f}^{(-1)}(t-\tfrac12\theta)\\
\mathrm{f}^{(-1)}t&=\mathrm{f}^{(-2)}(t+\tfrac12\theta)-\mathrm{f}^{(-2)}(t-\tfrac12\theta)
\end{aligned}\\
\text{etc.}
\end{gathered}
\]
An arbitrary value may be assigned to \(\mathrm{f}^{(-1)}(T-\tfrac12\theta)\), and the successive addition of the values of \(\mathrm{f}t\) will give the values of \(\mathrm{f}^{(-1)}(T+\tfrac12\theta),\ \mathrm{f}^{(-1)}(T+\tfrac32\theta),\ \mathrm{f}^{(-1)}(T+\tfrac52\theta)\) etc. Similarly, an arbitrary value will be assigned to \(\mathrm{f}^{(-2)}(T-\theta)\), and the successive addition of the values of \(\mathrm{f}^{(-1)}t\) will give the values of \(\mathrm{f}^{(-2)}T,\ \mathrm{f}^{(-2)}(T+\theta),\ \mathrm{f}^{(-2)}(T+2\theta)\) etc., and so on.
\par With these assumptions we have
\[
\begin{aligned}
\mathrm{I.}\quad&\int\mathrm{f}t.\,\mathrm{d}t=\alpha+\theta\bigl\{\mathrm{f}^{(-1)}t+\tfrac1{24}\mathrm{f}'t\\
&\qquad-\tfrac{17}{5760}\mathrm{f}'''t+\tfrac{367}{967680}\mathrm{f}^{\mathrm{V}}t\\
&\qquad-\tfrac{27859}{464486400}\mathrm{f}^{\mathrm{VII}}t+\tfrac{1295803}{122624409600}\mathrm{f}^{\mathrm{IX}}t-\text{etc.}\bigr\}
\end{aligned}
\]
\[
\begin{aligned}
\mathrm{II.}\quad&\int\!\int\mathrm{f}t.\,\mathrm{d}t^2=\alpha t+\beta+\theta\theta\bigl\{\mathrm{f}^{(-2)}t+\tfrac1{12}\mathrm{f}t\\
&\qquad-\tfrac1{240}\mathrm{f}''t+\tfrac{31}{60480}\mathrm{f}^{\mathrm{IV}}t\\
&\qquad-\tfrac{289}{3628800}\mathrm{f}^{\mathrm{VI}}t+\tfrac{317}{22809600}\mathrm{f}^{\mathrm{VIII}}t-\text{etc.}\bigr\},
\end{aligned}
\]
where \(\alpha\) and \(\beta\) are constant quantities.
\par The coefficients of the first series are obtained by dividing unity by
\[
\begin{aligned}
&1-\tfrac1{24}xx+\tfrac3{640}x^4-\tfrac5{7168}x^6+\text{etc.}\\
&\quad=1-\tfrac18\cdot\tfrac13xx+\dfrac{1.3}{8.16}\cdot\tfrac15\cdot x^4\\
&\qquad\quad-\dfrac{1.3.5}{8.16.24}\cdot\tfrac17\cdot x^6+\dfrac{1.3.5.7}{8.16.24.32}\cdot\tfrac19\cdot x^8-\text{etc.}\\
&\quad=\dfrac{\log(\BareRoot{(1+\tfrac14xx)}+\tfrac12x)}{\tfrac12x}\mathpunct{\cdot}
\end{aligned}
\]
Squaring the quotient gives the coefficients of the second series. Higher powers of the quotient would likewise give the coefficients of analogous series for expressing the integrals \(\int^3\mathrm{f}t.\,\mathrm{d}t^3\) etc., which we do not need for our investigation.
\par Here are two further series that can be used:
\[
\begin{aligned}
\mathrm{III.}\quad&\int\mathrm{f}t.\,\mathrm{d}t=\alpha+\tfrac12\theta\bigl\{\\
&\quad(\mathrm{f}^{(-1)}(t-\tfrac12\theta)+\mathrm{f}^{(-1)}(t+\tfrac12\theta))\\
&\quad-\tfrac1{12}(\mathrm{f}'(t-\tfrac12\theta)+\mathrm{f}'(t+\tfrac12\theta))\\
&\quad+\tfrac{11}{720}(\mathrm{f}'''(t-\tfrac12\theta)+\mathrm{f}'''(t+\tfrac12\theta))\\
&\quad-\tfrac{191}{60480}(\mathrm{f}^{\mathrm{V}}(t-\tfrac12\theta)+\mathrm{f}^{\mathrm{V}}(t+\tfrac12\theta))+\text{etc.}\bigr\}
\end{aligned}
\]
\[
\begin{aligned}
\mathrm{IV.}\quad&\int\!\int\mathrm{f}t.\,\mathrm{d}t^2=\alpha t+\beta+\tfrac12\theta\theta\bigl\{\\
&\quad(\mathrm{f}^{(-2)}(t-\tfrac12\theta)+\mathrm{f}^{(-2)}(t+\tfrac12\theta))\\
&\quad-\tfrac1{24}(\mathrm{f}(t-\tfrac12\theta)+\mathrm{f}(t+\tfrac12\theta))\\
&\quad+\tfrac{17}{1920}(\mathrm{f}''(t-\tfrac12\theta)+\mathrm{f}''(t+\tfrac12\theta))\\
&\quad-\tfrac{367}{193536}(\mathrm{f}^{\mathrm{IV}}(t-\tfrac12\theta)+\mathrm{f}^{\mathrm{IV}}(t+\tfrac12\theta))+\text{etc.}\bigr\}.
\end{aligned}
\]
\SourceLeaf{469}The coefficients of the third series are obtained by dividing \(1-\tfrac18xx+\dfrac{1.3}{8.16}x^4-\dfrac{1.2.5}{8.16.24}x^6+\text{etc.}\) by \(1-\tfrac18\cdot\tfrac13xx+\dfrac{1.3}{8.16}\cdot\tfrac15x^4-\dfrac{1.3.5}{8.16.24}\cdot\tfrac17x^6+\text{etc.}\) or by expanding the following in a series
\[
\dfrac{\tfrac12x}{\BareRoot{(1+\tfrac14xx)}.\log(\BareRoot{(1+\tfrac14xx)}+\tfrac12x)}\mathpunct{\cdot}
\]
Similarly, the coefficients of the fourth series arise from the expansion of
\[
\dfrac{\tfrac14xx}{\BareRoot{(1+\tfrac14xx)}.\{\log(\BareRoot{(1+\tfrac14xx)}+\tfrac12x)\}^2}\mathpunct{\cdot}
\]
The coefficients of the fourth series are obtained still more easily by multiplying those of the first by \(1,\ -1,\ -3,\ -5,\ -7\) etc. Integrals of higher order could also be expressed in an analogous way.
\par We omit the proofs of these theorems here, since they can easily be deduced from the theory of generating functions recently presented by an illustrious geometer.
\par\endgroup

\par\Needspace{9\baselineskip}\bigskip
\pdfbookmark[3]{Exposition, 19}{en-pallas-II-article19}
\begin{center}\textbf{19.}\end{center}
\begingroup
\setlength{\lineskip}{4pt}\setlength{\lineskiplimit}{4pt}
\noindent\hspace*{\parindent}Applying these methods of integration to our variations in the elements gives, apart from the constants introduced by integration, the values of \(i,\ \AscendingNode,\ \varphi,\ n,\ \tilde\omega,\ \varepsilon\) at epochs intermediate to those for which the instantaneous variations were calculated, and the value of \(\int n\mathrm{d}t\) at the original epochs, if formulas I, II are used, or vice versa if formulas III, IV are preferred. One can also use formula III for single integration and formula II for double integration. This gives all the elements at the same epochs. The choice is of little consequence, since these values of the elements need serve only to derive, by the known methods of interpolation, the values corresponding to the epochs of the different observations. The calculations from these observations will yield, by known methods, the values of the constants. There are seven of them, but they reduce to six because the constant \(\alpha\) resulting from \(\int\dfrac{\mathrm{d}\varepsilon}{\mathrm{d}t}\mathrm{d}t\) and the constant \(\beta\) arising from \(\int n\mathrm{d}t\) or \(\int\!\int\dfrac{\mathrm{d}n}{\mathrm{d}t}\mathrm{d}t^2\) combine into a single constant.
\par\endgroup

\SourceLeaf{470}
\par\Needspace{9\baselineskip}\bigskip
\pdfbookmark[3]{Exposition, 20}{en-pallas-II-article20}
\begin{center}\textbf{20.}\end{center}
\begingroup
\setlength{\lineskip}{4pt}\setlength{\lineskiplimit}{4pt}
\noindent\hspace*{\parindent}The variable values of the elements obtained by this method will be accurate up to quantities of the order of the square of the perturbing masses. If still greater precision is desired, one need only repeat this calculation using the variable elements just found. This gives results accurate up to quantities of the third order. It would be superfluous to repeat the calculation once more. In the second calculation one may even assume. that the elements remain constant for some time, i.e. use one and the same set of elements in calculating the instantaneous variations for several epochs before or after the one to which it corresponds. In general, one does not change the set until the difference between it and the set that would have to replace it becomes appreciable enough. Consequently, the smaller the instantaneous variations in the elements, the greater the number of epochs for which the same set of elements may be used.
\par In practice it will be a little more convenient to multiply the values of \(\dfrac{\mathrm{d}i}{\mathrm{d}t},\ \dfrac{\mathrm{d}\AscendingNode}{\mathrm{d}t},\ \dfrac{\mathrm{d}\varphi}{\mathrm{d}t},\ \dfrac{\mathrm{d}\tilde\omega}{\mathrm{d}t},\ \dfrac{\mathrm{d}\varepsilon}{\mathrm{d}t}\) by \(\theta\) and those of \(\dfrac{\mathrm{d}n}{\mathrm{d}t}\) by \(\theta\theta\) before forming the series of differences and sums. It hardly needs saying that these quantities should first be expressed in seconds. The most suitable size of the interval \(\theta\) depends partly on the speed of motion of the perturbing and perturbed planets and partly on the degree of precision sought. In using this method to calculate the perturbations of Pallas produced by Jupiter during the years \mbox{1803 . . . . 1816}, the author chose an interval of 50 days. The discerning calculator must judge whether, in other circumstances, this interval should be decreased or increased. We must omit here several other practical remarks that will suggest themselves to any experienced calculator undertaking similar work.
\par\endgroup
\begin{center}\rule{0.18\textwidth}{0.35pt}\end{center}

\SourceLeaf{471}
\par\Needspace{12\baselineskip}\bigskip
\pdfbookmark[2]{Exposition, Fourth section, First draft}{en-pallas-II-section4-first}
\begin{center}
{\large\bfseries Fourth section.\quad [First draft.]\par}
\medskip
\textit{Principles for determining the motion for an unlimited time.}
\end{center}
\pdfbookmark[3]{Exposition, [21]}{en-pallas-II-article21}
\begin{center}[\textbf{21.}]\end{center}
\noindent\hspace*{\parindent}Integrating the instantaneous variations of the elements from their numerical values gives the elements for only a limited time. To carry out the indefinite integration, one must first express these variations as functions of time that can be integrated. This is precisely where the difficulty of the problem lies. Given the smallness of the perturbing masses compared with the mass of the Sun, we regard the variations of the elements, or more generally the quantities containing the factor \(\mu\), as very small quantities of the \textit{first order}. Those containing its square or the product of \(\mu\) and another perturbing mass will be of the second order, and so on. From now on we shall denote the true longitude of the node (reckoned on the fixed ecliptic) at an undetermined instant by \(\AscendingNode+\delta\AscendingNode\), where \(\AscendingNode\) is a constant quantity and \(\delta\AscendingNode\) is the variable part of the first order. We shall proceed in the same way with the other elements. It is evident from this that if we determine the instantaneous variation of an element by calculating all the quantities in its expression from the constant parts of the elements, that variation will be accurate up to quantities of the second order (excluded). In general, the error in the variations of the elements will be one order higher than the order of the values of the elements used to calculate them. This gives rise to the method of successive approximations. We must admit that, however simple this method is in principle, carrying it out could become almost impracticable if even the second approximation had to be calculated \textit{in full}. Fortunately this is quite unnecessary for the needs of astronomy. We shall confine ourselves to the first approximation and add a few modifications derived from a reasoned consideration of the second-order terms.

\par\Needspace{9\baselineskip}\bigskip
\pdfbookmark[3]{Exposition, [22]}{en-pallas-II-article22}
\begin{center}[\textbf{22.}]\end{center}
\begingroup
\setlength{\lineskip}{4pt}\setlength{\lineskiplimit}{4pt}
\noindent\hspace*{\parindent}The instantaneous variations of each element are evidently products of \(\mathrm{d}t\) and functions of time and of the elements of the \SourceLeaf{472}perturbed planet and of the perturbing planet. In the first approximation, all these elements are supposed constant, and time enters only through the values of the mean longitudes of the two planets, which are
\[
\begin{aligned}
L&=N+nt\\
L'&=N'+n't,
\end{aligned}
\]
where we distinguish by primes all quantities relating to the perturbing planet. In this way the instantaneous variation of each element takes the form \(\mathrm{d}t.(\text{function of }L\text{ and }L')\). It is also evident that this function will be \textit{periodic} in \(L\text{ and }L'\), because it will [not] change in value if \(L\text{ and }L'\) are varied by \(360^{0}\) or a multiple of \(360^{0}\). Functions of this kind are known to be expressible as a series of terms of the form \(k\cos(iL+i'L')\) or \(k\sin(iL+i'L')\), where \(k\) is a constant coefficient, \(i\) runs through all positive integers (including zero), and \(i'\) through all positive or negative integers. On integration, the term for which \(i=i'=0\) will give \(kt\), the secular variation of the element. The other terms will give periodic parts of the form \(\dfrac{k}{in+i'n'}\sin(iL+i'L')\). If any terms for which \(in+i'n'=0\) were found, they would have to be excepted and would add \(kt\cos(iL+i'L')\) to the secular variation. It is evident, however, that such terms can occur only when the mean motions are in a rational ratio. Finally, a constant must be added.
\par\endgroup

\par\Needspace{9\baselineskip}\bigskip
\pdfbookmark[3]{Exposition, [23]}{en-pallas-II-article23}
\begin{center}[\textbf{23.}]\end{center}
\begingroup
\setlength{\lineskip}{4pt}\setlength{\lineskiplimit}{4pt}
\noindent\hspace*{\parindent}This method gives the elements \(\AscendingNode+\delta\AscendingNode,\ i+\delta i,\ \varphi+\delta\varphi,\ \tilde\omega+\delta\tilde\omega,\ N+\delta N,\ n+\delta n\). In the expansion of the instantaneous variation of \(n+\delta n\), the coefficients of all the terms for which \(i=0\) become zero. It follows that neither the mean motion nor the major axis contains a secular variation in the strict sense, at least if we stop at the first power of the perturbing force. These elements will also contain no periodic terms independent of \(L\). To prove this directly, let us take up the formula \(m\mathrm{d}\dfrac{1}{a}\bigl(\text{or rather }m\mathrm{d}\dfrac{1}{a+\delta a}\bigr)=2(\xi\mathrm{d}x+\eta\mathrm{d}y+\zeta\mathrm{d}z)\) again. It is easy to see that if we set
\[
m\left\{\frac{xx'+yy'+zz'}{r'^{8}}-\frac{1}{\rho}\right\}=\Omega
\]
\SourceLeaf{473}the forces \(\xi,\eta,\zeta\) are expressed by the partial differentials
\[
\xi=\mu\left(\frac{\mathrm{d}\Omega}{\mathrm{d}x}\right)\mathpunct{\raisebox{.45ex}{,}}\qquad
\eta=\mu\left(\frac{\mathrm{d}\Omega}{\mathrm{d}y}\right)\mathpunct{\raisebox{.45ex}{,}}\qquad
\zeta=\mu\left(\frac{\mathrm{d}\Omega}{\mathrm{d}z}\right)\mathpunct{\cdot}
\]
Thus \(\mathrm{d}\dfrac{2\mu}{a+\delta a}\) will be the differential of \(m\Omega\) when the quantities relating to the perturbing planet are treated as constant. It is now clear that \(\Omega\) is a \textit{periodic} function of \(\boldsymbol{L}\) and \(\boldsymbol{L}'\). If we therefore expand it in terms of the form \(k\cos(iL+i'L')\) and \(k\sin(iL+i'L')\), its differential, with \(L'\) treated as constant, will contain no term independent of \(L\). And since we have
\[
\begin{aligned}
n+\delta n&=\BareRoot{m}.(a+\delta a)^{-\frac{3}{2}}\\
\mathrm{d}(n+\delta n)&=-\tfrac{3}{2}\BareRoot{m}.(a+\delta a)^{-\frac{5}{2}}\mathrm{d}(a+\delta a)=\tfrac{3}{2}\BareRoot{\dfrac{m}{a+\delta a}}\cdot\mathrm{d}\frac{1}{a+\delta a}\mathpunct{\raisebox{.45ex}{,}}
\end{aligned}
\]
we obtain, considering only the first-order terms,
\[
\mathrm{d}(n+\delta n)=3\frac{\mu}{\BareRoot{ma}}\cdot\mathrm{d}\Omega,
\]
with the differential \(\mathrm{d}\Omega\) taken with respect to \(L\). It follows that the variation \(\mathrm{d}(n+\delta n)\) has the form indicated above.
\par
If \(\bar n\) is the constant introduced by integrating \(\mathrm{d}(n+\delta n)\), it is clear that what corresponds to the mean motion, that is, the integral \(\int n\mathrm{d}t\), will consist
\begin{enumerate}\setlength{\itemsep}{0pt}\setlength{\parsep}{0pt}
\item[1)] of periodic terms
\item[2)] of a term proportional to the\raisebox{.45ex}{-} time, \(=\bar n t\)
\item[3)] of a constant part.
\end{enumerate}
\par
If we therefore combine this mean motion with the variable epoch, which will itself also consist
\begin{enumerate}\setlength{\itemsep}{0pt}\setlength{\parsep}{0pt}
\item[1)] of periodic terms
\item[2)] of a secular variation that we shall denote by \(\bar\varepsilon t\)
\item[3)] of a constant part,
\end{enumerate}
\noindent the mean longitude will take the form \(\bar L+(\bar n+\bar\varepsilon)t+P\), where \(P\) denotes the periodic parts.
\par
This leaves six constant terms, which we shall call the \textit{mean values of the elements}. Combining them with the \SourceLeaf{474}periodic parts and the secular variations gives the complete values of the elements at any instant.
\par
For the constant parts of the elements \(\AscendingNode,\ i,\ \varphi,\ \tilde\omega\), from which the perturbations are calculated, it is appropriate to choose the mean values themselves, that is, the constants introduced by integration, and for [those of] \(L\) and \(n\) the quantities \(\bar L\) and \(\bar n+\bar\varepsilon\). It is clear, however, that in practice this will require two calculations. After [making] the first calculation using any approximate elements, we shall determine by known methods the values to assign to the six constants to obtain the best agreement with the observations, then repeat the calculation with these values. Unless the first values were too far from the true ones, we shall certainly have no need to make the calculation for the third time.
\par\endgroup

\par\Needspace{9\baselineskip}\bigskip
\pdfbookmark[3]{Exposition, [24]}{en-pallas-II-article24}
\begin{center}[\textbf{24}].\end{center}
\begingroup
\makeatletter
\def\@makefnmark{\hbox{\normalfont\@thefnmark}}
\makeatother
\noindent\hspace*{\parindent}If the ratio of \(n\text{ and }n'\) is rational, the value of \(n+\delta n\) will contain a part proportional to the time, or a secular variation, and the mean motion \(\int n\mathrm{d}t\) will contain a term proportional to the square of the time. We can leave it at that for the present needs of astronomy, but we shall see that considering terms that depend on higher powers of the masses restores a \textit{periodic form} to this apparently secular equation. This is all the more remarkable because the theory of the motion of Pallas will in fact furnish us with this case\HistoricalNoteEight{See pp. 557---559.] }.
\par\endgroup

\par\Needspace{9\baselineskip}\bigskip
\pdfbookmark[3]{Exposition, [25]}{en-pallas-II-article25}
\begin{center}[\textbf{25.}]\end{center}
\begingroup
\noindent\hspace*{\parindent}We shall now indicate a very simple method for calculating in full the perturbations of the order of the square of the perturbing force. Let \(Q\mathrm{d}t\) be the instantaneous variation of an element, for example of \(\AscendingNode+\delta\AscendingNode\). Then \(Q\) will depend on the elements of the perturbed planet and of the perturbing planet. If we substitute the values of these elements that are correct to the first order in the perturbations, it is clear that \(Q\) will be correct to the second order (inclusive). Let \SourceLeaf{475}\(a,\ b,\ c,\ e,\ f,\ g\) be the mean values of the elements of the perturbed planet and \(a+\Delta a,\ b+\Delta b,\ c+\Delta c,\ e+\Delta e,\ f+\Delta f,\ g+\Delta g\) the values correct to the first order. Let \(a',\ b',\ c',\ e',\ f',\ g',\ a'+\Delta a'\) etc. denote the same quantities for the perturbing planet. We may suppose
\[
\begin{alignedat}{2}
Q=Q^0&{}+\Delta a\cdot\left(\frac{\mathrm{d}Q^0}{\mathrm{d}a}\right)&&{}+\Delta a'\cdot\left(\frac{\mathrm{d}Q^0}{\mathrm{d}a'}\right)\\[3pt]
&{}+\Delta b\cdot\left(\frac{\mathrm{d}Q^0}{\mathrm{d}b}\right)&&{}+\Delta b'\cdot\left(\frac{\mathrm{d}Q^0}{\mathrm{d}b'}\right)\\[3pt]
&{}+\Delta c\cdot\left(\frac{\mathrm{d}Q^0}{\mathrm{d}c}\right)&&{}+\Delta c'\cdot\left(\frac{\mathrm{d}Q^0}{\mathrm{d}c'}\right)\\[3pt]
&\quad\text{etc.}&&\quad\text{etc.,}
\end{alignedat}
\]
\noindent if we restrict ourselves to quantities of the second order. The quantities \(\Delta a,\allowbreak\ \Delta b,\allowbreak\ \Delta c,\allowbreak\ \Delta e,\allowbreak\ \Delta f,\allowbreak\ \Delta g\) each contain a term proportional to the time and periodic functions of \(nt\) and \(n't\) or .\ .\ .\ .\ .
\par\medskip\begin{center}\rule{.18\linewidth}{.3pt}\end{center}
\endgroup

\par\Needspace{12\baselineskip}\bigskip
\pdfbookmark[2]{Fourth section. [Second draft.]}{en-pallas-II-fourth-second-draft}
\begin{center}{\large\bfseries Fourth section. [Second draft.]\par}\medskip
\textit{Expansion of periodic functions into series.}\end{center}
\pdfbookmark[3]{Exposition, Second Draft, 21}{en-pallas-II-second-article21}
\begin{center}\textbf{21.}\end{center}
\begingroup
\noindent\hspace*{\parindent}A function of one variable is called periodic if it does not change when the value of that variable is increased by a constant amount. This increment of the variable may be called its period. A function of several variables may be periodic with respect to some of them and nonperiodic with respect to others. We may suppose that the variables with respect to which a function is periodic are arcs of a circle and that the period of each is equal to \(360^0\) or \(2\pi\). Indeed, if a function of \(x,y,z\) etc. does not change when \(x\) is increased by \(a\), \(y\) by \(b\), \(z\) by \(c\) etc., we need only replace the variables \(x,y,z\) etc. by \(x'=\frac{2\pi x}{a}\), \(y'=\frac{2\pi y}{b}\), \(z'=\frac{2\pi z}{c}\) etc.
\par
Let us first consider the periodic function \(\mathrm{X}\) of a single variable \(x\) and suppose that
\[
\begin{aligned}
\mathrm{X}={}&a+a'\cos x+a''\cos2x+a'''\cos3x+\text{etc.}\\
&{}+\beta'\sin x+\beta''\sin2x+\beta'''\sin3x+\text{etc.}
\end{aligned}
\]
\noindent\SourceLeaf{476}We then have \(a=\frac{\int\mathrm{X}\mathrm{d}x}{2\pi}\), where the integral is taken from \(x=0\) to \(x=2\pi\). Indeed, indefinite integration gives
\[
\begin{aligned}
\int\mathrm{X}\mathrm{d}x={}&\text{Const.}+ax+a'\sin x+\tfrac12a''\sin2x+\tfrac13a'''\sin3x+\text{etc.}\\
&{}-\beta'\cos x-\tfrac12\beta''\cos2x-\tfrac13\beta'''\cos3x-\text{etc.}
\end{aligned}
\]
\noindent and since all terms except \(ax\) have the same value at \(x=0\) as at \(x=2\pi\), the value of the integral between these limits is \(2\pi a\). In the same way we obtain
\[
\setlength{\arraycolsep}{4pt}
\begin{array}{lll}
a'=\dfrac{\int\mathrm{X}\cos x\mathrm{d}x}{\pi},&a''=\dfrac{\int\mathrm{X}\cos2x\mathrm{d}x}{\pi},&a'''=\dfrac{\int\mathrm{X}\cos3x\mathrm{d}x}{\pi}\quad\text{etc.}\\[4pt]
\beta'=\dfrac{\int\mathrm{X}\sin x\mathrm{d}x}{\pi},&\beta''=\dfrac{\int\mathrm{X}\sin2x\mathrm{d}x}{\pi},&\beta'''=\dfrac{\int\mathrm{X}\sin3x\mathrm{d}x}{\pi}\quad\text{etc.}
\end{array}
\]
\par\endgroup

\par\Needspace{9\baselineskip}\bigskip
\pdfbookmark[3]{Exposition, Second Draft, 22}{en-pallas-II-second-article22}
\begin{center}\textbf{22.}\end{center}
\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\setlength{\lineskip}{4pt}\setlength{\lineskiplimit}{4pt}
\noindent\hspace*{\parindent}We have just proved that \textit{if there exists} a series
\[
\begin{aligned}
&a+a'\cos x+a''\cos2x+a'''\cos3x+\text{etc.}\\
&\quad{}+\beta'\sin x+\beta''\sin2x+\beta'''\sin3x+\text{etc.,}
\end{aligned}
\]
\noindent equal to the function \(\mathrm{X}\), the coefficients \(a\), \(a'\), \(\beta'\), \(a''\), \(\beta''\) etc. will conform to the stated formulas. But since the general possibility of such an expansion might seem doubtful, it will be appropriate to consider the converse theorem separately as well.
\par
Suppose, then, that \(\mathrm{f}x\) denotes a function of \(x\), whether periodic or not, whose value always remains \textit{finite} while \(x\) lies between \(0\) and \(2\pi\). Taking the integrals from \(x=0\) to \(x=2\pi\), let
\[
\begin{gathered}
\int\mathrm{f}x.\mathrm{d}x=2\pi a,\quad\int\mathrm{f}x.\cos x.\mathrm{d}x=\pi a',\\[3pt]
\int\mathrm{f}x.\cos2x.\mathrm{d}x=\pi a'',\quad\int\mathrm{f}x.\cos3x.\mathrm{d}x=\pi a'''\text{etc.}\\[3pt]
\int\mathrm{f}x.\sin x.\mathrm{d}x=\pi\beta',\quad\int\mathrm{f}x.\sin2x.\mathrm{d}x=\pi\beta'',\\[3pt]
\int\mathrm{f}x.\sin3x.\mathrm{d}x=\pi\beta'''\text{etc.}
\end{gathered}
\]
\noindent and let us seek to determine the value of the series
\[
\tag*{(T)}\begin{aligned}
&a+a'\cos t+a''\cos2t+a'''\cos3t+\text{etc.}\\
&\quad{}+\beta'\sin t+\beta''\sin2t+\beta'''\sin3t+\text{etc.}
\end{aligned}
\]
\noindent Since it is evidently a periodic function of \(t\), we may \SourceLeaf{477}assume that \(t\) lies between \(0\) and \(2\pi\). We shall see below that we must distinguish the case in which \(t\) is strictly between these limits from the case in which \(t=0\) or \(=2\pi\).
\par
Let us first consider the more general series
\[
\tag*{(U)}\begin{aligned}
&a+a'\tfrac{1-e}{1+e}\cos t+a''\left(\tfrac{1-e}{1+e}\right)^2\cos2t+a'''\left(\tfrac{1-e}{1+e}\right)^3\cos3t+\text{etc.}\\[3pt]
&\quad{}+\beta'\tfrac{1-e}{1+e}\sin t+\beta''\left(\tfrac{1-e}{1+e}\right)^2\sin2t+\beta'''\left(\tfrac{1-e}{1+e}\right)^3\sin3t+\text{etc.}
\end{aligned}
\]
\noindent Notice that it equals the integral
\[
\begin{aligned}
&\int\frac{1}{2\pi}\mathrm{f}x.\mathrm{d}x.\Bigl(1+2\frac{1-e}{1+e}\cos(x-t)\\[3pt]
&\qquad{}+2\left(\frac{1-e}{1+e}\right)^2\cos2(x-t)+2\left(\frac{1-e}{1+e}\right)^3\cos3(x-t)+\text{etc.}\Bigr),
\end{aligned}
\]
\noindent taken from \(x=0\) to \(x=2\pi\). The series in parentheses is equal to
\[
\frac{1-\left(\frac{1-e}{1+e}\right)^2}{1+\left(\frac{1-e}{1+e}\right)^2-2\frac{1-e}{1+e}\cos(x-t)}
=\frac{e}{\sin\tfrac12(x-t)^2+ee\cos\tfrac12(x-t)^2},
\]
\noindent as one can easily verify by multiplication. Thus we have
\[
{}^{\mathrm{e}}_{\mathrm{e}}\!U=\frac{1}{2\pi}\int\frac{e\mathrm{f}x.\mathrm{d}x}{\sin\tfrac12(x-t)^2+ee\cos\tfrac12(x-t)^2},
\]
\noindent with the integral taken from \(x=0\) to \(x=2\pi\). Now let us introduce another variable \(y\) such that
\[
\operatorname{tang}\tfrac12(x-t)=e\operatorname{tang}\tfrac12y,
\]
\noindent where we may assume that \(\tfrac12y\) lies in the same quadrant as \(\tfrac12(x-t)\) (provided that \(e\) is positive). We then have
\[
U=\frac{1}{2\pi}\int\mathrm{f}x.\mathrm{d}y,
\]
\noindent with the integration extending from the value of \(y\) corresponding to \(x=0\) to that corresponding to \(x=2\pi\), that is, from \(y=\theta-\pi\) to \(y=\theta+\pi\), if we set
\[
e\operatorname{cotang}\tfrac12t=\operatorname{tang}\tfrac12\theta
\]
\noindent and take \(\theta\) between \(-90^0\) and \(+90^0\).
\par
Now we see that \(T\) is the limit of \(U\) as \(e\) decreases indefinitely. Let \(e\) therefore be infinitesimal. Then \(\theta\) will be infinitesimal as well, at least apart from the case \(t=0\), which we shall discuss separately. Thus, since the value of \(\mathrm{f}x\) is always\SourceLeaf{478} finite, the value of the integral \(\int\mathrm{f}x.\mathrm{d}y\) taken between \(y=-\pi\) and \(y=\theta-\pi\) will be infinitesimal, as will the value between \(y=\pi\) and \(y=\theta+\pi\). Moreover, it is evident that for all values of \(y\) between \(-\pi\) and \(+\pi\) whose distances from these limits are finite, \(x\) differs infinitesimally little from \(t\), and consequently \(\mathrm{f}x\) differs infinitesimally little from \(\mathrm{f}t\). Thus the integral \(\int\mathrm{f}x.\mathrm{d}y\) taken from \(y=\theta-\pi\) to \(y=\theta+\pi\) will differ infinitesimally little from the same integral taken from \(y=-\pi\) to \(y=+\pi\) (the difference is generally and rigorously zero whenever \(\mathrm{f}\) is a periodic function). The latter in turn will differ infinitesimally little from the integral \(\int\mathrm{f}t.\mathrm{d}y\) taken between the same limits, that is, from \(2\pi\mathrm{f}t\). Hence \(T=\mathrm{f}t\).
\par
\Needspace{15\baselineskip}
In the case \(t=0\), the integration in the formula \(U=\frac{1}{2\pi}\int\mathrm{f}x.\mathrm{d}y\) must extend from \(y=0\) to \(y=2\pi\). For all values of \(y\) between \(0\) and \(\pi\) whose distances from these limits are finite, \(x\) will be infinitesimal. But for all values of \(y\) between \(\pi\) and \(2\pi\) whose distances from these limits are finite, \(x\) will differ infinitesimally little from \(2\pi\). Thus the integral \(\int\mathrm{f}x.\mathrm{d}y\) taken from \(y=0\) to \(y=\pi\) will differ infinitesimally little from the integral \(\int\mathrm{f}0.\mathrm{d}y\), that is, from \(\pi\mathrm{f}0\). But taken from \(y=\pi\) to \(y=2\pi\), it will differ infinitesimally little from \(\int\mathrm{f}2\pi.\mathrm{d}y\), that is, from \(\pi\mathrm{f}2\pi\), so that \(T=\frac12(\mathrm{f}0+\mathrm{f}2\pi)\). Moreover, when \(\mathrm{f}\) denotes a periodic function, this result is covered by the general formula \(T=\mathrm{f}t\).
\par\medskip\begin{center}\rule{.24\linewidth}{.3pt}\end{center}
\endgroup

\clearpage
\SourceLeaf{479}
\pdfbookmark[1]{Posthumous Papers III. Special Perturbations of Pallas by Jupiter. First Calculation.}{en-pallas-III}
\fancyhead[L]{\small POSTHUMOUS PAPERS. PERTURBATIONS OF PALLAS}
\begin{center}
{\Large POSTHUMOUS PAPERS.\par}
\bigskip
{\large [III. SPECIAL PERTURBATIONS OF PALLAS BY JUPITER. FIRST CALCULATION.]\par}
\medskip
[OCTOBER—DECEMBER 1810.]
\end{center}
\par\Needspace{9\baselineskip}\bigskip
\pdfbookmark[2]{First Calculation, [1]}{en-pallas-III-fragment1}
\begin{center}[1.]\end{center}
\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\setlength{\lineskip}{4pt}\setlength{\lineskiplimit}{4pt}
\noindent\hspace*{\parindent}[The calculation concerns the perturbations of the elements and extends over the 3000-day period from 1803 June 30 to 1811 September 16. The period was divided into 60 intervals of 50 days each, so that the calculations had to be carried out for 61 instants in all. The calculation relies chiefly on formulas derived, with insignificant modifications, in the »Exposition d’une nouvelle méthode« etc. See Art. 20 of that work (page 464 of this volume).
\par
The following notation was used, taking the plane of Pallas’s orbit as the fundamental plane.
\begin{center}
\begin{tabular}{@{}r@{\ }p{.86\linewidth}@{}}
\(r={}\)&Radius vector of Pallas\\
\(v={}\)&heliocentric longitude of Pallas in its orbit\\
\(E={}\)&eccentric anomaly of Pallas\\
\(r'={}\)&Radius vector of Jupiter\\
\(w'={}\)&heliocentric longitude of Jupiter in its orbit\\
\(v'={}\)&longitude of Jupiter, projected onto the plane of Pallas’s orbit\\
\(\beta'={}\)&latitude of Jupiter above the plane of Pallas’s orbit\\
\(\rho={}\)&distance between Pallas and Jupiter\\
\(\mu={}\)&mass of Jupiter in units of the Sun’s mass\\
\(k={}\)&constant of the Theoria motus
\end{tabular}
\end{center}
\[
\begin{gathered}
\left.
\begin{aligned}
\begin{gathered}a,\ e,\ \varphi,\ \tilde\omega,\ p=a(1-ee),\\ n,\ \varepsilon,\ i,\ \AscendingNode\end{gathered}&=\text{elements of Pallas’s orbit}\\
a',\ e'\ \text{etc.}&=\text{elements of Jupiter’s orbit}
\end{aligned}
\right\}\quad\\
\text{with their usual meanings.}
\end{gathered}
\]
\par
For brevity we put
\[
\begin{aligned}
r'\cos\beta'\cos(v-v')&=\xi&\qquad\frac{1}{\rho^{3}}-\frac{1}{r'^{3}}&=\Delta\\
r'\cos\beta'\sin(v-v')&=\eta&&\\
r'\sin\beta'&=\zeta&\frac{\mu k\mathrm{d}t}{\BareRoot{p}}&=(1),
\end{aligned}
\tag*{1)}
\]
\SourceLeaf{480}which also gives \(rr+r'r'-2r\xi=\rho\rho\). The quantities \(T,V,W\), which here differ from the quantities denoted by the same symbols in the Exposition, Art. 15 (page 458), by the factors \(-\dfrac{a}{\cos\varphi}\), \(-\dfrac{ar}{\cos\varphi}\), \(+\dfrac{ar}{\cos\varphi}\), respectively, are calculated by the following formulas.
\[
T=\frac{(1)r}{\rho^{3}}-(1)\Delta\xi,\qquad V=(1)r\Delta\eta,\qquad W=(1)r\Delta\zeta,
\tag*{2)}
\]
These give the amounts of the instantaneous perturbations during the interval \(\mathrm{d}t\).
\[
\begin{aligned}
\mathrm{d}i&=\cos(v-\AscendingNode).W\\
\mathrm{d}\AscendingNode&=(2)\sin(v-\AscendingNode).W\\
\mathrm{d}n&=(4)\sin(v-\tilde\omega).T+\frac{(5)}{rr}V\\
\mathrm{d}\varphi&=(6)\sin(v-\tilde\omega).T+\frac{(6)(\cos(v-\tilde\omega)+\cos E)}{r}V\\
\mathrm{d}\tilde\omega&=A+(7)\cos(v-\tilde\omega).T\\
&\qquad+(8)\sin(\dot v-\tilde\omega).\left(1+\frac{p}{r}\right)V\\
\mathrm{d}\varepsilon&=A+(9)rT+(10)\cos(v-\tilde\omega).T\\
&\qquad+(11)\sin(v-\tilde\omega).\left(1+\frac{p}{r}\right)V,
\end{aligned}
\tag*{3)}
\]
Here, for brevity, the following notation is used.
\[
A=(3)\sin(v-\AscendingNode).W
\]
\[
\begin{aligned}
(2)&=\frac{1}{\sin i}&\qquad(7)&=\frac{p}{e}\\[3pt]
(3)&=\operatorname{tang}\tfrac{1}{2}i&(8)&=-\frac{1}{e}\\[3pt]
(4)&=3aen&(9)&=2\cos\varphi\\[3pt]
(5)&=3apn&(10)&=a\cos\varphi^{2}\operatorname{tang}\tfrac{1}{2}\varphi\\[3pt]
(6)&=-a\cos\varphi&(11)&=-\operatorname{tang}\tfrac{1}{2}\varphi.]
\end{aligned}
\]
\par\endgroup

\par\Needspace{9\baselineskip}\bigskip
\pdfbookmark[2]{First Calculation, [2]}{en-pallas-III-fragment2}
\begin{center}[2.]\end{center}
\begingroup
\GaussNewcommand{\IIILeaderPoint}{.\kern1.1pt}
\GaussNewcommand{\IIILeaderUpperLeft}{\rlap{\kern-.05em\raisebox{.5ex}{.}}\IIILeaderPoint}
\GaussNewcommand{\IIILeaderUpperRight}{\rlap{\kern.12em\raisebox{.5ex}{.}}\IIILeaderPoint}
\noindent\hspace*{\parindent}[The heliocentric positions of Pallas, that is, the quantities \(r\) and \(v\), were calculated using the system of elements that represents the six oppositions observed so far as closely as possible and that was derived in the Disquisitio de elementis ellipticis Palladis, Art. 14 (Vol. VI, p. 24). Reduced to the mean equinox of 1803 June 30 (the precession in 181 days equals \(24'',\!83\)), this system is as follows.
\begin{center}
\fontsize{10}{12}\selectfont
\setlength{\tabcolsep}{3pt}

\end{center}
\par
\SourceLeaf{481}
The heliocentric positions of Jupiter needed to calculate the quantities \(r',\,v',\,\beta'\) can be taken from \textsc{Bouvard}’s tables. Since calculating 61 positions from these tables would require very great effort and the utmost precision is unnecessary in the positions of Jupiter, we can use the following device*)\HistoricalUnmarkedNote{[*) See \textsc{Gauss} n \textsc{Olbers} 26 Nov. 1810, p. 415 of this volume.]}, which consists essentially in obtaining a system of elliptic elements for each of the first and second halves of the 3000-day interval under consideration, each representing Jupiter’s motion with sufficient accuracy.
\par
For this we take from \textsc{Bouvard}’s tables the heliocentric positions of Jupiter for the initial epoch 1803 June 30 (Paris) \(=1803+181^{d}\), for the final epoch 1811 September 16 \(=1803+3181^{d}\), and for the epoch at the midpoint, 1807 August 8 \(=1803+1681^{d}\), as given below.
\begin{center}
\setlength{\tabcolsep}{6pt}
\begin{tabular}{r|c|c|r}
 & helioc. longitude & latitude & \(\log r'\)\\[3pt]
\(1803.\ 181^{d}\) & \(188^{0}\,32'\,23'',\!3\) & \(+1^{0}\,18'\,52'',\!6\) & \(0,7367964\)\\[3pt]
\(1681\) & \(307\quad56\quad19,2\) & \(-0\quad38\quad49,7\) & \(0,7061432\)\\[3pt]
\(3181\) & \(82\quad47\quad10,8\) & \(-0\quad21\quad19,8\) & \(0,7081999.\)
\end{tabular}
\end{center}
\par
The reduction to the ecliptic for the three positions is \(+0'',\!2\), \(-23'',\!4\), \(+14'',\!1\), respectively. To obtain the longitudes in the orbit for the three epochs reduced to the mean equinox of 1803 June 30, we take the precession in \(3000^{d}\) to be \(411'',\!5\). The respective longitudes are \(188^{0}\,32'\,23'',\!1\), \(307^{0}\,53'\,16'',\!8\), \(82^{0}\,40'\,5'',\!2\).
\par
From the two positions for \(1803.181^{d}\) and \(1803.1681^{d}\) we can now determine System I of the elements, which serves to calculate Jupiter’s positions for the first half of the interval. The latter two positions yield System II of the elements for the second half of our interval. The heliocentric longitudes and latitudes first give the following by the method set out in Art. 110 of the Theoria motus.
\[
\begin{array}{lll}
\text{System \rlap{\kern-.08em\raisebox{1.7ex}{.}}I.}&\AscendingNode'=98^{0}\,23'\,47''&i'=1\quad18\quad53\\[5pt]
\text{System II.}&\AscendingNode'=98^{0}\,22'\,16''&i'=1\quad18\quad49
\end{array}
\]
\par
The longitudes in the orbit and the radius vectors then give the remaining elements by the method described in the Theoria motus, Arts. 88—96.
\begin{center}
\fontsize{10}{12}\selectfont
\setlength{\tabcolsep}{2pt}
\begin{tabular}{@{}p{.60\linewidth}rr@{}}
 & System I & System II\\[3pt]
\raggedright Epoch of the mean longitude 1807 August 8 \IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint & \(300^{0}\,45'\,35''\) & \(300^{0}\,38'\,14''\)\\[4pt]
\raggedright Mean daily sidereal motion \IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint & \(299'',\!1063\) & \(299'',\!1053\)\\[4pt]
\raggedright Longitude of perihelion \IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint & \(12^{0}\,3'\,14''\) & \(12^{0}\,12'\,17''\)\\[4pt]
\raggedright Logarithm of the eccentricity \IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint & \(8,686027\) & \(8,687916\)\\[4pt]
 & \(e=\sin2^{0}\,46'\,54''\) & \(=\sin2^{0}\,47'\,38''\)\\[4pt]
\raggedright Logarithm of the semimajor axis \IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderUpperLeft\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint & \(0,716256\) & \(0,716257.\)
\end{tabular}
\end{center}
\par
Evidently, the position of Jupiter for \(1803.1681^{d}\) must be the same when calculated from either system.]
\endgroup

\par\Needspace{9\baselineskip}\bigskip
\pdfbookmark[2]{First Calculation, [3]}{en-pallas-III-fragment3}
\begin{center}[3.]\end{center}
\begingroup
\GaussNewcommand{\IIIthreeSum}[2][4.25pt]{\raisebox{-#1}[0pt][0pt]{\(#2\)}}
\GaussNewcommand{\IIIthreeStroke}{\text{\kern.2em\raisebox{1.1ex}{\rule{.3em}{.2pt}}}}
\GaussNewcommand{\IIIthreeLowPoint}{\text{\kern.02em\raisebox{-.5ex}{.}}}
\GaussNewcommand{\IIIthreeMarkedComma}{\mathord{\text{\rlap{\kern.17em\raisebox{1.1ex}{.}}\rlap{\kern.26em\raisebox{-.1ex}{.}},\kern.35em}}}
\noindent\hspace*{\parindent}[The rules for the calculation are as follows. Once the systems of elements just mentioned for Pallas and Jupiter have been obtained, the coordinates \(r\) and \(v\) of Pallas follow directly from the usual formulas of elliptic motion. To calculate Jupiter’s coordinates \(r'\), \(v'\), \(\beta'\), after finding \(r'\) and \(w'\) from the formulas of elliptic motion, we must first transform the system of elements to the plane of Pallas’s orbit by calculating, according to the formulas in Art. 15 of the Exposition (page 459 of this volume), the quantities \(I\), \(\Delta\), \(N\). Since the values of \(i'\) and \(\AscendingNode'\) in the two systems I and II differ very little, the same values can be used for both systems. They follow from the mean values \(i' = 1^0\,18'\,51''\) and \(\AscendingNode' = 98^0\,23'\,1''\) as given below.
\par
\Needspace{7\baselineskip}
Ascending node of Jupiter’s orbit on Pallas’s orbit
\begin{center}

\end{center}
\vspace{7pt}
\endgroup
\end{landscape}
\par
The formulas of Art. 15 of the Exposition then give \(v'\) and \(\beta'\).
\par
From formulas 1 we now calculate the quantities \(\xi\), \(\eta\), \(\zeta\), \(\rho\), \(\Delta\), (1). In our case, if Jupiter’s mass is taken to be \(\dfrac{1}{1067{,}2865}\), so that \(\log \mu = 6{,}9717190-10\), the latter expression equals 2,0130038. We take \(\mathrm{d}t\) equal to 50. Further, formulas 2 give the quantities \(T\), \(V\), \(W\), and formulas 3 give the instantaneous perturbations \(\mathrm{d}i\), \(\mathrm{d}\AscendingNode\) etc. for each instant, already multiplied by the interval 50. The numerical values of \(v\), \(r\), \(\rho\), \(T\), \(V\), \(W\), \(\mathrm{d}i\), \(\mathrm{d}\AscendingNode\) etc. resulting from the calculation are given in the following table. For \(\mathrm{d}n\), the table gives the values of \(50\,\mathrm{d}n = \mathrm{d}n\,\mathrm{d}t\), since this expression is integrated twice.
\begin{landscape}
\SourceLeaf{483}
\begingroup
\fontsize{9}{10}\selectfont
\setlength{\tabcolsep}{1.5pt}
\GaussNewcommand{\arraystretch}{.76}
\begin{center}

\end{center}
\vspace{7pt}
\endgroup
\end{landscape}
\par
Following the rules in Arts. 18--19 of the Exposition (page 462), we obtain from formulas I the integrals \(\delta i = \int \mathrm{d}i\), \(\delta\AscendingNode = \int \mathrm{d}\AscendingNode\) etc., and from formula II also the double integral \(\int \delta n\,\mathrm{d}t = \int\!\int \mathrm{d}n\,\mathrm{d}t = \int\!\int 50\,\mathrm{d}n\). This gives the perturbations of the elements at all instants between the tabulated values, that is, for \(1803.206^{\mathrm d}\), \(1803.256^{\mathrm d}\) etc. Only the values of \(\delta\int n\,\mathrm{d}t = \int \delta n\,\mathrm{d}t\) apply to the tabulated instants themselves. The table gives the quantities \(\Sigma\mathrm{d}i\), \(\Sigma\mathrm{d}\AscendingNode\) etc., which correspond to the first terms \(\theta f^{(-1)}t\) and \(\theta\theta f^{(-2)}t\), respectively, of the formulas mentioned and already give a very close approximation to the perturbations.
\par
The perturbation values can therefore be interpolated for any epoch. For the times of the six oppositions this gives the following perturbations of the elements. The elements of \(1803+156^{\mathrm d}\) are taken (approximately) as the normal elements by setting the constants \(\alpha\) and \(\beta\) in formulas I and II of the Exposition equal to zero.
\begin{landscape}
\begingroup
\fontsize{9}{11}\selectfont
\setlength{\tabcolsep}{4pt}
\begin{center}

\end{center}
\vspace{7pt}
\endgroup
\end{landscape}
\endgroup

\begin{landscape}
\pdfbookmark[2]{First Calculation, [4]}{en-pallas-III-fragment4}
\begin{center}[4.]\end{center}
\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\setlength{\lineskip}{4pt}\setlength{\lineskiplimit}{4pt}
\setlength{\arraycolsep}{3pt}
\GaussNewcommand{\IIIfourDayComma}{\mathord{\rlap{\(^{\mathrm d}\)}{,}\kern.2em}}
\GaussNewcommand{\IIIfourVStroke}{\rlap{\kern.18em\raisebox{.6ex}{\rotatebox{25}{\rule{.25em}{.2pt}}}}}
\GaussNewcommand{\IIIfourPlusMark}{\mathord{+}\text{\rlap{\kern-.1em\raisebox{1.4ex}{\tiny .}}}}
\GaussNewcommand{\IIIfourLowComma}{\mathord{\text{\rlap{\kern.1em\raisebox{-.7ex}{.}},}}}
\GaussNewcommand{\IIIfourLowC}{\mathord{\underset{\smash{\raisebox{.5ex}{\tiny .}}}{c}}}
\noindent\hspace*{\parindent}[We now have to determine the values of the normal elements that, in combination with these perturbations, best represent the oppositions. For this purpose we shall follow in broad outline the method set out in Arts. 5--6 of the Disquisitio de elementis ellipticis Palladis (see also the example in Art. 8), where (Vol. VI, p. 4) the observations of the six oppositions are given as follows.
\begin{center}
\begingroup\setlength{\tabcolsep}{8pt}
\endgroup
\end{center}
\noindent In that work the following notation was introduced.
\begin{center}
\SourceLeaf{486}
%
\end{center}
\par
The following approximate values were assumed for the four elements \(i\), \(\AscendingNode\), \(\varphi\), \(\tilde\omega\), referred to the equinox 1803,0.
\[\begin{aligned}
i&=34^0\,37'\,47''&\qquad\AscendingNode&=172^0\,28'\,32''\\
\varphi&=14\quad12\quad51&\tilde\omega&=121\quad7\quad54.
\end{aligned}\]
\par
From the six observed heliocentric longitudes, reduced to the equinox just mentioned,
\[%
\]
and from the following values of \(i\) and \(\AscendingNode\) assumed for the six times with the perturbations taken into account,
\[%
\]
we find, by the formulas
\[ \operatorname{tang}\delta = \operatorname{tang} i \sin(\alpha-\AscendingNode) \]
\[ \operatorname{tang}(v-\AscendingNode) = \frac{\operatorname{tang}(\alpha-\AscendingNode)}{\cos i} \]
the following heliocentric latitudes
\[%
\]
and the longitudes in the orbit
\[%
\]
\par
If we further set the longitude of perihelion and the angle \(\varphi\) according to the above perturbation values, as follows,
\[%
\]
the true and mean anomalies and the mean longitudes follow.
\[%
\]
\par
Applying the perturbation quantities \(\delta\int n\,\mathrm{d}t+\delta\varepsilon\) to the latter values with their signs reversed gives the following mean longitudes free of perturbations.
\[%
\]
Finally, we derive from these values the epoch of the mean longitude for \(1803.156^{\mathrm d}\) by subtracting the product of the mean motion, taken to be \(770'',7332\), and the intervening time. This gives
\[%
\]
\par
\SourceLeaf{487}These six values would be equal if our approximate values for the normal elements \(\tilde\omega\), \(\varphi\) and \(n\) were correct. From the differences among them we can now derive the corrections to the longitude of perihelion, the angle \(\varphi\), and the mean motion, together with the true value of the epoch of the mean longitude. If \(\Delta\tilde\omega\) and \(\Delta\varphi\) are the corrections to the quantities \(\tilde\omega\) and \(\varphi\), the corrected value of the mean longitude at each opposition is as follows (see Vol. VI, top of p. 7)
\[ L_0 + (m+1)\Delta\tilde\omega + n\Delta\varphi, \]
where the coefficients \(m\) and \(n\) have the same meaning as in the passage cited. If \(\Delta n\) is the correction to the mean motion, then the corrected epoch of the mean longitude, after subtracting the perturbations, is
\[ \varepsilon_0 = (\varepsilon_0) + (m+1)\Delta\tilde\omega + n\Delta\varphi - t\Delta n \tag*{A)}\]
where \(t\) denotes the time elapsed since \(1803.156^{\mathrm d}\) and \((\varepsilon_0)\) denotes the values calculated above from the observations.
\par
We can first eliminate the epoch from these six equations by taking their mean, which gives the corrected value of the epoch in the form
\[ \varepsilon_0 = \tfrac{1}{6}\Sigma(\varepsilon_0) + \tfrac{1}{6}\Sigma(m+1).\Delta\tilde\omega + \tfrac{1}{6}\Sigma n.\Delta\varphi - \tfrac{1}{6}\Sigma t.\Delta n \tag*{B)}\]
Subtracting each of the preceding equations A) from this mean B) gives six equations involving only the unknowns \(\Delta\tilde\omega\), \(\Delta\varphi\), \(\Delta n\). We solve these by the method of least squares. In the present case the numerical calculation shows that \(\Delta\tilde\omega\) and \(\Delta\varphi\) are extremely small, while
\[ \Delta n = +0'',0040 \]
follows, so that the mean motion becomes
\[ n = 770'',7372. \]
\par
Equation B) then gives the value of the epoch.
\[ \varepsilon_0 = 254^{0}\,56'40'',14. \]
\par
Correcting the six values of \((\varepsilon_0)\) found above by applying the corrections just obtained according to equations A) gives the following values.
\[\begin{array}{@{}r@{\;}r|r|r|r|r|r@{}}
\varepsilon_0={}&254^{0}\,56'41'',41 & 56'36'',35 & 56'44'',07 & 56'36'',88 & 56'43'',38 & 56'38'',74
\end{array}\]
Only the following very small deviations of the mean longitudes thus remain (see page 418 of this volume and Vol. VI, p. 320).
\[\begin{array}{@{}r@{\;}r|r|r|r|r|r@{}}
&+1'',27 & -3'',79 & +3'',93 & -3'',26 & +3'',24 & -1'',40.
\end{array}\]
\par
To improve the values of \(i\) and \(\AscendingNode\), we proceed as follows. The values of \(n\) just obtained give, for the several oppositions,
\[\begin{array}{@{}r@{\;}r|r|r|r|r|r@{}}
n={}&770'',7255 & 770'',3928 & 770'',1373 & 770'',5010 & 770'',1580 & 768''\IIIfourLowComma2969
\end{array}\]
from which we obtain
\[\begin{array}{@{}r@{\;}r|r|r|r|r|r@{}}
p={}&0{,}415\,0673 & 0{,}415\,2715 & 0{,}415\,4043 & 0{,}415\,3194 & 0{,}415\,5755 & 0{,}416\,6936
\end{array}\]
and
\[\begin{array}{@{}r@{\;}r|r|r|r|r|r@{}}
r={}&0{,}523\,2726 & 0{,}515\,5612 & 0{,}353\,3230 & 0{,}449\,2234 & 0{,}537\,0545 & 0{,}472\,2233
\end{array}\]
\SourceLeaf{488}
Then the formula \(\sin(\beta-\gamma) = \dfrac{R\sin\beta}{r}\) gives
\[\begin{array}{@{}r@{\;}r|r|r|r|r|r@{}}
\beta-\gamma={}&12^{0}\,45'32'',02 & 4^{0}\,34'41'',98 & 20^{0}\,50'28'',02 & 13^{0}\,56'26'',89 & 10^{0}\,23'37'',27 & 2^{0}\,29'4'',78
\\
\gamma={}&+33\ 41\ \ 3,98 & +10\ 27\ \ 7,82 & -33\ 40\ 26,88 & +28\ 14\ 58,71 & +27\ 20\ 16,43 & -4\ 53\ \ 5,32
\end{array}\]
and hence finally the difference
\[\begin{array}{@{}r@{\;}r|r|r|r|r|r@{}}
\gamma-\delta={}&-2'',32 & +2'',10 & +6'',66 & +3'',83 & -17'',53 & -4'',84.
\end{array}\]
\par
According to Art. 6 of the Disquisitio we then obtain for each opposition an equation of the form
\[ \IIIfourLowC\Delta\AscendingNode + f\Delta i = \gamma-\delta \]
where the quantities \(a\) and \(b\) have been omitted and \(c\) and \(f\) have nearly the same numerical values as in the passage cited. Our equations give the corrections if we set aside opposition V, since it was poorly observed.
\[ \Delta\AscendingNode = -2'',5 \quad\text{and}\quad \Delta i = -1'', \]
which gives
\[ \AscendingNode = 172^{0}\,28'29'',5 \quad\text{and}\quad i = 34^{0}\,37'46'' \]
After applying the resulting corrections to the above values of \(\gamma\), the following differences \(\gamma-\delta\) in the geocentric latitudes remain (see page 418 of this volume and Vol. VI, p. 320).
\[\begin{array}{@{}r@{\;}r|r|r|r|r|r@{}}
&-1'',00 & +4'',11 & +5'',99 & +3'',98 & -15'',86 & -3'',34.
\end{array}\]
\par
The resulting system of normal elements is as follows.
\[\begin{aligned}
n&=770'',7372\\
\tilde\omega&=121^{0}\,7'54''\\
\varphi&=14\ 12\ 51\\
\log a&=0{,}442\,0669\\
\varepsilon&=254^{0}\,56'40'',14\\
i&=34\ 37\ 46\\
\AscendingNode&=172\ 28\ 29,5.]
\end{aligned}\]
\par\medskip\begin{center}\rule{.45\linewidth}{.3pt}\end{center}
\par\endgroup
\end{landscape}

\clearpage
\SourceLeaf{489}
\pdfbookmark[1]{Posthumous Papers IV. Second Calculation}{en-pallas-IV}
\begin{center}
{\Large POSTHUMOUS PAPERS.\par}
\bigskip
[IV. SPECIAL PERTURBATIONS OF PALLAS BY JUPITER. SECOND CALCULATION.]\par
\medskip
[DECEMBER 1810.]\par
\bigskip
[1.]
\end{center}
\begingroup
\GaussNewcommand{\IVoneSum}[2][3.1pt]{\raisebox{-#1}[0pt][0pt]{\(#2\)}}
\GaussNewcommand{\IVoneMarkedComma}{\mathord{\text{\rlap{\kern.15em\raisebox{1.15ex}{\rule{.18em}{.25pt}}},\kern.25em}}}
\GaussNewcommand{\IVoneAboveMinus}{\text{\rlap{\kern.02em\raisebox{.95ex}{\tikz[baseline=0pt,x=1em,y=1ex]{\draw[line width=.15pt](0,.15) .. controls (.07,-.08) and (.16,-.10) .. (.24,0);}}}}}
\GaussNewcommand{\IVoneTrailingStroke}{\text{\kern.02em\raisebox{.5ex}{\rule{.22em}{.25pt}}}}
\noindent\hspace*{\parindent}[The preceding first calculation has already yielded approximate values for the perturbations and for the normal elements of Pallas. We can therefore repeat the whole calculation by dividing the entire interval from 1803 to 1811 into seven or eight periods and using for each period its own elements as given by the first calculation. Initially, these periods are to be 500 days each. When the perturbations become more considerable, the periods are to be correspondingly shorter. We accordingly take \(1803+156^{\rm d}\), \(706^{\rm d}\), \(1206^{\rm d}\), \(1706^{\rm d}\), \(2106^{\rm d}\), \(2406^{\rm d}\), \(2756^{\rm d}\) and \(3206^{\rm d}\) as the reference epochs at the midpoints of these periods. The results of the first calculation then give the values of the perturbations at our eight reference epochs.
\begin{landscape}
\begingroup
\fontsize{9}{11}\selectfont
\setlength{\tabcolsep}{3pt}
\begin{center}

\end{center}
\endgroup
\end{landscape}
\begin{landscape}
\noindent and hence the elements of Pallas on which the calculation is to be based
\begingroup
\fontsize{9}{11}\selectfont
\setlength{\tabcolsep}{3pt}
\begin{center}
%
\end{center}
\endgroup
\end{landscape}
\par
With the elements found for the first reference epoch we calculate the perturbations up to \(1803.431^{\text{d}}\), with those found for the second the perturbations from \(1803.481^{\text{d}}\) to \(1803.931^{\text{d}}\), and with those for the third the perturbations from \(1803.981^{\text{d}}\) to \(1803.1431^{\text{d}}\) and\,so\,on. In other respects the calculation proceeds in     exactly the same way as in the first calculation above. The resulting numerical values are collected in the following table.
\begin{landscape}
\SourceLeaf{490}
\begingroup
\fontsize{8}{9}\selectfont
\setlength{\tabcolsep}{1.3pt}
\GaussNewcommand{\arraystretch}{.65}
\begin{center}

\end{center}
\vspace{7pt}
\endgroup
\end{landscape}
\par
\begin{landscape}
The seventh opposition can now also be included in our calculations, since the recent observations give the following result for it (cf. vol. VI, p. 328).
\begingroup
\fontsize{9}{11}\selectfont
\setlength{\tabcolsep}{4pt}
\begin{center}
%
\end{center}
\endgroup
\end{landscape}
\endgroup

\begin{landscape}
\pdfbookmark[2]{Second Calculation, [2]}{en-pallas-IV-fragment2}
\begin{center}[2.]\end{center}
\begingroup
\setlength{\lineskip}{4pt}\setlength{\lineskiplimit}{4pt}
\setlength{\arraycolsep}{3pt}
\GaussNewcommand{\IVtwoDayComma}{\mathord{\rlap{\(^{\mathrm d}\)}{,}\kern.2em}}
\GaussNewcommand{\IVtwoLowNode}{\mathord{\underset{\smash{\raisebox{.4ex}{\rule{.28em}{.3pt}}}}{\AscendingNode}}}
\GaussNewcommand{\IVtwoBeforeVon}{\makebox[0pt][r]{\raisebox{.05ex}{\tiny .}\kern.12em}}
\noindent\hspace*{\parindent}[Our table gives the following values for the perturbations at the individual oppositions.
\begin{center}
\begingroup\setlength{\tabcolsep}{7pt}
\begin{tabular}{@{}l r|r|r|r|r|r|r|r@{}}
\multicolumn{2}{c|}{\rule[-2pt]{0pt}{10pt}Opposition} & \(\delta i\) & \(\delta\AscendingNode\) & \(50\delta n\) & \(\delta\!\int n\mathrm{d}t\) & \(\delta\varphi\) & \(\delta\tilde\omega\) & \(\delta\varepsilon\)\\
\hline
I. & \(181\IVtwoDayComma02\) & \(-0'',05\) & \(+0'',45\) & \(-0'',601\) & \(-0'',10\) & \(-3'',61\) & \(+0'',02\) & \(+4'',68\)\\
II. & \(608,21\) & \(-11,17\) & \(+17,88\) & \(-17,204\) & \(-71,39\) & \(-77,82\) & \(-75,37\) & \(+39,23\)\\
III. & \(1064,47\) & \(-34,58\) & \(+0,81\) & \(-29,977\) & \(-300,94\) & \(-112,39\) & \(-275,95\) & \(-4,82\)\\
IV. & \(1585,61\) & \(-21,83\) & \(-12,48\) & \(-11,825\) & \(-529,81\) & \(-160,90\) & \(-420,12\) & \(+0,99\)\\
V. & \(2034,89\) & \(-16,26\) & \(-43,55\) & \(-28,115\) & \(-659,68\) & \(-280,59\) & \(-499,69\) & \(+147,52\)\\
VI. & \(2457,68\) & \(-67,39\) & \(-46,12\) & \(-123,425\) & \(-1271,15\) & \(-674,35\) & \(-1325,85\) & \(+10,77\)\\
VII. & \(2974,81\) & \(-152,12\) & \(-163,89\) & \(-94,923\) & \(-2421,91\) & \(-834,09\) & \(-1163,53\) & \(-179,74\)
\end{tabular}\endgroup
\end{center}
\par
We now take the following approximate values for the normal elements, which again apply at about \(1803.156^{\mathrm d}\),
\[\begin{aligned}
i&=34^0\,37'\,46'',0&\qquad\varphi&=14^0\,12'\,47'',5\\
\AscendingNode&=172\quad28\quad29,5&\tilde\omega&=121\quad8\quad0
\end{aligned}\]
\[n=770'',7372\]
and to determine the corrections to these elements we calculate the values of the epoch of mean longitude from the observed heliocentric longitudes, just \hypertarget{en-native-493-cont}{}\label{en-native-493-cont}as in the first calculation.
\begingroup\small
\[
\]
\endgroup
\par
We further obtain the values
\[%
\]
\par
These give the corrections to the elements.
\[\begin{aligned}
\Delta\tilde\omega&=-5'',8\\
\Delta\varphi&=-1,2\\
\Delta n&=-0,0012
\end{aligned}\]
Applying these corrections gives the improved values
\[\begin{aligned}
\tilde\omega&=121^0\,7'\,54'',2&\qquad n&=770'',7360\\
\varphi&=14\quad12\quad46,3&\varepsilon&=254^0\,56'\,38'',19.
\end{aligned}\]
\par
For the individual oppositions, we obtain the following values for the epoch
\[%
\]
\SourceLeaf{494}\noindent and the following differences remain in the mean longitudes (cf. vol. VI, p. 329).
\[%
\]
\par
To determine the corrections \(\Delta i\) and \(\Delta\AscendingNode\), the calculation takes the following form.
\begingroup\small
\[%
\]
\endgroup
\par
This again gives seven equations \IVtwoBeforeVon of the form
\[c\Delta\AscendingNode+f\Delta i=\gamma-\delta,\]
which in our case are
\[\begin{aligned}
+0,9870\,\Delta i+0,1252\,\Delta\AscendingNode&=+1'',64\\
+0,3815\,\Delta i+0,6436\,\Delta\AscendingNode&=-4,04\\
-0,9869\,\Delta i+0,1251\,\Delta\AscendingNode&=-4,10\\
+0,8918\,\Delta i-0,3365\,\Delta\AscendingNode&=-3,78\\
+0,8725\,\Delta i+0,3610\,\Delta\IVtwoLowNode&=-16,87\\
-0,1846\,\Delta i+0,6914\,\Delta\AscendingNode&=+3,50\\
-0,4725\,\Delta i-0,6154\,\Delta\AscendingNode&=-18,14.
\end{aligned}\]
\par
When this calculation was made, the observations of the seventh opposition were still unavailable and the latitude at the fifth opposition had been poorly observed. We therefore give the result using only the first four equations and the sixth.
\[\Delta i=-1'',7\qquad\Delta\AscendingNode=-8'',6,\]
The corrected values are then
\[i=34^0\,37'\,44'',3\qquad\AscendingNode=172^0\,28'\,20'',9\]
After applying the corrections found, the following differences remain in the geocentric latitudes (cf. vol. VI, p. 329).
\[\begin{array}{@{}r|r|r|r|r|r|r@{}}
-1'',08&-10'',20&-3'',52&-2'',39&(-21'',42)&-2'',11&-12'',08.]
\end{array}\]
\begin{center}\rule{.22\linewidth}{.3pt}\end{center}
\endgroup
\end{landscape}

\clearpage
\SourceLeaf{495}
\pdfbookmark[1]{Posthumous papers V. General perturbations of Pallas by Jupiter. First calculation.}{en-pallas-V}
\fancyhead[L]{\small POSTHUMOUS PAPERS. PERTURBATIONS OF PALLAS}
\begin{center}
{\Large POSTHUMOUS PAPERS.\par}
\bigskip
{\large [V. GENERAL PERTURBATIONS OF PALLAS BY JUPITER. FIRST CALCULATION.]\par}
\medskip
[BEGUN IN AUGUST 1811.]\par
\end{center}
\par\Needspace{9\baselineskip}\bigskip
\pdfbookmark[2]{General perturbations, first calculation, [1]}{en-pallas-V-fragment1}
\begin{center}[1.]\end{center}
\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\setlength{\lineskip}{4pt}\setlength{\lineskiplimit}{4pt}
\GaussNewcommand{\VonePallasMarks}{\makebox[.16em][l]{\raisebox{1.35ex}{\rule{.07em}{.07em}}}\kern-.16em\makebox[.16em][l]{\raisebox{-.5ex}{\rule{.14em}{.035em}}}}
\noindent\hspace*{\parindent}[To develop the general theory of the perturbations of Pallas by Jupiter, the method set out in the »Exposition etc.« (pages 449 and 465 of this volume) was used in broad outline, as it was in calculating the special perturbations. Since the intention here, however, is to give the general theory and not merely to calculate the numerical values of the perturbations over a certain period, the equations for the perturbations will have to be set out here in a somewhat different form from that used there. They are therefore to be brought together here once more, using the same notation as in the earlier calculations (page 473 of this volume).
\par
The coordinates of Pallas and Jupiter, \(r,v,r',w'\), are calculated from the elliptic elements by known formulas. To calculate the relative orientation of the orbits, one also uses the formulas (see page 459 of this volume):
\[
\begin{aligned}
\sin\tfrac12\mathrm{J}.\sin\tfrac12(\Delta+N)&=\sin\tfrac12(i'+i).\sin\tfrac12(\AscendingNode'-\AscendingNode)\\
\sin\tfrac12\mathrm{J}.\cos\tfrac12(\Delta+N)&=\sin\tfrac12(i'-i).\cos\tfrac12(\AscendingNode'-\AscendingNode)\\
\cos\tfrac12\mathrm{J}.\sin\tfrac12(\Delta-N)&=\cos\tfrac12(i'+i).\sin\tfrac12(\AscendingNode'-\AscendingNode)\\
\cos\tfrac12\mathrm{J}.\cos\tfrac12(\Delta-N)&=\cos\tfrac12(i'-i).\cos\tfrac12(\AscendingNode'-\AscendingNode),
\end{aligned}
\tag*{1)}
\]
from which
\begin{center}
\begin{tabular}{@{}r@{\,}p{.82\linewidth}@{}}
\(\mathrm{J}={}\)&Mutual inclination of the orbital planes,\\
\(\AscendingNode+\Delta={}\)&Longitude of Jupiter's orbital node on \VonePallasMarks Pallas's orbit, measured along the latter,\\
\(\AscendingNode'+N={}\)&»\quad »\quad »\quad »\quad »\quad »\quad »\quad »\quad »\quad »\quad »\quad former
\end{tabular}
\end{center}
follow. To calculate \(v'\) and \(\beta'\), one also has the equations
\[
\begin{aligned}
\operatorname{tang}(v'-\AscendingNode-\Delta)&=\cos\mathrm{J}.\operatorname{tang}(w'-\AscendingNode'-N)\\
\operatorname{tang}\beta'&=\operatorname{tang}\mathrm{J}.\sin(v'-\AscendingNode-\Delta)\\
\sin\beta'&=\sin\mathrm{J}.\sin(w'-\AscendingNode'-N),
\end{aligned}
\tag*{2)}
\]
\SourceLeaf{496}of which one of the last two can serve as a check. Furthermore, one finds
\[
\begin{aligned}
\xi&=r'\cos\beta'\cos(v-v')&\quad\rho\rho&=r'r'+rr-2r\xi\\[.4em]
\eta&=r'\cos\beta'\sin(v-v')&\Delta&=\frac{1}{\rho^3}-\frac{1}{r'^3}\\[.4em]
\zeta&=r'\sin\beta'&&\\[.4em]
T&=\frac{\alpha r}{\rho^3}-\alpha\Delta\xi&&\\[.4em]
V&=\alpha r\Delta\eta&\alpha&=\frac{\mu a}{\cos\varphi}\mathpunct{\raisebox{.45ex}{.}}\\[.4em]
W&=\alpha r\Delta\zeta&&
\end{aligned}
\tag*{3)}
\]
The value of \(\alpha\) must still be multiplied by the number \(206265''\), which gives all the quantities in arcseconds.
\par
By equations 3 on page 474, the following relations then hold for the perturbations of the inclination and the longitude of the node:
\[
\begin{aligned}
\frac{\mathrm{d}i}{n\mathrm{d}t}&=\cos(v-\AscendingNode).W\\[.5em]
\frac{\mathrm{d}\AscendingNode}{n\mathrm{d}t}&=\frac{1}{\sin i}\sin(v-\AscendingNode).W.
\end{aligned}
\tag*{4)}
\]
\par
For the perturbations of the perihelion, a simple transformation of those equations gives:
\[
\begin{aligned}
\frac{\mathrm{d}\tilde\omega}{n\mathrm{d}t}
&=(1-\cos i)\frac{\mathrm{d}\AscendingNode}{n\mathrm{d}t}
+\frac{p}{e}\cos(v-\tilde\omega).T\\
&\qquad-\frac{1}{e}\{2+e\cos(v-\tilde\omega)\}\sin(v-\tilde\omega).V.
\end{aligned}
\tag*{5)}
\]
\par
For the semiparameter \(p\), which is to be introduced in place of the eccentricity, equation 63 of the Exposition gives the following, taking into account the changed meaning of \(V\):
\[
\frac{\mathrm{d}p}{n\mathrm{d}t}=-2a\cos\varphi^2.V,
\]
hence
\[
\frac{\mathrm{d}\log p}{n\mathrm{d}t}=-2V.
\tag*{6)}
\]
\par
Furthermore, equations 3 on page 474 give
\[
\begin{aligned}
\frac{\mathrm{d}\log\operatorname{hyp} n}{n\mathrm{d}t}
&=3ae\sin(v-\tilde\omega).T+\frac{3aa\cos\varphi^2}{rr}V\\[.7em]
\frac{\mathrm{d}\varepsilon}{n\mathrm{d}t}
&=\operatorname{tang}\tfrac12 i\sin(v-\AscendingNode).W\\
&\quad+\{2r\cos\varphi+p\operatorname{tang}\tfrac12\varphi\cos(v-\tilde\omega)\}T\\
&\quad-\operatorname{tang}\tfrac12\varphi(2+e\cos(v-\tilde\omega))\sin(v-\tilde\omega).V\\[.5em]
&=(1-\cos\varphi)\left(\frac{\mathrm{d}\tilde\omega}{n\mathrm{d}t}
 -(1-\cos i)\frac{\mathrm{d}\AscendingNode}{n\mathrm{d}t}\right)\\
&\quad+(1-\cos i)\frac{\mathrm{d}\AscendingNode}{n\mathrm{d}t}
 +2r\cos\varphi.T.
\end{aligned}
\tag*{7)}
\]
\par
If one now takes a set of elliptic elements for each of Pallas and Jupiter as the basis of the entire calculation, the quantities \(T,V,W\), like the derivatives of the elements, are clearly periodic functions of the mean anomalies of the two planets, that is, of the quantities \(M\) and \(M'\), and can be represented by trigonometric series in multiples of these two arguments. One may therefore use here the investigations in Theoria interpolationis methodo nova tractata (Vol. III, page 265) and determine the coefficients of these series by calculating the numerical values of \(T,V,W\) for sequences of values of \(M\) and \(M'\) that each cover a complete period.
\par
\SourceLeaf{497}To this end, the formulas derived in the paper just cited are to be transformed in the following articles to put them in the simplest possible form for solving the problem at hand.]
\par
\endgroup

\clearpage
\begin{landscape}
\begingroup
\fontsize{9.5}{12}\selectfont
\fancyhead[L]{\small POSTHUMOUS PAPERS. PERTURBATIONS OF PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\setlength{\lineskip}{4pt}\setlength{\lineskiplimit}{4pt}
\pdfbookmark[2]{General perturbations, first calculation, [2]}{en-pallas-V-fragment2}
\begin{center}[2.]\end{center}
\GaussNewcommand{\VtwoLowPoint}{\makebox[0pt][l]{\kern-.05em\raisebox{-.4ex}{\rule{.065em}{.065em}}}}
\GaussNewcommand{\VtwoMarkedSin}{\mathop{\mathrm{sin}\text{\llap{\raisebox{-.6ex}{\rule{.06em}{.06em}}\kern.1em}}}}
\GaussNewcommand{\VtwoMarkedL}{\mathord{L\text{\rlap{\kern.06em\raisebox{1.2ex}{\rule{.06em}{.06em}}}}}}
\GaussNewcommand{\VtwoLeader}{\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}}
\par\noindent\hspace*{\parindent}[Let \(X\) be a function of the angle \(x\) of the form
\[
\begin{aligned} X &= \alpha_0 + \alpha_1\cos x + \alpha_2\cos 2x + \alpha_3\cos 3x + \cdots \\ &\quad + \beta_1\sin x + \beta_2\sin 2x + \beta_3\sin 3x + \cdots \end{aligned}
\]
and suppose that for \(\mu\) equally spaced values of \(x\), namely \(x=0, a, 2a, 3a, \ldots (\mu-1)a\), the corresponding values of \(X\), namely \(X = A_0, A_1, A_2, \ldots A_{\mu-1}\), are given. Suppose further that \(\mu a = 360^{0}\), so that the \(\mu\) values of \(x\) divide the entire circumference into \(\mu\) equal parts. If we also assume that \(\mu\) is even, we can set \(\mu = 2m\) and use Art.\ 22 of Theoria interpolationis methodo nova tractata (vol. III, p. 298) to determine the \(2m\) coefficients \(\alpha_0, \alpha_1, \alpha_2 \ldots \alpha_m, \beta_1, \beta_2 \ldots \beta_{m-1}\) and thus obtain an approximate representation of the function \(X\).
\par\noindent\hspace*{\parindent}From the expression derived in the cited work (vol. III, p. 299) and denoted there by \(T\), we obtain the following equations for determining the coefficients:
\[
\begin{aligned}
m\alpha_n &= A_0 + A_1\cos na + A_2\cos 2na + \cdots + A_{\mu-1}\cos(\mu-1)na\\
m\beta_n &= A_1\sin na + A_2\sin 2na + \cdots + A_{\mu-1}\sin(\mu-1)na,
\end{aligned}
\]
where the index \(n\) takes the values \(1, 2 \ldots m-1\), while
\[
\begin{aligned}
\mu\alpha_0 &= A_0 + A_1 + A_2 + A_3 + \cdots + A_{\mu-1}\\
\mu\alpha_m &= A_0 - A_1 + A_2 - A_3 + \cdots - A_{\mu-1}
\end{aligned}
\]
hold.
\par\noindent\hspace*{\parindent}These equations allow further substantial simplifications:
\par\noindent\hspace*{\parindent}We have \(\cos(\mu-1)na = \cos na\) etc., \(\sin(\mu-1)na = -\sin na\) etc., so we can write:
\[
\begin{aligned}
m\alpha_n &= \tfrac12 B_0 + B_1\cos na + B_2\cos 2na + \cdots + B_{\frac{\mu}{2}-1}\cos\Big(\frac{\mu}{2}-1\Big)na + \tfrac12 B_{\frac{\mu}{2}}\cos\frac{\mu}{2}na\\
m\beta_n &= C_1\sin na + C_2\sin 2na + \cdots + C_{\frac{\mu}{2}-1}\sin\Big(\frac{\mu}{2}-1\Big)na,
\end{aligned}
\]
where
\[
\begin{gathered}
B_0 = 2A_0,\quad B_1 = A_1+A_{\mu-1},\quad B_2 = A_2+A_{\mu-2},\quad \ldots\quad B_{\frac{\mu}{2}-1} = A_{\frac{\mu}{2}-1}+A_{\frac{\mu}{2}+1},\quad B_{\frac{\mu}{2}} = 2A_{\frac{\mu}{2}}\\[4pt]
C_1 = A_1-A_{\mu-1},\quad C_2 = A_2-A_{\mu-2},\quad \ldots\quad C_{\frac{\mu}{2}-1} = A_{\frac{\mu}{2}-1}-A_{\frac{\mu}{2}+1}.
\end{gathered}
\]
\par\noindent\hspace*{\parindent}Moreover,
\[
\begin{gathered}
\cos\Big(\frac{\mu}{2}-1\Big)na = \mp\cos na \quad \text{etc.}\\[4pt]
\sin\Big(\frac{\mu}{2}-1\Big)na = \pm\sin na \quad \text{etc.,}
\end{gathered}
\]
where the upper or lower sign applies according as \(n\) is odd or even.
\SourceLeaf{498}
\par\noindent\hspace*{\parindent}Thus if \textls[140]{both \(n\) and \(\frac{\mu}{2}=m\) are odd}, we have
\[
\tag*{1)}
\begin{array}{l}
m\alpha_n = \tfrac{1}{2}D_0 + D_1\cos na + D_2\cos 2na + \cdots + D_{\frac{\mu}{4}-\frac{1}{2}}\cos\left(\frac{\mu}{4}-\frac{1}{2}\right)na \\[4pt]
m\beta_n = \phantom{{}={}} E_1\sin na + E_2\sin 2na + \cdots + E_{\frac{\mu}{4}-\frac{1}{2}}\sin\left(\frac{\mu}{4}-\frac{1}{2}\right)na,
\end{array}
\]
where
\[
\begin{gathered}
D_0 = B_0 - B_{\frac{\mu}{2}}, \quad D_1 = B_1 - B_{\frac{\mu}{2}-1}, \quad D_2 = B_2 - B_{\frac{\mu}{2}-2}, \quad \ldots \quad D_{\frac{\mu}{4}-\frac{1}{2}} = B_{\frac{\mu}{4}-\frac{1}{2}} - B_{\frac{\mu}{4}+\frac{1}{2}}\\[4pt]
E_1 = C_1 + C_{\frac{\mu}{2}-1}, \quad E_2 = C_2 + C_{\frac{\mu}{2}-2}, \quad \ldots \quad E_{\frac{\mu}{4}-\frac{1}{2}} = C_{\frac{\mu}{4}-\frac{1}{2}} + C_{\frac{\mu}{4}+\frac{1}{2}}.
\end{gathered}
\]
\par\noindent\hspace*{\parindent}If \textls[140]{\(n\) is odd and \(\frac{\mu}{2}=m\) is even}, we have:
\[
\tag*{2)}
\begin{array}{l}
m\alpha_n = \tfrac{1}{2}D_0 + D_1\cos na + D_2\cos 2na + \cdots + D_{\frac{\mu}{4}-1}\cos\left(\frac{\mu}{4}-1\right)na \\[4pt]
m\beta_n = \phantom{{}={}} E_1\sin na + E_2\sin 2na + \cdots + E_{\frac{\mu}{4}-1}\sin\left(\frac{\mu}{4}-1\right)na + \tfrac{1}{2}E_{\frac{\mu}{4}}\sin\frac{\mu}{4}na,
\end{array}
\]
where again
\[
\begin{gathered}
D_0 = B_0 - B_{\frac{\mu}{2}}, \quad D_1 = B_1 - B_{\frac{\mu}{2}-1}, \quad \ldots \quad D_{\frac{\mu}{4}-1} = B_{\frac{\mu}{4}-1} - B_{\frac{\mu}{4}+1}\\[4pt]
E_1 = C_1 + C_{\frac{\mu}{2}-1}, \quad \ldots \quad E_{\frac{\mu}{4}-1} = C_{\frac{\mu}{4}-1} + C_{\frac{\mu}{4}+1}, \quad E_{\frac{\mu}{4}} = 2C_{\frac{\mu}{4}}.
\end{gathered}
\]
\par\noindent\hspace*{\parindent}If \textls[140]{\(n\) is even and \(\frac{\mu}{2}=m\) is odd}, we have instead:
\[
\tag*{3)}
\begin{array}{l}
m\alpha_n = \tfrac{1}{2}F_0 + F_1\cos na + F_2\cos 2na + \cdots + F_{\frac{\mu}{4}-\frac{1}{2}}\cos\left(\frac{\mu}{4}-\frac{1}{2}\right)na \\[4pt]
m\beta_n = \phantom{{}={}} G_1\sin na + G_2\sin 2na + \cdots + G_{\frac{\mu}{4}-\frac{1}{2}}\sin\left(\frac{\mu}{4}-\frac{1}{2}\right)na,
\end{array}
\]
where
\[
\begin{gathered}
F_0 = B_0 + B_{\frac{\mu}{2}}, \quad F_1 = B_1 + B_{\frac{\mu}{2}-1}, \quad F_2 = B_2 + B_{\frac{\mu}{2}-2}, \quad \ldots \quad F_{\frac{\mu}{4}-\frac{1}{2}} = B_{\frac{\mu}{4}-\frac{1}{2}} + B_{\frac{\mu}{4}+\frac{1}{2}}\\[4pt]
G_1 = C_1 - C_{\frac{\mu}{2}-1}, \quad G_2 = C_2 - C_{\frac{\mu}{2}-2}, \quad \ldots \quad G_{\frac{\mu}{4}-\frac{1}{2}} = C_{\frac{\mu}{4}-\frac{1}{2}} - C_{\frac{\mu}{4}+\frac{1}{2}}.
\end{gathered}
\]
\par\noindent\hspace*{\parindent}If \textls[140]{\(n\) and \(\frac{\mu}{2}=m\) are both even}, we again have:
\[
\tag*{4)}
\begin{array}{l}
m\alpha = \tfrac{1}{2}F_0 + F_1\cos na + F_2\cos 2na + \cdots + F_{\frac{\mu}{4}-1}\cos\left(\frac{\mu}{4}-1\right)na + \tfrac{1}{2}F_{\frac{\mu}{4}}\cos\frac{\mu}{4}na \\[4pt]
m\beta_n = \phantom{{}={}} G_1\sin na + G_2\sin 2na + \cdots + G_{\frac{\mu}{4}-1}\sin\left(\frac{\mu}{4}-1\right)na,
\end{array}
\]
where
\[
\begin{gathered}
F_0 = B_0 + B_{\frac{\mu}{2}}, \quad F_1 = B_1 + B_{\frac{\mu}{2}-1}, \quad \ldots \quad F_{\frac{\mu}{4}-1} = B_{\frac{\mu}{4}-1} + B_{\frac{\mu}{4}+1}, \quad F_{\frac{\mu}{4}} = 2B_{\frac{\mu}{4}}\\[4pt]
G_1 = C_1 - C_{\frac{\mu}{2}-1}, \quad \ldots \quad G_{\frac{\mu}{4}-1} = C_{\frac{\mu}{4}-1} - C_{\frac{\mu}{4}+1}.
\end{gathered}
\]
\par\noindent\hspace*{\parindent}In the application to calculating the perturbations of Pallas, \(\frac{\mu}{2}=m\) is always taken to be even. For that reason only the two formulas 2 and 4 will be developed further:
\par\noindent\hspace*{\parindent}Consider first the
\par\nobreak\smallskip\noindent\hfill\textls[140]{case where \(n\) is odd,}\hfill\mbox{}\par\nobreak\smallskip\noindent
that is, formula 2. Substituting \(m-n\) for \(n\) there gives
\SourceLeaf{499}
\[
\begin{array}{l}
m\alpha_{m-n} = \tfrac{1}{2}D_0 + D_1\cos\left(\frac{\mu}{2}-n\right)a + D_2\cos 2\left(\frac{\mu}{2}-n\right)a + \cdots + D_{\frac{\mu}{4}-1}\cos\left(\frac{\mu}{4}-1\right)\left(\frac{\mu}{2}-n\right)a \\[4pt]
m\beta_{m-n} = \phantom{{}={}} E_1\sin\left(\frac{\mu}{2}-n\right)a + E_2\sin 2\left(\frac{\mu}{2}-n\right)a + \cdots + E_{\frac{\mu}{4}-1}\sin\left(\frac{\mu}{4}-1\right)\left(\frac{\mu}{2}-n\right)a \\[4pt]
\phantom{m\beta_{m-n} = {}} + \tfrac{1}{2}E_{\frac{\mu}{4}}\sin\frac{\mu}{4}\left(\frac{\mu}{2}-n\right)a.
\end{array}
\]
Now since
\[
\begin{gathered}
\cos\left(\frac{\mu}{2}-n\right)a = -\cos na, \quad \cos 2\left(\frac{\mu}{2}-n\right)a = +\cos 2na, \quad \ldots \quad \cos\left(\frac{\mu}{4}-1\right)\left(\frac{\mu}{2}-n\right)a = \pm\cos\left(\frac{\mu}{4}-1\right)na\\[4pt]
\sin\left(\frac{\mu}{2}-n\right)a = +\sin na, \quad \sin 2\left(\frac{\mu}{2}-n\right)a = -\sin 2na, \quad \VtwoLeader\\[4pt]
\sin\left(\frac{\mu}{4}-1\right)\left(\frac{\mu}{2}-n\right)a = \mp\sin\left(\frac{\mu}{4}-1\right)na, \quad \sin\frac{\mu}{4}\left(\frac{\mu}{2}-n\right)a = \pm\sin\frac{\mu}{4}na,
\end{gathered}
\]
where the upper or lower sign applies according as \(\frac{\mu}{4}=\frac{m}{2}\) is odd or even, for odd \(\frac{\mu}{4}\) we obtain:
\[
\tag*{5)}
\begin{array}{l}
\frac{m}{2}(\alpha_n+\alpha_{m-n}) = \tfrac{1}{2}D_0 + D_2\cos 2na + D_4\cos 4na + \cdots + D_{\frac{\mu}{4}-1}\cos\left(\frac{\mu}{4}-1\right)na \\[4pt]
\frac{m}{2}(\alpha_n-\alpha_{m-n}) = \phantom{{}={}} D_1\cos na + D_3\cos 3na + \cdots + D_{\frac{\mu}{4}-2}\cos\left(\frac{\mu}{4}-2\right)na \\[4pt]
\frac{m}{2}(\beta_n+\beta_{m-n}) = \phantom{{}={}} E_1\sin na + E_3\sin 3na + \cdots + E_{\frac{\mu}{4}-2}\sin\left(\frac{\mu}{4}-2\right)na + \tfrac{1}{2}E_{\frac{\mu}{4}}\sin\frac{\mu}{4}na \\[4pt]
\frac{m}{2}(\beta_n-\beta_{m-n}) = \phantom{{}={}} E_2\sin 2na + E_4\sin 4na + \cdots + E_{\frac{\mu}{4}-1}\sin\left(\frac{\mu}{4}-1\right)na,
\end{array}
\]
and for even \(\frac{\mu}{4}\):
\[
\tag*{6)}
\begin{array}{l}
\frac{m}{2}(\alpha_n+\alpha_{m-n}) = \tfrac{1}{2}D_0 + D_2\cos 2na + D_4\cos 4na + \cdots + D_{\frac{\mu}{4}-2}\cos\left(\frac{\mu}{4}-2\right)na \\[4pt]
\frac{m}{2}(\alpha_n-\alpha_{m-n}) = \phantom{{}={}} D_1\cos na + D_3\cos 3na + \cdots + D_{\frac{\mu}{4}-1}\cos\left(\frac{\mu}{4}-1\right)na \\[4pt]
\frac{m}{2}(\beta_n+\beta_{m-n}) = \phantom{{}={}} E_1\sin na + E_3\sin 3na + \cdots + E_{\frac{\mu}{4}-1}\sin\left(\frac{\mu}{4}-1\right)na \\[4pt]
\frac{m}{2}(\beta_n-\beta_{m-n}) = \phantom{{}={}} E_2\sin 2na + E_4\sin 4na + \cdots + E_{\frac{\mu}{4}-2}\sin\left(\frac{\mu}{4}-2\right)na + \tfrac{1}{2}E_{\frac{\mu}{4}}\sin\frac{\mu}{4}na.
\end{array}
\]
\par\nobreak\medskip\noindent\hfill\textls[140]{For the case where \(n\) is even,}\hfill\mbox{}\par\nobreak\smallskip\noindent
we have in \VtwoLowPoint equation 4:
\[
\begin{gathered}
\cos\frac{\mu}{2}na = \mp 1, \quad \cos\left(\frac{\mu}{4}-1\right)na = \mp\cos na \quad \text{etc.}\\[4pt]
\sin\left(\frac{\mu}{4}-1\right)na = \pm\sin na \quad \text{etc.,}
\end{gathered}
\]
where the upper or lower sign applies according as \(\frac{n}{2}\) is odd or even. The equations in 4 therefore become the following:
\par\noindent\hspace*{\parindent}If both \(\frac{n}{2}\) and \(\frac{\mu}{4}\) are odd:
\SourceLeaf{500}
\[
\tag*{7)}

\]
where
\[
\begin{gathered}
H_0 = F_0 - F_{\frac{\mu}{4}}, \quad H_1 = F_1 - F_{\frac{\mu}{4}-1}, \quad \ldots \quad H_{\frac{\mu}{8}-\frac{1}{2}} = F_{\frac{\mu}{8}-\frac{1}{2}} - F_{\frac{\mu}{8}+\frac{1}{2}}\\[4pt]
\mathrm{J}_1 = G_1 + G_{\frac{\mu}{4}-1}, \quad \ldots \quad \mathrm{J}_{\frac{\mu}{8}-\frac{1}{2}} = G_{\frac{\mu}{8}-\frac{1}{2}} + G_{\frac{\mu}{8}+\frac{1}{2}};
\end{gathered}
\]
if \(\frac{n}{2}\) is odd and \(\frac{\mu}{4}\) is even:
\[
\tag*{8)}
%
\]
where
\[
\begin{gathered}
H_0 = F_0 - F_{\frac{\mu}{4}}, \quad H_1 = F_1 - F_{\frac{\mu}{4}-1}, \quad \ldots \quad H_{\frac{\mu}{8}-1} = F_{\frac{\mu}{8}-1} - F_{\frac{\mu}{8}+1}\\[4pt]
\mathrm{J}_1 = G_1 + G_{\frac{\mu}{4}-1}, \quad \ldots \quad \mathrm{J}_{\frac{\mu}{8}-1} = G_{\frac{\mu}{8}-1} + G_{\frac{\mu}{8}+1}, \quad \mathrm{J}_{\frac{\mu}{8}} = 2G_{\frac{\mu}{8}};
\end{gathered}
\]
if \(\frac{n}{2}\) is even and \(\frac{\mu}{4}\) is odd:
\[
\tag*{9)}
%
\]
where
\[
\begin{gathered}
K_0 = F_0 + F_{\frac{\mu}{4}}, \quad K_1 = F_1 + F_{\frac{\mu}{4}-1}, \quad \ldots \quad K_{\frac{\mu}{8}-\frac{1}{2}} = F_{\frac{\mu}{8}-\frac{1}{2}} + F_{\frac{\mu}{8}+\frac{1}{2}}\\[4pt]
L_1 = G_1 - G_{\frac{\mu}{4}-1}, \quad \ldots \quad L_{\frac{\mu}{8}-\frac{1}{2}} = G_{\frac{\mu}{8}-\frac{1}{2}} - G_{\frac{\mu}{8}+\frac{1}{2}};
\end{gathered}
\]
if \(\frac{n}{2}\) and \(\frac{\mu}{4}\) are both even:
\[
\tag*{10)}
%
\]
where
\[
\begin{gathered}
K_0 = F_0 + F_{\frac{\mu}{4}}, \quad K_1 = F_1 + F_{\frac{\mu}{4}-1}, \quad \ldots \quad K_{\frac{\mu}{8}-1} = F_{\frac{\mu}{8}-1} + F_{\frac{\mu}{8}+1}, \quad K_{\frac{\mu}{8}} = 2F_{\frac{\mu}{8}}\\[4pt]
L_1 = G_1 - G_{\frac{\mu}{4}-1}, \quad \ldots \quad L_{\frac{\mu}{8}-1} = G_{\frac{\mu}{8}-1} - G_{\frac{\mu}{8}+1}.
\end{gathered}
\]
\par\noindent\hspace*{\parindent}Formulas 7, 8, and 9 admit no further reduction in the same way. Formula 10, in which \(\frac{n}{2}\) was assumed to be even, can be reduced further.
\par\noindent\hspace*{\parindent}For we have
again:
\[
\begin{gathered}
\cos\frac{\mu}{8}na = \mp 1, \quad \cos\left(\frac{\mu}{8}-1\right)na = \mp\cos na \quad \text{etc.}\\[4pt]
\sin\left(\frac{\mu}{8}-1\right)na = \pm\sin na\mathord{.}\quad \text{etc.,}
\end{gathered}
\]
where the upper or lower sign applies according as \(\frac{n}{4}\) is odd or even. This
gives, if \(\frac{n}{4}\)
\SourceLeaf{501}
and \(\frac{\mu}{8}\) are both odd:
\[
\tag*{11)}

\]
where
\[
\begin{gathered}
M_0 = K_0 - K_{\frac{\mu}{8}}, \quad M_1 = K_1 - K_{\frac{\mu}{8}-1}, \quad \ldots \quad M_{\frac{\mu}{16}-\frac{1}{2}} = K_{\frac{\mu}{16}-\frac{1}{2}} - K_{\frac{\mu}{16}+\frac{1}{2}}\\[4pt]
N_1 = L_1 + L_{\frac{\mu}{8}-1}, \quad \ldots \quad N_{\frac{\mu}{16}-\frac{1}{2}} = L_{\frac{\mu}{16}-\frac{1}{2}} + \VtwoMarkedL_{\frac{\mu}{16}+\frac{1}{2}};
\end{gathered}
\]
if \(\frac{n}{4}\) is odd and \(\frac{\mu}{8}\) is even:
\[
\tag*{12)}
%
\]
where
\[
\begin{gathered}
M_0 = K_0 - K_{\frac{\mu}{8}}, \quad M_1 = K_1 - K_{\frac{\mu}{8}-1}, \quad \ldots \quad M_{\frac{\mu}{16}-1} = K_{\frac{\mu}{16}-1} - K_{\frac{\mu}{16}+1}\\[4pt]
N_1 = L_1 + L_{\frac{\mu}{8}-1}, \quad \ldots \quad N_{\frac{\mu}{16}-1} = L_{\frac{\mu}{16}-1} + L_{\frac{\mu}{16}+1}, \quad N_{\frac{\mu}{16}} = 2L_{\frac{\mu}{16}};
\end{gathered}
\]
if \(\frac{n}{4}\) is even and \(\frac{\mu}{8}\) is odd:
\[
\tag*{13)}
%
\]
where
\[
\begin{gathered}
P_0 = K_0 + K_{\frac{\mu}{8}}, \quad P_1 = K_1 + K_{\frac{\mu}{8}-1}, \quad \ldots \quad P_{\frac{\mu}{16}-\frac{1}{2}} = K_{\frac{\mu}{16}-\frac{1}{2}} + K_{\frac{\mu}{16}+\frac{1}{2}}\\[4pt]
Q_1 = L_1 - L_{\frac{\mu}{8}-1}, \quad \ldots \quad Q_{\frac{\mu}{16}-\frac{1}{2}} = L_{\frac{\mu}{16}-\frac{1}{2}} - L_{\frac{\mu}{16}+\frac{1}{2}};
\end{gathered}
\]
if \(\frac{n}{4}\) and \(\frac{\mu}{8}\) are both even:
\[
\tag*{14)}
%
\]
where
\[
\begin{gathered}
P_0 = K_0 + K_{\frac{\mu}{8}}, \quad P_1 = K_1 + K_{\frac{\mu}{8}-1}, \quad \ldots \quad P_{\frac{\mu}{16}-1} = K_{\frac{\mu}{16}-1} + K_{\frac{\mu}{16}+1}, \quad P_{\frac{\mu}{16}} = 2K_{\frac{\mu}{16}}\\[4pt]
Q_1 = L_1 - L_{\frac{\mu}{8}-1}, \quad \ldots \quad Q_{\frac{\mu}{16}-1} = L_{\frac{\mu}{16}-1} - L_{\frac{\mu}{16}+1}.
\end{gathered}
\]
\par\noindent\hspace*{\parindent}It is easy to see that formula 14 can also be transformed further and that the procedure can in general be continued as far as desired, depending on the value of \(\mu\). We leave the remaining transformations aside here, both because they are readily apparent and because the present problem requires us to go no further.]
\par
\endgroup
\end{landscape}

\clearpage
\begin{landscape}
\begingroup
\fontsize{9.5}{12}\selectfont
\fancyhead[L]{\small POSTHUMOUS PAPERS. PERTURBATIONS OF PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\setlength{\lineskip}{4pt}\setlength{\lineskiplimit}{4pt}
\GaussNewcommand{\VthreeTerminalPair}{\mathord{\text{\makebox[.14em][l]{\raisebox{.75ex}{\rule{.055em}{.16ex}}\kern-.055em\raisebox{-.18ex}{,}}}}}
\GaussNewcommand{\VthreeRaisedPoint}{\mathord{\text{\raisebox{.5ex}{.}}}}
\GaussNewcommand{\VthreeLowDash}{\mathord{\text{\makebox[0pt][l]{\kern-.06em\raisebox{-.32ex}{\rule{.15em}{.045ex}}}}}}
\GaussNewcommand{\VthreeBrokenMark}{\mathord{\text{\makebox[.1em][l]{\raisebox{.8ex}{\rule{.055em}{.22ex}}\kern-.055em\raisebox{-.1ex}{\rule{.08em}{.5ex}}}}}}
\GaussNewcommand{\VthreeLowMark}{\mathord{\text{\makebox[0pt][l]{\kern-.1em\raisebox{-.65ex}{,}}}}}
\GaussNewcommand{\VthreeVerticalMark}{\mathord{\text{\makebox[.1em][l]{\raisebox{-.1ex}{\rule{.08em}{1.1ex}}}}}}
\SourceLeaf{502}
\pdfbookmark[2]{General perturbations, first calculation, [3]}{en-pallas-V-fragment3}
\begin{center}[3.]\end{center}
\par\noindent\hspace*{\parindent}[The formulas derived in the preceding article are now to be specialized for the cases used in calculating the perturbations of Pallas, namely \(\mu=12,24,48\). It is scarcely necessary to remark that all angles greater than \(90^0\) are immediately replaced by angles in the first quadrant.
\par\noindent\hspace*{\parindent}We first carry out the specialization for \(\mu=48\). Here the greatest multiple of \(a\) that occurs is \(11a=82^0 30'\).
\par\noindent\hspace*{\parindent}Formulas 12 of the preceding article give
\[
\tag*{1)}
\begin{aligned}
24\alpha_4&=\tfrac12 M_0+M_1\cos4a+M_2\cos8a\\
24\beta_4&=N_1\sin4a+N_2\sin8a+\tfrac12 N_3\\[4pt]
24\alpha_{12}&=\tfrac12 M_0-M_2\\
24\beta_{12}&=N_1-\tfrac12 N_3\\[4pt]
24\alpha_{20}&=\tfrac12 M_0-M_1\cos4a+M_2\cos8a\\
24\beta_{20}&=N_1\sin4a-N_2\sin8a+\tfrac12 N_3.
\end{aligned}
\]
\par\noindent\hspace*{\parindent}Further, from formulas 14
\[
\tag*{2)}
\begin{aligned}
24\alpha_8&=\tfrac12(P_0-P_3)+(P_1-P_2)\cos8a\\
24\beta_8&=(Q_1+Q_2)\sin8a\VthreeTerminalPair\\[4pt]
24\alpha_{16}&=\tfrac12(P_0+P_3)-(P_1+P_2)\cos8a\\
24\beta_{16}&=(Q_1-Q_2)\sin8a,
\end{aligned}
\]
to which the following two
\[
\begin{aligned}
48\alpha_0&=\tfrac12(P_0+P_3)+(P_1+P_2)\\
48\alpha_{24}&=\tfrac12(P_0-P_3)-(P_1-P_2)]
\end{aligned}
\]
may be added.
\par\noindent\hspace*{\parindent}Further, from 8 we obtain
\[
\tag*{3)}
\begin{aligned}
24\alpha_2&=\tfrac12 H_0+H_1\cos2a+H_2\cos4a+H_3\cos6a+H_4\cos8a+H_5\cos10a\\
24\beta_2&=\mathrm{J}_1\sin2a+\mathrm{J}_2\sin4a+\mathrm{J}_3\sin6a+\mathrm{J}_4\sin8a+\mathrm{J}_5\sin10a+\tfrac12\mathrm{J}_6\\[4pt]
24\alpha_6&=\tfrac12 H_0-H_4+(H_1-H_3-H_5)\cos6a\\
24\beta_6&=\mathrm{J}_2-\tfrac12\mathrm{J}_6+(\mathrm{J}_1+\mathrm{J}_3-\mathrm{J}_5)\sin6a\\[4pt]
24\alpha_{10}&=\tfrac12 H_0+H_1\cos10a-H_2\cos4a-H_3\cos6a+H_4\cos8a+H_5\cos2a\\
24\beta_{10}&=\mathrm{J}_1\sin10a+\mathrm{J}_2\sin4a-\mathrm{J}_3\sin6a-\mathrm{J}_4\sin8a+\mathrm{J}_5\sin2a+\tfrac12\mathrm{J}_6\\[4pt]
24\alpha_{14}&=\tfrac12 H_0-H_1\cos10a-H_2\cos4a+H_3\cos6a+H_4\cos8a-H_5\cos2a\\
24\beta_{14}&=\mathrm{J}_1\sin10a-\mathrm{J}_2\sin4a-\mathrm{J}_3\sin6a+\mathrm{J}_4\sin8a+\mathrm{J}_5\sin2a-\tfrac12\mathrm{J}_6\\[4pt]
24\alpha_{18}&=\tfrac12 H_0-H_4-(H_1-H_3-H_5)\cos6a\\
24\beta_{18}&=-\mathrm{J}_2+\tfrac12\mathrm{J}_6+(\mathrm{J}_1+\mathrm{J}_3-\mathrm{J}_5)\sin6a\\[4pt]
24\alpha_{22}&=\tfrac12 H_0-H_1\cos2a+H_2\cos4a-H_3\cos6a+H_4\cos8a-H_5\cos10a\\
24\beta_{22}&=\mathrm{J}_1\sin2a-\mathrm{J}_2\sin4a+\mathrm{J}_3\sin6a-\mathrm{J}_4\sin8a+\mathrm{J}_5\sin10a-\tfrac12\mathrm{J}_6.
\end{aligned}
\]
\clearpage\SourceLeaf{503}
\par\noindent\hspace*{\parindent}Finally, from 6
\[
\tag*{4)}
\begin{aligned}
12(\alpha_1+\alpha_{23})&=\tfrac12 D_0+D_2\cos2a+D_4\cos4a+D_6\cos6a+D_8\cos8a+D_{10}\cos10a\\
12(\beta_1-\beta_{23})&=E_2\sin2a+E_4\sin4a+E_6\sin6a+E_8\sin8a+E_{10}\sin10a+\tfrac12 E_{12}\\[4pt]
12(\alpha_3+\alpha_{21})&=\tfrac12 D_0-D_8+(D_2-D_6-D_{10})\cos6a\\
12(\beta_3-\beta_{21})&=E_4-\tfrac12 E_{12}+(E_2+E_6-E_{10})\sin6a\\[4pt]
12(\alpha_5+\alpha_{19})&=\tfrac12 D_0+D_2\cos10a-D_4\cos4a-D_6\cos6a+D_8\cos8a+D_{10}\cos2a\\
12(\beta_5-\beta_{19})&=E_2\sin10a+E_4\sin4a-E_6\sin6a-E_8\sin8a+E_{10}\sin2a+\tfrac12 E_{12}\\[4pt]
12(\alpha_7+\alpha_{17})&=\tfrac12 D_0-D_2\cos10a-D_4\cos4a+D_6\cos6a+D_8\cos8a-D_{10}\cos2a\\
12(\beta_7-\beta_{17})&=E_2\sin10a-E_4\sin4a-E_6\sin6a+E_8\sin8a+E_{10}\sin2a-\tfrac12 E_{12}\\[4pt]
12(\alpha_9+\alpha_{15})&=\tfrac12 D_0-D_8-(D_2-D_6-D_{10})\cos6a\VthreeTerminalPair\\
12(\beta_9-\beta_{15})&=-E_4+\tfrac12 E_{12}+(E_2+E_6-E_{10})\sin6a\\[4pt]
12(\alpha_{11}+\alpha_{13})&=\tfrac12 D_0-D_2\cos2a+D_4\cos4a-D_6\cos6a+D_8\cos8a-D_{10}\cos10a\\
12(\beta_{11}-\beta_{13})&=E_2\sin2a-E_4\sin4a+E_6\sin6a-E_8\sin8a+E_{10}\sin10a-\tfrac12 E_{12}
\end{aligned}
\]
and the remaining equations by forming, in some cases, their sum or difference again, as appropriate.
\[
\tag*{5)}
\begin{aligned}
12(\alpha_1+\alpha_7-\alpha_{17}-\alpha_{23})&=\VthreeLowDash(D_1+D_7)(\cos a+\cos7a)+(D_5-D_{11})(\cos5a-\cos11a)\\
12(\beta_1-\beta_7-\beta_{17}+\beta_{23})&=(E_1-E_7)(\sin a-\sin7a)+(E_5+E_{11})(\sin5a+\sin11a)\\[4pt]
12(\alpha_1-\alpha_7+\alpha_{17}-\alpha_{23})&=(D_1-D_7)(\cos a-\cos7a)+(D_5+D_{11})(\cos5a+\cos11a)+2D_3\cos3a+2D_9\cos9a\\
12(\beta_1+\beta_7+\beta_{17}+\beta_{23})&=(E_1+E_7)(\sin a+\sin7a)+(E_5-E_{11})(\sin5a-\sin11a)+2E_3\sin3a+2E_9\sin9a\\[4pt]
12(\alpha_3-\alpha_{21})&=(D_1-D_7-D_9)\cos3a+(D_3-D_5-D_{11})\cos9a\\
\VthreeBrokenMark12(\beta_3+\beta_{21})\VthreeLowMark&=(E_1+E_7-E_9)\sin3a+(E_3+E_5-E_{11})\sin9a\\[4pt]
12(\alpha_5+\alpha_{11}-\alpha_{13}-\alpha_{19})&=(D_1-D_7)(\cos5a+\cos11a)-(D_5+D_{11})(\cos a-\cos7a)-2D_3\cos9a+2D_9\cos3a\\
12(\beta_5-\beta_{11}-\beta_{13}+\beta_{19})&=(E_1+E_7)(\sin5a-\sin11a)-(E_5-E_{11})(\sin a+\sin7a)+2E_3\sin9a-2E_9\sin3a\\[4pt]
12(\alpha_5-\alpha_{11}+\alpha_{13}-\alpha_{19})&=(D_1+D_7)(\cos5a-\cos11a)-(D_5-D_{11})(\cos a+\cos7a)\\
12(\beta_5+\beta_{11}+\beta_{13}+\beta_{19})&=(E_1-E_7)(\sin5a+\sin11a)-(E_5+E_{11})(\sin a-\sin7a)\\[4pt]
12(\alpha_9-\alpha_{15})&=-(D_3-D_5-D_{11})\cos3a+(D_1-D_7-D_9)\cos9a\\
\VthreeVerticalMark12(\beta_9+\beta_{15})&=-(E_3+E_5-E_{11})\sin3a+(E_1+E_7-E_9)\sin9a.
\end{aligned}
\]
\par\noindent\hspace*{\parindent}In all these equations \(a=7^0 30'\). For greater clarity this value has been left unsubstituted. All the coefficients can be calculated from these equations, which can be simplified further for numerical calculation. We have \(\cos2a=\tfrac14(\BareRoot{6}+\BareRoot{2})\), \(\cos4a=\tfrac12\BareRoot{3}\), \(\cos6a=\tfrac12\BareRoot{2}\), \(\cos8a=\tfrac12\), and \(\cos10a=\tfrac14(\BareRoot{6}-\BareRoot{2})\). Substituting these values and the corresponding values for the sines in 1 gives
\[
\tag*{I.}
\begin{aligned}
\alpha_{12}&=\frac{M_0-2M_2}{48}&\qquad\beta_{12}&=\frac{2N_1-N_3}{48}\\[6pt]
\alpha_4&=\frac{M_0+M_2}{48}+\frac{M_1}{\BareRoot{768}}&\beta_4&=\frac{N_1+N_3}{48}+\frac{N_2}{\BareRoot{768}}\\[6pt]
\alpha_{20}&=\frac{M_0+M_2}{48}-\frac{M_1}{\BareRoot{768}}\VthreeRaisedPoint&\beta_{20}&=\frac{N_1+N_3}{48}-\frac{N_2}{\BareRoot{768}}\VthreeRaisedPoint
\end{aligned}
\]
\clearpage\SourceLeaf{504}
\par\noindent\hspace*{\parindent}Further, from 2
\[
\tag*{II.}
\begin{aligned}
\alpha^0&=\frac{P_0+P_3}{96}+\frac{P_1+P_2}{48}&&\\[6pt]
\alpha_{16}&=\frac{P_0+P_3}{48}-\frac{P_1+P_2}{48}&\qquad\beta_{16}&=\frac{Q_1-Q_2}{\BareRoot{768}}\\[6pt]
\alpha_8&=\frac{P_0-P_3}{48}+\frac{P_1-P_2}{48}&\beta_8&=\frac{Q_1+Q_2}{\BareRoot{768}}\\[6pt]
\alpha_{24}&=\frac{P_0-P_3}{96}-\frac{P_1-P_2}{48}\VthreeRaisedPoint&&
\end{aligned}
\]
\par\noindent\hspace*{\parindent}Further, from 3
\[
\tag*{III.}
\begin{aligned}
\alpha_6&=\frac{H_0-2H_4}{48}+\frac{H_1-H_3-H_5}{\BareRoot{1152}}&\qquad\beta_6&=\frac{2\mathrm{J}_2-\mathrm{J}_6}{48}+\frac{\mathrm{J}_1+\mathrm{J}_3-\mathrm{J}_5}{\BareRoot{1152}}\\[6pt]
\alpha_{18}&=\frac{H_0-2H_4}{48}-\frac{H_1-H_3-H_5}{\BareRoot{1152}}&\beta_{18}&=-\frac{2\mathrm{J}_2-\mathrm{J}_6}{48}+\frac{\mathrm{J}_1+\mathrm{J}_3-\mathrm{J}_5}{\BareRoot{1152}}\\[6pt]
\alpha_2&=\frac{H_0+H_4}{48}+\frac{H_2}{\BareRoot{768}}+\frac{H_1+H_5}{\BareRoot{1536}}+\frac{H_1-H_5+2H_3}{\BareRoot{4608}}&\beta_2&=\frac{\mathrm{J}_2+\mathrm{J}_6}{48}+\frac{\mathrm{J}_4}{\BareRoot{768}}+\frac{\mathrm{J}_1+\mathrm{J}_5}{\BareRoot{1536}}-\frac{\mathrm{J}_1-\mathrm{J}_5-2\mathrm{J}_3}{\BareRoot{4608}}\\[6pt]
\alpha_{10}&=\frac{H_0+H_4}{48}-\frac{H_2}{\BareRoot{768}}+\frac{H_1+H_5}{\BareRoot{1536}}-\frac{H_1-H_5+2H_3}{\BareRoot{4608}}&\beta_{10}&=\frac{\mathrm{J}_2+\mathrm{J}_6}{48}-\frac{\mathrm{J}_4}{\BareRoot{768}}+\frac{\mathrm{J}_1+\mathrm{J}_5}{\BareRoot{1536}}+\frac{\mathrm{J}_1-\mathrm{J}_5-2\mathrm{J}_3}{\BareRoot{4608}}\\[6pt]
\alpha_{14}&=\frac{H_0+H_4}{48}-\frac{H_2}{\BareRoot{768}}-\frac{H_1+H_5}{\BareRoot{1536}}+\frac{H_1-H_5+2H_3}{\BareRoot{4608}}&\beta_{14}&=-\frac{\mathrm{J}_2+\mathrm{J}_6}{48}+\frac{\mathrm{J}_4}{\BareRoot{768}}+\frac{\mathrm{J}_1+\mathrm{J}_5}{\BareRoot{1536}}+\frac{\mathrm{J}_1-\mathrm{J}_5-2\mathrm{J}_3}{\BareRoot{4608}}\\[6pt]
\alpha_{22}&=\frac{H_0+H_4}{48}+\frac{H_2}{\BareRoot{768}}-\frac{H_1+H_5}{\BareRoot{1536}}-\frac{H_1-H_5+2H_3}{\BareRoot{4608}}&\beta_{22}&=-\frac{\mathrm{J}_2+\mathrm{J}_6}{48}-\frac{\mathrm{J}_4}{\BareRoot{768}}+\frac{\mathrm{J}_1+\mathrm{J}_5}{\BareRoot{1536}}-\frac{\mathrm{J}_1-\mathrm{J}_5-2\mathrm{J}_3}{\BareRoot{4608}}\VthreeRaisedPoint
\end{aligned}
\]
\clearpage
\endgroup
\end{landscape}
\clearpage
\begin{landscape}
\begingroup
\fontsize{9.5}{12}\selectfont
\fancyhead[L]{\small POSTHUMOUS PAPERS. PERTURBATIONS OF PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\setlength{\lineskip}{4pt}\setlength{\lineskiplimit}{4pt}
\GaussNewcommand{\VthreeRaisedPoint}{\mathord{\text{\raisebox{.5ex}{.}}}}
\GaussNewcommand{\VthreeDZeroMark}{\mathord{\text{\makebox[0pt][l]{\kern-.2em\raisebox{1.25ex}{\rotatebox{10}{\rule{.04em}{.24ex}}}}}}}
\par\noindent\hspace*{\parindent}Further, from 4
\[
\tag*{IV.}
\begin{aligned}
\tfrac12(\alpha_3+\alpha_{21})&=\frac{D_0-2D_8}{48}+\frac{D_2-D_6-D_{10}}{\BareRoot{1152}}&\;\tfrac12(\beta_3-\beta_{21})&=\frac{2E_4-E_{12}}{48}+\frac{E_2+E_6-E_{10}}{\BareRoot{1152}}\\[6pt]
\tfrac12(\alpha_9+\alpha_{15})&=\frac{D_0-2D_8}{48}-\frac{D_2-D_6-D_{10}}{\BareRoot{1152}}&\tfrac12(\beta_9-\beta_{15})&=-\frac{2E_4-E_{12}}{48}+\frac{E_2+E_6-E_{10}}{\BareRoot{1152}}\\[6pt]
\tfrac12(\alpha_1+\alpha_{23})&=\frac{D_0+D_8}{48}+\frac{D_4}{\BareRoot{768}}+\frac{D_2+D_{10}}{\BareRoot{1536}}+\frac{D_2-D_{10}+2D_6}{\BareRoot{4608}}&\tfrac12(\beta_1-\beta_{23})&=\frac{E_4+E_{12}}{48}+\frac{E_8}{\BareRoot{768}}+\frac{E_2+E_{10}}{\BareRoot{1536}}-\frac{E_2-E_{10}-2E_6}{\BareRoot{4608}}\\[6pt]
\tfrac12(\alpha_7+\alpha_{17})&=\frac{D_0+D_8}{48}-\frac{D_4}{\BareRoot{768}}-\frac{D_2+D_{10}}{\BareRoot{1536}}+\frac{D_2-D_{10}+2D_6}{\BareRoot{4608}}&\tfrac12(\beta_7-\beta_{17})&=-\frac{E_4+E_{12}}{48}+\frac{E_8}{\BareRoot{768}}+\frac{E_2+E_{10}}{\BareRoot{1536}}+\frac{E_2-E_{10}-2E_6}{\BareRoot{4608}}\\[6pt]
\tfrac12(\alpha_5+\alpha_{19})&=\frac{D_0+D_8}{48}-\frac{D_4}{\BareRoot{768}}+\frac{D_2+D_{10}}{\BareRoot{1536}}-\frac{D_2-D_{10}+2D_6}{\BareRoot{4608}}&\tfrac12(\beta_5-\beta_{19})&=\frac{E_4+E_{12}}{48}-\frac{E_8}{\BareRoot{768}}+\frac{E_2+E_{10}}{\BareRoot{1536}}+\frac{E_2-E_{10}-2E_6}{\BareRoot{4608}}\\[6pt]
\tfrac12(\alpha_{11}+\alpha_{13})&=\frac{D_0\VthreeDZeroMark+D_8}{48}+\frac{D_4}{\BareRoot{768}}-\frac{D_2+D_{10}}{\BareRoot{1536}}-\frac{D_2-D_{10}+2D_6}{\BareRoot{4608}}&\tfrac12(\beta_{11}-\beta_{13})&=-\frac{E_4+E_{12}}{48}-\frac{E_8}{\BareRoot{768}}+\frac{E_2+E_{10}}{\BareRoot{1536}}-\frac{E_2-E_{10}-2E_6}{\BareRoot{4608}}\VthreeRaisedPoint
\end{aligned}
\]
\clearpage
\endgroup
\end{landscape}
\clearpage
\begin{landscape}
\begingroup
\fontsize{9.5}{12}\selectfont
\fancyhead[L]{\small POSTHUMOUS PAPERS. PERTURBATIONS OF PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\setlength{\lineskip}{4pt}\setlength{\lineskiplimit}{4pt}
\GaussNewcommand{\VthreeRaisedPoint}{\mathord{\text{\raisebox{.5ex}{.}}}}
\GaussNewcommand{\VthreeUpperMark}{\mathord{\text{\makebox[.15em][l]{\kern.25em\raisebox{1.7ex}{\rule{.11em}{.055ex}}}}}}
\GaussNewcommand{\VthreeFractionLowPoint}{\mathord{\text{\makebox[0pt][l]{\kern-.25em\raisebox{-.1ex}{\rule{.07em}{.05ex}}}}}}
\par\noindent\hspace*{\parindent}Finally, equations 5 can be put in a form suited to numerical calculation as follows. We have
\[
\begin{aligned}
\cos a+\cos7a&=\BareRoot{3}\mathord{.}\cos3a=\BareRoot{3}\mathord{.}\cos22^0 30'&\qquad\sin a+\sin7a&=\sin9a=\sin67^0 30'\\[4pt]
\cos a-\cos7a&=\cos9a=\cos67^0 30'&\sin a-\sin7a&=-\BareRoot{3}\mathord{.}\sin3a=-\BareRoot{3}\mathord{.}\sin22^0 30'\\[4pt]
\cos5a+\cos11a&=\sin9a=\sin67^0 30'&\sin5a+\sin11a&=\BareRoot{3}\mathord{.}\cos3a=\BareRoot{3}\mathord{.}\cos22^0 30'\\[4pt]
\cos5a-\cos11a&=\BareRoot{3}\mathord{.}\sin3a=\BareRoot{3}\mathord{.}\sin22^0 30'&\sin5a-\sin11a&=-\cos9a=-\cos67^0 30'.
\end{aligned}
\]
Thus, setting
\SourceLeaf{505}
\[
\begin{aligned}
D_1+D_7&=a\cos A&\qquad-E_1+E_7&=a'\sin A'\\
D_5-D_{11}&=a\sin A&E_5+E_{11}&=a'\cos A'\\[6pt]
D_1-D_7-D_9&=b\cos B&E_1+E_7-E_9&=b'\sin B'\\
D_3-D_5-D_{11}&=b\sin B&E_3+E_5-E_{11}&=b'\cos B'\\[6pt]
D_1-D_7+2D_9&=c\cos C&E_1+E_7+2E_9&=c'\sin C'\\
2D_3+D_5+D_{11}&=c\sin C&2E_3-E_5+E_{11}&=c'\cos C',
\end{aligned}
\]
one readily sees that the last formulas become
\[
\tag*{V.}
\begin{aligned}
24\mathord{.}\tfrac12(\alpha_3-\alpha_{21})&=b\cos(22^0 30'-B)&\qquad24\mathord{.}\tfrac12(\beta_3+\beta_{21})&=b'\cos(B'-22^0 30')\\[4pt]
24\mathord{.}\tfrac12(\alpha_9-\alpha_{15})&=b\sin(22^0 30'-B)&24\mathord{.}\tfrac12(\beta_9+\beta_{15})&=b'\sin(B'-22^0 30')\\[6pt]
\BareRoot{768}\mathord{.}\tfrac14(\alpha_1+\alpha_7-\alpha_{17}-\alpha_{23})&=a\cos(22^0 30'-A)&\BareRoot{768}\mathord{.}\tfrac14(\beta_1-\beta_7-\beta_{17}+\beta_{23})&=a'\cos(22^0 30'-A')\\[4pt]
\BareRoot{768}\mathord{.}\tfrac14(\alpha_5-\alpha_{11}+\alpha_{13}-\alpha_{19})&=a\sin(22^0 30'-A)&\BareRoot{768}\mathord{.}\tfrac14(\beta_5+\beta_{11}+\beta_{13}+\beta_{19})&=a'\sin(22^0 30'-A')\\[6pt]
48\mathord{.}\tfrac14(\alpha_1-\alpha_7+\alpha_{17}-\alpha_{23})&=c\cos(67^0 30'-C)&48\mathord{.}\tfrac14(\beta_1+\beta_7+\beta_{17}+\beta_{23})&=c'\cos(67^0 30'-C')\\[4pt]
48\mathord{.}\tfrac14(\alpha_5+\alpha_{11}-\alpha_{13}-\alpha_{19})&=c\sin(67^0 30'-C)&48\mathord{.}\tfrac14(\beta_5-\beta_{11}-\beta_{13}+\beta_{19})&=c'\sin(67^0 30'-C').
\end{aligned}
\]
\par\noindent\hspace*{\parindent}For \(\mu=24\), hence \(a=15^0\), the following formulas can be derived in exactly the same way.
\[
\begin{aligned}
\alpha_6&=\frac{H_0-2H_2}{24}&\qquad\beta_6&=\frac{2\mathrm{J}_1-\mathrm{J}_3}{24}\VthreeUpperMark\\[6pt]
\alpha_2&=\frac{H_0+H_2}{24}+\frac{H_1}{\BareRoot{192}}&\beta_2&=\frac{\mathrm{J}_1+\mathrm{J}_3}{24}+\frac{\mathrm{J}_2}{\BareRoot{192}}\\[6pt]
\alpha_{10}&=\frac{H_0+H_2}{24}-\frac{H_1}{\BareRoot{192}}&\beta_{10}&=\frac{\mathrm{J}_1+\mathrm{J}_3}{24}-\frac{\mathrm{J}_2}{\BareRoot{192}}\\[6pt]
\alpha_0&=\frac{P_0+2P_1}{48}&&\\[6pt]
\alpha_4&=\frac{M_0+M_1}{24}&\beta_4&=\frac{N_1}{\BareRoot{192}}\\[6pt]
\alpha_8&=\frac{P_0-P_1}{24}&\beta_8&=\frac{Q_1}{\BareRoot{192}}\\[6pt]
\alpha_{12}&=\frac{M_0-2M_1}{48}&&
\end{aligned}
\]
\clearpage
\[
\begin{aligned}
\tfrac12(\alpha_3+\alpha_9)&=\frac{D_0-2D_4}{24}&\tfrac12(\beta_3-\beta_9)&=\frac{2E_2-E_6}{24}\\[6pt]
\tfrac12(\alpha_3-\alpha_9)&=\frac{D_1-D_3-D_5}{\BareRoot{288}}&\tfrac12(\beta_3+\beta_9)&=\frac{E_1+E_3-E_5}{\BareRoot{288}}\\[10pt]
\tfrac12(\alpha_1+\alpha_{11})&=\frac{D_0+D_4}{24}+\frac{D_2}{\BareRoot{192}}&\tfrac12(\beta_1-\beta_{11})&=\frac{E_2+E_6}{24}+\frac{E_4}{\BareRoot{192}}\\[6pt]
\tfrac12(\alpha_5+\alpha_7)&=\frac{D_0+D_4}{24}-\frac{D_2}{\BareRoot{192}}&\tfrac12(\beta_5-\beta_7)&=\frac{E_2+E_6}{24}-\frac{E_4}{\BareRoot{192}}\\[6pt]
\tfrac12(\alpha_1-\alpha_{11})&=\frac{D_1+D_5}{\BareRoot{384}}+\frac{D_1-D_5+2D_3}{\BareRoot{1152}}&\tfrac12(\beta_1+\beta_{11})&=\frac{E_1+E_5}{\BareRoot{384}}-\frac{E_1-E_5-2E_3}{\BareRoot{1152}}\\[6pt]
\tfrac12(\alpha_5-\alpha_7)&=\frac{D_1+D_5}{\BareRoot{384}}-\frac{D_1-D_5+2D_3}{\BareRoot{1152}}&\tfrac12(\beta_5+\beta_7)&=\frac{E_1+E_5}{\BareRoot{384}}+\frac{E_1-E_5-2E_3}{\BareRoot{1152}}\VthreeRaisedPoint
\end{aligned}
\]
\clearpage\SourceLeaf{506}
\par\noindent\hspace*{\parindent}Finally, for \(\mu=12\), hence \(a=30^0\), we have
\[
\begin{aligned}
\alpha_2&=\frac{H_0+H_1}{12}&\qquad\beta_2&=\frac{\mathrm{J}_1}{\BareRoot{48}}\\[6pt]
\alpha_6&=\frac{H_0-2H_1}{24}&&\\[6pt]
\alpha_4&=\frac{K_0-K_1}{12}&\beta_4&=\frac{L_1}{\BareRoot{48}}\\[6pt]
\alpha_0&=\frac{K_0+2K_1}{24}&&\\[6pt]
\alpha_3&=\frac{D_0-2D_2}{12}&\beta_3&=\frac{2E_1-E_3}{12}\VthreeFractionLowPoint\\[6pt]
\tfrac12(\alpha_1+\alpha_5)&=\frac{D_0+D_2}{12}&\tfrac12(\beta_1+\beta_5)&=\frac{E_1+E_3}{12}\\[6pt]
\tfrac12(\alpha_1-\alpha_5)&=\frac{D_1}{\BareRoot{48}}&\tfrac12(\beta_1-\beta_5)&=\frac{E_2}{\BareRoot{48}}\VthreeRaisedPoint\Bigg]
\end{aligned}
\]
\clearpage
\endgroup
\end{landscape}

\clearpage
\begin{landscape}
\begingroup
\fontsize{9.5}{12}\selectfont
\fancyhead[L]{\small POSTHUMOUS PAPERS. PERTURBATIONS OF PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\setlength{\lineskip}{4pt}\setlength{\lineskiplimit}{4pt}
\setlength{\arraycolsep}{4pt}
\pdfbookmark[2]{General perturbations, first calculation, [4]}{en-pallas-V-fragment4}
\begin{center}[4.]\end{center}
\par\noindent\hspace*{\parindent}[The calculation rules of the preceding article are to be illustrated by an example, with \(\mu=48\), and with the values of \(A_0, A_1, A_2\ldots A_{\mu-1}\) taken as given.]
\begin{center}
\textit{Determination of the coefficients of a periodic function from 48 of its values.}\par
\medskip
The function is \(T\) for the perturbations of Pallas by Jupiter\par
Mean anomaly of Pallas \(=270^0\).
\end{center}
\[

\]
\GaussNewcommand{\VfourDots}[1]{\begingroup\count255=#1\relax\loop\mathord{.}\,\advance\count255 by -1\ifnum\count255>0\repeat\endgroup}
\clearpage\SourceLeaf{507}
\par\noindent\hspace*{\parindent}The cosines 4 (8-fold):
\[
%
\]
\par\noindent\hspace*{\parindent}The odd cosines 4 (16-fold):
\[M_0=-181{,}062\qquad M_1=-158{,}089\qquad M_2=-92{,}140\]
\[
%
\]
\par\noindent\hspace*{\parindent}The odd cosines 2 (8-fold):
\[H_0=+217{,}934\quad H_1=+202{,}316\quad H_2=+159{,}137\quad H_3=+105{,}600\quad H_4=+59{,}885\quad H_5=+26{,}325\]
\[
%
\]
\par\noindent\hspace*{\parindent}The odd cosines themselves (4-fold):
\[D_0=+11{,}106\quad D_2=+9{,}888\quad D_4=+5{,}398\quad D_6=-6{,}020\quad D_8=-33{,}443\quad D_{10}=-66{,}957\]
\clearpage\SourceLeaf{508}
\[
%
\]
\par\noindent\hspace*{\parindent}The remaining ones, however, as follows:
\[D_1=+10{,}833\quad D_3=+8{,}185\quad D_5=+0{,}986\quad D_7=-17{,}029\quad D_9=-53{,}863\quad D_{11}=-50{,}751\]
\[
%
\]
\par\noindent\hspace*{\parindent}The odd sines 4:
\[N_1=+67{,}371\qquad N_2=+102{,}894\qquad N_3=+111{,}072\]
\[
%
\]
\par\noindent\hspace*{\parindent}The odd sines 2:
\[\mathrm{J}_1=-52{,}750\quad\mathrm{J}_2=-71{,}097\quad\mathrm{J}_3=-60{,}578\quad\mathrm{J}_4=-43{,}565\quad\mathrm{J}_5=-31{,}911\quad\mathrm{J}_6=-28{,}024\]
\[
%
\]
\par\noindent\hspace*{\parindent}The odd sines themselves:
\par\noindent\hspace*{\parindent}For 2. 4. 6. 8. 10. 12, as for the odd sines 2:
\[E_2=+17{,}450\quad E_4=+30{,}136\quad E_6=+29{,}010\quad E_8=-6{,}937\quad E_{10}=-96{,}827\quad E_{12}=-153{,}132\]
\[
%
\]
\par\noindent The complete result is therefore:
\[
%
\]
\clearpage
\endgroup
\end{landscape}

\clearpage
\begin{landscape}
\begingroup
\fontsize{10}{13}\selectfont
\fancyhead[L]{\small POSTHUMOUS PAPERS. PERTURBATIONS OF PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\setlength{\lineskip}{4pt}\setlength{\lineskiplimit}{4pt}
\setlength{\arraycolsep}{4pt}
\makeatletter\tagsleft@true\makeatother
\GaussNewcommand{\VFivePair}{\mathord{\vcenter{\offinterlineskip\hbox{\rule{.12em}{.12em}}\kern.30em\hbox{\rule{.12em}{.12em}}}}}
\GaussNewcommand{\VFivePoint}{\mathord{.}\mkern5mu}
\GaussNewcommand{\VFiveTenPoints}{\VFivePoint\VFivePoint\VFivePoint\VFivePoint\VFivePoint\VFivePoint\VFivePoint\VFivePoint\VFivePoint\VFivePoint}
\pdfbookmark[2]{General perturbations, first calculation, [5]}{en-pallas-V-fragment5}
\SourceLeaf{511}
\begin{center}[5.]\end{center}
\par\noindent\hspace*{\parindent}[If a function of two arguments of the form
\[
\begin{aligned}
T&=\gamma_{0,0}+\gamma_{1,0}\cos x+\gamma_{2,0}\cos2x+\cdots\\
 &\quad+\delta_{1,0}\sin x+\delta_{2,0}\sin2x+\cdots\\[4pt]
 &\quad+\gamma_{0,1}\cos y+\gamma_{1,1}\cos(x+y)+\gamma_{2,1}\cos(2x+y)+\cdots\\
 &\quad+\delta_{0,1}\sin y+\delta_{1,1}\sin(x+y)+\delta_{2,1}\sin(2x+y)+\cdots\\[4pt]
 &\qquad\qquad\VFivePair+\varepsilon_{1,1}\cos(x-y)+\varepsilon_{2,1}\cos(2x-y)+\cdots\\
 &\qquad\qquad+\zeta_{1,1}\sin(x-y)+\zeta_{2,1}\sin(2x-y)+\cdots\\[4pt]
 &\quad+\gamma_{0,2}\cos2y+\gamma_{1,2}\cos(x+2y)+\gamma_{2,2}\cos(2x+2y)+\cdots\\
 &\quad+\delta_{0,2}\sin2y+\delta_{1,2}\sin(x+2y)+\delta_{2,2}\sin(2x+2y)+\cdots\\[4pt]
 &\qquad\qquad+\varepsilon_{1,2}\cos(x-2y)+\varepsilon_{2,2}\cos(2x-2y)+\cdots\\
 &\qquad\qquad+\zeta_{1,2}\sin(x-2y)+\zeta_{2,2}\sin(2x-2y)+\cdots\\[4pt]
 &\quad+\VFiveTenPoints\VFiveTenPoints\VFiveTenPoints\VFiveTenPoints\VFivePoint\VFivePoint\VFivePoint\VFivePoint\VFivePoint\VFivePoint\VFivePoint
\end{aligned}\tag*{1)}
\]
is to be expanded, the procedure explained in the preceding articles can also be applied. The function \(T\) can be written in the following form:
\[
\begin{aligned}
T&=\alpha_0+\alpha_1\cos x+\alpha_2\cos2x+\cdots\\
 &\quad+\beta_1\sin x+\beta_2\sin2x+\cdots
\end{aligned}\tag*{2)}
\]
where the \(\alpha_0,\ \alpha_1,\ \alpha_2\ldots\beta_1,\ \beta_2\ldots\) are functions of \(y\) alone, which can in turn be represented in the form
\[
\begin{aligned}
\alpha_0&=p_{0,0}+p_{0,1}\cos y+p_{0,2}\cos2y+\cdots\\
 &\quad+q_{0,1}\sin y+q_{0,2}\sin2y+\cdots\\[4pt]
\alpha_1&=p_{1,0}+p_{1,1}\cos y+p_{1,2}\cos2y+\cdots\\
 &\quad+q_{1,1}\sin y+\VFivePair q_{1,2}\sin2y+\cdots\\
 &\text{etc.}\\[4pt]
\beta_1&=r_{1,0}+r_{1,1}\cos y+r_{1,2}\cos2y+\cdots\\
 &\quad+s_{1,1}\sin y+s_{1,2}\sin2y+\cdots\\
 &\text{etc.}
\end{aligned}\tag*{3)}
\]
with the \(p_{0,0},\ p_{0,1},\ldots q_{0,1},\ q_{0,2},\ldots r_{1,0},\ r_{1,1},\ldots s_{1,1},\ s_{1,2},\ldots\) being constant coefficients.

\par\noindent\hspace*{\parindent}Suppose now that for the values \(x=0,\ a,\ 2a,\ldots(\mu-1)a\) and \(y=0,\ a',\ 2a',\ldots(\nu-1)a'\) the corresponding values of the function \(T\) are given, with \(T=A_{0,0}\) for \(x=0,\ y=0\), \(T=A_{1,0}\) for \(x=a,\ y=0\), \(T=A_{2,0}\) for \(x=2a,\ y=0\), \(\ldots T=A_{0,1}\) for \(x=0,\ y=a'\), and \(\ldots T=A_{\mu-1,\nu-1}\) for \(x=(\mu-1)a,\ y=(\nu-1)a'\). Thus in all \(\mu\nu\) values of \(T\) are given. As in the preceding articles, we shall assume here that \(\mu a=\nu a'=360^0\) and that both \(\mu\) and \(\nu\) are even. Let \(T_0\) denote the value taken by \(T\) when \(y=0\), \(T_1\) the value of \(T\) for \(y=a'\), \(T_2\) that for \(y=2a'\), \(\ldots\), and \(T_{\nu-1}\) that for \(y=(\nu-1)a'\). Thus \(T_0,\ T_1\) etc. are functions of \(x\) alone, which can in turn be
\SourceLeaf{512}
\[
\begin{aligned}
T_0&=\alpha_{0,0}+\alpha_{1,0}\cos x+\alpha_{2,0}\cos2x+\cdots\\
 &\quad+\beta_{1,0}\sin x+\beta_{2,0}\sin2x+\cdots\\[4pt]
T_1&=\alpha_{0,1}+\alpha_{1,1}\cos x+\alpha_{2,1}\cos2x+\cdots\\
 &\quad+\beta_{1,1}\sin x+\beta_{2,1}\sin2x+\cdots\\[4pt]
 &\VFiveTenPoints\VFiveTenPoints\VFiveTenPoints\VFivePoint\VFivePoint\\[4pt]
T_{\nu-1}&=\alpha_{0,\nu-1}+\alpha_{1,\nu-1}\cos x+\alpha_{2,\nu-1}\cos2x+\cdots\\
 &\quad+\beta_{1,\nu-1}\sin x+\beta_{2,\nu-1}\sin2x+\cdots
\end{aligned}\tag*{4)}
\]
written in this form.

\par\noindent\hspace*{\parindent}Clearly \(A_{0,0},\ A_{1,0},\ A_{2,0}\ldots A_{\mu-1,0}\) are, in order, the values taken by \(T_0\) for \(x=0,\ a,\ 2a,\ldots(\mu-1)a\). From these, following precisely the prescriptions of Articles [2]---[4], one can determine the coefficients \(\alpha_{0,0},\ \alpha_{1,0},\ldots\beta_{1,0},\ \beta_{2,0}\ldots\). Thus, e.~g.,
\[
\begin{aligned}
\mu\alpha_{0,0}&=A_{0,0}+A_{1,0}+A_{2,0}+\cdots A_{\mu-1,0}\\[4pt]
\frac\mu2\alpha_{1,0}&=A_{0,0}+A_{1,0}\cos a+A_{2,0}\cos2a+\cdots+A_{\mu-1,0}\cos(\mu-1)a\\[4pt]
\frac\mu2\beta_{1,0}&=A_{0,0}+A_{1,0}\sin a+A_{2,0}\sin2a+\cdots+A_{\mu-1,0}\sin(\mu-1)a\\
 &\text{etc.}
\end{aligned}
\]

\par\noindent\hspace*{\parindent}Likewise \(A_{0,1},\ A_{1,1},\ A_{2,1}\ldots A_{\mu-1,1}\) are, in order, the values of \(T_1\) for \(x=0,\ a,\ 2a,\ldots(\mu-1)a\), from which the coefficients \(\alpha_{0,1},\ \alpha_{1,1},\ \alpha_{2,1}\ldots\beta_{1,1},\ \beta_{2,1}\ldots\) can be determined in the same way. The same procedure is to be applied to \(T_2,\ T_3,\ldots T_{\nu-1}\).

\par\noindent\hspace*{\parindent}Once these calculations have been carried out, expressions 4 for the functions \(T_0,\ T_1,\ldots T_{\nu-1}\) are completely determined.

\par\noindent\hspace*{\parindent}Furthermore, the now known coefficients \(\alpha_{0,0},\ \alpha_{0,1},\ \alpha_{0,2}\ldots\alpha_{0,\nu-1}\) are, in order, the values taken by \(\alpha_0\) for \(y=0,\ a',\ 2a'\ldots(\nu-1)a'\), and \(\alpha_{1,0},\ \alpha_{1,1},\ \alpha_{1,2},\ldots\alpha_{1,\nu-1}\) are the values of \(\alpha_1\) for \(y=0,\ a',\ 2a'\ldots(\nu-1)a'\), etc. Likewise \(\beta_{1,0},\ \beta_{1,1},\ \beta_{1,2},\ldots\beta_{1,\nu-1}\) are the values of \(\beta_1\) for the stated values of \(y\). Thus one can determine
\[
\begin{array}{@{}ll@{\quad}l@{\quad}l@{\quad}l@{}}
\text{the}&\text{coefficients}&p_{0,0},\ p_{0,1},\ p_{0,2},\ldots q_{0,1},\ q_{0,2}\ldots&\text{from}&\alpha_{0,0},\ \alpha_{0,1},\ \alpha_{0,2}\ldots\\[4pt]
\text{»}&\text{»}&p_{1,0},\ p_{1,1},\ p_{1,2},\ldots q_{1,1},\ q_{1,2},\ldots&\text{from}&\alpha_{1,0},\ \alpha_{1,1},\ \alpha_{1,2}\ldots\\[4pt]
\multicolumn{5}{@{}c@{}}{\VFiveTenPoints\VFiveTenPoints\VFiveTenPoints\VFiveTenPoints\VFiveTenPoints\VFivePoint\VFivePoint\VFivePoint\VFivePoint\VFivePoint}\\[4pt]
\text{»}&\text{»}&r_{1\,0},\ r_{1,1},\ r_{1,2},\ldots s_{1,1},\ s_{1,2},\ldots&\text{from}&\beta_{1,0},\ \beta_{1,1},\ \beta_{1,2}\ldots\\
\multicolumn{5}{c}{\text{etc.}}
\end{array}
\]
by again following the preceding articles.

\par\noindent\hspace*{\parindent}The expansions 3 for the \(\alpha_0,\ \alpha_1,\ \alpha_2,\ldots\beta_1,\ \beta_2,\ldots\) are now also completely known. By substituting these values in series 2 for \(T\), one obtains the complete expansion of the function \(T\) in both variables. The products of trigonometric functions that arise are converted into single sines and cosines of the sums and differences to obtain \(T\) in form 1.

\par\noindent\hspace*{\parindent}We may also give the formulas for calculating \(\gamma_{0,0},\allowbreak\ \gamma_{1,0},\allowbreak\ \gamma_{2,0},\allowbreak\ldots\delta_{1,0},\allowbreak\ \delta_{2,0},\allowbreak\ldots\varepsilon_{1,1},\allowbreak\ \varepsilon_{2,1},\allowbreak\ldots\zeta_{1,1},\allowbreak\ \zeta_{2,1},\allowbreak\ldots\) from \(p_{0,0},\allowbreak\ p_{0,1},\allowbreak\ldots q_{0,1},\allowbreak\ q_{0,2},\allowbreak\ldots r_{1,0},\allowbreak\ r_{1,1},\allowbreak\ldots s_{1,1},\allowbreak\ s_{1,2},\allowbreak\ldots\), although the calculation can be performed just as conveniently in a purely mechanical way:
\[
\begin{aligned}
\gamma_{0,0}&=p_{0,0},&\gamma_{0,1}&=p_{0,1},&\gamma_{0,2}&=p_{0,2}\quad\text{etc.}\\
&&\delta_{0,1}&=q_{0,1},&\delta_{0,2}&=q_{0,2}\quad\text{etc.}
\end{aligned}
\]
\SourceLeaf{513}
\[
\begin{aligned}
\gamma_{1,0}&=p_{1,0},&\gamma_{1,1}&=\tfrac12(p_{1,1}-s_{1,1}),&\gamma_{1,2}&=\tfrac12(p_{1,2}-s_{1,2})\quad\text{etc.}\\
\delta_{1,0}&=r_{1,0},&\delta_{1,1}&=\tfrac12(r_{1,1}+q_{1,1}),&\delta_{1,2}&=\tfrac12(r_{1,2}+q_{1,2})\quad\text{etc.}\\[8pt]
&&\varepsilon_{1,1}&=\tfrac12(p_{1,1}+s_{1,1}),&\varepsilon_{1,2}&=\tfrac12(p_{1,2}+s_{1,2})\quad\text{etc.}\\
&&\zeta_{1,1}&=\tfrac12(r_{1,1}-q_{1,1}),&\zeta_{1,2}&=\tfrac12(r_{1,2}-q_{1,2})\quad\text{etc.}\\[8pt]
\gamma_{2,0}&=p_{2,0},&\gamma_{2,1}&=\tfrac12(p_{2,1}-s_{2,1}),&\gamma_{2,2}&=\tfrac12(p_{2,2}-s_{2,2})\quad\text{etc.}\\
\delta_{2,0}&=r_{2,0},&\delta_{2,1}&=\tfrac12(r_{2,1}+q_{2\,1}),&\delta_{2,2}&=\tfrac12(r_{2,2}+q_{2,2})\quad\text{etc.}\\[8pt]
&&\varepsilon_{2,1}&=\tfrac12(p_{2,1}+s_{2,1}),&\varepsilon_{2,2}&=\tfrac12(p_{2,2}+s_{2,2})\quad\text{etc.}\\
&&\zeta_{2,1}&=\tfrac12(r_{2,1}-q_{2,1}),&\zeta_{2,2}&=\tfrac12(r_{2,2}-q_{2,2})\quad\text{etc.}
\end{aligned}
\]
\begin{center}and~so~on.\end{center}
\par\noindent\hspace*{\parindent}For this article, compare Articles 25---27 of Theoria interpolationis (vol. III, p. 303).]
\clearpage
\endgroup
\end{landscape}

\clearpage
\begin{landscape}
\begingroup
\fontsize{10}{13}\selectfont
\fancyhead[L]{\small POSTHUMOUS PAPERS. PERTURBATIONS OF PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\GaussNewcommand{\VSixPoint}{\mathord{.}\mkern5mu}
\GaussNewcommand{\VSixTenPoints}{\VSixPoint\VSixPoint\VSixPoint\VSixPoint\VSixPoint\VSixPoint\VSixPoint\VSixPoint\VSixPoint\VSixPoint}
\pdfbookmark[2]{General perturbations, first calculation, [6]}{en-pallas-V-fragment6}
\begin{center}[6.]\end{center}
\par\noindent\hspace*{\parindent}[The first task is now to calculate the three quantities \(T,V,W\). As already mentioned, they are periodic functions of the two arguments \(M\) and \(M'\) and can be expanded as explained in the preceding articles. This expansion can, however, be performed in different ways. If \(T,V,W\) are periodic functions of \(M\) and \(M'\), they are also periodic functions of \(M-M'\). It is immediately evident that \(T,V,W\) are composed of quantities arising from three different sources. The first is the coordinates of Pallas, which are periodic functions of \(M\), and the second is the coordinates of Jupiter, which are periodic functions of \(M'\). The former proceed exclusively in powers of the eccentricity of Pallas, the latter exclusively in powers of the eccentricity of Jupiter and of the square of the mutual inclination. Thirdly, it is evident that the quantity \(\dfrac{1}{\rho^3}\) in equations 3 of Art.\,[1] also introduces multiples of \(M-M'\) directly. In addition to the expansions just mentioned, this calls for an expansion in powers of the ratio of the semimajor axes of the two planetary orbits, \(\dfrac{a}{a'}\).
\par\noindent\hspace*{\parindent}This last quantity \(\dfrac{a}{a'}\) is the closest to unity, whereas the two quantities named in the second group, the eccentricity of Jupiter's orbit and the square of the mutual inclination, are very small. The coefficients will therefore decrease least rapidly with the multiples of \(M-M'\), more rapidly with the multiples of \(M\), and most rapidly with the multiples of \(M'\).
\par\noindent\hspace*{\parindent}It is therefore clear that it is best to expand \(T,V,W\) as functions of the two arguments \(M-M'\) and \(M\), so as to obtain the largest terms of the expansion easily. It will also be advantageous for the argument \(M-M'\) to divide the circumference into more parts and take, e.\,g.\ \(\mu=48\), whereas for the argument \(M\) a division into 12 parts should suffice. Broadly speaking, this corresponds to taking account of the 24th\ powers of the ratio \(\dfrac{a}{a'}\) and the 5th\ powers of the eccentricities and of the square of the mutual inclination.
\par\noindent\hspace*{\parindent}Our next task is therefore to calculate the functions \(T,V,W\) by the formulas of Article [1], for the 48 values \(M-M'=0,\;7^0 30',\;15^0,\;22^0 30',\;30^0\ldots\) and the 12 values \(M=0,\;30^0,\;60^0\ldots\), giving \(12\times48=576\) values in all.
\par\noindent\edef\VSixSavedIndent{\the\parindent}\begin{minipage}{\linewidth}\setlength{\parindent}{\VSixSavedIndent}
\par\noindent\hspace*{\parindent}If we take the elements of Jupiter's orbit according to \textsc{Laplace} for 1805 as follows:
\SourceLeaf{514}
\begin{center}

\end{center}
\end{minipage}\par
\noindent and assume the following set of elements for Pallas, also for 1805:
\begin{center}
%
\end{center}
\noindent which, except for the value of \(\tilde\omega\), is the set of elements designated X.\ (vol. VI, p. 297), then we first obtain
\[
\begin{aligned}
N&=255^0 53'44''\\
\Delta&=182\quad14\quad34\;,
\end{aligned}
\]
\noindent hence:
\begin{center}
Ascending node of Jupiter's orbit on the orbit of Pallas

%
\end{center}
\par\noindent\edef\VSixSavedIndent{\the\parindent}\begin{minipage}{\linewidth}\setlength{\parindent}{\VSixSavedIndent}
\noindent and:
\begin{center}
Inclination of the two orbits \(\VSixPoint\VSixPoint\VSixPoint\VSixPoint\VSixPoint\VSixPoint\VSixPoint\VSixPoint\quad34\quad17\quad14\; .\)
\end{center}
\end{minipage}\par
\par\noindent\hspace*{\parindent}It would be superfluous to go into the details of the calculation. The following tables give only the values of \(T,V,W\) resulting from the numbers stated. It remains only to note that Jupiter's mass was taken to be \(\mu=\dfrac{1}{1067{,}09}\), so that \(\log\mu=6{,}9717990-10\) and hence \(\log\alpha=2{,}74198\).
\clearpage
\endgroup
\end{landscape}
\clearpage
\begin{landscape}
\begingroup
\fontsize{8.5}{10.5}\selectfont
\fancyhead[L]{\small POSTHUMOUS PAPERS. PERTURBATIONS OF PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\SourceLeaf{515}
\begin{center}\(T\)\end{center}
\setlength{\tabcolsep}{2.5pt}
\GaussNewcommand{\arraystretch}{1.08}

\clearpage
\endgroup
\end{landscape}
\clearpage
\begin{landscape}
\begingroup
\fontsize{8.5}{10.5}\selectfont
\fancyhead[L]{\small POSTHUMOUS PAPERS. PERTURBATIONS OF PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\SourceLeaf{516}
\begin{center}\(V\)\end{center}
\setlength{\tabcolsep}{2.5pt}
\GaussNewcommand{\arraystretch}{1.08}
%
\clearpage
\endgroup
\end{landscape}
\clearpage
\begin{landscape}
\begingroup
\fontsize{8.5}{10.5}\selectfont
\fancyhead[L]{\small POSTHUMOUS PAPERS. PERTURBATIONS OF PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\SourceLeaf{517}
\begin{center}\(W\)\end{center}
\setlength{\tabcolsep}{2.5pt}
\GaussNewcommand{\arraystretch}{1.08}
%
\clearpage
\endgroup
\end{landscape}
\clearpage
\begin{landscape}
\begingroup
\fontsize{10}{13}\selectfont
\fancyhead[L]{\small POSTHUMOUS PAPERS. PERTURBATIONS OF PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\SourceLeaf{518}
We now expand these three quantities in multiples of \(M'-M\). Applying
the method explained in the preceding articles, we take for \(x\) the argument \(M'-M\), and for \(y\)
the argument \(M\). For each of the 12 values \(M=0\), \(30^0\), \(60^0\) \dots\ we then
interpolate from the values given in the vertical columns of the preceding tables,
i.\,e. determine the coefficients designated in Article [5], equation 4, by \(\alpha_{0,0}, \alpha_{1,0}, \alpha_{0,1},
\dots \beta_{1,0}, \beta_{1,1}, \dots\). The result
is assembled in the following table. The entries in the top row
are the values of \(\alpha_{0,0}, \alpha_{0,1}, \alpha_{0,2}, \dots \alpha_{0,\nu-1}\),
those in the second row the values of \(\alpha_{1,0}, \alpha_{1,1}, \alpha_{1,2}, \dots
\alpha_{1,\nu-1}\), hence the coefficients of \(\cos(M'-M)\), and those in the third row the
coefficients of \(\cos 2(M'-M)\), and\,so\,on. The entries in the row multiplied by \(\sin(M'-M)\)
are the values of the \(\beta_{1,0}, \beta_{1,1}, \beta_{1,2}, \dots
\beta_{1,\nu-1}\), and\,so\,on. The first column gives the series for \(T_0, V_0, W_0\), respectively,
the second those for \(T_1, V_1, W_1\), and\,so\,on.

\fontsize{8.5}{10.5}\selectfont
\setlength{\tabcolsep}{2.5pt}
\GaussNewcommand{\arraystretch}{1.08}
\begin{center}\(T\)\end{center}

\fontsize{10}{13}\selectfont
It would be inadvisable to append here the expansion of \(T, V, W\) in multiples of \(M\).
In equations 4 of Article [1], for calculating the
derivatives of the elements, these three quantities are still multiplied by factors
that are periodic functions of \(M\) alone. The expansion in this
latter argument will therefore be performed directly for the derivatives themselves, without doing it first for \(T, V, W\).
The argument \(M'-M\) or \(M'\), as the case may be, no longer occurs in the factors
mentioned, so the expansion in that argument is complete once and for all.]
\clearpage
\endgroup
\end{landscape}

\clearpage
\begin{landscape}
\begingroup
\fontsize{10}{13}\selectfont
\fancyhead[L]{\small POSTHUMOUS PAPERS. PERTURBATIONS OF PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\GaussNewcommand{\VSevenPoint}{\mathord{.}\mkern5mu}
\GaussNewcommand{\VSevenFivePoints}{\VSevenPoint\VSevenPoint\VSevenPoint\VSevenPoint\VSevenPoint}
\pdfbookmark[2]{General Perturbations, First Calculation, [7]}{en-pallas-V-fragment7}
\begin{center}[7.]\end{center}
\par\noindent\hspace*{\parindent}[We shall now determine the perturbations of the inclination and the longitude of the line of nodes (the least laborious part). According to Article [1], we have
\SourceLeaf{520}
\[
\begin{aligned}
\frac{\mathrm{d}i}{n\,\mathrm{d}t}&=W\cos(v-\tilde\omega)\mathord{.}\cos(\tilde\omega-\Omega)-W\sin(v-\tilde\omega)\mathord{.}\sin(\tilde\omega-\Omega)\\
\frac{\sin i\,\mathrm{d}\Omega}{n\,\mathrm{d}t}&=W\sin(v-\tilde\omega)\mathord{.}\cos(\tilde\omega-\Omega)+W\cos(v-\tilde\omega)\mathord{.}\sin(\tilde\omega-\Omega).
\end{aligned}
\]
\par\noindent\hspace*{\parindent}Since \(\tilde\omega-\Omega\) is assumed constant, the quantities \(W\cos(v-\tilde\omega)\) and \(W\sin(v-\tilde\omega)\) are to be expanded in multiples of \(M\) and \(M'\). For this purpose, the corresponding values of these two quantities are to be calculated from the numerical values of \(W\) on the preceding page, giving two tables arranged in exactly the same way. From the numerical values in each horizontal row of these tables, a series in multiples of \(M\) is to be formed according to the instructions in Article [5]. These are the series numbered 3 in Article [5].
\par\noindent\hspace*{\parindent}To illustrate the procedure, let us calculate the coefficients of \(\cos(M'-M)\) in \(W\cos(v-\tilde\omega)\). According to the preceding page, the value of this coefficient in \(W\) for \(M\) resp.\ \(=0,\;30^0,\;60^0\) etc. is as follows:
\begin{center}
\begingroup\fontsize{8.5}{11}\selectfont\setlength{\tabcolsep}{3pt}

\endgroup
\end{center}
\noindent hence the corresponding coefficients of \(W\cos(v-\tilde\omega)\):
\begin{center}
\begingroup\fontsize{9}{12}\selectfont\setlength{\tabcolsep}{4pt}
%
\endgroup
\end{center}
\par\noindent\hspace*{\parindent}The interpolation calculation then takes the following form if we temporarily denote these coefficients by \(A_0,\;A_1,\;A_2\ldots A_{11}\) and otherwise use the notation of Articles [2]—[3]
\[
%
\]
\par\noindent\hspace*{\parindent}The coefficient of \(\cos(M'-M)\) in the expansion of \(W\cos(v-\tilde\omega)\), corresponding to the quantity \(\alpha_1\) in Article [5], is thus obtained as follows:
\SourceLeaf{521}
\[
\begin{aligned}
&-6''{,}699\\
&+10{,}680\cos M&&-4''{,}733\sin M\\
&-5{,}337\cos2M&&+3{,}656\sin2M\\
&+1{,}517\cos3M&&-0{,}279\sin3M\\
&-1{,}584\cos4M&&-1{,}481\sin4M\\
&-0{,}865\cos5M&&+0{,}261\sin5M\\
&+0{,}196\cos6M.
\end{aligned}
\]
\par\noindent The coefficient of \(\sin(M'-M)\) is obtained in the same way:
\[
\begin{aligned}
&+13''{,}541\\
&-16{,}187\cos M&&-1''{,}886\sin M\\
&+11{,}080\cos2M&&+3{,}829\sin2M\\
&+1{,}065\cos3M&&-7{,}255\sin3M\\
&-1{,}831\cos4M&&+1{,}502\sin4M\\
&+0{,}481\cos5M&&+1{,}153\sin5M\\
&+0{,}227\cos6M.
\end{aligned}
\]
\clearpage
\fontsize{9.5}{12}\selectfont
\setlength{\jot}{2pt}
\par\noindent\hspace*{\parindent}It would take us too far to give the values of all the coefficients here. We shall therefore give only the result obtained by multiplying out the series:
\[
W\cos(v-\tilde\omega)=\left\{
\right.
\]
\clearpage
\endgroup
\end{landscape}
\par\noindent\hspace*{\parindent}The remaining calculation was carried out as follows: If we take any argument from the preceding expressions for \(W\cos(v-\tilde\omega)\) and \(W\sin(v-\tilde\omega)\), selecting both the corresponding cosine and sine terms and for brevity temporarily denoting this argument by \(z\), so that \(z\) is necessarily of the form \(m'M'+mM\) (\(m'\) and \(m\) are positive or negative integers, including zero), then we have
\[
%
\]
\noindent where \(b,\;b',\;c,\;c'\) denote the numerical coefficients; this evidently yields the following
\[
\text{Term in }\frac{\mathrm{d}i}{n\,\mathrm{d}t}=p\cos(z-P)
\]
\noindent and the corresponding
\[
\text{Term in }\frac{\sin i\,\mathrm{d}\Omega}{n\,\mathrm{d}t}=p'\cos(z-P'),
\]
\noindent where we use
\[
\begin{aligned}
p\cos P&=b\cos(\tilde\omega-\Omega)-c\sin(\tilde\omega-\Omega)\\
p\sin P&=b'\cos(\tilde\omega-\Omega)-c'\sin(\tilde\omega-\Omega)\\
p'\cos P'&=c\cos(\tilde\omega-\Omega)+b\sin(\tilde\omega-\Omega)\\
p'\sin P'&=c'\cos(\tilde\omega-\Omega)+b'\sin(\tilde\omega-\Omega)
\end{aligned}
\]
\SourceLeaf{523}
\noindent as definitions; hence we obtain
\[
\begin{array}{rcl}
\text{the term in }i&=&\dfrac{p}{m'\dfrac{n'}{n}+m}\sin(z-P)\\[8pt]
\text{»\quad »\quad »\quad }\Omega&=&\dfrac{p'}{\left(m'\dfrac{n'}{n}+m\right)\sin i}\sin(z-P').
\end{array}
\]
\noindent To make it easier to calculate \(p,\;p',\;P,\;P'\), we may introduce the auxiliary quantities
\[
\begin{aligned}
q\cos Q&=b&\qquad q'\cos Q'&=b'\\
q\sin Q&=c& q'\sin Q'&=c'
\end{aligned}
\]
\noindent with which the relations
\[
\begin{aligned}
p\cos P&=q\cos(Q+\tilde\omega-\Omega)&\quad p'\cos P'&=q\sin(Q+\tilde\omega-\Omega)\\
p\sin P&=q'\cos(Q'+\tilde\omega-\Omega)&p'\sin P'&=q'\sin(Q'+\tilde\omega-\Omega)
\end{aligned}
\]
\noindent hold.
\par\noindent\hspace*{\parindent}The constant term in \(W\cos(v-\tilde\omega)\) and \(W\sin(v-\tilde\omega)\) gives the secular perturbations; here the quantities \(z,\;b',\;c',\;q',\;P,\;P'\) vanish and we obtain
\[
\begin{aligned}
p&=q\cos(Q+\tilde\omega-\Omega)\\
p'&=q\sin(Q+\tilde\omega-\Omega),
\end{aligned}
\]
\noindent as well as the annual increase
\[
\begin{aligned}
\text{of the inclination}&=pn\mathord{.}\,365{,}25\\
\text{of the longitude of the node}&=\frac{p'}{\sin i}n\mathord{.}\,365{,}25.
\end{aligned}
\]
\par\noindent\hspace*{\parindent}As an example we may give the calculation of the term depending on the argument \(5M'-2M\), which represents the great equation in the perturbations of Pallas; here we have \(\log\sin i=9{,}75453\) and \(\log\dfrac{n'}{n}=9{,}589\,684\):
\begingroup
\GaussNewcommand{\VSevenLogPoint}{\mathord{.}\mkern3mu}
\GaussNewcommand{\VSevenLogFive}{\VSevenLogPoint\VSevenLogPoint\VSevenLogPoint\VSevenLogPoint\VSevenLogPoint}
\begin{center}
\fontsize{9}{12}\selectfont
\setlength{\tabcolsep}{2pt}

\end{center}
\endgroup
\noindent which yields the corresponding perturbation term:
\SourceLeaf{524}
\[
\begin{aligned}
\text{in }i&=-105''{,}16\sin(5M'-2M-44^0\,15'\,31'')\\
\text{in }\Omega&=-73{,}14\sin(5M'-2M-214\;21\;9).
\end{aligned}
\]
\par\noindent\hspace*{\parindent}In this way we finally obtain the perturbations of the inclination and the longitude of the node, as follows:
\begingroup
\GaussNewcommand{\arraystretch}{1.15}
%
\end{center}
\endgroup

\clearpage
\begin{landscape}
\begingroup
\fontsize{10}{13}\selectfont
\fancyhead[L]{\small POSTHUMOUS PAPERS. PERTURBATIONS OF PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\pdfbookmark[2]{General perturbations, first calculation, [8]}{en-pallas-V-fragment8}
\begin{center}[8.]\end{center}
\par\noindent\hspace*{\parindent}[To determine the perturbations of the perihelion, the quantity \(\frac{\mathrm{d}\tilde\omega}{n\,\mathrm{d}t}-(1-\cos i)\frac{\mathrm{d}\Omega}{n\,\mathrm{d}t}\) was calculated from equation 5, Article [1]. After integrating this quantity, we can find the perturbations of the perihelion directly once those of the longitude of the node are known.
\par\noindent\hspace*{\parindent}Using the values of \(T\) and \(V\) given in the table on pp. 512--513, we found the expressions \(\frac{p}{e}\cos(v-\tilde\omega)\mathord{.}\,T\) and \(\frac{1}{e}\{2+e\cos(v-\tilde\omega)\}\sin(v-\tilde\omega)\mathord{.}\,V\). Their sum is then to be expanded in multiples of \(M\) by the method used in the preceding articles. The result of multiplying out is omitted to save space.
\par\noindent\hspace*{\parindent}The expression was integrated as follows. Let one of its terms be \(b\cos z+b'\sin z\), where \(z\), as in the preceding article, has the form \(m'M'+mM\). This term can then be rewritten in the form
\[
q\sin(z+Q),
\]
\noindent where
\[
\begin{aligned}
q\sin Q&=b\\
q\cos Q&=b'.
\end{aligned}
\]
\par\noindent\hspace*{\parindent}The corresponding perturbation term then becomes
\[
-\frac{q}{m'\frac{n'}{n}+m}\cos(z+Q).
\]
\par\noindent\hspace*{\parindent}For the constant term (\(m'=m=0\)), \(z\) and \(b'\) vanish, \(Q\) becomes \(90^0\), and the annual change in \(\tilde\omega-(1-\cos i)\Omega\) is accordingly
\[
bn\mathord{.}\,365{,}25.
\]
\par\noindent\hspace*{\parindent}The calculation of the large equation that depends on the argument \(5M'-2M\) again serves as an example.
\begingroup
\GaussNewcommand{\VEightPoint}{\mathord{.}\mkern5mu}
\GaussNewcommand{\VEightFive}{\VEightPoint\VEightPoint\VEightPoint\VEightPoint\VEightPoint}
\GaussNewcommand{\VEightComma}{\mathord{,}\mkern5mu}
\begin{center}

\end{center}
\endgroup
\par\noindent\hspace*{\parindent}The perturbations of the expression \(\tilde\omega-(1-\cos i)\Omega\) were thus found to be as follows.
\begingroup
\GaussNewcommand{\arraystretch}{1.15}
%
\end{center}
\endgroup
\clearpage
\endgroup
\end{landscape}

\clearpage
\begin{landscape}
\begingroup
\fontsize{10}{13}\selectfont
\fancyhead[L]{\small POSTHUMOUS PAPERS. PERTURBATIONS OF PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\pdfbookmark[2]{General perturbations, first calculation, [9]}{en-pallas-V-fragment9}
\begin{center}[9.]\end{center}
\par\noindent\hspace*{\parindent}[We now calculate the perturbations of the semiparameter \(p\). For this we need only carry out the integration \(\int Vn\,\mathrm{d}t\). By the same procedure as before, interpolation gives \(V\) as a series in multiples of \(M\) and \(M'\). The expansion is expressed in arcseconds.
\par\noindent\hspace*{\parindent}To obtain the perturbations of the logarithm of the semiparameter, the resulting expression must still be divided by \(206265\). For \textsc{Brigg}'s logarithm of the semiparameter in units of the 7th decimal place, we thus obtain
\[
\frac{\mathrm{d}\log p}{n\,\mathrm{d}t}=-\frac{10000000}{206265}\,2\lambda\mathord{.}\,V,
\]
\noindent where \(\lambda\) is the modulus of \textsc{Brigg}'s system of logarithms.
\par\noindent\hspace*{\parindent}The integration is carried out as above. We again give the example for the argument \(5M'-2M\).
\begingroup
\GaussNewcommand{\VNinePoint}{\mathord{.}\mkern5mu}
\GaussNewcommand{\VNineFive}{\VNinePoint\VNinePoint\VNinePoint\VNinePoint\VNinePoint}
\begin{center}

\end{center}
\endgroup
\par\noindent\hspace*{\parindent}This gives the following perturbations of the logarithm of the semiparameter, in units of the 7th decimal place.
\begingroup
\GaussNewcommand{\arraystretch}{1.15}
%
\end{center}
\endgroup
\par\noindent\hspace*{\parindent}The value of the semiparameter also gives the eccentricity once the semimajor axis is known, since \(p=a\cos\varphi^2\). We can already give the secular change in \(\varphi\), which is \(-11''{,}13\) annually and \(-0''{,}03047\) daily.]
\clearpage
\endgroup
\end{landscape}

\clearpage
\begin{landscape}
\begingroup
\fontsize{10}{13}\selectfont
\fancyhead[L]{\small POSTHUMOUS PAPERS. PERTURBATIONS OF PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\pdfbookmark[2]{General perturbations, first calculation, [10]}{en-pallas-V-fragment10}
\begin{center}[10.]\end{center}
\par\noindent\hspace*{\parindent}[To expand the perturbations of the semimajor axis, we calculate the expressions \(3ae\sin(v-\tilde\omega)\mathord{.}\,T\) and \(\frac{3aa\cos\varphi^2}{rr}\,V\) from the tables on pp. 512—513 and expand their sum in multiples of \(M\). Multiplying out gives the expression for \(\frac{\mathrm{d}\log\operatorname{hyp}n}{n\,\mathrm{d}t}\).
\par\noindent\SourceLeaf{529}\hspace*{\parindent}Then in units of the 7th decimal place we have
\[
\frac{\mathrm{d}\log a}{n\,\mathrm{d}t}=-\tfrac{2}{3}\lambda\frac{10000000}{206265}\frac{\mathrm{d}\log\operatorname{hyp}n}{n\,\mathrm{d}t}.
\]
\par\noindent\hspace*{\parindent}The integration proceeds as above. Here is an example.
\begingroup
\GaussNewcommand{\VTenPoint}{\mathord{.}\mkern5mu}
\GaussNewcommand{\VTenFive}{\VTenPoint\VTenPoint\VTenPoint\VTenPoint\VTenPoint}
\begin{center}

\end{center}
\endgroup
\par\noindent\hspace*{\parindent}The perturbations of the semimajor axis are thus as follows. The secular term vanishes, as do all other terms independent of the argument \(M\).
\begingroup
\GaussNewcommand{\arraystretch}{1.15}
%
\endgroup

\clearpage
\endgroup
\end{landscape}

\clearpage
\begin{landscape}
\begingroup
\fontsize{10}{13}\selectfont
\fancyhead[L]{\small POSTHUMOUS PAPERS. PERTURBATIONS OF PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\pdfbookmark[2]{General perturbations, first calculation, [11]}{en-pallas-V-fragment11}
\begin{center}[11.]\end{center}
\begingroup
\GaussNewcommand{\VElevenLongitude}{\mathord{\tikz[x=1ex,y=1ex,baseline=0.08ex,line width=.075ex,line cap=round,line join=round]{\draw (.30,1.05) .. controls (.24,.92) and (.02,.76) .. (.04,.62) .. controls (.07,.43) and (.52,.43) .. (.56,.62) .. controls (.58,.76) and (.37,.94) .. (.30,1.05);\draw (.30,.10)--(.30,.67);\draw (.04,.30)--(.56,.30);}}}
\par\noindent\hspace*{\parindent}[Since the mean longitude is defined by the relation
\[
\VElevenLongitude=\int n\,\mathrm{d}t+\varepsilon
\]
the perturbations of the epoch fall into two parts, the former arising from \(\int n\,\mathrm{d}t\) and the latter from \(\varepsilon\) itself. The former follows from the preceding article by integrating the perturbations of the logarithm of the mean motion
\[
\frac{\delta n}{n}=\delta\log\operatorname{hyp}n
\]
once more. For our example we take from the preceding article the coefficient for the argument \(5M'-2M\) in \(-\delta\log\operatorname{hyp}n\). It is marked there with \(*\). This gives:
\endgroup
\begingroup
\GaussNewcommand{\VElevenPoint}{\mathord{.}\mkern5mu}
\GaussNewcommand{\VElevenFive}{\VElevenPoint\VElevenPoint\VElevenPoint\VElevenPoint\VElevenPoint}
\begin{center}

\end{center}
\endgroup
\par\noindent\hspace*{\parindent}This gives the following perturbations of the first part of the epoch. The coefficients for the arguments \(5M'-2M\), \(8M'-3M\), \(10M'-4M\) were later recalculated with an improved divisor:
\begingroup
\GaussNewcommand{\arraystretch}{1.15}
%
\endgroup
\clearpage
\endgroup
\end{landscape}

\clearpage
\begin{landscape}
\begingroup
\fontsize{10}{13}\selectfont
\fancyhead[L]{\small POSTHUMOUS PAPERS. PERTURBATIONS OF PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\pdfbookmark[2]{General perturbations, first calculation, [12]}{en-pallas-V-fragment12}
\begin{center}[12.]\end{center}
\par\noindent\hspace*{\parindent}[Calculating the perturbations of the second part \(\varepsilon\) of the epoch requires integrating the expression \(2r\cos\varphi\mathord{.}\,T\). Once this expression has been obtained by interpolation, its integral gives the value of
\[
\begin{aligned}
&\varepsilon-(1-\cos i)\AscendingNode-(1-\cos\varphi)\{\tilde\omega-(1-\cos i)\AscendingNode\}\\
&\qquad=\varepsilon-(1-\cos\varphi)\tilde\omega-\cos\varphi(1-\cos i)\AscendingNode.
\end{aligned}
\]
\par\noindent The integration for our example:
\begingroup
\GaussNewcommand{\VTwelvePoint}{\mathord{.}\mkern5mu}
\GaussNewcommand{\VTwelveFive}{\VTwelvePoint\VTwelvePoint\VTwelvePoint\VTwelvePoint\VTwelvePoint}
\begin{center}

\end{center}
\endgroup
\par\noindent\hspace*{\parindent}The total perturbations are as follows:
\[
\delta\varepsilon-(1-\cos i)\delta\AscendingNode-(1-\cos\varphi)\{\delta\tilde\omega-(1-\cos i)\delta\AscendingNode\}=
\]
\begingroup
\GaussNewcommand{\arraystretch}{1.15}
%
\end{center}
\endgroup
from which expression we obtain \(\delta\varepsilon\) by adding \((1-\cos\varphi)\delta\tilde\omega\) and \(\cos\varphi(1-\cos i)\delta\AscendingNode\). The secular part of \(\delta\varepsilon\) can be set aside if \(n\) is changed accordingly.]
\clearpage
\endgroup
\end{landscape}

\clearpage
\begin{landscape}
\begingroup
\fontsize{10}{13}\selectfont
\fancyhead[L]{\small POSTHUMOUS PAPERS. PERTURBATIONS OF PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\pdfbookmark[2]{General perturbations, first calculation, [13]}{en-pallas-V-fragment13}
\begin{center}[13.]\end{center}
\par\noindent\hspace*{\parindent}[The task now is to determine the mean elements that, combined with the perturbations calculated above, represent the motion of Pallas. To obtain them, we use \SourceLeaf{533}the results derived on pp. 483---488 with the aid of the special perturbations to find the elements of Pallas for the seven observed oppositions. We then reverse the signs of the perturbations calculated according to the preceding articles and apply them to those elements.
\par\noindent\hspace*{\parindent}The perturbation values given on p. 486, together with the normal elements applicable there, give the following osculating elements for the seven oppositions:
\begingroup
\small\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.18}
\begin{center}
\begin{tabular}{c|r|r|r|r|r|r}
Opposition&\(n\)&\(\varepsilon\)&\(\varphi\)&\(\tilde\omega\)&\(i\)&\(\AscendingNode\)\\
I&\(770''{,}7240\)&\(254^0\,56'\,42''{,}87\)&\(14^0\,12'\,42''{,}7\)&\(121^0\;7'\,54''{,}2\)&\(34^0\,37'\,44''{,}3\)&\(172^0\,28'\,21''{,}3\)\\
II&\(3919\)&\(57\;17{,}42\)&\(11\;28{,}5\)&\(6\;38{,}8\)&\(33{,}1\)&\(38{,}8\)\\
III&\(1365\)&\(56\;33{,}37\)&\(10\;53{,}9\)&\(3\;18{,}2\)&\(9{,}7\)&\(21{,}7\)\\
IV&\(4995\)&\(56\;39{,}18\)&\(10\;5{,}4\)&\(0\;54{,}1\)&\(22{,}5\)&\(8{,}4\)\\
V&\(1737\)&\(59\;5{,}71\)&\(8\;5{,}7\)&\(120\;59\;34{,}5\)&\(28{,}0\)&\(27\;37{,}3\)\\
VI&\(768{,}2675\)&\(56\;48{,}96\)&\(1\;31{,}9\)&\(45\;48{,}4\)&\(36\;36{,}9\)&\(27\;34{,}8\)\\
VII&\(8375\)&\(53\;38{,}45\)&\(13\;58\;52{,}2\)&\(48\;30{,}7\)&\(35\;12{,}2\)&\(25\;37{,}0\)
\end{tabular}
\end{center}
\endgroup
\par\noindent\hspace*{\parindent}Only the derivation of the semimajor axis and the eccentricity is given here as an example.
\par\noindent\hspace*{\parindent}Using the following values of the mean anomalies for the seven oppositions:
\begingroup
\small\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.18}
\begin{center}
\begin{tabular}{@{}lrrrrrrr@{}}
\(M'\)&\(177^0\;3'\,19''\)&\(212^0\,33'\;2''\)&\(250^0\,28'\,46''\)&\(293^0\,45'\,48''\)&\(331^0\;5'\,39''\)&\(6^0\,13'\,25''\)&\(49^0\,11'\,33''\)\\
\(M\)&\(139\;19\;46\)&\(230\;47\;3\)&\(328\;28\;13\)&\(80\;2\;26\)&\(176\;13\;39\)&\(266\;44\;47\)&\(17\;27\;34\)
\end{tabular}
\end{center}
\endgroup
\par\noindent we obtain the following perturbations of the logarithms of the semimajor axis from the numerical values in Article [10]:
\[
-5648\quad-4381\quad-3424\quad-4729\quad-3516\quad+3776\quad+1683.
\]
\par\noindent The elements above now give
\[
\log a\quad 0{,}442\,0718\quad0{,}442\,1966\quad0{,}442\,2926\quad0{,}442\,1562\quad0{,}442\,2786\quad0{,}442\,9961\quad0{,}442\,7813
\]
\par\noindent and hence the mean value of the semimajor axis:
\[
0{,}442\,6366\quad0{,}442\,6347\quad0{,}442\,6350\quad0{,}442\,6291\quad0{,}442\,6302\quad0{,}442\,6185\quad0{,}442\,6130
\]
\par\noindent giving the mean
\[
\log a=0{,}442\,6282
\]
\par\noindent and
\[
n=769''{,}2443.
\]
\par\noindent\hspace*{\parindent}For the logarithm of the semiparameter we obtain the perturbations:
\[
-10935\quad-8902\quad-7593\quad-8433\quad-5895\quad+5550\quad+5160.
\]
\par\noindent The elements above give \(p=a\cos\varphi^2\):
\[
\log p\quad0{,}415\,0729\quad0{,}415\,2768\quad0{,}415\,4097\quad0{,}415\,3249\quad0{,}415\,5744\quad0{,}416\,7077\quad0{,}416\,6607
\]
\par\noindent from which the mean value of \(\log p\) follows:
\[
0{,}416\,1664\quad0{,}416\,1670\quad0{,}416\,1690\quad0{,}416\,1682\quad0{,}416\,1639\quad0{,}416\,1527\quad0{,}416\,1447
\]
\par\noindent giving the mean
\[
\log p=0{,}416\,1617.
\]
\SourceLeaf{534}
\par\noindent To determine the eccentricity, we obtain from the values found for \(a\) and \(p\):
\begingroup
\small\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.18}
\begin{center}
\begin{tabular}{@{}lrrrrrrr@{}}
\(\log\cos\varphi^2\)&\(9{,}973\,5298\)&\(9{,}973\,5323\)&\(9{,}973\,5340\)&\(9{,}973\,5391\)&\(9{,}973\,5337\)&\(9{,}973\,5342\)&\(9{,}973\,5317\)\\
\(\varphi=\)&\(14^0\,4'\,24''{,}5\)&\(22''{,}2\)&\(20''{,}6\)&\(15''{,}7\)&\(20''{,}8\)&\(20''{,}4\)&\(22''{,}7\)
\end{tabular}
\end{center}
\endgroup
\par\noindent the mean is:
\[
\varphi\;(1803)=14^0\,4'\,21''{,}0.
\]
\par\noindent The annual decrease in \(\varphi\) is \(11''{,}13\). Thus for the year 1810 we obtain:
\[
\varphi=14^0\,3'\,3''{,}1.]
\]
\begin{center}\rule{.24\linewidth}{.4pt}\end{center}
\clearpage
\endgroup
\end{landscape}

\clearpage
\begin{landscape}
\begingroup
\fontsize{10}{13}\selectfont
\fancyhead[L]{\small POSTHUMOUS PAPERS. PERTURBATIONS OF PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\SourceLeaf{535}
\pdfbookmark[1]{Posthumous papers VI. General perturbations of Pallas by Jupiter. Second calculation.}{en-pallas-VI-title}
\begin{center}
{\Large POSTHUMOUS PAPERS.}\par\bigskip
{\large [VI. GENERAL PERTURBATIONS\\OF PALLAS BY JUPITER.\\SECOND CALCULATION.]}\par\bigskip
[1.]
\end{center}
\par\noindent\hspace*{\parindent}[On the basis of the results of the preceding calculation, the whole calculation is now to be repeated with greater accuracy. For the argument \(M-M'\) the circumference is to be divided into 48 parts as before, and for the argument \(M\) it is now to be divided into 24 parts. This will correspond to taking into account the 11th powers of the eccentricities (and the square of the mutual inclination). The set of elements used is given below, referred to the beginning of the year 1810,
\begingroup
\small\setlength{\tabcolsep}{8pt}\GaussNewcommand{\arraystretch}{1.2}
\begin{center}
\begin{tabular}{@{}lcc@{}}
&\multicolumn{2}{c}{Elements 1810, Göttingen meridian:}\\
&Pallas&Jupiter\\
Mean sidereal daily motion\enspace .\,.\,.\,.\,.&\(769''{,}16512\)&\(299''{,}12817\)\\
\hspace*{2em}---\hfill tropical\enspace .\,.&\(769{,}30229\)&\(299{,}26534\)\\
Perihelion\enspace .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.&\(121^0\;8'\,54''{,}50\)&\(11^0\,17'\;5''{,}39\)\\
Eccentricity angle\enspace .\,.\,.\,.\,.\,.\,.\,.\,.&\(14\;3\;2{,}70\)&\(2\;45\;42{,}53\)\\
Log. semimajor axis\enspace .\,.\,.\,.\,.\,.\,.\,.\,.&\(0{,}442\,6423\)&\(0{,}716\,2305\)\\
Ascending node\enspace .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.&\(172^0\,31'\,51''{,}18\)&\(98^0\,30'\,42''{,}62\)\\
Inclination\enspace .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.&\(34\;36\;13{,}97\)&\(1\;18\;49{,}28.\)
\end{tabular}
\end{center}
\endgroup
\par\noindent For the relative orientation of the orbits, the formulas in 1 on p. 489 give the following:
\begin{center}
Mutual inclination of the two orbits \(34^0\,15'\,45''{,}30.\)
\end{center}
\noindent Ascending node of the {\mdseries\GaussWasy{88}} orbit on Pallas's orbit,\par\nobreak
\noindent\hfill measured along Jupiter's orbit, \(\AscendingNode'+N=354^0\,22'\,53''{,}32\)\par\nobreak
\noindent\hfill measured along Pallas's orbit, \(\AscendingNode+\Delta=354\;46\;28{,}25.\)
\par\noindent\hspace*{\parindent}The successive calculation of \(r,v;\ r',w';\ \beta',v';\ \xi,\eta,\zeta;\ T,V,W\) by formulas 2 and 3 on pp. 489---490 for 48 values of the argument \(M-M'\) and 24 values of the argument \(M\), hence for 1152 values in all, gave the quantities \(T,V,W\) in the following table. Jupiter's mass was set equal to \(\dfrac{1}{1067{,}09}\).
\par\noindent{\small VII.\hfill 67}
\par
\begingroup
\fontsize{8.5}{10.5}\selectfont
\fancyhead[L]{\small POSTHUMOUS PAPERS. PERTURBATIONS OF PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\SourceLeaf{536}
\begin{center}\(T\)\end{center}
\setlength{\tabcolsep}{2pt}
\GaussNewcommand{\arraystretch}{1.08}

\clearpage
\endgroup
\clearpage
\begingroup
\fontsize{8.5}{10.5}\selectfont
\fancyhead[L]{\small POSTHUMOUS PAPERS. PERTURBATIONS OF PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\SourceLeaf{537}
\begin{center}\(T\)\end{center}
\setlength{\tabcolsep}{2pt}
\GaussNewcommand{\arraystretch}{1.08}
%
\begin{flushright}\small 67*\end{flushright}
\clearpage
\endgroup
\clearpage
\begingroup
\fontsize{8.5}{10.5}\selectfont
\fancyhead[L]{\small POSTHUMOUS PAPERS. PERTURBATIONS OF PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\SourceLeaf{538}
\begin{center}\(V\)\end{center}
\setlength{\tabcolsep}{2pt}
\GaussNewcommand{\arraystretch}{1.08}
%
\clearpage
\endgroup
\clearpage
\begingroup
\fontsize{8.5}{10.5}\selectfont
\fancyhead[L]{\small POSTHUMOUS PAPERS. PERTURBATIONS OF PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\SourceLeaf{539}
\begin{center}\(V\)\end{center}
\setlength{\tabcolsep}{2pt}
\GaussNewcommand{\arraystretch}{1.08}
%
\clearpage
\endgroup
\clearpage
\begingroup
\fontsize{8.5}{10.5}\selectfont
\fancyhead[L]{\small POSTHUMOUS PAPERS. PERTURBATIONS OF PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\SourceLeaf{540}
\begin{center}\(W\)\end{center}
\setlength{\tabcolsep}{2pt}
\GaussNewcommand{\arraystretch}{1.08}
%
\clearpage
\endgroup
\clearpage
\begingroup
\fontsize{8.5}{10.5}\selectfont
\fancyhead[L]{\small POSTHUMOUS PAPERS. PERTURBATIONS OF PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\SourceLeaf{541}
\begin{center}\(W\)\end{center}
\setlength{\tabcolsep}{2pt}
\GaussNewcommand{\arraystretch}{1.08}
%
\clearpage
\endgroup
\clearpage
\begingroup
\fontsize{8.5}{10.5}\selectfont
\fancyhead[L]{\small POSTHUMOUS PAPERS. PERTURBATIONS OF PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\SourceLeaf{542}
As in the first calculation, each column is first expanded in multiples of \(M'-M\). The following table gives the result of this interpolation:

\begin{center}\(T\)\end{center}
\setlength{\tabcolsep}{2pt}
\GaussNewcommand{\arraystretch}{1.08}
%
\clearpage
\endgroup
\clearpage
\begingroup
\fontsize{8.5}{10.5}\selectfont
\fancyhead[L]{\small POSTHUMOUS PAPERS. PERTURBATIONS OF PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\SourceLeaf{543}
\begin{center}\(T\)\end{center}
\setlength{\tabcolsep}{2pt}
\GaussNewcommand{\arraystretch}{1.08}
%
\noindent VII.\hfill 68\par
\clearpage
\endgroup
\clearpage
\begingroup
\fontsize{8.5}{10.5}\selectfont
\fancyhead[L]{\small POSTHUMOUS PAPERS. PERTURBATIONS OF PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\SourceLeaf{544}
\begin{center}\(V\)\end{center}
\setlength{\tabcolsep}{2pt}
\GaussNewcommand{\arraystretch}{1.08}
%
\clearpage
\endgroup
\clearpage
\begingroup
\fontsize{8.5}{10.5}\selectfont
\fancyhead[L]{\small POSTHUMOUS PAPERS. PERTURBATIONS OF PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\SourceLeaf{545}
\begin{center}\(V\)\end{center}
\setlength{\tabcolsep}{2pt}
\GaussNewcommand{\arraystretch}{1.08}
%
\noindent\hfill68\textsuperscript{*}\par
\clearpage
\endgroup
\clearpage
\begingroup
\fontsize{8.5}{10.5}\selectfont
\fancyhead[L]{\small POSTHUMOUS PAPERS. PERTURBATIONS OF PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\SourceLeaf{546}
\begin{center}\(W\)\end{center}
\setlength{\tabcolsep}{2pt}
\GaussNewcommand{\arraystretch}{1.08}
%
\clearpage
\endgroup
\clearpage
\begingroup
\fontsize{8.5}{10.5}\selectfont
\fancyhead[L]{\small POSTHUMOUS PAPERS. PERTURBATIONS OF PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\SourceLeaf{547}
\begin{center}\(W\)\end{center}
\setlength{\tabcolsep}{2pt}
\GaussNewcommand{\arraystretch}{1.08}
%
\clearpage
\endgroup
\endgroup
\end{landscape}
\clearpage
\begingroup
\fontsize{10}{13}\selectfont
\fancyhead[L]{\small POSTHUMOUS PAPERS. PERTURBATIONS OF PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\SourceLeaf{548}
\par\noindent\hspace*{\parindent}The perturbations themselves were determined using slightly modified forms of formulas 4---7 (p. 490) of the first calculation. The forms below follow readily from the originals:
\[
\frac{\mathrm{d}i}{n\,\mathrm{d}t}=W\cos(v-\AscendingNode)
\]
\[
\begin{aligned}
(1-\cos i)\frac{\mathrm{d}\AscendingNode}{n\,\mathrm{d}t}
&=\frac{1-\cos i}{\sin i}W\sin(v-\AscendingNode)\\
&=\operatorname{tang}\tfrac12 i\mathbin{.}W\sin(v-\AscendingNode)
\end{aligned}
\]
\[
\begin{aligned}
\frac{\mathrm{d}\tilde\omega}{n\,\mathrm{d}t}
&=(1-\cos i)\frac{\mathrm{d}\AscendingNode}{n\,\mathrm{d}t}
+\frac{a\cos\varphi^2}{\sin\varphi}\cos(v-\tilde\omega)\mathbin{.}T\\
&\qquad-\frac{\sin(v-\tilde\omega)}{\sin\varphi}\left(1+\frac{p}{r}\right)V
\end{aligned}
\]
\[
\begin{aligned}
\frac{\mathrm{d}\varphi}{n\,\mathrm{d}t}
&=-b\sin(v-\tilde\omega)\mathbin{.}T-\frac{b}{r}(\cos v+\cos E)\mathbin{.}V,\\
&\qquad b=a\cos\varphi
\end{aligned}
\]
\[
\frac{\mathrm{d}\log\mathrm{hyp}\,n}{n\,\mathrm{d}t}
=3ae\sin(v-\tilde\omega)\mathbin{.}T+\frac{3bb}{rr}V
\]
\[
\begin{aligned}
\frac{\mathrm{d}\varepsilon}{n\,\mathrm{d}t}
&=(1-\cos i)\frac{\mathrm{d}\AscendingNode}{n\,\mathrm{d}t}\\
&\qquad+\bigl(2r\cos\varphi+p\operatorname{tang}\tfrac12\varphi\mathbin{.}\cos(v-\tilde\omega)\bigr)T\\
&\qquad-\operatorname{tang}\tfrac12\varphi\mathbin{.}\sin(v-\tilde\omega)\mathbin{.}\left(1+\frac{p}{r}\right)V.\biggr]
\end{aligned}
\]
\clearpage
\endgroup

\begin{landscape}
\begingroup
\fontsize{10}{13}\selectfont
\fancyhead[L]{\small POSTHUMOUS PAPERS. PERTURBATIONS OF PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\par\medskip
\pdfbookmark[2]{Posthumous papers VI [2]}{en-pallas-VI-fragment2}
\begin{center}[2.]\end{center}
\par\noindent\hspace*{\parindent}[To calculate the perturbations of the inclination and the longitude of the ascending node, the preceding formulas first gave expressions for \(\dfrac{\mathrm{d}i}{n\,\mathrm{d}t}\) and \((1-\cos i)\dfrac{\mathrm{d}\AscendingNode}{n\,\mathrm{d}t}\), entirely analogous to those in the table on pp. 536---541 for \(T,V,W\). Carrying out the interpolation with respect to the argument \(M\) as well gives these expressions in integrable form.
\par\noindent\hspace*{\parindent}The integration is performed in the same way as on p. 519. It gives, for example, for the term with the argument \(5M'-2M\):
\par
\begingroup\small
\noindent\begin{minipage}[t]{.49\textwidth}
\centering in the longitude of the node\par\smallskip
\begin{tabular}{@{}lr@{}}
\(b\)\enspace .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.&\(9{,}76072_n\)\\
\(b'\)\enspace .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.&\(9{,}45849_n\)\\
\multicolumn{2}{r}{\(Q=243^0\,29'\,54''\)}\\
\(\sin Q\)\enspace .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.&\(9{,}95178_n\)\\
\(q\)\enspace .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.&\(9{,}80894\)\\
\(2-5\dfrac{n'}{n}\)\enspace .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.&\(8{,}74430\)\\
\hline
&\(1{,}06464\)\\
\(\mathrm{C.}\log(1-\cos i)\)\enspace .\,.\,.\,.\,.\,.\,.\,.&\(0{,}75227\)\\
\hline
&\(1{,}81691\)
\end{tabular}
\par\smallskip\raggedright hence the perturbation term:
\[
+65\overset{\prime\prime}{,}60\cos(5M'-2M+243^0\,29'\,54'')
\]
\end{minipage}\hfill
\begin{minipage}[t]{.49\textwidth}
\centering in the inclination\par\smallskip
\begin{tabular}{@{}lr@{}}
\(b\)\enspace .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.&\(0{,}61909\)\\
\(b'\)\enspace .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.&\(0{,}61784\)\\
\multicolumn{2}{r}{\(Q=45^0\,4'\,58''\)}\\
\(\sin Q\)\enspace .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.&\(9{,}85011\)\\
\(q\)\enspace .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.&\(0{,}76898\)\\
\(2-5\dfrac{n'}{n}\)\enspace .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.&\(8{,}74430\)\\
\hline
&\(2{,}02468\)
\end{tabular}
\par\smallskip\raggedright hence the perturbation term:
\[
+105\overset{\prime\prime}{,}85\cos(5M'-2M+45^0\,4'\,58'').
\]
\end{minipage}\par
\endgroup
\par\noindent\hspace*{\parindent}The resulting expressions for the perturbation terms can be put into a somewhat more convenient form by replacing the mean anomalies \(M'\) and \(M\) with the mean longitudes \(\text{\mdseries\GaussWasy{88}}=M'+\tilde\omega'\) and \(\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}=M+\tilde\omega\), and converting the cosine terms into sine terms in such a way that all coefficients have a positive sign. Thus we set (\(m'\) and \(m\) are integers):
\[
\begin{aligned}
\cos(m'M'-mM+Q)&=+\sin(m'\text{\mdseries\GaussWasy{88}}-m\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}+Q-m'\tilde\omega'+m\tilde\omega+90^0)\\
\text{or}&=-\sin(m'\text{\mdseries\GaussWasy{88}}-m\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}+Q-m'\tilde\omega'+m\tilde\omega-90^0),
\end{aligned}
\]
\noindent according as the coefficient obtained in the integration is positive or negative.
\clearpage
\endgroup
\end{landscape}
\begingroup
\fancyhead[L]{\small POSTHUMOUS PAPERS. PERTURBATIONS OF PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\SourceLeaf{549}
\par\noindent\hspace*{\parindent}This gives the following result for the perturbations of the ascending node:
\begingroup\small
\end{center}
\par\noindent\hspace*{\parindent}The perturbations of the inclination are as follows:
\begingroup\small
%
\end{center}
\clearpage
\endgroup

\begin{landscape}
\begingroup
\fontsize{10}{13}\selectfont
\fancyhead[L]{\small POSTHUMOUS PAPERS. PERTURBATIONS OF PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\par\medskip
\pdfbookmark[2]{Posthumous papers VI [3]}{en-pallas-VI-fragment3}
\begin{center}[3.]\end{center}
\par\noindent\hspace*{\parindent}[For the perihelion perturbations, we use \(T\) and \(V\) (pp. 536---539) to calculate the quantities \(\dfrac{a\cos\varphi^2}{\sin\varphi}\cos(v-\tilde\omega)\mathbin{.}T\) and \(\dfrac{\sin(v-\tilde\omega)}{\sin\varphi}\left(1+\dfrac{p}{r}\right)V\), which give the expression \(\dfrac{\mathrm{d}\tilde\omega}{n\,\mathrm{d}t}-(1-\cos i)\dfrac{\mathrm{d}\AscendingNode}{n\,\mathrm{d}t}\). We then expand this expression in multiples of \(M\), again using interpolation, multiply out the products, and add to the result the expression found in the preceding article for \((1-\cos i)\dfrac{\mathrm{d}\AscendingNode}{n\,\mathrm{d}t}\). This gives \(\dfrac{\mathrm{d}\tilde\omega}{n\,\mathrm{d}t}\) in integrable form.
\par\noindent\hspace*{\parindent}The integration for the term with the argument \(5M'-2M\) is as follows:
\par
\begingroup\small
\noindent\begin{minipage}[c]{.43\textwidth}
\begin{tabular}{@{}lr@{}}
\(b\)\enspace .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.&\(1{,}22458\)\\
\(b'\)\enspace .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.&\(1{,}50689\)\\
\multicolumn{2}{r}{\(Q=27^0\,33'\,56''\)}\\
\(\cos Q\)\enspace .\,.\,.\,.\,.\,.\,.\,.\,.&\(9{,}94767\)\\
\(q\)\enspace .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.&\(1{,}55922\)\\
\(2-5\dfrac{n'}{n}\)\enspace .\,.\,.\,.\,.\,.\,.&\(8{,}74430\)\\
\hline
&\(2{,}81492\)
\end{tabular}
\end{minipage}\hfill
\begin{minipage}[c]{.55\textwidth}
hence the perturbation term:
\[
+653\overset{\prime\prime}{,}01\cos(5M'-2M+27^0\,33'\,56'').
\]
\end{minipage}\par
\endgroup
\noindent VII.\hfill 69\par
\clearpage
\endgroup
\end{landscape}
\begingroup
\fancyhead[L]{\small POSTHUMOUS PAPERS. PERTURBATIONS OF PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\SourceLeaf{552}
\par\noindent\hspace*{\parindent}We obtain the following result if, as in the preceding article, we introduce the mean longitudes in place of the mean anomalies:
\begingroup\small

\par\noindent\hfill 69*
\clearpage
\endgroup

\begin{landscape}
\begingroup
\fontsize{10}{13}\selectfont
\fancyhead[L]{\small POSTHUMOUS PAPERS. PERTURBATIONS OF PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\SourceLeaf{554}
\par\medskip
\pdfbookmark[2]{Posthumous papers VI [4]}{en-pallas-VI-fragment4}
\begin{center}[4.]\end{center}
\par\noindent\hspace*{\parindent}[For the perturbations of the eccentricity, we use the formulas on p. 542 in exactly the same way. After interpolating for the argument \(M\) and multiplying out, we obtain \(\dfrac{\mathrm{d}\varphi}{u\mathbin{.}\mathrm{d}t}\) in integrable form.
\par\noindent\hspace*{\parindent}For our example we have:
\par
\begingroup\small
\noindent\begin{minipage}[c]{.43\textwidth}

\end{minipage}\hfill
\begin{minipage}[c]{.55\textwidth}
hence the perturbation term:
\[
+213\overset{\prime\prime}{,}24\cos(5M'-2M+118^0\,30'\,12'').
\]
\end{minipage}\par
\endgroup
\clearpage
\endgroup
\end{landscape}
\begingroup
\fancyhead[L]{\small POSTHUMOUS PAPERS. PERTURBATIONS OF PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\par\noindent\hspace*{\parindent}The result is as follows:
\begingroup\small
%
\clearpage
\endgroup

\begin{landscape}
\begingroup
\fontsize{10}{13}\selectfont
\fancyhead[L]{\small POSTHUMOUS PAPERS. PERTURBATIONS OF PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\par\medskip
\pdfbookmark[2]{Posthumous papers VI [5]}{en-pallas-VI-fragment5}
\begin{center}[5.]\end{center}
\par\noindent\hspace*{\parindent}[We obtain the perturbations of the semimajor axis in exactly the same way as in the first calculation. Our example works out as follows if we set the constant \(=-\tfrac{2}{8}\lambda\dfrac{10000000}{206265}\), that is, if we choose the 7th\ decimal place as the unit:
\SourceLeaf{556}
\par
\begingroup\small
\noindent\begin{minipage}[c]{.43\textwidth}
\begin{tabular}{@{}lr@{}}
\(b\)\enspace .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.&\(0{,}95337\)\\
\(b'\)\enspace .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.&\(0{,}52101\)\\
\multicolumn{2}{r}{\(Q=69^0\,43'\,11''\)}\\
\(\sin Q\)\enspace .\,.\,.\,.\,.\,.\,.\,.\,.&\(9{,}97221\)\\
\(q\)\enspace .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.&\(0{,}98116\)\\
\(2-5\dfrac{n'}{n}\)\enspace .\,.\,.\,.\,.\,.&\(8{,}74430\)\\
\hline
\(*\)\enspace .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.&\(2{,}23686\)\\
constant\enspace .\,.\,.\,.\,.\,.\,.&\(1{,}14727_n\)\\
\hline
&\(3{,}38413_n\)
\end{tabular}
\end{minipage}\hfill
\begin{minipage}[c]{.55\textwidth}
hence the perturbation term
\[
-2422\cos(5M'-2M+69^0\,43'\,11'').
\]
\end{minipage}\par
\endgroup
\par\noindent\hspace*{\parindent}The complete result is given together with the perturbations of the first part of the epoch in the following note, since the arguments there are the same. In every case the sine of the corresponding argument is to be taken, so that, for\ example, the perturbation term just calculated reads:
\[
+2422\sin(5\text{\mdseries\GaussWasy{88}}-2\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}+165^0\,35'\,33'').]
\]
\clearpage
\endgroup
\end{landscape}

\begin{landscape}
\begingroup
\fontsize{10}{13}\selectfont
\fancyhead[L]{\small POSTHUMOUS PAPERS. PERTURBATIONS OF PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\par\medskip
\pdfbookmark[2]{Posthumous papers VI [6]}{en-pallas-VI-fragment6}
\begin{center}[6.]\end{center}
\par\noindent\hspace*{\parindent}[Here too the mean longitude is defined by the relation
\[
\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}=\int n\,\mathrm{d}t+\varepsilon
\]
and the first part \(\int\delta n\,\mathrm{d}t\) of the perturbations of the epoch is obtained as follows, continuing the preceding article.
\par
\begingroup\small
\noindent\begin{minipage}[c]{.43\textwidth}
\begin{tabular}{@{}lr@{}}
\(*\)\enspace .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.&\(2{,}23686\)\\
\(2-5\dfrac{n'}{n}\)\enspace .\,.\,.\,.\,.\,.&\(8{,}74430\)\\
\hline
&\(3{,}49256\)
\end{tabular}
\end{minipage}\hfill
\begin{minipage}[c]{.55\textwidth}
hence the perturbation term
\[
+3108\overset{\prime\prime}{,}57\sin(5M'-2M+69^0\,43'\,11'').
\]
\end{minipage}\par
\endgroup
\par\noindent\hspace*{\parindent}This gives the values in the following table for these perturbations. The coefficients under the heading \(\delta\int n\,\mathrm{d}t\) are to be multiplied by the cosines of the corresponding arguments. The term above thus becomes \(-3108\overset{\prime\prime}{,}57\cos(5\text{\mdseries\GaussWasy{88}}-2\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}+165^0\,35'\,33'')\).
\begingroup\small

\endgroup
\clearpage
\endgroup
\end{landscape}

\begin{landscape}
\begingroup
\fontsize{10}{13}\selectfont
\fancyhead[L]{\small POSTHUMOUS PAPERS. PERTURBATIONS OF PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\par\medskip
\pdfbookmark[2]{Posthumous papers VI [7]}{en-pallas-VI-fragment7}
\begin{center}[7.]\end{center}
\par\noindent\hspace*{\parindent}[To calculate the perturbations of the second part \(\varepsilon\) of the epoch, one must evaluate the expressions multiplied by \(T\) and \(V\) in the formula for \(\dfrac{\mathrm{d}\varepsilon}{n\,\mathrm{d}t}\) (page 542). It may be noted that the factor of \(V\) equals the corresponding factor of \(V\) in the perturbations of the perihelion, multiplied by \(\sin\varphi\mathbin{.}\operatorname{tang}\tfrac12\varphi\). After interpolation and carrying out the multiplications, we obtain the quantity \(\dfrac{\mathrm{d}\varepsilon}{n\,\mathrm{d}t}-(1-\cos i)\dfrac{\mathrm{d}\AscendingNode}{n\,\mathrm{d}t}\), and hence \(\dfrac{\mathrm{d}\varepsilon}{n\,\mathrm{d}t}\mathpunct{\cdot}\)
\par\noindent\hspace*{\parindent}Our example yields:
\par
\begingroup\small
\noindent\begin{minipage}[c]{.43\textwidth}

\end{minipage}\hfill
\begin{minipage}[c]{.55\textwidth}
hence the perturbation term
\[
+242\overset{\prime\prime}{,}52\cos(5M'-2M+157^0\,22'\,30'').
\]
\end{minipage}\par
\endgroup
\clearpage
\endgroup
\end{landscape}
\begingroup
\fancyhead[L]{\small POSTHUMOUS PAPERS. PERTURBATIONS OF PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\par\noindent\hspace*{\parindent}The result is as follows:
\SourceLeaf{559}
\begingroup\small
%
\endgroup
\clearpage
\endgroup

\begingroup
\fancyhead[L]{\small POSTHUMOUS PAPERS. PERTURBATIONS OF PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\par\medskip
\pdfbookmark[2]{Posthumous papers VI [8]}{en-pallas-VI-fragment8}
\begin{center}[8.]\end{center}
\par\noindent\hspace*{\parindent}[It is easy to see that the two parts of the perturbations of the epoch can be combined by setting
\[
a\sin(\psi+A)+a'\sin(\psi+A')=b\sin(\psi+B),
\]
where \(b\), \(B\) are to be determined from the relations
\[
\begin{aligned}
a+a'\cos(A'-A)&=b\cos(B-A)\\
a'\sin(A'-A)&=b\sin(B-A)
\end{aligned}
\]
The result was:
\par
\SourceLeaf{561}
\begingroup\small

\endgroup
\clearpage
\endgroup

\begin{landscape}
\begingroup
\fontsize{10}{13}\selectfont
\fancyhead[L]{\small POSTHUMOUS PAPERS. PERTURBATIONS OF PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\par\medskip
\SourceLeaf{563}
\pdfbookmark[2]{Posthumous papers VI [9]}{en-pallas-VI-fragment9}
\begin{center}[9.]\end{center}
\makeatletter
\providecommand{\VInineHistoricalNote}[1]{\begingroup
\GaussNewcommand{\thefootnote}{*)}
\long\def\@makefntext##1{\noindent [*)\ ##1}
\footnote{#1}\endgroup}
\makeatother
\par\noindent\hspace*{\parindent}[As already noted in Article 19 of the Exposition, Pallas provides a case in which the mean motions \(n\) and \(n'\) are in a rational ratio. The mean motions of Pallas and Jupiter are in the exact ratio \(18:7\), which is always exactly restored\VInineHistoricalNote{See \textsc{Gauss} to \textsc{Bessel}, 5 May 1812, p. 421 of this volume, and Göttingische gelehrte Anzeigen for 25 April 1812, vol. VI, p. 349.]}. Here the terms depending on the argument \(18\text{\mdseries\GaussWasy{88}}-7\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}\) are to be given in secular form for practical calculation. The next article will treat the exact integration by which their periodic form is recovered.
\par\noindent\hspace*{\parindent}From the numerical values of \(T,V,W\) above, after interpolation as in Articles 2—7, we obtain the terms depending on that argument
\[
\begin{aligned}
\text{in }\frac{(1-\cos i)\mathrm{d}\AscendingNode}{n\mathrm{d}t}:&\quad
0\overset{\prime\prime}{,}000\cos(18M'-7M)\\
&\qquad+0\overset{\prime\prime}{,}001\sin(18M'-7M)\\[.7ex]
\text{in }\frac{\mathrm{d}\tilde\omega}{n\mathrm{d}t}-\frac{(1-\cos i)\mathrm{d}\AscendingNode}{n\mathrm{d}t}:&\quad
+0\overset{\prime\prime}{,}095\cos(18M'-7M)\\
&\qquad-0\overset{\prime\prime}{,}055\sin(18M'-7M)\\[.7ex]
\text{in }\frac{\mathrm{d}\log\mathrm{hyp}\,n}{n\mathrm{d}t}=-\tfrac32\frac{\mathrm{d}\log\mathrm{hyp}\,a}{n\mathrm{d}t}:&\quad
+0\overset{\prime\prime}{,}012\cos(18M'-7M)\\
&\qquad-0\overset{\prime\prime}{,}027\sin(18M'-7M)\\[.7ex]
\text{in }\frac{\mathrm{d}\varepsilon}{n\mathrm{d}t}-\frac{(1-\cos i)\mathrm{d}\AscendingNode}{n\mathrm{d}t}:&\quad
-0\overset{\prime\prime}{,}039\cos(18M'-7M)\\
&\qquad-0\overset{\prime\prime}{,}021\sin(18M'-7M).
\end{aligned}
\]
\par\noindent\hspace*{\parindent}Combining the two terms in \(\cos(18M'-7M)\) and \(\sin(18M'-7M)\) into one and introducing the mean longitudes through the values
\[
\begin{aligned}
M'&=\text{\mdseries\GaussWasy{88}}-11^0 17'\quad5\overset{\prime\prime}{,}39\\
M&=\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}-121\quad8\quad54{,}50,
\end{aligned}
\]
gives the term
\[
\begin{aligned}
\text{in }\tilde\omega:&\quad-0\overset{\prime\prime}{,}1093\int\cos(18\text{\mdseries\GaussWasy{88}}-7\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}+134^0 31'\,38'')\mathrm{d}\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}\\
\text{in }\log a:&\quad+0{,}415\int\cos(18\text{\mdseries\GaussWasy{88}}-7\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}+170^0 56'\,57'')\mathrm{d}\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}\\
&\qquad\text{(in units of the 7th decimal place)}\\
\text{in }\int n\mathrm{d}t:&\quad-0\overset{\prime\prime}{,}02955\iint\cos(18\text{\mdseries\GaussWasy{88}}-7\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}+170^0 56'\,57'')\mathrm{d}\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}^{2}\\
\text{in }\varepsilon:&\quad-0\overset{\prime\prime}{,}0438\int\cos(18\text{\mdseries\GaussWasy{88}}-7\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}+257^0 45'\,45'')\mathrm{d}\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}};
\end{aligned}
\]
Integration, with \(18\text{\mdseries\GaussWasy{88}}-7\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}\) set equal to the constant value \(125^0 36'\,49''\), gives:
\begin{center}
\begin{tabular}{@{}cccll@{}}
Secular change&of&\(\tilde\omega\)&\(:+0\overset{\prime\prime}{,}0255\)&(annually)\\
»&»&\(\log a\)&\(:+0{,}25\)&»\\
&&\multicolumn{3}{l}{(in units of the 7th decimal place)}\\
»&»&\(\varepsilon\)&\(:-0\overset{\prime\prime}{,}0548\)&»\\
\multicolumn{3}{r}{Coefficient of \(tt\) in \(\int n\mathrm{d}t\)}&\(:-0\overset{\prime\prime}{,}0123\)&»
\end{tabular}
\end{center}
\par\noindent\hspace*{\parindent}For the inclination and the longitude of the node, the corresponding terms are very small.]
\clearpage
\endgroup
\end{landscape}

\begin{landscape}
\begingroup
\fontsize{10}{13}\selectfont
\fancyhead[L]{\small POSTHUMOUS PAPERS. PERTURBATIONS OF PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\par\medskip
\pdfbookmark[2]{Posthumous papers VI [10]}{en-pallas-VI-fragment10}
\begin{center}[10.]\end{center}
\par\noindent\hspace*{\parindent}[For the exact integration, set
\[
u=18\text{\mdseries\GaussWasy{88}}-7\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}+A,\qquad
A=\text{constant},\qquad
\int n\mathrm{d}t=\alpha\iint\sin u\,\mathrm{d}\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}^{2}.
\]
\SourceLeaf{564}
\par\noindent\hspace*{\parindent}Now since
\[
\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}=\int n\mathrm{d}t+\varepsilon,\quad
\text{hence}\quad\frac{\mathrm{d}\mathrm{d}\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}}{\mathrm{d}t^2}=\frac{\mathrm{d}n}{\mathrm{d}t},
\]
we obtain the equation for \(u\)
\[
\frac{\mathrm{d}\mathrm{d}u}{nn\mathrm{d}t^2}=-7\alpha\sin u,
\]
hence
\[
\left(\frac{\mathrm{d}u}{n\mathrm{d}t}\right)^2=C+14\alpha\cos u.
\]
\par\noindent\hspace*{\parindent}It follows that if \(C\) is positive and greater in magnitude than \(14\alpha\), then \(\dfrac{\mathrm{d}u}{\mathrm{d}t}\) does not vanish and \(u\) increases or decreases continuously. If \(C\) is positive and smaller than the magnitude of \(14\alpha\), or if \(C\) is negative, then \(u\) is a periodic function and oscillates about \(0\) or \(180^0\) according as \(\alpha\) is positive or negative. In the latter case, the mean motions are thus in a rational ratio and the ratio \(\dfrac{n'}{n}=\tfrac{7}{18}\) is repeatedly restored.
\par\noindent\hspace*{\parindent}If we denote the value of \(u\) at an arbitrary initial time by \(U\) and the corresponding value of \(\dfrac{\mathrm{d}u}{\mathrm{d}\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}}=18\dfrac{n'}{n}-7\) by \(\mu\), we have
\[
C=\mu\mu-14\alpha\cos U
\]
and with the numerical values
\begin{center}
\begin{tabular}{@{}lll@{}}
\(\alpha=0\overset{\prime\prime}{,}02955\)&\(n'=299\overset{\prime\prime}{,}12817\)&\(18\text{\mdseries\GaussWasy{88}}-7\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}=125^0 36'\,49''\)\\
\(A=80^0 56'\,57''\)&\(n=769{,}16512\)&\(U=206\quad33\quad46\)
\end{tabular}
\end{center}
we obtain
\[
\begin{gathered}
\log14\alpha=4{,}30221-10\\
\log\mu=6{,}29314-10
\end{gathered}
\qquad\log C=4{,}26300-10.
\]
Thus this is indeed a case in which the mean motions are in a rational ratio.
\par\noindent\hspace*{\parindent}Furthermore,
\[
\left(\frac{\mathrm{d}u}{n\mathrm{d}t}\right)^2=(C+14\alpha)\left\{1-\frac{28\alpha}{C+14\alpha}\sin\tfrac12u^2\right\},
\]
and by the substitution
\[
\BareRoot{\frac{28\alpha}{C+14\alpha}}\mathpunct{\cdot}\sin\tfrac12u=\sin\psi
\]
\[
\frac{\mathrm{d}u}{n\mathrm{d}t}=\BareRoot{(C+14\alpha)}\mathpunct{.}\cos\psi
\]
we obtain
\[
\frac{\mathrm{d}\psi}{n\mathrm{d}t}=\BareRoot{7\alpha}\mathpunct{.}\BareRoot{\left(1-\frac{C+14\alpha}{28\alpha}\sin\psi^2\right)}
\]
hence
\[
n\mathrm{d}t=\frac{\mathrm{d}\psi}{\BareRoot{\left(7\alpha-\dfrac{C+14\alpha}{4}\sin\psi^2\right)}}\mathpunct{\cdot}
\]
\par\noindent\hspace*{\parindent}The maximum (respectively, minimum) of \(\dfrac{\mathrm{d}u}{n\mathrm{d}t}\) is
\[
=\BareRoot{(C+14\alpha)}=\BareRoot{\left(28\alpha\sin\frac{U^2}{2}+\mu\mu\right)}.
\]
\SourceLeaf{565}
\par\noindent\hspace*{\parindent}Accordingly, the mean motion of Pallas oscillates between the values:
\[
\frac{18}{7}n'\pm0\overset{\prime\prime}{,}2153.
\]
\par\noindent\hspace*{\parindent}The ratio of the period of this oscillation to one revolution of Pallas is given by the integral, taken from \(0\) to \(\dfrac{\pi}{2}\):
\[
\begin{aligned}
\frac{2}{\pi}\int\frac{\mathrm{d}\psi}{\BareRoot{\left(7\alpha-\dfrac{C+14\alpha}{4}\sin\psi^2\right)}}
&=\frac{1}{M\left(\BareRoot{7\alpha},\BareRoot{\dfrac{14\alpha-C}{4}}\right)}\\[.8ex]
&=\frac{1}{M(\BareRoot{7\alpha},\BareRoot{(7\alpha\cos\tfrac12U^2-\tfrac14\mu\mu)})}\mathpunct{\raisebox{.35ex}{,}}
\end{aligned}
\]
that is, 1894 revolutions of Pallas \(=\) 737 revolutions of Jupiter.
\par\noindent\hspace*{\parindent}The maximum and minimum of \(u\) itself are:
\[
\pm156^0 1'.\text{]}
\]
\clearpage
\endgroup
\end{landscape}

\begin{landscape}
\begingroup
\fontsize{10}{13}\selectfont
\fancyhead[L]{\small POSTHUMOUS PAPERS. PERTURBATIONS OF PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\par\medskip
\begingroup\makeatletter\tagsleft@true\makeatother
\pdfbookmark[2]{Posthumous papers VI [11]}{en-pallas-VI-fragment11-first}
\begin{center}[11.]\end{center}
\makeatletter
\providecommand{\VIelevenFirstHistoricalNote}[1]{\begingroup
\GaussNewcommand{\thefootnote}{*)}
\long\def\@makefntext##1{\noindent [*)\ ##1}
\footnote{#1}\endgroup}
\makeatother
\par\noindent\hspace*{\parindent}[To compare the results of the second calculation of the general perturbations with the oppositions, the procedure was broadly the same as in the earlier comparisons. The arguments \(\text{\mdseries\GaussWasy{88}}\) and \(\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}\) for the perturbation equations were, however, calculated more precisely by taking the great equation for both planets into account, using the formulas
\[
\begin{aligned}
\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}&=47^0 24'\,28\overset{\prime\prime}{,}37+769\overset{\prime\prime}{,}15194t+\text{Great equation}\\
\text{\mdseries\GaussWasy{88}}&=25\quad24\quad44{,}12+299{,}12817t+\text{Great equation,}
\end{aligned}
\tag*{1)}
\]
where the time \(t\) is reckoned from 1810 January 0, Göttingen mean time. The great equation for Jupiter was taken from \textsc{Bouvard}'s tables, while that for Pallas was determined as follows.
\par\noindent\hspace*{\parindent}If one sets
\[
u=5\text{\mdseries\GaussWasy{88}}-2\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}},
\]
then the part of the great equation arising from \(\displaystyle\int n\mathrm{d}t\) is
\[
\begin{aligned}
\mathrm{f}(u)={}&(3{,}49256)\sin(u+75^0 35'\,33'')\\
&+(1{,}95199)\sin(2u+145\quad56\quad15\phantom{'})\\
&+(0{,}65379)\sin(3u+216\quad46\quad43\phantom{'})
\end{aligned}
\]
and the part arising from \(\varepsilon\) is
\[
\begin{aligned}
\mathrm{F}(u)={}&(2{,}38474)\sin(u+73^0 14'\,52'')\\
&+(1{,}14525)\sin(2u+143\quad9\quad51\phantom{'})\\
&+(0{,}01994)\sin(3u+214\quad17\quad10\phantom{'})
\end{aligned}
\]
or, on adding the two, the great equation is
\[
\begin{aligned}
\theta={}&(3{,}52516)\sin(u+75^0 25'\,22'')\\
&+(2{,}01491)\sin(2u+145\quad33\quad48\phantom{'})\\
&+(0{,}74446)\sin(3u+216\quad18\quad31\phantom{'}),
\end{aligned}
\tag*{2)}
\]
where the numbers in parentheses are logarithms.
\par\noindent\hspace*{\parindent}If \(u_0\) denotes the value taken by \(u\) when \(\theta\) is neglected, a value thus obtained linearly from the mean motions, then \(\theta\) can be expanded in multiples of \(u_0\). This expansion was carried out by the frequently used interpolation method. In the \SourceLeaf{566}preceding equation, \(u_0\) was first substituted for \(u\), and \(\theta\) was calculated for the 12 values \(0^0,30^0,60^0\,.\,.\,.\,.\,.\,330^0\) of \(u_0\). This yielded approximate values for \(u=u_0-2\theta\), with which the calculation of \(\theta\) was repeated. The interpolation finally gave:
\[
\begin{aligned}
\theta={}&+3252\overset{\prime\prime}{,}56\cos u_0&&+846\overset{\prime\prime}{,}85\sin u_0\\
&+\phantom{32}51{,}64\cos2u_0&&-\phantom{8}72{,}93\sin2u_0\\
&-\phantom{325}2{,}16\cos3u_0&&-\phantom{84}3{,}15\sin3u_0\\
&+\phantom{325}0{,}16\cos4u_0&&-\phantom{84}0{,}06\sin4u_0.
\end{aligned}
\tag*{3)}
\]
To facilitate the calculation, an auxiliary table was prepared giving \(\theta\) for the argument \(u_0\) degree by degree.
\par\noindent\hspace*{\parindent}The resulting values of the arguments, according to 1), were:
\begin{center}
\begingroup\fontsize{8}{10}\selectfont\setlength{\tabcolsep}{2pt}
\begin{tabular}{@{}lr|r|r|r|r|r|r|r@{}}
Opposition:&I&II&III&IV&V&VI&VII&VIII\\
\(\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}=\)&\(260^0 24'\,10''\)&\(351^0 43'\,15''\)&\(89^0 16'\,43''\)&\(200^0 40'\,50''\)&\(296^0 42'\,38''\)&\(27^0\ 4'\,15''\)&\(137^0 35'\,6''\)&\(238^0 55'\,53''\)\\
\(\text{\mdseries\GaussWasy{88}}=\)&\(188\ 19\ 23\)&\(223\ 49\ 6\)&\(261\ 43\ 46\)&\(305\ 1\ 55\)&\(342\ 21\ 44\)&\(17\ 29\ 31\)&\(60\ 27\ 39\)&\(99\ 52\ 19\)
\end{tabular}
\endgroup
\end{center}
and hence the values of the general perturbations:
\begin{center}
\begingroup\fontsize{8}{10}\selectfont\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}lr|r|r|r|r|r|r|r@{}}
\(\delta\AscendingNode=\)&\(+146\overset{\prime\prime}{,}94\)&\(+164\overset{\prime\prime}{,}75\)&\(+146\overset{\prime\prime}{,}61\)&\(+133\overset{\prime\prime}{,}55\)&\(+104\overset{\prime\prime}{,}15\)&\(+102\overset{\prime\prime}{,}96\)&\(-15\overset{\prime\prime}{,}12\)&\(-52\overset{\prime\prime}{,}83\)\\
\(\delta i=\)&\(+93{,}30\)&\(+81{,}59\)&\(+58{,}26\)&\(+72{,}06\)&\(+77{,}13\)&\(+24{,}20\)&\(-61{,}25\)&\(-76{,}94\)\\
\(\delta\varphi=\)&\(+583{,}52\)&\(+509{,}42\)&\(+474{,}89\)&\(+426{,}91\)&\(+308{,}92\)&\(-78{,}90\)&\(-238{,}71\)&\(-228{,}76\)\\
\(\delta\tilde\omega=\)&\(+344{,}59\)&\(+267{,}36\)&\(+61{,}89\)&\(-88{,}60\)&\(-173{,}50\)&\(-995{,}19\)&\(-844{,}85\)&\(-576{,}78.\)
\end{tabular}
\endgroup
\end{center}
\par\noindent\hspace*{\parindent}The mean elements can now be determined using the results for the special perturbations. From the normal elements (valid for 1810)\VIelevenFirstHistoricalNote{These values were obtained by comparing the special perturbations with the first 8 oppositions. The comparison was made in the same way as the one printed on pp. 486—488.]}:
\[
\begin{aligned}
\AscendingNode&=172^0 34'\,12\overset{\prime\prime}{,}40&\qquad\varphi&=14^0 12'\,42\overset{\prime\prime}{,}21\\
i&=34\quad37\quad43{,}09&\tilde\omega&=121\quad13\quad27{,}33
\end{aligned}
\]
the osculating elements follow upon applying the perturbations given on p. 486:
\begin{center}
\begingroup\fontsize{8}{10}\selectfont\setlength{\tabcolsep}{2pt}

\endgroup
\end{center}
and subtracting the above perturbations \(\delta\AscendingNode\), \(\delta i\), etc., from these gives the mean elements:
\begin{center}
\begingroup\fontsize{8}{10}\selectfont\setlength{\tabcolsep}{3pt}
%
\endgroup
\end{center}
The averages are thus:
\begin{center}
%
\end{center}
\SourceLeaf{567}
These values show how unexpectedly close the agreement is between the results of the special and the general perturbations.]
\endgroup
\clearpage
\endgroup
\end{landscape}

\begin{landscape}
\begingroup
\fontsize{10}{13}\selectfont
\fancyhead[L]{\small POSTHUMOUS PAPERS. PERTURBATIONS OF PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\pdfbookmark[2]{Posthumous papers VI [11] (second)}{en-pallas-VI-fragment11-second}
\makeatletter
\providecommand{\VIelevenSecondHistoricalNote}[1]{\begingroup%
\GaussNewcommand{\thefootnote}{*)}%
\long\def\@makefntext##1{\noindent [*)\ ##1}%
\footnote{#1}\endgroup}
\makeatother
\par\medskip
\begin{center}[11.]\end{center}
\par\noindent\hspace*{\parindent}[As soon as further oppositions of Pallas had been observed, these too were drawn into the calculations, and after opposition IX had occurred the first attempt was made\VIelevenSecondHistoricalNote{See the correspondence on pp. 422---424, 438 of this volume.]} to bring the observations into still better agreement by a correction of the mass of Jupiter. For this reason only the »Berechnung der Pallaselemente aus den neun ersten Oppositionen (mit den \textls[100]{allgemeinen} Jupiterstörungen)« will be given here in detail, the same method being applied as in the earlier calculations of the oppositions:
\begin{center}
\textls[100]{Data of the calculation} (referred to 1810,0).\par\smallskip

\end{center}
\par\noindent\hspace*{\parindent}Assumed normal values:
\[
\begin{aligned}
\AscendingNode&=172^0\,31'\,42\overset{\prime\prime}{,}14 & \qquad\varphi&=\phantom{0}14^0\;\,2'\,52\overset{\prime\prime}{,}72\\
i&=\phantom{0}34\quad 36\quad\phantom{0}9{,}\,01 & \tilde\omega&=121\quad\phantom{0}7\quad 49{,}\,27
\end{aligned}
\qquad\quad n=769\overset{\prime\prime}{,}152
\]
\par\noindent\hspace*{\parindent}With the notation and according to the formulas of the Disquisitio de elementis ellipticis Palladis (vol. VI, p. 1; see also p. 480 of this volume), one obtained
\SourceLeaf{568}
\begin{center}\begingroup\fontsize{8}{10}\selectfont\setlength{\tabcolsep}{1.5pt}%

\endgroup\end{center}
\par\noindent Hence $L$, freed from the perturbations:
\begin{center}
\begingroup\fontsize{8}{10}\selectfont\setlength{\tabcolsep}{1.5pt}%
%
\endgroup
\end{center}
\par\noindent from which one obtains, for the mean motion since 1810 and for $\varepsilon_0$:
\begin{center}
\begingroup\fontsize{8}{10}\selectfont\setlength{\tabcolsep}{1.5pt}%
%
\endgroup
\par\smallskip
Mean $=47^0\,24'\,29\overset{\prime\prime}{,}42.$
\end{center}
\par\noindent\hspace*{\parindent}In longitude the following differences accordingly remain
\begin{center}
%
\end{center}
\par\noindent We now have
\begin{center}
%
\end{center}
\par\noindent\hspace*{\parindent}From these data the equations for the correction of $n$, $\tilde{\omega}$ and $\varphi$ can be written down in the form A) on page 481; if, however, the correction of the mass of Jupiter is also to be taken into account, a further term in $\Delta\mu$ is added and they have the form
\par\smallskip\noindent\hspace*{\parindent}A*)\hfill$\varepsilon_0=(\varepsilon_0)+(m+1)\Delta\tilde{\omega}+n\Delta\varphi-t\Delta n+k\Delta\mu,$\hfill\null\par\smallskip
\par\noindent where evidently, if $\Delta\mu$ is chosen in units of the 2nd decimal,
\[100k=-\delta\int ndt-\delta\varepsilon+(m+1)\delta\tilde{\omega}+n\delta\varphi\]
\par\noindent holds. The values of $k$ are:
\begin{center}

\end{center}
\par\noindent If $\Delta n$ is taken in units of the 3rd decimal of the second, the mean of the nine equations A* becomes
\[\varepsilon_0=47^0\,24'\,29\overset{\prime\prime}{,}42+0{,}530\,\Delta n-0{,}221\,\Delta\tilde{\omega}-0{,}016\,\Delta\varphi-36\overset{\prime\prime}{,}61\,\Delta\mu\]
\par\noindent and by subtracting this, to eliminate $\varepsilon_0$, from each of the equations A* one obtains the equations:
\SourceLeaf{569}
\[
%
\]
\noindent whose solution gives:
\[
%
\]
\noindent hence
\[
\varphi=14^0 2'\,49\overset{\prime\prime}{,}99,\qquad\tilde{\omega}=121^0 8'\,5\overset{\prime\prime}{,}42,\qquad n=769\overset{\prime\prime}{,}15074.
\]
\noindent The mass of {\mdseries\GaussWasy{88}} had been assumed to be \(\dfrac{1}{1067{,}09}\); its corrected value would thus be \(\dfrac{1}{1042{,}86}\). For \(\varepsilon\) one then obtains:
\[
\varepsilon_0=47^0 23'\,5\overset{\prime\prime}{,}22
\]
\noindent and for the individual oppositions
\par\smallskip
\begin{center}\fontsize{9}{11}\selectfont $(\varepsilon_0)\quad 47^0 23'\,8\overset{\prime\prime}{,}74\mid 47^0 23'\,2\overset{\prime\prime}{,}11\mid 47^0 23'\,7\overset{\prime\prime}{,}51\mid 47^0 23'\,4\overset{\prime\prime}{,}72\mid 47^0 23'\,6\overset{\prime\prime}{,}48\mid 47^0 22'\,59\overset{\prime\prime}{,}36\mid 47^0 23'\,7\overset{\prime\prime}{,}14\mid 47^0 22'\,58\overset{\prime\prime}{,}13\mid 47^0 23'\,12\overset{\prime\prime}{,}76$\end{center}
\par\smallskip
\noindent hence the differences remaining in the longitudes:
\[
+3\overset{\prime\prime}{,}52\mid -3\overset{\prime\prime}{,}11\mid +2\overset{\prime\prime}{,}29\mid -0\overset{\prime\prime}{,}50\mid +1\overset{\prime\prime}{,}26\mid -5\overset{\prime\prime}{,}86\mid +1\overset{\prime\prime}{,}92\mid -7\overset{\prime\prime}{,}09\mid +7\overset{\prime\prime}{,}54.
\]
For the correction of the elements \(i\) and \AscendingNode{}, taking account of what precedes, the calculation runs as follows:
\par\medskip
\begin{center}\begingroup\fontsize{8}{10}\selectfont\setlength{\arraycolsep}{2pt}%
$
$
\endgroup\end{center}
\par\medskip
From this follow the nine equations
\SourceLeaf{570}
\[
%
\]
\noindent If opposition V is excluded, one obtains
\[
%
\]
\begin{center}
\rule{.3\linewidth}{.4pt}
\end{center}
\endgroup
\clearpage
\end{landscape}

\begingroup
\fancyhead[L]{\small POSTHUMOUS PAPERS AND CORRESPONDENCE}
\clearpage
\SourceLeaf{571}
\pdfbookmark[1]{Posthumous Papers VII. Tables for the Perturbations of Pallas by Jupiter}{en-pallas-nachlass-VII}
\begin{center}
\large POSTHUMOUS PAPERS AND CORRESPONDENCE.
\par\bigskip
\Large [VII. TABLES FOR THE PERTURBATIONS\par OF PALLAS BY JUPITER.]
\par\medskip
\normalsize [AUGUST 1816---DECEMBER 1817.]
\par\bigskip
[1.]
\par\medskip
\textsc{Gauss} to \textsc{Encke}, Göttingen, 5 August 1816.
\end{center}
\pdfbookmark[2]{[1] Gauss to Encke, 5 August 1816}{en-pallas-VII-letter1}
\par\noindent\hspace*{\parindent}.\ .\ .\ .\ .\quad At the same time I have another request. The whole calculation
of all the perturbations of Pallas for a single opposition always takes
a month because of the time spent sending it back and forth. I myself
(admittedly not continuously, but one seldom feels like doing it either)
spent nearly 14 days this time on the single calculation. I have thought
the matter over, considering how tables might shorten the work, and found
that with the aid of a certain table the work might indeed be finished in 3 hours.
But calculating the table will require an immense amount of work.
Above all, an estimate is needed of how
\textls[100]{much} work it would take, so that one can judge whether 6 or 8 calculators
could perhaps carry it out, even if it took years. To that end
I am sending you the data for a trial calculation. I am less interested
in the results (at least for now) than in knowing exactly how
much time you will have spent on it. This calculation would amount to
about \(\tfrac{1}{100}\) of the \textls[100]{whole} work.
\par\noindent\hspace*{\parindent}I should like the values
\SourceLeaf{572}
\[
\begin{aligned}
\text{1) for }P={}&+359\overset{\prime\prime}{,}834\\
&+54{,}481\cos x &{}+48\overset{\prime\prime}{,}391\sin x\\
&+14{,}295\cos2x &{}-36{,}951\sin2x\\
&+16{,}161\cos3x &{}-8{,}251\sin3x\\
&+6{,}273\cos4x &{}+2{,}923\sin4x\\
&+0{,}162\cos5x &{}+6{,}354\sin5x\\
&-0{,}674\cos6x &{}+3{,}129\sin6x\\
&+1{,}702\cos7x &{}+0{,}899\sin7x\\
&+0{,}922\cos8x &{}-0{,}065\sin8x\\
&+0{,}460\cos9x &{}-0{,}414\sin9x\\
&+0{,}181\cos10x &{}-0{,}326\sin10x\\
&+0{,}063\cos11x &{}-0{,}198\sin11x\\
&+0{,}023\cos12x &{}-0{,}101\sin12x
\end{aligned}
\]
\[
\begin{aligned}
\text{2) for }Q={}&-544\overset{\prime\prime}{,}924\\
&-98{,}084\cos x &{}-6\overset{\prime\prime}{,}178\sin x\\
&+27{,}589\cos2x &{}-10.928\sin2x\\
&+8{,}342\cos3x &{}+4{,}711\sin3x\\
&-0{,}875\cos4x &{}+1{,}294\sin4x\\
&-4{,}480\cos5x &{}-1{,}766\sin5x\\
&-1{,}813\cos6x &{}-1{,}284\sin6x\\
&-0{,}179\cos7x &{}+1{,}643\sin7x\\
&+0{,}434\cos8x &{}+1{,}020\sin8x\\
&+0{,}414\cos9x &{}+0{,}460\sin9x\\
&+0{,}326\cos10x &{}+0{,}181\sin10x\\
&+0{,}198\cos11x &{}+0{,}063\sin11x\\
&+0{,}101\cos12x &{}+0{,}023\sin12x
\end{aligned}
\]
\noindent\hspace*{\parindent}3) for \(\log N\) and \(\psi\), so that
\[
P=N\cos\psi,\qquad Q=N\sin\psi.
\]
\noindent\(\psi\) is ultimately required to \textls[100]{arcseconds}, and \(\log N\) to 5 decimal places. Ideally,
one would have this table for \(x=0\), \(x=1^0\), \(x=2^0\), \(x=3^0\) etc. up to
\(x=360^0\), but that would be far too formidable a task. We
\SourceLeaf{573}
must therefore set narrower limits. I think we may \textls[100]{if need be} be content
to let the values of \(x\) increase from \(15^0\) to \(15^0\), so that
24 such calculations have to be made. That is how I would like the trial calculation done.
Several shortcuts for particular cases can be used here,
which you will readily find for yourself and which the following identities
\[
\left.\begin{aligned}
\sin15^0&=\BareRoot{\tfrac{3}{8}}-\BareRoot{\tfrac{1}{8}}\\
\sin45^0&=2\,\mathord{.}\,\BareRoot{\tfrac{1}{8}}
&\qquad\sin60^0&=\BareRoot{\tfrac{3}{4}}\\
\sin75^0&=\BareRoot{\tfrac{3}{8}}+\BareRoot{\tfrac{1}{8}}
\end{aligned}\right\}\ \text{enable.}
\]
\noindent\hspace*{\parindent}.\ .\ .\ .\ .
\clearpage
\endgroup

\begin{landscape}
\begingroup
\fontsize{10}{13}\selectfont
\fancyhead[L]{\small POSTHUMOUS PAPERS AND CORRESPONDENCE}
\GaussNewcommand{\headrulewidth}{0pt}
\par\medskip
\pdfbookmark[2]{Posthumous Papers VII [2]}{en-pallas-VII-fragment2}
\begin{center}[2.]\end{center}
\makeatletter
\providecommand{\VIItwoHistoricalNote}[1]{\begingroup
\GaussNewcommand{\thefootnote}{*)}
\long\def\@makefntext##1{\noindent [*)\ ##1}
\footnote{#1}\endgroup}
\makeatother
\par\noindent\hspace*{\parindent}[To facilitate the calculation of the amounts of perturbation for the individual oppositions, tables can be
constructed as follows:
\par\noindent\hspace*{\parindent}First combine the perturbation equations with the arguments
\[
\begin{gathered}
2\text{\mdseries\GaussWasy{88}}-\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}},\quad
\text{\mdseries\GaussWasy{88}},\quad\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}},\quad
\text{\mdseries\GaussWasy{88}}-2\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}},\quad
2\text{\mdseries\GaussWasy{88}}-3\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}\ \text{etc.}\\
3\text{\mdseries\GaussWasy{88}}-2\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}},\quad
4\text{\mdseries\GaussWasy{88}}-3\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}\ \text{etc.,}
\end{gathered}
\]
\noindent into one group. Setting
\[
2\text{\mdseries\GaussWasy{88}}-\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}=A_1,\qquad
\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}-\text{\mdseries\GaussWasy{88}}=x
\]
\noindent puts them in the form
\[
A_1+nx+G^{(n)},
\]
\noindent where \(n\) denotes the positive and negative integers, including zero, and \(G^{(n)}\) the corresponding constant.
We may write:
\begingroup\small
\[
\begin{aligned}
&g\sin(A_1+G)+g'\sin(A_1+x+G')+g''\sin(A_1+2x+G'')+\cdots\\
&\qquad+h'\sin(A_1-x+H')+h''\sin(A_1-2x+H'')+\cdots\\
{}={}&\sin A_1\,\mathord{.}\,(a+a'\cos x+a''\cos2x+\cdots+b'\sin x+b''\sin2x+\cdots)\\
&+\cos A_1\,\mathord{.}\,(c+c'\cos x+c''\cos2x+\cdots+d'\sin x+d''\sin2x+\cdots),
\end{aligned}
\]
\endgroup
\noindent where
\begingroup\scriptsize
\[
\begin{array}{l l l}
a=g\cos G,&a'=g'\cos G'+h'\cos H',&a''=g''\cos G''+h''\cos H'',\quad\text{etc.}\\
&b'=-g'\sin G'+h'\sin H',&b''=-g''\sin G''+h''\sin H'',\quad\text{etc.}\\
c=g\sin G,&c'=g'\sin G'+h'\sin H',&c''=g''\sin G''+h''\sin H'',\quad\text{etc.}\\
&d'=g'\cos G'-h'\cos H',&d''=g''\cos G''-h''\cos H'',\quad\text{etc.}
\end{array}
\]
\endgroup
\par\noindent\hspace*{\parindent}Now if we determine \(r\) and \(\varphi\) from the equations
\[
\begin{aligned}
\left.\begin{aligned}
a+a'\cos x+a''\cos2x+\cdots\\
{}+b'\sin x+b''\sin2x+\cdots
\end{aligned}\right\}&=P=r\cos\varphi\\[1ex]
\left.\begin{aligned}
c+c'\cos x+c''\cos2x+\cdots\\
{}+d'\sin x+d''\sin2x+\cdots
\end{aligned}\right\}&=Q=r\sin\varphi,
\end{aligned}
\]
\SourceLeaf{574}
\noindent we obtain for the whole group the expression
\begingroup\small
\[
\left.\begin{aligned}
g\sin(A_1+G)+g'\sin(A_1+x+G')+g''\sin(A_1+2x+G'')+\cdots\\
{}+h'\sin(A_1-x+H')+h''\sin(A_1-2x+H'')+\cdots
\end{aligned}\right\}=r\sin(A_1+\varphi).
\]
\endgroup
\par\noindent\hspace*{\parindent}The \textls[100]{first operation}\VIItwoHistoricalNote{See the following letter.]} now consists in calculating \(a^{(n)}\), \(b^{(n)}\), \(c^{(n)}\), \(d^{(n)}\) from \(g^{(n)}\), \(h^{(n)}\),
\(G^{(n)}\), \(H^{(n)}\). The \textls[100]{second} consists in calculating \(P\) and \(Q\) for the values \(x=0^0\), \(15^0\), \(30^0\), etc., and the
\textls[100]{third} in calculating \(r\) and \(\varphi\).
\par\noindent\hspace*{\parindent}The remaining perturbation equations are to be combined into groups in the same way by taking
as a fixed definition
\[
x=\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}-\text{\mdseries\GaussWasy{88}},
\]
\noindent but using
\begingroup\footnotesize
\[
\begin{array}{l|l|l|l}
A_2=3\text{\mdseries\GaussWasy{88}}-\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}&
A_5=8\text{\mdseries\GaussWasy{88}}-3\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}&
A_8=13\text{\mdseries\GaussWasy{88}}-5\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}&
A_{11}=17\text{\mdseries\GaussWasy{88}}-6\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}\\
A_3=5\text{\mdseries\GaussWasy{88}}-2\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}&
A_6=10\text{\mdseries\GaussWasy{88}}-4\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}&
A_9=15\text{\mdseries\GaussWasy{88}}-6\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}&
A_{12}=20\text{\mdseries\GaussWasy{88}}-8\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}\\
A_4=6\text{\mdseries\GaussWasy{88}}-2\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}&
A_7=11\text{\mdseries\GaussWasy{88}}-4\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}&
A_{10}=16\text{\mdseries\GaussWasy{88}}-6\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}&
A_{13}=21\text{\mdseries\GaussWasy{88}}-8\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}
\end{array}
\]
\endgroup
\noindent for the other definitions.
\par\noindent\hspace*{\parindent}In this way the table printed as Note [4.] was constructed. For each \(A\) it gives the quantities
\(r\) and \(\varphi\) for the argument \(x\) at intervals of \(15^0\).
\par\noindent\hspace*{\parindent}The group of perturbation equations with the arguments \(\text{\mdseries\GaussWasy{88}}-\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}\), \(2\text{\mdseries\GaussWasy{88}}-2\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}\), \(3\text{\mdseries\GaussWasy{88}}-3\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}\) etc. can be calculated directly
for the argument \(x\). At the beginning of the table under the heading \(A_0=0\), their values are
given.]
\clearpage
\endgroup
\end{landscape}

\begin{landscape}
\begingroup
\fontsize{10}{13}\selectfont
\fancyhead[L]{\small POSTHUMOUS PAPERS AND CORRESPONDENCE}
\GaussNewcommand{\headrulewidth}{0pt}
\par\medskip
\pdfbookmark[2]{Posthumous Papers VII [3]}{en-pallas-VII-letters3}
\begin{center}[3.]\par\medskip
\textsc{Gauss} to \textsc{Encke}, Göttingen, 7 November 1816.
\end{center}
\par\noindent\hspace*{\parindent}Taking up your kind offer .\ .\ .\ .\ .\ I am sending you
today some calculations for the perturbations of Pallas. By way of explanation
I will first indicate what remains to be done. There are three kinds of operation:
\par\noindent\hspace*{\parindent}The \textls[100]{first operation} is already quite complete, so there is no need
to describe it here in greater detail.
\par\noindent\hspace*{\parindent}By the \textls[100]{second operation} I mean the calculation of 24 values of a
function of the form
\[
\odot)\qquad
\begin{aligned}
&a+a'\cos x+a''\cos2x+a'''\cos3x+\text{etc.}+a^{\mathrm{XII}}\cos12x\\
&\quad+b'\sin x+b''\sin2x+b'''\sin3x+\text{etc.}+b^{\mathrm{XII}}\sin12x
\end{aligned}
\]
\noindent for \(x=0^0\), \(x=15^0\), \(x=30^0\) etc. up to \(x=345^0\). This operation would have
to be carried out 126 times in all, of which 62 are still outstanding.
\par\noindent\hspace*{\parindent}By the \textls[100]{third operation} I mean determining \(\log r\) and \(\varphi\) 24 times from
\[
\begin{aligned}
r\cos\varphi&=P\\
r\sin\varphi&=Q
\end{aligned}
\]
\SourceLeaf{575}
\noindent where \(P\) and \(Q\) are given quantities (each calculated from the form \(\odot\)).
This operation had to be carried out 60 times in all. 48 are still outstanding.
\par\noindent\hspace*{\parindent}Today I am sending you the data on 8 small sheets for carrying out the third
operation 8 times. Each \(P\) is obtained from the numbers at the bottom of
the side headed \(\sin A\) and each \(Q\) from the numbers on the other side,
headed \(\cos A\), in the following way. Each \(P\) consists of two parts
(which come from the cosine and sine terms, respectively). These
two parts are given directly for 13 values in
this order
\providecommand{\VIIthreeStars}[1]{\begin{array}{@{}c@{}}\ast\\\ast\end{array}\;#1}
\begingroup\small
\[
\begin{aligned}
&\begin{array}{c|c|c|c|c|c|c}
\VIIthreeStars{0^0}&\VIIthreeStars{30^0}&\VIIthreeStars{60^0}&\VIIthreeStars{90^0}&\VIIthreeStars{120^0}&\VIIthreeStars{150^0}&\VIIthreeStars{180^0}
\end{array}\\[1ex]
&\begin{array}{c|c|c|c|c|c|}
\VIIthreeStars{15^0}&\VIIthreeStars{45^0}&\VIIthreeStars{75^0}&\VIIthreeStars{105^0}&\VIIthreeStars{135^0}&\VIIthreeStars{165^0}
\end{array}
\end{aligned}
\]
\endgroup
\par\noindent\hspace*{\parindent}After that the same order is followed in reverse, always taking the second
(sine) part with the opposite sign. For example, on the first sheet we
have
\[
\begin{array}{r|r|r}
x&P&Q\\
0^0&+39{,}5723&-24{,}3180\\
15^0&+18{,}4497&-17{,}9717\\
30^0&-1{,}5499&-18{,}3889\\
\vdots&\vdots&\vdots\\
180^0&-6{,}8889&-39{,}1004\\
195^0&-5{,}3849&-40{,}6708\\
210^0&-2{,}6665&-42{,}6184\\
\vdots&\vdots&\vdots
\end{array}
\]
\par\noindent I carry out a complete calculation of the second operation on a single octavo page
in this format for the following values
\begingroup\GaussNewcommand{\arraystretch}{1.8}\setlength{\tabcolsep}{13pt}
\begin{center}
\begin{tabular}{|c|c|c|c|c|c|}
\hline
\(0^0\)&\(15^0\)&\(30^0\)&\(45^0\)&\(60^0\)&\(75^0\)\\\hline
\(90^0\)&\(105^0\)&etc.&&&\\\hline
\rule{0pt}{1.8em}&&&&&\\\hline
\rule{0pt}{1.8em}&&&&&\\\hline
\end{tabular}
\end{center}\endgroup
\SourceLeaf{576}
\par\noindent In my way of doing the calculation, the first square would look like this:
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm]
\draw (0,-.75)--(0,2.30)--(3.65,2.30);
\draw (2.65,-.75)--(2.65,2.27);
\draw (.05,.22)--(2.58,.22);
\node[anchor=west,inner sep=0pt] at (.17,1.98) {\(1{,}385\,9278_n\)};
\node[anchor=west,inner sep=0pt] at (.17,1.60) {\(1{,}597\,3913\)};
\node[anchor=west,inner sep=0pt] at (.17,1.22) {\(9{,}930\,4328\)};
\node[anchor=west,inner sep=0pt] at (.17,.84) {\(1{,}666\,9585\)};
\node[anchor=west,inner sep=0pt] at (.17,.46) {\(328.\ 25.\ 42{,}30\)};
\end{tikzpicture}
\end{center}
\par\noindent I omit \(\log\operatorname{tang}\varphi\) here. If this is inconvenient for you,
please include it.
Then please send me all these details so that
I can compare the calculations more easily if
differences show up anywhere. There is no need,
however, to be excessively scrupulous in calculating. The calculations I have now assigned you will therefore fill 4 octavo leaves. I would like you to use both sides of the paper so that I do not have too many
papers to keep track of. — Incidentally, I carried out all the calculations to 7 decimal places.
\par\noindent\hspace*{\parindent}The 8 sheets I am sending you also contain 16 complete instances of the second operation in the form I use. To find your
way around them, a careful analysis of a form of this kind will serve you
better than lengthy instructions. I will only note that the
upper half of each sheet always contains the calculations for the cosine parts and
the lower half those for the sine parts. To help you decipher them,
the page .\ .\ .\ .\ .\ may serve as an example. The formula \(\odot\) was
\[

\end{center}
\par\noindent For the two parts of the operation marked with
\tikz[baseline=-.1em,x=1em,y=1em]{\draw (0,0) rectangle (.72,.72);}
\tikz[baseline=-.1em,x=1em,y=1em]{\draw (0,0) rectangle (.72,.72);\draw (.07,.07) rectangle (.65,.65);}
I always keep
this form at hand:
\begin{center}
%
\end{center}
\par\noindent The rest is easy to learn by heart.
\par\noindent\hspace*{\parindent}Once you have worked everything out, please carry out the following
two applications for the time being: .\ .\ .\ .\ .
\par\medskip
\begin{center}\textsc{Gauss} to \textsc{Encke}, Göttingen, 3 March 1817.\end{center}
\par\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ Four elements, the longitude of perihelion, the angle of eccentricity, the inclination
of the orbit, and the longitude of the node, are now fully settled and entered. What remains to be done on the 5th element, the epoch of longitude,
I have reserved for myself. For the 6th, however, the logarithm
of the semimajor axis, I take the liberty of asking for your help once again.
\par\noindent .\ .\ .\ .\ .
\clearpage
\endgroup
\end{landscape}

\clearpage
\begingroup
\fancyhead[L]{\small POSTHUMOUS PAPERS AND CORRESPONDENCE}
\GaussNewcommand{\headrulewidth}{0pt}
\par\medskip
\SourceLeaf{578}
\pdfbookmark[2]{Posthumous papers VII [4]}{en-pallas-VII-fragment4}
\begin{center}[4.]\end{center}
\[
A_0=0
\]
\begingroup\small
\setlength{\tabcolsep}{3pt}
\GaussNewcommand{\arraystretch}{1.12}
\begin{center}

\end{center}
\endgroup
\end{landscape}
\begin{landscape}
\SourceLeaf{583}
\begingroup
\fontsize{8}{10}\selectfont
\setlength{\tabcolsep}{2pt}
\GaussNewcommand{\arraystretch}{1.10}
\delimiterfactor=1000
\delimitershortfall=0pt
\def\GaussVIIcolumn#1{\begin{tabular}[c]{@{}r@{}}#1\end{tabular}}
\[
A_{10}=16\text{\mdseries\GaussWasy{88}}-6\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}
\]
\setbox0=\hbox{\GaussVIIcolumn{
\(0^0\) \\
\(15\) \\
\(30\) \\
\(45\) \\[3pt]
\(60\) \\
\(75\) \\
\(90\) \\
\(105\) \\[3pt]
\(120\) \\
\(135\) \\
\(150\) \\
\(165\) \\[3pt]
\(180\) \\
\(195\) \\
\(210\) \\
\(225\) \\[3pt]
\(240\) \\
\(255\) \\
\(270\) \\
\(285\) \\[3pt]
\(300\) \\
\(315\) \\
\(330\) \\
\(345\)
}}
\begin{center}

\par\medskip
\rule{8em}{0.3pt}
\end{center}
\endgroup
\end{landscape}
\clearpage
\endgroup

\clearpage
\begingroup
\fancyhead[L]{\small POSTHUMOUS PAPERS AND CORRESPONDENCE}
\GaussNewcommand{\headrulewidth}{0pt}
\clearpage
\SourceLeaf{584}
\pdfbookmark[1]{Posthumous papers VIII. Perturbations of Pallas by Saturn}{en-pallas-nachlass-VIII}
\begin{center}
\large POSTHUMOUS PAPERS AND CORRESPONDENCE.
\par\bigskip
\Large [VIII. PERTURBATIONS OF PALLAS\par BY SATURN.]
\par\bigskip
\normalsize [1.]
\end{center}
\pdfbookmark[2]{[1]}{en-pallas-VIII-fragment1}
\begingroup
\small
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\par\noindent\hspace*{\parindent}[The perturbations due to Saturn were calculated by \textsc{Nicolai} in essentially the same way
as those due to Jupiter. The perturbing forces were expanded by interpolation
in series with arguments \(M\) and \(M'\). The three quantities
\(T,V,W\) were set aside. The perturbing forces were resolved
into three rectangular components \(X,Y,Z\), of which the first lies along
the apsidal line of Pallas, the second lies perpendicular to it in the orbital plane of
Pallas, and the third is perpendicular to that plane. If \(x,y,z,x',y',z'\)
are the rectangular coordinates of the two planets referred to the axes just mentioned,
these components are
\[
\tag*{1)}
\begin{aligned}
X&=\mu\left(\frac{x'}{r'^3}-\frac{x'-x}{\rho^3}\right)\\[.6em]
Y&=\mu\left(\frac{y'}{r'^3}-\frac{y'-y}{\rho^3}\right)\\[.6em]
Z&=\mu\left(\frac{z'}{r'^3}-\frac{z'-z}{\rho^3}\right)\qquad(z=0)
\end{aligned}
\]
and their relations to the components used earlier are
\[
\begin{aligned}
\frac{ar}{\cos\varphi}\bigl(Y\cos(v-\tilde\omega)-X\sin(v-\tilde\omega)\bigr)&=V\\[.6em]
\frac{a}{\cos\varphi}\bigl(Y\sin(v-\tilde\omega)+X\cos(v-\tilde\omega)\bigr)&=T\\[.6em]
-\frac{ar}{\cos\varphi}Z&=W.
\end{aligned}
\]
\par\noindent\hspace*{\parindent}The perturbations of the elements are then determined from the equations
\SourceLeaf{585}
\[
\tag*{2)}
\begin{aligned}
\frac{\mathrm{d}i}{\mathrm{d}M}
&=-\frac{ar\cos(v-\AscendingNode)}{\cos\varphi}Z\\[.6em]
\frac{\mathrm{d}\AscendingNode}{\mathrm{d}M}
&=-\frac{ar\sin(v-\AscendingNode)}{\cos\varphi\sin i}Z\\[.6em]
\frac{\mathrm{d}\varphi}{\mathrm{d}M}
&=aa\sin(v-\tilde\omega)\mathord{.}\cos E\mathord{.}X
 -aa\bigl(1+\cos(v-\tilde\omega)\mathord{.}\cos E\bigr)Y\\[.6em]
\frac{\mathrm{d}\tilde\omega}{\mathrm{d}M}
&=\frac{aa}{e}\bigl(\cos\varphi+\sin(v-\tilde\omega)\mathord{.}\sin E\bigr)X
 -\frac{aa\cos(v-\tilde\omega)\sin E}{e}Y+A\\[.6em]
\frac{\mathrm{d}n}{\mathrm{d}M}
&=\frac{3a^3n\cos\varphi\cos E}{r}Y-\frac{3a^3n\sin E}{r}X\\[.6em]
\frac{\mathrm{d}\varepsilon}{\mathrm{d}M}
&=\frac{\mathrm{d}\tilde\omega}{\mathrm{d}M}
 -\frac{rr\left(\dfrac{\mathrm{d}\tilde\omega}{\mathrm{d}M}-A\right)}{aa\cos\varphi}
 -\frac{\sin E(2-ee-e\cos E)}{\cos\varphi}\frac{\mathrm{d}\varphi}{\mathrm{d}M}\\[.6em]
A&=-\frac{ar\,\mathrm{tg}\,\tfrac{1}{2}i\sin(v-\AscendingNode)}{\cos\varphi}Z,
\end{aligned}
\]
which are easily derived from Articles 8--12 of the Exposition d'une nouvelle méthode, pp. 450--455
of this volume. The notation has the meaning explained on pp. 473--474
of this volume.]
\par\endgroup
\clearpage
\endgroup

\clearpage
\begingroup
\fancyhead[L]{\small POSTHUMOUS PAPERS AND CORRESPONDENCE}
\GaussNewcommand{\headrulewidth}{0pt}
\par\medskip
\Needspace{8\baselineskip}
\pdfbookmark[2]{[2] Nicolai to Gauss, 19 March 1814}{en-pallas-VIII-letter2}
\begin{center}
[2.]\par\medskip
\textsc{Nicolai} to \textsc{Gauss}, Seeberg, 19 March 1814.
\end{center}
\par\noindent\hspace*{\parindent}\{.\ .\ .\ .\ .\quad I have recently taken up the perturbations of Pallas
due to Saturn again, and I am pleased to send you today the completed results for three
elements. You may be surprised at
the considerable number of equations, which surprised me at first as well.
Most are mere trifles that will probably make little difference to the results.
Nevertheless, I have neglected \textls[100]{not a single} equation that for \(\log a\) exceeds
one unit or for the other elements exceeds \(0\overset{\prime\prime}{,}1\), just as
you did in the case of Jupiter. I can also vouch for the correctness of
\textls[100]{every} equation, since I first calculated them all with great care and
diligence and then checked them once more briefly. I
felt obliged to do this, since with the possible exception of the interpolations
there is no check throughout the calculation.\quad .\ .\ .\ .\ .\quad I must also mention
that I have taken as Saturn's mass the value that
\textsc{Laplace} gives, on the basis of more recent investigations, in the latest, 4\textsuperscript{th} edition of his
Exposition du Système du monde, which arrived here a few weeks ago,
namely \(\frac{1}{3512{,}08}\mathpunct{\raisebox{.45ex}{.}}\) --- Calculation by this other method
\SourceLeaf{586}
seems to me, incidentally, far simpler and more convenient than calculation by
the first method. There is also undoubtedly far less risk of errors.
Only the second part of the epoch worries me a little. --- The secular changes
for inclination and the node, as well as the larger equations,
agree quite well with my first calculation. --- I should have thought
that for perihelion and for the 2\textsuperscript{nd} part of the epoch the assumed
number of twelve positions of Pallas taken as a basis would not be
too small. But when I compare the number of equations for these two elements
in my earlier calculation with the number for the other elements in the same
calculation, and then consider the number of equations for the
latter that the new calculation has yielded, I am almost afraid
it will be. For that reason I now wish I had taken at least 18 positions of Pallas
as a basis. The continuation of the calculation will clarify all this.
The numerical calculation of all the equations for the 9 oppositions
will, incidentally, take a little more work.\quad .\ .\ .\ .\ .
\par\medskip
\Needspace{28\baselineskip}
\begin{center}
\(\operatorname{Log}a\) and first part of the epoch\HistoricalDisplayNoteMark.
\end{center}
\HistoricalDisplayNoteText{The expression on the left gives the perturbations of \(\log a\) in units of the
7th decimal place. The coefficients on the right, multiplied by the
corresponding cosine, give the perturbations \(\delta\int n\,\mathrm{d}t\).]}
\begingroup
\small
\GaussNewcommand{\VIIIpallas}{\text{\GaussGlyph{26B4}{GaussPallas.pdf}}}
\GaussNewcommand{\VIIIsaturn}{\text{\GaussWasy{89}}}
\setlength{\arraycolsep}{2pt}
\GaussNewcommand{\arraystretch}{1.25}
\[

\]
\Needspace{10\baselineskip}
\begin{center}
Inclination of the orbit.\par
Annual change \(=+0\overset{\prime\prime}{,}16950\)
\end{center}
\[
%
\]
\Needspace{12\baselineskip}
\begin{center}
Longitude of the ascending node.\par
Annual change \(=-1\overset{\prime\prime}{,}47934\)
\end{center}
\[
%
\]
\endgroup
\clearpage
\endgroup

\clearpage
\begingroup
\fancyhead[L]{\small POSTHUMOUS PAPERS AND CORRESPONDENCE}
\GaussNewcommand{\headrulewidth}{0pt}
\par\medskip
\Needspace{8\baselineskip}
\pdfbookmark[2]{[3] Nicolai to Gauss, on Good Friday 1814}{en-pallas-VIII-letter3}
\begin{center}
[3.]\par\medskip
\textsc{Nicolai} to \textsc{Gauss}, Seeberg, on Good Friday 1814.
\end{center}
\par\noindent\hspace*{\parindent}\{.\ .\ .\ .\ .\quad Today I can send you two more elements, and next week
I expect to finish the whole work. My concern about the insufficient
number of Pallas positions used was un\SourceLeaf{588}founded. The equations 14, 19, 20, 25\HistoricalNoteEight{These are the equations with the arguments:
\(4\text{\GaussGlyph{26B4}{GaussPallas.pdf}}-2\text{\GaussWasy{89}}\),
\(4\text{\GaussGlyph{26B4}{GaussPallas.pdf}}-3\text{\GaussWasy{89}}\),
\(5\text{\GaussGlyph{26B4}{GaussPallas.pdf}}-3\text{\GaussWasy{89}}\),
\(4\text{\GaussGlyph{26B4}{GaussPallas.pdf}}-4\text{\GaussWasy{89}}\).]}
for the perihelion may perhaps be affected somewhat by the inaccuracy arising
from that insufficient number, but the coefficients of these equations are
so small that they cannot give rise to any appreciable inaccuracy
overall.\quad .\ .\ .\ .\ .
\par\medskip
\begingroup
\small
\GaussNewcommand{\VIIIpallas}{\text{\GaussGlyph{26B4}{GaussPallas.pdf}}}
\GaussNewcommand{\VIIIsaturn}{\text{\GaussWasy{89}}}
\setlength{\arraycolsep}{2pt}
\GaussNewcommand{\arraystretch}{1.25}
\Needspace{12\baselineskip}
\begin{center}
Eccentricity angle.\par
Annual change \(=-0\overset{\prime\prime}{,}30592\)
\end{center}
\[

\]
\Needspace{18\baselineskip}
\begin{center}
Longitude of the perihelion.\par
Annual change \(=+0\overset{\prime\prime}{,}01491\)
\end{center}
\[
%
\]
\endgroup
\clearpage
\endgroup

\clearpage
\begingroup
\fancyhead[L]{\small POSTHUMOUS PAPERS AND CORRESPONDENCE}
\GaussNewcommand{\headrulewidth}{0pt}
\par\medskip
\SourceLeaf{589}
\Needspace{8\baselineskip}
\pdfbookmark[2]{[4] Nicolai to Gauss, 22 April 1814}{en-pallas-VIII-letter4}
\begin{center}
[4.]\par\medskip
\textsc{Nicolai} to \textsc{Gauss}, Seeberg, 22 April 1814.
\end{center}
\par\noindent\hspace*{\parindent}\{.\ .\ .\ .\ .\quad You will have received my last letter of 8 April with the perturbation formulas for
the eccentricity and perihelion. Today I can send you
the rest of the work, namely the equations for the 2\textsuperscript{nd}
part of the epoch.\quad .\ .\ .\ .\ .

\par\noindent\hspace*{\parindent}In the analytic expression for \(\mathrm{d}L\) I used a small transformation
that I would like to send you for your consideration.

\par\noindent\hspace*{\parindent}If we set \(1+\cos v\cos E=u\), we obtain
\[
\begin{aligned}
\mathrm{d}\varphi&=-maa\sin v\cos E\mathord{.}\,X+maauY\\
\mathrm{d}\tilde\omega&=A-maa\operatorname{cotang}\varphi\mathord{.}\,(3-u)\mathord{.}\,X
  +\frac{maa}{e}\cos v\sin E\mathord{.}\,Y.
\end{aligned}
\]

\par\noindent\hspace*{\parindent}If the latter, with \(A\) left out, is multiplied by \(1-\dfrac{rr}{aa\cos\varphi}\), and the former by
\(-\left(\cos\varphi+\dfrac{r}{a\cos\varphi}\right)\sin E\), it follows immediately that
\[
\begin{aligned}
\mathrm{d}L={}&A+\frac{m}{e}\bigl\{(rr-aa\cos\varphi)(3-u)+ae(p+r)(2-u)\cos E\bigr\}X\\
 &{}-\frac{m\sin E}{e\cos\varphi}\bigl\{(rr-aa\cos\varphi)\cos v+ae(p+r)u\bigr\}Y.
\end{aligned}
\]

\par\noindent\hspace*{\parindent}I have not tried to simplify the factors in braces any further,
because they seemed convenient enough for numerical calculation, especially with
your auxiliary table. This transformation and the introduction of the
quantity \(u\), incidentally, are based on a property I recently came across by chance
in the relation between the true and eccentric anomalies.
If we regard the complements of \(v\) and \(E\) to \(90^0\)
(or to \(450^0\)) as the two sides of a spherical triangle that enclose the
eccentricity angle \(\varphi\), then the third side of the triangle, opposite
\(\varphi\), is always constant and is itself \(=\varphi\). The two
other angles of this triangle also have curious properties.
The one opposite the side \(\genfrac{}{}{0pt}{0}{90^0}{450^0}-v\) is always equal to that side, and
the other, opposite the side \(\genfrac{}{}{0pt}{0}{90^0}{450^0}-E\), is the complement of that
side to \(180^0\), or \(=90^0+E\).\quad .\ .\ .\ .\ .

\SourceLeaf{590}
\par\noindent\hspace*{\parindent}If our factors for the perturbing forces should fail to agree exactly,
this will be because you have probably used the latest
mean elements, whereas I used those obtained in
the very first calculation by maniples.
\par\medskip
\Needspace{13\baselineskip}
\begin{center}
Second part of the epoch.\par
Annual change \(=-1\overset{\prime\prime}{,}31973\)
\end{center}
\begingroup
\small
\GaussNewcommand{\VIIIpallas}{\text{\GaussGlyph{26B4}{GaussPallas.pdf}}}
\GaussNewcommand{\VIIIsaturn}{\text{\GaussWasy{89}}}
\setlength{\arraycolsep}{2pt}
\GaussNewcommand{\arraystretch}{1.25}
\[
\begin{array}{r@{\,}l@{\qquad}r@{\,}l}
0\overset{\prime\prime}{,}45&\sin(\VIIIpallas+180^0\ 35')&+0\overset{\prime\prime}{,}27&\sin(3\VIIIpallas-2\VIIIsaturn+65^0\ 10')\\
+0{,}29&\sin(2\VIIIpallas+181\ 47)&+0{,}30&\sin(3\VIIIsaturn+207\ 41)\\
+1{,}78&\sin(\VIIIsaturn+140\ 25)&+1{,}05&\sin(\VIIIpallas-3\VIIIsaturn+163\ 1)\\
+0{,}32&\sin(\VIIIpallas+\VIIIsaturn+181\ 12)&+0{,}45&\sin(2\VIIIpallas-3\VIIIsaturn+154\ 50)\\
+0{,}41&\sin(\VIIIpallas-\VIIIsaturn+178\ 5)&+0{,}42&\sin(3\VIIIpallas-3\VIIIsaturn+173\ 25)\\
+0{,}11&\sin(2\VIIIpallas-\VIIIsaturn+158\ 28)&+0{,}21&\sin(\VIIIpallas-4\VIIIsaturn+166\ 29)\\
+2{,}01&\sin(2\VIIIsaturn+221\ 24)&+0{,}15&\sin(2\VIIIpallas-4\VIIIsaturn+159\ 55)\\
+3{,}35&\sin(\VIIIpallas-2\VIIIsaturn+124\ 44)&+0{,}11&\sin(3\VIIIpallas-4\VIIIsaturn+156\ 39).\}\\
+2{,}04&\sin(2\VIIIpallas-2\VIIIsaturn+178\ 31)&&
\end{array}
\]
\endgroup
\clearpage
\endgroup

\clearpage
\begingroup
\fancyhead[L]{\small POSTHUMOUS PAPERS AND CORRESPONDENCE}
\GaussNewcommand{\headrulewidth}{0pt}
\par\medskip
\Needspace{8\baselineskip}
\pdfbookmark[2]{[5] Nicolai to Gauss, 6 August 1814}{en-pallas-VIII-letter5}
\begin{center}
[5.]\par\medskip
\textsc{Nicolai} to \textsc{Gauss}, Seeberg, 6 August 1814.
\end{center}
\par\noindent\hspace*{\parindent}\{.\ .\ .\ .\ .\quad As for the perturbations of Pallas by Saturn, I have
yet to check them by calculating a few special perturbations
(since my return here I have done hardly any
numerical calculations, having occupied myself instead with some theoretical matters),
but I have gone over the whole course of the calculation once more
with care. I found no errors in it, as I might well have
predicted, knowing the care with which I had carried out
the whole calculation. The assumed sign
of the forces is also quite correct, for afterwards,
I no longer remember why, I too started from the assumption
\(\dfrac{x'-x}{\rho^3}-\dfrac{x'}{r^{\prime3}}\). I hope that for all the elements
you will find your coefficients in agreement with mine. I take further
reassurance as to the correctness of my equations from the fact
that the larger ones agree fairly well with my earlier calculation, which
\SourceLeaf{591}
was, after all, carried out by an entirely different method.
Still, I shall shortly calculate a couple of special perturbations from one opposition
to the next, and I hope to obtain close agreement
here too. Should this fail to occur, I would still be more inclined
to lay the blame on the numerical calculation of the equations than on
the equations themselves. Who knows whether the perturbations due to Mars might also worsen
the agreement of the Pallas oppositions observed so far, if only
slightly?\quad .\ .\ .\ .\ .\}

\par\medskip
\Needspace{8\baselineskip}
\pdfbookmark[2]{[6] Nicolai to Gauss, 18 March and 17 July 1815}{en-pallas-VIII-letters6}
\begin{center}
[6.]\par\medskip
\textsc{Nicolai} to \textsc{Gauss}, Seeberg, 18 March 1815.
\end{center}
\par\noindent\hspace*{\parindent}\{.\ .\ .\ .\ .\quad I shall shortly carry out your request to combine the two parts
of the perturbation of the epoch for Pallas and send you
the formulas. For the perturbation due to Jupiter this must have been quite
a neat piece of work.\quad .\ .\ .\ .\ .\}

\par\medskip
\Needspace{6\baselineskip}
\begin{center}
\textsc{Nicolai} to \textsc{Gauss}, Seeberg, 17 July 1815.
\end{center}
\par\noindent\hspace*{\parindent}\{Yesterday afternoon I worked on combining the two
parts of the perturbation of the epoch of Pallas by Saturn, and I
hasten to send you the equations I found. The equations
in the first part of the epoch that had no corresponding equations in the second
were all below \(0\overset{\prime\prime}{,}1\), so I have left them out of the
final equations for the epoch. In this new form
of the perturbation of the epoch, however, many a small equation \textls[100]{above} \(0\overset{\prime\prime}{,}1\)
whose separate parts are nonetheless \textls[100]{below} \(0\overset{\prime\prime}{,}1\) will be missing. This will often be the case
especially in your perturbations due to Jupiter. --- In the course of this work
I noticed that if the first part of the perturbation of the epoch is brought
into the same form as the second by adding \(90^0\) to the constant angle,
namely \(a\sin(\varphi+A)\), then, especially in the larger equations,
those constant angles differ little from one another. Is this
phenomenon mere chance, or does it have some theoretical basis?
--- and does something similar occur in the perturbations due to Jupiter?\quad .\ .\ .\ .\ .

\SourceLeaf{592}
\par\medskip
\Needspace{13\baselineskip}
\begin{center}
Complete perturbation of the epoch of Pallas by Saturn.\par
Annual change \(=-1\overset{\prime\prime}{,}31973\)
\end{center}
\begingroup
\small
\GaussNewcommand{\VIIIpallas}{\text{\GaussGlyph{26B4}{GaussPallas.pdf}}}
\GaussNewcommand{\VIIIsaturn}{\text{\GaussWasy{89}}}
\setlength{\arraycolsep}{2pt}
\GaussNewcommand{\arraystretch}{1.25}
\[
\begin{array}{r@{\,}l@{\qquad}r@{\,}l}
0\overset{\prime\prime}{,}83&\sin(\VIIIpallas+175^0\ 20')&+0\overset{\prime\prime}{,}50&\sin(3\VIIIpallas-2\VIIIsaturn+63^0\ 14')\\
+0{,}53&\sin(2\VIIIpallas+182\ 41)&+0{,}30&\sin(3\VIIIsaturn+207\ 41)\\
+1{,}78&\sin(\VIIIsaturn+140\ 25)&+2{,}41&\sin(\VIIIpallas-3\VIIIsaturn+169\ 38)\\
+0{,}47&\sin(\VIIIpallas+\VIIIsaturn+180\ 3)&+0{,}71&\sin(2\VIIIpallas-3\VIIIsaturn+162\ 17)\\
+0{,}61&\sin(\VIIIpallas-\VIIIsaturn+179\ 37)&+0{,}66&\sin(3\VIIIpallas-3\VIIIsaturn+172\ 34)\\
+0{,}18&\sin(2\VIIIpallas-\VIIIsaturn+161\ 42)&+0{,}46&\sin(\VIIIpallas-4\VIIIsaturn+187\ 14)\\
+2{,}01&\sin(2\VIIIsaturn+221\ 24)&+0{,}24&\sin(2\VIIIpallas-4\VIIIsaturn+164\ 16)\\
+7{,}26&\sin(\VIIIpallas-2\VIIIsaturn+124\ 36)&+0{,}15&\sin(3\VIIIpallas-4\VIIIsaturn+161\ 42).\}\\
+3{,}69&\sin(2\VIIIpallas-2\VIIIsaturn+178\ 30)&&
\end{array}
\]
\endgroup
\begin{center}
\rule{0.3\linewidth}{0.4pt}
\end{center}
\clearpage
\endgroup

\clearpage
\begingroup
\fancyhead[L]{\small POSTHUMOUS PAPERS AND CORRESPONDENCE}
\GaussNewcommand{\headrulewidth}{0pt}
\clearpage
\SourceLeaf{593}
\pdfbookmark[1]{Posthumous Papers IX. Perturbations of Pallas by Mars}{en-pallas-nachlass-IX}
\begin{center}
\large POSTHUMOUS PAPERS.
\par\bigskip
\Large [IX. PERTURBATIONS OF PALLAS\par BY MARS.]
\par\bigskip
\normalsize [1.]
\end{center}
\pdfbookmark[2]{[1]}{en-pallas-IX-fragment1}
\begingroup
\small
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\par\noindent\hspace*{\parindent}[The calculation of the perturbations due to Mars was begun in 1814 by essentially the same methods
already used for those due to Jupiter and Saturn. The disturbing forces
were expressed in rectangular coordinates, with the \(xy\)-plane placed in the plane of Pallas’s orbit and the
\(x\)-axis along its line of apsides. They were set down as follows (with the opposite sign
to that used in calculating the perturbations due to Saturn).
\[
\tag*{1)}
\begin{aligned}
\frac{x'-x}{\rho^3}-\frac{x'}{r^{\prime3}}&=\xi,\\[.6em]
\frac{y'-y}{\rho^3}-\frac{y'}{r^{\prime3}}&=\eta,\\[.6em]
\frac{z'}{\rho^3}-\frac{z'}{r^{\prime3}}&=\zeta,
\end{aligned}
\]
This gives, for\ example, the equations for the perturbations of the logarithm of the mean motion and of the eccentricity angle
(the only perturbations calculated).
\[
\tag*{2)}
\begin{aligned}
\frac{\mathrm{d}\log\mathrm{hyp}\,n}{\mathrm{d}M}
&=\frac{3\mu a^3\sin E}{r}\xi-\frac{3\mu a^3\cos\varphi\cos E}{r}\eta\\[.6em]
\frac{\mathrm{d}\varphi}{\mathrm{d}M}
&=-\mu aa\sin(v-\tilde\omega)\mathord{.}\cos E\mathord{.}\xi
  +\mu aa(1+\cos(v-\tilde\omega)\cos E)\eta.
\end{aligned}
\]
\par\noindent\hspace*{\parindent}The systems of elements assumed for the two planets are approximately as follows.
\begin{center}

\end{center}
\par\noindent\hspace*{\parindent}This gave the following relative positions of the orbits.
\begin{center}
\begingroup
\scriptsize\setlength{\tabcolsep}{1.1pt}
\GaussNewcommand{\IXmars}{\text{\raisebox{-0.2ex}{\GaussWasy{26}}}}
\GaussNewcommand{\IXpallas}{\text{\GaussGlyph{26B4}{GaussPallas.pdf}}}
%
\endgroup
\end{center}
\par\noindent\hfill74\textsuperscript{*}\par
\SourceLeaf{594}
\par\noindent\hspace*{\parindent}We then calculated \(\xi,\eta,\zeta\) for \(M\), and likewise\ for \(M'=0^0,\ 15^0,\ .\ .\ .\ .\ 345^0\), dividing the circumference for both
anomalies into 24 parts. The values in the following tables were thus obtained.]
\par\endgroup

\clearpage
\begin{landscape}
\begingroup
\scriptsize
\setlength{\tabcolsep}{2pt}
\GaussNewcommand{\arraystretch}{1.12}
\[\frac{x'-x}{\rho^3}\]
\begin{center}
%
\end{center}
\endgroup
\end{landscape}
\clearpage
\endgroup

\clearpage
\begingroup
\fancyhead[L]{\small POSTHUMOUS PAPERS AND CORRESPONDENCE}
\GaussNewcommand{\headrulewidth}{0pt}
\clearpage
\SourceLeaf{597}
\pdfbookmark[2]{[2]}{en-pallas-IX-fragment2}
\begin{center}[2.]\end{center}
\begingroup
\small
\par\noindent\hspace*{\parindent}[Next, for each value of \(M\), we interpolated with respect to \(M'\). To the expansions thus
obtained for the quantities \(\dfrac{x'-x}{\rho^3}\) etc. in multiples of \(M'\), we added the
following series, also obtained by interpolation.
\[
\begin{aligned}
\frac{x'}{r^{\prime3}}&=+0{,}0000010&&\\
&-0{,}33991\cos M' && +0{,}16616\sin M'\\
&-0{,}06321\cos 2M' && +0{,}03092\sin 2M'\\
&-0{,}00992\cos 3M' && +0{,}00486\sin 3M'\\
&-0{,}00146\cos 4M' && +0{,}00071\sin 4M'\\
&-0{,}00021\cos 5M' && +0{,}00010\sin 5M'\\
&-0{,}00003\cos 6M' && +0{,}00001\sin 6M'
\end{aligned}
\]
\[
\begin{aligned}
\frac{y'}{r^{\prime3}}&=+0{,}0000007&&\\
&-0{,}24476\cos M' && -0{,}31988\sin M'\\
&-0{,}04552\cos 2M' && -0{,}05953\sin 2M'\\
&-0{,}00714\cos 3M' && -0{,}00935\sin 3M'\\
&-0{,}00105\cos 4M' && -0{,}00137\sin 4M'\\
&-0{,}00015\cos 5M' && -0{,}00019\sin 5M'\\
&-0{,}00002\cos 6M' && -0{,}00003\sin 6M'
\end{aligned}
\]
\[
\begin{aligned}
\frac{z'}{r^{\prime3}}&=+0{,}0000003&&\\
&-0{,}09423\cos M' && +0{,}23149\sin M'\\
&-0{,}01752\cos 2M' && +0{,}04308\sin 2M'\\
&-0{,}00275\cos 3M' && +0{,}00676\sin 3M'\\
&-0{,}00040\cos 4M' && +0{,}00099\sin 4M'\\
&-0{,}00006\cos 5M' && +0{,}00014\sin 5M'\\
&-0{,}00001\cos 6M' && +0{,}00002\sin 6M'
\end{aligned}
\]
This gives the following results.
\par
\endgroup

\clearpage
\begin{landscape}
\begingroup
\scriptsize
\setlength{\tabcolsep}{2pt}
\GaussNewcommand{\arraystretch}{1.2}
\SourceLeaf{598}
\[\frac{x'-x}{\rho^3}-\frac{x'}{r^{\prime3}}\]
\begin{center}

\end{center}
\par\noindent\hspace*{\parindent}The logarithms of the coefficients are given here.]
\endgroup
\end{landscape}
\clearpage
\endgroup

\clearpage
\begingroup
\fancyhead[L]{\small POSTHUMOUS PAPERS AND CORRESPONDENCE}
\GaussNewcommand{\headrulewidth}{0pt}
\par\medskip
\Needspace{8\baselineskip}
\pdfbookmark[2]{[3]}{en-pallas-IX-fragment3}
\begin{center}[3.]\end{center}
\begingroup
\small
\GaussNewcommand{\IXmars}{\text{\raisebox{-0.2ex}{\GaussWasy{26}}}}
\GaussNewcommand{\IXpallas}{\text{\GaussGlyph{26B4}{GaussPallas.pdf}}}
\par\noindent\hspace*{\parindent}[Finally, multiplication by the factors in equations 2) gives the expressions for
\(\frac{\mathrm{d}\log\mathrm{hyp}\,n}{n\,\mathrm{d}t}\) and \(\frac{\mathrm{d}\varphi}{n\,\mathrm{d}t}\). The former, when integrated as on pages 523---524, gives
the perturbations of the logarithm of the semimajor axis and those of the first part of the epoch. The latter
gives those of \(\varphi\). The results were as follows.
\[
\begin{alignedat}{2}
\delta\log a&=1\sin(\IXmars-3\IXpallas+10^0\ 27'\ 49'')
&\mspace{4mu}\delta\!\int n\,\mathrm{d}t&=0\overset{\prime\prime}{,}18\sin(\IXmars-3\IXpallas+280^0\ 27'\ 49'')\\
&\quad+1\sin(\IXmars-2\IXpallas+202\ 20\ 18)
&&\enspace+0{,}16\sin(\IXmars-2\IXpallas+292\ 20\ 18)\\
&\quad+6\sin(\IXmars-\IXpallas+90\ 54\ 56)
&&\enspace+0{,}28\sin(\IXmars-\IXpallas+180\ 54\ 56)\\
&\quad+11\sin(2\IXmars-5\IXpallas+124\ 17\ 38)
&&\enspace+8{,}14\sin(2\IXmars-5\IXpallas+34\ 17\ 38)\\
&\quad+2\sin(2\IXmars-4\IXpallas+162\ 24\ 56)
&&\enspace+0{,}12\sin(2\IXmars-4\IXpallas+252\ 24\ 56)\\
&\quad+2\sin(3\IXmars-7\IXpallas+76\ 26\ 28)
&&\enspace+0{,}38\sin(3\IXmars-7\IXpallas+166\ 26\ 28)\\
&\quad+2\sin(4\IXmars-10\IXpallas+171\ 18\ 55)
&&\enspace+0{,}79\sin(4\IXmars-10\IXpallas+81\ 18\ 55)\\
&\quad+1\sin(5\IXmars-12\IXpallas+120\ 44\ 45)
&&\enspace+0{,}28\sin(5\IXmars-12\IXpallas+210\ 44\ 45).
\end{alignedat}
\]
\[
\begin{aligned}
\delta\varphi&=0\overset{\prime\prime}{,}15\sin(\IXmars+335^0\ 22'\ 13'')\\
&\quad+0{,}49\sin(2\IXmars-5\IXpallas+106\ 33\ 27).
\end{aligned}
\]
\begin{center}
\begin{tabular}{@{}lrl@{}}
Secular part of \(\delta\varphi\): & daily & \(-0\overset{\prime\prime}{,}000\,0059\)\\
& annually & \(-0\overset{\prime\prime}{,}00215\).\\
\end{tabular}
\end{center}
\par\noindent\hspace*{\parindent}\(\delta\log a\) is given in units of the 7th decimal place. All equations are included whose magnitudes
reach one such unit or\ \(0\overset{\prime\prime}{,}10\), respectively.]
\par\smallskip\noindent VII.\hfill 75\par
\par\endgroup

\par\medskip
\SourceLeaf{600}
\Needspace{8\baselineskip}
\pdfbookmark[2]{[4]}{en-pallas-IX-fragment4}
\begin{center}[4.]\end{center}
\begingroup
\small
\par\noindent\hspace*{\parindent}[The series into which the quantities \(\frac{x'-x}{\rho^3}\), \(\frac{y'-y}{\rho^3}\), \(\frac{z'-z}{\rho^3}\) were expanded above
converge so slowly that, despite the smallness of the individual perturbation equations, 24 positions of Mars
and as many of Pallas had to be used as the basis of the calculation. Another procedure is possible here.
We multiply the quantities to be expanded by a factor \(\lambda\)
chosen so that the expansions of the products \(\frac{x'-x}{\rho^3}\lambda\) etc. converge as well as possible,
while the expansion of \(\lambda^{-1}\), though slowly convergent, can readily be carried as far as desired using analytical
formulas. The products \(\frac{x'-x}{\rho^3}\lambda\) etc. can then easily be expanded by interpolation,
using only a few positions of Mars, and the expansion of \(\lambda^{-1}\) can be continued with
little effort as far as seems necessary. Multiplying the two expansions then gives
the desired expansion of \(\frac{x'-x}{\rho^3}\) etc. This method can also serve to check the expansions obtained
by interpolation alone.
\par\noindent\hspace*{\parindent}The factor \(\lambda\) was determined in the following way.]
\par\endgroup
\clearpage
\endgroup

\clearpage
\begingroup
\fancyhead[L]{\small POSTHUMOUS PAPERS AND CORRESPONDENCE}
\GaussNewcommand{\headrulewidth}{0pt}
\par\medskip
\Needspace{8\baselineskip}
\pdfbookmark[2]{[5]}{en-pallas-IX-fragment5}
\begin{center}[5.]\end{center}
\begingroup
\small
\par\noindent\hspace*{\parindent}For the distance of Mars from Pallas, we find in general%
\HistoricalNoteEight{The numbers in braces \(\{\ \}\) are logarithms.]}:
\[
\begin{aligned}
\rho\rho={}&rr+\{9{,}442\,6583-10\}r\sin(v+234^0\ 14'\ 37\overset{\prime\prime}{,}09)\\
&+2{,}321\,6384\\
&+\bigl(-0{,}432\,7895+\{0{,}473\,2062\}r\sin(v+54^0\ 14'\ 37\overset{\prime\prime}{,}09)\bigr)
  \mathord{.}\cos E'\\
&+\{0{,}407\,0481\}r\sin(v+332^0\ 32'\ 2\overset{\prime\prime}{,}60)
  \mathord{.}\sin E'\\
&+\{8{,}304\,6988-10\}\cos E^{\prime2}.
\end{aligned}
\]
\par\noindent\hspace*{\parindent}For \(M=30^0\) this gives [--- for this value of the mean anomaly of
Pallas, the expansion of \(\frac{x'-x}{\rho^3}\), etc., in multiples of \(M'\) is given as
an example. It corresponds to the vertical columns headed \(M=30^0\)
in the tables on the preceding pages, apart from the quantities added there
\(\frac{x'}{r^{\prime3}}\) and \(\frac{y'}{r^{\prime3}}\)]
\[
\begin{aligned}
{[1]}\quad\rho\rho={}&\{8{,}304\,6988-10\}\bigl(335{,}1002\\
&-\{2{,}502\,7828\}\cos(E'-198^0\ 39'\ 45\overset{\prime\prime}{,}90)+\cos E^{\prime2}\bigr)\\
{[}={}&\{8{,}304\,6988-10\}(A-B\cos(E'-C)+\cos E^{\prime2}).
\end{aligned}
\]
\par\noindent\hspace*{\parindent}Now determine the roots \(E'\) of the equation \(\rho\rho=0\), which are
\SourceLeaf{601}all complex, and the corresponding values of \(M'\). Denote
by \(\varphi'\) the real part of that value of \(M'\) whose imaginary part is smallest.]
\par\noindent\hspace*{\parindent}To decompose the quantity
\[
A-B\cos(E'-C)+\cos E^{\prime2}
\]
into the factors
\[
[2]\quad(M-\cos(E'-\varphi))\mathord{.}(N-\cos(E'+\varphi))
\]
the following equations must be satisfied
\[
\begin{aligned}
{[3]}\quad MN&=A+\sin\varphi^2,\\
M\sin2\varphi&=B\sin(\varphi-C),\\
N\sin2\varphi&=B\sin(\varphi+C).
\end{aligned}
\]
In the example above, we obtain
\[
\begin{gathered}
\varphi=198^0\ 46'\ 43\overset{\prime\prime}{,}08,\\
\log M=0{,}023\,6709,\qquad
\log N=2{,}501\,6381.
\end{gathered}
\]
\par\noindent\hspace*{\parindent}Now set \(\frac1M=\sin\zeta\) [and we obtain for the required root]
\[
[4]\quad\cos(E'-\varphi)=\frac1{\sin\zeta},
\]
[from which we get
\[
\sin(E'-\varphi)=i\operatorname{cotang}\zeta
\]
and]
\[
\begin{aligned}
E'-M'={}&[e'\sin E'=]e'\sin(E'-\varphi)\mathord{.}\cos\varphi\\
&+e'\cos(E'-\varphi)\mathord{.}\sin\varphi\\
={}&\frac{e'\sin\varphi}{\sin\zeta}
  +e'\cos\varphi\mathord{.}i\operatorname{cotang}\zeta.
\end{aligned}
\]
\par\noindent\hspace*{\parindent}[Thus, by setting] \(\varphi-\frac{e'\sin\varphi}{\sin\zeta}=\varphi'\) [we obtain]
\[
[5]\quad M'-\varphi'=E'-\varphi-e'\cos\varphi\mathord{.}i\operatorname{cotang}\zeta.
\]
\par\noindent\hspace*{\parindent}[The required root of equation 4 evidently has
\begin{center}
\begin{tabular}{@{}ll@{}}
the real part & \(\varphi\),\\
the imaginary part & \(\operatorname{arc}\cos\frac1{\sin\zeta}\).\\
\end{tabular}
\end{center}
By equation 5, the required real part of \(M'\) is thus \(\varphi'\).
\par\noindent\hspace*{\parindent}From equation 5 we obtain]
\par\noindent\hfill75\textsuperscript{*}\par
\SourceLeaf{602}
\[
\begin{aligned}
\cos(M'-\varphi')\bigl[={}&\frac1{\sin\zeta}
 \cos(ie'\cos\varphi\operatorname{cotang}\zeta)\\
&+i\operatorname{cotang}\zeta\mathord{.}
 \sin(ie'\cos\varphi\operatorname{cotang}\zeta)\bigr]\\
={}&\tfrac12c^{e'\cos\varphi\operatorname{cotang}\zeta}\operatorname{tang}\tfrac12\zeta\\
&+\tfrac12c^{-e'\cos\varphi\operatorname{cotang}\zeta}\operatorname{cotang}\tfrac12\zeta,
\end{aligned}
\]
[where \(c\) is the base of the hyperbolic logarithms.
\par\noindent\hspace*{\parindent}If we set]
\[
\operatorname{tang}\tfrac12\zeta\mathord{.}c^{e'\cos\varphi\operatorname{cotang}\zeta}
 =\operatorname{tang}\tfrac12\zeta',
\]
then
\[
[\cos(M'-\varphi')=\frac1{\sin\zeta'}
\]
and the equation
\[
[6]\quad1-\sin\zeta'\cos(M'-\varphi')=0
\]
shares the root in question with the equation \(\rho\rho=0\). We therefore choose]
\(1-\sin\zeta'\cos(M'-\varphi')\) [as a] factor of \(\rho\rho\), namely
\[
\left(\frac1{\sin\zeta'}-\cos(M'-\varphi')\right)^{\frac32}=\lambda.
\]
\par\noindent\hspace*{\parindent}In our example
\begin{center}
\begingroup
\footnotesize
\setlength{\tabcolsep}{1.5pt}
\GaussNewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}l@{\quad}l@{\quad}l@{}}
\begin{tabular}[t]{@{}l@{\ }r@{}}
\(M\)\enspace .\,.\,.\,.\,.\,.\,.\,.\,.\,. & \(0{,}023\,6709\)\\
\(e'\)\enspace .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & \(4{,}283\,8772\)\\
\(\sin\varphi\)\enspace .\,.\,.\,.\,.\,.\,.\,. & \(9{,}507\,7380_n\)\\
\hline
\multicolumn{2}{@{}l@{}}{\(\log6535\overset{\prime\prime}{,}61=3{,}815\,2861_n\)}\\
\multicolumn{2}{@{}r@{}}{\(\varphi'=200^0\ 35'\ 38\overset{\prime\prime}{,}69\)}\\
\multicolumn{2}{@{}r@{}}{\(\zeta=71\ 15\ 15{,}57\)}\\
\end{tabular}
&
\begin{tabular}[t]{@{}l@{\ }r@{}}
\(\cos\varphi\)\enspace .\,.\,.\,.\,.\,.\,. & \(9{,}976\,2442_n\)\\
\(ke'\)\enspace .\,.\,.\,.\,.\,.\,.\,. & \(8{,}605\,0264\)\\
\(\operatorname{cotang}\zeta\)\enspace .\,.\,.\,. & \(9{,}530\,6736\)\\
\hline
& \(8{,}111\,9442_n\)\\
& \(-0{,}012\,9403\)\\
\(\operatorname{tang}\tfrac12\zeta\)\enspace .\,.\,.\,.\,. & \(9{,}855\,3053\)\\
\hline
\(\operatorname{tang}\tfrac12\zeta'\)\enspace .\,.\,.\,. & \(9{,}842\,3650\)\\
\multicolumn{2}{@{}r@{}}{\(\zeta'=69^0\ 38'\ 44\overset{\prime\prime}{,}22\)}\\
\end{tabular}
&
\begin{tabular}[t]{@{}l@{}}
\\
\\
\(\log\sin\zeta'=9{,}9719987\)\\
\(\displaystyle\frac1{\sin\zeta'}=1{,}0665993\)\\
\end{tabular}
\end{tabular}
\endgroup
\end{center}
\par\endgroup

\clearpage
\endgroup

\clearpage
\begingroup
\fancyhead[L]{\small POSTHUMOUS PAPERS AND CORRESPONDENCE}
\GaussNewcommand{\headrulewidth}{0pt}
\par\medskip
\Needspace{8\baselineskip}
\pdfbookmark[2]{[6]}{en-pallas-IX-fragment6}
\begin{center}[6.]\end{center}
\begingroup
\small
\par\noindent\hspace*{\parindent}If we now expand \(\left(\frac{1}{\sin\zeta'}-\cos\psi\right)^{-\frac32}\)
into the series \(A^{(0)}+2A'\cos\psi+2A''\cos2\psi+2A'''\cos3\psi\) etc., we find
\[
\begin{array}{@{}l@{\quad}l@{\quad}l@{}}
A^{(0)}\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}0{,}84080&A^{\mathrm{V}}\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}0{,}33519&A^{\mathrm{X}}\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}9{,}66361\\
A'\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}0{,}77891&A^{\mathrm{VI}}\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}0{,}20648&A^{\mathrm{XI}}\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}9{,}52324\\
A''\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}0{,}68575&A^{\mathrm{VII}}\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}0{,}07434&A^{\mathrm{XII}}\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}9{,}38162\\
A'''\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}0{,}57721&A^{\mathrm{VIII}}\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}9{,}93947&A^{\mathrm{XIII}}\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}9{,}23889\\
A^{\mathrm{IV}}\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}0{,}45934&A^{\mathrm{IX}}\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}9{,}80243&A^{\mathrm{XIV}}\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}9{,}09521
\end{array}
\]
\SourceLeaf{603}
\par\noindent\hspace*{\parindent}The products of \(\frac{x'-x}{\rho^3}\), \(\frac{y'-y}{\rho^3}\),
\(\frac{z'-z}{\rho^3}\) with that quantity [\(\lambda\)] are represented [by
interpolation, after] \(M'-200^0\ 35'\ 38\overset{\prime\prime}{,}69=\psi\)
is substituted, as follows
\[
\begin{aligned}
{\left[\frac{x'-x}{\rho^3}\lambda=\right]}&\quad(8{,}94640_n)\\
&+(8{,}92305)\cos(\psi-309^0\ 24'\ 15'')\\
&+(7{,}35278)\cos(2\psi-295\ 29\ 24)\\
&+(5{,}91082)\cos(3\psi-93\ 32\ 27)\\
&+(4{,}50000)\cos(4\psi-296\ 3\ 31)
\end{aligned}
\]
\[
\begin{aligned}
{\left[\frac{y'-y}{\rho^3}\lambda=\right]}&\quad(9{,}02925_n)\\
&+(8{,}96770)\cos(\psi-39^0\ 29'\ 23'')\\
&+(7{,}37447)\cos(2\psi-8\ 34\ 22)\\
&+(5{,}88737)\cos(3\psi-165\ 50\ 39)\\
&+(5{,}00000)\cos(4\psi-314\ 29\ 37)
\end{aligned}
\]
\[
\begin{aligned}
{\left[\frac{z'-z}{\rho^3}\lambda=\right]}&\quad(7{,}69425)\\
&+(8{,}79987)\cos(\psi-271^0\ 54'\ 33'')\\
&+(7{,}14295)\cos(2\psi-251\ 37\ 53)\\
&+(5{,}67590)\cos(3\psi-55\ 51\ 49)\\
&+(4{,}55697)\cos(4\psi-153\ 56\ 1)
\end{aligned}
\]
\noindent[where the numbers in parentheses are logarithms to which \(-10\) is to be added].
\par\noindent\hspace*{\parindent}Multiplication [by
\(\lambda^{-1}=\left(\frac1{\sin\zeta'}-\cos\psi\right)^{-\frac32}\)] gives the following
after the result is expressed in terms of \(M'\) and expanded
\[
\begin{aligned}
{\left[\frac{x'-x}{\rho^3}=\right]}&\quad(9{,}45993_n)\\
&+(9{,}54466)\cos M'       &&+(9{,}44757)\sin M'\\
&+(9{,}16448_n)\cos2M'    &&+(9{,}51903_n)\sin2M'\\
&+(7{,}08889_n)\cos3M'    &&+(9{,}45197)\sin3M'\\
&+(8{,}92892)\cos4M'      &&+(9{,}30092_n)\sin4M'\\
&+(9{,}06522_n)\cos5M'    &&+(9{,}06415)\sin5M'\\
&+(9{,}05166)\cos6M'      &&+(8{,}68506_n)\sin6M'\\
&+(8{,}95782_n)\cos7M'    &&+(7{,}46949)\sin7M'\\
&+(8{,}79925)\cos8M'      &&+(8{,}34536)\sin8M'
\end{aligned}
\]
\SourceLeaf{604}
\[
\begin{aligned}
&+(8{,}56991_n)\cos9M'    &&+(8{,}50109_n)\sin9M'\\
&+(8{,}22969)\cos10M'     &&+(8{,}49485)\sin10M'\\
&+(7{,}53031_n)\cos11M'   &&+(8{,}40768_n)\sin11M'\\
&+(7{,}63370_n)\cos12M'   &&+(8{,}25866)\sin12M'
\end{aligned}
\]
\[
\begin{aligned}
{\left[\frac{y'-y}{\rho^3}=\right]}&\quad(9{,}47668_n)\\
&+(9{,}63967)\cos M'       &&+(8{,}50233)\sin M'\\
&+(9{,}51059_n)\cos2M'    &&+(9{,}02705_n)\sin2M'\\
&+(9{,}33294)\cos3M'      &&+(9{,}18213)\sin3M'\\
&+(9{,}07532_n)\cos4M'    &&+(9{,}20796_n)\sin4M'\\
&+(8{,}64959)\cos5M'      &&+(9{,}16074)\sin5M'\\
&+(7{,}62379)\cos6M'      &&+(9{,}04919_n)\sin6M'\\
&+(8{,}48920_n)\cos7M'    &&+(8{,}88525)\sin7M'\\
&+(8{,}60708)\cos8M'      &&+(8{,}65567_n)\sin8M'\\
&+(8{,}59196_n)\cos9M'    &&+(8{,}32031)\sin9M'\\
&+(8{,}50393)\cos10M'     &&+(7{,}65180_n)\sin10M'\\
&+(8{,}35819_n)\cos11M'   &&+(7{,}69297_n)\sin11M'\\
&+(8{,}15293)\cos12M'     &&+(7{,}95684)\sin12M'
\end{aligned}
\]
\[
\begin{aligned}
{\left[\frac{z'-z}{\rho^3}=\right]}&\quad(8{,}65205)\\
&+(9{,}08688_n)\cos M'    &&+(8{,}98816)\sin M'\\
&+(9{,}16022)\cos2M'      &&+(8{,}82869_n)\sin2M'\\
&+(9{,}13827_n)\cos3M'    &&+(8{,}22448)\sin3M'\\
&+(9{,}04085)\cos4M'      &&+(8{,}37898)\sin4M'\\
&+(8{,}87381_n)\cos5M'    &&+(8{,}67000_n)\sin5M'\\
&+(8{,}61892)\cos6M'      &&+(8{,}72664)\sin6M'\\
&+(8{,}19282_n)\cos7M'    &&+(8{,}68629_n)\sin7M'\\
&+(7{,}21494_n)\cos8M'    &&+(8{,}58000)\sin8M'\\
&+(8{,}03783)\cos9M'      &&+(8{,}41399_n)\sin9M'\\
&+(8{,}15116_n)\cos10M'   &&+(8{,}17837)\sin10M'\\
&+(8{,}13185)\cos11M'     &&+(7{,}82727_n)\sin11M'\\
&+(8{,}03916_n)\cos12M'   &&+(7{,}05565)\sin12M'.
\end{aligned}
\]
\endgroup

\clearpage
\endgroup

\clearpage
\begingroup
\fancyhead[L]{\small POSTHUMOUS PAPERS AND CORRESPONDENCE}
\GaussNewcommand{\headrulewidth}{0pt}
\SourceLeaf{605}
\par\medskip
\Needspace{8\baselineskip}
\pdfbookmark[2]{[7]}{en-pallas-IX-fragment7}
\begin{center}[7.]\end{center}
\begingroup
\small
\par\noindent\hspace*{\parindent}[The quantities \(M,N,\varphi\) must be calculated by approximation from equations 3 in
note [5]. The roots of the
equation \(\rho\rho=0\) can also be determined in the following way.]
\par\noindent\hspace*{\parindent}Solution of the equation
\[
a+b\cos2u=\cos(u+D)
\]
\noindent[where \(u\) is written for \(E'\) and the relations of the constants \(a,b,D\)
to those in equation 1 of note [5] are readily apparent].
\par\noindent\hspace*{\parindent}Set
\[
u=x+y,
\]
\noindent so that
\[
\begin{aligned}
a+b\cos2x\cos2y-\cos(D+x)\cos y&\\
{}+\sin y(\sin(D+x)-2b\sin2x\cos y)&=0.
\end{aligned}
\]
\par\noindent\hspace*{\parindent}If, then, as we may, we set
\[
\text{1)}\qquad 2b\sin2x\cos y=\sin(D+x),
\]
\noindent we obtain
\[
\text{2)}\qquad b\cos2x\cos2y-\cos(D+x)\cos y+a=0.
\]
\par\noindent\hspace*{\parindent}Substituting the value of \(\cos y\) from 1) into 2) gives
\[
4b\sin2x^2\mathord{.}(a-b\cos2x)=\cos2D-\cos2x,
\]
\noindent so, setting \(\cos2x=t\), we have
\[
\text{3)}\qquad 4b(1-t)(1+t)(a-bt)=\cos2D-t
\]
\noindent or, on expanding,
\[
\text{4)}\qquad 4bbt^3-4abtt+(1-4bb)t+4ab-\cos2D=0.
\]
\par\noindent\hspace*{\parindent}Form 3) is the most convenient for an indirect solution.
\par\noindent\hspace*{\parindent}Once \(x\) is found, \(y\) can be determined either from 1) by
the formula
\[
\cos y=\frac{\sin(D+x)}{2b\sin2x}
\]
\SourceLeaf{606}
\noindent or from 2) by the formula
\[
\cos y=\frac{(-a+b\cos2x)\sin2x}{\sin(D-x)}
\]
\noindent For \(x\), one can be certain of always obtaining a real value.
If a value greater than 1 is found for \(\cos y\), the imaginary
value of \(y\) is
\[
y=i\log\mathrm{hyp}\{\cos y+\BareRoot{(\cos y^2-1)}\}.
\]
\noindent If \(u\) denotes an eccentric anomaly and \(e\) the eccentricity,
the corresponding mean anomaly is
\[
\begin{aligned}
x-e\sin x\cos y+i\{&\log\mathrm{hyp}(\cos y+\BareRoot{(\cos y^2-1)})\\
&-e\cos x\BareRoot{(\cos y^2-1)}\}.
\end{aligned}
\]
\par\noindent\hspace*{\parindent}If
\[
a\cos(nM+A),\qquad a'\cos((n+1)M+A')
\]
\noindent are two consecutive terms of a series representing a function that becomes
infinite when \(a+b\cos2u=\cos(u+D)\), then
\[
\begin{gathered}
\mathrm{Limes}\,(A-A')=x-e\sin x\cos y\\
\mathrm{Limes}\,\frac a{a'}=\frac{\cos y+\BareRoot{(\cos y^2-1)}}{e\cos x\BareRoot{(\cos y^2-1)}},
\end{gathered}
\]
\noindent where \(c\) denotes the base of the hyperbolic logarithms. To make
the calculation easier, we can also set \(\cos y=\frac1{\sin\zeta}\), which gives
\[
\mathrm{Limes}\,\frac a{a'}=\frac{\mathrm{cotang}\,\frac12\zeta}{c^{e\cos x\,\mathrm{cotang}\,\zeta}}
\]
\noindent for the limit.
\par\noindent\hspace*{\parindent}[Thus, as above, for the factor
\(\lambda=\left(\frac1{\sin\zeta'}-\cos(M'-\varphi')\right)^{\frac32}\) we take the values
corresponding to the root of the equation \(\lambda=0\)
\[
\varphi'=x-\frac{e\sin x}{\sin\zeta}=\mathrm{Limes}\,(A-A')
\]
\[
\begin{gathered}
\frac1{\sin\zeta'}=\cos\left(i\log\mathrm{hyp}\,\mathrm{Limes}\,\frac a{a'}\right)\\
\text{or}\qquad \mathrm{cotang}\,\tfrac12\zeta'=\mathrm{Limes}\,\frac a{a'}\mathpunct{\cdot}\Biggr]
\end{gathered}
\]
\par\medskip\begin{center}\rule{4em}{.4pt}\end{center}
\endgroup

\clearpage
\endgroup

\clearpage
\begingroup
\fancyhead[L]{\small REMARKS}
\GaussNewcommand{\headrulewidth}{0pt}
\SourceLeaf{607}
\needspace{6\baselineskip}
\pdfbookmark[1]{Remarks on the perturbations of Pallas}{en-pallas-bemerkungen}
\begin{center}\large REMARKS.\end{center}
\begingroup
\GaussNewcommand{\BIntroJ}{\text{\mdseries\GaussWasy{88}}}
\GaussNewcommand{\BIntroP}{\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}}

\par\noindent\hspace*{\parindent}What survives in the posthumous papers from \textsc{Gauss}'s investigations into the perturbations of Pallas consists almost entirely of
numerical calculations without explanatory text. They are written on a great many loose slips,
which fill five archival boxes. The calculation of the oppositions and the comparison with the
observations were, however, often carried out by \textsc{Gauss} in his notebooks as well. The sheer amount of
material made it much harder to sort. It was finally possible, particularly by studying
the correspondence at the same time, to put the whole in coherent order.

\par\noindent\hspace*{\parindent}The passages from the correspondence (pp.~413—438) placed first above
make clear the historical course of \textsc{Gauss}'s investigations. Their connection with the text
printed later calls for the following remarks:

\medskip
\par\noindent\hspace*{\parindent}While calculating the perturbations of Ceres, \textsc{Gauss} conceived the plan of preparing a table
to facilitate expanding the disturbing function for all the minor planets discovered by then.
He wrote about it to \textsc{Olbers} on 3~September, 7~and 29~October 1805. There is also
a set of entries in Notebook B\,e on the method \textsc{Gauss} intended to use.
The table, whose calculation \textsc{Bessel} helped with, was completed and is among the posthumous papers.
\textsc{Gauss} then used other methods when calculating the perturbations of Pallas,
so the table was never used. It was therefore omitted from this edition.

\par\noindent\hspace*{\parindent}The letters to \textsc{Olbers} from January 1806 to October 1810 concern preliminary work on calculating
the perturbations. They deal partly with how precisely the observations can be represented
using the method of least squares, and partly with the analytical
foundations for expanding the disturbing function. At the end of October 1810, \textsc{Gauss} then began the first calculation
of the special perturbations of Pallas (printed on p.~473), which is the subject of the letters from
November 1810. The letter to \textsc{Olbers} of 13~December 1810 concerns the second calculation of the
special perturbations (p.~483). Those of August and October 1811 concern the first calculation of the general
perturbations (p.~489). In April 1812, \textsc{Gauss} began the second calculation of the general perturbations,
which was completed in July 1813. For the period from March 1812 to January 1813, the letter to
\textsc{Bessel} of 5~May 1812 and the letters from \textsc{Olbers} to \textsc{Gauss} are the only ones that could be printed, since the corresponding
letters from \textsc{Gauss} to \textsc{Olbers} have been lost. Among them is the one
in which \textsc{Gauss}, as in the letter to \textsc{Bessel} just mentioned, reports his discovery of the rational ratio
of the periods of revolution of Pallas and Jupiter. \textsc{Gauss} thus first made the discovery before
carrying out the second calculation of the general perturbations, in March or early April 1812,
when he had yet to calculate with the small divisor \(18\BIntroJ-7\BIntroP\). It remains unclear (but see
the remarks below on p.~604) how he found that rational ratio in this particular case. The notes
\par\smallskip\noindent VII.\hfill 76\par
\noindent\SourceLeaf{608}on the subject that were found in the posthumous papers and are printed on p.~558 date from later, in any case
\textls[120]{after} at least a large part of the second calculation had been carried out.

\par\noindent\hspace*{\parindent}\textsc{Gauss} took special care in comparing his results with the observations,
and, in particular, in determining the normal elements which, in conjunction with the calculated perturbations, represented the
observations as closely as possible. This gives a very clear picture of
how closely the observations agree with the theory. Most of the differences between the two
had already been published by \textsc{Gauss} himself (see vol.~VI). They are also found in the comparisons
with the oppositions and in the passages from the letters printed above. The comparisons with the oppositions
printed above alongside the determination of the perturbations are accompanied in the posthumous papers by
a great many further comparisons, including some for later oppositions. Some take Saturn's perturbations into account
and some omit them. Some use the old value of Jupiter's mass and others use an improved value.
The most complete comparison with the first 10 or 12 oppositions (1802 to 1817) survives in Notebook
Bf. It is omitted here because it offers no new method and its
results can be found in the letter to \textsc{Olbers} printed on p.~430. These comparisons with the oppositions
were made by \textsc{Gauss} both with his special perturbations, which he seems to have continued up to 1816,
and with the general perturbations. In calculating the magnitudes of the perturbations from
the expressions for the general perturbations, \textsc{Westphal}, \textsc{Encke}, and \textsc{Nicolai} gave him substantial
assistance. While the tables (p.~572) were still unfinished, groups of perturbation equations
were collected on small slips according to their magnitude and called »Manipel«. Each Manipel
(apart from the last) contained ten perturbation terms. For~example, the first Manipel for the
longitude of perihelion are as follows:

\needspace{19\baselineskip}
\begin{center}\textit{Longitude of perihelion.}\end{center}
\begingroup\small
\setlength{\arraycolsep}{3pt}
\begin{center}\textit{Manipel 1.}\end{center}
\[

\]
\endgroup
\begin{center}\textit{etc.}\end{center}

\par\noindent For each Manipel the individual perturbation terms were calculated and then the amounts of the
Manipel were added to find the total perturbations of each element. Special perturbations for later
years were also calculated by \textsc{Encke} (see~Berliner Astronomisches Jahrbuch für 1837—38).

\par\noindent\hspace*{\parindent}The first investigation of Jupiter's mass is printed on p.~561. The course of \textsc{Gauss}'s work
on this is shown by the correspondence on pp.~424—429. It is striking how accurately \textsc{Gauss} ultimately gives the value
of this quantity in his letter to \textsc{Olbers} of 24~July 1816 as \(\frac{1}{1030}\).

\par\noindent\hspace*{\parindent}The letters concerning the tables of perturbations by Jupiter printed on p.~572 date from
\SourceLeaf{609}February 1817 to March 1818. The first plan for such a table is already mentioned in the letter to \textsc{Olbers} of
8~April 1813, in which \textsc{Gauss} also expresses his intention to have the perturbations by Saturn and
Mars calculated.

\par\noindent\hspace*{\parindent}Hints about the development of his method, which we must take to have begun with the »Exposition d’une nouvelle méthode
etc.«, are found in the letters of 12~December 1813 and 25~September
1814. That he began the work intending to compete for the prize offered by the French Academy
is already clear from his writing it in French. How the
astronomical community's hopes that the prize would go to \textsc{Gauss} persisted for many years
and were ultimately disappointed is plain enough from the correspondence.
\endgroup
\endgroup

\begingroup
\fancyhead[L]{\small REMARKS}
\GaussNewcommand{\headrulewidth}{0pt}
\par\noindent\hspace*{\parindent}The following details should be noted.

\par\noindent\hspace*{\parindent}On [I.]: The passages from the letters are printed from the originals,
with the exception of the first letter to \textsc{Olbers} of 3 January 1806,
the original of which is at Pulkovo Observatory. The archive holds a copy
through the mediation of Mr C. \textsc{Schilling}-Bremen.
Concerning the letter from \textsc{Hansen} to \textsc{Gauss} dated 7 February 1843, it should be noted
that it is not \(\dfrac{p''}{p_1''\mu}\) but the mean
\(\frac12\left(\dfrac{p''}{p_1''\mu}+\dfrac{r''}{r_1''\mu}\right)\)
that gives the last-mentioned number \(9{,}791\,4946_n\). Hence it is not
\(\dfrac{p''}{p_1''\mu}\) that agrees with \(\dfrac{p'''}{p_1'''\mu}\)
but this mean. I owe this information to Mr J. \textsc{Kramer},
who recalculated the example.

\par\noindent\hspace*{\parindent}On [II.]: There are two unfinished drafts of the »Exposition d'une nouvelle méthode« etc.
in the posthumous papers. Only the first draft
bears the motto reproduced with the text. The first three »Sections« do not differ
substantially between the two drafts and are printed (pages 439--464) from the second
draft. The »Quatrième Section«, however, is entirely different in the two drafts
and is therefore printed from both. In the first draft it breaks off
in the middle of a sentence. A slip of paper found among the manuscripts bears
the following remark, signed »L[\textsc{isting}] 1855 Aug. 18«:
»This treatise, apparently quite ready for the press, which was found in the \((3+4)\)th volume
of \textsc{Crelle}'s Journal, appears [to] have to be dated to 1806 (at the latest),
inasmuch as the method of expansion in the »Quatrième Section«,
according to \textsc{Gauss}'s oral remarks, was written down earlier than the one
given by \textsc{Fourier} in Dec. 1806«, with the later addition:
»\textls[120]{However}, the passage in Art. 20 »pendant les années 1803 \ldots{} 1816«
places the time of composition after the latter year. It would also be of some interest
to trace the origin of the constants cited at the end of Art. 3.«

\par\noindent\hspace*{\parindent}The correspondence, however, shows that the first
draft in any event must be dated to about 1815, and the second, which deals with the subject mentioned by \textsc{Listing},
therefore to a still later date. The oral remarks by \textsc{Gauss} can refer
only to the fact that he had already carried out these investigations
and may have recorded them elsewhere. From a friendly source I received
some interesting information about \textsc{Gauss}'s proof of convergence.
The only point I can mention here is that \textsc{Poisson}'s analogous proof already
appeared as an extract in 1815 in the Bulletin of the Société philomatique, p. 90.
It is not impossible that \textsc{Gauss} knew of this extract when composing the second
draft and that this very extract may have prompted him to write down
the proof he had found earlier. As already mentioned, \textsc{Gauss} seems
to have undertaken the preparation of the »Exposition« intending to submit it for the
prize offered by the Paris Academy for the perturbations of Pallas.
The award of the prize was ultimately postponed until 1816
(see also the letter to \textsc{Olbers} of 8 January 1816, p. 427).
\endgroup

\begingroup
\fancyhead[L]{\small REMARKS}
\GaussNewcommand{\headrulewidth}{0pt}
\par\noindent\hspace*{\parindent}On [III.]--[IV.]: The calculations for the special perturbations are found
mostly on sheets and to a lesser extent in notebooks. The entire text
and some of the numbers had to be supplied. The following material was taken from the originals.
On pp. 473--474 are the formulas found on the sheets belonging to the second
\par\smallskip\noindent\hfill 76\textsuperscript{*}\par
\noindent\SourceLeaf{610}calculation of the special perturbations.
On pp. 475--482 are, with a few exceptions, the numbers scattered partly on sheets and partly in
two notebooks (B\,c and B\,d). Some of these numbers were supplemented.
The numbers for the second calculation, pp. 483--488, are found without accompanying text
but in sequence, in a bundle of sheets.

\par\noindent\hspace*{\parindent}On [V.]: Notes [1.]--[3.] and [5.] had to be freely reconstructed throughout,
since the posthumous papers contain no account of the method of calculation.
They contain only the sheets with the calculations, and it was only after deciphering them that
the method could be made clear. In this the editor drew on
some preliminary work by \textsc{Schering} and \textsc{Schur}, who had already deciphered several sheets
and indicated the meaning of some of the numbers. Some of
\textsc{Schering}'s notes also suggested that he might have
understood most of the calculations. Unfortunately, those
notes were too incomplete to use in preparing the edition.
The worked example [4.], which appears in a notebook and is printed with only minor
changes, served as a guide. The presentation is arranged
to follow the »Theoria interpolationis«, Vol. III, p. 265, since
this was probably the approach \textsc{Gauss} took at first.
The interesting investigation in the »Quatrième Section« of the »Exposition«, p. 465,
therefore does not come into play here. Its connection with the numerical
calculation is plain, however, when the integrations for determining the
coefficients of the series are performed by mechanical quadrature.

\par\noindent\hspace*{\parindent}Of the numerical values in note [6.], those on pp. 507--508
were found after a long search in a small notebook, Schedae (A\,n). Those on pp. 509--513
are on separate sheets. They had to be supplemented in several places. In the tables
for \(T\), \(V\), \(W\), pp. 509--511, some values are missing and have been left unsupplied.
The calculation of the perturbations themselves, notes [7.]--[12.], and the comparison with
the oppositions, note [13.], are on separate sheets. Only as much was
printed as appeared necessary for an account without gaps.

\par\noindent\hspace*{\parindent}One of the sheets containing the integration of the perturbations of the epoch
\(\varepsilon\) has the following short calculation. The first of the
numbers given is the mean motion of Pallas:
\begingroup
\GaussNewcommand{\BNoteJ}{\text{\mdseries\GaussWasy{88}}}
\GaussNewcommand{\BNoteP}{\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}}
\[
\begin{gathered}
\mathit{769\overset{\prime\prime}{,}202079}\\[3pt]
\textit{7 times this}=\mathit{5384\overset{\prime\prime}{,}414553}\\[3pt]
\underline{\mathit{18}\ \textit{m.\,m.}\ \BNoteJ=\mathit{5384{,}392272}}\\[3pt]
\mathit{18}\BNoteJ-\mathit{7}\BNoteP=-\mathit{0{,}022281}\\[3pt]
\BNoteJ\ \textit{sid. in one day}\ \mathit{299\overset{\prime\prime}{,}132904}.
\end{gathered}
\]
\endgroup
\par\noindent This seems to be the only indication of the first step in
\textsc{Gauss}'s discovery of the rational ratio of the two orbital periods. All that
can be inferred from it is that he had found the quantity \(18n'-7n\)
to be extremely small.

\par\noindent\hspace*{\parindent}For some of the underlying elements of Pallas, p. 508,
\textsc{Gauss} adopted slightly different values in the course of the calculation.
For example, in the integrations he used \(\tilde\omega-\AscendingNode=308^0\ 29'\ 23''\).
A few minor calculation errors have been corrected, but the calculation was not checked
because of the enormous amount of work involved.
\textsc{Gauss} seems to have carried out this first calculation of the general perturbations with less
care.
\clearpage
\endgroup

\clearpage
\begingroup
\fancyhead[L]{\small REMARKS}
\GaussNewcommand{\headrulewidth}{0pt}
\begingroup
\GaussNewcommand{\BJournalDay}[1]{{\upshape#1}}
\par\noindent\hspace*{\parindent}On [VI.]: In April 1812 \textsc{Gauss} began the second calculation of the
general perturbations. On a slip of paper,
\textsc{Gauss} kept the following journal-like notes on the extent of the individual calculations and the time they took.
Because of their particular interest, they are printed here as faithfully as possible
from the original, with only a few numbers omitted. The signs
\BJournalDay{☾}, \BJournalDay{♂}, \BJournalDay{☿}, \BJournalDay{♃},
\BJournalDay{♀}, \BJournalDay{♄}, \BJournalDay{☉} de\SourceLeaf{611}note, as usual, the
days of the week Monday, Tuesday etc. They made it possible to establish the year beyond doubt.
The entries »complete Aug. 15« etc. give the times
by which, according to the advance estimate on each occasion,
the expansion of the disturbing function was expected to be
complete.

\begin{center}\textit{Journal of calculations on the perturbations of Pallas.}\end{center}
\begingroup\small\itshape
\noindent [1812]
\begin{center}
\begin{tabular}{@{}cll@{}}
\BJournalDay{☉}&April 5.&Preparation of the positions of Jupiter\\
\BJournalDay{☿}&April 8.&Preparation of the positions of Pallas\\
\BJournalDay{♃}&April 9.&Table for \(\mathit{240}^0\)\\
\multicolumn{3}{@{}l@{}}{\(\left.\begin{array}{cl}
\text{\BJournalDay{♄}}&\textit{April 11.}\\
\text{\BJournalDay{☉}}&\textit{April 12.}\\
\text{\BJournalDay{☾}}&\textit{April 13.}
\end{array}\right\}\ \textit{Interpolation for}\ T,\ V,\ W\)}\\
\BJournalDay{♂}&April 14.&Table for \(\mathit{255}^0\)\\
\multicolumn{3}{@{}l@{}}{\(\left.\begin{array}{cl}
\text{\BJournalDay{☿}}&\textit{April 15.}\\
\text{\BJournalDay{♃}}&\textit{April 16.}\\
\text{\BJournalDay{♀}}&\textit{April 17.}
\end{array}\right\}\ \textit{Interpolation for}\ T,\ V,\ W\)}\\
\BJournalDay{♄}&April 18.&\begin{tabular}[t]{@{}l@{}}For the 22 remaining tables,\\\quad drew the grid.\end{tabular}\\
\BJournalDay{☉}&April 19.&\begin{tabular}[t]{@{}l@{}}The angular arguments for these.\\\quad 6336 D[igits].\end{tabular}
\end{tabular}
\end{center}
\noindent\BJournalDay{☾} April 20.—\BJournalDay{☉} April 26.\nobreak\hspace{.2em}\mbox{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}\hfill 12672 D.\par
\noindent\BJournalDay{☾} April 27.\nobreak\hspace{.2em}\mbox{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}\hfill 1728 D.\par
\noindent\BJournalDay{♂} April 28.\nobreak\hspace{.2em}\mbox{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}\hfill 2592 Dig.\par
\noindent\BJournalDay{☿} April 29.\nobreak\hspace{.2em}\mbox{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}\hfill 3168 Dig.\par
\noindent\BJournalDay{♃} April 30.\nobreak\hspace{.2em}\mbox{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}\hfill 2592\par
\[
\underbrace{
}_{\textstyle\textit{67536 [Digits] in 26 days}}
\]
\begin{center}2598\qquad in 1 day\par\smallskip\rule{.25\linewidth}{.3pt}\end{center}
\noindent The total will be:
\begin{center}
%
\end{center}
\noindent\hangindent=4em\hangafter=1 Jul. 20. First start on the perturbation of the logarithm of the semimajor axis.\par
\begin{center}
Completed this on Aug. 10. \BJournalDay{☾}\par
In 21 days\qquad 51040 digits\par\smallskip
\rule{.25\linewidth}{.3pt}\par\smallskip
Node, inclination and eccentricity completed on\par
25 Nov. \BJournalDay{☿}\par
107 days, about 140000 digits.
\end{center}
\endgroup
\clearpage
\endgroup

\clearpage
\begingroup
\fancyhead[L]{\small REMARKS}
\GaussNewcommand{\headrulewidth}{0pt}
\begingroup
\GaussNewcommand{\BVIJ}{\text{\mdseries\GaussWasy{88}}}
\GaussNewcommand{\BVIP}{\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}}
\GaussNewcommand{\BVIsin}{\mathop{\mathit{sin}}}
\par\noindent\hspace*{\parindent}The entire calculation was actually completed in July 1813. See the letter to
\textsc{Olbers}, p. 422.

\par\noindent\hspace*{\parindent}The sets of elements printed on p. 529, and the calculation of the
relative positions of the orbits, are in notebook Bc, as is the »preparation
of the positions of Jupiter and Pallas«, that is, the calculation, also mentioned on p. 529,
of the coordinates \(r\), \(v\); \(r'\), \(w'\), \(\beta'\), \(v'\).
The rest of the calculation is carried out in full on a large number of separate sheets,
from which the numbers in the tables on pp. 530--541 and those in the
worked examples for the argument \(5M'-2M\), pp. 542, 545, 548, 550, 552, were taken.
The final results for the perturbations on pp. 543--545,
546--547, 548--549, 550--552 (only \(\delta\log a\)), 553--554, 555--556
are again in the notebook just mentioned. Only the coefficients of
\(\delta\int n\,\mathrm{d}t\) had to be taken from the sheets.
Unfortunately, some terms in the expression for \(\delta\tilde\omega\), p. 547,
were inadvertently omitted. They are therefore given here:
\[

\]

\par\noindent\hspace*{\parindent}The numerical values in note [9.], p. 557, are on the separate
sheets among the integrations for the other equations. Some of the values
had to be supplied.

\par\noindent\hspace*{\parindent}Note [10.] deserves particular interest. It was assembled from
a few very brief notes on two unassuming slips of paper,
one of which
\SourceLeaf{614}comes from a bundle of loose slips said to have been found in \textsc{Gauss}'s wastepaper basket after his death.
The appearance of this slip lends some probability to that account of its origin.
Judging from its contents, however, one can hardly suppose that it was thrown into the basket
shortly before \textsc{Gauss}'s death. In the repeated examinations
of the posthumous papers, it was naturally difficult to avoid some disturbance
of the original order of the individual slips that had been found.
It is scarcely possible to establish with certainty when the two slips were written.
According to the »Journal of calculations on the perturbations of Pallas« printed above,
\textsc{Gauss} could only have learned between 20 July
and 10 August 1812 the numerical value of the coefficient
\(\alpha\) (p. 558), hence after writing the letter to
\textsc{Bessel}, p. 422, and before composing the passage in the »Exposition«, p. 472.
One circumstance that perhaps favours a later date for both slips is that
\textsc{Gauss} made a mistake when taking the numerical values from his
earlier calculations, assigning the constant \(A\) an incorrect value,
namely
\[
A=198^0\,39'\,8'',
\]
\noindent with which he finds
\[
\begin{aligned}
U&=324^0\,15'\,57''\\
\log C&=4{,}26300
\end{aligned}
\]
\noindent and for the period
\[
1026{,}17\ \text{revolutions of Pallas}=399{,}07\ \text{revolutions of Jupiter}.
\]

\par\noindent\hspace*{\parindent}The limits between which \(n\) and \(u\) oscillate (p. 559) were left uncalculated by
\textsc{Gauss}. The value of \(A\) given above would yield:
\[
\begin{array}{ccccc@{\ }l}
\text{for}&\text{the}&\text{limits}&\text{of}&n:&\dfrac{18}{7}n'\pm0\overset{\prime\prime}{,}07219\\[3pt]
\text{»}&\text{»}&\text{»}&\text{»}&u:&\pm37^0\,35'.
\end{array}
\]
\noindent The corrected values have been substituted in the printed text. The difference
is quite considerable. It must be borne in mind, however, that the whole result is very
uncertain, because the value of \(\mu\), and hence that of \(C\), is very difficult to determine with confidence.

\par\noindent\hspace*{\parindent}The originals contain only the equations on p. 558, lines 4,
6, 14 from the top and 8, 6, 5, 4, 3 from the bottom, and p. 559, line 5, as well as the numerical
values of \(\alpha\), \(A\), \(18\BVIJ-7\BVIP\), \(U\), \(14\alpha\), \(\mu\)
and the note »\textit{1026,17 revolutions of Pallas, 399,07 revolutions of Jupiter}«.

\par\noindent\hspace*{\parindent}The investigations on calculating the arguments with allowance for the
great equation, note [11.], are mostly on separate sheets,
the rest in notebook Bc. Only the expressions \(\mathrm{f}(u)\)
and \(\mathrm{F}(u)\), p. 559, were taken from the sheets, and only relations 1) and 3)
from the notebook. Here too the reconstruction had to be fairly free, as the
various surviving calculations give no clear indication of which method
\textsc{Gauss} ultimately regarded as most expedient. The detailed
auxiliary table mentioned on p. 560 is in notebook Bc. It seemed
unnecessary to print it. The numerical values for comparison with the oppositions, p. 560,
are likewise scattered through notebook Bc. The amounts of the perturbations here are calculated from the
Manipel mentioned above, with \textsc{Gauss} receiving assistance from \textsc{Wachter}.
The surviving calculations cover only the four elements treated on p. 560.

\par\noindent\hspace*{\parindent}Note [12.], which on p. 561 is inadvertently labelled [11.],
contains the comparison with the first nine oppositions, which \textsc{Gauss} mentions in
his letter to \textsc{Bessel} of 21 March 1843 (p. 438). It too is carried out on
separate sheets from which only the numbers could be taken. On those
sheets \textsc{Gauss} later added a few more numbers relating to
the tenth opposition. In addition to
\SourceLeaf{615}those printed here, there are, as mentioned at the beginning of these remarks,
very many further comparisons, also with later oppositions.
\par
\endgroup
\clearpage
\endgroup

\clearpage
\begingroup
\fancyhead[L]{\small REMARKS}
\GaussNewcommand{\headrulewidth}{0pt}
\par\noindent\hspace*{\parindent}On [VII.], the letter extracts are printed from the originals. The editor
is responsible for the whole of Note [2.]. The enormously extensive
calculations for these tables (see p. 429), together with the completed table itself, form
a packet of neatly arranged sheets. Many of them are in hands other than
\textsc{Gauss}'s, having been written by \textsc{Encke} and \textsc{Westphal}.

\par\noindent\hspace*{\parindent}On [VIII.], among the posthumous papers the material on the perturbations of Pallas by Saturn
contains nothing in \textsc{Gauss}'s hand. It consists solely of the original letters from
\textsc{Nicolai} to \textsc{Gauss}, together with some sheets in \textsc{Nicolai}'s hand.
Equations 1) and 2) in Note [1.] come from these sheets. The remaining
contents of that note were supplied. The relevant letter extracts
are printed in Notes [2.]--[6.]. The results for the perturbations are on
separate sheets that originally accompanied \textsc{Nicolai}'s letters
and are now filed among the boxes containing the Pallas perturbations in the posthumous papers.
The results are printed in a somewhat different order from that of the
original sheets. There they are arranged in Manipel, while the printed
text follows their original natural sequence.

\par\noindent\hspace*{\parindent}The complete calculation of these perturbations survives among \textsc{Nicolai}'s papers
at the Grand Ducal Observatory in Heidelberg, and Mr
\textsc{Valentiner} kindly allowed the undersigned
to inspect it. It bears the inscription »Geendigt den
20\textsuperscript{ten} April 1814.« We may perhaps still hope to see it published
in somewhat greater detail elsewhere. Such a publication would scarcely have been appropriate in \textsc{Gauss}'s Works.
\textsc{Nicolai} also carried out two calculations of the
Saturn perturbations. The first dealt only with the principal equations,
and its results are likewise preserved among the posthumous papers. The corresponding
letters from \textsc{Gauss} to \textsc{Nicolai} appear to have been lost. Mr
\textsc{Valentiner} at any rate informed me that \textsc{Nicolai}'s papers contain only
a series of letters from \textsc{Gauss} from a later period (from 1819 onward),
which Mr \textsc{Valentiner} has published (Briefe von C. F.
\textsc{Gauss} an B. \textsc{Nicolai}, Karlsruhe 1877). The letters from \textsc{Nicolai}
to \textsc{Gauss} appear to have survived in full and have yet to
be published.

\par\noindent\hspace*{\parindent}On [IX.], the formulas and numbers in Note [1.] are found partly in
notebook Bc, partly on loose sheets, and partly in a booklet entitled »Astronomische Rechnungen;
Angefangen im März 1814«, which otherwise deals with other subjects
and is therefore filed among the posthumous papers under »Beobachtungen und Rechnungen«.
The numbers in Notes [2.]--[3.] come from calculations that \textsc{Gauss} carried out on separate sheets
and left unfinished. Note [4.]
is the editor's work. [5.]--[6.] come from the booklet »Astronomische Rechnungen« mentioned above,
with some relations in Note [5.] also coming from a separate sheet. Finally, [7.] comes
from notebook Be, where the passage printed here is followed by a worked example
(for \(M=165^0\)).

\par\noindent\hspace*{\parindent}Notes [4.]--[7.] describe a very interesting
device for expanding the disturbing function. In the end \textsc{Gauss}
set it aside, since it seems to offer little saving
in numerical calculation. By this method
\textsc{Gauss} calculated the printed values for \(M=30^0\) and only
those for \(M=15^0\) and \(45^0\) besides.

\medskip
\par\noindent\hspace*{\parindent}We see that \textsc{Gauss} brought the enormous problem of calculating
the perturbations of Pallas within the limits of observational accuracy almost to completion.
Even today an astronomer would be reluctant to tackle it.
Only a few perturbation equations for Mars are missing.
It was all the more regrettable that this work has remained
unknown to this day. As the last of the printed letter extracts shows,
\textsc{Gauss} himself felt this keenly.

\par\noindent\hspace*{\parindent}It is very striking that \textsc{Gauss} never once mentions this investigation
in his scientific diary (or journal of notes, as he himself calls it), which Mr
F. \textsc{Klein} edited in the »Festschrift zur Feier des 150jährigen Bestehens der K. Ge%
\SourceLeaf{616}sellschaft der Wissenschaften zu Göttingen«, published in
1901.
For the years 1802--1804, the diary gives the following remark. »\textit{Annis
insequentibus 1802, 1803, 1804 occupationes astronomicae maximam otii partem
abstulerunt, calculi imprimis circa planetarum novorum theoriam instituti.
Unde evenit, quod hisce annis catalogus hicce neglectus est} \mbox{.\ .\ .\ .\ .\ .\ .}«
In these years fall \textsc{Gauss}'s studies of the two-body problem
(in preparation for the Theoria motus) and the perturbations of Ceres. It is curious
that \textsc{Gauss}'s engagement with astronomical calculations
always interrupted the keeping of the diary. For in
1810, when \textsc{Gauss} began working on Pallas,
another long gap begins. On 29 February 1812 he then writes »\textit{Catalogum
praecedentem per fata iniqua iterum interruptum initio anni 1812 resumimus}
\mbox{.\ .\ .\ .\ .}« He then mentions rediscovering the second (»zweiten«) proof
of the fundamental theorem of algebra, which he had found in November 1811
and subsequently forgotten in part because he had written nothing
down. Between this entry and the next one of 26 September
1812, which concerns the attraction of an ellipsoid, falls the
discovery of the rationality of the mean motions of Pallas and Jupiter.
The diary is entirely silent about this as well.

\par\noindent\hspace*{\parindent}\textsc{Gauss}'s investigations of the perturbations of Pallas
clearly still provide valuable material today. It would be highly
desirable to reduce the perturbation expressions to the present
epoch.
\par\nobreak\noindent\hfill\textsc{Brendel}.\par
\nobreak\vspace{3pt}\noindent\makebox[\linewidth]{\rule{.24\linewidth}{.4pt}}\par
\clearpage
\endgroup

\clearpage
\begingroup
\fancyhead[L]{\small THEORY OF THE MOTION OF THE MOON.}
\GaussNewcommand{\headrulewidth}{0pt}
\clearpage
\pdfbookmark[0]{Theory of the Motion of the Moon}{en-div-617-0}\hypertarget{en-div-617-0}{}\zlabel{en-div-617-0}\SourceLeaf{617}
\begin{center}
\vspace*{.15\textheight}
{\Large\bfseries THEORY OF THE MOTION OF THE MOON.\par}
\end{center}
\vspace{.28\textheight}
\par\noindent\hfill 77\textsuperscript{*}\par

\clearpage
\SourceLeaf{619}
\begin{center}
{\large POSTHUMOUS PAPERS.\par}
\bigskip
{\Large\bfseries THEORY OF THE MOTION OF THE MOON.\par}
\bigskip
FIRST SECTION.
\medskip

\textit{Fundamental equations for the motion of the Moon.}
\bigskip

{\large Preliminary remarks.\par}
\end{center}

\par\noindent\hspace*{\parindent}Of the forces that influence the motion of the Moon, we consider here
only the gravitational attractions of the Earth, the Sun, and the Moon, which
we regard as concentrated at the centers of gravity of these celestial bodies. In
fact, the effects of the other planets are so extraordinarily small that
they entirely escape even the most delicate observations. The spheroidal
figure of the Earth, which modifies the latter assumption, likewise
gives rise to only a couple of equations amounting to a few seconds of arc. Moreover,
these circumstances can easily be taken into account as well, once the
motion of the Moon has been examined with these effects set aside.

\par\noindent\hspace*{\parindent}We shall also assume the motion of the Earth around the Sun to be elliptical
and set aside its perturbations by the Moon and the planets.
We therefore also regard the Earth's orbit around the Sun as lying
in a fixed plane (i.e. one that remains constantly parallel to itself),
and neglect both the gradual displacement
\SourceLeaf{620}of the plane itself, caused by the action of the planets,
and the periodic deviations of the Earth from it, which result from the
combined perturbations of the planets and the Moon. For all these
circumstances produce changes in the motion of the Moon around the Earth that
are imperceptible in themselves and may quite properly be left to a separate
investigation.

\par\noindent\hspace*{\parindent}To find the fundamental equations, we first refer the
positions of the Moon, Earth, and Sun in space to three fixed
planes that intersect at right angles at an entirely arbitrary point, or rather
at a point left unspecified, in space. We place one
of these planes parallel to the ecliptic and denote the distances
of the Moon, Earth, and Sun from it at any time \(t\) by
\(z,z',z''\), respectively. These distances are taken as positive on the side on which
the north pole of the ecliptic lies and as negative on the opposite side. We place the
second plane perpendicular to the first, so that the
line of intersection passes through the point on the celestial sphere where the vernal equinox
lies at a specified time \(T\). We denote the distances of the Moon, Earth, and
Sun from this plane, taken as positive on the side on which the
summer solstice point lies, by \(y,y',y''\). Finally, the
third plane is perpendicular to the two previous planes, and its line of intersection
with the first passes through the summer solstice point. We take the distances of the
Moon, Earth, and Sun from this plane as positive on the side of the
vernal equinox point and negative on the opposite side,
and denote them by \(x,x',x''\).

\par\noindent\hspace*{\parindent}Let the distances of the Earth from the Sun, of the Moon from the
Sun, and of the Moon from the Earth be \(R,R',R''\), respectively, and the masses of the Moon,
Earth, and Sun be \(m,m',m''\), respectively. The familiar principles of
dynamics then give the following six fundamental equations
\[
\begin{aligned}
0&=\frac{\mathrm{dd}x}{\mathrm{d}t^2}
  +\frac{m'(x-x')}{R''^3}+\frac{m''(x-x'')}{R'^3}\\[4pt]
0&=\frac{\mathrm{dd}y}{\mathrm{d}t^2}
  +\frac{m'(y-y')}{R''^3}+\frac{m''(x-x'')}{R'^3}\\[4pt]
0&=\frac{\mathrm{dd}z}{\mathrm{d}t^2}
  +\frac{m'(z-z')}{R''^3}+\frac{m''(z-z'')}{R'^3}
\end{aligned}
\]
\SourceLeaf{621}
\[
\begin{aligned}
0&=\frac{\mathrm{dd}x'}{\mathrm{d}t^2}
  +\frac{m(x'-x)}{R''^3}+\frac{m''(x'-x'')}{R^3}\\[4pt]
0&=\frac{\mathrm{dd}y'}{\mathrm{d}t^2}
  +\frac{m(y'-y)}{R''^3}+\frac{m''(y'-y'')}{R^3}\\[4pt]
0&=\frac{\mathrm{dd}z'}{\mathrm{d}t^2}
  +\frac{m(z'-z)}{R''^3}+\frac{m''(z'-z'')}{R^3}
  \mathpunct{\raisebox{.4ex}{.}}
\end{aligned}
\]
\clearpage
\endgroup

\clearpage
\begingroup
\fancyhead[L]{\small THEORY OF THE MOTION OF THE MOON.}
\GaussNewcommand{\headrulewidth}{0pt}
\par\noindent From this it follows that
\[
\begin{aligned}
0&=\frac{\mathrm{dd}(x-x')}{\mathrm{d}t^2}
  +\frac{(m+m')(x-x')}{R''^3}\\
 &\qquad+m''\left\{\frac{x-x'}{R'^3}
  -(x''-x')\left(\frac{1}{R'^3}-\frac{1}{R^3}\right)\right\}\\[5pt]
0&=\frac{\mathrm{dd}(y-y')}{\mathrm{d}t^2}
  +\frac{(m+m')(y-y')}{R''^3}\\
 &\qquad+m''\left\{\frac{y-y'}{R'^3}
  -(y''-y')\left(\frac{1}{R'^3}-\frac{1}{R^3}\right)\right\}\\[5pt]
0&=\frac{\mathrm{dd}(z-z')}{\mathrm{d}t^2}
  +\frac{(m+m')(z-z')}{R''^3}\\
 &\qquad+m''\left\{\frac{z-z'}{R'^3}
  -(z''-z')\left(\frac{1}{R'^3}-\frac{1}{R^3}\right)\right\}
  \mathpunct{\raisebox{.4ex}{.}}
\end{aligned}
\]

\par\noindent\hspace*{\parindent}Finally, we denote the longitudes of the Moon and the Sun, as seen from
the center of the Earth and reckoned from the point of the vernal equinox at time \(T\),
by \(v\), \(V\), respectively, and the latitude of the Moon by \(\beta\), and set
\(\operatorname{tang}\beta=\theta\), \(R''\cos\beta=r\), \(\frac{1}{r}=p\). It follows
readily from these assumptions that
\[
\begin{array}{lll}
x-x'=r\cos v=\dfrac{\cos v}{p},&
y-y'=\dfrac{\sin v}{p},&z-z'=\dfrac{\theta}{p}\\[5pt]
x''-x'=R\cos V,&y''-y'=R\sin V,&
\end{array}
\]
\noindent\(z''-z'=0\) (since we assume that the latitude of the Sun \(=0\)).

\par\noindent\hspace*{\parindent}Substituting these values into the above equations, we obtain
the following new equations:
\[
\begin{aligned}
0&=-\frac{\cos v\, .\,\mathrm{dd}p}{pp\,\mathrm{d}t^2}
  +\frac{2\cos v\, .\,\mathrm{d}p^2}{p^3\mathrm{d}t^2}
  +\frac{2\sin v\, .\,\mathrm{d}p\mathrm{d}v}{pp\,\mathrm{d}t^2}\\
 &\qquad-\frac{\sin v\, .\,\mathrm{dd}v}{p\,\mathrm{d}t^2}
  -\frac{\cos v\, .\,\mathrm{d}v^2}{p\,\mathrm{d}t^2}
  +\frac{(m+m')pp\cos v}{(1+\theta\theta)^{\frac{3}{2}}}\\
 &\qquad+m''\left\{\frac{\cos v}{pR'^3}
  -R\cos V\left(\frac{1}{R'^3}-\frac{1}{R^3}\right)\right\}\\[6pt]
0&=-\frac{\sin v\, .\,\mathrm{dd}p}{pp\,\mathrm{d}t^2}
  +\frac{2\sin v\, .\,\mathrm{d}p^2}{p^3\mathrm{d}t^2}
  -\frac{2\cos v\, .\,\mathrm{d}p\mathrm{d}v}{pp\,\mathrm{d}t^2}\\
 &\qquad+\frac{\cos v\, .\,\mathrm{dd}v}{p\,\mathrm{d}t^2}
  -\frac{\sin v\, .\,\mathrm{d}v^2}{p\,\mathrm{d}t^2}
  +\frac{(m+m')pp\sin v}{(1+\theta\theta)^{\frac{3}{2}}}\\
 &\qquad+m''\left\{\frac{\sin v}{pR'^3}
  -R\sin V\left(\frac{1}{R'^3}-\frac{1}{R^3}\right)\right\}\\[6pt]
0&=-\frac{\theta\mathrm{dd}p}{pp\,\mathrm{d}t^2}
  +\frac{2\theta\mathrm{d}p^2}{p^3\mathrm{d}t^2}
  -\frac{2\mathrm{d}p\mathrm{d}\theta}{pp\,\mathrm{d}t^2}
  +\frac{\mathrm{dd}\theta}{p\,\mathrm{d}t^2}\\
 &\qquad+\frac{(m+m')pp\theta}{(1+\theta\theta)^{\frac{3}{2}}}
  +\frac{m''\theta}{pR'^3}\mathpunct{\raisebox{.4ex}{.}}
\end{aligned}
\]

\par\noindent\hspace*{\parindent}Combining these equations gives us the following:
\[
\begin{aligned}
0&=-\frac{\mathrm{dd}p}{\mathrm{d}t^2}
  +\frac{2\mathrm{d}p^2}{p\,\mathrm{d}t^2}
  -\frac{p\,\mathrm{d}v^2}{\mathrm{d}t^2}
  +\frac{(m+m')p^4}{(1+\theta\theta)^{\frac{3}{2}}}\\
 &\qquad+m''\left\{\frac{p}{R'^3}
  -Rpp\cos(v-V)\left(\frac{1}{R'^3}-\frac{1}{R^3}\right)\right\}
\end{aligned}
\]
\SourceLeaf{622}
\[
\begin{aligned}
0&=-\frac{2\mathrm{d}p\mathrm{d}v}{p\,\mathrm{d}t^2}
  +\frac{\mathrm{dd}v}{\mathrm{d}t^2}
  +m''Rp\sin(v-V)\left(\frac{1}{R'^3}-\frac{1}{R^3}\right)\\[5pt]
0&=\frac{\mathrm{dd}\theta}{\mathrm{d}t^2}
  +\frac{\theta\mathrm{d}v^2}{\mathrm{d}t^2}
  -\frac{2\mathrm{d}p\mathrm{d}\theta}{p\,\mathrm{d}t^2}\\
 &\qquad+m''\theta Rp\cos(v-V)\left(\frac{1}{R'^3}-\frac{1}{R^3}\right)
  \mathpunct{\raisebox{.4ex}{.}}
\end{aligned}
\]

\par\noindent If we in turn put
\(\dfrac{\mathrm{dd}p}{\mathrm{d}t^2}
 =\dfrac{\mathrm{d}v^2}{\mathrm{d}t^2}
 \left(\dfrac{\mathrm{dd}p}{\mathrm{d}v^2}
 -\dfrac{\mathrm{dd}t}{\mathrm{d}v^2}\dfrac{\mathrm{d}p}{\mathrm{d}t}\right)\),
\(\dfrac{\mathrm{dd}v}{\mathrm{d}t^2}
 =-\dfrac{\mathrm{d}v^3}{\mathrm{d}t^3}
 \dfrac{\mathrm{dd}t}{\mathrm{d}v^2}\),
\(\dfrac{\mathrm{dd}\theta}{\mathrm{d}t^2}
 =\dfrac{\mathrm{d}v^2}{\mathrm{d}t^2}
 \left(\dfrac{\mathrm{dd}\theta}{\mathrm{d}v^2}
 -\dfrac{\mathrm{dd}t}{\mathrm{d}v^2}\dfrac{\mathrm{d}\theta}{\mathrm{d}t}\right)\),
by the principles of integral calculus, and for brevity take the mean motion
of the Moon in longitude \(=u\), and hence
\(\dfrac{\mathrm{d}u}{\mathrm{d}t}=\mathit{Const.}\), [as well as]
\[
\begin{aligned}
m''\frac{\mathrm{d}t^2}{\mathrm{d}u^2}Rp
 \left(\frac{1}{R'^3}-\frac{1}{R^3}\right)\sin 2(v-V)&=\pi\\[5pt]
m''\frac{\mathrm{d}t^2}{\mathrm{d}u^2}Rp
 \left(\frac{1}{R'^3}-\frac{1}{R^3}\right)\cos 2(v-V)&=\omega\\[5pt]
\omega-m''\frac{\mathrm{d}t^2}{\mathrm{d}u^2}\frac{1}{R'^3}&=\psi,
\end{aligned}
\]
\noindent our equations become:
\[
\begin{aligned}
0&=\frac{\mathrm{dd}p}{\mathrm{d}v^2}
  -\frac{\mathrm{dd}u}{\mathrm{d}v^2}\frac{\mathrm{d}p}{\mathrm{d}u}
  -\frac{2\mathrm{d}p^2}{p\,\mathrm{d}v^2}+p\\
 &\qquad-\frac{p^4(m+m')}{(1+\theta\theta)^{\frac{3}{2}}}
  \frac{\mathrm{d}t^2}{\mathrm{d}u^2}\frac{\mathrm{d}u^2}{\mathrm{d}v^2}
  +p\psi\frac{\mathrm{d}u^2}{\mathrm{d}v^2}\\[5pt]
0&=\frac{2\mathrm{d}p}{p\,\mathrm{d}v}
  +\frac{\mathrm{dd}u}{\mathrm{d}v^2}\frac{\mathrm{d}v}{\mathrm{d}u}
  -\frac{\mathrm{d}u^2}{\mathrm{d}v^2}\pi\\[5pt]
0&=\frac{\mathrm{dd}\theta}{\mathrm{d}v^2}
  -\frac{\mathrm{dd}u}{\mathrm{d}v^2}\frac{\mathrm{d}\theta}{\mathrm{d}u}
  -\frac{2\mathrm{d}p\mathrm{d}\theta}{p\,\mathrm{d}v^2}
  +\theta+\theta\frac{\mathrm{d}u^2}{\mathrm{d}v^2}\omega.
\end{aligned}
\]

\par\noindent Finally, if we use the second equation to eliminate
\(\dfrac{\mathrm{dd}u}{\mathrm{d}v^2}\) from the first and third, we obtain the following three
\textls[100]{fundamental equations}:
\[
\begin{aligned}
\mathrm{I.}\qquad0&=\frac{\mathrm{dd}p}{\mathrm{d}v^2}+p
 -p^4\frac{\mathrm{d}u^2}{\mathrm{d}v^2}
 \left\{\frac{(m+m')}{(1+\theta\theta)^{\frac{3}{2}}}
 \frac{\mathrm{d}t^2}{\mathrm{d}u^2}\right.\\
 &\hspace{9em}\left.-\frac{\psi}{p^3}
 +\frac{\mathrm{d}p}{p^4\mathrm{d}v}\pi\right\}\\[6pt]
\mathrm{II.}\qquad0&=\frac{\mathrm{dd}u}{\mathrm{d}v^2}\frac{\mathrm{d}v}{\mathrm{d}u}
 +\frac{2\mathrm{d}p}{p\,\mathrm{d}v}
 -\frac{\mathrm{d}u^2}{\mathrm{d}v^2}\pi\\[6pt]
\mathrm{III.}\qquad0&=\frac{\mathrm{dd}\theta}{\mathrm{d}v^2}+\theta
 +\left(\theta\omega-\frac{\mathrm{d}\theta}{\mathrm{d}v}\pi\right)
 \frac{\mathrm{d}u^2}{\mathrm{d}v^2}\mathpunct{\raisebox{.4ex}{.}}
\end{aligned}
\]
\begin{center}\rule{.9in}{.35pt}\end{center}
\clearpage
\endgroup

\clearpage
\begingroup
\fancyhead[L]{\small THEORY OF THE MOTION OF THE MOON.}
\GaussNewcommand{\headrulewidth}{0pt}
\SourceLeaf{623}
\section*{SECOND SECTION.}
\begin{center}
\itshape Integration of the fundamental equations, with the perturbing
forces of the Sun set aside.
\end{center}

\par\noindent\hspace*{\parindent}\textls[120]{Theorem from integral calculus:}

\par\noindent\hspace*{\parindent}The integral of the second-order differential equation
\[
0=\frac{\mathrm{dd}w}{\mathrm{d}v^2}+\alpha\alpha w+Z,
\]
\noindent where \(Z\) denotes a function of \(v\) and \(\alpha\alpha\) a constant
positive quantity, is
\[
\begin{aligned}
\alpha w&=\cos\alpha v\int\sin\alpha v\mathpunct{.}\,Z\mathrm{d}v
 -\sin\alpha v\int\cos\alpha v\mathpunct{.}\,Z\mathrm{d}v\\
 &\qquad+\mathit{Const.}\sin(\alpha v+\mathit{Const.}).
\end{aligned}
\]

\par\noindent\hspace*{\parindent}Thus, if \(Z=a+b\sin\beta v+c\sin\gamma v+\mathrm{etc.}\), we have
\[
\begin{aligned}
w&=-\frac{a}{\alpha\alpha}+\frac{b}{\beta\beta-\alpha\alpha}\sin\beta v
 +\frac{c}{\gamma\gamma-\alpha\alpha}\sin\gamma v\\
 &\qquad+\mathrm{etc.}+\mathit{Const.}\sin(\alpha v+C.).
\end{aligned}
\]

\par\noindent Or, if \(Z=a+b\cos\beta v+c\cos\gamma v+\mathrm{etc.}\), we have
\[
\begin{aligned}
w&=-\frac{a}{\alpha\alpha}+\frac{b}{\beta\beta-\alpha\alpha}\cos\beta v
 +\frac{c}{\gamma\gamma-\alpha\alpha}\cos\gamma v\\
 &\qquad+\mathrm{etc.}+\mathit{Const.}\cos(\alpha v+C.).
\end{aligned}
\]

\par\noindent\hspace*{\parindent}If, on the other hand, \(Z\) contained a term \(a\cos\alpha v\), the corresponding term to be put in
\(w\) would be \(-\tfrac12\frac{av\sin\alpha v}{\alpha}
-\tfrac14\frac{a\cos\alpha v}{\alpha\alpha}\), or, for a term
\(a\sin\alpha v\) in \(Z\), the term appearing in \(w\) would be
\(\tfrac12\frac{av\cos\alpha v}{\alpha}
-\tfrac14\frac{a\sin\alpha v}{\alpha\alpha}\mathpunct{\raisebox{.4ex}{.}}\)
Thus, if it is known a priori that \(w\) can contain no circular arcs,
\(Z\) can contain neither a sine nor a cosine of \(\alpha v\).

\par\noindent\hspace*{\parindent}We observe that each of the fundamental equations above consists of two
parts, one of which contains the quantities \(\pi,\omega,\psi\) as a factor,
while the other is independent of them. If the motion of the Moon
were unperturbed by the Sun, the first parts would drop out, and the
inte\SourceLeaf{624}gration\marginpar{\scriptsize VII.\quad78} would then present no difficulty. We also see from the theorem above
that the integration could be carried out even with those first terms retained,
if we could express them as functions of \(v\). But this cannot be done
without already knowing the motion of the Moon.
Fortunately, the effects of the Sun are quite small.
The greatest periodic equation for the longitude of the Moon
amounts to only \(1\tfrac13\) degrees, and the apogee of the Moon, which
would remain fixed without the action of the Sun, acquires from it
only a slow prograde motion, whose ratio to the mean motion of the
Moon is 1 to 118. The retrograde motion of the node is still smaller.
Without these circumstances, calculating the motion
of the Moon would exceed the powers of analysis. These circumstances make it possible
to approach the true motion of the Moon in successive steps. We
first substitute the purely elliptic motion of the Moon in the parts that depend on \(\pi,\omega,\psi\),
and derive a first approximation to the motion from this.
We then use this motion in those same parts in place of the elliptic motion
to obtain a more accurate determination, repeating these successive
improvements as often as the desired degree of accuracy
requires.

\par\noindent\hspace*{\parindent}After these preliminary remarks, we first take up the equations above
with the quantities \(\pi,\omega,\psi\) set aside, in order to
obtain the elliptic motion. In doing so we may also neglect quantities
that depend on higher powers of the eccentricity and
inclination.

\par\noindent\hspace*{\parindent}The third equation here becomes
\[
\frac{\mathrm{dd}\theta}{\mathrm{d}v^2}+\theta=0,
\]
\noindent whose integral is (exactly)
\[
\theta=g\sin\lambda,\quad\text{so that}\quad\lambda=v+\mathit{Const.}
\]
\noindent This shows that the orbit of the Moon, viewed from the center of the Earth,
[is] a great circle whose inclination to the ecliptic has
tangent \(g\). The longitude of the node \(=-\mathit{Const.}\), or, equivalently, \(\lambda\)
is the argument of latitude\HistoricalNoteEight{But reckoned along the ecliptic,
not along the orbit of the Moon.]}.

\SourceLeaf{625}
\par\noindent\hspace*{\parindent}The second equation becomes
\[
0=\frac{\mathrm{dd}u}{\mathrm{d}v\mathrm{d}u}
 +\frac{2\mathrm{d}p}{p\mathrm{d}v},
\]
\noindent from which we get
\[
\log\frac{pp\mathrm{d}u}{\mathrm{d}v}=\log\mathit{Const.},
\]
\noindent hence
\[
\frac{pp\mathrm{d}u}{\mathrm{d}v}=\mathit{Const.}=A.
\]
\noindent The first equation accordingly becomes
\[
0=\frac{\mathrm{dd}p}{\mathrm{d}v^2}+p-AAk(1+\theta\theta)^{-\frac32},
\]
\noindent if for brevity we set \(\frac{(m+m')\mathrm{d}t^2}{\mathrm{d}u^2}=k\).
Hence, substituting the value of \(\theta\) given above and neglecting the higher
powers of \(g\), we obtain
\[
0=\frac{\mathrm{dd}p}{\mathrm{d}v^2}+p
-AAk\left(1-\tfrac34gg+\tfrac34gg\cos2\lambda\right).
\]
\noindent From this we obtain \(p=AAk(1-\tfrac34gg)(1-e\cos M-\tfrac14gg\cos2\lambda)\).
Thus, for the constant part of \(p\), we set \(AAk(1-\tfrac34gg)=h\) and obtain
\[
\begin{aligned}
p&=h(1-e\cos M-\tfrac14gg\cos2\lambda)\\[5pt]
\log p&=\log h-\tfrac14ee-e\cos M-\tfrac14ee\cos2M-\tfrac14gg\cos2\lambda\\[5pt]
\log pp\frac{\mathrm{d}u}{\mathrm{d}v}
 &=\log A=\tfrac12\log h-\tfrac12\log k+\tfrac38gg\\[5pt]
\log\frac{\mathrm{d}u}{\mathrm{d}v}
 &=-\tfrac32\log h-\tfrac12\log k+\tfrac12ee+\tfrac38gg\\
 &\qquad+2e\cos M+\tfrac12ee\cos2M+\tfrac12gg\cos2\lambda\\[5pt]
\frac{\mathrm{d}u}{\mathrm{d}v}
 &=h^{-\frac32}k^{-\frac12}(1+\tfrac32ee+\tfrac38gg)\\
 &\qquad(1+2e\cos M+\tfrac32ee\cos2M+\tfrac12gg\cos2\lambda),
\end{aligned}
\]
\noindent consequently
\[
1+ee+\tfrac14gg=hk^{\frac13}
\]
\noindent and
\[
u=v+2e\sin M+\tfrac34ee\sin2M+\tfrac14gg\sin2\lambda,
\]
\noindent where we have neglected all quantities containing higher powers of
\(e\) and \(g\). Incidentally, here \(e\) is evidently a constant to be determined from
observations (the eccentricity), and \(M\) is the
true anomaly\HistoricalNoteEight{But reckoned along the ecliptic,
not along the orbit of the Moon.]} \(=v-\mathit{Const.}\), so that
\(\mathit{Const.}\) [is] the invariable longitude of the apogee.

\par\medskip\noindent\hfill\rule{.19\textwidth}{.3pt}\hfill\mbox{}\par
\noindent\hfill 78\textsuperscript{*}\par
\clearpage
\endgroup

\clearpage
\begingroup
\fancyhead[L]{\small THEORY OF THE MOTION OF THE MOON.}
\GaussNewcommand{\headrulewidth}{0pt}
\SourceLeaf{626}
\section*{THIRD SECTION.}
\begin{center}
\itshape First approximation.
\end{center}

\par\noindent\hspace*{\parindent}Our first task here is to determine \(m''\).
From the theory of elliptic motion it is known that, if we regard the
motion of the Earth about the Sun solely as a result of the attractive forces of these
two celestial bodies, and set the mean motion of the Sun \(=nu\) and
[the] mean distance of the Earth from the Sun \(=B\), the following relation holds.
\[
m'+m''=nnB^3\frac{\mathrm{d}u^2}{\mathrm{d}t^2};
\]
\noindent Thus, setting \(\dfrac{m'}{m''}=\mu\), a ratio known with sufficient
accuracy \(\left(=\dfrac{1}{365412}\right)\), we obtain
\[
m''=nnB^3\frac{\mathrm{d}u^2}{\mathrm{d}t^2}\frac{1}{1+\mu}
\mathpunct{\raisebox{.4ex}{.}}
\]
\noindent Furthermore,
\[
R'=\BareRoot{\left(RR-\frac{2R}{p}\cos(v-V)+\frac{1+\theta\theta}{pp}\right)}
\]
\noindent or, omitting higher powers of \(\dfrac{1}{R}\) and \(\theta\),
\[
\begin{aligned}
\frac{1}{R'^3}&=\frac{1}{R^3}\left\{1+\frac{3\cos(v-V)}{Rp}\right.\\
&\qquad\left.+\frac{15}{4}\frac{1}{RRpp}(1+\cos2(v-V))
-\frac32\frac{1}{RRpp}\right\}\mathpunct{\raisebox{.4ex}{.}}
\end{aligned}
\]
\noindent This gives
\[
\begin{aligned}
\pi&=\frac{nn}{1+\mu}\frac{B^3}{R^3}\left\{\frac32\sin2(v-V)\right.\\
&\qquad\left.+\frac{1}{Rp}\left(\frac38\sin(v-V)+\frac{15}{8}\sin3(v-V)\right)\right\}\\[5pt]
\omega&=\frac{nn}{1+\mu}\frac{B^3}{R^3}\left\{\frac32+\frac32\cos2(v-V)\right.\\
&\qquad\left.+\frac{1}{Rp}\left(\frac{33}{8}\cos(v-V)+\frac{15}{8}\cos3(v-V)\right)\right\}\\[5pt]
\psi&=\frac{nn}{1+\mu}\frac{B^3}{R^3}\left\{\frac12+\frac32\cos2(v-V)\right.\\
&\qquad\left.+\frac{1}{Rp}\left(\frac98\cos(v-V)+\frac{15}{8}\cos3(v-V)\right)\right\}
\mathpunct{\raisebox{.4ex}{.}}
\end{aligned}
\]
\SourceLeaf{627}
\noindent Finally, if we set the eccentricity of the Sun \(=\varepsilon\) and the mean
anomaly \(=a\), we have
\[
\frac{R}{B}=1+\tfrac12\varepsilon\varepsilon+\varepsilon\cos a
-\tfrac12\varepsilon\varepsilon\cos2a,
\]
\noindent hence
\[
\frac{B^3}{R^3}=1+\tfrac32\varepsilon\varepsilon-3\varepsilon\cos a
+\tfrac92\varepsilon\varepsilon\cos2a,
\]
\noindent and
\[
V=nu-2\varepsilon\sin a+\tfrac54\varepsilon\varepsilon\sin2a.
\]

\par\noindent\hspace*{\parindent}We further note that when substituting elliptic motion
in the terms \(\sin\lambda\) and \(\cos M\), we must keep the symbols \(\lambda\), \(M\)
undetermined. The substitution of \(v-\mathit{Const.}\)
for them is impermissible. The perturbation by the Sun might well impart
to the node and the apogee a motion with a nonperiodic component,
so that \(\lambda\) and \(M\) would take the form \(\zeta v-\mathit{Const.}\),
where \(\zeta\) would differ little from unity.
In that case the assumption of elliptic motion would be altogether false
if we changed \(\lambda\) from \(=\zeta v-\mathit{Const.}\) to \(=v-\mathit{Const.}\),
because this difference would accumulate.
We therefore leave the arguments \(\lambda\) and \(M\) undetermined. More precisely,
we set \(\lambda=\zeta v-\mathit{Const.}\), \(M=\eta v-\mathit{Const.}\),
so that \(\zeta\), \(\eta\) denote coefficients whose value in the absence of the perturbation
by the Sun would be \(=1\) and now remains undetermined
until the calculation settles it.

\par\noindent\hspace*{\parindent}If in this first approximation we set aside the
terms in the third equation that contain \(\dfrac{nn}{R}\), \(nn\varepsilon\) and \(nne\),
the equation becomes
\[
\begin{aligned}
0&=\frac{\mathrm{dd}\theta}{\mathrm{d}v^2}+(1+\tfrac32nn)\theta\\
&\qquad+\tfrac32nn\left(\theta\cos2(v-V)
-\frac{\mathrm{d}\theta}{\mathrm{d}v}\sin2(v-V)\right);
\end{aligned}
\]
\noindent Here we may put for \(V\) the expression \(nv[+\mathit{Const.}]\).
Thus, writing for \(v-nv[-\mathit{Const.}]\) the symbol \(E\) and for
\(\theta\) the expression \(g\sin\lambda\), we obtain
\[
0=\frac{\mathrm{dd}\theta}{\mathrm{d}v^2}+(1+\tfrac32nn)\theta
-\tfrac32nng\sin(2E-\lambda).
\]

\par\noindent\hspace*{\parindent}This equation immediately shows that the expression
\(\lambda=v-\mathit{Const.}\) must be replaced by
\(=v\BareRoot{(1+\tfrac32nn)}-\mathit{Const.}\).
Thus \(\dfrac{\mathrm{d}\lambda}{\mathrm{d}v}=1+\tfrac34nn\), or the
node has a retrograde motion whose ratio to the mean motion
of the Moon is \(\tfrac34nn:1\). From this follows the first approximate
\SourceLeaf{628}value
\[
\theta=g\sin\lambda+(\tfrac38n+\tfrac{3}{32}nn)g\sin(2E-\lambda).
\]

\par\noindent\hspace*{\parindent}To see what numerical coefficients this first
approximation gives, we note that according to observation
\[
\begin{array}{r@{\;}c@{\;}r}
\log n&=&8{,}873\,9096\\
\log nn&=&7{,}747\,8192\\
\log\tfrac34&=&9{,}875\,0613\\\cline{2-3}
&&7{,}622\,8805
\end{array}
\]
\noindent so that \(\tfrac34nn=0{,}004\,1964\,35\), while the observations give
\(\dfrac{\mathrm{d}\lambda}{\mathrm{d}v}=1{,}004\,0218\,706\).

\par\noindent\hspace*{\parindent}Furthermore, \(g\) in arcseconds is \(=18567\overset{\prime\prime}{,}933\).
\[
\begin{array}{r@{\;}c@{\;}r@{\qquad}r@{\;}c@{\;}r}
\log&=&4{,}268\,7636&&&4{,}268\,7636\\
\log\tfrac38n&=&8{,}447\,9409&\log\tfrac{3}{32}nn&=&6{,}719\,7905\\\cline{2-3}\cline{5-6}
&&2{,}716\,7045&&&0{,}988\,5541\\[3pt]
&&520\overset{\prime\prime}{,}840&&&+9\overset{\prime\prime}{,}740
\end{array}
\]
\noindent The coefficient is therefore \(=530\overset{\prime\prime}{,}580\), which, after a
reduction to be explained below, agrees exactly with the observations.
\clearpage
\endgroup

\clearpage
\begingroup
\fancyhead[L]{\small THEORY OF THE MOTION OF THE MOON.}
\GaussNewcommand{\headrulewidth}{0pt}
\par\noindent\hspace*{\parindent}The second equation becomes
\[
\begin{aligned}
0={}&\frac{\mathrm{dd}u}{\mathrm{d}v\,\mathrm{d}u}
+\frac{2\mathrm{d}p}{p\,\mathrm{d}v}
-\tfrac32nn\frac{B^3}{R^3}\frac{\mathrm{d}u^2}{\mathrm{d}v^2}\Bigl\{\sin2E\Bigl[+2\varepsilon\sin(2E+a)\\
&\qquad-2\varepsilon\sin(2E-a)\Bigr]\Bigr\}.
\end{aligned}
\]
\noindent For \(\dfrac{B^3}{R^3}\) we write \(1-3\varepsilon\cos a\)
(we may regard the apogee of the Sun as stationary, so that
\(a=nv-\mathit{Const.}\)). For \(\dfrac{\mathrm{d}u^2}{\mathrm{d}v^2}\)
we write \(1+4e\cos M\). Consequently,
\[
\begin{aligned}
0={}&\frac{\mathrm{dd}u}{\mathrm{d}v\,\mathrm{d}u}
+\frac{2\mathrm{d}p}{p\,\mathrm{d}v}-\tfrac32nn\Bigl\{\sin2E\\
&\qquad+2e\sin(2E+M)+2e\sin(2E-M)\\
&\qquad+\tfrac12\varepsilon\sin(2E+a)-\tfrac72\varepsilon\sin(2E-a)\Bigr\},
\end{aligned}
\]
\noindent hence
\[
\begin{aligned}
\log\frac{pp\mathrm{d}u}{\mathrm{d}v}={}&\log A-(\tfrac34nn+\tfrac34n^3)\cos2E\\
&-nne\cos(2E+M)-(3nne+6n^3e)\cos(2E-M)\\
&\Bigl[-\tfrac38nn\varepsilon\cos(2E+a)
+\tfrac{21}{8}nn\varepsilon\cos(2E-a)\Bigr].
\end{aligned}
\]
\noindent We omit here the terms that contain \(\varepsilon\), because these
coefficients are still only of the 3\textsuperscript{rd} order after integration.
This gives
\SourceLeaf{629}
\[
\begin{aligned}
\frac{pp\mathrm{d}u}{\mathrm{d}v}={}&A\Bigl\{1-\tfrac34nn\cos2E-3nne\cos(2E-M)\\
&-nne\cos(2E+M)\\
&\Bigl[\mathbin{\vcenter{\hbox{\rule{.33em}{.04em}\kern.025em\rule{.33em}{.04em}}}}
\tfrac38nn\varepsilon\cos(2E+a)
+\tfrac{21}{8}nn\varepsilon\cos(2E-a)\Bigr]\Bigr\}.
\end{aligned}
\]
\noindent Furthermore,
\[
\begin{aligned}
\psi={}&nn\Bigl(\tfrac12+\tfrac32\cos2E-\tfrac32\varepsilon\cos a\\
&\Bigl[+\tfrac34\varepsilon\cos(2E+a)-\tfrac{21}{4}\varepsilon\cos(2E-a)\Bigr]\Bigr)
\end{aligned}
\]
\noindent and putting for \(p\) the expression \(h(1-e\cos M)\),
\[
\begin{aligned}
\frac{\psi}{p^3}={}&\frac{nn}{h^3}\Bigl\{\tfrac12+\tfrac32e\cos M+\tfrac32\cos2E
-\tfrac32\varepsilon\cos a\\
&+\tfrac94e\cos(2E+M)+\tfrac94\cos(2E-M)\\
&\Bigl[+\tfrac34\varepsilon\cos(2E+a)-\tfrac{21}{4}\varepsilon\cos(2E-a)\Bigr]\Bigr\};
\end{aligned}
\]
\noindent finally,
\[
\pi=\tfrac32nn\sin2E
\]
\[
\frac{\mathrm{d}p}{p^4\,\mathrm{d}v}\pi
=\frac{nn}{h^3}\Bigl\{\tfrac34e\cos(2E-M)-\tfrac34e\cos(2E+M)\Bigr\}.
\]
\noindent This gives the first equation.
\[
\begin{aligned}
0={}&\frac{\mathrm{dd}p}{\mathrm{d}v^2}+p-AA\Bigl\{1-\tfrac32nn\cos2E\\
&-6nne\cos(2E-M)-2nne\cos(2E+M)\\
&\Bigl[-\tfrac34nn\varepsilon\cos(2E+a)+\tfrac{21}{4}nn\varepsilon\cos(2E-a)\Bigr]\Bigr\}\\
&\times\Bigl\{k(1-\tfrac34gg+\tfrac34gg\cos2\lambda)\\
&-\frac{nn}{h^3}\Bigl(\tfrac12+\tfrac32e\cos M+\tfrac32\cos2E
-\tfrac32\varepsilon\cos a\\
&+3e\cos(2E+M)+\tfrac32e\cos(2E-M)\\
&\Bigl[+\tfrac34\varepsilon\cos(2E+a)-\tfrac{21}{4}\varepsilon\cos(2E-a)\Bigr)\Bigr]\Bigr\}.
\end{aligned}
\]
\noindent If we put for \(\dfrac1{h^3}\) the value found above,
\(k(1-3ee-\tfrac34gg)\), and neglect the higher powers, we finally obtain
\[
\begin{aligned}
0={}&\frac{\mathrm{dd}p}{\mathrm{d}v^2}+p-AAk(1-\tfrac12nn-\tfrac34gg)\\
&\Bigl\{1+\tfrac34gg\cos2\lambda-\tfrac32nne\cos M-3nn\cos2E\\
&+\tfrac32nn\varepsilon\cos a-\tfrac{15}{2}nne\cos(2E-M)-5nne\cos(2E+M)\\
&\Bigl[-\tfrac32nn\varepsilon\cos(2E+a)+\tfrac{21}{2}nn\varepsilon\cos(2E-a)\Bigr]\Bigr\}.
\end{aligned}
\]
\noindent The integration at once shows a prograde motion of the
Moon’s apogee, since without it \(\dfrac{\mathrm{dd}p}{\mathrm{d}v^2}+p\)
could not contain the term \(\cos M\). Indeed, setting
\(\dfrac{\mathrm{d}M}{\mathrm{d}v}=\eta\), integration gives
\[
\begin{aligned}
p={}&AAk(1-\tfrac12nn-\tfrac34gg)\Bigl\{1-\tfrac14gg\cos2\lambda
+nn\cos2E+\tfrac32nn\varepsilon\cos a\\
&-\frac{15}{2}nne\frac{\cos(2E-M)}{1-(2-2n-\eta)^2}\\
&+\tfrac58nne\cos(2E+M)-\tfrac32nne\frac{\cos M}{1-\eta\eta}\\
&\Bigl[+\tfrac12nn\varepsilon\cos(2E+a)-\tfrac72nn\varepsilon\cos(2E-a)\Bigr]\Bigr\}\\
&+\mathit{Const.}\cos(v+\mathit{Const.}).
\end{aligned}
\]
\clearpage
\endgroup

\clearpage
\begingroup
\fancyhead[L]{\small THEORY OF THE MOTION OF THE MOON.}
\GaussNewcommand{\headrulewidth}{0pt}
\SourceLeaf{630}
\noindent Here we must have the coefficient of \(\cos M,\ =-e\),
so that \(\eta\eta=1-\tfrac32nn\) or \(\eta=1-\tfrac34nn\).
This value of \(\eta\) still differs considerably
from the true value, for reasons that will become apparent below. --- Furthermore,
we may set \(\mathit{Const.}\cos(v+\mathit{Const.})=0\) here,
since this integral equation already contains 2 arbitrary quantities
(\(e\) and \(M-\eta v\)), which can of course be determined
so as to represent the initial state exactly. If we retained the term
\(\mathit{Const.}\cos(v+\mathit{Const.})\), then at the second
refinement circular arcs would enter the value of \(p\), and at the
3\textsuperscript{rd} even squares of circular arcs, and~so~on, although
on closer examination these arcs in fact again give only periodic
equations and yield the same result as the assumption \(\mathit{Const.}=0\).
The preceding remark makes this expansion unnecessary. ---
We thus have
\[
 h=AAk(1-\tfrac12nn-\tfrac34gg)
\]
\[
\begin{aligned}
 p={}&h\Bigl\{1-\tfrac14gg\cos2\lambda+nn\cos2E+\tfrac32nn\varepsilon\cos a\\
 &-\tfrac{15}{8}ne\cos(2E-M)+\tfrac58nne\cos(2E+M)-e\cos M\\
 &\qquad\Bigl[+\tfrac12nn\varepsilon\cos(2E+a)
                  -\tfrac72nn\varepsilon\cos(2E-a)\Bigr]\Bigr\}
\end{aligned}
\]
\[
\begin{aligned}
 \log p={}&\log h-\tfrac14ee-\tfrac14gg\cos2\lambda+nn\cos2E
                  +\tfrac32nn\varepsilon\cos a\\
 &-\tfrac{15}{8}ne\cos(2E-M)+\tfrac98nne\cos(2E+M)
                  -e\cos M-\tfrac14ee\cos2M\\
 &\qquad\Bigl[+\tfrac12nn\varepsilon\cos(2E+a)
                  -\tfrac72nn\varepsilon\cos(2E-a)\Bigr]
\end{aligned}
\]
\[
\begin{aligned}
 \log\frac{\mathrm{d}u}{\mathrm{d}v}
   ={}&-\tfrac32\log h-\tfrac12\log k+\tfrac14nn+\tfrac38gg+\tfrac12ee\\
 &-\tfrac{11}{4}nn\cos2E+\tfrac{15}{4}ne\cos(2E-M)
                   -\tfrac{13}{4}nne\cos(2E+M)\\
 &+\tfrac12gg\cos2\lambda+2e\cos M+\tfrac12ee\cos2M-3nn\varepsilon\cos a\\
 &\qquad\Bigl[-\tfrac{11}{8}nn\varepsilon\cos(2E+a)
                   +\tfrac{77}{8}nn\varepsilon\cos(2E-a)\Bigr]
\end{aligned}
\]
\[
\begin{aligned}
 &\frac{\mathrm{d}u}{\mathrm{d}v}h^{\frac32}k^{\frac12}=\\
 &(1+\tfrac14nn+\tfrac38gg+\tfrac32ee)
       \Bigl\{1-\tfrac{11}{4}nn\cos2E\\
 &\qquad+\tfrac{15}{4}ne\cos(2E-M)-6nne\cos(2E+M)\\
 &\qquad+\tfrac12gg\cos2\lambda+2e\cos M
                         +\tfrac32ee\cos2M-3nn\varepsilon\cos a\\
 &\qquad\Bigl[-\tfrac{11}{8}nn\varepsilon\cos(2E+a)
                         +\tfrac{77}{8}nn\varepsilon\cos(2E-a)\Bigr]\Bigr\}.
\end{aligned}
\]
\par\noindent\hspace*{\parindent}Consequently,
\[
 h^3k=1+\tfrac12nn+\tfrac34gg+3ee
\]
\SourceLeaf{631}
\noindent and
\[
\begin{aligned}
 u={}&v-\tfrac{11}{8}nn\sin2E+\tfrac{15}{4}ne\sin(2E-M)-2nne\sin(2E+M)\\
 &+\tfrac14gg\sin2\lambda+2e\sin M+\tfrac34ee\sin2M-3n\varepsilon\sin a\\
 &\qquad\Bigl[-\tfrac{11}{16}nn\varepsilon\sin(2E+a)
                    +\tfrac{77}{16}nn\varepsilon\sin(2E-a)\Bigr].
\end{aligned}
\]
\par\noindent\hspace*{\parindent}To compare the numerical values of this first
approximation with the true values, we set down the following
calculations.
\[
\begin{array}{r@{\;}c@{\;}r@{\qquad}r@{\;}c@{\;}r}
 \log nn&=&7{,}747\,8192 &e&=&11340^{\prime\prime}\\
 \log1^{\prime\prime}&=&4{,}685\,5749 &\log e&=&4{,}054\,6131\\ \cline{2-3}
 &&3{,}062\,2443 &\log n&=&8{,}873\,9096\\ \cline{5-6}
 \log\frac{11}{8}&=&0{,}138\,3027 &&&2{,}928\,5227\\ \cline{2-3}
 &&3{,}200\,5470 &\log\frac{15}{4}&=&0{,}574\,0313\\ \cline{5-6}
 &&1586\overset{\prime\prime}{,}89 &&&3{,}502\,5540\\
 \multicolumn{2}{r}{\text{from obs.}}&1928^{\prime\prime}
                  &&&3180\overset{\prime\prime}{,}93\\
 &&&\multicolumn{2}{r}{\text{obs.}}&4695^{\prime\prime}
\end{array}
\]
\[
\begin{array}{r@{\;}c@{\;}r@{\qquad}r@{\;}c@{\;}r}
 \log e&=&4{,}054\,6131 &\varepsilon&=&0{,}016\,802\\
 \log ee&=&8{,}109\,2262 &\log\varepsilon&=&8{,}225\,3610\\
 &&4{,}685\,5749 &\log n&=&8{,}873\,9096\\ \cline{2-3}\cline{5-6}
 &&2{,}794\,8011 &&&7{,}099\,2706\\
 \log\tfrac34&=&9{,}875\,0613 &\log3&=&0{,}477\,1213\\ \cline{2-3}\cline{5-6}
 &&2{,}669\,8624 &&&7{,}576\,3919\\
 &&467\overset{\prime\prime}{,}59 &&&4{,}685\,5749\\ \cline{5-6}
 &&&&&2{,}890\,8170\\
 &&&&&777\overset{\prime\prime}{,}71\\
 &&&\multicolumn{2}{r}{\text{obs.}}&690^{\prime\prime}.
\end{array}
\]
\par\begin{center}\rule{.18\linewidth}{.4pt}\end{center}
\clearpage
\endgroup

\clearpage
\begingroup
\fancyhead[L]{\small THEORY OF THE MOTION OF THE MOON.}
\GaussNewcommand{\headrulewidth}{0pt}
\VIIInlineSourceHead{\SourceLeaf{632}}{626}{POSTHUMOUS PAPERS.}{}
\section*{FOURTH SECTION.}
\begin{center}
\itshape Second approximation for the latitude.
\end{center}

\par\noindent\hspace*{\parindent}In calculating the \textls[120]{latitude}, we omit from \(\omega\) and \(\pi\) the parts that
contain the factor \(\dfrac{1}{Rp}\). In the part of the third equation that contains the
perturbing forces, we substitute for \(\theta\) its value found above,
\(g\sin\lambda+\tfrac38ng(1+\tfrac14n)\sin(2E-\lambda)\), and for
\(\dfrac{\mathrm{d}\lambda}{\mathrm{d}v}\) the value \(1+\tfrac34nn\). This gives the equation
\[
\begin{aligned}
0={}&\frac{\mathrm{dd}\theta}{\mathrm{d}v^2}
+\theta\left(1+\frac32\frac{nn}{1+\mu}\frac{B^3}{R^3}
\frac{\mathrm{d}u^2}{\mathrm{d}v^2}\right)\\
&+\frac32\frac{nn}{1+\mu}g\frac{B^3}{R^3}\frac{\mathrm{d}u^2}{\mathrm{d}v^2}\Bigl\{\\
&\quad -(1+\tfrac38nn)\sin(2(v-V)-\lambda)
-\tfrac38nn\sin(2(v-V)+\lambda)\\
&\quad -\tfrac38n(1-\tfrac34n)\sin(\lambda+2nv-2V)\\
&\quad +\tfrac38nn\sin(4v-2V-2nv-\lambda)\Bigr\}.
\end{aligned}
\]

\par\noindent\hspace*{\parindent}We now have
\[
\begin{aligned}
V&=nu-2\varepsilon\sin a+\tfrac54\varepsilon\varepsilon\sin2a\\
 &=nv-2\varepsilon\sin a+\tfrac54\varepsilon\varepsilon\sin2a+2ne\sin M,
\end{aligned}
\]
\noindent where the terms of the 3\textsuperscript{rd} degree have been omitted.
Here \(a\) denotes \(nu-\mathrm{Apog.}\,\odot\), the mean anomaly of the Sun.
We shall, however, take it here to be \(nv-\mathrm{Apog.}\,\odot\), since the resulting
difference is only of the degree of the terms that we are
already neglecting. Substituting this value of \(V\) gives
\[
\begin{aligned}
2(v-V)-\lambda={}&2E-\lambda+4\varepsilon\sin a
-\tfrac52\varepsilon\varepsilon\sin2a-4ne\sin M
\end{aligned}
\]
\[
\begin{aligned}
\sin(2(v-V)-\lambda)={}&\sin(2E-\lambda)\mathbin{.}
(1-4\varepsilon\varepsilon+4\varepsilon\varepsilon\cos2a)\\
&+\cos(2E-\lambda)\mathbin{.}
(4\varepsilon\sin a-\tfrac52\varepsilon\varepsilon\sin2a-4ne\sin M)
\end{aligned}
\]
\noindent and hence our equation
\VIIInlineSourceHead{\SourceLeaf{633}}{}{THEORY OF THE MOTION OF THE MOON.}{627}
\[
\begin{aligned}
0={}&\frac{\mathrm{dd}\theta}{\mathrm{d}v^2}
+\theta\left(1+\frac32\frac{nn}{1+\mu}\frac{B^3}{R^3}
\frac{\mathrm{d}u^2}{\mathrm{d}v^2}\right)\\
&+\frac32\frac{nn}{1+\mu}g\frac{B^3}{R^3}\frac{\mathrm{d}u^2}{\mathrm{d}v^2}\Bigl\{\\
&\quad -(1+\tfrac38nn-4\varepsilon\varepsilon)\sin(2E-\lambda)
-\tfrac38nn\sin(2E+\lambda)\\
&\quad -\tfrac38n(1-\tfrac34n)\sin\lambda+\tfrac38nn\sin(4E-\lambda)\\
&\quad +2ne\sin(2E+M-\lambda)-2ne\sin(2E-M-\lambda)\\
&\quad -\tfrac34n\varepsilon\sin(\lambda+a)+\tfrac34n\varepsilon\sin(\lambda-a)\\
&\quad -2\varepsilon\sin(2E-\lambda+a)+2\varepsilon\sin(2E-\lambda-a)\\
&\quad -\tfrac34\varepsilon\varepsilon\sin(2E-\lambda+2a)
-\tfrac{13}{4}\varepsilon\varepsilon\sin(2E-\lambda-2a)\Bigr\}.
\end{aligned}
\]
\noindent Furthermore
\[
\frac{B^3}{R^3}=1+\tfrac32\varepsilon\varepsilon-3\varepsilon\cos a
+\tfrac92\varepsilon\varepsilon\cos2a
\]
\noindent and
\[
\begin{aligned}
\frac{\mathrm{d}u^2}{\mathrm{d}v^2}={}&1+2ee+4e\cos M+5ee\cos2M
-\tfrac{11}{2}nn\cos2E\\
&+\tfrac{15}{2}ne\cos(2E-M)+gg\cos2\lambda;
\end{aligned}
\]
\noindent consequently
\[
\begin{aligned}
\frac{B^3}{R^3}\frac{\mathrm{d}u^2}{\mathrm{d}v^2}
={}&1+2ee+\tfrac32\varepsilon\varepsilon+4e\cos M+5ee\cos2M
-\tfrac{11}{2}nn\cos2E\\
&+\tfrac{15}{2}ne\cos(2E-M)+gg\cos2\lambda
-3\varepsilon\cos a+\tfrac92\varepsilon\varepsilon\cos2a\\
&-6e\varepsilon\cos(M+a)-6e\varepsilon\cos(M-a);
\end{aligned}
\]
\noindent and thus the equation
\[
\begin{aligned}
0={}&\frac{\mathrm{dd}\theta}{\mathrm{d}v^2}
+\theta\left\{1+\frac32\frac{nn}{1+\mu}(1+2ee+\tfrac32\varepsilon\varepsilon)\right\}\\
&+\frac32\frac{nn}{1+\mu}g(1+2ee+\tfrac32\varepsilon\varepsilon)\times
\end{aligned}
\]
\begingroup\small
\setlength{\arraycolsep}{3pt}\GaussNewcommand{\arraystretch}{1.5}
\[
\begin{array}{r|l@{\qquad}r|l}
\multicolumn{1}{c}{\sin}& &\multicolumn{1}{c}{\sin}&\\
2E-\lambda&-1+\tfrac{19}{8}nn+4\varepsilon\varepsilon
 &\lambda+a&-\tfrac32\varepsilon+\tfrac{3}{16}n\varepsilon\\
2E+\lambda&-\tfrac{25}{8}nn-\tfrac12gg
 &\lambda-a&-\tfrac32\varepsilon+\tfrac{21}{16}n\varepsilon\\
\lambda&-\tfrac38n-\tfrac{79}{32}nn-\tfrac12gg
 &\lambda+2a&+\tfrac94\varepsilon\varepsilon\\
4E-\lambda&+\tfrac{25}{8}nn
 &\lambda-2a&+\tfrac94\varepsilon\varepsilon\\
2E+M-\lambda&-2e+\tfrac{11}{4}ne
 &2E-\lambda+a&-\tfrac12\varepsilon-\tfrac{9}{16}n\varepsilon\\
2E-M-\lambda&-2e-5ne
 &2E-\lambda-a&+\tfrac72\varepsilon-\tfrac{9}{16}n\varepsilon\\
2E-M+\lambda&+\tfrac{15}{4}ne
 &2E-\lambda+2a&0
\end{array}
\]
\endgroup
\noindent\hfill79\textsuperscript{*}\par
\VIIInlineSourceHead{\SourceLeaf{634}}{628}{POSTHUMOUS PAPERS.}{}
\begingroup\small
\setlength{\arraycolsep}{3pt}\GaussNewcommand{\arraystretch}{1.5}
\[
\begin{array}{r|l@{\qquad}r|l}
\multicolumn{1}{c}{\sin}& &\multicolumn{1}{c}{\sin}&\\
2E-\lambda-2a&-\tfrac{17}{2}\varepsilon\varepsilon
 &4E-M-\lambda&-\tfrac{15}{4}ne\\
M+\lambda&+2e-\tfrac34ne
 &2E-3\lambda&-\tfrac12gg\\
M-\lambda&-2e-3ne
 &2M+\lambda&+\tfrac52ee\\
2E-\lambda+M+a&-e\varepsilon
 &2M-\lambda&-\tfrac52ee\\
2E-\lambda+M-a&+7e\varepsilon
 &3\lambda&+\tfrac12gg\\
2E-\lambda-M+a&-e\varepsilon
 &M+\lambda+a&-3e\varepsilon\\
2E-\lambda-M-a&+7e\varepsilon
 &M+\lambda-a&-3e\varepsilon\\
2E+2M-\lambda&-\tfrac52ee
 &M-\lambda+a&+3e\varepsilon\\
2E-2M-\lambda&-\tfrac52ee
 &M-\lambda-a&+3e\varepsilon.
\end{array}
\]
\endgroup
\noindent Since, after integration of this equation, the term \(\sin\lambda\) must have the coefficient
\(g\), an operation like that used above for the
apogee gives
\[
\frac{\mathrm{d}\lambda}{\mathrm{d}v}
=\BareRoot{\left\{1+\tfrac32\frac{nn}{1+\mu}
(1+2ee+\tfrac32\varepsilon\varepsilon-\tfrac12gg-\tfrac38n-\tfrac{79}{32}nn)\right\}},
\]
\noindent hence, through quantities of the 4\textsuperscript{th} order,
\[
\left[\frac{\mathrm{d}\lambda}{\mathrm{d}v}\right]
=1+\tfrac34\frac{nn}{1+\mu}
(1-\tfrac38n-\tfrac{91}{32}nn+2ee+\tfrac32\varepsilon\varepsilon-\tfrac12gg).
\]
\clearpage
\endgroup

\clearpage
\begingroup
\fancyhead[L]{\small THEORY OF THE MOTION OF THE MOON.}
\GaussNewcommand{\headrulewidth}{0pt}
\par\noindent\hspace*{\parindent}We shall now see how closely this value of the motion of the
node agrees with the observations. We therefore note that
\begingroup\small
\setlength{\arraycolsep}{2pt}
\GaussNewcommand{\arraystretch}{1.15}
\[

\]
\endgroup
\VIIInlineSourceHead{\SourceLeaf{635}}{}{THEORY OF THE MOTION OF THE MOON.}{629}
\begingroup\small
\setlength{\arraycolsep}{2pt}
\GaussNewcommand{\arraystretch}{1.15}
\[
%
\]
\endgroup
\noindent Thus the error is only \(\tfrac1{19000}\) of the whole.
\par\noindent\hspace*{\parindent}The motion of the node in a sidereal year is found by
multiplying this quantity by \(\dfrac{360^\circ}{n}=\dfrac{1296000^{\prime\prime}}{n}\)
\begingroup\small
\setlength{\arraycolsep}{2pt}
\GaussNewcommand{\arraystretch}{1.15}
\[
%
\]
\endgroup
\noindent so the difference is \(3\overset{\prime\prime}{,}7\). Such close agreement could indeed
hardly have been expected.
\par\noindent\hspace*{\parindent}Integration of the equation now gives the following value of \(\theta\):
\[
\theta=g\times
\]
\begingroup\small
\setlength{\arraycolsep}{4pt}
\GaussNewcommand{\arraystretch}{1.3}
\[
%
\]
\endgroup
\clearpage
\endgroup

\clearpage
\begingroup
\fancyhead[L]{\small THEORY OF THE MOTION OF THE MOON.}
\GaussNewcommand{\headrulewidth}{0pt}
\par\noindent\hspace*{\parindent}We call the quantities \(n\), \(e\), \(\varepsilon\), \(g\), when multiplied by specified numbers,
quantities of one dimension. Products of two such quantities are quantities of
two dimensions, products of three are quantities of
three dimensions, and\,so\,on. In the formula for longitude, latitude, \(p\), and\,so\,forth,
we call all quantities of one dimension, of two, three, and\,so\,on,
parts of the first, second, third order, and\,so\,forth. It is immediately clear
that, to have the differential equation of the 2\textsuperscript{nd} order for \(\theta\) accurate through
quantities of the 5\textsuperscript{th} order inclusive, one must have the values of
\(\dfrac{B^3}{R^3}\), \(\dfrac{\mathrm{d}u^2}{\mathrm{d}v^2}\) accurate through
the second order, and the value of \(\theta\) through the 3\textsuperscript{rd}.
We have used only the parts whose arguments are \(\lambda\) and \(2E-\lambda\),
which are respectively of the first and second order. Consequently,
to have that differential equation accurate through the 5\textsuperscript{th} order,
we must also take account of the 5 parts just obtained by integration
that are of the 3\textsuperscript{rd} order. In this way the following additions arise
\begingroup\small
\setlength{\arraycolsep}{5pt}
\GaussNewcommand{\arraystretch}{1.2}
\[
\begin{array}{l@{\qquad}l}
\multicolumn{1}{c}{\text{by virtue of the part}}&
\multicolumn{1}{c}{\text{[to the differential equation}}\\
\multicolumn{1}{c}{\text{[of }\theta\text{:]}}&
\multicolumn{1}{c}{\text{for }\theta\text{:]}}\\
&\multicolumn{1}{c}{\tfrac32nng\times}\\
+\tfrac58eeg\sin(2M-\lambda)&-\tfrac58ee\sin(2E-2M+\lambda)\\
-\tfrac98n\varepsilon g\sin(\lambda+a)&+\tfrac98n\varepsilon\sin(2E-\lambda-a)\\
+\tfrac98n\varepsilon g\sin(\lambda-a)&-\tfrac98n\varepsilon\sin(2E-\lambda+a)\\
+\tfrac38n\varepsilon g\sin(2E-\lambda+a)&-\tfrac38n\varepsilon\sin(\lambda-a)\\
-\tfrac78n\varepsilon g\sin(2E-\lambda-a)&+\tfrac78n\varepsilon\sin(\lambda+a).
\end{array}
\]
\endgroup
\noindent Consequently, the following is also added to the value of \(\theta\):
\[
+g\left\{\tfrac{15}{64}nee\sin(2E-2M+\lambda)\right\}
\]
\VIIInlineSourceHead{\SourceLeaf{637}}{}{THEORY OF THE MOTION OF THE MOON.}{631}
\noindent and the coefficients of
\[
\begin{array}{r|l}
\multicolumn{1}{c}{g\times\sin}&\\
\lambda+a&-\tfrac98n\varepsilon\left(1-\tfrac{23}{24}n\right)\\
\lambda-a&+\tfrac98n\varepsilon\left(1-\tfrac18n\right)\\
2E-\lambda+a&+\tfrac38n\varepsilon\left(1+\tfrac{19}{8}n\right)\\
2E-\lambda-a&-\tfrac78n\varepsilon\left(1+\tfrac{65}{56}n\right).
\end{array}
\]
\par\noindent\hspace*{\parindent}To compare this formula with [\textsc{Mayer}'s] tables,
several reductions must first be carried out. —

\par\noindent\hspace*{\parindent}I. We must replace \(E\), i.\,e. the distance of the Moon from a
fictitious Sun moving with a mean speed proportional to that of the Moon,
with \(E^{\prime}\), the distance of the Moon from the
true Sun.

\par\noindent\hspace*{\parindent}II. In place of \(\lambda\), the distance of the Moon in the ecliptic from a
fictitious node moving with a speed proportional to that of the Moon,
we must use \(\lambda^{\prime}\), the distance of the Moon along the orbit
from a uniformly moving node.

\par\noindent\hspace*{\parindent}III. Likewise, in place of \(M\) we must use \(M^{\prime}\), the distance from the uniformly advancing
apogee, and

\par\noindent\hspace*{\parindent}IV. In place of \(a\) we must use \(a^{\prime}\), the actual mean anomaly of the Sun.

\par\noindent\hspace*{\parindent}Finally, V. from \(\theta\), the tangent of the latitude, we must derive the latitude itself, \(\beta\).
For these purposes we have the following equations:
\[
\begin{aligned}
\text{I.}\quad E={}&E^{\prime}-2\varepsilon\sin a+\tfrac54\varepsilon\varepsilon\sin2a
 +2ne\sin M+\tfrac34nee\sin2M\\
&-\tfrac{11}{8}n^3\sin2E+\tfrac{15}{4}nne\sin(2E-M)
 +\tfrac14ngg\sin2\lambda-3nn\varepsilon\sin a
\end{aligned}
\]
\[
\begin{aligned}
\text{II.}\quad\lambda={}&\lambda^{\prime}
 -\left(\tfrac14gg-\tfrac18g^4\right)\sin2\lambda^{\prime}
 +\tfrac{1}{32}g^4\sin4\lambda\\
&-\zeta\bigl\{2e\sin M+\tfrac34ee\sin2M-\tfrac{11}{8}nn\sin2E\\
&\qquad+\tfrac{15}{4}ne\sin(2E-M)+\tfrac14gg\sin2\lambda-3n\varepsilon\sin a\bigr\}
\end{aligned}
\]
\[
\text{III.}\quad M=M^{\prime}+2e\eta\sin M
\]
\[
\text{IV.}\quad a=a^{\prime}+2ne\sin M
\]
\[
\text{V.}\quad\beta=\theta-\tfrac13\theta^3+\tfrac15\theta^5.
\]
\clearpage
\endgroup

\clearpage
\begingroup
\fancyhead[L]{\small THEORY OF THE MOTION OF THE MOON.}
\GaussNewcommand{\headrulewidth}{0pt}
\VIIInlineSourceHead{\SourceLeaf{638}}{632}{POSTHUMOUS PAPERS.}{}
\par\noindent\hspace*{\parindent}Since in the value of \(\theta\) the quantity \(M\) occurs in no parts of an order
higher than the third, it is easy to see that reduction
III would add only terms of the sixth order. We may therefore simply
write \(M=M^{\prime}\). — Once all the reductions have been carried out,
we finally find that to obtain \(\beta\) we must replace, in \(\theta\), \(E,\lambda,M,a\), respectively, with
\(E^{\prime},\lambda^{\prime},M^{\prime},a^{\prime}\), and add the following parts:
\begin{center}
\makebox[.75\linewidth][s]{.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.}\\[4pt]
\makebox[.75\linewidth][s]{.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.}
\end{center}
\par\noindent\hspace*{\parindent}\textsc{Mayer}'s tables have another peculiarity. They use,
in place of the true anomaly \(M^{\prime}\), a quantity intermediate, as it were,
between the true and mean anomalies, \(M^{\prime\prime}\). A correction
depending on \(a\) is applied to the position of the mean node.
It serves to remove the parts whose arguments are \(a+\lambda\) and \(2a+\lambda\).
This gives
\[
\begin{aligned}
M^{\prime}={}&M^{\prime\prime}-2e\sin M^{\prime\prime}
 +\tfrac54ee\sin2M^{\prime\prime}\\
&+\tfrac{11}{8}nn\sin2E^{\prime}-\tfrac14gg\sin2\lambda
\end{aligned}
\]
\[
\lambda^{\prime}=\lambda^{\prime\prime}
 +\left(\tfrac94n\varepsilon-\tfrac{207}{96}nn\varepsilon
 -\tfrac94n^3\varepsilon\right)\sin a
 -\tfrac{27}{32}n\varepsilon\varepsilon\sin2a,
\]
\noindent and hence the following parts would still have to be added:
\begin{center}
\makebox[.75\linewidth][s]{.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.}\\[4pt]
\makebox[.75\linewidth][s]{.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.}
\end{center}
\par\noindent\hspace*{\parindent}In this way, omitting all terms of the 5\textsuperscript{th}
order where they either stand alone or cannot in any event be relied on,
we obtain:
\[
\beta=g\times
\]
\begin{landscape}
\begingroup\small
\setlength{\LTpre}{0pt}\setlength{\LTpost}{0pt}
\setlength{\tabcolsep}{3pt}
\GaussNewcommand{\arraystretch}{1.10}

\VIIInlineSourceHead{\SourceLeaf{639}}{}{THEORY OF THE MOTION OF THE MOON.}{633}
%
\endgroup
\par\vskip1pt\noindent\hspace*{\parindent}This formula agrees throughout with the tables as closely as the
tables themselves can be relied on.
\par\nobreak\kern2pt\nointerlineskip
\hbox to \linewidth{\hfil\rule{3cm}{.4pt}\hfil}
\end{landscape}
\endgroup

\clearpage
\begingroup
\fancyhead[L]{\small THEORY OF THE MOTION OF THE MOON.}
\GaussNewcommand{\headrulewidth}{0pt}
\VIIInlineSourceHead{\SourceLeaf{640}}{634}{POSTHUMOUS PAPERS.}{}
\begin{center}
\textbf{FIFTH SECTION.}\\[8pt]
\textit{Second approximation to the longitude.}
\end{center}
\par\noindent\hspace*{\parindent}We first take the 2\textsuperscript{nd} fundamental equation and expand
\[
\begin{aligned}
\frac{\mathrm du^2}{\mathrm dv^2}\pi
={}&\tfrac32nn\frac{\mathrm du^2}{\mathrm dv^2}\frac{B^3}{R^3}
\Bigl\{\sin2(v-V)\\
&+\frac{1}{Rp}\bigl(\tfrac14\sin(v-V)+\tfrac54\sin3(v-V)\bigr)\Bigr\}.
\end{aligned}
\]
\noindent If we take \(\dfrac{1}{Rp}\) here as a constant and denote it by \(7\),
the second factor of this expression can be [put into the form:]
\[
\begin{aligned}
&(1-4\varepsilon\varepsilon)\sin2E+\tfrac14\,7\sin E+\tfrac54\,7\sin3E\\
&\quad+2\varepsilon\sin(2E+a)-2\varepsilon\sin(2E-a)\\
&\quad+\tfrac34\varepsilon\varepsilon\sin(2E+2a)+\tfrac{13}{4}\varepsilon\varepsilon\sin(2E-2a)\\
&\quad-2ne\sin(2E+M)+2ne\sin(2E-M)\\
&\quad+\tfrac34nee\sin(2E-2M)+\tfrac14ngg\sin(2E-2\lambda)\\
&\quad\bigl[-\tfrac34nee\sin(2E+2M)-\tfrac14ngg\sin(2E+2\lambda)\bigr];
\end{aligned}
\]
\noindent hence
\[
\left[\frac{\mathrm du^2}{\mathrm dv^2}\pi\right]
=\tfrac32nn(1+2ee+\tfrac32\varepsilon\varepsilon)\times
\]
\[

\]
\VIIInlineSourceHead{\SourceLeaf{641}}{}{THEORY OF THE MOTION OF THE MOON.}{635}
\[
%
\]
\noindent Integration therefore gives
\[
\log pp\frac{\mathrm du}{\mathrm dv}=\log A+
\]
\[
%
\right]}
\end{array}
\]
\par\noindent\hspace*{\parindent}This immediately gives the value of \(p^4\dfrac{\mathrm du^2}{\mathrm dv^2}\), which we must substitute into the first
equation. It is
\[
=A(1+\text{twice the preceding equations}+\tfrac{9}{16}n^4+\tfrac{9}{16}n^4\cos4E).
\]
\noindent The formula for \(\theta\) found above also readily gives:\par
\nopagebreak
\vfill
\noindent\hfill80\textsuperscript{*}\par
\clearpage
\endgroup

\clearpage
\begingroup
\fancyhead[L]{\small THEORY OF THE MOTION OF THE MOON.}
\GaussNewcommand{\headrulewidth}{0pt}
\VIIInlineSourceHead{\SourceLeaf{642}}{636}{POSTHUMOUS PAPERS.}{}
\[
\begin{aligned}
(1+\theta\theta)^{-\frac32}
={}&1-\tfrac34gg-\tfrac{27}{256}nngg+\tfrac{45}{64}g^4\\
&+(\tfrac34gg-\tfrac{15}{16}g^4)\cos2\lambda
 +\tfrac{15}{64}g^4\cos4\lambda\\
&-\tfrac{9}{16}ngg(1+\tfrac14n)\cos(2E-2\lambda)\\
&-\tfrac{15}{16}ggee\cos(2M-2\lambda)
 -\tfrac{27}{16}ngg\varepsilon\cos(2\lambda+a)\\
&+\tfrac{27}{16}ngg\varepsilon\cos(2\lambda-a)\\
&-\tfrac{9}{16}ngg\varepsilon\cos(2E-2\lambda+a)
 +\tfrac{21}{16}ngg\varepsilon\cos(2E-2\lambda-a)\\
&+\tfrac{9}{16}ngg(1+\tfrac14n)\cos2E
 +\tfrac{15}{16}ggee\cos2M\\
&+\tfrac{9}{16}ngg\varepsilon\cos(2E+a)
 -\tfrac{21}{16}ngg\varepsilon\cos(2E-a)\\
&\bigl[-\tfrac{27}{256}nngg\cos(4E-2\lambda\bigr].
\end{aligned}
\]
\noindent Multiplying these parts and including the factor \(k\) gives
\(p^4\dfrac{\mathrm du^2}{\mathrm dv^2}\dfrac{k}{(1+\theta\theta)^{\frac32}}\).
\par\noindent\hspace*{\parindent}It remains, therefore, to expand
\[
\begin{aligned}
&nn\frac{B^3}{R^3}\frac{\mathrm du^2}{\mathrm dv^2}
 \Bigl\{\Bigl(\tfrac12+\tfrac32\cos2(v-V)
 +7\bigl(\tfrac98\cos E+\tfrac{15}{8}\cos3E\bigr)\Bigr)p\\
&\qquad-\Bigl(\tfrac32\sin2(v-V)
 +7\bigl(\tfrac38\cos E+\tfrac{15}{8}\cos3E\bigr)\Bigr)
 \frac{\mathrm dp}{\mathrm dv}\Bigr\}\\
&=nnh\frac{B^3}{R^3}\frac{\mathrm du^2}{\mathrm dv^2}
 \Bigl\{\tfrac12\frac{p}{h}+\tfrac98\,7\cos E+\tfrac{15}{8}\,7\cos3E
 +\tfrac32\cos2(v-V)\\
&\qquad-\tfrac32e\cos(2(v-V)-M)-\tfrac{45}{16}ne\cos M
 +\tfrac94nn-\tfrac34nn\cos4E\\
&\qquad-\tfrac{9}{16}gg\cos(2E-2\lambda)
 +\tfrac{3}{16}gg\cos(2E+2\lambda)\Bigr\}.
\end{aligned}
\]
\noindent Expanding the last factor gives
\[
\begin{aligned}
\cos2(v-V)
={}&(1-4\varepsilon\varepsilon)\cos2E
 +2\varepsilon\cos(2E+a)-2\varepsilon\cos(2E-a)\\
&+\tfrac34\varepsilon\varepsilon\cos(2E+2a)
 +\tfrac{13}{4}\varepsilon\varepsilon\cos(2E-2a)\\
&-2ne\cos(2E+M)+2ne\cos(2E-M)\\
\cos(2(v-V)\mathord{.}-M)
={}&\cos(2E-M)+2\varepsilon\cos(2E-M+a)\\
&-2\varepsilon\cos(2E-M-a).
\end{aligned}
\]
\noindent Consequently
\[
\begin{aligned}
&\frac{\mathrm du^2}{\mathrm dv^2}
 \Bigl(\psi p-\pi\frac{\mathrm dp}{\mathrm dv}\Bigr)=\\
&nnh\frac{B^3}{R^3}\frac{\mathrm du^2}{\mathrm dv^2}
 \Bigl\{\tfrac12\frac{p}{h}+\tfrac94nn
 +\tfrac32(1-4\varepsilon\varepsilon)\cos2E-\tfrac34nn\cos4E\\
&\qquad+\tfrac98\,7\cos E+\tfrac{15}{8}\,7\cos3E\\
&\qquad-\tfrac{45}{16}ne\cos M-3ne\cos(2E+M)
 -\tfrac32e(1-2n)\cos(2E-M)\\
&\qquad+3\varepsilon\cos(2E+a)-3\varepsilon\cos(2E-a)
 +\tfrac98\varepsilon\varepsilon\cos(2E+2a)\\
&\qquad+\tfrac{39}{8}\varepsilon\varepsilon\cos(2E-2a)\\
&\qquad-3e\varepsilon\cos(2E-M+a)+3e\varepsilon\cos(2E-M-a)
 +\tfrac{3}{16}gg\cos(2E+2\lambda)\\
&\qquad-\tfrac{9}{16}gg\cos(2E-2\lambda\Bigr\}.
\end{aligned}
\]
\endgroup

\begingroup
\fancyhead[L]{\small THEORY OF THE MOTION OF THE MOON.}
\GaussNewcommand{\headrulewidth}{0pt}
\Needspace{29\baselineskip}\VIIInlineSourceHead{\SourceLeaf{643}}{}{THEORY OF THE MOTION OF THE MOON.}{637}
\par\noindent Since \(\dfrac{B^3}{R^3}\dfrac{\mathrm du^2}{\mathrm dv^2}\) has already been expanded above and
\[
h=AAk(1-\tfrac12nn-\tfrac34gg),
\]
\noindent the first equation finally becomes:
\[
\begin{aligned}
0={}&\frac{\mathrm d\mathrm dp}{\mathrm dv^2}+p(1+\tfrac12nn)\\
&+AAk\Bigl\{-(1+\tfrac{9}{16}n^4-\tfrac34gg-\tfrac{27}{256}nngg+\tfrac{45}{64}g^4)\\
&\hspace{42mm}-\tfrac{15}{8}n^4+\tfrac34nn\varepsilon\varepsilon\Bigr\}\\
&+h\times
\end{aligned}
\]
\[

\]
\begingroup
\GaussNewcommand{\thefootnote}{}
\footnotetext{[*) The terms on the left arise from \(p^4\dfrac{\mathrm du^2}{\mathrm dv^2}\dfrac{k}{(1+\theta\theta)^{\frac32}}\) and those on the right from
\(\dfrac{\mathrm du^2}{\mathrm dv^2}\bigl(\pi\psi-\dfrac{\mathrm dp}{\mathrm dv}\pi\bigr)\).]}
\endgroup
\VIIInlineSourceHead{\SourceLeaf{644}}{638}{POSTHUMOUS PAPERS.}{}
\[
%
\]
\noindent Integration then gives
\[
p=h(1+
\]
\[
%
\]
\VIIInlineSourceHead{\SourceLeaf{645}}{}{THEORY OF THE MOTION OF THE MOON.}{639}
\[
%
\right]
\end{array}
\]
\begin{center}\rule{4cm}{0.4pt}\end{center}

\clearpage
\endgroup

\clearpage
\begingroup
\fancyhead[L]{}
\GaussNewcommand{\headrulewidth}{0pt}
\SourceLeaf{646}
\needspace{6\baselineskip}
\pdfbookmark[1]{Remarks on the Theory of the Motion of the Moon}{en-moon-bemerkungen}
\begin{center}\large REMARKS ON THE THEORY OF THE MOTION OF THE MOON.\end{center}

\par\noindent\hspace*{\parindent}The »Theorie der Bewegung des Mondes« printed above, which is written on a bundle of
sheets, remained unfinished. Besides the manuscript printed here, the posthumous papers contain two
earlier, less developed drafts. In \textsc{Gauss}’s scientific diary, there is the following note under 1801
August: »\textit{Theoriam motus Lunae aggressi sumus}«. The manuscript must in fact date from this period.
In addition to the handwriting and the manner of presentation, this early dating is supported by the
fact that the anomalies are reckoned from the apogee rather than the perigee. Compare
the perturbations of Ceres in this connection.

\par\noindent\hspace*{\parindent}The interest of these investigations by \textsc{Gauss}, in comparison with the methods of other authors, including
later ones, lies in his distinctive treatment of the differential equations of the Moon’s motion.
The integration and the determination of the perturbation terms remained incomplete.
Only the latitude perturbations are complete, and \textsc{Gauss} evidently never returned to these papers.
He did not comment on them anywhere else, even in the correspondence beginning in 1802
with \textsc{Olbers}. As early as 1802, the third volume of \textsc{Laplace’s}
Mécanique céleste appeared, containing the lunar theory and superseding the developments \textsc{Gauss}
had begun. This circumstance, as well as the direct connection with the work of \textsc{Tobias Mayer}, supports the
early date mentioned above.

\par\noindent\hspace*{\parindent}The form in which \textsc{Gauss} ultimately presents the perturbations is the same as \textsc{Plana}’s
(1832), since both expand the divisors in powers of the quantity \(n\) (the ratio of the orbital periods of the Moon and
the Sun).

\par\noindent\hspace*{\parindent}Some small additions and corrections have been made to present the results completely and correctly, at least
within the limits initially adopted by \textsc{Gauss}. Thus, in integrating
the second equation of the third section, p.~622, the terms in \(\varepsilon\sin(2E\pm a)\) were added and
retained in the following equations, although, as \textsc{Gauss} notes, they can be omitted there
because even after the integrations they are still only of the third order. Their inclusion is, however,
necessary for the second approximation to obtain the correct coefficients of the analogous terms in the expression
for \(\frac{\mathrm du^2}{\mathrm dv^2}\pi\), p.~634.

\par\noindent\hspace*{\parindent}In the fourth section the differential equation for \(\theta\) is accurate up to and including the terms of order~5.
After integration, the terms that the divisor \(n\) brings into
order~5 are therefore naturally missing, as is the term in \(\sin(2E-\lambda+2a)\) that receives the divisor \(nn\).
\textsc{Gauss} marks its omission with an \(*\). According to \textsc{Plana}, the term equals \(-\frac{9}{32}n\varepsilon\varepsilon\sin(2E-\lambda+2a)\).
In the transformation to \textsc{Mayer}’s form, pp.~631---633, the lists of terms to be added,
which are themselves incomplete, were omitted in printing. The comparison of the results of
\textsc{Gauss} and \textsc{Mayer} was also left without a check calculation.

\VIIInlineSourceHead{\SourceLeaf{647}}{}{REMARKS.\quad THEORY OF THE MOTION OF THE MOON.}{641}
\par\noindent\hspace*{\parindent}In the fifth section \textsc{Gauss} set up the differential equation for \(p\) only as far as the terms of the fourth order
inclusive. In expanding the expression for \(\sin 2(v-V)\), however, some
terms of the third order were retained because they acquire small divisors on integration. The two
terms in brackets are added here solely because \textsc{Gauss} took them into account in setting up the
following expression. Naturally, the final expression for \(p\) omits
the terms below order~5 that arise on integrating terms of order~5.
\textsc{Gauss} had, it is true, later added some of these terms to his manuscript. But
since he had done so only sporadically and hastily, and in many cases the values given were still incorrect,
these terms were omitted from the printed text. Some other inaccuracies were also found
and corrected. \textsc{Gauss} evidently broke off his investigations here rather abruptly,
without having checked his calculations.
\begin{flushright}\textsc{Brendel}.\end{flushright}
\par\begin{center}\rule{.24\linewidth}{.4pt}\end{center}
\clearpage
\endgroup

\clearpage
\begingroup
\fancyhead[L]{\small CORRECTIONS AND ADDITIONS.}
\GaussNewcommand{\headrulewidth}{0pt}
\SourceLeaf{648}
\needspace{8\baselineskip}
\pdfbookmark[1]{Corrections and Additions}{en-vii-berichtigungen}
\begin{center}\large CORRECTIONS AND ADDITIONS.\end{center}
\begin{center}\rule{.09\linewidth}{.4pt}\end{center}

\par\noindent\hspace*{\parindent}Page 39, line 5, for »imaginarium« read »imaginariam«.

\par\noindent\hspace*{\parindent}Page 302, line 13, for »Art. 117« read »Art. 177«.

\par\noindent\hspace*{\parindent}On page 547, add at the end of the expression for \(\delta\tilde{\omega}\) the terms listed on page 607
in the remarks.

\par\noindent\hspace*{\parindent}Page 547, line 13 from the bottom, for »\(142^{\circ}\,23^{\prime}\,38^{\prime\prime}\)« read »\(42^{\circ}\,23^{\prime}\,38^{\prime\prime}\)«.

\par\noindent\hspace*{\parindent}Page 561, line 3, for »[11.]« read »[12.]«.
\par\begin{center}\rule{.24\linewidth}{.4pt}\end{center}
\clearpage
\endgroup

\clearpage
\begingroup
\fancyhead[L]{\small REMARKS ON THE SEVENTH VOLUME.}
\GaussNewcommand{\headrulewidth}{0pt}
\SourceLeaf{649}
\needspace{8\baselineskip}
\pdfbookmark[1]{Remarks on the Seventh Volume}{en-vii-volume-note}
\begin{center}\large REMARKS ON THE SEVENTH VOLUME.\end{center}
\begin{center}\rule{.09\linewidth}{.4pt}\end{center}

\par\noindent\hspace*{\parindent}The present seventh volume of \textsc{Gauss}’s Works opens with a reprint of the Theoria motus.
As is well known, \textsc{Schering} had already edited a new edition, published in 1871 by F. A. Perthes in a
format matching volumes I--VI of the collected edition, with some notes from the posthumous
papers added. Even so, it seemed advisable to include such a reprint in the
present seventh volume of the collected edition. A close examination made it possible to correct some
further inaccuracies in the first edition. The numerical examples were also
carefully recomputed, and a large number of errors newly found here were corrected
or, where that was impossible, at least identified. A large number of additional notes from
the posthumous papers relating to the work were also included.

\par\noindent\hspace*{\parindent}The volume also contains the entire previously unpublished collection of posthumous papers
by \textsc{Gauss} on theoretical astronomy, above all \textsc{Gauss}’s investigations of the perturbations of Pallas.
Specialists had eagerly awaited their publication for decades, and they will still be
of great interest today.

\par\noindent\hspace*{\parindent}Two shorter papers already included in Volume VI are reprinted
because their connection with the posthumous notes made it desirable to include them. These are the
papers on the zodiac of the celestial bodies, page 313, and on the table for parabolic motion,
page 371.

\par\noindent\hspace*{\parindent}Mr. \textsc{Brendel} in Göttingen was responsible for preparing and editing the volume.

\par\noindent\hspace*{\parindent}In preparing the perturbations of Ceres and Pallas, the editor had to supplement the
posthumous notes extensively. The notes for which generally only isolated formulas and numbers could
be taken from the posthumous papers were therefore set in petit type. To save
space, the larger numerical tables were also set in petit type, even where the numbers come from
the posthumous papers.

\par\noindent\hspace*{\parindent}Otherwise, as in the other volumes, the editor’s insertions are always in square
brackets [\,]. Notes from the correspondence and other sources that do not originate with \textsc{Gauss} are
enclosed in braces \(\bigl\{\bigr\}\).

\par\noindent\hspace*{\parindent}Further details about the printing of the individual notes can be found in the remarks
by the editor after each part.
\begin{flushright}\textsc{F. Klein}.\end{flushright}
\par\begin{center}\rule{.24\linewidth}{.4pt}\end{center}
\noindent\hfill81\textsuperscript{*}\par
\clearpage
\endgroup

\clearpage
\begingroup
\fancyhead[L]{\small Contents.}
\GaussNewcommand{\headrulewidth}{0pt}
\begingroup
\GaussNewcommand{\ContentsEntry}[4]{\par\begingroup\leftskip=#1\relax\rightskip=0pt plus 1fil\parfillskip=0pt\hangindent=1.5em\hangafter=1\noindent#2\nobreak\hspace{.4em}\mbox{#4}\nobreak\hspace{.5em}\hfill\mbox{#3}\par\endgroup}
\GaussNewcommand{\ContentsPoint}{\hbox to .38em{\hfil.\hfil}}
\GaussNewcommand{\ContentsText}[2]{\par\begingroup\leftskip=#1\relax\hangindent=1.5em\hangafter=1\noindent#2\par\endgroup}
\GaussNewcommand{\ContentsHeading}[1]{\needspace{4\baselineskip}\begin{center}#1\end{center}}
\GaussNewcommand{\ContentsRule}{\begin{center}\rule{.14\linewidth}{.4pt}\end{center}}
\GaussNewcommand{\ContentsJupiter}{\text{\mdseries\GaussWasy{88}}}
\GaussNewcommand{\ContentsPallas}{\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}}
\SourceLeaf{650}
\needspace{10\baselineskip}
\pdfbookmark[1]{Contents}{en-vii-historical-inhalt}
\ContentsHeading{{\Large Contents.}}
\ContentsHeading{{\large Gauss's Works, Volume VII.}\\Theoretical Astronomy.}
\ContentsRule
\ContentsHeading{THEORIA MOTUS CORPORUM COELESTIUM IN SECTIONIBUS\\CONICIS SOLEM AMBIENTIUM.}
\ContentsEntry{1.5em}{Preface}{Page 3}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsText{1.5em}{Book I. General relations between the quantities that define the motions of celestial bodies about the Sun.}
\ContentsEntry{3em}{Section I. Relations concerning a single position in the orbit}{--- 13}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{3em}{Section II. Relations concerning a single position in space}{--- 59}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{3em}{Section III. Relations between several positions in the orbit}{--- 100}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{3em}{Section IV. Relations between several positions in space}{--- 148}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsText{1.5em}{Book II. Investigation of the orbits of celestial bodies from geocentric observations.}
\ContentsEntry{3em}{Section I. Determination of an orbit from three complete observations}{--- 155}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{3em}{Section II. Determination of an orbit from four observations, of which only two are complete}{--- 222}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{3em}{Section III. Determination of an orbit fitting any number of observations as closely as possible}{--- 236}{}
\ContentsEntry{3em}{Section IV. On determining orbits with allowance for perturbations}{--- 258}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Tables}{--- 263}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{0pt}{Remarks}{--- 281}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsRule
\ContentsHeading{ADDITIONS TO THE THEORIA MOTUS CORPORUM COELESTIUM\\AND OTHER SUPPLEMENTS ON ELLIPTICAL MOTION.}
\ContentsText{0pt}{I. Additions to the Theoria motus.}
\ContentsText{1.5em}{\textit{Posthumous papers.}}
\ContentsEntry{1.5em}{On Art. 7. Approximate formulas for the greatest equation of the center}{--- 291}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{On Art. 53. Projection of a planetary orbit onto the ecliptic}{--- 291}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}

\SourceLeaf{651}
\needspace{4\baselineskip}
\noindent\hfill Contents.\hfill 645\par
\ContentsEntry{1.5em}{On Art. 70. On calculating parallax}{Page 295}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{On Art. 76--77. General differential formulas for the geocentric positions of the planets}{--- 296}{\ContentsPoint}
\ContentsEntry{1.5em}{On Art. 78. Direct solution of the equations \(\sin(P-A)=k\sin(Q-B),\ \sin(P-A')=k'\sin(Q-B')\)}{--- 297}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{On Art. 88--90. Approximation formula giving, from \(\sin\frac14\varphi\), the logarithm of \(\dfrac{\varphi-\sin\varphi}{\frac43\sin\frac12\varphi^3}\). Directions for finding the logarithmic sine of a small arc}{--- 299}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsText{1.5em}{\textit{Publications.}}
\ContentsEntry{1.5em}{On Art. 90 and 100. On solving the problem of determining the elliptical or hyperbolic elements from two radius vectors and the included angle}{--- 300}{\ContentsPoint}
\ContentsEntry{1.5em}{On Art. 114 and 177. Misprints in Dr. \textsc{Gauss}’s Theoria motus etc., reported by Senator Bar. \textsc{Oriani}. On the integral \(\int\limits_0^\infty e^{-tt}\mathrm{d}t=\frac12\BareRoot{\pi}\)}{--- 301}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\kern.38em\ContentsPoint}
\ContentsText{1.5em}{\textit{Posthumous papers.}}
\ContentsEntry{1.5em}{On Art. 138. Criterion for the case in which the great circle tangent to the geocentric motion passes through the position of the Sun}{--- 303}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{On Art. 140. Derivation of some equations in this article}{--- 304}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsText{1.5em}{\textit{Publication.}}
\ContentsEntry{1.5em}{On Art. 182--184. Corrections}{--- 307}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsText{1.5em}{\textit{Posthumous papers.}}
\ContentsEntry{1.5em}{On Art. 183. Determination of the probable errors of the results of the method of least squares}{--- 307}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Relation of the initial state to the elements of a planetary orbit}{--- 309}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{On correcting the elements of a planet from four observed oppositions}{--- 310}{\ContentsPoint}
\ContentsEntry{1.5em}{Differential formulas for calculating oppositions}{--- 311}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsText{0pt}{II. On the zodiacs of celestial bodies.}
\ContentsText{1.5em}{\textit{Publication.}}
\ContentsEntry{1.5em}{Letter from Privy Court Councillor \textsc{Gauss} to the editor of the Astronomische Nachrichten}{--- 313}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsText{1.5em}{\textit{Posthumous papers.}}
\ContentsEntry{1.5em}{Zodiac on the celestial sphere}{--- 316}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Zodiac}{--- 319}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{0pt}{Remarks}{--- 322}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsRule
\ContentsHeading{ON PARABOLIC MOTION.}
\ContentsText{0pt}{I. On the determination of cometary orbits.}
\ContentsText{1.5em}{\textit{Posthumous papers.}}
\ContentsEntry{1.5em}{Parabolic motion. Time from two radius vectors and the chord}{--- 325}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{On calculating the chord from the time and the sum of the two radii}{--- 327}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{On parabolic motion. Determination of the elements from two radius vectors and the chord}{--- 327}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Ratio of the triangle to the sector between two radius vectors in parabolic motion}{--- 329}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}

\SourceLeaf{652}
\needspace{4\baselineskip}
\noindent 646\hfill Contents.\hfill\mbox{}\par
\ContentsText{1.5em}{\textit{Correspondence.}}
\ContentsEntry{1.5em}{Approximation formula for the time interval: \textsc{Gauss} to \textsc{Olbers} 1815 January 7}{Page 332}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{13em}{\textsc{Gauss} to \textsc{Olbers} 1815 January 13}{--- 335}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsText{1.5em}{\textit{Posthumous papers.}}
\ContentsEntry{1.5em}{General theory of calculating cometary orbits, with an application to the second comet of 1813}{--- 338}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsText{1.5em}{\textit{Correspondence.}}
\ContentsText{1.5em}{Supplement to the Theoria motus corporum coelestium:}
\ContentsEntry{10em}{\textsc{Gauss} to \textsc{Olbers} 1815 May 29}{--- 350}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{10em}{\textsc{Gauss} to \textsc{Olbers} 1815 June 24}{--- 350}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsText{0pt}{II. On calculating the true anomaly in parabolic motion.}
\ContentsText{1.5em}{\textit{Posthumous papers.}}
\ContentsEntry{1.5em}{Tabula nova motus parabolici}{--- 351}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsText{1.5em}{\textit{Correspondence.}}
\ContentsText{1.5em}{On calculating the table for parabolic motion:}
\ContentsEntry{10em}{\textsc{Gauss} to \textsc{Encke} 1815}{--- 368}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{10em}{\textsc{Gauss} to \textsc{Olbers} 1816 February 16}{--- 370}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsText{1.5em}{\textit{Publication.}}
\ContentsEntry{1.5em}{Letter from Court Councillor \textsc{Gauss} to the editor of the Astronomische Nachrichten 1843 April}{--- 371}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{0pt}{Remarks}{--- 373}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsRule
\ContentsHeading{PERTURBATIONS OF CERES.}
\ContentsText{0pt}{I. First method.}
\ContentsText{1.5em}{\textit{Correspondence:}}
\ContentsEntry{1.5em}{\textsc{Gauss} to \textsc{Olbers} 1802 October 12}{--- 377}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Gauss} to \textsc{Olbers} 1802 October 26}{--- 378}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Gauss} to \textsc{Gerling} 1815 December 28}{--- 378}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsText{1.5em}{\textit{Posthumous papers.}}
\ContentsEntry{1.5em}{The perturbations of the planets}{--- 378}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsText{0pt}{II. Tables for the perturbations of Ceres.}
\ContentsText{1.5em}{\textit{Correspondence:}}
\ContentsEntry{1.5em}{\textsc{Gauss} to \textsc{Olbers} 1802 December 3}{--- 396}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Gauss} to \textsc{Olbers} 1802 December 21}{--- 396}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Gauss} to \textsc{Olbers} 1803 January 4}{--- 397}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Gauss} to \textsc{Olbers} 1803 March 1}{--- 399}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Gauss} to \textsc{Olbers} 1803 April 8}{--- 399}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Gauss} to \textsc{Olbers} 1805 January 25}{--- 400}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsText{0pt}{III. Second method.}
\ContentsEntry{1.5em}{\textit{Correspondence:} \textsc{Gauss} to \textsc{Olbers} 1805 May 10}{--- 401}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}

\SourceLeaf{653}
\needspace{4\baselineskip}
\noindent\hfill Contents.\hfill 647\par
\ContentsEntry{1.5em}{\textit{Posthumous papers:} Carrying out the calculation}{Page 402}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textit{Correspondence:} \textsc{Gauss} to \textsc{Olbers} 1805 July 2}{--- 407}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{0pt}{Remarks}{--- 410}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsRule
\ContentsHeading{PERTURBATIONS OF PALLAS.}
\ContentsText{0pt}{I. \textit{Correspondence:}}
\ContentsEntry{1.5em}{\textsc{Gauss} to \textsc{Olbers} 1806 January 3}{--- 413}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Gauss} to \textsc{Olbers} 1810 August 6}{--- 413}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Gauss} to \textsc{Olbers} 1810 October 24}{--- 414}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Gauss} to \textsc{Olbers} 1810 November 26}{--- 415}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Gauss} to \textsc{Olbers} 1810 November 30}{--- 417}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Gauss} to \textsc{Olbers} 1810 December 13}{--- 418}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Olbers} to \textsc{Gauss} 1810 December 19}{--- 419}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Gauss} to \textsc{Schumacher} 1811 January 6}{--- 419}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Olbers} to \textsc{Gauss} 1811 January 26}{--- 419}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Schumacher} to \textsc{Gauss} 1811 June 31}{--- 419}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Gauss} to \textsc{Olbers} 1811 August 12}{--- 420}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Olbers} to \textsc{Gauss} 1812 April 5}{--- 421}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Gauss} to \textsc{Bessel} 1812 May 5}{--- 421}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Olbers} to \textsc{Gauss} 1812 May 12}{--- 421}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Gauss} to \textsc{Olbers} 1813 April 8}{--- 422}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Gauss} to \textsc{Olbers} 1813 July 2}{--- 422}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Gauss} to \textsc{Olbers} 1814 April 23}{--- 422}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Gauss} to \textsc{Bessel} 1814 May 18}{--- 424}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Gauss} to \textsc{Olbers} 1814 June 15}{--- 424}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Gauss} to \textsc{Olbers} 1814 September 25}{--- 425}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Gauss} to \textsc{Olbers} 1814 December 31}{--- 425}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Olbers} to \textsc{Gauss} 1815 January 25}{--- 426}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Gauss} to \textsc{Olbers} 1816 January 8}{--- 426}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Gauss} to \textsc{Olbers} 1816 February 16}{--- 426}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Olbers} to \textsc{Gauss} 1816 March 7}{--- 427}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Gauss} to \textsc{Olbers} 1816 July 24}{--- 428}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Gauss} to \textsc{Olbers} 1817 February 15}{--- 428}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Gauss} to \textsc{Olbers} 1817 December 2}{--- 429}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Gauss} to \textsc{Encke} 1818 March 25}{--- 430}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Gauss} to \textsc{Olbers} 1818 March 31}{--- 431}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Gauss} to \textsc{Schumacher} 1822 March 17}{--- 431}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Gauss} to \textsc{Gerling} 1834 February 8}{--- 432}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Encke} to \textsc{Gauss} 1834 October 4}{--- 432}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Gauss} to \textsc{Encke} 1834 October 13}{--- 433}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Hansen} to \textsc{Gauss} 1843 February 7}{--- 433}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Gauss} to \textsc{Hansen} 1843 March 11}{--- 436}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Gauss} to \textsc{Bessel} 1843 March 21}{--- 437}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}

\SourceLeaf{654}
\needspace{4\baselineskip}
\noindent 648\hfill Contents.\hfill\mbox{}\par
\ContentsText{0pt}{II. \textit{Posthumous papers.} Exposition d’une nouvelle méthode de calculer les perturbations planétaires avec l’application au calcul numérique des perturbations du mouvement de Pallas.}
\ContentsEntry{1.5em}{Preface}{Page 439}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Section I. Elliptic motion}{--- 440}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Section II. Instantaneous variations of the elements produced by perturbations}{--- 449}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Section III. Method for calculating the finite variations in the elements over a limited period}{--- 460}{}
\ContentsEntry{1.5em}{Section IV. First draft. Principles for determining the motion for an unlimited time}{--- 465}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Section IV. Second draft. Series expansion of periodic functions}{--- 469}{\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsText{0pt}{III. \textit{Posthumous papers.} Special perturbations of Pallas by Jupiter. First calculation.}
\ContentsEntry{1.5em}{Derivation of the formulas}{--- 473}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Sets of elements used as a basis}{--- 474}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Calculation of the perturbations}{--- 475}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Determination of the normal elements}{--- 479}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsText{0pt}{IV. \textit{Posthumous papers.} Special perturbations of Pallas by Jupiter. Second calculation.}
\ContentsEntry{1.5em}{Calculation of the perturbations}{--- 483}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Determination of the normal elements}{--- 486}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsText{0pt}{V. \textit{Posthumous papers.} General perturbations of Pallas by Jupiter. First calculation.}
\ContentsEntry{1.5em}{Formulas for the variation of the elements}{--- 489}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Expansion of a periodic function into a series}{--- 491}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Practical application of the foregoing}{--- 496}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Example calculation}{--- 500}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Expansion of a periodic function of two variables}{--- 505}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Calculation and expansion of the perturbing forces}{--- 507}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Perturbations of the inclination and the longitude of the node}{--- 513}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Perturbations of the perihelion}{--- 519}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Perturbations of the logarithm of the semiparameter}{--- 521}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Perturbations of the logarithm of the semimajor axis}{--- 522}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Perturbations of the first part of the epoch}{--- 524}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Perturbations of the second part of the epoch}{--- 525}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Determination of the normal elements}{--- 526}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsText{0pt}{VI. \textit{Posthumous papers.} General perturbations of Pallas by Jupiter. Second calculation.}
\ContentsEntry{1.5em}{Calculation and expansion of the perturbing forces; formulas for the variation of the elements}{--- 529}{}
\ContentsEntry{1.5em}{Perturbations of the inclination and the longitude of the node}{--- 542}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Perturbations of the perihelion}{--- 545}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Perturbations of the eccentricity angle}{--- 548}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Perturbations of the logarithm of the semimajor axis}{--- 549}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Perturbations of the first part of the epoch}{--- 550}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Perturbations of the second part of the epoch}{--- 552}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Combining the perturbations of the epoch}{--- 554}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Practical integration of the equations depending on the argument \(18\ContentsJupiter-7\ContentsPallas\)}{--- 557}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Rational ratio of the orbital periods of Pallas and Jupiter}{--- 557}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}

\SourceLeaf{655}
\needspace{4\baselineskip}
\noindent\hfill Contents.\hfill 649\par
\ContentsEntry{1.5em}{Determination of the normal elements}{Page 559}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Correction to the mass of Jupiter}{--- 561}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsText{0pt}{VII. Tables for the perturbations of Pallas by Jupiter.}
\ContentsEntry{1.5em}{\textit{Correspondence:} Trial calculation: \textsc{Gauss} to \textsc{Encke} 1816 August 5}{--- 565}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Formulas for calculating the tables}{--- 567}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsText{1.5em}{\textit{Correspondence:} Outline for carrying out the calculations:}
\ContentsEntry{7em}{\textsc{Gauss} to \textsc{Encke} 1816 November 7 and 1877 March 3}{--- 568}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textit{Posthumous papers:} Tables}{--- 572}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsText{0pt}{VIII. Perturbations of Pallas by Saturn, calculated by \textsc{Nicolai}.}
\ContentsText{1.5em}{\textit{Posthumous papers.}}
\ContentsEntry{1.5em}{Formulas for the variation of the elements}{--- 578}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsText{1.5em}{\textit{Correspondence.}}
\ContentsText{1.5em}{Perturbations of the logarithm of the semimajor axis, of the first part of the epoch, of the inclination, and of the longitude of the node:}
\ContentsEntry{10em}{\textsc{Nicolai} to \textsc{Gauss} 1814 March 19}{--- 579}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsText{1.5em}{Perturbations of the eccentricity angle and the longitude of the perihelion:}
\ContentsEntry{10em}{\textsc{Nicolai} to \textsc{Gauss} 1814 on Good Friday}{--- 581}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Perturbations of the second part of the epoch: \textsc{Nicolai} to \textsc{Gauss} 1814 April 22}{--- 583}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Checking the calculations: \textsc{Nicolai} to \textsc{Gauss} 1814 August 6}{--- 584}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Combining both parts of the epoch: \textsc{Nicolai} to \textsc{Gauss} 1815 March 18 and July 17}{--- 585}{\ContentsPoint\ContentsPoint}
\ContentsText{0pt}{IX. \textit{Posthumous papers.} Perturbations of Pallas by Mars.}
\ContentsEntry{1.5em}{Formulas for the variation of the elements; calculation of the perturbing forces}{--- 587}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Expansion of the perturbing forces}{--- 591}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Perturbations of the logarithm of the semimajor axis, of the first part of the epoch, and of the eccentricity angle}{--- 593}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{On the convergence of the series for the perturbing forces; another method for expanding them by introducing a factor \(\lambda\)}{--- 594}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Determination of the factor \(\lambda\)}{--- 594}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Construction of the series for the perturbing forces}{--- 596}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Another method for determining the factor \(\lambda\); solution of the equation \(a+b\cos2u=\cos(u+D)\)}{--- 599}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{0pt}{Remarks}{--- 601}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsRule
\ContentsHeading{THEORY OF THE MOTION OF THE MOON.}
\ContentsText{0pt}{\textit{Posthumous papers.}}
\ContentsEntry{1.5em}{First section. Fundamental equations for the motion of the Moon}{--- 613}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Second section. Integration of the fundamental equations with the perturbing forces of the Sun set aside}{--- 617}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\medskip\noindent VII.\hfill 82\par

\SourceLeaf{656}
\needspace{4\baselineskip}
\noindent 650\hfill Contents.\hfill\mbox{}\par
\ContentsEntry{1.5em}{Third section. First approximation}{Page 620}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Fourth section. Second approximation for the latitude}{--- 626}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Fifth section. Second approximation for the longitude}{--- 634}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{0pt}{Remarks}{--- 640}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsRule
\ContentsEntry{0pt}{Corrections and Additions}{--- 642}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{0pt}{Remarks on the Seventh Volume}{--- 643}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\begin{center}\rule{.28\linewidth}{.4pt}\end{center}
\bigskip
\begin{center}\small Göttingen, printed by the Dieterichschen Univ.-Buchdruckerei (W. Fr. Kaestner).\end{center}
\endgroup

\clearpage
\endgroup

\clearpage
\SourceLeaf{657}
\thispagestyle{empty}
\null
\clearpage
\SourceLeaf{658}
\thispagestyle{empty}
\begingroup
\setlength{\fboxsep}{5pt}
\setlength{\fboxrule}{.8pt}
\noindent\fbox{\begingroup\setlength{\fboxrule}{.35pt}\fbox{%
\begin{minipage}{\dimexpr\linewidth-4\fboxsep-2.3pt\relax}
\footnotesize
\raggedright\hyphenpenalty=10000\relax
\GaussNewcommand{\CatalogueEntry}[2]{\par\noindent\hangindent=4em\hangafter=1\makebox[4em][r]{#1\quad}#2\par}
\begin{center}
{\Large THE WORKS OF C. F. GAUSS}\\[.8em]
PUBLISHED BY THE ROYAL SOCIETY OF SCIENCES\\
IN GÖTTINGEN.\\[.6em]
DISTRIBUTED ON COMMISSION BY B. G. TEUBNER IN LEIPZIG.\\[.6em]
\rule{.2\linewidth}{.3pt}
\end{center}
\begin{center}\large A. EDITION ON PRINTING PAPER.\end{center}
\CatalogueEntry{Vol. I.}{DISQUISITIONES ARITHMETICAE. Second impression. 1870. \mbox{Price Mk.~20.---.}}
\CatalogueEntry{II.}{HIGHER ARITHMETIC. Second impression. 1876. \mbox{Price Mk.~20.---.}}
\CatalogueEntry{}{Supplements to the first impression of the second volume. 1876. \mbox{Price Mk.~2.---.}}
\CatalogueEntry{III.}{ANALYSIS. Second impression. 1876. \mbox{Price Mk.~20.---.}}
\CatalogueEntry{IV.}{PROBABILITY THEORY AND GEOMETRY. Second impression. 1880. \mbox{Price Mk.~25.---.}}
\CatalogueEntry{V.}{MATHEMATICAL PHYSICS. Second impression. 1877. \mbox{Price Mk.~25.---.}}
\CatalogueEntry{VI.}{ASTRONOMICAL TREATISES AND PAPERS. 1874. \mbox{Price Mk.~33.---.}}
\CatalogueEntry{VII.}{THEORIA MOTUS AND POSTHUMOUS PAPERS ON THEORETICAL ASTRONOMY. (Parabolic motion, perturbations of Ceres and Pallas, theory of the Moon.) 1906. \mbox{Price Mk.~30.---.}}
\CatalogueEntry{VIII.}{ARITHMETIC, ANALYSIS, PROBABILITY THEORY, GEOMETRY. (Supplements to Vols. I---IV.) 1900. \mbox{Price Mk.~24.---.}}
\CatalogueEntry{IX.}{GEODESY. (Continuation of Vol. IV.) 1903. \mbox{Price Mk.~26.---.}}
\medskip
\noindent Vol. X, together with a general index, is in preparation.\par
\begin{center}\large B. EDITION ON WRITING PAPER.\end{center}
\noindent Vols. I---VI (available only as a complete set). \mbox{Price Mk.~180.---.}\par
\noindent Vol. VII. \mbox{Price Mk.~37.---.}\par
\noindent Vol. VIII. \mbox{Price Mk.~30.---.}\par
\noindent Vol. IX. \mbox{Price Mk.~32.---.}\par
\begin{center}\rule{.2\linewidth}{.3pt}\end{center}
\par\noindent\hspace*{\parindent}Reports on the progress of the edition of \textsc{Gauss}’s works appear annually, beginning in 1898,
in the \textit{Nachrichten der Kgl. Gesellschaft der Wissenschaften zu Göttingen
(geschäftliche Mittheilungen)}.
\begin{center}
\rule{.54\linewidth}{.4pt}\\[.8em]
{\large\addfontfeatures{LetterSpace=14}GÖTTINGEN}\\[.8em]
PRINTED AT THE DIETERICHSCHE UNIVERSITÄTS-BUCHDRUCKEREI\\[.6em]
W. FR. KAESTNER.\\[.8em]
\rule{.54\linewidth}{.4pt}
\end{center}
\end{minipage}}\endgroup}
\endgroup

\clearpage
\endgroup
\clearpage
\markboth{}{}
\pagenumbering{arabic}
\renewcommand{\EdPrefix}{de-}
\pdfbookmark[-1]{Part III. Modern German translation}{de-edition}
\hypertarget{part-de}{}\zlabel{part-de}
\begingroup
\setlength{\parindent}{1.2em}\setlength{\parskip}{0pt plus .3pt}
\setlength{\emergencystretch}{1.4em}
\pagestyle{fancy}\fancyhf{}
\fancyhead[L]{\small THEORIA MOTUS CORPORUM COELESTIUM}
\fancyfoot[C]{\thepage}\GaussNewcommand{\headrulewidth}{.25pt}
\GaussNewcommand{\SourceLeaf}[1]{\hypertarget{native-#1}{}\label{native-#1}}
\GaussNewcommand{\VIIInlineSourceHead}[4]{%
  \par\Needspace{4\baselineskip}\smallskip
  \hbox to\linewidth{#1%
    \makebox[.125\linewidth][l]{\small #2}%
    \parbox[c]{.75\linewidth}{\centering\small #3}%
    \makebox[.125\linewidth][r]{\small #4}%
  }\nopagebreak[4]\smallskip
}
\GaussNewcommand{\thefootnote}{*)}
\widowpenalty=10000\clubpenalty=10000\displaywidowpenalty=10000
\raggedbottom
\GaussNewcommand{\BareRoot}[2][]{\mathord{{}^{#1}\!\surd}#2}
\makeatletter
\GaussNewcommand{\HistoricalNoteEight}[1]{\begingroup
\GaussNewcommand{\thefootnote}{[*)]}
\long\def\@makefntext##1{\noindent [*)\ ##1}
\footnote{#1}\endgroup}
\makeatother
\makeatletter
\GaussNewcommand{\HistoricalDisplayNoteMark}{\begingroup\GaussNewcommand{\thefootnote}{[*)]}\footnotemark\endgroup}\GaussNewcommand{\HistoricalDisplayNoteText}[1]{\begingroup\GaussNewcommand{\thefootnote}{[*)]}\long\def\@makefntext##1{\noindent [*)\ ##1}\footnotetext{#1}\endgroup\ignorespaces}
\makeatother
\providecommand{\AstroSymbols}{}
\GaussNewcommand{\AscendingNode}{\text{\mdseries\GaussWasy{19}}}
\makeatletter
\GaussNewcommand{\HistoricalNoteDouble}[1]{\begingroup
\GaussNewcommand{\thefootnote}{[**)]}
\long\def\@makefntext##1{\noindent [**)\ ##1}
\footnote{#1}\endgroup}
\makeatother
\GaussNewcommand{\HistoricalNoteDoubleUnbracketed}[1]{\begingroup\GaussNewcommand{\thefootnote}{**)}\footnote{#1}\endgroup}
\makeatletter
\GaussNewcommand{\HistoricalUnmarkedNote}[1]{\begingroup
\GaussNewcommand{\thefootnote}{}
\long\def\@makefntext##1{\noindent ##1}
\footnote{#1}\endgroup\ignorespaces}
\makeatother
\GaussNewcommand{\SourceLeaf}[1]{\hypertarget{\EdPrefix native-#1}{}}

\setlength{\emergencystretch}{6em}

\clearpage
\SourceLeaf{002}\pdfbookmark[0]{Werke. Siebenter Band}{de-werke-cover}\hypertarget{de-werke-cover}{}\zlabel{de-werke-cover}
\thispagestyle{empty}
\begin{center}
\vspace*{.8in}
{\Large CARL FRIEDRICH GAUSS}\par\bigskip
{\Huge WERKE}\par\bigskip
{\large SIEBENTER BAND}\par\vspace{.6in}
HERAUSGEGEBEN\par\medskip
VON DER\par\bigskip
{\small KÖNIGLICHEN GESELLSCHAFT DER WISSENSCHAFTEN}\par\medskip
ZU\par\bigskip
{\large GÖTTINGEN}\par\vfill
{\small IN KOMMISSION BEI B. G. TEUBNER IN LEIPZIG}\par\medskip
1906.
\end{center}
\clearpage
\SourceLeaf{004}\pdfbookmark[1]{Werke. Band VII.}{de-half-title}
\thispagestyle{empty}
\begin{center}\vspace*{2.3in}
{\Large CARL FRIEDRICH GAUSS WERKE}\par\bigskip
{\large BAND VII.}
\end{center}
\clearpage
\SourceLeaf{006}\pdfbookmark[1]{Werke. Siebenter Band.}{de-werke-title}
\thispagestyle{empty}
\begin{center}
{\Large CARL FRIEDRICH GAUSS}\par\bigskip
{\Huge WERKE}\par\bigskip
{\large SIEBENTER BAND.}\par\medskip
\includegraphics[height=2.05in]{de_gauss_title_vignette_1870.jpg}\par\medskip
HERAUSGEGEBEN\par\smallskip
VON DER\par\medskip
{\small KÖNIGLICHEN GESELLSCHAFT DER WISSENSCHAFTEN}\par\smallskip
ZU\par\medskip
{\large GÖTTINGEN.}\par\vfill
{\small IN KOMMISSION BEI B. G. TEUBNER IN LEIPZIG.}\par\medskip
1906.
\end{center}
\clearpage
\SourceLeaf{008}\pdfbookmark[0]{Theorie der Bewegung der Himmelskörper}{de-theoria-title}\hypertarget{de-theoria-title}{}\zlabel{de-theoria-title}
\thispagestyle{empty}
\begin{center}
\vspace*{.3in}
{\LARGE THEORIE}\par\bigskip
{\Large DER BEWEGUNG}\par\bigskip
{\Large DER HIMMELSKÖRPER}\par\bigskip
IN\par\bigskip
{\small KEGELSCHNITTEN UM DIE SONNE}\par\bigskip
VON\par\bigskip
{\large CARL FRIEDRICH GAUSS}\par\bigskip
\rule{.6\linewidth}{.3pt}\par\bigskip
{\small HAMBURG, VERLAG VON FRID. PERTHES UND I. H. BESSER}\par\medskip
1809.\par\medskip
\rule{.3\linewidth}{.3pt}\par\bigskip
Erhältlich
\end{center}
{\footnotesize\noindent
\begin{tabular*}{\linewidth}{@{}l@{\extracolsep{\fill}}l@{}}
\textsc{Paris} bei Treuttel \& Würtz. & \textsc{London} bei R. H. Evans.\\
\textsc{Stockholm} bei A. Wiborg. & \textsc{St. Petersburg} bei Klostermann.\\
\textsc{Madrid} bei Sancha. & \textsc{Florenz} bei Molini, Landi \& C\raisebox{.2ex}{\scriptsize o}.\\
\end{tabular*}\par\smallskip\noindent
\textsc{Amsterdam} in der Buchhandlung Kunst- und Industrie-Comptoir.\par}

\clearpage
\thispagestyle{empty}
\pdfbookmark[0]{Ausgabe und Quellen}{de-translation-sources}\hypertarget{de-translation-sources}{}\zlabel{de-translation-sources}
\begin{center}\textbf{Ausgabe und Quellen}\end{center}
\noindent Diese deutsche Fassung enthält die historischen Titelblätter, das Vorwort, das Inhaltsverzeichnis und alle 192 Artikel aus Carl Friedrich Gauß’ \textit{Theoria motus corporum coelestium in sectionibus conicis solem ambientium} (Hamburg, 1809) nach dem Abdruck in seinen \textit{Werken}, Band~VII (Göttingen und Leipzig, 1906), einschließlich der drei Tafeln, der vier Abbildungen und Brendels historischer Bemerkungen. Sie enthält außerdem alle 18 Zusätze zur Theoria motus und die zugehörigen historischen Bemerkungen. Es folgen die neun Notizen und Briefe zur Bestimmung von Kometenbahnen sowie Gauß’ neue Tafel für die parabolische Bewegung mit vollständiger Erläuterung und allen drei Teilen. Die Briefe an Encke, Olbers und den Herausgeber sowie Brendels Bemerkungen schließen den Teil zur parabolischen Bewegung ab. Der Teil über die Störungen der Ceres enthält beide Methoden, die Briefe und Tafeln sowie Brendels Bemerkungen. Der Teil über die Störungen der Pallas enthält alle 37 Briefe der Ausgabe von 1906 und die vollständige \textit{Darstellung einer neuen Methode zur Berechnung der Planetenstörungen} mit beiden Entwürfen des vierten Abschnitts. Es folgen beide Rechnungen der speziellen Störungen durch Jupiter, die erste Rechnung der allgemeinen Störungen und die zweite Rechnung bis zum Ende des zweiten mit [11] bezeichneten Abschnitts auf S. 561–564 der Ausgabe von 1906. Der zweite mit [11] bezeichnete Abschnitt wurde am 9. Dezember 2026 von Claude Opus 5.5 mit Aufwandsstufe max nach der am Scan geprüften Transkription ins heutige Deutsch übertragen. Die Zeilenbeschriftungen seiner Tafel auf S. 563 liegen in den benutzten Exemplaren im Bundsteg, sodass nur ihre gedruckten Enden wiedergegeben sind; den meisten Einträgen der neunten Spalte der großen Tafel auf S. 562 fehlt aus demselben Grund die letzte Ziffer. An beiden Stellen wird nichts ergänzt. Darauf folgen die Tafeln für die Jupiterstörungen sowie die Abschnitte über die Störungen durch Saturn und Mars. Zum Teil über Pallas gehören Brendels Bemerkungen. Die Theorie der Mondbewegung umfasst alle fünf Abschnitte und Brendels Bemerkungen. Den Abschluss bilden die historischen Berichtigungen und Zusätze, F. Kleins Bemerkungen, das historische Inhaltsverzeichnis mit dem Druckvermerk, das unnummerierte Leerblatt und der Verlagskatalog. Die Preisangaben von 25 Mk. (A. IV), 30 Mk. (A. VII) und 180 Mk. (B, Bände I–VI) folgen den Lesungen der schwer erkennbaren Ziffern im Exemplar von 1906. 
\par\medskip\noindent Der historische Text folgt dem vom \href{https://gdz.sub.uni-goettingen.de/id/PPN236008730}{Göttinger Digitalisierungszentrum} digitalisierten Exemplar. Die unsignierte Titelvignette zeigt dasselbe Motiv wie auf dem Titelblatt von 1906. Die Reproduktion stammt aus dem \href{https://commons.wikimedia.org/w/index.php?oldid=1179960952}{zweiten Abdruck von Band I aus dem Jahr 1870}, Exemplar der University of California Libraries, mit der Kennzeichnung \href{https://creativecommons.org/publicdomain/mark/1.0/}{Public Domain Mark 1.0}.
\par\medskip\noindent KI-Übersetzung aus dem Lateinischen und Französischen, KI-Übertragung ins moderne Deutsch und KI-Satz. Am 9. Dezember 2026 wurden die Formeln der Ausgabe in der Originalsprache von Claude Opus 5.5 mit Aufwandsstufe max mit den gedruckten Seiten verglichen und berichtigt; dieselben Berichtigungen stehen auch hier: das runde Epsilon und die fetten kursiven Großbuchstaben des Drucks von 1906 im ganzen Band, seine fetten Artikelnummern in der Theoria motus und der Exposition; auf S. 173–183 und 384–394 der Ausgabe von 1906 die einzeilige Formel in Artikel 132 und das kommaförmige Zeichen unter \(\theta''\) im selben Artikel, die fetten x und y in Artikel 134, die Klammern von \(\sin(A''D'-\delta'')\), \(\alpha\) in \(t-\alpha\), die Schlusspunkte von drei Formeln sowie fünf Flecken oder Zeichen des Göttinger Exemplars, die als drei Punkte, als Punkt über einem Gleichheitszeichen und als Strich über \(\tilde\omega'\) gelesen worden waren.

\clearpage
\pdfbookmark[0]{Vorwort.}{de-praefatio}\hypertarget{de-praefatio}{}\zlabel{de-praefatio}
\begin{center}\Large VORWORT.\end{center}
\medskip
\SourceLeaf{010}Nachdem \textsc{Kepler}s Genie die Gesetze der Planetenbewegung entdeckt hatte, standen genügend Hilfsmittel zur Verfügung, um die Elemente der einzelnen Planeten aus den Beobachtungen zu gewinnen. \textsc{Tycho Brahe}, der die praktische Astronomie auf eine bis dahin unbekannte Höhe geführt hatte, hatte sämtliche Planeten über eine lange Reihe von Jahren mit solcher Sorgfalt und Ausdauer beobachtet, dass \textsc{Kepler}, dem würdigsten Erben eines solchen Schatzes, nur noch die Auswahl der Beobachtungen blieb, die für den jeweils gesteckten Zweck geeignet schienen. Wesentlich erleichtert wurde diese Arbeit zudem durch die mittleren Bewegungen der Planeten, die schon lange zuvor aus den ältesten Beobachtungen mit größter Genauigkeit bestimmt worden waren.

Die Astronomen, die nach \textsc{Kepler} versuchten, die Planetenbahnen mithilfe neuerer oder besserer Beobachtungen noch genauer zu vermessen, konnten auf dieselben oder sogar auf noch mehr Hilfsmittel zurückgreifen. Die Aufgabe bestand nicht mehr darin, völlig unbekannte Elemente zu ermitteln. Die bekannten Elemente mussten nur geringfügig berichtigt und enger eingegrenzt werden.

Das vom großen \textsc{Newton} entdeckte Prinzip der allgemeinen Gravitation eröffnete ein ganz neues Gebiet. Es zeigte, dass sich \emph{alle} Himmelskörper, deren Bewegung allein von der Kraft der Sonne bestimmt wird, notwendig
\SourceLeaf{011}denselben Gesetzen fügen müssen, die nach \textsc{Kepler}s Befund für die fünf Planeten galten, sofern man diese Gesetze nur geringfügig abändert. Gestützt auf die Beobachtungen hatte \textsc{Kepler} erklärt, dass die Bahn jedes Planeten eine Ellipse ist, auf der um die Sonne, die einen der Brennpunkte einnimmt, gleichmäßig Flächen überstrichen werden, und zwar so, dass sich die Umlaufzeiten auf verschiedenen Ellipsen wie die \(3/2\)-Potenzen der großen Halbachsen verhalten. Ausgehend vom Prinzip der allgemeinen Gravitation wies \textsc{Newton} a priori nach, dass sich alle Körper, die der Anziehungskraft der Sonne unterliegen, auf Kegelschnitten bewegen müssen. Die Planeten zeigen uns eine Art von Kegelschnitten, nämlich Ellipsen. Die übrigen Arten, Parabeln und Hyperbeln, müssen als ebenso möglich gelten, sofern sich Körper mit der jeweils erforderlichen Geschwindigkeit unter dem Einfluss der Sonnenkraft bewegen. Ferner wies er nach, dass die Sonne stets einen Brennpunkt des Kegelschnitts einnimmt, dass die Flächen, die ein und derselbe Körper in verschiedenen Zeitspannen um die Sonne überstreicht, zu diesen Zeitspannen proportional sind und dass sich schließlich die Flächen, die verschiedene Körper in gleichen Zeitspannen um die Sonne überstreichen, wie die Quadratwurzeln der Halbparameter ihrer Bahnen verhalten. Das letzte dieser Gesetze stimmt bei elliptischer Bewegung mit \textsc{Kepler}s letztem Gesetz überein und gilt auch für parabolische und hyperbolische Bewegung. Auf diese lässt sich Keplers Gesetz mangels Umläufen nicht anwenden. Damit war ein Faden gefunden, an dem man sich in das bisher unzugängliche Labyrinth der Kometenbewegungen wagen konnte. Das gelang so gut, dass eine einzige Hypothese, nämlich die Annahme parabolischer Bahnen, zur Erklärung der Bewegungen aller Kometen genügte, die genau beobachtet worden waren. Damit hatte das System der allgemeinen Gravitation der Analysis neue und höchst glänzende Triumphe verschafft. Die Kometen, die bis dahin immer ungebändigt geblieben waren oder sich bald wieder aufrührerisch und widerspenstig gezeigt hatten, wenn sie besiegt schienen, ließen sich die Zügel anlegen. Aus Feinden zu Gästen geworden, setzten sie ihren Weg auf den von der Rechnung vorgezeichneten Bahnen fort und fügten sich getreulich denselben ewigen Gesetzen wie die Planeten.

Schon die Bestimmung parabolischer Kometenbahnen aus Beobachtungen brachte weit größere Schwierigkeiten mit sich als die Bestimmung elliptischer Planetenbahnen. Das lag vor allem daran, dass Kometen nur während einer kürzeren
\SourceLeaf{012}Zeitspanne sichtbar waren. Der Mathematiker konnte also keine Beobachtungen auswählen, die sich für den einen oder anderen Zweck besonders eigneten. Er war auf diejenigen angewiesen, die der Zufall ihm geboten hatte, sodass die bei den Planetenrechnungen eingesetzten besonderen Verfahren kaum je angewandt werden konnten. Der große \textsc{Newton} selbst, der führende Mathematiker seines Jahrhunderts, machte aus der Schwierigkeit des Problems kein Geheimnis, ging aber, wie zu erwarten war, auch aus diesem Wettstreit als Sieger hervor. Viele Mathematiker nach \textsc{Newton} widmeten sich demselben Problem, freilich mit unterschiedlichem Erfolg, doch bleibt heute kaum noch etwas zu wünschen übrig.

Dabei ist zu bedenken, dass auch bei diesem Problem die Kenntnis eines Elements des Kegelschnitts die Schwierigkeit auf sehr willkommene Weise verringert. Schon mit der Annahme einer parabolischen Bahn wird die große Achse als unendlich groß angesetzt. Denn alle Parabeln unterscheiden sich, wenn man von ihrer Lage absieht, allein durch den größeren oder kleineren Abstand des Scheitels vom Brennpunkt, während Kegelschnitte im Allgemeinen eine unendlich größere Vielfalt zulassen. Es gab freilich keinen hinreichenden Grund für die Annahme, dass die Kometenbahnen vollkommen parabolisch seien. Vielmehr muss es als unendlich unwahrscheinlich gelten, dass die Natur einer solchen Annahme je entsprochen hat. Es stand jedoch fest, dass die Erscheinungen eines Himmelskörpers auf einer Ellipse oder Hyperbel, deren große Achse im Verhältnis zum Parameter sehr groß ist, in der Nähe des Perihels nur sehr wenig von der Bewegung auf einer Parabel mit demselben Abstand des Scheitels vom Brennpunkt abweichen. Die Abweichung wird umso geringer, je größer jenes Verhältnis der Achse zum Parameter ist. Ferner hatte die Erfahrung gezeigt, dass zwischen der beobachteten und der für eine parabolische Bahn berechneten Bewegung kaum je größere Unterschiede übrig blieben, als sich den hier meist recht erheblichen Beobachtungsfehlern selbst mit Sicherheit zuschreiben ließen. Die Astronomen hielten es daher für angebracht, bei der Parabel zu bleiben. Mit Recht, denn es fehlte jedes Hilfsmittel, mit dem man hinreichend sicher hätte ermitteln können, ob und in welchem Maß Abweichungen von der Parabel vorlagen. Eine Ausnahme bildet der berühmte \textsc{Halley}sche Komet, der eine sehr lang gestreckte Ellipse beschreibt. Weil man ihn wiederholt beobachtet hat, wenn er
\SourceLeaf{013}zum Perihel zurückkehrte, ist uns seine Umlaufzeit bekannt geworden. Ist daraus die große Achse bekannt, so dürfte die Berechnung der übrigen Elemente kaum schwieriger sein als die Bestimmung einer parabolischen Bahn. Zu erwähnen ist auch, dass Astronomen bei einigen anderen, etwas länger beobachteten Kometen versucht haben, die Abweichung von der Parabel zu bestimmen. Alle zu diesem Zweck vorgeschlagenen oder angewandten Verfahren beruhen jedoch auf der Annahme, dass die Abweichung von der Parabel gering ist. Bei diesen Versuchen lieferte daher die zuvor berechnete Parabel bereits Näherungswerte für die einzelnen Elemente, abgesehen von der großen Achse oder der von ihr abhängigen Umlaufzeit. Diese Werte bedurften nur geringer Berichtigungen. Zudem muss man einräumen, dass alle diese Versuche kaum je eine sichere Entscheidung ermöglichten, wenn man vielleicht den Kometen von 1770 ausnimmt.

Sobald feststand, dass sich die Bewegung des 1781 entdeckten neuen Planeten mit der parabolischen Hypothese nicht vereinbaren ließ, begannen die Astronomen, ihm eine Kreisbahn anzupassen. Das lässt sich mit einer sehr leichten und einfachen Rechnung bewerkstelligen. Glücklicherweise war die Bahn dieses Planeten nur mäßig exzentrisch. So lieferten die ·durch jene Annahme gewonnenen Elemente wenigstens eine grobe Näherung, auf der sich dann die Bestimmung der elliptischen Elemente aufbauen ließ. Mehrere andere sehr günstige Umstände kamen hinzu. Die langsame Bewegung des Planeten und die sehr geringe Neigung seiner Bahn gegen die Ebene der Ekliptik vereinfachten die Rechnungen erheblich und gestatteten die Anwendung besonderer Verfahren, die für andere Fälle ungeeignet waren. Zugleich zerstreuten sie die Sorge, dass der Planet, in den Strahlen der Sonne verschwunden, sich später der Suche entziehen könnte. Unter anderen Umständen, besonders wenn sein Licht außerdem schwächer gewesen wäre, hätte diese Sorge die Gemüter durchaus beunruhigen können. Eine genauere Bestimmung der Bahn ließ sich somit gefahrlos aufschieben, bis man aus zahlreicheren und zeitlich weiter auseinanderliegenden Beobachtungen diejenigen auswählen konnte, die dem Zweck am besten zu entsprechen schienen.

\SourceLeaf{014}In allen Fällen also, in denen die Bahnen von Himmelskörpern aus Beobachtungen abzuleiten waren, gab es beachtliche Vorteile, die die Anwendung besonderer Verfahren nahelegten oder wenigstens ermöglichten. Der wichtigste davon war, dass man durch hypothetische Annahmen schon Näherungswerte für einige Elemente gewinnen konnte, ehe man sich an die Berechnung der elliptischen Elemente machte. Dennoch erscheint es recht erstaunlich, dass die allgemeine Aufgabe

\begin{quote}\itshape
Die Bahn eines Himmelskörpers ohne jede hypothetische Annahme aus Beobachtungen zu bestimmen, die nur einen kurzen Zeitraum umfassen und daher keine für die Anwendung besonderer Verfahren geeignete Auswahl zulassen
\end{quote}
\noindent bis zum Beginn dieses Jahrhunderts beinahe ganz vernachlässigt oder zumindest von niemandem ernsthaft und angemessen behandelt worden ist. Ihre Schwierigkeit und Eleganz hätten sie gewiss den Theoretikern empfehlen können, auch wenn ihr großer Nutzen unter den Praktikern noch nicht feststand. Es hatte sich nämlich allgemein die Meinung durchgesetzt, dass eine solche vollständige Bestimmung aus Beobachtungen, die auf eine kürzere Zeitspanne beschränkt sind, \emph{unmöglich} sei. Diese Meinung war schlecht begründet, da inzwischen mit größter Sicherheit erwiesen ist, dass sich die Bahn eines Himmelskörpers ohne jede hypothetische Annahme schon aus guten Beobachtungen weniger Tage hinreichend genau bestimmen lässt.

Im September 1801, als ich mit einer ganz anderen Arbeit beschäftigt war, kam ich auf einige Gedanken, die zur Lösung der großen Aufgabe geeignet schienen, von der ich gesprochen habe. In einem solchen Fall lassen wir, um uns nicht zu sehr von einer fesselnden Untersuchung ablenken zu lassen, nicht selten Gedankenverbindungen unbeachtet verloren gehen, die bei näherer Prüfung reiche Früchte hätten tragen können. Vielleicht hätte auch diesen kleinen Einfällen dasselbe Schicksal gedroht, wären sie mir nicht gerade zu einer Zeit gekommen, wie man sie sich günstiger für ihre Bewahrung und Weiterentwicklung nicht hätte wünschen können. Um dieselbe Zeit war nämlich die Nachricht in aller Munde, dass am 1.~Januar jenes Jahres an der Sternwarte von Palermo ein neuer Planet entdeckt worden war. Bald wurden auch die Beobachtungen öffentlich bekannt, die der hervorragende Astronom \textsc{Piazzi} von
\SourceLeaf{015}jenem Tag bis zum 11.~Februar angestellt hatte. Damals bot sich in jener schwierigen Lage und unter solch dringendem Handlungsdruck die Gelegenheit, die Bedeutung dieser Aufgabe so deutlich wie nur möglich vor Augen zu führen. In den Annalen der Astronomie findet sich gewiss keine gleich gewichtige Gelegenheit, und eine gewichtigere ließe sich kaum denken. Denn alle Hoffnung, jenes planetarische Atom nach fast einem Jahr unter zahllosen kleinen Sternen am Himmel wiederzufinden, hing einzig von einer hinreichend genauen Kenntnis seiner Bahn ab, die allein auf diesen wenigen Beobachtungen beruhen konnte. Hätte ich je zu einem günstigeren Zeitpunkt erproben können, was meine kleinen Einfälle in der Praxis taugten, als indem ich sie damals zur Bestimmung der Bahn der Ceres einsetzte? Der Planet hatte in jenen 41 Tagen geozentrisch nur einen Bogen von drei Grad beschrieben und musste nach Ablauf eines Jahres in einer sehr weit davon entfernten Himmelsgegend gesucht werden. Diese erste Anwendung des Verfahrens erfolgte im Oktober 1801. Gleich die erste klare Nacht, in der man den Planeten anhand der so gewonnenen Zahlen suchte\footnote{Am 7.~Dezember 1801 durch den angesehenen von \textsc{Zach}.}, führte den Flüchtling der Beobachtung wieder zu. Drei weitere seit jener Zeit entdeckte Planeten boten neue Gelegenheiten, die Wirksamkeit und Allgemeinheit des Verfahrens zu prüfen und zu bestätigen.

Unmittelbar nach der Wiederauffindung der Ceres wünschten mehrere Astronomen, dass ich die bei diesen Rechnungen angewandten Verfahren veröffentlichte. Mehreres hinderte mich damals daran, diesen freundlichen Bitten nachzukommen. Ich hatte andere Verpflichtungen, wollte die Sache eines Tages ausführlicher behandeln und erwartete vor allem, dass die weitere Arbeit an dieser Untersuchung die verschiedenen Teile der Lösung zu größerer Allgemeinheit, Einfachheit und Eleganz führen würde. Da mich diese Hoffnung nicht getäuscht hat, glaube ich keinen Grund zu haben, den Aufschub zu bereuen. Die anfangs benutzten Verfahren wurden immer wieder so vielfach und so tiefgreifend verändert, dass zwischen der damaligen Berechnung der Bahn der Ceres und dem Verfahren, das
\SourceLeaf{016}in diesem Werk dargelegt wird, kaum eine Spur von Ähnlichkeit übrig geblieben ist. Eine vollständige Darstellung aller dieser nach und nach immer weiter vervollkommneten Untersuchungen lag zwar außerhalb meiner Absicht, doch hielt ich es bei mehreren Gelegenheiten, besonders wenn es um ein gewichtigeres Problem ging, für angebracht, auch die früheren Verfahren wenigstens teilweise darzustellen. Über die Lösungen der Hauptprobleme hinaus habe ich in diesem Werk vieles behandelt, was mir bei meiner recht langen Beschäftigung mit den Bewegungen der Himmelskörper auf Kegelschnitten wegen seiner analytischen Eleganz oder vor allem wegen seines praktischen Nutzens besondere Aufmerksamkeit zu verdienen schien. Dabei habe ich stets den Gegenständen oder Verfahren, die mir eigen sind, mehr Sorgfalt gewidmet. Bekanntes habe ich nur kurz berührt, soweit es der Zusammenhang der Sache zu erfordern schien.

Das ganze Werk gliedert sich demnach in zwei Teile. Im ersten Buch werden die Beziehungen zwischen den Größen entwickelt, von denen die Bewegung der Himmelskörper um die Sonne nach den Gesetzen \textsc{Kepler}s abhängt. In den beiden ersten Abschnitten geht es um die Beziehungen für einen einzelnen, für sich betrachteten Ort. Im dritten und vierten Abschnitt geht es um die Beziehungen, bei denen mehrere Orte miteinander verglichen werden. Die ersten beiden Abschnitte stellen die gebräuchlichen Verfahren und vor allem weitere Verfahren dar, die meines Erachtens für den praktischen Gebrauch bei Weitem vorzuziehen sind und von den bekannten Elementen zu den Erscheinungen führen. Die beiden folgenden Abschnitte behandeln viele sehr wichtige Aufgaben, die den Weg zu den umgekehrten Operationen bahnen. Die Erscheinungen selbst entstehen aus einer kunstvollen und verwickelten Verflechtung der Elemente. Man muss diese Art der Verflechtung genauer durchschaut haben, ehe man mit Aussicht auf Erfolg die Fäden entwirren und das Werk in seine Elemente auflösen kann. Im ersten Buch werden also die Werkzeuge und Hilfsmittel bereitgestellt, mit denen dann im zweiten Buch diese schwierige Aufgabe selbst bewältigt wird. Der größte Teil der Arbeit besteht dann darin, jene Hilfsmittel richtig zusammenzutragen, in eine geeignete Ordnung zu bringen und auf das gesteckte Ziel auszurichten.

Die meisten der wichtigeren Aufgaben wurden durch geeignete
\SourceLeaf{017}Beispiele veranschaulicht, die, wo immer es möglich war, tatsächlichen Beobachtungen entnommen sind. So wird das Vertrauen in die Wirksamkeit der Verfahren gestärkt und ihre Anwendung deutlicher vor Augen geführt. Ich hoffe zudem, dass auch weniger Geübte vom Studium dieser Gegenstände nicht abgeschreckt werden, die ohne Zweifel den fruchtbarsten und schönsten Teil der theoretischen Astronomie ausmachen.

Ich schrieb dies in Göttingen am 28.~März 1809.

\clearpage
\SourceLeaf{018}\pdfbookmark[0]{Inhalt.}{de-contenta}\hypertarget{de-contenta}{}\zlabel{de-contenta}
\begin{center}
{\Large INHALT.}\par\bigskip
{\large ERSTES BUCH.}\par\medskip
Allgemeine Beziehungen zwischen den Größen, durch die die Bewegungen der Himmelskörper um die Sonne bestimmt werden.
\end{center}
\noindent\begin{tabular}{@{}p{.18\linewidth}p{.78\linewidth}@{}}
Abschnitt I. & \emph{Beziehungen für einen einzelnen Ort auf der Bahn.}\\[.4em]
Abschnitt II. & \emph{Beziehungen für einen einzelnen Ort im Raum.}\\[.4em]
Abschnitt III. & \emph{Beziehungen zwischen mehreren Orten auf der Bahn.}\\[.4em]
Abschnitt IV. & \emph{Beziehungen zwischen mehreren Orten im Raum.}
\end{tabular}
\begin{center}\bigskip
{\large ZWEITES BUCH.}\par\medskip
Untersuchung der Bahnen der Himmelskörper anhand geozentrischer Beobachtungen.
\end{center}
\noindent\begin{tabular}{@{}p{.18\linewidth}p{.78\linewidth}@{}}
Abschnitt I. & \emph{Bestimmung der Bahn aus drei vollständigen Beobachtungen.}\\[.4em]
Abschnitt II. & \emph{Bestimmung der Bahn aus vier Beobachtungen, von denen nur zwei vollständig sind.}\\[.4em]
Abschnitt III. & \emph{Bestimmung der Bahn, die mit beliebig vielen Beobachtungen möglichst gut übereinstimmt.}\\[.4em]
Abschnitt IV. & \emph{Über die Bahnbestimmung unter Berücksichtigung von Störungen.}
\end{tabular}
\par\bigskip\noindent\textsc{Tafeln.}

\clearpage
\SourceLeaf{019}\pdfbookmark[0]{Erstes Buch.}{de-liber-primus}\hypertarget{de-liber-primus}{}\zlabel{de-liber-primus}
\begin{center}
{\Large ERSTES BUCH.}\par\bigskip
{\large ALLGEMEINE BEZIEHUNGEN ZWISCHEN DEN GRÖSSEN, DURCH DIE DIE BEWEGUNGEN DER HIMMELSKÖRPER UM DIE SONNE BESTIMMT WERDEN.}\par\bigskip
\pdfbookmark[1]{Erster Abschnitt.}{de-sectio-prima}
{\large ERSTER ABSCHNITT.}\par\medskip
\emph{Beziehungen für einen einzelnen Ort auf der Bahn.}\par\bigskip
\pdfbookmark[2]{1.}{de-article-001}\textbf{1.}
\end{center}
In diesem Werk werden wir die Bewegungen der Himmelskörper nur insoweit betrachten, als sie von der Anziehungskraft der Sonne bestimmt werden. Von unserer Untersuchung ausgeschlossen sind daher alle Nebenplaneten, die Störungen, welche die Hauptplaneten aufeinander ausüben, und jede Drehbewegung. Die bewegten Körper selbst betrachten wir als mathematische Punkte und setzen voraus, dass alle Bewegungen nach den folgenden Gesetzen vor sich gehen, die daher als Grundlage aller Untersuchungen in diesem Werk anzusehen sind.

I. Die Bewegung eines jeden Himmelskörpers erfolgt stets in ein und derselben Ebene, in der auch der Mittelpunkt der Sonne liegt.

II. Die vom Körper beschriebene Bahn ist ein Kegelschnitt mit einem Brennpunkt im Mittelpunkt der Sonne.

III. Die Bewegung auf dieser Bahn erfolgt so, dass die in verschiedenen
\SourceLeaf{020}Zeitintervallen um die Sonne überstrichenen Flächeninhalte diesen Intervallen proportional sind. Drückt man also die Zeiten und Flächeninhalte durch Zahlen aus, so ergibt jeder Flächeninhalt, geteilt durch die Zeit, in der die Fläche überstrichen wird, einen unveränderlichen Quotienten.

IV. Für verschiedene Körper, die sich um die Sonne bewegen, stehen die Quadrate dieser Quotienten im zusammengesetzten Verhältnis der den Bahnen entsprechenden Parameter und der jeweiligen Summen aus der Sonnenmasse und den Massen der bewegten Körper.

Bezeichnet man also mit $2p$ den Parameter der Bahn, auf der sich der Körper bewegt, mit $\mu$ die Materiemenge dieses Körpers (wobei die Masse der Sonne $=1$ gesetzt wird) und mit $\frac{1}{2}g$ den Flächeninhalt, den er in der Zeit $t$ um die Sonne überstreicht, so ist $\frac{g}{t\BareRoot{p}\cdot\BareRoot{(1+\mu)}}$ eine für alle Himmelskörper konstante Zahl. Da es gleichgültig ist, welchen Körper wir zur Bestimmung des Wertes dieser Zahl heranziehen, werden wir sie aus der Bewegung der Erde ableiten, deren mittleren Abstand von der Sonne wir als Längeneinheit wählen. Unsere Zeiteinheit ist stets der mittlere Sonnentag. Bezeichnet ferner $\pi$ das Verhältnis des Kreisumfangs zum Durchmesser, so ist der Flächeninhalt der ganzen von der Erde beschriebenen Ellipse offenbar $\pi\BareRoot{p}$. Er ist daher $=\frac{1}{2}g$ zu setzen, wenn man für $t$ das siderische Jahr einsetzt. Damit wird unsere Konstante~$=\frac{2\pi}{t\BareRoot{(1+\mu)}}$. Um den Zahlenwert dieser Konstanten zu ermitteln, die wir im Folgenden mit $k$ bezeichnen, setzen wir nach der neuesten Bestimmung das siderische Jahr, also $t=365{,}2563835$, und die Erdmasse, also $\mu=\frac{1}{354710}=0{,}000\,0028\,192$, an. Daraus ergibt sich

\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[15em][l]{$\log 2\pi$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $0{,}798\,1798\,684$\\[.3em]
\makebox[15em][l]{Kompl. $\log t$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $7{,}437\,4021\,852$\\[.3em]
\makebox[15em][l]{Kompl. $\log\BareRoot{(1+\mu)}$\hfill .\,.\,.\,.\,.} & $9{,}999\,9993\,878$\\[.3em]
\hline
\makebox[15em][l]{$\log k$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $8{,}235\,5814\,414$\\[.3em]
\multicolumn{1}{c}{$k=$} & $0{,}017\,2020\,9895$
\end{tabular}
\end{center}

\par\Needspace{4\baselineskip}
\SourceLeaf{020b}
\begin{center}
\pdfbookmark[2]{2.}{de-article-002}\textbf{2.}
\end{center}
Die eben dargelegten Gesetze unterscheiden sich von denen, die unser \textsc{Kepler} entdeckt hat, nur darin, dass sie in einer für alle Arten von Kegelschnitten geltenden Form angegeben sind und dass die Wirkung des bewegten Körpers auf die Sonne berücksichtigt wird, von der der Faktor $\BareRoot{(1+\mu)}$ abhängt. Betrachten wir diese Gesetze als Erscheinungen, die aus unzähligen und unzweifelhaften Beobachtungen abgeleitet sind, so zeigt uns die Geometrie, welche Wirkung
\SourceLeaf{021}die Sonne auf die sie umkreisenden Körper ausüben muss, damit diese Erscheinungen beständig auftreten. So findet man, dass die Sonne auf die sie umkreisenden Körper so wirkt, als triebe eine Anziehungskraft, deren Stärke dem Quadrat der Entfernung umgekehrt proportional ist, die Körper zum Mittelpunkt der Sonne hin. Gehen wir umgekehrt von der Annahme einer solchen Anziehungskraft als Prinzip aus, so ergeben sich diese Erscheinungen daraus als notwendige Folgen. Hier genügt es, die Gesetze angegeben zu haben. Bei ihrem Zusammenhang mit dem Gravitationsprinzip brauchen wir hier umso weniger zu verweilen, als nach dem großen \textsc{Newton} mehrere Autoren diesen Gegenstand behandelt haben, darunter der berühmte \textsc{Laplace}, der ihn in seinem vollendeten Werk \textit{Mécanique Céleste} so behandelt hat, dass nichts weiter zu wünschen blieb.

\begin{center}
\pdfbookmark[2]{3.}{de-article-003}\textbf{3.}
\end{center}

Untersuchungen über die Bewegungen der Himmelskörper, soweit sie in Kegelschnitten erfolgen, erfordern keineswegs eine vollständige Theorie dieser Kurvenart. Vielmehr genügt uns eine einzige allgemeine Gleichung, auf der alles Weitere aufbaut. Dabei scheint es am zweckmäßigsten, gerade diejenige Gleichung zu wählen, die sich bei der Untersuchung einer nach dem Anziehungsgesetz beschriebenen Kurve als charakteristische Gleichung ergibt. Bestimmen wir nämlich einen beliebigen Ort des Körpers auf seiner Bahn durch die Abstände $x, y$ von zwei in der Bahnebene gezogenen Geraden, die sich im Mittelpunkt der Sonne, also in einem der Brennpunkte der Kurve, rechtwinklig schneiden, und bezeichnen wir außerdem den stets positiv zu nehmenden Abstand des Körpers von der Sonne mit $r$, so erhalten wir zwischen $r, x, y$ die lineare Gleichung $r+\alpha x+\beta y=\gamma$. Darin bezeichnen $\alpha, \beta, \gamma$ konstante Größen, wobei $\gamma$ seiner Natur nach stets positiv ist. Ändern wir die an sich willkürliche Lage der Geraden, auf die sich die Abstände $x, y$ beziehen, so ändern sich die Form der Gleichung und der Wert von $\gamma$ offensichtlich nicht, sofern sich die Geraden weiterhin rechtwinklig schneiden. Dagegen nehmen $\alpha$ und $\beta$ andere Werte an. Offenbar kann man die Lage so bestimmen, dass $\beta$ den Wert $=0$ annimmt und $\alpha$ jedenfalls nichtnegativ ist. Schreiben wir dann für $\alpha, \gamma$ jeweils $e, p$, so nimmt unsere Gleichung die Form $r+ex=p$ an. Die Gerade, auf die sich dann die Abstände $y$ beziehen, heißt \emph{Apsidenlinie}, $p$ \emph{Halbparameter} und $e$ \emph{Exzentrizität}. Der Kegelschnitt schließlich heißt \emph{Ellipse}, \emph{Parabel} oder \emph{Hyperbel}, je nachdem, ob $e$ kleiner als, gleich oder größer als eins ist.

\SourceLeaf{022}Im Übrigen ist leicht einzusehen, dass die Lage der Apsidenlinie durch die angegebenen Bedingungen vollständig bestimmt ist, außer in dem einen Fall, in dem sowohl $\alpha$ als auch $\beta$ von vornherein $=0$ waren. In diesem Fall gilt stets $r=p$, auf welche Geraden sich die Abstände $x, y$ auch beziehen. Da also $e=0$ gilt, gehört die Kurve (die dann ein Kreis ist) nach unserer Definition zur Gattung der Ellipsen. Sie hat aber die Besonderheit, dass die Lage der Apsiden völlig beliebig bleibt, sofern man diesen Begriff auch auf diesen Fall ausdehnen will.

\par\Needspace{4\baselineskip}
\begin{center}
\SourceLeaf{022b}\pdfbookmark[2]{4.}{de-article-004}\textbf{4.}
\end{center}
Anstelle des Abstands $x$ führen wir nun den Winkel $v$ zwischen der Apsidenlinie und der von der Sonne zum Ort des Körpers gezogenen Geraden (dem \emph{Radiusvektor}) ein. Dieser Winkel werde von dem Teil der Apsidenlinie aus gemessen, für den die Abstände $x$ positiv sind, und wachse in Richtung der Bewegung des Körpers. So ergibt sich $x=r\cos v$, und unsere Formel lautet damit $r=\frac{p}{1+e\cos v}$. Daraus können wir unmittelbar Folgendes schließen.

I. Für $v=0$ nimmt der Radiusvektor $r$ seinen kleinsten Wert an, nämlich $=\frac{p}{1+e}$. Dieser Punkt heißt \emph{Perihel}.

II. Entgegengesetzten Werten von $v$ entsprechen gleiche Werte von $r$. Daher teilt die Apsidenlinie den Kegelschnitt in zwei gleiche Teile.

III. In der \emph{Ellipse} wächst $r$ von $v=0$ an stetig, bis es den größten Wert $\frac{p}{1-e}$ im \emph{Aphel} bei $v=180^{0}$ erreicht. Nach dem Aphel nimmt es wieder so ab, wie es zuvor zugenommen hat, bis bei $v=360^{0}$ erneut das Perihel erreicht ist. Der Teil der Apsidenlinie, der auf der einen Seite vom Perihel und auf der anderen vom Aphel begrenzt wird, heißt \emph{große Achse}. Daher ist die große Halbachse, die auch \emph{mittlerer Abstand} heißt, $=\frac{p}{1-ee}$. Der Abstand des Mittelpunkts der Achse (des \emph{Mittelpunkts der Ellipse}) vom Brennpunkt ist $\frac{ep}{1-ee}=ea$, wobei $a$ die große Halbachse bezeichnet.

IV. Bei der \emph{Parabel} gibt es dagegen streng genommen kein Aphel. Der Wert von $r$ wächst unbegrenzt, je näher $v$ an $+180^{0}$ oder $-180^{0}$ herankommt. Für $v=\pm180^{0}$ wird der Wert von $r$ unendlich. Das zeigt, dass die Apsidenlinie die Kurve auf der dem Perihel gegenüberliegenden Seite nicht schneidet. Streng genommen kann man daher weder von einer großen Achse noch von einem Mittelpunkt der Kurve sprechen. Nach dem üblichen Vorgehen in der Analysis erweitern wir jedoch die für die Ellipse gefundenen Formeln, weisen der großen Achse einen unendlichen Wert zu und verlegen den Mittelpunkt der Kurve in unendliche Entfernung vom Brennpunkt.

\SourceLeaf{023}V. Bei der \emph{Hyperbel} schließlich ist $v$ auf noch engere Grenzen beschränkt, nämlich auf den Bereich zwischen $v = -(180^0-\psi)$ und $v = +(180^0-\psi)$. Dabei bezeichnet $\psi$ den Winkel mit dem Kosinus $= \frac{1}{e}\cdot$ Nähert sich nämlich $v$ diesen Grenzen, so wächst $r$ ins Unendliche. Setzte man für $v$ einen dieser Grenzwerte selbst ein, so ergäbe sich für $r$ ein unendlicher Wert. Das zeigt, dass eine Gerade, die mit der Apsidenlinie nach oben oder nach unten den Winkel $180^0-\psi$ bildet, die Hyperbel überhaupt nicht schneidet. Für die so ausgeschlossenen Werte, nämlich von $180^0-\psi$ bis $180^0+\psi$, weist unsere Formel $r$ einen negativen Wert zu. Die Gerade, die unter einem solchen Winkel zur Apsidenlinie geneigt ist, schneidet die Hyperbel selbst zwar nicht. Verlängert man sie aber nach rückwärts, so trifft sie den anderen Ast der Hyperbel. Dieser ist bekanntlich vom ersten Ast ganz getrennt und zu dem Brennpunkt hin konvex, in dem sich die Sonne befindet. Bei unserer Untersuchung, die, wie bereits bemerkt, auf der Annahme beruht, dass $r$ positiv anzusetzen ist, lassen wir diesen anderen Ast der Hyperbel jedoch außer Betracht. Auf ihm könnte sich nur ein Himmelskörper bewegen, auf den die Sonne nach denselben Gesetzen eine abstoßende statt einer anziehenden Kraft ausübte. — Streng genommen gibt es also auch bei der Hyperbel kein Aphel. Als Gegenstück zum Aphel kann man den Punkt des abgewandten Astes auffassen, der auf der Apsidenlinie liegt und den Werten $v = 180^0$, $r = -\frac{p}{e-1}$ entspricht. Wollen wir wie bei der Ellipse den Wert des Ausdrucks $\frac{p}{1-ee}$ auch hier, wo er negativ wird, als große Halbachse der Hyperbel bezeichnen, so gibt das Doppelte dieser Größe den Abstand des eben erwähnten Punkts vom Perihel an und zeigt zugleich, dass er auf der anderen Seite des Perihels liegt als der entsprechende Punkt bei der Ellipse. Ebenso nimmt $\frac{ep}{1-ee}$, also der Abstand des Mittelpunkts zwischen diesen beiden Punkten (des Mittelpunkts der Hyperbel) vom Brennpunkt, hier wegen seiner entgegengesetzten Lage einen negativen Wert an.

\par\Needspace{4\baselineskip}
\begin{center}
\SourceLeaf{023b}\pdfbookmark[2]{5.}{de-article-005}\textbf{5.}
\end{center}
Der Winkel $v$ liegt bei der Parabel zwischen $-180^0$ und $+180^0$, bei der Hyperbel zwischen $-(180^0-\psi)$ und $+(180^0-\psi)$. Bei der Ellipse dagegen durchläuft er in immer wiederkehrenden Perioden den ganzen Kreis. Wir nennen ihn die \emph{wahre Anomalie} des bewegten Körpers. Bisher haben allerdings fast alle Astronomen die wahre Anomalie bei der Ellipse vom Aphel statt vom Perihel an gezählt, entgegen der Analogie zur Parabel und zur Hyperbel, bei denen es kein Aphel gibt und man daher vom Perihel ausgehen musste. Bei der Wiederherstellung der Analogie zwischen allen Arten von Kegelschnitten
\SourceLeaf{024}zögerten wir umso weniger, als uns die französischen Astronomen der jüngsten Zeit bereits mit ihrem Beispiel vorangegangen waren.

Oft ist es zweckmäßig, die Form des Ausdrucks $r = \frac{p}{1+e\cos v}$ etwas zu ändern. Insbesondere sind die folgenden Formen zu beachten.
\[
r = \frac{p}{1+e-2e\sin\frac{1}{2}v^2} = \frac{p}{1-e+2e\cos\frac{1}{2}v^2}
\]
\[
r = \frac{p}{(1+e)\cos\frac{1}{2}v^2+(1-e)\sin\frac{1}{2}v^2}\cdot
\]

Für die Parabel gilt also $r = \frac{p}{2\cos\frac{1}{2}v^2}$. Für die Hyperbel empfiehlt sich besonders die Form $r = \frac{p\cos\psi}{2\cos\frac{1}{2}(v+\psi)\cos\frac{1}{2}(v-\psi)}\cdot$

\par\Needspace{4\baselineskip}
\begin{center}
\SourceLeaf{024b}\pdfbookmark[2]{6.}{de-article-006}\textbf{6.}
\end{center}
Wir wenden uns nun dem Zusammenhang zwischen der Bewegung und der \emph{Zeit} zu. Setzen wir wie in Art. 1 den in der Zeit $t$ um die Sonne überstrichenen Flächeninhalt $= \frac{1}{2}g$ und die Masse des bewegten Körpers $= \mu$, wobei die Masse der Sonne $= 1$ gesetzt wird, so erhalten wir $g = kt\BareRoot{p}.\BareRoot{(1+\mu)}$. Das Differential des Flächeninhalts ist $= \frac{1}{2}rr\,\mathrm{d}v$, woraus $kt\BareRoot{p}.\BareRoot{(1+\mu)}
= \int rr\,\mathrm{d}v$ folgt. Das Integral ist so zu nehmen, dass es für $t=0$ verschwindet. Die Integration muss je nach Art des Kegelschnitts unterschiedlich durchgeführt werden. Daher betrachten wir die einzelnen Arten getrennt und beginnen mit der ELLIPSE.

Der Bruch, durch den $r$ aus $v$ bestimmt wird, hat zwei Glieder im Nenner. Diesen Nachteil beseitigen wir zunächst, indem wir anstelle von $v$ eine neue Größe einführen. Dazu setzen wir $\operatorname{tang}\frac{1}{2}v\BareRoot{\frac{1-e}{1+e}}
= \operatorname{tang}\frac{1}{2}E$. Die letzte Formel des vorigen Artikels ergibt dann für $r$
\[
r = \frac{p\cos\frac{1}{2}E^2}{(1+e)\cos\frac{1}{2}v^2} = p\left(\frac{\cos\frac{1}{2}E^2}{1+e}+\frac{\sin\frac{1}{2}E^2}{1-e}\right) = \frac{p}{1-ee}(1-e\cos E).
\]
Weiter erhalten wir $\frac{\mathrm{d}E}{\cos\frac{1}{2}E^2} = \frac{\mathrm{d}v}{\cos\frac{1}{2}v^2}\BareRoot{\frac{1-e}{1+e}}$ und damit $\mathrm{d}v = \frac{p\,\mathrm{d}E}{r\BareRoot{(1-ee)}}$. Daraus folgt
\[
rr\,\mathrm{d}v = \frac{r\,\grave{p}\,\mathrm{d}E}{\BareRoot{(1-ee)}} = \frac{pp}{(1-ee)^{\frac{3}{2}}}(1-e\cos E)\,\mathrm{d}E,
\]
und durch Integration
\[
kt\BareRoot{p}.\BareRoot{(1+\mu)} = \frac{pp}{(1-ee)^{\frac{3}{2}}}(E-e\sin E)+\mathrm{Const.}
\]
Rechnen wir also die Zeit vom Durchgang durch das Perihel an, wo $v=0$ und $E=0$ gelten
\SourceLeaf{025}und somit die Konstante $= 0$ ist, so erhalten wir wegen $\frac{p}{1-ee}=a$
\[
E-e\sin E = \frac{kt\BareRoot{(1+\mu)}}{a^{\frac{3}{2}}}\cdot
\]

In dieser Gleichung muss der Hilfswinkel $E$, der \emph{exzentrische Anomalie} heißt, im Bogenmaß ausgedrückt werden. Natürlich können wir den Winkel weiterhin in Grad usw. angeben, sofern wir auch $e\sin E$ und $\frac{kt\BareRoot{(1+\mu)}}{a^{\frac{3}{2}}}$ auf dieselbe Weise ausdrücken. Durch Multiplikation mit $206264{,}806$ erhält man diese Größen in Bogensekunden. Die Multiplikation der zweiten Größe können wir uns ersparen, indem wir $k$ von vornherein in Bogensekunden einsetzen und somit anstelle des oben angegebenen Werts $k = 3548^{\prime\prime}{,}18761$ setzen. Sein Logarithmus ist $= 3{,}550\,0065\,746$. — Die auf diese Weise ausgedrückte Größe $\frac{kt\BareRoot{(1+\mu)}}{a^{\frac{3}{2}}}$ heißt \emph{mittlere Anomalie}. Sie wächst also proportional zur Zeit, und zwar täglich um $\frac{k\BareRoot{(1+\mu)}}{a^{\frac{3}{2}}}$. Dieser Zuwachs heißt \emph{mittlere tägliche Bewegung}. Die mittlere Anomalie bezeichnen wir mit $M$.

\par\Needspace{4\baselineskip}
\begin{center}
\SourceLeaf{025b}\pdfbookmark[2]{7.}{de-article-007}\textbf{7.}
\end{center}
Im Perihel sind also die wahre, die exzentrische und die mittlere Anomalie $= 0$.
Wenn die wahre Anomalie dann zunimmt, nehmen auch die exzentrische und die mittlere zu.
Dabei bleibt die exzentrische kleiner als die wahre und die mittlere kleiner als die
exzentrische, bis im Aphel alle drei zugleich $= 180^0$ werden. Von dort bis zum Perihel
ist die exzentrische Anomalie stets größer als die wahre und die mittlere größer als
die exzentrische, bis im Perihel alle drei $= 360^0$ werden, was gleichbedeutend damit
ist, dass sie alle wieder $= 0$ sind. Entsprechen der wahren Anomalie $v$ die exzentrische $E$ und die mittlere $M$, so
ergibt sich allgemein, dass der wahren Anomalie $360^0-v$ die exzentrische
$360^0-E$ und die mittlere $360^0-M$ entsprechen.
Die Differenz $v-M$ zwischen der wahren und der mittleren Anomalie heißt
\emph{Mittelpunktsgleichung}. Sie ist somit vom Perihel bis zum Aphel positiv und
vom Aphel bis zum Perihel negativ. Im Perihel und im Aphel selbst verschwindet sie.
Da nun $v$ und $M$ den ganzen Kreis von $0$ bis $360^0$ in derselben Zeit durchlaufen,
erhält man die Zeit eines Umlaufs, die auch \emph{Umlaufzeit} heißt, in Tagen, indem
man $360^0$ durch die tägliche Bewegung $\frac{k\BareRoot{(1+\mu)}}{a^{\frac{3}{2}}}$
teilt. Daraus ergibt sich, dass bei verschiedenen Körpern, die die Sonne umlaufen,
die Quadrate der Umlaufzeiten proportional zu den Kuben der mittleren Abstände sind,
soweit sich die Massen der Körper oder, genauer gesagt, deren Unterschiede
vernachlässigen lassen.

\par\Needspace{4\baselineskip}
\begin{center}
\SourceLeaf{026}\pdfbookmark[2]{8.}{de-article-008}\textbf{8.}
\end{center}
Wir stellen nun diejenigen Beziehungen zwischen den Anomalien und dem Radiusvektor
zusammen, die besondere Beachtung verdienen. Ihre Herleitung bereitet niemandem
Schwierigkeiten, der mit der trigonometrischen Analysis auch nur einigermaßen vertraut
ist. Mehrere dieser Formeln lassen sich eleganter schreiben, wenn man anstelle von $e$
einen Winkel einführt, dessen Sinus $=e$ ist. Bezeichnen wir ihn mit $\varphi$, so gilt $\BareRoot{(1-ee)}=\cos\varphi$, $\BareRoot{(1+e)}=\cos(45^0-\frac{1}{2}\varphi)\BareRoot{2}$, $\BareRoot{(1-e)}=\cos(45^0+\frac{1}{2}\varphi)\BareRoot{2}$, $\BareRoot{\frac{1-e}{1+e}}=\operatorname{tang}(45^0-\frac{1}{2}\varphi)$, $\BareRoot{(1+e)}+\BareRoot{(1-e)}=2\cos\frac{1}{2}\varphi$, $\BareRoot{(1+e)}-\BareRoot{(1-e)}=2\sin\frac{1}{2}\varphi$. Die wichtigsten Beziehungen zwischen $a$, $p$, $r$, $e$, $\varphi$, $v$, $E$ und $M$ sind die folgenden.\HistoricalNoteEight{Handschriftliche Bemerkung:]
\[
\begin{gathered}
1=\cos v\cos E+\frac{\sin v\sin E}{\cos\varphi},\\
\cos\varphi=\frac{\sin v\sin E}{1-\cos v\cos E},\\
\sin\varphi=\frac{\cos E-\cos v}{1-\cos v\cos E}\cdot
\end{gathered}
\]
}
\[
\mathrm{I.}\quad p=a\cos\varphi^2
\]
\[
\mathrm{II.}\quad r=\frac{p}{1+e\cos v}
\]
\[
\mathrm{III.}\quad r=a(1-e\cos E)
\]
\[
\mathrm{IV.}\quad \cos E=\frac{\cos v+e}{1+e\cos v},\quad\mathrm{oder}\quad\cos v=\frac{\cos E-e}{1-e\cos E}
\]
\[
\begin{aligned}
\mathrm{V.}\quad\sin\frac{1}{2}E&=\BareRoot{\frac{1}{2}(1-\cos E)}\\
&=\sin\frac{1}{2}v\BareRoot{\frac{1-e}{1+e\cos v}}=\sin\frac{1}{2}v\BareRoot{\frac{r(1-e)}{p}}\\
&=\sin\frac{1}{2}v\BareRoot{\frac{r}{a(1+e)}}
\end{aligned}
\]
\[
\begin{aligned}
\mathrm{VI.}\quad\cos\frac{1}{2}E&=\BareRoot{\frac{1}{2}(1+\cos E)}\\
&=\cos\frac{1}{2}v\BareRoot{\frac{1+e}{1+e\cos v}}=\cos\frac{1}{2}v\BareRoot{\frac{r(1+e)}{p}}\\
&=\cos\frac{1}{2}v\BareRoot{\frac{r}{a(1-e)}}
\end{aligned}
\]
\[
\mathrm{VII.}\quad\operatorname{tang}\frac{1}{2}E=\operatorname{tang}\frac{1}{2}v\operatorname{tang}(45^0-\frac{1}{2}\varphi)
\]
\[
\mathrm{VIII.}\quad\sin E=\frac{r\sin v\cos\varphi}{p}=\frac{r\sin v}{a\cos\varphi}
\]
\[
\begin{aligned}
\mathrm{IX.}\quad r\cos v&=a(\cos E-e)\\
&=2a\cos(\frac{1}{2}E+\frac{1}{2}\varphi+45^0)\cos(\frac{1}{2}E-\frac{1}{2}\varphi-45^0)
\end{aligned}
\]
\[
\begin{aligned}
\mathrm{X.}\quad\sin\frac{1}{2}(v-E)&=\sin\frac{1}{2}\varphi\sin v\BareRoot{\frac{r}{p}}\\
&=\sin\frac{1}{2}\varphi\sin E\BareRoot{\frac{a}{r}}
\end{aligned}
\]
\SourceLeaf{027}
\[
\begin{aligned}
\mathrm{XI.}\quad\sin\frac{1}{2}(v+E)&=\cos\frac{1}{2}\varphi\sin v\BareRoot{\frac{r}{p}}\\
&=\cos\frac{1}{2}\varphi\sin E\BareRoot{\frac{a}{r}}
\end{aligned}
\]
\[
\mathrm{XII.}\quad M=E-e\sin E.
\]

\par\Needspace{4\baselineskip}
\begin{center}
\SourceLeaf{027b}\pdfbookmark[2]{9.}{de-article-009}\textbf{9.}
\end{center}
Verlängert man das Lot, das von einem beliebigen Punkt der Ellipse auf die
Apsidenlinie gefällt wird, rückwärts, bis es den Kreis um den Mittelpunkt der Ellipse
mit dem Radius $a$ schneidet, so ist die Neigung des zum Schnittpunkt gehörenden Radius
gegen die Apsidenlinie (in demselben Sinne verstanden wie oben bei der wahren Anomalie)
gleich der exzentrischen Anomalie, wie sich ohne Weiteres aus Gl. IX des vorigen Artikels
ergibt. Ferner ist klar, dass $r\sin v$ der Abstand eines beliebigen Punktes der
Ellipse von der Apsidenlinie ist. Da dieser nach Gl. VIII $= a\cos\varphi\sin E$ ist,
wird er für $E = 90^0$, also im Mittelpunkt der Ellipse, am größten. Dieser größte
Abstand, der $= a\cos\varphi = \frac{p}{\cos\varphi} = \BareRoot{ap}$ ist, heißt
\emph{kleine Halbachse}. Im Brennpunkt der Ellipse, also für $v = 90^0$, ist dieser
Abstand offenbar $= p$, also gleich dem Halbparameter.

\par\Needspace{4\baselineskip}
\begin{center}
\SourceLeaf{027c}\pdfbookmark[2]{10.}{de-article-010}\textbf{10.}
\end{center}
Die Gleichungen in Art. 8 enthalten alles, was zur Berechnung der exzentrischen und
der mittleren Anomalie aus der wahren oder der exzentrischen und der wahren Anomalie
aus der mittleren erforderlich ist. Um die exzentrische Anomalie aus der wahren zu
bestimmen, verwendet man gewöhnlich Formel VII. Meist eignet sich dazu jedoch Gl. X
besser, besonders wenn die Exzentrizität nicht zu groß ist. In diesem Fall lässt sich
$E$ nach X genauer berechnen als nach VII. Bei Anwendung von Gl. X erhält man außerdem
den in XII benötigten Logarithmus des Sinus von $E$ unmittelbar aus Gl. VIII. Bei
Anwendung von VII müsste man ihn den Tafeln entnehmen. Entnimmt man diesen Logarithmus
also auch beim erstgenannten Verfahren den Tafeln, so erhält man damit zugleich eine
Bestätigung dafür, dass die Rechnung richtig durchgeführt wurde. Solche Prüfungen
und Bestätigungen einer Rechnung sind stets von großem Wert. Wir werden daher bei
allen in diesem Werk dargelegten Verfahren, wo es sich ohne Weiteres einrichten lässt,
beständig für solche Kontrollen sorgen.
--- Zur weiteren Veranschaulichung fügen wir ein vollständig durchgerechnetes Beispiel bei.

\Needspace{22\baselineskip}
Gegeben seien $v = 310^0\,55^{\prime}\,29^{\prime\prime}{,}64$, $\varphi = 14^0\,12^{\prime}\,1^{\prime\prime}{,}87$ und $\log r = 0{,}3307640$. Gesucht sind $p$, $a$, $E$ und $M$.

\SourceLeaf{028}
\begin{center}

\end{center}
\footnotetext{Der an einen Logarithmus angefügte Buchstabe $n$ zeigt an, dass die zugehörige Zahl negativ ist.}

\noindent Daraus folgt
\[
\begin{gathered}
\frac{1}{2}(v-E)=-4^0\,58^{\prime}\,22^{\prime\prime}{,}94;\quad v-E=-9^0\,56^{\prime}\,45^{\prime\prime}{,}88;\\
E=320^0\,52^{\prime}\,15^{\prime\prime}{,}52.
\end{gathered}
\]
\noindent Ferner ergibt sich
\begin{center}
%
\end{center}

\begin{center}
Berechnung von $\log\sin E$ nach Formel VIII.
\end{center}
\begin{center}
%
\end{center}

\noindent Daraus folgt
\[
\begin{gathered}
e\sin E\ \mathrm{in\ Bogensekunden}=-31932^{\prime\prime}{,}14=-8^0\,52^{\prime}\,12^{\prime\prime}{,}14\\
\mathrm{und}\quad M=329^0\,44^{\prime}\,27^{\prime\prime}{,}66.
\end{gathered}
\]
\Needspace{12\baselineskip}
\noindent Mit Formel VII würde sich die Berechnung von $E$ wie folgt gestalten.
\begin{center}
%
\end{center}
Daraus erhält man $\frac{1}{2}E=160^0\,26^{\prime}\,7^{\prime\prime}{,}76$ und $E=320^0\,52^{\prime}\,15^{\prime\prime}{,}52$ wie oben.

\par\Needspace{4\baselineskip}
\begin{center}
\SourceLeaf{029}\pdfbookmark[2]{11.}{de-article-011}\textbf{11.}
\end{center}
Das inverse Problem, das unter dem Namen \textsc{Kepler}\emph{sches Problem} bekannt ist und darin besteht, aus der mittleren Anomalie die wahre Anomalie und den Radiusvektor zu bestimmen, kommt in der Praxis viel häufiger vor. Die Astronomen stellen die Mittelpunktsgleichung gewöhnlich als unendliche Reihe in den Sinuswerten der Winkel $M$, $2M$, $3M$ usw. dar. Jeder Koeffizient eines solchen Sinusterms ist selbst eine unendliche Reihe in Potenzen der Exzentrizität. Mehrere Autoren haben diese Formel für die Mittelpunktsgleichung entwickelt. Wir hielten es hier umso weniger für nötig, bei ihr zu verweilen, als sie sich unseres Erachtens für den praktischen Gebrauch weit weniger eignet als das indirekte Verfahren, besonders wenn die Exzentrizität nicht sehr klein ist. Daher werden wir das indirekte Verfahren in der Form, die uns am zweckmäßigsten erscheint, etwas ausführlicher erläutern.

Die Gleichung XII, $E = M + e\sin E$, gehört zu den transzendenten Gleichungen und lässt sich durch endlich viele direkte Rechenoperationen nicht lösen. Man muss sie durch wiederholtes Probieren lösen, indem man von einem Näherungswert für $E$ ausgeht und diesen mit geeigneten Verfahren so oft korrigiert, bis er der Gleichung genau genügt, also entweder mit der vollen Genauigkeit, die die Sinustafeln erlauben, oder wenigstens mit der für den beabsichtigten Zweck ausreichenden Genauigkeit. Erfolgen diese Korrekturen nach einer zuverlässigen und festen Regel, so besteht zwischen einem solchen indirekten Verfahren und einer Lösung durch Reihen kaum ein wesentlicher Unterschied. Lediglich der Anfangswert der Unbekannten ist beim indirekten Verfahren bis zu einem gewissen Grad frei wählbar. Das ist eher als Vorteil anzusehen, weil ein passend gewählter Wert die Korrekturen erheblich beschleunigen kann. Es sei $\varepsilon$ ein Näherungswert für $E$ und $x$ die noch hinzuzufügende Korrektur (in Bogensekunden), sodass der Wert $E = \varepsilon + x$ unserer Gleichung genau genügt. Man berechne $e\sin\varepsilon$ in Bogensekunden mithilfe von Logarithmen und entnehme dabei den Tafeln zugleich die Änderung von $\log\sin\varepsilon$ bei einem Schritt von $1^{\prime\prime}$ für den Winkel $\varepsilon$ sowie die Änderung von $\log e\sin\varepsilon$ bei einer Änderung der Zahl $e\sin\varepsilon$ um eine Einheit. Diese Änderungen seien ohne Rücksicht auf ihre Vorzeichen der Reihe nach $\lambda$ und $\mu$. Es bedarf kaum der Erwähnung, dass beide Logarithmen mit gleich vielen Dezimalstellen angegeben sein sollen. Liegt nun $\varepsilon$ bereits so nahe am wahren Wert von $E$, dass die Änderungen des Logarithmus des Sinus von $\varepsilon$ bis $\varepsilon+x$ und die Änderungen des Logarithmus der Zahl von $e\sin\varepsilon$ bis $e\sin(\varepsilon+x)$ als gleichmäßig gelten können, so kann man offenbar $e\sin(\varepsilon+x) = e\sin\varepsilon \pm \frac{\lambda x}{\mu}$ setzen, wobei das \SourceLeaf{030}obere Vorzeichen im ersten und vierten Quadranten und das untere im zweiten und dritten gilt. Da nun $\varepsilon+x = M+e\sin(\varepsilon+x)$ ist, ergibt sich $x = \frac{\mu}{\mu\mp\lambda}(M+e\sin\varepsilon-\varepsilon)$ und für den wahren Wert von $E$ folglich $\varepsilon+x = M+e\sin\varepsilon \pm \frac{\lambda}{\mu\mp\lambda}(M+e\sin\varepsilon-\varepsilon)$, mit den Vorzeichen wie angegeben. Ferner sieht man leicht, dass ohne Rücksicht auf das Vorzeichen $\mu:\lambda = 1:e\cos\varepsilon$ und daher stets $\mu > \lambda$ gilt. Somit liegt im ersten und letzten Quadranten $M+e\sin\varepsilon$ zwischen $\varepsilon$ und $\varepsilon+x$, im zweiten und dritten dagegen $\varepsilon+x$ zwischen $\varepsilon$ und $M+e\sin\varepsilon$. Diese Regel kann es erleichtern, auf die Vorzeichen zu achten. War der angenommene Wert $\varepsilon$ noch zu weit vom wahren Wert entfernt, um die obige Annahme als hinreichend genau gelten zu lassen, so ergibt dieses Verfahren gewiss einen wesentlich näheren Wert. Mit ihm ist dieselbe Rechnung noch einmal oder, falls nötig, mehrmals zu wiederholen. Betrachtet man den Unterschied zwischen dem Anfangswert $\varepsilon$ und dem wahren Wert als Größe erster Ordnung, so ist leicht ersichtlich, dass der Fehler des neuen Werts von zweiter Ordnung ist und sich durch Wiederholung der Rechnung auf die vierte, achte und weitere Ordnungen vermindert. Je kleiner außerdem die Exzentrizität ist, desto schneller konvergieren die aufeinanderfolgenden Korrekturen.

\par\Needspace{4\baselineskip}
\begin{center}
\SourceLeaf{030b}\pdfbookmark[2]{12.}{de-article-012}\textbf{12.}
\end{center}
Ein Näherungswert für $E$, mit dem man die Rechnung beginnen kann, wird sich meist leicht finden lassen, besonders wenn die Aufgabe für mehrere Werte von $M$ zu lösen und für einige davon bereits gelöst ist. Fehlen alle anderen Hilfsmittel, so steht wenigstens fest, dass $E$ zwischen den Grenzen $M$ und $M \pm e$ liegen muss (wobei die Exzentrizität $e$ in Bogensekunden ausgedrückt wird und das obere Vorzeichen im ersten und zweiten Quadranten, das untere im dritten und vierten gilt). Daher kann man als Anfangswert für $E$ entweder $M$ selbst oder einen nach einer groben Schätzung vergrößerten oder verkleinerten Wert ansetzen. Es versteht sich fast von selbst, dass die erste Rechnung bei einem wenig genauen Anfangswert keine besondere Genauigkeit verlangt und dass kleinere Tafeln, wie sie der berühmte \textsc{Lalande} erstellt hat, völlig ausreichen. Zur Erleichterung der Rechnung wird man ferner für $\varepsilon$ stets Werte wählen, deren Sinus sich ohne Interpolation unmittelbar den Tafeln entnehmen lassen. Man kann etwa volle Bogenminuten oder Vielfache von zehn Bogensekunden wählen, je nachdem, ob die verwendeten Tafeln in Schritten von einer Bogenminute oder von zehn Bogensekunden fortschreiten. Wie diese Regeln anzupassen sind, wenn man die Winkel nach der neuen Dezimalteilung angibt, kann sich jeder selbst überlegen.

\par\Needspace{4\baselineskip}
\begin{center}
\SourceLeaf{031}\pdfbookmark[2]{13.}{de-article-013}\textbf{13.}
\end{center}
\emph{Beispiel.} Die Exzentrizität sei dieselbe wie im Beispiel in Art. 10, und es sei
\[
M = 332^0\,28^{\prime}\,54^{\prime\prime}{,}76.
\]
Drückt man die Exzentrizität in Bogensekunden aus, so beträgt hier $\log e$ $4{,}704\,1513$, und somit ist $e=50600^{\prime\prime}=14^0\,3^{\prime}\,20^{\prime\prime}$. Da $E$ hier kleiner als $M$ sein muss, setzen wir für die erste Rechnung $\varepsilon=326^0$ und erhalten aus den kleineren Tafeln
\begin{center}
\small
\begin{tabular}{@{}llp{13em}@{}}
\makebox[7em][l]{$\log\sin\varepsilon$\hfill .\,.\,.\,.\,.} & $9{,}74756_n,$ & Änderung je $1^{\prime}$ .\,.\,.\,.\,. $19$, also $\lambda=0{,}32$\\[.3em]
\makebox[7em][l]{$\log e$ in Sek.\hfill .\,.\,.} & $4{,}70415$ & \\
\cline{1-2}
 & $4{,}45171_n$ &
\end{tabular}
\end{center}
\begin{center}
\small
\begin{tabular}{@{}llp{12em}@{}}
\multicolumn{2}{@{}l}{daraus $e\sin\varepsilon=-28295^{\prime\prime}=-7^0\,51^{\prime}\,35^{\prime\prime}$.} & Änderung des Logarithmus je Tafeleinheit, die hier $10$\\
$M+e\sin\varepsilon=$ & $324\ \ 37\ \ 20$ & Bogensekunden entspricht, .\,.\,.\,.\,. $16$, also $\mu=1{,}6$\\[.3em]
Abweichung von $\varepsilon$ .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & $1\ \ 22\ \ 40=4960^{\prime\prime}$. &
\end{tabular}
\end{center}
\noindent Daraus folgt $\frac{0{,}32}{1{,}28}\times4960^{\prime\prime}=1240^{\prime\prime}=20^{\prime}\,40^{\prime\prime}$. Der korrigierte Wert lautet somit $E$~$=324^0\,37^{\prime}\,20^{\prime\prime}-20^{\prime}\,40^{\prime\prime}=324^0\,16^{\prime}\,40^{\prime\prime}$. Mit diesem Wert wiederholen wir die Rechnung anhand der größeren Tafeln.
\begin{center}
\begin{tabular}{@{}lll@{}}
\makebox[9em][l]{$\log\sin\varepsilon$\hfill .\,.\,.\,.\,.\,.} & $9{,}766\,3058_n$ & $\lambda=29{,}25$\\[.3em]
\makebox[9em][l]{$\log e$\hfill .\,.\,.\,.\,.\,.\,.\,.} & $4{,}704\,1513$ & \\
\cline{1-2}
 & $4{,}470\,4571_n$ & $\mu=147$
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{@{}ll@{}}
\multicolumn{2}{l}{$e\sin\varepsilon=-29543^{\prime\prime}{,}17=-8^0\,12^{\prime}\,23^{\prime\prime}{,}17$}\\[.3em]
$M+e\sin\varepsilon=$ & $324\ \ 16\ \ 31{,}59$\\[.3em]
Abweichung von $\varepsilon$ .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & $8{,}41$.
\end{tabular}
\end{center}
\noindent Multipliziert man diese Differenz mit $\frac{\lambda}{\mu-\lambda}=\frac{29{,}25}{117{,}75}$, so erhält man $2^{\prime\prime}{,}09$. Der erneut korrigierte Wert $E=324^0\,16^{\prime}\,31^{\prime\prime}{,}59-2^{\prime\prime}{,}09=324^0\,16^{\prime}\,29^{\prime\prime}{,}50$ ist damit auf $0^{\prime\prime}{,}01$ genau.

\par\Needspace{4\baselineskip}
\begin{center}
\SourceLeaf{031b}\pdfbookmark[2]{14.}{de-article-014}\textbf{14.}
\end{center}
Die Gleichungen in Art. 8 liefern mehrere Verfahren, um die wahre Anomalie und den Radiusvektor aus der exzentrischen Anomalie zu bestimmen. Die zweckmäßigsten davon werden wir erläutern.

\SourceLeaf{032}I. Beim üblichen Verfahren bestimmt man $v$ nach Gl. VII und anschließend $r$ nach Gl. II. Behält man für $p$ den in Art. 10 angegebenen Wert bei, so ergibt sich für das Beispiel des vorigen Artikels folgende Rechnung.
\begin{center}
\begin{tabular}{@{}ll@{}}
\multicolumn{2}{l}{$\frac{1}{2}E=162^0\,8^{\prime}\,14^{\prime\prime}{,}75$}\\[.3em]
\makebox[16em][l]{$\log\operatorname{tang}\frac{1}{2}E$\hfill .\,.\,.\,.\,.\,.} & $9{,}508\,2198_n$\\[.3em]
\makebox[16em][l]{$\log\operatorname{tang}(45^0-\frac{1}{2}\varphi)$\hfill .\,.} & $9{,}891\,2427$\\[.3em]
\hline\noalign{\vskip2pt}
\makebox[16em][l]{$\log\operatorname{tang}\frac{1}{2}v$\hfill .\,.\,.\,.\,.\,.\,.} & $9{,}616\,9771_n$\\[.3em]
\multicolumn{2}{l}{$\frac{1}{2}v=157^0\,30^{\prime}\,41^{\prime\prime}{,}50$}\\[.3em]
\multicolumn{2}{l}{$v=315\ \ 1\ \ 23{,}00$}\\[.3em]
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[16em][l]{$\log e$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $9{,}389\,7262$\\[.3em]
\makebox[16em][l]{$\log\cos v$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $9{,}849\,6597$\\[.3em]
\hline
 & $9{,}239\,3859$\\[.3em]
$e\cos v=$ & $0{,}173\,5345$\\[.3em]
\hline
\makebox[16em][l]{$\log p$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $0{,}395\,4837$\\[.3em]
\makebox[16em][l]{$\log(1+e\cos v)$\hfill .\,.\,.\,.\,.} & $0{,}069\,4959$\\[.3em]
\hline
\makebox[16em][l]{$\log r$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $0{,}325\,9878$\\[.3em]
\end{tabular}
\end{center}

II. Das folgende Verfahren ist kürzer, wenn mehrere Positionen zu berechnen sind, da die konstanten Logarithmen der Größen $\BareRoot{(a(1+e))}$ und $\BareRoot{(a(1-e))}$ nur einmal berechnet werden müssen. Aus Gl. V und VI folgt
\[
\begin{gathered}
\sin\frac{1}{2}v\cdot\BareRoot{r}=\sin\frac{1}{2}E\BareRoot{(a(1+e))}\\[.5em]
\cos\frac{1}{2}v\cdot\BareRoot{r}=\cos\frac{1}{2}E\BareRoot{(a(1-e))},
\end{gathered}
\]
woraus sich $\frac{1}{2}v$ und $\log\BareRoot{r}$ leicht bestimmen lassen. Allgemein erhält man, wenn $P\sin Q=A$ und $P\cos Q=B$ gegeben sind, zunächst $Q$ aus der Formel $\operatorname{tang}Q=\frac{A}{B}$ und dann $P$ aus $P=\frac{A}{\sin Q}$ oder aus $P=\frac{B}{\cos Q}$. Die erste Formel ist vorzuziehen, wenn $\sin Q$ größer als $\cos Q$ ist, die zweite, wenn $\cos Q$ größer als $\sin Q$ ist. Aufgaben, die zu solchen Gleichungen führen (sie werden in diesem Werk sehr häufig vorkommen), enthalten meist die Bedingung, dass $P$ positiv sein muss. Damit ist unmittelbar entschieden, ob $Q$ zwischen $0$ und $180^0$ oder zwischen $180^0$ und $360^0$ zu wählen ist. Fehlt eine solche Bedingung, so bleibt uns diese Wahl überlassen.

In unserem Beispiel ist $e=0{,}245\,3162$
\begin{center}

\end{center}

III. Wir fügen ein drittes Verfahren hinzu, das fast ebenso einfach durchzuführen ist wie das zweite. Für Rechnungen, die höchste Genauigkeit erfordern, ist es wegen seiner größeren Präzision meist vorzuziehen. Zunächst bestimmt man $r$ nach Gl. III und dann $v$ nach X. Damit ergibt sich für unser Beispiel folgende Rechnung.
\begin{center}
%
\end{center}

Zur Kontrolle der Rechnung eignet sich Formel VIII oder XI sehr gut, besonders wenn $v$ und $r$ nach dem dritten Verfahren bestimmt wurden. Die Rechnung lautet wie folgt.
\begin{center}
%
\end{center}

\par\Needspace{4\baselineskip}
\begin{center}
\hypertarget{de-native-033-article015}{}\pdfbookmark[2]{15.}{de-article-015}\textbf{15.}
\end{center}
Da die mittlere Anomalie $M$, wie wir gesehen haben, durch $v$ und $\varphi$ vollständig bestimmt ist, ebenso wie $v$ durch $M$ und $\varphi$, müssen die differenziellen Änderungen dieser drei Größen offenbar eine Bedingungsgleichung erfüllen, wenn man alle drei zugleich als veränderlich betrachtet. Es lohnt sich, diese Gleichung herzuleiten. Differenzieren wir \SourceLeaf{034}zunächst Gleichung VII aus Art. 8, so erhalten wir $\frac{\mathrm{d}E}{\sin E}=\frac{\mathrm{d}v}{\sin v}-\frac{\mathrm{d}\varphi}{\cos\varphi}$. Differenzieren wir ebenso Gleichung XII, so ergibt sich $\mathrm{d}M=(1-e\cos E)\mathrm{d}E-\sin E\cos\varphi\,\mathrm{d}\varphi$. Eliminieren wir $\mathrm{d}E$ aus diesen Differenzialgleichungen, so erhalten wir
\[
\mathrm{d}M=\frac{\sin E(1-e\cos E)}{\sin v}\,\mathrm{d}v-\left(\sin E\cos\varphi+\frac{\sin E(1-e\cos E)}{\cos\varphi}\right)\mathrm{d}\varphi
\]
oder, wenn wir für $\sin E$ und $1-e\cos E$ die jeweiligen Werte aus den Gleichungen VIII und III einsetzen,
\[
\mathrm{d}M=\frac{r r}{a a\cos\varphi}\,\mathrm{d}v-\frac{r(r+p)\sin v}{a a\cos\varphi^2}\,\mathrm{d}\varphi
\]
oder schließlich, wenn wir beide Koeffizienten allein durch $v$ und $\varphi$ ausdrücken,
\[
\mathrm{d}M=\frac{\cos\varphi^3}{(1+e\cos v)^2}\,\mathrm{d}v-\frac{(2+e\cos v)\sin v\cos\varphi^2}{(1+e\cos v)^2}\,\mathrm{d}\varphi.
\]
Betrachten wir umgekehrt $v$ als Funktion der Größen $M$ und $\varphi$, so nimmt die Gleichung folgende Form an
\[
\mathrm{d}v=\frac{a a\cos\varphi}{r r}\,\mathrm{d}M+\frac{(2+e\cos v)\sin v}{\cos\varphi}\,\mathrm{d}\varphi
\]
oder, wenn wir $E$ anstelle von $v$ einführen\,\raisebox{-.35ex}{.}
\[
\mathrm{d}v=\frac{a a\cos\varphi}{r r}\,\mathrm{d}M+\frac{a a}{r r}(2-e\cos E-e e)\sin E\,\mathrm{d}\varphi.
\]

\par\Needspace{4\baselineskip}
\begin{center}
\hypertarget{de-native-034-article016}{}\pdfbookmark[2]{16.}{de-article-016}\textbf{16.}
\end{center}
Für die vollständige Bestimmung des Radiusvektors $r$ aus $v$ und $\varphi$ oder aus $M$ und $\varphi$ benötigt man zusätzlich $p$ oder $a$. Sein Differenzial besteht also aus drei Gliedern. Durch Differenzieren von Gleichung II aus Art. 8 erhalten wir
\[
\frac{\mathrm{d}r}{r}=\frac{\mathrm{d}p}{p}+\frac{e\sin v}{1+e\cos v}\,\mathrm{d}v-\frac{\cos\varphi\cos v}{1+e\cos v}\,\mathrm{d}\varphi.
\]
Setzen wir hier $\frac{\mathrm{d}p}{p}=\frac{\mathrm{d}a}{a}-2\operatorname{tang}\varphi\,\mathrm{d}\varphi$ (was aus der Differenzierung von Gleichung I folgt) und drücken wir gemäß dem vorigen Artikel $\mathrm{d}v$ durch $\mathrm{d}M$ und $\mathrm{d}\varphi$ aus, so erhalten wir nach den nötigen Vereinfachungen
\[
\frac{\mathrm{d}r}{r}=\frac{\mathrm{d}a}{a}+\frac{a}{r}\operatorname{tang}\varphi\sin v\,\mathrm{d}M-\frac{a}{r}\cos\varphi\cos v\,\mathrm{d}\varphi
\]
oder
\[
\mathrm{d}r=\frac{r}{a}\,\mathrm{d}a+a\operatorname{tang}\varphi\sin v\,\mathrm{d}M-a\cos\varphi\cos v\,\mathrm{d}\varphi.
\]

Diesen Formeln liegt ebenso wie den im vorigen Artikel hergeleiteten die Annahme zugrunde, dass $v$, $\varphi$ und $M$ oder vielmehr $\mathrm{d}v$, $\mathrm{d}\varphi$ und $\mathrm{d}M$ in Teilen des Radius \SourceLeaf{035}ausgedrückt werden. Will man also die Änderungen der Winkel $v$, $\varphi$ und $M$ in Bogensekunden ausdrücken, so muss man entweder diejenigen Teile der Formeln, in denen $\mathrm{d}v$, $\mathrm{d}\varphi$ oder $\mathrm{d}M$ vorkommen, durch $206264{,}8$ teilen oder diejenigen, die $\mathrm{d}r$, $\mathrm{d}p$ oder $\mathrm{d}a$ enthalten, mit derselben Zahl multiplizieren. Die Formeln des vorigen Artikels, die in dieser Hinsicht homogen sind, bedürfen also keiner Änderung.

\par\Needspace{4\baselineskip}
\begin{center}
\hypertarget{de-native-035-article017}{}\pdfbookmark[2]{17.}{de-article-017}\textbf{17.}
\end{center}
Zur Bestimmung des \emph{Maximums der Mittelpunktsgleichung} seien noch einige Bemerkungen hinzugefügt. Zunächst ist offensichtlich, dass der Unterschied zwischen der exzentrischen und der mittleren Anomalie bei $E=90^0$ am größten ist und dort $=e$ ist (ausgedrückt in Grad und deren Unterteilungen). Der Radiusvektor ist an diesem Punkt $=a$, woraus sich $v=90^0+\varphi$ und damit für die gesamte Mittelpunktsgleichung $=\varphi+e$ ergibt. Sie erreicht hier noch nicht ihr Maximum, da der Unterschied zwischen $v$ und $E$ noch über $\varphi$ hinauswachsen kann. \emph{Dieser} Unterschied ist am größten, wenn $\mathrm{d}(v-E)=0$ oder $\mathrm{d}v=\mathrm{d}E$ gilt. Dabei ist die Exzentrizität offenbar als konstant anzusehen. Unter dieser Voraussetzung gilt allgemein $\frac{\mathrm{d}v}{\sin v}=\frac{\mathrm{d}E}{\sin E}$. Also muss an dem Punkt, an dem der Unterschied zwischen $v$ und $E$ am größten ist, $\sin v=\sin E$ gelten. Aus den Gleichungen VIII und III folgt daher
\[
r=a\cos\varphi
\]
\[
e\cos E=1-\cos\varphi
\]
oder
\[
\cos E=+\operatorname{tang}\frac{1}{2}\varphi.
\]
Entsprechend findet man $\cos v=-\operatorname{tang}\frac{1}{2}\varphi$, also gilt\footnote{Die Maxima zwischen Aphel und Perihel können außer Betracht bleiben, da sie sich von denen zwischen Perihel und Aphel offenbar nur im Vorzeichen unterscheiden.}
\[
v=90^0+\operatorname{arc.}\sin\operatorname{tang}\frac{1}{2}\varphi
\]
\[
E=90^0-\operatorname{arc.}\sin\operatorname{tang}\frac{1}{2}\varphi;
\]
Daraus folgt weiter $\sin E=\BareRoot{(1-\operatorname{tang}\frac{1}{2}\varphi^2)}=\frac{\BareRoot{\cos\varphi}}{\cos\frac{1}{2}\varphi}$, sodass die gesamte Mittelpunktsgleichung an diesem Punkt
\[
=2\operatorname{arc.}\sin\operatorname{tang}\frac{1}{2}\varphi+2\sin\frac{1}{2}\varphi\cdot\BareRoot{\cos\varphi}
\]
beträgt, wobei der zweite Term in Grad und deren Unterteilungen auszudrücken ist.

An dem Punkt schließlich, an dem die gesamte Mittelpunktsgleichung selbst ihr Maximum erreicht, muss $\mathrm{d}v=\mathrm{d}M$ und damit nach Art. 15 $r=a\BareRoot{\cos\varphi}$ gelten. Daraus folgt
\SourceLeaf{036}
\[
\cos v=-\frac{1-\cos\varphi^{\frac{3}{2}}}{e}
\]
\[
\cos E=\frac{1-\BareRoot{\cos\varphi}}{e}=\frac{1-\cos\varphi}{e(1+\BareRoot{\cos\varphi})}=\frac{\operatorname{tang}\frac{1}{2}\varphi}{1+\BareRoot{\cos\varphi}},
\]
woraus sich $E$ mit höchster Genauigkeit bestimmen lässt. Ist $E$ gefunden, so ergibt sich nach den Gleichungen X und XII für die Mittelpunktsgleichung $=2\operatorname{arc.}\sin\frac{\sin\frac{1}{2}\varphi\sin E}{\BareRoot[4]{\cos\varphi}}+e\sin E$\HistoricalNoteEight{Handschriftliche Bemerkung:] $\sin E=\BareRoot{\frac{\cos\varphi+2\BareRoot{\cos\varphi}+\cos\varphi^{\frac{3}{2}}}{(1+\BareRoot{\cos\varphi})(1+\cos\varphi)}},$ Mittelpunktsgleichung $=2\operatorname{arc.}\sin\BareRoot{\left(\frac{1}{1+\cos\varphi}-\frac{\BareRoot[4]{(1-e e)}}{2}\right)}+e\sin E=\operatorname{arc.}\cos\frac{-1+\BareRoot{\cos\varphi}+\cos\varphi+\cos\varphi^{\frac{3}{2}}}{1+\cos\varphi}+e\sin E=\operatorname{arc.}\sin(\operatorname{tg}\frac{1}{2}\varphi^2\operatorname{tg}E)+e\sin E.$}. Auf die Darstellung des Maximums der Mittelpunktsgleichung als Reihe in Potenzen der Exzentrizität, die mehrere Autoren angegeben haben, gehen wir hier nicht näher ein. Als Beispiel fügen wir eine Übersicht über die drei hier betrachteten Maxima für Juno bei, wobei wir nach den neuesten Elementen die Exzentrizität $=0{,}255\,4996$ ansetzen.
\begin{center}
\footnotesize
\setlength{\tabcolsep}{3pt}
\GaussNewcommand{\arraystretch}{1.3}
\begin{tabular}{|c|c|c|c|c|}
\hline
Maximum & $E\quad\text{·}$ & $E-M$ & $v-E$ & $v-M$\\
\hline
$E-M$ & $90^0\ 0^{\prime}\ 0^{\prime\prime}$ & $14^0\,38^{\prime}\,20^{\prime\prime}{,}57$ & $14^0\,48^{\prime}\,11^{\prime\prime}{,}48$ & $29^0\,26^{\prime}\,32^{\prime\prime}{,}05$\\
$v-E$ & $82\ \ 32\ \ 9$ & $14\ \ 30\ \ 54{,}01$ & $14\ \ 55\ \ 41{,}79$ & $29\ \ 26\ \ 35{,}80$\\
$v-M$ & $86\ \ 14\ \ 40$ & $14\ \ 36\ \ 27{,}39$ & $14\ \ 53\ \ 49{,}57$ & $29\ \ 30\ \ 16{,}96$\\
\hline
\end{tabular}
\end{center}

\par\Needspace{4\baselineskip}
\begin{center}
\hypertarget{de-native-036-article018}{}\pdfbookmark[2]{18.}{de-article-018}\textbf{18.}
\end{center}
In der PARABEL wären die exzentrische Anomalie, die mittlere Anomalie und die mittlere Bewegung sämtlich $=0$. Diese Begriffe eignen sich hier also nicht dazu, die Bewegung zur Zeit in Beziehung zu setzen. Bei der Parabel brauchen wir jedoch zur Integration von $r r\,\mathrm{d}v$ überhaupt keinen Hilfswinkel, denn es gilt
\[
\begin{aligned}
r r\,\mathrm{d}v&=\frac{p p\,\mathrm{d}v}{4\cos\frac{1}{2}v^4}=\frac{p p\,\mathrm{d}\operatorname{tang}\frac{1}{2}v}{2\cos\frac{1}{2}v^2}\\
&=\frac{1}{2}p p(1+\operatorname{tang}\frac{1}{2}v^2)\,\mathrm{d}\operatorname{tang}\frac{1}{2}v
\end{aligned}
\]
und somit $\int r r\,\mathrm{d}v=\frac{1}{2}p p(\operatorname{tang}\frac{1}{2}v+\frac{1}{3}\operatorname{tang}\frac{1}{2}v^3)+\mathrm{Const.}$ Rechnet man die Zeit vom Durchgang durch das Perihel an, so ist die Konstante $=0$. Damit erhält man
\[
\operatorname{tang}\frac{1}{2}v+\frac{1}{3}\operatorname{tang}\frac{1}{2}v^3=\frac{2t k\BareRoot{(1+\mu)}}{p^{\frac{3}{2}}},
\]
\SourceLeaf{037}Mit dieser Formel lässt sich $t$ aus $v$ und $v$ aus $t$ bestimmen, sobald $p$ und $\mu$ bekannt sind. Unter den parabolischen Elementen gibt man gewöhnlich anstelle von $p$ den Radiusvektor im Perihel an, der $\frac{1}{2}p$ beträgt, und vernachlässigt die Masse $\mu$ ganz. Die Masse eines Körpers, dessen Bahn als Parabel berechnet wird, wird sich gewiss kaum je bestimmen lassen. Tatsächlich scheinen nach den besten und neuesten Beobachtungen alle Kometen eine so geringe Dichte und Masse zu haben, dass ihre Masse als unmerklich gelten und ohne Bedenken vernachlässigt werden kann.

\par\Needspace{4\baselineskip}
\begin{center}
\hypertarget{de-native-037-article019}{}\pdfbookmark[2]{19.}{de-article-019}\textbf{19.}
\end{center}
Die Aufgabe, aus der wahren Anomalie die Zeit abzuleiten, lässt sich mit einer Hilfstafel, wie sie sich in mehreren astronomischen Büchern findet, viel schneller lösen. Das gilt noch mehr für die umgekehrte Aufgabe. Mit Abstand am bequemsten ist die \textsc{Barker}sche Tafel, die auch dem ausgezeichneten Werk des berühmten \textsc{Olbers} (\emph{Abhandlung über die leichteste und bequemste Methode die Bahn eines Cometen zu berechnen}, Weimar 1797.) beigefügt ist. Sie enthält für alle wahren Anomalien von 0 bis $180^0$ in Schritten von 5 Bogenminuten den Wert des Ausdrucks $75\operatorname{tang}\frac{1}{2}v+25\operatorname{tang}\frac{1}{2}v^3$ unter der Bezeichnung \emph{mittlere Bewegung}. Sucht man also die zur wahren Anomalie $v$ gehörige Zeit, so teilt man die der Tafel mit dem Argument $v$ entnommene mittlere Bewegung durch $\frac{150k}{p^{\frac{3}{2}}}$. Diese Größe heißt \emph{mittlere tägliche Bewegung}. Soll umgekehrt aus der Zeit die wahre Anomalie berechnet werden, so multipliziert man die in Tagen ausgedrückte Zeit mit $\frac{150k}{p^{\frac{3}{2}}}$. Damit erhält man die mittlere Bewegung, zu der man aus der Tafel die zugehörige Anomalie entnehmen kann. Einem negativen Wert von $v$ entsprechen offenbar dieselbe mittlere Bewegung und dieselbe Zeit, jeweils mit negativem Vorzeichen. Dieselbe Tafel ist daher für negative und positive Anomalien gleichermaßen brauchbar. Zieht man es vor, anstelle von $p$ den Perihelabstand $\frac{1}{2}p=q$ zu verwenden, so wird die mittlere tägliche Bewegung durch $\frac{k\BareRoot{2812{,}5}}{q^{\frac{3}{2}}}$ ausgedrückt. Dabei ist der konstante Faktor $k\BareRoot{2812{,}5}$ $=0{,}912\,2790\,61$ und sein Logarithmus $9{,}960\,1277\,069$. — Ist die Anomalie $v$ gefunden, so bestimmt man den Radiusvektor nach der bereits oben angegebenen Formel $r=\frac{q}{\cos\frac{1}{2}v^2}\cdot$

\par\Needspace{4\baselineskip}
\begin{center}
\hypertarget{de-native-037-article020}{}\pdfbookmark[2]{20.}{de-article-020}\textbf{20.}
\end{center}
Differenziert man die Gleichung $\operatorname{tang}\frac{1}{2}v+\frac{1}{3}\operatorname{tang}\frac{1}{2}v^3=2t k p^{-\frac{3}{2}}$ und behandelt dabei alle Größen $v,t,p$ als veränderlich, so erhält man
\[
\frac{\mathrm{d}v}{2\cos\frac{1}{2}v^4}=2k p^{-\frac{3}{2}}\,\mathrm{d}t-3t k p^{-\frac{5}{2}}\,\mathrm{d}p
\]
oder
\[
\mathrm{d}v=\frac{k\BareRoot{p}}{r r}\,\mathrm{d}t-\frac{3t k}{2r r\BareRoot{p}}\,\mathrm{d}p.
\]
\SourceLeaf{038}Sollen die Änderungen der Anomalie $v$ in Bogensekunden angegeben werden, so sind auch beide Terme von $\mathrm{d}v$ in dieser Einheit auszudrücken. Für $k$ ist also der in Art. 6 angegebene Wert $3548^{\prime\prime}{,}188$ zu nehmen. Führt man außerdem anstelle von $p$ die Größe $\frac{1}{2}p=q$ ein, so lautet die Formel
\[
\mathrm{d}v=\frac{k\BareRoot{2q}}{r r}\,\mathrm{d}t-\frac{3k t}{r r\BareRoot{2q}}\,\mathrm{d}q,
\]
wobei für die Konstanten die Logarithmen $\log k\BareRoot{2}=3{,}700\,5215\,724$,\\ $\log 3k\BareRoot{\frac{1}{2}}=3{,}876\,6128\,315$ zu verwenden sind.

Differenziert man ferner die Gleichung $r=\frac{p}{2\cos\frac{1}{2}v^2}$, so erhält man
\[
\frac{\mathrm{d}r}{r}=\frac{\mathrm{d}p}{p}+\operatorname{tang}\frac{1}{2}v\,\mathrm{d}v
\]
oder, wenn man $\mathrm{d}v$ durch $\mathrm{d}t$ und $\mathrm{d}p$ ausdrückt,
\[
\frac{\mathrm{d}r}{r}=\left(\frac{1}{p}-\frac{3k t\operatorname{tang}\frac{1}{2}v}{2r r\BareRoot{p}}\right)\mathrm{d}p+\frac{k\BareRoot{p}\operatorname{tang}\frac{1}{2}v}{r r}\,\mathrm{d}t.
\]
Für den Koeffizienten von $\mathrm{d}p$ erhält man, wenn man für $t$ seinen durch $v$ ausgedrückten Wert einsetzt,
\[
\begin{aligned}
&\frac{1}{p}-\frac{3p\operatorname{tang}\frac{1}{2}v^2}{4r r}-\frac{p\operatorname{tang}\frac{1}{2}v^4}{4r r}\\
&\quad=\frac{1}{r}\left(\frac{1}{2}+\frac{1}{2}\operatorname{tang}\frac{1}{2}v^2-\frac{3}{2}\sin\frac{1}{2}v^2-\frac{1}{2}\sin\frac{1}{2}v^2\operatorname{tang}\frac{1}{2}v^2\right)\\
&\quad=\frac{\cos v}{2r};
\end{aligned}
\]
Für den Koeffizienten von $\mathrm{d}t$ erhält man dagegen $=\frac{k\sin v}{r\BareRoot{p}}\cdot$ Daraus folgt $\mathrm{d}r=\frac{1}{2}\cos v\,\mathrm{d}p+\frac{k\sin v}{\BareRoot{p}}\,\mathrm{d}t$ oder, wenn man $q$ anstelle von $p$ einführt,
\[
\mathrm{d}r=\cos v\,\mathrm{d}q+\frac{k\sin v}{\BareRoot{2q}}\,\mathrm{d}t.
\]
Für die Konstante ist hier der Logarithmus $\log k\BareRoot{\frac{1}{2}}=8{,}085\,0664\,436$ zu verwenden.

\par\Needspace{4\baselineskip}
\begin{center}
\hypertarget{de-native-038-article021}{}\pdfbookmark[2]{21.}{de-article-021}\textbf{21.}
\end{center}
In der HYPERBEL würden $\varphi$ und $E$ imaginäre Größen. Will man solche Größen vermeiden, so muss man an ihrer Stelle andere Hilfsgrößen einführen. Den Winkel, dessen Kosinus $=\frac{1}{e}$ ist, haben wir oben bereits mit $\psi$ bezeichnet und für den Radiusvektor den folgenden Ausdruck gefunden.
\[
=\frac{p}{2e\cos\frac{1}{2}(v-\psi)\cos\frac{1}{2}(v+\psi)}
\]
Die Faktoren im Nenner dieses Bruchs, $\cos\frac{1}{2}(v-\psi)$ und $\cos\frac{1}{2}(v+\psi)$, sind für $v=0$ gleich. Der zweite verschwindet beim größten positiven Wert von $v$, der erste dagegen beim negativsten Wert. Setzt man also $\frac{\cos\frac{1}{2}(v-\psi)}{\cos\frac{1}{2}(v+\psi)}=u$, so gilt im Perihel $u=1$. Der Quotient wächst unbegrenzt, wenn sich $v$ seinem Grenzwert $180^0-\psi$ nähert. Dagegen nimmt er immer weiter ab, wenn man annimmt, dass $v$ zu seinem \SourceLeaf{039}anderen Grenzwert $-(180^0-\psi)$ zurückgeht. Somit entsprechen entgegengesetzten Werten von $v$ reziproke Werte von $u$, also Werte, deren Logarithmen einander entgegengesetzt sind.

Der Quotient $u$ eignet sich bei der Hyperbel sehr gut als Hilfsgröße. Fast ebenso zweckmäßig lässt sich an seiner Stelle der Winkel verwenden, dessen Tangens $=\operatorname{tang}\frac{1}{2}v\, .\,\BareRoot{\frac{e-1}{e+1}}$ ist. In Analogie zur Ellipse bezeichnen wir diesen Winkel mit $\frac{1}{2}F$. So ergeben sich leicht die folgenden Beziehungen zwischen den Größen $v$, $r$, $u$ und $F$, wobei wir $a=-b$ setzen, sodass $b$ eine positive Größe ist.
\[
\mathrm{I.}\quad b=p\operatorname{cotang}\psi^2
\]
\[
\mathrm{II.}\quad r=\frac{p}{1+e\cos v}=\frac{p\cos\psi}{2\cos\frac{1}{2}(v-\psi)\cos\frac{1}{2}(v+\psi)}
\]
\[
\begin{aligned}
\mathrm{III.}\quad\operatorname{tang}\frac{1}{2}F&=\operatorname{tang}\frac{1}{2}v\, .\,\BareRoot{\frac{e-1}{e+1}}\\
&=\operatorname{tang}\frac{1}{2}v\operatorname{tang}\frac{1}{2}\psi=\frac{u-1}{u+1}
\end{aligned}
\]
\[
\begin{aligned}
\mathrm{IV.}\quad u&=\frac{\cos\frac{1}{2}(v-\psi)}{\cos\frac{1}{2}(v+\psi)}=\frac{1+\operatorname{tang}\frac{1}{2}F}{1-\operatorname{tang}\frac{1}{2}F}\\
&=\operatorname{tang}(45^0+\frac{1}{2}F)
\end{aligned}
\]
\[
\begin{aligned}
\mathrm{V.}\quad\frac{1}{\cos F}&=\frac{1}{2}\left(u+\frac{1}{u}\right)\\
&=\frac{1+\cos\psi\cos v}{2\cos\frac{1}{2}(v-\psi)\cos\frac{1}{2}(v+\psi)}=\frac{e+\cos v}{1+e\cos v}\cdot
\end{aligned}
\]

Subtrahiert man auf beiden Seiten von Gleichung V $1$, so erhält man
\[
\begin{aligned}
\mathrm{VI.}\quad\sin\frac{1}{2}v\, .\,\BareRoot{r}&=\sin\frac{1}{2}F\, .\,\BareRoot{\frac{p}{(e-1)\cos F}}\\
&=\sin\frac{1}{2}F\, .\,\BareRoot{\frac{(e+1)b}{\cos F}}\\
&=\frac{1}{2}(u-1)\BareRoot{\frac{p}{(e-1)u}}=\frac{1}{2}(u-1)\BareRoot{\frac{(e+1)b}{u}}\cdot
\end{aligned}
\]

Addiert man entsprechend auf beiden Seiten $1$, so erhält man
\[
\begin{aligned}
\mathrm{VII.}\quad\cos\frac{1}{2}v\, .\,\BareRoot{r}&=\cos\frac{1}{2}F\, .\,\BareRoot{\frac{p}{(e+1)\cos F}}\\
&=\cos\frac{1}{2}F\, .\,\BareRoot{\frac{(e-1)b}{\cos F}}\\
&=\frac{1}{2}(u+1)\BareRoot{\frac{p}{(e+1)u}}=\frac{1}{2}(u+1)\BareRoot{\frac{(e-1)b}{u}}\cdot
\end{aligned}
\]

Teilt man VI durch VII, so erhält man wieder III. Multipliziert man die beiden Gleichungen, so ergibt sich
\[
\begin{aligned}
\mathrm{VIII.}\quad r\sin v&=p\operatorname{cotang}\psi\operatorname{tang}F=b\operatorname{tang}\psi\operatorname{tang}F\\
&=\frac{1}{2}p\operatorname{cotang}\psi\, .\,\left(u-\frac{1}{u}\right)=\frac{1}{2}b\operatorname{tang}\psi\, .\,\left(u-\frac{1}{u}\right).
\end{aligned}
\]

Aus der Verbindung der Gleichungen II und V erhält man ferner leicht
\[
\mathrm{IX.}\quad r\cos v=b\left(e-\frac{1}{\cos F}\right)=\frac{1}{2}b\left(2e-u-\frac{1}{u}\right)
\]
\[
\mathrm{X.}\quad r=b\left(\frac{e}{\cos F}-1\right)=\frac{1}{2}b\left\{e\left(u+\frac{1}{u}\right)-2\right\}.
\]

\par\Needspace{4\baselineskip}
\begin{center}
\SourceLeaf{040}\pdfbookmark[2]{22.}{de-article-022}\textbf{22.}
\end{center}
Durch Differenzieren von Formel IV erhält man (wenn man $\psi$ als konstant betrachtet)
\[
\begin{aligned}
\frac{\mathrm{d}u}{u}&=\frac{1}{2}\left(\operatorname{tang}\frac{1}{2}(v+\psi)-\operatorname{tang}\frac{1}{2}(v-\psi)\right)\mathrm{d}v\\
&=\frac{r\operatorname{tang}\psi}{p}\,\mathrm{d}v;
\end{aligned}
\]
daraus folgt
\[
r r\,\mathrm{d}v=\frac{p r}{u\operatorname{tang}\psi}\,\mathrm{d}u
\]
oder, wenn man für $r$ den Wert aus X einsetzt,
\[
r r\,\mathrm{d}v=b b\operatorname{tang}\psi\left\{\frac{1}{2}e\left(1+\frac{1}{u u}\right)-\frac{1}{u}\right\}\mathrm{d}u.
\]
Integriert man dann so, dass das Integral im Perihel verschwindet, so ergibt sich
\[
\begin{aligned}
\int r r\,\mathrm{d}v&=b b\operatorname{tang}\psi\left\{\frac{1}{2}e\left(u-\frac{1}{u}\right)-\log u\right\}\\
&=k t\BareRoot{p}\, .\,\BareRoot{(1+\mu)}=k t\operatorname{tang}\psi\, .\,\BareRoot{b}\, .\,\BareRoot{(1+\mu)}.
\end{aligned}
\]
Der Logarithmus ist hier hyperbolisch. Verwendet man Logarithmen des \textsc{Briggs}schen Systems oder allgemeiner eines Systems mit dem Modul $=\lambda$ und vernachlässigt man die Masse $\mu$ (von der wir annehmen dürfen, dass sie sich bei einem Körper auf einer hyperbolischen Bahn nicht bestimmen lässt), so erhält die Gleichung die folgende Form.
\[
\mathrm{XI.}\quad\begin{gathered}
\frac{1}{2}\lambda e\frac{u u-1}{u}-\log u=\frac{\lambda k t}{b^{\frac{3}{2}}},\\
\text{oder mit }F\\
\lambda e\operatorname{tang}F-\log\operatorname{tang}(45^0+\frac{1}{2}F)=\frac{\lambda k t}{b^{\frac{3}{2}}}\cdot
\end{gathered}
\]
Gehen wir von \textsc{Briggs}schen Logarithmen aus, so haben wir \\
$\log\lambda=9{,}637\,7843\,113$, $\log\lambda k=7{,}873\,3657\,527$. Eine etwas höhere Genauigkeit lässt sich jedoch erzielen, wenn man unmittelbar hyperbolische Logarithmen verwendet. Die hyperbolischen Logarithmen der Tangenswerte finden sich in mehreren Tafelsammlungen, etwa in der von \textsc{Schulze} herausgegebenen Sammlung, und für einen noch größeren Bereich im Magnus Canon Triangulorum Logarithmicus von \textsc{Beni. Ursinus}, Colon. 1624, wo sie in Schritten von $10^{\prime\prime}$ angegeben sind. — Aus Formel XI geht ferner hervor, dass reziproken Werten von $u$ oder entgegengesetzten Werten von $F$ und $v$ entgegengesetzte Werte von $t$ entsprechen. Daher werden gleich große Abschnitte der Hyperbel, die auf beiden Seiten des Perihels gleich weit von ihm entfernt liegen, in gleichen Zeiten durchlaufen.

\par\Needspace{4\baselineskip}
\begin{center}
\SourceLeaf{041}\pdfbookmark[2]{23.}{de-article-023}\textbf{23.}
\end{center}
Will man zur Bestimmung der Zeit aus der wahren Anomalie die Hilfsgröße $u$ verwenden, so lässt sich ihr Wert am einfachsten aus Gleichung IV bestimmen. Formel II liefert dann ohne weitere Rechnung unmittelbar $p$ aus $r$ oder $r$ aus $p$. Ist $u$ gefunden, so liefert Formel XI die Größe $\frac{\lambda k t}{b^{\frac{3}{2}}}$, die der mittleren Anomalie bei der Ellipse entspricht und mit $N$ bezeichnet wird. Daraus ergibt sich die seit dem Durchgang durch das Perihel verstrichene Zeit. Da der erste Teil von $N$, nämlich $\frac{\lambda e(u u-1)}{2u}$, nach Formel VIII $=\frac{\lambda r\sin v}{b\sin\psi}$ wird, kann man diese Größe auf beiden Wegen berechnen, um ihre Genauigkeit zu prüfen. Man kann aber auch $N$ ohne $u$ wie folgt ausdrücken.
\[
\mathrm{XII.}\quad N=\frac{\lambda\operatorname{tang}\psi\sin v}{2\cos\frac{1}{2}(v+\psi)\cos\frac{1}{2}(v-\psi)}-\log\frac{\cos\frac{1}{2}(v-\psi)}{\cos\frac{1}{2}(v+\psi)}\cdot
\]

Beispiel. Es sei $e=1{,}261\,8820$, also $\psi=37^0\,35^{\prime}\,0^{\prime\prime}$, ferner $v=18^0\,51^{\prime}\,0^{\prime\prime}$ und $\log r=0{,}033\,3585$. Die Rechnung für $u$, $p$, $b$, $N$ und $t$ verläuft dann wie folgt.
\begin{center}
\footnotesize

\end{tabular}
\end{center}

\par\Needspace{4\baselineskip}
\begin{center}
\SourceLeaf{042}\pdfbookmark[2]{24.}{de-article-024}\textbf{24.}
\end{center}
Will man die Rechnung mit hyperbolischen Logarithmen durchführen, so verwendet man zweckmäßigerweise die Hilfsgröße $F$, die sich aus Gleichung III bestimmen lässt. Daraus erhält man $N$ nach Formel XI. Mit Formel VIII berechnet man den Halbparameter aus dem Radiusvektor oder umgekehrt den Radiusvektor aus dem Halbparameter. Den zweiten Teil von $N$ kann man, wenn man möchte, auf zwei Arten bestimmen, nämlich mit der Formel $\log\operatorname{hyp}\operatorname{tang}(45^0+\frac{1}{2}F)$ und mit $\log\operatorname{hyp}\cos\frac{1}{2}(v-\psi)-\log\operatorname{hyp}\cos\frac{1}{2}(v+\psi)$. Offenbar ist die Größe $N$ hier, wo $\lambda=1$ gilt, im Verhältnis $1:\lambda$ größer als bei Verwendung \textsc{Briggs}scher Logarithmen. Mit diesem Verfahren ergibt sich für unser Beispiel die folgende Rechnung.
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[18em][l]{$\log\operatorname{tang}\frac{1}{2}\psi$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.} & $9{,}531\,8179$\\[.3em]
\makebox[18em][l]{$\log\operatorname{tang}\frac{1}{2}v$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.} & $9{,}220\,1009$\\[.3em]
\hline
\makebox[18em][l]{$\log\operatorname{tang}\frac{1}{2}F$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.} & $8{,}751\,9188$\\[.3em]
\hline
\makebox[18em][l]{$\log e$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $0{,}101\,0188$\\[.3em]
\makebox[18em][l]{$\log\operatorname{tang}F$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $9{,}054\,3366$\\[.3em]
\hline
 & $9{,}155\,3554$\\[.3em]
$e\operatorname{tang}F=$ & $0{,}143\,0063\,8$\\[.3em]
$\log\operatorname{hyp}\operatorname{tang}(45^0+\frac{1}{2}F)=$ & $0{,}113\,0866\,6$\\[.3em]
\hline
$N=$ & $0{,}029\,9197\,2$
\end{tabular}
\end{center}
\begin{center}
$\frac{1}{2}F=3^0\,13^{\prime}\,58^{\prime\prime}{,}12$
\end{center}
\begin{center}
\begin{tabular}{@{}ll@{}}
K. $\log\operatorname{hyp}\cos\frac{1}{2}(v-\psi)=$ & $0{,}013\,4226\,6$\\[.3em]
K. $\log\operatorname{hyp}\cos\frac{1}{2}(v+\psi)=$ & $0{,}126\,5093\,0$\\[.3em]
\hline
Diff. $=$ & $0{,}113\,0866\,4$\\[.7em]
\hline
\makebox[18em][l]{$\log N$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $8{,}475\,9575$
\end{tabular}
\end{center}
\begin{center}
\footnotesize
\begin{tabular}{@{}ll@{}}
$\left.\begin{array}{ll}
\log k\quad .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. &8{,}235\,5814\\[.3em]
\frac{3}{2}\log b\quad .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. &0{,}903\,0900
\end{array}\right\}$ & \begin{tabular}{@{}ll@{}}
Diff. .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & $7{,}332\,4914$\\[.3em]
\hline
$\log t$ .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & $1{,}143\,4661$\\[.3em]
$t=$ & $13{,}91445$
\end{tabular}
\end{tabular}
\end{center}

\par\Needspace{4\baselineskip}
\begin{center}
\hypertarget{de-native-042-article025}{}\pdfbookmark[2]{25.}{de-article-025}\textbf{25.}
\end{center}
Beim inversen Problem sollen aus der Zeit die wahre Anomalie und der Radiusvektor bestimmt werden. Dazu ermittelt man zunächst aus $N=\lambda kb^{-\frac{3}{2}}t$ mithilfe von Gleichung XI die Hilfsgröße $u$ oder $F$. Diese transzendente Gleichung ist durch Probieren zu lösen. Mit Verfahren, die den in Art. 11 erläuterten ähneln, lässt sich die Rechnung abkürzen. Auf eine ausführlichere Erläuterung verzichten wir. Hyperbolische Bewegung dürfte am Himmel kaum je vorkommen, sodass es sich wohl nicht lohnt, die Rechenvorschriften dafür ebenso sorgfältig auszuarbeiten wie für die elliptische Bewegung. \SourceLeaf{043}Außerdem lassen sich alle etwa auftretenden Fälle mit einem anderen Verfahren behandeln, das wir weiter unten angeben. Hat man $F$ oder $u$ gefunden, so bestimmt man daraus zunächst $v$ nach Formel III und anschließend $r$ nach Formel II oder VIII. Noch bequemer lassen sich $v$ und $r$ zugleich nach den Formeln VI und VII ermitteln. Zur Kontrolle der Rechnung kann man nach Belieben die eine oder andere der übrigen Formeln heranziehen.

\par\Needspace{4\baselineskip}
\begin{center}
\hypertarget{de-native-043-article026}{}\pdfbookmark[2]{26.}{de-article-026}\textbf{26.}
\end{center}
Beispiel. $e$ und $b$ bleiben wie im vorigen Beispiel. Es sei $t=65{,}41236$. Gesucht sind $v$ und $r$. Mit den \textsc{Briggs}schen Logarithmen erhält man
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[18em][l]{$\log t$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $1{,}815\,6598$\\[.3em]
\makebox[18em][l]{$\log\lambda kb^{-\frac{3}{2}}$\hfill .\,.\,.\,.\,.\,.\,.\,.} & $6{,}970\,2758$\\[.3em]
\hline
\makebox[18em][l]{$\log N$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $8{,}785\,9356$,
\end{tabular}\\[.25em]
woraus $N=0{,}061\,0851\,4$ folgt.
\end{center}
Daraus ergibt sich für die Gleichung $N=\lambda e\operatorname{tang}F-\log\operatorname{tang}(45^0+\frac{1}{2}F)$ der folgende Wert als Lösung
\[
F=25^0\,24^{\prime}\,27^{\prime\prime}{,}66,
\]
woraus sich nach Formel III ergibt
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[18em][l]{$\log\operatorname{tang}\frac{1}{2}F$\hfill .\,.\,.\,.\,.\,.\,.} & $9{,}353\,0120$\\[.3em]
\makebox[18em][l]{$\log\operatorname{tang}\frac{1}{2}\psi$\hfill .\,.\,.\,.\,.\,.\,.} & $9{,}531\,8179$\\[.3em]
\hline
\makebox[18em][l]{$\log\operatorname{tang}\frac{1}{2}v$\hfill .\,.\,.\,.\,.\,.\,.} & $9{,}821\,1941$
\end{tabular}
\end{center}
also $\frac{1}{2}v=33^0\,31^{\prime}\,29^{\prime\prime}{,}89$ und $v=67^0\,2^{\prime}\,59^{\prime\prime}{,}78$. Ferner erhält man
\begin{center}
\footnotesize
\begin{tabular}{@{}ll@{}}
$\left.\begin{array}{ll}
\text{C.}\log\cos\frac{1}{2}(v+\psi)\quad .\,.\,. &0{,}213\,7476\\[.3em]
\text{C.}\log\cos\frac{1}{2}(v-\psi)\quad .\,.\,. &0{,}014\,5197
\end{array}\right\}$ & \begin{tabular}{@{}ll@{}}
Differenz .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & $0{,}199\,2279$\\[.3em]
$\log\operatorname{tang}(45^0+\frac{1}{2}F)$ .\,.\,. & $0{,}199\,2280$
\end{tabular}
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[18em][l]{$\log\frac{p}{2e}$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $9{,}972\,5868$\\[.3em]
\hline
\makebox[18em][l]{$\log r$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $0{,}200\,8541$
\end{tabular}
\end{center}

\par\Needspace{4\baselineskip}
\begin{center}
\hypertarget{de-native-043-article027}{}\pdfbookmark[2]{27.}{de-article-027}\textbf{27.}
\end{center}
Differenziert man Gleichung IV und behandelt dabei $u$, $v$ und $\psi$ zugleich als veränderlich, so erhält man
\[
\begin{aligned}
\frac{\mathrm{d}u}{u}&=\frac{\sin\psi\,\mathrm{d}v+\sin v\,\mathrm{d}\psi}{2\cos\frac{1}{2}(v-\psi)\cos\frac{1}{2}(v+\psi)}\\
&=\frac{r\operatorname{tang}\psi}{p}\,\mathrm{d}v+\frac{r\sin v}{p\cos\psi}\,\mathrm{d}\psi.
\end{aligned}
\]

Differenziert man ebenso Gleichung XI, so ergibt sich die folgende Beziehung zwischen den differenziellen Änderungen der Größen $u$, $\psi$ und $N$
\SourceLeaf{044}
\[
\frac{\mathrm{d}N}{\lambda}=\left\{\frac{1}{2}e\left(1+\frac{1}{uu}\right)-\frac{1}{u}\right\}\mathrm{d}u+\frac{(uu-1)\sin\psi}{2u\cos\psi^2}\,\mathrm{d}\psi
\]
oder
\[
\frac{\mathrm{d}N}{\lambda}=\frac{r}{bu}\,\mathrm{d}u+\frac{r\sin v}{b\cos\psi}\,\mathrm{d}\psi.
\]
Eliminiert man daraus $\mathrm{d}u$ mithilfe der vorangehenden Gleichung, so erhält man
\[
\frac{\mathrm{d}N}{\lambda}=\frac{rr}{bb\operatorname{tang}\psi}\,\mathrm{d}v+\left(1+\frac{r}{p}\right)\frac{r\sin v}{b\cos\psi}\,\mathrm{d}\psi
\]
oder
\[
\begin{aligned}
\mathrm{d}v&=\frac{bb\operatorname{tang}\psi}{\lambda rr}\,\mathrm{d}N-\left(\frac{b}{r}+\frac{b}{p}\right)\frac{\sin v\operatorname{tang}\psi}{\cos\psi}\raisebox{-.6ex}{.}\,\mathrm{d}\psi\\
&=\frac{bb\operatorname{tang}\psi}{\lambda rr}\,\mathrm{d}N-\left(1+\frac{p}{r}\right)\frac{\sin v}{\sin\psi}\,\mathrm{d}\psi.
\end{aligned}
\]

\par\Needspace{4\baselineskip}
\begin{center}
\hypertarget{de-native-044-article028}{}\pdfbookmark[2]{28.}{de-article-028}\textbf{28.}
\end{center}
Wir differenzieren Gleichung X, wobei wir $r$, $b$, $e$ und $u$ sämtlich als veränderlich behandeln. Setzen wir $\mathrm{d}e=\frac{\sin\psi}{\cos\psi^2}\,\mathrm{d}\psi$ ein und eliminieren wir $\mathrm{d}u$ mithilfe der im vorigen Artikel angegebenen Gleichung zwischen $\mathrm{d}N$, $\mathrm{d}u$ und $\mathrm{d}\psi$, so erhalten wir
\[
\begin{aligned}
\mathrm{d}r&=\frac{r}{b}\,\mathrm{d}b+\frac{bbe(uu-1)}{2\lambda ur}\,\mathrm{d}N\\
&\quad+\frac{b}{2\cos\psi^2}\left\{\left(u+\frac{1}{u}\right)\sin\psi-\left(u-\frac{1}{u}\right)\sin v\right\}\mathrm{d}\psi.
\end{aligned}
\]
Nach Gleichung VIII wird der Koeffizient von $\mathrm{d}N$ zu $\frac{b\sin v}{\lambda\sin\psi}$. Setzt man im Koeffizienten von $\mathrm{d}\psi$ nach Gleichung IV $u(\sin\psi-\sin v)=\sin(\psi-v)$ und $\frac{1}{u}(\sin\psi+\sin v)=\sin(\psi+v)$ ein, so wird er zu $\frac{b\sin\psi\cos v}{\cos\psi^2}=\frac{p\cos v}{\sin\psi}$. Damit erhält man
\[
\mathrm{d}r=\frac{r}{b}\,\mathrm{d}b+\frac{b\sin v}{\lambda\sin\psi}\,\mathrm{d}N+\frac{p\cos v}{\sin\psi}\,\mathrm{d}\psi.
\]
Betrachtet man ferner $N$ als Funktion von $b$ und $t$, so erhält man $\mathrm{d}N=\frac{N}{t}\,\mathrm{d}t-\frac{3}{2}\cdot\frac{N}{b}\,\mathrm{d}b$. Setzt man diesen Wert ein, so erhält man $\mathrm{d}r$ und ebenso im vorigen Artikel $\mathrm{d}v$ als Ausdrücke in $\mathrm{d}t$, $\mathrm{d}b$ und $\mathrm{d}\psi$. Auch hier ist die obige Bemerkung zu wiederholen. Will man die Änderungen der Winkel $v$ und $\psi$ von Teilen des Radius in Bogensekunden umrechnen, so sind entweder alle Terme, die $\mathrm{d}v$ oder $\mathrm{d}\psi$ enthalten, durch $206264{,}8$ zu teilen oder alle übrigen Terme mit dieser Zahl zu multiplizieren.

\par\Needspace{4\baselineskip}
\begin{center}
\SourceLeaf{045}\pdfbookmark[2]{29.}{de-article-029}\textbf{29.}
\end{center}
Da die bei der Ellipse verwendeten Hilfsgrößen $\varphi$, $E$ und $M$ bei der Hyperbel imaginäre Werte annehmen, lohnt es sich, ihren Zusammenhang mit den hier verwendeten reellen Größen zu untersuchen. Wir geben daher die wichtigsten Beziehungen an und bezeichnen dabei die imaginäre Größe $\BareRoot{-1}$ mit $i$.
\[
\sin\varphi=e=\frac{1}{\cos\psi}
\]
\[
\operatorname{tang}(45^0-\frac{1}{2}\varphi)=\BareRoot{\frac{1-e}{1+e}}=i\BareRoot{\frac{e-1}{e+1}}=i\operatorname{tang}\frac{1}{2}\psi
\]
\[
\operatorname{tang}\varphi=\frac{1}{2}\operatorname{cotang}(45^0-\frac{1}{2}\varphi)-\frac{1}{2}\operatorname{tang}(45^0-\frac{1}{2}\varphi)=-\frac{i}{\sin\psi}
\]
\[
\cos\varphi=i\operatorname{tang}\psi
\]
\[
\varphi=90^0+i\log(\sin\varphi+i\cos\varphi)=90^0-i\log\operatorname{tang}(45^0+\frac{1}{2}\psi)
\]
\[
\operatorname{tang}\frac{1}{2}E=i\operatorname{tang}\frac{1}{2}F=\frac{i(u-1)}{u+1}
\]
\[
\frac{1}{\sin E}=\frac{1}{2}\operatorname{cotang}\frac{1}{2}E+\frac{1}{2}\operatorname{tang}\frac{1}{2}E=-i\operatorname{cotang}F
\]
oder
\[
\sin E=i\operatorname{tang}F=\frac{i(uu-1)}{2u}
\]
\[
\operatorname{cotang}E=\frac{1}{2}\operatorname{cotang}\frac{1}{2}E-\frac{1}{2}\operatorname{tang}\frac{1}{2}E=-\frac{i}{\sin F}
\]
oder
\[
\operatorname{tang}E=i\sin F=\frac{i(uu-1)}{uu+1}
\]
\[
\cos E=\frac{1}{\cos F}=\frac{uu+1}{2u}
\]
\[
iE=\log(\cos E+i\sin E)=\log\frac{1}{u}
\]
oder
\[
E=i\log u=i\log\operatorname{tang}(45^0+\frac{1}{2}F)
\]
\[
M=E-e\sin E=i\log u-\frac{ie(uu-1)}{2u}=-\frac{iN}{\lambda}\raisebox{.45ex}{.}
\]
Die Logarithmen in diesen Formeln sind hyperbolisch.

\par\Needspace{4\baselineskip}
\begin{center}
\SourceLeaf{046}\pdfbookmark[2]{30.}{de-article-030}\textbf{30.}
\end{center}
Da keine der Zahlen, die wir den logarithmischen und trigonometrischen Tafeln entnehmen, absolut genau sein kann und jede nur bis zu einem gewissen Grad angenähert ist, können alle mithilfe dieser Tafeln ausgeführten Rechnungen nur annähernd richtige Ergebnisse liefern. In den meisten Fällen bieten zwar die gewöhnlichen Tafeln, die bis zur siebten Dezimalstelle genau sind, also vom wahren Wert an der siebten Stelle weder nach oben noch nach unten um mehr als eine halbe Einheit abweichen, eine mehr als ausreichende Genauigkeit, sodass die unvermeidlichen Fehler ganz ohne Belang sind. Gleichwohl kann es in besonderen Fällen vorkommen, dass sich die Wirkung der Tafelfehler so sehr verstärkt, dass wir eine sonst optimale Methode ganz aufgeben und durch eine andere ersetzen müssen. Ein solcher Fall kann auch bei den Rechnungen auftreten, die wir bisher erläutert haben. Es entspricht daher unserem Vorhaben, hier einige Untersuchungen über den Grad der Genauigkeit anzustellen, den die gewöhnlichen Tafeln bei diesen Rechnungen zulassen. Obwohl wir hier dieses für das praktische Rechnen höchst wichtige Thema nicht erschöpfend behandeln können, wollen wir die Untersuchung so weit führen, dass sie für unseren Zweck ausreicht und von jedem Interessierten weiter ausgearbeitet und auf beliebige andere Rechenoperationen ausgedehnt werden kann.

\par\Needspace{4\baselineskip}
\begin{center}
\hypertarget{de-native-046-article031}{}\pdfbookmark[2]{31.}{de-article-031}\textbf{31.}
\end{center}
Jeder Logarithmus, Sinus, Tangens usw. (oder allgemeiner jede einer Tafel entnommene irrationale Größe) ist mit einem Fehler behaftet, der bis zu einer halben Einheit der letzten Stelle reichen kann. Diese Fehlergrenze bezeichnen wir mit $\omega$. Für die gewöhnlichen Tafeln ergibt sich damit der Wert $=0{,}000\,0000\,5$. Kann der Logarithmus usw. der Tafel nicht unmittelbar entnommen werden und muss man ihn durch Interpolation ermitteln, so kann der Fehler aus zwei Gründen noch etwas größer ausfallen. \emph{Erstens} setzt man für den proportionalen Teil, sooft er keine ganze Zahl ist (wenn man die letzte Stelle als Einheit nimmt), gewöhnlich die nächstgrößere oder nächstkleinere ganze Zahl ein. Wie man leicht sieht, kann sich der Fehler dadurch nahezu verdoppeln. Diese Vergrößerung des Fehlers lassen wir hier ganz außer Betracht, da wir dem proportionalen Teil ohne Weiteres noch eine oder zwei Dezimalstellen \SourceLeaf{047}anfügen können und unmittelbar ersichtlich ist, dass der interpolierte Logarithmus bei absolut genauem proportionalem Teil keinem größeren Fehler unterliegt als die unmittelbar in den Tafeln angegebenen Logarithmen, soweit sich deren Änderungen als gleichförmig auffassen lassen. Die \emph{zweite} Vergrößerung des Fehlers entsteht dadurch, dass diese Annahme streng genommen nicht zutrifft. Auch sie vernachlässigen wir, da der Einfluss der zweiten und höheren Differenzen in fast allen Fällen völlig unerheblich ist (besonders wenn man für die trigonometrischen Größen die hervorragenden Tafeln verwendet, deren Erstellung \textsc{Taylor} betreute) und sich ohne Mühe berücksichtigen lässt, wo er etwa etwas größer ausfällt. Wir setzen daher in allen Fällen den größten unvermeidlichen Tafelfehler $=\omega$, sofern das Argument (d. h. die Zahl, deren Logarithmus gesucht wird, oder der Winkel, dessen Sinus usw. gesucht wird) mit absoluter Genauigkeit bekannt ist. Ist dagegen das Argument selbst nur näherungsweise bekannt und nimmt man an, dass seinem größtmöglichen Fehler eine Änderung $\omega'$ des Logarithmus usw. entspricht (eine Änderung, die sich mithilfe von Differenzialen bestimmen lässt), so kann der größte Fehler des mithilfe der Tafeln berechneten Logarithmus bis zu $\omega+\omega'$ betragen.

Berechnet man umgekehrt mithilfe der Tafeln das Argument zu einem gegebenen Logarithmus, so ist sein größter Fehler gleich der Änderung des Arguments, die einer Änderung $\omega$ des Logarithmus entspricht, wenn dieser genau gegeben ist, oder einer Änderung $\omega+\omega'$ des Logarithmus, wenn dieser selbst mit einem Fehler von bis zu $\omega'$ behaftet sein kann. Es ist wohl kaum nötig zu bemerken, dass $\omega$ und $\omega'$ dasselbe Vorzeichen erhalten müssen.

Addiert man mehrere nur innerhalb bestimmter Grenzen genaue Größen, so ist der größte Fehler der Summe gleich der Summe der größten Einzelfehler, die sämtlich mit demselben Vorzeichen angesetzt werden. Daher ist auch bei der Subtraktion nur annähernd genauer Größen der größte Fehler der Differenz gleich der Summe der größten Einzelfehler. Bei der Multiplikation oder Division einer nicht absolut genauen Größe vergrößert oder verkleinert sich der größte Fehler im gleichen Verhältnis wie die Größe selbst.

\par\Needspace{4\baselineskip}
\begin{center}
\hypertarget{de-native-047-article032}{}\pdfbookmark[2]{32.}{de-article-032}\textbf{32.}
\end{center}
Wir wenden diese Grundsätze nun auf die nützlichsten der oben erläuterten Rechenverfahren an.

I. Verwendet man zur Berechnung der wahren Anomalie aus der exzentrischen Anomalie bei elliptischer Bewegung die Formel VII aus Artikel 8 und setzt man $\varphi$ und $E$ als genau bekannt voraus, so kann in \SourceLeaf{048}$\log\operatorname{tang}(45^0-\frac{1}{2}\varphi)$ und $\log\operatorname{tang}\frac{1}{2}E$ jeweils ein Fehler von $\omega$ auftreten, in ihrer Differenz $=\log\operatorname{tang}\frac{1}{2}v$ folglich ein Fehler von $2\omega$. Der größte Fehler bei der Bestimmung des Winkels $\frac{1}{2}v$ ist daher $\frac{3\omega\,\mathrm{d}\frac{1}{2}v}{\mathrm{d}\log\operatorname{tang}\frac{1}{2}v}=\frac{3\omega\sin v}{2\lambda}$, wobei $\lambda$ den Modul der für diese Rechnung verwendeten Logarithmen bezeichnet. Für den möglichen Fehler der wahren Anomalie $v$ ergibt sich also, in Bogensekunden ausgedrückt, $=\frac{3\omega\sin v}{\lambda}206265^{\prime\prime}=0^{\prime\prime}{,}0712\sin v$, wenn man \textsc{Briggs}sche Logarithmen mit sieben Dezimalstellen verwendet, sodass wir stets bis auf $0^{\prime\prime}{,}07$ Gewissheit über den Wert von $v$ haben können. Bei Verwendung kleinerer Tafeln mit nur fünf Stellen könnte der Fehler bis auf $7^{\prime\prime}{,}12$ anwachsen.

II. Berechnet man $e\cos E$ mithilfe von Logarithmen, so kann der Fehler bis zu $\frac{3\omega e\cos E}{\lambda}$ betragen. Demselben Fehler ist daher die Größe $1-e\cos E$ oder $\frac{r}{a}$ unterworfen. Bei der Berechnung des Logarithmus dieser Größe kann der Fehler somit bis auf $(1+\delta)\omega$ anwachsen, wobei $\delta$ den Betrag von $\frac{3e\cos E}{1-e\cos E}$ bezeichnet. Bis zu derselben Grenze $(1+\delta)\omega$ kann der Fehler in $\log r$ anwachsen, sofern $\log a$ als genau gegeben vorausgesetzt wird. Bei kleiner Exzentrizität bleibt die Größe $\delta$ stets in engen Grenzen. Unterscheidet sich dagegen $e$ nur wenig von 1, so bleibt $1-e\cos E$ sehr klein, solange $E$ klein ist. Dann kann $\delta$ also einen beträchtlichen Wert erreichen, weshalb in diesem Fall die Formel III aus Artikel 8 weniger geeignet wäre. Die Größe $\delta$ lässt sich auch als $\frac{3(a-r)}{r}=\frac{3e(\cos v+e)}{1-ee}$ ausdrücken. Diese Formel zeigt noch deutlicher, wann man den Fehler $(1+\delta)\omega$ vernachlässigen darf.

III. Verwendet man die Formel X aus Artikel 8 zur Berechnung der wahren aus der exzentrischen Anomalie, so ist $\log\BareRoot{\frac{a}{r}}$ einem Fehler von $(\frac{1}{2}+\frac{1}{2}\delta)\omega$ unterworfen und folglich $\log\sin\frac{1}{2}\varphi\sin E\BareRoot{\frac{a}{r}}$ einem Fehler von $(\frac{5}{2}+\frac{1}{2}\delta)\omega$. Daraus ergibt sich als größter möglicher Fehler bei der Bestimmung des Winkels $v-E$ oder $v$ der Wert $=\frac{\omega}{\lambda}(7+\delta)\operatorname{tang}\frac{1}{2}(v-E)$ oder, in Bogensekunden ausgedrückt, wenn man sieben Dezimalstellen verwendet, $=(0^{\prime\prime}{,}166+0^{\prime\prime}{,}024\,\delta)\operatorname{tang}\frac{1}{2}(v-E)$. Bei mäßiger Exzentrizität sind $\delta$ und $\operatorname{tang}\frac{1}{2}(v-E)$ kleine Größen, weshalb dieses Verfahren eine höhere Genauigkeit erlaubt als das in I betrachtete. Letzteres ist dagegen vorzuziehen, wenn die Exzentrizität sehr groß ist und sich der Eins nähert, da $\delta$ und $\operatorname{tang}\frac{1}{2}(v-E)$ dann sehr beträchtliche Werte annehmen können. Mit unseren Formeln lässt sich stets leicht entscheiden, welches Verfahren vorzuziehen ist.

IV. Bestimmt man die mittlere Anomalie aus der exzentrischen Anomalie nach Formel XII aus Artikel 8, so kann der Fehler der mithilfe von Logarithmen berechneten Größe $e\sin E$ und damit auch der Anomalie $M$ selbst bis auf $\frac{3\omega e\sin E}{\lambda}$ anwachsen. Diese Fehlergrenze ist,
\SourceLeaf{049}wenn man sie in Bogensekunden angeben will, mit $206265^{\prime\prime}$ zu multiplizieren. Daraus folgt leicht, dass bei der umgekehrten Aufgabe, bei der man $E$ aus $M$ durch wiederholtes Probieren bestimmt, $E$ um $\frac{3\omega e\sin E}{\lambda}\cdot\frac{\mathrm{d}E}{\mathrm{d}M}\cdot206265^{\prime\prime}=\frac{3\omega ea\sin E}{\lambda r}\cdot206265^{\prime\prime}$ vom richtigen Wert abweichen kann, selbst wenn die Gleichung $E-e\sin E=M$ mit der vollen Genauigkeit erfüllt ist, die die Tafeln zulassen.

Die aus der mittleren Anomalie berechnete wahre Anomalie kann also aus zwei Gründen fehlerhaft sein, wenn wir die mittlere als genau gegeben ansehen. Zum einen kann bei der Berechnung von $v$ selbst aus $E$ ein Fehler auftreten, der, wie wir gesehen haben, stets von geringer Bedeutung ist. Zum anderen kann der Wert der exzentrischen Anomalie selbst bereits fehlerhaft sein. Die Wirkung der zweiten Ursache ergibt sich aus dem Produkt des Fehlers in $E$ mit $\frac{\mathrm{d}v}{\mathrm{d}E}$. Dieses Produkt ist $=\frac{3\omega e\sin E}{\lambda}\cdot\frac{\mathrm{d}v}{\mathrm{d}M}\cdot206265^{\prime\prime}=\frac{3\omega ea\sin v}{\lambda r}\cdot206265^{\prime\prime}=\left(\frac{e\sin v+\frac{1}{2}ee\sin 2v}{1-ee}\right)0^{\prime\prime}{,}0712$, wenn man sieben Stellen verwendet. Dieser Fehler ist bei kleinen Werten von $e$ stets mäßig, kann aber sehr groß werden, wenn $e$ sich nur wenig von der Eins unterscheidet. Die folgende Tabelle zeigt dies, indem sie für einige Werte von $e$ den größten Wert dieses Ausdrucks angibt.

\begin{center}
\begin{tabular}{c|c||c|c||c|c}
$e$ & größter Fehler & $e$ & größter Fehler & $e$ & größter Fehler \\
0,90 & $0^{\prime\prime}{,}42$ & 0,94 & $0^{\prime\prime}{,}73$ & 0,98 & $2^{\prime\prime}{,}28$ \\
0,91 & $0{,}48$ & 0,95 & $0{,}89$ & 0,99 & $4{,}59$ \\
0,92 & $0{,}54$ & 0,96 & $1{,}12$ & 0,999 & $46{,}23$ \\
0,93 & $0{,}62$ & 0,97 & $1{,}50$ & & \\
\end{tabular}
\end{center}

V. Bestimmt man bei hyperbolischer Bewegung $v$ nach Formel III aus Artikel 21 aus den genau bekannten Größen $F$ und $\psi$, so kann der Fehler bis auf $\frac{3\omega\sin v}{\lambda}\cdot206265^{\prime\prime}$ anwachsen. Verwendet man zur Berechnung dagegen die Formel $\operatorname{tang}\frac{1}{2}v=\frac{(u-1)\operatorname{cotang}\frac{1}{2}\psi}{u+1}$ mit den genau bekannten Größen $u$ und $\psi$, so ist die Fehlergrenze um ein Drittel größer, nämlich $=\frac{4\omega\sin v}{\lambda}\cdot206265^{\prime\prime}=0^{\prime\prime}{,}09\sin v$ bei sieben Stellen.

VI. Berechnet man die Größe $\frac{\lambda kt}{b^{\frac{3}{2}}}=N$ nach Formel XI aus Artikel 22 mithilfe von \textsc{Briggs}schen Logarithmen und setzt man dabei $e$ und $u$ oder $e$ und $F$ als genau bekannt voraus, so ist der erste Teil einem Fehler von $\frac{5(uu-1)e\omega}{2u}$ unterworfen, wenn man ihn in der Form $\frac{\lambda e(u-1)(u+1)}{2u}$ berechnet, einem Fehler von $\frac{3(uu+1)e\omega}{2u}$ bei der Form $\frac{1}{2}\lambda eu-\frac{\lambda e}{2u}$ oder einem Fehler von $3e\omega\operatorname{tang}F$ bei der Form $\lambda e\operatorname{tang}F$, sofern wir den Fehler in $\log\lambda$ oder $\log\frac{1}{2}\lambda$ vernachlässigen. Im ersten Fall lässt sich der Fehler auch durch
\SourceLeaf{050}$5e\omega\operatorname{tang}F$, im zweiten durch $\frac{3e\omega}{\cos F}$ ausdrücken. Daraus geht hervor, dass der Fehler im dritten Fall stets am kleinsten ist. Im ersten beziehungsweise zweiten Fall ist er größer, je nachdem, ob $u$ oder $\frac{1}{u}>2$ beziehungsweise $<2$ ist, oder je nachdem, ob $\pm F>36^0 52^{\prime}$ beziehungsweise $<36^0 52^{\prime}$ ist. — Der zweite Teil von $N$ ist dagegen stets einem Fehler von $\omega$ unterworfen.

VII. Umgekehrt ist klar, dass bei der Bestimmung von $u$ oder $F$ aus $N$ durch wiederholtes Probieren die Größe $u$ einem Fehler von $(1\pm5e\operatorname{tang}F)\omega\frac{\mathrm{d}u}{\mathrm{d}N}$ oder $\left(1+\frac{3e}{\cos F}\right)\omega\frac{\mathrm{d}u}{\mathrm{d}N}$ unterworfen ist, je nachdem, ob man den ersten Term im Ausdruck für $N$ in Faktoren oder in Teile zerlegt verwendet. Die Größe $F$ ist dagegen einem Fehler von $(1\pm3e\operatorname{tang}F)\omega\frac{\mathrm{d}F}{\mathrm{d}N}$ unterworfen. Die oberen Vorzeichen gelten nach dem Perihel, die unteren vor dem Perihel. Setzt man hier für $\frac{\mathrm{d}u}{\mathrm{d}N}$ oder für $\frac{\mathrm{d}F}{\mathrm{d}N}$ den Ausdruck $\frac{\mathrm{d}v}{\mathrm{d}N}$ ein, so erhält man die Wirkung dieses Fehlers auf die Bestimmung von $v$. Sie beträgt also $\frac{bb\operatorname{tang}\psi(1\pm5e\operatorname{tang}F)\omega}{\lambda rr}$ oder $\frac{bb\operatorname{tang}\psi(1+3e\operatorname{sec} F)\omega}{\lambda rr}$, wenn man die Hilfsgröße $u$ verwendet hat. Hat man dagegen $F$ verwendet, so ergibt sich für diese Wirkung
\[
\begin{aligned}
&=\frac{bb\operatorname{tang}\psi(1\pm3e\operatorname{tang}F)\omega}{\lambda rr}\\
&=\frac{\omega}{\lambda}\left\{\frac{(1+e\cos v)^2}{\operatorname{tang}\psi^3}\pm\frac{3e\sin v(1+e\cos v)}{\operatorname{tang}\psi^2}\right\}\raisebox{.45ex}{.}
\end{aligned}
\]
Soll der Fehler in Bogensekunden ausgedrückt werden, so ist der Faktor $206265^{\prime\prime}$ hinzuzufügen. Offenbar kann dieser Fehler nur dann beträchtlich werden, wenn $\psi$ ein kleiner Winkel ist, also wenn $e$ nur wenig größer als 1 ist. Für einige Werte von $e$ sind hier die größten Werte dieses dritten Ausdrucks bei Verwendung von sieben Dezimalstellen angegeben.

\begin{center}
\begin{tabular}{c|c}
$e$ & größter Fehler \\
1,3 & $0^{\prime\prime}{,}34$ \\
1,2 & $0{,}54$ \\
1,1 & $1{,}31$ \\
1,05 & $3{,}36$ \\
1,01 & $34{,}41$ \\
1,001 & $1064{,}65$ \\
\end{tabular}
\end{center}
\noindent Zu diesem aus einem fehlerhaften Wert von $F$ oder $u$ entstandenen Fehler muss man den in V bestimmten Fehler hinzurechnen, um die gesamte Unsicherheit von $v$ zu erhalten.

VIII. Löst man die Gleichung XI aus Artikel 22 mithilfe hyperbolischer Logarithmen und verwendet man dabei $F$ als Hilfsgröße, so erhält man durch ähnliche Überlegungen für die Wirkung des bei dieser Rechnung möglichen Fehlers auf die Bestimmung von $v$
\SourceLeaf{051}
\[
= \frac{(1+e\cos v)^2\,\omega'}{\mathrm{tang}\,\psi^3} \pm \frac{3e\sin v(1+e\cos v)\,\omega}{\lambda\,\mathrm{tang}\,\psi^2},
\]
wobei $\omega'$ die größte Unsicherheit in den Tafeln der hyperbolischen Logarithmen bezeichnet. Der zweite Teil dieses Ausdrucks stimmt mit dem zweiten Teil des in VII angegebenen Ausdrucks überein. Der erste Teil ist dagegen im Verhältnis $\lambda\omega' : \omega$ kleiner als der erste Teil des dortigen Ausdrucks, also im Verhältnis $1:23$, wenn man annehmen dürfte, dass die Tafel von \textsc{Ursinus} durchweg auf acht Stellen genau ist, also $\omega' = 0{,}000\,0000\,05$ gilt.

\par\Needspace{4\baselineskip}
\begin{center}
\hypertarget{de-native-051-article033}{}\pdfbookmark[2]{33.}{de-article-033}\textbf{33.}
\end{center}
Bei Kegelschnitten also, deren Exzentrizität sich nur wenig von eins unterscheidet, also bei Ellipsen und Hyperbeln, die einer Parabel sehr nahekommen, lassen die oben erläuterten Verfahren zur Bestimmung der wahren Anomalie aus der Zeit und der Zeit aus der wahren Anomalie\footnote{Da die Zeit den Faktor $a^{\frac{3}{2}}$ oder $b^{\frac{3}{2}}$ enthält, wird ein Fehler in $M$ oder $N$ umso stärker vergrößert, je größer $a=\frac{p}{1-ee}$ oder $b=\frac{p}{ee-1}$ ist\raisebox{.45ex}{.}} nicht jede wünschenswerte Genauigkeit zu. Die unvermeidlichen Fehler wachsen sogar, je mehr sich die Bahn einer Parabel nähert, und würden schließlich jede Grenze überschreiten. Größere, auf mehr als sieben Stellen berechnete Tafeln würden diese Unsicherheit verringern. Sie bestünde jedoch fort und würde jede Grenze überschreiten, sobald die Bahn der Parabel zu nahekäme. Außerdem werden die oben angegebenen Verfahren in diesem Fall recht mühsam, weil ein Teil dieser Verfahren wiederholtes indirektes Probieren erfordert. Das macht die Rechnung bei Verwendung größerer Tafeln noch mühsamer. Es lohnt sich daher, ein besonderes Verfahren auszuarbeiten, mit dem man in diesem Fall jene Unsicherheit vermeiden und allein mithilfe der üblichen Tafeln hinreichende Genauigkeit erreichen kann.

\par\Needspace{4\baselineskip}
\begin{center}
\hypertarget{de-native-051-article034}{}\pdfbookmark[2]{34.}{de-article-034}\textbf{34.}
\end{center}
Das übliche Verfahren zur Behebung dieser Schwierigkeiten beruht auf den folgenden Grundsätzen. Wir betrachten eine Ellipse oder Hyperbel mit der Exzentrizität $e$, dem Halbparameter $p$ und somit der Periheldistanz $=\frac{p}{1+e}=q$. \SourceLeaf{052}Es sei $t$ die Zeit seit dem Periheldurchgang und $v$ die zugehörige wahre Anomalie. Ferner sei in einer Parabel mit dem Halbparameter $=2q$, also der Periheldistanz $=q$, die zur selben Zeit gehörige wahre Anomalie $w$. Die Masse $\mu$ werde in beiden Fällen entweder vernachlässigt oder gleich groß angenommen. Dann gilt offenbar
\[
\int\frac{pp\,\mathrm{d}v}{(1+e\cos v)^2}:\int\frac{4qq\,\mathrm{d}w}{(1+\cos w)^2}=\BareRoot{p}:\BareRoot{2q}
\]
wobei die Integrale bei $v=0$ und $w=0$ beginnen, oder
\[
\int\frac{(1+e)^{\frac{3}{2}}\mathrm{d}v}{(1+e\cos v)^2\BareRoot{2}}=\int\frac{2\mathrm{d}w}{(1+\cos w)^2}\raisebox{.45ex}{.}
\]
Bezeichnet man $\frac{1-e}{1+e}$ mit $\alpha$ und $\operatorname{tang}\frac{1}{2}v$ mit $\theta$, so erhält man für das erste Integral
\[
\begin{aligned}
={}&\BareRoot{(1+\alpha)}\cdot\{\theta+\tfrac{1}{3}\theta^3(1-2\alpha)-\tfrac{1}{5}\theta^5(2\alpha-3\alpha\alpha)\\
&\qquad+\tfrac{1}{7}\theta^7(3\alpha\alpha-4\alpha^3)-\text{usw.}\},
\end{aligned}
\]
und für das zweite $=\operatorname{tang}\frac{1}{2}w+\frac{1}{3}\operatorname{tang}\frac{1}{2}w^3$. Aus dieser Gleichung lassen sich mithilfe unendlicher Reihen leicht $w$ aus $\alpha$ und $v$ sowie $v$ aus $\alpha$ und $w$ bestimmen. Nach Belieben kann man $\alpha$ durch $1-e=\frac{2\alpha}{1+\alpha}=\delta$ ersetzen. Für $\alpha=0$ oder $\delta=0$ gilt offenbar $v=w$. Daher haben diese Reihen die folgende Form.
\[
\begin{aligned}
w&=v+\delta v^{\prime}+\delta\delta v^{\prime\prime}+\delta^3v^{\prime\prime\prime}+\text{usw.}\\
v&=w+\delta w^{\prime}+\delta\delta w^{\prime\prime}+\delta^3w^{\prime\prime\prime}+\text{usw.},
\end{aligned}
\]
Dabei sind $v^{\prime}$, $v^{\prime\prime}$, $v^{\prime\prime\prime}$ usw. Funktionen von $v$ und $w^{\prime}$, $w^{\prime\prime}$, $w^{\prime\prime\prime}$ usw. Funktionen von $w$. Ist $\delta$ eine sehr kleine Größe, so konvergieren diese Reihen rasch, und wenige Glieder genügen, um $w$ aus $v$ oder $v$ aus $w$ zu bestimmen. Man bestimmt aus $w$ den Wert von $t$ oder umgekehrt $w$ aus $t$, und zwar nach dem oben für die parabolische Bewegung erläuterten Verfahren.

\par\Needspace{4\baselineskip}
\begin{center}
\hypertarget{de-native-052-article035}{}\pdfbookmark[2]{35.}{de-article-035}\textbf{35.}
\end{center}
Unser \textsc{Bessel} leitete die analytischen Ausdrücke für die ersten drei Koeffizienten der zweiten Reihe, $w^{\prime}$, $w^{\prime\prime}$, $w^{\prime\prime\prime}$, her und fügte für die Zahlenwerte der ersten beiden, $w^{\prime}$ und $w^{\prime\prime}$, eine Tafel für jeden Grad des Arguments $w$ hinzu (\textsc{von Zach} Monatliche Correspondenz, Bd. XII, S. 197). Für den ersten Koeffizienten $w^{\prime}$ gab es bereits eine von \textsc{Simpson} berechnete Tafel, die dem oben angeführten Werk des berühmten \textsc{Olbers} beigefügt ist. In den meisten Fällen kann man mit diesem Verfahren mithilfe der \textsc{Bessel}schen Tafel die wahre Anomalie aus der Zeit mit hinreichender Genauigkeit \SourceLeaf{053}bestimmen. Was noch zu wünschen übrig bleibt, lässt sich im Wesentlichen auf die folgenden Punkte zurückführen.

I. Beim inversen Problem, nämlich der Bestimmung der Zeit aus der wahren Anomalie, muss man zu einem gewissermaßen indirekten Verfahren greifen und $w$ aus $v$ durch Probieren herleiten. Um diese Schwierigkeit zu beheben, müsste man die erste Reihe ebenso behandeln wie die zweite. Man sieht leicht, dass $-v^{\prime}$ dieselbe Funktion von $v$ ist wie $w^{\prime}$ von $w$, sodass man die Tafel für $w^{\prime}$ allein durch Umkehrung des Vorzeichens auch für $v^{\prime}$ verwenden kann. Es wäre also nur noch eine Tafel für $v^{\prime\prime}$ erforderlich, um beide Probleme mit gleicher Genauigkeit lösen zu können.

II. Es können durchaus Fälle vorkommen, in denen die Exzentrizität so wenig von eins abweicht, dass die oben erläuterten allgemeinen Verfahren keine hinreichende Genauigkeit zu liefern scheinen, die Abweichung aber noch zu groß ist, als dass man beim eben skizzierten besonderen Verfahren den Einfluss der dritten und höheren Potenzen von $\delta$ unbedenklich vernachlässigen könnte. Insbesondere bei der hyperbolischen Bewegung sind Fälle möglich, in denen ein Fehler von mehreren Bogensekunden unvermeidlich ist, wenn man nur die üblichen auf sieben Stellen berechneten Tafeln verwendet, gleichviel, ob man nach den allgemeinen Verfahren oder nach diesem besonderen Verfahren rechnet. Auch wenn solche Fälle in der Praxis selten vorkommen, könnte man doch mit Recht eine Lücke darin sehen, wenn sich die wahre Anomalie nur mithilfe größerer Tafeln in \emph{allen} Fällen bis auf $0^{\prime\prime}{,}1$ oder wenigstens $0^{\prime\prime}{,}2$ bestimmen ließe, denn diese Tafeln gehören bekanntlich zu den selteneren Büchern. Wir hoffen daher, dass es sich lohnt, ein besonderes Verfahren darzulegen, das wir schon seit Langem anwenden. Ein weiterer Vorzug dieses Verfahrens ist seine allgemeine Anwendbarkeit, zumindest was die Abweichung der Exzentrizität von eins angeht.

\par\Needspace{4\baselineskip}
\begin{center}
\hypertarget{de-native-053-article036}{}\pdfbookmark[2]{36.}{de-article-036}\textbf{36.}
\end{center}
Bevor wir dieses Verfahren erläutern, sei bemerkt, dass die Unsicherheit der oben angegebenen allgemeinen Verfahren bei Bahnen, die sich einer Parabel nähern, von selbst verschwindet, sobald $E$ oder $F$ eine beträchtliche Größe erreicht. Das geschieht erst in großen Entfernungen von der Sonne. Um dies zu zeigen, schreiben wir den größtmöglichen Fehler in der Ellipse, den wir in Art. 32, IV als $\frac{3\omega ea\sin v}{\lambda r}\cdot206265^{\prime\prime}$ gefunden haben, in der Form
\[
\frac{3\omega e\BareRoot{(1-ee)}.\sin E}{\lambda(1-e\cos E)^2}\cdot206265^{\prime\prime},
\]
\SourceLeaf{054}Daraus geht unmittelbar hervor, dass sich der Fehler stets in engen Grenzen hält, sobald $E$ einen beträchtlichen Wert erreicht hat oder, anders gesagt, sobald $\cos E$ weiter von eins abweicht, wie groß die Exzentrizität auch sein mag. Noch deutlicher zeigt dies die folgende Tafel, in der wir den größten Zahlenwert dieser Formel für einige feste Werte berechnet haben (bei sieben Dezimalstellen).
\begin{center}
\begin{tabular}{r|lr}
$E=10^0$ & größter Fehler $=$ & $3^{\prime\prime}{,}04$\\
$20$ & & $0{,}76$\\
$30$ & & $0{,}34$\\
$40$ & & $0{,}19$\\
$50$ & & $0{,}12$\\
$60$ & & $0{,}08$
\end{tabular}
\end{center}
\noindent Ähnlich verhält es sich bei der Hyperbel, wie unmittelbar zu erkennen ist, wenn man den in Art. 32, VII hergeleiteten Ausdruck in der Form $\frac{\omega\cos F.(\cos F+3e\sin F)\BareRoot{(ee-1)}}{\lambda(e-\cos F)^2}206265^{\prime\prime}$ schreibt. Die folgende Tafel gibt die größten Werte dieses Ausdrucks für einige feste Werte von $F$ an.
\begin{center}
\begin{tabular}{r|r|r|r}
\hline
$F$ & \multicolumn{2}{c|}{$u$} & größter Fehler\\
\hline
$10^0$ & $1{,}192$ & $0{,}839$ & $8^{\prime\prime}{,}66$\\
$20$ & $1{,}428$ & $0{,}700$ & $1{,}38$\\
$30$ & $1{,}732$ & $0{,}577$ & $0{,}47$\\
$40$ & $2{,}144$ & $0{,}466$ & $0{,}22$\\
$50$ & $2{,}747$ & $0{,}364$ & $0{,}11$\\
$60$ & $3{,}732$ & $0{,}268$ & $0{,}06$\\
$70$ & $5{,}671$ & $0{,}176$ & $0{,}03$
\end{tabular}
\end{center}
\noindent Überschreitet also $E$ oder $F$ den Wert $40^0$ oder $50^0$ (was allerdings bei Bahnen, die sich nur wenig von einer Parabel unterscheiden, kaum vorkommen wird, da sich Himmelskörper auf solchen Bahnen in so großen Entfernungen von der Sonne meist unseren Blicken entziehen), so gibt es keinen Grund, das allgemeine Verfahren aufzugeben. Übrigens würden in einem solchen Fall auch die in Art. 34 behandelten Reihen zu langsam konvergieren. Dass das nun zu erläuternde Verfahren vor allem für Fälle geeignet ist, in denen $E$ oder $F$ noch nicht über mäßige Werte hinausgewachsen ist, kann daher keineswegs als Mangel gelten.

\par\Needspace{4\baselineskip}
\begin{center}
\SourceLeaf{055}\pdfbookmark[2]{37.}{de-article-037}\textbf{37.}
\end{center}
Wir greifen für die elliptische Bewegung die Gleichung zwischen der exzentrischen Anomalie und der Zeit wieder auf
\[
E-e\sin E=\frac{kt\BareRoot{(1+\mu)}}{a^{\frac{3}{2}}},
\]
wobei wir voraussetzen, dass $E$ in Teilen des Radius ausgedrückt ist. Den Faktor $\BareRoot{(1+\mu)}$ lassen wir von nun an weg. Sollte es jemals möglich und der Mühe wert sein, diesen Faktor zu berücksichtigen, so müsste das Zeichen $t$ anstelle der seit dem Perihel verstrichenen Zeit selbst diese Zeit multipliziert mit $\BareRoot{(1+\mu)}$ bezeichnen. Ferner bezeichnen wir mit $q$ den Abstand im Perihel und führen anstelle von $E$ und $\sin E$ die Größen $E-\sin E$ und $E-\tfrac{1}{10}(E-\sin E)=\tfrac{9}{10}E+\tfrac{1}{10}\sin E$ ein. Warum wir gerade diese Größen wählen, wird der aufmerksame Leser aus dem Folgenden von selbst erkennen. Unsere Gleichung nimmt damit die folgende Form an
\[
(1-e)(\tfrac{9}{10}E+\tfrac{1}{10}\sin E)+(\tfrac{1}{10}+\tfrac{9}{10}e)(E-\sin E)=kt\left(\frac{1-e}{q}\right)^{\frac{3}{2}}.
\]
Betrachtet man $E$ als kleine Größe erster Ordnung, so ist $\tfrac{9}{10}E+\tfrac{1}{10}\sin E=E-\tfrac{1}{60}E^3+\tfrac{1}{1200}E^5-\text{usw.}$ eine Größe erster Ordnung, während $E-\sin E=\tfrac{1}{6} E^3-\tfrac{1}{120}E^5+\tfrac{1}{5040}E^7-\text{usw.}$ eine Größe dritter Ordnung ist. Setzt man also
\[
\frac{6(E-\sin E)}{\frac{9}{10}E+\frac{1}{10}\sin E}=4A,\qquad
\frac{\frac{9}{10}E+\frac{1}{10}\sin E}{2\BareRoot{A}}=B,
\]
so ist $4A=E^2-\tfrac{1}{30}E^4-\tfrac{1}{5040}E^6-\text{usw.}$ eine Größe zweiter Ordnung, und $B=1+\tfrac{3}{2800}E^4-\text{usw.}$ weicht von der Einheit um eine Größe vierter Ordnung ab. Unsere Gleichung wird damit zu
\[
\text{1)}\qquad B\left\{2(1-e)A^{\frac{1}{2}}+\tfrac{2}{15}(1+9e)A^{\frac{3}{2}}\right\}=kt\left(\frac{1-e}{q}\right)^{\frac{3}{2}}.
\]

Mit den gewöhnlichen trigonometrischen Tafeln lässt sich $\tfrac{9}{10}E+\tfrac{1}{10}\sin E$ hinreichend genau berechnen. Für $E-\sin E$ reicht ihre Genauigkeit nicht aus, sobald $E$ ein kleiner Winkel ist. Auf diesem Weg ließen sich $A$ und $B$ daher nicht genau genug bestimmen. Dieser Schwierigkeit könnte eine besondere Tafel abhelfen, aus der man mit dem Argument $E$ entweder $B$ selbst oder den Logarithmus von $B$ entnehmen könnte. Die zur Erstellung einer solchen Tafel nötigen Hilfsmittel liegen für jeden mit auch nur mäßigen Kenntnissen der Analysis auf der Hand. Mithilfe der Gleichung
\[
\frac{9E+\sin E}{20B}=\BareRoot{A}
\]
\SourceLeaf{056}ließe sich auch $\BareRoot{A}$ und daraus nach Formel 1) $t$ mit jeder gewünschten Genauigkeit bestimmen.

Hier ist eine Probe einer solchen Tafel, die wenigstens zeigt, wie langsam $\log B$ zunimmt. Es wäre überflüssig, diese Tafel weiter auszuarbeiten, denn weiter unten werden wir Tafeln in einer viel zweckmäßigeren Form beschreiben.
\begin{center}
\begin{tabular}{|r|r||r|r||r|r|}
\hline
$E$ & $\log B$ & $E$ & $\log B$ & $E$ & $\log B$\\
\hline
$0^0$ & $0{,}000\,0000$ & $25^0$ & $0{,}000\,0168$ & $50^0$ & $0{,}000\,2675$\\
$5$ & $00$ & $30$ & $0349$ & $55$ & $3910$\\
$10$ & $04$ & $35$ & $0645$ & $60$ & $5526$\\
$15$ & $22$ & $40$ & $1099$ & & \\
$20$ & $69$ & $45$ & $1758$ & & \\
\hline
\end{tabular}
\end{center}

\par\Needspace{4\baselineskip}
\begin{center}
\hypertarget{de-native-056-article038}{}\pdfbookmark[2]{38.}{de-article-038}\textbf{38.}
\end{center}
Es ist hilfreich, das im vorigen Artikel Dargelegte an einem Beispiel zu erläutern. Für das Beispiel seien die wahre Anomalie $=100^0$ und die Exzentrizität $=0{,}967\,6456\,7$ gegeben. Außerdem gelte $\log q=9{,}765\,6500$. Die Rechnung für $E$, $B$, $A$ und $t$ sieht dann so aus.
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[18em][l]{$\log\operatorname{tang}\tfrac{1}{2}v$\hfill .\,.\,.\,.} & $0{,}076\,1865$\\[.3em]
\makebox[18em][l]{$\log\BareRoot{\dfrac{1-e}{1+e}}$\hfill .\,.\,.\,.\,.} & $9{,}107\,9927$\\[.4em]
\hline
\makebox[18em][l]{$\log\operatorname{tang}\tfrac{1}{2}E$\hfill .\,.\,.} & $9{,}184\,1792$,
\end{tabular}
\end{center}
\noindent Daraus folgen $\tfrac{1}{2}E=8^0\,41^{\prime}\,19^{\prime\prime}{,}32$ und $E=17^0\,22^{\prime}\,38^{\prime\prime}{,}64$. Diesem Wert von $E$ entspricht $\log B=0{,}000\,0040$. Ferner findet man in Teilen des Radius $E=0{,}303\,2928$ und $\sin E=0{,}298\,6643$. Daraus ergibt sich $\tfrac{9}{20}E+\tfrac{1}{20}\sin E=0{,}151\,4150$ mit dem Logarithmus $=9{,}180\,1689$ und folglich $\log A^{\frac{1}{2}}=9{,}180\,1649$. Nach Formel 1) des vorigen Artikels erhält man die folgende Rechnung.
\begin{center}
\begin{tabular}{@{}lrl l@{}}
\multicolumn{3}{@{}l}{\makebox[22em][l]{$\log\dfrac{2Bq^{\frac{3}{2}}}{k\BareRoot{(1-e)}}$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.}} & $2{,}458\,9614$\\[1.0em]
\multicolumn{3}{@{}l}{\makebox[22em][l]{$\log A^{\frac{1}{2}}$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}} & $9{,}180\,1649$\\[.3em]
\hline
$\log$ & $43{,}56386$ & $=$ & $1{,}639\,1263$\\[.3em]
 & $19{,}98014$ & & \\
\cline{2-2}
 & $63{,}54400$ & $=t$ &
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[22em][l]{$\log\dfrac{2B(1+9e)}{15k}\left(\dfrac{q}{1-e}\right)^{\frac{3}{2}}$\hfill .\,.\,.} & $3{,}760\,1038$\\[.4em]
\makebox[22em][l]{$\log A^{\frac{3}{2}}$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $7{,}540\,4947$\\[.3em]
\hline
$\log 19{,}98014$\hfill $=$ & $1{,}300\,5985$
\end{tabular}
\end{center}
\noindent Behandelt man dasselbe Beispiel nach dem gewöhnlichen Verfahren, so ergibt sich für $e\sin E$ in \SourceLeaf{057}Bogensekunden $=59610^{\prime\prime}{,}79=16^0\,33^{\prime}\,30^{\prime\prime}{,}79$ und damit für die mittlere Anomalie $=49^{\prime}\,7^{\prime\prime}{,}85=2947^{\prime\prime}{,}85$. Daraus und aus $\log k\left(\dfrac{1-e}{q}\right)^{\frac{3}{2}}=1{,}666\,4302$ folgt $t=63{,}54410$. Die Differenz, die hier nur den $10\,000$. Teil eines Tages beträgt, hätte leicht drei- oder viermal so groß ausfallen können, wenn die Fehler in dieselbe Richtung gewirkt hätten.

Im Übrigen ist klar, dass eine solche Tafel für $\log B$ allein genügt, um auch das inverse Problem mit jeder gewünschten Genauigkeit zu lösen. Man bestimmt $E$ durch wiederholtes Probieren so, dass der daraus berechnete Wert von $t$ mit dem vorgegebenen übereinstimmt. Dieses Verfahren wäre jedoch recht mühsam. Wir zeigen daher jetzt, wie man die Hilfstafel viel zweckmäßiger einrichten, planloses Probieren ganz vermeiden und die gesamte Rechnung auf einen übersichtlichen und raschen Algorithmus zurückführen kann, der nichts zu wünschen übrig zu lassen scheint.

\par\Needspace{4\baselineskip}
\begin{center}
\hypertarget{de-native-057-article039}{}\pdfbookmark[2]{39.}{de-article-039}\textbf{39.}
\end{center}
Offenbar ließe sich fast die Hälfte des Aufwands für dieses Probieren einsparen, wenn man die Tafel so einrichtete, dass sich $\log B$ unmittelbar mit dem Argument $A$ entnehmen ließe. Dann blieben drei Rechenschritte. Der erste ist indirekt und besteht darin, $A$ so zu bestimmen, dass Gleichung 1) aus Art. 37 erfüllt ist. Der zweite, die Bestimmung von $E$ aus $A$ und $B$, erfolgt direkt entweder mit der Gleichung $E=2B(A^{\frac{1}{2}}+\tfrac{1}{15}A^{\frac{3}{2}})$ oder mit der Gleichung $\sin E=2B(A^{\frac{1}{2}}-\tfrac{3}{5}A^{\frac{3}{2}})$. Der dritte ist die Bestimmung von $v$ aus $E$ nach Gleichung VII aus Art. 8. Den ersten Schritt führen wir auf einen raschen Algorithmus zurück, der ohne planloses Probieren auskommt. Den zweiten und dritten fassen wir zu einem einzigen zusammen, indem wir die neue Größe $C$ in unsere Tafel aufnehmen. So kommen wir ganz ohne $E$ aus und gewinnen zugleich eine elegante und zweckmäßige Formel für den Radiusvektor. Wir gehen diese Punkte nun der Reihe nach durch.

Zunächst formen wir Gleichung 1) so um, dass sich die \textsc{Barker}sche Tafel zu ihrer Lösung verwenden lässt. Dazu setzen wir $A^{\frac{1}{2}}=\operatorname{tang}\tfrac{1}{2}w\,\mathord{.}\,\BareRoot{\frac{5-5e}{1+9e}}$ und erhalten
\[
75\operatorname{tang}\tfrac{1}{2}w+25\operatorname{tang}\tfrac{1}{2}w^3=\frac{75kt\BareRoot{(\tfrac{1}{5}+\tfrac{9}{5}e)}}{2Bq^{\frac{3}{2}}}=\frac{\alpha t}{B},
\]
wobei wir die Konstante $\frac{75k\BareRoot{(\tfrac{1}{5}+\tfrac{9}{5}e)}}{2q^{\frac{3}{2}}}$ mit $\alpha$ bezeichnen\HistoricalNoteEight{Handschriftliche Bemerkung:] Wenn man \textsc{Burckhardts} Tafel [Connaissance des Temps 1818, siehe auch Bd. VI, S. 596] verwendet, gilt $\frac{\BareRoot{(\tfrac{1}{10}+\tfrac{9}{10}e)}}{q^{\frac{3}{2}}}=\alpha$.}. Wäre also $B$ bekannt, so ließe sich $w$ sogleich der \SourceLeaf{058}\textsc{Barker}schen Tafel entnehmen. Dort ist es die wahre Anomalie, die zur mittleren Bewegung $\frac{\alpha t}{B}$ gehört. Aus $w$ ergibt sich $A$ nach der Formel $A=\beta\operatorname{tang}\tfrac{1}{2}w^2$, wobei wir die Konstante $\frac{5-5e}{1+9e}$ mit $\beta$ bezeichnen. Zwar ergibt sich $B$ erst aus $A$ mithilfe unserer Hilfstafel. Da seine Abweichung von der Einheit aber sehr klein ist, werden $w$ und $A$ voraussichtlich nur mit einem geringen Fehler behaftet sein, wenn man den Divisor $B$ zunächst ganz außer Acht lässt. Wir bestimmen daher zuerst $w$ und $A$ überschlägig, indem wir $B=1$ setzen. Mit dem Näherungswert von $A$ entnehmen wir unserer Hilfstafel $B$ selbst und wiederholen damit dieselbe Rechnung genauer. Meist ergibt sich aus dem so korrigierten Wert von $A$ genau derselbe Wert von $B$ wie aus dem Näherungswert. Eine weitere Wiederholung der Rechnung ist dann überflüssig, außer wenn der Wert von $E$ bereits beträchtlich ist. Es braucht kaum erwähnt zu werden, dass man einen anderweitig bereits zu Beginn bekannten Näherungswert von $B$ am besten gleich bei der ersten Näherung verwendet. Das ist stets möglich, wenn von mehreren nahe beieinanderliegenden zu berechnenden Orten schon einer oder zwei berechnet sind. Wer geübt rechnet, braucht die Rechnung dann sehr oft kein einziges Mal zu wiederholen. Diese sehr rasche Näherung verdanken wir dem Umstand, dass $B$ von $1$ nur um eine Größe vierter Ordnung abweicht, die zudem mit einem sehr kleinen Zahlenkoeffizienten multipliziert ist. Nun wird deutlich, dass wir diesen Vorteil dadurch gewonnen haben, dass wir die Größen $E-\sin E$ und $\tfrac{9}{10}E+\tfrac{1}{10}\sin E$ anstelle von $E$ und $\sin E$ eingeführt haben.

\par\Needspace{4\baselineskip}
\begin{center}
\hypertarget{de-native-058-article040}{}\pdfbookmark[2]{40.}{de-article-040}\textbf{40.}
\end{center}
Für den dritten Schritt, die Bestimmung der wahren Anomalie, brauchen wir den Winkel $E$ selbst nicht. Es genügt $\operatorname{tang}\tfrac{1}{2}E$ oder genauer $\log\operatorname{tang}\tfrac{1}{2}E$. Dieser Schritt ließe sich bequem mit dem zweiten verbinden, wenn unsere Tafel unmittelbar den Logarithmus der Größe $\frac{\operatorname{tang}\tfrac{1}{2}E}{\BareRoot{A}}$ lieferte, die von $1$ um eine Größe zweiter Ordnung abweicht. Wir haben es jedoch vorgezogen, unsere Tafel etwas anders einzurichten. Bei geringerem Umfang lässt sich so dennoch viel bequemer interpolieren. Schreiben wir der Kürze halber $T$ für $\operatorname{tang}\tfrac{1}{2}E^2$, so lässt sich der in Art. 37 angegebene Wert von $A$, nämlich $\frac{15(E-\sin E)}{9E+\sin E}$, leicht umformen zu
\[
A=\frac{T-\tfrac{6}{5}T^2+\tfrac{9}{7}T^3-\tfrac{12}{9}T^4+\tfrac{15}{11}T^5-\text{usw.}}{1-\tfrac{6}{15}T+\tfrac{7}{25}T^2-\tfrac{8}{35}T^3+\tfrac{9}{45}T^4-\text{usw.}},
\]
\SourceLeaf{059}Das Bildungsgesetz der Reihe liegt auf der Hand. Durch Reihenreversion ergibt sich daraus
\[
\begin{aligned}
\frac{A}{T}&=1-\frac{4}{5}A+\frac{8}{175}A^2+\frac{8}{525}A^3\\
&\quad+\frac{1896}{336875}A^4+\frac{28744}{13138125}A^5+\text{usw.}\mbox{\HistoricalDisplayNoteMark}
\end{aligned}
\]
\noindent\HistoricalDisplayNoteText{Handschriftliche Bemerkung:]
\[
\begin{aligned}
\log\operatorname{hyp}\frac{A}{T}&=-\frac{4}{5}A-\frac{48}{175}A^2-\frac{104}{875}A^3-\cdot\cdot\cdot\\
&=-\frac{4}{5}T+\frac{64}{175}T^2-\frac{8}{35}T^3+\cdot\cdot\cdot
\end{aligned}
\]
\[
\log\frac{A}{T}=-2Am=-2Tm'
\]
\begin{center}
\begin{tabular}{c|c|c@{\hspace{2em}}c|c}
$A$ & $\log m$ & $\log n$ & $T$ & $\log m'$ \\
$0.000$ & $9.23984$ & $9.63778$ & $0.000$ & $9.23984$ \\
$0.010$ & $9.24134$ & $9.63909$ & $0.010$ & $9.23787$ \\
$0.020$ & $9.24284$ & $9.64041$ & $0.020$ & $9.23591$ \\
$0.030$ & $9.24435$ & $9.64172$ & &
\end{tabular}
\end{center}
\[
\begin{gathered}
\operatorname{tang}\tfrac{1}{2}v=M\gamma\operatorname{tang}\tfrac{1}{2}w,\qquad r=\frac{q\sec\tfrac{1}{2}v^2}{N},\\
\log M=Am,\qquad \log N=An.
\end{gathered}
\]
}
Setzen wir also $\frac{A}{T}=1-\frac{4}{5}A+C$, so ist $C$ eine Größe vierter Ordnung. Nehmen wir sie in unsere Tafel auf, so können wir unmittelbar von $A$ zu $v$ übergehen, und zwar nach der Formel
\[
\operatorname{tang}\tfrac{1}{2}v=\BareRoot{\frac{1+e}{1-e}}\,\mathord{.}\,\BareRoot{\frac{A}{1-\frac{4}{5}A+C}}=\frac{\gamma\operatorname{tang}\tfrac{1}{2}w}{\BareRoot{(1-\frac{4}{5}A+C)}},
\]
Dabei bezeichnet $\gamma$ die Konstante $\BareRoot{\frac{5+5e}{1+9e}}\cdot$ Zugleich erhalten wir so ein sehr bequemes Verfahren zur Berechnung des Radiusvektors. Es gilt nämlich (Art. 8, VI)
\[
\begin{aligned}
r&=\frac{q\cos\tfrac{1}{2}E^2}{\cos\tfrac{1}{2}v^2}=\frac{q}{(1+T)\cos\tfrac{1}{2}v^2}\\
&=\frac{(1-\frac{4}{5}A+C)q}{(1+\frac{1}{5}A+C)\cos\tfrac{1}{2}v^2}\cdot
\end{aligned}
\]

\par\Needspace{4\baselineskip}
\begin{center}
\hypertarget{de-native-059-article041}{}\pdfbookmark[2]{41.}{de-article-041}\textbf{41.}
\end{center}
Es bleibt noch, auch für die umgekehrte Aufgabe, nämlich die Bestimmung der Zeit aus der wahren Anomalie, einen einfacheren Rechenweg anzugeben. Dazu haben wir unserer Tafel eine neue Spalte für $T$ hinzugefügt. Zunächst berechnet man $T$ aus $v$ nach der Formel $T=\frac{1-e}{1+e}\operatorname{tang}\tfrac{1}{2}v^2$. Mit dem Argument $T$ entnimmt man unserer Tafel $A$ und $\log B$ oder, was genauer und sogar bequemer ist, $C$ und $\log B$, und erhält daraus $A$ nach der Formel $A=\frac{(1+C)T}{1+\frac{4}{5}T}$. Schließlich erhält man aus $A$ und $B$ den Wert $t$ nach Formel 1) aus Art. 37. Will man auch hier die \textsc{Barker}sche Tafel verwenden, so erleichtert sie bei dieser umgekehrten Aufgabe die Rechnung weniger. Man erhält dann unabhängig von $A$ unmittelbar
\[
\operatorname{tang}\tfrac{1}{2}w=\operatorname{tang}\tfrac{1}{2}v\,\mathord{.}\,\BareRoot{\frac{1+C}{\gamma\gamma(1+\frac{4}{5}T)}},
\]
und daraus die Zeit $t$ durch Multiplikation der mittleren Bewegung, die in der \textsc{Barker}schen Tafel der wahren Anomalie $w$ entspricht, mit $\frac{B}{\alpha}\cdot$

\SourceLeaf{060}
\begin{center}
\pdfbookmark[2]{42.}{de-article-042}\textbf{42.}
\end{center}
Wir haben die bisher beschriebene Tafel über einen geeigneten Bereich berechnet und diesem Werk beigefügt (Tafel I). Auf die Ellipse bezieht sich allein der erste Teil. Den zweiten Teil, der die hyperbolische Bewegung umfasst, erläutern wir weiter unten. Das Argument der Tafel, die Größe $A$, geht in Schritten von einem Tausendstel von $0$ bis $0{,}300$. Es folgen $\log B$ und $C$, deren Angaben in $10\,000\,000^{\mathrm{steln}}$, also mit sieben Dezimalstellen, zu lesen sind. Die ersten Ziffern vor den signifikanten Stellen sind nämlich weggelassen. Die vierte Spalte enthält schließlich die Größe $T$, zunächst auf 5, dann auf 6 Stellen berechnet. Diese Genauigkeit genügt vollkommen, da die Spalte nur dazu dient, die zum Argument $T$ gehörigen Werte von $\log B$ und $C$ zu finden, wenn man nach dem vorigen Artikel $t$ aus $v$ bestimmen will. Die umgekehrte Aufgabe, die sehr viel häufiger vorkommt, besteht darin, $v$ und $r$ aus $t$ zu bestimmen, und lässt sich ganz ohne die Größe $T$ lösen. Deshalb haben wir als Argument unserer Tafel lieber $A$ gewählt als $T$, das sich sonst beinahe ebenso gut geeignet und die Berechnung der Tafel sogar etwas erleichtert hätte. Es sei darauf hingewiesen, dass alle Zahlen der Tafel ursprünglich auf zehn Stellen berechnet wurden, sodass man sich überall auf die sieben hier angegebenen Stellen verlassen kann. Auf die bei dieser Arbeit verwendeten analytischen Verfahren können wir hier nicht näher eingehen, da uns eine ausführliche Erläuterung zu weit von unserem Vorhaben abbringen würde. Der Bereich der Tafel genügt vollkommen für alle Fälle, in denen das bisher erläuterte Verfahren vorteilhaft ist. Jenseits der Grenze $A=0{,}3$, der $T=0{,}392374$ oder $E=64^0\,8'$ entspricht, kann man, wie oben gezeigt, ohne Weiteres auf besondere Verfahren verzichten.

\par\Needspace{4\baselineskip}
\begin{center}
\hypertarget{de-native-060-article043}{}\pdfbookmark[2]{43.}{de-article-043}\textbf{43.}
\end{center}
Zur weiteren Erläuterung der vorangegangenen Untersuchungen fügen wir ein vollständiges Beispiel für die Berechnung der wahren Anomalie und des Radiusvektors aus der Zeit hinzu. Dazu greifen wir die Zahlen aus Art. 38 wieder auf. Wir setzen also $e=0{,}967\,6456\,7$, $\log q=9{,}765\,6500$, $t=63{,}54400$ und leiten daraus zunächst die Konstanten $\log\alpha=0{,}305\,2357$, $\log\beta=8{,}221\,7364$, $\log\gamma=0{,}002\,8755$ ab.

\SourceLeaf{061}Daraus ergibt sich $\log\alpha t=2{,}108\,3102$, wozu die \textsc{Barker}sche Tafel den Näherungswert $w=99^0\,6^{\prime}$ liefert. Daraus folgt $A=0{,}02292$, und unsere Tafel liefert $\log B=0{,}000\,0040$. Das korrigierte Argument, mit dem man in die \textsc{Barker}sche Tafel eingeht, ist damit $=\log\dfrac{\alpha t}{B}=2{,}108\,3062$. Ihm entspricht $w=99^0\,6^{\prime}\,13^{\prime\prime}{,}18$. Die weitere Rechnung verläuft wie folgt.
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[18em][l]{$\log\operatorname{tang}\tfrac{1}{2}w^2$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.} & $0{,}138\,5934$\\[.3em]
\makebox[18em][l]{$\log\beta$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $8{,}221\,7364$\\[.3em]
\hline
\makebox[18em][l]{$\log A$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $8{,}360\,3298$\\[.3em]
$A$\hfill $=$ & $0{,}022\,9260\,8$\\[.3em]
\multicolumn{2}{@{}l@{}}{Daraus ergibt sich derselbe $\log B$ wie zuvor}\\[.3em]
$C$\hfill $=$ & $0{,}000\,0242$\\[.3em]
$1-\tfrac{4}{5}A+C$\hfill $=$ & $0{,}981\,6833$\\[.3em]
$1+\tfrac{1}{5}A+C$\hfill $=$ & $1{,}004\,6094$
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[20em][l]{$\log\operatorname{tang}\tfrac{1}{2}w$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $0{,}069\,2967$\\[.3em]
\makebox[20em][l]{$\log\gamma$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $0{,}002\,8755$\\[.3em]
\makebox[20em][l]{$\tfrac{1}{2}\operatorname{Comp.}\log(1-\tfrac{4}{5}A+C)$\hfill .} & $0{,}004\,0143$\\[.3em]
\hline
\makebox[20em][l]{$\log\operatorname{tang}\tfrac{1}{2}v$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $0{,}076\,1865$\\[.3em]
$\tfrac{1}{2}v$\hfill $=$ & $50^0\quad0^{\prime}\quad0^{\prime\prime}$\\[.3em]
$v$\hfill $=$ & $100\quad0\quad0$\\[.3em]
\makebox[20em][l]{$\log q$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $9{,}765\,6500$\\[.3em]
\makebox[20em][l]{$2\operatorname{Comp.}\log\cos\tfrac{1}{2}v$\hfill .\,.\,.\,.\,.\,.} & $0{,}383\,8650$\\[.3em]
\makebox[20em][l]{$\log(1-\tfrac{4}{5}A+C)$\hfill .\,.\,.\,.\,.\,.\,.} & $9{,}991\,9714$\\[.3em]
\makebox[20em][l]{$\mathrm{C.}\log(1+\tfrac{1}{5}A+C)$\hfill .\,.\,.\,.\,.} & $9{,}998\,0028$\\[.3em]
\hline
\makebox[20em][l]{$\log r$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $0{,}139\,4892$
\end{tabular}
\end{center}
\noindent Hätte man in dieser Rechnung den Faktor $B$ ganz vernachlässigt, so wäre die wahre Anomalie um nur $1^{\prime\prime}$ zu groß ausgefallen.

\par\Needspace{4\baselineskip}
\begin{center}
\hypertarget{de-native-061-article044}{}\pdfbookmark[2]{44.}{de-article-044}\textbf{44.}
\end{center}
Die \emph{hyperbolische} Bewegung können wir kürzer behandeln, da das Verfahren dem bisher für die elliptische Bewegung erläuterten ganz analog ist. Wir schreiben die Gleichung zwischen der Zeit $t$ und der Hilfsgröße $u$ in folgender Form.
\[
\begin{aligned}
&(e-1)\left\{\tfrac{1}{20}\left(u-\frac{1}{u}\right)+\tfrac{9}{10}\log u\right\}\\
&\quad+\left(\tfrac{1}{10}+\tfrac{9}{10}e\right)\left\{\tfrac{1}{2}\left(u-\frac{1}{u}\right)-\log u\right\}=kt\left(\frac{e-1}{q}\right)^{\frac{3}{2}},
\end{aligned}
\]
\noindent Hier werden hyperbolische Logarithmen verwendet. Dabei ist $\tfrac{1}{20}\left(u-\dfrac{1}{u}\right)+\tfrac{9}{10}\log u$ eine Größe erster Ordnung und $\tfrac{1}{2}\left(u-\dfrac{1}{u}\right)-\log u$ eine Größe dritter Ordnung, wenn man $\log u$ als kleine Größe erster Ordnung auffasst. Setzen wir also
\[
\begin{aligned}
\frac{6\left\{\tfrac{1}{2}\left(u-\frac{1}{u}\right)-\log u\right\}}{\tfrac{1}{20}\left(u-\frac{1}{u}\right)+\tfrac{9}{10}\log u}&=4A,\\[.7em]
\frac{\tfrac{1}{20}\left(u-\frac{1}{u}\right)+\tfrac{9}{10}\log u}{2\BareRoot{A}}&=B,
\end{aligned}
\]
\noindent\SourceLeaf{062}so ist $A$ eine Größe zweiter Ordnung, während $B$ von der Einheit um eine Größe vierter Ordnung abweicht. Unsere Gleichung nimmt dann die folgende Form an.
\[
\text{2)}\qquad B\left\{2(e-1)A^{\frac{1}{2}}+\tfrac{2}{15}(1+9e)A^{\frac{3}{2}}\right\}=kt\left(\frac{e-1}{q}\right)^{\frac{3}{2}},
\]
\noindent Sie ist Gleichung 1) in Artikel 37 ganz analog. Setzen wir $\left(\dfrac{u-1}{u+1}\right)^2=T$, so ist $T$ von zweiter Ordnung, und mit der Methode der unendlichen Reihen ergibt sich
\[
\begin{aligned}
\frac{A}{T}&=1+\tfrac{4}{5}A+\tfrac{8}{175}A^2-\tfrac{8}{525}A^3\\
&\quad+\tfrac{1896}{336875}A^4-\tfrac{28744}{13138125}A^5+\text{usw.}
\end{aligned}
\]
\noindent Setzen wir daher $\dfrac{A}{T}=1+\tfrac{4}{5}A+C$, so ist $C$ eine Größe vierter Ordnung, und es gilt $A=\dfrac{(1+C)T}{1-\tfrac{4}{5}T}\mathord{\raisebox{.35ex}{.}}$ Für den Radiusvektor folgt schließlich leicht aus Gleichung VII in Art. 21
\[
r=\frac{q}{(1-T)\cos\tfrac{1}{2}v^2}=\frac{(1+\tfrac{4}{5}A+C)q}{(1-\tfrac{1}{5}A+C)\cos\tfrac{1}{2}v^2}\mathord{\raisebox{.35ex}{.}}
\]

\par\Needspace{4\baselineskip}
\begin{center}
\hypertarget{de-native-062-article045}{}\pdfbookmark[2]{45.}{de-article-045}\textbf{45.}
\end{center}
Der zweite Teil der ersten diesem Werk beigefügten Tafel betrifft, wie schon oben erwähnt, die hyperbolische Bewegung. Für das Argument $A$, das beiden Teilen der Tafel gemeinsam ist, gibt er den Logarithmus von $B$ und die Größe $C$ auf sieben Dezimalstellen an, wobei die führenden Ziffern weggelassen sind, und die Größe $T$ zunächst auf fünf, dann auf sechs Stellen. Dieser Teil reicht ebenso wie der erste bis $A=0{,}300$. Dem entsprechen $T=0{,}241207$, $u=2{,}930$ oder $=0{,}341$ und $F=\pm52^0\,19'$. Eine weitere Ausdehnung wäre überflüssig gewesen (Art. 36).

Wir geben nun den Rechengang sowohl für die Bestimmung der Zeit aus der wahren Anomalie als auch für die Bestimmung der wahren Anomalie aus der Zeit an. In der ersten Aufgabe erhält man $T$ nach der Formel $T=\frac{e-1}{e+1}\operatorname{tang}\tfrac{1}{2}v^2$. Zu $T$ liefert unsere Tafel $\log B$ und $C$, woraus $A=\frac{(1+C)T}{1-\tfrac{4}{5}T}$ folgt. Daraus findet man schließlich nach Formel 2) des vorigen Artikels $t$. In der zweiten Aufgabe berechnet man zunächst die Logarithmen der Konstanten
\[
\begin{aligned}
\alpha&=\frac{75k\BareRoot{(\tfrac{1}{5}+\tfrac{9}{5}e)}}{2q^{\frac{3}{2}}}\mbox{\HistoricalDisplayNoteMark}\\[.7em]
\beta&=\frac{5e-5}{1+9e}\\[.7em]
\gamma&=\BareRoot{\frac{5e+5}{1+9e}}\mathord{\raisebox{.35ex}{.}}
\end{aligned}
\]
\noindent\HistoricalDisplayNoteText{Handschriftliche Bemerkung zu einer Tafel, die \textsc{Gauss} 1816 für seinen eigenen Gebrauch berechnete. Die Tafel ist noch ungedruckt und wird in diesem Band erneut besprochen:] in unserer Tafel $\alpha=\frac{k\BareRoot{(\tfrac{1}{5}+\tfrac{9}{5}e)}}{q^{\frac{3}{2}}}\mathord{\raisebox{.35ex}{.}}$}
\SourceLeaf{063}Dann bestimmt man $A$ aus $t$ genau wie bei der elliptischen Bewegung. Der mittleren Bewegung $\frac{\alpha t}{B}$ entspricht in der \textsc{Barker}schen Tafel die wahre Anomalie $w$, und es gilt $A=\beta\operatorname{tang}\tfrac{1}{2}w^2$. Zunächst ermittelt man einen Näherungswert für $A$, wobei man den Faktor $B$ vernachlässigt oder, falls die nötigen Hilfsmittel vorliegen, schätzt. Unsere Tafel liefert dann einen Näherungswert für $B$, mit dem man die Rechnung wiederholt. Der so erhaltene neue Wert von $B$ wird kaum je einer merklichen Korrektur bedürfen, sodass man die Rechnung kein weiteres Mal wiederholen muss. Nach der Korrektur von $A$ entnimmt man der Tafel $C$. Damit ergibt sich
\[
\begin{aligned}
\operatorname{tang}\tfrac{1}{2}v&=\frac{\gamma\operatorname{tang}\tfrac{1}{2}w}{\BareRoot{(1+\tfrac{4}{5}A+C)}},\\[.7em]
r&=\frac{(1+\tfrac{4}{5}A+C)q}{(1-\tfrac{1}{5}A+C)\cos\tfrac{1}{2}v^2}\mathord{\raisebox{.35ex}{.}}
\end{aligned}
\]
Daraus geht hervor, dass die Formeln für die elliptische und die hyperbolische Bewegung genau übereinstimmen, wenn wir $\beta$, $A$ und $T$ bei der hyperbolischen Bewegung als negative Größen behandeln.

\par\Needspace{4\baselineskip}
\begin{center}
\hypertarget{de-native-063-article046}{}\pdfbookmark[2]{46.}{de-article-046}\textbf{46.}
\end{center}
Es ist hilfreich, auch die hyperbolische Bewegung anhand einiger Beispiele zu veranschaulichen. Dazu greifen wir auf die Zahlen aus den Artikeln 23 und 26 zurück.

I. Gegeben sind $e=1{,}261\,8820$, $\log q=0{,}020\,1657$, $v=18^0\,51^{\prime}\,0^{\prime\prime}$. Gesucht ist $t$. Wir erhalten
\begin{center}

\end{center}

\SourceLeaf{064}II. Bei unveränderten Werten von $e$ und $q$ ist $t=65{,}41236$ gegeben. Gesucht sind $v$ und $r$. Für die Logarithmen der Konstanten erhalten wir
\begin{center}
%
\end{center}
\noindent Ferner ergibt sich $\log\alpha t=1{,}791\,4943$. Daraus ergibt sich nach der Tafel von \textsc{Barker} der Näherungswert $w=70^0\,31^{\prime}\,44^{\prime\prime}$ und daraus $A=0{,}052983$. Diesem Wert von $A$ entspricht in unserer Tafel $\log B=0{,}000\,0207$. Daraus folgen $\log\dfrac{\alpha t}{B}=1{,}791\,4736$ und der korrigierte Wert $w=70^0\,31^{\prime}\,36^{\prime\prime}{,}86$. Die übrigen Rechenschritte sind folgende.
\begin{center}
%
\end{center}
\noindent Die oben (Artikel 26) gefundenen Werte $v=67^0\,2^{\prime}\,59^{\prime\prime}{,}78$, $\log r=0{,}200\,8541$ sind weniger genau. Eigentlich hätte sich $v=67^0\,3^{\prime}\,0^{\prime\prime}{,}00$ ergeben müssen, denn mit diesem Wert war $t$ aus den größeren Tafeln berechnet worden.
\begin{center}
\rule{7em}{.4pt}
\end{center}

\clearpage
\SourceLeaf{065}\pdfbookmark[1]{Abschnitt II.}{de-sectio-secunda}
\begin{center}
{\large ABSCHNITT II.}\par\medskip
\emph{Beziehungen für einen einzelnen Ort im Raum.}\par\bigskip
\hypertarget{de-native-065-article047}{}\pdfbookmark[2]{47.}{de-article-047}\textbf{47.}
\end{center}
Im ersten Abschnitt haben wir die Bewegung der Himmelskörper auf ihren Bahnen behandelt, ohne die Lage dieser Bahnen im Raum zu berücksichtigen. Um diese Lage zu bestimmen und so die Orte eines Himmelskörpers zu beliebigen anderen Punkten im Raum in Beziehung setzen zu können, benötigen wir offenbar sowohl die Lage der Bahnebene gegenüber einer bekannten Ebene (zum Beispiel der Ebene der Erdbahn, der \emph{Ekliptik}) als auch die Lage der Apsiden in jener Ebene. Das lässt sich am bequemsten mit sphärischer Trigonometrie behandeln. Wir denken uns eine Kugelfläche mit beliebigem Radius um die Sonne als Mittelpunkt. Auf dieser beschreibt jede durch die Sonne gehende Ebene einen Großkreis und jede von der Sonne aus gezogene Gerade einen Punkt. Zu Ebenen und Geraden, die nicht durch die Sonne selbst gehen, ziehen wir parallele Ebenen und Geraden durch die Sonne. Die ihnen entsprechenden Großkreise und Punkte auf der Kugelfläche stellen dann auch die ursprünglichen Ebenen und Geraden dar. Man kann sich auch eine Kugel mit einem, wie man sagt, unendlich großen Radius denken, auf der parallele Ebenen und Geraden in gleicher Weise dargestellt werden.

Fällt die Bahnebene also nicht mit der Ebene der Ekliptik zusammen, so schneiden sich die diesen Ebenen entsprechenden Großkreise (die wir ebenfalls einfach Bahn und Ekliptik nennen) in zwei Punkten, den \emph{Knoten}. Im einen Knoten geht der Körper, von der Sonne aus gesehen, aus dem südlichen Gebiet über die Ekliptik in das nördliche über. Im anderen kehrt er aus diesem in jenes zurück. Der erste heißt \emph{aufsteigender}, der zweite \emph{absteigender Knoten}. Die Lage der Knoten auf der Ekliptik geben wir durch ihren Abstand vom mittleren
\SourceLeaf{066}Frühlingspunkt (ihre \emph{Länge}) an, in der Reihenfolge der Tierkreiszeichen gezählt. In Fig.~1 sei $\AscendingNode$ der aufsteigende Knoten, $A\AscendingNode B$ ein Teil der Ekliptik und $C\AscendingNode D$ ein Teil der Bahn. Die Erde bewege sich von $A$ nach $B$ und der Himmelskörper von $C$ nach $D$. Offenbar kann der sphärische Winkel, den $\AscendingNode D$ mit $\AscendingNode B$ bildet, von $0$ bis $180^0$ anwachsen. Darüber hinaus wäre $\AscendingNode$ nicht mehr der aufsteigende Knoten. Diesen Winkel nennen wir die \emph{Neigung der Bahn} gegen die Ekliptik. Ist die Lage der Bahnebene durch die Länge des Knotens und die Neigung der Bahn bestimmt, so brauchen wir nur noch den Abstand des Perihels vom aufsteigenden Knoten. Diesen zählen wir in der Bewegungsrichtung selbst und setzen ihn daher negativ oder zwischen $180^0$ und $360^0$ an, wenn das Perihel südlich der Ekliptik liegt. Ferner seien die folgenden Ausdrücke festgehalten. Die Länge eines beliebigen Punktes auf dem Bahnkreis wird von dem Punkt aus gezählt, der auf der Bahn ebenso weit rückwärts vom aufsteigenden Knoten liegt wie der Frühlingspunkt auf der Ekliptik rückwärts von demselben Knoten liegt. Die \emph{Länge des Perihels} ist daher die Summe aus der Länge des Knotens und dem Abstand des Perihels vom Knoten. Die \emph{wahre Länge} des Körpers \emph{auf der Bahn} ist die Summe aus der wahren Anomalie und der Länge des Perihels. Schließlich heißt die Summe aus der mittleren Anomalie und der Länge des Perihels die \emph{mittlere Länge}. Dieser letzte Ausdruck kann offenbar nur bei elliptischen Bahnen verwendet werden.

\par\Needspace{4\baselineskip}
\begin{center}
\hypertarget{de-native-066-article048}{}\pdfbookmark[2]{48.}{de-article-048}\textbf{48.}
\end{center}
Damit sich also der Ort eines Himmelskörpers im Raum für jeden beliebigen Zeitpunkt angeben lässt, müssen bei einer elliptischen Bahn die folgenden Größen bekannt sein.

I. Die mittlere Länge für einen beliebig gewählten Zeitpunkt, der \emph{Epoche} heißt. Bisweilen wird auch die Länge selbst so bezeichnet. Meist wählt man als Epoche den Beginn eines Jahres, nämlich den Mittag des 1. Januar in einem Schaltjahr oder den Mittag des vorausgehenden 31. Dezember in einem Gemeinjahr.

II. Die mittlere Bewegung während eines bestimmten Zeitintervalls, etwa während eines mittleren Sonnentages oder während $365$, $365\tfrac{1}{4}$ oder $36525$ Tagen.

III. Die große Halbachse. Sie könnte zwar immer dann weggelassen werden, wenn die Masse des Körpers entweder bekannt ist oder vernachlässigt werden kann, da die mittlere Bewegung die große Halbachse bereits bestimmt (Art. 7). Der Einfachheit halber werden jedoch üblicherweise stets beide angegeben.

IV. Die Exzentrizität.

V. Die Länge des Perihels.

\SourceLeaf{067}VI. Die Länge des aufsteigenden Knotens.

VII. Die Neigung der Bahn.

Diese sieben Größen heißen \emph{Elemente} der Bewegung des Körpers.

Bei der Parabel und der Hyperbel tritt der Zeitpunkt des Durchgangs durch das Perihel an die Stelle des ersten Elements. Für II gibt man die Größen an, die bei diesen Arten von Kegelschnitten der mittleren täglichen Bewegung entsprechen (vgl. Art. 19 und für die hyperbolische Bewegung die Größe $\lambda k b^{-\frac{3}{2}}$ in Art. 23). Bei der Hyperbel können die übrigen Elemente. ebenso beibehalten werden. Bei der Parabel dagegen, deren große Achse unendlich und deren Exzentrizität $=1$ ist, wird anstelle der Elemente III und IV nur der Abstand im Perihel angegeben.

\par\Needspace{4\baselineskip}
\begin{center}
\hypertarget{de-native-067-article049}{}\pdfbookmark[2]{49.}{de-article-049}\textbf{49.}
\end{center}
Nach dem üblichen Sprachgebrauch reicht die Bahnneigung, die wir von $0$ bis $180^0$ messen, nur bis $90^0$. Überschreitet der Winkel zwischen der Bahn und dem Bogen $\AscendingNode B$ (Abb. 1) einen rechten Winkel, so gilt der Winkel zwischen der Bahn und dem Bogen $\AscendingNode A$ (der den ersten Winkel zu $180^0$ ergänzt) als Bahnneigung. In diesem Fall muss man hinzufügen, dass die Bewegung \emph{rückläufig} ist (etwa wenn $E\AscendingNode F$ in unserer Abbildung einen Teil der Bahn darstellt), um ihn von dem anderen Fall zu unterscheiden, in dem die Bewegung \emph{rechtläufig} heißt. Die Länge in der Bahn wird dann gewöhnlich so gemessen, dass sie in $\AscendingNode$ mit der Länge dieses Punktes auf der Ekliptik übereinstimmt und in Richtung $\AscendingNode F$ \emph{abnimmt}. Der Ausgangspunkt, von dem aus die Längen entgegen der Bewegungsrichtung gemessen werden, liegt also in Richtung $\AscendingNode F$ ebenso weit von $\AscendingNode$ entfernt wie der Frühlingspunkt von demselben $\AscendingNode$ in Richtung $\AscendingNode A$. Daher ist in diesem Fall die Länge des Perihels gleich der Länge des Knotens, vermindert um den Abstand des Perihels vom Knoten\raisebox{.4ex}{.} Auf diese Weise lässt sich jede der beiden Konventionen leicht in die andere überführen. Wir haben die unsere vorgezogen, damit wir auf die Unterscheidung zwischen rechtläufiger und rückläufiger Bewegung verzichten und für beide stets dieselben Formeln verwenden können, da der übliche Sprachgebrauch sehr häufig zweierlei Rechenregeln erfordert.

\par\Needspace{4\baselineskip}
\begin{center}
\hypertarget{de-native-067-article050}{}\pdfbookmark[2]{50.}{de-article-050}\textbf{50.}
\end{center}
Der Ort eines beliebigen Punktes auf der Oberfläche der Himmelskugel lässt sich in Bezug auf die Ekliptik am einfachsten durch seinen Abstand von der Ekliptik (seine \emph{Breite}) und durch den Abstand des Lotfußpunkts vom Äquinoktialpunkt (seine \emph{Länge}) bestimmen. Der Lotfußpunkt liegt dort, wo das vom gegebenen Punkt gefällte Lot die Ekliptik trifft. Die Breite wird auf beiden Seiten der Ekliptik bis
\SourceLeaf{068}$90^0$ gemessen und im nördlichen Bereich als positiv, im südlichen als negativ betrachtet. Dem heliozentrischen Ort des Himmelskörpers, das heißt der Projektion der von der Sonne zum Körper gezogenen Geraden auf die Himmelskugel, sollen die Länge $\lambda$ und die Breite $\beta$ entsprechen. Ferner sei $u$ der Abstand des heliozentrischen Ortes vom aufsteigenden Knoten (das \emph{Breitenargument}), $i$ die Neigung der Bahn und $\AscendingNode$ die Länge des aufsteigenden Knotens. Dann sind $i$, $u$, $\beta$ und $\lambda-\AscendingNode$ Bestandteile eines rechtwinkligen sphärischen Dreiecks, zwischen denen die folgenden Beziehungen bestehen. Wie sich leicht zeigen lässt, gelten sie ohne jede Einschränkung.
\[
\begin{array}{rl}
\mathrm{I.}&\operatorname{tang}(\lambda-\AscendingNode)=\cos i\operatorname{tang}u\\[4pt]
\mathrm{II.}&\operatorname{tang}\beta=\operatorname{tang}i\sin(\lambda-\AscendingNode)\\[4pt]
\mathrm{III.}&\sin\beta=\sin i\sin u\\[4pt]
\mathrm{IV.}&\cos u=\cos\beta\cos(\lambda-\AscendingNode).
\end{array}
\]
Sind $i$ und $u$ gegeben, so lässt sich daraus $\lambda-\AscendingNode$ nach Gleichung I bestimmen und dann $\beta$ nach II oder III, sofern $\beta$ nicht zu nahe an $\pm90^0$ liegt. Formel IV kann bei Bedarf zur Kontrolle der Rechnung verwendet werden. Die Formeln I und IV zeigen außerdem, dass $\lambda-\AscendingNode$ und $u$ stets im selben Quadranten liegen, wenn $i$ zwischen $0$ und $90^0$ liegt. Dagegen liegen $\lambda-\AscendingNode$ und $360^0-u$ immer dann im selben Quadranten, wenn $i$ zwischen $90^0$ und $180^0$ liegt, also nach üblichem Sprachgebrauch immer dann, wenn die Bewegung rückläufig ist. Damit löst sich die Mehrdeutigkeit, die bei der Bestimmung von $\lambda-\AscendingNode$ über den Tangens nach Formel I verbleibt, von selbst auf.

Die folgenden Formeln ergeben sich leicht durch Kombination der vorangehenden.
\[
\begin{array}{rl}
\mathrm{V.}&\sin(u-\lambda+\AscendingNode)=2\sin\tfrac{1}{2}i^2\sin u\cos(\lambda-\AscendingNode)\\[4pt]
\mathrm{VI.}&\sin(u-\lambda+\AscendingNode)=\operatorname{tang}\tfrac{1}{2}i\sin\beta\cos(\lambda-\AscendingNode)\\[4pt]
\mathrm{VII.}&\sin(u-\lambda+\AscendingNode)=\operatorname{tang}\tfrac{1}{2}i\operatorname{tang}\beta\cos u\\[4pt]
\mathrm{VIII.}&\sin(u+\lambda-\AscendingNode)=2\cos\tfrac{1}{2}i^2\sin u\cos(\lambda-\AscendingNode)\\[4pt]
\mathrm{IX.}&\sin(u+\lambda-\AscendingNode)=\operatorname{cotang}\tfrac{1}{2}i\sin\beta\cos(\lambda-\AscendingNode)\\[4pt]
\mathrm{X.}&\sin(u+\lambda-\AscendingNode)=\operatorname{cotang}\tfrac{1}{2}i\operatorname{tang}\beta\cos u.
\end{array}
\]
Der Winkel $u-\lambda+\AscendingNode$, wenn $i$ unter $90^0$ liegt, oder $u+\lambda-\AscendingNode$, wenn $i$ über $90^0$ liegt, heißt nach üblichem Sprachgebrauch \emph{Reduktion auf die Ekliptik}. Er ist nämlich die Differenz zwischen der heliozentrischen Länge $\lambda$ und der Länge in der Bahn, die nach diesem Sprachgebrauch $\AscendingNode\pm u$ beträgt (nach unserem $\AscendingNode+u$). Ist
\SourceLeaf{069}die Neigung entweder klein oder nur wenig von $180^0$ verschieden, so kann man diese Reduktion als Größe zweiter Ordnung auffassen. Gerade in diesem Fall ist es vorzuziehen, zunächst $\beta$ nach Formel III und dann $\lambda$ nach VII oder X zu berechnen. So lässt sich eine höhere Genauigkeit erzielen als mit Formel I.

Fällt man vom Ort des Himmelskörpers im Raum ein Lot auf die Ebene der Ekliptik, so heißt der Abstand des Schnittpunkts von der Sonne die \emph{verkürzte Entfernung}. Bezeichnet man diese mit $r'$ und den Radiusvektor mit $r$, so erhält man
\[
\begin{array}{rl}
\mathrm{XI.}&r'=r\cos\beta.
\end{array}
\]

\par\medskip
\hypertarget{de-native-069-article051}{}\pdfbookmark[2]{51.}{de-article-051}
\begin{center}\textbf{51.}\end{center}
Als Beispiel führen wir die in Art. 13 und 14 begonnene Rechnung weiter, zu der der Planet Juno die Zahlenwerte geliefert hatte. Oben hatten wir als wahre Anomalie $315^0\,1^{\prime}\,23^{\prime\prime}{,}02$ und als Logarithmus des Radiusvektors $0{,}325\,9877$ gefunden. Nun sei $i=13^0\,6^{\prime}\,44^{\prime\prime}{,}10$ und der Abstand des Perihels vom Knoten $=241^0\,10^{\prime}\,20^{\prime\prime}{,}57$, also $u=196^0\,11^{\prime}\,43^{\prime\prime}{,}59$. Schließlich sei $\AscendingNode=171^0\,7^{\prime}\,48^{\prime\prime}{,}73$. Daraus erhalten wir
\begin{center}

\end{center}
\noindent Die Rechnung nach den Formeln III und VII würde sich folgendermaßen gestalten.
\begin{center}
%
\end{center}

\SourceLeaf{070}\hypertarget{de-native-070-article052}{}\pdfbookmark[2]{52.}{de-article-052}
\begin{center}\textbf{52.}\end{center}
Betrachtet man $i$ und $u$ als veränderliche Größen, so erhält man durch Differenzieren der Gleichung III in Art. 50
\[
\operatorname{cotang}\beta\,\mathrm{d}\beta=\operatorname{cotang}i\,\mathrm{d}i+\operatorname{cotang}u\,\mathrm{d}u
\]
oder
\[
\mathrm{XII.}\quad\mathrm{d}\beta=\sin(\lambda-\AscendingNode)\,\mathrm{d}i+\sin i\cos(\lambda-\AscendingNode)\,\mathrm{d}u.
\]
Ebenso erhält man durch Differenzieren der Gleichung I
\[
\mathrm{XIII.}\quad\mathrm{d}(\lambda-\AscendingNode)=-\operatorname{tang}\beta\cos(\lambda-\AscendingNode)\,\mathrm{d}i+\frac{\cos i}{\cos\beta^2}\,\mathrm{d}u.
\]
Schließlich ergibt das Differenzieren der Gleichung XI
\[
\mathrm{d}r^{\prime}=\cos\beta\,\mathrm{d}r-r\sin\beta\,\mathrm{d}\beta
\]
oder
\[
\begin{aligned}
\mathrm{XIV.}\quad\mathrm{d}r^{\prime}={}&\cos\beta\,\mathrm{d}r-r\sin\beta\sin(\lambda-\AscendingNode)\,\mathrm{d}i\\
&{}-r\sin\beta\sin i\cos(\lambda-\AscendingNode)\,\mathrm{d}u.
\end{aligned}
\]
In dieser letzten Gleichung sind entweder die Terme mit $\mathrm{d}i$ beziehungsweise $\mathrm{d}u$ durch $206265^{\prime\prime}$ zu teilen oder die übrigen Terme mit dieser Zahl zu multiplizieren, wenn die Änderungen von $i$ und $u$ in Bogensekunden angegeben werden.

\par\medskip
\hypertarget{de-native-070-article053}{}\pdfbookmark[2]{53.}{de-article-053}
\begin{center}\textbf{53.}\end{center}
Die Lage eines beliebigen Punktes im Raum bestimmt man am bequemsten durch seine Abstände von drei Ebenen, die einander rechtwinklig schneiden. Wählen wir als eine dieser Ebenen die Ebene der Ekliptik und bezeichnen wir mit $z$ den Abstand des Himmelskörpers von ihr, der auf der Nordseite positiv und auf der Südseite negativ gezählt wird, so gilt offensichtlich
\[
z=r'\operatorname{tang}\beta=r\sin\beta=r\sin i\sin u.
\]
Die beiden übrigen Ebenen, die wir ebenfalls durch die Sonne gelegt denken, erzeugen auf der Himmelskugel Großkreise. Diese schneiden die Ekliptik rechtwinklig, sodass ihre Pole auf der Ekliptik selbst liegen und um $90^0$ voneinander entfernt sind. Den Pol einer Ebene, auf dessen Seite die Abstände positiv gezählt werden, nennen wir den \textit{positiven Pol}. Es seien also $N$ und $N+90^0$ die Längen der positiven Pole, und die Abstände von den entsprechenden Ebenen seien mit $x$ beziehungsweise $y$ bezeichnet. \SourceLeaf{071}Dann sieht man leicht, dass gilt
\[
\begin{aligned}
x&=r'\cos(\lambda-N)\\
&=r\cos\beta\cos(\lambda-\AscendingNode)\cos(N-\AscendingNode)\\
&\quad+r\cos\beta\sin(\lambda-\AscendingNode)\sin(N-\AscendingNode)\\[.4em]
y&=r'\sin(\lambda-N)\\
&=r\cos\beta\sin(\lambda-\AscendingNode)\cos(N-\AscendingNode)\\
&\quad-r\cos\beta\cos(\lambda-\AscendingNode)\sin(N-\AscendingNode),
\end{aligned}
\]
Diese Ausdrücke gehen über in
\[
\begin{aligned}
x&=r\cos(N-\AscendingNode)\cos u+r\cos i\sin(N-\AscendingNode)\sin u\\
y&=r\cos i\cos(N-\AscendingNode)\sin u-r\sin(N-\AscendingNode)\cos u.
\end{aligned}
\]
Legt man also den positiven Pol der zu $x$ gehörigen Ebene in den aufsteigenden Knoten selbst, sodass $N=\AscendingNode$ ist, so erhält man die einfachsten Ausdrücke für die Koordinaten $x$, $y$ und $z$
\[
\begin{aligned}
x&=r\cos u\\
y&=r\cos i\sin u\\
z&=r\sin i\sin u.
\end{aligned}
\]
Trifft diese Annahme nicht zu, so nehmen die oben angegebenen Formeln dennoch eine fast ebenso bequeme Form an, wenn man vier Hilfsgrößen $a$, $b$, $A$ und $B$ einführt, die so bestimmt sind, dass gilt\HistoricalNoteEight{Handschriftliche Bemerkung, wozu vgl. Seite 69 Zeile 7:]
\[
\begin{aligned}
-\cos\AscendingNode'&=a\sin A\\
\cos i'\sin\AscendingNode'&=a\cos A\\
-\sin\AscendingNode'&=b\sin B\\
-\cos i'\cos\AscendingNode'&=b\cos B.
\end{aligned}
\]
}
\[
\begin{aligned}
\cos(N-\AscendingNode)&=a\sin A\\
\cos i\sin(N-\AscendingNode)&=a\cos A\\
-\sin(N-\AscendingNode)&=b\sin B\\
\cos i\cos(N-\AscendingNode)&=b\cos B
\end{aligned}
\]
(siehe Art. 14, II). Dann gilt offenbar
\[
\begin{aligned}
x&=ra\sin(u+A)\\
y&=rb\sin(u+B)\\
z&=r\sin i\sin u.
\end{aligned}
\]

\par\medskip
\SourceLeaf{072}\pdfbookmark[2]{54.}{de-article-054}
\begin{center}\textbf{54.}\end{center}
Die in den vorangehenden Artikeln erläuterten Beziehungen der Bewegung zur Ekliptik gelten offenbar ebenso, wenn man die Ekliptik durch eine beliebige andere Ebene ersetzt, sofern die Lage der Bahnebene zu dieser Ebene bekannt ist. Die Ausdrücke Länge und Breite müssen dann entfallen. Damit stellt sich die Aufgabe, \textit{aus der bekannten Lage der Bahnebene und einer weiteren Ebene zur Ekliptik die Lage der Bahnebene zu dieser neuen Ebene abzuleiten.} Es seien $n\AscendingNode$, $\AscendingNode\AscendingNode'$ und $n\AscendingNode'$ Bögen der Großkreise, die von der Ebene der Ekliptik, der Bahnebene und der neuen Ebene auf der Himmelskugel erzeugt werden (Abb. 2). Um die Neigung des zweiten Kreises gegen den dritten und die Lage des aufsteigenden Knotens eindeutig angeben zu können, muss man auf dem dritten Kreis eine der beiden Richtungen als Entsprechung zu der Richtung wählen, die auf der Ekliptik der Reihenfolge der Tierkreiszeichen folgt. In unserer Abbildung sei dies die Richtung von $n$ nach $\AscendingNode'$. Ferner muss man von den beiden Halbkugeln, die der Kreis $n\AscendingNode'$ trennt, die eine als der nördlichen, die andere als der südlichen Halbkugel entsprechend ansehen. Die beiden Halbkugeln sind bereits dadurch unterschieden, dass stets diejenige als nördlich gilt, die rechts liegt, wenn man auf dem Kreis in der Reihenfolge der Tierkreiszeichen fortschreitet\footnote{Dabei ist die \textit{innere} Oberfläche der Kugel gemeint, die unsere Abbildung darstellt.}. In unserer Abbildung sind demnach $\AscendingNode$, $n$ und $\AscendingNode'$ die aufsteigenden Knoten des zweiten Kreises auf dem ersten, des dritten auf dem ersten und des zweiten auf dem dritten. Die Neigungen des zweiten gegen den ersten, des dritten gegen den ersten und des zweiten gegen den dritten sind der Reihe nach $180^0-n\AscendingNode\AscendingNode'$, $\AscendingNode n\AscendingNode'$ und $n\AscendingNode'\AscendingNode$. Unsere Aufgabe hängt somit von der Lösung eines sphärischen Dreiecks ab, dessen übrige Stücke aus einer Seite und den anliegenden Winkeln abzuleiten sind. Die gewöhnlichen Regeln, die in der sphärischen Trigonometrie für diesen Fall angegeben werden, lassen wir als hinreichend bekannt beiseite. Zweckmäßiger ist ein anderes Verfahren, das auf einigen Gleichungen beruht, die man in unseren Lehrbüchern der Trigonometrie vergeblich sucht. Die folgenden Gleichungen werden wir häufig verwenden. Dabei bezeichnen $a$, $b$ und $c$ die Seiten des sphärischen Dreiecks und $A$, $B$ und $C$ die jeweils gegenüberliegenden Winkel.\HistoricalNoteDouble{Handschriftliche Bemerkung:] Haben zwei Dreiecke die beiden Seiten $b$ und $c$ gemeinsam, so gilt
\[
\begin{aligned}
\mathrm{I.}\quad&\frac{\sin\frac{1}{2}(a'-a)}{\sin\frac{1}{2}(A'-A)}=\frac{\sin b\sin\frac{1}{2}(C'+C)}{\cos\frac{1}{2}(B'-B)}=\frac{\sin c\sin\frac{1}{2}(B'+B)}{\cos\frac{1}{2}(C'-C)}\\[.5em]
\mathrm{II.}\quad&-\frac{\sin\frac{1}{2}(a'+a)}{\sin\frac{1}{2}(A'-A)}=\frac{\sin b\cos\frac{1}{2}(C'+C)}{\sin\frac{1}{2}(B'-B)}=\frac{\sin c\cos\frac{1}{2}(B'+B)}{\sin\frac{1}{2}(C'-C)}\\[.5em]
\mathrm{III.}\quad&-\frac{\sin\frac{1}{2}(a'-a)}{\sin\frac{1}{2}(A'+A)}=\frac{\sin b\sin\frac{1}{2}(C'-C)}{\cos\frac{1}{2}(B'+B)}=\frac{\sin c\sin\frac{1}{2}(B'-B)}{\cos\frac{1}{2}(C'+C)}\\[.5em]
\mathrm{IV.}\quad&\frac{\sin\frac{1}{2}(a'+a)}{\sin\frac{1}{2}(A'+A)}=\frac{\sin b\cos\frac{1}{2}(C'-C)}{\sin\frac{1}{2}(B'+B)}=\frac{\sin c\cos\frac{1}{2}(B'-B)}{\sin\frac{1}{2}(C'+C)}\cdot
\end{aligned}
\]
}
\par\Needspace{11\baselineskip}
\SourceLeaf{073}
\[
\mathrm{I.}\quad\frac{\sin\frac{1}{2}(b-c)}{\sin\frac{1}{2}a{,}}=\frac{\sin\frac{1}{2}(B-C)}{\cos\frac{1}{2}A}
\]
\[
\mathrm{II.}\quad\frac{\sin\frac{1}{2}(b+c)}{\sin\frac{1}{2}a}=\frac{\cos\frac{1}{2}(B-C)}{\sin\frac{1}{2}A}
\]
\[
\mathrm{III.}\quad\frac{\cos\frac{1}{2}(b-c)}{\cos\frac{1}{2}a}=\frac{\sin\frac{1}{2}(B+C)}{\cos\frac{1}{2}A}
\]
\[
\mathrm{IV.}\quad\frac{\cos\frac{1}{2}(b+c)}{\cos\frac{1}{2}a}=\frac{\cos\frac{1}{2}(B+C)}{\sin\frac{1}{2}A}\cdot
\]
Den Beweis dieser Aussagen müssen wir hier der Kürze halber übergehen. Ihre Gültigkeit lässt sich jedoch für Dreiecke, deren Seiten und Winkel sämtlich höchstens $180^0$ betragen, von jedem leicht überprüfen. Fasst man das sphärische Dreieck in größtmöglicher Allgemeinheit auf, sodass weder den Seiten noch den Winkeln irgendwelche Grenzen gesetzt sind (was viele bedeutende Vorteile bietet, jedoch einiger Vorbemerkungen bedarf), so kann es Fälle geben, in denen in sämtlichen vorangehenden Gleichungen das Vorzeichen zu wechseln ist. Die ursprünglichen Vorzeichen ergeben sich aber offensichtlich wieder, sobald man einen der Winkel oder eine der Seiten um $360^0$ vergrößert oder verkleinert. Man kann die angegebenen Vorzeichen daher stets unbedenklich beibehalten, gleichviel ob die übrigen Stücke aus einer Seite und den anliegenden Winkeln oder aus einem Winkel und den anliegenden Seiten zu bestimmen sind. Unsere Formeln liefern nämlich immer entweder die gesuchten Werte selbst oder Werte, die um $360^0$ von den wahren abweichen und ihnen somit gleichwertig sind. Eine ausführlichere Erläuterung dieses Gegenstands behalten wir uns für eine andere Gelegenheit vor. Vorerst lässt sich jedoch durch strenge Induktion, das heißt durch vollständige Aufzählung aller Fälle, leicht nachweisen, dass die Regeln, die wir sowohl zur Lösung unserer Aufgabe als auch bei anderen Gelegenheiten auf diese Formeln stützen werden, in allen Fällen allgemein gelten.

\par\medskip
\hypertarget{de-native-073-article055}{}\pdfbookmark[2]{55.}{de-article-055}
\begin{center}\textbf{55.}\end{center}
Wir bezeichnen wie oben die Länge des aufsteigenden Knotens der Bahn auf der Ekliptik mit $\AscendingNode$ und die Neigung mit $i$. Ferner bezeichnen wir die Länge des aufsteigenden Knotens der neuen Ebene auf der Ekliptik mit $n$ und ihre Neigung mit $\varepsilon$. Den Abstand des aufsteigenden Knotens der Bahn auf der neuen Ebene vom aufsteigenden Knoten der neuen Ebene auf der Ekliptik (den Bogen $n\AscendingNode'$ in Abb. 2) bezeichnen wir mit $\AscendingNode'$, die Neigung der Bahn gegen die neue Ebene mit $i'$. Den Bogen von $\AscendingNode$ nach $\AscendingNode'$ in Bewegungsrichtung bezeichnen wir schließlich mit $\Delta$. Unser sphärisches Dreieck hat dann die Seiten $\AscendingNode-n$, $\AscendingNode'$ und $\Delta$ und die gegenüberliegenden Winkel $i'$, $180^0-i$ und $\varepsilon$. Nach den Formeln des vorigen Artikels ergibt sich
\par\Needspace{11\baselineskip}
\SourceLeaf{074}
\[
\sin\tfrac{1}{2}i'\sin\tfrac{1}{2}(\AscendingNode'+\Delta) = \sin\tfrac{1}{2}(\AscendingNode-n)\sin\tfrac{1}{2}(i+\varepsilon)
\]
\[
\sin\tfrac{1}{2}i'\cos\tfrac{1}{2}(\AscendingNode'+\Delta) = \cos\tfrac{1}{2}(\AscendingNode-n)\sin\tfrac{1}{2}(i-\varepsilon)
\]
\[
\cos\tfrac{1}{2}i'\sin\tfrac{1}{2}(\AscendingNode'-\Delta) = \sin\tfrac{1}{2}(\AscendingNode-n)\cos\tfrac{1}{2}(i+\varepsilon)
\]
\[
\cos\tfrac{1}{2}i'\cos\tfrac{1}{2}(\AscendingNode'-\Delta) = \cos\tfrac{1}{2}(\AscendingNode-n)\cos\tfrac{1}{2}(i-\varepsilon).
\]
Die ersten beiden Gleichungen liefern $\frac{1}{2}(\AscendingNode'+\Delta)$ und
$\sin\frac{1}{2}i'$. Die beiden übrigen liefern $\frac{1}{2}(\AscendingNode'-\Delta)$ und $\cos\frac{1}{2}i'$.
Aus $\frac{1}{2}(\AscendingNode'+\Delta)$ und $\frac{1}{2}(\AscendingNode'-\Delta)$ erhält man $\AscendingNode'$ und
$\Delta$. Aus $\sin\frac{1}{2}i'$ oder $\cos\frac{1}{2}i'$ bestimmt man
$i'$ (die Übereinstimmung beider Ergebnisse dient zur Kontrolle der Rechnung). Die Ungewissheit, ob $\frac{1}{2}(\AscendingNode'+\Delta)$ und
$\frac{1}{2}(\AscendingNode'-\Delta)$ zwischen $0$ und $180^0$ oder zwischen $180^0$ und $360^0$ zu wählen sind,
beseitigt man, indem man sie so wählt, dass sowohl $\sin\frac{1}{2}i'$ als auch $\cos\frac{1}{2}i'$ positiv werden,
da $i'$ hier seiner Bedeutung nach unter $180^0$ liegen muss.

\par\medskip
\hypertarget{de-native-074-article056}{}\pdfbookmark[2]{56.}{de-article-056}
\begin{center}\textbf{56.}\end{center}
Es lohnt sich, die vorangehenden Regeln an einem Beispiel zu erläutern. Es sei $\AscendingNode=172^0\,28^{\prime}\,13^{\prime\prime}{,}7$ und $i=34^0\,38^{\prime}\,1^{\prime\prime}{,}1$. Ferner sei die neue Ebene zum Äquator parallel, sodass $n=180^0$ gilt. Für den Winkel $\varepsilon$, also die Schiefe der Ekliptik, setzen wir $=23^0\,27^{\prime}\,55^{\prime\prime}{,}8$. Damit erhalten wir
\begin{center}

\end{center}
\noindent Wir erhalten somit $\frac{1}{2}i'=5^0\,51^{\prime}\,56^{\prime\prime}{,}445$, $i'=11^0\,43^{\prime}\,52^{\prime\prime}{,}89$,\hfil\break $\AscendingNode'=338^0\,30^{\prime}\,50^{\prime\prime}{,}44$, $\Delta=-14^0\,52^{\prime}\,12^{\prime\prime}{,}42$. Der Punkt $n$ auf der Himmelskugel entspricht übrigens offenbar- dem Herbstpunkt. Somit beträgt der Abstand des aufsteigenden Knotens der Bahn auf dem Äquator vom Frühlingspunkt (seine \textit{Rektaszension}) $158^0\,30^{\prime}\,50^{\prime\prime}{,}44$.

\SourceLeaf{075}Zur Veranschaulichung von Art. 53 führen wir dieses Beispiel weiter und entwickeln Formeln für die Koordinaten in Bezug auf drei Ebenen durch die Sonne. Eine davon sei zum Äquator parallel, und die positiven Pole der beiden übrigen Ebenen mögen bei den Rektaszensionen $0^0$ und $90^0$ liegen. Die Abstände von diesen Ebenen seien der Reihe nach $z$, $x$ und $y$. Bezeichnen wir außerdem den Abstand des heliozentrischen Orts auf der Himmelskugel von den Punkten $\AscendingNode$ und $\AscendingNode'$ jeweils mit $u$ und $u'$, so gilt $u'=u-\Delta=u+14^0\,52^{\prime}\,12^{\prime\prime}{,}42$. Den in Art. 53 mit $i$, $N-\AscendingNode$ und $u$ bezeichneten Größen entsprechen hier $i'$, $180^0-\AscendingNode'$ und $u'$. Aus den dort angegebenen Formeln folgt damit
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[18em][l]{$\log a\sin A$\hfill .\,.\,.\,.} & $9{,}968\,7197_n$\\[.3em]
\makebox[18em][l]{$\log a\cos A$\hfill .\,.\,.\,.} & $9{,}554\,6380_n$\\[.3em]
\hline
daraus $A=$ & $248^0\,55^{\prime}\,22^{\prime\prime}{,}97$\\[.3em]
\makebox[18em][l]{$\log a$\hfill .\,.\,.\,.\,.\,.} & $9{,}998\,7923$
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[18em][l]{$\log b\sin B$\hfill .\,.\,.\,.} & $9{,}563\,8058$\\[.3em]
\makebox[18em][l]{$\log b\cos B$\hfill .\,.\,.\,.} & $9{,}959\,5519_n$\\[.3em]
\hline
daraus $B=$ & $158^0\,5^{\prime}\,54^{\prime\prime}{,}97$\\[.3em]
\makebox[18em][l]{$\log b$\hfill .\,.\,.\,.\,.\,.} & $9{,}992\,0848$
\end{tabular}
\end{center}
\noindent Wir erhalten somit
\[
\begin{aligned}
x&=ar\sin(u'+248^0\,55^{\prime}\,22^{\prime\prime}{,}97)\\
&=ar\sin(u+263^0\,47^{\prime}\,35^{\prime\prime}{,}39)\\[.4em]
y&=br\sin(u'+158\quad5\quad54{,}97)\\
&=br\sin(u+172\quad58\quad7{,}39)\\[.4em]
z&=cr\sin u'\\
&=cr\sin(u+14\quad52\quad12{,}42),
\end{aligned}
\]
wobei $\log c=\log\sin i'=9{,}308\,1870$ ist.

Eine andere Lösung der hier behandelten Aufgabe findet sich bei \textsc{von Zach} in der \textit{Monatliche Correspondenz}, Bd. IX, S. 385\HistoricalNoteEight{Mai 1804. Band VI. S. 94.]}.

\par\medskip
\hypertarget{de-native-075-article057}{}\pdfbookmark[2]{57.}{de-article-057}
\begin{center}\textbf{57.}\end{center}
Der Abstand eines Himmelskörpers von einer beliebigen durch die Sonne gehenden Ebene lässt sich also auf die Form $kr\sin(v + K)$ bringen. Dabei bezeichnet $v$ die wahre Anomalie, $k$ ist der Sinus der Neigung der Bahn gegen diese Ebene und $K$ der Abstand des Perihels vom aufsteigenden Knoten der Bahn in dieser Ebene. Soweit man die Lage der Bahnebene, die Lage der Apsidenlinie in ihr und die Lage der Bezugsebene für die Abstände als konstant ansehen kann, sind auch $k$ und $K$ konstant. Häufiger wird man dieses Verfahren jedoch in Fällen anwenden, in denen zumindest die dritte Annahme unzulässig ist, selbst wenn man die Störungen vernachlässigt, die die ersten beiden Annahmen stets in gewissem Maße beeinträchtigen. Dies ist immer dann der Fall, wenn man die Abstände auf den
\SourceLeaf{076}Äquator oder auf eine Ebene bezieht, die den Äquator bei gegebener Rektaszension rechtwinklig schneidet. Die Lage des Äquators ändert sich infolge der Präzession der Äquinoktien und, sofern seine wahre Lage anstelle der mittleren gemeint ist, auch infolge der Nutation. In diesem Fall unterliegen daher auch $k$ und $K$ Änderungen, die freilich langsam sind.
Diese Änderungen lassen sich mit leicht herzuleitenden Differenzialformeln berechnen. Der Kürze halber genügt es hier, die differenziellen Änderungen von $i'$, $\AscendingNode'$,
$\Delta$ anzugeben, soweit sie von den Änderungen von $\AscendingNode - n$
und $\varepsilon$ abhängen.
\[
\mathrm{d}i' = \sin\varepsilon \sin\AscendingNode'\, \mathrm{d}(\AscendingNode - n) - \cos\AscendingNode'\, \mathrm{d}\varepsilon
\]
\[
\mathrm{d}\AscendingNode' = \frac{\sin i \cos\Delta}{\sin i'}\, \mathrm{d}(\AscendingNode - n) + \frac{\sin\AscendingNode'}{\operatorname{tang} i'}\, \mathrm{d}\varepsilon
\]
\[
\mathrm{d}\Delta = \frac{\sin\varepsilon \cos\AscendingNode'}{\sin i'}\, \mathrm{d}(\AscendingNode - n) + \frac{\sin\AscendingNode'}{\sin i'}\, \mathrm{d}\varepsilon.
\]
Geht es im Übrigen nur darum, mehrere Positionen eines Himmelskörpers in Bezug auf solche veränderlichen Ebenen innerhalb eines mäßig langen Zeitraums, etwa eines Jahres, zu berechnen, so ist es meist am bequemsten, die Größen $a$, $A$, $b$, $B$, $c$, $C$ für zwei Epochen direkt zu berechnen, zwischen denen diese Positionen liegen. Aus diesen Werten lassen sich dann ihre Änderungen für die einzelnen vorgegebenen Zeitpunkte durch einfache Interpolation bestimmen.

\par\Needspace{6\baselineskip}\medskip
\hypertarget{de-native-076-article058}{}\pdfbookmark[2]{58.}{de-article-058}
\begin{center}\textbf{58.}\end{center}
Unsere Formeln für die Abstände von gegebenen Ebenen enthalten $v$ und $r$. Wenn man diese Größen erst aus der Zeit bestimmen muss, kann man einen Teil der Rechenschritte noch abkürzen und den Aufwand dadurch merklich verringern. Die Abstände lassen sich nämlich mit einer sehr einfachen Formel unmittelbar aus der exzentrischen Anomalie in der Ellipse oder aus der Hilfsgröße $F$ oder $u$ in der Hyperbel bestimmen. Damit entfällt die Berechnung der wahren Anomalie und des Radiusvektors ganz. Der Ausdruck $kr\sin(v+K)$ wird wie folgt umgeformt.

I. \textit{Für die Ellipse} wird er unter Beibehaltung der Bezeichnungen aus Artikel 8 zu
\[
ak\cos\varphi\cos K\sin E+ak\sin K(\cos E-e).
\]
Bestimmt man also $l$, $L$, $\lambda$ durch die Gleichungen
\[
\begin{aligned}
ak\sin K&=l\sin L\\
ak\cos\varphi\cos K&=l\cos L\\
-eak\sin K&=-el\sin L=\lambda,
\end{aligned}
\]
\SourceLeaf{077}so geht unser Ausdruck in $l\sin(E+L)+\lambda$ über. Dabei sind $l$, $L$, $\lambda$ konstant, soweit man $k$, $K$, $e$ als konstant ansehen kann. Andernfalls gilt für die Berechnung ihrer Änderungen dasselbe wie im vorigen Artikel.

Als Beispiel geben wir die Umformung des in Artikel 56 gefundenen Ausdrucks für $x$ an. Wir setzen die Länge des Perihels $=121^0\,17^{\prime}\,34^{\prime\prime}{,}4$, $\varphi=14^0\,13^{\prime}\,31^{\prime\prime}{,}97$ und $\log a=0{,}442\,3790$. Damit ergibt sich der Abstand des Perihels vom aufsteigenden Knoten in der Ekliptik zu $=308^0\,49^{\prime}\,20^{\prime\prime}{,}7=u-v$. Daraus folgt $K=212^0\,36^{\prime}\,56^{\prime\prime}{,}09$. Somit erhalten wir
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[13em][l]{$\log ak$\hfill .\,.\,.\,.\,.\,.\,.} & $0{,}441\,1713$\\[.3em]
\makebox[13em][l]{$\log\sin K$\hfill .\,.\,.\,.\,.} & $9{,}731\,5887_n$\\[.3em]
\makebox[13em][l]{$\log ak\cos\varphi$\hfill .\,.\,.} & $0{,}427\,6456$\\[.3em]
\makebox[13em][l]{$\log\cos K$\hfill .\,.\,.\,.\,.} & $9{,}925\,4698_n$
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[13em][l]{$\log l\sin L$\hfill .\,.\,.\,.} & $0{,}172\,7600_n$\\[.3em]
\makebox[13em][l]{$\log l\cos L$\hfill .\,.\,.\,.} & $0{,}353\,1154_n$\\[.3em]
\hline
daraus $L=$ & $213^0\,25^{\prime}\,51^{\prime\prime}{,}31$\\[.3em]
\makebox[13em][l]{$\log l$\hfill .\,.\,.\,.\,.\,.\,.\,.} & $0{,}431\,6627$\\[.3em]
\makebox[13em][l]{$\log\lambda$\hfill .\,.\,.\,.\,.\,.\,.\,.} & $9{,}563\,2352$\\[.3em]
$\lambda=$ & $+0{,}365\,7929$
\end{tabular}
\end{center}

II. Für die Hyperbel wird die Formel $kr\sin(v+K)$ nach Artikel 21 zu
\[
\lambda+\mu\operatorname{tang}F+\nu\operatorname{secans}F,
\]
wenn man setzt
\[
ebk\sin K=\lambda,\qquad bk\operatorname{tang}\psi\cos K=\mu,\qquad -bk\sin K=\nu;
\]
Offenbar lässt sich derselbe Ausdruck auch auf die Form $\frac{n\sin(F+N)+\nu}{\cos F}$ bringen. Verwendet man anstelle von $F$ die Hilfsgröße $u$, so geht der Ausdruck $kr\sin(v+K)$ nach Artikel 21 in $\alpha+\beta u+\frac{\gamma}{u}$ über. Dabei werden $\alpha$, $\beta$, $\gamma$ durch die Formeln bestimmt
\[
\begin{aligned}
\alpha&=\lambda=ebk\sin K\\
\beta&=\tfrac{1}{2}(\nu+\mu)=-\tfrac{1}{2}ebk\sin(K-\psi)\\
\gamma&=\tfrac{1}{2}(\nu-\mu)=-\tfrac{1}{2}ebk\sin(K+\psi).
\end{aligned}
\]

III. In der Parabel, wo sich die wahre Anomalie unmittelbar aus der Zeit ergibt, braucht man nur noch den Wert des Radiusvektors einzusetzen. Bezeichnet man also den Abstand im Perihel mit $q$, so wird der Ausdruck $kr\sin(v+K)$ zu $=\frac{qk\sin(v+K)}{\cos\tfrac{1}{2}v^2}\mathord{\cdot}$

\par\medskip
\SourceLeaf{078}\pdfbookmark[2]{59.}{de-article-059}
\begin{center}\textbf{59.}\end{center}
Die Regeln zur Bestimmung der Abstände von Ebenen, die durch die Sonne gehen, lassen sich offenbar auch auf die Abstände der Erde anwenden. Dabei kommen jedoch gewöhnlich nur die einfachsten Fälle vor. Es sei $R$ der Abstand der Erde von der Sonne, $L$ die heliozentrische Länge der Erde (die sich um $180^0$ von der geozentrischen Länge der Sonne unterscheidet) und $X$, $Y$, $Z$ die Abstände der Erde von drei Ebenen, die sich in der Sonne rechtwinklig schneiden. Wir betrachten nun die folgenden Fälle.

I. Ist die Ebene für die Abstände $Z$ die Ekliptik selbst und liegen die Pole der beiden anderen Ebenen, von denen die Erde die Abstände $X$, $Y$ hat, auf den Längen $N$ beziehungsweise $N+90^0$, so gilt
\[
X=R\cos(L-N),\qquad Y=R\sin(L-N),\qquad Z=0.
\]

II. Ist die Ebene für die Abstände $Z$ zum Äquator parallel und betragen die Rektaszensionen der Pole der beiden anderen Ebenen, von denen die Erde die Abstände $X$, $Y$ hat, $0$ beziehungsweise $90^0$, so erhält man, wenn $\varepsilon$ die Schiefe der Ekliptik bezeichnet,
\[
X=R\cos L,\qquad Y=R\cos\varepsilon\sin L,\qquad Z=R\sin\varepsilon\sin L.
\]
Die namhaften Herausgeber der neuesten Sonnentafeln, \textsc{de Zach} und \textsc{de Lambre}, haben begonnen, die Breite der Sonne zu berücksichtigen. Diese Größe entsteht durch die Störungen der übrigen Planeten und des Mondes und kann kaum eine Bogensekunde erreichen. Bezeichnen wir die heliozentrische Breite der Erde, die stets denselben Betrag wie die Breite der Sonne und das entgegengesetzte Vorzeichen hat, mit $B$, so erhalten wir
\[
\begin{array}{@{}l|l@{}}
\text{in Fall I.}&\text{in Fall II.}\\[.4em]
X=R\cos B\cos(L-N)&X=R\cos B\cos L\\[.4em]
Y=R\cos B\sin(L-N)&Y=R\cos B\cos\varepsilon\sin L-R\sin B\sin\varepsilon\\[.4em]
Z=R\sin B&Z=R\cos B\sin\varepsilon\sin L+R\sin B\cos\varepsilon.
\end{array}
\]
Hier kann man $\cos B$ stets unbedenklich durch $1$ ersetzen und den in Teilen des Radius ausgedrückten Winkel $B$ für $\sin B$ einsetzen.

Die so gefundenen Koordinaten beziehen sich auf den \textit{Mittelpunkt} der Erde. Sind $\xi$, $\eta$, $\zeta$ die Abstände eines beliebigen Punktes auf der Erd\textit{oberfläche} von drei Ebenen durch den Erdmittelpunkt, die zu den durch die Sonne gelegten Ebenen parallel sind, so betragen die Abstände dieses Punktes von den \SourceLeaf{079}Ebenen durch die Sonne offenbar $X+\xi$, $Y+\eta$, $Z+\zeta$. Die Werte der Koordinaten $\xi$, $\eta$, $\zeta$ lassen sich in beiden Fällen leicht auf folgende Weise bestimmen. Es sei $\rho$ der Radius der Erdkugel (oder der Sinus der mittleren Horizontalparallaxe der Sonne) und $\lambda$ die Länge des Punktes auf der Himmelskugel, auf den die Gerade vom Erdmittelpunkt zu dem Punkt auf der Oberfläche projiziert wird. Seine Breite sei $\beta$, seine Rektaszension $\alpha$ und seine Deklination $\delta$. Dann gilt
\[
\begin{array}{@{}l|l@{}}
\text{in Fall I.}&\text{in Fall II.}\\[.4em]
\xi=\rho\cos\beta\cos(\lambda-N)&\xi=\rho\cos\delta\cos\alpha\\[.4em]
\eta=\rho\cos\beta\sin(\lambda-N)&\eta=\rho\cos\delta\sin\alpha\\[.4em]
\zeta=\rho\sin\beta&\zeta=\rho\sin\delta.
\end{array}
\]
Dieser Punkt auf der Himmelskugel fällt offenbar mit dem Zenit des Ortes auf der Erdoberfläche zusammen, sofern man die Erde als Kugel betrachtet. Seine Rektaszension stimmt daher mit der Rektaszension der Himmelsmitte, also mit der in Grad umgerechneten Sternzeit, überein und seine Deklination mit der Polhöhe. Wäre es der Mühe wert, die sphäroidische Gestalt der Erde zu berücksichtigen, so müsste man für $\delta$ die \textit{korrigierte} Polhöhe und für $\rho$ den wahren Abstand des Ortes vom Erdmittelpunkt ansetzen. Beide Größen lassen sich nach bekannten Regeln bestimmen. Aus $\alpha$ und $\delta$ ergeben sich die Länge und Breite $\lambda$ und $\beta$ nach den bekannten Regeln, die auch weiter unten angegeben werden. Im Übrigen ist klar, dass $\lambda$ mit der Länge des \textit{Nonagesimus} und $90^0-\beta$ mit dessen Höhe übereinstimmt.

\par\medskip
\hypertarget{de-native-079-article060}{}\pdfbookmark[2]{60.}{de-article-060}
\begin{center}\textbf{60.}\end{center}
Es seien $x$, $y$, $z$ die Abstände des Himmelskörpers von drei Ebenen, die sich in der Sonne rechtwinklig schneiden, und $X$, $Y$, $Z$ die Abstände der Erde (ihres Mittelpunkts oder eines Punktes auf ihrer Oberfläche) von denselben Ebenen. Dann sind $x-X$, $y-Y$, $z-Z$ offenbar die Abstände des Himmelskörpers von drei Ebenen, die parallel zu jenen Ebenen durch die Erde gelegt sind. Diese Abstände stehen zum Abstand des Körpers von der Erde und zu seinem \textit{geozentrischen Ort}\footnote{Im weiteren Sinne. Im eigentlichen Sinne bezieht sich dieser Ausdruck auf den Fall, dass die Gerade vom \textit{Mittelpunkt} der Erde ausgeht.}, also zur Lage der Projektion der Geraden von der Erde zum Körper auf die Himmelskugel, in derselben Beziehung wie $x$, $y$, $z$ zu seinem Abstand von der Sonne und zu seinem heliozentrischen Ort. Es sei $\Delta$ der Abstand des Himmelskörpers von der Erde. Man denke sich auf der \SourceLeaf{080}Himmelskugel ein Lot vom geozentrischen Ort auf den Großkreis gefällt, der der Ebene für die Abstände $z$ entspricht. Es sei $a$ der Abstand des Schnittpunkts vom positiven Pol des Großkreises, der der Ebene für die Abstände $x$ entspricht. Schließlich sei $b$ die Länge des Lots, also der Abstand des geozentrischen Ortes vom Großkreis für die Abstände $z$. Dann ist $b$ die geozentrische Breite beziehungsweise Deklination, je nachdem, ob die Ebene für die Abstände $z$ die Ekliptik oder der Äquator ist. Entsprechend ist $a+N$ die geozentrische Länge beziehungsweise Rektaszension, wenn $N$ im ersten Fall die Länge und im zweiten die Rektaszension des Pols der Ebene für die Abstände $x$ bezeichnet. Somit gilt
\[
\begin{aligned}
x-X&=\Delta\cos b\cos a\\
y-Y&=\Delta\cos b\sin a\\
z-Z&=\Delta\sin b.
\end{aligned}
\]
Die ersten beiden Gleichungen liefern $a$ und $\Delta\cos b$. Die letztere Größe (die positiv anzusetzen ist) liefert zusammen mit der dritten Gleichung $b$ und $\Delta$.

\par\Needspace{6\baselineskip}\medskip
\hypertarget{de-native-080-article061}{}\pdfbookmark[2]{61.}{de-article-061}
\begin{center}\textbf{61.}\end{center}
Wir haben ein sehr einfaches Verfahren angegeben, mit dem sich der geozentrische Ort eines Himmelskörpers in Bezug auf die Ekliptik oder den Äquator bestimmen lässt, sowohl mit als auch ohne Berücksichtigung der Parallaxe und ebenso mit oder ohne Berücksichtigung der Nutation. Was die Nutation betrifft, so besteht der ganze Unterschied darin, ob wir die mittlere oder die wahre Lage des Äquators zugrunde legen. Im ersten Fall zählen wir die Längen daher vom mittleren Äquinoktium an, im zweiten vom wahren. Ebenso ist im ersten Fall die mittlere Schiefe der Ekliptik zu verwenden, im zweiten die wahre. Im Übrigen ist klar, dass umso mehr vorbereitende Rechenschritte nötig sind, je mehr Abkürzungen man bei der Berechnung der Koordinaten einführt. Der Vorteil des oben erläuterten Verfahrens, die Koordinaten unmittelbar aus der exzentrischen Anomalie abzuleiten, zeigt sich daher vor allem dann, wenn viele geozentrische Örter zu bestimmen sind. Ist dagegen nur ein einziger Ort oder sind nur sehr wenige Örter zu berechnen, so lohnt sich der Aufwand zur Berechnung so vieler Hilfsgrößen keineswegs. In einem solchen Fall behält man besser das übliche Verfahren bei, das aus der exzentrischen Anomalie die wahre Anomalie und den Radiusvektor ableitet. Daraus erhält man den heliozentrischen Ort in Bezug auf die Ekliptik, daraus die geozentrische Länge \SourceLeaf{081}und Breite und daraus schließlich Rektaszension und Deklination. Der Vollständigkeit halber erläutern wir auch die letzten beiden Schritte noch kurz.

\par\Needspace{6\baselineskip}\medskip
\hypertarget{de-native-081-article062}{}\pdfbookmark[2]{62.}{de-article-062}
\begin{center}\textbf{62.}\end{center}
Die heliozentrische Länge des Himmelskörpers sei $\lambda$ und seine Breite $\beta$, seine geozentrische Länge $l$ und seine Breite $b$, sein Abstand von der Sonne $r$ und von der Erde $\Delta$. Die heliozentrische Länge der Erde sei schließlich $L$, ihre Breite $B$ und ihr Abstand von der Sonne $R$. Da wir $B=0$ nicht voraussetzen, gelten unsere Formeln auch, wenn man die heliozentrischen Orte und den geozentrischen Ort auf eine beliebige andere Ebene als die Ekliptik bezieht. Man muss lediglich die Bezeichnungen Länge und Breite weglassen. Außerdem lässt sich die Parallaxe sofort berücksichtigen. Dazu genügt es, den heliozentrischen Ort der Erde unmittelbar auf einen Punkt ihrer Oberfläche anstelle ihres Mittelpunkts zu beziehen. Wir setzen ferner $r\cos\beta=r'$, $\Delta\cos b=\Delta'$, $R\cos B=R'$. Bezieht man nun die Orte des Himmelskörpers und der Erde im Raum auf drei Ebenen, von denen die erste die Ekliptik ist und die zweite und dritte ihre Pole auf den Längen $N$ und $N+90^0$ haben, so ergeben sich unmittelbar die folgenden Gleichungen
\[
\begin{gathered}
r'\cos(\lambda-N)-R'\cos(L-N)=\Delta'\cos(l-N)\\
r'\sin(\lambda-N)-R'\sin(L-N)=\Delta'\sin(l-N)\\
r'\operatorname{tang}\beta-R'\operatorname{tang}B=\Delta'\operatorname{tang}b,
\end{gathered}
\]
wobei der Winkel $N$ völlig beliebig ist. Die erste und zweite Gleichung liefern sofort $l-N$ und $\Delta'$. Aus diesen Größen ergibt sich mit der dritten Gleichung $b$, und aus $b$ und $\Delta'$ erhält man $\Delta$. Um die Rechnung möglichst bequem zu gestalten, wählen wir den beliebigen Winkel $N$ auf die folgenden drei Arten.

I. Mit $N=L$ setzen wir $\frac{r'}{R'}\sin(\lambda-L)=P$ und $\frac{r'}{R'}\cos(\lambda-L)-1=Q$. Dann findet man $l-L$, $\frac{\Delta'}{R'}$ und $b$ mit den Formeln
\[
\begin{gathered}
\operatorname{tang}(l-L)=\frac{P}{Q}\\[.5em]
\frac{\Delta'}{R'}=\frac{P}{\sin(l-L)}=\frac{Q}{\cos(l-L)}\\[.5em]
\operatorname{tang}b=\frac{\frac{r'}{R'}\operatorname{tang}\beta-\operatorname{tang}B}{\frac{\Delta'}{R'}}\mathord{\cdot}
\end{gathered}
\]

\SourceLeaf{082}II. Mit $N=\lambda$ setzen wir $\frac{R'}{r'}\sin(\lambda-L)=P$ und $1-\frac{R'}{r'}\cos(\lambda-L)=Q$. Dann gilt
\[
\begin{gathered}
\operatorname{tang}(l-\lambda)=\frac{P}{Q}\\[.5em]
\frac{\Delta'}{r'}=\frac{P}{\sin(l-\lambda)}=\frac{Q}{\cos(l-\lambda)}\\[.5em]
\operatorname{tang}b=\frac{\operatorname{tang}\beta-\frac{R'}{r'}\operatorname{tang}B}{\frac{\Delta'}{r'}}\mathord{\cdot}
\end{gathered}
\]

III. Mit $N=\frac12(\lambda+L)$ findet man $l$ und $\Delta'$ mit den Gleichungen
\[
\begin{gathered}
\operatorname{tang}\{l-\tfrac12(\lambda+L)\}=\frac{r'+R'}{r'-R'}\operatorname{tang}\tfrac12(\lambda-L)\\[.5em]
\Delta'=\frac{(r'+R')\sin\frac12(\lambda-L)}{\sin(l-\frac12(\lambda+L))}=\frac{(r'-R')\cos\frac12(\lambda-L)}{\cos(l-\frac12(\lambda+L))}
\end{gathered}
\]
und anschließend $b$ mit der oben angegebenen Gleichung. Der Logarithmus des Bruchs $\frac{r'+R'}{r'-R'}$ lässt sich bequem berechnen, wenn man $\frac{R'}{r'}=\operatorname{tang}\zeta$ setzt. Daraus folgt $\frac{r'+R'}{r'-R'}=\operatorname{tang}(45^0+\zeta)$. Auf diese Weise ist Verfahren III zur Bestimmung von $l$ etwas kürzer als I und II. Für die übrigen Rechenschritte halten wir jedoch I und II für zweckmäßiger als III.

\par\Needspace{6\baselineskip}\medskip
\hypertarget{de-native-082-article063}{}\pdfbookmark[2]{63.}{de-article-063}
\begin{center}\textbf{63.}\end{center}
Als Beispiel führen wir die Rechnung aus Artikel 51 über den heliozentrischen Ort hinaus fort. Die diesem Ort entsprechende heliozentrische Länge der Erde sei $24^0\,19^{\prime}\,49^{\prime\prime}{,}05=L$, und es sei $\log R=9{,}998\,0979$. Die Breite $B$ setzen wir $=0$. Damit erhalten wir $\lambda-L=-17^0\,24^{\prime}\,20^{\prime\prime}{,}07$, $\log R'=\log R$, und damit nach Methode II
\begin{center}

\end{center}
\SourceLeaf{083}\noindent Nach Methode III ergibt sich aus $\log\operatorname{tang}\zeta=9{,}672\,9813$ der Wert $\zeta=25^0\,13^{\prime}\,6^{\prime\prime}{,}31$ und somit
\begin{center}
%
\right\}
\quad\text{daraus }l=352^0\,34^{\prime}\,22^{\prime\prime}{,}225
\]

\par\Needspace{6\baselineskip}\medskip
\hypertarget{de-native-083-article064}{}\pdfbookmark[2]{64.}{de-article-064}
\begin{center}\textbf{64.}\end{center}
Zu der Aufgabe aus Artikel 62 fügen wir noch die folgenden Bemerkungen hinzu.

I. Setzt man in der dort angegebenen zweiten Gleichung $N=\lambda$, $N=L$, $N=l$, so erhält man $R'\sin(\lambda-L)=\Delta'\sin(l-\lambda)$, $r'\sin(\lambda-L)=\Delta'\sin(l-L)$, $r'\sin(l-\lambda)=R'\sin(l-L)$. Die erste oder die zweite Gleichung eignet sich zur Kontrolle der Rechnung, wenn man Methode I oder II aus Artikel 62 verwendet hat. In unserem Beispiel erhält man damit
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[13em][l]{$\log\sin(\lambda-L)$\hfill .\,.\,.} & $9{,}475\,8653_n$\\[.3em]
\makebox[13em][l]{$\log\frac{\Delta'}{r'}$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.} & $9{,}754\,6117$\\[.3em]
\hline
& $9{,}721\,2536_n$\\[.3em]
\makebox[13em][l]{$\log\sin(l-L)$\hfill .\,.\,.} & $9{,}721\,2536_n$
\end{tabular}
\end{center}
\begin{center}
$l-L=-31^0\,45^{\prime}\,26^{\prime\prime}{,}82$
\end{center}

II. Die Sonne und die beiden Punkte in der Ebene der Ekliptik, auf die der Ort des Himmelskörpers und der Ort der Erde projiziert werden, bilden ein ebenes Dreieck mit den Seiten $\Delta'$, $R'$, $r'$ und den gegenüberliegenden Winkeln entweder $\lambda-L$, $l-\lambda$, $180^0-l+L$ oder $L-\lambda$, $\lambda-l$, $180^0-L+l$. Daraus folgen unmittelbar die in I angegebenen Beziehungen.

III. Die Sonne, der wahre Ort des Himmelskörpers im Raum und der wahre Ort der Erde bilden ein weiteres Dreieck mit den Seiten $\Delta$, $R$, $r$. Bezeichnen wir die jeweils gegenüberliegenden Winkel mit $S$, $T$, $180^0-S-T$, so gilt $\frac{\sin S}{\Delta}=\frac{\sin T}{R}=\frac{\sin(S+T)}{r}\cdot$ Die Ebene dieses Dreiecks ergibt auf der Himmelskugel einen Großkreis. Auf ihm liegen der heliozentrische Ort der Erde, der heliozentrische Ort des Himmelskörpers und dessen geozentrischer Ort so, dass der Abstand des zweiten vom ersten, der des dritten vom zweiten und der des dritten vom ersten, in derselben Richtung gezählt, jeweils $S$, $T$, $S+T$ betragen.

\SourceLeaf{084}IV. Die folgenden Differenzialgleichungen lassen sich aus den bekannten differenziellen Änderungen der Stücke eines ebenen Dreiecks oder ebenso leicht aus den Formeln von Artikel 62 herleiten.
\[
\mathrm{d}l=\frac{r'\cos(\lambda-l)}{\Delta'}\,\mathrm{d}\lambda+\frac{\sin(\lambda-l)}{\Delta'}\,\mathrm{d}r'
\]
\[
\mathrm{d}\Delta'=-r'\sin(\lambda-l)\,\mathrm{d}\lambda+\cos(\lambda-l)\,\mathrm{d}r'
\]
\[
\begin{aligned}
\mathrm{d}b={}&\frac{r'\cos b\sin b\sin(\lambda-l)}{\Delta'}\,\mathrm{d}\lambda
+\frac{r'\cos b^2}{\Delta'\cos\beta^2}\,\mathrm{d}\beta\\
&+\frac{\cos b^2}{\Delta'}(\operatorname{tang}\beta-\cos(\lambda-l)\operatorname{tang}b)\,\mathrm{d}r',
\end{aligned}
\]
\noindent Werden die Winkeländerungen in Bogensekunden ausgedrückt, so sind hier die Terme, die $\mathrm{d}r'$, $\mathrm{d}\Delta'$ enthalten, mit $206265^{\prime\prime}$ zu multiplizieren oder die übrigen durch $206265^{\prime\prime}$ zu teilen.

V. Die umgekehrte Aufgabe, den heliozentrischen Ort aus dem geozentrischen zu bestimmen, ist der oben behandelten ganz analog. Es wäre daher überflüssig, länger bei ihr zu verweilen. Sämtliche Formeln aus Artikel 62 gelten auch für diese Aufgabe, wenn man alle auf den heliozentrischen Ort des Himmelskörpers bezogenen Größen mit den entsprechenden Größen für den geozentrischen Ort vertauscht und für $L$, $B$ entsprechend $L+180^0$, $-B$ einsetzt. Gleichbedeutend damit ist es, den geozentrischen Ort der Sonne anstelle des heliozentrischen Ortes der Erde zu nehmen.

\par\Needspace{6\baselineskip}\medskip
\hypertarget{de-native-084-article065}{}\pdfbookmark[2]{65.}{de-article-065}
\begin{center}\textbf{65.}\end{center}
Sind aus gegebenen Elementen nur sehr wenige geozentrische Orte zu bestimmen, so lohnt es sich kaum, alle oben angegebenen Kunstgriffe anzuwenden, mit denen man von der exzentrischen Anomalie unmittelbar zur geozentrischen Länge und Breite oder sogar zur Rektaszension und Deklination übergehen kann. Die so erzielte Ersparnis würde durch die Vielzahl der zuvor zu berechnenden Hilfsgrößen aufgezehrt. Verbindet man aber die Reduktion auf die Ekliptik mit der Berechnung der geozentrischen Länge und Breite, so ergibt sich stets eine beachtliche Ersparnis. Wählt man nämlich die Ekliptik selbst als Ebene für die Koordinate $z$ und legt die Pole der Ebenen für die Koordinaten $x$, $y$ auf die Längen $\AscendingNode$, $90^0+\AscendingNode$, so lassen sich die Koordinaten sehr leicht ohne jede Hilfsgröße bestimmen. Man erhält
\SourceLeaf{085}
\[

\]
\noindent Ist $B=0$, so gilt $R'=R$, $Z=0$. Nach diesen Formeln wird unser Beispiel mit den folgenden Zahlen durchgerechnet. Ausgangspunkt ist $L-\AscendingNode=213^0\,12^{\prime}\,0^{\prime\prime}{,}32$
\begin{center}
%
\end{center}
\noindent Daraus ergibt sich
\begin{center}
%
\end{center}

\par\Needspace{6\baselineskip}\medskip
\hypertarget{de-native-085-article066}{}\pdfbookmark[2]{66.}{de-article-066}
\begin{center}\textbf{66.}\end{center}
Aus der Länge und Breite eines beliebigen Punktes auf der Himmelskugel erhält man seine Rektaszension und Deklination, indem man das sphärische Dreieck löst, das dieser Punkt mit den Nordpolen der Ekliptik und des Äquators bildet. Es seien $\varepsilon$ die Schiefe der Ekliptik, $l$ die Länge, $b$ die Breite, $\alpha$ die Rektaszension und $\delta$ die Deklination. Die Seiten des Dreiecks sind dann $\varepsilon$, $90^0-b$, $90^0-\delta$. Als Winkel gegenüber der zweiten und dritten Seite darf man $90^0+\alpha$, $90^0-l$ nehmen (sofern man den Begriff des sphärischen Dreiecks in seiner ganzen Allgemeinheit auffasst). Den dritten Winkel, der gegenüber der Seite $\varepsilon$ liegt, setzen wir $=90^0-E$. Nach den Formeln aus Artikel 54 erhalten wir somit
\SourceLeaf{086}
\[
\begin{aligned}
\sin(45^0-\tfrac12\delta)\sin\tfrac12(E+\alpha)&=\sin(45^0+\tfrac12 l)\sin(45^0-\tfrac12(\varepsilon+b))\\[.5em]
\sin(45^0-\tfrac12\delta)\cos\tfrac12(E+\alpha)&=\cos(45^0+\tfrac12 l)\cos(45^0-\tfrac12(\varepsilon-b))\\[.5em]
\cos(45^0-\tfrac12\delta)\sin\tfrac12(E-\alpha)&=\cos(45^0+\tfrac12 l)\sin(45^0-\tfrac12(\varepsilon-b))\\[.5em]
\cos(45^0-\tfrac12\delta)\cos\tfrac12(E-\alpha)&=\sin(45^0+\tfrac12 l)\cos(45^0-\tfrac12(\varepsilon+b)).
\end{aligned}
\]
\noindent Die ersten beiden Gleichungen liefern $\tfrac12(E+\alpha)$ und $\sin(45^0-\tfrac12\delta)$. Die letzten beiden liefern $\tfrac12(E-\alpha)$ und $\cos(45^0-\tfrac12\delta)$. Aus $\tfrac12(E+\alpha)$ und $\tfrac12(E-\alpha)$ erhält man $\alpha$ und zugleich $E$. Aus $\sin(45^0-\tfrac12\delta)$ oder $\cos(45^0-\tfrac12\delta)$ bestimmt man $45^0-\tfrac12\delta$ und daraus $\delta$. Die Übereinstimmung beider Ergebnisse dient zur Kontrolle der Rechnung. Die Bestimmung der Winkel $\tfrac12(E+\alpha)$, $\tfrac12(E-\alpha)$ aus ihren Tangenten ist eindeutig, da sowohl der Sinus als auch der Kosinus des Winkels $45^0-\tfrac12\delta$ positiv ausfallen müssen.

Die differenziellen Änderungen der Größen $\alpha$, $\delta$ ergeben sich nach bekannten Grundsätzen aus den Änderungen von $l$, $b$ wie folgt.
\[
\begin{aligned}
\mathrm{d}\alpha&=\frac{\sin E\cos b}{\cos\delta}\,\mathrm{d}l-\frac{\cos E}{\cos\delta}\,\mathrm{d}b\\[.6em]
\mathrm{d}\delta&=\cos E\cos b\,\mathrm{d}l+\sin E\,\mathrm{d}b.
\end{aligned}
\]

\par\medskip
\hypertarget{de-native-086-article067}{}\pdfbookmark[2]{67.}{de-article-067}
\begin{center}\textbf{67.}\end{center}
Ein anderes Verfahren zur Lösung der Aufgabe des vorigen Artikels ergibt sich aus den Gleichungen\HistoricalNoteEight{Handschriftliche Bemerkung:]
\[
\begin{aligned}
\sin\alpha\cos\delta&=-\sin\varepsilon\sin b+\cos\varepsilon\cos b\sin l\\[.35em]
\cos\alpha\cos\delta&=\cos b\cos l\\[.35em]
\sin\delta&=\cos\varepsilon\sin b+\sin\varepsilon\cos b\sin l.
\end{aligned}
\]
}
\[
\begin{aligned}
\cos\varepsilon\sin l&=\sin\varepsilon\operatorname{tang}b+\cos l\operatorname{tang}\alpha\\[.4em]
\sin\delta&=\cos\varepsilon\sin b+\sin\varepsilon\cos b\sin l\\[.4em]
\cos b\cos l&=\cos\alpha\cos\delta
\end{aligned}
\]
Man bestimme den Hilfswinkel $\theta$ aus der Gleichung
\[
\operatorname{tang}\theta=\frac{\operatorname{tang}b}{\sin l},
\]
dann gilt
\[
\begin{aligned}
\operatorname{tang}\alpha&=\frac{\cos(\varepsilon+\theta)\operatorname{tang}l}{\cos\theta}\\[.6em]
\operatorname{tang}\delta&=\sin\alpha\operatorname{tang}(\varepsilon+\theta),
\end{aligned}
\]
\SourceLeaf{087}Zur Kontrolle der Rechnung kann man diesen Gleichungen hinzufügen
\[
\cos\delta=\frac{\cos b\cos l}{\cos\alpha}\quad\text{oder}\quad
\cos\delta=\frac{\cos(\varepsilon+\theta)\cos b\sin l}{\cos\theta\sin\alpha}\cdot
\]
Die Mehrdeutigkeit bei der Bestimmung von $\alpha$ aus der zweiten Gleichung wird dadurch aufgehoben, dass $\cos\alpha$ und $\cos l$ dasselbe Vorzeichen haben müssen.

Dieses Verfahren ist weniger bequem, wenn außer $\alpha$ und $\delta$ auch $E$ gesucht ist. Die bequemste Formel zur Bestimmung dieses Winkels lautet dann $\cos E=\frac{\sin\varepsilon\cos\alpha}{\cos b}=\frac{\sin\varepsilon\cos l}{\cos\delta}\cdot$ Mit dieser Formel lässt sich $E$ aber nicht genau berechnen, wenn $\pm\cos E$ nur wenig von der Einheit abweicht. Außerdem bleibt offen, ob $E$ zwischen $0$ und $180^0$ oder zwischen $180^0$ und $360^0$ anzusetzen ist. Der erste Nachteil fällt selten ins Gewicht, zumal zur Berechnung der Differenzialquotienten keine höchste Genauigkeit im Wert von $E$ erforderlich ist. Die Mehrdeutigkeit lässt sich jedoch mithilfe der Gleichung $\cos b\cos\delta\sin E=\cos\varepsilon-\sin b\sin\delta$ leicht beheben. Sie zeigt, dass $E$ zwischen $0$ und $180^0$ oder zwischen $180^0$ und $360^0$ anzusetzen ist, je nachdem, ob $\cos\varepsilon$ größer oder kleiner als $\sin b\sin\delta$ ist. Offenbar ist diese Prüfung nicht einmal nötig, wenn einer der Winkel $b$, $\delta$ die Grenze $66^0\,32'$ nicht überschreitet. Dann ist nämlich $\sin E$ stets positiv. Übrigens kann dieselbe Gleichung im oben erwähnten Fall auch zur genaueren Bestimmung von $E$ verwendet werden, wenn sich die Mühe zu lohnen scheint.

\par\Needspace{6\baselineskip}\medskip
\hypertarget{de-native-087-article068}{}\pdfbookmark[2]{68.}{de-article-068}
\begin{center}\textbf{68.}\end{center}
Die Lösung der umgekehrten Aufgabe, nämlich der Bestimmung von Länge und Breite aus Rektaszension und Deklination, beruht auf demselben sphärischen Dreieck. Die oben angegebenen Formeln lassen sich daher für diesen Zweck verwenden, indem man lediglich $b$ mit $\delta$ und $l$ mit $-\alpha$ vertauscht. Da diese Formeln häufig gebraucht werden, lohnt es sich, sie auch hier anzugeben.

Nach dem Verfahren aus Artikel 66 gilt
\[
\begin{aligned}
\sin(45^0-\tfrac12 b)\sin\tfrac12(E-l)&=\cos(45^0+\tfrac12\alpha)\sin(45^0-\tfrac12(\varepsilon+\delta))\\[.5em]
\sin(45^0-\tfrac12 b)\cos\tfrac12(E-l)&=\sin(45^0+\tfrac12\alpha)\cos(45^0-\tfrac12(\varepsilon-\delta))\\[.5em]
\cos(45^0-\tfrac12 b)\sin\tfrac12(E+l)&=\sin(45^0+\tfrac12\alpha)\sin(45^0-\tfrac12(\varepsilon-\delta))\\[.5em]
\cos(45^0-\tfrac12 b)\cos\tfrac12(E+l)&=\cos(45^0+\tfrac12\alpha)\cos(45^0-\tfrac12(\varepsilon+\delta)).
\end{aligned}
\]

Nach dem anderen Verfahren aus Artikel 67 bestimmen wir den \SourceLeaf{088}Hilfswinkel $\zeta$ aus der Gleichung
\[
\operatorname{tang}\zeta=\frac{\operatorname{tang}\delta}{\sin\alpha},
\]
\noindent und erhalten
\[
\begin{aligned}
\operatorname{tang}l&=\frac{\cos(\zeta-\varepsilon)\operatorname{tang}\alpha}{\cos\zeta}\\[.5em]
\operatorname{tang}b&=\sin l\operatorname{tang}(\zeta-\varepsilon).
\end{aligned}
\]
\noindent Zur Kontrolle der Rechnung kann man hinzufügen
\[
\cos b=\frac{\cos\delta\cos\alpha}{\cos l}=\frac{\cos(\zeta-\varepsilon)\cos\delta\sin\alpha}{\cos\zeta\sin l}\cdot
\]
\noindent Zur Bestimmung von $E$ dienen wie im vorigen Artikel die Gleichungen
\[
\begin{aligned}
\cos E&=\frac{\sin\varepsilon\cos\alpha}{\cos b}=\frac{\sin\varepsilon\cos l}{\cos\delta}\\[.5em]
\cos b\cos\delta\sin E&=\cos\varepsilon-\sin b\sin\delta.
\end{aligned}
\]

Die differenziellen Änderungen von $l$, $b$ ergeben sich aus den folgenden Formeln.
\[
\begin{aligned}
\mathrm{d}l&=\frac{\sin E\cos\delta}{\cos b}\,\mathrm{d}\alpha+\frac{\cos E}{\cos b}\,\mathrm{d}\delta\\[.5em]
\mathrm{d}b&=-\cos E\cos\delta\,\mathrm{d}\alpha+\sin E\,\mathrm{d}\delta.
\end{aligned}
\]

\par\Needspace{6\baselineskip}\medskip
\hypertarget{de-native-088-article069}{}\pdfbookmark[2]{69.}{de-article-069}
\begin{center}\textbf{69.}\end{center}
Als Beispiel berechnen wir die Länge und Breite aus der Rektaszension $355^0\,43'\,45''{,}30=\alpha$, der Deklination $-8^0\,47'\,25''=\delta$ und der Schiefe der Ekliptik $23^0\,27'\,59''{,}26=\varepsilon$. Es gilt also $45^0+\tfrac12\alpha=222^0\,51'\,52''{,}65$, $45^0-\tfrac12(\varepsilon+\delta)=37^0\,39'\,42''{,}87$, $45^0-\tfrac12(\varepsilon-\delta)=28^0\,52'\,17''{,}87$. Daraus ergibt sich weiter
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[21em][l]{$\log\cos(45^0+\tfrac12\alpha)$\hfill .\,.\,.\,.\,.\,.\,.} & $9{,}865\,0820_n$\\[.3em]
\makebox[21em][l]{$\log\sin(45^0-\tfrac12(\varepsilon+\delta))$\hfill .\,.\,.} & $9{,}786\,0418$\\[.3em]
\makebox[21em][l]{$\log\cos(45^0-\tfrac12(\varepsilon+\delta))$\hfill .\,.\,.} & $9{,}898\,5222$\\[.3em]
\makebox[21em][l]{$\log\sin(45^0+\tfrac12\alpha)$\hfill .\,.\,.\,.\,.\,.\,.} & $9{,}832\,6803_n$\\[.3em]
\makebox[21em][l]{$\log\sin(45^0-\tfrac12(\varepsilon-\delta))$\hfill .\,.\,.} & $9{,}683\,8112$\\[.3em]
\makebox[21em][l]{$\log\cos(45^0-\tfrac12(\varepsilon-\delta))$\hfill .\,.\,.} & $9{,}942\,3572$\\[.3em]
\hline
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[24em][l]{$\log\sin(45^0-\tfrac12 b)\sin\tfrac12(E-l)$\hfill .\,.\,.} & $9{,}651\,1238_n$\\[.3em]
\makebox[24em][l]{$\log\sin(45^0-\tfrac12 b)\cos\tfrac12(E-l)$\hfill .\,.\,.} & $9{,}775\,0375_n$\\[.3em]
\end{tabular}
\end{center}
\noindent woraus sich $\tfrac12(E-l)=216^0\,56'\,5''{,}39$ und $\log\sin(45^0-\tfrac12 b)=9{,}872\,3171$ ergeben.
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[24em][l]{$\log\cos(45^0-\tfrac12 b)\sin\tfrac12(E+l)$\hfill .\,.\,.} & $9{,}516\,4915_n$\\[.3em]
\makebox[24em][l]{$\log\cos(45^0-\tfrac12 b)\cos\tfrac12(E+l)$\hfill .\,.\,.} & $9{,}763\,6042_n$\\[.3em]
\end{tabular}
\end{center}
\noindent woraus sich $\tfrac12(E+l)=\grave{2}09^0\,30'\,49''{,}94$ und $\log\cos(45^0-\tfrac12 b)=9{,}823\,9669$ ergeben.

\SourceLeaf{089}Somit ergibt sich $E=426^0\,26'\,55''{,}33$, $l=-7^0\,25'\,15''{,}45$, was auf dasselbe hinausläuft wie $E=66^0\,26'\,55''{,}33$, $l=352^0\,34'\,44''{,}55$. Für den Winkel $45^0-\tfrac12 b$ erhält man aus dem Logarithmus des Sinus $48^0\,10'\,58''{,}11$, aus dem Logarithmus des Kosinus $48^0\,10'\,58''{,}17$ und aus dem Tangens, dessen Logarithmus die Differenz der beiden anderen Logarithmen ist, $48^0\,10'\,58''{,}14$. Daraus folgt $b=-6^0\,21'\,56''{,}28$.

Nach dem anderen Verfahren verläuft die Rechnung wie folgt.
\begin{center}

\end{center}
\noindent Zur Bestimmung des Winkels $E$ haben wir zwei Rechenwege.
\begin{center}
%
\end{center}
\noindent woraus sich $E=66^0\,26'\,55''{,}35$ ergibt.

\par\Needspace{6\baselineskip}\medskip
\hypertarget{de-native-089-article070}{}\pdfbookmark[2]{70.}{de-article-070}
\begin{center}\textbf{70.}\end{center}
Damit hier alles für die Berechnung geozentrischer Orte Erforderliche behandelt wird, ist noch einiges über die \emph{Parallaxe} und die \emph{Aberration} hinzuzufügen. Wir haben oben bereits ein Verfahren beschrieben, nach dem sich der mit Parallaxe behaftete Ort, das heißt der auf einen beliebigen Punkt der Erdoberfläche bezogene Ort, unmittelbar und sehr leicht bestimmen lässt. Da man aber bei dem in Artikel 62 und den folgenden Artikeln angegebenen üblichen Verfahren den geozentrischen Ort gewöhnlich auf den Erdmittelpunkt bezieht, wobei er als frei von Parallaxe bezeichnet wird, müssen wir ein besonderes Verfahren zur Bestimmung der Parallaxe angeben. Sie ist der Unterschied zwischen beiden Orten.

\SourceLeaf{090}Die geozentrische Länge und Breite eines Himmelskörpers seien in Bezug auf den Erdmittelpunkt $\lambda$, $\beta$ und in Bezug auf einen beliebigen Punkt der Erdoberfläche $l$, $b$. Der Abstand des Körpers vom Erdmittelpunkt sei $r$, der vom Punkt auf der Oberfläche $\Delta$. Dem Zenit dieses Punktes entspreche schließlich auf der Himmelskugel die Länge $L$ und die Breite $B$, und der Erdradius werde mit $R$ bezeichnet. Offenbar gelten sämtliche Gleichungen aus Artikel 62 auch hier. Sie lassen sich jedoch erheblich vereinfachen, da $R$ hier eine gegenüber $r$ und $\Delta$ beinahe verschwindende Größe bezeichnet. Im Übrigen gelten dieselben Gleichungen offenbar auch, wenn $\lambda$, $l$, $L$ anstelle der Längen Rektaszensionen und $\beta$, $b$, $B$ anstelle der Breiten Deklinationen bezeichnen. In diesem Fall sind $l-\lambda$, $b-\beta$ die Parallaxen in Rektaszension und Deklination, im vorherigen Fall die Parallaxen in Länge und Breite. Behandelt man nun $R$ als Größe erster Ordnung, so sind $l-\lambda$, $b-\beta$, $\Delta-r$ von derselben Ordnung. Vernachlässigt man höhere Ordnungen, so erhält man aus den Formeln in Artikel 62 leicht die folgenden Gleichungen.
\[
\begin{aligned}
\mathrm{I.}\quad l-\lambda&=\frac{R\cos B\sin(\lambda-L)}{r\cos\beta}\\[.5em]
\mathrm{II.}\quad b-\beta&=\frac{R\cos B\cos\beta}{r}\{\operatorname{tang}\beta\cos(\lambda-L)-\operatorname{tang}B\}\\[.5em]
\mathrm{III.}\quad \Delta-r&=-R\cos B\sin\beta\{\operatorname{cotang}\beta\cos(\lambda-L)+\operatorname{tang}B\}.
\end{aligned}
\]
\noindent Wählt man den Hilfswinkel $\theta$ so, dass $\operatorname{tang}\theta=\dfrac{\operatorname{tang}B}{\cos(\lambda-L)}$ gilt, so nehmen die Gleichungen II und III die folgende Form an.
\[
\begin{aligned}
\mathrm{II.}\quad b-\beta&=\frac{R\cos B\cos(\lambda-L)\sin(\beta-\theta)}{r\cos\theta}=\frac{R\sin B\sin(\beta-\theta)}{r\sin\theta}\\[.5em]
\mathrm{III.}\quad \Delta-r&=-\frac{R\cos B\cos(\lambda-L)\cos(\beta-\theta)}{\cos\theta}=-\frac{R\sin B\cos(\beta-\theta)}{\sin\theta}\,\cdot
\end{aligned}
\]
\noindent Um in I und II $l-\lambda$ und $b-\beta$ in Bogensekunden zu erhalten, muss man für $R$ offenbar die in Bogensekunden ausgedrückte mittlere Sonnenparallaxe einsetzen. In III ist für $R$ dieselbe Parallaxe, geteilt durch $206265''$, einzusetzen. Ist schließlich bei der umgekehrten Aufgabe aus dem mit Parallaxe behafteten Ort der von ihr freie Ort zu bestimmen, so darf man für $r$, $\lambda$, $\beta$ die Größen $\Delta$, $l$, $b$ einsetzen, ohne dass die Werte der Parallaxen an Genauigkeit verlieren.

\emph{Beispiel.} Für den Erdmittelpunkt sei die Rektaszension der Sonne $220^0\,46'\,44''{,}65=\lambda$, ihre Deklination $-15^0\,49'\,43''{,}94=\beta$ und ihr Abstand $0{,}9904311=r$. Für einen Ort auf der Erdoberfläche sei ferner die in Grad ausgedrückte Sternzeit $78^0\,20'\,38''=L$, die \SourceLeaf{091}Polhöhe des Ortes $45^0\,27'\,57''=B$ und die mittlere Sonnenparallaxe $8''{,}6=R$. Gesucht sind der von diesem Ort aus gesehene Sonnenort und sein Abstand von diesem Ort.
\begin{center}

\end{center}

\par\Needspace{6\baselineskip}\medskip
\hypertarget{de-native-091-article071}{}\pdfbookmark[2]{71.}{de-article-071}
\begin{center}\textbf{71.}\end{center}
Die Aberration der Fixsterne und auch derjenige Teil der Aberration der Planeten und Kometen, der allein auf die Bewegung der Erde zurückgeht, entstehen dadurch, dass sich der \emph{Tubus} mit der ganzen Erde bewegt, während ein Lichtstrahl seine optische Achse durchläuft. Der beobachtete Ort eines Himmelskörpers (auch sein scheinbarer oder von der Aberration betroffener Ort genannt) wird durch die Lage der optischen Achse eines so aufgestellten Fernrohrs bestimmt, dass der vom Himmelskörper ausgehende Lichtstrahl auf seinem Weg beide Enden dieser Achse trifft. Diese Lage unterscheidet sich von der wahren Lage des Lichtstrahls im Raum. Wir unterscheiden die beiden Zeitpunkte $t$ und $t'$, zu denen der Lichtstrahl das vordere Ende (die Mitte des Objektivglases) beziehungsweise das hintere Ende (den Brennpunkt des Objektivglases) erreicht. Die Orte dieser Enden im Raum seien zum früheren Zeitpunkt $a$ und $b$ und zum späteren $a'$ und $b'$. Offenbar gibt die Gerade $ab'$ die wahre Lage des Strahls im Raum an, während dem scheinbaren Ort die Gerade $ab$ oder $a'b'$ entspricht (beide Geraden darf man als parallel ansehen). Ferner \SourceLeaf{092}sieht man leicht, dass der scheinbare Ort von der Länge des Tubus unabhängig ist. Der Unterschied in der Lage der Geraden $b'a$ und $ba$ ist die Aberration, wie sie bei Fixsternen auftritt. Ihre Berechnung setzen wir hier als bekannt voraus und übergehen sie. Bei Wandelsternen ist dieser Unterschied jedoch noch nicht die volle Aberration. Der Planet selbst ändert nämlich seinen Ort, während der von ihm ausgegangene Lichtstrahl zur Erde gelangt. Daher entspricht die Lage dieses Strahls nicht dem wahren geozentrischen Ort zur Zeit der Beobachtung. Wir nehmen an, dass der Lichtstrahl, der zur Zeit $t$ in den Tubus eintritt, zur Zeit $T$ vom Planeten ausgegangen ist. Der Ort des Planeten im Raum werde zur Zeit $T$ mit $P$ und zur Zeit $t$ mit $p$ bezeichnet. Schließlich sei $A$ der Ort des vorderen Endes der Tubusachse zur Zeit $T$. Dann gilt
\par $1^{\mathrm{o}}$ Die Gerade $AP$ gibt den wahren Ort des Planeten zur Zeit $T$ an.
\par $2^{\mathrm{o}}$ Die Gerade $ap$ gibt den wahren Ort zur Zeit $t$ an.
\par $3^{\mathrm{o}}$ Die Gerade $ba$ oder $b'a'$ gibt den scheinbaren Ort zur Zeit $t$ oder $t'$ an (der Unterschied der beiden Zeiten kann als unendlich kleine Größe angesehen werden).
\par $4^{\mathrm{o}}$ Die Gerade $b'a$ gibt denselben scheinbaren Ort an, von der Aberration der Fixsterne befreit.

Nun liegen die Punkte $P$, $a$ und $b'$ auf einer Geraden, und die Strecken $Pa$ und $ab'$ sind den Zeitintervallen $t-T$ und $t'-t$ proportional, da sich das Licht mit gleichförmiger Geschwindigkeit bewegt. Wegen der ungeheuren Lichtgeschwindigkeit ist das Zeitintervall $t'-T$ stets sehr klein. Währenddessen darf die Bewegung der Erde als geradlinig und gleichförmig angenommen werden. Somit liegen auch $A$, $a$ und $a'$ auf einer Geraden, und die Strecken $Aa$ und $aa'$ sind ebenfalls den Intervallen $t-T$ und $t'-t$ proportional. Daraus folgt leicht, dass die Geraden $AP$ und $b'a'$ parallel sind und demnach der erste Ort mit dem dritten übereinstimmt.

Die Zeit $t-T$ ergibt sich als Produkt des Abstands $Pa$ mit $493^{\mathrm{s}}$, der Zeit, in der das Licht den mittleren Abstand der Erde von der Sonne durchläuft, den wir als Einheit gewählt haben. In dieser Rechnung dürfen wir für den Abstand $Pa$ auch $PA$ oder $pa$ einsetzen, da der Unterschied ohne Belang sein kann.

Aus diesen Grundsätzen ergeben sich drei Verfahren, um den scheinbaren Ort eines Planeten oder Kometen für eine beliebige Zeit $t$ zu bestimmen. Je nach den Umständen ist das eine oder das andere vorzuziehen.

I. Man ziehe von der gegebenen Zeit die Zeit ab, in der das Licht vom Planeten zur Erde gelangt. So erhält man die reduzierte Zeit $T$, für die der auf die übliche Weise berechnete wahre Ort mit dem scheinbaren Ort für $t$ übereinstimmt. Zur Berechnung der \SourceLeaf{093}Zeitreduktion $t-T$ muss der Abstand von der Erde bekannt sein. Dafür werden meist bequeme Hilfsmittel zur Verfügung stehen, etwa eine Ephemeride, auch wenn sie nur überschlägig berechnet ist. Andernfalls genügt es, den wahren Abstand für die Zeit $t$ in einer Vorrechnung auf die übliche Weise ohne übermäßige Genauigkeit zu bestimmen.

II. Man berechne für die gegebene Zeit $t$ den wahren Ort und den Abstand, aus diesem die Zeitreduktion $t-T$ und daraus mithilfe der täglichen Bewegung (in Länge und Breite oder in Rektaszension und Deklination) die Reduktion des wahren Ortes auf die Zeit $T$.

III. Man berechne den heliozentrischen Ort der Erde für die Zeit $t$ und den heliozentrischen Ort des Planeten für die Zeit $T$. Dann bestimme man aus ihrer Verbindung auf die übliche Weise den geozentrischen Ort des Planeten. Addiert man dazu die Aberration der Fixsterne (nach dem bekannten Verfahren zu ermitteln oder aus Tafeln zu entnehmen), so erhält man den gesuchten scheinbaren Ort.

Das zweite Verfahren, das gewöhnlich angewandt wird, hat vor den übrigen den Vorteil, dass zur Bestimmung des Abstands nie eine doppelte Rechnung nötig ist. Es hat jedoch den Nachteil, dass es nur dann angewandt werden kann, wenn mehrere benachbarte Orte berechnet werden oder aus Beobachtungen schon bekannt sind. Andernfalls könnte man die tägliche Bewegung nicht als gegeben ansehen.

Der Nachteil des ersten und des dritten Verfahrens entfällt ganz, wenn mehrere benachbarte Orte zu berechnen sind. Sobald nämlich für einige die Abstände bekannt sind, lassen sich die nächstfolgenden Abstände mit den üblichen Mitteln sehr bequem und hinreichend genau ableiten. Ist der Abstand bekannt, so wird das erste Verfahren dem dritten in der Regel vorzuziehen sein, weil es die Aberration der Fixsterne nicht benötigt. Muss man hingegen auf eine doppelte Rechnung zurückgreifen, so empfiehlt sich das dritte Verfahren dadurch, dass in der zweiten Rechnung wenigstens der Ort der Erde beizubehalten ist.

Was für die umgekehrte Aufgabe erforderlich ist, ergibt sich nun von selbst, etwa wenn der wahre Ort aus dem scheinbaren hergeleitet werden soll. Nach Verfahren I behält man den Ort selbst unverändert bei, wandelt aber die Zeit $t$, der der gegebene Ort als scheinbarer entspricht, in die reduzierte Zeit $T$ um, der derselbe Ort als wahrer entspricht. Nach Verfahren II behält man die Zeit $t$ bei und addiert zum gegebenen Ort die Bewegung während der Zeit $t-T$, als wollte man ihn auf die Zeit $t+(t-T)$ reduzieren. Nach Verfahren III \SourceLeaf{094}betrachtet man den von der Aberration der Fixsterne befreiten gegebenen Ort als wahren Ort zur Zeit $T$. Der wahre Ort der Erde, der der Zeit $t$ entspricht, ist jedoch so beizubehalten, als gehörte er zur reduzierten Zeit. Der Nutzen des dritten Verfahrens wird im zweiten Buch deutlicher hervortreten.

Der Vollständigkeit halber bemerken wir noch, dass der Ort der Sonne ebenso wie der Ort eines Planeten von der Aberration betroffen ist. Da sowohl der Abstand von der Erde als auch die tägliche Bewegung nahezu konstant sind, nimmt die Aberration selbst stets einen fast konstanten Wert an, der der mittleren Bewegung der Sonne in $493^{\mathrm{s}}$ entspricht, also $=20''{,}25$. Diese Größe ist von der wahren Länge abzuziehen, um die scheinbare zu erhalten. Der genaue Wert der Aberration ist dem Produkt aus Abstand und täglicher Bewegung proportional, oder, was auf dasselbe hinausläuft, dem Abstand umgekehrt proportional. Daher wäre jener mittlere Wert im Apogäum um $0''{,}34$ zu vermindern und im Perigäum um ebenso viel zu erhöhen. Unsere Sonnentafeln enthalten bereits die konstante Aberration $-20''{,}25$. Um die wahre Länge zu erhalten, muss man daher zur tabellierten Länge $20''{,}25$ addieren.

\par\Needspace{6\baselineskip}\medskip
\hypertarget{de-native-094-article072}{}\pdfbookmark[2]{72.}{de-article-072}
\begin{center}\textbf{72.}\end{center}
Einige Aufgaben, die bei der Bestimmung der Bahnen von Planeten und Kometen häufig vorkommen, bilden den Abschluss dieses Abschnitts. Zunächst kehren wir zur Parallaxe zurück. Wie man den beobachteten Ort von ihr befreit, haben wir in Artikel 70 gezeigt. Eine solche Reduktion auf den Erdmittelpunkt setzt voraus, dass der Abstand des Planeten von der Erde wenigstens annähernd bekannt ist, und kann nicht vorgenommen werden, solange die Bahn des beobachteten Planeten noch ganz unbekannt ist. Doch auch dann lässt sich wenigstens derselbe Zweck erreichen, der mit der Reduktion auf den Erdmittelpunkt verfolgt wird. Liegt dieser Mittelpunkt in der Ebene der Ekliptik oder nimmt man dies an, so werden mehrere Formeln einfacher und übersichtlicher, als wenn die Beobachtung auf einen Punkt außerhalb der Ekliptikebene bezogen würde. In dieser Hinsicht ist es daher gleichgültig, ob die Beobachtung auf den Erdmittelpunkt oder auf irgendeinen anderen Punkt in der Ebene der Ekliptik reduziert wird. Wählt man nun hierzu den Schnittpunkt der Ekliptikebene mit der vom Planeten zum wirklichen Beobachtungsort gezogenen Geraden, so bedarf die Beobachtung selbst offenbar überhaupt keiner Reduktion, da der Planet von jedem Punkt dieser Geraden aus in gleicher Weise gesehen wird\footnote{Wäre die äußerste Genauigkeit erwünscht, so müsste man die Zeit, in der das Licht vom wirklichen Beobachtungsort zum fiktiven oder von diesem zu jenem gelangt, zur gegebenen Zeit addieren oder von ihr abziehen, sofern es sich um von der Aberration betroffene Orte handelt. Dieser Unterschied kann kaum von Belang sein, es sei denn, die Breite ist sehr klein.}. Daher kann man \SourceLeaf{095}diesen Punkt als fiktiven Beobachtungsort an die Stelle des wirklichen setzen. Die Lage dieses Punktes bestimmen wir wie folgt.

Länge, Breite und Abstand des Himmelskörpers seien $\lambda$, $\beta$ und $\Delta$, sämtlich auf den wirklichen Beobachtungsort an der Erdoberfläche bezogen, dessen Zenit die Länge $l$ und die Breite $b$ hat. Ferner sei $\pi$ der Erdradius, $L$ die heliozentrische Länge des Erdmittelpunkts, $B$ seine Breite und $R$ sein Abstand von der Sonne. Schließlich sei $L'$ die heliozentrische Länge des fiktiven Ortes, $R'$ sein Abstand von der Sonne und $\Delta+\delta$ sein Abstand vom Himmelskörper. Dann ergeben sich leicht die folgenden Gleichungen, in denen $N$ einen beliebigen Winkel bezeichnet.
\[
\begin{aligned}
R'\cos(L'-N)+\delta\cos\beta\cos(\lambda-N)
  &=R\cos B\cos(L-N)\\
  &\quad+\pi\cos b\cos(l-N)\\
R'\sin(L'-N)+\delta\cos\beta\sin(\lambda-N)
  &=R\cos B\sin(L-N)\\
  &\quad+\pi\cos b\sin(l-N)\\
\delta\sin\beta&=R\sin B+\pi\sin b.
\end{aligned}
\]
Setzt man also
\[
\begin{aligned}
\mathrm{I.}\qquad &(R\sin B+\pi\sin b)\operatorname{cotang}\beta=\mu,
\end{aligned}
\]
so erhält man
\[
\begin{aligned}
\mathrm{II.}\qquad R'\cos(L'-N)&=R\cos B\cos(L-N)\\
 &\quad+\pi\cos b\cos(l-N)-\mu\cos(\lambda-N)\\
\mathrm{III.}\qquad R'\sin(L'-N)&=R\cos B\sin(L-N)\\
 &\quad+\pi\cos b\sin(l-N)-\mu\sin(\lambda-N)\\
\mathrm{IV.}\qquad \delta&=\frac{\mu}{\cos\beta}\mathpunct{\cdot}
\end{aligned}
\]

Aus den Gleichungen II und III lassen sich $R'$ und $L'$ bestimmen, aus IV das zur Beobachtungszeit zu addierende Zeitintervall, das in Sekunden $=493\delta$ beträgt.

Diese Gleichungen sind exakt und allgemein. Sie lassen sich auch dann anwenden, wenn an die Stelle der Ekliptikebene der Äquator tritt und $L$, $L'$, $l$ und $\lambda$ Rektaszensionen, $B$, $b$ und $\beta$ Deklinationen bezeichnen. In dem Fall, um den es uns hier vor allem geht, in dem also der fiktive Ort in der Ekliptik liegen soll, lassen sich die vorangehenden Formeln wegen der Kleinheit der Größen $B$, $\pi$ und $L'-L$ noch etwas vereinfachen. Man kann nämlich für $\pi$ die mittlere Sonnenparallaxe ansetzen, $B$ für $\sin B$, $1$ für $\cos B$ und $\cos(L'-L)$ sowie $L'-L$ für $\sin(L'-L)$. Setzt man nun $N=L$, so nehmen die vorangehenden Formeln folgende Gestalt an.
\[
\begin{aligned}
\mathrm{I.}\qquad \mu&=(RB+\pi\sin b)\operatorname{cotang}\beta\\
\mathrm{II.}\qquad R'&=R+\pi\cos b\cos(l-L)-\mu\cos(\lambda-L)\\
\mathrm{III.}\qquad L'-L&=\frac{\pi\cos b\sin(l-L)-\mu\sin(\lambda-L)}{R'}\mathpunct{\cdot}
\end{aligned}
\]
\SourceLeaf{096}Streng genommen sind hier $B$, $\pi$ und $L'-L$ in Teilen des Radius auszudrücken. Drückt man diese Winkel jedoch in Bogensekunden aus, so können offenbar die Gleichungen I und III unverändert beibehalten werden, während an die Stelle von II die folgende Gleichung treten muss.
\[
R'=R+\frac{\pi\cos b\cos(l-L)-\mu\cos(\lambda-L)}{206265''}\mathpunct{\cdot}
\]
Übrigens darf man in Formel III für den Nenner $R'$ stets ohne merklichen Fehler $R$ einsetzen. Drückt man die Winkel in Bogensekunden aus, so ergibt sich für die Zeitreduktion
\[
=\frac{493^{\mathrm{s}}\mathpunct{.}\mu}{206265''\mathpunct{.}\cos\beta}\mathpunct{\cdot}
\]

\par\Needspace{6\baselineskip}\medskip
\hypertarget{de-native-096-article073}{}\pdfbookmark[2]{73.}{de-article-073}
\begin{center}\textbf{73.}\end{center}
Beispiel. Es sei $\lambda=354^0\,44'\,54''$, $\beta=-4^0\,59'\,32''$, $l=24^0\,29'$, $b=46^0\,53'$, $L=12^0\,28'\,54''$, $B=+0''{,}49$, $R=0{,}9988839$, $\pi=8''{,}60$. Die Rechnung lautet wie folgt.
\begin{center}

\end{center}
\noindent Daraus folgt $R'=R+0{,}000\,3856=0{,}999\,2695$. Ferner erhält man
\begin{center}
%
\end{center}
\noindent \SourceLeaf{097}Daraus folgt $L'=L-22''{,}39$. Schließlich erhält man
\begin{center}
%
\end{center}
\noindent Die Zeitreduktion beträgt demnach $=-0^{\mathrm{s}}{,}186$, und ist somit ohne Belang.

\par\Needspace{6\baselineskip}\medskip
\hypertarget{de-native-097-article074}{}\pdfbookmark[2]{74.}{de-article-074}
\begin{center}\textbf{74.}\end{center}
Eine andere Aufgabe, \emph{aus dem geozentrischen Ort eines Himmelskörpers und der Lage seiner Bahnebene seinen heliozentrischen Ort auf der Bahn abzuleiten}, ist mit der vorhergehenden insofern verwandt, als auch sie vom Schnitt der zwischen der Erde und dem Himmelskörper gezogenen Geraden mit einer Ebene von gegebener Lage abhängt. Die Lösung erhält man am bequemsten aus den Formeln in Artikel 65. Dort hatten die Zeichen die folgende Bedeutung.

$L$ ist die Länge der Erde und $R$ ihr Abstand von der Sonne. Die Breite $B$ setzen wir $=0$ (denn der Fall, dass sie nicht $=0$ ist, lässt sich nach Artikel 72 leicht auf diesen Fall zurückführen), woraus $R'=R$ folgt. $l$ ist die geozentrische Länge des Himmelskörpers, $b$ seine Breite, $\Delta$ sein Abstand von der Erde, $r$ sein Abstand von der Sonne, $u$ das Breitenargument, $\AscendingNode$ die Länge des aufsteigenden Knotens und $i$ die Neigung der Bahn. Damit ergeben sich die Gleichungen
\[
\begin{aligned}
\mathrm{I.}\quad r\cos u-R\cos(L-\AscendingNode)&=\Delta\cos b\cos(l-\AscendingNode)\\[.5em]
\mathrm{II.}\quad r\cos i\sin u-R\sin(L-\AscendingNode)&=\Delta\cos b\sin(l-\AscendingNode)\\[.5em]
\mathrm{III.}\quad r\sin i\sin u&=\Delta\sin b.
\end{aligned}
\]
\noindent Multipliziert man Gleichung I mit $\sin(L-\AscendingNode)\sin b$, II mit $-\cos(L-\AscendingNode)\sin b$ und III mit $-\sin(L-l)\cos b$ und addiert die Produkte, so ergibt sich
\[
\begin{aligned}
&\cos u\sin(L-\AscendingNode)\sin b\\
&\quad-\sin u\cos i\cos(L-\AscendingNode)\sin b\\
&\quad-\sin u\sin i\sin(L-l)\cos b=0,
\end{aligned}
\]
\noindent woraus folgt
\[
\mathrm{IV.}\quad \operatorname{tang}u=\frac{\sin(L-\AscendingNode)\sin b}{\cos i\cos(L-\AscendingNode)\sin b+\sin i\sin(L-l)\cos b}\mathpunct{\cdot}
\]
\noindent \SourceLeaf{098}Multipliziert man nun I mit $\sin(l-\AscendingNode)$ und II mit $-\cos(l-\AscendingNode)$ und addiert die Produkte, so erhält man
\[
\mathrm{V.}\quad r=\frac{R\sin(L-l)}{\sin u\cos i\cos(l-\AscendingNode)-\cos u\sin(l-\AscendingNode)}\mathpunct{\cdot}
\]
\noindent Die Mehrdeutigkeit bei der Bestimmung von $u$ aus Gleichung IV löst sich durch Gleichung III von selbst auf. Sie zeigt, dass $u$ zwischen $0$ und $180^0$ oder zwischen $180^0$ und $360^0$ zu wählen ist, je nachdem, ob die Breite $b$ positiv oder negativ ist. Gilt hingegen $b=0$, so zeigt Gleichung V, dass $u=0$ oder $u=180^0$ zu setzen ist, je nachdem, ob $\sin(L-l)$ und $\sin(l-\AscendingNode)$ verschiedene oder gleiche Vorzeichen haben.

Die numerische Rechnung mit den Formeln IV und V lässt sich auf verschiedene Weise durch Einführung von Hilfswinkeln abkürzen. Zum Beispiel
\[
\begin{aligned}
\text{setzt man}\quad &\frac{\operatorname{tang}b\cos(L-\AscendingNode)}{\sin(L-l)}=\operatorname{tang}A,\\[.4em]
\text{so folgt}\quad &\operatorname{tang}u=\frac{\sin A\operatorname{tang}(L-\AscendingNode)}{\sin(A+i)}
\end{aligned}
\]
\[
\begin{aligned}
\text{setzt man}\quad &\frac{\operatorname{tang}i\sin(L-l)}{\cos(L-\AscendingNode)}=\operatorname{tang}B,\\[.4em]
\text{so folgt}\quad &\operatorname{tang}u=\frac{\cos B\sin b\operatorname{tang}(L-\AscendingNode)}{\sin(B+b)\cos i}\mathpunct{\cdot}
\end{aligned}
\]
\noindent Gleichung V nimmt ebenso eine übersichtlichere Form an, wenn man einen Winkel einführt, dessen Tangens $=\cos i\operatorname{tang}u$ oder $=\dfrac{\operatorname{tang}(l-\AscendingNode)}{\cos i}$ ist. So wie wir Formel V durch Kombination der Gleichungen I und II erhalten haben, gelangen wir durch Kombination der Gleichungen II und III zur folgenden Formel
\[
r=\frac{R\sin(L-\AscendingNode)}{\sin u(\cos i-\sin i\sin(l-\AscendingNode)\operatorname{cotang}b)}
\]
\noindent und ebenso durch Kombination der Gleichungen I und III zu dieser Formel
\[
r=\frac{R\cos(L-\AscendingNode)}{\cos u-\sin u\sin i\cos(l-\AscendingNode)\operatorname{cotang}b}\mathpunct{\cdot}
\]
\noindent Beide Formeln lassen sich ebenso wie V durch Einführung von Hilfswinkeln vereinfachen. Die aus dem Vorstehenden hervorgehenden Lösungen finden sich zusammengestellt und an einem Beispiel erläutert bei \textsc{von Zach}, \emph{Monatliche Correspondenz Bd. V. S. 540}\HistoricalNoteEight{Juni 1802. Band VI. S. 87.]}, weshalb wir hier auf eine weitere Ausführung verzichten. — Wird außer $u$ und $r$ auch der Abstand $\Delta$ gesucht, so lässt er sich aus Gleichung III bestimmen.

\par\Needspace{6\baselineskip}\medskip
\SourceLeaf{099}\hypertarget{de-native-099-article075}{}\pdfbookmark[2]{75.}{de-article-075}
\begin{center}\textbf{75.}\end{center}
Eine weitere Lösung der vorigen Aufgabe beruht auf der Bemerkung in Artikel 64, III, dass der heliozentrische Ort der Erde, der geozentrische Ort des Himmelskörpers und dessen heliozentrischer Ort auf ein und demselben Großkreis der Kugel liegen. Diese Orte seien in Abb.~3 der Reihe nach $T$, $G$ und $H$. Ferner sei $\AscendingNode$ der Ort des aufsteigenden Knotens, $\AscendingNode T$ und $\AscendingNode H$ seien Teile der Ekliptik und der Bahn, und $GP$ sei das von $G$ auf die Ekliptik gefällte Lot, das daher $=b$ ist. Hieraus und aus dem Bogen $PT=L-l$ bestimmen wir den Winkel $T$ und den Bogen $TG$. Im sphärischen Dreieck $\AscendingNode HT$ sind dann der Winkel $\AscendingNode=i$, der Winkel $T$ und die Seite $\AscendingNode T=L-\AscendingNode$ gegeben. Daraus findet man die beiden übrigen Seiten $\AscendingNode H=u$ und $TH$. Schließlich gilt $HG=TG-TH$ sowie $r=\frac{R\sin TG}{\sin HG}$, $\Delta=\frac{R\sin TH}{\sin HG}\mathpunct{\cdot}$

\par\Needspace{6\baselineskip}\medskip
\hypertarget{de-native-099-article076}{}\pdfbookmark[2]{76.}{de-article-076}
\begin{center}\textbf{76.}\end{center}
In Art.\ 52 haben wir gezeigt, wie sich die differenziellen Änderungen der heliozentrischen Länge und Breite sowie der verkürzten Entfernung durch die Änderungen des Breitenarguments $u$, der Neigung $i$ und des Radiusvektors $r$ ausdrücken lassen. Später (Art.\ 64, IV) haben wir daraus die Änderungen der geozentrischen Länge und Breite, $l$ und $b$, hergeleitet. Durch Kombination dieser Formeln erhält man also $\mathrm{d}l$ und $\mathrm{d}b$, ausgedrückt durch $\mathrm{d}u$, $\mathrm{d}i$, $\mathrm{d}\AscendingNode$ und $\mathrm{d}r$. Es lohnt sich jedoch zu zeigen, wie man auch bei dieser Rechnung auf die Reduktion des heliozentrischen Ortes auf die Ekliptik verzichten kann, so wie wir in Art.\ 65 den geozentrischen Ort unmittelbar aus dem heliozentrischen Ort in der Bahn hergeleitet haben. Damit die Formeln einfacher werden, vernachlässigen wir die Breite der Erde, da sie in den Differenzialformeln gewiss keine merkliche Wirkung haben kann. Somit stehen uns die folgenden Formeln zur Verfügung, in denen wir der Kürze halber $\omega$ für $l-\AscendingNode$ und wie oben $\Delta'$ für $\Delta\cos b$ schreiben.
\[
\begin{aligned}
\Delta'\cos\omega &= r\cos u - R\cos(L-\AscendingNode) &&= \xi\\
\Delta'\sin\omega &= r\cos i\sin u - R\sin(L-\AscendingNode) &&= \eta\\
\Delta'\operatorname{tang}b &= r\sin i\sin u &&= \zeta,
\end{aligned}
\]
\noindent Durch Differenzieren dieser Formeln erhält man
\SourceLeaf{100}\[
\begin{aligned}
\cos\omega\mathbin{.}\mathrm{d}\Delta' - \Delta'\sin\omega\mathbin{.}\mathrm{d}\omega &= \mathrm{d}\xi\\
\sin\omega\mathbin{.}\mathrm{d}\Delta' + \Delta'\cos\omega\mathbin{.}\mathrm{d}\omega &= \mathrm{d}\eta\\
\operatorname{tang}b\mathbin{.}\mathrm{d}\Delta' + \frac{\Delta}{\cos b}\mathrm{d}b &= \mathrm{d}\zeta.
\end{aligned}
\]
\noindent Durch Elimination ergibt sich daraus
\[
\begin{aligned}
\mathrm{d}\omega &= \frac{-\sin\omega\mathbin{.}\mathrm{d}\xi+\cos\omega\mathbin{.}\mathrm{d}\eta}{\Delta'}\\
\mathrm{d}b &= \frac{-\cos\omega\sin b\mathbin{.}\mathrm{d}\xi-\sin\omega\sin b\mathbin{.}\mathrm{d}\eta+\cos b\mathbin{.}\mathrm{d}\zeta}{\Delta}\mathpunct{\cdot}
\end{aligned}
\]

Setzt man in diese Formeln für $\xi$, $\eta$ und $\zeta$ die entsprechenden Werte ein, so erhält man $\mathrm{d}\omega$ und $\mathrm{d}b$, ausgedrückt durch $\mathrm{d}r$, $\mathrm{d}u$, $\mathrm{d}i$ und $\mathrm{d}\AscendingNode$. Wegen $\mathrm{d}l=\mathrm{d}\omega+\mathrm{d}\AscendingNode$ ergeben sich dann die folgenden partiellen Ableitungen von $l$ und $b$.
\[
\mathrm{I.}\quad \Delta'\left(\frac{\mathrm{d}l}{\mathrm{d}r}\right) = -\sin\omega\cos u + \cos\omega\sin u\cos i
\]
\[
\mathrm{II.}\quad \frac{\Delta'}{r}\left(\frac{\mathrm{d}l}{\mathrm{d}u}\right) = \sin\omega\sin u + \cos\omega\cos u\cos i
\]
\[
\mathrm{III.}\quad \frac{\Delta'}{r}\left(\frac{\mathrm{d}l}{\mathrm{d}i}\right) = -\cos\omega\sin u\sin i
\]
\[
\begin{aligned}
\mathrm{IV.}\quad \left(\frac{\mathrm{d}l}{\mathrm{d}\AscendingNode}\right) &= 1+\frac{R}{\Delta'}\cos(L-\AscendingNode-\omega)\\
& = 1+\frac{R}{\Delta'}\cos(L-l)
\end{aligned}
\]
\[
\begin{aligned}
\mathrm{V.}\quad \Delta\left(\frac{\mathrm{d}b}{\mathrm{d}r}\right) &= -\cos\omega\cos u\sin b\\
& - \sin\omega\sin u\cos i\sin b + \sin u\sin i\cos b
\end{aligned}
\]
\[
\begin{aligned}
\mathrm{VI.}\quad \frac{\Delta}{r}\left(\frac{\mathrm{d}b}{\mathrm{d}u}\right) &= \cos\omega\sin u\sin b\\
& - \sin\omega\cos u\cos i\sin b + \cos u\sin i\cos b
\end{aligned}
\]
\[
\mathrm{VII.}\quad \frac{\Delta}{r}\left(\frac{\mathrm{d}b}{\mathrm{d}i}\right) = \sin\omega\sin u\sin i\sin b + \sin u\cos i\cos b
\]
\[
\begin{aligned}
\mathrm{VIII.}\quad \frac{\Delta}{R}\left(\frac{\mathrm{d}b}{\mathrm{d}\AscendingNode}\right) &= \sin b\sin(L-\AscendingNode-\omega)\\
& = \sin b\sin(L-l).
\end{aligned}
\]
\noindent Die Formeln IV und VIII liegen hier bereits in der für die Rechnung bequemsten Form vor. Die Formeln I, III und V lassen sich durch naheliegende Einsetzungen in die folgende einfachere Form bringen.
\[
\mathrm{I}^{*}.\quad \left(\frac{\mathrm{d}l}{\mathrm{d}r}\right) = \frac{R}{r\Delta'}\sin(L-l)
\]
\[
\mathrm{III}^{*}.\quad \left(\frac{\mathrm{d}l}{\mathrm{d}i}\right) = -\cos\omega\operatorname{tang}b
\]
\[
\begin{aligned}
\mathrm{V}^{*}.\quad \left(\frac{\mathrm{d}b}{\mathrm{d}r}\right) &= -\frac{R}{r\Delta}\cos(L-l)\sin b\\
& = -\frac{R}{r\Delta'}\cos(L-l)\sin b\cos b.
\end{aligned}
\]

\SourceLeaf{101}Schließlich lassen sich auch die übrigen Formeln II, VI und VII durch Einführung einiger Hilfswinkel vereinfachen. Das geschieht am bequemsten auf folgende Weise. Man bestimme die Hilfswinkel $M$ und $N$ durch die Formeln
\[
\begin{gathered}
\operatorname{tang}M = \frac{\operatorname{tang}\omega}{\cos i},\\
\operatorname{tang}N = \sin\omega\operatorname{tang}i = \operatorname{tang}M\cos\omega\sin i.
\end{gathered}
\]
\noindent Zugleich ergibt sich dann
\[
\begin{aligned}
\frac{\cos M^2}{\cos N^2}&=\frac{1+\operatorname{tang}N^2}{1+\operatorname{tang}M^2}\\
&=\frac{\cos i^2+\sin\omega^2\sin i^2}{\cos i^2+\operatorname{tang}\omega^2}=\cos\omega^2:
\end{aligned}
\]
\noindent Da man die Mehrdeutigkeit, die bei der Bestimmung von $M$ und $N$ durch ihre Tangenten verbleibt, nach Belieben auflösen kann, lässt sich dies offenbar so tun, dass $\dfrac{\cos M}{\cos N}=+\cos\omega$ und folglich $\dfrac{\sin N}{\sin M}=+\sin i$ gilt. Bei dieser Wahl gehen die Formeln II, VI und VII in die folgenden über.
\[
\mathrm{II}^{*}.\quad \left(\frac{\mathrm{d}l}{\mathrm{d}u}\right) = \frac{r\sin\omega\cos(M-u)}{\Delta'\sin M}
\]
\[
\begin{aligned}
\mathrm{VI}^{*}.\quad \left(\frac{\mathrm{d}b}{\mathrm{d}u}\right)&=\frac{r}{\Delta}\left\{\cos\omega\sin i\cos(M-u)\cos(N-b)\right.\\
&\qquad\left.+\sin(M-u)\sin(N-b)\right\}
\end{aligned}
\]
\[
\mathrm{VII}^{*}.\quad \left(\frac{\mathrm{d}b}{\mathrm{d}i}\right) = \frac{r\sin u\cos i\cos(N-b)}{\Delta\cos N}\mathpunct{\cdot}
\]
\noindent Bei den Formeln II und VII werden diese Umformungen niemandem Schwierigkeiten bereiten. Bei Formel VI dagegen ist eine Erläuterung angebracht. Setzt man nämlich in Formel VI zunächst $M-(M-u)$ für $u$ ein, so ergibt sich
\[
\begin{aligned}
\frac{\Delta}{r}\left(\frac{\mathrm{d}b}{\mathrm{d}u}\right) = {}&\cos(M-u)\left\{\cos\omega\sin M\sin b\right.\\
&\qquad\left.-\sin\omega\cos i\cos M\sin b+\sin i\cos M\cos b\right\}\\
&-\sin(M-u)\left\{\cos\omega\cos M\sin b\right.\\
&\qquad\left.+\sin\omega\cos i\sin M\sin b-\sin i\sin M\cos b\right\}.
\end{aligned}
\]
\noindent Nun gilt
\[
\begin{aligned}
\cos\omega\sin M&=\allowbreak \cos i^2\cos\omega\sin M +\allowbreak \sin i^2\cos\omega\sin M\\
&=\allowbreak \sin\omega\cos i\cos M +\allowbreak \sin i^2\cos\omega\sin M,
\end{aligned}
\]
woraus sich für den ersten Teil dieses Ausdrucks ergibt
\[
\begin{aligned}
&\sin i\cos(M-u)\left\{\sin i\cos\omega\sin M\sin b + \cos M\cos b\right\}\\
&= \sin i\cos(M-u)\left\{\cos\omega\sin N\sin b + \cos\omega\cos N\cos b\right\}\\
&= \cos\omega\sin i\cos(M-u)\cos(N-b).
\end{aligned}
\]
\noindent Ebenso gilt $\cos N =\allowbreak \cos\omega^2\cos N +\allowbreak \sin\omega^2\cos N =\hfil\penalty-10000 \cos\omega\cos M +\allowbreak \sin\omega\cos i\sin M$, woraus sich für den zweiten Teil des Ausdrucks ergibt
\[
-\sin(M-u)\left\{\cos N\sin b - \sin N\cos b\right\} = \sin(M-u)\sin(N-b).
\]
\noindent Daraus folgt unmittelbar der Ausdruck VI\textsuperscript{*}.

\SourceLeaf{102}Der Hilfswinkel $M$ lässt sich auch zur Umformung der Formel I verwenden. Führt man ihn ein, so erhält die Formel die Gestalt
\[
\mathrm{I}^{**}.\quad \left(\frac{\mathrm{d}l}{\mathrm{d}r}\right) = -\frac{\sin\omega\sin(M-u)}{\Delta'\sin M},
\]
\noindent Vergleicht man dies mit Formel I\textsuperscript{*}, so folgt
\[
-R\sin(L-l)\sin M = r\sin\omega\sin(M-u);
\]
\noindent Damit lässt sich auch Formel II\textsuperscript{*} in eine noch etwas einfachere Form bringen, nämlich
\[
\mathrm{II}^{**}.\quad \left(\frac{\mathrm{d}l}{\mathrm{d}u}\right) = -\frac{R}{\Delta'}\sin(L-l)\operatorname{cotang}(M-u).
\]

Um Formel VI\textsuperscript{*} noch weiter zu verkürzen, muss man einen neuen Hilfswinkel einführen. Das kann auf zweierlei Weise geschehen, indem man entweder $\operatorname{tang}P=\dfrac{\operatorname{tang}(M-u)}{\cos\omega\sin i}$ oder $\operatorname{tang}Q=\dfrac{\operatorname{tang}(N-b)}{\cos\omega\sin i}$ setzt. Daraus ergibt sich
\[
\begin{aligned}
\mathrm{VI}^{**}.\quad \left(\frac{\mathrm{d}b}{\mathrm{d}u}\right) &= \frac{r\sin(M-u)\cos(N-b-P)}{\Delta\sin P}\\
& = \frac{r\sin(N-b)\cos(M-u-Q)}{\Delta\sin Q}\mathpunct{\cdot}
\end{aligned}
\]
\noindent Im Übrigen sind die Hilfsgrößen $M$, $N$, $P$ und $Q$ keine bloßen Fiktionen. Es ließe sich leicht angeben, was jeder einzelnen auf der Himmelskugel entspricht. Auf diese Weise ließen sich sogar mehrere der vorangehenden Gleichungen noch eleganter durch Bögen oder Winkel auf der Kugel darstellen. Wir verweilen hier umso weniger bei ihnen, als sie die oben angegebenen Formeln bei der eigentlichen numerischen Rechnung nicht entbehrlich machen können.

\par\Needspace{6\baselineskip}\medskip
\hypertarget{de-native-102-article077}{}\pdfbookmark[2]{77.}{de-article-077}
\providecommand{\DailyMotionSign}{\mathord{\text{\itshape 7}}}
\begin{center}\textbf{77.}\end{center}
Verbindet man die Herleitungen des vorigen Artikels mit dem, was wir in Art. 15, 16, 20, 27 und 28 für die einzelnen Arten von Kegelschnitten angegeben haben, so erhält man alles, was zur Berechnung der differenziellen Änderungen des geozentrischen Ortes infolge von Änderungen der einzelnen Elemente erforderlich ist. Zur weiteren Veranschaulichung dieser Regeln greifen wir das oben in Art. 13, 14, 51, 63 und 65 behandelte Beispiel wieder auf. Zunächst drücken wir nach dem vorigen Artikel $\mathrm{d}l$ und $\mathrm{d}b$ durch $\mathrm{d}r$, $\mathrm{d}u$, $\mathrm{d}i$ und $\mathrm{d}\AscendingNode$ aus. Die Rechnung verläuft wie folgt.
\begin{center}

\end{center}
\par
Fasst man diese Werte zusammen, so ergibt sich
\[
\begin{aligned}
\mathrm{d}l={}&+0{,}20589\,\mathrm{d}r+1{,}66073\,\mathrm{d}u-0{,}11152\,\mathrm{d}i+1{,}70458\,\mathrm{d}\AscendingNode\\
\mathrm{d}b={}&+0{,}03665\,\mathrm{d}r-0{,}42895\,\mathrm{d}u-0{,}47335\,\mathrm{d}i-0{,}04806\,\mathrm{d}\AscendingNode.
\end{aligned}
\]
Wir brauchen hier wohl kaum zu wiederholen, worauf wir schon mehrfach hingewiesen haben. Entweder sind die Änderungen $\mathrm{d}l$, $\mathrm{d}b$, $\mathrm{d}u$, $\mathrm{d}i$ und $\mathrm{d}\AscendingNode$ in Teilen des Radius auszudrücken, oder die Koeffizienten von $\mathrm{d}r$ selbst sind mit $206265''$ zu multiplizieren, wenn man jene Änderungen in Bogensekunden angibt.
\par
Bezeichnen wir die Länge des Perihels (hier $52^0\,18'\,9''{,}30$) mit $\Pi$ und die wahre Anomalie mit $v$, so ist die Länge in der Bahn $=u+\AscendingNode=v+\Pi$. Also gilt $\mathrm{d}u=\mathrm{d}v+\mathrm{d}\Pi-\mathrm{d}\AscendingNode$. Setzt man diesen Wert in die vorigen Formeln ein, so erhält man $\mathrm{d}l$ und $\mathrm{d}b$ ausgedrückt durch $\mathrm{d}r$, $\mathrm{d}v$, $\mathrm{d}\Pi$, $\mathrm{d}\AscendingNode$ und $\mathrm{d}i$. \SourceLeaf{104}Es bleibt somit nur noch, $\mathrm{d}r$ und $\mathrm{d}v$ nach Art. 15 und 16 durch die differenziellen Änderungen der elliptischen Elemente auszudrücken\footnote{Jeder wird ohne Weiteres erkennen, dass das Zeichen $M$ in der folgenden Rechnung aufhört, unseren Hilfswinkel zu bezeichnen, und wieder wie in Abschnitt I für die mittlere Anomalie steht.}.
\par
In unserem Beispiel hatten wir in Art. 14 $\log\frac{r}{a}=9{,}90355=\log\left(\frac{\mathrm{d}r}{\mathrm{d}a}\right)$.
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[17em][l]{$\log\frac{aa}{rr}$\hfill .\,.\,.\,.\,.\,.} & $0{,}19290$\\[.4em]
\makebox[17em][l]{$\log\cos\varphi$\hfill .\,.\,.\,.} & $9{,}98652$\\[.4em]
\hline\noalign{\vskip .3em}
\makebox[17em][l]{$\log\left(\frac{\mathrm{d}v}{\mathrm{d}M}\right)$\hfill .\,.\,.\,.} & $0{,}17942$\\[.4em]
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{@{}ll@{}}
$2-e\cos E=$ & $1{,}80085$\\[.4em]
$ee=$ & $0{,}06018$\\[.4em]
\hline\noalign{\vskip .3em}
 & $1{,}74067$\\[.4em]
\makebox[17em][l]{$\log$\hfill .\,.\,.\,.\,.\,.\,.\,.} & $0{,}24072$\\[.4em]
\makebox[17em][l]{$\log\frac{aa}{rr}$\hfill .\,.\,.\,.\,.\,.} & $0{,}19290$\\[.4em]
\makebox[17em][l]{$\log\sin E$\hfill .\,.\,.\,.} & $9{,}76634_n$\\[.4em]
\hline\noalign{\vskip .3em}
\makebox[17em][l]{$\log\left(\frac{\mathrm{d}v}{\mathrm{d}\varphi}\right)$\hfill .\,.\,.\,.\,.} & $0{,}19996_n$\\[.4em]
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[17em][l]{$\log a$\hfill .\,.\,.\,.\,.\,.\,.} & $0{,}42244$\\[.4em]
\makebox[17em][l]{$\log\operatorname{tang}\varphi$\hfill .\,.\,.} & $9{,}40320$\\[.4em]
\makebox[17em][l]{$\log\sin v$\hfill .\,.\,.\,.\,.} & $9{,}84931_n$\\[.4em]
\hline\noalign{\vskip .3em}
\makebox[17em][l]{$\log\left(\frac{\mathrm{d}r}{\mathrm{d}M}\right)$\hfill .\,.\,.\,.} & $9{,}67495_n$\\[.4em]
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[17em][l]{$\log a$\hfill .\,.\,.\,.\,.\,.\,.} & $0{,}42244$\\[.4em]
\makebox[17em][l]{$\log\cos\varphi$\hfill .\,.\,.\,.} & $9{,}98652$\\[.4em]
\makebox[17em][l]{$\log\cos v$\hfill .\,.\,.\,.} & $9{,}84966$\\[.4em]
\hline\noalign{\vskip .3em}
\makebox[17em][l]{$\log\left(\frac{\mathrm{d}r}{\mathrm{d}\varphi}\right)$\hfill .\,.\,.\,.\,.} & $0{,}25862_n$\\[.4em]
\end{tabular}
\end{center}
\noindent Daraus ergibt sich
\[
\begin{aligned}
\mathrm{d}v&=+1{,}51154\,\mathrm{d}M-1{,}58475\,\mathrm{d}\varphi\\
\mathrm{d}r&=-0{,}47310\,\mathrm{d}M-1{,}81393\,\mathrm{d}\varphi+0{,}80085\,\mathrm{d}a,
\end{aligned}
\]
und durch Einsetzen dieser Werte in die vorigen Formeln erhält man
\[
\begin{aligned}
\mathrm{d}l={}&+2{,}41287\,\mathrm{d}M-3{,}00531\,\mathrm{d}\varphi+0{,}16488\,\mathrm{d}a\\
 &+1{,}66073\,\mathrm{d}\Pi-0{,}11152\,\mathrm{d}i+0{,}04385\,\mathrm{d}\AscendingNode\\
\mathrm{d}b={}&-0{,}66572\,\mathrm{d}M+0{,}61331\,\mathrm{d}\varphi+0{,}02935\,\mathrm{d}a\\
 &-0{,}42895\,\mathrm{d}\Pi-0{,}47335\,\mathrm{d}i+0{,}38089\,\mathrm{d}\AscendingNode.
\end{aligned}
\]
\par
Es sei angenommen, dass der Zeitpunkt, zu dem der berechnete Ort gehört, $n$ Tage von der Epoche entfernt ist. Bezeichnet man die mittlere Länge zur Epoche mit $N$ und die tägliche Bewegung mit $\DailyMotionSign$, so gilt $M=N+n\DailyMotionSign-\Pi$, also $\mathrm{d}M=\mathrm{d}N+n\,\mathrm{d}\DailyMotionSign-\mathrm{d}\Pi$. In unserem Beispiel gehört der berechnete Ort zum $17{,}41501$. Oktober 1804, bezogen auf den Pariser Meridian. Nimmt man daher den Anfang des Jahres 1805 als Epoche, so ist $n=-74{,}58499$. Die für diese Epoche festgelegte mittlere Länge \SourceLeaf{105}war $=41^0\,52'\,21''{,}68$ und die tägliche Bewegung $=824''{,}7990$. Setzt man nun in die eben gefundenen Formeln den Wert für $\mathrm{d}M$ ein, so erhält man die folgenden differenziellen Änderungen des geozentrischen Ortes, ausgedrückt allein durch die Änderungen der Elemente.
\[
\begin{aligned}
\mathrm{d}l={}&+2{,}41287\,\mathrm{d}N-179{,}96\,\mathrm{d}\DailyMotionSign-0{,}75214\,\mathrm{d}\Pi\\
 &-3{,}00531\,\mathrm{d}\varphi+0{,}16488\,\mathrm{d}a-0{,}11152\,\mathrm{d}i+0{,}04385\,\mathrm{d}\AscendingNode\\
\mathrm{d}b={}&-0{,}66572\,\mathrm{d}N+49{,}65\,\mathrm{d}\DailyMotionSign+0{,}23677\,\mathrm{d}\Pi\\
 &+0{,}61331\,\mathrm{d}\varphi+0{,}02935\,\mathrm{d}a-0{,}47335\,\mathrm{d}i+0{,}38089\,\mathrm{d}\AscendingNode.
\end{aligned}
\]
\par
Wird die Masse des Himmelskörpers entweder vernachlässigt oder wenigstens als bekannt angesehen, so hängen $\DailyMotionSign$ und $a$ voneinander ab. Daher lässt sich entweder $\mathrm{d}\DailyMotionSign$ oder $\mathrm{d}a$ aus unseren Formeln eliminieren. Nach Art. 6 gilt $\DailyMotionSign a^{\frac{3}{2}}=k\BareRoot{(1+\mu)}$, also $\frac{\mathrm{d}\DailyMotionSign}{\DailyMotionSign}=-\frac{3}{2}\frac{\mathrm{d}a}{a}$. Soll in dieser Formel $\mathrm{d}\DailyMotionSign$ in Teilen des Radius ausgedrückt werden, so muss auch $\DailyMotionSign$ in derselben Weise ausgedrückt werden. Für unser Beispiel ergibt sich somit
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[17em][l]{$\log\DailyMotionSign$\hfill .\,.\,.\,.\,.} & $2{,}91635$\\[.4em]
\makebox[17em][l]{$\log1''$\hfill .\,.\,.\,.} & $4{,}68557$\\[.4em]
\makebox[17em][l]{$\log\frac{3}{2}$\hfill .\,.\,.\,.\,.} & $0{,}17609$\\[.4em]
\makebox[17em][l]{$\mathrm{C.}\log a$\hfill .\,.\,.} & $9{,}57756$\\[.4em]
\hline\noalign{\vskip .3em}
\makebox[17em][l]{$\log\frac{\mathrm{d}\DailyMotionSign}{\mathrm{d}a}$\hfill .\,.\,.\,.} & $7{,}35557_n$\\[.4em]
\end{tabular}
\end{center}
\noindent oder $\mathrm{d}\DailyMotionSign=-0{,}0022676\,\mathrm{d}a$ und $\mathrm{d}a=-440{,}99\,\mathrm{d}\DailyMotionSign$. Setzt man diesen Wert in unsere Formeln ein, so erhält man schließlich ihre endgültige Form.
\[
\begin{aligned}
\mathrm{d}l={}&+2{,}41287\,\mathrm{d}N-252{,}67\,\mathrm{d}\DailyMotionSign-0{,}75214\,\mathrm{d}\Pi\\
 &-3{,}00531\,\mathrm{d}\varphi-0{,}11152\,\mathrm{d}i+0{,}04385\,\mathrm{d}\AscendingNode\\
\mathrm{d}b={}&-0{,}66572\,\mathrm{d}N+36{,}71\,\mathrm{d}\DailyMotionSign+0{,}23677\,\mathrm{d}\Pi\\
 &+0{,}61331\,\mathrm{d}\varphi-0{,}47335\,\mathrm{d}i+0{,}38089\,\mathrm{d}\AscendingNode.
\end{aligned}
\]
Bei der Herleitung dieser Formeln haben wir vorausgesetzt, dass alle Änderungen $\mathrm{d}l$, $\mathrm{d}b$, $\mathrm{d}N$, $\mathrm{d}\DailyMotionSign$, $\mathrm{d}\Pi$, $\mathrm{d}\varphi$, $\mathrm{d}i$ und $\mathrm{d}\AscendingNode$ in Teilen des Radius ausgedrückt sind. Wegen der Homogenität aller Glieder gelten dieselben Formeln aber offenbar auch dann noch, wenn alle diese Änderungen in Bogensekunden ausgedrückt werden.
\begin{center}\rule{7em}{.4pt}\end{center}

\clearpage
\SourceLeaf{106}\pdfbookmark[1]{Abschnitt III.}{de-sectio-tertia}
\begin{center}
{\large ABSCHNITT III.}\par\medskip
\emph{Beziehungen zwischen mehreren Orten auf der Bahn.}\par\bigskip
\hypertarget{de-native-106-article078}{}\pdfbookmark[2]{78.}{de-article-078}\textbf{78.}
\end{center}
Der Vergleich zweier oder mehrerer Orte eines Himmelskörpers sowohl auf seiner Bahn als auch im Raum liefert so viele elegante Sätze, dass sie leicht einen ganzen Band füllen könnten. Eine erschöpfende Behandlung dieses reichen Gegenstands liegt außerhalb unseres Vorhabens. Unser Ziel ist es vor allem, daraus umfangreiche Hilfsmittel zur Lösung der wichtigen Aufgabe zu gewinnen, unbekannte Bahnen aus Beobachtungen zu bestimmen. Wir lassen daher beiseite, was zu weit von unserem Vorhaben abliegt, und entwickeln umso sorgfältiger alles, was in irgendeiner Weise dazu beitragen kann. Der eigentlichen Untersuchung stellen wir einige trigonometrische Sätze voran, die häufig gebraucht werden und auf die wir wiederholt zurückgreifen müssen.
\par
I. Es seien $A$, $B$ und $C$ beliebige Winkel. Dann gilt
\[
\begin{aligned}
\sin A\sin(C-B)+\sin B\sin(A-C)+\sin C\sin(B-A)&=0\\
\cos A\sin(C-B)+\cos B\sin(A-C)+\cos C\sin(B-A)&=0.
\end{aligned}
\]
\par
II. Sollen zwei Größen $p$ und $P$ aus Gleichungen der Form
\[
\begin{aligned}
p\sin(A-P)&=a\\
p\sin(B-P)&=b
\end{aligned}
\]
bestimmt werden, so geschieht dies allgemein mithilfe der Formeln
\SourceLeaf{107}
\[
\begin{aligned}
p\sin(B-A)\sin(H-P)&=b\sin(H-A)-a\sin(H-B)\\
p\sin(B-A)\cos(H-P)&=b\cos(H-A)-a\cos(H-B),
\end{aligned}
\]
wobei $H$ ein beliebiger Winkel ist. Daraus erhält man (Artikel 14, II) den Winkel $H-P$ sowie $p\sin(B-A)$ und aus diesen wiederum $P$ und $p$. Meist kommt die Bedingung hinzu, dass $p$ positiv sein muss. Dadurch wird die Mehrdeutigkeit bei der Bestimmung des Winkels $H-P$ aus seinem Tangens beseitigt. Fehlt diese Bedingung, so steht die Wahl frei. Um die Rechnung möglichst bequem zu machen, setzt man den beliebigen Winkel $H$ entweder $=A$, $=B$ oder $=\tfrac{1}{2}(A+B)$. Im ersten Fall lauten die Gleichungen zur Bestimmung von $P$ und $p$
\[
\begin{aligned}
p\sin(A-P)&=a\\
p\cos(A-P)&=\frac{b-a\cos(B-A)}{\sin(B-A)}\mathpunct{\cdot}
\end{aligned}
\]
Die Gleichungen im zweiten Fall sind ganz analog. Im dritten Fall lauten sie
\[
\begin{aligned}
p\sin(\tfrac{1}{2}A+\tfrac{1}{2}B-P)&=\frac{b+a}{2\cos\tfrac{1}{2}(B-A)}\\
p\cos(\tfrac{1}{2}A+\tfrac{1}{2}B-P)&=\frac{b-a}{2\sin\tfrac{1}{2}(B-A)}\mathpunct{\cdot}
\end{aligned}
\]
\par
Führt man also den Hilfswinkel $\zeta$ mit dem Tangens $=\frac{a}{b}$ ein, so erhält man $P$ nach der Formel
\[
\operatorname{tang}(\tfrac{1}{2}A+\tfrac{1}{2}B-P)=\operatorname{tang}(45^0+\zeta)\operatorname{tang}\tfrac{1}{2}(B-A)
\]
und anschließend $p$ nach einer der vorangehenden Formeln, wobei gilt
\[
\begin{aligned}
\tfrac{1}{2}(b+a)&=\sin(45^0+\zeta)\BareRoot{\frac{ab}{\sin2\zeta}}\\
&=\frac{a\sin(45^0+\zeta)}{\sin\zeta\BareRoot{2}}=\frac{b\sin(45^0+\zeta)}{\cos\zeta\BareRoot{2}}\\[.4em]
\tfrac{1}{2}(b-a)&=\cos(45^0+\zeta)\BareRoot{\frac{ab}{\sin2\zeta}}\\
&=\frac{a\cos(45^0+\zeta)}{\sin\zeta\BareRoot{2}}=\frac{b\cos(45^0+\zeta)}{\cos\zeta\BareRoot{2}}\mathpunct{\cdot}
\end{aligned}
\]
\par
III. Sollen $p$ und $P$ aus den Gleichungen
\[
\begin{aligned}
p\cos(A-P)&=a\\
p\cos(B-P)&=b,
\end{aligned}
\]
bestimmt werden, so ließe sich alles unter II Erläuterte unmittelbar anwenden, wenn man dort überall für $A$ und $B$ die Ausdrücke $90^0+A$ und $90^0+B$ schriebe. Der bequemeren Anwendung halber geben wir die daraus folgenden Formeln ausdrücklich an. Die allgemeinen Formeln lauten
\SourceLeaf{108}
\[
\begin{aligned}
p\sin(B-A)\sin(H-P)&=-b\cos(H-A)+a\cos(H-B)\\
p\sin(B-A)\cos(H-P)&=b\sin(H-A)-a\sin(H-B).
\end{aligned}
\]
Für $H=A$ gehen sie somit über in
\[
\begin{aligned}
p\sin(A-P)&=\frac{a\cos(B-A)-b}{\sin(B-A)}\\
p\cos(A-P)&=a.
\end{aligned}
\]
Für $H=B$ nehmen sie eine ähnliche Form an. Für $H=\tfrac{1}{2}(A+B)$ lauten sie
\[
\begin{aligned}
p\sin(\tfrac{1}{2}A+\tfrac{1}{2}B-P)&=\frac{a-b}{2\sin\tfrac{1}{2}(B-A)}\\
p\cos(\tfrac{1}{2}A+\tfrac{1}{2}B-P)&=\frac{a+b}{2\cos\tfrac{1}{2}(B-A)}\mathpunct{\raisebox{.45ex}{,}}
\end{aligned}
\]
sodass sich mit dem Hilfswinkel $\zeta$, dessen Tangens $=\frac{a}{b}$ ist, ergibt
\[
\operatorname{cotang}(\tfrac{1}{2}A+\tfrac{1}{2}B-P)=\operatorname{cotang}(\zeta-45^0)\operatorname{tang}\tfrac{1}{2}(B-A).
\]
\par
Will man ferner $p$ unmittelbar aus $a$ und $b$ bestimmen, ohne zuvor den Winkel $P$ zu berechnen, so gilt die Formel
\[
p\sin(B-A)=\BareRoot{(aa+bb-2ab\cos(B-A))}
\]
sowohl für die vorliegende Aufgabe als auch für die unter II.

\medskip
\hypertarget{de-native-108-article079}{}\pdfbookmark[2]{79.}{de-article-079}
\begin{center}\textbf{79.}\end{center}
Zur vollständigen Bestimmung eines Kegelschnitts in seiner Ebene braucht man \emph{drei} Größen, nämlich die Lage des Perihels, die Exzentrizität und den Halbparameter. Sind diese aus gegebenen, von ihnen abhängigen Größen zu ermitteln, so müssen genügend Daten vorliegen, um drei voneinander unabhängige Gleichungen aufstellen zu können. Jeder nach Betrag und Lage gegebene Radiusvektor liefert eine Gleichung. Zur Bestimmung der Bahn braucht man daher drei nach Betrag und Lage gegebene Radiusvektoren. Liegen nur zwei vor, so muss entweder eines der Elemente selbst schon gegeben sein oder wenigstens eine andere Größe, aus der sich eine dritte Gleichung aufstellen lässt. Daraus ergeben sich verschiedene Aufgaben, die wir nun der Reihe nach behandeln.
\par
Es seien $r$, $r'$ zwei Radiusvektoren, die mit einer beliebigen, von der Sonne aus in der Bahnebene gezogenen Geraden die Winkel $N$, $N'$ bilden, in Bewegungsrichtung gezählt. Ferner sei \SourceLeaf{109}$\Pi$ der Winkel, den der Radiusvektor im Perihel mit derselben Geraden bildet, sodass den Radiusvektoren $r$, $r'$ die wahren Anomalien $N-\Pi$, $N'-\Pi$ entsprechen. Schließlich sei $e$ die Exzentrizität und $p$ der Halbparameter. Dann gelten die Gleichungen
\[
\begin{aligned}
\frac{p}{r}&=1+e\cos(N-\Pi)\\
\frac{p}{r'}&=1+e\cos(N'-\Pi),
\end{aligned}
\]
aus denen sich die beiden übrigen Größen bestimmen lassen, wenn außerdem eine der Größen $p$, $e$, $\Pi$ gegeben ist.
\par
Nehmen wir zunächst an, der Halbparameter $p$ sei gegeben. Dann lassen sich die Größen $e$ und $\Pi$ offenbar aus den Gleichungen
\[
\begin{aligned}
e\cos(N-\Pi)&=\frac{p}{r}-1\\
e\cos(N'-\Pi)&=\frac{p}{r'}-1
\end{aligned}
\]
nach Lemma III des vorangehenden Artikels bestimmen. Somit gilt
\[
\begin{aligned}
\operatorname{tang}(N-\Pi)&=\operatorname{cotang}(N'-N)-\frac{r(p-r')}{r'(p-r)\sin(N'-N)}\\[5pt]
\operatorname{tang}(\tfrac12N+\tfrac12N'-\Pi)&=\frac{(r'-r)\operatorname{cotang}\tfrac12(N'-N)}{r'+r-\dfrac{2rr'}{p}}\mathpunct{\cdot}
\end{aligned}
\]

\medskip
\hypertarget{de-native-109-article080}{}\pdfbookmark[2]{80.}{de-article-080}
\begin{center}\textbf{80.}\end{center}
Ist der Winkel $\Pi$ gegeben, so bestimmen sich $p$ und $e$ aus den Gleichungen
\[
\begin{aligned}
p&=\frac{rr'(\cos(N-\Pi)-\cos(N'-\Pi))}{r\cos(N-\Pi)-r'\cos(N'-\Pi)}\\[4pt]
e&=\frac{r'-r}{r\cos(N-\Pi)-r'\cos(N'-\Pi)}\mathpunct{\cdot}
\end{aligned}
\]
Der gemeinsame Nenner dieser Formeln lässt sich in die Form $a\cos(A-\Pi)$ bringen, wobei $a$ und $A$ von $\Pi$ unabhängig sind. Bezeichnet nämlich $H$ einen beliebigen Winkel, so gilt
\[
\begin{aligned}
&r\cos(N-\Pi)-r'\cos(N'-\Pi)\\
&\quad=(r\cos(N-H)-r'\cos(N'-H))\cos(H-\Pi)\\
&\qquad-(r\sin(N-H)-r'\sin(N'-H))\sin(H-\Pi),
\end{aligned}
\]
und der Nenner ist somit $=a\cos(A-\Pi)$, wenn $a$ und $A$ aus den Gleichungen bestimmt werden
\SourceLeaf{110}
\[
\begin{aligned}
r\cos(N-H)-r'\cos(N'-H)&=a\cos(A-H)\\
r\sin(N-H)-r'\sin(N'-H)&=a\sin(A-H).
\end{aligned}
\]
So ergibt sich
\[
\begin{aligned}
p&=\frac{2rr'\sin\tfrac12(N'-N)\sin(\tfrac12N+\tfrac12N'-\Pi)}{a\cos(A-\Pi)}\\[4pt]
e&=\frac{r'-r}{a\cos(A-\Pi)}\mathpunct{\cdot}
\end{aligned}
\]
Diese Formeln sind besonders zweckmäßig, wenn $p$ und $e$ für mehrere Werte von $\Pi$ bei unveränderten $r$, $r'$, $N$, $N'$ berechnet werden sollen. — Bei der Berechnung der Hilfsgrößen $a$ und $A$ kann der Winkel $H$ frei gewählt werden. Daher setzt man zweckmäßigerweise $H=\tfrac12(N+N')$. Die Gleichungen für diese Größen gehen dann über in
\[
\begin{aligned}
(r'-r)\cos\tfrac12(N'-N)&=-a\cos(A-\tfrac12N-\tfrac12N')\\
(r'+r)\sin\tfrac12(N'-N)&=-a\sin(A-\tfrac12N-\tfrac12N').
\end{aligned}
\]
Hat man also den Winkel $A$ aus der Gleichung
\[
\operatorname{tang}(A-\tfrac12N-\tfrac12N')=\frac{r'+r}{r'-r}\operatorname{tang}\tfrac12(N'-N),
\]
bestimmt, so erhält man unmittelbar
\[
e=-\frac{\cos(A-\tfrac12N-\tfrac12N')}{\cos\tfrac12(N'-N)\cos(A-\Pi)}\mathpunct{\cdot}
\]
Die Berechnung des Logarithmus von $\dfrac{r'+r}{r'-r}$ lässt sich durch das schon mehrfach erläuterte Verfahren abkürzen.

\par\Needspace{6\baselineskip}\medskip
\hypertarget{de-native-110-article081}{}\pdfbookmark[2]{81.}{de-article-081}
\begin{center}\textbf{81.}\end{center}
Ist die Exzentrizität $e$ gegeben, so findet man den Winkel $\Pi$ aus der Gleichung
\[
\cos(A-\Pi)=-\frac{\cos(A-\tfrac12N-\tfrac12N')}{e\cos\tfrac12(N'-N)}
\]
nachdem man den Hilfswinkel $A$ aus der Gleichung
\[
\operatorname{tang}(A-\tfrac12N-\tfrac12N')=\frac{r'+r}{r'-r}\operatorname{tang}\tfrac12(N'-N)
\]
bestimmt hat. Die Mehrdeutigkeit, die bei der Bestimmung des Winkels $A-\Pi$ aus seinem Kosinus verbleibt, liegt in der Natur der Aufgabe, die daher zwei verschiedene Lösungen zulassen kann. Welche anzunehmen und welche zu verwerfen ist, muss anhand anderer Angaben entschieden werden. Dazu muss bereits wenigstens ein Näherungswert \SourceLeaf{111}für $\Pi$ bekannt sein. — Sobald $\Pi$ gefunden ist, berechnet man $p$ entweder nach den Formeln
\[
p=r(1+e\cos(N-\Pi))=r'(1+e\cos(N'-\Pi))
\]
oder nach der Formel
\[
p=\frac{2rr'e\sin\tfrac12(N'-N)\sin(\tfrac12N+\tfrac12N'-\Pi)}{r'-r}\mathpunct{\cdot}
\]

\par\Needspace{6\baselineskip}\medskip
\hypertarget{de-native-111-article082}{}\pdfbookmark[2]{82.}{de-article-082}
\begin{center}\textbf{82.}\end{center}
Nehmen wir schließlich an, es seien drei Radiusvektoren $r$, $r'$, $r''$ gegeben, die mit einer beliebigen, von der Sonne aus in der Bahnebene gezogenen Geraden die Winkel $N$, $N'$, $N''$ bilden. Behält man die übrigen Bezeichnungen bei, so erhält man die Gleichungen
\[
\begin{aligned}
&\frac{p}{r}=1+e\cos(N-\Pi)\\[4pt]
\mathrm{I.}\qquad&\frac{p}{r'}=1+e\cos(N'-\Pi)\\[4pt]
&\frac{p}{r''}=1+e\cos(N''-\Pi),
\end{aligned}
\]
aus denen sich $p$, $\Pi$ und $e$ auf verschiedene Arten ermitteln lassen. Will man $p$ vor den übrigen Größen berechnen, so multipliziert man die drei Gleichungen I der Reihe nach mit $\sin(N''-N')$, $-\sin(N''-N)$ und $\sin(N'-N)$. Durch Addition der Produkte ergibt sich nach Lemma I aus Art.\ 78
\[
p=\frac{\sin(N''-N')-\sin(N''-N)+\sin(N'-N)}{\dfrac1r\sin(N''-N')-\dfrac1{r'}\sin(N''-N)+\dfrac1{r''}\sin(N'-N)}\mathpunct{\cdot}
\]
Dieser Ausdruck verdient eine nähere Betrachtung. Der Zähler geht offenbar über in
\[
\begin{aligned}
&=2\sin\tfrac12(N''-N')\cos\tfrac12(N''-N')\\
&\qquad-2\sin\tfrac12(N''-N')\cos(\tfrac12N''+\tfrac12N'-N)\\
&=4\sin\tfrac12(N''-N')\sin\tfrac12(N''-N)\sin\tfrac12(N'-N).
\end{aligned}
\]
Setzt man ferner
\[
\begin{aligned}
r'r''\sin(N''-N')&=n\\
rr''\sin(N''-N)&=n'\\
rr'\sin(N'-N)&=n'',
\end{aligned}
\]
so ist klar, dass $\tfrac12n$, $\tfrac12n'$, $\tfrac12n''$ die Flächeninhalte der Dreiecke zwischen dem zweiten und dritten, dem ersten und dritten beziehungsweise dem ersten und zweiten Radiusvektor sind. Daraus erkennt man leicht, dass in der neuen Formel
\SourceLeaf{112}
\[
p=\frac{4\sin\tfrac12(N''-N')\sin\tfrac12(N''-N)\sin\tfrac12(N'-N)\mathbin{.}rr'r''}{n-n'+n''}
\]
der Nenner das Doppelte des Flächeninhalts des Dreiecks ist, dessen Ecken die Endpunkte der drei Radiusvektoren sind, also die drei Orte des Himmelskörpers im Raum. Liegen diese Orte nahe beieinander, so ist dieser Flächeninhalt stets sehr klein, und zwar von dritter Ordnung, wenn man $N'-N$, $N''-N'$ als kleine Größen erster Ordnung auffasst. Zugleich folgt daraus, dass Fehler in einer oder mehreren der Größen $r$, $r'$, $r''$, $N$, $N'$, $N''$, so gering sie auch sein mögen, einen sehr großen Fehler bei der Bestimmung von $p$ verursachen können. Dieses Verfahren zur Ermittlung der Abmessungen der Bahn kann daher nur dann eine hohe Genauigkeit liefern, wenn die drei heliozentrischen Orte beträchtliche Abstände voneinander haben.

Sobald der Halbparameter $p$ gefunden ist, bestimmt man $e$ und $\Pi$ nach dem Verfahren aus Art.\ 79, indem man zwei beliebige der Gleichungen I miteinander kombiniert.

\par\Needspace{6\baselineskip}\medskip
\hypertarget{de-native-112-article083}{}\pdfbookmark[2]{83.}{de-article-083}
\begin{center}\textbf{83.}\end{center}
Will man bei der Lösung derselben Aufgabe mit der Berechnung des Winkels $\Pi$ beginnen, so verfährt man wie folgt. Wir gehen von den Gleichungen I aus und ziehen die dritte von der zweiten, die dritte von der ersten und die zweite von der ersten ab. So erhalten wir die folgenden drei neuen Gleichungen.
\[
\begin{aligned}
&\frac{\dfrac1{r'}-\dfrac1{r''}}{2\sin\tfrac12(N''-N')}=\frac{e}{p}\sin(\tfrac12N'+\mathpunct{\cdot}\tfrac12N''-\Pi)\\[6pt]
\mathrm{II.}\qquad&\frac{\dfrac1r-\dfrac1{r''}}{2\sin\tfrac12(N''-N)}=\frac{e}{p}\sin(\tfrac12N+\tfrac12N''-\Pi)\\[6pt]
&\frac{\dfrac1r-\dfrac1{r'}}{2\sin\tfrac12(N'-N)}=\frac{e}{p}\sin(\tfrac12N+\tfrac12N'-\Pi).
\end{aligned}
\]
Je zwei dieser Gleichungen liefern nach Lemma II aus Art.\ 78 die Größen $\Pi$ und $\dfrac{e}{p}$. Daraus erhält man mit einer beliebigen der Gleichungen I auch $e$ und $p$. Wendet man die dritte in Art.\ 78, II angegebene Lösung an, so erhält man durch Kombination der ersten mit der dritten der Gleichungen II den folgenden Algorithmus. Man bestimme den Hilfswinkel $\zeta$ aus der Gleichung
\[
\operatorname{tang}\zeta=\frac{\dfrac{r'}r-1}{1-\dfrac{r'}{r''}}\cdot\frac{\sin\tfrac12(N''-N')}{\sin\tfrac12(N'-N)}\mathpunct{\raisebox{.45ex}{,}}
\]
\SourceLeaf{113}dann gilt
\[
\operatorname{tang}(\tfrac14N+\tfrac12N'+\tfrac14N''-\Pi)=\operatorname{tang}(45^0+\zeta)\operatorname{tang}\tfrac14(N''-N).
\]
Vertauscht man den zweiten Ort mit dem ersten oder dem dritten, so erhält man zwei weitere, ganz analoge Lösungen. Da dieses Verfahren weniger bequeme Formeln für $\dfrac{e}{p}$ liefert, bestimmt man $e$ und $p$ besser aus zwei der Gleichungen I nach dem Verfahren aus Art.\ 80. Die Mehrdeutigkeit bei der Bestimmung von $\Pi$ aus dem Tangens des Winkels $\tfrac14N+\tfrac12N'+\tfrac14N''-\Pi$ ist so aufzulösen, dass $e$ positiv wird. Offenbar ergeben sich für $e$ entgegengesetzte Werte, wenn man für $\Pi$ Werte wählt, die sich um $180^0$ unterscheiden. Das Vorzeichen von $p$ ist hingegen von dieser Mehrdeutigkeit unabhängig. Der Wert von $p$ kann nur dann negativ werden, wenn die drei gegebenen Punkte auf dem von der Sonne abgewandten Teil der Hyperbel liegen. Dieser Fall widerspricht den Naturgesetzen und bleibt hier außer Betracht.

Was sich bei Anwendung des ersten Verfahrens aus Art.\ 78, II nach aufwendigeren Substitutionen ergeben würde, lässt sich im vorliegenden Fall bequemer auf folgende Weise gewinnen. Man multipliziere die erste der Gleichungen II mit $\cos\tfrac12(N''-N')$, die dritte mit $\cos\tfrac12(N'-N)$ und ziehe das zweite Produkt vom ersten ab. Bei entsprechender Anwendung von Lemma I aus Art.\ 78\footnote{Dazu setzt man in der zweiten Formel $A=\tfrac12(N''-N')$, $B=\tfrac12N+\tfrac12N''-\Pi$, $C=\tfrac12(N-N'')$.} ergibt sich dann die Gleichung
\[
\begin{aligned}
&\tfrac12\left(\dfrac1{r'}-\dfrac1{r''}\right)\operatorname{cotang}\tfrac12(N''-N')-\tfrac12\left(\dfrac1r-\dfrac1{r'}\right)\operatorname{cotang}\tfrac12(N'-N)\\[4pt]
&\qquad=\frac{e}{p}\sin\tfrac12(N''-N)\cos(\tfrac12N+\tfrac12N''-\Pi).
\end{aligned}
\]
Verbindet man diese Gleichung mit der zweiten der Gleichungen II, so erhält man $\Pi$ und $\dfrac{e}{p}$, und zwar $\Pi$ nach der Formel
\[
\begin{aligned}
&\operatorname{tang}(\tfrac12N+\tfrac12N''-\Pi)\\[4pt]
&\qquad=\frac{\dfrac{r'}r-\dfrac{r'}{r''}}{\left(1-\dfrac{r'}{r''}\right)\operatorname{cotang}\tfrac12(N''-N')-\left(\dfrac{r'}r-1\right)\operatorname{cotang}\tfrac12(N'-N)}\mathpunct{\cdot}
\end{aligned}
\]
Auch daraus lassen sich zwei weitere, ganz analoge Formeln ableiten, indem man den zweiten Ort mit dem ersten oder dem dritten vertauscht.

\par\Needspace{6\baselineskip}\medskip
\hypertarget{de-native-113-article084}{}\pdfbookmark[2]{84.}{de-article-084}
\begin{center}\textbf{84.}\end{center}
Da zwei nach Betrag und Lage gegebene Radiusvektoren zusammen mit einem Bahnelement die ganze Bahn bestimmen, lässt sich aus diesen Angaben auch die \SourceLeaf{114}\emph{Zeit} bestimmen, in der sich der Himmelskörper von einem Radiusvektor zum anderen bewegt. Dabei muss man die Masse des Körpers entweder vernachlässigen oder wenigstens als bekannt ansehen. Wir bleiben bei der ersten Annahme, auf die sich die zweite leicht zurückführen lässt. Umgekehrt ist damit klar, dass zwei nach Betrag und Lage gegebene Radiusvektoren zusammen mit der Zeit, in der der Himmelskörper das dazwischenliegende Bahnstück durchläuft, die ganze Bahn bestimmen. Diese Aufgabe gehört zu den wichtigsten in der Theorie der Bewegung der Himmelskörper. Sie ist recht schwer zu lösen, da der Ausdruck für die Zeit in Abhängigkeit von den Elementen transzendent und überdies recht kompliziert ist. Umso mehr verdient sie es, mit aller Sorgfalt behandelt zu werden. Die später darzustellende Lösung scheint nichts weiter zu wünschen übrig zu lassen. Wir hoffen daher, dass unsere Leser es begrüßen, wenn wir auch die Lösung vor dem Vergessen bewahren, die wir oft benutzt haben, bevor sich jene spätere Lösung ergab. Bei schwierigeren Aufgaben lohnt es sich immer, mehrere Wege einzuschlagen und eine gute Methode auch dann beizubehalten, wenn man einer besseren den Vorzug gibt. Wir beginnen mit der Darstellung dieser früheren Methode.

\par\Needspace{6\baselineskip}\medskip
\hypertarget{de-native-114-article085}{}\pdfbookmark[2]{85.}{de-article-085}
\begin{center}\textbf{85.}\end{center}
Wir behalten die Zeichen $r$, $r'$, $N$, $N'$, $p$, $e$, $\Pi$ in ihrer bisherigen Bedeutung bei. Die Differenz $N'-N$ bezeichnen wir mit $\Delta$ und die Zeit, in der sich der Himmelskörper vom früheren zum späteren Ort bewegt, mit $t$. Ist ein Näherungswert für eine der Größen $p$, $e$, $\Pi$ bekannt, so lassen sich daraus offenbar auch die beiden anderen bestimmen. Anschließend erhält man nach den im ersten Abschnitt erläuterten Methoden die Zeit für die Bewegung vom ersten zum zweiten Ort. Stimmt sie mit der vorgegebenen Zeit $t$ überein, so ist der angenommene Wert von $p$, $e$ oder $\Pi$ der wahre Wert, und die Bahn selbst ist bereits gefunden. Andernfalls wiederholt man die Rechnung mit einem anderen, vom ersten nur wenig verschiedenen Wert. Daraus geht hervor, um wie viel sich die Zeit bei einer kleinen Änderung des Wertes von $p$, $e$ oder $\Pi$ ändert. Durch einfache Interpolation erhält man dann einen verbesserten Wert. Wiederholt man die Rechnung mit diesem Wert, so stimmt die daraus erhaltene Zeit mit der vorgegebenen entweder genau überein oder weicht nur sehr wenig davon ab. Mit weiteren Korrekturen lässt sich daher gewiss eine so genaue Übereinstimmung erzielen, wie es die logarithmischen und trigonometrischen Tafeln erlauben.

Die Aufgabe besteht also nur noch darin, für eine noch völlig unbekannte Bahn wenigstens einen Näherungswert für eine der Größen $p$, $e$, $\Pi$ zu \SourceLeaf{115}bestimmen. Wir geben nun eine Methode an, mit der sich der Wert von $p$ so genau ermitteln lässt, dass er bei kleinen Werten von $\Delta$ keiner weiteren Korrektur bedarf. Damit wird die ganze Bahn schon durch die erste Rechnung mit der Genauigkeit bestimmt, die die gewöhnlichen Tafeln erlauben. Man wird diese Methode wohl nur bei mäßig großen Werten von $\Delta$ benötigen. Wegen der verwickelten Natur der Aufgabe kann man die Bestimmung einer noch völlig unbekannten Bahn kaum anders in Angriff nehmen als mit Beobachtungen, die zeitlich verhältnismäßig nahe beieinanderliegen oder, genauer gesagt, zwischen denen die heliozentrische Bewegung verhältnismäßig klein ist.

\par\Needspace{6\baselineskip}\medskip
\hypertarget{de-native-115-article086}{}\pdfbookmark[2]{86.}{de-article-086}
\begin{center}\textbf{86.}\end{center}
Sei $v-\Pi$ die wahre Anomalie, und bezeichnen wir den zugehörigen unbestimmten oder veränderlichen Radiusvektor mit $\rho$. Der Flächeninhalt des Sektors, den der Himmelskörper in der Zeit $t$ überstreicht, ist $=\tfrac12\int\rho\rho\,\mathrm{d}v$, wobei von $v=N$ bis $v=N'$ integriert wird. Nimmt man $k$ in der Bedeutung, die ihm in Art. 6 gegeben wurde, so gilt also $kt\BareRoot{p}=\int\rho\rho\,\mathrm{d}v$. Bezeichnet $\varphi x$ eine beliebige Funktion von $x$, so liefern bekanntlich die von \textsc{Cotes} entwickelten Formeln immer genauere Näherungen für das Integral $\int\varphi x\mathbin{.}\mathrm{d}x$ von $x=u$ bis $x=u+\Delta$. Die Formeln lauten
\[
\begin{gathered}
\begin{aligned}
&\tfrac12\Delta\{\varphi u+\varphi(u+\Delta)\}\\[4pt]
&\tfrac16\Delta\{\varphi u+4\varphi(u+\tfrac12\Delta)+\varphi(u+\Delta)\}\\[4pt]
&\tfrac18\Delta\{\varphi u+3\varphi(u+\tfrac13\Delta)+3\varphi(u+\tfrac23\Delta)+\varphi(u+\Delta)\}
\end{aligned}\\[4pt]
\text{usw.}
\end{gathered}
\]
\noindent Für unseren Zweck genügen die ersten beiden Formeln.

Für unsere Aufgabe liefert die erste Formel also $\int\rho\rho\,\mathrm{d}v=\tfrac12\Delta(rr+r'r')=\dfrac{\Delta rr'}{\cos2\omega}$, wenn man $\dfrac{r'}r=\operatorname{tang}(45^0+\omega)$ setzt. Damit erhält man als ersten Näherungswert von $\BareRoot{p}$ den Ausdruck $=\dfrac{\Delta rr'}{kt\cos2\omega}$, den wir $=3a$ setzen.

Die zweite Formel liefert die genauere Näherung $\int\rho\rho\,\mathrm{d}v=\tfrac16\Delta(rr+r'r'+4RR)$. Dabei bezeichnet $R$ den Radiusvektor, der zur dazwischenliegenden Anomalie $\tfrac12N+\tfrac12N'-\Pi$ gehört. Drückt man nun $p$ nach der in Art. 82 angegebenen Formel durch $r$, $R$, $r'$, $N$, $N+\tfrac12\Delta$, $N+\Delta$ aus, so erhält man
\[
p=\frac{4\sin\tfrac14\Delta^2\sin\tfrac12\Delta}{\left(\dfrac1r+\dfrac1{r'}\right)\sin\tfrac12\Delta-\dfrac1R\sin\Delta}\mathpunct{\raisebox{.45ex}{,}}
\]
\SourceLeaf{116}und daraus
\[
\begin{aligned}
\frac{\cos\tfrac12\Delta}{R}&=\tfrac12\left(\frac1r+\frac1{r'}\right)-\frac{2\sin\tfrac14\Delta^2}{p}\\[4pt]
&=\frac{\cos\omega}{\BareRoot{(rr'\cos2\omega)}}-\frac{2\sin\tfrac14\Delta^2}{p}\mathpunct{\cdot}
\end{aligned}
\]
Setzt man also
\[
\frac{2\sin\tfrac14\Delta^2\BareRoot{(rr'\cos2\omega)}}{\cos\omega}=\delta,
\]
so erhält man
\[
R=\frac{\cos\tfrac12\Delta\mathbin{.}\BareRoot{(rr'\cos2\omega)}}{\cos\omega\mathbin{.}\left(1-\dfrac{\delta}{p}\right)}\mathpunct{\raisebox{.45ex}{,}}
\]
woraus sich der zweite Näherungswert von $\BareRoot{p}$ ergibt
\[
\BareRoot{p}=a+\frac{2a\cos\tfrac12\Delta^2\cos2\omega^2}{\cos\omega^2\left(1-\dfrac{\delta}{p}\right)^2}=a+\frac{\varepsilon}{\left(1-\dfrac{\delta}{p}\right)^2}\mathpunct{\raisebox{.45ex}{,}}
\]
wenn man $2a\left(\dfrac{\cos\tfrac12\Delta\cos2\omega}{\cos\omega}\right)^2=\varepsilon$ setzt. Schreibt man also $\pi$ für $\BareRoot{p}$, so lässt sich $\pi$ aus der Gleichung $(\pi-a)\left(1-\dfrac{\delta}{\pi\pi}\right)^2=\varepsilon$ bestimmen, die nach dem Ausmultiplizieren vom fünften Grad wäre. Setzen wir $\pi=q+\mu$, wobei $q$ ein Näherungswert von $\pi$ und $\mu$ eine sehr kleine Größe ist, deren Quadrat und höhere Potenzen man vernachlässigen kann.

Diese Substitution ergibt
\[
\begin{aligned}
&(q-a)\left(1-\frac{\delta}{qq}\right)^2\\[4pt]
&\quad+\mu\left\{\left(1-\frac{\delta}{qq}\right)^2+\frac{4\delta(q-a)}{q^3}\left(1-\frac{\delta}{qq}\right)\right\}=\varepsilon,
\end{aligned}
\]
oder
\[
\mu=\frac{\varepsilon q^5-(qq-aq)(qq-\delta)^2}{(qq-\delta)(q^3+3\delta q-4a\delta)}\mathpunct{\raisebox{.45ex}{,}}
\]
und damit
\[
\pi=\frac{\varepsilon q^5+(qq-\delta)(aqq+4\delta q-5a\delta)q}{(qq-\delta)(q^3+3\delta q-4a\delta)}\mathpunct{\cdot}
\]
Für unsere Aufgabe liegt bereits ein Näherungswert von $\pi$ vor, nämlich $=3a$. Setzt man diesen Wert in der vorhergehenden Formel für $q$ ein, so erhält man den verbesserten Wert
\[
\pi=\frac{243a^4\varepsilon+3a(9aa-\delta)(9aa+7\delta)}{(9aa-\delta)(27aa+5\delta)}\mathpunct{\cdot}
\]
Setzt man also $\dfrac{\delta}{27aa}=\beta$ und $\dfrac{\varepsilon}{(1-3\beta)a}=\gamma$, so nimmt die Formel die Gestalt $\pi=\dfrac{a(1+\gamma+21\beta)}{1+5\beta}$ an. Die folgenden fünf Formeln enthalten alle zur Lösung der Aufgabe erforderlichen Rechenschritte.
\[
\begin{aligned}
\mathrm{I.}\qquad&\frac{r'}{r}=\operatorname{tang}(45^0+\omega)\\[6pt]
\mathrm{II.}\qquad&\frac{\Delta rr'}{3kt\cos2\omega}=a
\end{aligned}
\]
\SourceLeaf{117}
\[
\begin{aligned}
\mathrm{III.}\qquad&\frac{2\sin\tfrac14\Delta^2\BareRoot{(rr'\cos2\omega)}}{27aa\cos\omega}=\beta\\[6pt]
\mathrm{IV.}\qquad&\frac{2\cos\tfrac12\Delta^2\cos2\omega^2}{(1-3\beta)\cos\omega^2}=\gamma\\[6pt]
\mathrm{V.}\qquad&\frac{a(1+\gamma+21\beta)}{1+5\beta}=\BareRoot{p}.
\end{aligned}
\]

Begnügt man sich mit etwas geringerer Genauigkeit als der dieser Formeln, so lassen sich noch einfachere Ausdrücke entwickeln. Setzt man $\cos\omega$ und $\cos2\omega=1$ und entwickelt den Wert von $\BareRoot{p}$ in eine Reihe nach Potenzen von $\Delta$, so erhält man nach Vernachlässigung der vierten und höheren Potenzen
\[
\BareRoot{p}=a\left(3-\tfrac12\Delta\Delta+\frac{\Delta\Delta\BareRoot{rr'}}{18aa}\right),
\]
Hier ist $\Delta$ in Teilen des Radius auszudrücken. Setzt man daher $\dfrac{\Delta rr'}{kt}=\BareRoot{p'}$, so ergibt sich
\[
\mathrm{VI.}\qquad p=p'\left(1-\tfrac13\Delta\Delta+\frac{\Delta\Delta\BareRoot{rr'}}{3p'}\right).
\]
Entwickelt man ebenso $\BareRoot{p}$ in eine Reihe nach Potenzen von $\sin\Delta$ und setzt $\dfrac{rr'\sin\Delta}{kt}=\BareRoot{p''}$, so erhält man
\[
\mathrm{VII.}\qquad\BareRoot{p}=\left(1+\frac{\sin\Delta^2\BareRoot{rr'}}{6p''}\right)\BareRoot{p''}
\]
oder
\[
\mathrm{VIII.}\qquad p=p''+\tfrac13\sin\Delta^2\BareRoot{rr'}.
\]
Die Formeln VII und VIII stimmen mit denen überein, die der berühmte \textsc{Euler} in \textit{Theoria motus planetarum et cometarum} [S. 56] angegeben hat. Formel VI stimmt mit derjenigen überein, die in \textit{Recherches et calculs sur la vraie orbite elliptique de la comète de 1769}, S. 80, verwendet wurde.

\par\Needspace{6\baselineskip}\medskip
\hypertarget{de-native-117-article087}{}\pdfbookmark[2]{87.}{de-article-087}
\begin{center}\textbf{87.}\end{center}
Die folgenden Beispiele veranschaulichen die Anwendung der vorhergehenden Rechenvorschriften und lassen zugleich den Grad der Genauigkeit abschätzen.

I. Es sei $\log r=0{,}330\,7640$, $\log r'=0{,}322\,2239$, $\Delta=7^0\,34'\,53''{,}73=27293''{,}73$ und $t=21{,}93391$ Tage. Daraus erhält man $\omega=-33'\,47''{,}90$. Die weitere Rechnung verläuft wie folgt.
\SourceLeaf{118}
\begin{center}

\end{center}
\noindent Dieser Wert von $\log p$ weicht vom wahren Wert um kaum eine Einheit an der siebten Dezimalstelle ab. Formel VI ergibt in diesem Beispiel $\log p=0{,}395\,4822$, Formel VII ergibt $0{,}395\,4780$ und Formel VIII schließlich $0{,}395\,4754$.

II. Es sei $\log r=0{,}428\,2792$, $\log r'=0{,}406\,2033$, $\Delta=62^0\,55'\,16''{,}64$ und $t=259{,}88477$ Tage. Daraus erhält man $\omega=-1^0\,27'\,20''{,}14$, $\log a=9{,}748\,2348$, $\beta=0{,}045\,3511\,4$, $\gamma=1{,}681\,121$, $\log\BareRoot{p}=0{,}219\,8013$ und $\log p=0{,}439\,6026$. Der letzte Wert ist um $211$ Einheiten an der siebten Dezimalstelle zu klein. Der wahre Wert in diesem Beispiel ist nämlich $0{,}439\,6237$. Formel VI ergibt $0{,}436\,8730$, Formel VII ergibt $0{,}415\,9824$ und Formel VIII schließlich $0{,}405\,1103$. Die beiden letzten Werte weichen hier so stark vom wahren Wert ab, dass sie nicht einmal als Näherungen dienen können.

\par\Needspace{6\baselineskip}\medskip
\hypertarget{de-native-118-article088}{}\pdfbookmark[2]{88.}{de-article-088}
\begin{center}\textbf{88.}\end{center}
Die Darstellung der \textit{zweiten} Methode gibt uns Gelegenheit, sehr viele neue und elegante Beziehungen herzuleiten. Da diese Beziehungen bei den verschiedenen Arten von Kegelschnitten verschiedene Formen annehmen, müssen wir jede Art für sich behandeln. Wir beginnen mit der ELLIPSE.

\SourceLeaf{119}Den beiden Orten seien die wahren Anomalien $v$ und $v'$ zugeordnet, wobei $v$ zum zeitlich früheren Ort gehöre. Die zugehörigen exzentrischen Anomalien seien $E$ und $E'$, die zugehörigen Radiusvektoren $r$ und $r'$. Ferner sei $p$ der Halbparameter, $e=\sin\varphi$ die Exzentrizität, $a$ die große Halbachse und $t$ die Zeit, in der die Bewegung vom ersten zum zweiten Ort erfolgt. Schließlich setzen wir $v'-v=2f$, $v'+v=2F$, $E'-E=2g$, $E'+E=2G$ und $a\cos\varphi=\dfrac{p}{\cos\varphi}=b$. Durch Kombination der Formeln V und VI aus Art. 8 erhält man nun leicht die folgenden Gleichungen.
\[
\begin{aligned}
\mathrm{1)}\qquad&b\sin g=\sin f\mathbin{.}\BareRoot{rr'}\\[4pt]
\mathrm{2)}\qquad&b\sin G=\sin F\mathbin{.}\BareRoot{rr'}
\end{aligned}
\]
\[
\begin{aligned}
p\cos g={}&\{\cos\tfrac12v\cos\tfrac12v'\mathbin{.}(1+e)\\[3pt]
&\quad+\sin\tfrac12v\sin\tfrac12v'\mathbin{.}(1-e)\}\BareRoot{rr'}
\end{aligned}
\]
oder
\[
\mathrm{3)}\qquad p\cos g=(\cos f+e\cos F)\BareRoot{rr'}
\]
und ebenso
\[
\mathrm{4)}\qquad p\cos G=(\cos F+e\cos f)\BareRoot{rr'}.
\]
Aus der Kombination der Gleichungen 3 und 4 folgt weiter
\[
\begin{aligned}
\mathrm{5)}\qquad&\cos f\mathbin{.}\BareRoot{rr'}=(\cos g-e\cos G)a\\[4pt]
\mathrm{6)}\qquad&\cos F\mathbin{.}\BareRoot{rr'}=(\cos G-e\cos g)a.
\end{aligned}
\]
Aus Formel III von Art. 8 erhält man
\[
\begin{aligned}
\mathrm{7)}\qquad r'-r&=2ae\sin g\sin G\\[4pt]
r'+r&=2a-2ae\cos g\cos G\\[4pt]
&=2a\sin g^2+2\cos f\cos g\mathbin{.}\BareRoot{rr'},
\end{aligned}
\]
und daraus
\[
\mathrm{8)}\qquad a=\frac{r+r'-2\cos f\cos g\mathbin{.}\BareRoot{rr'}}{2\sin g^2}\mathpunct{\cdot}
\]
Setzen wir
\[
\mathrm{9)}\qquad\frac{\BareRoot{\dfrac{r'}r}+\BareRoot{\dfrac{r}{r'}}}{2\cos f}=1+2l,
\]
so erhalten wir
\[
\mathrm{10)}\qquad a=\frac{2(l+\sin\tfrac12g^2)\cos f\mathbin{.}\BareRoot{rr'}}{\sin g^2}
\]
sowie $\BareRoot{a}=\pm\dfrac{\BareRoot{(2(l+\sin\tfrac12g^2)\cos f\mathbin{.}\BareRoot{rr'})}}{\sin g}\mathpunct{\raisebox{.45ex}{,}}$ wobei das obere oder untere Vorzeichen zu wählen ist, je nachdem, ob $\sin g$ positiv oder negativ ist. Formel XII aus Art. 8 \SourceLeaf{120}liefert die Gleichung
\[
\begin{aligned}
\frac{kt}{a^{3/2}}&=E'-e\sin E'-E+e\sin E\\[4pt]
&=2g-2e\sin g\cos G\\[4pt]
&=2g-\sin2g+2\cos f\sin g\frac{\BareRoot{rr'}}a\mathpunct{\cdot}
\end{aligned}
\]
Setzt man nun in dieser Gleichung für $a$ den Wert aus Gleichung 10 ein und schreibt der Kürze halber
\[
\mathrm{11)}\qquad\frac{kt}{2^{3/2}\cos f^{3/2}(rr')^{3/4}}=m,
\]
so erhält man nach entsprechender Umformung
\[
\mathrm{12)}\qquad\pm m=(l+\sin\tfrac12g^2)^{1/2}+(l+\sin\tfrac12g^2)^{3/2}\left(\frac{2g-\sin2g}{\sin g^3}\right),
\]
Dabei ist vor $m$ das obere oder untere Vorzeichen zu setzen, je nachdem, ob $\sin g$ positiv oder negativ ist.

Liegt die heliozentrische Bewegung zwischen $180^0$ und $360^0$ oder ist allgemeiner $\cos f$ negativ, so wäre die nach Formel 11 bestimmte Größe $m$ imaginär und $l$ negativ. Um dies zu vermeiden, verwenden wir in diesem Fall anstelle der Gleichungen 9 und 11 die folgenden Gleichungen.
\[
\begin{aligned}
\mathrm{9^*)}\qquad&\frac{\BareRoot{\dfrac{r'}r}+\BareRoot{\dfrac{r}{r'}}}{2\cos f}=1-2L\\[8pt]
\mathrm{11^*)}\qquad&\frac{kt}{2^{3/2}(-\cos f)^{3/2}(rr')^{3/4}}=M,
\end{aligned}
\]
Daraus erhalten wir anstelle der Gleichungen 10 und 12 die folgenden Gleichungen.
\[
\begin{aligned}
\mathrm{10^*)}\qquad a&=\frac{-2(L-\sin\tfrac12g^2)\cos f\mathbin{.}\BareRoot{rr'}}{\sin g^2}\\[8pt]
\mathrm{12^*)}\qquad\pm M&=-(L-\sin\tfrac12g^2)^{1/2}+(L-\sin\tfrac12g^2)^{3/2}\left(\frac{2g-\sin2g}{\sin g^3}\right),
\end{aligned}
\]
Das Vorzeichen ist hier auf dieselbe Weise zu wählen wie zuvor.

\par\Needspace{6\baselineskip}\medskip
\hypertarget{de-native-120-article089}{}\pdfbookmark[2]{89.}{de-article-089}
\begin{center}\textbf{89.}\end{center}
Wir haben nun zwei Aufgaben. Zunächst wollen wir die Unbekannte $g$ möglichst bequem aus der transzendenten Gleichung 12 ermitteln, da diese keine direkte Lösung zulässt. Anschließend wollen wir aus dem so gefundenen Winkel $g$ die Elemente selbst ableiten. Zuvor betrachten wir eine Umformung, \SourceLeaf{121}die die Berechnung der Hilfsgröße $l$ oder $L$ erleichtert und außerdem mehrere später herzuleitende Formeln auf eine elegantere Form bringt.

Dazu führen wir den Hilfswinkel $\omega$ ein, der durch die Formel
\[
\BareRoot[4]{\dfrac{r'}{r}}=\operatorname{tang}(45^0+\omega)
\]
bestimmt wird. Damit ergibt sich
\[
\begin{aligned}
\BareRoot{\dfrac{r'}{r}}+\BareRoot{\dfrac{r}{r'}}
&=2+\{\operatorname{tang}(45^0+\omega)-\operatorname{cotang}(45^0+\omega)\}^2\\[4pt]
&=2+4\operatorname{tang}2\omega^2;
\end{aligned}
\]
und daraus folgt
\[
\begin{aligned}
l&=\frac{\sin\tfrac12f^2}{\cos f}+\frac{\operatorname{tang}2\omega^2}{\cos f}\mathpunct{\raisebox{.45ex}{,}}\\[6pt]
L&=-\frac{\sin\tfrac12f^2}{\cos f}-\frac{\operatorname{tang}2\omega^2}{\cos f}\mathpunct{\cdot}
\end{aligned}
\]

\par\Needspace{6\baselineskip}\medskip
\hypertarget{de-native-121-article090}{}\pdfbookmark[2]{90.}{de-article-090}
\begin{center}\textbf{90.}\end{center}
Wir betrachten zuerst den Fall, dass die Lösung der Gleichung 12 einen Wert von $g$ ergibt, der klein genug ist, um $\dfrac{2g-\sin 2g}{\sin g^3}$ in eine Reihe nach Potenzen von $\sin\tfrac12 g$ zu entwickeln. Diesen Ausdruck bezeichnen wir mit $X$. Sein Zähler wird zu
\[
=\dfrac{32}{3}\sin\tfrac12 g^3-\dfrac{16}{5}\sin\tfrac12 g^5-\dfrac47\sin\tfrac12 g^7-\text{usw.}
\]
Der Nenner wird zu
\[
=8\sin\tfrac12 g^3-12\sin\tfrac12 g^5+3\sin\tfrac12 g^7+\text{usw.}
\]
Daher erhält $X$ die Form
\[
\dfrac43+\dfrac85\sin\tfrac12 g^2+\dfrac{64}{35}\sin\tfrac12 g^4+\text{usw.}
\]
Um das Bildungsgesetz der Koeffizienten zu finden, differenzieren wir die Gleichung $X\sin g^3=2g-\sin 2g$ und erhalten
\[
3X\cos g\sin g^2+\sin g^3\dfrac{\mathrm{d}X}{\mathrm{d}g}=2-2\cos 2g=4\sin g^2;
\]
Setzen wir ferner $\sin\tfrac12 g^2=x$, so ergibt sich $\dfrac{\mathrm{d}x}{\mathrm{d}g}=\tfrac12\sin g$, woraus folgt
\[
\dfrac{\mathrm{d}X}{\mathrm{d}x}=\dfrac{8-6X\cos g}{\sin g^2}=\dfrac{4-3X(1-2x)}{2x(1-x)}\mathpunct{\raisebox{.45ex}{,}}
\]
und daher
\[
(2x-2xx)\dfrac{\mathrm{d}X}{\mathrm{d}x}=4-(3-6x)X.
\]
\SourceLeaf{122}Setzen wir also
\[
X=\tfrac43(1+\alpha x+\beta xx+\gamma x^3+\delta x^4+\text{usw.}),
\]
so erhalten wir die Gleichung
\[
\begin{gathered}
\tfrac83\{\alpha x+(2\beta-\alpha)xx+(3\gamma-2\beta)x^3+(4\delta-3\gamma)x^4+\text{usw.}\}
\\[4pt]
=(8-4\alpha)x+(8\alpha-4\beta)xx+(8\beta-4\gamma)x^3+(8\gamma-4\delta)x^4+\text{usw.},
\end{gathered}
\]
die eine Identität sein muss. Daraus folgt $\alpha=\tfrac65$, $\beta=\tfrac87\alpha$, $\gamma=\tfrac{10}{9}\beta$, $\delta=\tfrac{12}{11}\gamma$ usw. Das Bildungsgesetz ist ersichtlich. Wir erhalten somit
\[
\begin{aligned}
X={}&\tfrac43+\dfrac{4\mathbin{.}6}{3\mathbin{.}5}x+\dfrac{4\mathbin{.}6\mathbin{.}8}{3\mathbin{.}5\mathbin{.}7}xx+\dfrac{4\mathbin{.}6\mathbin{.}8\mathbin{.}10}{3\mathbin{.}5\mathbin{.}7\mathbin{.}9}x^3
\\[4pt]
&+\dfrac{4\mathbin{.}6\mathbin{.}8\mathbin{.}10\mathbin{.}12}{3\mathbin{.}5\mathbin{.}7\mathbin{.}9\mathbin{.}11}x^4+\text{usw.}
\end{aligned}
\]

Diese Reihe lässt sich in den folgenden Kettenbruch umformen.
\[
X=\cfrac{\tfrac43}{1-\cfrac{\tfrac65x}{1+\cfrac{\tfrac{2}{5\mathbin{.}7}x}{1-\cfrac{\tfrac{5\mathbin{.}8}{7\mathbin{.}9}x}{1-\cfrac{\tfrac{1\mathbin{.}4}{9\mathbin{.}11}x}{1-\cfrac{\tfrac{7\mathbin{.}10}{11\mathbin{.}13}x}{1-\cfrac{\tfrac{3\mathbin{.}6}{13\mathbin{.}15}x}{1-\cfrac{\tfrac{9\mathbin{.}12}{15\mathbin{.}17}x}{1-\text{usw.}}}}}}}}}
\]
Das Bildungsgesetz der Koeffizienten $\tfrac65$, $-\tfrac{2}{5\mathbin{.}7}$, $\tfrac{5\mathbin{.}8}{7\mathbin{.}9}$, $\tfrac{1\mathbin{.}4}{9\mathbin{.}11}$ usw. ist ersichtlich. Das $n^{\mathrm{te}}$ Glied dieser Reihe hat für gerades $n$ den Wert $=\dfrac{(n-3)n}{(2n+1)(2n+3)}$, für ungerades $n$ den Wert $=\dfrac{(n+2)(n+5)}{(2n+1)(2n+3)}$. Eine weitere Ausarbeitung dieses Gegenstands\HistoricalNoteEight{Siehe Band III, S. 135.]} würde zu weit von unserem Vorhaben abführen. Setzen wir nun
\[
\cfrac{x}{1+\cfrac{\tfrac{2}{5\mathbin{.}7}x}{1-\cfrac{\tfrac{5\mathbin{.}8}{7\mathbin{.}9}x}{1-\cfrac{\tfrac{1\mathbin{.}4}{9\mathbin{.}11}x}{1-\text{usw.}}}}}=x-\xi,
\]
\SourceLeaf{123}so ergibt sich $X=\dfrac{1}{\frac34-\frac{9}{10}(x-\xi)}\mathpunct{\raisebox{.45ex}{,}}$ und $\xi=x-\frac56+\frac{10}{9X}\mathpunct{\raisebox{.45ex}{,}}$ oder
\[
\xi=\dfrac{\sin g^3-\frac34(2g-\sin 2g)(1-\frac65\sin\frac12 g^2)}{\frac{9}{10}(2g-\sin 2g)}\mathpunct{\cdot}
\]

Der Zähler dieses Ausdrucks ist von siebter Ordnung, der Nenner von dritter Ordnung und somit $\xi$ von vierter Ordnung, wenn man $g$ als Größe erster Ordnung beziehungsweise $x$ als Größe zweiter Ordnung auffasst. Daraus folgt, dass diese Formel zur genauen numerischen Berechnung von $\xi$ ungeeignet ist, wenn $g$ keinen besonders großen Winkel bezeichnet. Für diesen Zweck eignen sich dann die folgenden Formeln. Sie unterscheiden sich durch die veränderte Reihenfolge der Zähler in den gebrochenen Koeffizienten. Die erste lässt sich ohne Schwierigkeit aus dem angesetzten Wert von $x-\xi$ herleiten\footnote{Die Herleitung der zweiten setzt einige weniger naheliegende Umformungen voraus, die bei anderer Gelegenheit [Band III, S. 137] erläutert werden.
\par [Handschriftliche Bemerkung:] Es ergibt sich
\[
\xi=\dfrac{2}{35}xx\dfrac{1+\frac{2\mathbin{.}8}{9}x+\frac{3\mathbin{.}8\mathbin{.}10}{9\mathbin{.}11}xx+\frac{4\mathbin{.}8\mathbin{.}10\mathbin{.}12}{9\mathbin{.}11\mathbin{.}13}x^3+\text{usw.}}{1+\frac65x+\frac{6\mathbin{.}8}{5\mathbin{.}7}xx+\frac{6\mathbin{.}8\mathbin{.}10}{5\mathbin{.}7\mathbin{.}9}x^3+\text{usw.}}\mathpunct{\cdot}
\]
Setzt man also $1+\frac{2\mathbin{.}8}{9}x+\frac{3\mathbin{.}8\mathbin{.}10}{9\mathbin{.}11}xx+\text{usw.}=A$, so ergibt sich $\xi=\dfrac{\frac{2}{35}Axx(1-\frac65x)}{1-\frac{12}{175}Axx}\mathpunct{\cdot}$ Ferner gilt
\[
A=(1-x)^{-\frac32}\left(1+\frac{1\mathbin{.}5}{2\mathbin{.}9}x+\frac{1\mathbin{.}3\mathbin{.}5\mathbin{.}7}{2\mathbin{.}4\mathbin{.}9\mathbin{.}11}xx+\text{usw.}\right).
\]
}:
\[
\mathrm{13)}\qquad \xi=\cfrac{\tfrac{2}{35}xx}{1+\tfrac{2}{35}x-\cfrac{\tfrac{40}{63}x}{1-\cfrac{\tfrac{4}{99}x}{1-\cfrac{\tfrac{70}{143}x}{1-\cfrac{\tfrac{18}{195}x}{1-\cfrac{\tfrac{108}{255}x}{1-\text{usw.}}}}}}}
\]
oder
\[
\xi=\cfrac{\tfrac{2}{35}xx}{1-\tfrac{18}{35}x-\cfrac{\tfrac{4}{63}x}{1-\cfrac{\tfrac{40}{99}x}{1-\cfrac{\tfrac{18}{143}x}{1-\cfrac{\tfrac{70}{195}x}{1-\cfrac{\tfrac{40}{255}x}{1-\text{usw.}}}}}}}
\]
\SourceLeaf{124}Die dritte diesem Werk beigefügte Tafel enthält für alle Werte von $x$ von 0 bis 0,3 in Schritten von einem Tausendstel die zugehörigen, auf sieben Dezimalstellen berechneten Werte von $\xi$. Die Tafel zeigt auf den ersten Blick, wie klein $\xi$ bei mäßigen Werten von $g$ ist. So gilt etwa für $E'-E=10^0$ oder $g=5^0$, wo $x=0{,}00190$ ist, der Wert $\xi=0{,}000\ 0002$. Eine weitere Fortsetzung der Tafel wäre überflüssig gewesen, denn dem letzten Eintrag $x=0{,}3$ entspricht $g=66^0 25'$ oder $E'-E=132^0 50'$. Die dritte Spalte der Tafel enthält Werte von $\xi$, die negativen Werten von $x$ entsprechen. Sie wird weiter unten an der entsprechenden Stelle erläutert.

\par\Needspace{6\baselineskip}\medskip
\hypertarget{de-native-124-article091}{}\pdfbookmark[2]{91.}{de-article-091}
\begin{center}\textbf{91.}\end{center}
In Gleichung 12 ist in dem hier betrachteten Fall offenbar das obere Vorzeichen zu wählen. Durch Einführung der Größe $\xi$ erhält diese Gleichung die Form
\[
m=(l+x)^{\frac12}+\dfrac{(l+x)^{\frac32}}{\frac34-\frac{9}{10}(x-\xi)}\mathpunct{\cdot}
\]
Setzen wir also $\BareRoot{(l+x)}=\dfrac{m}{y}\mathpunct{\raisebox{.45ex}{,}}$ und
\[
\mathrm{14)}\qquad \dfrac{mm}{\frac56+l+\xi}=h,
\]
so ergibt sich nach der Umformung
\[
\mathrm{15)}\qquad h=\dfrac{(y-1)yy}{y+\frac13}\mbox{\HistoricalDisplayNoteMark}.
\]
\noindent\HistoricalDisplayNoteText{Handschriftliche Bemerkung:]
\[
y-1=\dfrac{l+x}{\frac34-\frac{9}{10}(x-\xi)}
\]
\[
y=1+\frac{10}{9}h-\frac{110}{81}hh+\frac{2410}{729}h^3-\text{usw.}
\]
\[
yy=1+\frac{20}{9}h-\frac{40}{27}hh+\frac{2620}{729}h^3-\text{usw.}
\]
\[
\dfrac{1}{yy}=1-\frac{20}{9}h+\frac{520}{81}hh-\frac{5140}{243}h^3+\text{usw.}
\]
}Dürfen wir also $h$ als bekannte Größe betrachten, so lässt sich daraus $y$ durch die kubische Gleichung bestimmen, und anschließend gilt
\[
\mathrm{16)}\qquad x=\dfrac{mm}{yy}-l.
\]
Obwohl $h$ die noch unbekannte Größe $\xi$ enthält, darf man diese in der \SourceLeaf{125}ersten Näherung vernachlässigen und für $h$ den Wert $\dfrac{mm}{\frac56+l}\mathpunct{\raisebox{.45ex}{,}}$ ansetzen, denn $\xi$ ist in dem betrachteten Fall gewiss stets sehr klein. Aus den Gleichungen 15 und 16 erhält man dann $y$ und $x$. Aus Tafel III entnimmt man zu $x$ den Wert von $\xi$ und erhält damit nach Formel 14 den korrigierten Wert von $h$. Wiederholt man mit diesem Wert dieselbe Rechnung, so erhält man korrigierte Werte für $y$ und $x$. Diese weichen in der Regel so wenig von den vorigen ab, dass der erneut aus Tafel III entnommene Wert von $\xi$ mit dem ersten übereinstimmt. Andernfalls muss man die Rechnung wiederholen, bis sich dieser Wert nicht mehr ändert. Sobald $x$ bestimmt ist, erhält man $g$ aus der Formel $\sin\tfrac12 g^2=x$.

Diese Regeln gelten für den ersten Fall, in dem $\cos f$ positiv ist. Im anderen Fall, in dem er negativ ist, setzen wir $\BareRoot{(L-x)}=\dfrac{M}{Y}$ und
\[
\mathrm{14}^{\ast}\mathrm{)}\qquad \dfrac{MM}{L-\frac56-\xi}=H,
\]
womit Gleichung $12^{\ast}$ nach der Umformung in die folgende übergeht
\[
\mathrm{15}^{\ast}\mathrm{)}\qquad H=\dfrac{(Y+1)YY}{Y-\frac13}\mathpunct{\cdot}
\]
Mit dieser kubischen Gleichung lässt sich also $Y$ aus $H$ bestimmen. Daraus ergibt sich wiederum $x$ nach der Gleichung
\[
\mathrm{16}^{\ast}\mathrm{)}\qquad x=L-\dfrac{MM}{YY}\mathpunct{\cdot}
\]
In der ersten Näherung erhält $H$ den Wert $\dfrac{MM}{L-\frac56}\mathpunct{\raisebox{.45ex}{;}}$ mit dem Wert von $x$, den man daraus nach den Gleichungen $15^{\ast}$ und $16^{\ast}$ gewinnt, entnimmt man Tafel III den Wert von $\xi$. Damit erhält man nach Formel $14^{\ast}$ den korrigierten Wert von $H$, mit dem man die Rechnung in gleicher Weise wiederholt. Schließlich bestimmt man aus $x$ den Winkel $g$ ebenso wie im ersten Fall.

\par\Needspace{6\baselineskip}\medskip
\hypertarget{de-native-125-article092}{}\pdfbookmark[2]{92.}{de-article-092}
\begin{center}\textbf{92.}\end{center}
Obwohl die Gleichungen 15 und $15^{\ast}$ in manchen Fällen drei reelle Wurzeln haben können, ist stets eindeutig, welche davon für unsere Aufgabe zu wählen ist. Da $h$ offenbar positiv ist, folgt aus der Theorie der Gleichungen leicht, dass Gleichung 15 genau eine positive Wurzel und daneben entweder zwei imaginäre oder zwei negative Wurzeln hat. Da $y=\dfrac{m}{\BareRoot{(l+x)}}$ notwendig positiv ist, bleibt hier offenbar keine Unsicherheit \SourceLeaf{126}bestehen. Was Gleichung $15^{\ast}$ betrifft, so bemerken wir zunächst, dass $L$ notwendig größer als 1 ist. Das lässt sich leicht zeigen, indem man die in Art. 89 angegebene Gleichung in die Form $L=1+\dfrac{\cos\tfrac12 f^2}{-\cos f}+\dfrac{\operatorname{tang}2\omega^2}{-\cos f}$ bringt. Setzt man ferner in Gleichung $12^{\ast}$ für $M$ den Ausdruck $Y\BareRoot{(L-x)}$ ein, so erhält man $Y+1=(L-x)X$ und damit
\[
\begin{aligned}
Y+1>(1-x)X>{}&\tfrac43+\dfrac{4}{3\mathbin{.}5}x+\dfrac{4\mathbin{.}6}{3\mathbin{.}5\mathbin{.}7}xx
\\[4pt]
&+\dfrac{4\mathbin{.}6\mathbin{.}8}{3\mathbin{.}5\mathbin{.}7\mathbin{.}9}x^3+\text{usw.}>\tfrac43,
\end{aligned}
\]
also $Y>\tfrac13$. Setzen wir also $Y=\tfrac13+Y'$, so muss $Y'$ positiv sein, und Gleichung $15^{\ast}$ geht über in
\[
Y'^3+2Y'Y'+(1-H)Y'+\tfrac{4}{27}-\tfrac29H=0,
\]
Diese Gleichung kann, wie sich aus der Theorie der Gleichungen leicht zeigen lässt, höchstens eine positive Wurzel haben. Daraus folgt, dass Gleichung $15^{\ast}$ genau eine Wurzel hat, die größer als $\tfrac13$ ist\footnote{Sofern wir voraussetzen, dass die Aufgabe tatsächlich lösbar ist.}. Diese Wurzel ist für unsere Aufgabe zu wählen, die übrigen bleiben außer Betracht\HistoricalNoteDouble{Handschriftliche Bemerkung:] Die Gleichung $15^{\ast}$ hat
\par 1) Eine reelle negative Wurzel, wenn $H$ zwischen den Grenzen 0 und $\dfrac{+1+\BareRoot{5}}{6}$ liegt, nebst zwei imaginären.
\par 2) Drei reelle Wurzeln, darunter eine positive, wenn $H$ zwischen $\dfrac{+1-\BareRoot{5}}{6}$ und 0 liegt.
\par 3) Eine reelle positive Wurzel und zwei imaginäre für $H$ zwischen $-\infty$ und $\dfrac{+1-\BareRoot{5}}{6}\mathpunct{\cdot}$
\par 4) Drei reelle Wurzeln, darunter eine negative für $H$ zwischen $\dfrac{+1+\BareRoot{5}}{6}$ und $+\infty$.
\par Offenbar kann also nur von Fall 4 hier die Rede sein, wo sich zwei positive Wurzeln finden. Eine davon ist hier stets kleiner als $\dfrac{-1+\BareRoot{5}}{6}\mathpunct{\raisebox{.45ex}{,}}$ die andere größer. Daher kommt nur die letztere infrage.
\par Nach dem im Text angegebenen Verfahren ist klar, dass die letzte Gleichung nur dann zwei positive Wurzeln haben könnte, wenn zugleich $1-H$ negativ und $\tfrac{4}{27}-\tfrac29H$ positiv wäre. Das ist offenbar unmöglich, da $\tfrac{4}{27}-\tfrac29H=\tfrac29(1-H)-\tfrac{2}{27}$.
}.

\par\Needspace{6\baselineskip}\medskip
\hypertarget{de-native-126-article093}{}\pdfbookmark[2]{93.}{de-article-093}
\begin{center}\textbf{93.}\end{center}
Um die Lösung der Gleichung 15 in den praktisch häufigsten Fällen möglichst bequem zu machen, fügen wir am Ende dieses Werkes eine besondere Tafel (Tafel II) bei. Sie gibt für Werte von $h$ von 0 bis 0,6 die entsprechenden Logarithmen von $yy$ an, die mit größter Sorgfalt auf sieben Dezimalstellen berechnet sind. Das Argument $h$ wächst von 0 bis 0,04 in Schritten von einem Zehntausendstel, wodurch die zweiten Differenzen von $\log yy$ zum \SourceLeaf{127}Verschwinden gebracht werden. In diesem Teil der Tafel genügt daher die einfache Interpolation. Da die Tafel bei gleicher Schrittweite über den gesamten Bereich sehr umfangreich geworden wäre, musste sie von $h=0{,}04$ bis zum Ende in Schritten von nur einem Tausendstel fortgeführt werden. In diesem letzten Teil muss man daher die zweiten Differenzen berücksichtigen, wenn man Fehler von einigen Einheiten in der siebten Stelle vermeiden will. In der Praxis kommen übrigens kleinere Werte von $h$ bei Weitem am häufigsten vor.

Sowohl Gleichung 15 bei Überschreitung der Tafelgrenze durch $h$ als auch Gleichung $15^{\ast}$ lassen sich ohne Schwierigkeit nach der indirekten Methode oder nach anderen hinreichend bekannten Methoden lösen. Es sei noch bemerkt, dass ein kleiner Wert von $g$ nur bei sehr exzentrischen Bahnen mit einem negativen Wert von $\cos f$ vereinbar ist, wie sich unmittelbar aus Gleichung 20 ergibt, die weiter unten in Art. 95 angegeben wird\footnote{Aus dieser Gleichung geht hervor, dass für negatives $\cos f$ der Winkel $\varphi$ jedenfalls größer sein muss als $90^0-g$.}.

\par\Needspace{6\baselineskip}\medskip
\hypertarget{de-native-127-article094}{}\pdfbookmark[2]{94.}{de-article-094}
\begin{center}\textbf{94.}\end{center}
Die Behandlung der Gleichungen 12 und $12^{\ast}$, wie sie in Art. 91, 92 und 93 erläutert wurde, beruht auf der Annahme, dass der Winkel $g$ nicht zu groß ist und jedenfalls unter der Grenze $66^0\,25'$ liegt, über die wir Tafel III nicht hinausführen. Ist diese Annahme nicht erfüllt, so erfordern die Gleichungen kein derart aufwendiges Verfahren. Sie lassen sich dann \textit{in unveränderter Form} stets sehr sicher und bequem durch Probieren lösen. \textit{Sicher}, weil man den Wert des Ausdrucks $\dfrac{2g-\sin 2g}{\sin g^3}\mathpunct{\raisebox{.45ex}{,}}$ in dem $2g$ selbstverständlich in Teilen des Radius auszudrücken ist, für größere Werte von $g$ mithilfe trigonometrischer Tafeln \textit{mit voller Genauigkeit} berechnen kann, was bei einem kleinen Winkel $g$ nicht möglich ist. \textit{Bequem}, weil man heliozentrische Orte mit so großem Abstand voneinander wohl kaum je zur Bestimmung einer noch völlig unbekannten Bahn verwenden wird und sich bei irgendeiner Kenntnis der Bahn ein Näherungswert für $g$ nahezu mühelos nach Gleichung 1 oder 3 in Art. 88 ergibt. Aus dem Näherungswert von $g$ erhält man schließlich stets mit wenigen Versuchen den korrigierten Wert, der Gleichung 12 oder $12^{\ast}$ mit jeder gewünschten Genauigkeit genügt. Wenn die beiden gegebenen heliozentrischen Orte mehr als einen vollen Umlauf umfassen, muss man übrigens bedenken, dass die exzentrische Anomalie ebenso viele volle Umläufe vollendet haben wird. Die Winkel $E'-E$ und $v'-v$ liegen daher \SourceLeaf{128}entweder beide zwischen 0 und $360^0$ oder beide zwischen entsprechenden Vielfachen eines Vollkreises, und folglich liegen $f$ und $g$ entweder beide zwischen 0 und $180^0$ oder zwischen entsprechenden Vielfachen eines Halbkreises. Wäre schließlich die Bahn völlig unbekannt, sodass es ungewiss bliebe, ob der Himmelskörper beim Übergang vom ersten Radiusvektor zum zweiten nur einen Teil eines Umlaufs zurückgelegt oder darüber hinaus einen oder mehrere volle Umläufe vollendet hat, so könnte unsere Aufgabe bisweilen mehrere verschiedene Lösungen zulassen. Wir gehen hier über diesen Fall hinweg, da er in der Praxis kaum je vorkommen wird.

\par\Needspace{10\baselineskip}\medskip
\hypertarget{de-native-128-article095}{}\pdfbookmark[2]{95.}{de-article-095}
\begin{center}\textbf{95.}\end{center}
Wir kommen zur zweiten Aufgabe, der Bestimmung der Elemente aus dem gefundenen Winkel $g$. Die große Halbachse erhält man sogleich aus den Formeln 10 und $10^{\ast}$. An ihrer Stelle lassen sich auch die folgenden Formeln verwenden.
\[
\begin{aligned}
\mathrm{17)}\qquad a&=\dfrac{2mm\cos f\mathpunct{.}\BareRoot{rr'}}{yy\sin g^2}=\dfrac{kktt}{4yyrr'\cos f^2\sin g^2}\\[6pt]
\mathrm{17}^{\ast}\mathrm{)}\qquad a&=\dfrac{-2MM\cos f\mathpunct{.}\BareRoot{rr'}}{YY\sin g^2}=\dfrac{kktt}{4YYrr'\cos f^2\sin g^2}\mathpunct{\cdot}
\end{aligned}
\]
Die kleine Halbachse $b=\BareRoot{ap}$ erhält man aus Gleichung 1, die in Verbindung mit den vorhergehenden Gleichungen Folgendes ergibt
\[
\begin{aligned}
\mathrm{18)}\qquad p&=\left(\dfrac{yrr'\sin 2f}{kt}\right)^2\\[6pt]
\mathrm{18}^{\ast}\mathrm{)}\qquad p&=\left(\dfrac{Yrr'\sin 2f}{kt}\right)^2\mathpunct{\cdot}
\end{aligned}
\]
Der Flächeninhalt des elliptischen Sektors zwischen den beiden Radiusvektoren und dem Ellipsenbogen ist $=\frac12 kt\BareRoot{p}$, der des Dreiecks zwischen denselben Radiusvektoren und der Sehne $=\frac12 rr'\sin 2f$. Das Verhältnis des Sektors zum Dreieck ist daher $y:1$ oder $Y:1$. Diese Beobachtung ist von größter Bedeutung und veranschaulicht zugleich die Gleichungen 12 und $12^{\ast}$ besonders schön. Man sieht nämlich, dass in Gleichung 12 die Terme $m$, $(l+x)^{\frac12}$, $X(l+x)^{\frac32}$ und in Gleichung $12^{\ast}$ die Terme $M$, $(L-x)^{\frac12}$, $X(L-x)^{\frac32}$ jeweils dem Flächeninhalt des Sektors (zwischen den Radiusvektoren und dem Ellipsenbogen), des Dreiecks (zwischen den Radiusvektoren und der Sehne) und des Segments (zwischen dem Bogen und der Sehne) proportional sind. Denn der erste Flächeninhalt ist offensichtlich gleich der Summe oder der Differenz der beiden übrigen, je nachdem, ob $v'-v$ zwischen 0 und $180^0$ oder zwischen $180^0$ und $360^0$ liegt. Ist $v'-v$ größer als $360^0$, so muss man für jeden vollen Umlauf in dieser Bewegung zum Flächeninhalt des \SourceLeaf{129}Sektors und ebenso zu dem des Segments den Flächeninhalt der ganzen Ellipse hinzurechnen.

Da $b$ den Wert $=a\cos\varphi$ hat, folgt aus der Verbindung der Gleichungen 1, 10 und $10^{\ast}$ ferner
\[
\begin{aligned}
\mathrm{19)}\qquad \cos\varphi&=\dfrac{\sin g\operatorname{tang}f}{2(l+\sin\frac12 g^2)}\\[6pt]
\mathrm{19}^{\ast}\mathrm{)}\qquad \cos\varphi&=\dfrac{-\sin g\operatorname{tang}f}{2(L-\sin\frac12 g^2)}\mathpunct{\raisebox{.45ex}{,}}
\end{aligned}
\]
Setzt man für $l$ und $L$ ihre Werte aus Art. 89 ein, so ergibt sich daraus
\[
\mathrm{20)}\qquad \cos\varphi=\dfrac{\sin f\sin g}{1-\cos f\cos g+2\operatorname{tang}2\omega^2}\mathpunct{\cdot}
\]
Für die genaue Berechnung der Exzentrizität eignet sich diese Formel bei kleinen Werten der Exzentrizität nicht. Aus ihr lässt sich leicht die folgende, besser geeignete Formel ableiten.
\[
\mathrm{21)}\qquad \operatorname{tang}\tfrac12\varphi^2=\dfrac{\sin\frac12(f-g)^2+\operatorname{tang}2\omega^2}{\sin\frac12(f+g)^2+\operatorname{tang}2\omega^2}\mathpunct{\raisebox{.45ex}{,}}
\]
Durch Multiplikation von Zähler und Nenner mit $\cos 2\omega^2$ kann man ihr auch die folgende Form geben.
\[
\mathrm{22)}\qquad \operatorname{tang}\tfrac12\varphi^2=\dfrac{\sin\frac12(f-g)^2+\cos\frac12(f-g)^2\sin 2\omega^2}{\sin\frac12(f+g)^2+\cos\frac12(f+g)^2\sin 2\omega^2}\mathpunct{\cdot}
\]
Mit beiden Formeln (gegebenenfalls unter Verwendung von Hilfswinkeln, deren Tangenten bei der ersten Formel $\dfrac{\operatorname{tang}2\omega}{\sin\frac12(f-g)}\mathpunct{\raisebox{.45ex}{,}}$ $\dfrac{\operatorname{tang}2\omega}{\sin\frac12(f+g)}$ oder bei der zweiten Formel $\dfrac{\sin 2\omega}{\operatorname{tang}\frac12(f-g)}\mathpunct{\raisebox{.45ex}{,}}$ $\dfrac{\sin 2\omega}{\operatorname{tang}\frac12(f+g)}$ sind) lässt sich der Winkel $\varphi$ stets mit voller Genauigkeit bestimmen.

Zur Bestimmung des Winkels $G$ kann man die folgende Formel verwenden. Sie folgt unmittelbar aus der Verbindung der Gleichungen 5 und 7 mit der auf die letztere folgenden unnummerierten Gleichung.
\[
\mathrm{23)}\qquad \operatorname{tang}G=\dfrac{(r'-r)\sin g}{(r'+r)\cos g-2\cos f\mathpunct{.}\BareRoot{rr'}}\mathpunct{\raisebox{.45ex}{,}}
\]
Führt man $\omega$ ein, so erhält man daraus leicht
\[
\mathrm{24)}\qquad \operatorname{tang}G=\dfrac{\sin g\sin 2\omega}{\cos 2\omega^2\sin\frac12(f-g)\sin\frac12(f+g)+\sin 2\omega^2\cos g}\mathpunct{\cdot}
\]
Die verbleibende Mehrdeutigkeit lässt sich mithilfe von Gleichung 7 leicht auflösen. Sie zeigt, dass $G$ zwischen 0 und $180^0$ oder zwischen $180^0$ und $360^0$ zu wählen ist, je nachdem, ob der Zähler in diesen beiden Formeln positiv oder negativ ist.

\SourceLeaf{130}Aus der Verbindung von Gleichung 3 mit den folgenden Gleichungen, die sich unmittelbar aus Gleichung II in Art. 8 ergeben,
\[
\begin{aligned}
\dfrac1r-\dfrac1{r'}&=\dfrac{2e}{p}\sin f\sin F\\[6pt]
\dfrac1r+\dfrac1{r'}&=\dfrac2p+\dfrac{2e}{p}\cos f\cos F,
\end{aligned}
\]
erhält man ohne Mühe die folgende Formel.
\[
\mathrm{25)}\qquad \operatorname{tang}F=\dfrac{(r'-r)\sin f}{2\cos g\mathpunct{.}\BareRoot{rr'}-(r'+r)\cos f}\mathpunct{\raisebox{.45ex}{,}}
\]
Führt man in ihr den Winkel $\grave{\omega}$ ein, so ergibt sich
\[
\mathrm{26)}\qquad \operatorname{tang}F=\dfrac{\sin f\sin 2\omega}{\cos 2\omega^2\sin\frac12(f-g)\sin\frac12(f+g)-\sin 2\omega^2\cos f}\mathpunct{\cdot}
\]
Die Mehrdeutigkeit wird hier ebenso wie zuvor aufgehoben. — Sobald die Winkel $F$ und $G$ gefunden sind, erhält man $v=F-f$, $v'=F+f$, womit die Lage des Perihels bekannt \raisebox{.45ex}{.}ist. Ferner erhält man $E=G-g$, $E'=G+g$. Schließlich hat die mittlere Bewegung während der Zeit $t$ den Wert $=\dfrac{kt}{a^{\frac32}}=2g-2e\cos G\sin g$. Die Übereinstimmung dieser Ausdrücke dient zur Kontrolle der Rechnung. Die Epoche der mittleren Anomalie für den Zeitpunkt in der Mitte zwischen den beiden gegebenen Zeitpunkten ist $G-e\sin G\cos g$ und kann nach Belieben auf jeden anderen Zeitpunkt übertragen werden. Noch etwas bequemer ist es, die mittleren Anomalien für die beiden gegebenen Zeitpunkte mit den Formeln $E-e\sin E$ und $E'-e\sin E'$ zu berechnen und ihre Differenz zur Kontrolle der Rechnung mit $\dfrac{kt}{a^{\frac32}}$ zu vergleichen.

\par\Needspace{6\baselineskip}\medskip
\hypertarget{de-native-130-article096}{}\pdfbookmark[2]{96.}{de-article-096}
\begin{center}\textbf{96.}\end{center}
Die im vorhergehenden Artikel angegebenen Gleichungen sind so elegant, dass sie nichts weiter zu wünschen übrig zu lassen scheinen. Dennoch lassen sich einige andere Formeln herleiten, mit denen man die Bahnelemente noch eleganter und bequemer bestimmt. Die Herleitung dieser Formeln ist allerdings etwas weniger naheliegend.

Wir greifen die folgenden Gleichungen aus Art. 8 wieder auf und geben ihnen der Einfachheit halber neue Nummern.
\[
\mathrm{I.}\qquad \sin\tfrac12 v\mathpunct{.}\BareRoot{\dfrac{r}{a}}=\sin\tfrac12 E\mathpunct{.}\BareRoot{(1+e)}
\]
\SourceLeaf{131}
\[
\begin{aligned}
\mathrm{II.}\qquad \cos\tfrac12 v\mathpunct{.}\BareRoot{\dfrac{r}{a}}&=\cos\tfrac12 E\mathpunct{.}\BareRoot{(1-e)}\\[6pt]
\mathrm{III.}\qquad \sin\tfrac12 v'\mathpunct{.}\BareRoot{\dfrac{r'}{a}}&=\sin\tfrac12 E'\mathpunct{.}\BareRoot{(1+e)}\\[6pt]
\mathrm{IV.}\qquad \cos\tfrac12 v'\mathpunct{.}\BareRoot{\dfrac{r'}{a}}&=\cos\tfrac12 E'\mathpunct{.}\BareRoot{(1-e)}.
\end{aligned}
\]
Wir multiplizieren I mit $\sin\frac12(F+g)$ und II mit $\cos\frac12(F+g)$. Addiert man die Produkte, so erhält man
\[
\begin{aligned}
\cos\tfrac12(f+g)\mathpunct{.}\BareRoot{\dfrac{r}{a}}&=\sin\tfrac12 E\sin\tfrac12(F+g)\mathpunct{.}\BareRoot{(1+e)}\\[4pt]
&\quad+\cos\tfrac12 E\cos\tfrac12(F+g)\mathpunct{.}\BareRoot{(1-e)}
\end{aligned}
\]
oder wegen $\BareRoot{(1+e)}=\cos\frac12\varphi+\sin\frac12\varphi$ und $\BareRoot{(1-e)}=\cos\frac12\varphi-\sin\frac12\varphi$
\[
\begin{aligned}
\cos\tfrac12(f+g)\mathpunct{.}\BareRoot{\dfrac{r}{a}}&=\cos\tfrac12\varphi\cos(\tfrac12 F-\tfrac12 G+g)\\[4pt]
&\quad-\sin\tfrac12\varphi\cos\tfrac12(F+G).
\end{aligned}
\]
Ganz entsprechend multipliziert man III mit $\sin\frac12(F-g)$ und IV mit $\cos\frac12(F-g)$ und addiert die Produkte. Das ergibt
\[
\begin{aligned}
\cos\tfrac12(f+g)\mathpunct{.}\BareRoot{\dfrac{r'}{a}}&=\cos\tfrac12\varphi\cos(\tfrac12 F-\tfrac12 G-g)\\[4pt]
&\quad-\sin\tfrac12\varphi\cos\tfrac12(F+G).
\end{aligned}
\]
Subtrahiert man von dieser Gleichung die vorhergehende, so erhält man
\[
\cos\tfrac12(f+g)\mathpunct{.}\left(\BareRoot{\dfrac{r'}{a}}-\BareRoot{\dfrac{r}{a}}\right)=2\cos\tfrac12\varphi\sin g\sin\tfrac12(F-G)
\]
oder nach Einführung des Hilfswinkels $\omega$
\[
\begin{aligned}
\mathrm{27)}\qquad &\cos\tfrac12(f+g)\operatorname{tang}2\omega\\[4pt]
&=\sin\tfrac12(F-G)\cos\tfrac12\varphi\sin g\mathpunct{.}\BareRoot[4]{\dfrac{aa}{rr'}}\mathpunct{\cdot}
\end{aligned}
\]
Durch ganz ähnliche Umformungen, deren Ausführung wir dem kundigen Leser überlassen, findet man
\[
\begin{aligned}
\mathrm{28)}\qquad &\dfrac{\sin\frac12(f+g)}{\cos 2\omega}\\[4pt]
&=\cos\tfrac12(F-G)\cos\tfrac12\varphi\sin g\mathpunct{.}\BareRoot[4]{\dfrac{aa}{rr'}}\\[8pt]
\mathrm{29)}\qquad &\cos\tfrac12(f-g)\operatorname{tang}2\omega\\[4pt]
&=\sin\tfrac12(F+G)\sin\tfrac12\varphi\sin g\mathpunct{.}\BareRoot[4]{\dfrac{aa}{rr'}}\\[8pt]
\mathrm{30)}\qquad &\dfrac{\sin\frac12(f-g)}{\cos 2\omega}\\[4pt]
&=\cos\tfrac12(F+G)\sin\tfrac12\varphi\sin g\mathpunct{.}\BareRoot[4]{\dfrac{aa}{rr'}}\mathpunct{\cdot}
\end{aligned}
\]
Da die linken Seiten dieser vier Gleichungen bekannte Größen sind, bestimmt man aus 27 und 28 die Größen $\frac12(F-G)$ und $\cos\frac12\varphi\sin g\mathpunct{.}\BareRoot[4]{\dfrac{aa}{rr'}}=P$ und ebenso aus 29 und 30 die Größen $\frac12(F+G)$ und $\sin\frac12\varphi\sin g\mathpunct{.}\BareRoot[4]{\dfrac{aa}{rr'}}=Q$. Die Mehrdeutigkeit bei der \SourceLeaf{132}Bestimmung der Winkel $\frac12(F-G)$ und $\frac12(F+G)$ ist so aufzulösen, dass $P$ und $Q$ dasselbe Vorzeichen wie $\sin g$ haben. Aus $P$ und $Q$ leitet man dann $\frac12\varphi$ und $\sin g\mathpunct{.}\BareRoot[4]{\dfrac{aa}{rr'}}=R$ ab. Aus $R$ lassen sich $a=\dfrac{RR\BareRoot{rr'}}{\sin g^2}\mathpunct{\raisebox{.45ex}{,}}$ und $p=\dfrac{\sin f^2\BareRoot{rr'}}{RR}\mathpunct{\raisebox{.45ex}{,}}$ ableiten, sofern man diese Größe, die sich zu $=\pm\BareRoot{\{2(l+\sin\frac12 g^2)\cos f\}}$, $=\pm\BareRoot{\{-2(L-\sin\frac12 g^2)\cos f\}}$ ergeben muss, nicht lieber allein zur Kontrolle der Rechnung verwendet. In diesem Fall bestimmt man $a$ und $p$ am bequemsten nach den Formeln
\[
b=\dfrac{\sin f\mathpunct{.}\BareRoot{rr'}}{\sin g}\mathpunct{\raisebox{.45ex}{,}}\qquad a=\dfrac{b}{\cos\varphi}\mathpunct{\raisebox{.45ex}{,}}\qquad p=b\cos\varphi.
\]
Zur Kontrolle der Rechnung kann man nach Belieben auch mehrere Gleichungen aus Art. 88 und 95 heranziehen. Diesen fügen wir noch die folgenden hinzu.
\[
\begin{aligned}
\dfrac{2\operatorname{tang}2\omega}{\cos 2\omega}\BareRoot{\dfrac{rr'}{aa}}&=e\sin G\sin g\\[6pt]
\dfrac{2\operatorname{tang}2\omega}{\cos 2\omega}\BareRoot{\dfrac{pp}{rr'}}&=e\sin F\sin f\\[6pt]
\dfrac{2\operatorname{tang}2\omega}{\cos 2\omega}&=\operatorname{tang}\varphi\sin G\sin f=\operatorname{tang}\varphi\sin F\sin g.
\end{aligned}
\]
Schließlich erhält man die mittlere Bewegung und die Epoche der mittleren Anomalie ebenso wie im vorhergehenden Artikel.

\par\Needspace{6\baselineskip}\medskip
\hypertarget{de-native-132-article097}{}\pdfbookmark[2]{97.}{de-article-097}
\begin{center}\textbf{97.}\end{center}
Zur Erläuterung der seit Art. 88 entwickelten Methode greifen wir die beiden Beispiele aus Art. 87 wieder auf. Es braucht kaum erwähnt zu werden, dass die bisher verwendete Bedeutung des Hilfswinkels $\omega$ von der Bedeutung zu unterscheiden ist, die dasselbe Zeichen in Art. 86 und 87 hatte.

I. Im ersten Beispiel gilt $f=3^0\,47'\,26''{,}865$. Ferner ergibt sich
\[
\begin{gathered}
\log\dfrac{r'}r=9{,}991\,4599,\qquad
\log\operatorname{tang}(45^0+\omega)=9{,}997\,8649\,75,\\
\omega=-8'\,27''{,}006.
\end{gathered}
\]
\noindent Daraus folgt nach Art. 89

\begin{center}

\end{center}

\noindent\SourceLeaf{133}und folglich $l=0{,}001\,1205\,691$, $\tfrac56+l=0{,}834\,4539$. Ferner ergibt sich $\log kt=9{,}576\,6974$

\begin{center}
%
\end{center}

\noindent Der Näherungswert ist also $h=0{,}002\,2504\,7$. Ihm entspricht in unserer Tafel II der Wert $\log yy=0{,}002\,1633$. Somit ergibt sich $\log\dfrac{mm}{yy}=7{,}271\,5132$ oder $\dfrac{mm}{yy}=0{,}001\,8685\,87$, woraus nach Formel 16 $x=0{,}000\,7480\,179$ folgt. Da $\xi$ nach Tafel III gänzlich vernachlässigbar ist, brauchen die gefundenen Werte für $h$, $y$ und $x$ keine Korrektur. Die Elemente werden nun wie folgt bestimmt.

\begin{center}
%
\end{center}

\[
\begin{gathered}
\tfrac12 g=1^0\,34'\,2''{,}0286,\qquad
\tfrac12(f+g)=3^0\,27'\,45''{,}4611,\\
\tfrac12(f-g)=19'\,41''{,}4039.
\end{gathered}
\]
\Needspace{19\baselineskip}
\noindent Nach den Formeln 27, 28, 29 und 30 erhält man daher

\begin{center}
%
\end{center}

\begin{center}\small Zur Kontrolle der Rechnung\end{center}

\begin{center}
%
\end{center}

\noindent Die mittlere tägliche Bewegung ist also $=824''{,}7990$. Die mittlere Bewegung in der Zeit $t=18091''{,}07=5^0\,1'\,31''{,}07$.

\begin{center}
%
\end{center}

\[
\begin{aligned}
e\sin E&=-31932''{,}14=-8^0\,52'\,12''{,}14\\
e\sin E'&=-27455{,}08=-7\quad37\quad35{,}08
\end{aligned}
\]
\begin{center}Daraus die mittlere Anomalie\end{center}

\begin{center}
%
\end{center}

II. Im zweiten Beispiel erhält man $f=31^0\,27'\,38''{,}32$, $\omega=-21'\,50''{,}565$, $l=0{,}086\,3565\,9$, $\log mm=9{,}353\,0651$, und der Quotient $\dfrac{mm}{\frac56+l}$ liefert den Näherungswert $h=0{,}245\,1454$. Dem entspricht in Tafel II der Wert $\log yy=0{,}172\,2663$, aus dem sich $\dfrac{mm}{yy}=0{,}151\,6347\,7$ und $x=0{,}065\,2781\,8$ ergeben. Damit entnimmt man Tafel III den Wert $\xi=0{,}000\,2531$. Verwendet man diesen Wert, so erhält man die korrigierten Werte $h=0{,}245\,0779$, $\log yy=0{,}172\,2303$, $\dfrac{mm}{yy}=0{,}151\,6473\,5$, $x=0{,}065\,2907\,6$ und $\xi=0{,}000\,2532$. Wiederholte man die Rechnung mit diesem Wert von $\xi$, der sich vom vorigen nur um eine Einheit an der siebten Dezimalstelle unterscheidet, so würden sich $h$, $\log yy$ und $x$ nicht merklich ändern. Der gefundene Wert von $x$ ist daher bereits der wahre Wert, und man kann unmittelbar zur Bestimmung der Elemente übergehen. Darauf gehen wir hier nicht näher ein, da sie genau wie im vorigen Beispiel verläuft.

III. Auch den anderen Fall, in dem $\cos f$ negativ ist, wollen wir an einem Beispiel erläutern. Es sei $v'-v=224^0\,0'\,0''$ oder $f=112^0\,0'\,0''$, ferner $\log r=0{,}139\,4892$, $\log r'=0{,}397\,8794$ und $t=206{,}80919$ Tage. Hier erhält man $\omega=+4^0\,14'\,43''{,}82$, $L=1{,}894\,2298$, $\log MM=0{,}672\,4333$ und als ersten Näherungswert $\log H=0{,}646\,7603$. Durch Lösen der Gleichung $15^*$ erhält man $Y=1{,}591\,432$ und daraus $x=0{,}037\,037$, wozu in Tafel III der Wert $\xi=0{,}000\,0801$ gehört. \SourceLeaf{135}Daraus ergeben sich die korrigierten Werte $\log H=0{,}646\,7931$, $Y=1{,}591\,5107$, $x=0{,}037\,2195$ und $\xi=0{,}000\,0809$. Wiederholt man die Rechnung mit diesem Wert von $\xi$, so erhält man $x=0{,}037\,2213$. Dieser Wert bedarf keiner weiteren Korrektur, da sich daraus derselbe Wert von $\xi$ ergibt. Anschließend erhält man $\tfrac12 g=11^0\,7'\,25''{,}40$ und daraus, ebenso wie in Beispiel I,

\begin{center}
\begin{tabular}{@{}ll@{}}
$\tfrac12(F-G)=$ & $3^0\,33'\,53''{,}62$\\[.3em]
$\tfrac12(F+G)=$ & $8\quad26\quad6{,}38$\\[.3em]
$F=$ & $12\quad0\quad0{,}00$\\[.3em]
$v=$ & $-100\quad0\quad0{,}00$\\[.3em]
$v'=$ & $+124\quad0\quad0{,}00$\\[.3em]
$G=$ & $4\quad52\quad12{,}76$\\[.3em]
$E=$ & $-17\quad22\quad38{,}04$\\[.3em]
$E'=$ & $+27\quad7\quad3{,}56$\\[.3em]
\end{tabular}
\end{center}

\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[17em][l]{$\log P=\log R\cos\tfrac12\varphi$\hfill .\,.\,.\,.} & $9{,}970\,0508$\\[.3em]
\makebox[17em][l]{$\log Q=\log R\sin\tfrac12\varphi$\hfill .\,.\,.\,.} & $9{,}858\,0553$\\[.3em]
$\tfrac12\varphi=$ & $37^0\,41'\,34''{,}27$\\[.3em]
$\varphi=$ & $75\quad23\quad8{,}54$\\[.3em]
\makebox[17em][l]{$\log R$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $0{,}071\,7097$\\[.3em]
\end{tabular}
\end{center}

\Needspace{6\baselineskip}
\begin{center}\small Zur Kontrolle der Rechnung erhält man\end{center}

\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[17em][l]{$\log\dfrac M Y\BareRoot{(-2\cos f)}$\hfill .\,.\,.\,.\,.\,.\,.} & $0{,}071\,7097$\\[.3em]
\end{tabular}
\end{center}

\noindent Bei Bahnen von so großer Exzentrizität lässt sich der Winkel $\varphi$ nach Formel $19^*$ etwas genauer berechnen. Sie liefert in unserem Beispiel $\varphi=75^0\,23'\,8''{,}57$. Auch die Exzentrizität $e$ lässt sich nach der Formel $1-2\sin(45^0-\tfrac12\varphi)^2$ genauer bestimmen als nach $\sin\varphi$. Die erste Formel ergibt $e=0{,}967\,6463\,0$.

Ferner ergibt Formel 1 den Wert $\log b=0{,}657\,6611$ und daraus $\log p=0{,}0595967$, $\log a=1{,}255\,7255$ sowie für den Logarithmus des Abstands im Perihel
\[
\begin{aligned}
{}={}&\log\dfrac p{1+e}=\log(a(1-e))\\
{}={}&\log(b\operatorname{tang}(45^0-\tfrac12\varphi))=9{,}765\,6496.
\end{aligned}
\]

Bei Bahnen, die der Parabel so nahekommen, gibt man gewöhnlich den Zeitpunkt des Durchgangs durch das Perihel anstelle der Epoche der mittleren Anomalie an. Sind die Elemente bekannt, so lassen sich die Zeitabstände zwischen diesem Zeitpunkt und den Zeitpunkten der beiden gegebenen Orte nach der in Art. 41 angegebenen Methode bestimmen. Ihre Differenz oder Summe, je nachdem, ob das Perihel außerhalb oder zwischen den beiden gegebenen Orten liegt, dient zur Kontrolle der Rechnung, da sie mit der Zeit $t$ übereinstimmen muss. — Die Zahlen dieses dritten Beispiels beruhten auf den Elementen, die im Beispiel aus Art. 38 und 43 vorausgesetzt wurden. Dieses Beispiel lieferte sogar unseren ersten Ort. Die geringfügigen Abweichungen der hier ermittelten Elemente rührten allein von der begrenzten Genauigkeit der logarithmischen und trigonometrischen Tafeln her.

\par\Needspace{6\baselineskip}\medskip
\SourceLeaf{136}\pdfbookmark[2]{98.}{de-article-098}
\begin{center}\textbf{98.}\end{center}
Die in den vorangehenden Artikeln entwickelte Lösung unserer Aufgabe für die Ellipse ließe sich auch auf die Parabel und die Hyperbel übertragen. Dazu würde man die Parabel als Ellipse auffassen, in der $a$ und $b$ unendliche Größen wären und $\varphi=90^0$ sowie schließlich $E$, $E'$, $g$ und $G=0$ gälten. Ebenso würde man die Hyperbel als Ellipse auffassen, in der $a$ negativ und $b$, $E$, $E'$, $g$, $G$ und $\varphi$ imaginär wären. Wir ziehen es jedoch vor, diese Annahmen\raisebox{.45ex}{.} beiseitezulassen und die Aufgabe für jede der beiden Arten von Kegelschnitten gesondert zu behandeln. Die auffallende Analogie zwischen allen drei Arten wird so von selbst sichtbar.

Für die PARABEL behalten wir die Zeichen $p$, $v$, $v'$, $F$, $f$, $r$, $r'$ und $t$ in ihrer bisherigen Bedeutung bei. Aus der Theorie der parabolischen Bewegung folgt
\[
\begin{aligned}
\mathrm{1)}\qquad&\BareRoot{\dfrac p{2r}}=\cos\tfrac12(F-f)\\[.7em]
\mathrm{2)}\qquad&\BareRoot{\dfrac p{2r'}}=\cos\tfrac12(F+f)
\end{aligned}
\]
\[
\begin{aligned}
\frac{2kt}{p^{\frac32}}&=\operatorname{tang}\tfrac12(F+f)-\operatorname{tang}\tfrac12(F-f)\\
&\quad+\tfrac13\operatorname{tang}\tfrac12(F+f)^3-\tfrac13\operatorname{tang}\tfrac12(F-f)^3\\[.5em]
&=\{\operatorname{tang}\tfrac12(F+f)-\operatorname{tang}\tfrac12(F-f)\}\\
&\quad\Bigl\{1+\operatorname{tang}\tfrac12(F+f)\operatorname{tang}\tfrac12(F-f)\\
&\qquad+\tfrac13(\operatorname{tang}\tfrac12(F+f)-\operatorname{tang}\tfrac12(F-f))^2\Bigr\}\\[.5em]
&=\frac{2\sin f\,\mathpunct{.}\BareRoot{rr'}}p
\left\{\frac{2\cos f\,\mathpunct{.}\BareRoot{rr'}}p+\frac{4\sin f^2rr'}{3pp}\right\},
\end{aligned}
\]
\noindent woraus folgt
\[
\mathrm{3)}\qquad kt=\frac{2\sin f\cos f\,\mathpunct{.}\,rr'}{\BareRoot{p}}+\frac{4\sin f^3(rr')^{\frac32}}{3p^{\frac32}}\mathpunct{\cdot}
\]
\noindent Durch Multiplikation der Gleichungen 1 und 2 erhält man ferner
\[
\mathrm{4)}\qquad \frac p{\BareRoot{rr'}}=\cos F+\cos f,
\]
\noindent und durch Addition ihrer Quadrate
\[
\mathrm{5)}\qquad \frac{p(r+r')}{2rr'}=1+\cos F\cos f.
\]
\noindent Eliminiert man daraus $\cos F$, so erhält man
\[
\mathrm{6)}\qquad p=\frac{2rr'\sin f^2}{r+r'-2\cos f\,\mathpunct{.}\BareRoot{rr'}}\mathpunct{\cdot}
\]
\noindent Übernehmen wir also auch hier die Gleichungen 9 und $9^*$ aus Art. 88, die erste für \SourceLeaf{137}positives $\cos f$ und die zweite für negative Werte, so erhalten wir
\[
\begin{aligned}
\mathrm{7)}\qquad&p=\frac{\sin f^2\BareRoot{rr'}}{2l\cos f}\\[.6em]
\mathrm{7^*)}\qquad&p=\frac{\sin f^2\BareRoot{rr'}}{-2L\cos f}\mathpunct{\raisebox{.45ex}{,}}
\end{aligned}
\]
\noindent Setzt man diese Werte in Gleichung 3 ein und behält die Zeichen $m$ und $M$ in der durch die Gleichungen 11 und $11^*$ aus Art. 88 festgelegten Bedeutung bei, so erhält man
\[
\begin{aligned}
\mathrm{8)}\qquad&m=l^{\frac12}+\tfrac43l^{\frac32}\\[.5em]
\mathrm{8^*)}\qquad&M=-L^{\frac12}+\tfrac43L^{\frac32}.
\end{aligned}
\]
\noindent Diese Gleichungen stimmen mit 12 und $12^*$ aus Art. 88 überein, wenn man dort $g=0$ setzt. Nimmt man folglich bei zwei heliozentrischen Orten, denen eine Parabel genügt, eine elliptische Bahn an, so muss sich bei Anwendung der Vorschriften aus Art. 91 sogleich $x=0$ ergeben. Ergibt sich umgekehrt nach diesen Vorschriften $x=\mathpunct{\raisebox{.65ex}{.}}0$, so sieht man leicht, dass sich die angenommene Ellipse als Parabel erweist, da die Gleichungen 1, 16, 17, 19 und 20 die Werte $b=\infty$, $a=\infty$ und $\varphi=90^0$ liefern. Die Bestimmung der Elemente lässt sich dann sehr leicht abschließen. Für $p$ kann man entweder Gleichung 7 dieses Artikels oder Gleichung 18 aus Art. 95 verwenden\footnote{Daraus ist zugleich ersichtlich, dass $y$ und $Y$ in der Parabel dieselben Verhältnisse ausdrücken wie in der Ellipse. Siehe Art. 95.}. Für $F$ ergibt sich aus den Gleichungen 1 und 2 dieses Artikels $\operatorname{tang}\tfrac12 F=\dfrac{\BareRoot{r'}-\BareRoot{r}}{\BareRoot{r'}+\BareRoot{r}}\operatorname{cotang}\tfrac12 f=\sin2\omega\operatorname{cotang}\tfrac12 f$, wenn der Hilfswinkel dieselbe Bedeutung wie in Art. 89 hat.

Bei dieser Gelegenheit bemerken wir noch, dass sich die bekannte Gleichung ergibt, wenn man in Gleichung 3 für $p$ seinen Wert aus Gleichung 6 einsetzt.
\[
kt=\tfrac13(r+r'+\cos f\,\mathpunct{.}\BareRoot{rr'})(r+r'-2\cos f\,\mathpunct{.}\BareRoot{rr'})^{\frac12}\BareRoot{2}.
\]

\par\Needspace{6\baselineskip}\medskip
\hypertarget{de-native-137-article099}{}\pdfbookmark[2]{99.}{de-article-099}
\begin{center}\textbf{99.}\end{center}
Auch für die HYPERBEL behalten wir die Zeichen $p$, $v$, $v'$, $f$, $F$, $r$, $r'$ und $t$ in derselben Bedeutung bei. Für die hier negative große Halbachse $a$ schreiben wir $-\alpha$. Wie in Art. 21 und den folgenden Artikeln setzen wir für die Exzentrizität $e$ $=\dfrac1{\cos\psi}\mathpunct{\cdot}$ Die dort mit $u$ bezeichnete Hilfsgröße setzen wir für den ersten Ort $=\dfrac Cc$ und für den zweiten $=Cc$. Daraus folgt leicht, dass $c$ stets größer als 1 ist, \SourceLeaf{138}unter sonst gleichen Umständen jedoch umso weniger von 1 abweicht, je näher die beiden gegebenen Orte beieinanderliegen. Von den in Art. 21 entwickelten Gleichungen übernehmen wir hier die sechste und siebte in etwas veränderter Form.
\[
\begin{aligned}
\mathrm{1)}\qquad&\cos\tfrac12v=\tfrac12\left(\BareRoot{\dfrac Cc}+\BareRoot{\dfrac cC}\right)\BareRoot{\dfrac{(e-1)\alpha}r}\\[.8em]
\mathrm{2)}\qquad&\sin\tfrac12v=\tfrac12\left(\BareRoot{\dfrac Cc}-\BareRoot{\dfrac cC}\right)\BareRoot{\dfrac{(e+1)\alpha}r}\\[.8em]
\mathrm{3)}\qquad&\cos\tfrac12v'=\tfrac12\left(\BareRoot{Cc}+\BareRoot{\dfrac1{Cc}}\right)\BareRoot{\dfrac{(e-1)\alpha}{r'}}\\[.8em]
\mathrm{4)}\qquad&\sin\tfrac12v'=\tfrac12\left(\BareRoot{Cc}-\BareRoot{\dfrac1{Cc}}\right)\BareRoot{\dfrac{(e+1)\alpha}{r'}}\mathpunct{\cdot}
\end{aligned}
\]
\noindent Daraus ergeben sich unmittelbar die folgenden Gleichungen.
\[
\begin{aligned}
\mathrm{5)}\qquad&\sin F=\tfrac12\alpha\left(C-\dfrac1C\right)\BareRoot{\dfrac{ee-1}{rr'}}\\[.8em]
\mathrm{6)}\qquad&\sin f=\tfrac12\alpha\left(c-\dfrac1c\right)\BareRoot{\dfrac{ee-1}{rr'}}\\[.8em]
\mathrm{7)}\qquad&\cos F=\left(e\left(c+\dfrac1c\right)-\left(C+\dfrac1C\right)\right)\dfrac\alpha{2\BareRoot{rr'}}\\[.8em]
\mathrm{8)}\qquad&\cos f=\left(e\left(C+\dfrac1C\right)-\left(c+\dfrac1c\right)\right)\dfrac\alpha{2\BareRoot{rr'}}\mathpunct{\cdot}
\end{aligned}
\]
\noindent Ferner liefert Gleichung X aus Art. 21
\[
\begin{aligned}
\frac r\alpha&=\tfrac12e\left(\frac Cc+\frac cC\right)-1\\[.6em]
\frac{r'}\alpha&=\tfrac12e\left(Cc+\frac1{Cc}\right)-1,
\end{aligned}
\]
\noindent und daraus folgt
\[
\begin{aligned}
\mathrm{9)}\qquad&\frac{r'-r}\alpha=\tfrac12e\left(C-\frac1C\right)\left(c-\frac1c\right)\\[.6em]
\mathrm{10)}\qquad&\frac{r'+r}\alpha=\tfrac12e\left(C+\frac1C\right)\left(c+\frac1c\right)-2.
\end{aligned}
\]
\noindent Durch Verbindung dieser Gleichung 10 mit Gleichung 8 erhält man
\[
\mathrm{11)}\qquad\alpha=\frac{r'+r-\left(c+\dfrac1c\right)\cos f\,\mathpunct{.}\BareRoot{rr'}}{\tfrac12\left(c-\dfrac1c\right)^2}\mathpunct{\cdot}
\]
\noindent Wie bei der Ellipse setzen wir also $\dfrac{\BareRoot{\dfrac{r'}r}+\BareRoot{\dfrac r{r'}}}{2\cos f}=1+2l$ oder $=1-2L$, \SourceLeaf{139}je nachdem, ob $\cos f$ positiv oder negativ ist. Damit ergibt sich
\[
\begin{aligned}
\mathrm{12)}\qquad&\alpha=\frac{8\left(l-\tfrac14\left(\BareRoot c-\BareRoot{\dfrac1c}\right)^2\right)\cos f\,\mathpunct{.}\BareRoot{rr'}}{\left(c-\dfrac1c\right)^2}\\[1em]
\mathrm{12^*)}\qquad&\alpha=\frac{-8\left(L+\tfrac14\left(\BareRoot c-\BareRoot{\dfrac1c}\right)^2\right)\cos f\,\mathpunct{.}\BareRoot{rr'}}{\left(c-\dfrac1c\right)^2}\mathpunct{\cdot}
\end{aligned}
\]
\noindent Die Größe $l$ oder $L$ wird hier wie bei der Ellipse mithilfe des Hilfswinkels $\omega$ berechnet. Schließlich erhält man aus Gleichung XI in Art. 22 bei Verwendung hyperbolischer Logarithmen
\[
\begin{aligned}
\frac{kt}{\alpha^{\frac32}}&=\tfrac12e\left(Cc-\frac1{Cc}-\frac Cc+\frac cC\right)-\log Cc+\log\frac Cc\\[.6em]
&=\tfrac12e\left(C+\frac1C\right)\left(c-\frac1c\right)-2\log c
\end{aligned}
\]
\noindent oder nach Elimination von $C$ mithilfe von Gleichung 8
\[
\frac{kt}{\alpha^{\frac32}}=\frac{\left(c-\dfrac1c\right)\cos f\,\mathpunct{.}\BareRoot{rr'}}\alpha\mathpunct{\raisebox{-1ex}{.}}+\tfrac12\left(cc-\frac1{cc}\right)-2\log c.
\]
\noindent In dieser Gleichung setzen wir für $\alpha$ den Wert aus 12 oder $12^*$ ein. Dann führen wir das Zeichen $m$ oder $M$ in der Bedeutung ein, die ihm die Formeln 11 und $11^*$ aus Art. 88 geben. Schließlich schreiben wir der Kürze halber
\[
\begin{gathered}
\tfrac14\left(\BareRoot c-\BareRoot{\frac1c}\right)^2=z,\\[.6em]
\frac{cc-\dfrac1{cc}-4\log c}{\tfrac14\left(c-\dfrac1c\right)^3}=Z,
\end{gathered}
\]
\noindent Damit ergeben sich die Gleichungen
\[
\begin{aligned}
\mathrm{13)}\qquad&m=(l-z)^{\frac12}+(l-z)^{\frac32}Z\\[.6em]
\mathrm{13^*)}\qquad&M=-(L+z)^{\frac12}+(L+z)^{\frac32}Z,
\end{aligned}
\]
\noindent Sie enthalten nur die eine Unbekannte $z$, da $Z$ offenbar eine Funktion von $z$ ist, die durch die folgende Formel gegeben ist.
\[
Z=\frac{(1+2z)\BareRoot{(z+zz)}-\log(\BareRoot{1+z}+\BareRoot z)}{2(z+zz)^{\frac32}}\mathpunct{\cdot}
\]

\par\Needspace{6\baselineskip}\medskip
\SourceLeaf{140}\pdfbookmark[2]{100.}{de-article-100}
\begin{center}\textbf{100.}\end{center}
Bei der Lösung der Gleichung 13 oder $13^*$ betrachten wir zunächst gesondert den Fall, dass $z$ so klein ist, dass sich $Z$ durch eine rasch konvergierende Reihe nach Potenzen von $z$ ausdrücken lässt. Es ergibt sich
\[
\begin{gathered}
(1+2z)\BareRoot{(z+zz)}=z^{\frac12}+\tfrac52z^{\frac32}+\tfrac78z^{\frac52}-\cdots,\\[.5em]
\log(\BareRoot{(1+z)}+\BareRoot z)=z^{\frac12}-\tfrac16z^{\frac32}+\tfrac3{40}z^{\frac52}-\cdots,
\end{gathered}
\]
\noindent Somit ergibt sich als Zähler von $Z=\tfrac83z^{\frac32}+\tfrac45z^{\frac52}-\cdots$ und als Nenner $=2z^{\frac32}+3z^{\frac52}+\cdots$. Daraus folgt $Z=\tfrac43-\tfrac85z+\cdots$. Um das Bildungsgesetz der Reihe zu finden, differenzieren wir die Gleichung
\[
2(z+zz)^{\frac32}Z=(1+2z)\BareRoot{(z+zz)}-\log(\BareRoot{(1+z)}+\BareRoot z),
\]
\noindent woraus sich nach Vereinfachung ergibt
\[
2(z+zz)^{\frac32}\frac{\mathrm dZ}{\mathrm dz}+3Z(1+2z)\BareRoot{(z+zz)}=4\BareRoot{(z+zz)}
\]
\noindent oder
\[
(2z+2zz)\frac{\mathrm dZ}{\mathrm dz}=4-(3+6z)Z,
\]
\noindent woraus man auf ähnliche Weise wie in Art. 90 erhält
\[
\begin{aligned}
Z={}&\tfrac43-\frac{4\mathpunct{.}6}{3\mathpunct{.}5}z+\frac{4\mathpunct{.}6\mathpunct{.}8}{3\mathpunct{.}5\mathpunct{.}7}zz\\[.5em]
&-\frac{4\mathpunct{.}6\mathpunct{.}\overset{\mkern2mu .}{8}\mathpunct{.}10}{3\mathpunct{.}5\mathpunct{.}7\mathpunct{.}9}z^3+\frac{4\mathpunct{.}6\mathpunct{.}8\mathpunct{.}10\mathpunct{.}12}{3\mathpunct{.}5\mathpunct{.}7\mathpunct{.}9\mathpunct{.}11}z^4-\text{usw.}
\end{aligned}
\]
\noindent Offenbar hängt $Z$ also von $-z$ genau so ab wie oben bei der Ellipse $X$ von $x$. Setzen wir daher
\[
Z=\frac1{\tfrac34+\tfrac9{10}(z+\zeta)}\mathpunct{\raisebox{.45ex}{,}}
\]
\noindent so bestimmt sich auch $\zeta$ aus $-z$ ebenso wie oben $\xi$ aus $x$, und es ergibt sich
\[
\mathrm{14)}\qquad\zeta=\cfrac{\tfrac2{35}zz}{1-\tfrac2{35}z+\cfrac{\tfrac{40}{63}z}{1+\cfrac{\tfrac4{99}z}{1+\cfrac{\tfrac{70}{143}z}{1+\text{usw.}}}}}
\]
\noindent oder
\[
\zeta=\cfrac{\tfrac2{35}zz}{1+\tfrac{18}{35}z+\cfrac{\tfrac4{63}z}{1+\cfrac{\tfrac{40}{99}z}{1+\cfrac{\tfrac{18}{143}z}{1+\text{usw.}}}}}
\]
\noindent\SourceLeaf{141}Die Werte für $\zeta$ wurden auf diese Weise im Bereich von $z=0$ bis $z=0{,}3$ in Schritten von einem Tausendstel berechnet. Die dritte Spalte der Tafel III gibt diese Werte an.

\par\Needspace{6\baselineskip}\medskip
\hypertarget{de-native-141-article101}{}\pdfbookmark[2]{101.}{de-article-101}
\begin{center}\textbf{101.}\end{center}
Führt man die Größe $\zeta$ ein und setzt $\BareRoot{(l-z)}=\dfrac my$ oder $\BareRoot{(L+z)}=\dfrac MY$ sowie
\[
\mathrm{15)}\qquad\frac{mm}{\tfrac56+l+\zeta}=h
\]
\noindent oder
\[
\mathrm{15^*)}\qquad\frac{MM}{L-\tfrac56-\zeta}=H,
\]
\noindent so nehmen die Gleichungen 13 und $13^*$ die Form an
\[
\begin{aligned}
\mathrm{16)}\qquad&\frac{(y-1)yy}{y+\tfrac19}=h\\[.6em]
\mathrm{16^*)}\qquad&\frac{(Y+1)YY}{Y-\tfrac19}=H,
\end{aligned}
\]
\noindent und sind somit genau dieselben wie die für die Ellipse erhaltenen Gleichungen (15 und $15^*$, Art. 91). Soweit also $h$ oder $H$ als bekannt gelten kann, lässt sich $y$ oder $Y$ daraus ableiten, und man erhält dann
\[
\begin{aligned}
\mathrm{17)}\qquad&z=l-\frac{mm}{yy}\\[.6em]
\mathrm{17^*)}\qquad&z=\frac{MM}{YY}-L.
\end{aligned}
\]
\noindent Daraus folgt, dass alle oben für die Ellipse angegebenen Rechenschritte ebenso für die Hyperbel gelten, bis aus dem Näherungswert von $h$ oder $H$ die Größe $y$ oder $Y$ gewonnen ist. Dann muss die Größe $\dfrac{mm}{yy}-l$ oder $L-\dfrac{MM}{YY}$, die bei der Ellipse positiv und bei der Parabel $=0$ sein musste, bei der Hyperbel negativ sein. Dieses Kriterium bestimmt somit die Art des Kegelschnitts. Für das gefundene $z$ liefert unsere Tafel den Wert von $\zeta$, aus dem sich ein berichtigter Wert von $h$ oder $H$ ergibt. Mit diesem Wert ist die Rechnung zu wiederholen, bis alles genau übereinstimmt.
\par
Sobald der wahre Wert von $z$ gefunden ist, ließe sich daraus $c$ mit der Formel $c=1+2z+2\BareRoot{(z+zz)}$ ableiten. Auch im Hinblick auf die folgenden Anwendungen empfiehlt es sich, den Hilfswinkel $n$ einzuführen, der durch die Gleichung $\operatorname{tang}2n=2\BareRoot{(z+zz)}$ zu bestimmen ist. Damit ergibt sich $c=\operatorname{tang}2n+\BareRoot{(1+\operatorname{tang}2n^2)}=\operatorname{tang}(45^0+n)$.

\par\Needspace{6\baselineskip}\medskip
\SourceLeaf{142}\pdfbookmark[2]{102.}{de-article-102}
\begin{center}\textbf{102.}\end{center}
Da $y$ bei der Hyperbel ebenso wie bei der Ellipse positiv sein muss, ist die Lösung der Gleichung 16 auch hier eindeutig\footnote{Es braucht kaum erwähnt zu werden, dass unsere Tafel II bei der Hyperbel ebenso wie bei der Ellipse zur Lösung dieser Gleichung verwendet werden kann, solange $h$ innerhalb ihrer Grenzen bleibt.}. Bei Gleichung $16^*$ ist hier jedoch etwas anders zu argumentieren als bei der Ellipse. Aus der Theorie der Gleichungen lässt sich leicht zeigen, dass diese Gleichung bei positivem $H$\HistoricalNoteDoubleUnbracketed{Die Größe $H$ kann offenbar nur negativ werden, wenn $\zeta>\tfrac16$ ist. Einem solchen Wert von $\zeta$ entspräche ein Wert von $z$, der größer als $2{,}684$ wäre und somit weit außerhalb der Grenzen dieses Verfahrens läge.}, sofern sie überhaupt eine positive reelle Wurzel hat, eine negative und zwei positive Wurzeln besitzt. Die beiden positiven Wurzeln sind entweder gleich, und zwar beide $=\tfrac16\BareRoot5-\tfrac16=0{,}20601$, oder die eine liegt über und die andere unter dieser Grenze. Wir zeigen nun, dass bei unserer Aufgabe stets die größere Wurzel zu nehmen ist. Der Aufgabe liegt die Annahme zugrunde, dass $z$ klein und jedenfalls nicht größer als $0{,}3$ ist, damit die dritte Tafel verwendbar bleibt. Setzt man in Gleichung $13^*$ für $M$ den Ausdruck $Y\BareRoot{(L+z)}$ ein, so erhält man
\[
Y+1=(L+z)Z>(1+z)Z,
\]
\noindent oder
\[
Y>\tfrac13-\frac4{3\mathpunct{.}5}z+\frac{4\mathpunct{.}6}{3\mathpunct{.}5\mathpunct{.}7}zz-\frac{4\mathpunct{.}6\mathpunct{.}8}{3\mathpunct{.}5\mathpunct{.}7\mathpunct{.}9}z^3+\text{usw.},
\]
\noindent woraus leicht folgt, dass für so kleine Werte von $z$, wie wir sie hier voraussetzen, stets $Y>0{,}20601$ sein muss. Tatsächlich ergibt die Rechnung, dass für die Gleichheit von $(1+z)Z$ mit dieser Grenze $z=0{,}79858$ sein müsste. So große Werte von $z$ liegen jedoch weit außerhalb des Bereichs, für den unser Verfahren gedacht ist.

\par\Needspace{6\baselineskip}\medskip
\hypertarget{de-native-142-article103}{}\pdfbookmark[2]{103.}{de-article-103}
\begin{center}\textbf{103.}\end{center}
Wenn $z$ einen größeren Wert außerhalb der Grenzen von Tafel III annimmt, lassen sich die Gleichungen 13 und $13^*$ stets zuverlässig und bequem in unveränderter Form durch Probieren lösen, und zwar aus ähnlichen Gründen, wie wir sie in Art. 94 für die Ellipse dargelegt haben. In einem solchen Fall kann man \SourceLeaf{143}voraussetzen, dass die Bahnelemente wenigstens ungefähr bekannt sind. Ein Näherungswert von $n$ ergibt sich dann sofort aus der Formel $\operatorname{tang}2n=\dfrac{\sin f\mathpunct{.}\BareRoot{rr'}}{\alpha\BareRoot{(ee-1)}}$, die unmittelbar aus Gleichung 6 in Art. 99 folgt. Aus $n$ erhält man $z$ mit der Formel $z=\dfrac{1-\cos2n}{2\cos2n}=\dfrac{\sin n^2}{\cos2n}$. Vom Näherungswert von $z$ ausgehend findet man durch wenige Versuche den Wert, der Gleichung 13 oder $13^*$ genau erfüllt. Diese Gleichungen lassen sich auch in der Form schreiben
\[
\begin{aligned}
m={}&\left(l-\frac{\sin n^2}{\cos2n}\right)^{\frac12}\\[.6em]
&+2\left(l-\frac{\sin n^2}{\cos2n}\right)^{\frac32}\frac{\dfrac{\operatorname{tang}2n}{\cos2n}-\log\operatorname{hyp}\operatorname{tang}(45^0+n)}{\operatorname{tang}2n^3}
\end{aligned}
\]
\[
\begin{aligned}
M={}&-\left(L+\frac{\sin n^2}{\cos2n}\right)^{\frac12}\\[.6em]
&+2\left(L+\frac{\sin n^2}{\cos2n}\right)^{\frac32}\frac{\dfrac{\operatorname{tang}2n}{\cos2n}-\log\operatorname{hyp}\operatorname{tang}(45^0+n)}{\operatorname{tang}2n^3}
\end{aligned}
\]
\noindent und so lässt sich unter Weglassung von $z$ der wahre Wert von $n$ unmittelbar ermitteln.

\par\Needspace{6\baselineskip}\medskip
\hypertarget{de-native-143-article104}{}\pdfbookmark[2]{104.}{de-article-104}
\begin{center}\textbf{104.}\end{center}
Es bleibt, aus $z$, $n$ oder $c$ die Elemente selbst zu bestimmen. Setzt man
\[
\alpha\BareRoot{(ee-1)}=\beta,
\]
\noindent so erhält man aus Gleichung 6 in Art. 99
\[
\mathrm{18)}\qquad\beta=\frac{\sin f\mathpunct{.}\BareRoot{rr'}}{\operatorname{tang}2n}\mathpunct{\cdot}
\]
\noindent Verbindet man diese Formel mit 12 und $12^*$ in Art. 99, so ergibt sich
\[
\begin{aligned}
\mathrm{19)}\qquad&\BareRoot{(ee-1)}=\operatorname{tang}\psi=\frac{\operatorname{tang}f\operatorname{tang}2n}{2(l-z)}\\[.6em]
\mathrm{19^*)}\qquad&\operatorname{tang}\psi=-\frac{\operatorname{tang}f\operatorname{tang}2n}{2(L+z)},
\end{aligned}
\]
\noindent Aus diesen Formeln lässt sich die Exzentrizität bequem und genau berechnen. Die Division von $\beta$ durch $\BareRoot{(ee-1)}$ ergibt $\alpha$, die Multiplikation der beiden Größen ergibt $p$. Damit gilt
\[
\begin{aligned}
\alpha&=\frac{2(l-z)\cos f\mathpunct{.}\BareRoot{rr'}}{\operatorname{tang}2n^2}
=\frac{2mm\cos f\mathpunct{.}\BareRoot{rr'}}{yy\operatorname{tang}2n^2}\\[.7em]
&=\frac{kktt}{4yyrr'\cos f^2\operatorname{tang}2n^2}\\[.7em]
&=\frac{-2(L+z)\cos f\mathpunct{.}\BareRoot{rr'}}{\operatorname{tang}2n^2}
=\frac{-2MM\cos f\mathpunct{.}\BareRoot{rr'}}{YY\operatorname{tang}2n^2}\\[.7em]
&=\frac{kktt}{4YYrr'\cos f^2\operatorname{tang}2n^2}
\end{aligned}
\]
\[
\begin{aligned}
p&=\frac{\sin f\mathpunct{.}\operatorname{tang}f\mathpunct{.}\BareRoot{rr'}}{2(l-z)}
=\frac{yy\sin f\mathpunct{.}\operatorname{tang}f\mathpunct{.}\BareRoot{rr'}}{2mm}\\[.7em]
&=\left(\frac{yrr'\sin2f}{kt}\right)^2\\[.7em]
&=\frac{-\sin f\mathpunct{.}\operatorname{tang}f\mathpunct{.}\BareRoot{rr'}}{2(L+z)}
=\frac{-YY\sin f\mathpunct{.}\operatorname{tang}f\mathpunct{.}\BareRoot{rr'}}{2MM}\\[.7em]
&=\left(\frac{Yrr'\sin2f}{kt}\right)^2\mathpunct{\cdot}
\end{aligned}
\]
\noindent\SourceLeaf{144}Der dritte und der sechste Ausdruck für $p$ stimmen mit den Formeln 18 und $18^*$ in Art. 95 genau überein. Sie zeigen, dass das dort über die Bedeutung der Größen $y$, $Y$ Gesagte auch für die Hyperbel gilt.
\par
Aus der Verbindung der Gleichungen 6 und 9 in Art. 99 folgt
\[
(r'-r)\BareRoot{\frac{ee-1}{rr'}}=e\sin f\mathpunct{.}\left(C-\frac1C\right);
\]
\noindent Führt man also $\psi$ und $\omega$ ein und setzt $C=\operatorname{tang}(45^0+N)$, so erhält man
\[
\mathrm{20)}\qquad\operatorname{tang}2N=\frac{2\sin\psi\operatorname{tang}2\omega}{\sin f\cos2\omega}\mathpunct{\cdot}
\]
\noindent Sobald $C$ auf diese Weise gefunden ist, erhält man für beide Orte die Werte der in Art. 21 mit $u$ bezeichneten Größe. Aus Gleichung III in Art. 21 ergibt sich dann
\[
\begin{aligned}
\operatorname{tang}\tfrac12v&=\frac{C-c}{(C+c)\operatorname{tang}\tfrac12\psi}\\[.6em]
\operatorname{tang}\tfrac12v'&=\frac{Cc-1}{(Cc+1)\operatorname{tang}\tfrac12\psi}
\end{aligned}
\]
\noindent oder wenn man $C$, $c$ durch die Winkel $N$, $n$ ersetzt
\[
\begin{aligned}
\mathrm{21)}\qquad&\operatorname{tang}\tfrac12v=\frac{\sin(N-n)}{\cos(N+n)\operatorname{tang}\tfrac12\psi}\\[.6em]
\mathrm{22)}\qquad&\operatorname{tang}\tfrac12v'=\frac{\sin(N+n)}{\cos(N-n)\operatorname{tang}\tfrac12\psi}\mathpunct{\cdot}
\end{aligned}
\]
\noindent Daraus lassen sich die wahren Anomalien $v$, $v'$ bestimmen. Der Vergleich ihrer Differenz mit $2f$ dient zugleich zur Kontrolle der Rechnung.
\par
Schließlich ergibt sich aus Formel XI in Art. 22 ohne Schwierigkeit für das Zeitintervall vom Perihel bis zum Zeitpunkt, der dem ersten Ort entspricht,
\[
=\frac{\alpha^{\frac32}}k\left\{\frac{2e\cos(N+n)\sin(N-n)}{\cos2N\cos2n}-\log\operatorname{hyp}\frac{\operatorname{tang}(45^0+N)}{\operatorname{tang}(45^0+n)}\right\}
\]
\noindent und ebenso für das Zeitintervall vom Perihel bis zum Zeitpunkt, der dem zweiten Ort entspricht,
\[
=\frac{\alpha^{\frac32}}k\left\{\begin{aligned}&\frac{2e\cos(N-n)\sin(N+n)}{\cos2N\cos2n}\\[.5em]&-\log\operatorname{hyp}\operatorname{tang}(45^0+N)\operatorname{tang}(45^0+n)\end{aligned}\right\}.
\]
\noindent Setzt man also den ersten Zeitpunkt $=T-\tfrac12t$ und demnach den zweiten $=T+\tfrac12t$, so erhält man
\[
\mathrm{23)}\qquad T=\frac{\alpha^{\frac32}}k\left\{\frac{e\operatorname{tang}2N}{\cos2n}-\log\operatorname{hyp}\operatorname{tang}(45^0+N)\right\},
\]
\noindent\SourceLeaf{145}woraus sich der Zeitpunkt des Periheldurchgangs ergibt. Schließlich gilt
\[
\mathrm{24)}\qquad t=\frac{2\alpha^{\frac32}}k\left\{\frac{e\operatorname{tang}2n}{\cos2N}-\log\operatorname{hyp}\operatorname{tang}(45^0+n)\right\},
\]
\noindent Diese Gleichung kann nach Belieben zur abschließenden Kontrolle der Rechnung verwendet werden.

\par\Needspace{6\baselineskip}\medskip
\hypertarget{de-native-145-article105}{}\pdfbookmark[2]{105.}{de-article-105}
\begin{center}\textbf{105.}\end{center}
Zur Veranschaulichung dieser Rechenregeln führen wir ein Beispiel mit zwei Orten durch, die in Art. 23, 24, 26 und 46 nach denselben hyperbolischen Elementen berechnet worden sind. Es sei also $v'-v=48^0\,12'\,0''$ oder $f=24^0\,6'\,0''$, $\log r=0{,}033\,3585$, $\log r'=0{,}200\,8541$ und $t=51{,}49788$ Tage. Man findet $\omega=2^0\,45'\,28''{,}47$, $l=0{,}057\,9603\,9$ und $\frac{mm}{\tfrac56+l}$, also als Näherungswert $h=0{,}064\,4371$. Mithilfe von Tafel II erhält man daraus $\log yy=0{,}056\,0848$, $\frac{mm}{yy}=0{,}050\,4745\,4$ und $z=0{,}007\,4858\,5$, wozu Tafel III den Wert $\zeta=0{,}000\,0032$ liefert. Daraus ergibt sich der berichtigte Wert $h=0{,}064\,4369\,1$, ferner $\log yy=0{,}056\,0846$, $\frac{mm}{yy}=0{,}050\,4745\,6$ und $z=0{,}007\,4858\,3$. Da sich $\zeta$ dadurch nicht ändert, bedürfen diese Werte keiner weiteren Berichtigung. Die Berechnung der Elemente verläuft dann wie folgt.

\begin{center}

\end{center}

\noindent Der Periheldurchgang liegt somit $13{,}91444$ Tage von dem Zeitpunkt entfernt, der dem ersten Ort entspricht, und $65{,}41232$ Tage von dem Zeitpunkt, der dem zweiten Ort entspricht. — Die geringen Abweichungen der hier gefundenen Elemente von denen, nach denen die gegebenen Orte berechnet wurden, sind der begrenzten Genauigkeit der Tafeln zuzuschreiben.

\par\Needspace{6\baselineskip}\medskip
\hypertarget{de-native-146-article106}{}\pdfbookmark[2]{106.}{de-article-106}
\begin{center}\textbf{106.}\end{center}
Bei der Behandlung der bemerkenswertesten Beziehungen für die Bewegung der Himmelskörper auf Kegelschnitten müssen wir den eleganten Ausdruck erwähnen, der die Zeit durch die große Halbachse, die Summe $r+r'$ und die Sehne zwischen den beiden Orten angibt. Für die Parabel scheint diese Formel zuerst \SourceLeaf{147}von dem berühmten \textsc{Euler} gefunden worden zu sein (Miscell. Berolin. T. VII p. 20). Er ließ sie jedoch später unbeachtet und dehnte sie auch nicht auf die Ellipse und die Hyperbel aus. Wer die Formel dem namhaften \textsc{Lambert} zuschreibt, irrt sich also, obwohl diesem Geometer das Verdienst zukommt, den in Vergessenheit geratenen Ausdruck selbstständig wiedergefunden und auf die übrigen Kegelschnitte ausgedehnt zu haben. Mehrere Geometer haben diesen Gegenstand bereits behandelt, doch aufmerksame Leser werden die folgende Darstellung für angebracht halten. Wir beginnen mit der elliptischen Bewegung.
\par
Zunächst bemerken wir, dass der um die Sonne beschriebene Winkel $2f$ (Art. 88, dem wir auch die übrigen Bezeichnungen entnehmen) kleiner als $360^0$ vorausgesetzt werden kann. Vergrößert man diesen Winkel um 360 Grad, so verlängert sich die Zeit offenbar um die Dauer eines Umlaufs, also um $\dfrac{a^{\frac32}\mathpunct{.}360^0}{k}=a^{\frac32}\times365{,}25$ Tage. Bezeichnen wir nun die Sehne mit $\rho$, so gilt offenbar
\[
\rho\rho=(r'\cos v'-r\cos v)^2+(r'\sin v'-r\sin v)^2
\]
\noindent und daher nach den Gleichungen VIII und IX in Art. 8
\[
\begin{aligned}
\rho\rho&=aa(\cos E'-\cos E)^2+aa\cos\varphi^2(\sin E'-\sin E)^2\\[.6em]
&=4aa\sin g^2(\sin G^2+\cos\varphi^2\cos G^2)\\[.6em]
&=4aa\sin g^2(1-ee\cos G^2).
\end{aligned}
\]
\noindent Wir führen einen Hilfswinkel $h$ ein, für den $\cos h=e\cos G$ gilt. Um jede Mehrdeutigkeit zu beseitigen, wählen wir $h$ zwischen 0 und $180^0$, sodass $\sin h$ positiv ist. Da $g$ ebenfalls zwischen denselben Grenzen liegt (denn würde $2g$ den Wert $360^0$ erreichen oder überschreiten, so würde die Bewegung um die Sonne einen ganzen Umlauf erreichen oder überschreiten), folgt aus der vorhergehenden Gleichung unmittelbar
\[
\rho=2a\sin g\sin h,
\]
\noindent sofern die Sehne als positive Größe aufgefasst wird. Da ferner
\[
r+r'=2a(1-e\cos g\cos G)=2a(1-\cos g\cos h),
\]
\noindent gilt, folgt offenbar mit $h-g=\delta$, $h+g=\varepsilon$
\[
\begin{aligned}
\mathrm{1)}\qquad&r+r'-\rho=2a(1-\cos\delta)=4a\sin\tfrac12\delta^2\\[.6em]
\mathrm{2)}\qquad&r+r'+\rho=2a(1-\cos\varepsilon)=4a\sin\tfrac12\varepsilon^2.
\end{aligned}
\]
\par
Schließlich gilt
\[
kt=a^{\frac32}(2g-2e\sin g\cos G)=a^{\frac32}(2g-2\sin g\cos h),
\]
\noindent\SourceLeaf{148}oder
\[
\mathrm{3)}\qquad kt=a^{\frac32}(\varepsilon-\sin\varepsilon-(\delta-\sin\delta)).
\]
\par
Nach den Gleichungen 1 und 2 lassen sich also die Winkel $\delta$ und $\varepsilon$ aus $r+r'$, $\rho$ und $a$ bestimmen. Damit lässt sich nach Gleichung 3 aus denselben Größen die Zeit $t$ bestimmen. Die Formel lässt sich nach Belieben auch in der folgenden Form schreiben.
\[
\begin{aligned}
kt=a^{\frac32}\Biggl\{&\operatorname{arc}\cos\frac{2a-(r+r')-\rho}{2a}\\[.6em]
&-\sin\operatorname{arc}\cos\frac{2a-(r+r')-\rho}{2a}\\[.6em]
&-\operatorname{arc}\cos\frac{2a-(r+r')+\rho}{2a}\\[.6em]
&+\sin\operatorname{arc}\cos\frac{2a-(r+r')+\rho}{2a}\Biggr\}\mathpunct{\cdot}
\end{aligned}
\]
\noindent Bei der Bestimmung der Winkel $\delta$, $\varepsilon$ aus ihren Kosinuswerten bleibt eine Mehrdeutigkeit, die genauer zu betrachten ist. Offenbar muss $\delta$ zwischen $-180^0$ und $+180^0$ und $\varepsilon$ zwischen 0 und $360^0$ liegen. Auch innerhalb dieser Grenzen scheint jeder der beiden Winkel zwei Bestimmungen und die sich ergebende Zeit damit vier Bestimmungen zuzulassen. Aus Gleichung 5 in Art. 88 haben wir jedoch
\[
\cos f\mathpunct{.}\BareRoot{rr'}=a(\cos g-\cos h)=2a\sin\tfrac12\delta\sin\tfrac12\varepsilon:
\]
\noindent Nun ist $\sin\tfrac12\varepsilon$ notwendigerweise positiv. Daraus folgt, dass $\cos f$ und $\sin\tfrac12\delta$ dasselbe Vorzeichen haben müssen. Daher ist $\delta$ zwischen 0 und $180^0$ oder zwischen $-180^0$ und 0 zu wählen, je nachdem, ob $\cos f$ positiv oder negativ ist, das heißt, ob die heliozentrische Bewegung $2f$ unter oder über $180^0$ liegt. Offenbar muss für $2f=180^0$ der Wert $\delta=0$ sein. Damit ist $\delta$ vollständig bestimmt. Die Bestimmung des Winkels $\varepsilon$ bleibt dagegen notwendigerweise mehrdeutig, sodass sich für die Zeit stets \textit{zwei} Werte ergeben. Welcher davon der wahre ist, lässt sich nur entscheiden, wenn dies anderweitig feststeht. Der Grund dafür ist leicht einzusehen. Durch zwei gegebene Punkte lassen sich nämlich \textit{zwei} verschiedene Ellipsen legen, die beide einen Brennpunkt im selben gegebenen Punkt und dieselbe große Halbachse haben\footnote{Beschreibt man um den ersten Ort einen Kreis mit dem Radius $2a-r$ und um den zweiten einen weiteren mit dem Radius $2a-r'$, so liegt der andere Brennpunkt der Ellipse offenbar in einem Schnittpunkt dieser Kreise. Da es im allgemeinen Fall stets zwei Schnittpunkte gibt, ergeben sich zwei verschiedene Ellipsen.}. Die Bewegung vom ersten zum zweiten Ort vollzieht sich auf diesen Ellipsen offenbar in ungleichen Zeiten.

\par\Needspace{6\baselineskip}\medskip
\SourceLeaf{149}\pdfbookmark[2]{107.}{de-article-107}
\begin{center}\textbf{107.}\end{center}
Bezeichnen wir mit $\chi$ einen beliebigen Bogen zwischen $-180^0$ und $+180^0$ und mit $s$ den Sinus des Bogens $\tfrac12\chi$, so gilt bekanntlich
\[
\tfrac12\chi=s+\tfrac13\cdot\tfrac12s^3+\tfrac15\cdot\frac{1\mathpunct{.}3}{2\mathpunct{.}4}s^5+\tfrac17\cdot\frac{1\mathpunct{.}3\mathpunct{.}5}{2\mathpunct{.}4\mathpunct{.}6}s^7+\text{usw.}
\]
\noindent Ferner gilt
\[
\tfrac12\sin\chi=s\BareRoot{(1-ss)}=s-\tfrac12s^3-\frac{1\mathpunct{.}1}{2\mathpunct{.}4}s^5-\frac{1\mathpunct{.}1\mathpunct{.}3}{2\mathpunct{.}4\mathpunct{.}6}s^7-\text{usw.}
\]
\noindent und daher
\[
\begin{aligned}
\chi-\sin\chi=4\Bigl(&\tfrac13s^3+\tfrac15\cdot\tfrac12s^5\\[.5em]
&+\tfrac17\cdot\frac{1\mathpunct{.}3}{2\mathpunct{.}4}s^7+\tfrac19\cdot\frac{1\mathpunct{.}3\mathpunct{.}5}{2\mathpunct{.}4\mathpunct{.}6}s^9+\text{usw.}\Bigr).
\end{aligned}
\]
\noindent Wir setzen in dieser Reihe für $s$ nacheinander $\tfrac12\BareRoot{\dfrac{r+r'-\rho}{a}}$ und $\tfrac12\BareRoot{\dfrac{r+r'+\rho}{a}}$ ein und multiplizieren die Ergebnisse mit $a^{\frac32}$. Daraus ergeben sich der Reihe nach die Reihen
\[
\begin{aligned}
&\tfrac16(r+r'-\rho)^{\frac32}+\tfrac1{80}\cdot\frac1a(r+r'-\rho)^{\frac52}\\[.5em]
&\qquad+\tfrac3{1792}\cdot\frac1{aa}(r+r'-\rho)^{\frac72}+\tfrac5{18432}\cdot\frac1{a^3}(r+r'-\rho)^{\frac92}+\text{usw}
\end{aligned}
\]
\[
\begin{aligned}
&\tfrac16(r+r'+\rho)^{\frac32}+\tfrac1{80}\cdot\frac1a(r+r'+\rho)^{\frac52}\\[.5em]
&\qquad+\tfrac3{1792}\cdot\frac1{aa}(r+r'+\rho)^{\frac72}+\tfrac5{18432}\cdot\frac1{a^3}(r+r'+\rho)^{\frac92}+\text{usw.,}
\end{aligned}
\]
\noindent deren Summen wir mit $T$ und $U$ bezeichnen. Da $2\sin\tfrac12\delta=\pm\BareRoot{\dfrac{r+r'-\rho}{a}}$ ist, wobei das obere oder untere Vorzeichen gilt, je nachdem, ob $2f$ unter oder über $180^0$ liegt, ergibt sich unmittelbar $a^{\frac32}(\delta-\sin\delta)=\pm T$ mit derselben Wahl des Vorzeichens. Nimmt man für $\varepsilon$ den kleineren Wert unter $180^0$, so gilt entsprechend $a^{\frac32}(\varepsilon-\sin\varepsilon)=U$. Nimmt man den anderen Wert, der den ersten zu $360^0$ ergänzt, so ergibt sich offenbar $a^{\frac32}(\varepsilon-\sin\varepsilon)=a^{\frac32}\mathpunct{.}360^0-U$. Daraus ergeben sich zwei Werte für die Zeit $t$
\[
\frac{U\mp T}{k}\qquad\text{und}\qquad\frac{a^{\frac32}\mathpunct{.}360^0}{k}-\frac{U\pm T}{k}\mathpunct{\cdot}
\]

\par\Needspace{6\baselineskip}\medskip
\hypertarget{de-native-149-article108}{}\pdfbookmark[2]{108.}{de-article-108}
\begin{center}\textbf{108.}\end{center}
Betrachtet man die Parabel als Ellipse mit unendlich großer Hauptachse, so geht der im vorigen Artikel gefundene Ausdruck für die Zeit in $\dfrac1{6k}\{(r+r'+\rho)^{\frac32}\mp(r+r'-\rho)^{\frac32}\}$ über. Da diese Herleitung der Formel vielleicht Anlass zu einigen Zweifeln gibt, stellen wir eine andere Herleitung dar, die von der Ellipse unabhängig ist.
\par\SourceLeaf{150}
Setzen wir der Kürze halber
\[
\operatorname{tang}\tfrac12v=\theta,\qquad\operatorname{tang}\tfrac12v'=\theta',
\]
\noindent so ergibt sich
\[
\begin{aligned}
r&=\tfrac12p(1+\theta\theta),&r'&=\tfrac12p(1+\theta'\theta'),\\[.6em]
\cos v&=\frac{1-\theta\theta}{1+\theta\theta},&\cos v'&=\frac{1-\theta'\theta'}{1+\theta'\theta'},\\[.6em]
\sin v&=\frac{2\theta}{1+\theta\theta},&\sin v'&=\frac{2\theta'}{1+\theta'\theta'}\mathpunct{\cdot}
\end{aligned}
\]
\noindent Daraus folgt
\[
\begin{aligned}
r'\cos v'-r\cos v&=\tfrac12p(\theta\theta-\theta'\theta')\\[.6em]
r'\sin v'-r\sin v&=p(\theta'-\theta),
\end{aligned}
\]
\noindent und somit
\[
\rho\rho=\tfrac14pp(\theta'-\theta)^2(4+(\theta'+\theta)^2).
\]
\begingroup\postdisplaypenalty=10000
\noindent Man sieht leicht, dass
\[
\theta'-\theta=\frac{\sin f}{\cos\tfrac12v\cos\tfrac12v'},
\]
\noindent eine positive Größe ist.\endgroup\ Setzen wir also
\[
\BareRoot{(1+\tfrac14(\theta'+\theta)^2)}=\eta,
\]
\noindent so gilt
\[
\rho=p(\theta'-\theta)\eta.
\]
\noindent Ferner gilt
\[
r+r'=\tfrac12p(2+\theta\theta+\theta'\theta')=p(\eta\eta+\tfrac14(\theta'-\theta)^2):
\]
\noindent und daher
\[
\begin{aligned}
\frac{r+r'+\rho}{p}&=(\eta+\tfrac12(\theta'-\theta))^2\\[.6em]
\frac{r+r'-\rho}{p}&=(\eta-\tfrac12(\theta'-\theta))^2.
\end{aligned}
\]
\HistoricalUnmarkedNote{[Handschriftliche Bemerkung:] $\eta$ ist der Kosekans des Winkels zwischen der Sehne und der Achse\\
$\tfrac12(\theta'+\theta)$ ist sein Kotangens\\
$\dfrac{r'-r}{\rho}$ ist sein Kosinus $=\cos\psi$
\[
\begin{aligned}
p&=\tfrac12\sin\psi^2\{r+r'+\BareRoot{((r+r')^2-\rho\rho)}\}\\[.6em]
&=(r'+r)\frac{\rho\rho-(r'-r)^2}{\rho\rho}\Bigl\{1-\tfrac14\frac{\rho\rho}{(r'+r)^2}\\[.6em]
&\qquad-\tfrac1{16}\frac{\rho^4}{(r'+r)^4}-\cdots\Bigr\}.
\end{aligned}
\]}
\par
Aus der ersten Gleichung folgt unmittelbar
\[
+\BareRoot{\frac{r+r'+\rho}{p}}=\eta+\tfrac12(\theta'-\theta),
\]
\noindent da $\eta$ und $\theta'-\theta$ positive Größen sind. Nun ist $\tfrac12(\theta'-\theta)$ kleiner \SourceLeaf{151}oder größer als $\eta$, je nachdem, ob
\[
\eta\eta-\tfrac14(\theta'-\theta)^2=1+\theta\theta'=\frac{\cos f}{\cos\tfrac12v\cos\tfrac12v'}
\]
\noindent positiv oder negativ ist. \begingroup\postdisplaypenalty=10000 Aus der zweiten Gleichung folgt somit
\[
\pm\BareRoot{\frac{r+r'-\rho}{p}}=\eta-\tfrac12(\theta'-\theta),
\]
\noindent wobei das obere oder untere Vorzeichen zu wählen ist, je nachdem, ob der um die Sonne beschriebene Winkel unter $180^0$ oder über $180^0$ liegt.\endgroup
\par
Aus der Gleichung, die in Artikel 98 auf die zweite folgt, erhalten wir ferner
\[
\begin{aligned}
\frac{2kt}{p^{\frac32}}&=(\theta'-\theta)(1+\theta\theta'+\tfrac13(\theta'-\theta)^2)\\[.6em]
&=(\theta'-\theta)(\eta\eta+\tfrac1{12}(\theta'-\theta)^2)\\[.6em]
&=\tfrac13(\eta+\tfrac12(\theta'-\theta))^3-\tfrac13(\eta-\tfrac12(\theta'-\theta))^3,
\end{aligned}
\]
\begingroup\postdisplaypenalty=10000
\noindent woraus unmittelbar folgt
\[
kt=\tfrac16\{(r+r'+\rho)^{\frac32}\mp(r+r'-\rho)^{\frac32}\}
\]
\noindent wobei das obere oder untere Vorzeichen gilt, je nachdem, ob $2f$ unter oder über $180^0$ liegt.\endgroup
\HistoricalUnmarkedNote{[Handschriftliche Bemerkung:] Die mittlere Zeit zwischen zwei Orten auf einer Parabel ergibt sich aus der Formel
\[
\begin{aligned}
&\frac1{2k\BareRoot{18}}\Biggl\{-\Biggl(\frac{r'-r}{\BareRoot{\frac{r'+r+\rho}{2}}\mp\BareRoot{\frac{r'+r-\rho}{2}}}\Biggr)^3\\[.8em]
&\qquad+\frac{3(r'r'-rr)}{\BareRoot{\frac{r'+r+\rho}{2}}\mp\BareRoot{\frac{r'+r-\rho}{2}}}\Biggr\}\\[.8em]
&=-\frac1{3k}\Biggl(\frac{r'-r}{\BareRoot{(r'+r+\rho)}\mp\BareRoot{(r'+r-\rho)}}\Biggr)^3\\[.8em]
&\qquad+\frac1{2k}\frac{r'r'-rr}{\BareRoot{(r'+r+\rho)}\mp\BareRoot{(r'+r-\rho)}}\mathpunct{\cdot}
\end{aligned}
\]
\par\noindent Abstand im Perihel $=\dfrac{\rho\rho-(r'-r)^2}{4\{r'+r\mp\BareRoot{((r'+r)^2-\rho\rho)}\}}\mathpunct{\cdot}$}

\par\Needspace{6\baselineskip}\medskip
\hypertarget{de-native-151-article109}{}\pdfbookmark[2]{109.}{de-article-109}
\begin{center}\textbf{109.}\end{center}
Verwenden wir für die Hyperbel die Zeichen $\alpha$, $C$ und $c$ in derselben Bedeutung wie in Artikel 99, so ergibt sich aus den Gleichungen VIII und IX in Artikel 21
\[
\begin{aligned}
r'\cos v'-r\cos v&=-\tfrac12\left(c-\frac1c\right)\left(C-\frac1C\right)\alpha\\[.7em]
r'\sin v'-r\sin v&=\tfrac12\left(c-\frac1c\right)\left(C+\frac1C\right)\alpha\BareRoot{(ee-1)},
\end{aligned}
\]
\noindent und somit
\[
\rho=\tfrac12\alpha\left(c-\frac1c\right)\BareRoot{\left(ee\left(C+\frac1C\right)^2-4\right)}.
\]
\noindent\SourceLeaf{152}Sei $\gamma$ die durch die Gleichung $\gamma+\dfrac1\gamma=e\left(C+\dfrac1C\right)$ bestimmte Größe. Da dieser Gleichung offenbar \emph{zwei} zueinander reziproke Werte genügen, wählen wir denjenigen, der größer als 1 ist. Damit ergibt sich
\[
\rho=\tfrac12\alpha\left(c-\frac1c\right)\left(\gamma-\frac1\gamma\right)\mathpunct{\cdot}
\]
\noindent Ferner gilt
\[
\begin{aligned}
r+r'&=\tfrac12\alpha\left(e\left(c+\frac1c\right)\left(C+\frac1C\right)-4\right)\\[.7em]
&=\tfrac12\alpha\left(\left(c+\frac1c\right)\left(\gamma+\frac1\gamma\right)-4\right),
\end{aligned}
\]
\noindent und somit
\[
\begin{aligned}
r+r'+\rho&=\alpha\left(\BareRoot{c\gamma}-\BareRoot{\frac1{c\gamma}}\right)^2\\[.7em]
r+r'-\rho&=\alpha\left(\BareRoot{\frac\gamma c}-\BareRoot{\frac c\gamma}\right)^2\mathpunct{\cdot}
\end{aligned}
\]
\noindent Setzen wir also
\[
\BareRoot{\frac{r+r'+\rho}{4\alpha}}=m,\qquad\BareRoot{\frac{r+r'-\rho}{4\alpha}}=n,
\]
\noindent so gilt notwendig $\BareRoot{c\gamma}-\BareRoot{\dfrac1{c\gamma}}=2m$. Um zu entscheiden, ob $\BareRoot{\dfrac\gamma c}-\BareRoot{\dfrac c\gamma}$ den Wert $=+2n$ oder $=-2n$ annimmt, müssen wir feststellen, ob $\gamma$ größer oder kleiner als $c$ ist. Aus Gleichung 8 in Artikel 99 folgt leicht, dass der erste Fall immer dann eintritt, wenn $2f$ unter $180^0$ liegt, und der zweite immer dann, wenn $2f$ über $180^0$ liegt. Schließlich ergibt sich aus demselben Artikel
\[
\begin{aligned}
\frac{kt}{\alpha^{\frac32}}&=\tfrac12\left(\gamma+\frac1\gamma\right)\left(c-\frac1c\right)-2\log c\\[.8em]
&=\tfrac12\left(c\gamma-\frac1{c\gamma}\right)-\tfrac12\left(\frac\gamma c-\frac c\gamma\right)-\log c\gamma+\log\frac\gamma c\\[.8em]
&=2m\BareRoot{(1+mm)}\mp2n\BareRoot{(1+nn)}\\[.5em]
&\qquad-2\log\bigl(\BareRoot{(1+mm)}+m\bigr)\pm2\log\bigl(\BareRoot{(1+nn)}+n\bigr)
\end{aligned}
\]
\noindent wobei die unteren Vorzeichen stets für den Fall $2f>180^0$ gelten. Nun lässt sich
\[
\log\bigl(\BareRoot{(1+mm)}+m\bigr)
\]
\noindent leicht in die folgende Reihe entwickeln
\[
m-\tfrac13\cdot\tfrac12m^3+\tfrac15\cdot\frac{1\mathpunct{.}3}{2\mathpunct{.}4}m^5-\tfrac17\cdot\frac{1\mathpunct{.}3\mathpunct{.}5}{2\mathpunct{.}4\mathpunct{.}6}m^7+\text{usw.}
\]
\noindent Das folgt unmittelbar aus $\mathrm d\log\bigl(\BareRoot{(1+mm)}+m\bigr)=\dfrac{\mathrm dm}{\BareRoot{(1+mm)}}\mathpunct{\cdot}$ Damit erhalten wir
\[
\begin{aligned}
&2m\BareRoot{(1+mm)}-2\log\bigl(\BareRoot{(1+mm)}+m\bigr)\\[.6em]
&\qquad=4\left(\tfrac13m^3-\tfrac15\cdot\tfrac12m^5+\tfrac17\cdot\frac{1\mathpunct{.}3}{2\mathpunct{.}4}m^7-\text{usw.}\right)
\end{aligned}
\]
\noindent\SourceLeaf{153}und ebenso eine ganz entsprechende Formel, wenn man $m$ mit $n$ vertauscht. Setzen wir schließlich
\[
\begin{aligned}
T={}&\tfrac16(r+r'-\rho)^{\frac32}-\tfrac1{80}\cdot\frac1\alpha(r+r'-\rho)^{\frac52}\\[.6em]
&+\tfrac3{1792}\cdot\frac1{\alpha\alpha}(r+r'-\rho)^{\frac72}-\tfrac5{18432}\cdot\frac1{\alpha^3}(r+r'-\rho)^{\frac92}+\text{usw.}
\end{aligned}
\]
\[
\begin{aligned}
U={}&\tfrac16(r+r'+\rho)^{\frac32}-\tfrac1{80}\cdot\frac1\alpha(r+r'+\rho)^{\frac52}\\[.6em]
&+\tfrac3{1792}\cdot\frac1{\alpha\alpha}(r+r'+\rho)^{\frac72}-\tfrac5{18432}\cdot\frac1{\alpha^3}(r+r'+\rho)^{\frac92}+\text{usw.,}
\end{aligned}
\]
\noindent so folgt $kt=U\mp T$. Diese Ausdrücke stimmen vollständig mit den in Artikel 107 angegebenen überein, wenn man dort $a$ durch $-\alpha$ ersetzt.
\par
Sowohl für die Ellipse als auch für die Hyperbel sind diese Reihen in der Praxis besonders bequem, wenn $a$ oder $\alpha$ einen sehr großen Wert annimmt, das heißt, wenn der Kegelschnitt einer Parabel sehr nahekommt. In einem solchen Fall ließen sie sich auch zur Lösung der oben behandelten Aufgabe (Artikel 85--105) verwenden. Da sie aber nach unserem Urteil selbst dann nicht die Kürze der oben angegebenen Lösung bieten, gehen wir auf dieses Verfahren nicht näher ein.
\par\bigskip\begin{center}\rule{.23\linewidth}{.35pt}\end{center}

\clearpage
\SourceLeaf{154}\pdfbookmark[1]{Abschnitt IV.}{de-sectio-quarta}
\begin{center}
{\large ABSCHNITT IV.}\par\medskip
\emph{Beziehungen zwischen mehreren Orten im Raum.}\par\bigskip
\hypertarget{de-native-154-article110}{}\pdfbookmark[2]{110.}{de-article-110}\textbf{110.}
\end{center}
Die in diesem Abschnitt betrachteten Beziehungen sind von der Beschaffenheit der Bahn unabhängig und beruhen allein auf der Annahme, dass alle Bahnpunkte mit der Sonne in derselben Ebene liegen. Wir begnügen uns hier damit, einige der einfachsten Beziehungen zu berühren, und behalten uns die verwickelteren und spezielleren für das zweite Buch vor.

Zwei Orte eines Himmelskörpers im Raum bestimmen die Lage der Bahnebene vollständig, sofern sie nicht mit der Sonne auf derselben Geraden liegen. Da sich der Ort eines Punktes im Raum vor allem auf zwei Arten angeben lässt, ergeben sich daraus zwei Aufgaben.

Wir nehmen zunächst an, die beiden Orte seien durch ihre heliozentrischen Längen und Breiten gegeben, die wir in dieser Reihenfolge mit $\lambda$, $\lambda'$, $\beta$ und $\beta'$ bezeichnen. Die Abstände von der Sonne gehen in die Rechnung nicht ein. Bezeichnet $\AscendingNode$ die Länge des aufsteigenden Knotens und $i$ die Neigung der Bahn gegen die Ekliptik, so gilt
\[
\begin{aligned}
\operatorname{tang}\beta&=\operatorname{tang}i\sin(\lambda-\AscendingNode)\\
\operatorname{tang}\beta'&=\operatorname{tang}i\sin(\lambda'-\AscendingNode).
\end{aligned}
\]
Die Bestimmung der Unbekannten $\AscendingNode$ und $\operatorname{tang}i$ führt hier auf die in Artikel 78, II behandelte Aufgabe zurück. Nach der ersten Lösung erhalten wir
\[
\begin{aligned}
\operatorname{tang}i\sin(\lambda-\AscendingNode)&=\operatorname{tang}\beta\\
\operatorname{tang}i\cos(\lambda-\AscendingNode)&=\frac{\operatorname{tang}\beta'-\operatorname{tang}\beta\cos(\lambda'-\lambda)}{\sin(\lambda'-\lambda)};
\end{aligned}
\]
\SourceLeaf{155}Nach der dritten Lösung hingegen finden wir $\AscendingNode$ aus der Gleichung
\[
\operatorname{tang}(\tfrac12\lambda+\tfrac12\lambda'-\underset{\rule{.45em}{.35pt}}{\AscendingNode})=\frac{\sin(\beta'+\beta)\operatorname{tang}\tfrac12(\lambda'-\lambda)}{\sin(\beta'-\beta)}
\]
Das ist etwas bequemer, wenn die Winkel $\beta$ und $\beta'$ unmittelbar gegeben sind und nicht durch die Logarithmen ihrer Tangenten. Zur Bestimmung von $i$ müssen wir jedoch auf eine der folgenden Formeln zurückgreifen
\[
\operatorname{tang}i=\frac{\operatorname{tang}\beta}{\sin(\lambda-\AscendingNode)}=\frac{\operatorname{tang}\beta'}{\sin(\lambda'-\AscendingNode)}\mathpunct{\cdot}
\]
Bei der Bestimmung des Winkels $\lambda-\AscendingNode$ oder $\tfrac12\lambda+\tfrac12\lambda'-\AscendingNode$ aus seiner Tangente ist die Mehrdeutigkeit so aufzulösen, dass $\operatorname{tang}i$ positiv oder negativ ausfällt, je nachdem, ob die auf die Ekliptik projizierte Bewegung rechtläufig oder rückläufig ist. Diese Unsicherheit lässt sich also nur beheben, wenn feststeht, auf welcher Seite der Himmelskörper vom ersten Ort zum zweiten gelangt ist. Andernfalls kann man den aufsteigenden Knoten nicht vom absteigenden unterscheiden.

Sind die Winkel $\AscendingNode$ und $i$ gefunden, so erhält man die Breitenargumente $u'$ und $u$ aus den Formeln
\[
\operatorname{tang}u=\frac{\operatorname{tang}(\lambda-\AscendingNode)}{\cos i},\qquad
\operatorname{tang}u'=\frac{\operatorname{tang}(\lambda'-\AscendingNode)}{\cos i},
\]
Die Breitenargumente sind im ersten oder zweiten Halbkreis zu nehmen, je nachdem, ob die entsprechenden Breiten nördlich oder südlich sind. Diesen Formeln fügen wir noch die folgenden hinzu, von denen man nach Belieben die eine oder andere zur Kontrolle der Rechnung verwenden kann.
\[
\begin{aligned}
\cos u&=\cos\beta\cos(\lambda-\AscendingNode),&\quad \cos u'&=\cos\beta'\cos(\lambda'-\AscendingNode),\\[3pt]
\sin u&=\frac{\sin\beta}{\sin i},&\sin u'&=\frac{\sin\beta'}{\sin i},
\end{aligned}
\]
\[
\begin{aligned}
\sin(u'+u)&=\frac{\sin(\lambda+\lambda'-2\AscendingNode)\cos\beta\cos\beta'}{\cos i},\\[3pt]
\sin(u'-u)&=\frac{\sin(\lambda'-\lambda)\cos\beta\cos\beta'}{\cos i}\mathpunct{\cdot}
\end{aligned}
\]

\par\Needspace{6\baselineskip}\medskip
\hypertarget{de-native-155-article111}{}\pdfbookmark[2]{111.}{de-article-111}
\begin{center}\textbf{111.}\end{center}
Wir nehmen nun zweitens an, die beiden Orte seien durch ihre Abstände von drei Ebenen gegeben, die einander in der Sonne rechtwinklig schneiden. Wir bezeichnen diese Abstände für den ersten Ort mit $x$, $y$ und $z$, für den zweiten mit $x'$, $y'$ und $z'$. Die dritte Ebene sei die Ekliptik selbst, und die positiven Pole der ersten und zweiten Ebene sollen bei den Längen $N$ und $90^0+N$ liegen. So gilt nach Artikel 53, wenn die beiden Radiusvektoren
\SourceLeaf{156}mit $r$ und $r'$ bezeichnet werden,
\[
\begin{aligned}
x&=r\cos u\cos(N-\AscendingNode)+r\sin u\sin(N-\AscendingNode)\cos i\\
y&=r\sin u\cos(N-\AscendingNode)\cos i-r\cos u\sin(N-\AscendingNode)\\
z&=r\sin u\sin i\\
x'&=r'\cos u'\cos(N-\AscendingNode)+r'\sin u'\sin(N-\AscendingNode)\cos i\\
y'&=r'\sin u'\cos(N-\AscendingNode)\cos i-r'\cos u'\sin(N-\AscendingNode)\\
z'&=r'\sin u'\sin i.
\end{aligned}
\]
Daraus folgt
\[
\begin{aligned}
zy'-yz'&=rr'\sin(u'-u)\sin(N-\AscendingNode)\sin i\\
xz'-zx'&=rr'\sin(u'-u)\cos(N-\AscendingNode)\sin i\\
xy'-yx'&=rr'\sin(u'-u)\cos i.
\end{aligned}
\]
Aus der Verbindung der ersten und zweiten Formel erhält man $N-\AscendingNode$ und $rr'\sin(u'-u)\sin i$. Daraus und aus der dritten Formel ergeben sich $i$ und $rr'\sin(u'-u)$.

Wird der Ort, dem die Koordinaten $x'$, $y'$ und $z'$ entsprechen, als der zeitlich spätere angenommen, so muss $u'$ größer sein als $u$. Steht außerdem fest, ob der um die Sonne vom ersten bis zum zweiten Ort überstrichene Winkel kleiner oder größer als zwei rechte Winkel ist, so müssen $rr'\sin(u'-u)\sin i$ und $rr'\sin(u'-u)$ im ersten Fall positiv und im zweiten negativ sein. Dann ist $N-\AscendingNode$ eindeutig bestimmt, und zugleich entscheidet das Vorzeichen von $xy'-yx'$, ob die Bewegung rechtläufig oder rückläufig ist. Ist umgekehrt die Bewegungsrichtung bekannt, so lässt sich aus dem Vorzeichen von $xy'-yx'$ entscheiden, ob $u'-u$ kleiner oder größer als $180^0$ zu nehmen ist. Sind hingegen sowohl die Bewegungsrichtung als auch die Beschaffenheit des um die Sonne überstrichenen Winkels völlig unbekannt, so kann man den aufsteigenden Knoten offenbar nicht vom absteigenden unterscheiden.

Man erkennt leicht, dass, ebenso wie $\cos i$ der Kosinus der Neigung der Bahnebene gegen die dritte Ebene ist, $\sin(N-\AscendingNode)\sin i$ und $\cos(N-\AscendingNode)\sin i$ die Kosinus der Neigungen gegen die erste beziehungsweise zweite Ebene sind. Ferner ist $rr'\sin(u'-u)$ der doppelte Flächeninhalt des von den beiden Radiusvektoren eingeschlossenen Dreiecks, und $zy'-yz'$, $xz'-zx'$ und $xy'-yx'$ sind die doppelten Flächeninhalte der Projektionen desselben Dreiecks auf die jeweiligen Ebenen.

Schließlich ist klar, dass anstelle der Ekliptik jede beliebige andere Ebene als dritte Ebene dienen kann, sofern alle durch ihre Beziehungen zur Ekliptik bestimmten Größen in gleicher Weise auf die jeweils gewählte dritte Ebene bezogen werden.

\par\Needspace{6\baselineskip}\medskip
\SourceLeaf{157}\pdfbookmark[2]{112.}{de-article-112}
\begin{center}\textbf{112.}\end{center}
Es seien $x''$, $y''$ und $z''$ die Koordinaten eines dritten Ortes, $u''$ sein Breitenargument und $r''$ sein Radiusvektor. Wir bezeichnen die Größen
\[
r'r''\sin(u''-u'),\qquad rr''\sin(u''-u),\qquad rr'\sin(u'-u),
\]
die die doppelten Flächeninhalte der Dreiecke zwischen dem zweiten und dritten, dem ersten und dritten sowie dem ersten und zweiten Radiusvektor sind, mit $n$, $n'$ beziehungsweise $n''$. Für $x''$, $y''$ und $z''$ erhält man somit Ausdrücke, die den im vorigen Artikel für $x$, $y$, $z$ und für $x'$, $y'$, $z'$ angegebenen ähnlich sind. Mithilfe von Lemma I in Artikel 78 lassen sich daraus leicht die folgenden Gleichungen ableiten.
\[
\begin{aligned}
0&=nx-n'x'+n''x''\\
0&=ny-n'y'+n''y''\\
0&=nz-n'z'+n''z''.
\end{aligned}
\]
Es seien nun $\alpha$, $\alpha'$ und $\alpha''$ die geozentrischen Längen des Himmelskörpers an den drei Orten, $\beta$, $\beta'$ und $\beta''$ seine geozentrischen Breiten und $\delta$, $\delta'$ und $\delta''$ seine auf die Ekliptik projizierten Abstände von der Erde. Ferner seien $L$, $L'$ und $L''$ die entsprechenden heliozentrischen Längen der Erde und $B$, $B'$ und $B''$ ihre Breiten. Diese Breiten setzen wir nicht $=0$, damit sich die Parallaxe berücksichtigen und nach Belieben anstelle der Ekliptik jede andere Ebene wählen lässt. Schließlich seien $D$, $D'$ und $D''$ die auf die Ekliptik projizierten Abstände der Erde von der Sonne. Drückt man nun $x$, $y$ und $z$ durch $L$, $B$, $D$, $\alpha$, $\beta$ und $\delta$ aus und verfährt ebenso mit den Koordinaten des zweiten und dritten Ortes, so nehmen die vorangehenden Gleichungen die folgende Form an.
\[
\begin{aligned}
1)\quad 0&=n(\delta\cos\alpha+D\cos L)-n'(\delta'\cos\alpha'+D'\cos L')\\
&\qquad+n''(\delta''\cos\alpha''+D''\cos L'')\\[.5ex]
2)\quad 0&=n(\delta\sin\alpha+D\sin L)-n'(\delta'\sin\alpha'+D'\sin L')\\
&\qquad+n''(\delta''\sin\alpha''+D''\sin L'')\\[.5ex]
3)\quad 0&=n(\delta\operatorname{tang}\beta+D\operatorname{tang}B)-n'(\delta'\operatorname{tang}\beta'+D'\operatorname{tang}B')\\
&\qquad+n''(\delta''\operatorname{tang}\beta''+D''\operatorname{tang}B'').
\end{aligned}
\]
Betrachtet man hier $\alpha$, $\beta$, $D$, $L$ und $B$ sowie die entsprechenden Größen für die beiden übrigen Orte als bekannt und teilt die Gleichungen durch $n$, $n'$ oder $n''$, so bleiben fünf Unbekannte. Von diesen kann man zwei eliminieren oder aus zwei beliebigen die übrigen drei bestimmen. Auf diese Weise führen die drei Gleichungen zu vielen wichtigen Folgerungen, von denen wir hier einige besonders bemerkenswerte entwickeln.

\par\Needspace{6\baselineskip}\medskip
\SourceLeaf{158}\pdfbookmark[2]{113.}{de-article-113}
\begin{center}\textbf{113.}\end{center}
Damit die Formeln nicht allzu umfangreich werden, verwenden wir die folgenden Abkürzungen. Zunächst bezeichnen wir die Größe
\[
\operatorname{tang}\beta\sin(\alpha''-\alpha')+\operatorname{tang}\beta'\sin(\alpha-\alpha'')+\operatorname{tang}\beta''\sin(\alpha'-\alpha)
\]
mit $(0.1.2)$. Ersetzt man in diesem Ausdruck Länge und Breite eines beliebigen geozentrischen Ortes durch Länge und Breite eines beliebigen der drei heliozentrischen Orte der Erde, so ersetzen wir im Zeichen $(0.1.2)$ die dem ersten Ort entsprechende Zahl durch die römische Zahl für den eingesetzten Ort. So bezeichnet etwa das Zeichen $(0.1.\mathrm{I})$ die Größe
\[
\operatorname{tang}\beta\sin(L'-\alpha')+\operatorname{tang}\beta'\sin(\alpha-L')+\operatorname{tang}B'\sin(\alpha'-\alpha)
\]
und das Zeichen $(0.\mathrm{O}.2)$ die Größe
\[
\operatorname{tang}\beta\sin(\alpha''-L)+\operatorname{tang}B\sin(\alpha-\alpha'')+\operatorname{tang}\beta''\sin(L-\alpha).
\]
Ebenso ändern wir das Zeichen, wenn im ersten Ausdruck \emph{zwei} geozentrische Paare aus Länge und Breite durch zwei beliebige heliozentrische Paare der Erde ersetzt werden. Werden zwei Paare aus Länge und Breite, die in denselben Ausdruck eingehen, lediglich miteinander vertauscht, so muss man auch im Zeichen die entsprechenden Zahlen vertauschen. Der Wert selbst ändert sich dabei nicht, sondern wird nur aus einem positiven zu einem negativen oder aus einem negativen zu einem positiven. So gilt etwa $(0.1.2)=-(0.2.1)=(1.2.0)=-(1.0.2)=(2.0.1)=-(2.1.0)$. Alle auf diese Weise entstehenden Größen lassen sich daher auf die folgenden 19 zurückführen
\[
\begin{aligned}
&(0.1.2)\\
&(0.1.\mathrm{O}),\ (0.1.\mathrm{I}),\ (0.1.\mathrm{II}),\\
&(0.\mathrm{O}.2),\ (0.\mathrm{I}.2),\ (0.\mathrm{II}.2),\\
&(\mathrm{O}.1.2),\ (\mathrm{I}.1.2),\ (\mathrm{II}.1.2)\\
&(0.\mathrm{O}.\mathrm{I}),\ (0.\mathrm{O}.\mathrm{II}),\ (0.\mathrm{I}.\mathrm{II}),\\
&(1.\mathrm{O}.\mathrm{I}),\ (1.\mathrm{O}.\mathrm{II}),\ (1.\mathrm{I}.\mathrm{II}),\\
&(2.\mathrm{O}.\mathrm{I}),\ (2.\mathrm{O}.\mathrm{II}),\ (2.\mathrm{I}.\mathrm{II}),
\end{aligned}
\]
Zu ihnen kommt als zwanzigste $(\mathrm{O}.\mathrm{I}.\mathrm{II})$ hinzu.
\par
Es lässt sich leicht zeigen, dass jeder dieser Ausdrücke, multipliziert mit dem Produkt der Kosinus der drei in ihn eingehenden Breiten, gleich dem sechsfachen Volumen der Pyramide ist, deren Spitze in der Sonne liegt und deren Grundfläche das Dreieck aus den drei Punkten der Himmelskugel ist, die den in den Ausdruck eingehenden Orten entsprechen, wenn man den Radius der Kugel $=1$ setzt. Liegen also diese drei \SourceLeaf{159}Orte auf demselben Großkreis, so muss der Wert des Ausdrucks $=0$ sein. Dies trifft für die drei heliozentrischen Orte der Erde stets zu, wenn wir die Parallaxen und die durch Störungen verursachten Breiten der Erde außer Betracht lassen, das heißt, wenn wir die Erde in der Ebene der Ekliptik selbst ansetzen. Unter dieser Annahme gilt daher stets $(\mathrm{O}.\mathrm{I}.\mathrm{II})=0$. Diese Gleichung ist eine Identität, wenn die Ekliptik selbst als dritte Ebene gewählt wurde. Verschwinden ferner $B$ und $B'$ und gilt $B''=0$, so werden alle diese Ausdrücke bis auf den ersten viel einfacher. Vom zweiten bis zum zehnten bestehen sie jeweils aus zwei Gliedern, vom elften bis zum neunzehnten jeweils aus einem einzigen Glied.

\par\Needspace{6\baselineskip}\medskip
\hypertarget{de-native-159-article114}{}\pdfbookmark[2]{114.}{de-article-114}
\begin{center}\textbf{114.}\end{center}
Multipliziert man Gleichung 1 mit $\sin\alpha''\operatorname{tang}B''-\sin L''\operatorname{tang}\beta''$, Gleichung 2 mit $\cos L''\operatorname{tang}\beta''-\cos\alpha''\operatorname{tang}B''$ und Gleichung 3 mit $\sin(L''-\alpha'')$ und addiert die Produkte, so erhält man
\[
\begin{aligned}
0={}&n\{(0.2.\mathrm{II})\delta+(\mathrm{O}.2.\mathrm{II})D\}\\
&-n'\{(1.2.\mathrm{II})\delta'+(\mathrm{I}.2.\mathrm{II})D'\}
\end{aligned}\tag*{4)}
\]
und ebenso oder, bequemer, durch bloßes Vertauschen der Orte
\[
\begin{aligned}
0={}&n\{(0.1.\mathrm{I})\delta+(\mathrm{O}.1.\mathrm{I})D\}\\
&+n''\{(2.1.\mathrm{I})\delta''+(\mathrm{II}.1.\mathrm{I})D''\}
\end{aligned}\tag*{5)}
\]
\[
\begin{aligned}
0={}&n'\{(1.0.\mathrm{O})\delta'+(\mathrm{I}.0.\mathrm{O})D'\}\\
&-n''\{(2.0.\mathrm{O})\delta''+(\mathrm{II}.0.\mathrm{O})D''\}.
\end{aligned}\tag*{6)}
\]
Ist also das Verhältnis der Größen $n$, $n'$ gegeben, so lässt sich mithilfe von Gleichung 4 aus $\delta$ der Wert von $\delta'$ oder der Wert von $\delta$ aus $\delta'$ bestimmen. Entsprechendes gilt für die Gleichungen 5 und 6. Aus der Verbindung der Gleichungen 4, 5 und 6 ergibt sich die Gleichung
\[
\begin{aligned}
&\frac{(0.2.\mathrm{II})\delta+(\mathrm{O}.2.\mathrm{II})D}{(0.1.\mathrm{I})\delta+(\mathrm{O}.1.\mathrm{I})D}\\[.6em]
&\qquad\times\frac{(1.0.\mathrm{O})\delta'+(\mathrm{I}.0.\mathrm{O})D'}{(1.2.\mathrm{II})\delta'+(\mathrm{I}.2.\mathrm{II})D'}\\[.6em]
&\qquad\times\frac{(2.1.\mathrm{I})\delta''+(\mathrm{II}.1.\mathrm{I})D''}{(2.0.\mathrm{O})\delta''+(\mathrm{II}.0.\mathrm{O})D''}=-1,
\end{aligned}\tag*{7)}
\]
mit der man aus zwei Abständen des Himmelskörpers von der Erde den dritten bestimmen kann. Es lässt sich jedoch zeigen, dass Gleichung 7 zu einer Identität wird und somit zur Bestimmung eines Abstands aus den beiden anderen ungeeignet ist, wenn $B=B'=B''=0$ und
\[
\left.\begin{aligned}
&\operatorname{tang}\beta'\operatorname{tang}\beta''\sin(L-\alpha)\sin(L''-L')\\
&+\operatorname{tang}\beta''\operatorname{tang}\beta\sin(L'-\alpha')\sin(L-L'')\\
&+\operatorname{tang}\beta\operatorname{tang}\beta'\sin(L''-\alpha'')\sin(L'-L)
\end{aligned}\right\}=0.
\]
\par
Die folgende Formel vermeidet diese Schwierigkeit und ergibt sich \SourceLeaf{160}leicht aus den Gleichungen 1, 2 und 3.
\[
\begin{aligned}
&(0.1.2)\delta\delta'\delta''+(\mathrm{O}.1.2)D\delta'\delta''\\
&+(0.\mathrm{I}.2)D'\delta\delta''+(0.1.\mathrm{II})D''\delta\delta'\\
&+(0.\mathrm{I}.\mathrm{II})D'D''\delta+(\mathrm{O}.1.\mathrm{II})DD''\delta'\\
&+(\mathrm{O}.\mathrm{I}.2)DD'\delta''+(\mathrm{O}.\mathrm{I}.\mathrm{II})DD'D''=0.
\end{aligned}\tag*{8)}
\]
\par
Multipliziert man Gleichung 1 mit $\sin\alpha'\operatorname{tang}\beta''-\sin\alpha''\operatorname{tang}\beta'$, Gleichung 2 mit $\cos\alpha''\operatorname{tang}\beta'-\cos\alpha'\operatorname{tang}\beta''$ und Gleichung 3 mit $\sin(\alpha''-\alpha')$ und addiert die Produkte, so erhält man
\[
\begin{aligned}
0={}&n\{(0.1.2)\delta+(\mathrm{O}.1.2)D\}\\
&-n'(\mathrm{I}.1.2)D'+n''(\mathrm{II}.1.2)D''
\end{aligned}\tag*{9)}
\]
und ebenso
\[
\begin{aligned}
0={}&n(0.\mathrm{O}.2)D-n'\{(0.1.2)\delta'+(0.\mathrm{I}.2)D'\}\\
&+n''(0.\mathrm{II}.2)D''
\end{aligned}\tag*{10)}
\]
\[
\begin{aligned}
0={}&n(0.1.\mathrm{O})D-n'(0.1.\mathrm{I})D'\\
&+n''\{(0.1.2)\delta''+(0.1.\mathrm{II})D''\}.
\end{aligned}\tag*{11)}
\]
Mithilfe dieser Gleichungen lassen sich aus dem bekannten Verhältnis der Größen $n$, $n'$, $n''$ die Abstände $\delta$, $\delta'$, $\delta''$ ermitteln. Dieser Schluss gilt jedoch nur im Allgemeinen und lässt eine Ausnahme zu, wenn $(0.1.2)=0$ ist. In diesem Fall folgt nämlich, wie sich zeigen lässt, aus den Gleichungen 9, 10 und 11 lediglich eine notwendige Beziehung zwischen den Größen $n$, $n'$, $n''$, und zwar aus jeder der drei Gleichungen dieselbe. Die entsprechenden Einschränkungen für die Gleichungen 4, 5 und 6 wird der kundige Leser ohne Weiteres erkennen.
\par
Im Übrigen sind alle hier entwickelten Schlussfolgerungen unbrauchbar, wenn die Bahnebene mit der Ekliptik zusammenfällt. Sind nämlich $\beta$, $\beta'$, $\beta''$, $B$, $B'$, $B''$ sämtlich $=0$, so ist Gleichung 3 eine \emph{Identität}, und damit sind es auch alle darauf folgenden Gleichungen.
\par\bigskip\begin{center}\rule{.23\linewidth}{.35pt}\end{center}

\clearpage
\SourceLeaf{161}\pdfbookmark[0]{Zweites Buch.}{de-liber-secundus}\hypertarget{de-liber-secundus}{}\zlabel{de-liber-secundus}
\begin{center}
{\Large ZWEITES BUCH.}\par\bigskip
{\large UNTERSUCHUNG DER BAHNEN VON HIMMELSKÖRPERN AUS GEOZENTRISCHEN BEOBACHTUNGEN.}\par\bigskip
\rule{3em}{.3pt}\par\bigskip
\pdfbookmark[1]{Erster Abschnitt.}{de-liber-secundus-sectio-prima}
{\large ERSTER ABSCHNITT.}\par\medskip
\emph{Bestimmung der Bahn aus drei vollständigen Beobachtungen.}\par\bigskip
\hypertarget{de-native-161-article115}{}\pdfbookmark[2]{115.}{de-article-115}\textbf{115.}
\end{center}
Zur vollständigen Bestimmung der Bewegung eines Himmelskörpers in seiner Bahn sind \emph{sieben} Elemente erforderlich. Ihre Zahl vermindert sich jedoch um eins, wenn die Masse des Körpers bekannt ist oder vernachlässigt wird. Bei der Bestimmung einer bisher völlig unbekannten Bahn wird sich die Vernachlässigung der Masse kaum vermeiden lassen, da alle Größen von der Ordnung der Störungen so lange außer Betracht bleiben müssen, bis die Massen, von denen sie abhängen, anderweitig bekannt geworden sind. In der vorliegenden Untersuchung vernachlässigen wir daher die Masse des Körpers und vermindern die Zahl der Elemente auf sechs. Zur Bestimmung einer unbekannten Bahn braucht man demnach ebenso viele Größen, die von den Elementen abhängen und voneinander unabhängig sind. Diese Größen können nur aus den von der Erde aus beobachteten Orten des Himmelskörpers stammen. Da jeder dieser Orte zwei Angaben liefert, nämlich Länge und Breite oder Rektaszension und Deklination, ist es am einfachsten, \emph{drei geozentrische Orte} zu verwenden. Sie genügen im Allgemeinen zur Bestimmung der sechs unbekannten Elemente. Diese Aufgabe ist als die \SourceLeaf{162}wichtigste des vorliegenden Werkes anzusehen und wird daher in diesem Abschnitt mit größter Sorgfalt behandelt.

Fällt jedoch im Sonderfall die Bahnebene mit der Ekliptik zusammen und verschwinden somit alle heliozentrischen wie geozentrischen Breiten ihrer Natur nach, so lassen sich die drei verschwindenden geozentrischen Breiten nicht mehr als drei voneinander unabhängige Angaben betrachten. Die Aufgabe bliebe dann unbestimmt, und unendlich viele Bahnen könnten den drei geozentrischen Orten genügen. In einem solchen Fall müssen also vier geozentrische Längen gegeben sein, damit man die vier übrigen unbekannten Elemente bestimmen kann (die Bahnneigung und die Länge des Knotens fallen weg). Obwohl nach dem Prinzip des Ununterscheidbaren nicht zu erwarten ist, dass ein solcher Fall in der Natur jemals eintritt, liegt die Vermutung nahe, dass die Aufgabe, die für eine genau mit der Ekliptikebene zusammenfallende Bahn gänzlich unbestimmt wird, \emph{bei sehr schwach gegen die Ekliptik geneigten Bahnen} wegen der begrenzten Genauigkeit der Beobachtungen nahezu unbestimmt bleiben muss. Schon die geringsten Beobachtungsfehler können hier die Bestimmung der Unbekannten völlig stören. Um auch diesem Fall Rechnung zu tragen, müssen wir sechs andere Angaben wählen. Zu diesem Zweck werden wir im zweiten Abschnitt zeigen, wie man die unbekannte Bahn aus vier Beobachtungen bestimmt, von denen zwei vollständig sind, während bei den beiden übrigen die Breiten oder Deklinationen fehlen.

Schließlich sind alle unsere Beobachtungen wegen der Unvollkommenheit unserer Instrumente und Sinne nur Annäherungen an die Wahrheit. Eine Bahn, die allein auf den sechs unbedingt erforderlichen Angaben beruht, kann daher noch beträchtliche Fehler aufweisen. Um diese Fehler so weit wie möglich zu vermindern und damit die größtmögliche Genauigkeit zu erreichen, bleibt uns nur, möglichst viele möglichst genaue Beobachtungen zu sammeln und die Elemente so zu verfeinern, dass sie mit allen Beobachtungen möglichst gut übereinstimmen, ohne dass für einzelne Beobachtungen völlige Übereinstimmung verlangt wird. Wie man nach den Grundsätzen der Wahrscheinlichkeitsrechnung eine solche Übereinstimmung erzielt, die überall möglichst eng ist, auch wenn sie nirgends vollkommen ist, werden wir im dritten Abschnitt zeigen.

Auf diese Weise lässt sich die Bestimmung der Bahnen, soweit sich die Himmelskörper darin nach den Gesetzen \textsc{Kepler}s bewegen, bis zu jedem gewünschten Grad der Vollkommenheit führen. Die letzte Verfeinerung lässt sich freilich erst vornehmen, \SourceLeaf{163}wenn auch die Störungen, die die übrigen Planeten in der Bewegung hervorrufen, in die Rechnung einbezogen worden sind. Wie man diese Störungen zu berücksichtigen hat, werden wir im vierten Abschnitt kurz angeben, soweit es für unser Vorhaben von Belang erscheint.

\par\medskip
\begin{center}\hypertarget{de-native-163-article116}{}\pdfbookmark[2]{116.}{de-article-116}\textbf{116.}\end{center}
Bevor man eine Bahn aus geozentrischen Beobachtungen bestimmt, muss man an diesen, sofern höchste Genauigkeit verlangt wird, gewisse Reduktionen wegen Nutation, Präzession, Parallaxe und Aberration vornehmen. Bei einer gröberen Rechnung kann man diese kleinen Korrekturen vernachlässigen.

Beobachtungen von Planeten und Kometen werden gewöhnlich in scheinbaren Rektaszensionen und Deklinationen angegeben, also auf die scheinbare Lage des Äquators bezogen. Da sich diese Lage wegen Nutation und Präzession ändert und daher von Beobachtung zu Beobachtung verschieden ist, empfiehlt es sich, zunächst die veränderliche Ebene durch eine feste zu ersetzen. Dazu kann man entweder den Äquator in seiner mittleren Lage für eine bestimmte Epoche oder die Ekliptik wählen. Meist wird die Ekliptik verwendet, doch auch der Äquator hat eigene Vorteile, die Beachtung verdienen.

Wählt man die Äquatorebene, so sind die Beobachtungen zunächst von der Nutation zu befreien und anschließend unter Berücksichtigung der Präzession auf eine beliebige Epoche zu reduzieren. Dieses Verfahren entspricht genau demjenigen, mit dem aus dem beobachteten Ort eines Fixsterns seine mittlere Position für eine gegebene Epoche abgeleitet wird, und bedarf daher hier keiner Erläuterung. Wählt man dagegen die Ekliptikebene, so stehen zwei Verfahren zur Verfügung. Aus den um Nutation und Präzession korrigierten Rektaszensionen und Deklinationen lassen sich mithilfe der mittleren Schiefe die Längen und Breiten ableiten, wobei die erhaltenen Längen bereits auf das mittlere Äquinoktium bezogen sind. Bequemer ist es, aus den scheinbaren Rektaszensionen und Deklinationen mithilfe der scheinbaren Schiefe die Längen und Breiten zu berechnen und dann die Längen von Nutation und Präzession zu befreien.

Die den einzelnen Beobachtungen entsprechenden Orte der Erde werden aus den Sonnentafeln berechnet. Sie sind offenbar auf dieselbe Ebene zu beziehen wie die Beobachtungen des Himmelskörpers. Bei der Berechnung der Sonnenlänge wird daher die Nutation vernachlässigt. Anschließend wird diese Länge unter Berücksichtigung der Präzession auf die \SourceLeaf{164}feste Epoche reduziert und um 180 Grad vergrößert. Scheint es der Mühe wert, die Sonnenbreite zu berücksichtigen, so gibt man ihr das entgegengesetzte Vorzeichen. So erhält man den heliozentrischen Ort der Erde. Ist der Äquator als Grundebene gewählt, so lässt sich dieser Ort mithilfe der mittleren Schiefe in Rektaszension und Deklination umrechnen.

\par\medskip
\begin{center}\hypertarget{de-native-164-article117}{}\pdfbookmark[2]{117.}{de-article-117}\textbf{117.}\end{center}
Der auf diese Weise aus den Tafeln berechnete Ort der Erde ist auf den Erdmittelpunkt zu beziehen, der beobachtete Ort des Himmelskörpers hingegen auf einen Punkt der Erdoberfläche. Diese Abweichung lässt sich auf drei Arten beheben. Man kann die Beobachtung auf den Erdmittelpunkt reduzieren, sie also von der Parallaxe befreien. Man kann den heliozentrischen Ort der Erde auf den tatsächlichen Beobachtungsort reduzieren, indem man die Parallaxe auf den aus den Tafeln berechneten Ort der Sonne richtig anwendet. Schließlich kann man beide Orte auf einen dritten Punkt beziehen, den man am bequemsten als Schnittpunkt der Sichtlinie mit der Ekliptikebene wählt. Die Beobachtung selbst bleibt dabei unverändert. Wie man den Ort der Erde auf diesen Punkt reduziert, haben wir in Artikel 72 gezeigt. Das erste Verfahren lässt sich nur anwenden, wenn der Abstand des Himmelskörpers von der Erde wenigstens annähernd bekannt ist. Dann ist es recht bequem, besonders wenn die Beobachtung unmittelbar im Meridian stattfindet, wo sich die Parallaxe nur auf die Deklination auswirkt. Im Übrigen ist es vorzuziehen, diese Reduktion unmittelbar am beobachteten Ort vorzunehmen, bevor man die Umrechnungen des vorhergehenden Artikels ausführt. Ist der Abstand von der Erde jedoch noch völlig unbekannt, so muss man auf das zweite oder dritte Verfahren zurückgreifen. Das zweite kommt zur Anwendung, wenn der Äquator als Grundebene gewählt wird. Das dritte ist vorzuziehen, wenn man alle Orte auf die Ekliptik beziehen will.

\par\medskip
\begin{center}\hypertarget{de-native-164-article118}{}\pdfbookmark[2]{118.}{de-article-118}\textbf{118.}\end{center}
Ist der einer Beobachtung entsprechende Abstand des Himmelskörpers von der Erde bereits annähernd bekannt, so lässt sich die Beobachtung auf mehrere Arten von der Wirkung der \emph{Aberration} befreien. Sie beruhen auf den verschiedenen in Artikel 71 angegebenen Verfahren. Es sei $t$ die wirkliche Beobachtungszeit und $\theta$ die Zeitspanne, in der das Licht vom Himmelskörper zur Erde gelangt. Man erhält sie, indem man $493^{\mathrm{s}}$ mit dem Abstand multipliziert. Ferner sei $l$ der beobachtete Ort und $l'$ derselbe Ort, der mithilfe der täglichen geozentrischen Bewegung auf die Zeit $t+\theta$ reduziert ist. Es sei \SourceLeaf{165}$l''$ der Ort $l$, befreit von dem Teil der Aberration, den die Planeten mit den Fixsternen gemeinsam haben. Es sei $L$ der wahre Ort der Erde zur Zeit $t$ (also der Tafelort, vergrößert um $20''{,}25$) und schließlich ${}'L$ der wahre Ort der Erde zur Zeit $t-\theta$. Dann gilt
\par I. $l$ ist der wahre Ort des Himmelskörpers, gesehen von ${}'L$ aus zur Zeit $t-\theta$
\par II. $l'$ ist der wahre Ort des Himmelskörpers, gesehen von $L$ aus zur Zeit $t$
\par III. $l''$ ist der wahre Ort des Himmelskörpers, gesehen von $L$ aus zur Zeit $t-\theta$.
\par\noindent Im Verfahren I behält man also den beobachteten Ort bei und setzt an die Stelle der wirklichen Zeit die fiktive Zeit $t-\theta$, für die man auch den Ort der Erde berechnet. Im Verfahren II ändert man nur die Beobachtung. Diese Änderung erfordert jedoch außer dem Abstand auch die tägliche Bewegung. Im Verfahren III bringt man an der Beobachtung eine vom Abstand unabhängige Korrektur an und ersetzt die wirkliche Zeit durch die fiktive Zeit $t-\theta$. Dabei behält man den Ort der Erde bei, der der wirklichen Zeit entspricht. Das erste Verfahren ist weitaus am bequemsten, wenn der Abstand bereits so weit bekannt ist, dass man die Zeitkorrektur $\theta$ mit hinreichender Genauigkeit berechnen kann.

Ist dieser Abstand jedoch noch völlig unbekannt, so lässt sich keines dieser Verfahren unmittelbar anwenden. Beim ersten Verfahren hat man zwar den geozentrischen Ort des Himmelskörpers, doch fehlen die Zeit und der Ort der Erde, die vom unbekannten Abstand abhängen. Beim zweiten hat man diese beiden Größen, aber der geozentrische Ort fehlt. Beim dritten hat man den geozentrischen Ort des Himmelskörpers und den Ort der Erde, doch fehlt die zu diesen Angaben gehörige Zeit.

Wie sollen wir also bei unserer Aufgabe vorgehen, wenn in einem solchen Fall eine auch hinsichtlich der Aberration genaue Lösung verlangt wird? Am einfachsten ist es, die Bahn zunächst unter Vernachlässigung der Aberration zu bestimmen. Da die Aberration niemals eine beträchtliche Wirkung hervorrufen kann, ergeben sich daraus die Abstände gewiss mit solcher Genauigkeit, dass man die Beobachtungen nach einem der eben beschriebenen Verfahren von der Aberration befreien und die Bahnbestimmung genauer wiederholen kann. Hierbei ist das dritte Verfahren den übrigen bei Weitem vorzuziehen. Beim ersten muss man alle vom Ort der Erde abhängigen Rechenoperationen von vorn beginnen. Beim zweiten (das nur anwendbar ist, wenn genügend Beobachtungen vorliegen, um daraus die tägliche Bewegung abzuleiten) müssen alle vom geozentrischen Ort des Himmelskörpers abhängigen Rechenoperationen erneut ausgeführt werden. Beim dritten lassen sich hingegen, sofern schon die erste Rechnung auf geozentrischen Orten beruhte, die von der Aberration der Fixsterne befreit waren, alle vorbereitenden Rechenoperationen, die vom \SourceLeaf{166}Ort der Erde und vom geozentrischen Ort des Himmelskörpers abhängen, unverändert in die neue Rechnung übernehmen. Auf diese Weise lässt sich die Aberration sogar schon in die erste Rechnung einbeziehen, wenn das zur Bahnbestimmung verwendete Verfahren so beschaffen ist, dass sich die Werte der Abstände ergeben, bevor die korrigierten Zeiten in die Rechnung eingeführt werden müssen. Wegen der Aberration allein ist dann keine zweite Rechnung nötig, wie bei der ausführlicheren Behandlung unserer Aufgabe deutlicher werden wird.

\par\medskip
\begin{center}\hypertarget{de-native-166-article119}{}\pdfbookmark[2]{119.}{de-article-119}\textbf{119.}\end{center}
Aus dem Zusammenhang zwischen den gegebenen und den unbekannten Größen unserer Aufgabe ließe sich diese leicht auf sechs Gleichungen oder sogar auf weniger zurückführen, da man die eine oder andere Unbekannte recht bequem eliminieren könnte. Dieser Zusammenhang ist jedoch so verwickelt, dass die Gleichungen äußerst schwer zu behandeln wären. Eine solche Trennung der Unbekannten, dass sich schließlich eine Gleichung mit nur einer Unbekannten ergibt, kann man im Allgemeinen\footnote{Liegen die Beobachtungen zeitlich so nahe beieinander, dass man die Zeitintervalle als unendlich kleine Größen behandeln darf, so gelingt eine solche Trennung, und die gesamte Aufgabe lässt sich auf die Lösung einer algebraischen Gleichung siebten oder achten Grades zurückführen.} für unmöglich halten. Umso weniger wird man die Aufgabe allein mit direkten Rechenoperationen vollständig lösen können.

Unsere Aufgabe lässt sich jedoch auf verschiedene Weise auf die Lösung von \emph{zwei} Gleichungen $X=0$, $Y=0$ zurückführen, in denen nur noch zwei Unbekannte $x$, $y$ miteinander verknüpft sind. Dabei müssen $x$, $y$ keine zwei der Elemente selbst sein. Sie können auf beliebige Weise mit den Elementen zusammenhängen, sofern sich die Elemente aus ihnen bequem ableiten lassen, sobald sie gefunden sind. Ebenso wenig ist es offenbar erforderlich, $X$, $Y$ als explizite Funktionen von $x$, $y$ darzustellen. Es genügt, dass sie durch ein Gleichungssystem so mit ihnen verbunden sind, dass man von gegebenen Werten von $x$, $y$ zu den entsprechenden Werten von $X$, $Y$ gelangen kann.

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{de-native-166-article120}{}\pdfbookmark[2]{120.}{de-article-120}\textbf{120.}\end{center}
Da die Natur der Aufgabe nur eine Reduktion auf zwei Gleichungen zulässt, in denen zwei Unbekannte gemeinsam auftreten, kommt es zunächst auf die geeignete \emph{Wahl} dieser Unbekannten und die passende \SourceLeaf{167}\emph{Anordnung} der Gleichungen an. Dabei sollen $X$ und $Y$ möglichst einfach von $x,y$ abhängen und sich die Elemente selbst aus den gefundenen Werten der Unbekannten möglichst bequem ergeben. Dann ist zu überlegen, wie sich die Werte der Unbekannten, die den Gleichungen genügen, ohne allzu mühsame Rechnungen gewinnen lassen. Müsste dies gleichsam durch blindes Probieren geschehen, so wäre eine ungeheure, kaum zumutbare Arbeit nötig. Eine annähernd so große Arbeit haben dennoch schon oft Astronomen auf sich genommen, die Kometenbahnen nach dem von ihnen indirekt genannten Verfahren bestimmt haben. Die Arbeit erleichtert sich dabei erheblich, weil für die ersten Versuche gröbere Rechnungen genügen, bis Näherungswerte der Unbekannten gefunden sind. Sobald eine näherungsweise Bestimmung vorliegt, lässt sich die Aufgabe stets mit sicheren und raschen Verfahren zu Ende führen. Diese wollen wir hier erläutern, bevor wir weitergehen.

Die Gleichungen $X=0$, $Y=0$ sind selbstverständlich genau erfüllt, wenn man für $x,y$ ihre wahren Werte einsetzt. Setzt man für $x,y$ davon verschiedene Werte ein, so nehmen $X$ und $Y$ von $0$ verschiedene Werte an. Je näher die eingesetzten Werte den wahren kommen, desto kleiner müssen auch die entstehenden Werte von $X,Y$ sein. Sind die Unterschiede zu den wahren Werten sehr klein, so darf man annehmen, dass die Änderungen von $X,Y$ annähernd proportional zur Änderung von $x$ sind, wenn $y$ unverändert bleibt, oder zur Änderung von $y$, wenn $x$ unverändert bleibt. Bezeichnen wir daher die wahren Werte von $x,y$ mit $\xi,\eta$, so lassen sich die Werte von $X,Y$ unter der Annahme $x=\xi+\lambda$, $y=\eta+\mu$ in der Form $X=\alpha\lambda+\beta\mu$, $Y=\gamma\lambda+\delta\mu$ schreiben. Dabei darf man die Koeffizienten $\alpha,\beta,\gamma,\delta$ als konstant ansehen, solange $\lambda$ und $\mu$ sehr klein bleiben. Bestimmt man also für drei Sätze von Werten von $x,y$, die sich nur wenig von den wahren unterscheiden, die zugehörigen Werte von $X,Y$, so lassen sich daraus die wahren Werte von $x,y$ herleiten, soweit diese Annahme zulässig ist. Setzen wir
\[
\begin{array}{rlllll}
\text{für}\quad & x=a, & y=b & \text{gilt}\quad & X=A, & Y=B\\
& x=a', & y=b' && X=A', & Y=B'\\
& x=a'', & y=b'' && X=A'', & Y=B''
\end{array}
\]
so erhalten wir
\[
\begin{aligned}
A&=\alpha(a-\xi)+\beta(b-\eta),\\
B&=\gamma(a-\xi)+\delta(b-\eta)\\
A'&=\alpha(a'-\xi)+\beta(b'-\eta),\\
B'&=\gamma(a'-\xi)+\delta(b'-\eta)\\
A''&=\alpha(a''-\xi)+\beta(b''-\eta),\\
B''&=\gamma(a''-\xi)+\delta(b''-\eta).
\end{aligned}
\]
\SourceLeaf{168}Durch Elimination von $\alpha,\beta,\gamma,\delta$ ergibt sich
\[
\begin{aligned}
\xi&=\frac{a(A'B''-A''B')+a'(A''B-AB'')+a''(AB'-A'B)}{A'B''-A''B'+A''B-AB''+AB'-A'B}\\[6pt]
\eta&=\frac{b(A'B''-A''B')+b'(A''B-AB'')+b''(AB'-A'B)}{A'B''-A''B'+A''B-AB''+AB'-A'B}
\end{aligned}
\]
oder in einer für die Rechnung bequemeren Form
\[
\begin{aligned}
\xi&=a+\frac{(a'-a)(A''B-AB'')+(a''-a)(AB'-A'B)}{A'B''-A''B'+A''B-AB''+AB'-A'B}\\[6pt]
\eta&=b+\frac{(b'-b)(A''B-AB'')+(b''-b)(AB'-A'B)}{A'B''-A''B'+A''B-AB''+AB'-A'B}\mathpunct{\cdot}
\end{aligned}
\]
In diesen Formeln lassen sich offensichtlich auch $a,b,A,B$ mit $a',b',A',B'$ oder mit $a'',b'',A'',B''$ vertauschen.

Der gemeinsame Nenner aller dieser Ausdrücke, den man auch in die Form $(A'-A)(B''-B)-(A''-A)(B'-B)$ bringen kann, wird zu
\[
=(\alpha\delta-\beta\gamma)\{(a'-a)(b''-b)-(a''-a)(b'-b)\}:
\]
Daraus folgt, dass $a,a',a'',b,b',b''$ so zu wählen sind, dass sich die Gleichheit $\dfrac{a''-a}{b''-b}=\dfrac{a'-a}{b'-b}\mathpunct{\raisebox{.45ex}{,}}$ nicht ergibt. Andernfalls wäre das Verfahren unanwendbar und würde für $\xi$ und $\eta$ Brüche liefern, deren Zähler und Nenner zugleich verschwinden. Ebenso ist klar, dass für $\alpha\delta-\beta\gamma=0$ derselbe Mangel das Verfahren ganz unbrauchbar macht, wie auch immer $a,a',a'',b,b',b''$ gewählt werden. In einem solchen Fall müsste man für die Werte von $X$ eine Form wie $\alpha\lambda+\beta\mu+\varepsilon\lambda\lambda+\zeta\lambda\mu+\theta\mu\mu$ und für die Werte von $Y$ eine ähnliche Form ansetzen. Die Analysis würde dann Verfahren liefern, die dem vorhergehenden entsprechen und mit denen sich aus den Werten von $X,Y$, die für vier Sätze von Werten von $x,y$ berechnet wurden, die wahren Werte der Unbekannten gewinnen ließen. Die Rechnung würde dadurch sehr mühsam. Außerdem lässt sich zeigen, dass die Natur der Aufgabe in einem solchen Fall die Bahnbestimmung mit der nötigen Genauigkeit nicht zulässt. Da sich diese Schwierigkeit nur durch neue, geeignetere Beobachtungen vermeiden lässt, gehen wir hier nicht weiter darauf ein.

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{de-native-168-article121}{}\pdfbookmark[2]{121.}{de-article-121}\textbf{121.}\end{center}
Liegen bereits Näherungswerte der Unbekannten vor, so lassen sich daraus nach dem eben erläuterten Verfahren die wahren Werte mit aller gewünschten Genauigkeit \SourceLeaf{169}herleiten. Zuerst berechnen wir die Werte von $X,Y$, die diesen Näherungswerten $a,b$ entsprechen. Verschwinden sie dabei nicht schon von selbst, so wiederholen wir die Rechnung mit einem anderen Wertepaar $a',b'$, das vom ersten nur wenig abweicht, und danach mit einem dritten Wertepaar $a'',b''$, sofern nicht $X$ und $Y$ beim zweiten Paar zufällig verschwunden sind. Dann erhalten wir nach den Formeln des vorhergehenden Artikels die wahren Werte, soweit die Annahme, auf der diese Formeln beruhen, von der Wahrheit nicht merklich abweicht. Um dies besser beurteilen zu können, berechnen wir die Werte von $X,Y$ nochmals mit den berichtigten Werten. Zeigt diese Rechnung, dass die Gleichungen $X=0$, $Y=0$ noch nicht erfüllt sind, so ergeben sich doch gewiss viel kleinere Werte von $X,Y$ als aus den ersten drei Hypothesen. Die so erhaltenen Bahnelemente sind daher weit genauer als die den ersten Hypothesen entsprechenden. Wollen wir weitergehen, so lassen wir am besten die Hypothese weg, die die größten Differenzen ergeben hat, und verbinden die beiden übrigen mit der vierten. So bilden wir nach dem vorhergehenden Artikel ein fünftes Wertepaar von $x,y$. Ebenso können wir, wo es sich der Mühe zu lohnen scheint, zu einer sechsten Hypothese und so weiter übergehen, bis die Gleichungen $X=0$, $Y=0$ so genau erfüllt sind, wie es die logarithmischen und trigonometrischen Tafeln erlauben. Nur sehr selten wird es jedoch nötig sein, über das vierte Wertepaar hinauszugehen, sofern die ersten Hypothesen nicht noch zu weit von der Wahrheit entfernt waren.

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{de-native-169-article122}{}\pdfbookmark[2]{122.}{de-article-122}\textbf{122.}\end{center}
Die Werte, die man in der zweiten und dritten Hypothese für die Unbekannten ansetzt, sind in gewissem Maße beliebig. Sie dürfen sich nur nicht zu weit von denen der ersten Hypothese entfernen, und man muss darauf achten, dass sich das Verhältnis $(a''-a):(b''-b)$ dem Verhältnis $(a'-a):(b'-b)$ nicht zu sehr nähert. Meist setzt man daher $a'=a$, $b''=b$. Dies bringt einen doppelten Vorteil. Die Formeln für $\xi,\eta$ werden noch etwas einfacher, und ein Teil der ersten Rechnung bleibt bei der zweiten Hypothese, ein anderer bei der dritten derselbe.

Es gibt jedoch einen Fall, in dem andere Erwägungen dazu raten, von diesem Vorgehen abzuweichen. Nehmen wir an, $X$ habe die Form $X'-x$ und $Y$ die Form $Y'-y$, und die Funktionen $X',Y'$ seien nach der Natur der Aufgabe so beschaffen, dass sie von mäßigen Fehlern in den Werten von $x,y$ nur sehr wenig beeinflusst werden. Das heißt, $\left(\dfrac{\mathrm{d}X'}{\mathrm{d}x}\right)\mathpunct{\raisebox{.45ex}{,}}$ $\left(\dfrac{\mathrm{d}X'}{\mathrm{d}y}\right)\mathpunct{\raisebox{.45ex}{,}}$ $\left(\dfrac{\mathrm{d}Y'}{\mathrm{d}x}\right)\mathpunct{\raisebox{.45ex}{,}}$ $\left(\dfrac{\mathrm{d}Y'}{\mathrm{d}y}\right)$ sind sehr kleine Größen. Dann lassen sich die Unterschiede \SourceLeaf{170}zwischen den Werten dieser Funktionen, die dem Wertepaar $x=\xi$, $y=\eta$ entsprechen, und denjenigen, die sich aus $x=a$, $y=b$ ergeben, offenbar gewissermaßen einer höheren Ordnung zuweisen als die Unterschiede $\xi-a$, $\eta-b$. Die ersteren Werte sind $X'=\xi$, $Y'=\eta$, die letzteren $X'=a+A$, $Y'=b+B$. Daraus folgt, dass $a+A$, $b+B$ weit genauere Werte von $x,y$ sind als $a,b$. Legt man diese Werte der zweiten Hypothese zugrunde, so sind die Gleichungen $X=0$, $Y=0$ sehr oft schon so genau erfüllt, dass man nicht weiterzugehen braucht. Andernfalls bildet man aus der zweiten Hypothese auf dieselbe Weise die dritte, indem man $a''=a'+A'=a+A+A'$, $b''=b'+B'=b+B+B'$ setzt. Erweist sich diese noch als nicht genau genug, so gewinnt man daraus schließlich nach Artikel 120 eine vierte Hypothese.

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{de-native-170-article123}{}\pdfbookmark[2]{123.}{de-article-123}\textbf{123.}\end{center}
Bisher haben wir vorausgesetzt, dass Näherungswerte der Unbekannten $x,y$ bereits aus irgendeiner Quelle vorliegen. Sind die ungefähren Abmessungen der ganzen Bahn bekannt, etwa aus früheren Rechnungen mit anderen Beobachtungen gewonnen und nun anhand neuer Beobachtungen zu berichtigen, so lässt sich diese Bedingung ohne Schwierigkeit erfüllen, welche Bedeutung wir den Unbekannten auch geben. Bei der ersten Bestimmung einer noch völlig unbekannten Bahn, der bei Weitem schwierigsten Aufgabe, kommt es dagegen sehr darauf an, welche Unbekannten wir verwenden. Sie sind mit Bedacht so zu wählen, dass sich ihre Näherungswerte aus der Natur der Aufgabe selbst gewinnen lassen. Dies gelingt am besten, wenn die drei zur Untersuchung der Bahn verwendeten Beobachtungen eine nicht zu große heliozentrische Bewegung des Himmelskörpers umfassen. Solche Beobachtungen sind daher stets für die erste Bestimmung zu verwenden, die man dann nach Belieben anhand weiter auseinanderliegender Beobachtungen berichtigen kann. Es ist leicht einzusehen, dass die unvermeidlichen Beobachtungsfehler die Rechnung umso stärker stören, je näher die verwendeten Beobachtungen beieinanderliegen. Für die erste Bestimmung sind die Beobachtungen daher mit Bedacht auszuwählen. Man muss \emph{erstens} darauf achten, dass sie nicht zu dicht beieinanderliegen, und \emph{zweitens}, dass sie nicht zu weit auseinanderliegen. Lägen die Beobachtungen zu dicht beieinander, so ließen sich die ihnen genügenden Elemente zwar sehr leicht berechnen, doch könnte man sich auf diese Elemente selbst kaum verlassen. Die Fehler könnten sie sogar so stark entstellen, dass sie nicht einmal als Näherung brauchbar wären. Lägen die Beobachtungen zu weit auseinander, so fehlten uns die Hilfsmittel zur näherungsweisen Bestimmung der Unbekannten. Wir erhielten dann \SourceLeaf{171}nur eine sehr grobe Näherung, für die viel mehr Hypothesen nötig wären, oder eine ganz ungeeignete, bei der sich äußerst mühsame Versuche nicht vermeiden ließen. Diese Grenzen des Verfahrens richtig zu beurteilen lernt man besser durch häufige Übung als durch Vorschriften. Die unten folgenden Beispiele werden zeigen, dass sich aus Beobachtungen der Juno, die nur 22 Tage auseinanderliegen und eine heliozentrische Bewegung von $7^0 35'$ umfassen, bereits Elemente mit beträchtlicher Genauigkeit gewinnen lassen. Umgekehrt lässt sich unser Verfahren noch mit sehr gutem Erfolg auf Beobachtungen der Ceres anwenden, die 260 Tage auseinanderliegen und eine heliozentrische Bewegung von $62^0 55'$ umfassen. Mit vier Hypothesen oder vielmehr vier aufeinanderfolgenden Näherungen liefert es Elemente, die mit den Beobachtungen sehr gut übereinstimmen.

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{de-native-171-article124}{}\pdfbookmark[2]{124.}{de-article-124}\textbf{124.}\end{center}
Wir gehen nun zur Aufzählung der geeignetsten Verfahren über, die auf den vorhergehenden Grundsätzen beruhen. Ihre Hauptzüge sind im ersten Buch dargestellt und brauchen hier nur unserem gegenwärtigen Zweck angepasst zu werden.

Das einfachste Verfahren scheint darin zu bestehen, für $x,y$ die Entfernungen des Himmelskörpers von der Erde bei zwei Beobachtungen zu nehmen, oder vielmehr entweder die Logarithmen dieser Entfernungen oder die Logarithmen der auf die Ekliptik oder den Äquator projizierten Entfernungen. Daraus erhält man nach Artikel 64, V die heliozentrischen Orte und die zugehörigen Entfernungen von der Sonne, sodann nach Artikel 110 die Lage der Bahnebene und die heliozentrischen Längen in der Bahn. Daraus sowie aus den zugehörigen Radiusvektoren und Zeiten erhält man alle übrigen Elemente mit der Lösung der in den Artikeln 85–105 ausführlich behandelten Aufgabe. Diese stellen die beiden Beobachtungen offenbar genau dar, welche Werte man auch für $x,y$ angesetzt hat. Berechnet man nun mit diesen Elementen den geozentrischen Ort zur Zeit der dritten Beobachtung, so entscheidet seine Übereinstimmung mit dem beobachteten Ort oder seine Abweichung von ihm darüber, ob die angesetzten Werte die wahren waren oder von ihnen abwichen. Der Vergleich ist zweifach. Man kann die eine Differenz, in Länge oder Rektaszension, als $X$ und die andere, in Breite oder Deklination, als $Y$ nehmen. Ergeben sich also die Werte dieser Differenzen $X,Y$ nicht von selbst $=0$, so lassen sich die wahren Werte von $x,y$ nach dem in Artikel 120 und den folgenden Artikeln beschriebenen Verfahren ermitteln. An sich ist es beliebig, von welchen beiden der drei Beobachtungen man ausgeht. Meist empfiehlt es sich jedoch, die erste und die letzte zu wählen, abgesehen von dem besonderen Fall, auf den wir gleich eingehen.

\SourceLeaf{172}Dieses Verfahren ist den meisten später zu erläuternden vorzuziehen, weil es am allgemeinsten anwendbar ist. Ausgenommen ist der Fall, in dem die beiden äußersten Beobachtungen eine heliozentrische Bewegung von 180, 360, 540 Grad und so weiter umfassen. Dann lässt sich nämlich die Lage der Bahnebene aus zwei heliozentrischen Orten nicht bestimmen (Artikel 110). Ebenso empfiehlt es sich, das Verfahren zu meiden, wenn die heliozentrische Bewegung zwischen den beiden äußersten Beobachtungen nur sehr wenig von $180^0$ oder $360^0$ und so weiter abweicht. In diesem Fall lässt sich die Lage der Bahn nicht genau bestimmen. Genauer gesagt würden schon geringste Änderungen der für die Unbekannten angesetzten Werte so große Änderungen der Bahnlage und damit auch der Werte von $X,Y$ hervorrufen, dass man diese jenen nicht mehr als proportional ansehen könnte. Es gibt hier jedoch ein Mittel zur Abhilfe. Man geht in einem solchen Fall von der ersten und der mittleren Beobachtung oder von der mittleren und der letzten aus und nimmt für $X,Y$ die Differenzen zwischen Rechnung und Beobachtung am dritten beziehungsweise ersten Ort. Läge jedoch sowohl der zweite Ort vom ersten als auch der dritte vom zweiten etwa 180 Grad entfernt, so ließe sich die Schwierigkeit auf diese Weise nicht beheben. Solche Beobachtungen verwendet man besser nicht zur Berechnung der Elemente, da sich aus ihnen der Natur der Sache nach überhaupt keine genaue Bestimmung der Bahnlage gewinnen lässt.

Außerdem empfiehlt sich dieses Verfahren dadurch, dass man leicht abschätzen kann, wie stark sich die Elemente ändern, wenn die beiden äußersten Orte festgehalten werden und der mittlere geringfügig verändert wird. So lässt sich der Grad der Genauigkeit, den man den gefundenen Elementen zuschreiben kann, einigermaßen beurteilen.

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{de-native-172-article125}{}\pdfbookmark[2]{125.}{de-article-125}\textbf{125.}\end{center}
Durch eine geringe Abwandlung des vorhergehenden Verfahrens gewinnen wir ein \emph{zweites}. Wie dort gehen wir von den Entfernungen bei zwei Beobachtungen aus und bestimmen alle Elemente. Für die dritte Beobachtung führen wir die Rechnung aus diesen Elementen nur bis zum heliozentrischen Ort in der Bahn und lassen den geozentrischen Ort unberechnet. Andererseits leiten wir denselben heliozentrischen Ort aus dem beobachteten geozentrischen Ort und der Lage der Bahnebene her, indem wir die in den Artikeln 74 und 75 behandelte Aufgabe lösen. Diese beiden Bestimmungen weichen voneinander ab, sofern nicht zufällig die wahren Werte von $x,y$ angesetzt wurden, und liefern uns $X,Y$. Als $X$ nehmen wir die Differenz zwischen den beiden Werten der Länge in der Bahn und als $Y$ die \SourceLeaf{173}Differenz zwischen den beiden Werten des Radiusvektors oder vielmehr seines Logarithmus. Für dieses Verfahren gelten dieselben Vorbehalte wie im vorhergehenden Artikel. Ein weiterer kommt hinzu. Der heliozentrische Ort in der Bahn lässt sich aus dem geozentrischen Ort nicht herleiten, wenn der Ort der Erde mit einem der beiden Bahnknoten zusammenfällt. Dann ist dieses Verfahren also unanwendbar. Auch wenn der Ort der Erde einem der beiden Knoten sehr nahe liegt, sollte man auf dieses Verfahren verzichten. Die Annahme, dass kleinen Änderungen von $x,y$ proportionale Änderungen von $X,Y$ entsprechen, wäre aus einem ähnlichen Grund wie dem im vorhergehenden Artikel erwähnten zu ungenau. Auch hier lässt sich Abhilfe suchen, indem man den mittleren Ort mit einem der beiden äußeren vertauscht, zu dem ein von den Knoten weiter entfernter Erdort gehört, sofern die Erde nicht bei allen drei Beobachtungen zufällig in der Nähe der Knoten stand.

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{de-native-173-article126}{}\pdfbookmark[2]{126.}{de-article-126}\textbf{126.}\end{center}
Das vorhergehende Verfahren führt unmittelbar zu einem \emph{dritten}. Wie zuvor bestimme man aus den Entfernungen des Himmelskörpers von der Erde bei der ersten und letzten Beobachtung die zugehörigen Längen in der Bahn samt den Radiusvektoren. Mithilfe der Lage der Bahnebene, die diese Rechnung liefert, ermittle man aus der mittleren Beobachtung die Länge in der Bahn und den Radiusvektor. Dann berechne man aus diesen drei heliozentrischen Orten die übrigen Elemente mit der Lösung der in den Artikeln 82 und 83 behandelten Aufgabe. Diese Rechnung ist von den Beobachtungszeiten unabhängig. So erhält man die drei mittleren Anomalien und die tägliche Bewegung, aus denen sich die Zeitabstände zwischen der ersten und zweiten Beobachtung sowie zwischen der zweiten und dritten berechnen lassen. Ihre Differenzen gegenüber den wahren Zeitabständen werden als $X$ und $Y$ genommen.

Dieses Verfahren wäre weniger geeignet, wenn die heliozentrische Bewegung nur einen kleinen Bogen umfasst. In einem solchen Fall hängt diese Bahnbestimmung, wie wir bereits in Artikel 82 bemerkt haben, von Größen dritter Ordnung ab und lässt daher keine hinreichende Genauigkeit zu. Geringste Änderungen der Werte von $x,y$ könnten sehr große Änderungen der Elemente und somit auch der Werte von $X,Y$ hervorrufen. Diese Änderungen dürfte man nicht als proportional zu den Änderungen der angesetzten Werte ansehen. Ist die heliozentrische Bewegung, die die drei Orte umfassen, jedoch beträchtlich, so wird das Verfahren gewiss sehr gut gelingen, sofern es durch die in den vorhergehenden Artikeln \SourceLeaf{174}erläuterten Ausnahmefälle nicht beeinträchtigt wird, auf die man offenbar auch hier achten muss.

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{de-native-174-article127}{}\pdfbookmark[2]{127.}{de-article-127}\textbf{127.}\end{center}
Sobald die drei heliozentrischen Orte auf die im vorigen Artikel beschriebene Weise gefunden
sind, kann man auch folgendermaßen vorgehen. Man bestimmt die übrigen Elemente nach dem in den
Artikeln 85–105 behandelten Verfahren zunächst aus dem ersten und dem zweiten Ort samt dem
zugehörigen Zeitintervall, dann ebenso aus dem zweiten und dem dritten Ort samt dem zugehörigen
Zeitintervall. So ergeben sich für jedes Element zwei Werte, und zwei beliebige der Differenzen
zwischen diesen Werten kann man für $X$ und $Y$ nehmen. Ein beträchtlicher Vorteil dieses Verfahrens
besteht darin, dass man bei den ersten Hypothesen alle übrigen Elemente bis auf die beiden außer
Acht lassen kann, die man zur Bestimmung von $X$ und $Y$ auswählt. Die anderen werden erst in der
letzten Rechnung auf der Grundlage der korrigierten Werte von $x,y$ bestimmt, und zwar allein aus der
ersten Kombination, allein aus der zweiten oder, was meist vorzuziehen ist, aus der Kombination des
ersten mit dem dritten Ort. Die Wahl der beiden Elemente ist im Allgemeinen beliebig und ermöglicht
viele verschiedene Lösungen. So kann man etwa den Logarithmus des Halbparameters mit dem Logarithmus
der großen Halbachse, einen dieser beiden Logarithmen mit der Exzentrizität oder eines dieser drei
Elemente mit der Länge des Perihels verbinden. Ergibt sich eine elliptische Bahn, so kann man auch
eines dieser vier Elemente mit der exzentrischen Anomalie verbinden, die in beiden Rechnungen dem
mittleren Ort entspricht. Die Formeln 27–30 in Artikel 96 machen die Rechnung dann besonders
einfach. In Sonderfällen ist bei dieser Wahl jedoch eine gewisse Umsicht nötig. Bei Bahnen, die sich
einer Parabel nähern, wären etwa die große Halbachse $a$ oder ihr Logarithmus weniger geeignet, weil
ihre übermäßig großen Änderungen kaum als proportional zu den Änderungen von $x,y$ gelten könnten. In
einem solchen Fall wäre die zweckmäßigere Wahl $\dfrac{1}{a}\mathpunct{\cdot}$ Auf diese Vorsichtsmaßnahmen gehen wir nur kurz
ein, da das fünfte Verfahren, das im nächsten Artikel erläutert wird, den vier bisher dargestellten
in fast allen Fällen überlegen ist.

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{de-native-174-article128}{}\pdfbookmark[2]{128.}{de-article-128}\textbf{128.}\end{center}
Wir bezeichnen die drei wie in den Artikeln 125 und 126 ermittelten Radiusvektoren mit $r,r',r''$.
Die heliozentrische Winkelbewegung in der Bahn vom zweiten zum \SourceLeaf{175}dritten Ort sei $2f$, die vom
ersten zum dritten $2f'$ und die vom ersten zum zweiten $2f''$, sodass $f'=f+f''$ gilt. Ferner gelte
\[
r'r''\sin2f=n,\qquad rr''\sin2f'=n',\qquad rr'\sin2f''=n'';
\]
und die Produkte der Konstanten $k$ (Artikel 2) mit den Zeitintervallen von der zweiten bis zur
dritten, von der ersten bis zur dritten und von der ersten bis zur zweiten Beobachtung bezeichnen
wir in dieser Reihenfolge mit $\theta,\theta',\theta''$. Wie im vorigen Artikel setzt man zur Bestimmung der Elemente
zwei Rechnungen an, die erste mit $r,r',f''$ und $\theta''$, die zweite mit $r',r'',f,\theta$. In beiden Rechnungen geht man
nur so weit, bis die Größe ermittelt ist, die das Verhältnis des elliptischen Sektors zum Dreieck
ausdrückt und oben (Artikel 91) mit $y$ oder $-Y$ bezeichnet wurde. Der Wert dieser Größe sei in
der ersten Rechnung $\eta''$, in der zweiten $\eta$. Nach Formel 18 in Artikel 95 erhält man so für den
Halbparameter $p$ zwei Werte
\[
\BareRoot{p}=\frac{\eta''n''}{\theta''}\qquad\text{und}\qquad
\BareRoot{p}=\frac{\eta n}{\theta}\mathpunct{\cdot}
\]
Nach Artikel 82 erhalten wir außerdem einen dritten Wert
\[
p=\frac{4rr'r''\sin f\sin f'\sin f''}{n-n'+n''}\mathpunct{\raisebox{.45ex}{,}}
\]
und alle drei Werte müssten offenbar übereinstimmen, wenn von Anfang an die wahren Werte für $x,y$
angesetzt worden wären. Es müsste daher gelten
\[
\frac{\theta''}{\theta}=\frac{\eta''n''}{\eta n}
\]
\[
\begin{aligned}
n-n'+n''&=\frac{4\theta\theta''rr'r''\sin f\sin f'\sin f''}{\eta\eta''nn''}\\[5pt]
&=\frac{n'\theta\theta''}{2\eta\eta''rr'r''\cos f\cos f'\cos f''}\mathpunct{\cdot}
\end{aligned}
\]
Sind diese Gleichungen nicht schon in der ersten Rechnung von selbst erfüllt, so kann man setzen
\[
\begin{aligned}
X&=\log\frac{\eta n\theta''}{\eta''n''\theta}\\[5pt]
Y&=n-n'+n''-\frac{n'\theta\theta''}{2\eta\eta''rr'r''\cos f\cos f'\cos f''}\mathpunct{\cdot}
\end{aligned}
\]

Dieses Verfahren ist ebenso allgemein anwendbar wie das zweite, das in Artikel 125 erläutert wurde.
Der große Vorteil dieses fünften Verfahrens besteht darin, dass die Rechnung bei den ersten
Hypothesen gleichsam auf halbem Weg zur Bestimmung der Elemente selbst stehen bleiben kann. Sobald
die Rechnung so weit gediehen ist, dass man absehen kann, dass die neue Hypothese von der Wahrheit
nicht merklich abweicht, genügt es, die Elemente selbst für diese Hypothese allein aus $r,r',f'',\theta''$, aus
$r',r'',f,\theta$ oder, vorzugsweise, aus $r,r'',f',\theta'$ zu bestimmen.

\SourceLeaf{176}\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{de-native-176-article129}{}\pdfbookmark[2]{129.}{de-article-129}\textbf{129.}\end{center}
Aus den fünf bisher erläuterten Verfahren ergeben sich unmittelbar fünf weitere. Sie
unterscheiden sich von jenen allein dadurch, dass man für $x$ und $y$ die Bahnneigung und die Länge
des aufsteigenden Knotens anstelle der Abstände von der Erde einsetzt. Die neuen Verfahren laufen
folgendermaßen ab.

I. Aus $x$ und $y$ und den beiden äußeren geozentrischen Orten bestimmt man nach den Artikeln 74 und
75 die heliozentrischen Längen in der Bahn und die Radiusvektoren. Aus diesen und den entsprechenden
Zeiten bestimmt man alle übrigen Elemente. Aus diesen Elementen berechnet man schließlich den
geozentrischen Ort zum Zeitpunkt der mittleren Beobachtung. Die Differenzen seiner Länge und Breite
gegenüber Länge und Breite des beobachteten Ortes ergeben $X$ und $Y$.

Bei den vier übrigen Verfahren berechnet man zunächst aus der Lage der Bahnebene und den
geozentrischen Orten alle drei heliozentrischen Längen in der Bahn und die entsprechenden
Radiusvektoren. Danach geht man folgendermaßen vor.

II. Man bestimmt die übrigen Elemente allein aus den beiden äußeren Orten und den entsprechenden
Zeiten. Mithilfe dieser Elemente berechnet man für den Zeitpunkt der mittleren Beobachtung die Länge
in der Bahn und den Radiusvektor. Die Differenzen dieser Größen gegenüber den zuvor gefundenen, also
aus dem geozentrischen Ort abgeleiteten Werten ergeben $X,Y$.

III. Oder man leitet die übrigen Abmessungen der Bahn aus allen drei heliozentrischen Orten ab
(Artikel 82 und 83). In diese Rechnung gehen die Zeiten nicht ein. Anschließend ermittelt man,
welche Zeitintervalle auf der so gefundenen Bahn zwischen der ersten und der zweiten sowie zwischen
der zweiten und der dritten Beobachtung hätten verstreichen müssen. Die Differenzen dieser
Intervalle gegenüber den wahren Werten ergeben $X,Y$.

IV. Man berechnet die übrigen Elemente auf zweierlei Weise, zunächst aus der Kombination des ersten
mit dem zweiten Ort, dann aus der Kombination des zweiten mit dem dritten, jeweils unter Verwendung
der zugehörigen Zeitintervalle. Vergleicht man die beiden Systeme von Elementen miteinander, so kann
man zwei beliebige der Differenzen für $X,Y$ nehmen.

V. Schließlich kann man dieselbe doppelte Rechnung nur bis zu den Werten der in Artikel 91 mit $y$
bezeichneten Größe führen und für $X,Y$ die im vorigen Artikel angegebenen Ausdrücke verwenden.

Damit man die letzten vier Verfahren sicher anwenden kann, darf die Erde bei keiner der drei
Beobachtungen den Knoten der Bahn zu nahe sein. \SourceLeaf{177}Das erste Verfahren verlangt diese Bedingung nur
für die beiden äußeren Beobachtungen. Genauer gesagt darf höchstens einer der drei Orte der Erde in
der Nähe der Knoten liegen, da man den mittleren Ort anstelle eines der beiden äußeren verwenden
kann.

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{de-native-177-article130}{}\pdfbookmark[2]{130.}{de-article-130}\textbf{130.}\end{center}
Die zehn ab Artikel 124 erläuterten Verfahren setzen voraus, dass bereits Näherungswerte für
die Abstände des Himmelskörpers von der Erde oder für die Lage der Bahnebene vorliegen. Diese
Voraussetzung bereitet offenbar keine Schwierigkeiten, wenn die bereits näherungsweise bekannten
Abmessungen der Bahn anhand weiter auseinanderliegender Beobachtungen korrigiert werden sollen. Die
Näherungswerte können etwa aus einer früheren, auf anderen Beobachtungen beruhenden Rechnung
stammen. Damit ist noch offen, wie man die erste Rechnung beginnen kann, wenn alle Abmessungen der
Bahn noch völlig unbekannt sind. Das ist der bei weitem wichtigste und schwierigste Fall unserer
Aufgabe, wie schon die entsprechende Aufgabe in der Theorie der Kometen vermuten lässt. Es ist
hinlänglich bekannt, wie lange jene Aufgabe die Mathematiker beschäftigte und wie viele vergebliche
Versuche sie veranlasste. Soll unsere Aufgabe als richtig gelöst gelten, so muss eine Lösung nach
dem ab Artikel 119 erläuterten Vorgehen offenbar die folgenden Bedingungen erfüllen. \emph{Erstens}
sind die Größen $x,y$ so zu wählen, dass sich ihre Näherungswerte aus der Natur der Aufgabe selbst
gewinnen lassen, zumindest solange die heliozentrische Bewegung des Himmelskörpers zwischen den
Beobachtungen nicht zu groß ist. \emph{Zweitens} dürfen kleine Änderungen der Größen $x,y$ in den
daraus abgeleiteten Größen keine zu großen Änderungen hervorrufen. Sonst könnten etwaige Fehler in
den angenommenen Werten der ersteren verhindern, dass man die letzteren noch als Näherungswerte
ansehen kann. \emph{Drittens} schließlich verlangen wir, dass die Rechenschritte, die von den Größen
$x,y$ nach und nach zu $X,Y$ führen, nicht zu langwierig werden.

Diese Bedingungen liefern einen Maßstab, nach dem sich die Güte eines jeden Verfahrens beurteilen
lässt. Bei häufiger Anwendung zeigt sie sich noch deutlicher. Das Verfahren, das wir nun erläutern
wollen und das in gewisser Weise als der wichtigste Teil dieses Werks gelten kann, erfüllt diese
Bedingungen so gut, dass es anscheinend nichts weiter \SourceLeaf{178}zu wünschen übrig lässt. Bevor wir es in
der für die Praxis geeignetsten Form erläutern, schicken wir einige Überlegungen voraus. Sie sollen
gleichsam den Zugang zu diesem Verfahren erhellen und eröffnen, der sonst vielleicht weniger klar
und weniger leicht zu finden wäre.

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{de-native-178-article131}{}\pdfbookmark[2]{131.}{de-article-131}\textbf{131.}\end{center}
In Artikel 114 wurde gezeigt, dass sich die Abstände des Himmelskörpers von der Erde mit sehr
einfachen Formeln bestimmen lassen, wenn die Verhältnisse zwischen den dort und in Artikel 128 mit
$n,n',n''$ bezeichneten Größen bekannt sind. Nähme man also für $x,y$ die Quotienten $\dfrac{n}{n'},\ \dfrac{n''}{n'}$, so würden sich,
sofern die heliozentrische Bewegung zwischen den Beobachtungen nicht sehr groß ist, sogleich die
Näherungswerte $\dfrac{\theta}{\theta'},\ \dfrac{\theta''}{\theta'}$ anbieten, wobei die Zeichen $\theta,\theta',\theta''$ dieselbe Bedeutung wie in Artikel 128 haben.
Damit scheint sich eine naheliegende Lösung unserer Aufgabe zu ergeben, wenn man aus $x$ und $y$
zwei Abstände von der Erde ermittelt und dann nach einem der fünf Verfahren aus den Artikeln 124–128
vorgeht. Behält man auch für die Zeichen $\eta,\eta''$ die Bedeutung aus Artikel 128 bei und bezeichnet man
entsprechend mit $\eta'$ den Quotienten aus dem Flächeninhalt des von zwei Radiusvektoren
eingeschlossenen Sektors und dem Flächeninhalt des Dreiecks zwischen denselben Radiusvektoren, so
erhält man tatsächlich
\[
\frac{n}{n'}=\frac{\theta}{\theta'}\cdot\frac{\eta'}{\eta}\mathpunct{\raisebox{.45ex}{,}}\qquad
\frac{n''}{n'}=\frac{\theta''}{\theta'}\cdot\frac{\eta'}{\eta''}\mathpunct{\raisebox{.45ex}{,}}
\]
und betrachtet man $n,n',n''$ als kleine Größen erster Ordnung, so ist leicht zu erkennen, dass $\eta-1,\eta'-1,\eta''-1$ im
Allgemeinen Größen zweiter Ordnung sind. Die Näherungswerte für $x,y$, nämlich $\dfrac{\theta}{\theta'},\ \dfrac{\theta''}{\theta'}$, unterscheiden
sich daher von den wahren Werten nur um Größen zweiter Ordnung. Bei näherer Betrachtung erweist sich
dieses Verfahren dennoch als völlig ungeeignet. Den Grund dafür wollen wir kurz erläutern. Man sieht
leicht, dass die Größe $(0.1.2)$, mit der die Abstände in den Formeln 9, 10 und 11 aus Artikel 114
multipliziert sind, mindestens von dritter Ordnung ist. In Gleichung 9 etwa sind die Größen $(\mathrm{O}.1.2)$,
$(\mathrm{I}.1.2)$ und $(\mathrm{II}.1.2)$ von erster Ordnung. Daraus folgt leicht, dass ein Fehler zweiter Ordnung in den Werten
von $\dfrac{n}{n'},\ \dfrac{n''}{n'}$ in den Werten der Abstände einen Fehler der Ordnung $0$ hervorruft. In der üblichen
Ausdrucksweise wären die so erhaltenen Abstände also selbst dann mit einem endlichen Fehler
behaftet, wenn die Zeitintervalle unendlich klein sind. Folglich ließen sich weder diese Abstände
noch die übrigen daraus abzuleitenden Größen auch nur als Näherungswerte ansehen, und das Verfahren
würde die zweite Bedingung des vorigen Artikels verletzen.

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{de-native-179}{}\hypertarget{de-native-179-article132}{}\pdfbookmark[2]{132.}{de-article-132}\textbf{132.}\end{center}
Der Kürze halber setzen wir
\[
(0.1.2)=a,\qquad (0.\mathrm{I}.2)D'=-b,\qquad (0.\mathrm{O}.2)D=c,\qquad (0.\mathrm{II}.2)D''=d,
\]
sodass Gleichung 10 in Artikel 114 die Form
\[
a\delta'=b+c\cdot\frac{n}{n'}+d\cdot\frac{n''}{n'}\mathpunct{\raisebox{.45ex}{,}}
\]
annimmt. Die Koeffizienten $c$ und $d$ sind von erster Ordnung. Für die Differenz $c-d$ lässt sich
leicht zeigen, dass sie von zweiter Ordnung ist. Daraus folgt, dass der Wert der Größe $\dfrac{cn+dn''}{n+n''}$, der sich
aus der näherungsweisen Annahme $n:n''=\theta:\theta''$ ergibt, nur mit einem Fehler vierter Ordnung behaftet ist, ja
sogar nur mit einem Fehler fünfter Ordnung, wenn die mittlere Beobachtung von den beiden äußeren
jeweils denselben zeitlichen Abstand hat. Dieser Fehler ist
\[
=\frac{c\theta+d\theta''}{\theta+\theta_{,}''}
-\frac{cn+dn''}{n+n''}
=\frac{\theta\theta''(d-c)(\eta''-\eta)}{(\theta+\theta'')(\eta''\theta+\eta\theta'')}\mathpunct{\raisebox{.45ex}{,}}
\]
wobei der Nenner von zweiter Ordnung ist. Der eine Faktor $\theta\theta''(d-c)$ des Zählers ist von vierter Ordnung
und der andere, $\eta''-\eta$, von zweiter oder im genannten Sonderfall von dritter Ordnung. Schreibt man die
Gleichung also in der Form
\[
a\delta'=b+\frac{cn+dn''}{n+n''}\cdot\frac{n+n''}{n'}\mathpunct{\raisebox{.45ex}{,}}
\]
so sieht man unmittelbar, dass bei der angenommenen Proportionalität der Größen $n,n''$ zu $\theta,\theta''$
der Mangel des im vorigen Artikel vorgeschlagenen Verfahrens erst durch die \textit{zusätzliche} Annahme entsteht,
dass $n'$ zu $\theta'$ proportional ist. Denn damit wird für den
Faktor $\dfrac{n+n''}{n'}$ der weniger genaue Wert $\dfrac{\theta+\theta''}{\theta'}=1$ eingesetzt, von dem der wahre Wert
\[
=1+\frac{\theta\theta''}{2\eta\eta''rr'r''\cos f\cos f'\cos f''}
\]
um eine Größe zweiter Ordnung abweicht (Artikel 128).

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{de-native-179-article133}{}\pdfbookmark[2]{133.}{de-article-133}\textbf{133.}\end{center}
Da sich die Kosinus der Winkel $f,f',f''$ ebenso wie die Größen $\eta,\eta''$ um eine Größe zweiter Ordnung
von eins unterscheiden, begeht man einen Fehler vierter Ordnung, wenn man für $\dfrac{n+n''}{n'}$ den
Näherungswert $1+\dfrac{\theta\theta''}{2rr'r''}$ einsetzt. Verwendet man daher anstelle der Gleichung in Artikel 114 die
Gleichung
\[
a\delta'=b+\frac{c\theta+d\theta''}{\theta'}\left(1+\frac{\theta\theta''}{2rr'r''}\right)\mathpunct{\raisebox{.45ex}{,}}
\]
\hypertarget{de-native-180}{}so ergibt sich im Wert des Abstands $\delta'$ ein Fehler zweiter Ordnung, wenn die äußeren
Beobachtungen von der mittleren gleich weit entfernt sind, und in den übrigen Fällen ein Fehler
erster Ordnung. Diese neue Form der Gleichung eignet sich jedoch nicht zur Bestimmung von $\delta'$,
weil sie die noch unbekannten Größen $r,r',r''$ enthält.
\par
Im Allgemeinen unterscheiden sich die Größen $\dfrac{r}{r'}\mathpunct{\raisebox{.45ex}{,}}\;\dfrac{r''}{r'}$ ebenso wie das Produkt $\dfrac{rr''}{r'r'}$ um eine Größe
erster Ordnung von eins. In dem mehrfach erwähnten Sonderfall sieht man leicht, dass sich dieses
Produkt von eins nur um eine Größe zweiter Ordnung unterscheidet. Ist die Bahn eine Ellipse mit
geringer Exzentrizität, sodass man die Exzentrizität als Größe erster Ordnung betrachten darf,
so lässt sich der Unterschied zwischen $\dfrac{rr''}{r'r'}$ und eins sogar einer nochmals um eine Stufe
höheren Ordnung zuordnen. Der Fehler bleibt also offensichtlich von derselben Ordnung wie zuvor,
wenn man in unserer Gleichung für $\dfrac{\theta\theta''}{2rr'r''}$ den Ausdruck $\dfrac{\theta\theta''}{2r'^3}\mathpunct{\raisebox{.45ex}{,}}$ einsetzt. Die Gleichung nimmt damit
folgende Form an
\[
a\delta'=b+\frac{c\theta+d\theta''}{\theta'}\left(1+\frac{\theta\theta''}{2r'^3}\right)\mathpunct{\cdot}
\]
Diese Gleichung enthält zwar noch die unbekannte Größe $r'$, doch lässt sich diese offenbar
eliminieren, da sie nur von $\delta'$ und von bekannten Größen abhängt. Brächte man die Gleichung
anschließend in die übliche Form, so wäre sie vom \textit{achten} Grad.

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{de-native-180-article134}{}\pdfbookmark[2]{134.}{de-article-134}\textbf{134.}\end{center}
Aus dem Vorangehenden ergibt sich nun, warum wir in unserem Verfahren für $\boldsymbol{x},\boldsymbol{y}$ der Reihe nach
die Größen
\[
\frac{n''}{n}=P\qquad\text{und}\qquad
2\left(\frac{n+n''}{n'}-1\right)r'^3=Q
\]
ansetzen. \textit{Erstens} ist klar, dass sich, wenn $P$ und $Q$ als bekannt betrachtet
werden, $\delta'$ daraus durch die Gleichung
\[
a\delta'=b+\frac{c+dP}{1+P}\left(1+\frac{Q}{2r'^3}\right)
\]
bestimmen lässt. Anschließend erhält man $\delta$ und $\delta''$ aus den Gleichungen 4 und 6 in Artikel
114, da
\[
\frac{n}{n'}=\frac{1}{1+P}\left(1+\frac{Q}{2r'^3}\right)\mathpunct{\raisebox{.45ex}{,}}\qquad
\frac{n''}{n'}=\frac{P}{1+P}\left(1+\frac{Q}{2r'^3}\right)\mathpunct{\cdot}
\]
\textit{Zweitens} ist klar, dass sich bei der ersten Hypothese für die Größen $P,Q$ mit den
exakten Werten
\hypertarget{de-native-181}{}
\[
\frac{\theta''}{\theta}\cdot\frac{\eta}{\eta''}\mathpunct{\raisebox{.45ex}{,}}\qquad
\frac{r'r'\theta\theta''}{rr''\eta\eta''\cos f\cos f'\cos f''}\mathpunct{\raisebox{.45ex}{,}}
\]
sofort die Näherungswerte $\dfrac{\theta''}{\theta}\mathpunct{\raisebox{.45ex}{,}}\;\theta\theta''$ anbieten. Diese Hypothese führt bei der Bestimmung von $\delta'$
und damit auch von $\delta,\delta''$ zu Fehlern erster Ordnung oder in dem mehrfach erwähnten Sonderfall zu
Fehlern zweiter Ordnung. So zuverlässig diese Schlüsse im Allgemeinen auch sind, so können sie
doch in einem bestimmten Sonderfall ihre Gültigkeit verlieren. Dies geschieht immer dann, wenn
die Größe $(0.1.2)$, die im Allgemeinen von dritter Ordnung ist, zufällig $=0$ wird oder so klein
ist, dass sie einer höheren Ordnung zuzurechnen ist. Das tritt ein, wenn die geozentrische
Bewegung auf der Himmelskugel nahe dem mittleren Ort einen Wendepunkt aufweist. Schließlich ist
offensichtlich, dass die heliozentrische Bewegung zwischen den drei Beobachtungen hinreichend
klein sein muss, damit unser Verfahren angewandt werden kann. Bei einem derart komplizierten
Problem ist diese Einschränkung unvermeidlich. Sie ist auch nicht als Nachteil anzusehen, da man
die erste Bestimmung der unbekannten Bahn eines neuen Himmelskörpers stets so bald wie möglich
in Angriff nehmen möchte. Außerdem lässt sich die Einschränkung recht weit auslegen, wie die
folgenden Beispiele zeigen werden.

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{de-native-181-article135}{}\pdfbookmark[2]{135.}{de-article-135}\textbf{135.}\end{center}
Die vorangehenden Untersuchungen sollten die Grundsätze, auf denen unser Verfahren beruht, und
gewissermaßen seinen eigentlichen Kern deutlicher erkennen lassen. In der eigentlichen
Darstellung wird das Verfahren jedoch in einer ganz anderen Form erscheinen. Nach sehr häufiger
Anwendung können wir diese Form als die zweckmäßigste unter den verschiedenen von uns erprobten
Formen empfehlen. Da die Bestimmung einer unbekannten Bahn aus drei Beobachtungen immer auf
einige aufeinanderfolgende Hypothesen oder vielmehr Näherungen hinausläuft, ist es ein
beträchtlicher Gewinn, wenn man die Rechnung so einrichten kann, dass von Anfang an möglichst
viele Rechenschritte, die von $P$ und $Q$ unabhängig sind und allein von der Verbindung
bekannter Größen abhängen, von den Hypothesen selbst getrennt werden können. Diese
vorbereitenden Schritte, die allen Hypothesen gemeinsam sind, braucht man dann offenbar nur
einmal auszuführen, und bei den Hypothesen selbst fallen möglichst wenige Rechenschritte an.
Ebenso wichtig ist es, wenn man bei den einzelnen Hypothesen nicht bis zu den Elementen selbst
vordringen muss und ihre Berechnung der \hypertarget{de-native-182}{}letzten Hypothese vorbehalten kann. In beiderlei
Hinsicht scheint unser Verfahren, mit dessen Darstellung wir nun beginnen, nichts zu wünschen
übrig zu lassen.

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{de-native-182-article136}{}\pdfbookmark[2]{136.}{de-article-136}\textbf{136.}\end{center}
Zunächst sind die drei heliozentrischen Orte der Erde auf der Himmelskugel $A,A'\;A''$ (Abb. 4) mit
den drei entsprechenden geozentrischen Orten des Himmelskörpers $B,B',B''$ durch Großkreise zu
verbinden. Dann berechnet man sowohl die Lage dieser Großkreise in Bezug auf die Ekliptik
(sofern wir die Ekliptik als Grundebene wählen) als auch die Lage der Punkte $B,B',B''$ auf diesen
Kreisen. Es seien $\alpha,\alpha',\alpha''$ die drei geozentrischen Längen des Himmelskörpers, $\beta,\beta',\beta''$ seine Breiten
und $l,l',l''$ die heliozentrischen Längen der Erde, deren Breiten wir $=0$ setzen (Artikel 117,
72). Ferner seien $\gamma,\gamma',\gamma''$ die Neigungen der von $A,A',A''$ jeweils nach $B,B',B''$ gezogenen Großkreise
gegen die Ekliptik. Damit wir bei der Bestimmung dieser Neigungen nach einer festen Regel
verfahren, messen wir sie stets in Bezug auf den Teil der Ekliptik, der sich von den Punkten
$A,A',A''$ aus in der Reihenfolge der Tierkreiszeichen erstreckt. Ihre Größe wird also von $0$
bis $360^0$ gezählt, oder gleichbedeutend auf der Nordseite von $0$ bis $180^0$ und auf der
Südseite von $0$ bis $-180^0$. Die Bögen $AB,A'B',A''B''$, die wir stets zwischen $0$ und $180^0$
ansetzen können, bezeichnen wir mit $\delta,\delta',\delta''$. Zur Bestimmung von $\gamma,\delta$ haben wir damit die
Formeln
\[
\begin{aligned}
1)\quad&\operatorname{tang}\gamma=\frac{\operatorname{tang}\beta}{\sin(\alpha-l)}\\[.7ex]
2)\quad&\operatorname{tang}\delta=\frac{\operatorname{tang}(\alpha-l)}{\cos\gamma}\mathpunct{\raisebox{.45ex}{,}}
\end{aligned}
\]
Zur Kontrolle der Rechnung kann man bei Bedarf die folgenden Formeln hinzufügen
\[
\sin\delta=\frac{\sin\beta}{\sin\gamma}\mathpunct{\raisebox{.45ex}{,}}\qquad
\cos\delta=\cos\beta\cos(\alpha-l).
\]
Zur Bestimmung von $\gamma',\delta',\gamma'',\delta''$ gelten offenbar ganz entsprechende Formeln. Gälten $\beta=0$ und zugleich
entweder $\alpha-l=0$ oder $=180^0$, d.\,h. stünde der Himmelskörper in Opposition oder Konjunktion und
läge zugleich auf der Ekliptik, so wäre $\gamma$ unbestimmt. Wir setzen voraus, dass dieser Fall
bei keiner der drei Beobachtungen eintritt.

Wählt man als Grundebene anstelle der Ekliptik den Äquator, so benötigt man zur Bestimmung der
Lage der drei Großkreise in Bezug auf den Äquator außer den Neigungen auch die Rektaszensionen
der Schnittpunkte mit dem \hypertarget{de-native-183}{}Äquator. Außer den Abständen der Punkte $B,B',B''$ von diesen
Schnittpunkten sind auch die Abstände der Punkte $A,A',A''$ von ihnen zu berechnen. Da diese
Berechnungen von der in Artikel 110 behandelten Aufgabe abhängen, gehen wir hier auf die
Herleitung der Formeln nicht weiter ein.

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{de-native-183-article137}{}\pdfbookmark[2]{137.}{de-article-137}\textbf{137.}\end{center}
Die \emph{zweite} Aufgabe besteht darin, die Lage jener drei Großkreise zueinander zu bestimmen.
Ihre Lage zueinander hängt von der Lage ihrer gegenseitigen Schnittpunkte und von ihren
Neigungen ab. Wollen wir diese Verhältnisse eindeutig mit klaren, allgemeinen Begriffen
erfassen, sodass wir für die verschiedenen Fälle keine besonderen Abbildungen benötigen, so
müssen wir einige Erläuterungen vorausschicken. \emph{Erstens} sind auf jedem Großkreis die
beiden entgegengesetzten \emph{Richtungen} voneinander zu unterscheiden. Dazu betrachten wir die
eine als vorwärts gerichtet oder positiv, die andere als rückwärts gerichtet oder negativ. Da
diese Wahl an sich völlig willkürlich ist, folgen wir der festen Regel, stets die Richtungen von
$A,A',A''$ nach $B,B',B''$ als positiv anzusehen. Wird zum Beispiel der Schnittpunkt des ersten Kreises
mit dem zweiten durch einen positiven Abstand vom Punkt $A$ angegeben, so ist dieser von $A$
aus in Richtung $B$ zu nehmen (wie bei $D''$ in unserer Abbildung). Wäre der Abstand negativ,
so müsste man ihn auf der anderen Seite von $A$ abtragen. \emph{Zweitens} sind auch die beiden
Halbkugeln, in die jeder Großkreis die ganze Kugel teilt, durch passende Bezeichnungen zu
unterscheiden. Als \emph{obere} Halbkugel bezeichnen wir diejenige, die rechts liegt, wenn man
den Großkreis auf der Innenseite der Kugel in Vorwärtsrichtung durchläuft, und als \emph{untere}
die andere. Die obere Seite entspricht also der nördlichen Halbkugel in Bezug auf die Ekliptik
oder den Äquator, die untere der südlichen Halbkugel.

Mit diesen Festlegungen lassen sich \emph{beide} Schnittpunkte zweier Großkreise leicht
voneinander unterscheiden. Im einen Schnittpunkt geht der erste Kreis von der unteren Seite des
zweiten auf dessen obere Seite über. Gleichbedeutend damit ist, dass der zweite von der oberen
Seite des ersten auf dessen untere Seite übergeht. Im anderen Schnittpunkt verhält es sich
umgekehrt. Welche Schnittpunkte wir in unserer Aufgabe wählen, ist an sich völlig willkürlich.
Um auch hier nach einer festen Regel zu verfahren, wählen wir stets diejenigen Schnittpunkte
($D,D',D''$ in Abb. 4), an denen der dritte Kreis $A''B''$ auf die obere Seite des zweiten $A'B'$, der
dritte auf die obere Seite des ersten $AB$ und der zweite auf die obere Seite des ersten
übergeht. Die Lage dieser Schnittpunkte wird durch \hypertarget{de-native-184}{}ihre Abstände von den Punkten $A'$
und $A''$, $A$ und $A''$, $A$ und $A'$ bestimmt, die wir einfach mit $A'D,A''D,AD',A''D',AD'',A'D''$
bezeichnen. Die gegenseitigen Neigungen der Kreise sind dann die Winkel, die in den jeweiligen
Schnittpunkten $D,D',D''$ zwischen den in Vorwärtsrichtung verlaufenden Teilen der sich schneidenden
Kreise liegen. Diese Neigungen, die stets zwischen $0$ und $180^0$ anzusetzen sind, bezeichnen
wir mit $\varepsilon,\varepsilon',\varepsilon''$. Die Bestimmung dieser neun unbekannten Größen aus den bekannten hängt offenbar
von derselben Aufgabe ab, die wir in Artikel 55 behandelt haben. Damit erhalten wir die
folgenden Gleichungen
\[
\begin{aligned}
3)\quad&\sin\tfrac12\varepsilon\sin\tfrac12(A'D+A''D)=\sin\tfrac12(l''-l')\sin\tfrac12(\gamma''+\gamma')\\[.5ex]
4)\quad&\sin\tfrac12\varepsilon\cos\tfrac12(A'D+A''D)=\cos\tfrac12(l''-l')\sin\tfrac12(\gamma''-\gamma')\\[.5ex]
5)\quad&\cos\tfrac12\varepsilon\sin\tfrac12(A'D-A''D)=\sin\tfrac12(l''-l')\cos\tfrac12(\gamma''+\gamma')\\[.5ex]
6)\quad&\cos\tfrac12\varepsilon\cos\tfrac12(A'D-A''D)=\cos\tfrac12(l''-l')\cos\tfrac12(\gamma''-\gamma').
\end{aligned}
\]
Aus den Gleichungen 3 und 4 ergeben sich $\tfrac12(A'D+A''D)$ und $\sin\tfrac12\varepsilon$, aus den beiden übrigen $\tfrac12(A'D-A''D)$ und
$\cos\tfrac12\varepsilon$. Daraus erhält man $A'D,A''D$ und $\varepsilon$. Die Mehrdeutigkeit bei der Bestimmung der Bögen
$\tfrac12(A'D+A''D)$, $\tfrac12(A'D-A''D)$ aus ihren Tangenswerten wird durch die Bedingung beseitigt, dass $\sin\tfrac12\varepsilon$ und
$\cos\tfrac12\varepsilon$ positiv sein müssen. Die Übereinstimmung zwischen $\sin\tfrac12\varepsilon$ und $\cos\tfrac12\varepsilon$ dient zur Kontrolle
der gesamten Rechnung.

Die Größen $AD',A''D',\varepsilon',AD'',A'D'',\varepsilon''$ bestimmt man auf ganz dieselbe Weise. Die acht dafür benötigten Gleichungen
brauchen wir hier nicht abzuschreiben, da sie sich unmittelbar aus den Gleichungen 3---6
ergeben, wenn man die Größen jeweils wie folgt ersetzt
\[
\begin{array}{r c|c|c|c|c|c}
 & A'D & A''D & \varepsilon & l''-l' & \gamma'' & \gamma'\\
\text{durch} & AD' & A''D' & \varepsilon' & l''-l & \gamma'' & \gamma\\
\text{oder durch} & AD'' & A'D'' & \varepsilon'' & l'-l & \gamma' & \gamma
\end{array}
\]

Eine weitere Kontrolle der gesamten Rechnung ergibt sich aus der Beziehung zwischen den Seiten
und Winkeln des sphärischen Dreiecks, das von den Punkten $D,D',D''$ gebildet wird. Daraus erhält
man die folgenden Gleichungen, die für jede Lage dieser Punkte gelten
\[
\frac{\sin(AD'-AD'')}{\sin\varepsilon}=\frac{\sin(A'D-A'D'')}{\sin\varepsilon'}=\frac{\sin(A''D-A''D')}{\sin\varepsilon''}\mathpunct{\cdot}
\]

Wird schließlich als Grundebene anstelle der Ekliptik der Äquator \hypertarget{de-native-185}{}gewählt, so ändert sich
an der Rechnung nur, dass an die Stelle der heliozentrischen Orte der Erde $A,A',A''$ die Punkte des
Äquators treten, in denen ihn die Kreise $AB,A'B',A''B''$ schneiden. Für $l,l',l''$ setzt man also die
Rektaszensionen dieser Schnittpunkte ein und für $A'D$ den Abstand des Punkts $D$ vom
zweiten Schnittpunkt usw.

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{de-native-185-article138}{}\pdfbookmark[2]{138.}{de-article-138}\textbf{138.}\end{center}
Die \emph{dritte} Aufgabe besteht nun darin, den ersten und den letzten geozentrischen Ort des
Himmelskörpers, d.\,h. die Punkte $B,B''$, durch einen Großkreis zu verbinden und dessen
Schnittpunkt mit dem Großkreis $A'B'$ zu bestimmen. Es sei $B^*$ dieser Schnittpunkt, $\delta'-\sigma$ sein
Abstand vom Punkt $A'$, $\alpha^*$ seine Länge und $\beta^*$ seine Breite. Da $B,B^*,B''$ auf demselben
Großkreis liegen, gilt die bekannte Gleichung
\[
\begin{aligned}
0={}&\operatorname{tang}\beta\sin(\alpha''-\alpha^*)-\operatorname{tang}\beta^*\sin(\alpha''-\alpha)\\
&+\operatorname{tang}\beta''\sin(\alpha^*-\alpha),
\end{aligned}
\]
Setzt man darin $\operatorname{tang}\gamma'\sin(\alpha^*-l')$ für $\operatorname{tang}\beta^*$ ein, so nimmt sie die folgende Form an
\[
\begin{aligned}
0={}&\cos(\alpha^*-l')\{\operatorname{tang}\beta\sin(\alpha''-l')-\operatorname{tang}\beta''\sin(\alpha-l')\}\\
&-\sin(\alpha^*-l')\{\operatorname{tang}\beta\cos(\alpha''-l')\\
&\qquad+\operatorname{tang}\gamma'\sin(\alpha''-\alpha)-\operatorname{tang}\beta''\cos(\alpha-l')\}.
\end{aligned}
\]
Da nun $\operatorname{tang}(\alpha^*-l')=\cos\gamma'\operatorname{tang}(\delta'-\sigma)$ gilt, erhält man
\[
\begin{gathered}
\operatorname{tang}(\delta'-\sigma)=\\[.4ex]
\frac{\operatorname{tang}\beta\sin(\alpha''-l')-\operatorname{tang}\beta''\sin(\alpha-l')}{\begin{gathered}\cos\gamma'(\operatorname{tang}\beta\cos(\alpha''-l')-\operatorname{tang}\beta''\cos(\alpha-l'))\\+\sin\gamma'\sin(\alpha''-\alpha)\end{gathered}}\mathpunct{\cdot}
\end{gathered}
\]

Daraus leiten wir die folgenden, für die numerische Rechnung besser geeigneten Formeln ab. Man
setze
\[
\begin{aligned}
7)\quad&\operatorname{tang}\beta\sin(\alpha''-l')-\operatorname{tang}\beta''\sin(\alpha-l')=S\\[.5ex]
8)\quad&\operatorname{tang}\beta\cos(\alpha''-l')-\operatorname{tang}\beta''\cos(\alpha-l')=T\sin t\\[.5ex]
9)\quad&\sin(\alpha''-\alpha)=T\cos t
\end{aligned}
\]
(Artikel 14, II). Dann ergibt sich
\[
10)\quad\operatorname{tang}(\delta'-\sigma)=\frac{S}{T\sin(t+\gamma')}\mathpunct{\cdot}
\]
Die Bestimmung des Bogens $\delta'-\sigma$ aus seinem Tangens ist mehrdeutig, weil sich die Großkreise
$A'B',BB''$ in \emph{zwei} Punkten schneiden. Für $B^*$ wählen wir stets den \hypertarget{de-native-186}{}Schnittpunkt, der
dem Punkt $B'$ am nächsten liegt, sodass $\sigma$ stets zwischen den Grenzen $-90^0$ und $+90^0$
liegt. Damit ist die Mehrdeutigkeit beseitigt. Der Wert des Bogens $\sigma$ (der von der
\emph{Krümmung} der geozentrischen Bewegung abhängt) ist dann meist recht klein. Im Allgemeinen
ist er von zweiter Ordnung, wenn man die Zeitabstände als Größen erster Ordnung betrachtet.

Welche Änderungen an der Rechnung erforderlich sind, wenn man als Grundebene anstelle der
Ekliptik den Äquator wählt, ergibt sich unmittelbar aus der Bemerkung im vorigen Artikel.

Offenbar bliebe die Lage des Punkts $B^*$ unbestimmt, wenn die Kreise $BB'',A'B'$ vollständig
zusammenfielen. Diesen Fall, in dem die vier Punkte $A',B,B',B''$ auf demselben Großkreis lägen,
schließen wir von unserer Untersuchung aus. Bei der Wahl der Beobachtungen empfiehlt es sich
auch, den Fall zu vermeiden, dass die vier Punkte nahe bei einem einzigen Großkreis liegen. Dann
würden schon geringste Beobachtungsfehler die Lage des Punkts $B^*$, auf die es bei den
folgenden Rechenschritten wesentlich ankommt, zu stark beeinflussen. Sie ließe sich daher nicht
mit der erforderlichen Genauigkeit bestimmen. --- Ebenso bleibt der Punkt $B^*$ offenbar
unbestimmt, wenn die Punkte $B,B''$ zusammenfallen\footnote{Oder wenn sie einander
gegenüberliegen. Diesen Fall erörtern wir nicht, da unser Verfahren nicht auf Beobachtungen
ausgedehnt werden soll, die einen so langen Zeitraum umfassen.}, denn dann wäre die Lage des
Kreises $BB''$ selbst unbestimmt. Deshalb schließen wir auch diesen Fall aus. Aus ähnlichen
Gründen wie zuvor sind auch Beobachtungen zu vermeiden, bei denen der erste und der letzte
geozentrische Ort auf der Kugel nahe beieinanderliegen.

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{de-native-186-article139}{}\pdfbookmark[2]{139.}{de-article-139}\textbf{139.}\end{center}
Es seien $C,C',C''$ die drei heliozentrischen Orte des Himmelskörpers auf der Himmelskugel. Sie
liegen der Reihe nach auf den Großkreisen $AB,A'B',A''B''$, und zwar zwischen $A$ und $B$, $A'$ und
$B'$, $A''$ und $B''$ (Artikel 64, III). Außerdem liegen die Punkte $C,C',C''$ auf demselben
Großkreis, nämlich auf dem Schnittkreis der Bahnebene mit der Himmelskugel. Wir
bezeichnen mit $r,r',r''$ die drei Abstände des Himmelskörpers von der Sonne, mit $\rho,\rho',\rho''$ seine
Abstände von der Erde und mit $R,R',R''$ die Abstände der Erde von der Sonne. Ferner setzen wir die
Bögen $C'C'',CC'',CC'$ der Reihe nach $=2f,2f',2f''$ und
\[
r'r''\sin2f=n,\qquad rr''\sin2f'=n',\qquad rr'\sin2f''=n''.
\]
\hypertarget{de-native-187}{}Damit gilt
\[
\begin{gathered}
f'=f+f''\\[.4ex]
AC+CB=\delta,\qquad A'C'+C'B'=\delta',\\[.4ex]
A''C''+C''B''=\delta'',
\end{gathered}
\]
und außerdem
\[
\begin{aligned}
\frac{\sin\delta}{r}&=\frac{\sin AC}{\rho}=\frac{\sin CB}{R}\\[.7ex]
\frac{\sin\delta'}{r'}&=\frac{\sin A'C'}{\rho'}=\frac{\sin C'B'}{R'}\\[.7ex]
\frac{\sin\delta''}{r''}&=\frac{\sin A''C''}{\rho''}=\frac{\sin C''B''}{R''}\mathpunct{\cdot}
\end{aligned}
\]

Daraus ist ersichtlich, dass sich, sobald die Lage der Punkte $C,C',C''$ bekannt ist, die Größen
$r,r',r'',\rho,\rho',\rho''$ bestimmen lassen. Wir werden nun zeigen, wie sich diese Lage aus den Größen
\[
\frac{n''}{n}=P,\qquad 2\left(\frac{n+n''}{n'}-1\right)r'^3=Q
\]
ableiten lässt, die wir oben als Ausgangspunkt unseres Verfahrens angegeben haben.

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{de-native-187-article140}{}\pdfbookmark[2]{140.}{de-article-140}\textbf{140.}\end{center}
Ist zunächst $N$ ein beliebiger Punkt des Großkreises $CC'C''$ und zählt man die Abstände der Punkte $C,C',C''$ von $N$ in derselben Richtung, die von $C$ nach $C''$ führt, sodass allgemein gilt
\[
NC''-NC'=2f,\qquad NC''-NC=2f',\qquad NC'-NC=2f'',
\]
so erhält man die Gleichung
\[
\text{I.}\qquad 0=\sin2f\sin NC-\sin2f'\sin NC'+\sin2f''\sin NC''.
\]
Nun wählen wir $N$ im Schnitt der Großkreise $BB^*B''$, $CC'C''$, und zwar als aufsteigenden Knoten des ersten Großkreises auf dem zweiten. Mit $\mathfrak{C},\mathfrak{C}',\mathfrak{C}'',\mathfrak{D},\mathfrak{D}',\mathfrak{D}''$ bezeichnen wir der Reihe nach die Abstände der Punkte $C,C',C'',D,D',D''$ vom Großkreis $BB^*B''$, die auf der einen Seite positiv und auf der gegenüberliegenden Seite negativ genommen werden. Daraus folgt unmittelbar, dass $\sin\mathfrak{C},\sin\mathfrak{C}',\sin\mathfrak{C}''$ jeweils proportional zu $\sin NC,\sin NC',\sin NC''$ sind. Gleichung I nimmt damit die Form an
\[
0=\sin2f\sin\mathfrak{C}-\sin2f'\sin\mathfrak{C}'+\sin2f''\sin\mathfrak{C}''
\]
oder, nach Multiplikation mit $rr'r''$,
\hypertarget{de-native-188}{}
\[
\text{II.}\qquad 0=nr\sin\mathfrak{C}-n'r'\sin\mathfrak{C}'+n''r''\sin\mathfrak{C}''.
\]
Ferner verhält sich offenbar $\sin\mathfrak{C}$ zu $\sin\mathfrak{D}'$ wie der Sinus des Abstands des Punktes $C$ von $B$ zum Sinus des Abstands des Punktes $D'$ von $B$, wobei beide Abstände in derselben Richtung gemessen werden. Daraus folgt
\[
-\sin\mathfrak{C}=\frac{\sin\mathfrak{D}'\sin CB}{\sin(AD'-\delta)}\mathpunct{\raisebox{.45ex}{,}}
\]
und ganz entsprechend ergibt sich
\[
\begin{aligned}
-\sin\mathfrak{C}&=\frac{\sin\mathfrak{D}''\sin CB}{\sin(AD''-\delta)}\\[.8ex]
-\sin\mathfrak{C}'&=\frac{\sin\mathfrak{D}\sin C'B^*}{\sin(A'D-\delta'+\sigma)}
=\frac{\sin\mathfrak{D}''\sin C'B^*}{\sin(A'D''-\delta'+\sigma)}\\[.8ex]
-\sin\mathfrak{C}''&=\frac{\sin\mathfrak{D}\sin C''B''}{\sin(A''D-\delta'')}
=\frac{\sin\mathfrak{D}'\sin C''B''}{\sin(A''D'-\delta'')}\mathpunct{\cdot}
\end{aligned}
\]
Teilt man also Gleichung II durch $r''\sin\mathfrak{C}''$, so erhält man
\[
\begin{aligned}
0={}&n\cdot\frac{r\sin CB}{r''\sin C''B''}\cdot\frac{\sin(A''D'-\delta'')}{\sin(AD'-\delta)}\\[.8ex]
&-n'\cdot\frac{r'\sin C'B^*}{r''\sin C''B''}\cdot\frac{\sin(A''D-\delta'')}{\sin(A'D-\delta'+\sigma)}+n''.
\end{aligned}
\]
Bezeichnen wir nun den Bogen $C'B'$ mit $z$, setzen für $r,r',r''$ ihre Werte aus dem vorigen Artikel ein und setzen der Kürze halber
\[
\begin{aligned}
11)\quad&\frac{R\sin\delta\sin(A''D'-\delta'')}{R''\sin\delta''\sin(AD'-\delta)}=a\\[.8ex]
12)\quad&\frac{R'\sin\delta'\sin(A''D-\delta'')}{R''\sin\delta''\sin(A'D-\delta'+\sigma)}=b,
\end{aligned}
\]
so nimmt unsere Gleichung die Form an
\[
\text{III.}\qquad 0=an-bn'\cdot\frac{\sin(z-\sigma)}{\sin z}+n''.
\]
Der Koeffizient $b$ lässt sich auch mit der folgenden Formel berechnen, die sich leicht aus den soeben angegebenen Gleichungen ableiten lässt.
\[
13)\qquad a\cdot\frac{R'\sin\delta'\sin(AD''-\delta)}{R\sin\delta\sin(A'D''-\delta'+\sigma)}=b.
\]
Zur Kontrolle der Rechnung ist es zweckmäßig, beide Formeln 12 und 13 zu verwenden.\HistoricalUnmarkedNote{[Handschriftliche Bemerkung:] Zu Abb. 4: Sei $P$ der Pol des Großkreises $CC'C''$. Dann gilt
\[
\begin{aligned}
&\left(\frac{n''\cos BP}{N''\sin\beta}-1\right)\sin A'D''.\sin B'D\\[.7ex]
&\qquad=\left(\frac{n\cos B''P}{N\sin\beta''}-1\right)\sin A'D.\sin B'D''
\end{aligned}
\]
[wo $N,N''$ die doppelten Dreiecksflächen zwischen den Radiusvektoren der Erde sind.]}
\hypertarget{de-native-189}{}Ist $\sin(A'D''-\delta'+\sigma)$ größer als $\sin(A'D-\delta'+\sigma)$, so wirken sich die unvermeidlichen Fehler der Tafeln auf die zweite Formel weniger aus als auf die erste. Die zweite ist daher vorzuziehen, wenn die Werte von $b$ eine kleine Abweichung zeigen, die sich daraus erklären lässt. Umgekehrt ist die erste Formel zuverlässiger, wenn $\sin(A'D''-\delta'+\sigma)$ kleiner als $\sin(A'D-\delta'+\sigma)$ ist. Nach Belieben kann man auch einen geeigneten Mittelwert aus beiden Werten wählen.

Zur Überprüfung der Rechnung können auch die folgenden Formeln dienen. Ihre recht einfache Herleitung übergehen wir der Kürze halber.
\[
\begin{aligned}
0&=\frac{a\sin(l''-l')}{R}-\frac{b\sin(l''-l)}{R'}\cdot\frac{\sin(\delta'-\sigma)}{\sin\delta'}+\frac{\sin(l'-l)}{R''}\\[.8ex]
b&=\frac{R'\sin\delta'}{R''\sin\delta''}\cdot\frac{U\cos\beta\cos\beta''}{\sin(AD'-\delta)\sin\varepsilon'}\mathpunct{\raisebox{.45ex}{,}}
\end{aligned}
\]
Dabei bezeichnet $U$ den Quotienten $\frac{S}{\sin(\delta'-\sigma)}=\frac{T\sin(t+\gamma')}{\cos(\delta'-\sigma)}$ (Artikel 138, Gleichung 10).

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{de-native-189-article141}{}\pdfbookmark[2]{141.}{de-article-141}\textbf{141.}\end{center}
Aus $P=\dfrac{n''}{n}$ und Gleichung III des vorigen Artikels folgt
\[
(n+n'')\frac{P+a}{P+1}=bn'\frac{\sin(z-\sigma)}{\sin z}\mathpunct{\raisebox{.45ex}{;}}
\]
Daraus und aus $Q=2\left(\dfrac{n+n''}{n'}-1\right)r'^3$ sowie $r'=\dfrac{R'\sin\delta'}{\sin z}$ ergibt sich
\[
\sin z+\frac{Q\sin z^4}{2R'^3\sin\delta'^3}=b\frac{P+1}{P+a}\sin(z-\sigma)
\]
oder
\[
\begin{aligned}
\frac{Q\sin z^4}{2R'^3\sin\delta'^3}&=\left(b\frac{P+1}{P+a}-\cos\sigma\right)\sin(z-\sigma)\\[.5ex]
&\quad-\sin\sigma\cos(z-\sigma).
\end{aligned}
\]
Setzen wir also der Kürze halber
\[
\tag*{14)}\frac{1}{2R'^3\sin\delta'^3\sin\sigma}=c
\]
und führen einen Hilfswinkel $\omega$ so ein, dass
\[
\operatorname{tang}\omega=\frac{\sin\sigma}{b\dfrac{P+1}{P+a}-\cos\sigma}\mathpunct{\raisebox{.45ex}{,}}
\]
so ergibt sich die Gleichung
\[
\tag*{IV.}cQ\sin\omega\sin z^4=\sin(z-\omega-\sigma),
\]
\SourceLeaf{190}aus der die Unbekannte $z$ zu bestimmen ist. Damit sich der Winkel $\omega$ bequemer berechnen lässt, schreibt man die vorige Formel für $\operatorname{tang}\omega$ zweckmäßig in der Form
\[
\operatorname{tang}\omega=\frac{(P+a)\operatorname{tang}\sigma}{P\left(\dfrac{b}{\cos\sigma}-1\right)+\left(\dfrac{b}{\cos\sigma}-a\right)}\mathpunct{\cdot}
\]
Setzt man daher
\[
\tag*{15)}\frac{\dfrac{b}{\cos\sigma}-a}{\dfrac{b}{\cos\sigma}-1}=d
\]
\[
\tag*{16)}\frac{\operatorname{tang}\sigma}{\dfrac{b}{\cos\sigma}-1}=e
\]
so erhält man zur Bestimmung von $\omega$ die folgende sehr einfache Formel
\[
\operatorname{tang}\omega=\frac{e(P+a)}{P+d}\mathpunct{\cdot}
\]
Die Berechnung der Größen $a,b,c,d,e$ nach den Formeln 11–16 hängt allein von den gegebenen Größen ab und bildet die vierte Aufgabe. Von den Größen $b,c,e$ werden nur die Logarithmen benötigt.

In einem Sonderfall müssen diese Vorschriften etwas abgeändert werden. Fällt nämlich der Großkreis $BB''$ mit $A''B''$ zusammen und damit die Punkte $B,B^\ast$ der Reihe nach mit $D',D$, so würden die Größen $a,b$ unendlich. Setzt man in diesem Fall
\[
\frac{R\sin\delta\sin(A'D''-\delta'+\sigma)}{R'\sin\delta'\sin(AD''-\delta)}=\pi,
\]
so erhält man anstelle von Gleichung III die Gleichung $0=\pi n-\dfrac{n'\sin(z-\sigma)}{\sin z}\mathpunct{\raisebox{.45ex}{,}}$ und indem man
\[
\operatorname{tang}\omega=\frac{\pi\sin\sigma}{P+(1-\pi\cos\sigma)}
\]
setzt, erhält man dieselbe Gleichung IV.

Ähnlich verhält es sich im Sonderfall $\sigma=0$. Dann wird $c$ unendlich und es gilt $\omega=0$, sodass der Faktor $c\sin\omega$ in Gleichung IV unbestimmt erscheint. Er ist jedoch bestimmt und hat den Wert
\[
=\frac{P+a}{2R'^3\sin\delta'^3(b-1)(P+d)}\mathpunct{\raisebox{.45ex}{,}}
\]
wie man leicht sieht. Damit gilt in diesem Fall
\[
\sin z=R'\sin\delta'\;\BareRoot[3]{\frac{2(b-1)(P+d)}{Q(P+a)}}\mathpunct{\cdot}
\]

\SourceLeaf{191}
\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{de-native-191-article142}{}\pdfbookmark[2]{142.}{de-article-142}\textbf{142.}\end{center}
Gleichung IV, die in entwickelter Form vom achten Grad wäre, löst man in der vorliegenden Form am schnellsten durch Probieren. Aus der Theorie der Gleichungen lässt sich außerdem leicht zeigen (was wir hier der Kürze halber nicht näher ausführen), dass diese Gleichung entweder zwei oder vier reelle Lösungen zulässt\HistoricalNoteEight{\interlinepenalty=10000 Handschriftliche Bemerkung:] $z$ hat mindestens zwei reelle Werte, da die Werte von $G\sin z^4-\sin(z+H)$ für $z=0$ und für $z=180^0$ entgegengesetzte Vorzeichen haben. $z$ hat nicht mehr als 4 reelle Werte, da $\dfrac{\sin(z+A)}{\sin z^4}$ zwischen $z=0$ und $z=180^0$ nur einmal ein Maximum und einmal ein Minimum erreicht, ebenso zwischen $z=180^0$ und $360^0$. Dies tritt jeweils ein, wenn $2\operatorname{tang}z=-3\operatorname{cotang}A\pm\BareRoot{(9\operatorname{cotang}A^2-16)}=8\operatorname{tang}(z+A)$. —
\par\indent Die Auflösung der Gleichung $a\sin z^4=\sin(z-A)$ lässt sich auf eine zierliche Konstruktion zurückführen. Man setze $\operatorname{cotang}z=x$, also $\sin z=\dfrac{1}{\BareRoot{(1+xx)}}\mathpunct{\cdot}$ Folglich die Gleichung
\[
\frac{1}{(1+xx)^{\frac{3}{2}}}=\frac{\cos A}{a}-\frac{\sin A}{a}x.
\]
Es handelt sich also nun um den Schnitt der Kurve $y=\dfrac{1}{(1+xx)^{\frac{3}{2}}}$ mit der Geraden $y=\dfrac{\cos A}{a}-\dfrac{\sin A}{a}x$.
\par\noindent\textsc{Binet}, \textit{Ecole polyt. Cah. 20. p. 285.}}. Im ersten Fall ist der eine Wert von $\sin z$ positiv, und der negative ist zu verwerfen, da $r'$ nach der Natur der Aufgabe nicht negativ werden kann. Im zweiten Fall ist entweder einer der Werte von $\sin z$ positiv und die übrigen drei sind negativ — dann ist die Wahl eindeutig — oder es sind drei Werte positiv und einer negativ. In diesem letzten Fall sind auch alle etwaigen positiven Werte zu verwerfen, für die $z$ größer als $\delta'$ ist, da nach einer weiteren wesentlichen Bedingung der Aufgabe $\rho'$ und damit auch $\sin(\delta'-z)$ positiv sein muss.

Wenn die Beobachtungen in mäßigen zeitlichen Abständen aufeinanderfolgen, liegt meist der letzte Fall vor, sodass drei positive Werte von $\sin z$ die Gleichung erfüllen. Neben der wahren Lösung findet sich unter ihnen gewöhnlich eine, bei der $z$ nur wenig von $\delta'$ abweicht, bald nach oben, bald nach unten. Diese Erscheinung erklärt sich folgendermaßen. Die analytische Behandlung unserer Aufgabe beruht allein auf der Bedingung, dass die drei Orte des Himmelskörpers im Raum \textit{auf} Geraden liegen müssen, deren Lage durch den absoluten Ort der Erde und die \SourceLeaf{192}beobachtete Position bestimmt ist. Der Natur der Sache nach müssen jene Orte zwar auf \textit{denjenigen} Teilen der Geraden liegen, \textit{von denen} das Licht zur Erde gelangt. Die analytischen Gleichungen kennen diese Einschränkung jedoch nicht. Sie müssen alle Systeme von Orten, die mit den Gesetzen \textsc{Kepler}s vereinbar sind, gleichermaßen erfassen, ob sie nun auf diesen Geraden auf der einen oder anderen Seite der Erde liegen oder mit der Erde selbst zusammenfallen. Dieser letzte Fall genügt unserer Aufgabe gewiss, da sich die Erde selbst nach diesen Gesetzen bewegt. Daraus folgt, dass die Gleichungen eine Lösung umfassen müssen, in der die Punkte $C,C',C''$ mit den Punkten $A,A',A''$ zusammenfallen (sofern man die äußerst kleinen Änderungen der Orte der Erde auf ihrer elliptischen Bahn infolge von Störungen und Parallaxe vernachlässigt). Gleichung IV müsste daher stets die Lösung $z=\delta'$ zulassen, wenn für $P$ und $Q$ die wahren, den Erdorten entsprechenden Werte eingesetzt würden. Setzt man für diese Größen jedoch Werte an, die nur wenig von den wahren Werten abweichen (was bei kurzen Zeitabständen stets angenommen werden darf), so muss unter den Lösungen von Gleichung IV eine liegen, die $z=\delta'$ sehr nahekommt.

Lässt Gleichung IV drei Lösungen mit positiven Werten von $\sin z$ zu, so ergibt die dritte (neben der wahren und der soeben besprochenen) meistens einen Wert von $z$, der größer ist als $\delta'$. Diese Lösung ist daher analytisch möglich, physikalisch jedoch unmöglich. Dann ist die Wahl eindeutig. Die Gleichung kann jedoch zwei verschiedene zulässige Lösungen haben, sodass zwei ganz verschiedene Bahnen unserer Aufgabe genügen. In einem solchen Fall lässt sich die wahre Bahn leicht von der falschen unterscheiden, sobald man weitere, zeitlich weiter entfernte Beobachtungen zur Prüfung heranziehen kann.

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{de-native-192-article143}{}\pdfbookmark[2]{143.}{de-article-143}\textbf{143.}\end{center}
Sobald der Winkel $z$ gefunden ist, erhält man $r'$ unmittelbar aus der Gleichung
\[
r'=\frac{R'\sin\delta'}{\sin z}\mathpunct{\cdot}
\]
Ferner folgt aus den Gleichungen $P=\dfrac{n''}{n}$ und III
\[
\frac{n'r'}{n}=\frac{(P+a)R'\sin\delta'}{b\sin(z-\sigma)}
\]
\[
\frac{n'r'}{n''}=\frac{1}{P}\cdot\frac{n'r'}{n}\mathpunct{\cdot}
\]

\SourceLeaf{193}Wir behandeln nun die Formeln, nach denen die Lage der Punkte $C,C''$ aus der Lage des Punktes $C'$ zu bestimmen ist, so, dass ihre allgemeine Gültigkeit auch für die in Abb. 4 nicht dargestellten Fälle sofort ersichtlich wird. Dazu bemerken wir, dass der Sinus des Abstands des Punktes $C'$ vom Großkreis $CB$ (der Abstand wird auf der oberen Seite positiv, auf der unteren negativ genommen) gleich dem Produkt aus $\sin\varepsilon''$ und dem Sinus des in Vorwärtsrichtung gemessenen Abstands des Punktes $C'$ von $D''$ ist, also $=-\sin\varepsilon''\sin C'D''=-\sin\varepsilon''\sin(z+A'D''-\delta')$. Ebenso ist der Sinus des Abstands des Punktes $C''$ von demselben Großkreis $=-\sin\varepsilon'\sin C''D'$. Diese Sinuswerte verhalten sich offenbar wie $\sin CC'$ zu $\sin CC''$ oder wie $\dfrac{n''}{rr'}$ zu $\dfrac{n'}{rr''}\mathpunct{\raisebox{.45ex}{,}}$ oder wie $n''r''$ zu $n'r'$. Setzt man also $C''D'=\zeta''$, so erhält man
\[
\tag*{V.}r''\sin\zeta''=\frac{n'r'}{n''}\cdot\frac{\sin\varepsilon''}{\sin\varepsilon'}\sin(z+A'D''-\delta').
\]
Ganz entsprechend ergibt sich mit $CD'=\zeta$
\[
\tag*{VI.}r\sin\zeta=\frac{n'r'}{n}\cdot\frac{\sin\varepsilon}{\sin\varepsilon'}\sin(z+A'D-\delta')
\]
\[
\tag*{VII.}r\sin(\zeta+AD''-AD')=r''P\cdot\frac{\sin\varepsilon}{\sin\varepsilon''}\sin(\zeta''+A''D-A''D').
\]
Verbindet man die Gleichungen V und VI mit den folgenden, aus Artikel 139 übernommenen Gleichungen,
\[
\tag*{VIII.}r''\sin(\zeta''-A''D'+\delta'')=R''\sin\delta''
\]
\[
\tag*{IX.}r\sin(\zeta-AD'+\delta)=R\sin\delta,
\]
so lassen sich die Größen $\zeta,\zeta'',r,r''$ nach der Regel in Artikel 78 ableiten. Um die Rechnung zu erleichtern, geben wir die Formeln hier ausdrücklich an. Man setze
\[
\tag*{17)}\frac{R\sin\delta}{\sin(AD'-\delta)}=\varkappa
\]
\[
\tag*{18)}\frac{R''\sin\delta''}{\sin(A''D'-\delta'')}=\varkappa''
\]
\[
\tag*{19)}\frac{\cos(AD'-\delta)}{R\sin\delta}=\lambda
\]
\[
\tag*{20)}\frac{\cos(A''D'-\delta'')}{R''\sin\delta''}=\lambda''.
\]
Die Berechnung dieser Größen, genauer ihrer Logarithmen, ist weiterhin unabhängig von $P$ und $Q$ und bildet die \emph{fünfte} und letzte der gewissermaßen vorbereitenden Rechnungen. Sie lässt sich bequem gleich mit der Berechnung von $a,b$, also mit der vierten Aufgabe, erledigen, denn es gilt $a=\dfrac{\varkappa}{\varkappa''}\mathpunct{\cdot}$ — Setzt man \SourceLeaf{194}dann
\[
\begin{aligned}
\frac{n'r'}{n}\cdot\frac{\sin\varepsilon}{\sin\varepsilon'}\cdot\sin(z+A'D-\delta')&=p\\[.5ex]
\frac{n'r'}{n''}\cdot\frac{\sin\varepsilon''}{\sin\varepsilon'}\cdot\sin(z+A'D''-\delta')&=p''\\[.5ex]
\varkappa(\lambda p-1)&=q\\[.5ex]
\varkappa''(\lambda''p''-1)&=q''
\end{aligned}
\]
so erhält man $\zeta$ und $r$ aus $r\sin\zeta=p$, $r\cos\zeta=q$ sowie $\zeta''$ und $r''$ aus $r''\sin\zeta''=p''$, $r''\cos\zeta''=q''$. Bei der Bestimmung von $\zeta$ und $\zeta''$ kann hier keine Mehrdeutigkeit auftreten, weil $r$ und $r''$ notwendig positiv sein müssen. Die abgeschlossene Rechnung kann man nach Belieben mit Gleichung VII überprüfen.

In zwei Fällen muss man jedoch anders vorgehen. Fällt der Punkt $D'$ mit $B$ zusammen oder liegt er ihm auf der Kugel gegenüber, gilt also $AD'-\delta=0$ oder $=180^0$, so müssen die Gleichungen VI und IX identisch sein. Dann ergäbe sich $\varkappa=\infty$, $\lambda p-1=0$, und $q$ wäre folglich unbestimmt. In diesem Fall bestimmt man $\zeta''$ und $r''$ wie angegeben. Anschließend muss man $\zeta$ und $r$ aus der Verbindung von Gleichung VII mit VI oder IX ableiten. Die Formeln selbst, die man Artikel 78 entnehmen kann, schreiben wir hier nicht noch einmal hin. Wir bemerken nur, dass dasselbe Verfahren auch dann vorzuziehen ist, wenn $AD'-\delta$ weder $=0$ noch $=180^0$, wohl aber ein sehr kleiner Bogen ist, weil das vorige Verfahren dann die nötige Genauigkeit nicht zulässt. Je nachdem, ob $\sin(AD''-AD')$ größer oder kleiner ist als $\sin(AD''-\delta)$, verbindet man Gleichung VII mit VI oder mit IX.

Fällt ebenso der Punkt $D'$ oder sein Gegenpunkt mit $B''$ zusammen oder liegt er nur wenig davon entfernt, so wäre die Bestimmung von $\zeta'',r''$ nach dem vorigen Verfahren entweder unmöglich oder wenig zuverlässig. Dann bestimmt man $\zeta$ und $r$ nach diesem Verfahren und leitet anschließend $\zeta''$ und $r''$ aus der Verbindung von Gleichung VII mit V oder VIII ab, je nachdem, ob $\sin(A''D-A''D')$ größer oder kleiner ist als $\sin(A''D-\delta'')$. Es ist jedoch nicht zu befürchten, dass \emph{gleichzeitig} $D'$ mit den Punkten $B,B''$ oder ihren Gegenpunkten zusammenfällt oder nur wenig von ihnen entfernt liegt. Denn den Fall, dass $B$ mit $B''$ zusammenfällt oder sehr nahe bei ihm liegt, haben wir bereits oben in Artikel 138 von unserer Untersuchung ausgeschlossen.

\par\Needspace{6\baselineskip}\medskip
\SourceLeaf{195}\begin{center}\hypertarget{de-native-195-article144}{}\pdfbookmark[2]{144.}{de-article-144}\textbf{144.}\end{center}
Sind die Bögen $\zeta,\zeta''$ gefunden, so ist die Lage der Punkte $C,C''$ gegeben, und der Abstand $CC''=2f'$ lässt sich aus $\zeta,\zeta''$ und $\varepsilon'$ bestimmen. Es seien $u,u''$ die Neigungen der Großkreise $AB,A''B''$ gegen den Großkreis $CC''$ (in Abb. 4 sind dies der Reihe nach die Winkel $C''CD'$ und $180^{0}-CC''D'$). Dann gelten die folgenden Gleichungen, die den Gleichungen 3—6 aus Artikel 137 genau entsprechen.
\[
\begin{aligned}
\sin f'\sin\tfrac12(u''+u)&=\sin\tfrac12\varepsilon'\sin\tfrac12(\zeta+\zeta'')\\
\sin f'\cos\tfrac12(u''+u)&=\cos\tfrac12\varepsilon'\sin\tfrac12(\zeta-\zeta'')\\
\cos f'\sin\tfrac12(u''-u)&=\sin\tfrac12\varepsilon'\cos\tfrac12(\zeta+\zeta'')\\
\cos f'\cos\tfrac12(u''-u)&=\cos\tfrac12\varepsilon'\cos\tfrac12(\zeta-\zeta'').
\end{aligned}
\]
Die ersten beiden liefern $\tfrac12(u''+u)$ und $\sin f'$, die letzten beiden $\tfrac12(u''-u)$ und $\cos f'$. Aus $\sin f'$ und $\cos f'$ erhält man $f'$. Die Winkel $\tfrac12(u''+u)$ und $\tfrac12(u''-u)$ werden erst bei der letzten Hypothese zur Bestimmung der Lage der Bahnebene herangezogen und können bei den ersten Hypothesen außer Betracht bleiben.

Ganz entsprechend ließe sich $f$ aus $\varepsilon,C'D$ und $C''D$ ableiten sowie $f''$ aus $\varepsilon'',CD'',C'D''$. Für diesen Zweck sind jedoch die folgenden Formeln wesentlich bequemer.
\[
\begin{aligned}
\sin2f&=r\sin2f'\cdot\frac{n}{n'r'}\\
\sin2f''&=r''\sin2f'\cdot\frac{n''}{n'r'}\mathpunct{\raisebox{.45ex}{,}}
\end{aligned}
\]
Dabei liegen die Logarithmen der Größen $\dfrac{n}{n'r'}\mathpunct{\raisebox{.45ex}{,}}$ $\dfrac{n''}{n'r'}$ bereits aus den vorigen Rechnungen vor. Schließlich lässt sich die gesamte Rechnung noch einmal dadurch prüfen, dass $2f+2f''=2f'$ gelten muss. Ergibt sich dennoch eine Differenz, so ist sie gewiss ohne Belang, wenn alle Rechnungen möglichst genau ausgeführt wurden. Mitunter kann sie jedoch, selbst wenn durchgehend mit sieben Dezimalstellen gerechnet wurde, einige Zehntel einer Bogensekunde erreichen. Scheint es der Mühe wert, so lässt sie sich sehr leicht so auf $2f,2f''$ verteilen, dass die Logarithmen der Sinuswerte um denselben Betrag erhöht oder vermindert werden. Damit ist die Gleichung $P=\dfrac{r\sin2f''}{r''\sin2f}=\dfrac{n''}{n}$ mit der vollen von den Tafeln erlaubten Genauigkeit erfüllt. Unterscheiden sich $f$ und $f''$ nur wenig, so genügt es, die Differenz gleichmäßig auf $2f$ und $2f''$ zu verteilen.

\par\Needspace{6\baselineskip}\medskip
\SourceLeaf{196}\begin{center}\hypertarget{de-native-196-article145}{}\pdfbookmark[2]{145.}{de-article-145}\textbf{145.}\end{center}
Sind die Orte des Himmelskörpers auf seiner Bahn auf diese Weise bestimmt, so beginnt man mit zwei Berechnungen der Bahnelemente. Für die eine verbindet man den zweiten Ort mit dem dritten, für die andere den ersten mit dem zweiten und verwendet jeweils das zugehörige Zeitintervall. Bevor man damit beginnt, müssen jedoch die Zeitintervalle selbst korrigiert werden, wenn man die Aberration nach dem dritten Verfahren aus Artikel 118 berücksichtigen will. In diesem Fall sind die wirklichen Zeiten durch fiktive zu ersetzen, die jeweils um $493\rho,493\rho',493\rho''$ Sekunden früher liegen. Zur Berechnung der Abstände $\rho,\rho',\rho''$ dienen die Formeln
\[
\begin{aligned}
\rho&=\frac{R\sin(AD'-\zeta)}{\sin(\zeta-AD'+\delta)}=\frac{r\sin(AD'-\zeta)}{\sin\delta}\\[3pt]
\rho'&=\frac{R'\sin(\delta'-z)}{\sin z}=\frac{r'\sin(\delta'-z)}{\sin\delta'}\\[3pt]
\rho''&=\frac{R''\sin(A''D'-\zeta'')}{\sin(\zeta''-A''D'+\delta'')}=\frac{r''\sin(A''D'-\zeta'')}{\sin\delta''}\mathpunct{\cdot}
\end{aligned}
\]

Wären die Beobachtungen dagegen schon zu Beginn nach dem ersten oder zweiten Verfahren aus Artikel 118 um die Aberration berichtigt worden, so wäre diese Rechnung wegzulassen. Dann müssten auch die Abstände $\rho,\rho',\rho''$ nicht bestimmt werden, außer vielleicht zur Kontrolle, ob die der Berechnung der Aberrationen zugrunde gelegten Werte hinreichend genau waren. Schließlich entfällt die ganze Rechnung selbstverständlich auch dann, wenn man die Aberration gänzlich außer Betracht lassen will.

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{de-native-196-article146}{}\pdfbookmark[2]{146.}{de-article-146}\textbf{146.}\end{center}
Zur Berechnung der Bahnelemente verwenden wir in der ersten Kombination $r',r'',2f$ und das korrigierte Zeitintervall zwischen der zweiten und dritten Beobachtung. Das Produkt dieses Intervalls mit der Größe $k$ (Art. 1) bezeichnen wir mit $\theta$. In der zweiten Kombination verwenden wir $r,r',2f''$ und das Zeitintervall zwischen der ersten und zweiten Beobachtung und setzen sein Produkt mit $k$ $=\theta''$. Die Rechnung nach dem in Art.$^{\prime}$ 88—105 dargelegten Verfahren ist jeweils nur bis zu der dort mit $y$ bezeichneten Größe fortzuführen. Ihren Wert bezeichnen wir in der ersten Kombination mit $\eta$, in der zweiten mit $\eta''$. Man setze dann
\[
\frac{\theta''\eta}{\theta\eta''}=P',\qquad
\frac{r'r'\theta\theta''}{rr''\eta\eta''\cos f\cos f'\cos f''}=Q',
\]
\SourceLeaf{197}Wenn die Werte der Größen $P,Q$, auf denen die ganze bisherige Rechnung beruht, selbst richtig waren, muss sich offenbar $P'=P,Q'=Q$ ergeben. Umgekehrt ist leicht einzusehen, dass für $P'=P,Q'=Q$ beide Rechnungen der Bahnelemente, bis zum Ende durchgeführt, genau dieselben Zahlen liefern. Diese stellen somit alle drei Beobachtungen exakt dar und lösen die Aufgabe vollständig. Ergibt sich hingegen nicht $P'=P,Q'=Q$, so nimmt man $P'-P,Q'-Q$ für $X$ und $Y$, sofern $P$ und $Q$ für $x$ und $y$ genommen wurden. Noch bequemer ist es, $\log P=x$, $\log Q=y$, $\log P'-\log P=X$, $\log Q'-\log Q=Y$ zu setzen.
Dann ist die Rechnung mit anderen Werten von $x,y$ zu wiederholen.

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{de-native-197-article147}{}\pdfbookmark[2]{147.}{de-article-147}\textbf{147.}\end{center}
Streng genommen steht es uns auch hier, wie bei den zehn oben dargelegten Verfahren, frei, welche neuen Werte für $x$ und $y$ wir in der zweiten Hypothese ansetzen, sofern sie den oben erläuterten allgemeinen Bedingungen genügen. Es ist jedoch offensichtlich von großem Vorteil, gleich von genaueren Werten ausgehen zu können. Daher wäre es bei diesem Verfahren unklug, die zweiten Werte aufs Geratewohl zu wählen. Aus der Natur der Sache ist leicht einzusehen, dass bei kleinen Fehlern der ersten Werte von $P,Q$ die Größen $P',Q'$ wesentlich genauere Werte liefern, sofern die heliozentrische Bewegung mäßig ist. Wir werden daher stets $P',Q'$ als zweite Werte von $P,Q$ übernehmen, oder $\log P',\log Q'$ als zweite Werte von $x,y$, falls $\log P,\log Q$ zur Bezeichnung der ersten Werte angesetzt wurden.

Bei dieser zweiten Hypothese bleiben sämtliche in den Formeln 1—20 angegebenen Vorarbeiten unverändert, und die Rechnung wird auf genau dieselbe Weise wiederholt. Zuerst bestimmt man den Winkel $\omega$, dann $z,r',\dfrac{n'r'}{n}\mathpunct{\raisebox{.45ex}{,}}$ $\dfrac{n'r'}{n''}$
$\zeta,r,\zeta'',r'',f',f,f''$. Je nachdem, wie stark sich die neuen Werte dieser Größen von den ersten unterscheiden, lässt sich leicht beurteilen, ob sich auch eine erneute Berechnung der Aberrationskorrektur der Zeiten lohnt. Andernfalls bleiben die Zeitintervalle und damit auch die Größen $\theta$ und $\theta''$ wie zuvor. Schließlich gewinnt man aus $f,r',r''$; $f'',r,r'$ und den Zeitintervallen die Größen $\eta,\eta''$ und daraus neue Werte von $P',Q'$. Diese werden sich von den Werten aus der ersten Hypothese meist weit weniger unterscheiden als jene von den ersten Werten von $P,Q$. Die zweiten Werte von $X,Y$ werden also viel
\SourceLeaf{198}kleiner sein als die ersten. Die zweiten Werte von $P',Q'$ werden als dritte Werte von $P,Q$ übernommen, und mit ihnen wird die Rechnung erneut durchgeführt.
Wie sich auf diese Weise aus der zweiten Hypothese genauere Zahlen ergaben als aus der ersten, so werden sich aus der dritten wiederum genauere ergeben als aus der zweiten. Man könnte die dritten Werte von $P',Q'$ als vierte Werte von $P,Q$ übernehmen und die Rechnungen so lange wiederholen, bis man zu einer Hypothese gelangt, in der $X$ und $Y$ als verschwindend betrachtet werden können. Scheint die dritte Hypothese noch nicht auszureichen, so ist es zweckmäßiger, die für die vierte Hypothese anzusetzenden Werte von $P,Q$ nach dem in Art. 120, 121 erläuterten Verfahren aus den ersten drei Hypothesen abzuleiten. So erhält man die Näherung schneller und wird nur selten zu einer fünften Hypothese übergehen müssen.

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{de-native-198-article148}{}\pdfbookmark[2]{148.}{de-article-148}\textbf{148.}\end{center}
Sind die aus drei Beobachtungen abzuleitenden Bahnelemente noch völlig unbekannt (für diesen Fall eignet sich unser Verfahren besonders), so werden in der ersten Hypothese, wie bereits bemerkt, für $P$ und $Q$ die Näherungswerte $\dfrac{\theta''}{\theta}$ und $\theta\theta''$ genommen. Dabei sind $\theta$ und $\theta''$ vorläufig aus den unkorrigierten Zeitintervallen abzuleiten. Drückt man deren Verhältnisse zu den korrigierten Intervallen durch $\mu:1$ beziehungsweise $\mu'':1$ aus, so erhält man in der ersten Hypothese
\[
\begin{aligned}
X&=\log\mu-\log\mu''+\log\eta-\log\eta''\\
Y&=-\log\mu-\log\mu''-\log\eta-\log\eta''\\
&\quad+\mathrm{Comp.}\log\cos f+\mathrm{Comp.}\log\cos f'\\
&\quad+\mathrm{Comp.}\log\cos f''+2\log r'-\log r-\log r''.
\end{aligned}
\]
Die Logarithmen der Größen $\mu,\mu''$ fallen gegenüber den übrigen Termen nicht ins Gewicht. Die beiden positiven Größen $\log\eta$ und $\log\eta''$ heben sich in $X$ teilweise gegenseitig auf, besonders wenn die Zeitintervalle nahezu gleich sind. Daher nimmt $X$ einen kleinen, bald positiven, bald negativen Wert an. Bei $Y$ gleichen die negativen Terme $\log\eta$ und $\log\eta''$ die positiven Terme $\mathrm{Comp.}\log\cos f$, $\mathrm{Comp.}\log\cos f'$, $\mathrm{Comp.}\log\cos f''$ zwar zum Teil aus, doch weniger vollständig, da die positiven meist deutlich überwiegen. Über das Vorzeichen von $\log\dfrac{r'r'}{rr''}$ lässt sich im Allgemeinen nichts sagen.

Ist nun die heliozentrische Bewegung zwischen den Beobachtungen mäßig, so braucht man nur selten bis zur vierten Hypothese zu gehen. Meist liefert die dritte, häufig
\SourceLeaf{199}schon die zweite eine hinreichende Genauigkeit, und bisweilen kann man sich sogar mit den Zahlen aus der ersten Hypothese begnügen. Es ist stets zweckmäßig, darauf zu achten, welchen Grad an Genauigkeit die Beobachtungen besitzen. Es wäre eine undankbare Mühe, in der Rechnung eine hundert- oder tausendmal höhere Genauigkeit anzustreben, als die Beobachtungen zulassen. In solchen Dingen schärft häufige praktische Übung das Urteil besser als Regeln, und wer geübt ist, erwirbt leicht ein Gespür dafür, wann man die Rechnung beenden sollte.

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{de-native-199-article149}{}\pdfbookmark[2]{149.}{de-article-149}\textbf{149.}\end{center}
Erst in der letzten Hypothese berechnet man die Bahnelemente selbst, und zwar entweder aus $f,r',r''$ oder aus $f'',r,r'$. Dazu führt man eine der beiden Rechnungen zu Ende, die man in den vorangegangenen Hypothesen nur bis zu $\eta$ oder $\eta''$ verfolgen musste. Führt man beide Rechnungen aus, so liefert die Übereinstimmung der erhaltenen Zahlen eine weitere Kontrolle der gesamten Arbeit. Sobald $f,f',f''$ gefunden sind, leitet man die Elemente jedoch zweckmäßiger allein aus der Kombination des ersten und dritten Ortes ab, also aus $f',r,r''$ und dem Zeitintervall. Zur besseren Kontrolle der Rechnung bestimmt man schließlich den mittleren Ort in der Bahn aus den gefundenen Elementen.

So erhält man die Abmessungen des Kegelschnitts, nämlich die Exzentrizität, die große Halbachse oder den Halbparameter und die Lage des Perihels zu den heliozentrischen Orten $C,C',C''$, ferner bei einer elliptischen Bahn die mittlere Bewegung und die mittlere Anomalie für eine beliebige Epoche oder bei einer hyperbolischen oder parabolischen Bahn den Zeitpunkt des Periheldurchgangs. Es bleibt also nur noch, die Lage der heliozentrischen Orte in der Bahn zum aufsteigenden Knoten, die Lage dieses Knotens zum Äquinoktialpunkt und die Neigung der Bahn gegen die Ekliptik (oder den Äquator) zu bestimmen. All dies lässt sich durch Auflösen eines einzigen sphärischen Dreiecks erreichen. Es seien $\AscendingNode$ die Länge des aufsteigenden Knotens, $i$ die Neigung der Bahn, $g$ und $g''$ die Breitenargumente bei der ersten und dritten Beobachtung und schließlich $l-\AscendingNode=h$, $l''-\AscendingNode=h''$. Bezeichnet nun in der vierten Abbildung $\AscendingNode$ den aufsteigenden Knoten, so sind die Seiten des Dreiecks $\AscendingNode AC$ gleich $AD'-\zeta,g,h$, und die jeweils gegenüberliegenden Winkel sind $i,180^{0}-\gamma,u$.
Wir erhalten also
\SourceLeaf{200}
\[
\begin{aligned}
\sin\tfrac12i\sin\tfrac12(g+h)&=\sin\tfrac12(AD'-\zeta)\sin\tfrac12(\gamma+u)\\
\sin\tfrac12i\cos\tfrac12(g+h)&=\cos\tfrac12(AD'-\zeta)\sin\tfrac12(\gamma-u)\\
\cos\tfrac12i\sin\tfrac12(g-h)&=\sin\tfrac12(AD'-\zeta)\cos\tfrac12(\gamma+u)\\
\cos\tfrac12i\cos\tfrac12(g-h)&=\cos\tfrac12(AD'-\zeta)\cos\tfrac12(\gamma-u).
\end{aligned}
\]

Die ersten beiden Gleichungen liefern $\tfrac12(g+h)$ und $\sin\tfrac12i$, die beiden übrigen $\tfrac12(g-h)$ und $\cos\tfrac12i$. Aus $g$ ergibt sich die Lage des Perihels zum aufsteigenden Knoten, aus $h$ die Lage des Knotens auf der Ekliptik. Schließlich ergibt sich $i$, wobei Sinus und Kosinus einander bestätigen. Zum selben Ergebnis gelangen wir mit dem Dreieck $\AscendingNode A''C''$, indem wir in den vorangehenden Formeln die Zeichen $g,h,A,\zeta,\gamma,u$ durch $g'',h'',A'',\zeta'',\gamma'',u''$ ersetzen. Zur weiteren Kontrolle der gesamten Arbeit ist es sinnvoll, die Rechnung auf beide Arten auszuführen. Ergeben sich dabei geringfügige Unterschiede zwischen den Werten von $i,\AscendingNode$ und der Länge des Perihels in der Bahn, so empfiehlt es sich, die Mittelwerte zu nehmen. Diese Unterschiede werden jedoch selten $0''{,}1$ oder $0''{,}2$ erreichen, sofern alle Rechnungen sorgfältig mit sieben Dezimalstellen durchgeführt wurden.

Wird schließlich anstelle der Ekliptik der Äquator als Grundebene gewählt, so ändert sich an der Rechnung lediglich, dass anstelle der Punkte $A,A''$ die Schnittpunkte des Äquators mit den Großkreisen $AB,A''B''$ zu nehmen sind.

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{de-native-200-article150}{}\pdfbookmark[2]{150.}{de-article-150}\textbf{150.}\end{center}
Wir veranschaulichen dieses Verfahren nun an einigen ausführlich durchgerechneten Beispielen. Sie werden zugleich sehr deutlich zeigen, wie weit sein Anwendungsbereich reicht und wie leicht und rasch es stets zum gewünschten Ziel führt\footnote{Es ist ungenau gesprochen, wenn man ein Verfahren für \textit{mehr oder weniger exakt} erklärt als ein anderes. Eine Aufgabe kann nur durch ein Verfahren als gelöst gelten, mit dem sich zumindest jeder beliebige Grad an Genauigkeit erreichen lässt. Ein Verfahren ist daher einem anderen nur insofern überlegen, als sich \textit{derselbe} Grad an Genauigkeit mit dem einen schneller und mit geringerem Aufwand, mit dem anderen langsamer und mit größerem Aufwand erreichen lässt.}.

Unser \textit{erstes} Beispiel liefert der neue Planet Juno. Dazu wählen wir die folgenden in Greenwich angestellten Beobachtungen, die uns der berühmte \textsc{Maskelyne} mitgeteilt hat.
\SourceLeaf{201}
\begin{center}
\small\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.2}

\end{center}

Aus den Sonnentafeln ergibt sich für dieselben Zeiten
\begin{center}
\footnotesize\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.2}
%
\end{center}

Wir setzen die Rechnung so an, als wäre die Bahn noch völlig unbekannt. Deshalb müssen wir die Parallaxe auf die Orte der Erde übertragen, da wir die Orte Junos noch nicht von ihr befreien können. Zunächst reduzieren wir daher die beobachteten Orte selbst mit der scheinbaren Schiefe vom Äquator auf die Ekliptik und erhalten die folgenden Werte.
\begin{center}
\small\setlength{\tabcolsep}{6pt}\GaussNewcommand{\arraystretch}{1.2}
%
\end{center}

Mit dieser Rechnung verbinden wir gleich die Bestimmung der Länge und Breite des Zenits am Beobachtungsort für die drei Beobachtungen. Die Rektaszension stimmt mit der Rektaszension Junos überein (da die Beobachtungen im Meridian selbst angestellt wurden), und die Deklination ist gleich der Polhöhe $=51^{0}\,28'\,39''$.
So erhalten wir
\begin{center}
\small\setlength{\tabcolsep}{6pt}\GaussNewcommand{\arraystretch}{1.2}
%
\end{center}
\noindent\SourceLeaf{202}Nach den in Art. 72 gegebenen Regeln bestimmen wir nun die fiktiven Orte der Erde in der Ekliptikebene selbst, an denen der Himmelskörper genauso erschienen wäre wie an den wirklichen Beobachtungsorten. Setzen wir die mittlere Sonnenparallaxe $=8''{,}6$, so ergibt sich
\begin{center}
\small\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.2}
%
\end{center}
\noindent Die Zeitreduktion ist nur angegeben, um zu zeigen, dass sie überhaupt nicht merklich ist.

Anschließend sind alle Längen des Planeten wie der Erde auf das mittlere Frühlingsäquinoktium einer bestimmten Epoche zu reduzieren. Wir wählen dafür den Beginn des Jahres 1805. Nach Abzug der Nutation ist daher noch die Präzession zu addieren, die für die drei Beobachtungen jeweils $11''{,}87$, $10''{,}23$, $8''{,}86$ beträgt. Für die erste Beobachtung ist somit $-3''{,}56$ zu addieren, für die zweite $-5''{,}28$ und für die dritte $-6''{,}74$.

Schließlich sind Junos Längen und Breiten von der Aberration der Fixsterne zu befreien. Nach den bekannten Regeln sind von den Längen jeweils $19''{,}12$, $17''{,}11$, $14''{,}82$ abzuziehen und zu den Breiten $0''{,}53$, $1''{,}18$, $1''{,}75$ zu addieren. Durch diese Addition werden die Beträge kleiner, da südliche Breiten als negativ gelten.

\par\Needspace{6\baselineskip}\medskip
\hypertarget{de-native-202-article151}{}\pdfbookmark[2]{151.}{de-article-151}
\begin{center}\textbf{151.}\end{center}
Wendet man alle diese Reduktionen ordnungsgemäß an, so erhält man die folgenden tatsächlichen Daten der Aufgabe.
\begin{center}
\footnotesize\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.3}

\end{center}

\SourceLeaf{203}Die Rechnungen nach Art. 136, 137 ergeben daraus die folgenden Zahlen
\begin{center}
\footnotesize\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.3}
%
\end{center}

Weiter erhalten wir nach Art. 138
\begin{center}
%
\end{center}
\noindent Formel 13 würde $\log b=9{,}861\,3531$ liefern. Wir ziehen den obigen Wert vor, da $\sin(A'D-\delta'+\sigma)$ größer ist als $\sin(A'D''-\delta'+\sigma)$.

Weiter erhält man nach Art. 141
\begin{center}
%
\end{center}
\noindent Daraus erhält man $d=-1{,}362\,5052$, $\log e=8{,}392\,9518_n$.

Schließlich ergibt sich aus den Formeln in Art. 143
\begin{center}
%
\end{center}

\par\Needspace{6\baselineskip}\medskip
\hypertarget{de-native-204-article152}{}\pdfbookmark[2]{152.}{de-article-152}
\begin{center}\textbf{152.}\end{center}
Nachdem die vorbereitenden Rechnungen so abgeschlossen sind, gehen wir zur ersten Hypothese über. Das (unkorrigierte) Zeitintervall zwischen der zweiten und dritten Beobachtung beträgt $9{,}971\,192$ Tage, zwischen der ersten und zweiten $11{,}963\,241$ Tage. Die Logarithmen dieser Zahlen sind $0{,}998\,7471$ und $1{,}077\,8489$. Daraus folgt $\log\theta=9{,}234\,3285$, $\log\theta''=9{,}313\,4303$. Für die \textit{erste Hypothese} setzen wir daher
\[
\begin{aligned}
x&=\log P=0{,}079\,1018\\
y&=\log Q=8{,}547\,7588.
\end{aligned}
\]
Daraus ergibt sich $P=1{,}199\,7804$, $P+a=1{,}554\,1396$, $P+d=-0{,}162\,7248$.
\SourceLeaf{205}
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[18em][l]{$\log e$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $8{,}392\,9518_n$\\[.3em]
\makebox[18em][l]{$\log(P+a)$\hfill .\,.\,.\,.\,.} & $0{,}191\,4900$\\[.3em]
\makebox[18em][l]{C. $\log(P+d)$\hfill .\,.\,.} & $0{,}788\,5463_n$\\[.3em]
\hline
\makebox[18em][l]{$\log\operatorname{tang}\omega$\hfill .\,.\,.\,.\,.} & $9{,}372\,9881$\\[.3em]
\hline
\end{tabular}
\end{center}
\noindent daraus $\omega=+13^0\,16'\,51''{,}89$, $\omega+\sigma=+13^0\,40'\,5''{,}01$.
\begin{center}
\begin{tabular}{@{}ll@{}}
\makebox[18em][l]{$\log Q$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.} & $8{,}547\,7588$\\[.3em]
\makebox[18em][l]{$\log c$\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $2{,}690\,7847$\\[.3em]
\makebox[18em][l]{$\log\sin\omega$\hfill .\,.\,.\,.\,.\,.\,.} & $9{,}361\,2147$\\[.3em]
\hline
\makebox[18em][l]{$\log Qc\sin\omega$\hfill .\,.\,.} & $0{,}599\,7582$\\[.3em]
\end{tabular}
\end{center}
\noindent Nach wenigen Versuchen findet man, dass die Gleichung $Qc\sin\omega\sin z^4=\sin(z-13^0\,40'\,5''{,}01)$ durch den Wert $z=14^0\,35'\,4''{,}90$ erfüllt wird. Daraus folgt $\log\sin z=9{,}401\,0744$, $\log r'=0{,}325\,1340$. Außer dieser Lösung lässt die Gleichung drei weitere zu, nämlich
\[
\begin{aligned}
z&=32^0\quad2'\,28''\\
z&=137\quad27\quad59\\
z&=193\quad4\quad18.
\end{aligned}
\]
Die dritte ist zu verwerfen, weil $\sin z$ negativ wird, die zweite, weil $z$ größer als $\delta'$ ist. Die erste entspricht der in Art. 142 besprochenen Näherung an die Erdbahn.

Weiter erhalten wir nach Art. 143
\begin{center}

\end{center}
\noindent Daraus ergibt sich $\log p=9{,}927\,0735_n$, $\log p''=0{,}022\,6459_n$ und dann $\log q=0{,}293\,0977_n$, $\log q''=0{,}258\,0086_n$, woraus folgt
\SourceLeaf{206}
\begin{center}
%
\end{center}
\noindent Schließlich erhalten wir nach Art. 144
\[
\begin{aligned}
\tfrac12(u''+u)&=205^0\,18'\,10''{,}53\\
\tfrac12(u''-u)&=-3\quad14\quad2{,}02\\
f'&=3\quad48\quad14{,}66
\end{aligned}
\]
\begin{center}
%
\end{center}
\noindent Die Summe $2f+2f''$ unterscheidet sich hier von $2f'$ nur um $0''{,}01$.

Um nun die Zeiten wegen der Aberration zu korrigieren, berechnet man die Abstände $\rho,\rho',\rho''$ nach den Formeln in Art. 145 und multipliziert anschließend die Zeit $493^{\mathrm{s}}$ oder $0^{\mathrm{d}}{,}005\,706$ mit diesen Abständen. Die Rechnung lautet
\begin{center}
%
\end{center}
\noindent Die korrigierten Logarithmen der Größen $\theta,\theta''$ sind daher $9{,}234\,3153$ und $9{,}313\,4223$. Beginnt man nun die Bestimmung der Bahnelemente aus $f,r',r'',\theta$, so ergibt sich $\log\eta=0{,}000\,2285$, ebenso aus $f'',r,r',\theta''$ der Wert $\log\eta''=0{,}000\,3191$. Wir übergehen diese Rechnung hier, da sie im Ersten Buch, Abschnitt III, ausführlich erläutert wurde.

\SourceLeaf{207}Zuletzt erhalten wir nach Art. 146
\begin{center}
%
\end{center}
\noindent Die erste Hypothese liefert also $X=-0{,}000\,0854$, \mbox{$Y=-0{,}000\,1607$}.

\par\Needspace{6\baselineskip}\medskip
\hypertarget{de-native-207-article153}{}\pdfbookmark[2]{153.}{de-article-153}
\begin{center}\textbf{153.}\end{center}
In der \textit{zweiten Hypothese} geben wir $P$, $Q$ genau die Werte, die wir in der ersten für $P'$, $Q'$ gefunden haben. Wir setzen also
\[
\begin{aligned}
x&=\log P=0{,}079\,0164\\
y&=\log Q=8{,}5475981.
\end{aligned}
\]

Da die Rechnung hier genau wie in der ersten Hypothese durchzuführen ist, genügt es, ihre wichtigsten Ergebnisse anzugeben:
\begin{center}
\small
\setlength{\tabcolsep}{6pt}
\begin{tabular}{@{}r|r@{}}
$\omega=13^0\,15'\,38''{,}13$ & $\zeta''=210^0\,8'\,24''{,}98$\\[.5em]
$\omega+\sigma=13\;\;38\;\;51{,}25$ & $\log r=0{,}330\,7676$\\[.5em]
$\log Qc\sin\omega=0{,}598\,9389$ & $\log r''=0{,}322\,2280$\\[.5em]
$z=14^0\,33'\,19''{,}00$ & $\tfrac12(u''+u)=205^0\,22'\,15''{,}58$\\[.5em]
$\log r'=0{,}325\,9918$ & $\tfrac12(u''-u)=-3\;\;14\;\;4{,}79$\\[.7em]
$\log\dfrac{n'r'}{n}=0{,}667\,5193$ & $2f'=7\;\;34\;\;53{,}32$\\[.7em]
$\log\dfrac{n'r'}{n''}=0{,}588\,5029$ & $2f=3\;\;29\;\;0{,}18$\\[.5em]
$\zeta=203^0\,16'\,38''{,}16$ & $2f''=4\;\;5\;\;53{,}12$
\end{tabular}
\end{center}

Es würde sich kaum lohnen, die Zeitreduktionen wegen der Aberration erneut zu berechnen, denn sie unterscheiden sich um kaum $2^{\mathrm{s}}$ von denen, die wir in der ersten Hypothese ermittelt haben.

Die weiteren Rechnungen liefern $\log\eta=0{,}000\,2270$, $\log\eta''=0{,}000\,3173$, woraus sich ergibt
\SourceLeaf{208}
\[
\begin{aligned}
\log P'&=0{,}079\,0167,&\qquad X&=+0{,}000\,0003\\
\log Q'&=8{,}5476110,&\qquad Y&=+0{,}000\,0129.
\end{aligned}
\]
Daran sieht man, um wie viel genauer die zweite Hypothese als die erste ist.

\par\Needspace{6\baselineskip}\medskip
\hypertarget{de-native-208-article154}{}\pdfbookmark[2]{154.}{de-article-154}
\begin{center}\textbf{154.}\end{center}
Der Vollständigkeit halber stellen wir noch eine \textit{dritte Hypothese} auf. Dabei übernehmen wir wieder die in der zweiten Hypothese ermittelten Werte von $P',Q'$ als Werte von $P,Q$. Setzt man also
\[
\begin{aligned}
x&=\log P=0{,}079\,0167\\
y&=\log Q=8{,}547\,6110,
\end{aligned}
\]
\Needspace{14\baselineskip}
so erhält man die folgenden wichtigsten Ergebnisse der Rechnung:
\begin{center}\small\setlength{\tabcolsep}{6pt}
\begin{tabular}{@{}r|r@{}}
$\omega=13^{0}\,15'\,38''{,}39$ & $\zeta''=210^{0}\,8'\,25''{,}65$\\[.5em]
$\omega+\sigma=13\quad38\quad51{,}51$ & $\log r=0{,}330\,7640$\\[.5em]
$\log Qc\sin\omega=0{,}598\,9542$ & $\log r''=0{,}322\,2239$\\[.5em]
$z=14^{0}\,33'\,19''{,}50$ & $\tfrac12(u''+u)=205^{0}\,22'\,14''{,}57$\\[.5em]
$\log r'=0{,}325\,9878$ & $\tfrac12(u''-u)=-3\quad14\quad4{,}78$\\[.5em]
$\log\dfrac{n'r'}{n}=0{,}667\,5154$ & $2f'=7\quad34\quad53{,}73$\\[.7em]
$\log\dfrac{n'r'}{n''}=0{,}588\,4987$ & $2f=3\quad29\quad0{,}39$\\[.7em]
$\zeta=203^{0}\,16'\,38''{,}41$ & $2f''=4\quad5\quad53{,}34$
\end{tabular}
\end{center}

Alle diese Zahlen unterscheiden sich so wenig von denen der zweiten Hypothese, dass wir mit Sicherheit schließen können, dass die dritte Hypothese keiner weiteren Korrektur bedarf\footnote{Führte man die Rechnung wie in den vorangegangenen Hypothesen zu Ende, so erhielte man $X=0$, $Y=-0{,}000\,0003$. Der letztere Wert kann als verschwindend angesehen werden und geht kaum über die Unsicherheit hinaus, die der letzten Dezimalstelle stets anhaftet.}. Wir können daher zur Bestimmung der Elemente selbst aus $2f',r,r'',\theta'$ übergehen. Auf ihre Wiedergabe verzichten wir hier, da sie bereits oben in Artikel~97 als Beispiel ausführlich dargestellt wurde. Es bleibt nur noch, die Lage der Bahnebene nach Artikel~149 zu berechnen und die Epoche auf den Beginn des Jahres 1805 zu verlegen. Dieser Rechnung sind die folgenden Zahlen zugrunde zu legen:
\SourceLeaf{209}
\[
\begin{aligned}
AD'-\zeta&=9^{0}\,55'\,51''{,}41\\
\tfrac12(\gamma+u)&=202\quad18\quad13{,}855\\
\tfrac12(\gamma-u)&=-6\quad18\quad5{,}495,
\end{aligned}
\]
daraus leiten wir ab
\[
\begin{aligned}
\tfrac12(g+h)&=196^{0}\,43'\,14''{,}62\\
\tfrac12(g-h)&=-4\quad37\quad24{,}41\\
\tfrac12i&=6\quad33\quad22{,}05.
\end{aligned}
\]
Damit ergibt sich $h=201^{0}\,20'\,39''{,}03$, also $\AscendingNode=l-h=171^{0}\,7'\,48''{,}73$. Ferner ergibt sich $g=192^{0}\,5'\,50''{,}21$. Da die wahre Anomalie für die erste Beobachtung in Artikel~97 zu $=310^{0}\,55'\,29''{,}64$ gefunden wurde, ist der Abstand des Perihels vom aufsteigenden Knoten in der Bahn $=241^{0}\,10'\,20''{,}57$ und die Länge des Perihels $=52^{0}\,18'\,9''{,}30$. Schließlich beträgt die Bahnneigung $=13^{0}\,6'\,44''{,}10$. --- Will man bei derselben Rechnung lieber vom dritten Ort ausgehen, so hat man
\[
\begin{aligned}
A''D'-\zeta''&=24^{0}\,18'\,35''{,}25\\
\tfrac12(\gamma''+u'')&=196\quad24\quad54{,}98\\
\tfrac12(\gamma''-u'')&=-5\quad43\quad14{,}81.
\end{aligned}
\]
Daraus folgt
\[
\begin{aligned}
\tfrac12(g''+h'')&=211^{0}\,24'\,32''{,}44\\
\tfrac12(g''-h'')&=-11\quad43\quad48{,}49\\
\tfrac12i&=6\quad33\quad22{,}05,
\end{aligned}
\]
und daraus die Länge des aufsteigenden Knotens $=l''-h''=171^{0}\,7'\,48''{,}72$, die Länge des Perihels $=52^{0}\,18'\,9''{,}30$ und die Bahnneigung $=13^{0}\,6'\,44''{,}10$, ganz wie zuvor.

Das Zeitintervall von der letzten Beobachtung bis zum Beginn des Jahres 1805 beträgt $64{,}614\,102$ Tage. Ihm entspricht die mittlere heliozentrische Bewegung $53293''{,}65=14^{0}\,48'\,13''{,}65$. Damit ergibt sich die Epoche der mittleren Anomalie für den Beginn des Jahres 1805 am Pariser Meridian $=349^{0}\,34'\,12''{,}38$ und die Epoche der mittleren Länge $=41^{0}\,52'\,21''{,}68$.

\par\Needspace{6\baselineskip}\medskip
\hypertarget{de-native-209-article155}{}\pdfbookmark[2]{155.}{de-article-155}
\begin{center}\textbf{155.}\end{center}
Damit deutlicher hervortritt, wie genau die gefundenen Elemente sind, berechnen wir aus ihnen den mittleren Ort. Für Okt.\ $17{,}415\,011$ ergibt sich die mittlere Anomalie $=332^{0}\,28'\,54''{,}76$, daraus die wahre Anomalie $315^{0}\,1'\,23''{,}02$ und $\log r'=0{,}325\,9877$ (siehe \SourceLeaf{210}die Beispiele in den Artikeln 13, 14). Diese wahre Anomalie müsste gleich der wahren Anomalie bei der ersten Beobachtung, vermehrt um den Winkel $2f''$, oder der wahren Anomalie bei der dritten Beobachtung, vermindert um den Winkel $2f$, sein, d.\ h.\ $=315^{0}\,1'\,22''{,}98$. Der Logarithmus des Radiusvektors müsste dagegen $=0{,}325\,9878$ sein: Die Unterschiede sind zu vernachlässigen. Führt man die Rechnung für die mittlere Beobachtung bis zum geozentrischen Ort fort, so weichen die erhaltenen Zahlen von der Beobachtung nur um wenige Hundertstel einer Bogensekunde ab (Artikel 63). Solche Unterschiede gehen gewissermaßen in den unvermeidlichen Fehlern auf, die aus der begrenzten Genauigkeit der Tafeln entstehen.

Wir haben das vorhergehende Beispiel mit größter Genauigkeit durchgerechnet, um zu zeigen, wie leicht sich mit unserer Methode eine möglichst genaue Lösung gewinnen lässt. In der Praxis wird man diesem Beispiel nur selten so peinlich genau folgen müssen: Meist genügt es, durchweg \textit{sechs} Dezimalstellen zu verwenden. In unserem Beispiel hätte schon die zweite Hypothese eine ebenso große, die erste eine mehr als ausreichende Genauigkeit geliefert. Wir glauben, dass die Leser gerne die aus der dritten Hypothese ermittelten Elemente mit denen vergleichen werden, die sich bei gleicher Anwendung der zweiten oder gar der ersten Hypothese für denselben Zweck ergeben hätten. Diese drei Sätze von Elementen stellen wir in der folgenden Tabelle zusammen:
\begin{center}
\begingroup\footnotesize\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.2}
\begin{tabular}{|p{1.35in}|r|r|r|}\hline
& aus Hypothese III & aus Hypothese II & aus Hypothese I\\\hline
Epoche der mittl.\ Länge 1805 & $41^{0}\,52'\,21''{,}68$ & $41^{0}\,52'\,18''{,}40$ & $42^{0}\,12'\,37''{,}83$\\
mittlere tägl.\ Bewegung & $824''{,}7990$ & $824''{,}7978$ & $823''{,}5026$\\
Perihel & $52^{0}\,18'\,9''{,}30$ & $52^{0}\,18'\,6''{,}66$ & $52^{0}\,41'\,9''{,}81$\\
$\varphi$ & $14\quad12\quad1{,}87$ & $14\quad11\quad59{,}94$ & $14\quad24\quad27{,}49$\\
Log.\ der großen Halbachse & $0{,}422\,4389$ & $0{,}422\,4394$ & $0{,}422\,8944$\\
aufsteigender Knoten & $171^{0}\,7'\,48''{,}73$ & $171^{0}\,7'\,49''{,}15$ & $171^{0}\,5'\,48''{,}86$\\
Bahnneigung & $13\quad6\quad44{,}10$ & $13\quad6\quad45{,}12$ & $13\quad2\quad37{,}50$\\\hline
\end{tabular}\endgroup
\end{center}

Berechnet man den heliozentrischen Ort in der Bahn für die mittlere Beobachtung mit dem zweiten Satz von Elementen, so erhält man für den Logarithmus des Radiusvektors den Fehler $=0$ und für die Länge in der Bahn den Fehler $=0''{,}03$. Berechnet man diesen Ort hingegen mit dem aus der ersten Hypothese abgeleiteten Satz, so erhält man für den Logarithmus des Radiusvektors den Fehler $=0{,}000\,0002$ und für die Länge in der Bahn den Fehler $=1''{,}31$. Führt man die Rechnung bis zum geozentrischen Ort fort, so erhält man
\SourceLeaf{211}
\begin{center}
\begingroup\small\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.2}
\begin{tabular}{|l|r|r|}\hline
& aus Hypothese II & aus Hypothese I\\\hline
Geozentrische Länge & $352^{0}\,34'\,22''{,}26$ & $352^{0}\,34'\,19''{,}97$\\
Fehler & $0{,}14$ & $2{,}15$\\
geozentrische Breite & $-6\quad21\quad55{,}06$ & $-6\quad21\quad54{,}47$\\
Fehler & $0{,}01$ & $0{,}60$\\\hline
\end{tabular}\endgroup
\end{center}

\par\Needspace{6\baselineskip}\medskip
\hypertarget{de-native-211-article156}{}\pdfbookmark[2]{156.}{de-article-156}
\begin{center}\textbf{156.}\end{center}
Unser \textit{zweites} Beispiel nehmen wir von Pallas. Die folgenden in Mailand angestellten Beobachtungen entnehmen wir der gelehrten Korrespondenz des berühmten \textsc{de Zach}, Bd.\ XIV. S.\ 90.
\begin{center}
\begingroup\footnotesize\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.2}
\begin{tabular}{|l|r|l|}\hline
Mittlere Mailänder Zeit & Scheinb.\ Rektasz. & Scheinb.\ Dekl.\\\hline
1805 Nov.\ 5.\ $14^{\mathrm h}\,14^{\mathrm m}\,4^{\mathrm s}$ & $78^{0}\,20'\,37''{,}8$ & $27^{0}\,16'\,56''{,}7$ südl.\\
\hspace{2.4em}Dez.\ 6.\ $11\quad51\quad27$ & $73\quad8\quad48{,}8$ & $32\quad52\quad44{,}3$\\
1806 Jan.\ 15.\ $8\quad50\quad36$ & $67\quad14\quad11{,}1$ & $28\quad38\quad8{,}1$\\\hline
\end{tabular}\endgroup
\end{center}

\Needspace{9\baselineskip}
Hier nehmen wir anstelle der Ekliptik den Äquator als Grundebene und führen die Rechnung so aus, als wäre die Bahn noch völlig unbekannt. Zunächst entnehmen wir den Sonnentafeln für die gegebenen Zeiten Folgendes:
\begin{center}
\begingroup\footnotesize\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.2}
\begin{tabular}{|l|r|r|r|}\hline
& \raisebox{0pt}[\dimexpr\height+2pt\relax]{\shortstack{Länge der Sonne vom\\mittl.\ Äquinoktium}} & Abstand von der Erde & \shortstack{Breite der\\Sonne}\\\hline
Nov.\ 5 & $223^{0}\,14'\,7''{,}61$ & $0{,}990\,4311$ & $+0''{,}59$\\
Dez.\ 6 & $254\quad28\quad42{,}59$ & $0{,}984\,6753$ & $+0{,}12$\\
Jan.\ 15 & $295\quad5\quad47{,}62$ & $0{,}983\,8153$ & $-0{,}19$\\\hline
\end{tabular}\endgroup
\end{center}

Durch Hinzufügen der Präzessionen $+7''{,}59$, $+3''{,}36$, $-2''{,}11$ reduzieren wir die Längen der Sonne auf den Beginn des Jahres 1806. Daraus leiten wir mit der mittleren Schiefe $23^{0}\,27'\,53''{,}53$ und unter gebührender Berücksichtigung der Breiten die Rektaszensionen und Deklinationen ab. So erhalten wir
\SourceLeaf{212}
\begin{center}
\begingroup\small\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.2}
\begin{tabular}{|l|r|l|}\hline
& Rektaszension der Sonne & Deklination der Sonne\\\hline
Nov.\ 5 & $220^{0}\,46'\,44''{,}65$ & $15^{0}\,49'\,43''{,}94$ südl.\\
Dez.\ 6 & $253\quad9\quad23{,}26$ & $22\quad33\quad39{,}45$\\
Jan.\ 15 & $297\quad2\quad51{,}11$ & $21\quad8\quad12{,}98$\\\hline
\end{tabular}\endgroup
\end{center}

Diese Positionen beziehen sich auf den Erdmittelpunkt und sind daher durch Hinzufügen der Parallaxe auf den Beobachtungsort zu reduzieren, da man die Positionen des Planeten nicht von der Parallaxe befreien kann. Die bei dieser Rechnung zu verwendenden Rektaszensionen des Zenits stimmen mit den Rektaszensionen des Planeten überein (da die Beobachtungen im Meridian selbst angestellt wurden). Die Deklination ist in jedem Fall die Polhöhe $=45^{0}\,28'$. Daraus ergeben sich die folgenden Zahlen:
\begin{center}
\begingroup\footnotesize\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.2}
\begin{tabular}{|l|r|l|r|}\hline
& Rektasz.\ der Erde & Deklination der Erde & Log.\ Abst.\ von der Sonne\\\hline
Nov.\ 5 & $40^{0}\,46'\,48''{,}51$ & $15^{0}\,49'\,48''{,}59$ nördl. & $9{,}995\,8375$\\
Dez.\ 6 & $73\quad9\quad23{,}26$ & $22\quad33\quad42{,}83$ & $9{,}993\,3099$\\
Jan.\ 15 & $117\quad2\quad46{,}09$ & $21\quad8\quad17{,}29$ & $9{,}992\,9259$\\\hline
\end{tabular}\endgroup
\end{center}

Die beobachteten Orte von Pallas sind von der Nutation und der Aberration der Fixsterne zu befreien und dann durch Hinzufügen der Präzession auf den Beginn des Jahres 1806 zu reduzieren. Unter diesen Bezeichnungen sind die folgenden Korrekturen auf die beobachteten Positionen anzuwenden:
\begin{center}
\begingroup\footnotesize\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.2}
\begin{tabular}{|l|r|r||r|r||r|r|}\hline
& \multicolumn{2}{c||}{Beobachtung I} & \multicolumn{2}{c||}{Beobachtung II} & \multicolumn{2}{c|}{Beobachtung III}\\\hline
& Rektasz. & Dekl. & Rektasz. & Dekl. & Rektasz. & Dekl.\\\hline
Nutation & $-12''{,}86$ & $-3''{,}08$ & $-12''{,}21$ & $-3''{,}42$ & $-13''{,}06$ & $-3''{,}75$\\
Aberration & $-18{,}13$ & $-9{,}89$ & $-22{,}68$ & $-1{,}63$ & $-15{,}60$ & $+9{,}76$\\
Präzession & $+5{,}43$ & $+0{,}62$ & $+2{,}25$ & $+0{,}39$ & $-1{,}51$ & $-0{,}33$\\\hline
Summe & $-25{,}56$ & $-12{,}35$ & $-32{,}64$ & $-4{,}66$ & $-30{,}17$ & $+5{,}68$\\\hline
\end{tabular}\endgroup
\end{center}

So ergeben sich die folgenden Positionen von Pallas, die der Rechnung zugrunde zu legen sind:
\begin{center}
\begingroup\small\setlength{\tabcolsep}{6pt}\GaussNewcommand{\arraystretch}{1.2}
\begin{tabular}{|r|r|r|}\hline
Mittl.\ Pariser Zeit & Rektasz. & Deklination\\\hline
Nov.\ $5{,}574\,074$ & $78^{0}\,20'\,12''{,}24$ & $-27^{0}\,17'\,9''{,}05$\\
$36{,}475\,035$ & $73\quad8\quad16{,}16$ & $-32\quad52\quad48{,}96$\\
$76{,}349\,444$ & $67\quad13\quad40{,}93$ & $-28\quad38\quad2{,}42$\\\hline
\end{tabular}\endgroup
\end{center}

\par\Needspace{6\baselineskip}\medskip
\SourceLeaf{213}\hypertarget{de-native-213-article157}{}\pdfbookmark[2]{157.}{de-article-157}
\begin{center}\textbf{157.}\end{center}
Zunächst bestimmen wir nun die Lage der Großkreise, die von den heliozentrischen Orten der Erde zu den geozentrischen Orten des Planeten gezogen werden. Die Schnittpunkte dieser Kreise mit dem Äquator oder, wenn man will, ihre aufsteigenden Knoten denken wir uns mit den Zeichen $\mathfrak A,\mathfrak A',\mathfrak A''$ versehen. Die Abstände der Punkte $B,B',B''$ von diesen Schnittpunkten bezeichnen wir mit $\Delta,\Delta',\Delta''$. Bei den meisten Rechenschritten müssen wir nun $A,A',A''$ durch $\mathfrak A,\mathfrak A',\mathfrak A''$ und $\delta,\delta',\delta''$ durch $\Delta,\Delta',\Delta''$ ersetzen. Wo hingegen $A,A',A'',\delta,\delta',\delta''$ beizubehalten sind, wird der aufmerksame Leser auch ohne unseren Hinweis leicht erkennen.

Die Rechnung ergibt nun
\begin{center}
\begingroup\footnotesize\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.25}
\endgroup
\end{center}

In der Rechnung nach Artikel 138 wird für $l'$ die Rektaszension des Punktes $\mathfrak A'$ verwendet. So ergibt sich
\begin{center}%
\end{center}
\noindent woraus sich $\Delta'-\sigma=208^0\,1'\,55''{,}64$ und $\sigma=4^0\,50'\,53''{,}32$ ergeben.

\Needspace{13\baselineskip}
In den Formeln aus Artikel 140 für $a$, $b$ und $\dfrac b a$ sind $\sin\delta$, $\sin\delta'$, $\sin\delta''$ selbst beizubehalten, ebenso in den Formeln aus Artikel 142. Für diese Rechnungen haben wir
\SourceLeaf{214}
\begin{center}\begingroup\footnotesize\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.3}
%
\endgroup\end{center}
\noindent Daraus erhalten wir
\[
\begin{aligned}
\log\varkappa&=0{,}921\,1850&\log\lambda&=0{,}081\,2057_n\\
\log\varkappa''&=0{,}811\,2762&\log\lambda''&=0{,}031\,9691_n\\
\log a&=0{,}109\,9088,&a&=+1{,}287\,9790\\
\log b&=0{,}181\,0404&&\\
\log\frac b a&=0{,}071\,1314&&
\end{aligned}
\]
\noindent woraus sich $\log b=0{,}181\,0402$ ergibt. Aus diesen beiden nahezu gleichen Werten übernehmen wir den Mittelwert $\log b=0{,}181\,0403$. Schließlich ergibt sich
\[
\begin{aligned}
\log c&=1{,}045\,0295\\
d&=+0{,}448\,9906\\
\log e&=9{,}210\,2894,
\end{aligned}
\]
\noindent Damit sind die Vorrechnungen abgeschlossen.

Das Zeitintervall zwischen der zweiten und dritten Beobachtung beträgt $39{,}874\,409$ Tage, zwischen der ersten und zweiten $30{,}900\,961$ Tage. Daraus ergibt sich $\log\theta=9{,}836\,2757$, $\log\theta''=9{,}725\,5533$. Wir setzen also \textit{für die erste Hypothese}
\[
\begin{aligned}
x=\log P&=9{,}889\,2776\\
y=\log Q&=9{,}561\,8290.
\end{aligned}
\]
\noindent Als wichtigste Ergebnisse der Rechnung erhält man dann:
\[
\begin{aligned}
\omega+\sigma&=20^0\,8'\,46''{,}72\\
\log Qc\sin\omega&=0{,}028\,2028.
\end{aligned}
\]
\noindent Daraus ergibt sich der wahre Wert $z=21^0\,11'\,24''{,}30$ sowie $\log r'=0{,}350\,9379$. Die drei übrigen Werte von $z$, die der Gleichung IV in Artikel 141 genügen, sind in diesem Fall
\[
\begin{aligned}
z&=63^0\,40'\,50''\\
z&=101\quad12\quad58\\
z&=199\quad24\quad7,
\end{aligned}
\]
\noindent\SourceLeaf{215}von denen der erste als Näherung an die Erdbahn anzusehen ist. Wegen des zu großen Zeitintervalls ist seine Abweichung hier allerdings viel größer als im vorhergehenden Beispiel. --- Die weitere Rechnung liefert die folgenden Zahlen:
\begin{center}\begingroup\footnotesize\setlength{\tabcolsep}{6pt}\GaussNewcommand{\arraystretch}{1.3}
\begin{tabular}{ll}
$\zeta=195^0\,12'\,2''{,}48$ & $\zeta''=196^0\,57'\,50''{,}78$\\
$\log r=0{,}364\,7022$ & $\log r''=0{,}335\,5758$\\
$\tfrac12(u''+u)=266^0\,47'\,50''{,}47$ & $\tfrac12(u''-u)=-43^0\,39'\,5''{,}33$
\end{tabular}\endgroup\end{center}
\[
\begin{aligned}
2f'&=22^0\,32'\,40''{,}86\\
2f&=13\quad5\quad41{,}17\\
2f''&=9\quad27\quad0{,}05.
\end{aligned}
\]
\noindent Die Differenz zwischen $2f'$ und $2f+2f''$, die hier $0''{,}36$ beträgt, verteilen wir so auf $2f$ und $2f''$, dass wir $2f=13^0\,5'\,40''{,}96$, $2f''=9^0\,26'\,59''{,}90$ setzen.

Nun sind die Zeiten wegen der Aberration zu korrigieren. Dabei ist in den Formeln aus Artikel 145 $AD'-\zeta=\mathfrak AD'-\Delta+\delta-\zeta$, $A''D'-\zeta''=\mathfrak A''D'-\Delta''+\delta''-\zeta''$ zu setzen. Wir haben also
\begin{center}\begin{tabular}{ll}
$\log r$ .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & $0{,}36470$\\
$\log\sin(AD'-\zeta)$ .\,.\,. & $9{,}76462$\\
$\mathrm C.\log\sin\delta$ .\,.\,.\,.\,.\,.\,. & $0{,}07918$\\
$\log\mathrm{Konst.}$ .\,.\,.\,.\,.\,.\,.\,. & $7{,}75633$\\\hline
& $7{,}96483$\\
Zeitreduktion$=$ & $0{,}009222$
\end{tabular}\end{center}
\begin{center}\begin{tabular}{ll}
$\log r'$ .\,.\,.\,.\,.\,. & $0{,}35094$\\
$\log\sin(\delta'-z)$ & $9{,}75038$\\
$\mathrm C.\log\sin\delta'$ . & $0{,}08431$\\
& $7{,}75633$\\\hline
& $7{,}94196$\\
& $0{,}008749$
\end{tabular}\end{center}
\begin{center}\begin{tabular}{ll}
$\log r''$ .\,.\,.\,.\,.\,.\,.\,.\,.\,. & $0{,}33558$\\
$\log\sin(A''D'-\zeta'')$ & $9{,}84220$\\
$\mathrm C.\log\sin\delta''$ .\,.\,.\,.\,. & $0{,}02932$\\
& $7{,}75633$\\\hline
& $7{,}96343$\\
& $0{,}009192$
\end{tabular}\end{center}
\Needspace{8\baselineskip}
\noindent Daraus ergibt sich
\begin{center}\begin{tabular}{r|r|r}
Korrigierte Zeiten & Intervalle & Logarithmen\\
Nov.\ $5{,}564\,852$ & &\\
& $30{,}901\,434$ & $1{,}489\,9785$\\
$36{,}466\,286$ & &\\
& $39{,}873\,966$ & $1{,}60\overset{.}{0}\,6894$\\
$76{,}340\,252$ & &
\end{tabular}\end{center}
\noindent woraus sich die korrigierten Logarithmen der Größen $\theta,\theta''$ ableiten, und zwar $9{,}836\,2708$ beziehungsweise $9{,}725\,5599$. Beginnt man dann die Berechnung der Elemente aus $r',r'',2f,\theta$, so ergibt sich $\log\eta=0{,}003\,1921$, ebenso wie man aus $r,r',2f'',\theta''$ $\log\eta''=0{,}001\,7300$ erhält. Damit erhält man $\log P'=9{,}890\,7512$, $\log Q'=9{,}571\,2864$, also
\[X=+0{,}001\,4736,\qquad Y=+0{,}009\,4574.\]

Die wichtigsten Ergebnisse der \textit{zweiten Hypothese}, in der wir ansetzen
\SourceLeaf{216}
\[
\begin{aligned}
x=\log P&=9{,}890\,7512\\
y=\log Q&=9{,}571\,2864,
\end{aligned}
\]
\noindent sind folgende:
\begin{center}\begingroup\footnotesize\setlength{\tabcolsep}{6pt}\GaussNewcommand{\arraystretch}{1.3}
\begin{tabular}{r|r}
$\omega+\sigma=20^0\,8'\,0''{,}87$ & $\log r''=0{,}336\,9708$\\
$\log Qc\sin\omega=0{,}037\,3071$ & $\tfrac12(u''+u)=267^0\,6'\,10''{,}75$\\
$z=21^0\,12'\,6''{,}09$ & $\tfrac12(u''-u)=-43\quad39\quad4{,}00$\\
$\log r'=0{,}350\,7110$ & $2f'=22\quad32\quad8{,}69$\\
$\zeta=195^0\,16'\,59''{,}90$ & $2f=13\quad1\quad54{,}65$\\
$\zeta''=196\quad52\quad40{,}63$ & $2f''=9\quad30\quad14{,}38$\\
$\log r=0{,}363\,0642$ &
\end{tabular}\endgroup\end{center}
\noindent Die Differenz $0''{,}34$ zwischen $2f'$ und $2f+2f''$ ist so zu verteilen, dass $2f=13^0\,1'\,54''{,}45$, $2f''=9^0\,30'\,14''{,}24$ angesetzt werden.

Wenn es sich zu lohnen scheint, die Zeitkorrekturen hier neu zu berechnen, so erhält man für die erste Beobachtung $0{,}009\,169$, für die zweite $0{,}008\,742$, für die dritte $0{,}009\,236$ und damit die korrigierten Zeiten Nov.\ $5{,}564\,905$, Nov.\ $36{,}466\,293$, Nov.\ $76{,}340\,208$. Daraus folgt
\[
\begin{aligned}
\log\theta&=9{,}836\,2703,&\log\theta''&=9{,}725\,5594\\
\log\eta&=0{,}003\,1790,&\log\eta''&=0{,}001\,7413\\
\log P'&=9{,}890\,7268,&\log Q'&=9{,}571\,0593.
\end{aligned}
\]
\noindent Auf diese Weise ergibt sich also aus der zweiten Hypothese
\[X=-0{,}000\,0244,\qquad Y=-0{,}000\,2271.\]

Schließlich setzen wir in der \textit{dritten Hypothese}
\[
\begin{aligned}
x=\log P&=9{,}890\,7268\\
y=\log Q&=9{,}571\,0593,
\end{aligned}
\]
\noindent Die wichtigsten Ergebnisse der Rechnung lauten:
\begin{center}\begingroup\footnotesize\setlength{\tabcolsep}{6pt}\GaussNewcommand{\arraystretch}{1.3}
\begin{tabular}{r|r}
$\omega+\sigma=20^0\,8'\,1''{,}62$ & $\log r''=0{,}336\,9536$\\
$\log Qc\sin\omega=0{,}037\,0857$ & $\tfrac12(u''+u)=267^0\,5'\,53''{,}09$\\
$z=21^0\,12'\,4''{,}60$ & $\tfrac12(u''-u)=-43\quad39\quad4{,}19$\\
$\log r'=0{,}350\,7191$ & $2f'=22\quad32\quad7{,}67$\\
$\zeta=195^0\,16'\,54''{,}08$ & $2f=13\quad1\quad57{,}42$\\
$\zeta''=196\quad52\quad44{,}45$ & $2f''=9\quad30\quad10{,}55$\\
$\log r=0{,}363\,0960$ &
\end{tabular}\endgroup\end{center}
\noindent\SourceLeaf{217}Die Differenz $0''{,}30$ wird hier so verteilt, dass $2f=13^0\,1'\,57''{,}25$, $2f''=9^0\,30'\,10''{,}42$ angesetzt werden\footnote{Diese recht große und in allen Hypothesen nahezu gleiche Differenz entstand zum größten Teil dadurch, dass $\sigma$ um \underline{f}ast zwei Hundertstel einer Bogensekunde zu klein und der Logarithmus von $b$ um einige Einheiten zu groß ermittelt worden war.}.

Da sich all diese Zahlen nur sehr wenig von denen unterscheiden, die die zweite Hypothese geliefert hat, können wir nun sicher schließen, dass die dritte Hypothese keiner weiteren Korrektur bedarf und eine neue Hypothese somit überflüssig ist. Wir können daher jetzt zur Berechnung der Elemente aus $2f',\theta',r,r''$ übergehen. Da diese Rechnung aus den oben bereits ausführlich erläuterten Rechenschritten besteht, genügt es, hier für diejenigen, die sie selbst ausführen wollen, die daraus folgenden Elemente anzugeben:
\begin{center}\begingroup\footnotesize\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.3}
\begin{tabular}{ll}
\shortstack[l]{Rektaszension des aufsteigenden\\Knotens am Äquator\quad .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $158^0\,40'\,38''{,}93$\\
Neigung der Bahn gegen den Äquator\quad .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & $11\quad42\quad49{,}13$\\
\shortstack[l]{Abstand des Perihels von diesem\\aufsteigenden Knoten\quad .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $323\quad14\quad56{,}92$\\
Mittlere Anomalie für die Epoche 1806\quad .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & $335\quad4\quad13{,}05$\\
Mittlere (siderische) tägliche Bewegung\quad .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & $770''{,}2663$\\
Winkel $\varphi$\quad .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & $14^0\,9'\,3''{,}91$\\
Logarithmus der großen Halbachse\quad .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & $0{,}442\,2438$.
\end{tabular}\endgroup\end{center}

\par\Needspace{6\baselineskip}\medskip
\hypertarget{de-native-217-article158}{}\pdfbookmark[2]{158.}{de-article-158}
\begin{center}\textbf{158.}\end{center}
Die beiden vorhergehenden Beispiele gaben noch keinen Anlass, die Methode aus Artikel~120 anzuwenden: Die aufeinanderfolgenden Hypothesen konvergierten so rasch, dass man schon bei der zweiten hätte stehen bleiben können und die dritte kaum merklich vom wahren Ergebnis abwich. Diesen Vorteil haben wir tatsächlich immer und können auf eine vierte Hypothese verzichten, wenn die heliozentrische Bewegung mäßig ist und die drei Radiusvektoren nicht allzu verschieden sind, besonders wenn außerdem die Zeitintervalle wenig voneinander abweichen. Je weiter sich die Bedingungen der Aufgabe jedoch davon entfernen, desto stärker weichen die zuerst angenommenen Werte der Größen $P$, $Q$ von den wahren ab, und desto langsamer konvergieren die folgenden Werte gegen die wahren. In einem solchen Fall sind die ersten drei Hypothesen so durchzurechnen, wie es die beiden vorhergehenden Beispiele zeigen (mit dem einzigen Unterschied, dass man in der dritten Hypothese wie in der ersten und zweiten die
\SourceLeaf{218}
Größen $\eta$, $\eta''$, $P'$, $Q'$, $X$, $Y$ anstelle der Elemente selbst berechnen muss). Dann werden die zuletzt erhaltenen Werte von $P'$, $Q'$ nicht mehr als neue Werte der Größen $P$, $Q$ in der vierten Hypothese angesetzt. Diese neuen Werte ermittelt man vielmehr nach der Methode aus Artikel~120 durch Kombination der ersten drei Hypothesen. Nur sehr selten wird es dann nötig sein, nach den Anweisungen in Artikel~121 zu einer fünften Hypothese überzugehen. --- Wir veranschaulichen nun auch diese Rechnungen an einem Beispiel, das zugleich zeigen wird, wie weit unsere Methode anwendbar ist.

\par\Needspace{6\baselineskip}\medskip
\hypertarget{de-native-218-article159}{}\pdfbookmark[2]{159.}{de-article-159}
\begin{center}\textbf{159.}\end{center}
Für das \emph{dritte} Beispiel wählen wir die folgenden Beobachtungen der Ceres. Die
erste stellte der namhafte \textsc{Olbers} in Bremen an, die zweite der namhafte \textsc{Harding} in Göttingen und die dritte der namhafte \textsc{Bessel} in Lilienthal:
\begin{center}\begingroup\footnotesize\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.3}
\begin{tabular}{|c|c|c|}
\hline
\shortstack{Mittlere Ortszeit\\der Beobachtung} & Rektasz. & Nördl. Dekl. \\
\hline
1805 Sept. 5. $13^{\mathrm h}$ $8^{\mathrm m}$ $54^{\mathrm s}$ & $95^0\,59'\,25''$ & $22^0\,21'\,25''$ \\
1806 Jan. 17. $10$ $58$ $51$ & $101\quad18\quad40{,}6$ & $30\quad21\quad22{,}3$ \\
1806 Mai 23. $10$ $23$ $53$ & $121\quad56\quad7$ & $28\quad2\quad45$ \\
\hline
\end{tabular}
\endgroup\end{center}

Die beiden vorangegangenen Beispiele haben bereits ausführlich gezeigt, wie sich
Parallaxe und Aberration berücksichtigen lassen, wenn die Abstände von der Erde
als völlig unbekannt gelten. In diesem dritten Beispiel ersparen wir uns daher den
Mehraufwand und entnehmen der gelehrten Korrespondenz des namhaften
de \textsc{Zach} (Bd. XI S. 284) Näherungswerte für die Abstände, um die Beobachtungen von den Auswirkungen der Parallaxe und Aberration zu befreien. Diese Abstände
und die daraus abgeleiteten Reduktionen gibt die folgende Tabelle an:
\begin{center}\begingroup\footnotesize\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.3}
\begin{tabular}{l|c|c|c}
Abstand der Ceres von der Erde & $2{,}899$ & $1{,}638$ & $2{,}964$ \\
\shortstack[l]{Laufzeit des Lichts\\bis zur Erde} & $23^{\mathrm m}49^{\mathrm s}$ & $13^{\mathrm m}28^{\mathrm s}$ & $24^{\mathrm m}21^{\mathrm s}$ \\
reduzierter Beobachtungszeitpunkt & $12^{\mathrm h}45^{\mathrm m}5^{\mathrm s}$ & $10^{\mathrm h}45^{\mathrm m}23^{\mathrm s}$ & $9^{\mathrm h}59^{\mathrm m}32^{\mathrm s}$ \\
Sternzeit in Grad & $355^0\,55'$ & $97^0\,59'$ & $210^0\,41'$ \\
Parallaxe in Rektaszension & $+1''{,}90$ & $+0''{,}22$ & $-1''{,}97$ \\
Parallaxe in Deklination & $-2{,}08$ & $-1{,}90$ & $-2{,}04$ \\
\end{tabular}
\endgroup\end{center}

\SourceLeaf{219}Nach der Korrektur für Parallaxe und Aberration und der Reduktion der Zeiten
auf den Pariser Meridian lauten die Daten der Aufgabe somit:
\begin{center}\begingroup\footnotesize\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.3}
\begin{tabular}{|c|c|c|}
\hline
 & Rektasz. & Deklination \\
\hline
1805 Sept. 5. $12^{\mathrm h}$ $19^{\mathrm m}$ $14^{\mathrm s}$ & $95^0\,59'\,23''{,}10$ & $22^0\,21'\,27''{,}08$ \\
1806 Jan. 17. $10$ $15$ $2$ & $101\quad18\quad40{,}38$ & $30\quad21\quad24{,}20$ \\
1806 Mai 23. $9$ $33$ $18$ & $121\quad56\quad8{,}97$ & $28\quad2\quad47{,}04$ \\
\hline
\end{tabular}
\endgroup\end{center}

Aus diesen Rektaszensionen und Deklinationen wurden die Längen und Breiten
mit den Werten $23^0\,27'\,55''{,}90$, $23^0\,27'\,54''{,}59$,
$23^0\,27'\,53''{,}27$ für die Schiefe der Ekliptik abgeleitet. Anschließend wurden die Längen um die Nutation korrigiert, die jeweils
$+17''{,}31$, $+17''{,}88$, $+18''{,}00$ betrug, und auf den Jahresanfang 1806 reduziert, wobei die Präzession $+15''{,}98$, $-2''{,}39$, $-19''{,}68$ berücksichtigt wurde. Schließlich entnahmen wir
den Tafeln die Orte der Sonne für die reduzierten Zeiten. Bei den Längen blieb
die Nutation unberücksichtigt, während die Präzession ebenso wie bei den Längen der Ceres hinzugerechnet wurde. Die Breite der Sonne
wurde ganz vernachlässigt. So ergaben sich die folgenden Zahlen für die Rechnung:
\begin{center}\begingroup\footnotesize\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.3}
\begin{tabular}{l|c|c|c}
Zeit 1805 Sept. & $5{,}51336$ & $139{,}42711$ & $265{,}39813$ \\
$a$, $a'$, $a''$ & $95^0\,32'\,18''{,}56$ & $99^0\,49'\,5''{,}87$ & $118^0\,5'\,28''{,}85$ \\
$\beta$, $\beta'$, $\beta''$ & $-0\quad59\quad34{,}06$ & $+7\quad16\quad36{,}80$ & $+7\quad38\quad49{,}39$ \\
$l$, $l'$, $l''$ & $342\quad54\quad56{,}00$ & $117\quad12\quad43{,}25$ & $241\quad58\quad50{,}71$ \\
$\log R$, $\log R'$, $\log R''$ & $0{,}003\,1514$ & $9{,}992\,9861$ & $0{,}005\,6974$ \\
\end{tabular}
\endgroup\end{center}

Die in Art. 136---143 erläuterten vorbereitenden Rechnungen ergeben nun Folgendes:
\begin{center}\begingroup\footnotesize\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.3}
\begin{tabular}{l|c|c|c}
$\gamma$, $\gamma'$, $\gamma''$ & $358^0\,55'\,28''{,}09$ & $156^0\,52'\,11''{,}49$ & $170^0\,48'\,44''{,}79$ \\
$\delta$, $\delta'$, $\delta''$ & $112\quad37\quad9{,}66$ & $18\quad48\quad39{,}81$ & $123\quad32\quad52{,}13$ \\
$A'D$, $AD'$, $AD''$ & $15\quad32\quad41{,}40$ & $252\quad42\quad19{,}14$ & $136\quad2\quad22{,}38$ \\
$A''D$, $A''D'$, $A'D''$ & $138\quad45\quad4{,}60$ & $6\quad26\quad41{,}10$ & $358\quad5\quad57{,}00$ \\
$\varepsilon$, $\varepsilon'$, $\varepsilon''$ & $29\quad18\quad8{,}21$ & $170\quad32\quad59{,}08$ & $156\quad6\quad25{,}25$ \\
\end{tabular}
\endgroup\end{center}
\SourceLeaf{220}
\begin{center}\begingroup\footnotesize\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.3}
\begin{tabular}{ll}
$\sigma=8^0\,52'\,4''{,}05$ & \\
$\log a=0{,}184\,0193_n$, & $a=-1{,}527\,6340$\\
$\log b=0{,}004\,0987$ & \\
$\log\varkappa=0{,}161\,1012$ & \\
$\log\lambda=9{,}916\,4090_n$ &
\end{tabular}
\par\smallskip
\begin{tabular}{r@{\;=\;}l}
$\log c$ & $2{,}006\,6735$\\
$d$ & $117{,}50873$\\
$\log e$ & $0{,}856\,8244$\\
$\log\varkappa''$ & $9{,}977\,0819_n$\\
$\log\lambda''$ & $9{,}732\,0127_n$.
\end{tabular}
\endgroup\end{center}

Der zeitliche Abstand zwischen der ersten und der zweiten Beobachtung beträgt
$133{,}91375$ Tage, zwischen der zweiten und der dritten $125{,}97102$ Tage. Daraus ergibt sich $\log\theta = 0{,}335\,8520$,
$\log\theta'' = 0{,}362\,4066$, $\log\dfrac{\theta''}{\theta} = 0{,}026\,5546$, $\log\theta\theta'' = 0{,}698\,2586$. Die wichtigsten Größen der ersten drei nacheinander
aufgestellten Hypothesen geben wir in der folgenden Übersicht an:
\begin{center}\begingroup\footnotesize\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.3}
\begin{tabular}{l|c|c|c}
 & I & II & III \\
\hline
$\log P = x$ & $0{,}026\,5546$ & $0{,}025\,6968$ & $0{,}025\,6275$ \\
$\log Q = y$ & $0{,}698\,2586$ & $0{,}739\,0190$ & $0{,}748\,1055$ \\
$\omega + \sigma$ & $7^0\,15'\,13''{,}523$ & $7^0\,14'\,47''{,}199$ & $7^0\,14'\,45''{,}071$ \\
$\log Qc\sin\omega$ & $1{,}154\,6650_n$ & $1{,}197\,3880_n$ & $1{,}206\,6327_n$ \\
$z$ & $7^0\,3'\,59''{,}018$ & $7^0\,2'\,32''{,}938$ & $7^0\,2'\,16''{,}900$ \\
$\log r'$ & $0{,}411\,4726$ & $0{,}412\,9371$ & $0{,}413\,2107$ \\
$\zeta$ & $160^0\,10'\,46''{,}74$ & $160^0\,20'\,7''{,}82$ & $160^0\,22'\,9''{,}42$ \\
$\zeta''$ & $262\quad6\quad1{,}03$ & $262\quad12\quad18{,}26$ & $262\quad14\quad19{,}49$ \\
$\log r$ & $0{,}432\,3934$ & $0{,}429\,1773$ & $0{,}428\,4841$ \\
$\log r''$ & $0{,}409\,4712$ & $0{,}407\,1975$ & $0{,}406\,4697$ \\
$\tfrac12(u''+u)$ & $262^0\,55'\,23''{,}22$ & $262^0\,57'\,6''{,}83$ & $262^0\,57'\,31''{,}17$ \\
$\tfrac12(u''-u)$ & $273\quad28\quad50{,}95$ & $273\quad29\quad15{,}06$ & $273\quad29\quad19{,}56$ \\
$2f'$ & $62\quad34\quad28{,}40$ & $62\quad49\quad56{,}50$ & $62\quad53\quad57{,}06$ \\
$2f$ & $31\quad8\quad30{,}03$ & $31\quad15\quad59{,}09$ & $31\quad18\quad13{,}83$ \\
$2f''$ & $31\quad25\quad58{,}45$ & $31\quad33\quad57{,}32$ & $31\quad35\quad43{,}32$ \\
$\log \eta$ & $0{,}020\,2496$ & $0{,}020\,3158$ & $0{,}020\,3494$ \\
$\log \eta''$ & $0{,}021\,1074$ & $0{,}021\,2429$ & $0{,}021\,2751$ \\
$\log P'$ & $0{,}025\,6968$ & $0{,}025\,6275$ & $0{,}025\,6289$ \\
$\log Q'$ & $0{,}739\,0190$ & $0{,}748\,1055$ & $0{,}750\,2337$ \\
$X$ & $-0{,}000\,8578$ & $-0{,}000\,0693$ & $+0{,}000\,0014$ \\
$Y$ & $+0{,}040\,7604$ & $+0{,}009\,0865$ & $+0{,}002\,1282$ \\
\end{tabular}
\endgroup\end{center}
\SourceLeaf{221}

Wir bezeichnen nun die drei Werte von $X$ mit $A$, $A'$, $A''$ und die drei Werte von $Y$
mit $B$, $B'$, $B''$. Die Quotienten, die sich bei der Division von $A'B''-A''B'$, $A''B-AB''$,
$AB'-A'B$ durch ihre Summe ergeben, bezeichnen wir mit $k$, $k'$, $k''$ in dieser Reihenfolge, sodass $k+k'+k''=1$ gilt. Schließlich bezeichnen wir die Werte von $\log P'$ und $\log Q'$ in der dritten
Hypothese mit $M$ und $N$ (dies wären die neuen Werte von $x$, $y$, wenn man die vierte
Hypothese aus der dritten ebenso ableiten wollte wie die dritte aus
der zweiten). Aus den Formeln in Art. 120 ergibt sich leicht, dass der korrigierte Wert von $x$
$=M-k(A'+A'')-k'A''$ beträgt und dass für den anderen korrigierten Wert $y = N-k(B'+B'')-k'B''$ gilt.
Die Rechnung ergibt für den ersten Wert $=0{,}025\,6331$, für den zweiten $=0{,}750\,9143$. Auf diese korrigierten Werte gründen wir nun die \emph{vierte Hypothese}, deren wichtigste Größen die folgenden sind:
\begin{center}\begingroup\footnotesize\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.3}
\begin{tabular}{r|r}
$\omega + \sigma=7^0\,14'\,45''{,}247$ & $\log r''=0{,}406\,2033$\\
$\log Qc\sin\omega=1{,}209\,4284_n$ & $\tfrac12(u''+u)=262^0\,57'\,38''{,}78$\\
$z=7^0\,2'\,12''{,}736$ & $\tfrac12(u''-u)=273\quad29\quad20{,}73$\\
$\log r'=0{,}413\,2817$ & $2f'=62\quad55\quad16{,}64$\\
$\zeta=160^0\,22'\,45''{,}38$ & $2f=31\quad19\quad1{,}49$\\
$\zeta''=262\quad15\quad3{,}90$ & $2f''=31\quad36\quad15{,}20$\\
$\log r=0{,}428\,2792$ & \\
\end{tabular}
\endgroup\end{center}

Zwischen $2f'$ und $2f+2f''$ ergibt sich ein Unterschied von $0''{,}05$, den wir so verteilen, dass
wir $2f=31^0\,19'\,1''{,}47$, $2f''=31^0\,36'\,15''{,}17$ setzen. Bestimmt man nun die Elemente selbst aus den beiden
äußersten Orten, so ergeben sich die folgenden Zahlen:
\begin{center}\begingroup\footnotesize\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.3}
\begin{tabular}{ll}
Wahre Anomalie am ersten Ort\quad .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & $289^0\,7'\,39''{,}75$\\
Wahre Anomalie am dritten Ort\quad .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & $352\quad2\quad56{,}39$\\
Mittlere Anomalie am ersten Ort\quad .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & $297\quad41\quad35{,}65$\\
Mittlere Anomalie am dritten Ort\quad .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & $353\quad15\quad22{,}49$\\
Mittlere tägliche siderische Bewegung\quad .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & $769''{,}6750$\\
Mittlere Anomalie zum Jahresanfang 1806\quad .\,.\,.\,.\,.\,.\,.\,.\,.\,. & $322^0\,35'\,52''{,}51$\\
Winkel $\varphi$\quad .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & $4\quad37\quad57{,}78$\\
Logarithmus der großen Halbachse\quad .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & $0{,}442\,4661$.
\end{tabular}
\endgroup\end{center}

Berechnet man mit diesen Elementen den heliozentrischen Ort zum Zeitpunkt der mittleren Beobachtung, so erhält man die mittlere Anomalie $326^0\,19'\,25''{,}72$, den Logarithmus des
Radiusvektors $0{,}413\,2825$ und die wahre Anomalie $320^0\,43'\,54''{,}87$. Letztere müsste sich von der \SourceLeaf{222} wahren Anomalie am ersten Ort um $2f''$ oder von der wahren Anomalie
am dritten Ort um $2f$ unterscheiden und somit $=320^{0}\,43'\,54''{,}92$ betragen. Ebenso müsste
der Logarithmus des Radiusvektors $=0{,}413\,2817$ betragen. Der Unterschied von $0''{,}05$ in der wahren Anomalie
und der von acht Einheiten in diesem Logarithmus sind als unerheblich anzusehen.

Führte man die vierte Hypothese ebenso zu Ende wie die drei vorangegangenen,
so ergäbe sich $X=0$, $Y=-0{,}000\,0168$. Daraus ließen sich die folgenden korrigierten Werte für $x$, $y$
ableiten
\[
\begin{aligned}x &= \log P = 0{,}025\,6331 \\ &\quad\text{(wie in der vierten Hypothese)}
\\
y &= \log Q = 0{,}750\,8973.
\end{aligned}
\]
\noindent Gründete man auf diese Werte eine fünfte Hypothese, so erreichte die Lösung die höchste
Genauigkeit, die die Tafeln zulassen. Die daraus gewonnenen Elemente würden sich aber
kaum merklich von denen der vierten Hypothese unterscheiden.

\Needspace{19\baselineskip}
Um die vollständigen Elemente zu erhalten, braucht man nur noch die Lage der Bahnebene zu
berechnen. Nach den Regeln in Art. 149 ergibt sich
\begin{center}\begingroup\footnotesize\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.3}
\begin{tabular}{ll}\multicolumn{2}{c}{aus dem ersten Ort}\\
$g$\quad .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & $354^0\,9'\,44''{,}22$\\
$h$\quad .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & $261\quad56\quad6{,}94$\\
$i$\quad .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & $10\quad37\quad33{,}02$\\
$\AscendingNode$\quad .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & $80\quad58\quad49{,}06$\\
Abstand des Perihels vom aufsteigenden Knoten & $65\quad2\quad4{,}47$\\
Länge des Perihels\quad .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & $146\quad0\quad53{,}53$\\
\noalign{\smallskip}\multicolumn{2}{c}{aus dem dritten Ort}\\
$g''$\quad .\,.\,.\,.\,. & $57^0\,5'\,0''{,}91$\\
$h''$\quad .\,.\,.\,.\,. & $161\quad0\quad1{,}61$\\
.\,.\,.\,.\,.\,.\,. & $10\quad37\quad33{,}00$\\
.\,.\,.\,.\,.\,.\,. & $80\quad58\quad49{,}10$\\
.\,.\,.\,.\,.\,.\,. & $65\quad2\quad4{,}52$\\
.\,.\,.\,.\,.\,.\,. & $146\quad0\quad53{,}62$.
\end{tabular}
\endgroup\end{center}
\noindent Als Mittelwerte setzen wir daher $i=10^{0}\,37'\,33''{,}01$, $\AscendingNode=80^{0}\,58'\,49''{,}08$,
Länge des Perihels $=146^{0}\,0'\,53''{,}57$. Schließlich beträgt die mittlere Länge zum Jahresanfang
1806 $=108^{0}\,36'\,46''{,}08$.

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{de-native-222-article160}{}\pdfbookmark[2]{160.}{de-article-160}\textbf{160.}\end{center}
Bei der Darstellung des Verfahrens, dem die vorangegangenen Untersuchungen gewidmet waren, sind wir auf einige Sonderfälle gestoßen, in denen es sich zumindest in der von uns dargestellten Form nicht anwenden lässt. Diese Schwierigkeit tritt, wie wir gesehen haben, in den folgenden Fällen auf:

\SourceLeaf{223}\noindent\emph{erstens}, wenn einer der drei geozentrischen Orte entweder mit dem entsprechenden heliozentrischen Ort der Erde oder mit dem Gegenpunkt zusammenfällt (der letztere Fall kann offenbar nur eintreten, wenn der Himmelskörper zwischen Sonne und Erde hindurchgegangen ist),

\noindent\emph{zweitens}, wenn der erste geozentrische Ort des Himmelskörpers mit dem dritten zusammenfällt,

\noindent\emph{drittens}, wenn alle drei geozentrischen Orte zusammen mit dem zweiten heliozentrischen Ort der Erde auf demselben Großkreis liegen.

Im ersten Fall bleibt die Lage eines der Großkreise $AB$, $A'B'$, $A''B''$ unbestimmt, im zweiten und dritten Fall die Lage des Punktes $B^*$. Die oben dargestellten Verfahren, mit denen wir bei als bekannt vorausgesetzten Größen $P$, $Q$ aus den geozentrischen Orten die heliozentrischen zu bestimmen gelehrt haben, versagen daher in diesen Fällen. Dabei ist jedoch ein wesentlicher Unterschied zu beachten. Im ersten Fall ist diese Schwierigkeit allein dem Verfahren zuzuschreiben, im zweiten und dritten Fall liegt sie in der Natur der Aufgabe selbst. Im ersten Fall kann die Bestimmung also durchaus gelingen, wenn man das Verfahren geeignet abwandelt. Im zweiten und dritten Fall ist sie gänzlich unmöglich, und die heliozentrischen Orte bleiben unbestimmt. Es lohnt sich, diese Zusammenhänge kurz zu erläutern. Eine erschöpfende Behandlung wäre umso weniger zweckmäßig, als in all diesen Sonderfällen eine genaue Bestimmung der Bahn unmöglich ist, da sie schon durch die geringsten Beobachtungsfehler außerordentlich stark beeinflusst würde. Dieselbe Schwierigkeit tritt auch dann noch auf, wenn die Beobachtungen einem dieser Fälle zwar nicht genau entsprechen, ihm aber nahekommen. Darauf ist bei der Auswahl der Beobachtungen zu achten. Insbesondere darf kein Ort verwendet werden, an dem sich der Himmelskörper zugleich in der Nähe eines Knotens und in der Nähe der Opposition oder Konjunktion befindet. Ebenso sind Beobachtungen zu vermeiden, bei denen der Himmelskörper in der letzten Beobachtung fast zum selben geozentrischen Ort zurückgekehrt ist, den er bei der ersten einnahm, und schließlich solche, bei denen der vom mittleren heliozentrischen Ort der Erde zum mittleren geozentrischen Ort des Himmelskörpers gezogene Großkreis mit der Richtung der geozentrischen Bewegung einen sehr spitzen Winkel bildet und den ersten und dritten Ort gleichsam streift.

\par\Needspace{6\baselineskip}\medskip
\SourceLeaf{224}\begin{center}\hypertarget{de-native-224-article161}{}\pdfbookmark[2]{161.}{de-article-161}\textbf{161.}\end{center}
Den \emph{ersten Fall} unterteilen wir in drei Unterfälle.

I. Fällt der Punkt $B$ mit $A$ oder mit dem Gegenpunkt zusammen, so gilt $\delta=0$ oder $=180^0$. Die Größen $\gamma$, $\varepsilon'$, $\varepsilon''$ und die Punkte $D'$, $D''$ bleiben unbestimmt, während $\gamma'$, $\gamma''$, $\varepsilon$ und die Punkte $D$, $B^*$ bestimmt sind. Der Punkt $C$ fällt notwendig mit $A$ zusammen. Durch Überlegungen, die denen in Artikel 140 entsprechen, erhält man leicht die folgende Gleichung.
\[
0=n'\frac{\sin(z-\sigma)}{\sin z}\cdot\frac{R'\sin\delta'}{R''\sin\delta''}
\cdot\frac{\sin(A''D-\delta'')}{\sin(A'D-\delta'+\sigma)}-n''.
\]
Alles in den Artikeln 141, 142 Dargestellte lässt sich somit auf diesen Fall übertragen, sofern man $a=0$ setzt und $b$ unmittelbar aus Gleichung 12 in Artikel 140 bestimmt. Die Größen $z$, $r'$, $\dfrac{n'r'}{n}\mathpunct{\raisebox{.45ex}{,}}$
$\dfrac{n'r'}{n''}$ werden ebenso wie oben berechnet. Sobald $z$ und damit die Lage des Punktes $C'$ bekannt sind, lassen sich die Lage des Großkreises $CC'$, sein Schnittpunkt mit dem Großkreis $A''B''$, also der Punkt $C''$, und damit die Bögen $CC'$, $CC''$, $C'C''$ beziehungsweise $2f''$, $2f'$, $2f$ angeben. Daraus ergibt sich schließlich
\[
r=\frac{n'r'}{n}\cdot\frac{\sin2f}{\sin2f'}\mathpunct{\raisebox{.45ex}{,}}\qquad
r''=\frac{n'r'}{n''}\cdot\frac{\sin2f''}{\sin2f'}\mathpunct{\cdot}
\]

II. Fällt der Punkt $B''$ mit $A''$ oder mit dem Gegenpunkt zusammen, so lässt sich alles eben Dargestellte übertragen, sofern man alles, was sich auf den ersten Ort bezieht, mit dem vertauscht, was sich auf den dritten bezieht.

III. Etwas anders ist der Fall zu behandeln, in dem $B'$ entweder mit $A'$ oder mit dem Gegenpunkt zusammenfällt. Hier fällt der Punkt $C'$ mit $A'$ zusammen. Die Größen $\gamma'$, $\varepsilon$, $\varepsilon''$ und die Punkte $D$, $D''$, $B^*$ bleiben unbestimmt. Der Schnittpunkt des Großkreises $BB''$ mit der Ekliptik\footnote{Allgemeiner mit dem Großkreis $AA''$. Der Kürze halber betrachten wir hier nur den Fall, in dem die Ekliptik als Grundebene gewählt wird.} lässt sich jedoch angeben. Seine Länge sei $=l'+\pi$. Mit ähnlichen Überlegungen wie in Artikel 140 erhält man die Gleichung
\[
0=n\frac{R\sin\delta\sin(A''D'-\delta'')}{R''\sin\delta''\sin(AD'-\delta)}
+n'r'\frac{\sin\pi}{R''\sin(l''-l'-\pi)}+n''.
\]
Den Koeffizienten von $n$, der mit $a$ in Artikel 140 übereinstimmt, bezeichnen wir mit demselben \SourceLeaf{225}Zeichen $a$ und den Koeffizienten von $n'r'$ mit $\beta$. Dabei lässt sich $a$ selbst hier auch nach der Formel
\[
a=-\frac{R\sin(l'+\pi-l)}{R''\sin(l''-l'-\pi)}
\]
bestimmen. Somit gilt $0=an+\beta n'r'+n''$. Verbindet man diese Gleichung mit
\[
P=\frac{n''}{n}\mathpunct{\raisebox{.45ex}{,}}\qquad
Q=2\left(\frac{n+n''}{n'}-1\right)r'^3,
\]
so ergibt sich
\[
\frac{\beta(P+1)}{P+a}r'^4+r'^3+\tfrac12Q=0,
\]
woraus sich der Abstand $r'$ bestimmen lässt, außer wenn $\beta=0$ gilt. In diesem Fall ergäbe sich daraus lediglich $P=-a$. Auch wenn der Fall $\beta=0$ (der uns zum dritten, im nächsten Artikel zu behandelnden Fall führen würde) ausbleibt, ist $\beta$ stets eine sehr kleine Größe. Daher kann $P$ nur wenig von $-a$ abweichen. Offenbar wird damit die Bestimmung des Koeffizienten $\dfrac{\beta(P+1)}{P+a}$ sehr unsicher, sodass sich $r'$ nicht mit Genauigkeit bestimmen lässt.

Ferner erhält man $\dfrac{n'r'}{n}=-\dfrac{P+a}{\beta}\mathpunct{\raisebox{.45ex}{,}}$
$\dfrac{n'r'}{n''}=-\dfrac{P+a}{\beta P}\mathpunct{:}$ dann lassen sich ähnlich wie in Artikel 143 leicht die Gleichungen
\[
\begin{aligned}
r\sin\zeta&=\frac{n'r'}{n}\cdot\frac{\sin\gamma''}{\sin\varepsilon'}\sin(l''-l')\\[.5em]
r''\sin\zeta''&=-\frac{n'r'}{n''}\cdot\frac{\sin\gamma}{\sin\varepsilon'}\sin(l'-l)\\[.5em]
r\sin(\zeta-AD')&=r''P\frac{\sin\gamma''}{\sin\gamma}\sin(\zeta''-A''D'),
\end{aligned}
\]
herleiten. Verbindet man sie mit den Gleichungen VIII und IX aus Artikel 143, so lassen sich die Größen $r$, $\zeta$, $r''$, $\zeta''$ bestimmen. Die übrigen Rechenschritte entsprechen den oben beschriebenen.

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{de-native-225-article162}{}\pdfbookmark[2]{162.}{de-article-162}\textbf{162.}\end{center}
Im \emph{zweiten} Fall, in dem $B''$ mit $B$ zusammenfällt, fällt auch $D'$ mit diesen Punkten oder mit dem Gegenpunkt zusammen. Für $AD'-\delta$ und $A''D'-\delta''$ gilt also entweder $=0$ oder $=180^0$. Aus den Gleichungen in Artikel 143 folgt daher
\SourceLeaf{226}\[
\frac{n'r'}{n}=\pm\frac{\sin\varepsilon'}{\sin\varepsilon}\cdot
\frac{R\sin\delta}{\sin(z+A'D-\delta')}
\]
\[
\frac{n'r'}{n''}=\pm\frac{\sin\varepsilon'}{\sin\varepsilon''}\cdot
\frac{R''\sin\delta''}{\sin(z+A'D''-\delta')}
\]
\[
\begin{aligned}
&R\sin\delta\sin\varepsilon''\sin(z+A'D''-\delta')\notag\\
&\qquad=PR''\sin\delta''\sin\varepsilon\sin(z+A'D-\delta').
\end{aligned}
\]
Daraus ist ersichtlich, dass sich $z$ unabhängig von $Q$ allein aus $P$ bestimmen lässt (es sei denn, es gilt $A'D''=A'D$ oder $=A'D\pm180^0$, womit wir zum dritten Fall kämen). Sobald $z$ gefunden ist, ist auch $r'$ bekannt. Mithilfe der Werte der Größen $\dfrac{n'r'}{n}\mathpunct{\raisebox{.45ex}{,}}$
$\dfrac{n'r'}{n''}$ erhält man dann auch $\dfrac{n}{n'}$ und $\dfrac{n''}{n'}\mathpunct{\raisebox{.45ex}{;}}$ daraus schließlich auch $Q=2\left(\dfrac{n}{n'}+\dfrac{n''}{n'}-1\right)r'^3$. Offenbar lassen sich $P$ und $Q$ also nicht als voneinander unabhängige Angaben betrachten. Sie liefern entweder nur eine einzige Angabe oder widersprüchliche Angaben. Die Lage der Punkte $C$, $C''$ bleibt in diesem Fall beliebig, sofern man sie auf demselben Großkreis wie $C'$ wählt.

Im \emph{dritten} Fall, in dem $A'$, $B$, $B'$, $B''$ auf demselben Großkreis liegen, fallen $D$ und $D''$ jeweils mit den Punkten $B''$, $B$ oder mit deren Gegenpunkten zusammen. Durch Verbindung der Gleichungen VII, VIII, IX aus Artikel 143 folgt hieraus
\[
P=\frac{R\sin\delta\sin\varepsilon''}{R''\sin\delta''\sin\varepsilon}
=\frac{R\sin(l'-l)}{R''\sin(l''-l')}\mathpunct{\cdot}
\]
In diesem Fall ergibt sich der Wert von $P$ also schon aus den Angaben der Aufgabe selbst, sodass die Lage der Punkte $C$, $C'$, $C''$ unbestimmt bleibt.

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{de-native-226-article163}{}\pdfbookmark[2]{163.}{de-article-163}\textbf{163.}\end{center}
Das seit Artikel 136 dargestellte Verfahren ist vor allem für die erste Bestimmung einer bisher völlig unbekannten Bahn geeignet. Es lässt sich aber mit gleichem Erfolg anwenden, wenn eine bereits annähernd bekannte Bahn anhand von drei beliebig weit auseinanderliegenden Beobachtungen korrigiert werden soll. In diesem Fall empfehlen sich einige Änderungen. Umfassen die Beobachtungen eine sehr große heliozentrische Bewegung, so lassen sich $\dfrac{\theta''}{\theta}$ und $\theta\theta''$ nicht mehr als Näherungswerte der Größen $P$, $Q$ betrachten. Aus den annähernd bekannten Elementen lassen sich vielmehr weit genauere Werte gewinnen. Mit diesen Elementen kann man die heliozentrischen Orte auf der Bahn für die drei Beobachtungszeiten leicht berechnen. Bezeichnet man die wahren Anomalien mit $v$, $v'$, $v''$, die Radiusvektoren mit $r$, $r'$, $r''$ und den Halbparameter mit \SourceLeaf{227}$p$, so erhält man die folgenden Näherungswerte.
\[
\begin{aligned}
P&=\frac{r\sin(v'-v)}{r''\sin(v''-v')}\mathpunct{\raisebox{.45ex}{,}}\\[.6em]
Q&=\frac{4r'^4\sin\frac12(v'-v)\sin\frac12(v''-v')}{p\cos\frac12(v''-v)}\mathpunct{\cdot}
\end{aligned}
\]
\noindent Auf diese Werte stützt man also die erste Hypothese, auf geringfügig nach Belieben veränderte Werte die zweite und dritte. Es wäre nämlich unzweckmäßig, hier $P'$ und $Q'$ als neue Werte zu übernehmen (wie wir es oben getan haben), da man nicht mehr annehmen darf, dass diese Werte genauer ausfallen. Auf diese Weise lassen sich alle drei Hypothesen sehr bequem \emph{zugleich} ausarbeiten. Die vierte bildet man dann nach den Anweisungen in Artikel 120. Im Übrigen haben wir nichts dagegen einzuwenden, wenn jemand das eine oder andere der zehn in den Artikeln 124---129 dargestellten Verfahren in einem solchen Fall für beinahe ebenso zweckmäßig, wenn nicht für zweckmäßiger hält und es daher lieber anwendet.
\par\nopagebreak[4]\smallskip{\centering\rule{.23\linewidth}{.35pt}\par}

\clearpage
\SourceLeaf{228}\pdfbookmark[1]{Zweiter Abschnitt.}{de-liber-secundus-sectio-secunda}
\begin{center}
{\large ZWEITER ABSCHNITT.}\par\medskip
\emph{Bestimmung der Bahn aus vier Beobachtungen, von denen nur zwei vollständig sind.}\par\bigskip
\hypertarget{de-native-228-article164}{}\pdfbookmark[2]{164.}{de-article-164}\textbf{164.}
\end{center}
Schon zu Beginn des zweiten Buches (Artikel 115) haben wir erklärt, dass der Anwendungsbereich der im vorhergehenden Abschnitt behandelten Aufgabe auf Bahnen beschränkt ist, deren Neigung weder verschwindet noch zu klein ist, und dass die Bestimmung schwach geneigter Bahnen auf vier Beobachtungen beruhen muss. Vier vollständige Beobachtungen entsprechen jedoch acht Gleichungen, und es gibt nur sechs Unbekannte. Die Aufgabe wäre somit überbestimmt. Daher muss man bei zwei Beobachtungen die Breiten (oder Deklinationen) beiseitelassen, damit die übrigen Angaben genau erfüllt werden können. So ergibt sich die Aufgabe, der dieser Abschnitt gewidmet ist. Die hier angegebene Lösung lässt sich auf schwach geneigte Bahnen ebenso erfolgreich anwenden wie auf Bahnen mit beliebig großer Neigung. Auch hier muss man, wie bei der Aufgabe im vorhergehenden Abschnitt, den Fall, in dem die ungefähren Abmessungen der Bahn bereits bekannt sind, von der ersten Bestimmung einer bisher völlig unbekannten Bahn unterscheiden. Wir beginnen mit dem ersteren Fall.

\begin{center}\hypertarget{de-native-228-article165}{}\pdfbookmark[2]{165.}{de-article-165}\textbf{165.}\end{center}
Das folgende Verfahren scheint das einfachste zu sein, um eine bereits annähernd bekannte Bahn an vier Beobachtungen anzupassen. Es seien $x$, $y$ die ungefähren Abstände des \SourceLeaf{229}Himmelskörpers von der Erde bei den beiden vollständigen Beobachtungen. Aus diesen Abständen berechnet man die entsprechenden heliozentrischen Orte und daraus die Elemente selbst. Aus diesen Elementen berechnet man dann die geozentrischen Längen oder Rektaszensionen für die beiden übrigen Beobachtungen. Stimmen diese mit den beobachteten Werten überein, so brauchen die Elemente nicht weiter korrigiert zu werden. Andernfalls notiert man die Differenzen $X$, $Y$ und wiederholt dieselbe Rechnung noch zweimal mit geringfügig veränderten Werten von $x$, $y$. So erhält man drei Sätze von Werten der Größen $x$, $y$ und der Differenzen $X$, $Y$. Nach den Anweisungen in Artikel 120 gewinnt man daraus die korrigierten Werte von $x$, $y$, denen die Werte $X=0$, $Y=0$ entsprechen. Eine entsprechende Rechnung auf der Grundlage dieses vierten Satzes liefert die Elemente, mit denen alle vier Beobachtungen richtig wiedergegeben werden.

Hat man die Wahl, so behält man vorzugsweise diejenigen Beobachtungen vollständig bei, aus denen sich die Lage der Bahn am genauesten bestimmen lässt. Das sind die erste und die letzte Beobachtung, sofern sie eine heliozentrische Bewegung von höchstens $90$ Grad umfassen. Sind die Beobachtungen jedoch nicht gleich genau, so lässt man die Breiten oder Deklinationen derjenigen beiseite, die man für weniger genau hält.

\Needspace{6\baselineskip}
\begin{center}\hypertarget{de-native-229-article166}{}\pdfbookmark[2]{166.}{de-article-166}\textbf{166.}\end{center}
Für die erste Bestimmung einer bisher völlig unbekannten Bahn aus vier Beobachtungen muss man Orte verwenden, die keine zu große heliozentrische Bewegung umfassen. Sonst fehlten uns die Mittel, um bequem eine erste Näherung zu gewinnen. Das Verfahren, das wir sogleich angeben werden, ist jedoch so vielseitig anwendbar, dass man ohne Bedenken Beobachtungen verwenden kann, die eine heliozentrische Bewegung von $30$ oder $40$ Grad umfassen, sofern nur die Abstände von der Sonne nicht zu sehr voneinander abweichen. Hat man die Wahl, so empfiehlt es sich, die Zeitabstände zwischen der ersten und zweiten, der zweiten und dritten sowie der dritten und vierten Beobachtung annähernd gleich zu wählen. Doch auch hierbei ist keine übertriebene Vorsicht nötig, wie das folgende Beispiel zeigen wird. Dort betragen die Zeitabstände $48$, $55$ und $59$ Tage, und die heliozentrische Bewegung beträgt mehr als $50^0$.

Unsere Lösung verlangt ferner, dass die zweite und dritte Beobachtung vollständig sind. Daher werden die Breiten oder Deklinationen der ersten und letzten Beobachtung \SourceLeaf{230}vernachlässigt. Wir haben oben zwar darauf hingewiesen, dass es im Interesse größerer Genauigkeit meist vorzuziehen ist, die Elemente an die beiden vollständigen äußeren Beobachtungen und an die Längen oder Rektaszensionen der dazwischenliegenden anzupassen. Bei der ersten Bahnbestimmung wird man es jedoch nicht bedauern, auf diesen Vorteil zu verzichten, denn eine möglichst mühelos gewonnene Näherung ist von weit größerer Bedeutung. Der Verlust betrifft vor allem die Länge des Knotens und die Bahnneigung, wirkt sich auf die übrigen Elemente kaum merklich aus und lässt sich später leicht ausgleichen.

Der Kürze halber stellen wir das Verfahren so dar, dass alle Orte auf die Ekliptik bezogen sind. Demnach setzen wir vier Längen und zwei Breiten als gegeben voraus. Da in unseren Formeln auch die Breite der Erde berücksichtigt wird, lassen sie sich ohne Weiteres auf den Fall übertragen, in dem der Äquator als Grundebene gewählt wird, sofern man die Längen und Breiten durch Rektaszensionen und Deklinationen ersetzt.

Für Nutation, Präzession und Parallaxe sowie für die Aberration gilt auch hier alles im vorhergehenden Abschnitt Dargestellte. Sind die ungefähren Abstände von der Erde noch nicht anderweitig bekannt, sodass sich zur Berücksichtigung der Aberration Verfahren I aus Artikel 118 anwenden ließe, so werden die beobachteten Orte zunächst nur von der Aberration der Fixsterne befreit. Die Zeiten werden korrigiert, sobald sich im Laufe der Rechnung die Abstände näherungsweise bestimmen lassen, wie weiter unten deutlicher werden wird.

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{de-native-230-article167}{}\pdfbookmark[2]{167.}{de-article-167}\textbf{167.}\end{center}
Der Darstellung der Lösung stellen wir eine Liste der wichtigsten Zeichen voran. Wir bezeichnen mit
\par\noindent
\begin{tabular}{@{}ll@{}}
$t,\ t',\ t'',\ t'''$ & die Zeitpunkte der vier Beobachtungen\\
$a,\ a',\ a'',\ a'''$ & die geozentrischen Längen des Himmelskörpers\\
$\beta,\ \beta',\ \beta'',\ \beta'''$ & seine Breiten\\
$r,\ r',\ r'',\ r'''$ & die Abstände von der Sonne\\
$\rho,\ \rho',\ \rho'',\ \rho'''$ & die Abstände von der Erde\\
$l,\ l',\ l'',\ l'''$ & die heliozentrischen Längen der Erde\\
$B,\ B',\ B'',\ B'''$ & die heliozentrischen Breiten der Erde\\
$R,\ R',\ R'',\ R'''$ & die Abstände der Erde von der Sonne
\end{tabular}
\par\noindent\SourceLeaf{231}
$(n01),\ (n12),\ (n23),\ (n02),\ (n13)$ die doppelten Flächeninhalte der Dreiecke, die jeweils
die Sonne und den ersten und zweiten,
zweiten und dritten, dritten und vierten, ersten und dritten, zweiten und vierten Ort des Himmelskörpers als Eckpunkte haben
\par\noindent
$\dfrac{1}{(\eta01)}\mathpunct{\raisebox{.45ex}{,}}\quad
\dfrac{1}{(\eta12)}\mathpunct{\raisebox{.45ex}{,}}\quad
\dfrac{1}{(\eta23)}$ die Quotienten, die sich aus der Division der Flächeninhalte
\newline
$\frac12(n01),\ \frac12(n12),\ \frac12(n23)$
durch die Flächeninhalte der entsprechenden Sektoren ergeben
\[
P'=\frac{(n12)}{(n01)}\mathpunct{\raisebox{.45ex}{,}}\qquad
P''=\frac{(n12)}{(n23)}
\]
\[
\begin{aligned}
Q'&=\left(\frac{(n01)+(n12)}{(n02)}-1\right)r'^3,\\[.5em]
Q''&=\left(\frac{(n12)+(n23)}{(n13)}-1\right)r''^3
\end{aligned}
\]
\noindent $v,\ v',\ v'',\ v'''$ die Längen des Himmelskörpers auf seiner Bahn, von einem beliebigen Punkt aus gezählt.
\par
Schließlich bezeichnen wir für die zweite und dritte Beobachtung die heliozentrischen Orte der Erde auf
der Himmelskugel mit $A'$, $A''$, die geozentrischen Orte des Himmelskörpers
mit $B'$, $B''$ und seine heliozentrischen Orte mit $C'$, $C''$.
\par
Mit diesen Bezeichnungen geht es wie bei der Aufgabe des vorigen Abschnitts
(Artikel 136) zunächst darum, die Lage der Großkreise $A'C'B'$,
$A''C''B''$ zu bestimmen. Ihre Neigungen gegen die Ekliptik bezeichnen wir mit $\gamma'$, $\gamma''$. In derselben
Rechnung bestimmen wir auch die Bögen $A'B'=\delta'$, $A''B''=\delta''$. Daraus
folgt unmittelbar
\[
\begin{aligned}
r'&=\surd(\rho'\rho'+2\rho'R'\cos\delta'+R'R')\\
r''&=\surd(\rho''\rho''+2\rho''R''\cos\delta''+R''R''),
\end{aligned}
\]
\noindent Oder wir setzen $\rho'+R'\cos\delta'=x'$, $\rho''+R''\cos\delta''=x''$,
$R'\sin\delta'=a'$, $R''\sin\delta''=a''$ und erhalten
\[
\begin{aligned}
r'&=\surd(x'x'+a'a')\\
r''&=\surd(x''x''+a''a'').
\end{aligned}
\]

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{de-native-231-article168}{}\pdfbookmark[2]{168.}{de-article-168}\textbf{168.}\end{center}
Verbindet man die Gleichungen 1 und 2 aus Artikel 112, so erhält man in der hier verwendeten Schreibweise die folgenden Gleichungen.
\[
\begin{aligned}
0={}&(n12)R\cos B\sin(l-a)\\
&-(n02)\bigl(\rho'\cos\beta'\sin(a'-a)+R'\cos B'\sin(l'-a)\bigr)\\
&+(n01)\bigl(\rho''\cos\beta''\sin(a''-a)+R''\cos B''\sin(l''-a)\bigr)
\end{aligned}
\]
\SourceLeaf{232}
\[
\begin{aligned}
0={}&(n23)\bigl(\rho'\cos\beta'\sin(a'''-a')+R'\cos B'\sin(a'''-l')\bigr)\\
&-(n13)\bigl(\rho''\cos\beta''\sin(a'''-a'')+R''\cos B''\sin(a'''-l'')\bigr)\\
&+(n12)R'''\cos B'''\sin(a'''-l''').
\end{aligned}
\]

Setzen wir
\[
\begin{gathered}
\frac{R'\cos B'\sin(l'-a)}{\cos\beta'\sin(a'-a)}-R'\cos\delta'=b'\\[.7em]
\frac{R\cos B\sin(l-a)}{\cos\beta''\sin(a''-a)}=\lambda\\[.7em]
\frac{R''\cos B''\sin(a'''-l'')}{\cos\beta''\sin(a'''-a'')}-R''\cos\delta''=b''\\[.7em]
\frac{R'''\cos B'''\sin(a'''-l''')}{\cos\beta'\sin(a'''-a')}=\lambda'''\\[.7em]
\frac{R'\cos B'\sin(a'''-l')}{\cos\beta'\sin(a'''-a')}-R'\cos\delta'=\varkappa'\\[.7em]
\frac{\cos\beta'\sin(a'-a)}{\cos\beta''\sin(a''-a)}=\mu'\\[.7em]
\frac{R''\cos B''\sin(l''-a)}{\cos\beta''\sin(a''-a)}-R''\cos\delta''=\varkappa''\\[.7em]
\frac{\cos\beta''\sin(a'''-a'')}{\cos\beta'\sin(a'''-a')}=\mu''
\end{gathered}
\]
und formen entsprechend um, so gehen diese Gleichungen über in
\[
\begin{gathered}
\frac{\mu'(1+P')(x'+b')}{1+\dfrac{Q'}{(x'x'+a'a')^{\frac32}}}=x''+\varkappa''+\lambda P'\\[1em]
\frac{\mu''(1+P'')(x''+b'')}{1+\dfrac{Q''}{(x''x''+a''a'')^{\frac32}}}=x'+\varkappa'+\lambda'''P'',
\end{gathered}
\]
oder, wenn wir außerdem
\[
\begin{gathered}
-\varkappa''-\lambda P'=c',\qquad\mu'(1+P')=d'\\[.5em]
-\varkappa'-\lambda'''P''=c'',\qquad\mu''(1+P'')=d'',
\end{gathered}
\]
setzen, in die folgenden
\[
\tag*{I.}x''=c'+\frac{d'(x'+b')}{1+\dfrac{Q'}{(x'x'+a'a')^{\frac32}}}
\]
\[
\tag*{II.}x'=c''+\frac{d''(x''+b'')}{1+\dfrac{Q''}{(x''x''+a''a'')^{\frac32}}}\mathpunct{\cdot}
\]
Mithilfe dieser beiden Gleichungen lassen sich $x'$ und $x''$ aus \newline $a',b',c',d',Q',a'',b'',c'',d'',Q''$ bestimmen. Müsste man daraus $x'$ oder $x''$ eliminieren, so gelangte man zu einer Gleichung sehr hohen Grades\HistoricalNoteEight{Handschriftliche Bemerkung:] vom Grad $64^{\mathrm{ti}}$.}. Mit indirekten Verfahren lassen sich jedoch die Werte der Unbekannten $x',x''$ recht \SourceLeaf{233}einfach aus diesen Gleichungen in ihrer vorliegenden Form gewinnen. Meist erhält man schon Näherungswerte der Unbekannten, wenn man zunächst $Q'$ und $Q''$ vernachlässigt. Es ergibt sich
\[
\begin{gathered}
x'=\frac{c''+d''(b''+c')+d'd''b'}{1-d'd''}\\[.6em]
x''=\frac{c'+d'(b'+c'')+d'd''b''}{1-d'd''}\mathpunct{\cdot}
\end{gathered}
\]
Sobald ein Näherungswert für eine der beiden Unbekannten vorliegt, lassen sich Werte, die den Gleichungen genau genügen, sehr leicht gewinnen. Sei $\xi'$ ein Näherungswert von $x'$, der beim Einsetzen in Gleichung I den Wert $x''=\xi''$ ergibt. Setzt man ebenso $x''=\xi''$ in Gleichung II ein, so ergibt sich $x'=X'$. Man wiederholt dieselben Rechnungen und setzt für $x'$ in I einen anderen Wert $\xi'+\nu'$ ein. Daraus ergibt sich $x''=\xi''+\nu''$, und setzt man diesen Wert in II ein, so erhält man $x'=X'+N'$. Der korrigierte Wert von $x'$ ist dann
\[
=\xi'+\frac{(\xi'-X')\nu'}{N'-\nu'}=\frac{\xi'N'-X'\nu'}{N'-\nu'}\mathpunct{\raisebox{.45ex}{,}}
\]
und der korrigierte Wert von $x''$
\[
=\xi''+\frac{(\xi'-X')\nu''}{N'-\nu'}\mathpunct{\cdot}
\]
Scheint es der Mühe wert, so wiederholt man dieselben Rechnungen mit dem korrigierten Wert von $x'$ und einem weiteren, davon leicht abweichenden Wert, bis sich Werte von $x',x''$ ergeben, die den Gleichungen I und II genau genügen. Im Übrigen wird jeder, der auch nur einigermaßen in der Analysis geübt ist, Mittel finden, die Rechnung abzukürzen.

Bei diesen Rechnungen lassen sich die irrationalen Größen $(x'x'+a'a')^{\frac32}$, $(x''x''+a''a'')^{\frac32}$ durch Einführung der Bögen $z',z''$ bequem berechnen. Ihre Tangenswerte sind der Reihe nach $\dfrac{a'}{x'}\mathpunct{\raisebox{.45ex}{,}}$ $\dfrac{a''}{x''}\mathpunct{\raisebox{.45ex}{,}}$ woraus folgt
\[
\begin{gathered}
\surd(x'x'+a'a'\mathpunct{\raisebox{-.5ex}{.}})=r'=\frac{a'}{\sin z'}=\frac{x'}{\cos z'}\\[.6em]
\surd(x''x''+a''a'')=r''=\frac{a''}{\sin z''}=\frac{x''}{\cos z''}\mathpunct{\cdot}
\end{gathered}
\]
Diese Hilfsbögen sind zwischen $0$ und $180^0$ zu wählen, damit $r',r''$ positiv werden. Sie stimmen offenbar mit den Bögen $C'B'$, $C''B''$ überein. Auf diese Weise erhält man daher sowohl $r'$ und $r''$ als auch die Lage der Punkte $C',C''$.

Diese Bestimmung der Größen $x',x''$ setzt voraus, dass\newline $a',a'',b',b'',c',c'',d',d'',Q',Q''$ bekannt sind. Die ersten vier dieser Größen ergeben sich aus den Angaben der Aufgabe, die nächsten vier hängen von $P',P''$ ab. Die \SourceLeaf{234}Größen $P',P'',Q',Q''$ lassen sich noch nicht genau bestimmen. Da aber gilt
\[
\tag*{III.}P'=\frac{t''-t'}{t'-t}\cdot\frac{(\eta01)}{(\eta12)}
\]
\[
\tag*{IV.}P''=\frac{t''-t'}{t'''-t''}\cdot\frac{(\eta23)}{(\eta12)}
\]
\[
\tag*{V.}\begin{aligned}
Q'={}&\tfrac12kk(t'-t)(t''-t')\cdot\frac{r'r'}{rr''}\cdot{}\\[.5em]
&\frac{1}{(\eta01)(\eta12)\cos\tfrac12(v'-v)\cos\tfrac12(v''-v)\cos\tfrac12(v''-v')}
\end{aligned}
\]
\[
\tag*{VI.}\begin{aligned}
Q''={}&\tfrac12kk(t''-t')(t'''-t'')\cdot\frac{r''r''}{r'r'''}\cdot{}\\[.5em]
&\frac{1}{(\eta12)(\eta23)\cos\tfrac12(v''-v')\cos\tfrac12(v'''-v')\cos\tfrac12(v'''-v'')}\mathpunct{\raisebox{.45ex}{,}}
\end{aligned}
\]
erhält man sofort die Näherungswerte
\[
\begin{gathered}
P'=\frac{t''-t'}{t'-t}\mathpunct{\raisebox{.45ex}{,}}\qquad P''=\frac{t''-t'}{t'''-t''}\\[.6em]
Q'=\tfrac12kk(t'-t)(t''-t'),\qquad Q''=\tfrac12kk(t''-t')(t'''-t''),
\end{gathered}
\]
auf denen die erste Rechnung aufbaut.

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{de-native-234-article169}{}\pdfbookmark[2]{169.}{de-article-169}\textbf{169.}\end{center}
Nach Abschluss der Rechnung des vorigen Artikels ist zunächst der Bogen $C'C''$ zu bestimmen. Am bequemsten geschieht dies, wenn man zuvor wie in Artikel 137 den Schnittpunkt $D$ der Großkreise $A'C'B'$, $A''C''B''$ und ihre gegenseitige Neigung $\varepsilon$ ermittelt. Dann erhält man aus $\varepsilon$, $C'D=z'+B'D$ und $C''D=z''+B''D$ mit denselben Formeln, die wir in Artikel 144 angegeben haben, sowohl $C'C''=v''-v'$ als auch die Winkel $(u',u'')$, unter denen die Großkreise $A'B'$, $A''B''$ den Großkreis $C'C''$ schneiden.

Sobald der Bogen $v''-v'$ gefunden ist, ergeben sich $v'-v$ und $r$ aus der Verbindung der Gleichungen
\[
r\sin(v'-v)=\frac{r''\sin(v''-v')}{P'}
\]
\[
r\sin(v'-v+v''-v')=\frac{1+P'}{P'}\cdot\frac{r'\sin(v''-v')}{1+\dfrac{Q'}{r'^3}}
\]
und ebenso $r'''$ und $v'''-v''$ aus der Verbindung der folgenden Gleichungen
\[
r'''\sin(v'''-v'')=\frac{r'\sin(v''-v')}{P''}
\]
\[
r'''\sin(v'''-v''+v''-v')=\frac{1+P''}{P''}\cdot\frac{r''\sin(v''-v')}{1+\dfrac{Q''}{r''^3}}\mathpunct{\cdot}
\]
\SourceLeaf{235}Alle auf diese Weise gefundenen Zahlen wären exakt, hätte man von Anfang an von den wahren Werten von $P',P'',Q',Q''$ ausgehen können. Dann wäre wie in Artikel 149 die Lage der Bahnebene entweder aus $A'C',u'$ und $\gamma'$ oder aus $A''C'',u''$ und $\gamma''$ zu bestimmen, und die Abmessungen der Bahn selbst entweder aus $r',r'',t',t''$ und $v''-v'$ oder, was genauer ist, aus $r,r''',t,t'''$ und $v'''-v$. Bei der ersten Rechnung übergehen wir jedoch all dies und bemühen uns vor allem um bessere Näherungswerte für die Größen $P',P'',Q',Q''$. Dazu wenden wir das ab Artikel 88 erläuterte Verfahren an und erhalten
\begin{center}
\begin{tabular}{@{}llll@{}}
aus & $r,\ r',\ v'-v,\ t'-t$ & den Wert & $(\eta01)$\\
& $r',\ r'',\ v''-v',\ t''-t'$ & . . . . . . . . & $(\eta12)$\\
& $r'',\ r''',\ v'''-v'',\ t'''-t''$ & . . . . . . . . & $(\eta23)$.
\end{tabular}
\end{center}
Diese Größen setzen wir zusammen mit den Werten von $r,r',r'',r''',\cos\tfrac12(v'-v)$ usw. in die Formeln III—VI ein. So ergeben sich für $P',Q',P'',Q''$ wesentlich genauere Werte als die, auf denen die erste Hypothese beruhte. Mit diesen Werten bildet man daher die zweite Hypothese. Führt man sie genau wie die erste zu Ende, so liefert sie für $P',Q',P'',Q''$ noch wesentlich genauere Werte und führt so zur dritten Hypothese. Diese Rechnungen wiederholt man, bis die Werte von $P',Q',P'',Q''$ keiner weiteren Korrektur mehr zu bedürfen scheinen. Dies richtig zu beurteilen lernt man bald durch häufige Übung. Ist die heliozentrische Bewegung gering, so liefert die erste Hypothese diese Werte meist schon mit hinreichender Genauigkeit. Umfasst die Bewegung dagegen einen größeren Bogen und weichen außerdem die Zeitabstände erheblich voneinander ab, so sind mehrere Hypothesen nacheinander durchzurechnen. In einem solchen Fall brauchen die Rechnungen für die ersten Hypothesen keine große Genauigkeit. In der letzten Hypothese bestimmt man schließlich die Elemente selbst auf die eben angegebene Weise.

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{de-native-235-article170}{}\pdfbookmark[2]{170.}{de-article-170}\textbf{170.}\end{center}
In der ersten Hypothese müssen wir die unkorrigierten Zeiten $t,t',t'',t'''$ verwenden, weil sich die Abstände von der Erde noch nicht berechnen lassen. Sobald aber Näherungswerte der Größen $x',x''$ bekannt sind, können wir auch diese Abstände annähernd bestimmen. Da die Formeln für $\rho$ und $\rho'''$ hier etwas komplizierter sind, empfiehlt es sich, die Berechnung der Zeitkorrektur aufzuschieben, bis die Abstände hinreichend genau bestimmt sind. So erübrigt sich eine Wiederholung der \SourceLeaf{236}Rechnung. Daher legen wir dieser Rechnung zweckmäßigerweise die Werte von $x',x''$ zugrunde, die sich aus der vorletzten Hypothese ergeben haben. Erst die letzte Hypothese geht dann von den korrigierten Zeiten und Werten der Größen $P',P'',Q',Q''$ aus. Hierfür dienen die folgenden Formeln.
\[
\tag*{VII.}
\rho'=x'-R'\cos\delta'
\]
\[
\tag*{VIII.}
\rho''=x''-R''\cos\delta''
\]
\[
\tag*{IX.}
\begin{aligned}
\rho\cos\beta={}&-R\cos B\cos(a-l)\\
&+\frac{1+P'}{P'\left(1+\dfrac{Q'}{r'^3}\right)}\bigl(\rho'\cos\beta'\cos(a'-a)+R'\cos B'\cos(l'-a)\bigr)\\
&-\frac{1}{P'}\bigl(\rho''\cos\beta''\cos(a''-a)+R''\cos B''\cos(l''-a)\bigr)
\end{aligned}
\]
\[
\tag*{X.}
\begin{aligned}
\rho\sin\beta={}&-R\sin B\\
&+\frac{1+P'}{P'\left(1+\dfrac{Q'}{r'^3}\right)}\bigl(\rho'\sin\beta'+R'\sin B'\bigr)\\
&-\frac{1}{P'}\bigl(\rho''\sin\beta''+R''\sin B''\bigr)
\end{aligned}
\]
\[
\tag*{XI.}
\begin{aligned}
\rho'''\cos\beta'''={}&-R'''\cos B'''\cos(a'''-l''')\\
&+\frac{1+P''}{P''\left(1+\dfrac{Q''}{r''^3}\right)}\bigl(\rho''\cos\beta''\cos(a'''-a'')\\
&\qquad{}+R''\cos B''\cos(a'''-l'')\bigr)\\
&-\frac{1}{P''}\bigl(\rho'\cos\beta'\cos(a'''-a')+R'\cos B'\cos(a'''-l')\bigr)
\end{aligned}
\]
\[
\tag*{XII.}
\begin{aligned}
\rho'''\sin\beta'''={}&-R'''\sin B'''\\
&+\frac{1+P''}{P''\left(1+\dfrac{Q''}{r''^3}\right)}\bigl(\rho''\sin\beta''+R''\sin B''\bigr)\\
&-\frac{1}{P''}\bigl(\rho'\sin\beta'+R'\sin B'\bigr).
\end{aligned}
\]
Die Formeln IX—XII lassen sich ohne Mühe aus den Gleichungen 1, 2, 3 in Artikel 112 ableiten, wenn man die dort verwendeten Zeichen in die hier verwendeten überträgt. Die Formeln werden offenbar viel einfacher, wenn $B,B',B''$ verschwinden. Aus der Verbindung der Formeln IX und X ergeben sich sowohl $\rho$ als auch $\beta$ und ebenso aus XI und XII neben $\rho'''$ auch $\beta'''$. Sind die beobachteten Breiten (die nicht in die Rechnung eingehen) gegeben, so zeigt der Vergleich mit ihnen, mit welcher Genauigkeit sich die Breiten der ersten und letzten Beobachtung durch die sechs an die übrigen Angaben angepassten Elemente darstellen lassen.

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{de-native-236-article171}{}\pdfbookmark[2]{171.}{de-article-171}\textbf{171.}\end{center}
Zur Veranschaulichung dieser Untersuchung bietet sich ein Beispiel anhand der \emph{Vesta} an, die unter allen zuletzt entdeckten Planeten die geringste Neigung zur \SourceLeaf{237}Ekliptik aufweist\footnote{Diese Neigung ist dennoch groß genug, um die Bahn mit hinreichender Sicherheit und Genauigkeit auf der Grundlage von \emph{drei} Beobachtungen zu bestimmen: Tatsächlich kommen die ersten Elemente, die auf diese Weise aus Beobachtungen mit einem Abstand von nur 19 Tagen abgeleitet worden waren (siehe \textsc{von Zach} Monatl. Corresp. Vol. XV. p. 595), bereits denjenigen sehr nahe, die hier aus vier Beobachtungen mit einem Abstand von 162 Tagen abgeleitet werden.}. Wir wählen die folgenden Beobachtungen aus, die in Bremen, Paris, Lilienthal und Mailand von den angesehenen Astronomen \textsc{Olbers}, \textsc{Bouvard}, \textsc{Bessel} und \textsc{Oriani} angestellt wurden:
\begin{center}
\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}
\begin{tabular}{|l|c|l|}
\hline
\shortstack{Mittlere Ortszeit\\der Beobachtung} & Rektaszension & Deklination\\\hline
1807 März 30. $12^{\mathrm h}33^{\mathrm m}17^{\mathrm s}$ & $183^0\,52'\,40''{,}8$ & $11^0\,54'\,27''$ N.\\
\phantom{1807 }Mai 17. $8\quad16\quad5$ & $178\quad36\quad42{,}3$ & $11\quad39\quad46{,}8$ —\\
\phantom{1807 }Juli 11. $10\quad30\quad19$ & $189\quad49\quad7{,}7$ & $3\quad9\quad10{,}1$ —\\
\phantom{1807 }Sept. 8. $7\quad22\quad16$ & $212\quad50\quad3{,}4$ & $8\quad38\quad17{,}0$ S.\\\hline
\end{tabular}\endgroup
\end{center}
Für dieselben Zeitpunkte entnehmen wir den Tafeln der Sonnenbewegungen
\begin{center}
\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}
\begin{tabular}{|l|c|c|c|c|c|}
\hline
& \shortstack{Sonnenlänge vom\\scheinb. Äquin.} & Nutation & \shortstack{Entfernung\\von der Erde} & \shortstack{Breite der\\Sonne} & \shortstack{Scheinbare Schiefe\\der Ekliptik}\\\hline
März 30 & $9^0\,21'\,59''{,}5$ & $+16''{,}8$ & $0{,}999\,6448$ & $+0''{,}23$ & $23^0\,27'\,50''{,}82$\\
Mai 17 & $55\quad56\quad20{,}0$ & $+16{,}2$ & $1{,}0119789$ & $-0{,}63$ & $49{,}83$\\
Juli 11 & $108\quad34\quad53{,}3$ & $+17{,}3$ & $1{,}0165795$ & $-0{,}46$ & $49{,}19$\\
Sept. 8 & $165\quad8\quad57{,}1$ & $+16{,}7$ & $1{,}0067421$ & $+0{,}29$ & $49{,}26$\\\hline
\end{tabular}\endgroup
\end{center}

Die beobachteten Orte des Planeten wurden nun unter Verwendung der scheinbaren Schiefe der Ekliptik in Längen und Breiten umgerechnet, um die Nutation und die Aberration der Fixsterne bereinigt und schließlich nach Abzug der Präzession auf den Beginn des Jahres 1807 bezogen, dann wurden nach den Anweisungen in Art. 72 aus den Orten der Sonne die fiktiven Orte der Erde abgeleitet (um der Parallaxe Rechnung zu tragen) und ihre Längen nach Abzug von Nutation und Präzession auf dieselbe Epoche bezogen; zuletzt wurden die Zeiten vom Jahresbeginn an gezählt und auf den Pariser Meridian bezogen. So ergaben sich die folgenden Zahlen:
\begin{center}
\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2.5pt}
\endgroup
\end{center}

\SourceLeaf{238}Daraus leiten wir ab
\[
%
\]
Nach Abschluss dieser Vorberechnungen gehen wir zur \emph{ersten Hypothese} über. Aus den
Zeitintervallen erhalten wir
\[
%
\]
und daraus die ersten Näherungswerte
\[
%
\]
und hieraus ferner
\[
%
\]
Mit diesen Werten erhält man nach wenigen Versuchen
die folgende Lösung der Gleichungen I. II:
\[
%
\]
Aus $z'$, $z''$ und $\varepsilon$ erhalten wir $C'C'' = v''-v' = 17^{0}7'5''$: Daraus
sind $v'-v$, $r$, $v'''-v''$, $r'''$ mittels der folgenden Gleichungen zu bestimmen:
\[
%
\]
woraus wir erhalten
\SourceLeaf{239}
\[
%
\]
Schließlich erhält man
\[
\begin{gathered}
\log(\eta 01) = 0{,}00426, \\ \log(\eta 12) = 0{,}00599, \\ \log(\eta 23) = 0{,}00711,
\end{gathered}
\]
und daraus die korrigierten Werte von $P'$, $P''$, $Q'$, $Q''$:
\[
%
\]
auf denen die \emph{zweite Hypothese} aufzubauen ist. Ihre wichtigsten Ergebnisse
lauten:
\[
%
\]
\[
\begin{gathered}
\log(\eta 01) = 0{,}004\,359, \\ \log(\eta 12) = 0{,}006\,102, \\ \log(\eta 23) = 0{,}007\,280.
\end{gathered}
\]
Hieraus ergeben sich die erneut korrigierten Werte von $P'$, $P''$, $Q'$, $Q''$:
\[
%
\]
Gehen wir mit diesen Werten zur \emph{dritten Hypothese} über, so ergeben sich
die folgenden Zahlen:
\[
%
\]
\[
\begin{gathered}
\log(\eta 01) = 0{,}004\,363, \\ \log(\eta 12) = 0{,}006\,106, \\ \log(\eta 23) = 0{,}007\,290.
\end{gathered}
\]
\SourceLeaf{240}
Berechnet man nun die Entfernungen von der Erde nach den Anweisungen des vorhergehenden Artikels,
so erhält man:
\[
%
\]
Hieraus erhält man
\[
%
\]
woraus sich die erneut korrigierten Werte der Größen $P'$, $P''$, $Q'$, $Q''$ ergeben
\[
%
\]
Stellt man schließlich mit diesen neuen Werten die \emph{vierte Hypothese} auf, so ergeben sich
die folgenden Zahlen:
\[
%
\]
Diese Zahlen weichen so wenig von denen der dritten Hypothese ab,
dass wir nun mit Sicherheit zur Bestimmung der Elemente selbst übergehen
können. Zuerst bestimmen wir die Lage der Bahnebene. Nach den Anweisungen in Art.\ 149
erhält man aus $\gamma'$, $u'$ und $A'C' = \delta'-z'$ die Bahnneigung
$= 7^{0}8'14''{,}8$, die Länge des aufsteigenden Knotens $103^{0}16'37''{,}2$, das Breitenargument
der zweiten Beobachtung $94^{0}36'4''{,}9$, \SourceLeaf{241}also die Länge in der Bahn $197^{0}52'42''{,}1$; ebenso erhält man aus $\gamma''$, $u''$
und $A''C'' = \delta''-z''$ die Bahnneigung $= 7^{0}8'14''{,}8$,
die Länge des aufsteigenden Knotens $103^{0}16'37''{,}5$, das Breitenargument
der dritten Beobachtung $111^{0}44'9''{,}7$, also die Länge in der Bahn
$215^{0}0'47''{,}2$. Damit beträgt die Länge in der Bahn für die erste Beobachtung
$183^{0}30'50''{,}2$, für die vierte $233^{0}51'56''{,}7$. Bestimmt man nun aus $t'''-t$,
$r$, $r'''$ und $v'''-v = 50^{0}21'6''{,}5$ die Abmessungen der Bahn,
so ergibt sich:
\begin{center}
\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}lr@{}}
Wahre Anomalie für den ersten Ort . . . . . . . . . . . . . . . . . & $293^{0}33'43''{,}7$ \\
Wahre Anomalie für den vierten Ort . . . . . . . . . . . . . . . . . & $343\ \ 54\ \ 50{,}2$ \\
Daraus die Länge des Perihels . . . . . . . . . . . . . . . . . . . . . . . & $249\ \ 57\ \ \ 6{,}5$ \\
Mittlere Anomalie für den ersten Ort . . . . . . . . . . . . . . . . & $302\ \ 33\ \ 32{,}6$ \\
Mittlere Anomalie für den vierten Ort . . . . . . . . . . . . . . . & $346\ \ 32\ \ 25{,}2$ \\
Mittlere siderische Tagesbewegung . . . . . . . . . . . . . . . . . & $978''{,}7216$ \\
Mittlere Anomalie für den Beginn des Jahres 1807 . . . . . . . . . . . & $278^{0}13'39''{,}1$ \\
Mittlere Länge für dieselbe Epoche . . . . . . . . . . . . & $168\ \ 10\ \ 45{,}6$ \\
Winkel $\varphi$ . . . . . . . . . . . . . . . . . . . . . . . . . . . . . . . . . . & $5\ \ \ 2\ \ 58{,}1$ \\
Logarithmus der großen Halbachse . . . . . . . . . . . . . . . . . . & $0{,}372\,898.$
\end{tabular}\endgroup
\end{center}

Berechnet man mit diesen Elementen für die korrigierten Zeiten $t$, $t'$, $t''$, $t'''$
die geozentrischen Orte des Planeten, so stimmen die vier Längen mit $a$, $a'$,
$a''$, $a'''$ und die beiden mittleren Breiten mit $\beta'$, $\beta''$ bis auf
eine Zehntelbogensekunde überein; für die erste und die letzte Breite ergeben sich dagegen
$12^{0}26'43''{,}7$ und $4^{0}20'40''{,}1$, wobei die erste um $22''{,}4$
zu klein, die letzte um $18''{,}5$ zu groß ist. Lässt man jedoch die übrigen Elemente unverändert
und vergrößert lediglich die Bahnneigung um $6''$ und verkleinert die Knotenlänge um $4' 40''$,
so verteilen sich die Fehler auf alle Breiten und sinken auf wenige
Bogensekunden, während die Längen nur sehr geringe Fehler aufweisen,
die ebenfalls fast ganz verschwinden, wenn man darüber hinaus
die Epoche der Länge um $2''$ verkleinert.
\par\medskip\begin{center}\rule{.24\linewidth}{.35pt}\end{center}

\clearpage
\SourceLeaf{242}\pdfbookmark[1]{Dritter Abschnitt.}{de-liber-secundus-sectio-tertia}
\begin{center}
{\large DRITTER ABSCHNITT.}\par\medskip
\emph{Bestimmung einer Bahn, die beliebig vielen Beobachtungen möglichst genau genügt.}\par\bigskip
\hypertarget{de-native-242-article172}{}\pdfbookmark[2]{172.}{de-article-172}\textbf{172.}
\end{center}
Hätten die astronomischen Beobachtungen und die übrigen Zahlen, auf denen die Bahnberechnung beruht, absolute Präzision, so erhielte man auch die Bahnelemente, ob sie nun auf drei oder auf vier Beobachtungen beruhen, sofort mit absoluter Genauigkeit (sofern man freilich annimmt, dass die Bewegung genau nach den Gesetzen \textsc{Kepler}s erfolgt), und weitere Beobachtungen könnten sie daher nur bestätigen, niemals korrigieren. Da aber alle unsere Messungen und Beobachtungen nur Annäherungen an die Wahrheit sind und dasselbe für alle darauf beruhenden Rechnungen gelten muss, ist es das oberste Ziel aller Berechnungen konkreter Erscheinungen, der Wahrheit so nahe wie möglich zu kommen. Dazu müssen \emph{mehr} Beobachtungen, als zur Bestimmung der unbekannten Größen unbedingt erforderlich sind, in geeigneter Weise kombiniert werden. Diese Aufgabe lässt sich erst in Angriff nehmen, wenn die Bahn bereits näherungsweise bekannt ist. Sie ist dann so zu korrigieren, dass sie allen Beobachtungen \emph{möglichst genau} genügt. Mag dieser Ausdruck auch etwas unbestimmt erscheinen, so werden wir doch weiter unten die Grundsätze angeben, nach denen sich die Aufgabe streng und methodisch lösen lässt.

Nach höchster Präzision zu streben kann sich erst lohnen, wenn man der Bahnbestimmung gewissermaßen den letzten Schliff gibt. Solange hingegen Aussicht besteht, dass neue Beobachtungen bald zu weiteren Korrekturen \SourceLeaf{243}Anlass geben werden, empfiehlt es sich, je nach Lage der Dinge mehr oder weniger auf äußerste Präzision zu verzichten, sofern sich dadurch der Rechenaufwand erheblich verringern lässt. Wir werden versuchen, beiden Fällen gerecht zu werden.

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{de-native-243-article173}{}\pdfbookmark[2]{173.}{de-article-173}\textbf{173.}\end{center}
Besonders wichtig ist es, jede geozentrische Position des Himmelskörpers, auf der die Bahnbestimmung beruhen soll, möglichst aus mehreren Beobachtungen zu gewinnen, die so kombiniert werden, dass sich etwaige Fehler so weit wie möglich gegenseitig aufheben, statt sie aus einer einzelnen Beobachtung abzuleiten. Beobachtungen, die nur wenige Tage auseinanderliegen --- oder je nach Lage der Dinge auch 15 oder 20 Tage ---, gehen also nicht als ebenso viele verschiedene Positionen in die Rechnung ein. Vielmehr wird daraus eine einzige Position abgeleitet, die gewissermaßen das Mittel aller Beobachtungen bildet und daher eine weit höhere Präzision zulässt als die einzelnen Beobachtungen für sich genommen. Dieses Verfahren beruht auf den folgenden Grundsätzen.

Die aus den näherungsweise bekannten Bahnelementen berechneten geozentrischen Orte des Himmelskörpers dürften nur wenig von den wahren Orten abweichen. Die Differenzen zwischen ihnen dürften sich nur sehr langsam ändern, sodass sie im Laufe weniger Tage als nahezu konstant gelten können oder zumindest ihre Änderungen als proportional zu den Zeiten anzusehen sind. Wären also die Beobachtungen völlig fehlerfrei, so wären die Differenzen zwischen den zu den Zeiten $t$, $t'$, $t''$, $t'''$ usw. beobachteten Orten und den aus den Bahnelementen berechneten Orten, d.\,h. die Differenzen zwischen beobachteten und berechneten Längen und Breiten beziehungsweise Rektaszensionen und Deklinationen, entweder praktisch gleich oder sie würden zumindest gleichmäßig und sehr langsam zu- oder abnehmen. Seien z.\,B. die zu diesen Zeiten beobachteten Rektaszensionen $a$, $a'$, $a''$, $a'''$ usw. und die berechneten $a+\delta$, $a'+\delta'$, $a''+\delta''$, $a'''+\delta'''$ usw.; dann weichen die Differenzen $\delta$, $\delta'$, $\delta''$, $\delta'''$ usw. von den wahren, durch die Bahnelemente bedingten Abweichungen nur insoweit ab, als die Beobachtungen selbst fehlerhaft sind: Lassen sich also jene Abweichungen für alle diese Beobachtungen als konstant ansehen, so liefern die Größen $\delta$, $\delta'$, $\delta''$, $\delta'''$ usw. ebenso viele verschiedene Bestimmungen derselben Größe. Als ihren richtigen Wert wird man daher das arithmetische Mittel dieser Bestimmungen ansetzen, sofern kein Grund besteht, die eine \SourceLeaf{244}oder die andere vorzuziehen. Scheint es jedoch nicht angebracht, allen Beobachtungen denselben Grad an Präzision zuzuschreiben, so nehmen wir an, dass die Präzision der einzelnen Beobachtungen jeweils als proportional zu den Zahlen $e$, $e'$, $e''$, $e'''$ usw. zu veranschlagen ist, d.\,h. dass bei den Beobachtungen Fehler, die zu diesen Zahlen umgekehrt proportional sind, gleich leicht auftreten konnten; dann ist nach den weiter unten darzulegenden Grundsätzen der wahrscheinlichste Mittelwert nicht mehr das einfache arithmetische Mittel, sondern
\[
=\frac{ee\delta+e'e'\delta'+e''e''\delta''+e'''e'''\delta'''+\text{usw.}}
{ee+e'e'+e''e''+e'''e'''+\text{usw.}}\mathpunct{\cdot}
\]
Setzen wir nun diesen Mittelwert $=\Delta$, so können wir als wahre Rektaszensionen der Reihe nach $a+\delta-\Delta$, $a'+\delta'-\Delta$, $a''+\delta''-\Delta$, $a'''+\delta'''-\Delta$ usw. ansetzen, und es bleibt uns überlassen, welche davon wir in der Rechnung verwenden. Liegen jedoch die Beobachtungen zeitlich zu weit auseinander oder sind die Bahnelemente noch nicht hinreichend genau bekannt, sodass sich ihre Abweichungen nicht für alle Beobachtungen als konstant ansehen lassen, so ergibt sich offenbar nur der Unterschied, dass die so gefundene mittlere Abweichung auf eine bestimmte mittlere Zeit zu beziehen ist, statt sie für alle Beobachtungen als dieselbe anzunehmen. Die mittlere Zeit muss aus den einzelnen Zeitpunkten ebenso hergeleitet werden wie $\Delta$ aus den einzelnen Abweichungen. Allgemein ergibt sich also die Zeit
$\frac{eet+e'e't'+e''e''t''+e'''e'''t'''+\text{usw.}}{ee+e'e'+e''e''+e'''e'''+\text{usw.}}\mathpunct{\cdot}$
Strebt man die höchste Präzision an, so muss man für diese Zeit den geozentrischen Ort aus den Bahnelementen berechnen und anschließend den mittleren Fehler $\Delta$ abziehen, um eine möglichst genaue Position zu erhalten: In der Regel genügt es jedoch vollkommen, den mittleren Fehler auf die Beobachtung zu beziehen, die der mittleren Zeit am nächsten liegt. Was hier über die Rektaszensionen gesagt wurde, gilt ebenso für die Deklinationen oder auch, wenn man es vorzieht, für die Längen und Breiten: Es ist jedoch stets günstiger, die aus den Bahnelementen berechneten Rektaszensionen und Deklinationen unmittelbar mit den beobachteten zu vergleichen; damit vereinfacht sich die Rechnung, besonders wenn man die in Art.\ 53---60 dargelegten Verfahren anwendet. Außerdem hat dieses Vorgehen den Vorzug, dass sich auch unvollständige Beobachtungen verwenden lassen. Würde man darüber hinaus alles auf Längen und Breiten beziehen, so wäre zu befürchten, dass eine hinsichtlich der Rektaszension gut, hinsichtlich der Deklination schlecht ausgeführte Beobachtung (oder umgekehrt) in beiden Koordinaten beeinträchtigt und damit völlig unbrauchbar würde. --- Der Grad an Präzision, der dem so gefundenen Mittel nach den sogleich zu erläuternden Grundsätzen zukommt, ist $=\surd(ee+e'e'+e''e''+e'''e'''+\text{usw.})$, sodass vier oder neun gleich \SourceLeaf{245}genaue Beobachtungen erforderlich sind, wenn das Mittel die doppelte oder dreifache Präzision haben soll, und so weiter.

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{de-native-245-article174}{}\pdfbookmark[2]{174.}{de-article-174}\textbf{174.}\end{center}
Ist die Bahn eines Himmelskörpers nach den in den vorangegangenen Abschnitten dargelegten Verfahren aus drei oder vier geozentrischen Positionen bestimmt worden, die ihrerseits nach der Vorschrift des vorigen Artikels jeweils aus mehreren Beobachtungen gewonnen worden waren. so wird diese Bahn gewissermaßen die Mitte zwischen all diesen Beobachtungen einnehmen, und in den Differenzen zwischen beobachteten und berechneten Orten wird keine Spur einer Regelmäßigkeit verbleiben, die sich durch Korrektur der Bahnelemente beseitigen oder merklich abschwächen ließe. Wenn sich die Gesamtheit der Beobachtungen über keinen allzu langen Zeitraum erstreckt, lässt sich auf diese Weise die gewünschte Übereinstimmung der Bahnelemente mit allen Beobachtungen erreichen, sofern man die drei oder vier sogenannten Normalpositionen geschickt wählt. Bei der Bestimmung der Bahnen von Kometen oder neuen Planeten, deren Beobachtungen sich noch nicht über ein Jahr hinaus erstrecken, kommen wir auf diese Weise gewöhnlich so weit, wie es die Natur der Sache erlaubt. Ist also die zu bestimmende Bahn in einem beträchtlichen Winkel gegen die Ekliptik geneigt, so wird man sie im Allgemeinen auf drei Beobachtungen stützen, die man so weit wie möglich auseinanderliegend wählt: Geraten wir dabei jedoch zufällig in einen der oben ausgeschlossenen Fälle (Art.\ 160---162) oder erscheint die Bahnneigung zu gering, so werden wir die Bestimmung aus vier Positionen vorziehen, die wir ebenfalls mit möglichst großem zeitlichen Abstand wählen.

Liegt dagegen bereits eine längere Beobachtungsreihe über mehrere Jahre vor, so lassen sich daraus mehr Normalpositionen ableiten: Der höchsten Präzision wäre also wenig gedient, wenn wir zur Bahnbestimmung nur drei oder vier Positionen auswählten und alle übrigen völlig außer Acht ließen. Vielmehr werden wir in einem solchen Fall, wenn wir die höchste Präzision anstreben, möglichst viele sorgfältig bestimmte Positionen zusammentragen und verwenden. Dann liegen also mehr Daten vor, als zur Bestimmung der Unbekannten erforderlich sind: Doch alle diese Daten sind mit Fehlern behaftet, mögen sie noch so gering sein, sodass es im Allgemeinen unmöglich ist, allen genau zu genügen. Nun gibt es keinen Grund, gerade sechs bestimmte dieser Daten als absolut genau zu betrachten. Nach den Grundsätzen der Wahrscheinlichkeit müssen wir vielmehr voraussetzen, dass in \SourceLeaf{246}allen Daten unterschiedslos größere oder kleinere Fehler gleichermaßen möglich sind; zudem treten im Allgemeinen geringere Fehler häufiger auf als größere: Daher entspricht eine Bahn, die sechs Daten genau genügt, von den übrigen aber mehr oder weniger abweicht, offenbar den Grundsätzen der Wahrscheinlichkeitsrechnung weniger als eine andere, die zwar auch von diesen sechs etwas abweicht, dafür aber mit den übrigen umso besser übereinstimmt. Die Untersuchung der Bahn mit der im strengen Sinne \emph{größten} Wahrscheinlichkeit hängt von der Kenntnis des Gesetzes ab, nach dem die Wahrscheinlichkeit der Fehler mit zunehmender Größe abnimmt: Diese Kenntnis hängt aber ihrerseits von so vielen vagen oder zweifelhaften Überlegungen ab --- darunter auch physiologischen ---, die sich keiner Rechnung unterwerfen lassen, dass man ein solches Gesetz in der praktischen Astronomie kaum je, wenn überhaupt, gehörig angeben kann. Gleichwohl ist die Untersuchung des Zusammenhangs zwischen diesem Gesetz und der wahrscheinlichsten Bahn, die wir nun in größter Allgemeinheit in Angriff nehmen, keineswegs als müßige Spekulation anzusehen.

\par\Needspace{6\baselineskip}\medskip
\begin{center}\hypertarget{de-native-246-article175}{}\pdfbookmark[2]{175.}{de-article-175}\textbf{175.}\end{center}
Zu diesem Zweck gehen wir von unserer besonderen Aufgabe zu einer sehr allgemeinen Untersuchung über, die sich bei jeder. Anwendung der Rechnung auf die Naturphilosophie als äußerst fruchtbar erweist. Es seien $V$, $V'$, $V''$ usw. Funktionen der Unbekannten $p$, $q$, $r$, $s$ usw., $\mu$ sei die Anzahl dieser Funktionen und $\nu$ die Anzahl der Unbekannten. Wir nehmen an, dass sich durch unmittelbare Beobachtungen die folgenden Funktionswerte ergeben haben: $V=M$, $V'=M'$, $V''=M''$ usw. Im Allgemeinen ist also die Ermittlung der Werte der Unbekannten eine unbestimmte, bestimmte oder überbestimmte Aufgabe, je nach der geltenden Beziehung $\mu<\nu$, $\mu=\nu$ oder $\mu>\nu$\footnote{Wären im dritten Fall die Funktionen $V$, $V'$, $V''$ usw. so beschaffen, dass sich $\mu+1-\nu$ oder mehr von ihnen als Funktionen der übrigen ansehen ließen, so wäre die Aufgabe hinsichtlich dieser Funktionen immer noch überbestimmt, hinsichtlich der Größen $p$, $q$, $r$, $s$ usw. aber unbestimmt: Ihre Werte ließen sich nämlich selbst dann nicht bestimmen, wenn die Werte der Funktionen $V$, $V'$, $V''$ usw. absolut genau gegeben wären: Diesen Fall schließen wir jedoch aus unserer Untersuchung aus.}.
Hier ist nur vom letzten Fall die Rede, in dem sich offenbar alle Beobachtungen nur dann exakt darstellen ließen, wenn sie sämtlich völlig fehlerfrei wären. Da dies in der Wirklichkeit nicht vorkommt, muss jedes System von Werten der Unbekannten $p$, $q$, $r$, $s$ usw. als möglich gelten, aus dem sich Werte der \SourceLeaf{247}Funktionen $M-V$, $M'-V'$, $M''-V''$ usw. ergeben, die nicht größer sind als die Grenzen der Fehler, die bei diesen Beobachtungen auftreten konnten: Das ist jedoch keineswegs so zu verstehen, als ob alle diese möglichen Systeme den gleichen Grad an Wahrscheinlichkeit hätten.

Nehmen wir zunächst an, die Umstände seien bei allen Beobachtungen so gewesen, dass kein Grund zu der Vermutung besteht, eine sei weniger genau als eine andere, oder, anders ausgedrückt, dass gleich große Fehler bei jeder Beobachtung als gleich wahrscheinlich anzusehen sind. Die Wahrscheinlichkeit, die einem beliebigen Fehler $\Delta$ zukommt, wird folglich durch eine Funktion von $\Delta$ selbst ausgedrückt, die wir mit $\varphi\Delta$ bezeichnen. Auch wenn sich diese Funktion nicht genau angeben lässt, können wir doch sagen, dass ihr Wert für $\Delta=0$ am größten sein muss, dass er für betragsgleiche Werte von $\Delta$ mit entgegengesetztem Vorzeichen in der Regel gleich ist und schließlich verschwindet, wenn man für $\Delta$ den größten Fehler oder einen größeren Wert einsetzt. Streng genommen ist $\varphi\Delta$ somit den unstetigen Funktionen zuzurechnen, und wenn wir uns für praktische Zwecke erlauben, sie durch eine analytische Funktion zu ersetzen, so muss diese so beschaffen sein, dass sie auf beiden Seiten von $\Delta=0$ gewissermaßen asymptotisch gegen $0$ konvergiert und daher jenseits dieser Grenze als tatsächlich verschwindend betrachtet werden kann. Ferner ist die Wahrscheinlichkeit, dass der Fehler zwischen den Grenzen $\Delta$ und $\Delta+\mathrm{d}\Delta$ liegt, deren Abstand die unendlich kleine Differenz $\mathrm{d}\Delta$ beträgt, durch $\varphi\Delta\, .\,\mathrm{d}\Delta$ auszudrücken; im Allgemeinen ergibt sich daher die Wahrscheinlichkeit, dass der Fehler zwischen $D$ und $D'$ liegt, aus dem Integral $\int\varphi\Delta\, .\,\mathrm{d}\Delta$, genommen von $\Delta=D$ bis $\Delta=D'$. Dieses Integral, genommen vom äußersten negativen Wert von $\Delta$ bis zum größten positiven Wert, oder allgemeiner von $\Delta=-\infty$ bis $\Delta=+\infty$, muss notwendigerweise $=1$ sein.

Nehmen wir also an, ein bestimmtes System von Werten der Größen $p$, $q$, $r$, $s$ usw. liege vor. Die Wahrscheinlichkeit, dass sich für $V$ aus der Beobachtung der Wert $M$ ergibt, wird durch $\varphi(M-V)$ ausgedrückt, nachdem man in $V$ für $p$, $q$, $r$, $s$ usw. die jeweiligen Werte eingesetzt hat; ebenso drücken $\varphi(M'-V')$, $\varphi(M''-V'')$ usw. die Wahrscheinlichkeiten aus, dass die Beobachtungen für die Funktionen $V'$, $V''$ usw. die Werte $M'$, $M''$ usw. ergeben. Da sich somit alle Beobachtungen als voneinander unabhängige Ereignisse ansehen lassen, drückt das Produkt
\[
\varphi(M-V)\, .\,\varphi(M'-V')\, .\,\varphi(M''-V'')\, .\,\text{usw.}=\Omega
\]
die Erwartung oder Wahrscheinlichkeit aus, dass sich alle diese Werte gemeinsam aus den Beobachtungen ergeben.

\Needspace{6\baselineskip}
\begin{center}\SourceLeaf{248}\pdfbookmark[2]{176.}{de-article-176}\textbf{176.}\end{center}
Ebenso wie bei beliebigen fest vorgegebenen Werten der Unbekannten jedem System von Werten der Funktionen $V$, $V'$, $V''$ usw. vor der Beobachtung eine bestimmte Wahrscheinlichkeit zukommt, so kommt umgekehrt, nachdem sich aus den Beobachtungen bestimmte Funktionswerte ergeben haben, jedem System von Werten der Unbekannten, aus dem sie hervorgegangen sein können, eine bestimmte Wahrscheinlichkeit zu: Offenbar sind diejenigen Systeme als wahrscheinlicher anzusehen, bei denen das tatsächlich eingetretene Ereignis eher zu erwarten war. Die Bestimmung dieser Wahrscheinlichkeit beruht auf folgendem Satz:

\emph{Ist unter einer Hypothese $H$ für ein bestimmtes Ereignis $E$ die Wahrscheinlichkeit $=h$, unter einer anderen Hypothese $H'$ aber, die jene ausschließt und an sich ebenso wahrscheinlich ist, die Wahrscheinlichkeit desselben Ereignisses $=h'$: Dann behaupte ich, dass nach dem tatsächlichen Eintreten des Ereignisses $E$ die Wahrscheinlichkeit, dass $H$ die wahre Hypothese war, sich zur Wahrscheinlichkeit, dass $H'$ die wahre Hypothese war, verhält wie $h$ zu $h'$}\HistoricalNoteEight{Handschriftliche Bemerkung:] Hätten die Hypothesen $H$, $H'$ an sich (d.\,h. vor dem Eintreten von $E$ oder bevor dieses Eintreten bekannt wurde), ungleiche Wahrscheinlichkeiten $\mu$, $\mu'$ gehabt, so muss man ihnen, nach dem Eintreten von $E$, Wahrscheinlichkeiten zuweisen, die den Produkten $\mu h$, $\mu' h'$ proportional sind.}.

Zum Beweis nehmen wir an, dass wir, indem wir alle Umstände unterscheiden, von denen es abhängt, ob $H$ oder $H'$ oder eine andere Hypothese zutrifft und ob das Ereignis $E$ oder ein anderes eintreten muss, ein System verschiedener Fälle erhalten. Jeder dieser Fälle ist an sich (d.\,h. solange ungewiss ist, ob das Ereignis $E$ oder ein anderes eintreten wird) als gleich wahrscheinlich anzusehen. Diese Fälle sollen sich wie folgt verteilen,
\begin{center}
\small
\begin{tabular}{c|c|c}
\shortstack{sodass darunter\\so viele Fälle sind} & \shortstack{in denen die Hypothese\\zutreffen muss} & \shortstack{unter solchen Bedingungen,\\dass das Ereignis sein muss} \\
\hline
$m$ & $H$ & $E$ \\
$n$ & $H$ & von $E$ verschieden \\
$m'$ & $H'$ & $E$ \\
$n'$ & $H'$ & von $E$ verschieden \\
$m''$ & von $H$ und $H'$ verschieden & $E$ \\
$n''$ & von $H$ und $H'$ verschieden & von $E$ verschieden
\end{tabular}
\end{center}
Dann gilt $h=\dfrac{m}{m+n}\mathpunct{\raisebox{.45ex}{,}}$ $h'=\dfrac{m'}{m'+n'}\mathpunct{\raisebox{.45ex}{;}}$ ferner hatte, bevor das Ereignis bekannt wurde, die Wahrscheinlichkeit der \SourceLeaf{249}Hypothese $H$ den Wert $=\dfrac{m+n}{m+n+m'+n'+m''+n''}\mathpunct{\raisebox{.45ex}{,}}$ nachdem das Ereignis bekannt ist und die Fälle $n$, $n'$, $n''$ aus der Menge der möglichen Fälle ausscheiden, ergibt sich für die Wahrscheinlichkeit derselben Hypothese der Wert $=\dfrac{m}{m+m'+m''}\mathpunct{\raisebox{.45ex}{;}}$ ebenso ergibt sich die Wahrscheinlichkeit der Hypothese $H'$ vor und nach dem Ereignis jeweils aus $\dfrac{m'+n'}{m+n+m'+n'+m''+n''}$ und $\dfrac{m'}{m+m'+m''}\mathpunct{:}$ Da wir also voraussetzen, dass die Hypothesen $H$ und $H'$ gleich wahrscheinlich sind, bevor das Ereignis bekannt ist, gilt $m+n=m'+n'$, woraus die Behauptung unmittelbar folgt.

Soweit wir nun annehmen, dass außer den Beobachtungen $V=M$, $V'=M'$, $V''=M''$ usw. keine weiteren Daten zur Bestimmung der Unbekannten vorliegen, und somit alle Systeme von Werten dieser Unbekannten vor diesen Beobachtungen gleich wahrscheinlich waren, ist die Wahrscheinlichkeit jedes bestimmten Systems nach diesen Beobachtungen offenbar proportional zu $\Omega$ selbst. Das ist so zu verstehen, dass die Wahrscheinlichkeit, mit der die Werte der Unbekannten jeweils zwischen den unendlich nahen Grenzen $p$ und $p+\mathrm{d}p$, $q$ und $q+\mathrm{d}q$, $r$ und $r+\mathrm{d}r$, $s$ und $s+\mathrm{d}s$ usw. liegen, durch $\lambda\Omega\,\mathrm{d}p\,\mathrm{d}q\,\mathrm{d}r\,\mathrm{d}s$ usw. ausgedrückt wird, wobei $\lambda$ eine von $p$, $q$, $r$, $s$ usw. unabhängige Konstante ist. Und zwar ist $\dfrac{1}{\lambda}$ offenbar der Wert des Integrals $\nu^{ti}$ Ordnung: $\int^{\nu}\Omega\,\mathrm{d}p\,\mathrm{d}q\,\mathrm{d}r\,\mathrm{d}s\, .\, .\, .\, .$, wobei jede der Variablen $p$, $q$, $r$, $s$ usw. von $-\infty$ bis $+\infty$ läuft.

\Needspace{6\baselineskip}
\begin{center}\hypertarget{de-native-249-article177}{}\pdfbookmark[2]{177.}{de-article-177}\textbf{177.}\end{center}
Daraus folgt unmittelbar, dass das wahrscheinlichste System von Werten der Größen $p$, $q$, $r$, $s$ usw. dasjenige ist, bei dem $\Omega$ den größten Wert annimmt. Es ist daher aus den $\nu$ Gleichungen $\frac{\mathrm{d}\Omega}{\mathrm{d}p}=0$, $\frac{\mathrm{d}\Omega}{\mathrm{d}q}=0$, $\frac{\mathrm{d}\Omega}{\mathrm{d}r}=0$, $\frac{\mathrm{d}\Omega}{\mathrm{d}s}=0$ usw. zu ermitteln. Setzt man $M-V=v$, $M'-V'=v'$, $M''-V''=v''$ usw. sowie $\frac{\mathrm{d}\varphi\Delta}{\varphi\Delta\,.\,\mathrm{d}\Delta}=\varphi'\Delta$, so nehmen diese Gleichungen die folgende Form an:
\[
\begin{gathered}
\frac{\mathrm{d}v}{\mathrm{d}p}\varphi'v+
\frac{\mathrm{d}v'}{\mathrm{d}p}\varphi'v'+
\frac{\mathrm{d}v''}{\mathrm{d}p}\varphi'v''+\text{usw.}=0\\
\frac{\mathrm{d}v}{\mathrm{d}q}\varphi'v+
\frac{\mathrm{d}v'}{\mathrm{d}q}\varphi'v'+
\frac{\mathrm{d}v''}{\mathrm{d}q}\varphi'v''+\text{usw.}=0\\
\frac{\mathrm{d}v}{\mathrm{d}r}\varphi'v+
\frac{\mathrm{d}v'}{\mathrm{d}r}\varphi'v'+
\frac{\mathrm{d}v''}{\mathrm{d}r}\varphi'v''+\text{usw.}=0\\
\frac{\mathrm{d}v}{\mathrm{d}s}\varphi'v+
\frac{\mathrm{d}v'}{\mathrm{d}s}\varphi'v'+
\frac{\mathrm{d}v''}{\mathrm{d}s}\varphi'v''+\text{usw.}=0\\
\text{usw.}
\end{gathered}
\]

Hieraus lässt sich durch Elimination eine vollständig bestimmte Lösung der Aufgabe ableiten, sobald die Beschaffenheit der Funktion $\varphi'$ bekannt ist. Da sie sich nicht a priori bestimmen lässt, gehen wir die Sache von der anderen Seite an und fragen, welche \SourceLeaf{250}Funktion der geläufige Grundsatz, dessen Vorzug allgemein anerkannt wird, eigentlich gleichsam stillschweigend voraussetzt. Man pflegt nämlich die Annahme als Axiom anzusehen, dass bei einer durch mehrere unmittelbare Beobachtungen unter gleichen Umständen und mit gleicher Sorgfalt bestimmten Größe das arithmetische Mittel aller beobachteten Werte den wahrscheinlichsten Wert ergibt, wenn schon nicht mit absoluter Strenge, so doch wenigstens näherungsweise, sodass es stets am sichersten ist, sich daran zu halten. Setzen wir also $V=V'=V''=\text{usw.}=p$, so muss allgemein $\varphi'(M-p)+\varphi'(M'-p)+\varphi'(M''-p)+\text{usw.}=0$ gelten, wenn man für $p$ den Wert $\frac{1}{\mu}(M+M'+M''+\text{usw.})$ einsetzt, für welche positive ganze Zahl $\mu$ auch steht. Nehmen wir also $M'=M''=\text{usw.}=M-\mu N$ an, so gilt allgemein, d.\,h. für jeden positiven ganzzahligen Wert von $\mu$, $\varphi'(\mu-1)N=(1-\mu)\varphi'(-N)$, woraus sich leicht ergibt, dass $\frac{\varphi'\Delta}{\Delta}$ im Allgemeinen eine konstante Größe sein muss, die wir mit $k$ bezeichnen. Daraus folgt $\log\varphi\Delta=\tfrac12 k\Delta\Delta+\text{Konst.}$ oder, wenn wir die Basis der hyperbolischen Logarithmen mit $e$ bezeichnen und $\text{Konst.}=\log\varkappa$ annehmen,
\[
\varphi\Delta=\varkappa e^{\frac12 k\Delta\Delta}.
\]
Ferner ist leicht zu sehen, dass $k$ notwendig negativ sein muss, damit $\Omega$ tatsächlich ein Maximum annehmen kann, weshalb wir $\tfrac12 k=-hh$ setzen; und da nach dem eleganten Satz, den zuerst der berühmte \textsc{Laplace} gefunden hat, das Integral $\int e^{-hh\Delta\Delta}\mathrm{d}\Delta$ von $\Delta=-\infty$ bis $\Delta=+\infty$ den Wert $=\frac{\BareRoot{\pi}}{h}\mathpunct{\raisebox{.45ex}{,}}$ annimmt (wobei $\pi$ den halben Umfang eines Kreises mit dem Radius $1$ bezeichnet), wird unsere Funktion zu
\[
\varphi\Delta=\frac{h}{\BareRoot{\pi}}e^{-hh\Delta\Delta}.
\]

\Needspace{6\baselineskip}
\begin{center}\hypertarget{de-native-250-article178}{}\pdfbookmark[2]{178.}{de-article-178}\textbf{178.}\end{center}
Die soeben gefundene Funktion kann die Wahrscheinlichkeiten der Fehler gewiss nicht mit aller Strenge ausdrücken. Da die möglichen Fehler stets auf bestimmte Grenzen beschränkt sind, müsste die Wahrscheinlichkeit größerer Fehler stets $=0$ werden, während unsere Formel immer einen endlichen Wert ergibt. Dieser Mangel, der jeder analytischen Funktion ihrer Natur nach anhaften muss, ist für alle praktischen Anwendungen ohne Belang. Der Wert unserer Funktion nimmt so rasch ab, sobald $h\Delta$ einen beträchtlichen Wert erreicht hat, dass man ihn ohne Bedenken als gleichwertig mit $0$ ansehen kann. Außerdem lässt die Natur der Sache es niemals zu, die Grenzen der Fehler selbst mit absoluter Strenge anzugeben.

\SourceLeaf{251}Die Konstante $h$ lässt sich ferner als Maß für die Genauigkeit der Beobachtungen ansehen. Die Wahrscheinlichkeit eines Fehlers $\Delta$ werde in einer Beobachtungsreihe durch $\frac{h}{\BareRoot{\pi}}e^{-hh\Delta\Delta}$ ausgedrückt, in einer anderen Reihe mehr oder weniger genauer Beobachtungen dagegen durch $\frac{h'}{\BareRoot{\pi}}e^{-h'h'\Delta\Delta}$. Die Erwartung, dass der Fehler bei einer Beobachtung der ersten Reihe zwischen den Grenzen $-\delta$ und $+\delta$ liegt, wird durch das Integral $\int\frac{h}{\BareRoot{\pi}}e^{-hh\Delta\Delta}\,\mathrm{d}\Delta$ von $\Delta=-\delta$ bis $\Delta=+\delta$ ausgedrückt. Ebenso wird die Erwartung, dass der Fehler bei einer Beobachtung der zweiten Reihe innerhalb der Grenzen $-\delta'$ und $+\delta'$ bleibt, durch das Integral $\int\frac{h'}{\BareRoot{\pi}}e^{-h'h'\Delta\Delta}\,\mathrm{d}\Delta$ von $\Delta=-\delta'$ bis $\Delta=+\delta'$ ausgedrückt. Beide Integrale sind offenbar gleich, wenn $h\delta=h'\delta'$ gilt. Ist also zum Beispiel $h'=2h$, so kann in der ersten Reihe ein doppelt so großer Fehler ebenso leicht auftreten wie ein halb so großer in der zweiten. Im gewöhnlichen Sprachgebrauch schreibt man den Beobachtungen der zweiten Reihe dann die doppelte Genauigkeit zu.

\Needspace{6\baselineskip}
\begin{center}\hypertarget{de-native-251-article179}{}\pdfbookmark[2]{179.}{de-article-179}\textbf{179.}\end{center}
Wir entwickeln nun die Folgerungen aus diesem Gesetz. Damit das Produkt $\Omega=h^\mu\pi^{-\frac{1}{2}\mu}e^{-hh(vv+v'v'+v''v''+\mathord{.}\,\mathord{.})}$ ein Maximum wird, muss offenbar die Summe $vv+v'v'+v''v''+\mathord{.}\,\mathord{.}$ ein Minimum werden. \emph{Das wahrscheinlichste System von Werten für die Unbekannten $p$, $q$, $r$, $s$ usw. ist demnach dasjenige, bei dem die Quadrate der Differenzen zwischen den beobachteten und den berechneten Werten der Funktionen $V$, $V'$, $V''$ usw. die kleinste Summe ergeben,} sofern bei allen Beobachtungen derselbe Genauigkeitsgrad vorauszusetzen ist.

Dieses Prinzip findet bei allen Anwendungen der Mathematik auf die Naturphilosophie sehr häufig Verwendung. Es soll überall mit demselben Recht als Axiom gelten, mit dem das arithmetische Mittel aus mehreren beobachteten Werten ein und derselben Größe als ihr wahrscheinlichster Wert angenommen wird.

Das Prinzip lässt sich nun ohne Schwierigkeit auf Beobachtungen von \emph{ungleicher} Genauigkeit ausdehnen. Das Maß der Genauigkeit der Beobachtungen, aus denen $V=M$, $V'=M'$, $V''=M''$ usw. gefunden wurden, werde der Reihe nach durch $h$, $h'$, $h''$ usw. ausgedrückt. Man nehme also an, dass Fehler, die diesen Größen umgekehrt proportional sind, bei diesen Beobachtungen ebenso leicht auftreten konnten. Das ist offenbar gleichbedeutend damit, dass durch Beobachtungen gleicher Genauigkeit (mit dem Maß $=1$) für die Funktionen $hV$, $h'V'$, $h''V''$ usw. unmittelbar die Werte $=hM$, $h'M'$, $h''M''$ usw. gefunden worden wären. \SourceLeaf{252}Das wahrscheinlichste System von Werten für die Größen $p$, $q$, $r$, $s$ usw. ist daher dasjenige, bei dem die Summe $hhvv+h'h'v'v'+h''h''v''v''+\text{usw.}$, also \emph{die Summe der Quadrate der Differenzen zwischen den tatsächlich beobachteten und den berechneten Werten, wobei jede Differenz mit der Zahl multipliziert wird, die den Grad der Genauigkeit misst, ein Minimum wird.} Dabei brauchen sich die Funktionen $V$, $V'$, $V''$ usw. nicht einmal auf gleichartige Größen zu beziehen. Sie können auch verschiedenartige Größen darstellen (zum Beispiel Bogensekunden und Zeitsekunden), sofern sich das Verhältnis der Fehler abschätzen lässt, die bei den einzelnen Beobachtungen ebenso leicht auftreten konnten.

\Needspace{6\baselineskip}
\begin{center}\hypertarget{de-native-252-article180}{}\pdfbookmark[2]{180.}{de-article-180}\textbf{180.}\end{center}
Das im vorigen Artikel dargelegte Prinzip hat auch den Vorteil, dass sich die numerische Bestimmung der Unbekannten auf einen sehr einfachen Algorithmus zurückführen lässt, wenn die Funktionen $V$, $V'$, $V''$ usw. linear sind. Wir setzen voraus, dass gilt
\[
\begin{gathered}
M-V=v=-m+ap+bq+cr+ds+\text{usw.}\\
M'-V'=v'=-m'+a'p+b'q+c'r+d's+\text{usw.}\\
M''-V''=v''=-m''+a''p+b''q+c''r+d''s+\text{usw.}\\
\text{usw.,}
\end{gathered}
\]
und setzen
\[
\begin{gathered}
av+a'v'+a''v''+\text{usw.}=P\\
bv+b'v'+b''v''+\text{usw.}=Q\\
cv+c'v'+c''v''+\text{usw.}=R\\
dv+d'v'+d''v''+\text{usw.}=S\\
\text{usw.}
\end{gathered}
\]
Dann lauten die $\nu$ Gleichungen aus Artikel 177, aus denen die Werte der Unbekannten zu bestimmen sind, offenbar
\[
P=0,\qquad Q=0,\qquad R=0,\qquad S=0\quad\text{usw.,}
\]
sofern wir die Beobachtungen als gleich gut voraussetzen. Im vorigen Artikel haben wir gezeigt, wie sich die übrigen Fälle auf diesen zurückführen lassen. Es liegen also ebenso viele lineare Gleichungen vor, wie Unbekannte zu bestimmen sind. Ihre Werte lassen sich durch gewöhnliche Elimination gewinnen.

Sehen wir nun, ob diese Elimination stets möglich ist oder ob die \SourceLeaf{253}Lösung mitunter unbestimmt oder sogar unmöglich werden kann. Aus der Theorie der Elimination ist bekannt, dass der zweite oder dritte Fall dann eintritt, wenn sich nach Weglassen einer der Gleichungen $P=0$, $Q=0$, $R=0$, $S=0$ usw. aus den übrigen eine Gleichung bilden lässt, die entweder mit der weggelassenen übereinstimmt oder ihr widerspricht. Gleichbedeutend damit ist, dass sich eine lineare Funktion angeben lässt
\[
\alpha P+\beta Q+\gamma R+\delta S+\text{usw.,}
\]
die identisch $=0$ oder zumindest von allen Unbekannten $p$, $q$, $r$, $s$ usw. unabhängig ist. Wir nehmen daher an, dass $\alpha P+\beta Q+\gamma R+\delta S+\text{usw.}=\varkappa$ gilt. Unmittelbar ergibt sich die Identität
\[
\begin{aligned}
&(v+m)v+(v'+m')v'+(v''+m'')v''+\text{usw.}\\
&\qquad=pP+qQ+rR+sS+\text{usw.}
\end{aligned}
\]
Nehmen wir nun an, dass durch die Substitutionen $p=\alpha x$, $q=\beta x$, $r=\gamma x$, $s=\delta x$ usw. die Funktionen $v$, $v'$, $v''$ usw. der Reihe nach in $-m+\lambda x$, $-m'+\lambda'x$, $-m''+\lambda''x$ usw. übergehen, so ergibt sich offenbar die Identität
\[
\begin{aligned}
&(\lambda\lambda+\lambda'\lambda'+\lambda''\lambda''+\text{usw.})xx\\
&\qquad-(\lambda m+\lambda'm'+\lambda''m''+\text{usw.})x=\varkappa x,
\end{aligned}
\]
das heißt, es gilt $\lambda\lambda+\lambda'\lambda'+\lambda''\lambda''+\text{usw.}=0$, $\varkappa+\lambda m+\lambda'm'+\lambda''m''+\text{usw.}=0$. Daraus folgt notwendig $\lambda=0$, $\lambda'=0$, $\lambda''=0$ usw. sowie $\varkappa=0$. Alle Funktionen $V$, $V'$, $V''$ usw. sind also so beschaffen, dass sich ihre Werte nicht ändern, wenn die Größen $p$, $q$, $r$, $s$ usw. beliebige Zuwächse oder Abnahmen erhalten, die den Zahlen $\alpha$, $\beta$, $\gamma$, $\delta$ usw. proportional sind. Fälle dieser Art gehören, wie bereits oben bemerkt, nicht hierher, da sich die Unbekannten offenbar selbst dann nicht bestimmen ließen, wenn die wahren Werte der Funktionen $V$, $V'$, $V''$ usw. gegeben wären.

Alle übrigen Fälle, in denen die Funktionen $V$, $V'$, $V''$ usw. nicht linear sind, lassen sich leicht auf den hier betrachteten Fall zurückführen. Es bezeichnen $\pi$, $\chi$, $\rho$, $\sigma$ usw. die Näherungswerte der Unbekannten $p$, $q$, $r$, $s$ usw. (die man leicht erhält, wenn man von den $\mu$ Gleichungen $V=M$, $V'=M'$, $V''=M''$ usw. zunächst nur $\nu$ verwendet). An die Stelle der Unbekannten setzen wir neue Unbekannte $p'$, $q'$, $r'$, $s'$ usw., indem wir $p=\pi+p'$, $q=\chi+q'$, $r=\rho+r'$, $s=\sigma+s'$ usw. setzen. Die Werte dieser neuen Unbekannten werden offenbar so klein sein, dass man ihre Quadrate und Produkte vernachlässigen kann. Dadurch werden die Gleichungen unmittelbar linear. Ergeben sich nach Abschluss der Rechnung wider Erwarten Werte der Unbekannten $p'$, $q'$, $r'$, $s'$ usw. \SourceLeaf{254}von solcher Größe, dass es bedenklich erscheint, die Quadrate und Produkte vernachlässigt zu haben, so lässt sich die Schwierigkeit durch Wiederholung desselben Verfahrens leicht beheben, wobei man anstelle von $\pi$, $\chi$, $\rho$, $\sigma$ usw. die korrigierten Werte von $p$, $q$, $r$, $s$ usw. einsetzt.

\Needspace{6\baselineskip}
\begin{center}\hypertarget{de-native-254-article181}{}\pdfbookmark[2]{181.}{de-article-181}\textbf{181.}\end{center}
Gibt es also nur eine Unbekannte $p$ und hat man zur Bestimmung dieser Unbekannten die Werte der Funktionen $ap+n$, $a'p+n'$, $a''p+n''$ usw. durch gleich genaue Beobachtungen jeweils als $=M$, $M'$, $M''$ usw. ermittelt, so ist der wahrscheinlichste Wert von $p$
\[
=\frac{am+a'm'+a''m''+\text{usw.}}{aa+a'a'+a''a''+\text{usw.}}=A,
\]
wobei $m$, $m'$, $m''$ usw. jeweils für $M-n$, $M'-n'$, $M''-n''$ usw. stehen.

Um abzuschätzen, welcher Grad an Präzision bei diesem Wert zu erwarten ist, nehmen wir an, dass die Wahrscheinlichkeit eines Beobachtungsfehlers $\Delta$ durch $\frac{h}{\BareRoot{\pi}}e^{-hh\Delta\Delta}$ gegeben ist. Die Wahrscheinlichkeit dafür, dass der wahre Wert von $p$ $=A+p'$ ist, ist daher proportional zur Funktion
\[
e^{-hh((ap-m)^2+(a'p-m')^2+(a''p-m''^2+\text{usw.})},
\]
wenn man $p$ durch $A+p'$ ersetzt. Der Exponent dieser Funktion lässt sich auf die Form $-hh(aa+a'a'+a''a''+\text{usw.})(pp-2pA+B)$ bringen, wobei $B$ von $p$ unabhängig ist. Die Funktion selbst ist daher proportional zu
\[
e^{-hh(aa+a'a'+a''a''+\text{usw.})p'p'}.
\]
Dem Wert $A$ ist also derselbe Grad an Präzision zuzuschreiben, als hätte man ihn durch eine unmittelbare Beobachtung gefunden, deren Präzision sich zu der der ursprünglichen Beobachtungen wie $h\BareRoot{(aa+a'a'+a''a''+\text{usw.})}$ zu $h$ oder wie $\BareRoot{(aa+a'a'+a''a''+\text{usw.})}$ zu $1$ verhält.

\Needspace{6\baselineskip}
\begin{center}\hypertarget{de-native-254-article182}{}\pdfbookmark[2]{182.}{de-article-182}\textbf{182.}\end{center}
Bevor wir untersuchen, welcher Grad an Präzision den Werten mehrerer Unbekannter zuzuschreiben ist, müssen wir die Funktion $vv+v'v'+v''v''+\text{usw.}$ genauer betrachten. Wir bezeichnen sie mit $W$.

I. Wir setzen $\tfrac12\frac{\mathrm{d}W}{\mathrm{d}p}=p'
=\lambda+\alpha p+\beta q+\gamma r+\delta s+\text{usw.}$ und $W-\frac{p'p'}{\alpha}=W'$. \SourceLeaf{255}Dann gilt offenbar $p'=P$. Wegen $\frac{\mathrm{d}W'}{\mathrm{d}p}=\frac{\mathrm{d}W}{\mathrm{d}p}
-\frac{2p'}{\alpha}\cdot\frac{\mathrm{d}p'}{\mathrm{d}p}=0$ ist die Funktion $W'$ von $p$ unabhängig. Der Koeffizient $\alpha=aa+a'a'+a''a''+\text{usw.}$ ist offensichtlich stets positiv.

II. Ebenso setzen wir $\tfrac12\cdot\frac{\mathrm{d}W'}{\mathrm{d}q}=q'
=\lambda'+\beta'q+\gamma'r+\delta's+\text{usw.}$ und $W'-\frac{q'q'}{\beta'}=W''$. Dann gilt $q'=\tfrac12\cdot\frac{\mathrm{d}W}{\mathrm{d}q}
-\frac{p'}{\alpha}\cdot\frac{\mathrm{d}p'}{\mathrm{d}q}
=Q-\frac{\beta}{\alpha}\cdot p'$ und außerdem $\frac{\mathrm{d}W''}{\mathrm{d}q}=0$, woraus folgt, dass die Funktion $W''$ sowohl von $p$ als auch von $q$ unabhängig ist. Das würde nicht gelten, wenn $\beta'=0$ möglich wäre. Offenbar geht aber $W'$ aus $vv+v'v'+v''v''+\text{usw.}$ hervor, indem man $p$ aus $v$, $v'$, $v''$ usw. mithilfe der Gleichung $p'=0$ eliminiert. Somit ist $\beta'$ die Summe der Koeffizienten von $qq$ in $vv$, $v'v'$, $v''v''$ usw. nach dieser Elimination. Die einzelnen Koeffizienten sind selbst Quadrate und können nur in dem oben ausgeschlossenen Fall zugleich verschwinden, in dem die Unbekannten unbestimmt bleiben. Folglich muss $\beta'$ positiv sein.

III. Setzen wir wiederum $\tfrac12\cdot\frac{dW''}{dr}=r'
=\lambda''+\gamma''r+\delta''s+\text{usw.}$ und $W''-\frac{r'r'}{\gamma''}=W'''$, so gilt $r'=R-\frac{\gamma}{\alpha}p'-\frac{\gamma'}{\beta'}q'$, und $W'''$ ist von $p$, $q$ und $r$ unabhängig. Wie in II lässt sich auch hier zeigen, dass der Koeffizient $\gamma''$ notwendig positiv ist. Denn man sieht leicht, dass $\gamma''$ die Summe der Koeffizienten von $rr$ in $vv$, $v'v'$, $v''v''$ usw. ist, nachdem $p$ und $q$ mithilfe der Gleichungen $p'=0$, $q'=0$ aus $v$, $v'$, $v''$ usw. eliminiert worden sind.

IV. Setzt man ebenso $\tfrac12\frac{dW'''}{ds}=s'
=\lambda'''+\delta'''s+\text{usw.}$ und $W^{\mathrm{IV}}=W'''-\frac{s's'}{\delta'''}$, so gilt $s'=S-\frac{\delta}{\alpha}p'-\frac{\delta'}{\beta'}q'-\frac{\delta''}{\gamma''}r'$. Dabei ist $W^{\mathrm{IV}}$ von $p$, $q$, $r$, $s$ unabhängig, und $\delta'''$ ist positiv.

V. Gibt es neben $p$, $q$, $r$, $s$ noch weitere Unbekannte, so lässt sich das Verfahren in gleicher Weise fortsetzen. Schließlich erhält man
\[
W=\frac{1}{\alpha}p'p'+\frac{1}{\beta'}q'q'+\frac{1}{\gamma''}r'r'
+\frac{1}{\delta'''}s's'+\text{usw.}+\text{Konst.},
\]
wobei alle Koeffizienten $\alpha$, $\beta'$, $\gamma''$, $\delta'''$ usw. positiv sind.

VI. Die Wahrscheinlichkeit eines Systems bestimmter Werte für die Größen $p$, $q$, $r$, $s$ usw. ist nun proportional\HistoricalNoteEight{Handschriftliche Bemerkung:] \emph{Gleich} [dem Produkt] der Funktion[\quad\raisebox{.65ex}{.}
\[
e^{-hh\left(\frac{1}{\alpha}p'p'+\frac{1}{\beta'}q'q'+\frac{1}{\gamma''}r'r'+\frac{1}{\delta'''}s's'+\text{usw.}\right)}
\]
mit dem konstanten Faktor]
$\frac{h^\nu\BareRoot{(\alpha\beta'\gamma''\delta'''\ldots)}}{(\BareRoot{\pi})^\nu}e^{-hh\,\text{Konst.}}$,
wobei Konst. den letzten, konstanten Teil von $W$ bezeichnet.}
 zur Funktion $e^{-hhW}$.
\SourceLeaf{256}Lässt man also den Wert von $p$ unbestimmt, so ist die Wahrscheinlichkeit eines Systems bestimmter Werte für die übrigen Größen proportional zum Integral $\int e^{-hhW}\mathrm{d}p$ von $p=-\infty$ bis $p=+\infty$. Nach dem Satz des berühmten \textsc{Laplace} erhält man dafür
\[
=h^{-1}\alpha^{-\frac12}\pi^{\frac12}
e^{-hh\left(\frac{1}{\beta'}q'q'+\frac{1}{\gamma''}r'r'+\frac{1}{\delta'''}s's'+\text{usw.}\right)};
\]
Diese Wahrscheinlichkeit ist also proportional zur Funktion $e^{-hhW'}$.
Behandelt man ebenso zusätzlich $q$ als unbestimmt, so ist die Wahrscheinlichkeit eines Systems bestimmter Werte für $r$, $s$ usw. proportional zum Integral $\int e^{-hhW'}\mathrm{d}q$ von $q=-\infty$ bis $q=+\infty$. Man erhält dafür
\[
=h^{-1}{\beta'}^{-\frac12}\pi^{\frac12}
e^{-hh\left(\frac{1}{\gamma''}r'r'+\frac{1}{\delta'''}s's'+\text{usw.}\right)},
\]
Die Wahrscheinlichkeit ist somit proportional zur Funktion $e^{-hhW''}$. Betrachtet man in ganz gleicher Weise auch $r$ als unbestimmt, so ist die Wahrscheinlichkeit bestimmter Werte für die übrigen Größen $s$ usw. proportional zur Funktion $e^{-hhW'''}$, und so weiter. Nehmen wir vier Unbekannte an. Derselbe Schluss gilt auch, wenn es mehr oder weniger sind. Der wahrscheinlichste Wert von $s$ ist dann
$=-\frac{\lambda'''}{\delta'''}\mathpunct{\raisebox{.45ex}{,}}$
und die Wahrscheinlichkeit, dass dieser Wert vom wahren Wert um $\sigma$ abweicht, ist proportional zur Funktion $e^{-hh\delta'''\sigma\sigma}$. Daraus schließen wir, dass das dieser Bestimmung zuzuschreibende Maß der relativen Präzision durch $\BareRoot{\delta'''}$ gegeben ist, wenn man das Maß der Präzision der ursprünglichen Beobachtungen $=1$ setzt.

\Needspace{6\baselineskip}
\begin{center}\hypertarget{de-native-256-article183}{}\pdfbookmark[2]{183.}{de-article-183}\textbf{183.}\end{center}
Mit dem Verfahren des vorigen Artikels lässt sich das Maß der Präzision nur für die Unbekannte bequem ausdrücken, der bei der Elimination der letzte Platz zugewiesen wurde. Um diese Schwierigkeit zu umgehen, empfiehlt es sich, den Koeffizienten $\delta'''$ anders auszudrücken. Aus den Gleichungen
\[
\begin{aligned}
P&=p'\\
Q&=q'+\frac{\beta}{\alpha}p'\\
R&=r'+\frac{\gamma'}{\beta'}q'+\frac{\gamma}{\alpha}p'\\
S&=s'+\frac{\delta''}{\gamma''}r'+\frac{\delta'}{\beta'}q'+\frac{\delta}{\alpha}p'
\end{aligned}
\]
folgt, dass sich $p'$, $q'$, $r'$, $s'$ durch $P$, $Q$, $R$, $S$ in folgender Form ausdrücken lassen
\SourceLeaf{257}
\[
\begin{aligned}
p'&=P\\
q'&=Q+\mathfrak{A}P\\
r'&=R+\mathfrak{B}'Q+\mathfrak{A}'P\\
s'&=S+\mathfrak{C}''R+\mathfrak{B}''Q+\mathfrak{A}''P,
\end{aligned}
\]
wobei $\mathfrak{A}$, $\mathfrak{A}'$, $\mathfrak{B}'$, $\mathfrak{A}''$, $\mathfrak{B}''$, $\mathfrak{C}''$ bestimmte Größen sind. Beschränken wir die Zahl der Unbekannten auf vier, so ergibt sich damit
\[
s=-\frac{\lambda'''}{\delta'''}+\frac{\mathfrak{A}''}{\delta'''}P
+\frac{\mathfrak{B}''}{\delta'''}Q+\frac{\mathfrak{C}''}{\delta'''}R
+\frac{1}{\delta'''}S.
\]
Daraus ziehen wir den folgenden Schluss. Die wahrscheinlichsten Werte der Unbekannten $p$, $q$, $r$, $s$ usw. sind durch Elimination aus den Gleichungen $P=0$, $Q=0$, $R=0$, $S=0$ usw. zu gewinnen. Betrachtet man nun $P$, $Q$, $R$, $S$ usw. vorübergehend als unbestimmt, so liefert dasselbe Eliminationsverfahren offenbar lineare Ausdrücke für die Unbekannten in $P$, $Q$, $R$, $S$ usw. Man erhält also
\[
\begin{gathered}
\begin{aligned}
p&=L+AP+BQ+CR+DS+\text{usw.}\\
q&=L'+A'P+B'Q+C'R+D'S+\text{usw.}\\
r&=L''+A''P+B''Q+C''R+D''S+\text{usw.}\\
s&=L'''+A'''P+B'''Q+C'''R+D'''S+\text{usw.}
\end{aligned}\\
\text{usw.}
\end{gathered}
\]
Damit sind die wahrscheinlichsten Werte von $p$, $q$, $r$, $s$ usw. offenbar jeweils $L$, $L'$, $L''$, $L'''$ usw. Das Maß der Präzision, das diesen Bestimmungen zuzuschreiben ist, wird jeweils durch
$\BareRoot{\dfrac{1}{A}}\mathpunct{\raisebox{.45ex}{,}}$
$\BareRoot{\dfrac{1}{B'}}\mathpunct{\raisebox{.45ex}{,}}$
$\BareRoot{\dfrac{1}{C''}}\mathpunct{\raisebox{.45ex}{,}}$
$\BareRoot{\dfrac{1}{D'''}}$ usw. ausgedrückt, wenn man die Präzision der ursprünglichen Beobachtungen $=1$ setzt. Was wir bereits für die Bestimmung der Unbekannten $s$ gezeigt haben (für die $\dfrac{1}{\delta'''}$ dem Koeffizienten $D'''$ entspricht), lässt sich allein durch Vertauschen der Unbekannten auf alle übrigen übertragen.%
\HistoricalUnmarkedNote{[Handschriftliche Bemerkung:] Betragen die Grade der Präzision der Größen $a$, $b$, $c$ usw. jeweils $\alpha$, $\beta$, $\gamma$ usw., so beträgt der Grad der Präzision der Größe $x=a+b+c+\text{usw.}$ $\dfrac{1}{\BareRoot{\left(\dfrac{1}{\alpha\alpha}+\dfrac{1}{\beta\beta}+\dfrac{1}{\gamma\gamma}+\text{usw.}\right)}}\mathpunct{\cdot}$}

\Needspace{6\baselineskip}
\begin{center}\hypertarget{de-native-257-article184}{}\pdfbookmark[2]{184.}{de-article-184}\textbf{184.}\end{center}
Um die vorangegangenen Untersuchungen an einem Beispiel zu veranschaulichen, nehmen wir an, dass Beobachtungen von vermutlich gleicher Präzision zu den Gleichungen
\[
\begin{aligned}
p-q+2r&=3\\
3p+2q-5r&=5\\
4p+q+4r&=21,
\end{aligned}
\]
geführt haben und dass \SourceLeaf{258}eine vierte Beobachtung, der nur die halbe Präzision zuzuschreiben ist, die Gleichung
\[
-2p+6q+6r=28.
\]
ergeben hat. Wir ersetzen daher die letzte Gleichung durch
\[
-p+3q+3r=14
\]
und nehmen an, dass sie aus einer Beobachtung von derselben Präzision wie die vorangegangenen hervorgegangen ist. Damit ergibt sich
\[
\begin{aligned}
P&=27p+6q-88\\
Q&=6p+15q+r-70\\
R&=q+54r-107,
\end{aligned}
\]
und daraus durch Elimination
\[
\begin{aligned}
19899p&=49154+809P-324Q+6R\\
737q&=2617-12P+54Q-R\\
6633r&=12707+2P-9Q+123R.
\end{aligned}
\]
Die wahrscheinlichsten Werte der Unbekannten sind also
\[
\begin{aligned}
p&=2{,}470\\
q&=3{,}551\\
r&=1{,}916,
\end{aligned}
\]
und die diesen Bestimmungen zuzuschreibende relative Präzision beträgt, wenn man die Präzision der ursprünglichen Beobachtungen $=1$ setzt,
\[
\begin{aligned}
\text{für }p\quad .\,.\,.\,.\quad &\BareRoot{\frac{19899}{809}}=4{,}96\\[4pt]
\text{für }q\quad .\,.\,.\,.\quad &\BareRoot{\frac{737}{54}}=3{,}69\\[4pt]
\text{für }r\quad .\,.\,.\,.\quad &\BareRoot{\frac{2211}{41}}=7{,}34.
\end{aligned}
\]

\Needspace{6\baselineskip}
\begin{center}\hypertarget{de-native-258-article185}{}\pdfbookmark[2]{185.}{de-article-185}\textbf{185.}\end{center}
Der bisher behandelte Gegenstand könnte Anlass zu mehreren eleganten analytischen Untersuchungen geben. Darauf gehen wir hier nicht näher ein, damit wir uns nicht zu weit von unserem Vorhaben entfernen. Aus demselben Grund müssen wir die Darstellung der Verfahren, mit denen sich die numerische Rechnung auf einen leichter handhabbaren Algorithmus zurückführen lässt, einer anderen Gelegenheit vorbehalten. Eine einzige Bemerkung sei hier gestattet. Ist die Zahl der \SourceLeaf{259}vorgelegten Funktionen oder Gleichungen beträchtlich, so wird die Rechnung vor allem deshalb etwas mühsamer, weil die Koeffizienten, mit denen die ursprünglichen Gleichungen multipliziert werden müssen, um $P$, $Q$, $R$, $S$ usw. zu erhalten, meist unhandliche Dezimalbrüche enthalten. Erscheint es in diesem Fall nicht lohnend, diese Multiplikationen mithilfe von Logarithmentafeln so genau wie möglich auszuführen, genügt es in den meisten Fällen, anstelle dieser Multiplikatoren andere zu verwenden, mit denen es sich leichter rechnen lässt und die nur wenig von ihnen abweichen. Diese Vereinfachung kann nur dann merkliche Fehler verursachen, wenn das Maß der Präzision bei der Bestimmung der Unbekannten erheblich kleiner ausfällt als die Präzision der ursprünglichen Beobachtungen.

\Needspace{6\baselineskip}
\begin{center}\hypertarget{de-native-259-article186}{}\pdfbookmark[2]{186.}{de-article-186}\textbf{186.}\end{center}
Im Übrigen lässt sich der Grundsatz, dass die Quadrate der Differenzen zwischen den beobachteten und den berechneten Größen eine möglichst kleine Summe ergeben sollen, auch unabhängig von der Wahrscheinlichkeitsrechnung in folgender Weise betrachten.

Ist die Zahl der Unbekannten gleich der Zahl der voneinander unabhängigen beobachteten Größen, so lassen sich die Unbekannten so bestimmen, dass sie den Beobachtungen genau genügen. Ist die Zahl der Unbekannten dagegen kleiner, so ist eine vollkommen genaue Übereinstimmung insoweit unerreichbar, als die Beobachtungen keine absolute Präzision haben. In diesem Fall müssen wir also die bestmögliche Übereinstimmung anstreben oder, anders gesagt, die Differenzen möglichst klein machen. Dieser Begriff ist jedoch von Natur aus etwas unbestimmt. Ein System von Werten für die Unbekannten, das \emph{alle} Differenzen jeweils kleiner macht als ein anderes, verdient zweifellos den Vorzug. Gleichwohl bleibt die Wahl zwischen zwei Systemen, von denen das eine für manche Beobachtungen eine bessere Übereinstimmung liefert und das andere für andere, in gewissem Maße unserem Ermessen überlassen. Offenbar lassen sich unzählige verschiedene Grundsätze angeben, durch die die erste Bedingung erfüllt wird. Bezeichnen wir die Differenzen zwischen Beobachtung und Rechnung mit $\Delta$, $\Delta'$, $\Delta''$ usw. Die erste Bedingung ist sowohl erfüllt, wenn $\Delta\Delta+\Delta'\Delta'+\Delta''\Delta''+\text{usw.}$ minimal wird (darin besteht unser Grundsatz), als auch, wenn $\Delta^4+\Delta'^4+\Delta''^4+\text{usw.}$ oder $\Delta^6+\Delta'^6+\Delta''^6+\text{usw.}$ oder allgemein die Summe der Potenzen mit einem beliebigen geraden Exponenten ein Minimum annimmt. Von all diesen Grundsätzen ist jedoch unserer der einfachste, da die übrigen zu äußerst verwickelten Rechnungen führen würden. Unseren Grundsatz, den wir bereits seit 1795 anwenden, hat kürzlich auch der angesehene \textsc{Legendre} in seinem Werk \emph{Nouvelles méthodes pour la
\SourceLeaf{260}détermination des orbites des comètes, Paris} 1806 ausgesprochen. Dort sind mehrere weitere Eigenschaften dieses Grundsatzes dargelegt, die wir hier der Kürze halber übergehen.

Wählten wir eine Potenz mit einem unendlich großen geraden Exponenten, so gelangten wir zu dem System, in dem die größten Differenzen möglichst klein werden.

Zur Lösung linearer Gleichungen, deren Zahl größer ist als die Zahl der Unbekannten, verwendet der berühmte \textsc{Laplace} einen anderen Grundsatz, den schon der angesehene \textsc{Boscovich} vorgeschlagen hatte. Die Differenzen selbst, alle mit positivem Vorzeichen genommen, sollen die kleinste Summe ergeben. Es lässt sich leicht zeigen, dass ein allein nach diesem Grundsatz ermitteltes System von Werten für die Unbekannten notwendigerweise\footnote{Ausgenommen sind Sonderfälle, in denen die Lösung in gewissem Maße unbestimmt bleibt.} ebenso vielen der gegebenen Gleichungen exakt genügen muss, wie es Unbekannte gibt. Die übrigen Gleichungen kommen also nur insoweit in Betracht, als sie \emph{die Wahl mitbestimmen}. Gehört etwa die Gleichung $V=M$ zu denen, die nicht erfüllt sind, so bliebe das nach diesem Grundsatz gefundene System von Werten unverändert, selbst wenn anstelle von $M$ irgendein anderer Wert $N$ beobachtet worden wäre, vorausgesetzt, dass bei der Bezeichnung $n$ für den berechneten Wert die Differenzen $M-n$ und $N-n$ dasselbe Vorzeichen haben. Der berühmte \textsc{Laplace} schränkt diesen Grundsatz allerdings durch eine zusätzliche Bedingung etwas ein. Er verlangt, dass die Summe der Differenzen selbst bei unveränderten Vorzeichen $=0$ wird. Daraus folgt, dass die Zahl der genau erfüllten Gleichungen um eins kleiner wird als die Zahl der Unbekannten. Unsere vorherige Beobachtung gilt dennoch weiterhin, sofern mindestens zwei Unbekannte vorliegen.

\Needspace{6\baselineskip}
\begin{center}\hypertarget{de-native-260-article187}{}\pdfbookmark[2]{187.}{de-article-187}\textbf{187.}\end{center}
Wir kehren von diesen allgemeinen Untersuchungen zu der besonderen Aufgabe
zurück, derentwegen wir sie angestellt haben. Bevor wir eine Bahn aus mehr
Beobachtungen als unbedingt nötig möglichst genau bestimmen können, muss
bereits eine Näherungsbestimmung vorliegen, die von allen gegebenen
Beobachtungen nur wenig abweicht. Gesucht sind die Korrekturen, die an
diesen Näherungselementen noch anzubringen sind, um eine möglichst genaue
Übereinstimmung zu erzielen. Da man annehmen darf, dass diese Korrekturen
so \SourceLeaf{261}klein ausfallen, dass ihre Quadrate und Produkte vernachlässigt
werden können, lassen sich die daraus folgenden Änderungen der berechneten
geozentrischen Örter des Himmelskörpers mit den Differentialformeln aus
Abschnitt II des ersten Buches berechnen. Die mit den gesuchten korrigierten
Elementen berechneten Örter werden somit durch lineare Funktionen der
Korrekturen an den Elementen dargestellt. Der Vergleich mit den beobachteten
Örtern nach den oben dargelegten Grundsätzen führt zur Bestimmung der
wahrscheinlichsten Werte. Diese Rechenschritte sind so einfach, dass sie
keiner weiteren Erläuterung bedürfen. Es liegt auf der Hand, dass man
beliebig viele Beobachtungen heranziehen kann, wie weit sie auch
auseinanderliegen. --- Dasselbe Verfahren lässt sich auch zur Korrektur
\emph{parabolischer} Kometenbahnen verwenden, wenn eine längere
Beobachtungsreihe vorliegt und eine möglichst gute Übereinstimmung
verlangt wird.

\Needspace{6\baselineskip}
\begin{center}\hypertarget{de-native-261-article188}{}\pdfbookmark[2]{188.}{de-article-188}\textbf{188.}\end{center}
Das vorige Verfahren eignet sich vor allem für Fälle, in denen höchste
Genauigkeit erwünscht ist. Sehr oft kann man jedoch ohne Bedenken etwas
Genauigkeit preisgeben, wenn sich dadurch die Rechnung erheblich abkürzen
lässt. Das gilt besonders dann, wenn die Beobachtungen noch keinen langen
Zeitraum umfassen und daher an eine, wenn man so sagen darf, endgültige
Bahnbestimmung noch nicht zu denken ist. In solchen Fällen lässt sich
das folgende Verfahren mit beträchtlichem Gewinn anwenden.

Man wähle aus allen Beobachtungen zwei vollständige Örter $L$ und $L'$ aus
und berechne für die entsprechenden Zeitpunkte aus den Näherungselementen
die Entfernungen des Himmelskörpers von der Erde. Dann stelle man für
diese Entfernungen drei Hypothesen auf. In der ersten behalte man die
berechneten Werte bei, in der zweiten ändere man die erste Entfernung, in
der dritten die zweite. Beide Änderungen kann man nach Belieben so wählen,
dass sie der Unsicherheit entsprechen, die man bei den jeweiligen
Entfernungen noch vermutet. Unter den drei Hypothesen in der folgenden
Übersicht
\begin{center}
\begingroup
\setlength{\tabcolsep}{4pt}
\GaussNewcommand{\arraystretch}{1.3}
\begin{tabular}{|l|c|c|c|}
\hline
 & Hyp. I & Hyp. II & Hyp. III\\
\hline
Entfernung\footnotemark\ für den ersten Ort & $D$ & $D+\delta$ & $D$\\
Entfernung für den zweiten Ort & $D'$ & $D'$ & $D'+\delta'$\\
\hline
\end{tabular}
\endgroup
\end{center}
\footnotetext{Noch bequemer ist es, anstelle der Entfernungen selbst die Logarithmen der verkürzten Entfernungen zu verwenden.}
\noindent\SourceLeaf{262}berechne man aus den beiden
Örtern $L,L'$ nach den im ersten Buch erläuterten Verfahren drei Systeme
von Elementen. Aus jedem dieser Systeme berechne man dann die geozentrischen
Örter des Himmelskörpers zu den Zeitpunkten aller übrigen Beobachtungen.
Sie seien wie folgt bezeichnet, wobei die einzelnen Längen und Breiten
beziehungsweise Rektaszensionen und Deklinationen gesondert bezeichnet werden.
\begin{center}
\begin{tabular}{@{}l@{\quad}l@{\quad}l@{\quad}l@{\quad}l@{}}
\makebox[12.8em][l]{im ersten System\hfill .\,.\,.\,.\,.\,.} & $M$, & $M'$, & $M''$ & usw.\\[.3em]
\makebox[12.8em][l]{im zweiten System\hfill .\,.\,.\,.\,.} & $M+a$, & $M'+a'$, & $M''+a''$ & usw.\\[.3em]
\makebox[12.8em][l]{im dritten System\hfill .\,.\,.\,.\,.\,.\,.} & $M+\beta$, & $M'+\beta'$, & $M''+\beta''$ & usw.
\end{tabular}
\end{center}
\noindent Ferner seien die entsprechenden beobachteten Örter
\begin{center}
\begin{tabular}{@{}l@{\quad}l@{\quad}l@{\quad}l@{\quad}l@{}}
\makebox[12.8em][l]{beobachtete Örter\hfill .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.} & $N$, & $N'$, & $N''$ & usw.
\end{tabular}
\end{center}

Soweit nun kleinen Änderungen der Entfernungen $D,D'$ proportionale
Änderungen der einzelnen Elemente und der daraus berechneten
geozentrischen Örter entsprechen, darf man Folgendes annehmen. Legt man
einem vierten System von Elementen die Entfernungen $D+x\delta,D'+y\delta'$
von der Erde zugrunde, so betragen die daraus berechneten geozentrischen
Örter der Reihe nach $M+ax+\beta y,M'+a'x+\beta'y,M''+a''x+\beta''y$ usw.
Nach den vorangegangenen Untersuchungen sind dann
$x,y$ so zu bestimmen, dass jene Größen mit den entsprechenden
$N,N',N''$ usw. möglichst gut übereinstimmen. Dabei ist die relative
Genauigkeit der Beobachtungen zu berücksichtigen. Das korrigierte
System von Elementen selbst lässt sich entweder auf gleiche Weise aus
$L,L'$ und den Entfernungen $D+x\delta,D'+y\delta'$ oder nach den
bekannten Regeln durch einfache Interpolation aus den ersten drei
Systemen von Elementen ableiten.

\Needspace{6\baselineskip}
\begin{center}\hypertarget{de-native-262-article189}{}\pdfbookmark[2]{189.}{de-article-189}\textbf{189.}\end{center}
Dieses Verfahren unterscheidet sich vom vorangegangenen nur darin, dass
es zwei geozentrischen Örtern genau und den übrigen möglichst genau
entspricht. Beim anderen Verfahren wird keine Beobachtung gegenüber den
übrigen bevorzugt, und die Fehler werden so weit wie möglich auf alle
verteilt\rlap{\raisebox{1.4ex}{\rule{.6em}{.35pt}}}. Das Verfahren des vorigen
Artikels steht daher nur insofern hinter dem früheren zurück, als sich
die Fehler bei den übrigen Örtern merklich verringern lassen, wenn man
einen Teil der Fehler den Örtern $L,L'$ zuweist. Meist lässt sich jedoch
durch eine geeignete Wahl der Beobachtungen $L,L'$ leicht verhindern,
dass dieser Unterschied ins Gewicht fällt. Man muss also darauf
\SourceLeaf{263}achten, für $L,L'$ Beobachtungen von besonders hoher Genauigkeit
zu wählen, die außerdem so beschaffen sind, dass kleine Änderungen der
geozentrischen Positionen selbst die aus ihnen und den Entfernungen
abgeleiteten Elemente nicht allzu stark beeinflussen. Es wäre daher
unzweckmäßig, Beobachtungen zu wählen, die zeitlich dicht beieinanderliegen
oder denen nahezu entgegengesetzte oder nahezu zusammenfallende
heliozentrische Örter entsprechen.
\begin{center}\rule{3cm}{.4pt}\end{center}

\clearpage
\SourceLeaf{264}
\begin{center}
{\large ABSCHNITT IV.}\par\medskip
\pdfbookmark[1]{Über die Bahnbestimmung unter Berücksichtigung von Störungen.}{de-liber-ii-sectio-iv}
\textit{Über die Bahnbestimmung unter Berücksichtigung von Störungen.}
\end{center}
\Needspace{6\baselineskip}
\begin{center}\hypertarget{de-native-264-article190}{}\pdfbookmark[2]{190.}{de-article-190}\textbf{190.}\end{center}
Die Störungen, die die Bewegungen der Planeten durch die Wirkung der
übrigen Planeten erfahren, sind so gering und vollziehen sich so langsam,
dass sie erst nach längerer Zeit merklich werden. Über einen kürzeren
Zeitraum --- oder je nach den Umständen sogar über einen oder mehrere
volle Umläufe --- weicht die Bewegung so wenig von der Bewegung auf
einer vollkommenen, genau nach den Gesetzen \textsc{Kepler}s durchlaufenen
Ellipse ab, dass die Abweichung aus den Beobachtungen nicht hervorgeht.
Solange dies der Fall ist, lohnt es sich kaum, die Störungen vorzeitig
zu berechnen. Es genügt vielmehr, einen gleichsam oskulierenden Kegelschnitt
an die Beobachtungen anzupassen. Wenn der Planet längere Zeit genau
beobachtet worden ist, macht sich die Wirkung der Störungen schließlich
so deutlich bemerkbar, dass sich nicht mehr alle Beobachtungen mit einer
rein elliptischen Bewegung genau in Einklang bringen lassen. Eine
vollständige und dauerhafte Übereinstimmung lässt sich dann nur erzielen,
wenn man die Störungen mit der elliptischen Bewegung in geeigneter Weise
verbindet.

Die Bestimmung der elliptischen Elemente, mit denen die Störungen zu
verbinden sind, um die Beobachtungen genau darzustellen, setzt die
Kenntnis dieser Störungen voraus. Umgekehrt kann man die Theorie der
Störungen nur dann genau ausarbeiten, wenn die Elemente bereits
näherungsweise bekannt sind. Die Natur der Sache lässt es nicht zu, diese
schwierige Aufgabe gleich beim ersten Versuch vollkommen zu lösen. Die
höchste Genauigkeit bei der Bestimmung der Störungen und der Elemente
lässt sich erst durch mehrmalige abwechselnde Korrektur erreichen. Für
die erste Ausarbeitung der Störungstheorie legt man daher die rein
elliptischen \SourceLeaf{265}Elemente zugrunde, die näherungsweise an die
Beobachtungen angepasst worden sind.
Dann sucht man eine neue Bahn, die zusammen mit diesen Störungen den
Beobachtungen möglichst genau entspricht. Weicht sie erheblich von der
vorherigen Bahn ab, so sind die Störungen auf dieser Grundlage erneut
zu berechnen. Diese abwechselnden Korrekturen werden so oft wiederholt,
bis die Beobachtungen, die Elemente und die Störungen möglichst genau
übereinstimmen.

\Needspace{6\baselineskip}
\begin{center}\hypertarget{de-native-265-article191}{}\pdfbookmark[2]{191.}{de-article-191}\textbf{191.}\end{center}
Die Entwicklung der Theorie der Störungen aus gegebenen Elementen liegt
außerhalb unserer Aufgabe. Hier ist nur zu zeigen, wie sich eine
Näherungsbahn so korrigieren lässt, dass sie zusammen mit den gegebenen
Störungen den Beobachtungen möglichst genau entspricht. Am einfachsten
lässt sich diese Aufgabe mit einem Verfahren lösen, das den in
Art.~124, 165, 188 dargelegten Verfahren ähnelt. Für die Zeitpunkte
aller Beobachtungen, die man zu diesem Zweck verwenden will und deren
Zahl je nach den Umständen drei, vier oder mehr betragen kann, berechne
man die Zahlenwerte der Störungen aus den zugehörigen Gleichungen, und
zwar für die Längen auf der Bahn, die Radiusvektoren und die heliozentrischen Breiten.
Die Argumente für diese Rechnung entnimmt man den elliptischen
Näherungselementen, auf denen die Theorie der Störungen beruhte. Dann
wähle man aus allen Beobachtungen zwei aus und berechne für sie die
Entfernungen von der Erde aus denselben Näherungselementen. Diese
Entfernungen bilden die erste Hypothese. Die zweite und die dritte
Hypothese erhält man durch geringfügige Änderung dieser Entfernungen.
Für jede Hypothese bestimme man dann aus den beiden geozentrischen
Örtern die heliozentrischen Positionen und die Entfernungen von der
Sonne. Aus den heliozentrischen Positionen leitet man, nachdem die
Breiten um die Störungen bereinigt worden sind, die Länge des
aufsteigenden Knotens, die Bahnneigung und die Längen auf der Bahn ab.
Bei dieser Rechnung muss das Verfahren aus Art.~110 etwas abgeändert
werden, wenn es sich zu lohnen scheint, die säkulare Änderung der
Knotenlänge und der Neigung zu berücksichtigen. Es seien $\beta,\beta'$
die um die periodischen Störungen bereinigten heliozentrischen Breiten,
$\lambda,\lambda'$ die heliozentrischen Längen, $\AscendingNode,\AscendingNode+\Delta$
die Längen des aufsteigenden Knotens und $i,i+\delta$ die Bahnneigungen.
Die Gleichungen schreibt man dann zweckmäßig in folgender Form.
\[
\begin{gathered}
\mathrm{tang}\,\beta=\mathrm{tang}\,i\sin(\lambda-\AscendingNode)\\
\frac{\mathrm{tang}\,i}{\mathpunct{.}\mathrm{tang}(i+\delta)}\mathrm{tang}\,\beta'
=\mathrm{tang}\,i\sin(\lambda'-\Delta-\AscendingNode).
\end{gathered}
\]
\SourceLeaf{266}Den Wert von $\frac{\mathrm{tang}\,i}{\mathrm{tang}(i+\delta)}$
erhält man mit aller nötigen Genauigkeit, indem man für $i$ einen
Näherungswert einsetzt. Dann lassen sich $i$ und $\AscendingNode$ nach den
üblichen Verfahren ermitteln.

Von den beiden Längen auf der Bahn und den beiden Radiusvektoren zieht man
ferner die Summen der Störungen ab, um die rein elliptischen Werte zu
erhalten. Dabei ist auch die Wirkung der säkularen Änderungen der
Lage des Perihels und der Exzentrizität auf die Länge auf der Bahn und
den Radiusvektor zu berücksichtigen. Sie ist anhand der
Differentialformeln aus Abschnitt~I des ersten Buches zu bestimmen und
gleich mit den periodischen Störungen zu verbinden, wenn die
Beobachtungen so weit auseinanderliegen, dass sich die Berücksichtigung
dieser Wirkung lohnt. Aus den so korrigierten Längen auf der Bahn und
Radiusvektoren sowie den entsprechenden Zeitpunkten bestimmt man die
übrigen Elemente. Schließlich berechnet man aus diesen Elementen die
geozentrischen Positionen für alle übrigen Beobachtungen. Durch den
Vergleich mit den beobachteten Positionen erhält man auf die in
Art.~188 erläuterte Weise das System von Entfernungen, aus dem sich
Elemente ergeben, die allen übrigen Beobachtungen möglichst gut
entsprechen.

\Needspace{6\baselineskip}
\begin{center}\hypertarget{de-native-266-article192}{}\pdfbookmark[2]{192.}{de-article-192}\textbf{192.}\end{center}
Das im vorigen Artikel dargelegte Verfahren eignet sich vor allem für die
\emph{erste} Bestimmung einer Bahn unter Berücksichtigung der Störungen.
Sobald sowohl die mittleren elliptischen Elemente als auch die
Gleichungen für die Störungen bereits näherungsweise bekannt sind, lässt
sich die genaueste Bestimmung mithilfe möglichst vieler Beobachtungen am
bequemsten nach dem Verfahren aus Art. 187 durchführen, das hier keiner
besonderen Erläuterung bedarf. Liegen hinreichend viele Beobachtungen
von höchster Güte vor und umfassen sie einen langen Zeitraum, so kann
dieses Verfahren in vielen Fällen zugleich zur genaueren Bestimmung
der Massen der störenden Planeten dienen, zumindest der größeren unter
ihnen. Erscheint nämlich die bei der Berechnung der Störungen
angenommene Masse eines störenden Planeten noch nicht hinreichend
gesichert, so führt man neben den sechs von den Korrekturen der Elemente
abhängigen Unbekannten eine weitere Unbekannte $\mu$ ein. Dazu setzt man
das Verhältnis der korrigierten zur angenommenen Masse gleich $1+\mu$
zu $1$. Man darf dann annehmen, dass sich die Störungen selbst in
demselben Verhältnis ändern. Dadurch entsteht offenbar in jeder
berechneten Position ein neuer linearer Term, der $\mu$ enthält und
sich ohne Schwierigkeit entwickeln lässt. Der Vergleich der berechneten
mit den beobachteten Positionen nach den oben dargelegten
\SourceLeaf{267}Grundsätzen liefert zusammen mit den Korrekturen der Elemente
auch die Korrektur $\mu$. Auf diese Weise kann man sogar die Massen
\emph{mehrerer} Planeten genauer bestimmen, sofern sie hinreichend
beträchtliche Störungen ausüben. Zweifellos werden die Bewegungen der
neuen Planeten, vor allem von Pallas und Juno, die durch Jupiter so
starke Störungen erfahren, nach einigen Jahrzehnten auf diese Weise
eine äußerst genaue Bestimmung der Masse Jupiters ermöglichen. Vielleicht
lässt sich sogar die Masse des einen oder anderen dieser neuen
Planeten selbst eines Tages aus den Störungen bestimmen, die er auf die
übrigen ausübt.
\begin{center}\rule{3cm}{.4pt}\end{center}

\clearpage
\SourceLeaf{269}\pdfbookmark[0]{Tafeln}{de-tabulae}\hypertarget{de-tabulae}{}\zlabel{de-tabulae}
\thispagestyle{empty}
\vspace*{2.5in}
\begin{center}{\Large T A F E L N.}\end{center}
\clearpage
\SourceLeaf{270}
\begingroup
\centering
\fontsize{9}{9}\selectfont
\setlength{\tabcolsep}{6pt}
\GaussNewcommand{\arraystretch}{1}
\setlength{\parskip}{0pt}
\textbf{TAFEL I.}\quad (siehe Art. 42, 45).
\par\vspace{7pt}
\par
\endgroup
\HistoricalUnmarkedNote{[Handschriftliche Bemerkung:] Näherungsweise ergibt sich \(y=\dfrac{1}{(1-\frac{4}{3}h)^{\frac{5}{6}}}\mathpunct{\cdot}\)}
\clearpage
\SourceLeaf{277}
\begingroup
\centering
\fontsize{9}{9}\selectfont
\setlength{\tabcolsep}{8pt}
\GaussNewcommand{\arraystretch}{1}
\setlength{\parskip}{0pt}
\textbf{TAFEL II.}
\par\vspace{7pt}
%
\par
\endgroup

\clearpage
\phantomsection\pdfbookmark[0]{Bemerkungen}{de-bemerkungen}\hypertarget{de-bemerkungen}{}\zlabel{de-bemerkungen}
\SourceLeaf{287}
\begin{center}\large BEMERKUNGEN.\end{center}
Bei dem vorstehenden Abdruck der Theoria motus ist besondere Sorgfalt auf die Berichtigung
aller Druckfehler und sonstigen Unrichtigkeiten verwendet worden, wobei außer den bereits
allgemein bekannten viele neu aufgefundene berücksichtigt wurden. Die numerischen
Beispiele wurden nachgerechnet, wobei sich auch eine größere Anzahl verbesserungsbedürftiger
Stellen ergab. Sehr häufig wichen die mit modernen Logarithmentafeln erhaltenen numerischen
Werte um eine bis zwei Einheiten der letzten Stelle ab. Das liegt wohl meist daran, dass
die älteren Tafeln, mit deren Hilfe diese Beispiele seinerzeit berechnet wurden, in den
Proportionaltäfelchen keine Dezimalen angeben (vgl. hierzu den Inhalt des Art. 31). In
einigen Fällen geben diese kleinen Abweichungen im weiteren Verlauf der Rechnung Anlass
zu größeren Differenzen. So wurde z.\,B. auf Seite 35 für die Größe $N$ der Wert
0,012\,9939 gefunden, also nur eine Einheit in der siebten Dezimalstelle weniger als der
von \textsc{Gauss} angegebene Wert. Da \textsc{Gauss} aber den entsprechenden Logarithmus
auch auf sieben Stellen angibt, beträgt hier die Differenz 33 Einheiten der letzten
Stelle (nämlich $\log N = 8{,}113\,7396$), und das Endresultat lautet $t = 13{,}91438$
statt $13{,}91448$. Ebenso sind die letzten Stellen im Beispiel rechts auf Seite 36 und
an anderen Stellen unsicher. Da diese Differenzen innerhalb der Genauigkeitsgrenzen
der Rechnung liegen, wurde in allen solchen Fällen auf eine Änderung verzichtet. Das
Gleiche gilt für alle sonst aufgefundenen unerheblichen Differenzen in den letzten
Dezimalstellen.

Die Stellen, an denen eine Verbesserung vorgenommen wurde, sind im Folgenden aufgeführt.
Die bereits in der deutschen Ausgabe (»Theorie der Bewegung der Himmelskörper etc.«,
von C.\,F. \textsc{Gauss}, ins Deutsche übertragen von C. \textsc{Haase}, Hannover 1865)
angegebenen Verbesserungen werden ebenso wie alle rein orthografischen und grammatischen
Textänderungen in der Regel nicht erwähnt, damit das Verzeichnis nicht übermäßig lang
wird. Die Druckfehler in den Tafeln sind jedoch vollständig aufgeführt. Ein hinzugefügtes
G. bedeutet, dass \textsc{Gauss} selbst den betreffenden Fehler angezeigt hat.

\begingroup
\GaussNewcommand{\BM}[2]{\raisebox{0pt}[\dimexpr\height+1.25pt\relax]{\parbox[c]{#1}{\centering\strut #2\strut}}}
\GaussNewcommand{\BN}[1]{\raisebox{0pt}[\dimexpr\height+1.25pt\relax]{\parbox[c]{90pt}{\raggedright\strut #1\strut}}}
\GaussNewcommand{\BS}[1]{

\end{landscape}

\begin{landscape}
Eine Reihe anderer Unrichtigkeiten wurde nicht verbessert, weil dann sämtliche folgenden Zahlen hätten geändert werden müssen. In solchen Fällen wurde nur die Richtigkeit der weiteren Rechnung unter Annahme der unverbesserten Werte überprüft. Es handelt sich um die folgenden Stellen.

\fontsize{10}{12.5}\selectfont
%
\end{landscape}\endgroup

\hypertarget{de-native-291-remarks}{}\pdfbookmark[1]{Bemerkungen zu einzelnen Stellen}{de-bemerkungen-remarks}
Zu Seite 45, Zeile 1 findet sich eine Notiz von \textsc{Gauss} in seinem Handexemplar,
wonach dort $\omega'$ statt $\omega$ stehen soll. Allerdings ist $\omega$ richtig, falls in
Gleichung XI., Art. 22, nur das zweite Glied mit Hilfe hyperbolischer Logarithmen berechnet
wird, das erste ($e\operatorname{tang} F$) aber mit Briggs’schen Logarithmen. $\omega'$ muss stehen, wenn \textls[150]{beide}
Glieder mit hyperbolischen Logarithmen berechnet werden. Dann muss aber $\lambda$ im
Nenner fortfallen.

Zu den numerischen Beispielen ist im Einzelnen Folgendes zu bemerken. Auf den Planeten
\textls[150]{Juno} beziehen sich außer Art. 150---155 auch die Zahlen in den Art. 10, 13, 14, 51,
63---65, 69, 77, 87\,I, 97\,I und die Berechnung des Sonnenorts Art. 73. Auf den Planeten
\textls[150]{Pallas} außer Art. 156---157 auch Art. 56 und 58 und die Berechnung des Sonnenorts
Art. 70. Auf den Planeten \textls[150]{Ceres} außer Art. 159 auch Art. 87\,II, 97\,II. Außerdem stehen
im Zusammenhang die Beispiele in den Art. 38, 43, 97\,III für eine Ellipse mit großer
Exzentrizität, und Art. 23, 24, 26, 46, 105 für eine Hyperbel.

Zu Art. 150---155. Die Beobachtungen der Juno teilt \textsc{Maskelyne} in einem Brief an
\textsc{Gauss} vom 8. Mai 1805 mit. Die Sonnenörter, sowie die Nutation und die Schiefe der
Ekliptik hat \textsc{Gauss} aus den \textsc{Zach}schen Sonnentafeln entnommen. Auf eine
genaue Kontrolle derselben (Seite 195, Zeile 8---10) wurde verzichtet, da ihre strenge
Richtigkeit für die Durchführung der Beispiele unwesentlich ist und sie mit Rücksicht auf
die weitere Rechnung auch nicht hätten geändert werden können. Allerdings ist Seite 195, Zeile 8
im ersten Sonnenort $53''{,}72$ in $53''{,}71$ verwandelt worden, um das Folgende hiermit zur
Übereinstimmung zu bringen. Die Werte der Konstanten, welche \textsc{Gauss} zur Reduktion
der Beobachtungen benutzt hat, sind
\[
\begin{aligned}
\text{Präzession}&=50''{,}11\\
\text{Aberration}&=20''{,}00\\
\text{Längendifferenz Paris-Greenwich}&=9^{\mathrm m}20^{\mathrm s}{,}8.
\end{aligned}
\]

Die Werte für die Elemente (Seite 204) ergaben sich bei der Kontrollrechnung teilweise
etwas abweichend. Die Genauigkeitsgrenze, innerhalb welcher sie überhaupt zu bestimmen
sind, hängt von der Schärfe ab, mit der die Größe $x = \sin\tfrac12 g^2$ bekannt ist. In
der ersten Hypothese wurde bei der \SourceLeaf{292}Kontrollrechnung gefunden
\[
\tfrac12 g = 1^0 34' 10''{,}046 \qquad x = 0{,}000\,7501\,446
\]
und hieraus ergab sich
\[
\begin{aligned}
\text{Epoche} &= 42^0 12' 39''{,}89 \\
\text{Mittlere Bewegung} &= 823''{,}4987 \\
\text{Perihel} &= 52^0 41' 13''{,}24 \\
\varphi &= 14\ 24\ 28{,}58 \\
\text{Logarithmus der halben großen Achse} &= 0{,}422\,8958 \\
\text{Aufsteigender Knoten} &= 171^0 5' 48''{,}84 \\
\text{Neigung} &= 13^0 2' 37''{,}50.
\end{aligned}
\]

Die von \textsc{Gauss} angegebenen Werte scheinen auf der Annahme
\[
\tfrac12 g = 1^0 34' 10''{,}056 \qquad x = 0{,}000\,7501\,474
\]
zu beruhen. Die Differenzen liegen also unterhalb der zu erreichenden Genauigkeitsgrenze.
In der zweiten Hypothese wurden sie noch geringer gefunden, in der dritten ergaben sich
genau die \textsc{Gauss}schen Werte, abgesehen von den im Fehlerverzeichnis vermerkten
Stellen.

Zu Art. 156---157. Die Deklination der dritten Beobachtung der Pallas ist in
\textsc{Zach}s Monatlicher Correspondenz a.\,a.\,O. zu $-28^0 38' 8''{,}3$ angegeben. Die
Sonnenörter Seite 205, Zeile 5---7 von unten sind nicht kontrolliert. Die Nutation hat
\textsc{Gauss} vermutlich nach seinen eigenen, handschriftlich in ein Handbuch (B\,b)
eingetragenen Tafeln berechnet. Diese Vorarbeit unterscheidet sich von den in der
Monatlichen Correspondenz (s. Band VI, Seite 123) abgedruckten Tafeln nur durch andere
Werte der Konstanten. Die Nutation erwies sich als richtig
bis auf den dritten Wert ($13''{,}68$ statt $12''{,}20$). Die Aberration, mit dem Wert der
Konstanten $20''{,}00$ berechnet, erwies sich als richtig bis auf den dritten und vierten Wert ($21''{,}51$ und $1''{,}63$ statt
$23''{,}68$ und $1''{,}31$). Die Präzession hat \textsc{Gauss} mit den Werten $m = 45''{,}93$,
$n = 20''{,}02$ berechnet. Hier differiert der dritte Ort ($2''{,}55$ statt $2''{,}25$). Diese
Differenzen haben beim Abdruck nur teilweise berücksichtigt werden können, vgl. das
Fehlerverzeichnis.

Die Elemente Seite 211 fanden sich z.\,T. auch etwas abweichend, aber innerhalb der
Genauigkeitsgrenze der ganzen Rechnung, z.\,B. für das Perihel vom Knoten $323^0 44' 56''{,}64$.

Zu Art. 159. Die Beobachtungszeit des ersten Orts der Ceres ist im Briefe \textsc{Olbers}
an \textsc{Gauss} vom 8. September 1805 zu $13^{\mathrm h} 8^{\mathrm m} 47^{\mathrm s}$
angegeben. Der Reduktion sind die Längendifferenzen Bremen-Paris $= 25^{\mathrm m}
51^{\mathrm s}$, Göttingen-Paris $= 30^{\mathrm m} 21^{\mathrm s}$, Lilienthal-Paris $=
26^{\mathrm m} 14^{\mathrm s}$ zugrunde gelegt, welche in \textsc{Zach}, Tabulae motuum
Solis, Supplementum, Gotha 1804, mitgeteilt sind. Seite 213 Zeile 8---11 sind die Werte
für Schiefe der Ekliptik, Präzession und Nutation und Zeile 9 u. 8 von unten die
Sonnenörter keiner Kontrolle unterworfen worden. Seite 214 haben sich in den
Zahlenangaben für Hypothese II größere Unrichtigkeiten herausgestellt, die nur zum Teil
verbessert werden konnten. Die Werte von $\omega+\sigma$, $\log Qc\sin\omega$ und $z$
sind verbessert worden. Der darauf folgende Wert von $r'$ ergibt sich dann auch so, wie
\textsc{Gauss} ihn angibt, ist also wahrscheinlich mit dem eingesetzten richtigen Werte
von $z$ berechnet. Dagegen ist von hier ab die weitere Rechnung mit dem unrichtigen
Werte der alten Ausgabe ($z = 7^0 2' 32''{,}870$) richtig weitergeführt. Seite 215 ist die
Rechnung bis zum $\log r' = 0{,}413\,2817$ richtig. Von hier ab aber scheint
\textsc{Gauss} mit den unrichtigen Werten $\log\dfrac{n'r'}{n} = 0{,}662\,0412$ (statt
$0{,}662\,0380$) und $\log\dfrac{n'r'}{n''} = 0{,}636\,4081$ (statt $0{,}636\,4049$)
gerechnet zu haben, denen die weitere Rechnung richtig entspricht. Auch die Werte für die
wahren Anomalien, den Winkel $\varphi$ und die halbe große Achse Seite 215, Zeile 11, 10,
5, 4 v. unten ergaben sich bei der Nachrechnung etwas abweichend, sowohl mit Anwendung des
in der alten Ausgabe Art. 97 gegebenen
\SourceLeaf{293}
Wertes $x = 0{,}065\,29078$, als auch des verbesserten $x = 0{,}065\,29076$. Den von
\textsc{Gauss} angegebenen Werten würde $g = 29^0 36' 31''{,}975$ ($x = 0{,}065\,290798$)
entsprechen.

Zu Art. 171. In der ersten Beobachtung der \textls[150]{Vesta} gibt \textsc{Olbers} im Briefe an
\textsc{Gauss} vom 5. April 1807 die Rektaszension zu $183^0 52' 37''$ an. Seite 231 sind
die Sonnenörter Zeile 12---15, sowie die Ableitung der Zahlen ebenda Zeile 9---6 v. unten
aus den Beobachtungen nicht kontrolliert. Seite 235 scheinen die Werte der Elemente mit
Hilfe von $g = 23^0 34' 22''{,}34$ ($x = 0{,}041\,7240$) gerechnet zu sein. Die Zahlen Seite
235, Zeile 7 bis 2 v. unten wurden ebenfalls nicht kontrolliert.

Alle handschriftlichen Bemerkungen, welche \textsc{Gauss} in sein Handexemplar der
Theoria motus eingetragen hat, sind als Fußnoten eingefügt, und zwar Seite 20, 30, 52,
53, 56, 65, 66, 80, 117---118, 120, 144, 145, 183, 226, 242, 249, 251, 270, wobei in der
Notiz Seite 118, letzte Zeile, $\dfrac{17420}{729}$ in $\dfrac{15420}{729} =
\dfrac{5120}{243}$ und Seite 185, Zeile 7 v. unten $-3 \pm \BareRoot{(9-16\operatorname{cotang} A^2)}$ in
$-3\operatorname{cotang} A \pm \BareRoot{(9\operatorname{cotang} A^2-16)}$ verbessert worden ist. Die Entwicklung des
Ausdrucks in der Fußnote S. 270 gibt $y = 1 + \dfrac{10}{9}h + \dfrac{110}{81}hh +
\cdots$. Es ist also vermutlich (vgl. S. 118) ein Zeichenfehler begangen worden, und
sollte etwa heißen $y = \left(1+\dfrac{32}{9}h\right)^{\frac{5}{16}}$. Zu Seite 144
vgl. die Bemerkungen über \textsc{Ivory}s Methode zur Kometenbahnbestimmung im Briefe
\textsc{Gauss} an \textsc{Olbers} vom 31. Dezember 1814.

Ferner mag Folgendes bemerkt werden.

Zu Art. 32\,IV. Der Maximalfehler in der wahren Anomalie tritt für den Wert von $v$ ein,
den eine der beiden folgenden Gleichungen bestimmt.
\begin{center}
$\cos v + e\cos 2v = 0$\quad oder\quad \mbox{$\cos v = \dfrac1e\left\{
-\tfrac14 + \BareRoot{\left(\tfrac1{16}+\tfrac12 ee\right)}\right\}$}
\end{center}
Für alle auf
Seite 43 angegebenen Werte von $e$ ist $v$ ungefähr gleich~$60^0$.

Zu Art. 32\,VII. In der Hyperbel tritt der Maximalfehler für $F$ ein, wenn $\cos F +
\tfrac13\sin 2F - e\cos 2F = 0$. Die der Tabelle auf Seite 44 entsprechenden Werte von
$F$ sind

\begin{center}
\begin{tabular}{c|c}
$e$ & $F$ \\
\hline
$1{,}3$ & $14^0 46'$ \\
$1{,}2$ & $11\ 16$ \\
$1{,}1$ & $6\ 41$ \\
$1{,}05$ & $3\ 44$ \\
$1{,}01$ & $0\ 50$ \\
$1{,}001$ & $0\ 5$ \\
\end{tabular}
\end{center}

Zu Art. 36. Der Maximalfehler in der Ellipse tritt ein für $1-2ee+e\cos E = 0$, in der
Hyperbel für $ee(1+6\sin F)+e(\cos F-3\operatorname{tang} F) = 2+3\sin F$. Die zu den Seite 48
gegebenen Tabellen gehörigen Werte von $e$ sind also die folgenden

\begin{center}
\begin{minipage}[t]{.42\linewidth}\centering
Ellipse\par\smallskip
\begin{tabular}{c|c}
$E$ & $e$ \\
\hline
$10^0$ & $0{,}99494$ \\
$20$ & $0{,}98003$ \\
$30$ & $0{,}95602$ \\
$40$ & $0{,}92409$ \\
$50$ & $0{,}88583$ \\
$60$ & $0{,}83534$ \\
\end{tabular}
\end{minipage}\hfill
\begin{minipage}[t]{.42\linewidth}\centering
Hyperbel\par\smallskip
\begin{tabular}{c|c}
$F$ & $e$ \\
\hline
$10^0$ & $1{,}00508$ \\
$20$ & $1{,}02094$ \\
$30$ & $1{,}04993$ \\
$40$ & $1{,}09754$ \\
$50$ & $1{,}17671$ \\
$60$ & $1{,}32007$ \\
$70$ & $1{,}63435$ \\
\end{tabular}
\end{minipage}
\end{center}
\SourceLeaf{294}
\textsc{Gauss}’ Vorarbeiten zur Theoria motus finden sich hauptsächlich in den mit B\,b, B\,c, B\,d bezeichneten Handbüchern, die Tafeln im Handbuch B\,b S. 30, 31, 35. Zur Entstehung des Manuskriptes und für die Vorbereitungen zur Drucklegung vergleiche man den Briefwechsel mit \textsc{Olbers} (W. \textsc{Olbers}, sein Leben und seine Werke, herausgegeben von C. \textsc{Schilling}, Band II).

\begin{flushright}
\textsc{Brendel}.
\end{flushright}

\begin{center}
\rule{0.3\linewidth}{0.4pt}
\end{center}

\clearpage
\thispagestyle{empty}
\SourceLeaf{295}\pdfbookmark[0]{Zusätze zur Theoria motus}{de-zusaetze-title}\hypertarget{de-zusaetze-title}{}\zlabel{de-zusaetze-title}
\vspace*{1.6in}
\begin{center}
{\LARGE ZUSÄTZE\par}
\bigskip
{\large ZUR\par}
\bigskip
{\large THEORIA MOTUS CORPORUM COELESTIUM\par}
\bigskip
{\large UND\par}
\bigskip
{\Large ANDERE NACHTRÄGE\par}
\medskip
{\large ZUR ELLIPTISCHEN BEWEGUNG.\par}
\end{center}
\clearpage
\SourceLeaf{297}\pdfbookmark[0]{Nachlass und Veröffentlichungen}{de-nachlass-veroeffentlichungen}\hypertarget{de-nachlass-veroeffentlichungen}{}\zlabel{de-nachlass-veroeffentlichungen}
\begin{center}
{\large NACHLASS UND VERÖFFENTLICHUNGEN.\par}
\bigskip
\pdfbookmark[1]{1. Zu Art. 7.}{de-zusatz-001}[1. Zu Art. 7.]
\medskip

Näherungsformeln für die größte Mittelpunktsgleichung.
\end{center}
\[
e=\sin\varphi
\]
\[
\begin{aligned}
\mathrm{I.}\quad &[v-M=]\ \varphi+e+\frac{3}{8}(\varphi-e),\\
&\text{gibt: }2e+\frac{11}{48}e^3+\frac{33}{320}e^5,\\
&\text{Fehler: }-\frac{71}{5120}e^5.
\end{aligned}
\]
\[
\begin{aligned}
\mathrm{II.}\quad &[v-M=]\ e+2\operatorname{arc}\sin\BareRoot{(\sin\frac{1}{2}\varphi\operatorname{tang}\frac{1}{2}\varphi)},\\
&\text{gibt: }2e+\frac{11}{48}e^3+\frac{297}{2560}e^5;\\
&\text{Fehler: }-\frac{5}{5120}e^5.
\end{aligned}
\]
\begin{center}\rule{.3\linewidth}{.4pt}\end{center}

\needspace{10\baselineskip}
\begin{center}
\pdfbookmark[1]{2. Zu Art. 53. Projektion einer Planetenbahn auf die Ekliptik.}{de-zusatz-002}
[2. Zu Art. 53.]
\medskip

Projektion einer Planetenbahn auf die Ekliptik.
\end{center}
\noindent \(e,\varphi,a,i,\AscendingNode,E\) in der üblichen Bedeutung\\
\(\tilde\omega\) Perihel\\
\(g=\tilde\omega-\AscendingNode\)\\
\(\lambda\) hel[iozentrische] L[än]ge\\
\(\rho\) verkürzte Entfernung [von der Sonne].

[Für die rechtwinkligen Koordinaten in der Ebene der Ekliptik, mit der Knotenlinie als Abszissenachse, gilt nach Art. 53 und 58 der Theoria motus corporum coelestium]
\[
\begin{aligned}
\text{[1]}\quad &a\cos g(\cos E-e)-a\cos\varphi\sin g\sin E\\
&\qquad=\rho\cos(\lambda-\AscendingNode)\\
&a\cos i\sin g(\cos E-e)+a\cos\varphi\cos i\cos g\sin E\\
&\qquad=\rho\sin(\lambda-\AscendingNode).
\end{aligned}
\]

[Man setze
\[
[2]\quad\begin{aligned}
a\cos g&=\alpha\cos\varepsilon\cos\gamma-\beta\sin\varepsilon\sin\gamma\\
a\cos\varphi\sin g&=\alpha\sin\varepsilon\cos\gamma+\beta\cos\varepsilon\sin\gamma\\
a\cos i\sin g&=\alpha\cos\varepsilon\sin\gamma+\beta\sin\varepsilon\cos\gamma\\
a\cos\varphi\cos i\cos g&=-\alpha\sin\varepsilon\sin\gamma+\beta\cos\varepsilon\cos\gamma,]
\end{aligned}
\]
\SourceLeaf{298}man bestimme [also] \(\alpha,\beta,\gamma,\varepsilon\) durch die Gleichungen
\[
[3]\quad\begin{aligned}
a(1-\cos\varphi\cos i)\cos g&=(\alpha-\beta)\cos(\gamma-\varepsilon)\\
a(\cos i-\cos\varphi)\sin g&=(\alpha-\beta)\sin(\gamma-\varepsilon)\\
a(1+\cos\varphi\cos i)\cos g&=(\alpha+\beta)\cos(\gamma+\varepsilon)\\
a(\cos i+\cos\varphi)\sin g&=(\alpha+\beta)\sin(\gamma+\varepsilon),
\end{aligned}
\]
[so erhält man
\[
\begin{aligned}
&\alpha(\cos(E+\varepsilon)-e\cos\varepsilon)\cos\gamma\\
&\qquad-\beta(\sin(E+\varepsilon)-e\sin\varepsilon)\sin\gamma
=\rho\cos(\lambda-\AscendingNode)\\
&\alpha(\cos(E+\varepsilon)-e\cos\varepsilon)\sin\gamma\\
&\qquad+\beta(\sin(E+\varepsilon)-e\sin\varepsilon)\cos\gamma
=\rho\sin(\lambda-\AscendingNode)
\end{aligned}
\]
oder]
\[
[4]\quad\begin{aligned}
\alpha\cos(E+\varepsilon)-\alpha e\cos\varepsilon&=\rho\cos(\lambda-\gamma-\AscendingNode)\\
\beta\sin(E+\varepsilon)-\beta e\sin\varepsilon&=\rho\sin(\lambda-\gamma-\AscendingNode).
\end{aligned}
\]

Hier sind \(\alpha,\beta\) die beiden Haupthalbachsen der projizierten Ellipse;
\(-\alpha e\cos\varepsilon,\allowbreak -\beta e\sin\varepsilon\) die Koordinaten des Mittelpunkts,
[\(\rho\cos(\lambda-\gamma-\AscendingNode),\allowbreak\rho\sin(\lambda-\gamma-\AscendingNode)\) die rechtwinkligen Koordinaten des Planeten,] wobei die [durch die Sonne zur] Achse \(2\alpha\) [gezogene Parallele] als Abszissenachse angenommen wird; \(\gamma+\AscendingNode\) ist deren Neigung gegen die Äquinoktiallinie.

Bei der Berechnung kann man außerdem die folgenden Hilfsgrößen einführen:
\[
\cos i=\operatorname{tang}k,\qquad
\cos\varphi=\operatorname{tang}l,\qquad
\frac{a}{\cos k\cos l}=c;
\]
dann gilt
\[
[5]\quad\begin{aligned}
a(1-\cos\varphi\cos i)&=c\cos(k+l)\\
a(\cos i-\cos\varphi)&=c\sin(k-l)\\
a(1+\cos\varphi\cos i)&=c\cos(k-l)\\
a(\cos i+\cos\varphi)&=c\sin(k+l).
\end{aligned}
\]

Beispiel. Juno. Elemente für 1810.
\[
\begin{aligned}
\varphi&=14^0\,45'\,35''\\
\log a&=0{,}42648\\
\text{trop. tägl. Bew.}&=813''{,}5165\quad\text{sid.}=813''{,}379\\
i&=13^0\,4'\,12''\\
\AscendingNode&=171\quad7\quad48\\
\tilde\omega&=53\quad10\quad52
\end{aligned}
\]
\[
\begin{gathered}
\text{Epoche [der mittleren Länge] }1810=95^0\,33'\,50'',\\
g=242^0\,3'\,4''
\end{gathered}
\]
\SourceLeaf{299}
\[

\]

[Man kann also die heliozentrischen Koordinaten jetzt nach der Formel
\[
\begin{aligned}
&\rho\cos(\lambda-28^0\,38'\,2'')\\
&\qquad=-0{,}60923+(0{,}41974)\cos(E+24^0\,32'\,12'')\\
&\rho\sin(\lambda-28\quad38\quad2)\\
&\qquad=-0{,}27022+(0{,}40725)\sin(E+24\quad32\quad12)
\end{aligned}
\]
berechnen, sobald die exzentrische Anomalie bekannt ist.

Die Zahlen in Klammern bedeuten Logarithmen.]
\begin{center}\rule{.3\linewidth}{.4pt}\end{center}

Die wesentlichen Schritte zur Lösung der umgekehrten Aufgabe, aus der Projektion einer Planetenbahn und ihres Brennpunkts die Bahn selbst zu bestimmen, sind die folgenden:

\SourceLeaf{300}Es sei \(\alpha\) die große, \(\beta\) die kleine Halbachse der Projektionsellipse; ferner seien, vom Mittelpunkt der Ellipse aus und relativ zu einer beliebigen Abszissenachse gemessen
\begin{center}
\begin{tabular}{@{}lcl@{}}
\(P\)&.\ .\ .\ .&Richtung von \(\alpha\)\\
\(Q\)&.\ .\ .\ .&\begin{minipage}[t]{.75\linewidth}Richtung der Linie zum Brennpunkt, deren Länge \(=\delta\).\end{minipage}
\end{tabular}
\end{center}

Man setze
\[
[6]\quad\operatorname{tang}(R-P)\,.\,\operatorname{tang}(Q-P)
=-\frac{\beta\beta}{\alpha\alpha}\mathpunct{\raisebox{.45ex}{,}}
\]
[sodass also \(R\) die Richtung des zur Linie zum Brennpunkt konjugierten Durchmessers ist; wenn \(q\) den durch den Brennpunkt gehenden Halbmesser und \(r\) den dazu konjugierten bezeichnet, gilt]
\[
[7]\quad\begin{aligned}
\BareRoot{\left\{\frac{\cos(Q-P)^2}{\alpha\alpha}+
\frac{\sin(Q-P)^2}{\beta\beta}\right\}}&=\frac{1}{q}\\
\BareRoot{\left\{\frac{\cos(R-P)^2}{\alpha\alpha}+
\frac{\sin(R-P)^2}{\beta\beta}\right\}}&=\frac{1}{r}\mathpunct{\raisebox{.45ex}{,}}
\end{aligned}
\]
also
\[
[8]\quad\frac{qq}{rr}=-\frac{\sin2(R-P)}{\sin2(Q-P)}\mathpunct{\cdot}
\]

[Die Exzentrizität der Ellipse ist]
\[
[9]\quad e=\frac{\delta}{q}\mathpunct{\cdot}
\]

[Mit dem auch zuvor verwendeten Winkel \(\varepsilon\), der die zum Radiusvektor \(q\) gehörige exzentrische Anomalie in der Projektionsellipse darstellt, lassen sich die Endpunkte der konjugierten Radiusvektoren \(q\) und \(r\) in rechtwinkligen Koordinaten, jetzt bezogen auf die Achse \(2\alpha\) als Abszissenachse, wie folgt ausdrücken:
\[
\begin{aligned}
q\cos(Q-P)&=\alpha\cos\varepsilon,&
r\cos(R-P)&=-\alpha\sin\varepsilon,\\
q\sin(Q-P)&=\beta\sin\varepsilon,&
r\sin(R-P)&=\beta\cos\varepsilon;
\end{aligned}
\]
leitet man daraus durch Drehung um den Winkel \(\gamma=P-\AscendingNode\) die rechtwinkligen Koordinaten mit der Knotenlinie als Abszissenachse ab, so gilt unter Berücksichtigung der Gleichungen 2:]
\[
[10]\quad\begin{aligned}
q\cos(Q-\AscendingNode)&=a\cos g,\\
\frac{r}{\BareRoot{(1-ee)}}\cos(R-\AscendingNode)&=-a\sin g\\
q\sin(Q-\AscendingNode)&=a\cos i\sin g,\\
\frac{r}{\BareRoot{(1-ee)}}\sin(R-\AscendingNode)&=a\cos i\cos g,
\end{aligned}
\]
\SourceLeaf{301}[woraus man leicht ableitet]
\[
[11]\quad\frac{qq}{rr}(1-ee)
=-\frac{\sin2(R-\AscendingNode)}{\sin2(Q-\AscendingNode)}\mathpunct{\cdot}
\]

[Ferner erhält man]
\[
[12]\quad\begin{aligned}
qq+\frac{rr}{1-ee}&=aa(1+\cos i^2)\\
\frac{qr}{\BareRoot{(1-ee)}}\sin(R-Q)&=aa\cos i\\
\frac{qr}{\BareRoot{(1-ee)}}\cos(R-Q)&=-\tfrac{1}{2}aa\sin i^2\sin2g\\
qq-\frac{rr}{1-ee}&=aa\sin i^2\cos2g.
\end{aligned}
\]

[Auf ähnliche Weise leitet man ab
\[
\begin{aligned}
\frac{qr}{\BareRoot{(1-ee)}}\cos(Q+R-2\AscendingNode)
&=-\tfrac{1}{2}aa(1+\cos i^2)\sin2g\\
\frac{qr}{\BareRoot{(1-ee)}}\sin(Q+R-2\AscendingNode)
&=aa\cos i\cos2g,
\end{aligned}
\]
also unter Berücksichtigung der Gleichungen 12:]
\[
[13]\quad\begin{aligned}
&aa\sin i^2\cos(Q+R-2\AscendingNode)\\
&\qquad=\left(qq+\frac{rr}{1-ee}\right)\cos(R-Q)\\
&aa\sin i^2\sin(Q+R-2\AscendingNode)\\
&\qquad=\left(qq-\frac{rr}{1-ee}\right)\sin(R-Q).
\end{aligned}
\]

[Die abgeleiteten Gleichungen enthalten alles zur Lösung der Aufgabe Nötige und können auf vielfältige Weise verwendet werden; sind \(\alpha,\beta,P,Q,\delta\) gegeben, so kann man z.\,B. \(R\) aus 6, \(q\) und \(r\) aus 7, \(e\) aus 9 bestimmen; anschließend erhält man \(\AscendingNode,a,i,g\) aus 13 und 10. Die Lage der Abszissenachse, von der aus die Richtungen \(P,Q,R,\AscendingNode\) gemessen werden, bleibt vollkommen beliebig.]
\begin{center}\rule{.3\linewidth}{.4pt}\end{center}

\needspace{9\baselineskip}
\begin{center}
\pdfbookmark[1]{3. Zu Art. 70.}{de-zusatz-003}
[3. Zu Art. 70.]
\end{center}
Da der Winkel \(N\) in den Gleichungen von Art. 62 beliebig ist, setze man \(N=\lambda\); wegen \(r'=r\cos\beta\), \(R'=R\cos B\), \(\Delta'=\Delta\cos b\) werden diese dadurch zu:
\[
\begin{aligned}
1)\quad&r\cos\beta-R\cos B\cos(L-\lambda)=\Delta\cos b\cos(l-\lambda)\\
2)\quad&R\cos B\sin(\lambda-L)=\Delta\cos b\sin(l-\lambda)\\
3)\quad&r\sin\beta-R\sin B=\Delta\sin b.
\end{aligned}
\]

\SourceLeaf{302}Aus 2 und 3 folgt
\[
\operatorname{tang}(l-\lambda)=\frac{R\cos B\sin(\lambda-L)}{r\cos\beta-R\cos B\cos(\lambda-L)}\,\mathpunct{\vcenter{\hbox{\rule{.45em}{.35pt}}}}
\]
oder näherungsweise
\[
4)\quad l-\lambda=\frac{R\cos B\sin(\lambda-L)}{r\cos\beta}\mathpunct{\cdot}
\]

Ferner folgt aus 1 und 3
\[
\begin{aligned}
&R\cos B\sin\beta\cos(\lambda-L)-R\sin B\cos\beta\\
&\qquad=\Delta(\sin b\cos\beta-\cos b\sin\beta\cos(l-\lambda))
\end{aligned}
\]
oder
\[
\begin{aligned}
5)\quad&\frac{R\cos B\cos\beta(\operatorname{tang}\beta\cos(\lambda-L)-\operatorname{tang}B)}{r}\\
&\qquad=\frac{\Delta}{r}(\sin(b-\beta)+2\cos b\sin\beta\sin\tfrac12(l-\lambda)^2)
\end{aligned}
\]
oder näherungsweise
\[
=b-\beta.
\]
\begin{center}\rule{.18\textwidth}{.35pt}\end{center}

\needspace{12\baselineskip}
\begin{center}
\pdfbookmark[1]{4. Zu Art. 76–77.}{de-zusatz-004}
[4. Zu Art. 76–77.]\par
Allgemeine Differentialformeln für die geozentrischen Positionen der Planeten.
\end{center}
\noindent
\(l\) geozentrische Länge des Planeten,\\
\hfill \(l-\AscendingNode=\eta\)\\
\(L\) heliozentrische Länge der Erde\\
\(u\) Argument der Breite\\
\(b\) geozentrische Breite\\{}
[\(v\) wahre Anomalie\\
\(\tilde\omega\) Länge des Perihels\\
\(\DailyMotionSign\) mittlere tägliche Bewegung\\
Ep. mittlere Länge zur Epoche\\
\(n\) seit der Epoche vergangene Zeit in Tagen.]
\[
\begin{aligned}
1.\quad&a\operatorname{tang}\varphi\sin v=\alpha=\left(\frac{\mathrm{d}r}{\mathrm{d}M}\right)\\
2.\quad&-a\cos\varphi\cos v=\alpha'=\left(\frac{\mathrm{d}r}{\mathrm{d}\varphi}\right)\\
3.\quad&\frac{aa\cos\varphi}{rr}=\beta=\left(\frac{\mathrm{d}v}{\mathrm{d}M}\right)\\
4.\quad&\frac{aa\sin E}{rr}(2-ee-e\cos E)=\beta'=\left(\frac{\mathrm{d}v}{\mathrm{d}\varphi}\right)
\end{aligned}
\]
\[
5.\quad\frac{\operatorname{tang}\eta}{\cos i}=\operatorname{tang}M
\]
\[
\begin{aligned}
6.\quad&\sin\eta\operatorname{tang}i=\operatorname{tang}N;\\
&\cos N=\frac{\cos M}{\cos\eta}\mathpunct{\raisebox{.45ex}{,}}\quad\sin N=\sin M\sin i
\end{aligned}
\]
\[
\begin{aligned}
7.\quad&\frac{\operatorname{tang}(M-u)}{\cos\eta\sin i}=\operatorname{tang}P\\
8.\quad&\frac{R}{\Delta'}\sin(L-l)=x
\end{aligned}
\]
\SourceLeaf{303}
\[
\begin{aligned}
9.\quad&\frac{x}{r}=A=\left(\frac{\mathrm{d}l}{\mathrm{d}r}\right)\\
10.\quad&-x\operatorname{cotang}(M-u)=B=\left(\frac{\mathrm{d}l}{\mathrm{d}u}\right)\\
11.\quad&-\cos\eta\operatorname{tang}b=C=\left(\frac{\mathrm{d}l}{\mathrm{d}i}\right)\\
12.\quad&\frac{R}{\Delta'}\cos(L-l)=y\\
13.\quad&1+y=D=\left(\frac{\mathrm{d}l}{\mathrm{d}\AscendingNode}\right)
\end{aligned}
\]
\[
\begin{aligned}
14.\quad&-\frac{y\sin b\cos b}{r}=A'=\left(\frac{\mathrm{d}b}{\mathrm{d}r}\right)\\
15.\quad&\frac{r\sin(M-u)\cos(N-b-P)}{\Delta\sin P}=B'=\left(\frac{\mathrm{d}b}{\mathrm{d}u}\right)\\
16.\quad&\frac{r\sin u\cos i\cos(N-b)}{\Delta\cos N}=C'=\left(\frac{\mathrm{d}b}{\mathrm{d}i}\right)\\
17.\quad&x\sin b\cos b=D'=\left(\frac{\mathrm{d}b}{\mathrm{d}\AscendingNode}\right)
\end{aligned}
\]
\[
\begin{aligned}
18.\quad&A\alpha+B\beta=E\\
19.\quad&A'\alpha+B'\beta=E'\\
20.\quad&A\alpha'+B\beta'=F\\
21.\quad&A'\alpha'+B'\beta'=F'
\end{aligned}
\]
\[
\begin{aligned}
\mathrm{d}l={}&E\,\mathrm{d}\mathrm{Ep.}+\left(nE-\frac{2rA}{3\DailyMotionSign}\right)\mathrm{d}\DailyMotionSign+(B-E)\,\mathrm{d}\tilde\omega\\
&+F\,\mathrm{d}\varphi+C\,\mathrm{d}i+(D-B)\,\mathrm{d}\AscendingNode
\end{aligned}
\]
\[
\begin{aligned}
\mathrm{d}b={}&E'\,\mathrm{d}\mathrm{Ep.}+\left(nE'-\frac{2rA'}{3\DailyMotionSign}\right)\mathrm{d}\DailyMotionSign+(B'-E')\,\mathrm{d}\tilde\omega\\
&+F'\,\mathrm{d}\varphi+C'\,\mathrm{d}i+(D'-B')\,\mathrm{d}\AscendingNode.
\end{aligned}
\]
\begin{center}\rule{.18\textwidth}{.35pt}\end{center}

\needspace{9\baselineskip}
\begin{center}
\pdfbookmark[1]{5. Zu Art. 78 II.}{de-zusatz-005}
[5. Zu Art. 78 II.]
\end{center}
Direkte Lösung der Gleichungen
\[
\begin{aligned}
1)\quad&\sin(P-A)=k\sin(Q-B)\\
2)\quad&\sin(P-A')=k'\sin(Q-B')
\end{aligned}
\]
[wo \(A,A',B,B',k,k'\) gegebene Größen und \(P,Q\) zu bestimmen sind].

Es folgt daraus
\[
\begin{aligned}
\operatorname{tang}\tfrac12(P+Q-A-B)&=\frac{k+1}{k-1}\operatorname{tang}\tfrac12(P-Q-A+B)\\
\operatorname{tang}\tfrac12(P+Q-A'-B')&=\frac{k'+1}{k'-1}\operatorname{tang}\tfrac12(P-Q-A'+B')
\end{aligned}
\]
oder wenn wir
\[
\begin{aligned}
\tfrac12(P+Q-A-B)&=x, &\tfrac12(P-Q-A+B)&=y\\
\tfrac12(A+B-A'-B')&=\alpha, &\tfrac12(A-B-A'+B')&=\beta\\
\frac{k+1}{k-1}&=m, &\frac{k'+1}{k'-1}&=n
\end{aligned}
\]
setzen:
\[
\begin{aligned}
3)\quad&\operatorname{tang}x=m\operatorname{tang}y\\
4)\quad&\operatorname{tang}(x+\alpha)=n\operatorname{tang}(y+\beta)
\end{aligned}
\]
\SourceLeaf{304}
oder in imaginärer Form
\[
\frac{e^{ix}-e^{-ix}}{e^{ix}+e^{-ix}}=m\frac{e^{iy}-e^{-iy}}{e^{iy}+e^{-iy}}
\]
[und analog für Gleichung 4] oder
\[
e^{2ix}=\frac{(1+m)e^{iy}+(1-m)e^{-iy}}{(1-m)e^{iy}+(1+m)e^{-iy}}
\]
und
\[
e^{2i(x+\alpha)}=\frac{(1+n)e^{i(y+\beta)}+(1-n)e^{-i(y+\beta)}}{(1-n)e^{i(y+\beta)}+(1+n)e^{-i(y+\beta)}}\mathpunct{\raisebox{.45ex}{;}}
\]
folglich
\[
\begin{aligned}
&\bigl((1+m)e^{iy}+(1-m)e^{-iy}\bigr)\bigl((1-n)e^{i(y+\beta)}+(1+n)e^{-i(y+\beta)}\bigr)e^{i\alpha}\\
={}&\bigl((1-m)e^{iy}+(1+m)e^{-iy}\bigr)\bigl((1+n)e^{i(y+\beta)}+(1-n)e^{-i(y+\beta)}\bigr)e^{-i\alpha}
\end{aligned}
\]
oder wenn man ausmultipliziert und durch 2 dividiert:
\[
\begin{aligned}
&e^{i(2y+\beta)}\bigl((m-n)\cos\alpha+i(1-mn)\sin\alpha\bigr)\\
&\quad-e^{-i(2y+\beta)}\bigl((m-n)\cos\alpha-i(1-mn)\sin\alpha\bigr)\\
={}&2i\bigl\{(m+n)\cos\alpha\sin\beta-(1+mn)\sin\alpha\cos\beta\bigr\}.
\end{aligned}
\]

Führt man also die Hilfsgrößen \(g,G,h,H\) so ein, dass
\[
\begin{aligned}
(m-n)\cos\alpha&=g\cos G, &(m+n)\cos\alpha&=h\cos H\\
(1-mn)\sin\alpha&=g\sin G, &(1+mn)\sin\alpha&=h\sin H,
\end{aligned}
\]
so wird diese Gleichung
\[
5)\quad g\sin(2y+\beta+G)=h\sin(\beta-H),
\]
woraus sich die beiden Werte von \(y\) ergeben. Die zugehörigen Werte von \(x\) erhält man dann aus (3) oder (4).

Man kann auch setzen
\[
\begin{aligned}
(k'-k)\cos\alpha&=g^*\cos G, &(kk'-1)\cos\alpha&=h^*\cos H\\
-(k'+k)\sin\alpha&=g^*\sin G, &(kk'+1)\sin\alpha&=h^*\sin H
\end{aligned}
\]
und hat dann
\[
g^*\sin(2y+\beta+G)=h^*\sin(\beta-H).
\]
[Übrigens ist hier
\[
\begin{aligned}
g^*&=\tfrac12(k-1)(k'-1)g\\
h^*&=\tfrac12(k-1)(k'-1)h.]
\end{aligned}
\]
\begin{center}\rule{.18\textwidth}{.35pt}\end{center}

\SourceLeaf{305}
\needspace{9\baselineskip}
\begin{center}
\pdfbookmark[1]{6. Zu Art. 88–90.}{de-zusatz-006}
[6. Zu Art. 88–90.]
\end{center}
Um aus \(\sin\tfrac14\varphi\) den Logarithmus von \(\frac{\varphi-\sin\varphi}{\tfrac43\sin\tfrac12\varphi^3}\) zu bestimmen, verwende man die folgende Näherungsformel
\[
\log\left(\frac{1}{\sin\tfrac14\varphi^2}+\tfrac{2}{35}\right)-\log\left(\frac{1}{\sin\tfrac14\varphi^2}-\tfrac87\right).
\]

Damit erhält man den gesuchten Logarithmus zu groß: Die folgende Tafel gibt die abzuziehende Korrektur in der 7. Dezimalstelle an.
\begin{center}
\begingroup\GaussNewcommand{\arraystretch}{.7}

\endgroup
\end{center}
\begin{center}\rule{.22\textwidth}{.35pt}\end{center}

Regeln zur Bestimmung des logarithmischen Sinus eines kleinen Bogens.
\[
\begin{aligned}
\log\sin n''&=\log\sin\varphi\\
&=\log\varphi-k\bigl(\tfrac16\varphi\varphi+\tfrac1{180}\varphi^4+\tfrac1{2835}\varphi^6+\tfrac1{37800}\varphi^8+\text{usw.}\bigr)
\end{aligned}
\]

Man bilde die Größen \(%
\) nach der folgenden Regel
\[
\begin{aligned}
\lambda&=2\log n+8{,}230\,7828-20&\lambda&=\log\mu\\
\lambda'&=\lambda+\tfrac15\mu&\lambda'&=\log\mu'\\
\lambda''&=\lambda'+\tfrac{59}{210}(\mu'-\mu)&\lambda''&=\log\mu''\\
\lambda'''&=\lambda''+\tfrac{169}{590}(\mu''-\mu')&\lambda'''&=\log\mu'''
\end{aligned}
\]
\noindent usw.,
\SourceLeaf{306}
dann gilt
\[
\log\sin\varphi=4{,}685\,5749-10+\log n-\mu^{\infty}
\]

Beispiel: \(\varphi=37^0\,6'=133560''\).
\begin{center}
%
\end{center}
.... Ihrem Wunsch entsprechend füge ich noch einen kleinen Zusatz zu meiner Theoria motus corporum coelestium bei.

Zur Lösung der wichtigen Aufgabe, aus zwei Radiusvektoren und dem eingeschlossenen Winkel die elliptischen oder hyperbolischen Elemente zu bestimmen, habe ich mit großem Vorteil eine Hilfsgröße verwendet, \(\xi\) bei der Ellipse und \(\zeta\) bei der Hyperbel, für die ich jenem Werk eine Tafel angehängt habe. Diese Tafel ist nach einem dort angeführten Kettenbruch berechnet, dessen vollständige Herleitung dort jedoch nicht gegeben ist und dessen theoretische Entwicklung, die mit anderen Untersuchungen zusammenhängt, ich bisher noch nicht darzustellen Gelegenheit gefunden habe. Daher wird es manchem willkommen sein, hier einen anderen Weg angegeben zu finden, auf dem man jene Hilfsgröße ebenso bequem hätte berechnen können.

Wir haben (Art. 90)
\[
\xi=x-\tfrac56+\frac{10}{9X}=\frac{xX-\tfrac56X+\tfrac{10}{9}}{X}\mathpunct{\cdot}
\]

\SourceLeaf{307}
Der Zähler dieses Bruchs lässt sich leicht, wenn man für \(X\) die dort gegebene Reihe einsetzt, umformen in
\[
\begin{aligned}
&\tfrac8{105}xx\Bigl(1+\frac{2.8}{9}x+\frac{3.8.10}{9.11}xx+\frac{4.8.10.12}{9.11.13}x^3\\
&\qquad+\frac{5.8.10.12.14}{9.11.13.15}x^4+\text{usw.}\Bigr).
\end{aligned}
\]

Setzt man also die Reihe
\[
1+\frac{2.8}{9}x+\frac{3.8.10}{9.11}xx+\ldots=A,
\]
so wird
\[
\begin{aligned}
xX-\tfrac56X+\tfrac{10}{9}&=\tfrac8{105}Axx\\[.5ex]
X&=\frac{\tfrac43\bigl(1-\tfrac{12}{175}Axx\bigr)}{1-\tfrac65x}\\[.5ex]
\xi&=\frac{\tfrac2{35}Axx\bigl(1-\tfrac65x\bigr)}{1-\tfrac{12}{175}Axx}\mathpunct{\raisebox{.45ex}{,}}
\end{aligned}
\]
nach welcher Formel man \(\xi\) immer bequem und sicher berechnen kann. Für \(\zeta\) braucht man nur \(z\) anstelle von \(x\) zu setzen.

Ich bemerke nur noch, dass man \(A\) noch bequemer nach folgender Formel berechnen kann
\[
\begin{aligned}
A=(1-x)^{-\frac32}\Bigl(&1+\frac{1.5}{2.9}x+\frac{1.3.5.7}{2.4.9.11}xx\\
&+\frac{1.3.5.5.7.9}{2.4.6.9.11.13}x^3+\text{usw.}\Bigr);
\end{aligned}
\]
doch beruht die Herleitung dieser Reihe aus der vorigen auf Gründen, die hier nicht ausgeführt werden können\HistoricalNoteEight{Vgl. Band III S. 209.]}.
\begin{center}\rule{.18\textwidth}{.35pt}\end{center}

\needspace{12\baselineskip}
\begin{center}
\pdfbookmark[1]{8. Zu Art. 114 und 177.}{de-zusatz-008}
[8. Zu Art. 114 und 177.]
\end{center}
\begin{center}
\{Druckfehler in Dr. \textsc{Gauss}' Theoria motus corporum coelestium etc. Hamburgi 1809, von Senator Bar. \textsc{Oriani}.\}
\end{center}
\begin{center}
\begin{tabular}{c}\hline
\small Monatliche Correspondenz Band XXI, S. 282--283, März 1810.\\\hline
\end{tabular}
\end{center}
\{.... Damit Gleichung 7 [Art. 114] eine Identität wird, müssen die Koeffizienten von \(\delta\delta'\delta''\), \(D\delta'\delta''\), \(DD'\delta''\) usw. \(=0\) sein; nach den gehörigen Reduktionen ist aber der Koeffizient von \(\delta\delta'\delta''\)
\SourceLeaf{308}
\[
(0.1.2)=\left\{\begin{aligned}
&\operatorname{tang}\beta'\operatorname{tang}\beta\,\sin(L''-\alpha'')\sin(L'-L)\\
&+\operatorname{tang}\beta'\operatorname{tang}B\,\sin(L''-\alpha'')\sin(L'-\alpha)\\
&+\operatorname{tang}\beta\operatorname{tang}\beta''\sin(L'-\alpha')\sin(L-L'')\\
&+\operatorname{tang}B\operatorname{tang}\beta''\sin(L'-\alpha')\sin(\alpha-L'')\\
&+\operatorname{tang}\beta''\operatorname{tang}\beta'\sin(L-\alpha)\sin(L''-L')\\
&+\operatorname{tang}\beta''\operatorname{tang}B'\sin(L-\alpha)\sin(L''-\alpha')\\
&+\operatorname{tang}B'\operatorname{tang}\beta\,\sin(L''-\alpha'')\sin(\alpha'-L)\\
&+\operatorname{tang}B'\operatorname{tang}B\,\sin(L''-\alpha'')\sin(\alpha'-\alpha)\\
&+\operatorname{tang}\beta\operatorname{tang}B''\sin(L'-\alpha')\sin(L-\alpha'')\\
&+\operatorname{tang}B\operatorname{tang}B''\sin(L'-\alpha')\sin(\alpha-\alpha'')\\
&+\operatorname{tang}B''\operatorname{tang}\beta'\sin(L-\alpha)\sin(\alpha''-L')\\
&+\operatorname{tang}B''\operatorname{tang}B'\sin(L-\alpha)\sin(\alpha''-\alpha').
\end{aligned}\right.
\]
Gilt daher lediglich
\[
\left.\begin{aligned}
&\operatorname{tang}\beta'\operatorname{tang}\beta\,\sin(L''-\alpha'')\sin(L'-L)\\
&+\operatorname{tang}\beta\operatorname{tang}\beta''\sin(L'-\alpha')\sin(L-L'')\\
&+\operatorname{tang}\beta''\operatorname{tang}\beta'\sin(L-\alpha)\sin(L''-L')
\end{aligned}\right\}=0,
\]
so wird derselbe Koeffizient nicht \(=0\), sondern es ist außerdem erforderlich, dass
\[
B=0,\qquad B'=0,\qquad B''=0.\}
\]
\begin{center}\rule{.25\textwidth}{.35pt}\end{center}

\{Der elegante Satz, der [Art. 117] dem berühmten \textsc{Laplace} zugeschrieben wird, ist tatsächlich zuerst von \textsc{Leonardo Eulero} gefunden worden. Denn in Comment. Acad. Petropol. Tom. XVI\HistoricalNoteEight{Handschriftliche Bemerkung von \textsc{Gauss}:] \textls[150]{Dieser} Satz findet sich an der angegebenen Stelle nicht, wohl aber auf S. 101 Folgendes: \(\int_0^1\BareRoot{\left(\log\frac1x\right)}\mathrm{d}x=\tfrac12\BareRoot{\pi}.\) Setzt man hier \(x=e^{-tt}\), so wird \(\int_0^\infty2tte^{-tt}\mathrm{d}t=\tfrac12\BareRoot{\pi}.\) Es ist aber \(2tte^{-tt}\mathrm{d}t=-\mathrm{d}(te^{-tt})+e^{-tt}\mathrm{d}t\) und \(te^{-tt}=0\) sowohl für \(t=0\) als auch für \(t=\infty\), also \(\int_0^\infty e^{-tt}\mathrm{d}t=\tfrac12\BareRoot{\pi}.\)} zeigt \textsc{Eulerus}, dass das Integral \(-\int\frac{\mathrm{d}x}{\BareRoot{\left(\log\frac1x\right)}}\), von \(x=1\) bis \(x=0\) genommen, \(=\BareRoot{\pi}\) ist, wobei \(\pi\) der halbe Umfang eines mit dem Radius \(=1\) gezeichneten Kreises ist. Setzt man nun \(x=e^{-tt}\), so erhält man
\[
\frac{-\mathrm{d}x}{\BareRoot{\left(\log\frac1x\right)}}=2e^{-tt}\mathrm{d}t.
\]

Daher ist das Integral \(\int e^{-tt}\mathrm{d}t\) von \(t=0\) bis \(t=\infty\) \(=\tfrac12\BareRoot{\pi}\), und folglich wird dasselbe Integral von \(t=-\infty\) bis \(t=+\infty\) \(=\BareRoot{\pi}.\)\}
\begin{center}\rule{.25\textwidth}{.35pt}\end{center}

\SourceLeaf{309}
\begin{center}
\begin{tabular}{c}\hline
\small Monatliche Correspondenz. Band XXI. S. 280. März 1810.\\\hline
\end{tabular}
\end{center}
Für die Notierung der Druckfehler in meiner Theoria bin ich Herrn \textsc{Oriani} sehr verbunden. Er hat ganz recht, dass ich auf S. 129 [Art. 114] hinzuzufügen vergessen habe, dass \(B,B',B''=0\) vorausgesetzt werden müssen, wenn die Bedingungsgleichung, bei der Gleichung 7 unbrauchbar ist, die dort angegebene Gestalt haben soll. Es ist übrigens klar, dass auch dann, wenn nicht \(B,B',B''=0\) gilt, Gleichung 7 unbrauchbar sein kann, nämlich wenn der 12-gliedrige Ausdruck, den \textsc{Oriani} entwickelt hat, zufällig \(=0\) oder sehr klein wird.

Dass \textsc{Euler} schon den Satz gefunden hat, aus dem der schöne, von mir \textsc{Laplace} zugeschriebene Lehrsatz sehr leicht abgeleitet werden kann, fiel mir selbst schon früher ein, allerdings erst, als die Stelle auf S. 212 [Art. 177] bereits gedruckt war; ich wollte es jedoch nicht unter die Errata setzen, weil \textsc{Laplace} wenigstens den obigen Satz zuerst in der dort verwendeten Form aufgestellt hat. ....
\begin{center}\rule{.18\textwidth}{.35pt}\end{center}

\needspace{10\baselineskip}
\begin{center}
\pdfbookmark[1]{9. Zu Art. 138.}{de-zusatz-009}
[9. Zu Art. 138.]
\end{center}
Das Kriterium für den Fall, dass der die geozentrische Bewegung tangierende Großkreis durch den Sonnenort geht, lässt sich sehr elegant auf die heliozentrischen Positionen beziehen.

Es seien
\begin{center}
\begin{tabular}{@{}l@{\quad}p{.79\linewidth}@{}}
\(R,r\)&Abstände von der Sonne für Erde und Planet;\\
\(L,l\)&Längen der Erde und des Planeten, letztere in der Bahn und beide vom aufsteigenden Knoten aus gezählt;\\
\(E,e\)&Exzentrizitäten;\\
\(V,v\)&wahre Anomalien;\\
\(P,p\)&halbe Parameter;
\end{tabular}
\end{center}
dann ist das Kriterium jenes Falls in der Gleichung
\[
\frac{r\sin l}{\BareRoot{p}}=\frac{R\sin L}{\BareRoot{P}}
\quad\text{oder}\quad
\frac{\BareRoot{p}\mathbin{.}\sin l}{1+e\cos v}=\frac{\BareRoot{P}\mathbin{.}\sin L}{1+E\cos V}
\]
enthalten.

\SourceLeaf{310}
Der Beweis stützt sich auf folgende Figur:
\begin{center}
\begin{tikzpicture}[x=.35pt,y=-.35pt,line width=.6pt,line cap=round,line join=round]
\path[use as bounding box] (1640,600) rectangle (2440,1010);
\draw (1665,818)..controls(1720,816)and(1790,816)..(1855,817)..controls(2040,815)and(2260,840)..(2371,865);
\draw (1678,952)..controls(1755,951)and(1820,946)..(1887,937)..controls(2070,927)and(2260,886)..(2371,865);
\draw (1796,632)--(1855,817)--(1887,937);
\fill (1796,632) circle[radius=2.5pt];
\fill (1800,816.5) circle[radius=2.5pt];
\fill (1835,944) circle[radius=2.5pt];
\node[inner sep=0pt,font=\fontsize{10}{11}\selectfont] at (1822,632) {\(\mathsf{B}\)};
\node[inner sep=0pt,font=\fontsize{10}{11}\selectfont] at (1805,781) {\(\mathsf{C}'\)};
\node[inner sep=0pt,font=\fontsize{10}{11}\selectfont] at (1870,782) {\(\mathsf{C}\)};
\node[inner sep=0pt,font=\fontsize{10}{11}\selectfont] at (2081,785) {\(\mathsf{l}\)};
\node[inner sep=0pt,font=\fontsize{10}{11}\selectfont] at (1833,982) {\(\mathsf{A}'\)};
\node[inner sep=0pt,font=\fontsize{10}{11}\selectfont] at (1890,980) {\(\mathsf{A}\)};
\node[inner sep=0pt,font=\fontsize{10}{11}\selectfont] at (2075,951) {\(\mathsf{L}\)};
\node[inner sep=0pt,font=\fontsize{10}{11}\selectfont] at (2400,872) {\(\AscendingNode\)};
\end{tikzpicture}
\end{center}

\(A\) Ort der Erde, \(B\) geozentrischer, \(C\) heliozentrischer Ort des Planeten; \(A',C'\) Positionen von \(A\) und \(C\) nach einem unendlich kleinen Zeitintervall \(\mathrm{d}t\).

Es ist also
\[
AA'=\mathrm{d}L,\qquad CC'=\mathrm{d}l.
\]
Wegen der Natur des Problems müssen die beiden neuen Positionen von der durch Sonne, Erde und Planet gelegten Ebene (der durch \(ACB\) dargestellten Ebene) gleich weit entfernt sein. Diese Abstände sind \(R\mathrm{d}L\sin A\) und \(r\mathrm{d}l\sin C\); da nun \(\sin A:\sin C=\sin l:\sin L\), folgt \(\dfrac{R\mathrm{d}L}{\sin L}=\dfrac{r\mathrm{d}l}{\sin l}\mathpunct{\raisebox{.45ex}{,}}\) oder, da \(RR\mathrm{d}L:rr\mathrm{d}l=\BareRoot{P}:\BareRoot{p}\):
\[
\frac{\BareRoot{P}}{R\sin L}=\frac{\BareRoot{p}}{r\sin l}\mathpunct{\raisebox{.45ex}{,}}
\]
was die obige Gleichung ist.
\begin{center}\rule{.18\textwidth}{.35pt}\end{center}

\needspace{10\baselineskip}
\begin{center}
\pdfbookmark[1]{10. Zu Art. 140.}{de-zusatz-010}
[10. Zu Art. 140.]
\end{center}
I. Es seien \(\mathfrak{A},\mathfrak{A}',\mathfrak{A}''\) die Abstände der drei Punkte \(A,A',A''\) vom Großkreis \(BB^*B''\); \(h\) die Neigung dieses Großkreises gegen die Ekliptik und \(H\) die Länge seines aufsteigenden Knotens auf der Ekliptik. Dann hat man
\[
\begin{aligned}
\sin\mathfrak{A}&=\sin h\sin(l-H)\\
\sin\mathfrak{A}'&=\sin h\sin(l'-H)\\
\sin\mathfrak{A}''&=\sin h\sin(l''-H),
\end{aligned}
\]
woraus leicht mithilfe von Lemma I in Art. 78 folgt:
\[
\begin{aligned}
1)\quad &\sin\mathfrak{A}\sin(l''-l')+\sin\mathfrak{A}'\sin(l-l'')\\
&\qquad+\sin\mathfrak{A}''\sin(l'-l)=0.
\end{aligned}
\]

II. Es seien ferner \(B,B^*,B''\) die Winkel, die der Großkreis \(BB^*B''\) mit \(AB,A'B^*,A''B''\) bildet; dann gilt
\[
\begin{aligned}
\sin\mathfrak{A}&=\sin\delta\sin B\\
\sin\mathfrak{A}'&=\sin(\delta'-\sigma)\sin B^*\\
\sin\mathfrak{A}''&=\sin\delta''\sin B''.
\end{aligned}
\]

\SourceLeaf{311}
Die Gleichung 1 erhält demnach folgende Gestalt:
\[
\begin{aligned}
2)\quad &\sin\delta\sin B\sin(l''-l')\\
&\quad+\sin(\delta'-\sigma)\sin B^*\sin(l-l'')\\
&\quad+\sin\delta''\sin B''\sin(l'-l)=0.
\end{aligned}
\]

III. Man hat ferner
\[
\left.\begin{aligned}
A''D'-\delta''&=B''D'\\
AD'-\delta&=BD'\\
\frac{\sin B''D'}{\sin BD'}&=\frac{\sin B}{\sin B''}
\end{aligned}\right\}
\quad\text{folglich}\quad a=\frac{R\sin\delta\sin B}{R''\sin\delta''\sin B''}
\]
und
\[
3)\qquad \sin\delta\sin B=\frac{aR''\sin\delta''\sin B''}{R}\mathpunct{\raisebox{.45ex}{,}}
\]
wie auch
\[
\left.\begin{aligned}
A''D-\delta''&=B''D\\
A'D-\delta'+\sigma&=B^*D\\
\frac{\sin B''D}{\sin B^*D}&=\frac{\sin B^*}{\sin B''}
\end{aligned}\right\}
\quad\text{folglich}\quad b=\frac{R'\sin\delta'\sin B^*}{R''\sin\delta''\sin B''}
\]
und
\[
4)\qquad \sin B^*=\frac{bR''\sin\delta''\sin B''}{R'\sin\delta'}\mathpunct{\cdot}
\]

Setzt man diese Werte aus 3, 4 in 2 ein, so erhält man eine Gleichung, die sich bei näherer Betrachtung als identisch mit der ersten Gleichung am Schluss von Art. 140 erweist.

IV. Um die andere Formel zu beweisen, sei \(P\) der Pol der Ekliptik, \(H\) der Punkt der Ekliptik, dessen Länge oben mit demselben Buchstaben bezeichnet wurde, der also mit \(BB''\) auf einem Großkreis liegt,
\[
\begin{aligned}
\text{also}\qquad HP&=90^0\\
BP&=90^0-\beta\\
B''P&=90^0-\beta''\\
BHP&=90^0-h\\
BPB''&=\alpha''-\alpha;
\end{aligned}
\]
\begin{center}
\begin{tikzpicture}[x=.25pt,y=-.25pt,line width=.6pt,line cap=round,line join=round]
\path[use as bounding box] (1850,2220) rectangle (2310,2885);
\draw (2151,2266)..controls(2060,2365)and(1970,2470)..(1929,2590);
\draw (1929,2590)..controls(1965,2635)and(2017,2685)..(2066,2723)..controls(2125,2770)and(2200,2810)..(2253,2828);
\draw (2253,2828)..controls(2260,2640)and(2215,2425)..(2151,2266);
\draw (2151,2266)..controls(2110,2395)and(2083,2575)..(2066,2723);
\node[inner sep=0pt,font=\fontsize{10}{11}\selectfont] at (2180,2262) {\(\mathsf{P}\)};
\node[inner sep=0pt,font=\fontsize{10}{11}\selectfont] at (1898,2598) {\(\mathsf{B}''\)};
\node[inner sep=0pt,font=\fontsize{10}{11}\selectfont] at (2056,2753) {\(\mathsf{B}\)};
\node[inner sep=0pt,font=\fontsize{10}{11}\selectfont] at (2253,2858) {\(\mathsf{H}\)};
\end{tikzpicture}
\end{center}
\[
\sin HB''P=\frac{\cos\beta\sin(\alpha''-\alpha)}{\sin BB''}\quad\text{(im Dreieck }BPB''\text{)}
\]
\[
\sin HB''P=\frac{\cos h}{\cos\beta''}\quad\text{(in dem Dreieck }HB''P\text{),}
\]
folglich
\[
5)\qquad \sin(\alpha''-\alpha)=\frac{\sin BB''\mathbin{.}\cos h}{\cos\beta\cos\beta''}\mathpunct{\cdot}
\]

Nun ist nach Art. 138, (7),
\[
S=\operatorname{tang}\beta\sin(\alpha''-l')-\operatorname{tang}\beta''\sin(\alpha-l'),
\]
\SourceLeaf{312}
also, da leicht zu erkennen ist, dass
\[
\operatorname{tang}\beta=\operatorname{tang}h\sin(\alpha-H),\quad\operatorname{tang}\beta''=\operatorname{tang}h\sin(\alpha''-H):
\]
\[
\begin{aligned}
S=\operatorname{tang}h\{&\sin(\alpha''-l')\sin(\alpha-H)\\
&-\sin(\alpha-l')\sin(\alpha''-H)\}
\end{aligned}
\]
oder, da nach Lemma I in Art. 78 (wenn dort \(A,B,C\ldots\ \alpha-l',\alpha''-l',H-l'\) eingesetzt werden, und zwar die letzteren anstelle der ersteren) identisch gilt
\[
\begin{aligned}
&\sin(\alpha-H)\sin(\alpha''-l')+\sin(H-\alpha'')\sin(\alpha-l')\\
&\qquad+\sin(\alpha''-\alpha)\sin(H-l')=0:
\end{aligned}
\]
\[
S=\operatorname{tang}h\sin(\alpha''-\alpha)\sin(l'-H),
\]
oder, wenn man für \(\sin(\alpha''-\alpha)\) den Wert aus 5 einsetzt,
\[
6)\qquad S=\frac{\sin h\sin(l'-H)\sin BB''}{\cos\beta\cos\beta''}=\frac{\sin\mathfrak{A}'\sin BB''}{\cos\beta\cos\beta''}\mathpunct{\cdot}
\]

V. Wir haben ferner
\[
\sin\mathfrak{A}'=\sin AB^*\mathbin{.}\sin B^*=\sin(\delta'-\sigma)\sin B^*.
\]

Es ist also (Schluss von Art. 140)
\[
U=\frac{S}{\sin(\delta'-\sigma)}=\frac{\sin B^*\sin BB''}{\cos\beta\cos\beta''}
\]
oder da
\[
\sin BB'':\sin BD'=\sin\varepsilon':\sin B'',
\]
das heißt
\[
\sin BB''=\frac{\sin(AD'-\delta)\sin\varepsilon'}{\sin B''}:
\]
\[
U=\frac{\sin(AD'-\delta)\sin\varepsilon'\sin B^*}{\cos\beta\cos\beta''\sin B''}
\]
oder
\[
\frac{\sin B^*}{\sin B''}=\frac{U\cos\beta\cos\beta''}{\sin(AD'-\delta)\sin\varepsilon'}\mathpunct{\cdot}
\]

Setzt man dies in die obige Gleichung \(b=\dfrac{R'\sin\delta'\sin B^*}{R''\sin\delta''\sin B''}\) ein, so erhält man
\[
b=\frac{R'\sin\delta'}{R''\sin\delta''}\cdot\frac{U\cos\beta\cos\beta''}{\sin(AD'-\delta)\sin\varepsilon'}\mathpunct{\raisebox{.45ex}{,}}
\]
identisch mit der Gleichung am Schluss von Art. 140.
\begin{center}\rule{.18\textwidth}{.35pt}\end{center}

\needspace{12\baselineskip}
\SourceLeaf{313}
\begin{center}
\pdfbookmark[1]{11. Zu Art. 182–184.}{de-zusatz-011}
[11. Zu Art. 182--184.]
\end{center}
\begin{center}
\small
\rule{\textwidth}{.35pt}\par
Zeitschrift für Astronomie, herausgegeben von B. \textsc{von Lindenau} und J. G. F. \textsc{Bohnenberger}.\par
Erster Band. Heft für März und April 1816.\par
\rule{\textwidth}{.35pt}
\end{center}
Ich zeige bei dieser Gelegenheit noch eine Berichtigung an, die auf S. 218 und] 219 [S. 250--252 dieses Bandes] der Theoria Motus Corporum Coelestium vorzunehmen ist. Man lese nämlich
\[
\begin{aligned}
&\text{S. 218 Z. 3 statt}\quad e^{-\frac{hh\sigma\sigma}{\delta'''}}\quad\text{. . . .}\quad e^{-hh\delta'''\sigma\sigma}\\[5pt]
&\phantom{\text{S. 218 }}\text{Z. 4 statt}\quad\BareRoot{\frac{1}{\delta'''}}\quad\text{. . . . . .}\quad\BareRoot{\delta'''}\\[5pt]
&\text{S. 219 Z. 8 statt}\quad\BareRoot{A},\BareRoot{B'},\BareRoot{C''},\BareRoot{D'''}\\[4pt]
&\qquad\text{der Ordnung nach}\quad
\frac{1}{\BareRoot{A}}\mathpunct{\raisebox{.45ex}{,}}\quad
\frac{1}{\BareRoot{B'}}\mathpunct{\raisebox{.45ex}{,}}\quad
\frac{1}{\BareRoot{C''}}\mathpunct{\raisebox{.45ex}{,}}\quad
\frac{1}{\BareRoot{D'''}}\mathpunct{\cdot}
\end{aligned}
\]

Diese Unrichtigkeit hat ihren Ursprung darin, dass früher bei der Untersuchung andere Bezeichnungen verwendet worden waren, deren Austausch an den angegebenen Stellen versäumt wurde. Das numerische Beispiel ist, wie man sieht, gemäß den berichtigten Ausdrücken berechnet, doch wurde darin ein Rechenfehler begangen. Die Gleichung auf S. 219, Z. 5 von unten, muss nämlich lauten
\[
6633r=12707+2P-9Q+123R,
\]
folglich die Genauigkeit von \(r\) auf S. 220
\[
=\BareRoot{\frac{2211}{41}}=7{,}34.
\]

Herr \textsc{Nicolai} hat mich auf diese Berichtigungen aufmerksam gemacht; ich spreche ihm dafür hier meinen verbindlichsten Dank aus.
\begin{center}\rule{.18\textwidth}{.35pt}\end{center}

\needspace{10\baselineskip}
\begin{center}
\pdfbookmark[1]{12. Zu Art. 183.}{de-zusatz-012}
[12. Zu Art. 183.]
\end{center}
\begin{center}
Bestimmung der wahrscheinlichen Fehler der Resultate\\
der Methode der kleinsten Quadrate.
\end{center}
Man nehme an, der Algorithmus, der im I. Band der G[öttinger] C[ommenta\-tiones: Disquisitio de elementis ellipticis Palladis, Werke, Band VI, S. 21--22] gelehrt wird, führe auf folgende Gleichungen zur Bestimmung der unbekannten \SourceLeaf{314}Größen \(p,q,r,s\)
\[
\begin{aligned}
\relax[A=]\;0&=\lambda+\alpha p+\beta q+\gamma r+\delta s\\
[B=]\;0&=\lambda'\phantom{+\alpha p}+\beta'q+\gamma'r+\delta's\\
[C=]\;0&=\lambda''\phantom{+\alpha p+\beta q}+\gamma''r+\delta''s\\
[D=]\;0&=\lambda'''\phantom{+\alpha p+\beta q+\gamma r}+\delta'''s.
\end{aligned}
\]

Man bestimme \(\pi,\chi,\rho,\sigma\) durch die Gleichungen
\[
\begin{aligned}
&\alpha\pi=\text{Wahrsch. Beobachtungsfehler}\\
&\beta\pi+\beta'\chi=0\\
&\gamma\pi+\gamma'\chi+\gamma''\rho=0\\
&\delta\pi+\delta'\chi+\delta''\rho+\delta'''\sigma=0,
\end{aligned}
\]
so ist der wahrscheinliche Fehler von \(p\):
\[
\BareRoot{(\alpha\pi\pi+\beta'\chi\chi+\gamma''\rho\rho+\delta'''\sigma\sigma)}.
\]
Noch eleganter so: Aus den Gleichungen
\[
\begin{aligned}
\alpha p+\beta q+\gamma r+\delta s&=u\\
\beta'q+\gamma'r+\delta's&=u'\\
\gamma''r+\delta''s&=u''\\
\delta'''s&=u'''
\end{aligned}
\]
entstehe durch Elimination
\[
\begin{aligned}
p&=p^0u+p'u'+p''u''+p'''u'''\\
q&=\phantom{p^0u+{}}q'u'+q''u''+q'''u'''\\
r&=\phantom{p^0u+p'u'+{}}r''u''+r'''u'''\\
s&=\phantom{p^0u+p'u'+p''u''+{}}s'''u''';
\end{aligned}
\]
dann sind die wahrscheinlichsten Werte
\[
\begin{aligned}
-p&=p^0\lambda+p'\lambda'+p''\lambda''+p'''\lambda'''\\
-q&=\phantom{p^0\lambda+{}}q'\lambda'+q''\lambda''+q'''\lambda'''\\
-r&=\phantom{p^0\lambda+p'\lambda'+{}}r''\lambda''+r'''\lambda'''\\
-s&=\phantom{p^0\lambda+p'\lambda'+p''\lambda''+{}}s'''\lambda'''
\end{aligned}
\]
und die wahrscheinlichen Fehler dieser Bestimmungen, den wahrscheinlichen Fehler der Beobachtungen \(=1\) gesetzt:
\SourceLeaf{315}
\[
\begin{aligned}
\text{für }p\;\text{. . . . .}\quad&\BareRoot{(\alpha p^0p^0+\beta'p'p'+\gamma''p''p''+\delta'''p'''p''')}\\[5pt]
\text{» }q\;\text{. . . . .}\quad&\BareRoot{(\beta'q'q'+\gamma''q''q''+\delta'''q'''q''')}\\[5pt]
\text{» }r\;\text{. . . . .}\quad&\BareRoot{(\gamma''r''r''+\delta'''r'''r''')}\\[5pt]
\text{» }s\;\text{. . . . .}\quad&s'''\BareRoot{\delta'''}=\BareRoot{\frac{1}{\delta'''}}\\[10pt]
\text{» }r\;\text{. . . . .}\quad&\BareRoot{\left(\frac{1}{\gamma''}+\frac{\delta''\delta''}{\gamma''\gamma''\delta'''}\right)}\mathpunct{\cdot}
\end{aligned}
\]
\begin{center}\rule{.18\textwidth}{.35pt}\end{center}

\needspace{12\baselineskip}
\begin{center}
\pdfbookmark[1]{13. Anfangszustand und Elemente einer Planetenbahn}{de-zusatz-013}
[13.]
\end{center}
\begin{center}
Zusammenhang des Anfangszustands mit den Elementen [einer Planetenbahn].
\end{center}
\begin{center}
\begin{tabular}{@{}ll@{}}
\(r\) . . . . . . . . . . . & Radiusvektor\\
\(v\) . . . . . . . . . . . & Länge in der Bahn\\
\(\lambda\) . . . . . . . . . . . & Länge in der Ekliptik\\
\(\beta\) . . . . . . . . . . . & Breite\\
\(\AscendingNode\) . . . . . . . . . . . & Länge des aufsteigenden Knotens\\
\(i\) . . . . . . . . . . . & Neigung der Bahn\\
\(e=\sin\varphi\) . . . . & Exzentrizität\\
\(p\) . . . . . . . . . . . & Halbparameter\\
\(\omega\) . . . . . . . . . . & Perihel\\
\(t\) . . . . . . . . . . . & Zeit\\
\(k\) . . . . . . . . . . & Konstante \(=\BareRoot{\odot}\)
\end{tabular}
\end{center}
\[
\begin{aligned}
1)\quad&\operatorname{tang}\beta=\operatorname{tang}i\sin(\lambda-\AscendingNode)\\[6pt]
2)\quad&\frac{\mathrm{d}\beta}{\cos\beta^2\,\mathrm{d}\lambda}=\operatorname{tang}i\cos(\lambda-\AscendingNode)\\[6pt]
3)\quad&\frac{rr\,\mathrm{d}v}{k\,\mathrm{d}t}=\BareRoot{p}
\end{aligned}\qquad\begin{aligned}
4)\quad&\frac{r^3\mathrm{d}v^2}{\odot\,\mathrm{d}t^2}-1=e\cos(v-\omega)\\[6pt]
5)\quad&\frac{rr\,\mathrm{d}r\,\mathrm{d}v}{\odot\,\mathrm{d}t^2}=e\sin(v-\omega)\\[6pt]
6)\quad&\frac{2}{r}-\frac{rr\,\mathrm{d}v^2+\mathrm{d}r^2}{\odot\,\mathrm{d}t^2}=\frac{1}{a}
\end{aligned}
\]
\[
\begin{aligned}
7)\quad&2\operatorname{Arc\,tang}\left\{\BareRoot{\frac{1-e}{1+e}}\cdot\operatorname{tg}\tfrac12(v-\omega)\right\}\\[5pt]
&\quad-\frac{e\BareRoot{(1-ee)}\mathord{.}\sin(v-\omega)}{1+e\cos(v-\omega)}-k\int\frac{\mathrm{d}t}{a^{\frac32}}=\varepsilon-\omega.
\end{aligned}
\]
\begin{center}\rule{.18\textwidth}{.35pt}\end{center}

\needspace{10\baselineskip}
\SourceLeaf{316}
\begin{center}
\pdfbookmark[1]{14. Verbesserung der Elemente anhand von vier Oppositionen}{de-zusatz-014}
[14.]
\end{center}
\begin{center}
\{Über die Verbesserung der Elemente eines Planeten\\anhand von vier beobachteten Oppositionen.\}
\end{center}
Sind die Elemente eines Planeten bereits so genau bekannt, dass die angenommenen Werte nur sehr wenig von den wahren abweichen, und liegen Beobachtungen von vier Oppositionen vor, lassen sich die Elemente leichter und einfacher verbessern als bei vier beliebig gewählten Planetenörtern. Die Theorie dieser Untersuchung wurde bereits in der Abhandlung »Disquisitio de elementis ellipticis Palladis« dargelegt. Hier folgen einige praktische Bemerkungen, die allgemein bei der Berechnung von Oppositionen und ähnlichen Fällen brauchbar sind.

Zuerst muss die Epoche verbessert werden. Man berechnet aus einer beliebigen Beobachtung, am besten aus einer, die zu einer der mittleren Oppositionen gehört, die geozentrische Länge und Breite des Planeten. Mithilfe des Radiusvektors, den man aus der unveränderten Epoche mit den bekannten Formeln erhält, berechnet man daraus die heliozentrische Länge und Breite und aus diesen die Länge in der Bahn. Nachdem man die Störungen bei dieser Länge berücksichtigt hat (sofern dafür bereits Formeln vorliegen), leitet man daraus die mittlere Anomalie ab. Vergleicht man sie mit der aus der unveränderten Epoche erhaltenen mittleren Anomalie, so ergibt sich die Änderung der Epoche. Liegen keine Beobachtungen vor und sind nur die berechneten Längen und Breiten zur Zeit der vier Oppositionen gegeben, so ist eine dieser Längen zu wählen. Es ist jedoch besser, die Beobachtungen selbst vorzunehmen, als sich auf die Berechnungen anderer zu verlassen.

Mit der so verbesserten Epoche und den übrigen, unveränderten Elementen berechnet man nun vorläufig die vier Oppositionen. Frühere Berechnungen lassen sich dabei mit hinreichender Genauigkeit verwenden. Zur möglichst einfachen Berechnung einer Opposition verfährt man folgendermaßen.

Liegen Beobachtungen von mehreren Orten vor, wählt man die Beobachtungen des Ortes, der die meisten geliefert hat. Aus den angegebenen Zeiten des Meridiandurchgangs bestimmt man die Kulminationszeiten des Planeten im Abstand von jeweils zwei Tagen für den gesamten Zeitraum, den die Beobachtungen abdecken. Durch eine vorläufige Rechnung für einen Tag in der Mitte der Beobachtungszeit bestimmt man die Entfernung des Planeten von der Erde und daraus die Zeit, die das Licht für den Weg vom Planeten zur Erde benötigt. Diese Zeit ist von den Kulminationszeiten abzuziehen. Damit ist die Aberration berücksichtigt. Aus der verbesserten Epoche leitet man nun durch Abziehen der Perihellänge zur Zeit der Epoche die mittlere Anomalie ab. Mithilfe der täglichen tropischen Bewegung bestimmt man daraus die mittleren Anomalien für die gewählten Tage und aus diesen die Rektaszensionen und Deklinationen. Um die Nutation zu berücksichtigen, verwendet man die wahre Länge des Knotens. Man erhält sie, indem man die Nutation in der Länge (\textsc{Bohnenbergers} Astron. p. 672) zur mittleren, durch die Elemente gegebenen Länge addiert. Die Parallaxe berücksichtigt man nach dem in der Theoria motus Corpor. Coel. art. 59 oder 70 erläuterten Verfahren. Es ist leicht einzusehen, warum die Rechnung auch dann im Abstand von zwei Tagen durchgeführt wird, wenn an einigen dieser Tage keine Beobachtungen vorliegen. Durch Differenzen kann man die Rechnung sehr bequem prüfen, sodass kein Fehler übersehen werden kann. Durch genaue Interpolation erhält man anschließend die Berechnungen für \textls[150]{alle} Tage.

Die so erhaltenen Rektaszensionen und Deklinationen vergleicht man mit den beobachteten Werten und bestimmt daraus die mittlere Abweichung sowohl der Rektaszension als auch der Deklination. Indem man diese Abweichungen zu den berechneten Werten addiert, leitet man die geozentrische Länge für den Tag der Opposition ab. Dieser Tag lässt sich sehr schnell \SourceLeaf{317}durch Vergleich der Beobachtungen mit den berechneten Sonnenlängen finden. Dieselbe Länge bestimmt man für einen Zeitpunkt, der um einen beliebigen Betrag (etwa einige Stunden) von der zuvor angenommenen Zeit abweicht. Nun sucht man durch Interpolation den Augenblick zu bestimmen, in dem sich die Längen der Sonne und des Planeten um genau \(180^{0}\) unterscheiden. Bei der Berechnung für die Sonne ist für die um die Aberration des Planeten korrigierte Kulminationszeit die \textls[150]{wahre} Länge zu suchen, also die anhand der Tafeln gefundene Länge, die die Aberration der Sonne bereits einschließt, um diese Aberration zu erhöhen.

Liegen nur wenige Beobachtungen vor (etwa bis zu sechs), so kann man die Rektaszensionen und Deklinationen auch nur für die Beobachtungstage berechnen, wenn das günstiger erscheint.

Bei der vorläufigen Berechnung der Oppositionen kann man die Aberration, Nutation und Parallaxe gegebenenfalls vernachlässigen. Will man die Oppositionen jedoch nur einmal berechnen, so muss man sie berücksichtigen.

Aus den für die Zeit der vier Oppositionen gefundenen Längen und Breiten leitet man nun nach dem in der Abhandlung de Elementis Palladis angegebenen Verfahren die Verbesserungen der einzelnen Elemente ab.

\par\medskip\begin{center}\rule{.22\textwidth}{.3pt}\end{center}

\needspace{10\baselineskip}
\hypertarget{de-native-317-zusatz15}{}
\begin{center}
\pdfbookmark[1]{15. Differentialformeln zur Berechnung der Oppositionen}{de-zusatz-015}
[15.]
\end{center}
\begin{center}
Differentialformeln zur Berechnung der Oppositionen.
\end{center}
\begin{center}
\begin{tabular}{@{}ll@{}}
\(\lambda\) & berechnete heliozentrische Länge\\
\(\lambda^{\prime}\) & beobachtete heliozentrische Länge\\
\(\omega\) & Perihel\\
\(v\) & wahre Anomalie\\
\(E\) & exzentrische Anomalie\\
\(e=\sin\varphi\) & Exzentrizität\\[5pt]
\(r\) & Radiusvektor\\
\(a\) & große Halbachse\\
\(i\) & Neigung der Bahn\\
\(\AscendingNode\) & Knoten\\
\(\vartheta\) & heliozentrische Breite\\
\(\beta\) & geozentrische Breite\\[5pt]
\(n\) & Tage seit der Epoche\\
\(\mathord{7}\) & tägliche Bewegung
\end{tabular}
\end{center}
\[
\begin{aligned}
\frac{\sin2(\lambda-\AscendingNode)}{\sin2(v+\omega-\AscendingNode)}&=A,\\[5pt]
\frac{Aaa\cos\varphi}{rr}&=B,\\[5pt]
\frac{Aaa\sin E(2-ee-e\cos E)}{rr}&=C,
\end{aligned}
\]
\[
\begin{aligned}
\mathrm{d}\lambda={}&B\mathord{.}\mathrm{dEp.}+nB\mathord{.}\mathrm{d}\mathord{7}+(A-B)\mathrm{d}\omega+C\mathord{.}\mathrm{d}\varphi\\
&+(1-A)\mathrm{d}\AscendingNode-\tfrac12\operatorname{tang}i\sin2(\lambda-\AscendingNode)\mathrm{d}i;
\end{aligned}
\]
\[
\frac{\sin\beta\sin(\beta-\vartheta)}{\sin\vartheta}=D,\qquad
\sin\beta\cos(\beta-\vartheta)\cos\vartheta=\mathrm{E},
\]
\[
\frac{Da\operatorname{tang}\varphi\sin v}{r}=F,\qquad
\frac{Da\cos\varphi\cos v}{r}=G,
\]
\[
\begin{aligned}
\mathrm{d}\beta={}&-F\mathord{.}\mathrm{dEp.}+\left(\frac{2D}{3\mathord{7}}-nF\right)\mathrm{d}\mathord{7}+F\mathord{.}\mathrm{d}\omega+G\mathord{.}\mathrm{d}\varphi\\
&-\frac{\mathrm{E}}{\operatorname{tang}(\lambda^{\prime}-\AscendingNode)}\mathrm{d}\AscendingNode
+\frac{\mathrm{E}}{\sin i\cos i}\mathrm{d}i.
\end{aligned}
\]
\SourceLeaf{318}
\Needspace{9\baselineskip}
\begin{center}
Beispiel. Opposition der Pallas im Jahr 1807.
\end{center}
[Mit den in der Disquisitio de elementis ellipticis Palladis \mbox{art. 2. 3. 8} angegebenen Werten
\begin{center}

\end{center}
[und den leicht zu bestimmenden
\[
E=93^{0}\,46^{\prime}\,4^{\prime\prime}\qquad \log r=0{,}44916
\]
ergibt die Rechnung:]
\begin{center}
\GaussNewcommand{\arraystretch}{1.4}
%
\end{center}
\[
\begin{aligned}
\mathrm{d}\lambda={}&0{,}99584\,\mathrm{dEp.}+1579{,}03\,\mathrm{d}\mathord{7}+2{,}00486\,\mathrm{d}\varphi\\
&+0{,}06456\,\mathrm{d}\omega-0{,}06040\,\mathrm{d}\AscendingNode-0{,}33750\,\mathrm{d}i
\end{aligned}
\]
\[
\begin{aligned}
\mathrm{d}\beta={}&-0{,}08089\,\mathrm{dEp.}-67{,}22\,\mathrm{d}\mathord{7}-0{,}09970\,\mathrm{d}\varphi\\
&+0{,}08089\,\mathrm{d}\omega-0{,}46359\,\mathrm{d}\AscendingNode+1{,}22803\,\mathrm{d}i.
\end{aligned}
\]
\par\medskip\begin{center}\rule{.22\textwidth}{.3pt}\end{center}

\needspace{12\baselineskip}
\SourceLeaf{319}
\pdfbookmark[1]{16. Über die Zodiaken der Himmelskörper}{de-zusatz-016}
\begin{center}
[Über die Zodiaken der Himmelskörper.]
\end{center}

\begin{center}
[16.]
\end{center}

\par\noindent\rule{\textwidth}{.3pt}\par

\noindent\small Astronomische Nachrichten. Band XXVII. Nr. 625. Seite 1. 29. Januar 1848.\normalsize

\par\noindent\rule{\textwidth}{.3pt}\par

\begin{center}
Schreiben des Herrn Geheimen Hofrats \textsc{Gauss} an den Herausgeber.

Göttingen, 23. November 1847.
\end{center}

Der in Nr. 615 der A.\,N. abgedruckte zweite Satz von Bahnelementen der Iris, den Herr Prof. \textsc{Goldschmidt} gleich nach dem 19\textsuperscript{.} September berechnet hatte, stimmte auch in den beiden folgenden Monaten noch gut mit den Beobachtungen überein (am 17\textsuperscript{.} und 18\textsuperscript{.} November betrug die Differenz zu Herrn \textsc{Rümkers} Meridianbeobachtung \(16^{\prime\prime}\) in Rektaszension\ und \(2^{\prime\prime}\) in Deklination). Man kann diese Bahnelemente daher schon als sehr gute Näherung betrachten, und ich habe deshalb Herrn Prof. \textsc{Goldschmidt} veranlasst, daraus den Zodiakus der Iris zu berechnen. Das Ergebnis dieser Arbeit gebe ich nachstehend wieder, da es die Suche nach demselben Objekt in früheren Beobachtungen erleichtern kann.

Bei dieser Gelegenheit nehme ich den Aufsatz\HistoricalNoteEight{Band VI, S. 106.]} wieder zur Hand, in dem ich vor 44 Jahren das allgemeine Verfahren zur Bestimmung der Grenzen eines solchen Zodiakus angegeben habe. Ich sehe, dass ich darin auch schon die Ausnahmefälle angedeutet habe, in denen der Bereich der Himmelskugel, in dem ein nach den \textsc{Kepler}schen Gesetzen um die Sonne kreisender Himmelskörper geozentrisch erscheinen kann, entweder gar keine oder nur eine Grenze hat, obwohl das Verfahren im ersten Fall eine geschlossene
\SourceLeaf{320}Kurve, im zweiten zwei solche Kurven ergibt. Dort wird auch die Frage aufgeworfen, was die durch Rechnung gefundenen Kurven in solchen Ausnahmefällen eigentlich bedeuten. Ich habe mich damals auf diese Andeutungen beschränkt, weil eine ausführlichere Behandlung dort ein Horsd’oeuvre gewesen wäre und ich auch gern anderen das Vergnügen lassen wollte, sich mit einer meiner Meinung nach nicht uninteressanten mathematischen Aufgabe zu beschäftigen. Da ich jedoch nicht erfahren habe, dass jemand anderes in der langen Zwischenzeit die mir inzwischen völlig entfallene Frage aufgegriffen hätte, nutze ich diese Gelegenheit, um hier wenigstens das Wesentliche zur Beantwortung mitzuteilen.

Ein geozentrischer Ort des betreffenden Planeten (oder Kometen) ergibt sich, wenn man einen Punkt seiner Bahn mit einem Punkt der Erdbahn kombiniert. Derselbe geozentrische Ort kann sich aber auch aus zwei, drei oder vier verschiedenen Kombinationen ergeben. Zur Veranschaulichung lege man durch die Sonne eine Ebene, die senkrecht zu der Geraden steht, die einen vorgegebenen geozentrischen Ort auf der Himmelskugel darstellt, und projiziere sowohl die Erdbahn als auch die Planetenbahn orthografisch auf diese Ebene. Beide Projektionen sind Ellipsen oder, allgemeiner, Kegelschnitte, die sich entweder gar nicht, zweimal oder viermal schneiden. Eine Berührung ist dabei als das Zusammenfallen zweier Schnittpunkte anzusehen. Jeder Schnittpunkt stellt einen geozentrischen Ort dar, der entweder mit dem vorgegebenen Ort übereinstimmt oder ihm auf der Himmelskugel gegenüberliegt. Das hängt davon ab, welcher der beiden Punkte der Planetenbahn und der Erdbahn, deren Projektionen zusammenfallen, höher liegt. Als Oberseite der Projektionsebene gilt dabei diejenige, auf der der vorgegebene geozentrische Ort liegt.

Daraus ist klar, dass ein beliebiger Punkt der Himmelskugel, der als möglicher geozentrischer Ort vorgegeben wird, dies entweder auf gar keine Weise, auf eine Weise oder auf zwei, drei oder vier Weisen sein kann. Für einen gegebenen Planeten gliedert sich so die ganze Oberfläche der Himmelskugel in verschiedene Teile. Die nach meinem Verfahren bestimmten Kurven sind allgemein gesprochen nichts anderes als Trennlinien zwischen zwei Flächenteilen der Kugel, wobei die Punkte auf der einen Seite auf zwei Weisen mehr geozentrische Orte sein können als die auf der
\SourceLeaf{321}anderen Seite. Die Punkte auf den Trennlinien bilden den Übergang, d. h. sie können auf eine Weise mehr als die Punkte auf der einen Seite und auf eine Weise weniger als die Punkte auf der anderen Seite geozentrische Orte sein. Es lässt sich auch ein Kriterium angeben, nach dem man a priori entscheiden kann, auf welcher Seite der Trennlinie es zwei Lösungen mehr gibt als auf der anderen. Darauf möchte ich hier nicht weiter eingehen\HistoricalNoteEight{Siehe Notiz 17.]}.

Alle bisher bekannten Planeten haben Bahnen, bei denen die aus der Theorie gewonnenen Trennlinien stets tatsächliche Grenzen sind. Es gibt nämlich zwei Trennlinien, die die Himmelskugel in drei Flächenbereiche unterteilen. Zwei davon sind voneinander getrennte Flächen, in die gar keine geozentrischen Orte fallen. Der dritte, gürtelförmige Bereich zwischen ihnen enthält alle geozentrischen Orte. Jeder Punkt innerhalb des Gürtels kann auf zwei Weisen und jeder Punkt auf der Grenze auf eine Weise ein geozentrischer Ort sein.

Man kann sich aber hypothetische Bahnen vorstellen\HistoricalNoteDouble{Siehe Notiz 18.]} (mehrere Kometenbahnen könnten vielleicht unter diesen Fall fallen, was ich bisher jedoch nicht untersucht habe), bei denen zwei Grenzen die Himmelskugel ebenfalls in drei Teile teilen. Der eine Teil enthält gar keine geozentrischen Orte, der andere die geozentrischen Orte, die sich auf zwei Weisen ergeben, der dritte hingegen die Punkte, die auf vier verschiedene Weisen geozentrische Orte sein können.

Weitere Vielfalt ergibt sich, wenn eine Trennlinie sich selbst ein- oder zweimal schneidet und so eine einfache oder doppelte Schleife bildet. Im ersten Fall trennt sie zwei, im zweiten drei Flächenbereiche vom gürtelförmigen Teil ab, in denen es entsprechend 4 und 0 oder 4, 0, 4 Lösungen gibt.

Wieder anders verhält es sich mit einer Bahn, die wie ein Kettenglied in die Erdbahn eingreift. In einem solchen Fall gibt es nur eine zusammenhängende Grenzlinie und damit zwei getrennte Flächenteile. Die Punkte des einen Teils können auf eine Weise, die des anderen Teils auf drei Weisen geozentrische Orte sein.

\needspace{29\baselineskip}
\SourceLeaf{322}
\begin{center}
Zodiakus der Iris.
\end{center}
\begingroup\small
\setlength{\tabcolsep}{7pt}
\GaussNewcommand{\arraystretch}{1.15}
\begin{center}

\end{center}
\endgroup
\par\medskip\begin{center}\rule{.22\textwidth}{.3pt}\end{center}

\needspace{10\baselineskip}
\hypertarget{de-native-322-zusatz17}{}
\pdfbookmark[1]{17. Zodiakus auf der Himmelskugel}{de-zusatz-017}
\begin{center}
[17.]

Zodiakus auf der Himmelskugel.

28. Okt. 1847.
\end{center}

Für jeden Punkt der Himmelskugel gibt es entweder keine, eine oder mehrere Kombinationen, durch die der eine Planet vom anderen aus an diesem Punkt sichtbar ist, also eine bestimmte Anzahl von Lösungen. Beim Überschreiten der Grenzlinie ändert sich die Anzahl der Lösungen jedes Mal um 2. Solange man aber auf einem beliebigen Weg auf der Himmelskugel die Grenzlinie nicht trifft, bleibt die Zahl der Lösungen unverändert. Die Frage ist nun, wie man die Seite der Grenze mit zwei Lösungen mehr von der anderen Seite mit zwei Lösungen weniger unterscheidet. Dazu dienen die folgenden Überlegungen.

1. Es sei \(p\) ein Punkt der Planetenbahn, von der aus die Punkte der anderen Bahn auf die Himmelskugel projiziert werden, \(P\) der \SourceLeaf{323}entsprechende Punkt der anderen Bahn und \(\Pi\) der Punkt der Knotenlinie, an dem sich die Tangenten an die beiden Planetenbahnen in \(p\) und \(P\) schneiden. Ferner sei
\[
p\Pi=n,\qquad P\Pi=N,\qquad pP=\Delta,
\]
\(S\) ein anderer beliebiger fester Punkt der Knotenlinie (etwa die Sonne). Die drei Figuren sind in drei verschiedenen Ebenen vorzustellen: I in der Ebene durch \(\Pi pP\), II in der Ebene durch \(\Pi Sp\), III in der Ebene durch \(\Pi SP\). Ferner bezeichnen wir mit
\begin{quote}
\noindent \(p,P\) die Winkel der Ebenen II und III mit I,\\
\(q,Q\) die Winkel \(p\Pi S,P\Pi S\),\\
\(u,U\) die Winkel \(\Pi pP,\Pi Pp\),\\
\(r,R\) die Krümmungsradien der beiden Bahnen in \(p\) und \(P\).
\end{quote}

Nun seien \(p^{\prime},P^{\prime}\) zwei andere einander entsprechende Punkte und \(\Pi^{\prime}\) der zugehörige Punkt der Knotenlinie. Dabei wird \(\Pi\Pi^{\prime}=\delta\) als unendlich klein angenommen. Dann ergeben sich für die Lote von \(p^{\prime},P^{\prime}\) auf \(pP\):
\[
p^{*}p^{\prime}=\frac{\delta r\sin q\sin u}{n}\mathpunct{\raisebox{.45ex}{\normalfont,}}\qquad
P^{*}P^{\prime}=\frac{\delta R\sin Q\sin U}{N}\mathpunct{\cdot}
\]

Ferner seien \(p^{\prime\prime},P^{\prime\prime}\) zwei andere Punkte auf den Tangenten \(p\Pi,P\Pi\), sodass \(p^{\prime\prime}P^{\prime\prime}\) zu \(pP\) parallel und \(\frac{pp^{\prime\prime}}{p\Pi}=\frac{PP^{\prime\prime}}{P\Pi}=\omega\) unendlich klein ist. Eine durch \(p^{\prime\prime}P^{\prime\prime}\) senkrecht zu I gelegte Ebene treffe die Kurven in \(p^{\prime\prime\prime},P^{\prime\prime\prime}\), und \(p^{\mathrm{IV}},P^{\mathrm{IV}}\) seien die Fußpunkte der Lote von \(p^{\prime\prime\prime},P^{\prime\prime\prime}\) auf I. Dann gilt
\[
\begin{aligned}
p^{\prime\prime\prime}p^{\mathrm{IV}}&=p^{\prime\prime}p^{\prime\prime\prime}\mathord{.}\sin p=\frac{nn\omega\omega}{2r}\sin p\\[5pt]
P^{\prime\prime\prime}P^{\mathrm{IV}}&=P^{\prime\prime}P^{\prime\prime\prime}\mathord{.}\sin P=\frac{NN\omega\omega}{2R}\sin P\\[5pt]
p^{\prime\prime\prime}p^{\mathrm{IV}}\mathord{.}p^{*}p^{\prime}&=\frac{\delta\omega\omega n\sin p\sin q\sin u}{2}\\[5pt]
P^{\prime\prime\prime}P^{\mathrm{IV}}\mathord{.}P^{*}P^{\prime}&=\frac{\delta\omega\omega N\sin P\sin Q\sin U}{2}\mathpunct{\cdot}
\end{aligned}
\]

Man sieht aber leicht, dass \(n\sin u=N\sin U\) das Lot von \(\Pi\) auf \(pP\) ist. Ferner gilt \(\sin p\sin q=\sin P\sin Q={}\) Sinus des Winkels, den die Gerade \(\Pi S\) mit der Ebene I und folglich mit dem genannten Lot bildet. Daraus schließt man leicht, dass \(n\sin p\sin q\sin u=N\sin P\sin Q\sin U\) der kürzeste Abstand zwischen den Geraden \(pP,\Pi S\) ist.

\SourceLeaf{324}Das Endergebnis ist also
\[
p^{\prime\prime\prime}p^{\mathrm{IV}}\mathord{.}p^{*}p^{\prime}=P^{\prime\prime\prime}P^{\mathrm{IV}}\mathord{.}P^{*}P^{\prime}.
\]
Ist folglich \(p^{\prime\prime\prime}p^{\mathrm{IV}}>P^{\prime\prime\prime}P^{\mathrm{IV}}\), so gilt \(p^{*}p^{\prime}<P^{*}P^{\prime}\) und umgekehrt. Die erste Ungleichung zeigt an, dass eine zu \(p^{\prime\prime\prime}P^{\prime\prime\prime}\) parallele, von \(p\) aus gezogene Gerade und der Punkt \(S\) auf entgegengesetzten Seiten von I liegen. Die zweite zeigt an, dass die Projektionen der beiden Geraden \(p^{\prime}P^{\prime}\) und \(pP^{\prime}\) auf die Himmelskugel (wobei die zweite Gerade nur um eine unendlich kleine Größe 2\textsuperscript{ter} Ordnung von der Grenzlinie entfernt ist) auf derselben Seite der Projektion von \(pP\) liegen.

Daraus lässt sich das gesuchte Kriterium leicht ableiten und wie folgt formulieren:

[Sei] \(B\) [die] äußere Planetenbahn, von der Sonne aus auf die Himmelskugel bezogen. Dieser Großkreis teilt die Himmelskugel in zwei Hälften (1) und (2). Sei (1) die Hälfte, in der der heliozentrische Ort des inneren Planeten erscheint. Dann liegt die Gegend mit zwei Lösungen mehr in Bezug auf ein Stück \(LL^{\prime}\) der Grenze genauso wie (1) in Bezug auf \(B\), wenn auf \(LL^{\prime}\) und \(B\) einander entsprechende Richtungen als vorwärts gelten. Dabei wird vorausgesetzt, dass der Planet auf der äußeren Bahn beobachtet wird. Im entgegengesetzten Fall verhält es sich umgekehrt.

In Symbolen lässt sich das Kriterium noch allgemeiner ausdrücken:

Es seien \(l,l^{\prime}\) zwei einander unendlich nahe Punkte auf einer Grenze, \(p,p^{\prime}\) die entsprechenden heliozentrischen Örter des Planeten, von dem aus [beobachtet wird], \(P,P^{\prime}\) dagegen die des Planeten, der beobachtet wird, und \(a\) ein Punkt nahe \(ll^{\prime}\) auf der Seite mit zwei Lösungen mehr als auf der anderen. Wenn das Kongruenzzeichen \(\equiv\) die gleiche Orientierung [bezeichnet] und ein vorangestelltes \(-\)-Zeichen die entgegengesetzte Orientierung bedeutet, gilt:
\[
ll^{\prime}a\equiv PP^{\prime}p\equiv-pp^{\prime}P.
\]
\begin{center}\rule{.22\textwidth}{.3pt}\end{center}

\needspace{10\baselineskip}
\SourceLeaf{325}
\pdfbookmark[1]{18. Zodiak[u]s}{de-zusatz-018}
\begin{center}
[18.]

Zodiak[u]s.
\end{center}

[Um ein Beispiel für den Fall zu erhalten, in dem zwei Grenzen die Himmelskugel in mehrere Gebiete teilen und einige dieser Gebiete gar keine geozentrischen Örter enthalten, andere solche, die auf zwei Arten, und wieder andere solche, die auf vier Arten geozentrische Örter sein können, wähle man für die]
\[
\begin{aligned}
\text{Äußere Bahn}\quad &k=1&\qquad e&=0\\
\text{Innere Bahn}\quad &k^{\prime}=0{,}8&g^{\prime}&=270^{0}
\end{aligned}
\qquad [i=90^{0}]
\]
[wobei die Bezeichnungen dieselben sind wie in der Abhandlung »Über die Grenzen der geocentrischen Örter etc.« Band VI S. 106. Dann ergeben sich die]
\[
\begin{aligned}
\text{Formeln:}\qquad &\cos t^{\prime}=\frac{k^{\prime}}{k}\cos t\\[5pt]
&r^{\prime}=\frac{k^{\prime}}{1-e^{\prime}\sin t^{\prime}}\\[5pt]
&r^{\prime}\cos t^{\prime}-k\cos t=\Delta\cos\alpha\cos\beta\\[5pt]
&-k\sin t=\Delta\sin\alpha\cos\beta\\[5pt]
&r^{\prime}\sin t^{\prime}=\Delta\sin\beta.
\end{aligned}
\]

[In diesem Fall gibt es zwei getrennte Grenzlinien, die sich selbst schneiden können, und zwar liegt die] kritische Stelle [bei]
\[
\sin t^{\prime}=\BareRoot[3]{\frac{1-\dfrac{k^{\prime}k^{\prime}}{kk}}{e^{\prime}}}\mathpunct{\cdot}
\]
[Hier sind vier Typen von Grenzen zu unterscheiden, für die die folgenden Zahlen Beispiele geben:]
\begin{center}
Bahn I.\\[3pt]
Kritische Stelle \(t=90^{0}\)\\
\(e^{\prime}=0{,}36\)\\
\(\log e^{\prime}=9{,}55630\)\par\smallskip

\end{center}

[Die Rechnung ist nur für die nördliche Grenzlinie ausgeführt, und für diese lässt sich] also bei symmetrischer Lage der Übergang [von einem Typ zum anderen durch die folgenden Figuren darstellen:]
\SourceLeaf{327}
\begin{center}
%
\end{center}

[Als Mittelpunkt der Figuren ist der Nordpol der inneren Bahn vorzustellen. Die Zahlen in den Figuren geben an, auf wie viele Arten die betreffenden Gebiete der Himmelskugel geozentrische Örter sein können.]
\begin{center}\rule{.22\textwidth}{.3pt}\end{center}

\clearpage
\SourceLeaf{328}
\pdfbookmark[1]{Bemerkungen zu den Zusätzen}{de-zusaetze-bemerkungen}
\begin{center}
\textbf{BEMERKUNGEN.}
\end{center}

Die Notizen [2], [4], [5], [13], [15] finden sich in einem Handbuch, [3], [9], [10], [17], [18] auf losen Blättern, [1] und [12] in \textsc{Gauss}’ Exemplaren des Berliner Astronomischen Jahrbuchs für 1805 und 1818 und [6] in \textsc{Gauss}’ Exemplar von \textsc{Vega}, log.-trig. Handbuch, Leipzig, 1797. Die Notizen [7], [8], [11], [16] sind bereits an den angegebenen Stellen veröffentlicht. Die Notiz [14] stammt aus einem Heft mit dem Titel »Abhandlungen von \textsc{Carl Friedrich Gauss}, Erstes Heft«, das Herr Professor \textsc{Jacobi} in Göttingen freundlicherweise zur Verfügung gestellt hat und das aus dem Nachlass von \textsc{Wilhelm Weber} stammt. Im Einband findet sich die Namenseintragung »\textsc{J. H. Westphal}, Danzig 1818«. Außer einigen Kopien von Aufsätzen \textsc{Gauss}’ enthält das Heft Notizen derselben Art wie die Notiz [14], die aus Vorlesungen oder anderen mündlichen Mitteilungen von \textsc{Gauss} zu stammen scheinen.

Der zweite Teil der Notiz [6] wurde mit aufgenommen, obwohl er in keinem direkten Zusammenhang mit den Art. 88---90 steht. Man vergleiche Band VIII, S. 128.

Die Formeln der Notiz [15] finden sich bereits in der Disquisitio de elementis ellipticis Palladis (Bd. VI, S. 17---18). Sie wurden hier in eine für die numerische Rechnung geeignetere Form gebracht. Auch das Ergebnis des numerischen Beispiels findet sich dort auf S. 19. Die Abweichung beim Wert von \(C\) rührt daher, dass in der Notiz [15] bei der Herausgabe ein Rechenfehler korrigiert wurde.

Zu den Grenzen der geozentrischen Örter der Himmelskörper (Zodiakus, Notiz\linebreak[4] [16]---[18]) finden sich im Nachlass auf losen Blättern noch weitere einzelne Herleitungen und Rechnungen. Sie erwiesen sich jedoch als zu fragmentarisch für eine Bearbeitung.

An mehreren Stellen mussten geringfügige Änderungen am Originaltext vorgenommen werden.
\begin{flushright}
\textsc{Brendel}.
\end{flushright}
\begin{center}
\rule{0.3\linewidth}{0.4pt}
\end{center}

\clearpage
\thispagestyle{empty}
\SourceLeaf{329}\pdfbookmark[0]{Zur parabolischen Bewegung}{de-parabolische-bewegung}\hypertarget{de-parabolische-bewegung}{}\zlabel{de-parabolische-bewegung}
\vspace*{1.6in}
\begin{center}
{\Large ZUR PARABOLISCHEN BEWEGUNG.\par}
\end{center}
\clearpage
\fancyhead[L]{\small ZUR PARABOLISCHEN BEWEGUNG}
\SourceLeaf{331}\pdfbookmark[1]{Nachlass und Briefwechsel}{de-parabolisch-nachlass}
\begin{center}
{\large NACHLASS UND BRIEFWECHSEL.\par}
\bigskip
[I. Zur Bestimmung von Kometenbahnen.]\par
\medskip
\pdfbookmark[2]{1. Parabolische Bewegung. Zeit aus zwei Radiusvektoren und der Sehne.}{de-parabolisch-001}[1.]\par
\medskip
Parabolische Bewegung.\par
\medskip

Zeit aus zwei Radiusvektoren und der Sehne.
\medskip

[Bezeichnungen wie in Theoria motus corporum coelestium, Art.~108.]
\end{center}
\[
\begin{aligned}
r&=\tfrac{1}{2}p(1+\theta\theta),\qquad r'=\tfrac{1}{2}p(1+\theta'\theta')\\
\rho&=p(\theta'-\theta)\eta,\qquad \eta=\tfrac{1}{2}\BareRoot{(4+(\theta'+\theta)^2)}
\end{aligned}
\]
\[
r'+r=\tfrac{1}{4}p(4+2\theta\theta+2\theta'\theta')=\tfrac{1}{4}p(4\eta\eta+(\theta'-\theta)^2)
\]
\[
r'+r+\rho=\tfrac{1}{4}p(2\eta+\theta'-\theta)^2,\qquad
r'+r-\rho=\tfrac{1}{4}p(2\eta-\theta'+\theta)^2.
\]

Setzt man also
\[
\BareRoot{(r'+r+\rho)}=m,\qquad \pm\BareRoot{(r'+r-\rho)}=n,
\]
wobei je nach einer Bewegung von weniger oder mehr als \(180^0\) das obere oder das untere Zeichen gilt, so erhält man
\[
\begin{aligned}
m&=\BareRoot{p}\,.(\eta+\tfrac{1}{2}\theta'-\tfrac{1}{2}\theta)\\
&=\frac{\rho}{(\theta'-\theta)\BareRoot{p}}+\frac{(\theta'-\theta)\BareRoot{p}}{2}\\[.5ex]
n&=\BareRoot{p}\,.(\eta-\tfrac{1}{2}\theta'+\tfrac{1}{2}\theta)\\
&=\frac{\rho}{(\theta'-\theta)\BareRoot{p}}-\frac{(\theta'-\theta)\BareRoot{p}}{2}\mathpunct{\cdot}
\end{aligned}
\]
Also
\[
m-n=(\theta'-\theta)\BareRoot{p};
\]
ferner ist
\[
r'-r=\tfrac{1}{2}p(\theta'-\theta)(\theta'+\theta),
\]
also
\[
\frac{2(r'-r)}{m-n}=(\theta'+\theta)\BareRoot{p},
\]
\SourceLeaf{332}[womit man erhält]
\[
\begin{aligned}
\theta\BareRoot{p}&=\frac{2(r'-r)-(m-n)^2}{2(m-n)}\\[.5ex]
\theta'\BareRoot{p}&=\frac{2(r'-r)+(m-n)^2}{2(m-n)}\mathpunct{\cdot}
\end{aligned}
\]

Weiter ist
\[
\begin{aligned}
\rho\rho&=pp(\theta'-\theta)^2\eta\eta\\
&=pp(\theta'-\theta)^2+\tfrac{1}{4}pp(\theta'-\theta)^2(\theta'+\theta)^2\\
&=pp(\theta'-\theta)^2+(r'-r)^2
\end{aligned}
\]
[oder, da \(2\rho=mm-nn\),]
\[
\frac{\rho\rho-(r'-r)^2}{(m-n)^2}=p=\frac{(mm-nn)^2-4(r'-r)^2}{4(m-n)^2}\mathpunct{\cdot}
\]

[Sind nun \(t\) beziehungsweise \(t'\) die seit dem Durchgang durch das Perihel verflossenen Zeiten, so erhält man]
\[
\begin{aligned}
t&=\frac{p^{\frac{3}{2}}}{6k}(3\theta+\theta^3)=\frac{p}{2k}\theta\BareRoot{p}+\frac{1}{6k}(\theta\BareRoot{p})^3\\[.5ex]
&=\frac{1}{48k(m-n)^3}\Bigl\{(2(r'-r)-(m-n)^2)^3\\
&\qquad-3(2(r'-r)-(m-n)^2)(4(r'-r)^2-(mm-nn)^2)\Bigr\}\\[.5ex]
&=\frac{1}{12k(m-n)^3}\Bigl\{-4(r'-r)^3+3(r'-r)(m-n)^2(mm+nn)\\
&\qquad-(m-n)^4(mm+mn+nn)\Bigr\}
\end{aligned}
\]
[und analog]
\[
\begin{aligned}
t'&=\frac{1}{12k(m-n)^3}\Bigl\{-4(r'-r)^3+3(r'-r)(m-n)^2(mm+nn)\\
&\qquad+(m-n)^4(mm+mn+nn)\Bigr\}.
\end{aligned}
\]

Also:
\[
\begin{aligned}
\mathrm{[I]}\quad&t'-t=\frac{1}{6k}(m^3-n^3)\\[1ex]
\mathrm{[II]}\quad&\tfrac{1}{2}(t'+t)=\frac{1}{6k}\left\{-2\left(\frac{r'-r}{m-n}\right)^2+\frac{3(r'r'-rr)}{m-n}\right\}\mathpunct{\cdot}
\end{aligned}
\]

Die letztere Formel allein lässt sich leichter wie folgt herleiten:
\[
\begin{aligned}
&\tfrac{1}{2}(t'+t)=\frac{p^{\frac{3}{2}}}{12k}(\theta'+\theta)(3+\theta'\theta'-\theta'\theta+\theta\theta)\\
&\qquad=\frac{p^{\frac{3}{2}}}{12k}(\theta'+\theta)\left(\frac{3(r'+r)}{p}-\tfrac{1}{2}(\theta'+\theta)^2\right)\\[.5ex]
&\qquad=\frac{r'+r}{4k}\cdot\frac{2(r'-r)}{m-n}-\frac{1}{24k}\left(\frac{2(r'-r)}{m-n}\right)^3\\[.5ex]
\mathrm{[II^{*}]}\quad&\qquad=\frac{1}{2k}\cdot\frac{r'r'-rr}{m-n}-\frac{1}{3k}\left(\frac{r'-r}{m-n}\right)^3\mathpunct{\cdot}
\end{aligned}
\]
\begin{center}\rule{.3\linewidth}{.4pt}\end{center}

\clearpage
\SourceLeaf{333}\pdfbookmark[2]{2. Zur Berechnung der Sehne aus der Zeit}{de-parabolisch-002}
\begin{center}
[2.]\par
\medskip
Zur Berechnung der Sehne \(\rho\) aus der Zeit \(=T\;[=t'-t]\) u[nd der] Summe der beiden Rad[ien] \(=r+r'\).
\end{center}
\[
6kT=(r+r'+\rho)^{\frac{3}{2}}-(r+r'-\rho)^{\frac{3}{2}}.
\]

Es sei
\[
\frac{\BareRoot{\left(1+\frac{\rho}{r+r'}\right)}-\BareRoot{\left(1-\frac{\rho}{r+r'}\right)}}{\BareRoot{8}}=\sin\psi
\]
\[
\frac{1-\BareRoot{\left(1-\frac{\rho\rho}{(r+r')^2}\right)}}{4}=\sin\psi^2
\]
\[
\frac{1+\BareRoot{\left(1-\frac{\rho\rho}{(r+r')^2}\right)}}{2}=\cos2\psi
\]
\[
\frac{\BareRoot{\left(1+\frac{\rho}{r+r'}\right)}+\BareRoot{\left(1-\frac{\rho}{r+r'}\right)}}{2}=\BareRoot{\cos2\psi}
\]
\[
\mathrm{[I]}\qquad \frac{\rho}{\BareRoot{8}\,.(r+r')}=\sin\psi\,.\BareRoot{\cos2\psi}.
\]

[Setzt man vorübergehend \(t=\BareRoot{\left(1+\frac{\rho}{r+r'}\right)}\) und \(u=\BareRoot{\left(1-\frac{\rho}{r+r'}\right)}\), so gilt ferner]
\[
\begin{aligned}
6kT&=(r+r')^{\frac{3}{2}}(t-u)(tt+tu+uu)\\
&=(r+r')^{\frac{3}{2}}(t-u)\left(3-\frac{(t-u)^2}{2}\right)
\end{aligned}
\]
[also, wegen] \(\frac{t-u}{\BareRoot{8}}=\sin\psi\):
\[
\mathrm{[II]}\qquad \frac{3}{\BareRoot{2}}\frac{kT}{(r+r')^{\frac{3}{2}}}=\sin3\psi.
\]
[Nachdem \(\psi\) aus Gleichung II gefunden ist, ergibt sich \(\rho\) aus Gleichung I.]
\begin{center}\rule{.3\linewidth}{.4pt}\end{center}

\clearpage
\pdfbookmark[2]{3. Bestimmung der Elemente}{de-parabolisch-003}
\begin{center}
[3.]\par
\medskip
Zur parabolischen Bewegung.\par
\medskip
[Bestimmung der Elemente aus zwei Radiusvektoren \(r\), \(r'\) und der Sehne \(\rho\).]
\end{center}

Es sei
\[
\mathrm{[1]}\qquad \frac{r'-r}{\rho}=\sin\psi,\qquad \frac{\rho}{r'+r}=\sin\varphi.
\]
\SourceLeaf{334}[Mit den Bezeichnungen aus Theoria motus, Art. 98 und 108, gilt:
\[
\begin{gathered}
\frac{p(r'+r)}{2rr'}=1+\cos f\cos F,\qquad
\frac{p(r'-r)}{2rr'}=\sin f\sin F\\
\frac{pp}{rr'}=(\cos f+\cos F)^2;
\end{gathered}
\]
also
\[
\begin{gathered}
\frac{r'+r}{2p}=\frac{1+\cos f\cos F}{(\cos f+\cos F)^2}\mathpunct{\raisebox{.45ex}{,}}\\
\frac{r'-r}{2p}=\frac{\sin f\sin F}{(\cos f+\cos F)^2}
\end{gathered}
\]
oder, da
\[
p=\frac{\rho}{\eta(\theta'-\theta)}\mathpunct{\raisebox{.45ex}{,}}
\]
wobei
\[
\begin{gathered}
\eta\eta=1+\tfrac14(\theta'+\theta)^2=\frac{1+\cos f^2+2\cos f\cos F}{(\cos f+\cos F)^2}\mathpunct{\raisebox{.45ex}{,}}\\
\theta'-\theta=\frac{2\sin f}{\cos f+\cos F}\mathpunct{\raisebox{.45ex}{,}}
\end{gathered}
\]
erhält man
\[
\begin{gathered}
\frac{\rho}{r'+r}=\sin\varphi=\frac{\sin f\BareRoot{(1+\cos f^2+2\cos f\cos F)}}{1+\cos f\cos F}\\
\frac{r'-r}{\rho}=\sin\psi=\frac{\sin F}{\BareRoot{(1+\cos f^2+2\cos f\cos F)}}\mathpunct{\cdot}
\end{gathered}
\]

Hieraus:
\[
\begin{gathered}
\cos\varphi=\frac{\cos f(\cos f+\cos F)}{1+\cos f\cos F}\mathpunct{\raisebox{.45ex}{,}}\\
\cos\psi=\frac{\cos f+\cos F}{\BareRoot{(1+\cos f^2+2\cos f\cos F)}}\mathpunct{\raisebox{.45ex}{,}}
\end{gathered}
\]
also]
\[
\mathrm{[2]}\qquad \cos\psi\,\mathrm{tang}\,\varphi=\mathrm{tang}\,f
\]
[woraus \(f\) gefunden wird.

Ferner
\[
\begin{gathered}
\sin\varphi\sin\psi=\frac{\sin f\sin F}{1+\cos f\cos F}\\
\sin\varphi\cos\psi=\frac{\sin f(\cos f+\cos F)}{1+\cos f\cos F}\mathpunct{\raisebox{.25ex}{;}}
\end{gathered}
\]
hieraus
\[
\begin{gathered}
\sin\varphi\sin(F-\psi)=\cos f\sin\varphi\sin\psi=\sin f\,\mathrm{tang}\,\psi\cos\varphi\\
\sin\varphi\cos(F-\psi)=\sin f.
\end{gathered}
\]

Diese Gleichungen selbst, oder die daraus folgenden:]
\[
\mathrm{tang}\,\psi\cos\varphi=\mathrm{tang}\,(F-\psi)
\]
oder
\[
\begin{gathered}
\sin f\sin\psi\,\mathrm{tang}\,\tfrac12\varphi=\sin(2\psi-F)\\
\sin f\sin\psi\,\mathrm{cotang}\,\tfrac12\varphi=\sin F
\end{gathered}
\]
\SourceLeaf{335}[dienen zur Bestimmung von \(F\).] Die wahren Anomalien [sind dann] \(F-f\) und \(F+f\).

[Weiter ist
\[
\frac{r'+r}{2p}=\frac{\sin f}{\sin F}\frac{\mathrm{tang}\,\psi}{\sin\varphi\cos\psi}=\frac{\mathrm{tang}\,\tfrac12\varphi}{\sin\varphi\cos\psi^2}\mathpunct{\raisebox{.45ex}{,}}
\]
also]
\[
q=\left[\frac p2=\right]\tfrac12(r'+r)\cos\tfrac12\varphi^2\,.\cos\psi^2,
\]
[woraus \(q\) bekannt ist.

Zur Berechnung der seit dem Periheldurchgang verflossenen Zeiten gilt mit den Bezeichnungen aus Notiz 1:
\[
\begin{aligned}
mm&=2(r'+r)\cos(45^0-\tfrac12\varphi)^2\\
nn&=2(r'+r)\sin(45^0-\tfrac12\varphi)^2\\
mn&=(r'+r)\cos\varphi
\end{aligned}
\]
also
\[
\begin{aligned}
m+n&=2\BareRoot{(r'+r)}\,.\cos\tfrac12\varphi\\
m-n&=2\BareRoot{(r'+r)}\,.\sin\tfrac12\varphi.
\end{aligned}
\]
Da nun
\[
r'-r=(r'+r)\sin\psi\sin\varphi,
\]
so wird]
\[
\tfrac12(t'+t)=\frac{(r'+r)^{\frac32}\sin\psi\cos\tfrac12\varphi}{6k}(3-2\sin\psi^2\cos\tfrac12\varphi^2).
\]
\begin{center}\rule{.3\linewidth}{.4pt}\end{center}

\clearpage
\pdfbookmark[2]{4. Verhältnis von Dreieck und Sektor}{de-parabolisch-004}
\begin{center}
[4.]\par
\medskip
[Verhältnis von Dreieck und Sektor zwischen zwei Radiusvektoren bei der parabolischen Bewegung.]
\end{center}

[Aus dem Vorangegangenen folgt:
\[
\begin{aligned}
m^3-n^3&=2^{\frac32}(r'+r)^{\frac32}\bigl(\cos(45^0-\tfrac12\varphi)^3-\sin(45^0-\tfrac12\varphi)^3\bigr)\\
&=2(r'+r)^{\frac32}\sin\tfrac12\varphi\,.(2+\cos\varphi),
\end{aligned}
\]
also]
\[
2k(t'-t)=\rho\BareRoot{(r'+r)}\frac{2+\cos\varphi}{3\cos\tfrac12\varphi}\mathpunct{\cdot}
\]

[Hieraus ergibt sich der in der Zeit \(t'-t\) überstrichene Sektor
\[
=\frac{k\BareRoot q}{\BareRoot2}(t'-t)=\frac{\rho(r'+r)}4\frac{2+\cos\varphi}3\cos\psi.
\]

\SourceLeaf{336}Das Dreieck zwischen \(r\) und \(r'\) ist aber
\[
\begin{aligned}
&=\tfrac14\BareRoot{\bigl((r'+r+\rho)(r'+r-\rho)(\rho+r'-r)(\rho-r'+r)\bigr)}\\
&=\frac{\rho(r'+r)}4\cos\varphi\cos\psi;
\end{aligned}
\]
also]
\[
\frac{\mathrm{Sektor}}{\mathrm{Dreieck}}=\frac{2+\cos\varphi}{3\cos\varphi}\mathpunct{\cdot}
\]
\begin{center}\rule{.3\linewidth}{.4pt}\end{center}

[Durch Entwicklung der Gleichung \(6k(t'-t)=(r'+r+\rho)^{\frac32}-(r'+r-\rho)^{\frac32}\) ergibt sich:]
\[
\begin{gathered}
\begin{aligned}
2k(t'-t)=\rho\BareRoot{(r'+r)}\,.\bigl\{1&-\tfrac1{24}a-\tfrac1{128}aa-\tfrac3{1024}a^3\\
&-\bigl[\tfrac{143}{98304}a^4\bigr]\mathrm{usw.}\bigr\}
\end{aligned}\\
\frac{\mathrm{Sektor}}{\mathrm{Dreieck}}=1+\tfrac13a+\tfrac14aa+\tfrac5{24}a^3+\tfrac{35}{192}a^4+\mathrm{usw.},
\end{gathered}
\]
wobei \(a=\dfrac{\rho\rho}{(r'+r)^2}\ [=\sin\varphi^2].\)

Setzt man \(\dfrac{4kk(t'-t)^2}{(r'+r)^3}=\beta,\) so wird
\[
\beta=a-\tfrac1{12}aa-\tfrac1{72}a^3-\tfrac1{192}a^4-\tfrac1{384}a^5-\mathrm{usw.}
\]
Folglich
\[
\frac{\mathrm{Dreieck}}{\mathrm{Sektor}}=1-\tfrac13\beta-\tfrac16\beta\beta-\tfrac19\beta^3-\tfrac{55}{648}\beta^4-\mathrm{usw.}
\]
\begin{center}\rule{.3\linewidth}{.4pt}\end{center}

[Die obige Reihe im Ausdruck für \(2k(t'-t)\) lässt sich sehr genau annähern durch]
\[
\BareRoot[10]{(1-\tfrac5{12}a)}.
\]
\begin{center}\rule{.3\linewidth}{.4pt}\end{center}

[Setzt man
\[
\begin{gathered}
\frac{\rho}{r'+r}=\biggr]x=\sin\varphi,\\
\left[\frac{\rho\BareRoot{(r'+r)}}{2k(t'-t)}=\right]y=\frac{3\cos\tfrac12\varphi}{2+\cos\varphi}\mathpunct{\raisebox{.45ex}{,}}
\end{gathered}
\]
so ist]
\[
(1+x)^{\frac32}-(1-x)^{\frac32}=\frac{3x}y\mathpunct{\cdot}
\]

[Zur Lösung dieser Gleichung kann man eine Tafel der folgenden Form aufstellen:]
\SourceLeaf{337}
\[
\setlength{\arraycolsep}{5pt}
\GaussNewcommand{\arraystretch}{1.08}
\begin{array}{r|r||r|r||r|r||r|r}
\hline
\log x&\log y&\log x&\log y&\log x&\log y&\log x&\log y\\
\hline\hline
-10&&-10&&-10&&-10&\\
8{,}22&0{,}00000&9{,}00&0{,}00018&9{,}32&0{,}00080&9{,}64&0{,}00360\\
8{,}23&1&9{,}01&19&9{,}33&84&9{,}65&377\\
8{,}45&1&9{,}02&20&9{,}34&87&9{,}66&396\\
8{,}46&2&9{,}03&21&9{,}35&92&9{,}67&416\\
8{,}57&2&9{,}04&22&9{,}36&96&9{,}68&436\\
8{,}58&3&9{,}05&23&9{,}37&101&9{,}69&458\\
8{,}64&3&9{,}06&24&9{,}38&105&9{,}70&481\\
8{,}65&4&9{,}07&25&9{,}39&110&9{,}71&505\\
8{,}69&4&9{,}08&26&9{,}40&116&9{,}72&530\\
8{,}70&5&9{,}09&27&9{,}41&121&9{,}73&557\\
8{,}74&5&9{,}10&29&9{,}42&127&9{,}74&585\\
8{,}75&6&9{,}11&30&9{,}43&133&9{,}75&615\\
8{,}77&6&9{,}12&32&9{,}44&140&9{,}76&647\\
8{,}78&7&9{,}13&33&9{,}45&146&9{,}77&680\\
8{,}80&7&9{,}14&35&9{,}46&153&9{,}78&715\\
8{,}81&8&9{,}15&36&9{,}47&161&9{,}79&752\\
8{,}83&8&9{,}16&38&9{,}48&168&9{,}80&791\\
8{,}84&9&9{,}17&40&9{,}49&176&9{,}81&833\\
8{,}85&9&9{,}18&42&9{,}50&185&9{,}82&877\\
8{,}86&10&9{,}19&44&9{,}51&194&9{,}83&924\\
8{,}88&10&9{,}20&46&9{,}52&203&9{,}84&973\\
8{,}89&11&9{,}21&48&9{,}53&213&9{,}85&1026\\
8{,}90&11&9{,}22&50&9{,}54&223&9{,}86&1082\\
8{,}91&12&9{,}23&53&9{,}55&234&9{,}87&1142\\
8{,}92&13&9{,}24&55&9{,}56&245&9{,}88&1205\\
8{,}93&13&9{,}25&58&9{,}57&257&9{,}89&1273\\
8{,}94&14&9{,}26&60&9{,}58&270&9{,}90&1346\\
8{,}95&14&9{,}27&63&9{,}59&283&\text{—}&\text{—}\\
8{,}96&15&9{,}28&66&9{,}60&297&\text{—}&\text{—}\\
8{,}97&16&9{,}29&69&9{,}61&311&\text{—}&\text{—}\\
8{,}98&17&9{,}30&73&9{,}62&327&\text{—}&\text{—}\\
8{,}99&0{,}00017&9{,}31&0{,}00076&9{,}63\mathpunct{\cdot}&0{,}00343&0{,}00&0{,}02558
\end{array}
\]
\begin{center}\rule{.3\linewidth}{.4pt}\end{center}

\clearpage
\SourceLeaf{338}
\pdfbookmark[2]{5. Gauss an Olbers, 7. Januar 1815}{de-parabolisch-005}
\begin{center}
[5.]\par
\medskip
\textsc{Gauss} an \textsc{Olbers}, Göttingen, 7. Januar 1815.
\end{center}
\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .\par
Ich habe Ihnen in meinem vorigen Brief die Näherungsformel für die Zwischenzeit
\[
t''-t=3mk\BareRoot{(r+r'')}\,.\BareRoot[10]{\left(1-\tfrac5{12}\frac{kk}{(r+r'')^2}\right)}\text{\begingroup\GaussNewcommand{\thefootnote}{[*]}\footnotemark\endgroup}
\]
\HistoricalDisplayNoteText{Hier bezeichnet, abweichend von den vorstehenden Notizen, \(k\) die Sehne und \(\frac1{6m}\) die zuvor mit \(k\) bezeichnete Konstante, vgl. S. 330.]}
geschrieben und gesagt, dass sie in den meisten Fällen hinreichend genau sei. Ich hätte sagen sollen, dass sie in der Praxis stets mehr als genau genug wäre. Solange \(k<\tfrac12(r+r'')\), wirkt sich der Fehler noch nicht auf die 5\textsuperscript{te} Dezimalstelle aus. Es ist eine Freude zu sehen, wie bequem sich die Versuche für \(u\) damit durchführen lassen. Für jeden Versuch muss man nur 8-mal nachschlagen, 3-mal in den Logarithmentafeln, 4-mal in den Sinustafeln und einmal in meiner Hilfstafel für Logarithmen von Summen und Differenzen. Um möglichst wenig schreiben zu müssen, setze ich \(r\BareRoot{\frac{12}5}=s\) und \(r''\BareRoot{\frac{12}5}=s''\). Setzt man noch \(\frac{k}{s+s''}=\sin Q\), so ergibt sich
\[
\frac{t''-t}{m\BareRoot[4]{\frac{135}4}}=\frac{k\BareRoot{(s+s'')}}{\BareRoot[5]{\sec Q}}\mathpunct{\cdot}
\]

Die gesamte Vorrechnung besteht also nur noch im Folgenden.
\[
\begin{aligned}
\frac{bB}{u+c}&=\operatorname{tang}\theta,&\frac{b''B''}{u+c''}&=\operatorname{tang}\theta'',&\frac Au&=\operatorname{tang}\eta\\[5pt]
\frac{B\BareRoot{\frac{12}5}}{\sin\theta}&=s,&\frac{B''\BareRoot{\frac{12}5}}{\sin\theta''}&=s'',&\frac A{\sin\eta}&=\frac u{\cos\eta}=k.
\end{aligned}
\]

\SourceLeaf{339}\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .\par
Weil diese Versuche außerordentlich leicht sind, ist es ziemlich gleichgültig, mit welchem Wert von \(u\) man beginnt. Doch kann man auch hierbei einigermaßen methodisch vorgehen. Um nicht ganz im Dunkeln zu tappen, bestimme ich den ersten Wert von \(u\) auf folgende Art. Ich setze
\[
\frac{\BareRoot[6]{(A^4BB'')}}{\left(\frac{t''-t}{m\BareRoot{18}}\right)^{\frac23}}=\sin P,
\]
\[
u=-\tfrac16(c+c'')+\cos P\cdot\left(\frac{t''-t}{m\BareRoot{18}}\right)^{\frac23}\cdot\BareRoot[6]{(bb'')},
\]
was freilich nur eine höchst grobe Näherung sein kann. Der Grund für diese Formel ist folgender. Zunächst lasse ich \(\BareRoot[5]{\sec Q}\) außer Betracht. Ich setze
\[
\tfrac12(r+r'')=\BareRoot{\left\{\left(\frac{u+\frac12(c+c'')}{\BareRoot{(bb'')}}\right)^2+\BareRoot{(BB'')}^2\right\}}
\]
und, was freilich noch kühner ist,
\[
k^{\frac23}\left(\frac{r+r''}2\right)^{\frac13}=\BareRoot{\left\{\left(\frac{u+\frac16(c+c'')}{\BareRoot[3]{(\BareRoot{(bb'')})}}\right)^2+\left(A^{\frac23}(\BareRoot{(BB'')})^{\frac13}\right)^2\right\}}.
\]
Nachdem ich die Rechnung mit diesem ersten Wert von \(u\) durchgeführt habe, erhalte ich den Fehler bei \(\log\frac{t''-t}{m\BareRoot[4]{\frac{135}4}}\mathpunct{\cdot}\) Jetzt stelle ich die zweite Hypothese nicht auf gut Glück auf. Ich überlege vielmehr, dass sich eine Änderung von \(u\) bei mäßigen Zwischenzeiten immer viel stärker auf \(\log k\) als auf \(\tfrac12\log(r+r'')\) auswirkt, von \(\sec Q\) ganz zu schweigen. Ich rechne also den ganzen Fehler der ersten Hypothese \(\log k\) zu und gehe bei der zweiten Hypothese vom geänderten Wert von \(\log k\) aus, um daraus \(u\) mithilfe der Formeln
\[
\frac Ak=\sin\eta,\qquad u=k\cos\eta
\]
zu bestimmen. Nachdem ich auch diese Hypothese durchgerechnet und ihren Fehler ermittelt habe, bestimme ich den dritten Wert von \(u\) bereits durch Interpolation und habe damit schon gewonnenes Spiel. Sehen Sie hier die Anwendung auf das Beispiel aus meiner Abhandlung.

Die obige Formel ergibt
\[
\mathrm{I.}\quad u=0{,}15599.
\]

Aus der Zwischenzeit folgt \(\log\frac{t''-t}{m\BareRoot[4]{\frac{135}4}}=9{,}77932\). Aus diesem Wert \SourceLeaf{340}von \(u\), bei dem sich \(\log k=9{,}36029\) ergibt, folgt dafür hingegen \(9{,}65406\), also ein um 12526 Einheiten der fünften Stelle zu kleiner Wert. Für die zweite Hypothese nehme ich daher \(\log k=9{,}48555\), woraus folgt
\[
\mathrm{II.}\quad u=0{,}25561.
\]

Der Fehler dieser Hypothese beträgt \(+1598\), denn sie ergibt \(9{,}79530\). Daraus finde ich durch Interpolation als Verbesserung des zweiten \(u\) den Wert \(-0{,}01127\), also
\[
\mathrm{III.}\quad u=0{,}24434.
\]

Der Fehler dieser Hypothese beträgt \(+67\). Erneute Interpolation zwischen II und III ergibt also
\[
\mathrm{IV.}\quad u=0{,}24385,
\]
welcher Wert bis auf die letzte Einheit richtig ist. In meiner Abhandlung steht \(0{,}24388\), aber dort wird nach der exakten Formel gerechnet, die bei nur fünf Dezimalstellen weniger zuverlässig ist als die Näherungsformel. Sehen Sie hier die vollständige Durchführung des vierten Versuchs. Die roten\HistoricalNoteEight{Die im Original mit roter Tinte geschriebenen Zahlen sind hier unterstrichen.]} Zahlen sind bei allen Versuchen dieselben, und die Bedeutung der einzelnen Zahlen steht daneben.
\begingroup
\small
\setlength{\arraycolsep}{5pt}
\GaussNewcommand{\arraystretch}{1.35}
\[
\begin{array}{rrr@{\quad}l}
0{,}24385&&&u\\
\underline{0{,}31365}&&&c\\
\underline{0{,}95443}&&&c''\\
\underline{9{,}74351}&\underline{9{,}91066}&\underline{9{,}22527}&bB,\ b''B'',\ A\\
9{,}74624&0{,}07856&9{,}38712&u+c,\ u+c'',\ u\\
\underline{0{,}17717}&\underline{0{,}05049}&9{,}91567&B\BareRoot{\frac{12}5},\ B''\BareRoot{\frac{12}5},\ \cos\eta\\
9{,}84812&9{,}74970&&\sin\theta,\ \sin\theta''\\
0{,}32905&&&s\\
0{,}30079&&&s''\\
0{,}28713&&&\text{\footnotemark}\\
0{,}61618&&&s+s''
\end{array}
\]
\[
\left.\begin{array}{r}9{,}47145\\0{,}30809\\-22\end{array}\right\}
9{,}77932\ \text{vollkommen genau}
\qquad
\left.\begin{array}{l}k\\\BareRoot{(s+s'')}\\-\BareRoot[5]{\sec Q}\end{array}\right\}\text{Ergebnis}
\]
\endgroup
\footnotetext{Aus der zweiten Spalte meiner Hilfstafel, wenn man in der ersten mit der Differenz der Logarithmen von \(s\) und \(s''\) nachschlägt.}

\pagebreak
\SourceLeaf{341}\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .\par
Ich bemerke noch, dass von den oben für die erste Näherung gemachten Voraussetzungen die erste bei mäßigen Zwischenzeiten völlig \textls[150]{legitim} ist. Insofern \(r\), \(r''\) ähnliche Funktionen von Größen sind, die sich nach dem Gesetz der Stetigkeit ändern, kann man das arithmetische Mittel \(\tfrac12(r+r'')\) näherungsweise als dieselbe Funktion der jeweiligen Mittelwerte ansehen. Die Ausdehnung auf \(k\) kann freilich in manchen Fällen allzu gewagt sein, doch ist der Versuch in jedem Fall unschädlich. Verzichtet man auf diese letzte Freiheit, so ist \(u\) durch die folgende Gleichung zu bestimmen
\[
\BareRoot[4]{(bb'')}\cdot\frac{t''-t}{m\BareRoot{18}}=\BareRoot{(uu+AA)}\,.\BareRoot[4]{\left\{\bigl(u+\tfrac12(c+c'')\bigr)^2+bb''BB''\right\}},
\]
die in entwickelter Form vom 6. Grad wäre, sich aber leicht durch Versuche lösen lässt. Dies wird wohl stets eine wirklich brauchbare Näherung ergeben. In unserem Beispiel folgt daraus \(u=0{,}2382\), wie Sie sehen, schon sehr nahe am wahren Wert. Am besten berechnet man wohl mithilfe dieser Gleichung nur eine oder zwei Ziffern von \(u\) und geht dann sogleich zu den genauen Versuchen über.
\par\medskip\noindent\makebox[\linewidth]{\rule{.18\linewidth}{.35pt}}\par

\clearpage
\pdfbookmark[2]{6. Gauss an Olbers, 13. Januar 1815}{de-parabolisch-006}
\begin{center}
[6.]\par
\medskip
\textsc{Gauss} an \textsc{Olbers}, Göttingen, 13. Januar 1815.
\end{center}
\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .\par
Ich habe mich diese Woche hindurch weiter mit der Theorie der Kometenbahnen beschäftigt und bin auf eine weitere Vereinfachung gekommen, nach der mir nun nichts mehr zu wünschen übrig zu bleiben scheint. Ich finde nämlich für die Zwischenzeit den Ausdruck
\[
t''-t=3mk\BareRoot{(r+r'')}\cdot\BareRoot{\left(1-\frac{27m^4k^6}{4(t''-t)^4}\right)}\mathpunct{\raisebox{.45ex}{,}}
\]
der in allen in der Praxis vorkommenden Fällen genau genug ist. Ganz streng genommen sollte die letzte Quadratwurzel eine unendliche Reihe sein, die, wenn ich der Kürze halber \(\frac{27m^4k^6}{4(t''-t)^4}=x\) setze, nach meiner Entwicklung \(=\BareRoot{(1-x-2x^3-8x^4-\ldots)}\) wird und in der also glücklicherweise das zweite Glied fehlt. Selbst wenn \(k=\tfrac12(r+r'')\), wäre \(x\) nur etwa \(\frac1{47}\), der Fehler also, \SourceLeaf{342}wenn man sich auf \(\BareRoot{(1-x)}\) beschränkt, nur etwa \(\frac1{100000}\) des Ganzen\HistoricalNoteEight{In einem Exemplar der deutschen Übersetzung der Abhandlung »Observationes Cometae secundi A. 1813 etc.« findet sich die handschriftliche Bemerkung:] NB. Die Reihe \(1-z-2z^3-8z^4-45z^5-272z^6-\ldots\) konvergiert, solange \(z<\frac{27}{256}\). An dieser Grenze, der \(k=r+r''\) entspricht, ist ihr Wert \(=\frac89\).}. Ich wende nun die obige Formel auf folgende Art an. Ich setze
\[
u=A\operatorname{tang}Q,
\]
wodurch
\[
k=\frac A{\cos Q}\quad\text{und}\quad\rho=\frac{g\cos(Q-\varphi)}{h\cos Q}\mathpunct{\cdot}
\]

Man hat also
\[
\begin{aligned}
(t''-t)^2\cos Q^2={}&9mmAA\left(1-\frac{27m^4A^6}{4(t''-t)^4\cos Q^6}\right)\\[4pt]
&\quad\Biggl\{\BareRoot{\left(BB+\left(\frac{A\operatorname{tang}Q+c}{b}\right)^2\right)}\\[4pt]
&\qquad+\BareRoot{\left(B''B''+\frac{A\operatorname{tang}Q+c''}{b''}\right)^2}\Biggr\}
\end{aligned}
\]
oder, wenn ich die folgenden Bezeichnungen einführe,
\[
\begin{gathered}
\frac{9mmAAB}{(t''-t)^2}=\delta,\qquad\frac{9mmAAB''}{(t''-t)^2}=\delta'',\\[5pt]
\frac A{bB}=\varepsilon,\qquad\frac A{b''B''}=\varepsilon'',\\[5pt]
\frac c{bB}=\eta,\qquad\frac{c''}{b''B''}=\eta'',\qquad\frac{27m^4A^6}{4(t''-t)^4}=\omega,
\end{gathered}
\]
ergibt sich
\[
\begin{aligned}
\frac{\cos Q^2}{1-\dfrac\omega{\cos Q^6}}={}&\delta\BareRoot{\bigl(1+(\varepsilon\operatorname{tang}Q+\eta)^2\bigr)}\\[4pt]
&+\delta''\BareRoot{\bigl(1+(\varepsilon''\operatorname{tang}Q+\eta'')^2\bigr)}.
\end{aligned}
\]

Etwas Einfacheres ist wohl nicht zu wünschen. Man könnte noch zwei Hilfswinkel \(\vartheta\), \(\vartheta''\) einführen, indem man
\[
\begin{aligned}
\delta\varepsilon&=\lambda\sin\vartheta, &\delta''\varepsilon''&=\lambda''\sin\vartheta''\\
\delta\eta&=\lambda\cos\vartheta, &\delta''\eta''&=\lambda''\cos\vartheta''
\end{aligned}
\]
setzte, wodurch die Gleichung folgende Gestalt erhielte
\[
\begin{aligned}
\frac{\cos Q^3}{1-\dfrac\omega{\cos Q^6}}={}&\BareRoot{\bigl(\delta\delta\cos Q^2+\lambda\lambda\cos(Q-\vartheta)^2\bigr)}\\[4pt]
&+\BareRoot{\bigl(\delta''\delta''\cos Q^2+\lambda''\lambda''\cos(Q-\vartheta'')^2\bigr)}.
\end{aligned}
\]

Man könnte sogar noch weiter gehen und der Gleichung durch bekannte Umformungen die folgende Gestalt geben.
\[
\begin{aligned}
\frac{\cos Q^3}{1-\dfrac\omega{\cos Q^6}}={}&\mu\BareRoot{\bigl(1+\nu\nu\cos(Q+\pi)^2\bigr)}\\[4pt]
&+\mu''\BareRoot{\bigl(1+\nu''\nu''\cos(Q+\pi'')^2\bigr)}.
\end{aligned}
\]

\SourceLeaf{343}Doch der Gewinn\footnote{Er würde nämlich \textls[150]{nur} darin bestehen, dass man sofort das Maximum und das Minimum der Werte der beiden Wurzelausdrücke beurteilen könnte. Vernachlässigte man zunächst \(\omega\), so erhielte man dadurch \textls[150]{Grenzen} für \(\cos Q^3\) und folglich für \(Q\). Bei der Berechnung jedes einzelnen Versuchs muss man immer noch 7-mal nachschlagen, gleich welche Form man wählt.} wäre zu gering, als dass sich die Mühe dieser Umformungen lohnte. Die Gleichung ist stets vollkommen exakt, sobald man an die Stelle des Nenners auf der linken Seite die Reihe setzt
\[
1-\frac\omega{\cos Q^6}-\frac{2\omega^3}{\cos Q^{18}}-\frac{8\omega^4}{\cos Q^{24}}-\text{usw.}
\]

Das Problem ist also auf eine Gleichung mit sieben bekannten Größen zurückgeführt, und ich glaube nicht, dass es sich auf eine geringere Anzahl reduzieren lässt.

Die allgemeine Aufgabe stellt sich, wenn der mittlere Ort unvollständig bekannt ist und man nur irgendeinen Großkreis kennt, auf dem er liegt. Die vorliegende Aufgabe ist eigentlich nur der einzelne Fall, in dem dieser Großkreis durch den mittleren \(\odot\)ort geht. Man muss auf die allgemeine Aufgabe zurückgreifen, sooft dieser \(\odot\)ort nahe bei der Richtung der geoz[entrischen] Bewegung liegt. Diese allgemeine Aufgabe habe ich nun auch auf analoge Art durchgeführt und ein Musterbeispiel sorgfältig berechnet\HistoricalNoteEight{Siehe die folgende Notiz.]}. Der Natur der Sache nach ist die Arbeit hier viel verwickelter. Ich komme am Ende auf zwei Gleichungen mit 11\HistoricalNoteDoubleUnbracketed{Für jeden Versuch muss man 11-mal nachschlagen.} bekannten Größen und zweifle auch, ob sich diese Anzahl verringern lässt. Wenn die Berechnung einer Kometenbahn im ersten Fall nach allen Abkürzungen jetzt mindestens 1 Stunde erfordert (so ist es etwa bei mir), könnte der andere Fall leicht 2—3 Stunden erfordern.
\par\medskip\noindent\makebox[\linewidth]{\rule{.18\linewidth}{.35pt}}\par

\clearpage
\SourceLeaf{344}
\pdfbookmark[2]{7. Allgemeine Theorie der Berechnung von Kometenbahnen}{de-parabolisch-007}
\begin{center}
[7.]\par\medskip
Allgemeine Theorie der Berechnung von Kometenbahnen\par
[mit Anwendung auf den zweiten Kometen des Jahres 1813].
\end{center}
\begin{center}\small
\setlength{\tabcolsep}{3pt}
\begin{tabular}{c|c|c}
Beobachtungszeiten & Beobachtete Längen & Beobachtete Breiten\\\hline
\(t=[1813\ \text{April}]\ 7{,}55002\)&\(\alpha=271^{0}\,16'\,38''\)&\(\beta=+29^{0}\,2'\,0''\)\\
\(t'=\text{»}\quad\text{»}\quad14{,}54694\)&\(\alpha'=266\quad27\quad22\)&\(\beta'=+22\quad52\quad18\)\\
\(t''=\text{»}\quad\text{»}\quad21{,}59931\)&\(\alpha''=256\quad48\quad8\)&\(\beta''=+\ 9\quad53\quad12\)
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{c|c}
\shortstack{Längen der Sonne}&\shortstack{Logarithmen der Abstände\\von der Erde}\\\hline
\(\odot=17^{0}\,47'\,41''\)&\(\log R=0{,}00091\)\\
\(\odot'=24\quad38\quad45\)&\(\log R'=0{,}00175\)\\
\(\odot''=31\quad31\quad25\)&\(\log R''=0{,}00260\)
\end{tabular}
\end{center}
\noindent[\(r,r',r''\) die Abstände von der Sonne,\par
\noindent\(\rho,\rho',\rho''\) die Abstände von der Erde.]
\begin{center}Vorbereitende Rechnungen:\end{center}
[Es ist
\[
\begin{aligned}
rr&=\rho\rho-2\rho R\cos\beta\cos(\alpha-\odot)+RR\\
r''r''&=\rho''\rho''-2\rho''R''\cos\beta''\cos(\alpha''-\odot'')+R''R'';
\end{aligned}
\]
setzt man, wie in der Abhandlung »Observationes cometae secundi A. MDCCCXIII« etc.]
\[
\begin{array}{l@{\quad}l}
[\mathrm{I}]&\begin{aligned}
\cos\psi&=\cos\beta\cos(\alpha-\odot),& A&=R\sin\psi\\
\cos\psi''&=\cos\beta''\cos(\alpha''-\odot''),& A''&=R''\sin\psi'',
\end{aligned}
\end{array}
\]
[so wird
\[
\begin{aligned}
rr&=(\rho-R\cos\psi)^2+AA\\
r''r''&=(\rho''-R''\cos\psi'')^2+A''A''.
\end{aligned}
\]

Legt man durch den ersten und dritten geozentrischen Ort einen Großkreis, der die Ekliptik im Punkt \(N\) unter dem Neigungswinkel \(J\) schneidet, so gilt, wenn die Länge dieses Punktes ebenfalls mit \(N\) bezeichnet wird,
\SourceLeaf{345}
\[
\begin{aligned}
\operatorname{tang}J\sin(\alpha-N)&=\operatorname{tang}\beta\\
\operatorname{tang}J\sin(\alpha''-N)&=\operatorname{tang}\beta'';
\end{aligned}
\]
\(J\) und \(N\) können aus den Formeln, vgl. Theoria motus corporum coelestium Art. 78,]
\[
\begin{array}{l@{\quad}l}
[\mathrm{II}]&\begin{aligned}
\operatorname{tang}J\sin(\alpha-N)&=\operatorname{tang}\beta\\
\operatorname{tang}J\cos(\alpha-N)&=\frac{\operatorname{tang}\beta''-\operatorname{tang}\beta\cos(\alpha''-\alpha)}{\sin(\alpha''-\alpha)}
\end{aligned}
\end{array}
\]
[berechnet werden.

Zählt man die Längen vom Punkt \(N\) aus, so erhält man für die Sehne zwischen dem ersten und dritten Ort
\[
\begin{aligned}
\text{Sehne}^2={}&\bigl\{\rho''\cos\beta''\cos(\alpha''-N)-\rho\cos\beta\cos(\alpha-N)\\
&\qquad{}-R''\cos(\odot''-N)+R\cos(\odot-N)\bigr\}^2\\
&+\bigl\{\rho''\cos\beta''\sin(\alpha''-N)-\rho\cos\beta\sin(\alpha-N)\\
&\qquad{}-R''\sin(\odot''-N)+R\sin(\odot-N)\bigr\}^2\\
&+\{\rho''\sin\beta''-\rho\sin\beta\}^2.
\end{aligned}
\]

Man setze
\[
\begin{aligned}
R''\cos(\odot''-N)-R\cos(\odot-N)&=f\cos(F-N)\\
R''\sin(\odot''-N)-R\sin(\odot-N)&=f\sin(F-N)
\end{aligned}
\]
und bezeichne mit \(K,K''\) die Abstände des ersten und dritten geozentrischen Ortes vom Punkt \(N\). Dann gilt
\[
\begin{aligned}
\cos\beta\cos(\alpha-N)&=\cos K,\\
\cos\beta\sin(\alpha-N)&=\cos J\sin K,\\
\sin\beta&=\sin J\sin K\\
\cos\beta''\cos(\alpha''-N)&=\cos K'',\\
\cos\beta''\sin(\alpha''-N)&=\cos J\sin K'',\\
\sin\beta''&=\sin J\sin K'',
\end{aligned}
\]
woraus folgt
\[
\begin{aligned}
\text{Sehne}^2={}&(\rho''\cos K''-\rho\cos K-f\cos(F-N))^2\\
&+(\rho''\cos J\sin K''-\rho\cos J\sin K-f\sin(F-N))^2\\
&+(\rho''\sin J\sin K''-\rho\sin J\sin K)^2.
\end{aligned}
\]

Man kann die Größen \(f,F,K,K''\) aus den Formeln]
\[

\]
\SourceLeaf{346}
[berechnen und außerdem setzen]
\[
%
\]

[Legt man nun durch den mittleren geozentrischen Ort einen Großkreis, der den durch die beiden äußeren Orte gehenden Großkreis rechtwinklig schneidet, und nennt man \(Q\) die Länge des Punktes, in dem dieser Kreis die Ekliptik schneidet, so gilt]
\[
%
\]

[In unserem Beispiel erhält man]
\[
%
\\\hline
\cos(\alpha-N)&\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}&9{,}97041\\
\operatorname{tang}J&\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}&0{,}19183\\
\sin J&\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}&9{,}92487\\
\cos J&\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}&9{,}73304\\
\multicolumn{2}{r}{\alpha-N=}&20^{0}\,54'\,32''
\end{array}
\]
\[

\]

Die bisherigen Vorschriften sind allgemein. Jetzt muss man entscheiden, welche Beobachtungsdaten man weglassen will. Man denke sich durch den mittleren geozentrischen Ort zwei Großkreise gezogen. Er liegt tatsächlich auf beiden zugleich. Da man jedoch zu viele Daten hat, gibt man die eine Bedingung auf und behält nur die Bedingung bei, dass er auf \textls[150]{einem} gegebenen Großkreis liegt. Dieser ist an sich ganz willkürlich. Legt man ihn durch den [mittleren] Ort der Sonne, so erhält man die bequemste Rechnung, aber zuweilen keine hinreichende Genauigkeit. Im Allgemeinen schneide er die Ekliptik in dem Punkt, dessen Länge \(=P\) ist. Setzt man \(P=N\), so wird nur die Krümmung der scheinbaren Kometenbahn dargestellt, während die Änderung der Geschwindigkeit unberücksichtigt bleibt. Setzt man \(P=Q\), so verhält es sich umgekehrt, und dies wird im Allgemeinen das genaueste Ergebnis liefern.

Wir haben nun, wenn wir \(n,n',n'',k\) in der Bedeutung der Th[eoria] M[otus] C[orporum] C[oelestium] nehmen, dagegen \(\rho,\rho''\) die wahren Abstände des Kometen [von der Erde] bedeuten lassen [und wenn wir die Längen von dem noch ganz willkürlichen Punkt \(P\) aus zählen, nach Art. 112 der genannten
\SourceLeaf{348}Theoria
\[
\begin{aligned}
&n\rho\cos\beta\sin(\alpha-P)-n'\rho'\cos\beta'\sin(\alpha'-P)\\
&\qquad{}+n''\rho''\cos\beta''\sin(\alpha''-P)\\
&\quad=nR\sin(\odot-P)-n'R'\sin(\odot'-P)+n''R''\sin(\odot''-P)\\
&n\rho\sin\beta-n'\rho'\sin\beta'+n''\rho''\sin\beta''=0
\end{aligned}
\]
und hieraus zur Herstellung einer Beziehung zwischen \(\rho\) und \(\rho''\)] die vollkommen strenge Gleichung
\[

\]

Nun kann man ohne Bedenken setzen [vgl. Art. 133 und 134 der Theoria motus]
\[
\begin{aligned}
\frac{n''}{n}&=\frac{t'-t}{t''-t'}\\
n'&=(n+n'')\left(1-\frac{4kk(t'-t)(t''-t')}{(r+r'')^3}\right)
\end{aligned}
\]
[oder
\[
\frac{n'}{n}=\frac{t''-t}{t''-t'}-\frac{4kk(t''-t)(t'-t)}{(r+r'')^3}\Biggr]\mathpunct{\cdot}
\]
Wir haben also
\[
%
\]
wenn wir setzen
\[
%
\]

Man kann hier jedoch ohne Weiteres \(\mu=\dfrac{1}{(R+R'')^3}\) oder \(\mu=\dfrac{1}{8R'^3}\) annehmen [denn die Gleichungen VII und VIII gelten auch, die letztere näherungsweise, wenn man alle auf den Kometen bezogenen Daten durch die entsprechenden Daten für die Erde ersetzt. Dabei verschwinden \(\rho\) und \(\rho''\), und es ergibt sich der obige Näherungswert.

Unser Beispiel ergibt, wenn man \(P=272^{0}\,40'\,21''\) wählt:]
\SourceLeaf{349}
\[
%
\]

Die übrigen vorbereitenden Rechnungen sind folgende:

[Man setze
\[
\begin{aligned}
M\sin K''+M''\sin K&=h\sin H\\
M\cos K''+M''\cos K&=h\cos H,
\end{aligned}
\]
oder, für die Rechnung bequemer,]
\[
%
\\\hline
[\cos(H-K)]&\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}&9{,}97892_n\\
h&\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}&0{,}09621\\
\multicolumn{2}{r}{H-K=}&197^{0}\,42'\,23''\\
\multicolumn{2}{r}{H=}&232\quad56\quad42\\
\multicolumn{2}{r}{H-K''=}&221\quad10\quad0.
\end{array}
\]

\SourceLeaf{350}
[Der Ausdruck für die Sehne nimmt nun folgende Form an, wenn man für \(\rho''\) seinen Wert aus VIII einsetzt:
\[
\begin{aligned}
\text{Sehne}^2={}&\Bigl\{\frac{\rho}{M''}h\cos H+g\cos G\\
&\qquad{}+\frac{\cos K''}{M''}\left(\mu-\frac{1}{(r+r'')^3}\right)\Bigr\}^2\\
&+\Bigl\{\frac{\rho}{M''}h\cos J\sin H+\frac{g\sin G}{\cos J}\\
&\qquad{}+\frac{\cos J\sin K''}{M''}\left(\mu-\frac{1}{(r+r'')^3}\right)\Bigr\}^2\\
&+\Bigl\{\frac{\rho}{M''}h\sin J\sin H\\
&\qquad{}+\frac{\sin J\sin K''}{M''}\left(\mu-\frac{1}{(r+r'')^3}\right)\Bigr\}^2\\
={}&\frac{\rho\rho hh}{M''M''}+gg+gg\operatorname{tang}J^2\sin G^2\\
&+\frac{1}{M''M''}\left(\mu-\frac{1}{(r+r'')^3}\right)^2\\
&+\frac{2\rho gh}{M''}\cos(H-G)\\
&+\frac{2\rho h}{M''M''}\left(\mu-\frac{1}{(r+r'')^3}\right)\cos(H-K'')\\
&+\frac{2g}{M''}\left(\mu-\frac{1}{(r+r'')^3}\right)\cos(G-K'')
\end{aligned}
\]
oder, wenn man \(\cos(G-K'')=\cos(H-G)\cos(H-K'')+\sin(H-G)\sin(H-K'')\) setzt und einige leicht ersichtliche Umformungen vornimmt:
\[
\begin{aligned}
\text{Sehne}^2={}&\Bigl\{\frac{\rho h}{M''}+g\cos(H-G)\\
&\qquad{}+\frac{\cos(H-K'')}{M''}\left(\mu-\frac{1}{(r+r'')^3}\right)\Bigr\}^2\\
&+(f\sin J\sin(F-N))^2\\
&+\Bigl\{g\sin(H-G)\\
&\qquad{}+\frac{\sin(H-K'')}{M''}\left(\mu-\frac{1}{(r+r'')^3}\right)\Bigr\}^2\mathpunct{\cdot}\Bigr]
\end{aligned}
\]
Anschließend erhält man folgende Ausdrücke [wenn man
\[
\begin{aligned}
-u={}&\frac{\rho h}{M''}+g\cos(H-G)\\
&+\frac{\cos(H-K'')}{M''}\left(\mu-\frac{1}{(r+r'')^3}\right)\\
={}&-\frac{\rho''h}{M}+g\cos(H-G)\\
&-\frac{\cos(H-K)}{M}\left(\mu-\frac{1}{(r+r'')^3}\right)
\end{aligned}
\]
setzt und beachtet, dass \(\dfrac{\sin(H-K'')}{M''}=-\dfrac{\sin(K''-K)}{h}\) gilt]:
\[

\]

\SourceLeaf{351}
[Numerisch nehmen die Gleichungen 1—5 folgende Form an:]
\[
%
\]

Damit sind noch folgende Formeln zu verbinden
\[
%
\]

[Entwickelt man nämlich die bekannte Gleichung, vgl. Band VI, Seite 33,
\SourceLeaf{352}
\[
(r+r''+\text{Sehne})^{\frac{3}{2}}-(r+r''-\text{Sehne})^{\frac{3}{2}}=\frac{t''-t}{m}
\]
nach Potenzen der Größe \(\dfrac{\text{Sehne}}{r+r''}\mathpunct{\raisebox{.45ex}{,}}\) so erhält man
\[
\begin{aligned}
\frac{t''-t}{3m}={}&(r+r'')^{\frac{3}{2}}\frac{\text{Sehne}}{r+r''}\Bigl\{1-\frac{1}{24}\left(\frac{\text{Sehne}}{r+r''}\right)^2\\
&\qquad{}-\frac{1}{8\mathord{.}16}\left(\frac{\text{Sehne}}{r+r''}\right)^4\\
&\qquad{}-\frac{3}{16\mathord{.}64}\left(\frac{\text{Sehne}}{r+r''}\right)^6-\mathord{.}\,\mathord{.}\,\mathord{.}\Bigr\}
\end{aligned}
\]
und setzt man
\[
\frac{\text{Sehne}}{r+r''}=\BareRoot{\frac{12}{5}}\mathord{.}\operatorname{tang}W,
\]
so gilt
\[
\begin{aligned}
\frac{t''-t}{m}={}&(r+r'')^{\frac{3}{2}}\BareRoot{\frac{108}{5}}\operatorname{tang}W\Bigl\{1-\frac{1}{10}\operatorname{tang}W^2\\
&\qquad{}-\frac{9}{200}\operatorname{tang}W^4-\mathord{.}\,\mathord{.}\,\mathord{.}\Bigr\};
\end{aligned}
\]
nun ist aber
\[
\BareRoot[5]{\cos W}=1-\frac{1}{10}\operatorname{tang}W^2+\frac{11}{200}\operatorname{tang}W^4-\mathord{.}\,\mathord{.}\,\mathord{.}\Bigr\},
\]
also näherungsweise
\[
\frac{t''-t}{m\BareRoot{\dfrac{108}{5}}}=(r+r'')^{\frac{3}{2}}\operatorname{tang}W\BareRoot[5]{\cos W},
\]
woraus sich die Gleichungen 6 und 7 ergeben.]
\[
\begin{array}{l@{\;}l@{\;}r}
m&\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}&0{,}986\,2673\\
\BareRoot{\dfrac{108}{5}}&\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}&0{,}667\,2269\\[3pt]\hline
&&1{,}653\,4942\\
t''-t&\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}&1{,}147\,6544\\\hline
&&0{,}505\,8398
\end{array}
\]
\[
\begin{array}{l@{\;}l@{\;}r}
&\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}&0{,}986\,2673\\
\BareRoot[4]{\dfrac{135}{4}}&\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}&0{,}382\,0684\\[3pt]\hline
&&1{,}368\,3357\\
&\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}&1{,}147\,6544\\\hline
&&0{,}220\,6813
\end{array}
\]
\[
\begin{array}{l@{\quad}l}
[6]&\displaystyle r+r''=\frac{(9{,}66277)}{\left(\dfrac{\operatorname{tang}W}{\BareRoot[5]{\sec W}}\right)^{\frac{2}{3}}}\mathpunct{\raisebox{.45ex}{,}}\\[8pt]
[7]&\displaystyle\text{Sehne}=(9{,}85288)\operatorname{tang}W^{\frac{1}{3}}\mathord{.}\sec W^{\frac{2}{15}}.
\end{array}
\]

Ausgehend von einem angenommenen Wert für \(W\), berechnet man aus den Formeln 6 und 7 die Sehne und \(r+r''\), dann aus Formel 5 den Wert von \(u\) und schließlich aus 3 und 4 den zweiten Wert von \(r+r''\).

Noch zweckmäßiger ist folgende Formel
\[
\begin{array}{l@{\quad}l}
[8]&\begin{aligned}
\text{Sehne}&=\frac{\dfrac{t''-t}{3m}}{\BareRoot{(r+r'')}\mathord{.}\BareRoot[14]{\left(1-\dfrac{(t''-t)^2}{\dfrac{108}{7}mm(r+r'')^3}\right)}}\\[5pt]
&=\frac{(9{,}68427)}{\BareRoot{(r+r'')}\mathord{.}\BareRoot[14]{\left(1-\dfrac{(9{,}1344484)}{(r+r'')^3}\right)}}
\end{aligned}
\end{array}
\]
\SourceLeaf{353}
[aus der man mit einem angenommenen Wert für \(r+r''\) die Sehne berechnet, worauf wie zuvor Gleichung 5 den Wert von \(u\) und 3 und 4 den zweiten Wert von \(r+r''\) liefern.

Man erhält Gleichung 8, indem man die obige Reihe umkehrt, woraus sich
\[
\begin{aligned}
\text{Sehne}={}&\frac{t''-t}{3m\BareRoot{(r+r'')}}\Bigl\{1+\frac{1}{2\mathord{.}108}\left(\frac{t''-t}{m(r+r'')^{\frac{3}{2}}}\right)^2\\
&\qquad{}+\frac{15}{8\mathord{.}108^2}\left(\frac{t''-t}{m(r+r'')^{\frac{3}{2}}}\right)^4\\
&\qquad{}+\frac{177}{16\mathord{.}108^3}\left(\frac{t''-t}{m(r+r'')^{\frac{3}{2}}}\right)^6+\mathord{.}\,\mathord{.}\,\mathord{.}\Bigr\}
\end{aligned}
\]
ergibt. Da nun
\[
\begin{aligned}
\frac{1}{\BareRoot[14]{\left(1-\dfrac{(t''-t)^2}{\dfrac{108}{7}mm(r+r'')^3}\right)}}
&=1+\frac{1}{2\mathord{.}108}\left(\frac{t''-t}{m(r+r'')^{\frac{3}{2}}}\right)^2\\
&\quad{}+\frac{15}{8\mathord{.}108^2}\left(\frac{t''-t}{m(r+r'')^{\frac{3}{2}}}\right)^4\\
&\quad{}+\frac{145}{16\mathord{.}108^3}\left(\frac{t''-t}{m(r+r'')^{\frac{3}{2}}}\right)^6+\mathord{.}\,\mathord{.}\,\mathord{.},
\end{aligned}
\]
gilt, folgt daraus Gleichung 8, die eine noch bessere Näherung liefert als die Gleichungen 6 und 7.]
\Needspace{6\baselineskip}
\begin{center}Numerische Rechnung.\end{center}
Angenommener Wert \(\log(r+r'')=0{,}42622\).
\[

\]
\noindent Wie vorausgesetzt, erhält man \(r+r''\quad\mathord{.}\,\mathord{.}\,\mathord{.}\quad0{,}42622\).
\SourceLeaf{354}
\[
%
\]

Wir geben außerdem die vollständige Berechnung der Elemente an [vgl. Band VI, Seiten 34—36]:
\[
\alpha-\odot=253^{0}\,28'\,57''
\]
\[
%
}_{\textstyle[\text{Mittel }T=]\ 49{,}3742}}\\[4pt]
\multicolumn{2}{c}{[=\text{ Mai }19{,}3742.]}
\end{array}
\]
\par\medskip\centerline{\rule{.18\linewidth}{.4pt}}\medskip

\clearpage
\SourceLeaf{356}
\pdfbookmark[2]{8. Gauss an Olbers, 29. Mai 1815}{de-parabolisch-008}
\begin{center}
[8.]\par
\medskip
\textsc{Gauss} an \textsc{Olbers}, Göttingen, 29. Mai 1815.
\end{center}
\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .\quad Ich wäre wohl geneigt, meine theoretischen Untersuchungen über die Berechnung der Kometenbahnen im Allgemeinen irgendwann in einem eigenen Werk als Supplement zu meiner Th. M. C. C. zu veröffentlichen. Es könnte vielleicht 6—8 Bogen umfassen, und ich würde dann noch eine neu eingerichtete Tafel für die parabolische Bewegung beifügen, deren Gebrauch noch etwas bequemer ist als der der \textsc{Barker}schen Tafel. Diese dürfte weitere 3 Bogen umfassen. Der Grund dafür ist schon gelegt, wobei mir Herr \textsc{Encke} geholfen hat.\quad .\ .\ .\ .\ .
\par\medskip
\begin{center}\rule{.18\textwidth}{.4pt}\end{center}
\medskip
\pdfbookmark[2]{9. Gauss an Bessel, 24. Juni 1815}{de-parabolisch-009}
\begin{center}
[9.]\par
\medskip
\textsc{Gauss} an \textsc{Bessel}, Göttingen, 24. Juni 1815.
\end{center}
\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .\quad Ich habe halb und halb die Absicht, demnächst ein Supplement zur Theoria motus corporum coelestium für die parabolischen Bahnen herauszugeben. Dazu habe ich mehrere theoretische Zusätze von einigem Gewicht. Auch denke ich eine neue Tafel für die parabolische Bewegung beizufügen, die noch bequemer eingerichtet ist als die \textsc{Barker}sche Tafel. Ihre Berechnung ist bereits so weit gediehen, dass ich für meinen eigenen Gebrauch schon jetzt keine andere mehr verwende.\quad .\ .\ .\ .\ .
\par\medskip
\begin{center}\rule{.22\textwidth}{.4pt}\end{center}

\clearpage
\SourceLeaf{357}\pdfbookmark[1]{Nachlass und Veröffentlichung}{de-parabolisch-veroeffentlichung}
\begin{center}
{\large NACHLASS UND VERÖFFENTLICHUNG.\par}
\bigskip
\pdfbookmark[2]{II. Zur Berechnung der wahren Anomalie in der parabolischen Bewegung}{de-parabolisch-anomalie}
\textbf{[II. Zur Berechnung der wahren Anomalie in der parabolischen Bewegung.]}\par
\bigskip
\pdfbookmark[3]{1. Neue Tafel für die parabolische Bewegung}{de-tabula-nova}
\textbf{[1. Neue Tafel für die parabolische Bewegung.]}\par
\medskip
\textbf{Erläuterung der neuen Tafel für die parabolische Bewegung.}
\end{center}
\medskip
\pdfbookmark[4]{1.}{de-tabula-nova-001}
\begin{center}1.\end{center}
\noindent\hspace*{\parindent}Wie in Art. 18–20 der Theoria Motus bezeichnen wir mit \(q\) den Abstand von der Sonne im Perihel, mit \(v\) die wahre Anomalie, mit \(t\) die seit dem Durchgang durch das Perihel verstrichene Zeit und schließlich mit [\(k\)] die Konstante \(3548''{,}188\) (Art. [6]). Da bei der parabolischen Bewegung eines Kometen, dessen Masse wir vernachlässigen, die in Bogensekunden ausgedrückte Winkelgeschwindigkeit im Allgemeinen
\[
\frac{\mathrm{d}v}{\mathrm{d}t}=\frac{k\BareRoot{2}}{q^{\frac32}}\cos\tfrac12v^4,
\]
beträgt, setzen wir der Kürze halber
\[
\frac{k\BareRoot{2}}{q^{\frac32}}=A,
\]
sodass \(A\) die Winkelgeschwindigkeit im Perihel angibt, die man zweckmäßig den parabolischen Elementen eines jeden Kometen hinzufügt. Es gilt
\[
\log k\BareRoot{2}=3{,}700\ 5216.
\]
\par\medskip
\pdfbookmark[4]{2.}{de-tabula-nova-002}
\begin{center}2.\end{center}
\noindent\hspace*{\parindent}Der Zusammenhang zwischen der wahren Anomalie und der Zeit wird durch die Formel
\SourceLeaf{358}
\[
\operatorname{tang}\tfrac12v+\tfrac13\operatorname{tang}\tfrac12v^3
=\frac{At}{2\mathpunct{.}206265''}=\frac{\pi}{1296000''}At
\]
ausgedrückt, wobei \(\pi\) den halben Umfang eines Kreises mit Einheitsradius bezeichnet. Die Zeit ergibt sich somit unmittelbar aus der wahren Anomalie. Für die umgekehrte Rechnung liefert die \textsc{Cardano}sche Regel unter Einführung zweier Hilfswinkel \(P\), \(Q\) die folgenden Formeln:
\[
\operatorname{tang}P=\frac{4\mathpunct{.}206265''}{3At}=\frac{864000''}{\pi At}
\]
\[
\operatorname{tang}Q=\BareRoot[3]{\operatorname{tang}\tfrac12P}
\]
\[
\operatorname{tang}\tfrac12v=2\operatorname{cotang}2Q.
\]
\par\medskip
\pdfbookmark[4]{3.}{de-tabula-nova-003}
\begin{center}3.\end{center}
\noindent\hspace*{\parindent}Da aber die letztere Aufgabe sehr häufig vorkommt, wäre es mühsam, stets auf diese Formeln oder auf indirekte Verfahren zurückzugreifen. Daher verwenden die Astronomen zu diesem Zweck gewöhnlich eine Hilfstafel. Die gebräuchliche Tafel liefert zum Argument
\[
\frac{t}{q^{\frac32}}=\frac{At}{k\BareRoot{2}}
\]
die wahre Anomalie. Der berühmte \textsc{Burckhardt} wählte den Logarithmus dieser Größe\footnote{Connaiss. des tems 1816.}. Das Argument der \textsc{Barker}schen Tafel ist die wahre Anomalie, neben der der zugehörige Wert der Größe
\[
\frac{k\pi\BareRoot{2}\mathpunct{.}t}{17280''\mathpunct{.}q^{\frac32}}=\frac{\pi At}{17280''}
\]
angegeben ist. In der diesem Werk beigefügten neuen Tafel (die bereits erstellt war, als die Tafel des berühmten \textsc{Burckhardt} veröffentlicht wurde) haben wir den Logarithmus der Größe \(At\) als Argument gewählt und ihn in Schritten von einem Tausendstel der Einheit fortschreiten lassen. Da bei der parabolischen Bewegung der Wert von \(At\) von \(0\) bis ins Unendliche wächst, hätte die Tafel auf diese Weise offenbar weder am Anfang noch am Ende vollständig werden können. Deshalb haben wir am Anfang der Tafel die Größe \(At\) selbst als Argument genommen und sind in Hunderterschritten bis zum Wert \(40000\) fortgeschritten, dem die wahre Anomalie \(11^0\ 2'\ 32''\) entspricht. Dann laufen die Logarithmen von \(4{,}6\) bis \(8{,}2\). Diesen Grenzen entsprechen die Anomalien \(10^0\ 59'\ 26''\) und \(169^0\ 0'\ 15''\).
\par
\SourceLeaf{359}
Größere Anomalien werden nur sehr selten benötigt. Damit die Tafel dennoch an beiden Enden vollständig ist, haben wir einen dritten Teil hinzugefügt, in dem wir als Argument die Größe
\[
\BareRoot[3]{\frac{B}{t}}\mathpunct{\raisebox{.45ex}{,}}
\]
gewählt haben, wobei
\[
B=\frac{1296000^4}{3\pi^4A}=\frac{1296000^4}{3\pi^4k\BareRoot{2}}q^{\frac32}.
\]
\par
\Needspace{8\baselineskip}
Dieses Argument erstreckt sich absteigend vom Wert \(40000\) bis \(0\). Diesen Werten entsprechen die Anomalien \(168^0\ 49'\ 9''\) und \(180^0\). Zur Bestimmung des Logarithmus der Konstanten \(B\) geben wir die folgenden Logarithmen an
\[
\log\frac{1296000^4}{3\pi^4}=[22{,}461\ 8207]
\]
\[
\log\frac{1296000^4}{3\pi^4k\BareRoot{2}}=[18{,}761\ 2991.]
\]
\par
Der Anwendungsbereich des ersten Teils der Tafel reicht somit
\[
\begin{array}{rll}
\text{von}&t=0&\text{bis }[t=]\ 7{,}971\,q^{\frac32}\\
\text{der des zweiten Teils von}&t=7{,}934\,q^{\frac32}&\text{bis }t=31585\,q^{\frac32}\\
\text{der des dritten Teils von}&t=30061\,q^{\frac32}&\text{bis ins Unendliche.}
\end{array}
\]
\par
Im Übrigen bemerken wir, dass die ganze Tafel für die Anomalie ursprünglich auf Hunderttausendstel einer Bogensekunde berechnet wurde, sodass man sich stets auf die zweite Stelle verlassen konnte.
\par\medskip
\pdfbookmark[4]{4.}{de-tabula-nova-004}
\begin{center}4.\end{center}
\noindent\hspace*{\parindent}Es lohnt sich, den Anfang und das Ende unserer Tafel getrennt zu betrachten und die Anomalie in eine nach Potenzen des Arguments fortschreitende Reihe zu entwickeln.
\par
Wir setzen
\[
\operatorname{tang}\tfrac12v=\theta
\]
\[
\frac{At}{206265''}=\alpha
\]
und erhalten dann
\[
\theta=\tfrac12\alpha-\tfrac13\theta^3.
\]
Daraus ergibt sich mithilfe des \textsc{Lagrange}schen Satzes im Allgemeinen
\SourceLeaf{360}
\[
\begin{aligned}
\theta^n={}&\left(\frac{\alpha}{2}\right)^n-\frac{n}{3}\left(\frac{\alpha}{2}\right)^{n+2}
+\frac{n\mathpunct{.}n+5}{3\mathpunct{.}6}\left(\frac{\alpha}{2}\right)^{n+4}\\
&-\frac{n\mathpunct{.}+n+7\mathpunct{.}n+8}{3\mathpunct{.}6\mathpunct{.}9}\left(\frac{\alpha}{2}\right)^{n+6}\\
&+\frac{n\mathpunct{.}n+9\mathpunct{.}n+10\mathpunct{.}n+11}{3\mathpunct{.}6\mathpunct{.}9\mathpunct{.}12}\left(\frac{\alpha}{2}\right)^{n+8}-\text{usw.}
\end{aligned}
\]
Setzen wir diesen Ausdruck für die einzelnen Potenzen \(\theta^n\) in die Reihe
\[
v=2\theta-\tfrac23\theta^3+\tfrac25\theta^5-\tfrac27\theta^7+\text{usw.}
\]
ein, so erhalten wir
\[
\begin{aligned}
v={}&\alpha-\tfrac13\cdot\tfrac14\left(1+\tfrac33\right)\alpha^3\\
&+\tfrac15\cdot\tfrac1{16}\left(1+\tfrac53+\tfrac{5\mathpunct{.}6}{3\mathpunct{.}6}\right)\alpha^5\\
&-\tfrac17\cdot\tfrac1{64}\left(1+\tfrac73+\tfrac{7\mathpunct{.}8}{3\mathpunct{.}6}+\tfrac{7\mathpunct{.}8\mathpunct{.}9}{3\mathpunct{.}6\mathpunct{.}9}\right)\alpha^7\\
&+\tfrac19\cdot\tfrac1{256}\Bigl(1+\tfrac93+\tfrac{9\mathpunct{.}10}{3\mathpunct{.}6}+\tfrac{9\mathpunct{.}10\mathpunct{.}11}{3\mathpunct{.}6\mathpunct{.}9}\\
&\hspace{5em}+\tfrac{9\mathpunct{.}10\mathpunct{.}11\mathpunct{.}12}{3\mathpunct{.}6\mathpunct{.}9\mathpunct{.}12}\Bigr)\alpha^9-\text{usw.,}
\end{aligned}
\]
Das Bildungsgesetz dieser Reihe liegt auf der Hand. Bestimmt man die Zahlenwerte der Koeffizienten, so erhält man
\[
\begin{aligned}
v={}&\alpha-\tfrac16\alpha^3+\tfrac{13}{240}\alpha^5-\tfrac{43}{2016}\alpha^7\\
&+\tfrac{191}{20736}\alpha^9-\tfrac{479}{114048}\alpha^{11}+\text{usw.}
\end{aligned}
\]
\par
Offenbar ist \(v\) hier als ein in Teilen des Radius ausgedrückter Bogen aufzufassen. Wird er in Bogensekunden verlangt, so ist die Reihe mit \(206265''\) zu multiplizieren, sodass sich ergibt
\[
v=At-\tfrac16\frac{(At)^3}{206265^2}+\tfrac{13}{240}\frac{(At)^5}{206265^4}-\text{usw.}
\]
Kleine Anomalien weichen also nur wenig von den zugehörigen Argumenten ab.
\par
Im Übrigen liefert der oben angegebene Ausdruck für \(\theta^n\) auch eine elegante Reihe für den Radiusvektor \(r\). Es ergibt sich nämlich
\[
\begin{aligned}
r={}&q(1+\theta\theta)\\
={}&q\Bigl(1+\tfrac14\alpha\alpha-\tfrac13\cdot\frac{\alpha^4}{8}+\frac{7}{3\mathpunct{.}6}\frac{\alpha^6}{32}\\
&-\frac{9\mathpunct{.}10}{3\mathpunct{.}6\mathpunct{.}9}\frac{\alpha^8}{128}
+\frac{11\mathpunct{.}12\mathpunct{.}13}{3\mathpunct{.}6\mathpunct{.}9\mathpunct{.}12}\frac{\alpha^{10}}{512}\\
&-\frac{13\mathpunct{.}14\mathpunct{.}15\mathpunct{.}16}{3\mathpunct{.}6\mathpunct{.}9\mathpunct{.}12\mathpunct{.}15}\frac{\alpha^{12}}{2048}+\text{usw.}\Bigr).
\end{aligned}
\]
Es lässt sich zeigen, dass beide Reihen konvergieren, solange \(\alpha<\tfrac43\) oder, was dasselbe ist, \(v<61^0\ 35'\ 45''{,}4\).
\par

\par\medskip
\pdfbookmark[4]{5.}{de-tabula-nova-005}
\begin{center}5.\end{center}
\noindent\hspace*{\parindent}Setzt man das Argument des dritten Teils unserer Tafel, nämlich die Größe
\[
\BareRoot[3]{\frac{B}{t}}=206265''\mathpunct{.}\beta=\frac{648000''}{\pi}\beta,
\]
so erhält man
\[
\theta+\tfrac13\theta^3=\frac{8}{3\beta^3}\mathpunct{\raisebox{.45ex}{,}}
\]
\SourceLeaf{361}eine Formel, die wir mit der Setzung \(\dfrac{1}{\theta^3}=\eta\) so schreiben können
\[
\eta=\frac{\beta^3}{8}+\frac{3\beta^3}{8}\eta^{\frac23}.
\]
Wenden wir auf diese Gleichung den \textsc{Lagrange}schen Satz an, so finden wir im Allgemeinen
\[
\begin{aligned}
\eta^{\frac n3}=\frac{1}{\theta^n}={}&\left(\frac{\beta}{2}\right)^n+n\left(\frac{\beta}{2}\right)^{n+2}
+\frac{n\mathpunct{.}n+1}{1\mathpunct{.}2}\left(\frac{\beta}{2}\right)^{n+4}\\
&+\frac{n\mathpunct{.}n\mathpunct{.}n+3}{1\mathpunct{.}2\mathpunct{.}3}\left(\frac{\beta}{2}\right)^{n+6}\\
&+\frac{n\mathpunct{.}n-1\mathpunct{.}n+2\mathpunct{.}n+5}{1\mathpunct{.}2\mathpunct{.}3\mathpunct{.}4}\left(\frac{\beta}{2}\right)^{n+8}\\
&+\frac{n\mathpunct{.}n-2\mathpunct{.}n+1\mathpunct{.}n+4\mathpunct{.}n+7}{1\mathpunct{.}2\mathpunct{.}3\mathpunct{.}4\mathpunct{.}5}\left(\frac{\beta}{2}\right)^{n+10}+\text{usw.,}
\end{aligned}
\]
Das Bildungsgesetz der Reihe ist leicht zu erkennen. Daraus ergibt sich
\[
\begin{aligned}
2\operatorname{arc.}\operatorname{tang}\frac1\theta
={}&\frac2\theta-\frac2{3\theta^3}+\frac2{5\theta^5}-\frac2{7\theta^7}+\text{usw.}\\
={}&\beta-\tfrac13\cdot\tfrac14\left(1-\tfrac31\right)\beta^3
+\tfrac15\cdot\tfrac1{16}\left(1-\tfrac51+\tfrac{5\mathpunct{.}2}{1\mathpunct{.}2}\right)\beta^5\\
&-\tfrac17\cdot\tfrac1{64}\left(1-\tfrac71+\tfrac{7\mathpunct{.}4}{1\mathpunct{.}2}-\tfrac{7\mathpunct{.}4\mathpunct{.}1}{1\mathpunct{.}2\mathpunct{.}3}\right)\beta^7\\
&+\tfrac19\cdot\tfrac1{256}\Bigl(1-\tfrac91+\tfrac{9\mathpunct{.}6}{1\mathpunct{.}2}-\tfrac{9\mathpunct{.}6\mathpunct{.}3}{1\mathpunct{.}2\mathpunct{.}3}\\
&\hspace{5em}+\tfrac{9\mathpunct{.}6\mathpunct{.}3\mathpunct{.}0}{1\mathpunct{.}2\mathpunct{.}3\mathpunct{.}4}\Bigr)\beta^9-\text{usw.}
\end{aligned}
\]
\par
Diese Reihe gibt die Ergänzung der Anomalie zu \(180^0\) in Teilen des Radius an, und das Bildungsgesetz der Koeffizienten ist hinreichend klar. Der Koeffizient der Potenz \(\beta^{2m+1}\) lautet nämlich im Allgemeinen
\[
\begin{aligned}
&\pm\frac{1}{2m+1}\times\frac{1}{2^{2m}}\times\text{die Summe der ersten }m+1\text{ Glieder}\\
&\text{der Reihe, die aus der Entwicklung des Binoms }(1-3)^{\frac{2m+1}{3}}\text{ hervorgeht.}
\end{aligned}
\]
Bestimmen wir die Zahlenwerte, so erhalten wir in Teilen des Radius
\[
\begin{aligned}
v={}&\pi-\beta-\tfrac16\beta^3-\tfrac1{80}\beta^5+\tfrac5{672}\beta^7+\tfrac1{288}\beta^9\\
&+\tfrac7{16896}\beta^{11}-\tfrac{113}{479232}\beta^{13}-\tfrac1{7680}\beta^{15}\text{usw.,}
\end{aligned}
\]
und folglich in Bogensekunden
\[
v=180^0-\BareRoot[3]{\frac{B}{t}}-\tfrac16\frac{B}{t}\frac1{206265^2}
-\tfrac1{80}\left(\frac{B}{t}\right)^{\frac53}\frac1{206265^4}+\text{usw.}
\]
\par
Hieraus ist ersichtlich, warum wir gerade die Größe \(\BareRoot[3]{\frac{B}{t}}\) als Argument des dritten Teils der Tafel gewählt haben. So stimmt das Argument näherungsweise mit der Ergänzung der Anomalie zu \(180^0\) überein.
\par
Für den Radiusvektor erhalten wir, wenn wir \(n=-2\) setzen,
\SourceLeaf{362}
\[
\begin{aligned}
r={}&q\Biggl(\left(\frac2\beta\right)^2-1+\left(\frac\beta2\right)^2
+\frac{-2\mathpunct{.}-2\mathpunct{.}+1}{1\mathpunct{.}2\mathpunct{.}3}\left(\frac\beta2\right)^4+\ast\\
&+\frac{-2\mathpunct{.}-4\mathpunct{.}-1\mathpunct{.}+2\mathpunct{.}+5}{1\mathpunct{.}2\mathpunct{.}3\mathpunct{.}4\mathpunct{.}5}\left(\frac\beta2\right)^8\\
&+\frac{-2\mathpunct{.}-5\mathpunct{.}-2\mathpunct{.}+1\mathpunct{.}+4\mathpunct{.}+7}{1\mathpunct{.}2\mathpunct{.}3\mathpunct{.}4\mathpunct{.}5\mathpunct{.}6}\left(\frac\beta2\right)^{10}+\ast+\text{usw.}\Biggr)
\end{aligned}
\]
\[
\begin{aligned}
={}&q\Biggl(\left(\frac2\beta\right)^2-1+\left(\frac\beta2\right)^2
+\frac{1\mathpunct{.}2\mathpunct{.}2}{1\mathpunct{.}2\mathpunct{.}3}\left(\frac\beta2\right)^4+\ast\\
&-\frac{1\mathpunct{.}2\mathpunct{.}2\mathpunct{.}4\mathpunct{.}5}{1\mathpunct{.}2\mathpunct{.}3\mathpunct{.}4\mathpunct{.}5}\left(\frac\beta2\right)^8\\
&-\frac{1\mathpunct{.}2\mathpunct{.}2\mathpunct{.}4\mathpunct{.}5\mathpunct{.}7}{1\mathpunct{.}2\mathpunct{.}3\mathpunct{.}4\mathpunct{.}5\mathpunct{.}6}\left(\frac\beta2\right)^{10}+\ast\\
&+\frac{1\mathpunct{.}2\mathpunct{.}2\mathpunct{.}4\mathpunct{.}5\mathpunct{.}7\mathpunct{.}8\mathpunct{.}11}{1\mathpunct{.}2\mathpunct{.}3\mathpunct{.}4\mathpunct{.}5\mathpunct{.}6\mathpunct{.}7\mathpunct{.}8}\left(\frac\beta2\right)^{14}\\
&+\frac{1\mathpunct{.}2\mathpunct{.}2\mathpunct{.}4\mathpunct{.}5\mathpunct{.}7\mathpunct{.}8\mathpunct{.}10\mathpunct{.}13}{1\mathpunct{.}2\mathpunct{.}3\mathpunct{.}4\mathpunct{.}5\mathpunct{.}6\mathpunct{.}7\mathpunct{.}8\mathpunct{.}9}\left(\frac\beta2\right)^{16}+\ast\\
&-\frac{1\mathpunct{.}2\mathpunct{.}2\mathpunct{.}4\mathpunct{.}5\mathpunct{.}7\mathpunct{.}8\mathpunct{.}10\mathpunct{.}11\mathpunct{.}14\mathpunct{.}17}{1\mathpunct{.}2\mathpunct{.}3\mathpunct{.}4\mathpunct{.}5\mathpunct{.}6\mathpunct{.}7\mathpunct{.}8\mathpunct{.}9\mathpunct{.}10\mathpunct{.}11}\left(\frac\beta2\right)^{20}-\text{usw.}\Biggr)
\end{aligned}
\]
oder
\[
\begin{aligned}
[r]={}&q\Biggl[\Biggl(\left(\frac2\beta\right)^2-1+\left(\frac\beta2\right)^2
+\frac23\left(\frac\beta2\right)^4-\frac23\left(\frac\beta2\right)^8\\
&-\frac79\left(\frac\beta2\right)^{10}+\frac{11}{9}\left(\frac\beta2\right)^{14}+\frac{130}{81}\left(\frac\beta2\right)^{16}
-\frac{238}{81}\left(\frac\beta2\right)^{20}-\ldots\Biggr)\Biggr].
\end{aligned}
\]
\par
Im Übrigen konvergieren beide Reihen, solange \(\beta<\BareRoot[3]{4}\) ist oder, was dasselbe ist, solange die wahre Anomalie größer [als] \(61^0\ 35'\ 45''{,}4\) ist.
\par\medskip
\begin{center}\rule{.18\textwidth}{.35pt}\end{center}

\clearpage
\SourceLeaf{363}\pdfbookmark[2]{Neue Tafel für die parabolische Bewegung, Teil I}{de-tabula-nova-pars-I}
\begingroup
\centering
\fontsize{9}{9}\selectfont
\setlength{\tabcolsep}{3pt}
\GaussNewcommand{\arraystretch}{.9}
\setlength{\parskip}{0pt}
\textbf{[TEIL I DER NEUEN TAFEL FÜR DIE PARABOLISCHE BEWEGUNG.]}
\par\vspace{7pt}
\par
\endgroup
\clearpage

\clearpage
\SourceLeaf{364}\pdfbookmark[2]{Neue Tafel für die parabolische Bewegung, Teil II}{de-tabula-nova-pars-II}
\begingroup
\centering
\fontsize{8.4}{9}\selectfont
\setlength{\tabcolsep}{1.25pt}
\GaussNewcommand{\arraystretch}{.9}
\setlength{\parskip}{0pt}
\textbf{[TEIL II DER NEUEN TAFEL FÜR DIE PARABOLISCHE BEWEGUNG.]}
\par\vspace{7pt}
%
\par
\endgroup
\clearpage

\clearpage
\SourceLeaf{365}\pdfbookmark[2]{Neue Tafel für die parabolische Bewegung, Teil II, 359}{de-tabula-nova-pars-II-359}
\begingroup
\centering
\fontsize{8.4}{9}\selectfont
\setlength{\tabcolsep}{1.25pt}
\GaussNewcommand{\arraystretch}{.9}
\setlength{\parskip}{0pt}
\textbf{[TEIL II DER NEUEN TAFEL FÜR DIE PARABOLISCHE BEWEGUNG.]}
\par\vspace{7pt}
%
\par
\endgroup
\clearpage

\clearpage
\SourceLeaf{366}\pdfbookmark[2]{Neue Tafel für die parabolische Bewegung, Teil II, 360}{de-tabula-nova-pars-II-360}
\begingroup
\centering
\fontsize{8.4}{9}\selectfont
\setlength{\tabcolsep}{1.25pt}
\GaussNewcommand{\arraystretch}{.9}
\setlength{\parskip}{0pt}
\textbf{[TEIL II DER NEUEN TAFEL FÜR DIE PARABOLISCHE BEWEGUNG.]}
\par\vspace{7pt}
%
\par
\endgroup
\clearpage

\clearpage
\SourceLeaf{367}\pdfbookmark[2]{Neue Tafel für die parabolische Bewegung, Teil II, 361}{de-tabula-nova-pars-II-361}
\begingroup
\centering
\fontsize{8.4}{9}\selectfont
\setlength{\tabcolsep}{1pt}
\GaussNewcommand{\arraystretch}{.9}
\setlength{\parskip}{0pt}
\textbf{[TEIL II DER NEUEN TAFEL FÜR DIE PARABOLISCHE BEWEGUNG.]}
\par\vspace{7pt}
%
\par
\endgroup
\clearpage

\clearpage
\SourceLeaf{368}\pdfbookmark[2]{Neue Tafel für die parabolische Bewegung, Teil II, 362}{de-tabula-nova-pars-II-362}
\begingroup
\centering
\fontsize{8.4}{9}\selectfont
\setlength{\tabcolsep}{.2pt}
\GaussNewcommand{\arraystretch}{.9}
\setlength{\parskip}{0pt}
\textbf{[TEIL II DER NEUEN TAFEL FÜR DIE PARABOLISCHE BEWEGUNG.]}
\par\vspace{7pt}
%
\par
\endgroup
\clearpage

\clearpage
\SourceLeaf{369}\pdfbookmark[2]{Neue Tafel für die parabolische Bewegung, Teil II, 363}{de-tabula-nova-pars-II-363}
\begingroup
\centering
\fontsize{8.4}{9}\selectfont
\setlength{\tabcolsep}{.75pt}
\GaussNewcommand{\arraystretch}{.9}
\setlength{\parskip}{0pt}
\textbf{[TEIL II DER NEUEN TAFEL FÜR DIE PARABOLISCHE BEWEGUNG.]}
\par\vspace{7pt}
%
\par
\endgroup
\clearpage

\clearpage
\SourceLeaf{370}\pdfbookmark[2]{Neue Tafel für die parabolische Bewegung, Teil II, 364}{de-tabula-nova-pars-II-364}
\begingroup
\centering
\fontsize{8.4}{9}\selectfont
\setlength{\tabcolsep}{.2pt}
\GaussNewcommand{\arraystretch}{.9}
\setlength{\parskip}{0pt}
\textbf{[TEIL II DER NEUEN TAFEL FÜR DIE PARABOLISCHE BEWEGUNG.]}
\par\vspace{7pt}
%
\par
\endgroup
\clearpage

\clearpage
\SourceLeaf{372}\pdfbookmark[2]{Neue Tafel für die parabolische Bewegung, Teil II, 366}{de-tabula-nova-pars-II-366}
\begingroup
\centering
\fontsize{9}{9}\selectfont
\setlength{\tabcolsep}{.2pt}
\GaussNewcommand{\arraystretch}{.9}
\setlength{\parskip}{0pt}
\textbf{[TEIL II DER NEUEN TAFEL FÜR DIE PARABOLISCHE BEWEGUNG.]}
\par\vspace{7pt}
%
\par
\endgroup
\clearpage

\clearpage
\SourceLeaf{373}\pdfbookmark[2]{Neue Tafel für die parabolische Bewegung, Teil III, 367}{de-tabula-nova-pars-III-367}
\begingroup
\centering
\fontsize{9}{9}\selectfont
\setlength{\tabcolsep}{.75pt}
\GaussNewcommand{\arraystretch}{.9}
\setlength{\parskip}{0pt}
\textbf{[TEIL III DER NEUEN TAFEL FÜR DIE PARABOLISCHE BEWEGUNG.]}
\par\vspace{7pt}
%
\par
\endgroup
\clearpage

\clearpage
\SourceLeaf{374}
\pdfbookmark[2]{3. Gauss an Encke und Olbers}{de-tabula-nova-brief-003}
\begingroup
\makeatletter
\GaussNewcommand{\LetterThreeFirstNote}[1]{\begingroup\GaussNewcommand{\thefootnote}{*)}\long\def\@makefntext##1{\noindent [*)\ ##1}\footnote{#1}\endgroup}
\makeatother
\begin{center}
[3.]\par\medskip
\textsc{Gauss} an [\textsc{Encke}, Göttingen 1815\LetterThreeFirstNote{Vgl. \textsc{Gauss} an \textsc{Olbers}, 29. Mai 1815, S. 350.]}.]\par\medskip
{\bfseries [Zur Berechnung der vorstehenden Tafel für die parabolische Bewegung.]}
\end{center}
\noindent\hspace*{\parindent}Auflösung der Gleichung
\[
\alpha\,\mathrm{tang}\,\tfrac12v+\beta\,\mathrm{tang}\,\tfrac12v^3=A,
\]
wo \(A\) durch seinen Logarithmus gegeben ist und
\[
\begin{aligned}
\alpha&=2\mathpunct{.}206265&&\text{u. genau}\quad\log\alpha=5{,}61545\ 51288\ 4044\\
\beta&=\tfrac23\mathpunct{.}206265&&\phantom{\text{u. genau}\quad}\log\beta=5{,}13833\ 38741\ 2078.
\end{aligned}
\]
Es sei \(V\) derjenige Winkel in runden \(20^{\mathrm{ern}}\) von Sekunden, welcher \(v\) am nächsten kommt; man berechne
\[
\frac{\alpha\,\mathrm{tang}\,\tfrac12V}{\mathord{\text{\raisebox{-.35ex}{\(\scriptstyle:\)}}}A}
+\frac{\beta\,\mathrm{tang}\,\tfrac12V^3}{A}=m,
\]
welches von 1 sehr wenig verschieden sein wird. Sodann hat man
\[
v=V+(1-m)A\cos\tfrac12\left(\frac{v+V}{2}\right)^4;
\]
um diese Formel berechnen zu können, bedient man sich für \(v\) desjenigen Werts, den die \textsc{Barker}sche Tafel gibt\HistoricalNoteDoubleUnbracketed{Wenn es nötig ist, kann man die Rechnung mit dem aus der Formel gefundenen verbesserten Wert wiederholen.}, indem man mit \(\dfrac{75}{2\mathpunct{.}206265}\cdot A\) eingeht (oder mit dem Logarithmus dieser Größe). Hier ist
\[
\log\frac{75}{2\mathpunct{.}206265}=6{,}259\ 6061\,[-10].
\]
\par\medskip
\noindent\hspace*{2\parindent}Beispiel: \(\log A=6{,}166.\)
\par
\noindent\hspace*{\parindent}Hier gibt die \textsc{Barker}sche Tafel
\[
v=120^0\ 37'\ 18''{,}67,
\]
wir setzen also
\[
\begin{aligned}
V&=120\ \ 37\ \ 20\\
\tfrac14(V+v)&=\phantom1 60\ \ 18\ \ 39{,}6675
\end{aligned}
\]
\SourceLeaf{375}
\[
\begin{array}{l@{\;}l@{\;}l}
\mathrm{tang}\,\tfrac12V & .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & 0{,}24402\ 38664\\[3pt]
\dfrac{\alpha}{A} & .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & 9{,}44945\ 51288\\[3pt]\hline
&&9{,}69347\ 89952
\end{array}
\]
\[
\begin{array}{l@{\;}l@{\;}l}
\mathrm{tang}\,\tfrac12V^3 & .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & 0{,}73207\ 15992\\[3pt]
\dfrac{\beta}{A} & .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & 8{,}97233\ 38741\\[3pt]\hline
&&9{,}70440\ 54733
\end{array}
\]
\[
\begin{array}{r@{\;}l}
\text{Zahl}&0{,}49371\ 80388\ 54\\
.\,.\,.\,.\,.\,.\,.\,.\,.&0{,}50629\ 71390\ 22\\\hline
m=&1{,}00001\ 51778\ 76
\end{array}
\]
\[
\begin{array}{l@{\;}l@{\;}l@{\quad}l}
1-m & .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. &5{,}181\ 2109_n&\\[3pt]
\multicolumn{2}{r}{4\log\cos\dfrac{v+V}{4}=}&8{,}779\ 4436&\\[3pt]
A & .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.&6{,}166\ 0000&\\\cline{1-3}
&&0{,}126\ 6545_n&\text{Zahl }-1''{,}33861.
\end{array}
\]
Also
\[
v=120^0\ 37'\ 18''{,}66139.
\]
Die Wiederholung mit \(\dfrac{v+V}{4}=60^0\ 18'\ 34''{,}665\) gibt kein verändertes Resultat.
\par
\noindent\hspace*{\parindent}Um zu einem Logarithmus \(l\) die Zahl \(m\) zu finden, dient folgendes Verfahren. Es sei \(L\) der nächste Logarithmus der Tafeln und \(M\) die dazugehörige Zahl. Sodann hat man
\[
m=M+\frac{(l-L)\BareRoot{(mM)}}{k}\mathpunct{\text{\raisebox{.45ex}{,}}}
\]
wo \(k\) der Modul der \textsc{Briggs}schen Logarithmen und \(\log\dfrac1k=0{,}362\ 2157.\)
\par\nobreak
\noindent\hspace*{2\parindent}Beispiel:
\[
\begin{array}{r@{\;}l@{\;}l}
l&.\,.\,.\,.\,.&9{,}69347\ 90052\\
L&.\,.\,.\,.&9{,}69348\ 07203\\
&&0{,}.\,.\,.\,.\,.\,17151
\end{array}
\qquad M=0{,}49372
\]
\[
\begin{array}{l@{\;}l@{\;}l}
l-L&.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.&4{,}234\ 2894_n\\[3pt]
\multicolumn{2}{r}{\tfrac12\log(mM)=}&9{,}693\ 4799\\[3pt]
\dfrac1k&.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.&0{,}362\ 2157\\[3pt]\hline
&&4{,}289\ 9850_n
\end{array}
\]
\[
\begin{array}{r@{\;}l}
\text{Zahl}&-0{,}.\,.\,.\,.\,.\,19497\ 8\\\hline
m=&0{,}49371\ 80502\ 2.
\end{array}
\]
\par
\noindent\hspace*{\parindent}Sie könnten nun den Anfang machen (um dies Beispiel mit benutzen zu \SourceLeaf{376}können) von \(\log A=6{,}166\), welches ungefähr in die Mitte der Tafel fällt, vorwärts zu gehen, indem Sie
\[
\begin{aligned}
\log A&=6{,}230\\
\log A&=6{,}294\\
\log A&=6{,}358\quad\text{usw.}
\end{aligned}
\]
setzen, während ich, sowie ich Zeit habe, rückwärts gehe, wozu Sie sich \textsc{Vega}s Thesaurus Logarithmorum von der Bibliothek nehmen können, da ich mein Exemplar hierbei selbst anwende. Die Gründe der Vorschriften werden Sie leicht selbst entwickeln können. Dies Blatt, wovon ich keine Abschrift behalten habe, erbitte ich mir bald zurück.\hfill G.
\par\medskip
\begin{center}\rule{.22\textwidth}{.4pt}\end{center}
\Needspace{8\baselineskip}
\pdfbookmark[3]{Gauss an Olbers, 16. Februar 1816}{de-tabula-nova-brief-003-olbers}
\begin{center}\textsc{Gauss} an \textsc{Olbers}, Göttingen, 16. Februar 1816.\end{center}
\noindent\hspace*{\parindent}.\ .\ .\ .\ .\quad Ich sehe aus Ihrem Brief nicht bestimmt, ob \textsc{Burckhardt}s neue Tafel in der C[onn.] d[es] t[ems] abgedruckt oder bloß angezeigt ist. Im ersteren Fall bitte ich mir ein paar aufeinanderfolgende Glieder mitzuteilen. Ich selbst habe eine ganz ähnliche Tafel in müßigen Stunden angefangen und bereits zum größeren Teil vollendet. Wahrscheinlich ist aber doch noch einiger Unterschied in der Einrichtung. Ich habe die Tafel durchgehend auf 100000 Teile der Sekunde berechnet, um die Hundertteile (bis auf wenige Ausnahmen) immer gewiss zu geben; meine Argumente wachsen immer um 0,001, aber sie sind von den Logarithmen der Tage in \textsc{Lacaille}s Tafel um eine Konstante verschieden, die so gewählt ist, dass die absolute Zahl der Logarithmen für unendlich kleine Anomalien diesen selbst in Sekunden gleich ist. Für die ersten \(11^0\) gebe ich die Zahlen selbst, wo dann das Interpolieren sehr leicht à vue geschehen kann, da die Differenz immer sehr wenig von 100 abweicht. Hier einige Proben\HistoricalNoteEight{\textsc{Gauss} gibt drei Proben, von denen hier nur die erste abgedruckt ist.]}:
\[
\GaussNewcommand{\arraystretch}{.65}
\begin{array}{r@{\qquad}r@{\qquad}l}
\text{Argum.}&&\\[4pt]
8000&2^0\ 13'\ 18''{,}00&\\
&&99''{,}92\\
8100&14\ \ 57{,}92&\\
&&99{,}92\\
8200&16\ \ 37{,}84&\\
&&99{,}92\\
8300&18\ \ 17{,}76&\\
&&99{,}92.\\
8400&19\ \ 57{,}68&
\end{array}
\]
\par
\SourceLeaf{377}
\noindent\hspace*{\parindent}.\ .\ .\ .\ .\quad Die Tafel wird etwa bis \(167^0\) oder \(169^0\) fortgehen, und für den Schluss bis \(180^0\) wird wieder eine andere Einrichtung stattfinden, wobei man dieselbe Bequemlichkeit hat wie im Anfang, sodass die Tafel eine absolute Vollständigkeit hat und auch sonst für kubische Gleichungen mit Vorteil gebraucht werden kann. Bis jetzt ist die Tafel erst für die Hälfte der Argumente berechnet; durch eine bequeme Interpolationsmethode, die fast nichts als das Schreiben erfordert, wird das Übrige ausgefüllt werden, sodass sie zusammen etwas über 4000 Glieder enthalten wird. Die Differenz \(348''{,}58\) ist das Maximum. Ich habe diese Tafel schon im vorigen Jahr bei Ihrem Kometen mit Vorteil angewandt.\quad .\ .\ .\ .\ .
\par\medskip
\begin{center}\rule{.22\textwidth}{.4pt}\end{center}
\endgroup

\clearpage
\hypertarget{de-native-377-letter4}{}\label{de-native-377-letter4}
\pdfbookmark[2]{4. Gauss an den Herausgeber, 1. April 1843}{de-tabula-nova-brief-004}
\begin{center}
[4.]\par\medskip
\rule{\linewidth}{.4pt}\par
{\small Astronomische Nachrichten. Band XX. Nr. 474. Seite 299. 1843 April 13.}\par
\rule{\linewidth}{.4pt}\par\medskip
Schreiben des Herrn Hofrats \textsc{Gauss} an den Herausgeber.\par
Göttingen 1843 April 1.
\end{center}
\noindent\hspace*{\parindent}Um aus Elementen für eine gegebene Zeit einen Ort zu berechnen, brauche ich zur Berechnung der Anomalie gern die \textsc{Burckhardt}sche Tafel, die aber nur bis \(163^0\ 45'\) geht, und daher für den gegenwärtigen Stand des Kometen nach Herrn \textsc{Galle}s Elementen unzureichend wird. \textsc{Barker}s Tafel reicht zwar überall aus, wird aber bei großen Anomalien wegen des beschwerlichen Interpolierens sehr unbequem. In solchen Fällen pflege ich ein besonderes Verfahren anzuwenden, dessen Mitteilung Ihnen vielleicht angenehm sein wird. Ist \(M\) die Zahl, mit der (oder für größere Werte, mit deren Logarithmus) man in die \textsc{Barker}sche Tafel eingehen müsste, also \(M=\dfrac{\text{Zwischenzeit}}{nq^{\frac32}}\), wo \(\log n=0{,}039\ 8723\), so setze ich \(\log\dfrac{MM}{16875}=3P\), und suche in meiner kleinen Logarithmentafel, \(A\) und \(B\) in der dortigen Bedeutung genommen, der Gleichung \(3A+2B=3P\) Genüge zu leisten, was immer, wenn \(P\) groß ist, sehr schnell bewirkt wird. Ist dann \(a\) die zum Logarithmus \(A\) gehörige Zahl, so wird, die Anomalie \(=v\) gesetzt,
\[
\mathrm{tang}\,\tfrac12v=\BareRoot{(3a)}\qquad\text{oder}\qquad\log\mathrm{tang}\,\tfrac12v=\tfrac12(A+\log3).
\]
\SourceLeaf{378}
Auch der Logarithmus des Radiusvektors wird dann äußerst bequem berechnet, indem man mit \(A+\log3\) wieder in die erste Kolumne eingeht, oder \(A+\log3=A^*\) und die dazugehörige Größe in der zweiten Kolumne \(=B^*\) [setzt], wodurch sogleich der Logarithmus des Radiusvektors \(=A^*+B^*+\log q\) wird.
\par
\noindent\hspace*{\parindent}Die indirekte Auflösung jener Gleichung geschieht, wenigstens für die ersten Versuche, etwas bequemer und fast à vue in der Form \(C=P+\tfrac13B\); man kann zuerst \(P\) in der dritten Kolumne aufsuchen, oder \(P=C'\) und die dazugehörige Größe in der zweiten Kolumne \(=B'\) setzen, dann \(P+\tfrac13B'=C''\) und dazu aus der Tafel die Größe der zweiten Kolumne \(=B''\), dann (wo nötig) \(P+\tfrac13B''=C'''\) und dazugehörig \(B'''\) nehmen usw., welche Rechnung sehr schnell zum Stillstand kommt. Will man sich mit der Genauigkeit, welche fünfziffrige Logarithmen geben, nicht begnügen, so kann man die \textsc{Matthiessen}sche Tafel (welche ich sonst wegen der unzeitigen Ökonomie, womit sie ganz unnötigerweise gedruckt ist, nicht gern gebrauche) hier mit Vorteil zu Hilfe nehmen, was ich aber lieber erst dann tue, wenn ich durch die kleinere Tafel die beiden Stellen, zwischen welchen der Definitivwert von \(A\) fällt, schon bestimmt habe, und dann wende ich lieber die Gleichung in ihrer ursprünglichen Form \(3A+2B=3P\) an.
\par
\noindent\hspace*{\parindent}Soll z. B. die Anomalie für Februar \(48{,}33333\), oder für die Zeit nach der Sonnennähe \(20^{\mathrm T}{,}87663\) bestimmt werden, so ist nach \textsc{Galles} Elementen
\[
\begin{array}{l@{\;}l@{\;}l}
q^{\frac32}&.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.&7{,}080\ 9490\\[3pt]
n\BareRoot{16875}&.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.&2{,}153\ 4942\\[3pt]\hline
\multicolumn{2}{r}{\text{Konst. Logarithmus}=}&9{,}234\ 4432
\end{array}
\]
\[
\begin{array}{r@{\;}l@{\;}l}
20{,}87663&.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.&1{,}319\ 6604\\[3pt]
&&9{,}234\ 4432\\[3pt]\cline{3-3}
&&2{,}085\ 2172\\[3pt]
\multicolumn{2}{r}{\text{Also }3P=}&4{,}170\ 4344\\[3pt]
\multicolumn{2}{r}{P=}&1{,}390\ 1448.
\end{array}
\]
\par
\noindent\hspace*{\parindent}Mit den kleinen Tafeln findet sich daraus
\[
\begin{aligned}
B'&=0{,}01806&\qquad C''&=1{,}39616\\[3pt]
B''&=0{,}01781&C'''&=1{,}39608,
\end{aligned}
\]
womit die Rechnung schon steht, und \(A=1{,}37827\) wird, \textsc{Matthiessen}s Tafel gibt genauer \(A=1{,}378\ 2739.\) Die weitere Rechnung wird dann
\SourceLeaf{379}
\[
\begin{array}{r@{\;}l@{\;}l@{\quad}l}
\multicolumn{2}{r}{A=}&1{,}378\ 2739&\\[3pt]
3&.\,.\,.\,.\,.\,.\,.&0{,}477\ 1213&\\[3pt]\cline{1-3}
&&1{,}855\ 3952&\\[3pt]
&&0{,}927\ 6976&=\log\mathrm{tang}\ 83^0\ 15'\ 49''{,}53\\[3pt]
\multicolumn{3}{r}{\text{und die wahre Anomalie}=}&166\ \ 31\ \ 39{,}06.
\end{array}
\]
\par
\noindent\hspace*{\parindent}Ferner gehört zu
\[
\begin{array}{r@{\;}l@{\;}l}
\multicolumn{2}{r}{A^*=}&1{,}855\ 3952\\[3pt]
\multicolumn{2}{r}{B^*=}&0{,}006\ 0170\\[3pt]
q&.\,.\,.\,.&8{,}053\ 9660\\[3pt]\hline
\multicolumn{2}{r}{\text{Logarithmus des Radiusvektors}=}&9{,}915\ 3782.
\end{array}
\]
\par
\noindent\hspace*{\parindent}Man sieht übrigens, dass diese Methode nichts weiter ist, als eine indirekte Auflösung der bekannten kubischen Gleichung\raisebox{-.35ex}{.} zwischen der Tangente der halben Anomalie und der Sektorfläche, und zugleich, dass meine, oder für schärfere Rechnung die \textsc{Matthiessen}sche Logarithmentafel auf ganz ähnliche Weise zu einer sehr bequemen Auffindung aller reellen Wurzeln \textls[80]{jeder algebraischen Gleichung, die nicht mehr als drei effektive Glieder hat}, benutzt werden kann, wie ich in Beziehung auf die quadratische Gleichung unlängst bei der letzten Ausgabe der \textsc{Vega}schen Logarithmentafel schon gezeigt habe.
\par\medskip
\begin{center}\rule{.2\linewidth}{.4pt}\end{center}

\par\bigskip
\hypertarget{de-native-379-parabolic-remarks}{}\label{de-native-379-parabolic-remarks}
\pdfbookmark[2]{Bemerkungen zur parabolischen Bewegung}{de-parabolic-bemerkungen}
\begin{center}\textsc{Bemerkungen.}\end{center}
\begingroup\small
\noindent\hspace*{\parindent}In der »Zeitschrift für Astronomie, herausgegeben von \textsc{Lindenau} und \textsc{Bohnenberger}«, Erster Band, steht in der von \textsc{Lindenau} im November 1815 entworfenen Einleitung, S. 46, die Bemerkung: »\textsc{Gauss} hat neuerlich beinahe die ganze Cometentheorie umgearbeitet, neue Tafeln entworfen, und wir haben ein eigenthümliches Werk darüber von ihm zu erwarten, was wohl nichts zu wünschen übrig lassen wird.« Die Schlussworte bilden eine von \textsc{Gauss} häufig gebrauchte Redewendung, dürften also einem Brief von \textsc{Gauss} an \textsc{Lindenau} entnommen sein. Hiermit in Übereinstimmung steht der Brief an \textsc{Olbers} vom 13. Jan. 1815, S. 335, wo sich dieselbe Redewendung findet. In einem Brief an \textsc{Schumacher} vom 21. Nov. 1825 sagt \textsc{Gauss}: »Der Wunsch, den ich immer bei meinen Arbeiten gehabt habe, ihnen eine solche Vollendung zu geben, ut nihil amplius desiderari possit, erschwert sie mir freilich ausserordentlich.« Man sehe auch \textsc{Schumacher}s Antwort darauf vom 2. Dez. 1825. Dass \textsc{Gauss} sich namentlich im Dezember 1814 und im Januar 1815 mit der Bahnbestimmung der Kometen beschäftigt hat, geht auch aus dem Briefwechsel mit \textsc{Olbers} (S. 332 u. 350) hervor, während die in Band VI, Seite 25 ff. abgedruckte Abhandlung über diesen Gegenstand bereits im September 1813 der Göttinger Societät vorgelegt worden ist.
\par
\SourceLeaf{380}
\noindent\hspace*{\parindent}Auf Seite 325—370 sind alle Notizen zusammengestellt, welche sich im Nachlass darüber vorgefunden haben. Die Notizen [1] und [2] stehen in Handbüchern, [3] auf der Einbandseite eines Exemplars von »\textsc{Lambert}, insigniores orbitae cometarum proprietates, Augustae Vindelicorum 1761«; [4] ist aus Eintragungen im vorgenannten Buch und einem Handbuch zusammengestellt. Die Fußnote auf S. 336 stammt aus dem Umschlag eines Exemplars der deutschen Übersetzung der oben erwähnten Band VI, S. 25 ff. abgedruckten Abhandlung, welches auch viele andere hierhergehörige Notizen enthält (z. B. eine andere Ableitung der Formel \(\dfrac{\text{Sektor}}{\text{Dreieck}}=\dfrac{2+\cos\varphi}{3\cos\varphi}\mathpunct{\text{\raisebox{.45ex}{,}}}\) als die S. 329—330 gegebene), deren Inhalt sich aber durch die abgedruckten Notizen und Briefstellen erledigt. Außer der S. 331 abgedruckten Tafel finden sich Andeutungen über weitere Hilfstafeln, die \textsc{Gauss} zur Lösung der auftretenden Gleichungen zu entwerfen beabsichtigte.
\par
\noindent\hspace*{\parindent}Merkwürdigerweise ist von den in den vorgenannten Notizen benutzten Kunstgriffen in der Notiz [7], welche im Januar 1815 entstanden zu sein scheint und vermutlich das im Brief an \textsc{Olbers} vom 13. Januar 1815 (S. 337) erwähnte »Musterbeispiel« enthält, nur weniges wiederzufinden. Diese Notiz steht in einem Handbuch, die Bezeichnungen sind wohl verständlich, wenn sie auch zum Teil von denen der Abhandlung vom September 1813 abweichen. Übrigens ist in dieser Notiz ein Rechenfehler untergelaufen: \textsc{Gauss} hatte (vgl. Seite 341) den Wert von \(Q\) zu \(272^0\ 40'\ 21''\) gefunden statt \(294^0\ 31'\ 57''\) und hat auch diesen Fehler selbst später bemerkt. Er hatte beabsichtigt, dass Beispiel mit dem Wert \(P=Q\) weiterzurechnen, weil diese Wahl von \(P\) die größte Schärfe (vgl. Seite 341) bietet. Infolge des Rechenfehlers ist aber die weitere Rechnung mit \(P=272^0\ 40'\ 21''\) (S. 342) ausgeführt, und in dieser Form bei der Herausgabe beibehalten, weil ja doch die Wahl von \(P\) beliebig und die Abweichung von dem richtigen Wert von \(Q\) nicht sehr erheblich ist.
\par
\noindent\hspace*{\parindent}Zu der Seite 351—367 abgedruckten Tafel zur parabolischen Bewegung vergleiche man die Fußnote in der Theoria motus S. 56 dieses Bandes. Gauss hat diese Tafel, wie er selbst (S. 353) sagt, auf 5 Dezimalen der Bogensekunde berechnet und beabsichtigte, sie in Intervalle von \(\frac1{1000}\) für das Argument \(\log(At)\) und auf 2 Dezimalen der Bogensekunde abzudrucken; aus diesem Grunde ist bei der Herausgabe die 3. Dezimale beibehalten worden, sodass sich die Interpolation (vgl. S. 371) mit der von \textsc{Gauss} gewünschten Schärfe für das von ihm beabsichtigte Intervall ausführen lässt.
\par
\noindent\hspace*{\parindent}Die Tafel steht so, wie sie abgedruckt ist, in einem Handbuch, zum Teil auch auf einem Konvolut loser Blätter; an ersterer Stelle trägt sie die Unterschrift »Vollendet Febr. 25. 1816«, an letzterer: »Vollendet 1816 Febr. 21.«
\par
\noindent\hspace*{\parindent}Das hinter der Tafel abgedruckte Schreiben, das sich im Nachlass vorfand, war offenbar an \textsc{Encke} gerichtet, der hier rechnen half; es verdient besonders deswegen Interesse, weil es die ganze Technik zeigt, mit der \textsc{Gauss} seine Tafeln zu berechnen pflegte.
\par
\noindent\hspace*{\parindent}Auffallend ist übrigens, dass der S. 371 abgedruckte im Jahre 1843 veröffentlichte Artikel gar keine Andeutung mehr von \textsc{Gauss} eigener Tafel enthält.
\par\smallskip
\hfill\textsc{Brendel}.
\par\endgroup\bigskip
\begin{center}\rule{.27\linewidth}{.4pt}\end{center}

\clearpage
\thispagestyle{empty}
\SourceLeaf{381}\pdfbookmark[0]{Störungen der Ceres}{de-ceres}\hypertarget{de-ceres}{}\zlabel{de-ceres}
\vspace*{1.6in}
\begin{center}{\Large STÖRUNGEN DER CERES.\par}\end{center}
\clearpage
\fancyhead[L]{\small STÖRUNGEN DER CERES}
\SourceLeaf{383}\pdfbookmark[1]{Briefwechsel und Nachlass}{de-ceres-briefwechsel}
\begin{center}
{\large BRIEFWECHSEL UND NACHLASS.\par}
\bigskip
[I. ERSTE METHODE.]\par
[OKTOBER—DEZEMBER 1802.]\par
\bigskip
\pdfbookmark[2]{1. Briefe, 12. und 26. Oktober 1802; 28. Dezember 1815}{de-ceres-001}[1.]\par
\medskip
\textsc{Gauss} an \textsc{Olbers}, Braunschweig, 12. Oktober 1802.
\end{center}
\noindent\hspace*{\parindent}.\quad.\quad.\quad.\quad.\quad Ich habe angefangen, mich mit der Verbesserung der {\GaussGlyph{26B3}{GaussCeres.pdf}}-Bahn zu beschäftigen. Ich habe erstlich nach den VII. Elementen die Störungen berechnet, aber bloß erst die erste Potenz der Exzentrizität in Betracht gezogen, weil der Bogen noch zu klein ist, um die beträchtliche Arbeit der Berechnung der höheren Potenzen zu vergüten. Ich habe einige beträchtliche Unterschiede mit \textsc{Oriani}. Mit diesen Störungen habe ich bereits eine neue Bahn, und nach dieser neuen Bahn wiederum die Störungen aufs Neue bestimmt. Ich habe in allem 54 Gleichungen. Mit diesen Störungen, die von den ersten nicht \textls[180]{sehr} verschieden sind, berechne ich morgen oder übermorgen eine neue Bahn, das Resultat schicke ich Ihnen dann zusammen. Die gefundenen Störungen sind in der Länge:
\begin{center}
\begingroup\footnotesize\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.25}
\begin{tabular}{l|c|c|c|c|c}
 & 1801 1. Jan. & 11. Febr. & 7. Dez. & 1802 17. März & 24. Mai\\
\hline
nach d. 1. Form. & \(-428''{,}72\) & \(-358''{,}23\) & \(+646''{,}91\) & \(+954''{,}39\) & \(+1083''{,}37\)\\
»\quad »\quad 2.\quad » & \(-415{,}82\) & \(-346{,}12\) & \(+641{,}41\) & \(+945{,}31\) & \(+1069{,}42\)\\
\end{tabular}\endgroup
\end{center}
\par
\noindent\hspace*{\parindent}In der Breite ist der Unterschied ganz unbedeutend, beim Radiusvektor bin ich noch nicht fertig. — In der Zeit, dass ich nach den Störungsformeln den numerischen Wert berechne, könnte ich mehr wie eine Bahnbestimmung \SourceLeaf{384}machen. Übrigens hoffe ich, alle bisher vorhandenen Beobachtungen durchgehend fast haarscharf darstellen zu können, und darf so auf künftiges Jahr noch eine sehr gute Übereinstimmung erwarten. — Bei der Ceres wird man nun für die Störungen wohl noch eine brauchbare Konvergenz erhalten, und ich habe schon einige Ideen zu einer bequemen Abkürzung und Zusammenziehung der Tafeln entworfen, aber bei der {\GaussGlyph{26B4}{GaussPallas.pdf}} wird sicher die Theorie noch einer Art von Revolution bedürfen.\quad.\quad.\quad.\quad.\quad.
\par\bigskip
\begin{center}\textsc{Gauss} an \textsc{Olbers}, Braunschweig, 26. Oktober 1802.\end{center}
\noindent\hspace*{\parindent}.\quad.\quad.\quad.\quad.\quad Die in meinem letzten Briefe erwähnten Rechnungen über die {\GaussGlyph{26B3}{GaussCeres.pdf}} habe ich beendigt.\quad.\quad.\quad.\quad.\quad.
\par\medskip
\begin{center}\rule{.27\linewidth}{.4pt}\end{center}
\par\bigskip
\begin{center}\textsc{Gauss} an \textsc{Gerling}, Göttingen, 28. Dezember 1815.\end{center}
\noindent\hspace*{\parindent}.\quad.\quad.\quad.\quad.\quad Die Anordnung des Kalküls der Störungen nach dem gewöhnlichen Verfahren hatte ich 1802, als ich es auf die Ceres anwandte, mir selbst entwickelt; allein meine Papiere sind freilich nicht so, dass ein anderer als ich sie gebrauchen könnte. Indessen müssen die Vorschriften von \textsc{Laplace} in der Mec. Cel. Vol. I oder auch von \textsc{Schubert} B. 3 im Wesentlichen damit übereinstimmen.\quad.\quad.\quad.\quad.\quad.
\par\medskip
\begin{center}\rule{.27\linewidth}{.4pt}\end{center}

\par\bigskip
\hypertarget{de-native-384-ceres2}{}
\begin{center}
\pdfbookmark[2]{2. Die Störungen der Planeten}{de-ceres-002}[2.]\par
\medskip
\textls[120]{Die Störungen der Planeten.}
\end{center}
\[
\begin{gathered}
\left.\begin{array}{c}x,y,z\\x',y',z'\end{array}\right\}
\text{ Koordinaten des }
\left\{\begin{array}{l}\text{gestörten}\\\text{störenden}\end{array}\right\},\\[4pt]
\mu=\frac{\text{Masse des st. Pl.}}{\text{Masse der Sonne}}
\end{gathered}
\]
\[
\begin{gathered}
r=\BareRoot{(xx+yy+zz)},\qquad
r'r'=\BareRoot{(x'x'+y'y'+z'z')},\\
\mathfrak{R}=\text{Abst[and] d. beiden Planeten [voneinander]}
\end{gathered}
\]
\noindent\(m,A\) mittlere [Länge] und [mittlerer] Abstand eines beliebigen Plan[eten von der Sonne]
\[
\begin{aligned}
R&=\frac{xx'+yy'+zz'}{r'^{3}}-\frac{1}{\mathfrak{R}}\\
 &=\frac{r}{r'r'}\cos(\text{Winkelabst. d. Pl.})-\frac{1}{\mathfrak{R}}\mathpunct{\cdot}
\end{aligned}
\]
\SourceLeaf{385}
\par\medskip
\noindent\hspace*{\parindent}\textls[120]{Fundamentalgleichungen:}
\[
\begin{aligned}
0&=\frac{\mathrm{d}\mathrm{d}x}{\mathrm{d}m^{2}}+\frac{xA^{3}}{r^{3}}+\mu A^{3}\left(\frac{\mathrm{d}R}{\mathrm{d}x}\right)\\[4pt]
0&=\frac{\mathrm{d}\mathrm{d}y}{\mathrm{d}m^{2}}+\frac{yA^{3}}{r^{3}}+\mu A^{3}\left(\frac{\mathrm{d}R}{\mathrm{d}y}\right)\\[4pt]
0&=\frac{\mathrm{d}\mathrm{d}z}{\mathrm{d}m^{2}}+\frac{zA^{3}}{r^{3}}+\mu A^{3}\left(\frac{\mathrm{d}R}{\mathrm{d}z}\right)
\end{aligned}
\]
\[
\begin{aligned}
[1]\quad 0&=\frac{\mathrm{d}r^{2}+rr\mathrm{d}v^{2}}{\mathrm{d}m^{2}}-\frac{2A^{3}}{r}+\frac{A^{3}}{a}+2\mu A^{3}\int\partial R\\[6pt]
[2]\quad 0&=\frac{\mathrm{d}r^{2}+r\mathrm{d}\mathrm{d}r}{\mathrm{d}m^{2}}-\frac{\mathrm{d}r^{2}+rr\mathrm{d}v^{2}}{\mathrm{d}m^{2}}\\
&\qquad+\frac{A^{3}}{r}+\mu A^{3}r\left(\frac{\mathrm{d}R}{\mathrm{d}r}\right)\\[6pt]
[3]\quad 0&=\frac{r\mathrm{d}\mathrm{d}r+\mathrm{d}r^{2}}{\mathrm{d}m^{2}}-\frac{A^{3}}{r}+\frac{A^{3}}{a}\\
&\qquad+2\mu A^{3}\int\partial R+\mu A^{3}r\left(\frac{\mathrm{d}R}{\mathrm{d}r}\right)\mathpunct{\cdot}
\end{aligned}
\]
\par
\noindent\hspace*{\parindent}Wir setzen
\[
2\mu A^{3}\int\partial R+\mu A^{3}r\left(\frac{\mathrm{d}R}{\mathrm{d}r}\right)=Q;
\]
[der Ausdruck \(\partial R\) ist so zu verstehen, dass bei der Differentiation nur die Koordinaten des gestörten Planeten zu variieren sind.
\par
\noindent\hspace*{\parindent}Sind \(\delta r\) die Störungen von \(r\), so wird aus der Gleichung 3 mit Vernachlässigung der 2. Potenzen der störenden Masse]
\[
[4]\qquad 0=\frac{\mathrm{d}\mathrm{d}(r\delta r)}{\mathrm{d}m^{2}}+\frac{A^{3}}{r^{3}}r\delta r+Q.
\]
\par
\noindent\hspace*{\parindent}[Zur Einführung der wahren Länge \(v\) als unabhängige Veränderliche schreibt sich] die vollständige Gleichung also, \(\delta r=\rho\) gesetzt,
\[
\begin{aligned}
[5]\quad 0&=\frac{r\mathrm{d}\mathrm{d}\rho+2\mathrm{d}r\mathrm{d}\rho+\rho\mathrm{d}\mathrm{d}r}{\mathrm{d}m^{2}}\\
&\qquad-(r\mathrm{d}\rho+\rho\mathrm{d}r)\frac{\mathrm{d}\mathrm{d}m}{\mathrm{d}m^{3}}+\frac{A^{3}}{r^{3}}r\rho+Q.
\end{aligned}
\]
\par
\noindent\hspace*{\parindent}Nun ist, die Exzentriz[ität] des gest. Pl.\(=e\) und \(\BareRoot{(1-ee)}=\gamma\) gesetzt, [mit demselben Genauigkeitsgrad]
\[
rr\mathrm{d}v=\gamma A^{\frac32}a^{\frac12}\mathrm{d}m
\]
und, \(\mathrm{d}v\) als konstant betrachtet,
\[
2r\mathrm{d}r\mathrm{d}v=\gamma A^{\frac32}a^{\frac12}\mathrm{d}\mathrm{d}m
\]
[also wird Gleichung 5]
\[
[6]\qquad 0=\frac{r\mathrm{d}\mathrm{d}\rho+\rho\mathrm{d}\mathrm{d}r-\frac{2\rho}{r}\mathrm{d}r^{2}}{\mathrm{d}m^{2}}+\frac{A^{3}}{r^{3}}r\rho+Q.
\]
\par
\noindent\hspace*{\parindent}Endlich ist [wieder mit dem gleichen Genauigkeitsgrad]
\SourceLeaf{386}
\[
\begin{gathered}
\frac{\mathrm{d}\mathrm{d}\dfrac1r}{\mathrm{d}v^{2}}+\frac1r=\frac1{a\gamma\gamma}\qquad\text{oder}\\[4pt]
\frac{\mathrm{d}v^{2}}{r}-\frac{\mathrm{d}\mathrm{d}r}{rr}+\frac{2\mathrm{d}r^{2}}{r^{3}}=\frac{\mathrm{d}v^{2}}{a\gamma\gamma}\mathpunct{\cdot}
\end{gathered}
\]
\par
\noindent\hspace*{\parindent}Also
\[
[7]\qquad 0=\frac{r\mathrm{d}\mathrm{d}\rho+r\rho\mathrm{d}v^{2}-\frac{rr\rho}{a\gamma\gamma}\mathrm{d}v^{2}}{\mathrm{d}m^{2}}+\frac{A^{3}}{r^{3}}r\rho+Q
\]
oder [da das dritte und vierte Glied rechterhand sich fortheben]
\[
0=\frac{\mathrm{d}\mathrm{d}\rho}{\mathrm{d}v^{2}}+\rho+\frac{\mathrm{d}m^{2}}{\mathrm{d}v^{2}}\frac{Q}{r}
\]
oder
\[
[8]\qquad 0=\frac{\mathrm{d}\mathrm{d}\rho}{\mathrm{d}v^{2}}+\rho+\frac{r^{3}Q}{A^{3}a\gamma\gamma}\mathpunct{\cdot}
\]
\par
\noindent\hspace*{\parindent}Hieraus ergibt sich sogleich
\[
\rho=\cos v\int\frac{r^{3}Q}{A^{3}a\gamma\gamma}\sin v\,\mathrm{d}v-\sin v\int\frac{r^{3}Q}{A^{3}a\gamma\gamma}\cos v\,\mathrm{d}v
\]
oder [da \(rr\mathrm{d}v=\gamma aa\mathrm{d}(nt)\)]
\[
*\quad\rho=\left\{\begin{aligned}&\cos v\int rQ\sin v\,\mathrm{d}(nt)\\[-2pt]&-\sin v\int rQ\cos v\,\mathrm{d}(nt)\end{aligned}\right\}\frac{a}{A^{3}\BareRoot{(1-ee)}}\mathpunct{\cdot}
\]
\par\medskip
\begin{center}\rule{.27\linewidth}{.4pt}\end{center}
\par
\noindent\hspace*{\parindent}[Ferner folgt aus den Gleichungen 1 und 3]
\[
\begin{aligned}
0&=\frac{\frac32\mathrm{d}r^{2}-\frac12rr\mathrm{d}v^{2}+2r\mathrm{d}\mathrm{d}r}{\mathrm{d}m^{2}}-\frac{A^{3}}{r}+\frac32\frac{A^{3}}{a}\\
&\qquad+3\mu A^{3}\int\partial R+2\mu A^{3}r\left(\frac{\mathrm{d}R}{\mathrm{d}r}\right)
\end{aligned}
\]
[also nach Einführung von \(\rho\) und \(\delta v\), Forthebung der ungestörten Werte, und Vernachlässigung der 2. Potenzen der Störungen]
\[
\begin{aligned}
0&=\frac{3\mathrm{d}r\mathrm{d}\rho-rr\mathrm{d}v\mathrm{d}(\delta v)-r\rho\mathrm{d}v^{2}+2\rho\mathrm{d}\mathrm{d}r+2r\mathrm{d}\mathrm{d}\rho}{\mathrm{d}m^{2}}\\
&\qquad+\frac{A^{3}\rho}{rr}+3\mu A^{3}\int\partial R+2\mu A^{3}r\left(\frac{\mathrm{d}R}{\mathrm{d}r}\right)\\[6pt]
[9]\quad&=\frac{\mathrm{d}(\rho\mathrm{d}r+2r\mathrm{d}\rho)-rr\mathrm{d}v\mathrm{d}(\delta v)-r\rho\mathrm{d}v^{2}+\rho\mathrm{d}\mathrm{d}r}{\mathrm{d}m^{2}}\\
&\qquad+\frac{A^{3}\rho}{rr}+3\mu A^{3}\int\partial R+2\mu A^{3}r\left(\frac{\mathrm{d}R}{\mathrm{d}r}\right)\mathpunct{\cdot}
\end{aligned}
\]
\par
\noindent\hspace*{\parindent}Nun ist nach obiger Gleichung [2 mit ausreichender Genauigkeit]
\[
0=\frac{-r\mathrm{d}v^{2}+\mathrm{d}\mathrm{d}r}{\mathrm{d}m^{2}}+\frac{A^{3}}{rr}\mathpunct{\text{\raisebox{.45ex}{,}}}
\]
also
\[
\begin{aligned}
[10]\quad 0&=\frac{\mathrm{d}(\rho\mathrm{d}r+2r\mathrm{d}\rho)-rr\mathrm{d}v\mathrm{d}(\delta v)}{\mathrm{d}m^{2}}\\
&\qquad+3\mu A^{3}\int\partial R+2\mu A^{3}r\left(\frac{\mathrm{d}R}{\mathrm{d}r}\right)\mathpunct{\cdot}
\end{aligned}
\]
\par
\noindent\hspace*{\parindent}Folglich
\[
\begin{aligned}
*\quad\delta v&=\frac{\rho\mathrm{d}r+2r\mathrm{d}\rho}{aa\BareRoot{(1-ee)}\mathord{.}\mathrm{d}(nt)}\\
&\quad+\frac{3\mu a\int\!\int\partial R\mathord{.}\mathrm{d}(nt)+2\mu a\int r\left(\frac{\mathrm{d}R}{\mathrm{d}r}\right)\mathrm{d}(nt)}{\BareRoot{(1-ee)}}\mathpunct{\cdot}
\end{aligned}
\]
\par\medskip
\begin{center}\rule{.27\linewidth}{.4pt}\end{center}
\SourceLeaf{387}
\par
\noindent\hspace*{\parindent}Nehmen wir endlich für die Fundamentalebene, worin die Koordinaten \(x,y\) liegen, die ursprüngliche Bahn des [gestörten] Planeten an und setzen \(z=r\theta\), so ist
\[
0=\frac{\mathrm{d}\mathrm{d}(r\theta)}{\mathrm{d}m^{2}}+\frac{A^{3}\theta}{rr}+\mu A^{3}\left(\frac{\mathrm{d}R}{\mathrm{d}z}\right)\mathpunct{\text{\raisebox{.45ex}{,}}}
\]
welche [Gleichung] sich ebenso integrieren lässt wie obige [4], daher
\[
*\quad\theta=\left\{\begin{aligned}&\cos v\int r\left(\frac{\mathrm{d}R}{\mathrm{d}z}\right)\sin v\mathord{.}\mathrm{d}(nt)\\[2pt]&-\sin v\int r\left(\frac{\mathrm{d}R}{\mathrm{d}z}\right)\cos v\mathord{.}\mathrm{d}(nt)\end{aligned}\right\}\frac{\mu a}{\BareRoot{(1-ee)}}\mathpunct{\cdot}
\]
\par
\noindent\hspace*{\parindent}[\(\theta\) bedeutet die Breite resp. den Sinus der Breite über der als fest angenommenen ungestörten Bahnebene.] Dadurch wird also
\[
\begin{gathered}
\text{die hel[iocentrische] Breite vermehrt um }\\[2pt]
\frac{\cos(\mathrm{Neig.})}{\cos(\mathrm{hel.\ Br.})}\theta\\[6pt]
\text{die hel[iocentrische] Länge vermindert um }\\[2pt]
\frac{\theta\sin(\mathrm{Neig.})\cos(\mathrm{Arg.\ d.\ Br.})}{\cos(\mathrm{hel.\ Br.})^{2}}\mathpunct{\cdot}
\end{gathered}
\]
\par\medskip
\begin{center}\rule{.27\linewidth}{.4pt}\end{center}

\begingroup
\setlength{\abovedisplayskip}{8pt plus2pt minus1pt}
\setlength{\belowdisplayskip}{8pt plus2pt minus1pt}
\setlength{\abovedisplayshortskip}{4pt plus2pt}
\setlength{\belowdisplayshortskip}{6pt plus2pt minus1pt}
\par\bigskip
\hypertarget{de-native-387-ceres3}{}
\begin{center}\pdfbookmark[2]{3. Entwicklung der Störungsfunktion}{de-ceres-003}[3.]\end{center}
\noindent\hspace*{\parindent}[Die obigen Gleichungen für die Störungen \(\rho=\delta r\) und \(\delta v\) lassen sich schreiben, wenn mit \(V\) die wahre Anomalie der Ceres bezeichnet, und die Größe \(Q\) etwas anders definiert wird,]
\[
\begin{aligned}
{}[11]\quad\delta r=\frac{\mu a}{\BareRoot{(1-ee)}}\Big\{&\cos V\int rQ\sin V\mathord{.}\,n\mathrm{d}t\\
&-\sin V\int rQ\cos V\mathord{.}\,n\mathrm{d}t\Big\}
\end{aligned}
\]
\[
\begin{aligned}
{}[12]\quad\delta v=\frac{1}{\BareRoot{(1-ee)}}\Big\{&\frac{2r\mathrm{d}\rho+\rho\mathrm{d}r}{aan\mathrm{d}t}+3\mu a\iint\partial R\mathord{.}\,n\mathrm{d}t\\
&+2\mu a\int r\left(\frac{\mathrm{d}R}{\mathrm{d}r}\right)n\mathrm{d}t\Big\},
\end{aligned}
\]
\noindent[wo]
\[Q=2\int\partial R+r\left(\frac{\mathrm{d}R}{\mathrm{d}r}\right)\]
\[
R=\frac{r\cos w}{r'r'}-\frac{1}{\mathfrak{R}}\qquad
[\mathfrak{R}=\BareRoot{(rr+r'r'-2rr'\cos w)};
\]
\noindent\(w\) ist der von den beiden Radiusvektoren eingeschlossene Winkel.

Zur Entwicklung der Störungsfunktion ist (vgl. \textsc{Laplace}, Méc. cél. Tome I. p. 263):]
\[
\begin{aligned}
&\frac{a}{a'a'}\cos w-\frac{1}{\BareRoot{(aa+a'a'-2aa'\cos w)}}\\
&\qquad=\tfrac12 A^{(0)}+A^{(1)}\cos w+A^{(2)}\cos2w+\cdot\cdot\cdot\\
&\qquad=\Sigma\tfrac12 A^{(i)}\cos iw,
\end{aligned}
\]
\noindent[wo für \(i\) alle positiven und negativen ganzen Zahlen mit Einschluss der Null zu nehmen sind.
\SourceLeaf{388}

Setzt man
\[
\begin{gathered}
r=a(1+\Delta r),\qquad r'=a'(1+\Delta r'),\\
w=D+\Delta w,\qquad D=\text{\GaussGlyph{26B3}{GaussCeres.pdf}}-\text{\GaussWasy{88}},
\end{gathered}
\]
\noindent wo \(\text{\GaussGlyph{26B3}{GaussCeres.pdf}}=nt+\varepsilon\) und \(\text{\GaussWasy{88}}=n't+\varepsilon'\) die mittleren Längen von Ceres und Jupiter sind, so ist (\textsc{Laplace}, a. a. O., p. 264) mit Vernachlässigung der zweiten Potenzen der Exzentrizitäten und der gegenseitigen Neigung:
\[
\begin{aligned}
R={}&\Sigma\tfrac12 A^{(i)}\cos iD+\tfrac12\Delta r\mathord{.}\,\Sigma a\left(\frac{\mathrm{d}A^{(i)}}{\mathrm{d}a}\right)\cos iD\\
&+\tfrac12\Delta r'\mathord{.}\,\Sigma a'\left(\frac{\mathrm{d}A^{(i)}}{\mathrm{d}a'}\right)\cos iD-\tfrac12\Delta w\mathord{.}\,\Sigma iA^{(i)}\sin iD.
\end{aligned}
\]

Mit der gleichen Genauigkeit ist, wenn \(M\) und \(M'\) die mittleren Anomalien, vom Aphel gezählt, sind:]
\[
\begin{gathered}
r=a(1+e\cos M),\qquad [r'=a'(1+e'\cos M'),]\\
w=D-2e\sin M+2e'\sin M'
\end{gathered}
\]
\[
\begin{gathered}
{}[\Delta r=e\cos M,\qquad\Delta r'=e'\cos M',\\
\Delta w=-2e\sin M+2e'\sin M;
\end{gathered}
\]
\noindent also, da \(A^{(-i)}=A^{(i)}\):]
\[
\begin{aligned}
R={}&\Sigma\tfrac12 A^{(i)}\cos iD\\
&+\tfrac12 e\Sigma a\left(\frac{\mathrm{d}A^{(i)}}{\mathrm{d}a}\right)\cos(iD+M)-e\Sigma iA^{(i)}\cos(iD+M)\\
&+\tfrac12 e'\Sigma a'\left(\frac{\mathrm{d}A^{(i)}}{\mathrm{d}a'}\right)\cos(iD+M')+e'\Sigma iA^{(i)}\cos(iD+M').
\end{aligned}
\]

[Da nun
\[
\begin{gathered}
\partial R=\left(\frac{\mathrm{d}R}{\mathrm{d}r}\right)\mathrm{d}r+\left(\frac{\mathrm{d}R}{\mathrm{d}V}\right)\mathrm{d}V\qquad\text{und}\\
\left(\frac{\mathrm{d}R}{\mathrm{d}V}\right)=\left(\frac{\mathrm{d}R}{\mathrm{d}w}\right)=\left(\frac{\mathrm{d}R}{\mathrm{d}D}\right)\text{\raisebox{.45ex}{,}}\qquad
\left(\frac{\mathrm{d}R}{\mathrm{d}r}\right)=\left(\frac{\mathrm{d}R}{\mathrm{d}a}\right)\text{\raisebox{.45ex}{,}}
\end{gathered}
\]
\noindent wo der letztere Differentialquotient so zu verstehen ist, dass \(a\) nur insoweit variiert werden darf, als es in den Koeffizienten \(A^{(i)}\) vorkommt, so wird:
\[
\begin{aligned}
\left(\frac{\mathrm{d}R}{\mathrm{d}r}\right)={}&\Sigma\tfrac12\left(\frac{\mathrm{d}A^{(i)}}{\mathrm{d}a}\right)\cos iD\\
&+\tfrac12 e\Sigma\left\{a\left(\frac{\mathrm{d}\mathrm{d}A^{(i)}}{\mathrm{d}a^2}\right)-2i\left(\frac{\mathrm{d}A^{(i)}}{\mathrm{d}a}\right)\right\}\cos(iD+M)\\
&+\tfrac12 e'\Sigma\left\{a'\left(\frac{\mathrm{d}\mathrm{d}A^{(i)}}{\mathrm{d}a\,\mathrm{d}a'}\right)+2i\left(\frac{\mathrm{d}A^{(i)}}{\mathrm{d}a}\right)\right\}\cos(iD+M')
\end{aligned}
\]
\[
\begin{aligned}
\left(\frac{\mathrm{d}R}{\mathrm{d}V}\right)={}&-\Sigma\tfrac12 iA^{(i)}\sin iD\\
&-\tfrac12 e\Sigma i\left\{a\left(\frac{\mathrm{d}A^{(i)}}{\mathrm{d}a}\right)-2iA^{(i)}\right\}\sin(iD+M)\\
&-\tfrac12 e'\Sigma i\left\{a'\left(\frac{\mathrm{d}A^{(i)}}{\mathrm{d}a'}\right)+2iA^{(i)}\right\}\sin(iD+M').
\end{aligned}
\]

Es wird also:]
\[
\begin{aligned}
r\frac{\mathrm{d}R}{\mathrm{d}r}={}&\tfrac12\Sigma a\left(\frac{\mathrm{d}A^{(i)}}{\mathrm{d}a}\right)\cos iD\\
&+\tfrac12 ea\Sigma\left\{a\left(\frac{\mathrm{d}\mathrm{d}A^{(i)}}{\mathrm{d}a^2}\right)-(2i-1)\left(\frac{\mathrm{d}A^{(i)}}{\mathrm{d}a}\right)\right\}\cos(iD+M)\\
&+\tfrac12 e'a\Sigma\left\{a'\left(\frac{\mathrm{d}\mathrm{d}A^{(i)}}{\mathrm{d}a\,\mathrm{d}a'}\right)+2i\left(\frac{\mathrm{d}A^{(i)}}{\mathrm{d}a}\right)\right\}\cos(iD+M')
\end{aligned}
\]
\SourceLeaf{389}
\noindent[und wegen \(\mathrm{d}r=-ae\sin M\mathord{.}\,n\mathrm{d}t\), \(\mathrm{d}V=(1-2e\cos M)n\mathrm{d}t\):
\[
\begin{aligned}
\frac{\partial R}{n\mathrm{d}t}={}&-\tfrac12\Sigma iA^{(i)}\sin iD\\
&-\tfrac12 e\Sigma(i+1)\left\{a\left(\frac{\mathrm{d}A^{(i)}}{\mathrm{d}a}\right)-2iA^{(i)}\right\}\sin(iD+M)\\
&-\tfrac12 e'\Sigma i\left\{a'\left(\frac{\mathrm{d}A^{(i)}}{\mathrm{d}a'}\right)+2iA^{(i)}\right\}\sin(iD+M')
\end{aligned}
\]
\Needspace{5\baselineskip}
\noindent und hieraus, wenn man
\[\theta=\frac{n'}{n}\]
\noindent setzt:]
\[
\begin{aligned}
2\int\partial R={}&2g+\Sigma\frac{1}{1-\theta}A^{(i)}\cos iD\\
&+e\Sigma\frac{i+1}{i+1-i\theta}\left\{a\left(\frac{\mathrm{d}A^{(i)}}{\mathrm{d}a}\right)-2iA^{(i)}\right\}\cos(iD+M)\\
&+e'\Sigma\frac{i}{i-(i-1)\theta}\left\{a'\left(\frac{\mathrm{d}A^{(i)}}{\mathrm{d}a'}\right)+2iA^{(i)}\right\}\cos(iD+M')
\end{aligned}
\]
\noindent[wo \(g\) eine noch beliebig zu wählende Konstante ist.

Setzt man also:]
\[
\begin{aligned}
2\int\partial R={}&2g+\Sigma\alpha^{(i)}\cos iD+\Sigma e\beta^{(i)}\cos(iD+M)\\
&+\Sigma e'\gamma^{(i)}\cos((i+1)D+M')
\end{aligned}
\]
\[
\begin{aligned}
{}[13]\quad Q={}&2g+\Sigma\mathfrak{A}^{(i)}\cos iD+\Sigma e\mathfrak{B}^{(i)}\cos(iD+M)\\
&+\Sigma e'\mathfrak{C}^{(i)}\cos((i+1)D+M'),
\end{aligned}
\]
\noindent[so haben die hier auftretenden Konstanten folgende Werte:]
\[
\begin{gathered}
\alpha^{(i)}=\frac{i}{h}A^{(i)},\qquad[\alpha^{(0)}=0,]\qquad\mathfrak{A}^{(i)}=\alpha^{(i)}+\tfrac12 B^{(i)},\\[4pt]
\beta^{(i)}=\frac{i+1}{h+1}(B^{(i)}-2iA^{(i)}),\qquad\mathfrak{B}^{(i)}=\beta^{(i)}+\tfrac12 C^{(i)}-iB^{(i)},\\[4pt]
\gamma^{(i)}=\frac{i+1}{h+1}({}'B^{(i+1)}+2(i+1)A^{(i+1)}),\\
\mathfrak{C}^{(i)}=\gamma^{(i)}+\tfrac12{}'C^{(i+1)}+(i+1)B^{(i+1)},
\end{gathered}
\]
\noindent[wo gesetzt ist:]
\[
\begin{gathered}
a\left(\frac{\mathrm{d}A^{(i)}}{\mathrm{d}a}\right)=B^{(i)},\qquad a'\left(\frac{\mathrm{d}A^{(i)}}{\mathrm{d}a'}\right)={}'B^{(i)},\\[4pt]
a\left(\frac{\mathrm{d}B^{(i)}}{\mathrm{d}a}\right)=C^{(i)},\qquad a\left(\frac{\mathrm{d}{}'B^{(i)}}{\mathrm{d}a}\right)={}'C^{(i)},\qquad h=i(1-\theta).
\end{gathered}
\]

[Übrigens ist auch]
\[A^{(i)}+B^{(i)}+{}'B^{(i)}=0,\qquad B^{(i)}+C^{(i)}+{}'C^{(i)}=0.\]

Daher
\[
\begin{gathered}
\gamma^{(i)}=\frac{i+1}{h+1}\{-B^{(i+1)}+(2i+1)A^{(i+1)}\},\\
\mathfrak{C}^{(i)}=\gamma^{(i)}-\tfrac12 C^{(i+1)}+(i+\tfrac12)B^{(i+1)},
\end{gathered}
\]
\noindent[so dass die Koeffizienten \({}'B^{(i)}\) und \({}'C^{(i)}\) nicht erst berechnet zu werden brauchen].
\par\medskip\noindent\rule{\linewidth}{.4pt}

\endgroup

\par\bigskip
\hypertarget{de-native-390}{}
\begin{center}\pdfbookmark[2]{4. Berechnung der Koeffizienten}{de-ceres-004}[4.]\end{center}
\noindent\hspace*{\parindent}[Zur Berechnung der Koeffizienten \(A^{(i)}, B^{(i)}, C^{(i)}\) usw. geht man wie folgt vor:]

Man setzt
\[
\frac{1}{\BareRoot{(aa+a'a'-2aa'\cos w)}}=\tfrac12P^{(0)}+P'\cos w+P''\cos2w+\text{usw.}
\]
\[
\frac{1}{\BareRoot{(aa+a'a'-2aa'\cos w)}^{\frac32}}=\tfrac12Q^{(0)}+Q'\cos w+Q''\cos2w+\text{usw.}
\]
\noindent[und erhält dann entsprechend den Entwicklungen, die \textsc{Laplace} a. a. O. auf S. 268—269 angibt, die Rekursionsformeln:]
\[
0=(i-\tfrac12)P^{(i-1)}-i\left(\frac a{a'}+\frac{a'}a\right)P^{(i)}+(i+\tfrac12)P^{(i+1)}
\]
\[
0=(i+\tfrac12)Q^{(i-1)}-i\left(\frac a{a'}+\frac{a'}a\right)Q^{(i)}+(i-\tfrac12)Q^{(i+1)}
\]
\[
\tfrac12\left(\frac a{a'}-\frac{a'}a\right)^2Q^{(i)}=\left(\frac a{a'}+\frac{a'}a\right)(i+\tfrac12)P^{(i)}-2(i+\tfrac12)P^{(i+1)},
\]
\noindent[aus denen man alle \(P^{(i)}\) und \(Q^{(i)}\) berechnen kann, sobald die beiden ersten Koeffizienten \(P^{(0)}\) und \(P'\) gefunden sind. Ein eigenes Verfahren führt bei ihrer Berechnung schneller zum Ziel als die üblichen Reihen, die \textsc{Laplace} a. a. O. auf S. 271—272 angibt:]

Man setzt
\[
\tfrac12(a+a')=x,\qquad\pm\tfrac12(a-a')=y
\]
\noindent[wobei in unserem Fall, \(a<a'\), das untere Vorzeichen zu nehmen ist], und bildet die Folgen
\[
\begin{gathered}
x,\ x',\ x''\quad\text{usw.}\\
y,\ y',\ y''\quad\text{usw.}\\
z,\ z',\ z''\quad\text{usw.}
\end{gathered}
\]
\noindent auf folgende Art:
\[
\begin{aligned}
x'&=\tfrac12(x+y),&y'&=\BareRoot{(xy)},\\
x''&=\tfrac12(x'+y'),&y''&=\BareRoot{(x'y')}\\
&\text{usw.}&&\text{usw.}
\end{aligned}
\]
\[
z=xx-yy=aa',
\]
\[
\begin{aligned}
z'&=x'x'-y'y'=\left(\frac z{4x'}\right)^2\\
&=\tfrac14aa\ \text{oder}\ \tfrac14a'a',\ \text{je nachdem, ob}\ a<\text{oder}>a',
\end{aligned}
\]
\[
\begin{gathered}
z''=x''x''-y''y''=\left(\frac{z'}{4x''}\right)^2\\
[\text{usw.}].
\end{gathered}
\]

\hypertarget{de-native-391}{}Dann gilt
\[
P^{(0)}=\frac1{x^{(\infty)}}=\frac1{y^{(\infty)}}\mathpunct{\text{\raisebox{.45ex}{,}}}
\]
\refstepcounter{footnote}
\[
\begin{aligned}
P'&=\frac{2P^{(0)}}z\left(z'+2z''+4z'''+8z^{\mathrm{IV}}+\text{usw.}\right)\\
&=\frac{P^{(0)}}2\frac{a'}a\hyperlink{de-ceres4-note}{\text{[*)]}}\left(1+\frac{2z''}{z'}+\frac{4z'''}{z'}+\text{usw.}\right).
\end{aligned}
\]
\begingroup
\makeatletter
\long\def\@makefntext#1{\noindent[*)] #1}
\makeatother
\footnotetext{\hypertarget{de-ceres4-note}{}oder \(\frac a{a'}\), wobei die kleinere Größe im Zähler und die größere im Nenner steht.}
\endgroup

[Für unser] Beispiel [ergeben die mit VII bezeichneten Elemente]
\[
a=2{,}76996\,44796,\qquad\log a=0{,}44247\,42000
\]
\noindent[und]
\[
a'=5{,}20277\,80000,\qquad\log a'=0{,}71623\,52952
\]
\[
\begin{array}{r@{\;}l@{\qquad}r@{\;}l}
x&=3{,}98637\,12398&\log=&0{,}60057\,77409\\
y&=1{,}21640\,67602&&0{,}08507\,88250\\\hline
x'&=2{,}60138\,90000&\log=&0{,}41520\,52995\\
y'&=2{,}20205\,56130&&0{,}34282\,82829\\\hline
x''&=2{,}40172\,23065&\log=&0{,}38052\,27916\\
y''&=2{,}39340\,82913&&0{,}37901\,67912\\\hline
x'''&=2{,}39756\,52989&\log=&0{,}37977\,04442\\
y'''&=2{,}39756\,16953&&0{,}37976\,97914\\\hline
\left.\begin{gathered}x^{\mathrm{IV}}\\y^{\mathrm{IV}}\end{gathered}\right\}&=2{,}39756\,39971&\log=&0{,}37977\,01178
\end{array}
\]
\[
[\text{also}]\quad\log P^{(0)}=9{,}62022\,98822.
\]

[Ferner]
\[
\log P'=9{,}06314\,11941.
\]

Es sei \(\frac a{a'}+\frac{a'}a=u\). [Dann ergeben die obigen Rekursionsformeln]
\[
\begin{aligned}
P''&=-\tfrac13P^{(0)}+\tfrac23uP'\\
P'''&=-\tfrac35P'+\tfrac45uP''\\
P^{\mathrm{IV}}&=-\tfrac57P''+\tfrac67uP'''\\
P^{\mathrm{V}}&=-\tfrac79P'''+\tfrac89uP^{\mathrm{IV}}\\
&\text{usw.}
\end{aligned}
\]
\[
\left[\begin{aligned}
\left(\frac{a'}a-\frac a{a'}\right)^2Q^{(0)}&=uP^{(0)}-2P'\\
\left(\frac{a'}a-\frac a{a'}\right)^2Q'&=2P^{(0)}-uP'
\end{aligned}\right]
\]
\[
\begin{aligned}
Q''&=-3Q^{(0)}+2uQ'\\
Q'''&=-\tfrac53Q'+\tfrac43uQ''\\
Q^{\mathrm{IV}}&=-\tfrac75Q''+\tfrac65uQ'''\\
&\text{usw.}
\end{aligned}
\]
\noindent[wonach die Rechnung gibt:]
\hypertarget{de-native-392}{}
\[
\begin{array}{r@{\;}l@{\qquad}r@{\;}l}
P^{(0)}&=0{,}417\,0901&Q^{(0)}&=0{,}427\,3906\\
P'&=0{,}113\,6488&Q'&=0{,}306\,6070\\
P''&=0{,}046\,8318&Q''&=0{,}196\,0930\\
P'''&=0{,}020\,9281&Q'''&=0{,}119\,2794\\
P^{\mathrm{IV}}&=0{,}009\,7925&Q^{\mathrm{IV}}&=0{,}070\,5238\\
P^{\mathrm{V}}&=0{,}004\,7063&Q^{\mathrm{V}}&=0{,}040\,9390\\
P^{\mathrm{VI}}&=0{,}002\,3019&Q^{\mathrm{VI}}&=0{,}023\,4617\\
P^{\mathrm{VII}}&=0{,}001\,1400&Q^{\mathrm{VII}}&=0{,}013\,3179.
\end{array}
\]

[Zur Berechnung der \(A^{(i)}\) und ihrer Ableitungen findet man leicht die folgenden Formeln, die sich aus den Entwicklungen von \textsc{Laplace} a. a. O. auf S. 270 ableiten lassen:]
\[
A^{(i)}=-P^{(i)}\qquad[\text{aber}]\qquad A^{(1)}=-P'+\frac a{a'a'}
\]
\[
B^{(i)}=\tfrac12P^{(i)}-\tfrac12\left(\frac{a'}a-\frac a{a'}\right)Q^{(i)}
\]
\[
B^{(1)}=\tfrac12P'-\tfrac12\left(\frac{a'}a-\frac a{a'}\right)Q'+\frac a{a'a'}
\]
\[
C^{(i)}=-iiP^{(i)}-\frac a{a'}Q^{(i)}
\]
\[
C^{(1)}=-P'-\frac a{a'}Q'+\frac a{a'a'}
\]
\[
\begin{gathered}
A^{(i)}+B^{(i)}+{}'B^{(i)}=0\\
B^{(i)}+C^{(i)}+{}'C^{(i)}=0.
\end{gathered}
\]
\begin{center}\rule{.18\linewidth}{.3pt}\end{center}

\par\bigskip
\hypertarget{de-native-392-ceres5}{}
\begin{center}\pdfbookmark[2]{5. Integration der Störungsgleichungen}{de-ceres-005}[5.]\end{center}
\noindent\hspace*{\parindent}[Die rechten Seiten der Gleichungen 11 und 12 für \(\delta r\) und \(\delta v\) lassen sich wie folgt berechnen.] Es sei [allgemein]
\[
\text{ein Glied von }Q=A\cos\{(kn-k'n')t-\alpha\}=A\cos\psi,
\]
\noindent[und man setze] näherungsweise [d. h. unter Vernachlässigung der 2. Potenzen der Exzentrizitäten:]
\[V=M-2e\sin M,\]
\[\sin V=\sin M-e\sin2M,\]
\[\cos V=\cos M+e-e\cos2M,\]
\[r=a(1+e\cos M),\]
\[r\sin V=a(\sin M-\tfrac12e\sin2M),\]
\[r\cos V=a(\cos M+\tfrac32e-\tfrac12e\cos2M),\]
\noindent so ist [das entsprechende \hypertarget{de-native-393}{}Glied von] \(rQ\sin V\)
\[
\begin{aligned}
={}&\tfrac12aA\{\sin(M+\psi)+\sin(M-\psi)\}\\
&-\tfrac14eaA\{\sin(2M+\psi)+\sin(2M-\psi)\}
\end{aligned}
\]
\noindent Glied von] \(rQ\cos V\)
\[
\begin{aligned}
={}&\tfrac12aA\{\cos(M+\psi)+\cos(M-\psi)\}+\tfrac32eaA\cos\psi\\
&-\tfrac14eaA\{\cos(2M+\psi)+\cos(2M-\psi)\}.
\end{aligned}
\]

Nach der Integration
\[
\begin{gathered}
{}[\text{Glied von }\cos V\int rQ\sin V\mathord{.}\,n\mathrm{d}t=]\\[1ex]
\left\{\begin{aligned}
&-\frac{\tfrac12aA\cos(M+\psi)}{1+k-k'\theta}-\frac{\tfrac12aA\cos(M-\psi)}{1-k+k'\theta}\\
&+\frac{\tfrac14eaA\cos(2M+\psi)}{2+k-k'\theta}+\frac{\tfrac14eaA\cos(2M-\psi)}{2-k+k'\theta}
\end{aligned}\right\}\\[1ex]
(\cos M+e-e\cos2M)
\end{gathered}
\]
\[
\begin{gathered}
{}[\text{Glied von }-\sin V\int rQ\cos V\mathord{.}\,n\mathrm{d}t=]\\[1ex]
\left\{\begin{aligned}
&-\frac{\tfrac12aA\sin(M+\psi)}{1+k-k'\theta}-\frac{\tfrac12aA\sin(M-\psi)}{1-k+k'\theta}\\
&-\frac{\tfrac32eaA\sin\psi}{k-k'\theta}\\
&+\frac{\tfrac14eaA\sin(2M+\psi)}{2+k-k'\theta}+\frac{\tfrac14eaA\sin(2M-\psi)}{2-k+k'\theta}
\end{aligned}\right\}\\[1ex]
(\sin M-e\sin2M).
\end{gathered}
\]

Hieraus folgt [nach 11] das zugehörige
\[
\begin{gathered}
{}[14]\quad\text{Glied von }\delta r=\\[1ex]
\frac{\mu aaA}{\BareRoot{(1-ee)}}\left\{\begin{aligned}
&-\frac{\cos\psi}{1-(k-k'\theta)^2}+\frac{\tfrac14e\cos(M+\psi)}{2+k-k'\theta}\\
&+\frac{(k-k'\theta)e\cos(M+\psi)}{1-(k-k'\theta)^2}+\frac{\tfrac34e\cos(M+\psi)}{k-k'\theta}\\
&+\frac{\tfrac14e\cos(M-\psi)}{2-k+k'\theta}-\frac{(k-k'\theta)e\cos(M-\psi)}{1-(k-k'\theta)^2}\\
&-\frac{\tfrac34e\cos(M-\psi)}{k-k'\theta}
\end{aligned}\right\}.
\end{gathered}
\]

[Diese Formel gilt mit einer Ausnahme, wenn einer der Nenner verschwindet, erstens also, wenn \(\psi=0\) und damit \(k=k'=0\) ist. Dann ist dafür zu setzen
\[
-\frac{\mu aaA}{\BareRoot{(1-ee)}}(1-\tfrac14e\cos M+\tfrac32ent\sin M);
\]
\noindent und zweitens] für \(\psi=nt-\text{konstant}\) [also \(k=1\), \(k'=0\)] wird [dieses Glied:]
\[
\begin{gathered}
=\frac{\mu aaA}{\BareRoot{(1-ee)}}\\[1ex]
\left\{\begin{aligned}
&-\tfrac14\cos\psi-\tfrac12nt\sin\psi\\
&\left[\begin{aligned}
&+\tfrac7{12}e\cos(M+\psi)+\tfrac12ent\sin(M+\psi)\\
&-\tfrac14e\cos(M-\psi)+\tfrac12ent\sin(M-\psi)
\end{aligned}\right]
\end{aligned}\right\}
\end{gathered}
\]
\noindent[wobei \(M-\psi\) eine Konstante ist.

Der Ausdruck 12 für \(\delta v\) lässt sich schreiben:]
\[
\begin{aligned}
{}[15]\quad\delta v=\frac1{\BareRoot{(1-ee)}}\Bigg\{&\frac{2\BareRoot{\frac ra}\,\mathrm{d}\left(\rho\BareRoot{\frac ra}\right)}{an\mathrm{d}t}\\
&+2\mu a\int Qn\mathrm{d}t-\mu a\iint\partial Rn\mathrm{d}t\Bigg\}
\end{aligned}
\]

[Zunächst ist das erste Glied in der Klammer zu berechnen:] Der Beitrag [des Teils von \(Q\), der gleich] \(A\cos\psi\) ist, zu \(\rho\) \hypertarget{de-native-394}{}[ist der Gleichung 14 zu entnehmen. Durch Multiplikation mit] \(\BareRoot{\frac ra}=1+\tfrac12e\cos M\) [ergibt sich der zugehörige Teil von \(\frac\rho a\BareRoot{\frac ra}\)]=
\[
\begin{gathered}
\frac{\mu aA}{\BareRoot{(1-ee)}}\\[1ex]
\left\{\begin{aligned}
&-\frac{\cos\psi}{1-(k-k'\theta)^2}\\
&+\left(\frac{\tfrac14}{2+k-k'\theta}+\frac{k-k'\theta-\tfrac14}{1-(k-k'\theta)^2}+\frac{\tfrac34}{k-k'\theta}\right)e\cos(M+\psi)\\
&+\left(\frac{\tfrac14}{2-k+k'\theta}-\frac{k-k'\theta+\tfrac14}{1-(k-k'\theta)^2}-\frac{\tfrac34}{k-k'\theta}\right)e\cos(M-\psi)
\end{aligned}\right\},
\end{gathered}
\]
\noindent folglich [der zugehörige Teil von] \(2\frac{\mathrm{d}\left(\frac\rho a\BareRoot{\frac ra}\right)}{n\mathrm{d}t}=\)
\[
\begin{gathered}
\frac{\mu aA}{\BareRoot{(1-ee)}}\\[1ex]
\left\{\begin{aligned}
&\frac{2(k-k'\theta)}{1-(k-k'\theta)^2}\sin\psi\\
&-\left(\frac{\tfrac12(1+k-k'\theta)}{2+k-k'\theta}+\frac{2(k-k'\theta)-\tfrac12}{1-k+k'\theta}+\frac{\tfrac32(1+k-k'\theta)}{k-k'\theta}\right)\\
&\hfill e\sin(M+\psi)\\
&-\left(\frac{\tfrac12(1-k+k'\theta)}{2-k+k'\theta}-\frac{2(k-k'\theta)+\tfrac12}{1+k-k'\theta}-\frac{\tfrac32(1-k+k'\theta)}{k-k'\theta}\right)\\
&\hfill e\sin(M-\psi)
\end{aligned}\right\}.
\end{gathered}
\]

[Der entsprechende Teil von \(\frac{2\BareRoot{\frac ra}\,\mathrm{d}\left(\rho\BareRoot{\frac ra}\right)}{an\mathrm{d}t}\) ergibt sich damit aus dem vorstehenden Ausdruck, dem] auf der rechten Seite durch die Multiplikation mit \(\BareRoot{\frac ra}\) Folgendes hinzugefügt wird:
\[
\frac{\mu aA}{\BareRoot{(1-ee)}}\left\{\begin{aligned}
&\tfrac12\frac{k-k'\theta}{1-(k-k'\theta)^2}e\sin(M+\psi)\\
&-\tfrac12\frac{k-k'\theta}{1-(k-k'\theta)^2}e\sin(M-\psi)
\end{aligned}\right\}.
\]

[Bei den beiden letzten Ausdrücken gibt es wieder eine Ausnahme, erstens, wenn \(\psi=\text{konstant}\). Dann wird das Glied in \(\frac{2\BareRoot{\frac ra}\,\mathrm{d}\left(\rho\BareRoot{\frac ra}\right)}{an\mathrm{d}t}\) gleich
\[
-\frac{\mu aA}{\BareRoot{(1-ee)}}\{\tfrac52e\sin M+3entM\}
\]
\noindent und zweitens] für \(\psi=nt-\text{konstant}\) [ergibt die Rechnung dieses Glied in] \(\frac{2\BareRoot{\frac ra}\,\mathrm{d}\left(\rho\BareRoot{\frac ra}\right)}{an\mathrm{d}t}=\)
\[
\begin{gathered}
\frac{\mu aA}{\BareRoot{(1-ee)}}\\[1ex]
\left\{\begin{aligned}
&-\tfrac12\sin\psi-nt\cos\psi\\
&\left[\begin{aligned}
&-\tfrac{35}{24}e\sin(M+\psi)+\tfrac{11}8e\sin(M-\psi)\\
&+\tfrac54ent\cos(M+\psi)-\tfrac14ent\cos(M-\psi)
\end{aligned}\right]
\end{aligned}\right\}.
\end{gathered}
\]
\noindent[Der übrige Teil von \(\delta v\) ist leicht zu bilden.]
\par\medskip\centerline{\rule{.28\linewidth}{.35pt}}\par

\par\bigskip
\hypertarget{de-native-395}{}
\begin{center}\pdfbookmark[2]{6. Säkularstörungen}{de-ceres-006}[6.]\end{center}
\noindent\hspace*{\parindent}[Man kann nun alle Glieder bilden, aus denen sich \(\delta r\) und \(\delta v\) zusammensetzen, indem man die einzelnen Teile von \(Q\) nach 13 in die Gleichung 14 einsetzt.] So erhält man die Teile von \(\delta r\) folgendermaßen
\[
\begin{gathered}
1)\quad\text{aus }2g+\mathfrak A^{(0)}\quad .\, .\, .\, .\, .\, .\, .\, .\, .\, .\, .\, .\\[.5ex]
-aa(2g+\mathfrak A^{(0)})\{1-\tfrac14e\cos M+\underline{\tfrac32ent\sin M\}}
\end{gathered}
\]
\[
\begin{gathered}
2)\quad\text{aus }\mathfrak A^{(i)}\cos iD\quad .\, .\, .\, .\, .\, .\, .\, .\, .\, .\, .\, .\, .\, .\\[.5ex]
aa\mathfrak A^{(i)}\left\{\begin{aligned}
&\frac1{hh-1}\cos iD\\
&+\tfrac14e\left(\frac1{h+2}-\frac{4h}{hh-1}+\frac3h\right)\cos(iD+M)\\
&-\tfrac14e\left(\frac1{h-2}-\frac{4h}{hh-1}+\frac3h\right)\cos(iD-M)
\end{aligned}\right\}
\end{gathered}
\]
\[
\begin{gathered}
3)\quad\text{aus }e\mathfrak B^{(0)}\cos M\quad .\, .\, .\, .\, .\, .\, .\, .\, .\, .\, .\\[.5ex]
-eaa\mathfrak B^{(0)}\{\tfrac14\cos M+\underline{\tfrac12nt\sin M}\}
\end{gathered}
\]
\[
\begin{gathered}
4)\quad\text{aus }e'\mathfrak C^{(0)}\cos(D+M')\quad .\, .\, .\, .\, .\\[.5ex]
-e'aa\mathfrak C^{(0)}\{\tfrac14\cos(D+M')+\underline{\tfrac12nt\sin(D+M')}\}
\end{gathered}
\]
\[
\begin{gathered}
5)\quad\text{aus }e\mathfrak B^{(i)}\cos(iD+M)\quad .\, .\, .\, .\, .\, .\, .\\[.5ex]
eaa\mathfrak B^{(i)}\cdot\frac1{hh+2h}\cos(iD+M)
\end{gathered}
\]
\[
\begin{gathered}
6)\quad\text{aus }e'\mathfrak C^{(i)}\cos((i+1)D+M')\quad .\, .\\[.5ex]
e'aa\mathfrak C^{(i)}\cdot\frac1{hh+2h}\cos((i+1)D+M').
\end{gathered}
\]

[Die Summe aller dieser Teile, die noch mit der störenden Masse \(\mu\) zu multiplizieren sind, ist \(\delta r\), wobei \(i\) in 2, 5 und 6 alle positiven und negativen ganzen Zahlen durchläuft, mit Ausnahme der Null.

Hingegen [ergeben sich] die Teile von \(\delta v\), [die aus dem ersten Glied der Gleichung 15 stammen, folgendermaßen:]
\[
\begin{gathered}
1)\quad\text{aus }2g+A^{(0)}\quad .\, .\, .\, .\, .\, .\, .\, .\, .\, .\, .\, .\\[.5ex]
-a(2g+\mathfrak A^{(0)})\{\tfrac52e\sin M+\underline{3ent\cos M\}}
\end{gathered}
\]
\[
\begin{gathered}
2)\quad\text{aus }\mathfrak A^{(i)}\cos iD\quad .\, .\, .\, .\, .\, .\, .\, .\, .\, .\, .\, .\\[.5ex]
-a\mathfrak A^{(i)}\left\{\begin{aligned}
&\frac{2h}{hh-1}\sin iD\\
&+\left(\frac{\tfrac12(h+1)}{h+2}-\frac{2hh+h-\tfrac12}{hh-1}+\frac{\tfrac32(h+1)}h\right)e\sin(iD+M)\\
&-\left(\frac{\tfrac12(h-1)}{h-2}-\frac{2hh-h-\tfrac12}{hh-1}+\frac{\tfrac32(h-1)}h\right)e\sin(iD-M)
\end{aligned}\right\}
\end{gathered}
\]
\[
\begin{gathered}
3)\quad\text{aus }e\mathfrak B^{(0)}\cos M\quad .\, .\, .\, .\, .\, .\, .\, .\, .\, .\, .\\[.5ex]
-\tfrac12ea\mathfrak B^{(0)}\{\sin M+\underline{2nt\cos M}\}
\end{gathered}
\]
\[
\begin{gathered}
4)\quad\text{aus }e'\mathfrak C^{(0)}\cos(D+M')\quad .\, .\, .\, .\, .\\[.5ex]
-\tfrac12ea\mathfrak C^{(0)}\{\sin(D+M')+\underline{2nt\cos(D+M')}\}
\end{gathered}
\]
\[
\begin{gathered}
5)\quad\text{aus }e\mathfrak B^{(i)}\cos(iD+M)\quad .\, .\, .\, .\, .\\[.5ex]
-2ea\mathfrak B^{(i)}\frac{h+1}{hh+2h}\sin(iD+M)
\end{gathered}
\]
\[
\begin{gathered}
6)\quad\text{aus }e'\mathfrak C^{(i)}\cos((i+1)D+M')\quad .\, .\\[.5ex]
-2e'a\mathfrak C^{(i)}\frac{h+1}{hh+2h}\sin((i+1)D+M').
\end{gathered}
\]

[Aus den beiden letzten Gliedern von 15] sind noch die folgenden Teile hinzuzufügen:
\hypertarget{de-native-396}{}
\[
\begin{aligned}
&a(3g+2\mathfrak A^{(0)})nt+\Sigma\frac{a(2\mathfrak A^{(i)}-\tfrac12\alpha^{(i)})}h\sin iD\\
&+(2\mathfrak B^{(0)}-\tfrac12\beta^{(0)})ea\sin M+\Sigma\frac{2\mathfrak B^{(i)}-\tfrac12\beta^{(i)}}{h+1}ea\sin(iD+M)\\
&+(2\mathfrak C^{(0)}-\tfrac12\gamma^{(0)})e'a\sin(D+M')\\
&\qquad+\Sigma\frac{2\mathfrak C^{(i)}-\tfrac12\gamma^{(i)}}{h+1}e'a\sin((i+1)D+M'),
\end{aligned}
\]
\noindent[Hier bleibt der Koeffizient \(\alpha^{(0)}\) unberücksichtigt, weil für den konstanten Teil von \(\int\partial R\) die Bezeichnung \(g\) eingeführt wurde. Auch hier sind alle Glieder noch mit \(\mu\) zu multiplizieren.]

[Nun sollen noch einige geeignete Umformungen vorgenommen werden:

In \(\delta v\) wurde das Glied \(a(3g+2\mathfrak A^{(0)})nt\) gefunden, das sich durch geeignete Wahl von \(g\) zum Verschwinden bringen lässt, sodass \(n\) tatsächlich die mittlere Bewegung bezeichnet.] Daraus folgt
\[g=-\tfrac13a\left(\frac{\mathrm{d}A^{(0)}}{\mathrm{d}a}\right)\mathpunct{\cdot}\]

[Weiter sollen die säkularen Glieder in \(\delta r\) und \(\delta v\) in Säkularstörungen der Exzentrizität und des Aphels umgewandelt werden. Nach den obigen Formeln ist
\[
\begin{gathered}
\text{der säkulare Teil von }\delta r\text{ gleich}\\[.5ex]
\tfrac14aa(B^{(0)}-2\mathfrak B^{(0)})ent\sin M-\tfrac12aa\mathfrak C^{(0)}e'nt\sin(D+M')\\[1ex]
\text{»}\qquad\text{»}\qquad\text{»}\qquad\text{»}\quad\delta v\quad\text{»}\\[.5ex]
\tfrac12a(\mathfrak B^{(0)}-2\mathfrak B^{(0)})ent\cos M-a\mathfrak C^{(0)}e'nt\cos(D+M')
\end{gathered}
\]
\noindent und da \(D=M-M'+\tilde\omega-\tilde\omega'\), so wird
\[
\begin{gathered}
\text{der erste Teil gleich}\\[.5ex]
\begin{aligned}
&\tfrac14aa\left(B^{(0)}-2\mathfrak B^{(0)}-2\frac{e'}e\mathfrak C^{(0)}\cos(\tilde\omega-\tilde\omega')\right)ent\sin M\\
&\hfill-\tfrac12aa\mathfrak C^{(0)}\sin(\tilde\omega-\tilde\omega')e'nt\cos M
\end{aligned}
\end{gathered}
\]
\[
\begin{gathered}
\text{der zweite Teil gleich}\\[.5ex]
\begin{aligned}
&\tfrac12a\left(B^{(0)}-2\mathfrak B^{(0)}-2\frac{e'}e\mathfrak C^{(0)}\cos(\tilde\omega-\tilde\omega')\right)ent\cos M\\
&\hfill+a\mathfrak C^{(0)}\sin(\tilde\omega-\tilde\omega')e'nt\sin M.
\end{aligned}
\end{gathered}
\]

Aus den Beziehungen
\[r=a(1+e\cos M)\qquad v=nt+\varepsilon-2e\sin M\]
\noindent erhält man aber
\[
\begin{aligned}
\delta r&=a\cos M\mathord{.}\,\delta e+ae\sin M\mathord{.}\,\delta\tilde\omega\\
\delta v&=-2\sin M\mathord{.}\,\delta e+2e\cos M\mathord{.}\,\delta\tilde\omega;
\end{aligned}
\]
\noindent\hypertarget{de-native-397}{}also erhält man
\[
\begin{aligned}
\delta e&=\tfrac12e'a\mathfrak C^{(0)}nt\sin(\tilde\omega'-\tilde\omega)\\
\delta\tilde\omega&=\tfrac14a\left(B^{(0)}-2\mathfrak B^{(0)}-2\frac{e'}e\mathfrak C^{(0)}\cos(\tilde\omega'-\tilde\omega)\right)nt.]
\end{aligned}
\]
\par\medskip\centerline{\rule{.28\linewidth}{.35pt}}\par

\par\bigskip
\begin{center}\pdfbookmark[2]{7. Säkulare und periodische Störungen}{de-ceres-007}[7.]\end{center}
\noindent\hspace*{\parindent}Aus obigen Formeln folgt nunmehr

I) Säkularer Zuwachs der Exzentrizität \(=\tfrac12e'a\mathfrak C^{(0)}nt\sin(\tilde\omega'-\tilde\omega)\). [Nun ist] \(\mathfrak C^{(0)}=\tfrac12Q''\), also der Zuwachs \(=\tfrac14e'aQ''nt\sin(\tilde\omega'-\tilde\omega)\)
\[
\begin{array}{cc}
\text{Für Ceres ist:}&\text{[Für Jupiter:]}\\[.5ex]
\tilde\omega=352^{0}\,58'\,0''&\tilde\omega'=191^{0}\,10'\,20''\\[.5ex]
\log n\ \text{[täglich]}=2{,}886\,2959&\log e'=8{,}681\,3317\,[-10]
\end{array}
\]
[und hieraus findet man
\[
\text{jährliche Abnahme der Exzentrizität]}\quad0{,}00000\,59089.
\]

II) Säkulare Zunahme der Länge des Aphels:
\[
=\frac a4\left(B^{(0)}-2\mathfrak B^{(0)}-2\frac{e'}e\mathfrak C^{(0)}\cos(\tilde\omega'-\tilde\omega)\right)nt.
\]
Nun ist
\[
B^{(0)}-2\mathfrak B^{(0)}=Q',
\]
also jene Zunahme
\[
=\frac a4\left(Q'-\frac{e'}eQ''\cos(\tilde\omega'-\tilde\omega)\right)nt.
\]

Für Ceres, jährliche Bewegung der Apsiden \(=+70''{,}1503.\)

Nach diesen Säkularänderungen der Exzentrizität und des Aphels fallen die oben rot\refstepcounter{footnote}\hyperlink{de-ceres7-note}{[*)]}\begingroup
\makeatletter
\long\def\@makefntext#1{\noindent[*) #1}
\makeatother
\footnotetext{\hypertarget{de-ceres7-note}{}Seite 389, wo sie auch im Abdruck unterstrichen sind.]}
\endgroup{} unterstrichenen Gleichungen ganz weg.

III) Der konstante Teil von \(\delta r\) ist \(=[-aa(2g+\mathfrak A^{(0)})=]+\tfrac16aaB^{(0)}\)
\[
\text{[also]}\quad=-0{,}000\,9475.
\]

IV) Der Koeffizient von \(\cos iD\) [in \(\delta r\)] wird (weil \(i\) oben sowohl für positive als auch für negative Zahlen stand und nun auf die positiven beschränkt wird)
\[
\left[\frac{2aa\mathfrak A^{(i)}}{hh-1}=\right]\frac{2aa}{hh-1}\left(\frac ihA^{(i)}+\tfrac12B^{(i)}\right).
\]

\hypertarget{de-native-398}{}[In unserem Fall, \(\log n'=2{,}475\,8562\),] ergibt sich \(\log\theta=9{,}589\,5603\) [und damit der Teil von \(\delta r\):]
\[
\begin{aligned}
&+0{,}001\,0304\cos D&&-0{,}000\,0350\cos5D\\
&-0{,}003\,8023\cos2D&&-0{,}000\,0128\cos6D\\
&-0{,}000\,4206\cos3D&&-0{,}000\,0050\cos7D.\\
&-0{,}000\,1077\cos4D
\end{aligned}
\]

V) In \(\delta v\) wird der Koeffizient von \(\sin iD\)
\[
\begin{aligned}
&-\frac{4ai(1-\theta)}{ii(1-\theta)^2-1}\left(\frac1{1-\theta}A^{(i)}+\tfrac12B^{(i)}\right)\\
&+\frac a{i(1-\theta)}\left(\frac{3A^{(i)}}{1-\theta}+2B^{(i)}\right)
\end{aligned}
\]
[also in unserem Fall die entsprechenden Glieder:]
\[
\begin{aligned}
&-231''{,}94\sin D&&+3''{,}05\sin5D\\
&+496{,}68\sin2D&&+1{,}07\sin6D\\
&+44{,}15\sin3D&&+0{,}41\sin7D.\\
&+10{,}07\sin4D
\end{aligned}
\]

VI) Zur Bestimmung der von \(M\) und \(M'+D\) [abhängigen Glieder] dient folgende Untersuchung. [Bisher sind in \(\delta v\) die Integrationskonstanten aus Gleichung 11 unberücksichtigt geblieben. Sie können beliebig gewählt werden, da sie sich mit den elliptischen Elementen \(e\) und \(\tilde\omega\) vereinigen, und sollen so bestimmt werden, dass die von \(M\) und \(D+M'=M+\tilde\omega-\tilde\omega'\) abhängigen Glieder in \(\delta v\) verschwinden. Werden die Integrationskonstanten \(f_1\) und \(f_1'\) so eingeführt, dass die Konstante von \(\int rQ\sin V\mathord{.}\,n\,\mathrm{d}t\) gleich \(aaef_1+aae'f_1'\cos(\tilde\omega-\tilde\omega')\) und die aus \(\int rQ\cos V\mathord{.}\,n\,\mathrm{d}t\) entstehende Konstante gleich \(aae'f_1'\sin(\tilde\omega-\tilde\omega')\) wird, so ist der entsprechende Teil von \(\delta r\) unter Vernachlässigung der zweiten Potenzen der Exzentrizitäten
\[
\alpha)\qquad aaef_1\cos M+aae'f_1'\cos(M+\tilde\omega-\tilde\omega')
\]
und dadurch entsteht in \(\delta v\) der Teil
\[
\beta)\qquad-2aef_1\sin M-2ae'f_1'\sin(M+\tilde\omega-\tilde\omega').]
\]

Die [gesamten von \(M\) und \(D+M'\) abhängigen] Glieder einschließlich derer [\(\alpha\)], die sich aus den Konstanten ergeben, seien
\hypertarget{de-native-399}{}
\[
\text{in }\delta r\ .\, .\, .\, .\quad aaef\cos M+aae'f'\cos(M+\tilde\omega-\tilde\omega')
\]
[sodass also
\[
\begin{aligned}
f&=f_1-\tfrac1{24}B^{(0)}-\tfrac14\mathfrak B^{(0)}\\
f'&=f_1'-\tfrac14\mathfrak C^{(0)}.
\end{aligned}
\]

Damit ergibt sich der gesamte von den beiden Argumenten abhängige Teil
\[
\begin{aligned}
\text{in }\delta v\ .\, .\, .\, .\quad&-2a\{f-\tfrac16B^{(0)}-\tfrac12\mathfrak B^{(0)}+\tfrac14\beta^{(0)}\}e\sin M\\
&-2a\{f'-\tfrac12\mathfrak C^{(0)}+\tfrac14\gamma^{(0)}\}e'\sin(M+\tilde\omega-\tilde\omega').]
\end{aligned}
\]
Man bestimmt \(f,f'\) so, dass die Summe dieser Größen in \(\delta v\) verschwindet. So bleibt
\[
\begin{aligned}
\text{in }\delta r\ .\, .\, .\, .\quad&aae(\tfrac12\mathfrak B^{(0)}-\tfrac14\beta^{(0)}+\tfrac16B^{(0)})\cos M\\
&+aae'(\tfrac12\mathfrak C^{(0)}-\tfrac14\gamma^{(0)})\cos(M+\tilde\omega-\tilde\omega')
\end{aligned}
\]
oder
\[
\begin{aligned}
&aae(\tfrac5{12}B^{(0)}+\tfrac14C^{(0)})\cos M\\
&+aae'(\tfrac14A'-\tfrac14C')\cos(M+\tilde\omega-\tilde\omega')
\end{aligned}
\]
[und numerisch]
\[
-0{,}000\,0526\cos M\qquad+0{,}000\,0141\cos(M+\tilde\omega-\tilde\omega').
\]

[Diese beiden Glieder lassen sich zu einem zusammenfassen. Bezeichnet man sie vorübergehend mit
\[
b_1\cos M+b_2\cos(M+\tilde\omega-\tilde\omega')
\]
und bestimmt man die Konstanten \(c\) und \(C\) aus den Gleichungen
\[
\begin{aligned}
c\cos C&=b_1+b_2\cos(\tilde\omega-\tilde\omega')\\
c\sin C&=b_2\sin(\tilde\omega-\tilde\omega'),
\end{aligned}
\]
so erhalten sie die Form
\[
c\cos(M+C),
\]
numerisch] \(-0{,}000\,0633\cos(M+25^{0}\,56'\,46'').\)

VII) In \(\delta r\) wird der Koeffizient von \(\cos(iD+M)\), [der mit] \(aaeE^{(i)}\) [bezeichnet werden mag]
\[
\begin{aligned}
aaeE^{(i)}&=aae\left\{\frac{\mathfrak B^{(i)}}{hh+2h}+\tfrac12\mathfrak A^{(i)}\left(\frac1{h+2}-\frac{4h}{hh-1}+\frac3h\right)\right\}\\
&=\frac{aae}{h(h+2)}\left\{\begin{aligned}
&\tfrac12C^{(i)}-\tfrac12B^{(i)}-\frac{3A^{(i)}}{1-\theta}\\
&-2\mathfrak A^{(i)}\left(\frac{3+ih(h-1)}{hh-1}\right)
\end{aligned}\right\}\mathpunct{\cdot}
\end{aligned}
\]

VIII) In \(\delta r\) wird der Koeffizient von \(\cos((i+1)D+M')\), [der mit] \(aae'D^{(i)}\) \hypertarget{de-native-400}{}[bezeichnet werden mag]
\[
\begin{aligned}
aae'D^{(i)}&=\frac{aae'\mathfrak C^{(i)}}{hh+2h}\\
&=\frac{aae'}{hh+2h}\left\{\begin{aligned}
&\frac{i+1}{h+1}\bigl((2i+1)A^{(i+1)}-B^{(i+1)}\bigr)\\
&+(i+\tfrac12)B^{(i+1)}-\tfrac12C^{(i+1)}
\end{aligned}\right\}.
\end{aligned}
\]

[Auch hier unterscheiden sich die Argumente \(iD+M\) und \((i+1)D+M'\) nur um konstante Größen. Die Glieder lassen sich ebenfalls zu einem zusammenfassen. Setzt man ähnlich wie unter VI]
\[
\alpha\genfrac{}{}{0pt}{1}{\sin}{\cos}(x-A)+\beta\genfrac{}{}{0pt}{1}{\sin}{\cos}(x-B)
=f\genfrac{}{}{0pt}{1}{\sin}{\cos}(x-A+z),
\]
[so bestimmen sich \(f\) und \(z\) aus
\[
\begin{aligned}
\beta\sin(A-B)&=f\sin z\\
\alpha+\beta\cos(A-B)&=f\cos z.]
\end{aligned}
\]

IX) In \(\delta v\) wird der Koeffizient von \(\sin(iD+M)\)
\[
\begin{aligned}
&=ae\left\{\begin{aligned}
&-2(h+1)E^{(i)}+\frac{2\mathfrak B^{(i)}-\tfrac12\beta^{(i)}}{h+1}\\
&-(2h+1)\frac{\mathfrak A^{(i)}}{hh-1}
\end{aligned}\right\}\\
&=\frac{ae}{h+1}\left\{\begin{aligned}
&-2E^{(i)}-2\mathfrak A^{(i)}\frac{\tfrac12i(h-1)-3}{hh-1}\\
&+\frac{(i+1)A^{(i)}}{1-\theta}
\end{aligned}\right\}\mathpunct{\cdot}
\end{aligned}
\]

X) In \(\delta v\) wird der Koeffizient von \(\sin((i+1)D+M')\)
\[
\begin{aligned}
&=ae'\left\{-2(h+1)D^{(i)}+\frac{2\mathfrak C^{(i)}-\tfrac12\gamma^{(i)}}{h+1}\right\}\\
&=\frac{ae'}{h+1}\left\{\begin{aligned}
&-2D^{(i)}\\
&-\tfrac12\frac{i+1}{h+1}\bigl((2i+1)A^{(i+1)}-B^{(i+1)}\bigr)
\end{aligned}\right\}\mathpunct{\cdot}
\end{aligned}
\]
\par\medskip\centerline{\rule{.23\textwidth}{.35pt}}\medskip

\par\bigskip
\begin{center}\pdfbookmark[2]{8. Breitenstörungen}{de-ceres-008}[8.]\end{center}
\noindent\hspace*{\parindent}[Die Formeln für die Breitenstörungen wurden auf ähnliche Weise abgeleitet. In Notiz 2 diente die ungestörte Bahnebene als feste Fundamentalebene. Hier wurde die Ekliptik als feste Fundamentalebene angenommen. Es seien] \(I,I'\) die Tangenten der Neigungen und \(N,N'\) die aufst[eigenden] Knoten \(\AscendingNode\), [und] man setze
\[
\begin{gathered}
I\sin(v'-N)-I'\sin(v'-N')=\mathfrak I\sin(v'-\mathfrak N)\\[.7ex]
[I\cos(v'-N)-I'\cos(v'-N')=\mathfrak I\cos(v'-\mathfrak N)]
\end{gathered}
\]
so ist:

\SourceLeaf{401}XI) Säkulare Bewegung des Knotens
\[
=-\tfrac14antQ'\frac{\mathfrak I}{I}\cos(N-\mathfrak N).
\]

XII) Säkulare Zunahme der Neigung
\[
=-\tfrac14antQ'\mathfrak I\sin(N-\mathfrak N).
\]

XIII) Periodische Gleichungen der Breite
\[
\begin{aligned}
&=\frac{a\mathfrak I}{1-\theta\theta}\left(\frac a{a'a'}-\tfrac12Q^{(0)}\right)\sin(v'-\mathfrak N)\\[.7ex]
&\quad+\frac{a\mathfrak I}{2(1-\theta)}\left\{\begin{aligned}
&\sum_{2}^{\infty}\frac{Q^{(i)}}{i+1-(i-1)\theta}\frac{\sin(iD+v'-\mathfrak N)}{i-1}\\[.7ex]
&-\sum_{1}^{\infty}\frac{Q^{(i)}}{i-1-(i+1)\theta}\frac{\sin(iD-v'+\mathfrak N)}{i+1}
\end{aligned}\right\}\mathpunct{\cdot}
\end{aligned}
\]

[Die vollständigen numerischen Ergebnisse der vorstehenden Entwicklungen sind in \textsc{Zachs} Monatlicher Correspondenz, Band VI, S. 492—498, veröffentlicht.\refstepcounter{footnote}\hyperlink{de-ceres8-note}{\textsuperscript{*)}}]\begingroup
\makeatletter
\long\def\@makefntext#1{\noindent[*) #1}
\makeatother
\footnotetext{\hypertarget{de-ceres8-note}{}Band VI, S. 227—230.]}
\endgroup{}
\par\medskip\centerline{\rule{.24\linewidth}{.4pt}}\medskip

\clearpage
\SourceLeaf{402}\pdfbookmark[1]{II. Tafeln für die Störungen der Ceres}{de-ceres-tables-letters}
\begin{center}
{\large BRIEFWECHSEL.\par}
\bigskip
[II. TAFELN FÜR DIE STÖRUNGEN DER CERES.]\par
\bigskip
\textsc{Gauss} an \textsc{Olbers}, Braunschweig, 3. Dezember 1802.
\end{center}
\noindent\hspace*{\parindent}.\quad.\quad.\quad.\quad.\quad Ich berechne mir jetzt eine Tafel für die im \rlap{\kern.02em\raisebox{1.02em}{\rule{.2em}{.25pt}}}Nov. der M. C. a\rlap{\kern.35em\raisebox{1.02em}{\rule{.2em}{.25pt}}}ngezeigten Störungen der {\GaussGlyph{26B3}{GaussCeres.pdf}}. Dabei weiche ich in der Einrichtung zum Teil vom üblichen Verfahren ab. Die Tafeln für die nur von \(\text{\GaussGlyph{26B3}{GaussCeres.pdf}}-\text{\GaussWasy{88}}\) abhängigen Störungen der Länge und des Radiusvektors und die für die Breite sind schon fertig. Ich schreibe Ihnen darüber demnächst ausführlicher.\quad.\quad.\quad.\quad.\quad.

\begin{center}
\textsc{Gauss} an \textsc{Olbers}, Braunschweig, 21. Dezember 1802.
\end{center}
\noindent\hspace*{\parindent}.\quad.\quad.\quad.\quad.\quad Meine jetzt fertiggestellten Tafeln\refstepcounter{footnote}\hyperlink{de-ceresII-note}{[*)]}\begingroup
\makeatletter\long\def\@makefntext#1{\noindent[*) #1}\makeatother
\footnotetext{\hypertarget{de-ceresII-note}{}Band VI, Seite 235—243.]}
\endgroup{} für die Störungen der {\GaussGlyph{26B3}{GaussCeres.pdf}} durch {\GaussWasy{88}} werde ich noch in dieser Woche an \textsc{Zach} schicken. Sind sie für die M. C. noch zu umfangreich, so werde ich Ihnen eine Abschrift besorgen. Ihnen kann ich die Einrichtung mit ein paar Worten beschreiben. Bei der Länge bilden zunächst alle Gleichungen, deren Argument ein Vielfaches von \(\text{\GaussGlyph{26B3}{GaussCeres.pdf}}-\text{\GaussWasy{88}}\) ist, eine Tafel. Die Summe aller übrigen Gleichungen, die von der einfachen Exzentrizität abhängen, lässt sich durch \(A\sin(B-\text{\GaussGlyph{26B3}{GaussCeres.pdf}})\) ausdrücken, sodass \(A\) und \(B\) nur Funktionen von \(\text{\GaussGlyph{26B3}{GaussCeres.pdf}}-\text{\GaussWasy{88}}\) sind. Diese Größen \(A\) und \(B\) gibt eine zweite Tafel für alle Werte von \(\text{\GaussGlyph{26B3}{GaussCeres.pdf}}-\text{\GaussWasy{88}}\) von Grad zu Grad an. Ebenso kommen 2 Tafeln für den Radiusvektor und eine für die Breite hinzu, zusammen 5 Tafeln, da man sonst für alle von mir verwendeten Gleichungen 40 Tafeln oder doch an die 30 brauchen \SourceLeaf{403}würde, wenn man diejenigen wegließe, die nicht auf \(2''\) kommen. Mir wenigstens ist es \textls[180]{weit} leichter, diese einfachen trigonometrischen Rechnungen auszuführen, als so viele Argumente zu bilden, in so vielen Tafeln nachzuschlagen und so viele Additionen auszuführen. Man könnte den Gebrauch meiner Tafel leicht noch weiter erleichtern, wenn man zum Beispiel statt \(A\) gleich \(\log A\) aufnähme. Man könnte auch nach Belieben eine konstante Größe \(=2M\) wählen, die mindestens so groß wäre wie jeder Wert von \(A\), und \(\frac{A}{M}=\cos C\) setzen. Dadurch würde die Summe der von der Exzentrizität abhängigen Gleichungen
\[
=M\sin(B-C-\text{\GaussGlyph{26B3}{GaussCeres.pdf}})+M\sin(B+C-\text{\GaussGlyph{26B3}{GaussCeres.pdf}}).
\]
Man nähme dann in die Tafel für jeden Wert von \(\text{\GaussGlyph{26B3}{GaussCeres.pdf}}-\text{\GaussWasy{88}}\) die Werte von \(B-C\) und \(B+C\) auf und fügte noch eine Tafel hinzu, die \(M\sin\varphi\) für alle Werte von \(\varphi\) enthielte. — In meiner Tafel habe ich übrigens anstelle der Winkel \(B\) für
\[
\begin{array}{@{}l@{\quad}l@{}}
\text{die Länge}\quad\text{.\ .\ .\ .}&B-2(\text{\GaussGlyph{26B3}{GaussCeres.pdf}}-\text{\GaussWasy{88}})\\[3pt]
\left.\begin{array}{@{}l@{}}\text{den R. V.}\\\text{Breite}\end{array}\right\}\ \text{.\ .\ .}&B-3(\text{\GaussGlyph{26B3}{GaussCeres.pdf}}-\text{\GaussWasy{88}})
\end{array}
\]
die angegebenen Werte angesetzt oder der Summe der Gleichungen die Form
\[
\begin{array}{@{}l@{\quad}l@{}}
\text{für die Länge}\ \text{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}&A\sin(B'+\text{\GaussGlyph{26B3}{GaussCeres.pdf}}-2\text{\GaussWasy{88}})\\[4pt]
\text{für den R. V. und die Br.}\ \text{.\ .\ .\ .}&A\sin(B'+2\text{\GaussGlyph{26B3}{GaussCeres.pdf}}-3\text{\GaussWasy{88}})
\end{array}
\]
gegeben.

Dieses \(B'\) bleibt so stets innerhalb bestimmter Grenzen, wenn \(\text{\GaussGlyph{26B3}{GaussCeres.pdf}}-\text{\GaussWasy{88}}\) alle Werte durchläuft, während \(B\) in einer Periode von \(\text{\GaussGlyph{26B3}{GaussCeres.pdf}}-\text{\GaussWasy{88}}\) einen oder zwei Umläufe machen würde.\quad.\quad.\quad.\quad.\quad.

\begin{center}
\textsc{Gauss} an \textsc{Olbers}, Braunschweig, 4. Januar 1803.
\end{center}
\noindent\hspace*{\parindent}.\quad.\quad.\quad.\quad.\quad Mit meinen vorläufigen Tafeln der {\GaussGlyph{26B3}{GaussCeres.pdf}}-Störungen .\quad.\quad.\quad.\quad habe ich schon oft gerechnet und ihre vorzügliche \textls[180]{Bequemlichkeit} bestätigt gefunden. Aber mit den VIII. im Nov. der M. C. abgedruckten Elementen bin ich noch nicht recht zufrieden. Ich hatte dafür ausschließlich Meridianbeobachtungen verwendet, die durch diese Elemente sehr gut und viel besser als durch die\,\raisebox{.65ex}{.} VII. dargestellt wurden. Doch seit die ohne Tafeln so \SourceLeaf{404}beschwerlichen Berechnungen der Störungen kein Hindernis mehr waren, habe ich auch die letzten Beobachtungen von \textsc{Oriani} damit verglichen und zu meiner Verwunderung den Fehler merklich größer gefunden als bei den VII. Elementen. Die Rektaszensionen stimmen alle ziemlich gut, aber die Deklinationen sind recht einheitlich etwa \(40''\) zu klein. Daher setze ich den Längenfehler für den 5. Aug. im Mittel mit \(+18''\) und den Breitenfehler mit \(-37''\) an. Der Fehler der VII. Elemente ist nur etwa halb so groß. Mir scheint, dies bestätigt eine Meinung, die ich schon früher geäußert habe. Die Unsicherheit infolge der noch zu kurzen Dauer der Beobachtungen kann sich vorerst auf die Vorhersage der künftigen Bewegung nachteiliger auswirken als die Vernachlässigung der Störungen. Ich will daher die Elemente noch weiter verfeinern und möglichst genau an alle vorhandenen Beobachtungen anpassen. Fast alle dafür nötigen Rechnungen müsste ich ohnehin in diesem Jahr 1803 ausführen, um die künftigen Beobachtungen auswerten zu können. Die Arbeit ist also nicht vergeblich, obwohl sie zur Wiederauffindung am östlichen Himmel nicht unbedingt nötig ist. Dafür werden, denke ich, die von \textsc{Triesnecker} und \textsc{Bode} berechneten Ephemeriden hinreichend genau sein. — Was eine hohe Genauigkeit der Elemente noch verhindert, ist vor allem die kurze Dauer der Beobachtungen \textsc{Piazzi}s von 1801. Für eine genaue Bestimmung ist es, wenn sich die mittlere Bewegung wie hier nicht aus zeitlich weit auseinanderliegenden Beobachtungen ableiten lässt, \textls[180]{wesentlich}, 4 Beobachtungen \(A,B,C,D\) zu haben, die alle weit genug auseinanderliegen. Auch sollte das Intervall \(B,C\) möglichst viel größer sein als \(A,B\) und\,\raisebox{.8ex}{.} \(C,D\). Dafür muss man als \(A\) und \(B\) die ersten und letzten Beobachtungen von \textsc{Piazzi} nehmen, die nur 41 Tage auseinanderliegen. Man kann sich also einen viel höheren Grad an Genauigkeit versprechen, wenn man von \textsc{Piazzi}s Beobachtungen nur noch eine für \(A\) braucht (die man natürlich durch Vergleich mit den benachbarten genauer macht, als eine einzelne Beobachtung ist), also 1803
\[\textstyle
\text{wo man }\left\{\begin{array}{c}A\\B\\C\\D\end{array}\right\}
\text{ aus }\left\{\begin{array}{ll}
1801&\\
1802&\text{(oder \textsc{Zach}s Beob. vom 7. Dez. 1801)}\\
1802&\\
1803&
\end{array}\right.
\]
\SourceLeaf{405}nehmen kann. Eine wirklich hohe Genauigkeit darf man aber erst nach der {\GaussWasy{87}} von 1804 erhoffen, wenn man \(A,B,C,D\) aus ebenso vielen verschiedenen Jahren nehmen kann. 1806, wenn man 4 Oppositionen verwenden kann, wird man die Bahn der {\GaussGlyph{26B3}{GaussCeres.pdf}}, vielleicht mit Ausnahme der mittleren Bewegung, hoffentlich fast so genau kennen wie die Bahnen der übrigen Planeten. Bei der {\GaussGlyph{26B4}{GaussPallas.pdf}} wird alles ein Jahr länger dauern. — Finden wir aber einen der beiden Himmelskörper in einer älteren Beobachtung wieder, woran wir noch nicht verzweifeln wollen, so wird natürlich alles viel schneller gehen.\quad.\quad.\quad.\quad.\quad.

\begin{center}
\textsc{Gauss} an \textsc{Olbers}, Braunschweig, 1. März 1803.
\end{center}
\noindent\hspace*{\parindent}.\quad.\quad.\quad.\quad.\quad Meine Tafeln für die Störungen der {\GaussGlyph{26B3}{GaussCeres.pdf}} hätte ich Ihnen längst geschickt, wenn von \textsc{Zach} mir nicht geschrieben hätte, dass alles im Februarheft der M. C. erscheinen würde. Da der Platz darin wohl nicht ausgereicht hat, erhalten Sie sie mit meinem nächsten Brief. Ich habe mir auch die übrigen für die Bewegung der {\GaussGlyph{26B3}{GaussCeres.pdf}} nötigen Tafeln ohne großen Aufwand nur auf Minuten genau berechnet, eigentlich nur zum eigenen Gebrauch, um die erst kürzlich erhaltene Histoire Céleste durchzusehen. Ich habe sie bereits durchblättert und einige flüchtige Versuche angestellt. Ich verzweifle aber fast daran, die {\GaussGlyph{26B3}{GaussCeres.pdf}} darin zu finden, obwohl ich auf mehrere Tage gestoßen bin, an denen der Unterschied der Deklination nur einige Grade betrug. Auch diese Tafel schicke ich Ihnen demnächst. Beide Tafeln sind jedoch nur vorläufig. Nach Abschluss der diesjährigen Beobachtungen werden wir viel genauere Elemente haben, und dann wird es sich lohnen, die Störungen genauer und vollständiger zu berechnen und in die Tafeln aufzunehmen.\quad.\quad.\quad.\quad.\quad.

\begin{center}
\textsc{Gauss} an \textsc{Olbers}, Braunschweig, 8. April 1803.
\end{center}
\noindent\hspace*{\parindent}.\quad.\quad.\quad.\quad.\quad Hiermit schicke ich Ihnen die seit Langem versprochenen kleinen {\GaussGlyph{26B3}{GaussCeres.pdf}}- und {\GaussGlyph{26B4}{GaussPallas.pdf}}-Tafeln. Die eine noch ausstehende für die {\GaussGlyph{26B4}{GaussPallas.pdf}} erhalten Sie demnächst.\quad.\quad.\quad.\quad.\quad.

Erst in diesem Jahr werde ich zur weiteren Verbesserung der {\GaussGlyph{26B3}{GaussCeres.pdf}}-Elemente die Methode anwenden können, die dann auch für die fortlaufende Verfeinerung brauchbar sein wird. Bisher war es dafür zu früh. Da diese \SourceLeaf{406}Methode meiner Meinung nach ein wichtiger Teil des Ganzen ist, will ich mich der Bearbeitung des Ganzen zuwenden, wenn ich diesen Teil erst \textls[180]{praktisch} erprobt und, wie das gewöhnlich geschieht, in der Praxis vervollkommnet habe.\quad.\quad.\quad.\quad.\quad.

\begin{center}
\textsc{Gauss} an \textsc{Olbers}, Braunschweig, 25. Januar 1805.
\end{center}
\noindent\hspace*{\parindent}.\quad.\quad.\quad.\quad.\quad Meine neuen Elemente der Ceres .\quad.\quad.\quad.\quad.\quad sind die folgenden.
\begin{center}
\begingroup\small\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.25}
\begin{tabular}{r r r r}
 & Epoche & Aphel & Exzentrizität\\
1801 & \(77^0\ 17'\ \ 0''{,}1\) & \(326^0\ 19'\ 59''\) & \(0{,}078\ 4929\)\\
1802 & \(155\ \ 27\ \ 34{,}2\) & \(22\ \ \ 0\) & \(4871\)\\
1803 & \(233\ \ 38\ \ \ 8{,}3\) & \(24\ \ \ 2\) & \(4814\)\\
1804 & \(312\ \ \ 1\ \ 33{,}5\) & \(26\ \ \ 3\) & \(4757\)\\
1805 & \(30\ \ 12\ \ \ 7{,}7\) & \(28\ \ \ 4\) & \(4700\)
\end{tabular}\endgroup
\end{center}
\begin{center}
\begingroup\footnotesize\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.25}
\begin{tabular}{l@{\quad}r}
Logarithmus der großen Halbachse .\ .\ .\ .\ . & \(0{,}442\ 0004\)\\
Tägliche tropische Bewegung .\ .\ .\ .\ .\ .\ .\ .\ .\ . & \(771''{,}0524\)\\
\(\AscendingNode\) 1801 .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ . & \(80^0\ 54'\ 46''\)\\
Neigung 1801 .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ . & \(10^0\ 38'\ 13''\).
\end{tabular}\endgroup
\end{center}

Diese Elemente, die noch mit meinen alten Störungstafeln verbunden werden müssen, beruhen auf den 3 {\GaussWasy{87}} und den Beobachtungen \textsc{Piazzi}s von 1801. Allerdings lassen sich die \textls[180]{Breiten} in den 4 Jahren mit der gefundenen Säkularänderung von \(\AscendingNode\) und Neigung nicht darstellen (das Erstere bemerkte ich schon im vorigen Jahr). Um die Beobachtungen mit meinen Störungstafeln in Einklang zu bringen, muss ich
\begin{center}
\begin{tabular}{l l l}
dem Knoten & \(0''{,}243\) & tägl. Verschiebung\\
der Neigung & \(0''{,}025\) & tägl. Abnahme
\end{tabular}
\end{center}
zuweisen. Beide Werte sind viel größer, als sich aus der Rechnung ergibt. Das liegt zweifellos nur an der Unvollständigkeit der periodischen Gleichungen für den Radiusvektor und die Breite und wird sich künftig bei einer ausführlicheren Berechnung der Störungen zeigen.
\par\medskip\begin{center}\rule{.22\linewidth}{.4pt}\end{center}

\clearpage
\SourceLeaf{407}\pdfbookmark[1]{III. Zweite Methode. Mai–Juli 1805}{de-ceres-second-method}
\begin{center}
{\large BRIEFWECHSEL UND NACHLASS.\par}
\bigskip
[III. ZWEITE METHODE.]\par
[MAI—JULI 1805.]\par
\bigskip
[1.]\par
\medskip
\textsc{Gauss} an \textsc{Olbers}, Braunschweig, 10. Mai 1805.
\end{center}
\noindent\hspace*{\parindent}.\quad.\quad.\quad.\quad.\quad Die Methode, nach der ich die {\GaussGlyph{26B3}{GaussCeres.pdf}}-Störungen zu berechnen angefangen hatte, habe ich doch wieder aufgegeben. Die allzu vielen eintönigen mechanischen Rechnungen, die ich dabei vor mir sah, haben mich abgeschreckt. Selbst wenn alle Rechnungen, die ich anderen hätte übertragen können, von Herrn \textsc{Bessel} und Herrn von \textsc{Lindenau}\quad.\quad.\quad.\quad.\quad übernommen worden wären, wäre für mich noch mehr übrig geblieben, als meine Geduld hätte bewältigen können.

Ich habe indessen bereits eine andere Methode ersonnen, die ebenso weit führen kann wie jene, aber bei weitem weniger, wenn auch anspruchsvollere Arbeit erfordert. Ich bin bei ihrer Anwendung auf Ceres schon ein gutes Stück vorangekommen, vorerst allerdings nach einem eingeschränkteren Plan, da ich nur bis zu den 5. Potenzen der Exzentrizitäten von {\GaussWasy{88}} und {\GaussGlyph{26B3}{GaussCeres.pdf}} gehe. Diese Methode hat für mich umso mehr Reiz, als ich dabei viele, schon vor längerer Zeit angestellte, ziemlich tiefgehende Untersuchungen über besondere Arten transzendenter Funktionen gut verwenden kann. Ich werde versuchen, Ihnen in [der] Folge eine Vorstellung davon zu geben. Ich hoffe auch, alles so einrichten zu können, dass mir Unterstützung von anderer Seite die Arbeit erheblich erleichtert. Für meine diesmalige Rechnung für {\GaussGlyph{26B3}{GaussCeres.pdf}} kommt das zu spät (denn gerade in dem Teil, in dem Hilfe nötig wäre, bin ich selbst schon zu weit \SourceLeaf{408}vorgerückt). Wenn ich sie wiederhole, wird es aber möglich sein. Die Wiederholung wird nötig sein, da die erweiterten Störungsgleichungen zweifellos noch mit erheblichen Änderungen der Elemente selbst verbunden sein werden. Ebenso wäre Unterstützung möglich, wenn ich diese Arbeit einmal für {\GaussGlyph{26B4}{GaussPallas.pdf}} und {\GaussGlyph{26B5}{GaussJuno.pdf}} vornehme, wo sie beträchtlich umfangreicher sein wird.\quad.\quad.\quad.\quad.\quad.
\par\medskip
\begin{center}\rule{.30\linewidth}{.4pt}\end{center}

\par\bigskip\Needspace{9\baselineskip}
\pdfbookmark[2]{Zweite Methode, [2]}{de-ceres-second-2}
\begin{center}[2.]\end{center}
\begingroup\small
\noindent\hspace*{\parindent}[Zur Berechnung der Breitenstörungen soll die ungestörte Bahn der Ceres als Fundamentalebene gewählt werden. Zunächst ist also die gegenseitige Lage der Bahnen von {\GaussGlyph{26B3}{GaussCeres.pdf}} und {\GaussWasy{88}} zu berechnen\refstepcounter{footnote}\hyperlink{de-ceresIII2-note}{\textsuperscript{*)}}\begingroup
\makeatletter\long\def\@makefntext#1{\noindent[*) #1}\makeatother
\footnotetext{\hypertarget{de-ceresIII2-note}{}Siehe Art. 15 der weiter unten abgedruckten Exposition d’une nouvelle méthode de calculer les perturbations planétaires oder die etwas ausführlichere Darstellung bei der Berechnung der Pallasstörungen.]}
\endgroup{}.

Bezeichnen \(N\) und \(N'\) die Längen der aufsteigenden Knoten beider Bahnen und nimmt man an, dass
\[
\begin{array}{@{}r@{\;}l@{\qquad}r@{\;}l@{}}
i=&10^{0}37'54''&i'=&1^{0}18'51''\\
N=&80\ 57\ 43&N'=&98\ 26\ 27,
\end{array}
\]
so ergibt sich:
\[
\text{Neigung beider Bahnen}=\mathrm{J}=9^{0}23'11'',\qquad \log\sin\mathrm{J}=9{,}2124316,
\]
Länge des aufsteigenden Knotens der {\GaussGlyph{26B3}{GaussCeres.pdf}}-Bahn auf der {\GaussWasy{88}}-Bahn:
\[
\begin{array}{@{}c@{\;}c@{\;}c@{\;}l@{\quad}l@{}}
\text{gezählt}&\text{in}&\text{der}&\text{{\GaussGlyph{26B3}{GaussCeres.pdf}}-Bahn:}&78^{0}32'26''\\
\text{»}&\text{»}&\text{»}&\text{{\GaussWasy{88}}-Bahn:}&\AscendingNode=78^{0}34'38''.
\end{array}
\]

Schreibt man in der Gleichung \(*\) für \(\theta\) (S. 381) statt der Länge \(v\) die wahre Anomalie \(V\), so wird
\[
\theta=\frac{\mu a}{\BareRoot{(1-ee)}}
\left\{\begin{aligned}
&\cos V\!\int r\left(\frac{\mathrm{d}R}{\mathrm{d}z}\right)\sin V.n\,\mathrm{d}t\\
&-\sin V\!\int r\left(\frac{\mathrm{d}R}{\mathrm{d}z}\right)\cos V.n\,\mathrm{d}t
\end{aligned}\right\}.
\]
Nun ist (vgl. S. 378)
\[
\begin{gathered}
\left(\frac{\mathrm{d}R}{\mathrm{d}z}\right)=z'\left(\frac{1}{r'^{3}}-\frac{1}{\mathfrak{R}^{3}}\right)\mathpunct{\raisebox{.45ex}{,}}\qquad
\mathfrak{R}=\BareRoot{(rr+r'r'-2rr'\cos w)}.
\end{gathered}
\]

Bezeichnen \(l\) und \(b\) die heliozentrische Länge und Breite der Ceres, bezogen auf die {\GaussWasy{88}}-Bahn als Fundamentalebene, und \(v'\) die wahre Länge des {\GaussWasy{88}} in seiner Bahn, so gilt
\[
\cos w=\cos b\cos(v'-l).
\]

Setzt man
\[
\begin{array}{@{}l@{\qquad}l@{}}
l=v+\delta&D=\text{\GaussWasy{88}}-\text{\GaussGlyph{26B3}{GaussCeres.pdf}}\\
v=\text{\GaussGlyph{26B3}{GaussCeres.pdf}}+\varepsilon&\alpha=\varepsilon+\delta,\\
v'=\text{\GaussWasy{88}}+\varepsilon'&
\end{array}
\]
wobei \(v\) die wahre Länge der {\GaussGlyph{26B3}{GaussCeres.pdf}} in ihrer Bahn, \(\delta\) bis auf das Vorzeichen die Reduktion dieser Länge auf die {\GaussWasy{88}}-Bahn, {\GaussGlyph{26B3}{GaussCeres.pdf}} und {\GaussWasy{88}} die mittleren Längen sowie \(\varepsilon=\text{Mittelpunktsgl. {\GaussGlyph{26B3}{GaussCeres.pdf}}}\) und \(\varepsilon'=\text{Mittelpunktsgl. {\GaussWasy{88}}}\) sind, so ergibt sich
\[
\cos w=\cos b\cos(D+\varepsilon'-\alpha).
\]
\SourceLeaf{409}Also
\[
\frac{1}{\mathfrak{R}^{3}}=\frac{1}{(rr+r'r'-2rr'\cos b\cos(D+\varepsilon'-\alpha))^{\frac{8}{2}}}\mathpunct{\cdot}
\]

Dieser Ausdruck lässt sich in die Reihe
\[
\frac{2}{\mathfrak{R}^{3}}=\tfrac12 Q+Q'\cos(D+\varepsilon'-\alpha)+Q''\cos2(D+\varepsilon'-\alpha)+\ldots
\]
entwickeln, und
\[
\begin{aligned}
1)\quad\frac{2}{\mathfrak{R}^{3}}-\frac{2}{r'^{3}}={}&\tfrac12 Q^{(0)}+Q'\cos(D+\varepsilon'-\alpha)\\
&+Q''\cos2(D+\varepsilon'-\alpha)+\ldots
\end{aligned}
\]
setzen, wobei die \(Q^{(i)}\) Funktionen von \(r\), \(r'\) und \(\cos b\) sind und \(Q^{(0)}=Q-\frac{4}{r'^{3}}\) gilt.

Ferner ist
\[
z'=r'\sin\mathrm{J}\sin(v'-\AscendingNode)=r'\sin\mathrm{J}\sin(\text{\GaussWasy{88}}+\varepsilon'-\AscendingNode);
\]
folglich wird der Ausdruck für \(\theta\):
\[
\begin{aligned}
2)\,\theta={}&-\frac{\mu a\sin\mathrm{J}}{4\BareRoot{(1-ee)}}\Biggl\{\pm\genfrac{}{}{0pt}{}{\cos}{\sin}V\!\int rr'\genfrac{}{}{0pt}{}{\sin}{\cos}V.\\
&\left\{\begin{array}{@{}l@{\,}l@{}}
Q'\sin(\text{\GaussGlyph{26B3}{GaussCeres.pdf}}+\alpha-\AscendingNode)&\\[3pt]
+Q^{(0)}\sin(D+\text{\GaussGlyph{26B3}{GaussCeres.pdf}}+\varepsilon'-\AscendingNode)&-Q''\sin(D-\text{\GaussGlyph{26B3}{GaussCeres.pdf}}+\varepsilon'-2\alpha+\AscendingNode)\\[3pt]
+Q'\sin(2D+\text{\GaussGlyph{26B3}{GaussCeres.pdf}}+2\varepsilon'-\alpha-\AscendingNode)&-Q'''\sin(2D-\text{\GaussGlyph{26B3}{GaussCeres.pdf}}+2\varepsilon'-3\alpha+\AscendingNode)\\[3pt]
+Q''\sin(3D+\text{\GaussGlyph{26B3}{GaussCeres.pdf}}+3\varepsilon'-2\alpha-\AscendingNode)&-Q^{\mathrm{V}}\sin(3D-\text{\GaussGlyph{26B3}{GaussCeres.pdf}}+3\varepsilon'-4\alpha+\AscendingNode)\\[3pt]
+\ldots&-\ldots
\end{array}\right\}n\,\mathrm{d}t
\end{aligned}
\]
wobei unter der Abkürzung \(\displaystyle\pm\genfrac{}{}{0pt}{}{\cos}{\sin}\) und entsprechend \(\displaystyle\genfrac{}{}{0pt}{}{\sin}{\cos}\) die Summe dieser \textls[180]{beiden} Glieder zu verstehen ist.]
\par\endgroup
\begin{center}\rule{.30\linewidth}{.4pt}\end{center}

\par\bigskip\Needspace{9\baselineskip}
\pdfbookmark[2]{Zweite Methode, [3]}{de-ceres-second-3}
\begin{center}[3.]\end{center}
\begingroup\small
\noindent\hspace*{\parindent}[Der Ausdruck unter dem Integralzeichen ist eine periodische Funktion der beiden Argumente {\GaussGlyph{26B3}{GaussCeres.pdf}} und {\GaussWasy{88}} beziehungsweise der beiden mittleren Anomalien \(M\) und \(M'\) und lässt sich in eine Reihe nach deren Vielfachen entwickeln. Diese Entwicklung wurde für jedes Glied einzeln nach der in der Theoria interpolationis methodo nova tractata vorbereiteten Methode\refstepcounter{footnote}\hyperlink{de-ceresIII3-note}{\textsuperscript{*)}}\begingroup
\makeatletter\long\def\@makefntext#1{\noindent[*) #1}\makeatother
\footnotetext{\hypertarget{de-ceresIII3-note}{}Band III, Seite 265. Vgl. auch die Entwicklungen bei den Störungen der Pallas.]}
\endgroup{} vorgenommen und soll hier als Beispiel für das Glied
\[
3)\quad \mathrm{const.}\,rr'Q''\sin(3D+\text{\GaussGlyph{26B3}{GaussCeres.pdf}}+3\varepsilon'-2\alpha-\AscendingNode),\qquad
\text{wo }\mathrm{const.}=\frac{\mu a\sin\mathrm{J}}{4\BareRoot{(1-ee)}.\sin i}\mathpunct{\raisebox{.45ex}{,}}
\]
\[
\text{numerisch}\qquad\log\mathrm{const.}=2{,}073\ 9541\text{ in Bogensekunden,}
\]
mitgeteilt werden. Für diese Entwicklung wurde der Kreisumfang in 10 Teile geteilt. Die numerischen Werte der zu entwickelnden Funktionen wurden für \(M\) beziehungsweise \(M'=\pm18^{0},\ \pm54^{0},\ \pm90^{0},\ \pm126^{0},\ \pm162^{0}\) berechnet, wobei \(M\) und \(M'\) vom Aphel aus gezählt werden. Um die weiter unten in Art. 2 der ersten Rechnung der allgemeinen Störungen der Pallas angegebenen Formeln verwenden zu können, setzt man vorübergehend \(m=90^{0}-M\). Will man eine Funktion \(T\) in die Reihe
\SourceLeaf{410}
\[
\begin{aligned}
T={}&\begin{aligned}[t]&\alpha_0+\alpha_1\cos m+\alpha_2\cos2m+\ldots\\&+\beta_1\sin m+\beta_2\sin2m+\ldots\end{aligned}\\[4pt]
={}&\begin{aligned}[t]&\alpha_0-\beta_1\cos M-\alpha_2\cos2M+\ldots\\&+\alpha_1\sin M-\beta_2\sin2M-\ldots\end{aligned}
\end{aligned}
\]
entwickeln, und sind
\[
\begin{aligned}
\text{für die Werte }m={}&0,\ 36^{0},\ 72^{0},\ \ldots\ 288^{0},\ 324^{0}\\
T={}&A_0,\ A_1,\ A_2,\ \ldots\ A_8,\ A_9
\end{aligned}
\]
gegeben, so gilt nach den dort entwickelten Formeln
\[
10\alpha_0=A_0+A_2+A_4+A_6+A_8-(A_1+A_3+A_5+A_7+A_9)
\]
\[
\left.\begin{aligned}
5\alpha_n={}&A_0-A_5+(A_1+A_9-A_4-A_6)\cos na\\
&+(A_2+A_8-A_3-A_7)\cos2na\\[3pt]
5\beta_n={}&(A_1-A_9+A_4-A_6)\sin na\\
&+(A_2-A_8+A_3-A_7)\sin2na
\end{aligned}\right\}\quad n\text{ ungerade}
\]
\[
\left.\begin{aligned}
5\alpha_n={}&A_0+A_5+(A_1+A_9+A_4+A_6)\cos na\\
&+(A_2+A_8+A_3+A_7)\cos2na\\[3pt]
5\beta_n={}&(A_1-A_9-A_4+A_6)\sin na\\
&+(A_2-A_8-A_3+A_7)\sin2na
\end{aligned}\right\}\quad n\text{ gerade}
\]
\[
a=36^{0}.
\]

Das zu entwickelnde Glied 3) wurde nun wie folgt zerlegt:
\[
\begin{aligned}
&rr'Q''\sin(3D+\text{\GaussGlyph{26B3}{GaussCeres.pdf}}+3\varepsilon'-2\alpha-\AscendingNode)=\\
&\quad r'\cos3\varepsilon'\left\{\begin{aligned}&r\cos2\alpha.\,Q''\sin(3D+\text{\GaussGlyph{26B3}{GaussCeres.pdf}}-\AscendingNode)\\&-r\sin2\alpha.\,Q''\cos(3D+\text{\GaussGlyph{26B3}{GaussCeres.pdf}}-\AscendingNode)\end{aligned}\right\}\\[4pt]
&\quad+r'\sin3\varepsilon'\left\{\begin{aligned}&r\cos2\alpha.\,Q''\cos(3D+\text{\GaussGlyph{26B3}{GaussCeres.pdf}}-\AscendingNode)\\&+r\sin2\alpha.\,Q''\sin(3D+\text{\GaussGlyph{26B3}{GaussCeres.pdf}}-\AscendingNode)\end{aligned}\right\}
\end{aligned}
\]
und zunächst wurden die Ausdrücke \(\displaystyle r\genfrac{}{}{0pt}{}{\cos}{\sin}2\alpha.\,Q''\) für alle Wertepaare
\[
M\text{ bzw. }M'=\pm18^{0},\ \pm54^{0},\ \pm90^{0},\ \pm126^{0},\ \pm162^{0}
\]
berechnet.]
\par\endgroup
\begin{center}\rule{.30\linewidth}{.4pt}\end{center}

\clearpage
\par\bigskip\Needspace{9\baselineskip}
\pdfbookmark[2]{Zweite Methode, [4]}{de-ceres-second-4}
\begin{center}[4.]\end{center}
\begingroup\small
\noindent\hspace*{\parindent}[Zur Berechnung der \(Q^{(i)}\) verwendet man die bereits auf S. 385 angewandte Methode. Man setzt
\[
4)\qquad \mathfrak{R}\mathfrak{R}=\frac{rr'\cos b}{\beta}(1+\beta\beta-2\beta\cos(D+\varepsilon'-\alpha)),
\]
wobei
\[
\beta=\frac{\BareRoot{(rr+r'r'+2rr'\cos b)}-\BareRoot{(rr+r'r'-2rr'\cos b)}}{\BareRoot{(rr+r'r'+2rr'\cos b)}+\BareRoot{(rr+r'r'-2rr'\cos b)}}\mathpunct{\raisebox{.45ex}{;}}
\]
Sobald man also für ein Wertepaar von \(M,M'\) die Größen \(r,r',\cos b\) und daraus \(\beta\) berechnet hat, ergeben sich die entsprechenden Werte der \(Q^{(i)}\) nach dem auf Seite 385 angegebenen Verfahren mit den nötigen Anpassungen, die sich aus der Form der Gleichungen 1 und 4 ergeben. Auch \(\alpha\) berechnet man nach bekannten Formeln. So erhält man für unser Beispiel unter der Annahme
\[
\begin{aligned}
\log a&=0{,}442\ 0004&\log a'&=0{,}716\ 2304\\
\log e&=8{,}894\ 7674&\log e'&=8{,}682\ 7554
\end{aligned}
\]
\[
\text{Aphel}=\tilde\omega=326^{0}\,24'\,2''
\]
\SourceLeaf{411}z. B. für \(M'=\pm18^{0}\):
\[
\log r'=0{,}735\ 7693\qquad \varepsilon'=-1^{0}\,36'\,46''{,}36
\]
\begingroup\footnotesize\setlength{\arraycolsep}{2pt}
\[

\]
\endgroup
woraus man nach den obigen Interpolationsformeln erhält
\[
\begin{aligned}
\mathrm{const.}\,r\cos2\alpha.\,Q''={}&1{,}1961+0{,}3761\cos M\ .\ .\ .\ .\\
&\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\\
\mathrm{const.}\,r\sin2\alpha.\,Q''={}&.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\\
&\quad-0{,}3770\sin M-\ldots,
\end{aligned}
\]
wobei nur die größten Glieder berechnet sind. Dieselbe Rechnung ist für die übrigen Werte von \(M'\) auszuführen. Berücksichtigt man nur die größten Glieder, erhält man
\[
%
\]

Für die Größe
\[
\begin{aligned}
&\mathrm{const.}\,r\cos2\alpha.\,Q''\cos(3D+\text{\GaussGlyph{26B3}{GaussCeres.pdf}}-\AscendingNode)\\
&+\mathrm{const.}\,r\sin2\alpha.\,Q''\sin(3D+\text{\GaussGlyph{26B3}{GaussCeres.pdf}}-\AscendingNode)
\end{aligned}
\]
gelten dieselben Werte wie oben, wobei anstelle von \(\sin(3D+\text{\GaussGlyph{26B3}{GaussCeres.pdf}}-\AscendingNode)\) und \(\sin(3D+\text{\GaussGlyph{26B3}{GaussCeres.pdf}}-\AscendingNode+M)\) die entsprechenden Kosinuswerte einzusetzen sind.

\SourceLeaf{412}Die vorigen Ausdrücke sind schließlich mit \(r'\cos3\varepsilon'\) beziehungsweise \(r'\sin3\varepsilon'\) zu multiplizieren. Man erhält:
\begingroup\footnotesize\setlength{\arraycolsep}{4pt}
\[

\]
\endgroup
\end{landscape}

Interpoliert man danach noch nach dem Argument \(M'\), so erhält man die Hauptglieder der Entwicklung:
\[
\begin{aligned}
&r'\cos3\varepsilon'\left\{\begin{aligned}&\mathrm{const.}\,r\cos2\alpha.\,Q''\sin(3D+\text{\GaussGlyph{26B3}{GaussCeres.pdf}}-\AscendingNode)\\&-\mathrm{const.}\,r\sin2\alpha.\,Q''\cos(3D+\text{\GaussGlyph{26B3}{GaussCeres.pdf}}-\AscendingNode)\end{aligned}\right\}=\\
&\quad(8''{,}2112-2''{,}1246\cos M')\sin(3D+\text{\GaussGlyph{26B3}{GaussCeres.pdf}}-\AscendingNode)\\
&\quad+(2''{,}6312-0''{,}7243\cos M')\sin(3D+\text{\GaussGlyph{26B3}{GaussCeres.pdf}}-\AscendingNode+M)
\end{aligned}
\]
\[
\begin{aligned}
&r'\sin3\varepsilon'\left\{\begin{aligned}&\mathrm{const.}\,r\cos2\alpha.\,Q''\cos(3D+\text{\GaussGlyph{26B3}{GaussCeres.pdf}}-\AscendingNode)\\&+\mathrm{const.}\,r\sin2\alpha.\,Q''\sin(3D+\text{\GaussGlyph{26B3}{GaussCeres.pdf}}-\AscendingNode)\end{aligned}\right\}=\\
&\quad-2''{,}3726\sin M'.\cos(3D+\text{\GaussGlyph{26B3}{GaussCeres.pdf}}-\AscendingNode)\\
&\quad-0''{,}7592\sin M'.\cos(3D+\text{\GaussGlyph{26B3}{GaussCeres.pdf}}-\AscendingNode+M)
\end{aligned}
\]

Die Summe dieser beiden Ausdrücke ergibt die Entwicklung des Gliedes 3).]
\par\endgroup
\begin{center}\rule{.30\linewidth}{.4pt}\end{center}

\par\bigskip\Needspace{9\baselineskip}
\pdfbookmark[2]{Zweite Methode, [5]}{de-ceres-second-5}
\begin{center}[5.]\end{center}
\begingroup\small
\noindent\hspace*{\parindent}[Nachdem auf diese Weise alle Glieder des Ausdrucks 2) auf die Form
\[
A\sin(iD\pm\text{\GaussGlyph{26B3}{GaussCeres.pdf}}\mp\AscendingNode+kM-k'M')
\]
gebracht sind, wird das entsprechende
\[
\begin{aligned}
&5)\qquad\text{Glied in }\frac{\theta}{\sin i}=\\
&\quad-A\cos V\int\sin V.\sin(iD\pm\text{\GaussGlyph{26B3}{GaussCeres.pdf}}\mp\AscendingNode+kM-k'M')\,n\,\mathrm{d}t\\
&\quad+A\sin V\int\cos V.\sin(iD\pm\text{\GaussGlyph{26B3}{GaussCeres.pdf}}\mp\AscendingNode+kM-k'M')\,n\,\mathrm{d}t.
\end{aligned}
\]

Der nächste Schritt besteht darin, \(\displaystyle\genfrac{}{}{0pt}{}{\sin}{\cos}V\) nach Vielfachen von \(M\) zu entwickeln. Auch dies kann durch Interpolation geschehen. Man erhielt
\[
\begin{aligned}
\cos V&=0{,}07848+0{,}99308\cos M-0{,}07784\cos2M\quad\text{usw.}\\
\sin V&=\phantom{0{,}07848+}0{,}99461\sin M-0{,}07792\sin2M\quad\text{usw.}
\end{aligned}
\]

Nach dem Ausmultiplizieren mit diesen Größen unter den Integralzeichen in 5) lässt sich die Integration unmittelbar ausführen. Durch erneute Multiplikation mit \(\cos V\) beziehungsweise \(\sin V\) erhält man das entsprechende Glied in \(\theta\). Für das oben als Beispiel verwendete Glied 3) ergab sich so:
\SourceLeaf{413}
\[
\begin{aligned}
&-27''{,}47\sin(3D+\text{\GaussGlyph{26B3}{GaussCeres.pdf}}-\AscendingNode)\\
&-\phantom{2}4''{,}56\sin(3D+\text{\GaussGlyph{26B3}{GaussCeres.pdf}}-\AscendingNode+M)\\
&+\phantom{2}2''{,}26\sin(3D+\text{\GaussGlyph{26B3}{GaussCeres.pdf}}-\AscendingNode-M)\\
&+\phantom{2}2''{,}81\sin(3D+\text{\GaussGlyph{26B3}{GaussCeres.pdf}}-\AscendingNode+M').
\end{aligned}
\]

Die gesamten numerischen Ergebnisse finden sich im folgenden Brief. Daraus geht auch hervor, wie Glieder, deren Argumente sich nur um konstante Größen unterscheiden, zu einem einzigen zusammengefasst wurden.]
\par\endgroup
\begin{center}\rule{.30\linewidth}{.4pt}\end{center}

\par\bigskip\Needspace{9\baselineskip}
\pdfbookmark[2]{Zweite Methode, [6], Olbers, 2. Juli 1805}{de-ceres-second-6}
\begin{center}[6.]\par\medskip
\textsc{Gauss} an \textsc{Olbers}, Braunschweig, 2. Juli 1805.
\end{center}
\noindent\hspace*{\parindent}. . . . .\quad Mit meiner Rechnung der Störungen der {\GaussGlyph{26B3}{GaussCeres.pdf}} bin ich leider noch nicht fertig. Zum Teil habe ich nicht durchgehend daran gearbeitet, zum Teil hat sie mir weit mehr Mühe gemacht, als ich zuvor glaubte, hier und da wohl mehr als nötig. Aber wie man eine Methode am zweckmäßigsten einsetzt, lernt man erst bei ihrer Anwendung. Mit den Breitenstörungen hatte ich angefangen. Bei meiner ersten Rechnung hatte ich alles übergangen, was von den Exzentrizitäten abhing. \textsc{Oriani} hatte nur ein einziges Glied mitgenommen. Nun habe ich alle Gleichungen berücksichtigt, die ich über \(1''\) fand. Darunter sind auch ein paar, die vom Produkt der Exzentrizitäten abhängen, also (da in alle Breitengleichungen ohnehin die Neigung eingeht) von der Ordnung 3 sind. Von dieser Arbeit habe ich nun gewissermaßen auch schon Früchte geerntet. Sie erinnern sich, dass ich mich schon seit 1803 darüber beklagt habe, dass sich die Breiten in der {\GaussWasy{87}} von 1803 mit denen von 1801 nach der aus der Theorie bestimmten Bewegung des \(\AscendingNode\) nicht mehr vereinbaren ließen und dass ich gezwungen war, den \(\AscendingNode\) 1803 um \(3'\) weiterzurücken. Ebenso stimmte in der {\GaussWasy{87}} von 1804 die Breite nicht mit der von 1802 überein. Die Neigung musste weit stärker verringert werden, als die Theorie angab.

Bei meinen neuesten Elementen musste ich dem \(\AscendingNode\) eine tägliche tropische Bewegung von \(0''{,}241\) und der Neigung eine tägliche Abnahme von \(0''{,}0243\) geben, um die Beobachtungen in Einklang zu bringen, sodass
\begin{center}\small

\end{center}

\SourceLeaf{414}Zu meiner großen Freude ist dies nun nicht mehr nötig, und die Beobachtungen stimmen jetzt mit den neuen Breitengleichungen und Säkularbewegungen recht gut überein. Die an sich unbedeutenden verbleibenden Differenzen von ein paar Bogensekunden lassen sich recht gut dadurch erklären, dass die verwendeten Radiusvektoren noch verbessert werden müssen, da die Störungsgleichungen noch nicht vollständig angewandt wurden. Hier sind die Breitenstörungen:
\begin{center}\small
%
\par\smallskip
\(\AscendingNode\) Länge des aufst. Knotens der {\GaussGlyph{26B3}{GaussCeres.pdf}} auf der {\GaussWasy{88}}-Bahn \(=78^{0}\,35'\)
\end{center}
\begin{center}\small
%
\]
\endgroup

Hiermit ist \textsc{Orianis} Rechnung im Dezember 1802 der M. C. zu vergleichen. Alle rot unterstrichenen\HistoricalNoteEight{Die Striche sind im Abdruck wiedergegeben worden.]} Gleichungen hat er übergangen. Der numerische Wert ist
\begin{center}\small
\setlength{\tabcolsep}{6pt}
%
\end{center}

Daraus ist klar, dass die Vernachlässigung der Gleichungen B der alleinigen Verwendung von A jeden Wert nahm.
\begin{center}\rule{.30\linewidth}{.4pt}\end{center}

\par\bigskip\Needspace{8\baselineskip}
\pdfbookmark[1]{Störungen der Ceres: Bemerkungen}{de-ceres-bemerkungen}
\SourceLeaf{416}
\begin{center}BEMERKUNGEN.\end{center}
\begingroup\small
\noindent\hspace*{\parindent}Die Notiz [2] des Abschnitts I stammt aus einem Heftchen mit dem Titel Schedae, die Notizen [3]---[7] aus einem Handbuch. Wegen der fragmentarischen Beschaffenheit der Originale musste die Bearbeitung recht frei ausfallen. Das genannte Handbuch enthält auch die erste numerische Rechnung der Störungen nach den in [7] angegebenen Formeln. Ihre Ergebnisse sind in \textsc{Zachs} Monatlicher Correspondenz, Bd. VI (Werke, Bd. VI, S. 225), abgedruckt. Auf der Grundlage dieser Störungen hat \textsc{Gauss} die Elemente erneut verbessert (Bd. VI, S. 228 und Notiz [1]) und dann mit den verbesserten Elementen die Störungen neu berechnet. Diese letzte Rechnung findet sich auf einigen zusammengehefteten Blättern mit dem Titel »Praktische Anweisung zur Berechnung der Störungen«. Sie enthalten eingangs auch eine Zusammenstellung der verwendeten Formeln einschließlich derjenigen für die Breitenstörungen (Notiz [8]). Diese hatte \textsc{Gauss} in der ersten Rechnung beiseitegelassen. Ihre Herleitung wurde nicht gefunden. Die Ergebnisse der zweiten Rechnung sind in \textsc{Zachs} Monatlicher Correspondenz, Bd. VI (Werke, Bd. VI, S. 228---229), abgedruckt. \textsc{Gauss} setzte die Jupitermasse gleich \(\dfrac{1}{1067{,}09}\) (nach \textsc{Laplace}).

Die unter II abgedruckten Briefstellen beziehen sich auf die Tafeln, die \textsc{Gauss} im Anschluss an die genannten Rechnungen erstellt und in \textsc{Zachs} Monatlicher Correspondenz, Bd. VII (Werke, Bd. VI, S. 235---243), veröffentlicht hat.

Zwischen den beiden Briefen an \textsc{Olbers} vom 25. Januar und 10. Mai 1805 (oder früher) begann \textsc{Gauss}, seine erste Methode auf die zweiten Potenzen der Exzentrizitäten auszudehnen. Der Beginn dieser Entwicklungen findet sich ebenfalls im genannten Handbuch. Wegen ihres Umfangs gab \textsc{Gauss} sie jedoch sehr bald wieder auf. Darauf folgte die Rechnung nach der zweiten, unter III mitgeteilten Methode. Vgl. hierzu den Brief an \textsc{Olbers} vom 10. Mai 1805.

Bei dieser zweiten Methode wandte \textsc{Gauss} bereits die spätere \textsc{Hansen}sche Entwicklung der Störungsfunktion durch Interpolation an (vgl. \textsc{Gauss} an \textsc{Hansen}, 11. März 1843). Die Methode bildet auch die Grundlage der späteren Rechnung der Pallasstörungen. Von ihr ließen sich im selben Handbuch nur die numerischen Rechnungen finden, anhand derer die Entwicklungen rekonstruiert wurden. Da die Notizen [2]---[5] somit ganz neu verfasst wurden, sind sie in Petitsatz gedruckt. Aus dem Original stammen nur auf S. 402 die Werte von \(N\), \(\sin J\), \(\AscendingNode\) und die Erklärung der Bedeutung von \(\alpha,\varepsilon,\varepsilon'\), auf S. 403 die Gleichung 2) und der Wert der Konstanten bei Gleichung 3) sowie auf S. 405---407 die numerischen Werte mit Ausnahme derer auf S. 405, Zeile 9---5 von unten, und der Faktoren von \(\cos(3D+\text{\GaussGlyph{26B3}{GaussCeres.pdf}}-\AscendingNode+M)\) auf S. 406, Zeile 11---15, die ergänzt wurden. \textsc{Gauss} hat hier nur die Breitenstörungen berechnet. Von der Anwendung auf die Störungen des Radiusvektors und der Länge fand sich nur der allererste Anfang. \textsc{Gauss} ging dann zur Bearbeitung der Pallasstörungen über. Die Ergebnisse finden sich im Brief an \textsc{Olbers} vom 2. Juli 1805. Sie wurden damals nicht abgedruckt.

Im Ganzen tragen \textsc{Gauss}’ Arbeiten über Ceres den Charakter von Vorarbeiten zu seinen ausgedehnten Untersuchungen über Pallas. Das erklärt, warum manche Punkte dort ausführlicher bearbeitet sind als hier.

Man vergleiche auch die bereits in Bd. VI abgedruckten einzelnen Mitteilungen über den Fortgang von \textsc{Gauss}’ Untersuchungen. An mehreren Stellen wurden kleinere Unrichtigkeiten berichtigt.
\par\nobreak\smallskip
{\raggedleft\textsc{Brendel}.\par}
\nobreak\smallskip
{\centering\rule{.38\linewidth}{.4pt}\par}
\endgroup

\clearpage
\thispagestyle{empty}
\SourceLeaf{417}\pdfbookmark[0]{Störungen der Pallas}{de-pallas}\hypertarget{de-pallas}{}\zlabel{de-pallas}
\vspace*{1.6in}
\begin{center}{\Large STÖRUNGEN DER PALLAS.\par}\end{center}
\clearpage
\fancyhead[L]{\small STÖRUNGEN DER PALLAS}
\SourceLeaf{419}\pdfbookmark[1]{I. Briefwechsel}{de-pallas-briefwechsel}
\begin{center}
{\large [I. BRIEFWECHSEL.]\par}
\bigskip
\pdfbookmark[2]{Gauss an Olbers, 3. Januar 1806}{de-pallas-brief-18060103}
\textsc{Gauss} an \textsc{Olbers}, Braunschweig, 3. Januar 1806.
\end{center}
\noindent\hspace*{\parindent}.\quad.\quad.\quad.\quad.\quad Einige zufällige Umstände veranlassten mich vor einiger Zeit, verschiedene Untersuchungen zur Interpolationstheorie\HistoricalNoteEight{Vgl. Band III, S. 265.]} auszuarbeiten. Ich glaubte, das auf einem oder ein paar Bogen unterbringen zu können. Nun sind es aber 4 geworden, die gedruckt wohl 8 füllen könnten. Gerade die zweite, größere Hälfte brauche ich unbedingt für meine Methode zur Berechnung der Störungen und kann sie dabei sehr vorteilhaft nutzen. Daher würde ich mir wünschen, die Abhandlung vorher irgendwo drucken lassen zu können.\quad.\quad.\quad.\quad.\quad.
\par\bigskip
\begin{center}
\pdfbookmark[2]{Gauss an Olbers, 6. August 1810}{de-pallas-brief-18100806}
\textsc{Gauss} an \textsc{Olbers}, Göttingen, 6. August 1810.
\end{center}
\noindent\hspace*{\parindent}.\quad.\quad.\quad.\quad.\quad Ich habe angefangen, einen Aufsatz\HistoricalNoteDouble{Vgl. Band VI, S. 1.]} für die Sozietät über meine Rechnungen zur Pallas zu schreiben. Außer den numerischen Ergebnissen werden Sie darin vielleicht auch mein Verfahren, aus 4 Oppositionen eine Planetenbahn zu bestimmen (genauer gesagt die elliptischen Elemente aus 4 Längen in der Bahn), sowie die Vereinfachungen, die ich bei der Methode der kleinsten Quadrate verwende, nicht ganz uninteressant finden. Läge der Termin für die Pariser Preisfrage noch 4 Monate weiter in der Zukunft, würde ich mich jetzt vielleicht noch darum bewerben. So aber ist die Zeit zu kurz, und seit 10 Monaten fehlten mir zu jeder \SourceLeaf{420}etwas umfangreicheren zusammenhängenden Arbeit völlig die Lust und der Mut. Trotzdem denke ich nun, alle Teile der Methode, mit der sich die Pallasstörungen meiner Ansicht nach zweckmäßig berechnen lassen, in etwa 4 oder 5 einzelnen Abhandlungen für die Sozietät auszuarbeiten.
\par\bigskip
\begin{center}
\pdfbookmark[2]{Gauss an Olbers, 24. Oktober 1810}{de-pallas-brief-18101024}
\textsc{Gauss} an \textsc{Olbers}, 24. Oktober 1810.
\end{center}
\noindent\hspace*{\parindent}.\quad.\quad.\quad.\quad.\quad Demnächst werde ich bei der Sozietät die Arbeit\HistoricalNoteEight{Vgl. Band VI, S. 1.]} über die Pallas vorlesen, die ich Ihnen, glaube ich, schon einmal erwähnt habe. Sie werden dann einen ausführlichen Bericht darüber in unseren Anzeigen finden. Einiges Theoretische ist ebenfalls darin enthalten. Zum einen entwickle ich meine schon seit mehreren Jahren verwendete Methode, aus 4 Oppositionen eine elliptische Bahn zu bestimmen, gewissermaßen als Ergänzung zum 2. Abschnitt des 2. Buchs meiner Theoria. Zum anderen erkläre ich einen praktischen Kunstgriff, der bei der Methode der kleinsten Quadrate das sonst so beschwerliche Eliminieren erheblich verkürzt.\quad.\quad.\quad.\quad.\quad.\quad Ich werde daher vielleicht bald anfangen, die Störungen eines der neuen Planeten vollständiger zu berechnen. Wüsste ich, dass das Institut die Frist für die Preisfrage noch einmal verlängert, wäre ich nicht abgeneigt, dafür die {\GaussGlyph{26B4}{GaussPallas.pdf}} zu wählen. Sonst gebührt der {\GaussGlyph{26B3}{GaussCeres.pdf}} der Vortritt. Da bald die 8. {\GaussWasy{87}} beobachtet wird, ist hier auch ein befriedigenderes Ergebnis zu erwarten. Bei der {\GaussGlyph{26B4}{GaussPallas.pdf}} würde ich wohl zunächst die Elemente als veränderlich ansehen und ihre Störungen während 7 Jahren durch Quadraturen bestimmen. Dafür habe ich Formeln entworfen, die mir etwas bequemer erscheinen als die von \textsc{Laplace}. Gelingt es dann, wie zu erwarten ist, die 6 bisher beobachteten Oppositionen, die sich überhaupt nicht mehr in eine einzige Ellipse fügen wollen, gut miteinander zu vereinbaren, würde ich nach meiner schon vor 4 oder 5 Jahren entworfenen Methode die Störungen in der sonst üblichen Form berechnen, als periodische Störungen der Länge, der Breite und des Radiusvektors oder, noch besser, seines Logarithmus.\quad.\quad.\quad.\quad.\quad.
\par

\par\bigskip
\SourceLeaf{421}
\begin{center}
\pdfbookmark[2]{Gauss an Olbers, 26. November 1810}{de-pallas-brief-18101126}
\textsc{Gauss} an \textsc{Olbers}, 26. November 1810.
\end{center}
\noindent\hspace*{\parindent}Ich glaube, ich habe Ihnen bereits in meinem letzten Brief geschrieben, dass ich eine Arbeit\HistoricalNoteEight{Vgl. S. 473 dieses Bandes.]} über die Störungen der Pallas durch Jupiter unternehmen wollte. Dabei wollte ich allein ihren Betrag von 1803 bis 1811 berechnen und ihre allgemeine Theorie beiseitelassen. Die Berechnung dreier Sätze elliptischer Elemente aus den Oppositionen von 1803, 1804, 1805, 1807 — 1804, 1805, 1807, 1808 — 1805, 1807, 1808, 1809 hatte die starke Wirkung der Störungen gezeigt. Urteilen Sie selbst anhand der folgenden Beispiele:
\begin{center}
\begingroup\footnotesize\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.2}
\begin{tabular}{lccc}
Perihel 1803\ .\,.\,.\,.\,.\,.\,.\,. & \(121^{0}\,3'11''\) & \(121^{0}\,5'22''\) & \(120^{0}58'\,5''\)\\
\(\varphi\)\ .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & \(14^{0}10'59''\) & \(14^{0}10'\,4''\) & \(14^{0}\,9'37''\)\\
Tägl. mittl. Bewegung.\ .\,.\,. & \(770''{,}214\) & \(770''{,}447\) & \(770''{,}926.\)\\
\end{tabular}\endgroup
\end{center}
\par
\noindent\hspace*{\parindent}Ich wurde neugierig, ob sich diese sechs Oppositionen viel besser miteinander vereinbaren ließen, wenn man die Störungen durch Jupiter berücksichtigte. Ich gestehe, dass eine solche an sich unangenehme Arbeit für mich zu wenig Reiz hatte, solange eine einzige Ellipse alle Beobachtungen darstellte, und dass mich selbst der Preis von 6000 Francs kaum dazu hätte verleiten können. Jetzt habe ich die Arbeit jedoch mutig in Angriff genommen. Nachdem ich ihr 4 Wochen lang den größten Teil meiner verfügbaren Zeit gewidmet habe, ist die Hauptsache erledigt, sodass ich, wenn meine Rechnung keine wesentlichen Fehler enthält, bald die Früchte davon zu ernten hoffe. Ich hielt es für am zweckmäßigsten, die Elemente als veränderlich zu betrachten und ihre täglichen Änderungen durch Jupiter von 50 zu 50 Tagen über einen Zeitraum von mehr als 8 Jahren zu berechnen. Ich begann damit, eigene Formeln dafür zu entwickeln, oder vielmehr die bereits vor mehreren Jahren von mir entwickelten in eine möglichst handliche Form zu bringen. Die Formeln von \textsc{Laplace} erschienen mir viel zu umständlich, und bei ihrer Anwendung hätte ich gewiss zwei- bis dreimal so viel Zeit gebraucht wie mit meinen. Die Positionen des Jupiters berechnete ich nach den Tafeln von \textsc{Bouvard} (mit einem besonderen Kunstgriff\HistoricalNoteDouble{Vgl. S. 475 dieses Bandes.]}) \SourceLeaf{422}und die Positionen der Pallas nach einem 4. Satz von Elementen, der sich möglichst genau an alle Oppositionen anschließt. Heute habe ich endlich jene 61 täglichen Änderungen für jedes der sechs Elemente fertig berechnet. Übrig bleiben die mechanische Integration (die kaum mehr als Addieren ist) und die Neuberechnung der Grundelemente, die zusammen mit den sich so ergebenden Störungen die Oppositionen am besten darstellen. Diese Störungen sind viel beträchtlicher, als ich dachte, und besonders stark im Jahr 1809, als Jupiter und Pallas in heliozentrischer Konjunktion standen. Ich glaube deshalb, dass meine Ephemeride bei der nächsten Opposition sehr stark abweichen wird. \textsc{Harding} hat neulich nach Pallas gesucht, weiß aber noch nicht sicher, ob er sie gefunden hat. Sollten Sie sie beobachten, wäre ich Ihnen für eine baldige Mitteilung sehr verbunden. Die tägliche Bewegung wird jetzt um mehr als \(2''\) größer sein als 1803. Der Winkel \(\varphi\), der beständig abgenommen hat, wird wohl um \(13'\) kleiner sein, und das Perihel ist wohl auch um \(20'\) oder \(30'\) zurückgegangen usw. Sollte die Übereinstimmung mit den sechs bisherigen Oppositionen und der 7. des nächsten Jahres zu meiner Zufriedenheit ausfallen, nehme ich vielleicht auch die allgemeine Theorie in Angriff, obwohl mich das ungeheure Ausmaß an mechanischer Rechnung dabei sehr abschreckt. Die Störungen durch Jupiter überwiegen so sehr, dass man die durch die anderen Planeten vorerst beiseitelassen kann.\quad\mbox{.\quad.\quad.\quad.\quad.}
\par
\noindent\hspace*{\parindent}Sollten Sie durch einen Hinweis in Paris eine weitere Verlängerung der Frist für die Preisfrage bewirken, wäre das für mich ein Grund mehr, die eben erwähnte Arbeit in Angriff zu nehmen. Zuerst muss mir jedoch die gegenwärtige gelingen. In vierzehn Tagen werde ich darüber im Klaren sein, zumindest in Bezug auf die bisherigen Beobachtungen. Doppelt neugierig werde ich dann auf die bevorstehenden sein, an denen sich die bei der Konjunktion erlittenen Störungen erst in ihrer ganzen Stärke zeigen werden.\quad.\quad.\quad.\quad.\quad.
\par
\Needspace{15\baselineskip}
\noindent\hspace*{\parindent}P. S. Vor dem Schluss dieses Briefs habe ich noch die Integration der Störung der Neigung abgeschlossen, die am wenigsten beträchtlich ist. Setze ich die Neigung bei der 1. Opposition
\begin{center}1803\quad auf\quad \(34^{0}37'47'',\)\end{center}
so beträgt sie
\SourceLeaf{423}
\begin{center}
\begin{tabular}{lc}
1804 & \(34^{0}37'36''\)\\
1805 & \(34^{0}37'12''\)\\
1807 & \(34^{0}37'25''\)\\
1808 & \(34^{0}37'31''\)\\
1809 & \(34^{0}36'40''\)\\
1811 & \(34^{0}35'\,5''.\)\\
\end{tabular}
\end{center}
\par

\par\bigskip
\begin{center}
\pdfbookmark[2]{Gauss an Olbers, 30. November 1810}{de-pallas-brief-18101130}
\textsc{Gauss} an \textsc{Olbers}, 30. November 1810.
\end{center}
\noindent\hspace*{\parindent}Ich kann nicht umhin, Ihnen wenigstens mit ein paar Worten zu schreiben, dass ich die Arbeit, von der ich Ihnen neulich schrieb, beinahe beendet habe und dass sie, wenn mich nicht alles täuscht, über alle meine Erwartungen hinaus befriedigend ausfallen wird. Gestern berechnete ich zunächst aus den ersten 4 Oppositionen die Normalelemente, die zusammen mit den vorher integrierten Störungen diese Oppositionen genau wiedergaben. Zu meinem großen Schrecken wichen sie von der 5. Opposition um \(4'\) und von der 6. um \(20'\) ab. Dadurch entdeckte ich, dass sich in meine ganze Rechnung ein Fehler eingeschlichen hatte. Ich hatte den Hauptteil der Störung der mittleren Bewegung mit falschem Vorzeichen angesetzt. Heute habe ich alles berichtigt. Nach den vorläufig und überschlägig nur mit den kleinen Tafeln berechneten Normalelementen ergeben sich diese Abweichungen:
\begin{center}\begingroup\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{lrrrrrr}
bei den 6 Längen & \(8''\) & \(1''\) & \(8''\) & \(0''\) & \(6''\) & \(5''\)\\
bei den 6 Breiten & \(2''\) & \(5''\) & \(6''\) & \(5''\) & \(17''\) & \(3''\)\\
\end{tabular}\endgroup\end{center}
Eine genauere Ausarbeitung steht noch aus (die Breite der 5. Opposition war bekanntlich schlecht beobachtet, und ich hielt bei ihr einen Fehler von \(30''\) für möglich). Die rein elliptischen Elemente, die am \textls[180]{besten} übereinstimmten, wichen ab
\begin{center}\begingroup\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{lrrrrrr}
in der Länge & \(-111''\) & \(+59''\) & \(+20''\) & \(+86''\) & \(+137''\) & \(-217''\)\\
in der Breite & \(-8''\) & \(-37''\) & \(0''\) & \(+25''\) & \(+29''\) & \(+83''.\)\\
\end{tabular}\endgroup\end{center}
\par
\noindent\hspace*{\parindent}Um Ihnen eine Vorstellung von den Störungen der Elemente zu geben, führe ich ein paar davon an:
\begin{center}\begingroup\scriptsize\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.2}
\begin{tabular}{lccccccc}
{\GaussWasy{87}}\ .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & 1803 & 1804 & 1805 & 1807 & 1808 & 1809 & 1811\\
\(\left.\begin{gathered}\text{Mittl. tägliche}\\\text{sider. Bewegung}\end{gathered}\right\}\) & \(770''{,}721\) & \(770''{,}389\) & \(770''{,}133\) & \(770''{,}497\) & \(770''{,}154\) & \(768''{,}293\) & \(768''{,}860\)\\
\(\varphi\)\ .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & \(14^{0}12'47''\) & \(11'33''\) & \(10'59''\) & \(10'10''\) & \(8'10''\) & \(1'35''\) & \(13^{0}58'57''.\)\\
\end{tabular}\endgroup\end{center}
\par

\par\bigskip
\Needspace{8\baselineskip}
\SourceLeaf{424}
\begin{center}
\pdfbookmark[2]{Gauss an Olbers, 13. Dezember 1810}{de-pallas-brief-18101213}
\textsc{Gauss} an \textsc{Olbers}, 13. Dezember 1810.
\end{center}
\noindent\hspace*{\parindent}Meine beiden letzten Briefe haben sich mit Ihrem gekreuzt. Seitdem habe ich meine Arbeit über die Störungen der Pallas durch Jupiter abgeschlossen und eine Übereinstimmung erzielt, die meine kühnsten Erwartungen übertrifft. Hier sehen Sie die Abweichungen:
\begin{center}\begingroup\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{lrrrrrr}
& 1803 & 1804 & 1805 & 1807 & 1808 & 1809\\
Mittl. Länge & \(+1''{,}3\) & \(-3''{,}8\) & \(+3''{,}9\) & \(-3''{,}3\) & \(+3''{,}2\) & \(-1''{,}4\)\\
Helioz. Breite & \(-1''{,}0\) & \(+4''{,}1\) & \(+6''{,}0\) & \(+3''{,}9\) & \(-16''\) & \(-3''{,}9.\)\\
\end{tabular}\endgroup\end{center}
\par
\noindent\hspace*{\parindent}Bei der Berechnung der Störungen hatte ich die Elemente zugrunde gelegt, die Sie auf den beiliegenden Blättern\HistoricalNoteEight{Band VI, S. 63.]} auf S. [1971] als Nr. IV finden. Ich habe begonnen, die gesamte Rechnung nochmals zu wiederholen. Dazu teile ich den Zeitraum von 1803 bis 1811 in sieben oder acht Perioden und lege jeder davon die besonderen Elemente zugrunde, die sich aus meiner ersten Rechnung ergeben haben. Aber wie werden Sie sich mit mir wundern, wenn ich Ihnen sage, dass meine Ephemeride in der Oktoberausgabe der M. C. jetzt um mehr als \(1^{0}\) falsch ist, sofern ich mich auf die Ergebnisse der Störungsrechnungen verlassen kann? Ich glaube zwar, meiner Sache sicher zu sein, aber die Rechnung ist so umfangreich, dass ich erst ganz beruhigt sein werde, wenn Pallas wiedergefunden ist. Dafür wünsche ich mir jetzt ungeduldig günstiges Wetter. Sollten Sie in Bremen mehr Glück haben, schauen Sie sich dort doch auch einmal nach ihr um. Nach den gestörten Elementen sollte die AR am 19. Dez. um \(1^{0}10'\) und am 10. Jan. um \(1^{0}40'\) kleiner und die südliche Deklination um \(12'\,.\,.\,.\,10'\) größer sein als in der Ephemeride. Bei der {\GaussWasy{86}} 1809 mit {\GaussWasy{88}} wurde {\GaussGlyph{26B4}{GaussPallas.pdf}} besonders stark gestört. Bestätigt sich meine Rechnung auch hier zu meiner Zufriedenheit, werde ich vielleicht Juno und Vesta auf ähnliche Weise behandeln.
\par
\noindent\hspace*{\parindent}Die Abhandlung, deren Anzeige ich Ihnen hier beilege, wird bald gedruckt werden.\quad.\quad.\quad.\quad.\quad.
\par

\par\bigskip
\SourceLeaf{425}
\begin{center}
\pdfbookmark[2]{Olbers an Gauss, Bremen, 19. Dezember 1810}{de-pallas-brief-18101219}
\textsc{Olbers} an \textsc{Gauss}, Bremen, 19. Dezember 1810.
\end{center}
\noindent\hspace*{\parindent}\{.\quad.\quad.\quad.\quad.\quad Ich hoffe, bald, vielleicht noch diese Woche, einen Anlass zu finden, an \textsc{Delambre} zu schreiben, und werde, natürlich ohne Sie im Geringsten zu kompromittieren, zu erfahren suchen, ob sich die Frist für die Preisfrage zu den {\GaussGlyph{26B4}{GaussPallas.pdf}}-Störungen noch verlängern lässt.\}
\par\Needspace{7\baselineskip}\bigskip
\begin{center}
\pdfbookmark[2]{Gauss an Schumacher, Göttingen, 6. Januar 1811}{de-pallas-brief-18110106}
\textsc{Gauss} an \textsc{Schumacher}, Göttingen, 6. Januar 1811.
\end{center}
\noindent\hspace*{\parindent}.\quad.\quad.\quad.\quad.\quad Für den Fall, dass das Pariser Institut die Pallasstörungen zum vierten Mal als Preisfrage stellt, bin ich nicht ganz abgeneigt, eine Teilnahme in Betracht zu ziehen, da mich dieser Gegenstand jetzt auch an sich interessiert. Ich bezweifle aber, dass dies geschehen wird. Da Sie dort den Moniteur selbst lesen, bitte ich Sie, mir freundlicherweise mitzuteilen, wenn Sie in diesen Tagen etwas darüber darin finden.
\par\bigskip
\begin{center}
\pdfbookmark[2]{Olbers an Gauss, Bremen, 26. Januar 1811}{de-pallas-brief-18110126}
\textsc{Olbers} an \textsc{Gauss}, Bremen, 26. Januar 1811.
\end{center}
\noindent\hspace*{\parindent}\{.\quad.\quad.\quad.\quad.\quad Mit dem größten Vergnügen habe ich dem Moniteur entnommen, dass die Frist für den Preis von 6000 Franken für die Störungen der Pallas bis zum 1. Oktober 1816 verlängert worden ist, allerdings mit der Maßgabe, dass der Preis der ersten in diesem Zeitraum eingehenden Schrift verliehen werden soll, die den Absichten und Anforderungen der Preisstifter entspricht. Nun zweifle ich nicht\quad.\quad.\quad., dass Sie nach Ihrer für mich so erfreulichen Äußerung die vollständige Lösung dieser Aufgabe in Angriff nehmen werden.\quad.\quad.\quad.\quad.\quad.\}
\par

\par\Needspace{7\baselineskip}\bigskip
\begin{center}
\pdfbookmark[2]{Schumacher an Gauss, Hamburg, 31. Juni 1811}{de-pallas-brief-18110631}
\textsc{Schumacher} an \textsc{Gauss}, Hamburg, 31. Juni 1811.
\end{center}
\noindent\hspace*{\parindent}\{Erst jetzt habe ich den Moniteur vom 9. Juni 1811 zu sehen bekommen, und ich beeile mich, Ihnen, falls Sie es noch nicht wissen, Näheres über die Preise zu schreiben. Über die Störungen der Pallas sind zwei Abhandlungen eingegangen, von denen die eine gar nicht beachtet wird, die andere zwar große Kenntnisse in der Analysis verrät, den Anforderungen aber dennoch nicht genügt hat. Die Frist ist also um weitere 5 Jahre bis zum 1. \SourceLeaf{426}Juni 1816 verlängert worden, und das Institut wird die erste innerhalb dieser Frist eingehende Abhandlung auszeichnen, die den Bedingungen vollständig genügt. Der Preis bleibt derselbe, nämlich 6000 Francs.\}
\par

\par\Needspace{7\baselineskip}\bigskip
\begin{center}
\pdfbookmark[2]{Gauss an Olbers, Göttingen, 12. August 1811}{de-pallas-brief-18110812}
\textsc{Gauss} an \textsc{Olbers}, Göttingen, 12. August 1811.
\end{center}
\noindent\hspace*{\parindent}. . . . .\quad Ich habe Ihnen . . . .\ nicht früher geschrieben, um doch noch einiges über Ihre Pallas hinzufügen zu können. Einiges, was Sie in einer der nächsten Ausgaben unserer Gel. Anz. finden werden\HistoricalNoteEight{Band VI, S. 327.]} (ich glaube in der vom 17. Aug.), übergehe ich, um nur einiges von den allgemeinen Ergebnissen der Störungsrechnung zu erwähnen. In der ersten Rechnung habe ich die Störungen der Neigung und der Länge der Knotenlinie (als den am wenigsten mühsamen Teil) fertig berechnet und auch die ersteren an den 7 Oppositionen (für die meine früheren Arbeiten die Elemente angeben) geprüft. Anfangs schlechte Übereinstimmung, bis ich feststellte, dass 2 Gleichungen das falsche Vorzeichen hatten. Jetzt stimmen sie zu meiner Zufriedenheit überein. Mit der Prüfung des \(\AscendingNode\) werde ich auch in einigen Tagen fertig sein, dann will ich die Exzentrizität in Angriff nehmen, eine Arbeit von etwa einem Monat. Um Ihnen doch eine Vorstellung von den Ergebnissen zu geben, füge ich die 40 Störungsgleichungen für die Neigung bei. Ich habe nur beibehalten, was über eine Bogensekunde hinausging. Auch können vielleicht noch einige kleine Korrekturglieder hinzukommen, die vom 9-Fachen und 10-Fachen der Jupiterlänge abhängen\HistoricalNoteDouble{Hier folgen die auf S. 518 dieses Bandes angegebenen Glieder von \(\delta i\).]}.\quad . . . . .
\par
Die 80 Gleichungen für die Inklination und den \(\AscendingNode\) ließen sich zu 40 für die Breite zusammenfassen. Ich glaube aber nicht, dass dadurch etwas gewonnen wird, denn wenn man die Elemente selbst den Störungen unterwirft, kann man ohne Bedenken dieselben gestörten Elemente als mehrere Monate lang gültig ansehen und braucht also nur einmal im Jahr für 6 Elemente die Störungen zu berechnen (insgesamt vielleicht etwa 300—400 Gleichungen). Bringt man dagegen bei den Elementen nur Säkularänderungen an und die periodischen Änderungen bei Breite, Länge und Radiusvektor (insgesamt vielleicht an die 200), so müssten diese innerhalb eines Jahres doch wohl für wenigstens 6 verschiedene Orte berechnet werden, um interpolieren zu können. Doch kann man dies in der \SourceLeaf{427}Folge machen, wie man will, wenn nur erst alle Störungen \textls[180]{in irgendeiner Form} vorliegen.
\par

\par\Needspace{7\baselineskip}\bigskip
\begin{center}
\pdfbookmark[2]{Olbers an Gauss, Bremen, 5. April 1812}{de-pallas-brief-18120405}
\textsc{Olbers} an \textsc{Gauss}, Bremen, 5. April 1812.
\end{center}
\noindent\hspace*{\parindent}\{. . . . .\quad Ganz entzückt bin ich über die äußerst merkwürdigen Resultate, die Sie mir aus Ihren tiefsinnigen Untersuchungen über die Pallasbahn mitteilen. Allerdings halte auch ich Ihre Entdeckung, dass \(18\text{\GaussWasy{88}}\) genau \(=7\text{\GaussGlyph{26B4}{GaussPallas.pdf}}\) sei, für eine der merkwürdigsten, die seit langer Zeit im Sonnensystem gemacht worden ist. — Aber wie ist es mit der Ceres? Hat diese eine beträchtliche von \(18\text{\GaussWasy{88}}-7\text{\GaussGlyph{26B3}{GaussCeres.pdf}}\) abhängende Gleichung? Wird sich für diese und die übrigen kleinen Planeten nicht auch ähnliche Gleichungen von der Form \(m\text{\GaussWasy{88}}=n\text{\GaussGlyph{26B3}{GaussCeres.pdf}}\) u. s. w. finden lassen?\quad . . . . .\}
\par\Needspace{7\baselineskip}\bigskip
\begin{center}
\pdfbookmark[2]{Gauss an Bessel, Göttingen, 5. Mai 1812}{de-pallas-brief-18120505}
\textsc{Gauss} an \textsc{Bessel}, Göttingen, 5. Mai 1812.
\end{center}
\noindent\hspace*{\parindent}. . . . .\ habe ich mich hauptsächlich mit den Pallasstörungen durch Jupiter beschäftigt. Sie werden darüber in Nr. 67 unserer Gelehrten Anzeigen einiges gelesen haben. Ihnen teile ich das merkwürdige daselbst in einer Chiffre niedergelegte Resultat gern mit, doch mit der Bitte, dass es vorerst \textls[180]{ganz unter uns beiden} bleibe. Es besteht darin, dass die mittleren Bewegungen von {\GaussWasy{88}} und {\GaussGlyph{26B4}{GaussPallas.pdf}} in dem \textls[180]{rationalen} Verhältnis \(7:18\) stehen, was sich durch die Einwirkung Jupiters immer \textls[180]{genau} wiederherstellt, wie die Rotationszeit unseres Mondes. Ich habe mit einer zweiten Berechnung der periodischen Störungen bereits einen Anfang gemacht.\quad . . . . .
\par\Needspace{7\baselineskip}\bigskip
\begin{center}
\pdfbookmark[2]{Olrers an Gauss, Paris, 12. Mai 1812}{de-pallas-brief-18120512}
\textsc{Olrers} an \textsc{Gauss}, Paris, 12. Mai 1812.
\end{center}
\noindent\hspace*{\parindent}\{. . . . .\quad \textsc{Laplace} erkundigt sich sehr umständlich nach Ihnen und Ihrer Arbeit über die Pallas. Er scheint sehr neugierig auf Ihre Methode zu sein, von der ich ihm nichts sagen konnte, auch nichts sagen wollte. Sie können nicht glauben, wie enthusiastisch er und alle anderen . . . . .\ die Hoffnung aufnahmen, Sie . . . . .\ bei einer meiner künftigen Reisen nach Paris zur Begleitung bereden zu können.\quad . . . . .\}
\par

\par\Needspace{7\baselineskip}\bigskip
\begin{center}
\pdfbookmark[2]{Gauss an Olbers, Göttingen, 8. April 1813}{de-pallas-brief-18130408}
\textsc{Gauss} an \textsc{Olbers}, Göttingen, 8. April 1813.
\end{center}
\SourceLeaf{428}\noindent\hspace*{\parindent}. . . . .\quad Mit den Pallasstörungen bin ich ziemlich vorgerückt; es fehlt jetzt nur noch ein Element, die Epoche. Beim Perihel sind (vom {\GaussWasy{88}} herrührend) 183 Gleichungen, die über \(0''{,}1\) betragen. Wenn die Epoche auch beseitigt ist, unternehme ich vielleicht noch wenigstens eine \textls[180]{Probe} von Tafeln; 800 Gleichungen schrecken freilich ab, aber der Umstand \(7\text{\GaussGlyph{26B4}{GaussPallas.pdf}}=18\text{\GaussWasy{88}}\) (so genau wie möglich) erlaubt eine große Abkürzung. Inzwischen beendigt Hr. \textsc{Nicolai} wohl die Störungen durch {\GaussWasy{89}}, und vielleicht unternimmt ein anderer sehr geschickter Schüler von mir, Hr. \textsc{Encke}, die Störungen durch {\raisebox{-0.2ex}{\GaussWasy{26}}}. Erlaubt es Ihre Zeit, so helfen Sie doch auch nächstens die {\GaussGlyph{26B4}{GaussPallas.pdf}} aufsuchen.\quad . . . . .
\par\Needspace{7\baselineskip}\bigskip
\begin{center}
\pdfbookmark[2]{Gauss an Olbers, Göttingen, 2. Juli 1813}{de-pallas-brief-18130702}
\textsc{Gauss} an \textsc{Olbers}, Göttingen, 2. Juli 1813.
\end{center}
\noindent\hspace*{\parindent}. . . . .\quad Die Störungen der Pallas durch Jupiter, soweit ich sie zu berechnen die Absicht hatte, sind jetzt zum größten Teil vollendet. Von den numerischen Rechnungen für die bisherigen Oppositionen ist aber noch viel zurück.\quad\mbox{ . . . . .}
\par

\par\Needspace{7\baselineskip}\bigskip
\begin{center}
\pdfbookmark[2]{Gauss an Olbers, Göttingen, 23. April 1814}{de-pallas-brief-18140423}
\textsc{Gauss} an \textsc{Olbers}, Göttingen, 23. April 1814.
\end{center}
\noindent\hspace*{\parindent}. . . . .\quad Wie genau die 9 Pallas-Oppositionen mit meinen Störungsrechnungen übereinstimmen, habe ich Ihnen bereits geschrieben. Indes sind mir doch die Differenzen noch zu groß. Die Störungen durch Saturn und Mars können sie vielleicht noch etwas herunterbringen, aber nach einem gemachten Überschlag doch nicht sehr viel. Es scheint freilich etwas bedenklich, auf Resultate Gewicht zu legen, welche zu finden für jede Opposition gegen 1000 Gleichungen numerisch berechnet werden mussten. Da indessen diese 9000 Rechnungen alle doppelt gerechnet sind, und ich in die Berechnung der Gleichungen selbst die größte Sorgfalt gelegt habe, so halte ich es für kaum zweifelhaft, dass meine Jupitermasse noch eine Verbesserung nötig hat. Den wahren Wert dieser Korrektur zu finden, müssen notwendig erst die Störungen durch Saturn und Mars abgestreift werden; jene hat \textsc{Nicolai} beinahe fertig, diese habe ich angefangen. Indes habe ich doch der Ungeduld nicht widerstehen können, zu sehen, wie viel sich (noch ohne Rücksicht der {\GaussWasy{89}}- \SourceLeaf{429}und {\raisebox{-0.2ex}{\GaussWasy{26}}}-Störungen) jene Differenzen herunterbringen lassen, wenn die Jupitermasse selbst als unbekannte Größe behandelt wird. Sehr überrascht fand ich, dass die Übereinstimmung dadurch \textls[180]{ganz außerordentlich} gebessert wird. Sehen Sie hier die Längendifferenzen
\begin{center}
\begingroup\small\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}rrrrrrrrc@{}}
\multicolumn{9}{l}{mit der alten {\GaussWasy{88}}-Masse}\\[2pt]
\(-0''{,}5\)&\(-21''{,}0\)&\(-13''{,}2\)&\(+19''{,}6\)&\(-25''{,}2\)&\(+16''{,}6\)&\(+4''{,}5\)&\(-27''{,}7\)&—\\[4pt]
\multicolumn{9}{l}{mit der verbesserten}\\[2pt]
\(+3{,}5\)&\(-3{,}1\)&\(+2{,}3\)&\(-0{,}5\)&\(+1{,}3\)&\(-5{,}9\)&\(+1{,}9\)&\(-7{,}1\)&—
\end{tabular}\endgroup
\end{center}
\begin{center}
\begingroup\small\setlength{\tabcolsep}{2pt}
\begin{tabular}{@{}cccccccr@{}}
mittlerer&Fehler&ohne&Korrektur&der&Masse&. . . . . .&\(17''{,}3\)\\
»&»&mit&»&»&»&. . . . . .&\(4{,}3\).
\end{tabular}\endgroup
\end{center}
\par Ich nenne mittleren Fehler die Quadratwurzel aus dem mittleren Wert des Quadrats des Fehlers, d.\,i.\ aus der Summe der Quadrate mit der Anzahl dividiert. Die Summe der Quadrate ist
\begin{center}
\begin{tabular}{@{}lcr@{}}
ohne Korrektur&. . . . . .&2684\\
mit Korrektur&. . . . . .&167.
\end{tabular}
\end{center}
\par Auch die Breiten, die übrigens schon ohne die Korrektur recht gut harmonierten, stimmen mit derselben noch etwas besser untereinander:
\begin{center}
\begin{tabular}{@{}lcccr@{}}
[ohne Korrektur]&mittlerer&Fehler&. . . . . .&\(5''{,}5\)\\
{}[mit Korrektur]&»&»&. . . . . .&\(4{,}0\).
\end{tabular}
\end{center}
\par Die Verbesserung der Masse ist \(\frac{1}{43}\) der alten und zwar Vergrößerung. Freilich ist dies Resultat noch prekär, aber ich vermute, dass sie doch, nachdem {\GaussWasy{89}} und {\raisebox{-0.2ex}{\GaussWasy{26}}} zugezogen sein werden, nicht kleiner als \(\frac{1}{60}\) sein wird. Wie ich höre, hat \textsc{Laplace} selbst in der IV. Ausgabe der Expos. (welche ich noch nicht gesehen habe) die alte Masse nach den Saturnbeobachtungen etwas vergrößert, obwohl nur sehr wenig, ich glaube die Pallas (zumal wenn erst noch mehrere Oppositionen benutzt werden können) muss hier zuverlässigere Resultate geben. Ich wünsche übrigens, dass obige Mitteilung noch unter uns bleibe. Die alte Bestimmung gründete sich bloß auf den 4. Jupitertrabanten, dessen Abstand \textsc{Laplace} \(8'16''\) setzte; \textsc{Triesnecker} fand \(1\frac{1}{2}''\) mehr, und man müsste noch \(1\frac{1}{2}''\) mehr nehmen, um meine Masse zu finden.
\par

\par\Needspace{7\baselineskip}\bigskip
\begin{center}
\pdfbookmark[2]{Gauss an Bessel, Göttingen, 18. Mai 1814}{de-pallas-brief-18140518}
\textsc{Gauss} an \textsc{Bessel}, Göttingen, 18. Mai 1814.
\end{center}
\SourceLeaf{430}\noindent\hspace*{\parindent}. . . . .\quad Die Störungen der Pallas durch Jupiter, soweit ich sie berechnen wollte, habe ich vollendet. Die 9 ersten Oppositionen lassen sich mit diesen Störungen allein schon ziemlich gut vereinigen, aber sonderbar genug noch \textls[180]{ungleich} besser, so dass die Fehler im \textls[180]{Durchschnitt} nur \(4''\text{—}5''\) groß werden, \(\BareRoot{\frac{\text{Summe der Fehlerquadrate}}{\text{Anzahl}}}\mathpunct{\raisebox{.45ex}{,}}\) wenn man die Jupitermasse nicht unbedeutend vergrößert; besser wird sich hierüber urteilen lassen, wenn erst die Saturnstörungen mit zugezogen werden, die auch schon vollendet sind. Ich habe jetzt auch die Marsstörungen angefangen, die freilich zwar zahlreich aber fast alle sehr klein sind. Doch ist eine von \(10''\) dabei, die in Zukunft das beste Mittel zur Bestimmung der Marsmasse geben wird.\quad . . . . .
\par

\par\Needspace{7\baselineskip}\bigskip
\begin{center}
\pdfbookmark[2]{Gauss an Olbers, Göttingen, 15. Juni 1814}{de-pallas-brief-18140615}
\textsc{Gauss} an \textsc{Olbers}, Göttingen, 15. Juni 1814.
\end{center}
\noindent\hspace*{\parindent}. . . . .\quad Mit der Pallas geht es wunderlich. \textsc{Nicolai} hat die numerische Berechnung der Saturnstörungen für die 9 Oppositionen vollendet; aber die vorherige schöne Übereinstimmung wird dadurch etwas schlechter. Immer aber bleibt die Notwendigkeit der Vergrößerung der Jupitermasse entschieden, und wird noch etwas größer, nämlich \(=\frac{1}{40}\mathpunct{\raisebox{.3ex}{.}}\) Ohne Verbesserung der Jupitermasse wird die möglich beste Übereinstimmung der Längen wie folgt:
\begin{center}
\begingroup\small\setlength{\arraycolsep}{3pt}
\(\underbrace{\begin{array}{@{}rrrrrrrrr@{}}
-6''{,}7&-27''{,}7&-4''{,}2&+28''{,}7&+31''{,}0&-18''{,}7&-6''{,}5&-33''{,}3&+0''{,}1
\end{array}}\)\par
Summe der Quadrate . . . . . . 4110\par\smallskip
Mittlerer Fehler \(=\BareRoot{\frac{4110}{9}}=21''\).
\endgroup
\end{center}
\par Mit Vergrößerung der Jupitermasse um \(\frac{1}{40}\) hingegen:
\begin{center}
\begingroup\small\setlength{\arraycolsep}{3pt}
\(\underbrace{\begin{array}{@{}rrrrrrrrr@{}}
-2''{,}3&-9''{,}8&+11''{,}3&+8''{,}5&+5''{,}1&-8''{,}8&-5''{,}7&-5''{,}7&+7''{,}4
\end{array}}\)\par
Summe der Quadrate \(=525\), die sich aber durch eine kleine Nachfeilung noch auf 503 herunterbringen lässt, so dass mittlerer Fehler \(=7''{,}5\) wird.
\endgroup
\end{center}
\par\Needspace{7\baselineskip}
Die Breiten hingegen stimmen sehr schön und noch etwas besser, als vor Zuziehung der {\GaussWasy{89}}-Störungen, nämlich:
\begin{center}
\begingroup\small\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}rrrrrrrrr@{}}
\(+5''{,}8\)&\(-0''{,}1\)&\(-2''{,}0\)&\(-3''{,}2\)&\(-8''{,}5\)\footnotemark&\(-1''{,}7\)&\(-8''{,}2\)&\(+1''{,}2\)&\(-4''{,}3\).
\end{tabular}
\endgroup
\end{center}
\footnotetext{Die schlecht beobachtete {\GaussWasy{87}} in der Breite.}
\par\SourceLeaf{431}Ob bei den Längen vielleicht ein Fehler bei einem Elemente in Hrn. \textsc{Nicolais} Rechnung eingeschlichen ist, will ich nicht entscheiden; sonderbar ist es freilich, dass, wenn ich allen Störungen der Epoche das entgegengesetzte Zeichen gebe, die Übereinstimmung \textls[180]{weit} besser wird, und die Summe der Quadrate der Fehler nur etwa 200 beträgt; ich habe Hrn. \textsc{Nicolai} eine Methode angegeben, dies zu prüfen. Die Marsstörungen werde ich schwerlich früher als binnen \(\frac{1}{2}\) Jahr endigen, ob sie gleich sehr klein sind; mein Eigensinn ist einmal, sie so zu absolvieren, dass nichts zu wünschen übrig bleibt.
\par

\par\Needspace{7\baselineskip}\bigskip
\begin{center}
\pdfbookmark[2]{Gauss an Olbers, Göttingen, 25. September 1814}{de-pallas-brief-18140925}
\textsc{Gauss} an \textsc{Olbers}, Göttingen, 25. September 1814.
\end{center}
\noindent\hspace*{\parindent}. . . . .\quad Meine Beschäftigung mit den Pallasstörungen hat einige Zeit ganz geruht, ich werde aber bald wieder daran gehen, und das Theoretische davon ausarbeiten. Die bevorstehende Opposition scheint sich sehr gut anschließen zu wollen. Ich bin neugierig, ob der Saturn, wenn diese Opposition dazugekommen sein wird, noch immer die schöne Harmonie wieder etwas verdirbt.\quad . . . . .
\par

\par\Needspace{7\baselineskip}\bigskip
\begin{center}
\pdfbookmark[2]{Gauss an Olbers, Göttingen, 31. Dezember 1814}{de-pallas-brief-18141231}
\textsc{Gauss} an \textsc{Olbers}, Göttingen, 31. Dezember 1814.
\end{center}
\noindent\hspace*{\parindent}. . . . .\quad Eine kurze Nachricht über die letzte Pallasopposition haben Sie wahrscheinlich in unseren Gel. Anz. gelesen. Ich habe seitdem die Elemente noch schärfer angepasst und finde folgende Unterschiede:
\begin{center}
\begingroup\small\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}lrrrr@{}}
&\multicolumn{2}{c}{Alte Jupitermasse \(\left[\frac{1}{1067{,}09}\right]\)}&\multicolumn{2}{c}{Jupitermasse um \(\frac{1}{64}\) vermehrt}\\[3pt]
&\multicolumn{1}{c}{Mittl. Länge}&\multicolumn{1}{c}{Hel. Br.}&\multicolumn{1}{c}{Mittl. Länge}&\multicolumn{1}{c}{Hel. Br.}\\
I.&\(-2''{,}6\)&\(-5''{,}1\)&\(+4''{,}4\)&\(-3''{,}0\)\\
II.&\(-11{,}2\)&\(-12{,}2\)&\(+1{,}8\)&\(-8{,}5\)\\
III.&\(-17{,}3\)&\(-0{,}5\)&\(-5{,}9\)&\(-3{,}3\)\\
IV.&\(+3{,}2\)&\(-6{,}7\)&\(-10{,}8\)&\(-6{,}1\)\\
V.&\(+22{,}8\)&\(+9{,}0\)&\(+3{,}3\)&\(+11{,}5\)\\
VI.&\(+23{,}8\)&\(-3{,}4\)&\(+1{,}1\)&\(-0{,}5\)\\
VII.&\(+16{,}8\)&\(-7{,}2\)&\(+13{,}2\)&\(-5{,}4\)\\
VIII.&\(-17{,}9\)&\(+4{,}5\)&\(-1{,}2\)&\(+2{,}2\)\\
IX.&\(-9{,}6\)&\(-0{,}1\)&\(-4{,}0\)&\(-0{,}7\)\\
X.&\(-7{,}7\)&\(+2{,}2\)&\(-2{,}0\)&\(+5{,}5\)\\
Summa Quadr.&2284&391&381&325.
\end{tabular}
\endgroup
\end{center}
\par\SourceLeaf{432}Hierbei liegen aber nur die Jupiterstörungen nach derjenigen Rechnung, die ich die \textls[180]{spezielle} nenne (von einem Jahre zum andern durch mechanische Quadratur fortgesetzt) [zugrunde]. Die Berechnung nach meinen allgemeinen Formeln, sowie die der Saturnstörungen, ist noch nicht vollendet. Darüber gehen jedes Mal einige Monate hin. Ich werde nun bald meine Methode ausarbeiten und auf eine oder andere Art bekannt machen, um endlich dieser zwar durch guten Erfolg belohnten, aber an sich gar zu lästigen Arbeit quitt zu werden.
\par

\par\Needspace{7\baselineskip}\bigskip
\begin{center}
\pdfbookmark[2]{Olbers an Gauss, Bremen, 25. Januar 1815}{de-pallas-brief-18150125}
\textsc{Olbers} an \textsc{Gauss}, Bremen, 25. Januar 1815.
\end{center}
\noindent\hspace*{\parindent}\{. . . . .\quad Hat sich der Kontrast, da die Saturnstörungen die nach Ihrer letzten Mitteilung wieder so vortreffliche Harmonie unter den Pallas-Oppositionen bei etwas vermehrter Jupitermasse zu verwirren schienen, aufgeklärt? — Ich hoffe doch . . . . . Sie werden Ihre Methode dem Pariser Institut mitteilen. Nur Ihretwegen hat man den Preis so lange offen gelassen. Von Paris höre ich jetzt nichts.\quad . . . . .\}
\par

\par\Needspace{7\baselineskip}\bigskip
\begin{center}
\pdfbookmark[2]{Gauss an Olbers, Göttingen, 8. Januar 1816}{de-pallas-brief-18160108}
\textsc{Gauss} an \textsc{Olbers}, Göttingen, 8. Januar 1816.
\end{center}
\noindent\hspace*{\parindent}. . . . .\quad Sollte der {\GaussGlyph{26B4}{GaussPallas.pdf}}-Preis nunmehr ausgegeben oder zurückgenommen sein, so würde ich meine Theorie nunmehr entweder stückweise in den Comm. oder auch in einer besonderen Schrift herauszugeben denken.\quad . . . . .
\par

\par\Needspace{7\baselineskip}\bigskip
\begin{center}
\pdfbookmark[2]{Gauss an Olbers, Göttingen, 16. Februar 1816}{de-pallas-brief-18160216}
\textsc{Gauss} an \textsc{Olbers}, Göttingen, 16. Februar 1816.
\end{center}
\noindent\hspace*{\parindent}. . . . .\quad Für Ihre Anzeigen aus der Conn. des tems 1818 bin ich Ihnen sehr verpflichtet. \textsc{Laplaces} Berechnung über die Zuverlässigkeit der Jupitermasse lasse ich auf sich beruhen, da sie von seiner Störungstheorie abhängt, bei welcher die Genauigkeit der Resultate prekär ist. Die neuen Planeten werden uns in Zukunft die Jupitermasse am genauesten kennen lehren; nach Jahrhunderten werden auch der \textsc{Halley}sche und Ihr Komet beitragen.\quad\mbox{ . . . . .}
\par

\par\Needspace{7\baselineskip}\bigskip
\begin{center}
\pdfbookmark[2]{Olbers an Gauss, Bremen, 7. März 1816}{de-pallas-brief-18160307}
\textsc{Olbers} an \textsc{Gauss}, Bremen, 7. März 1816.
\end{center}
\noindent\hspace*{\parindent}\SourceLeaf{433}\{. . . . .\quad Jetzt eile ich nur, Ihnen wegen der Preisaufgabe zu Paris, wenn Sie es etwa noch nicht erfahren haben sollten, das Nähere zu melden. Der Ausspruch über den Preis wegen der Perturbationen der Planeten, namentlich der Pallas, ist wieder bis zum Jahr 1817 vertagt worden. Doch müssen die Schriften vor dem 1. Oktober 1816 eingesandt sein.
\par Die Preisfrage war: »Die Theorie der Planeten, deren Excentricität und Neigung zu gross sind, als dass wir im Stande wären, ihre Störungen nach den schon bekannten Methoden genau zu berechnen.« Die Klasse verlangt keine numerische Anwendung, sondern nur analytische Formeln, aber so eingerichtet, dass ein geschickter Rechner fähig sei, sie mit Sicherheit entweder auf den Planeten Pallas, oder auf einen anderen der neu entdeckten oder noch zu entdeckenden Planeten anzuwenden. — Es waren nur zwei Abhandlungen eingelaufen, deren Verfasser aber die ausgesprochene Absicht der Klasse in der Preisankündigung nicht genug berücksichtigt haben. Beide (besonders der eine) haben noch zu mancherlei analytische Entwicklungen vorbeigelassen, die die Mathematiker noch erst machen müssten, um sie in den Stand zu setzen, die Auflösung des Problems, die sie gegeben haben, verstehen und beurteilen zu können. Sie haben es zu sehr versäumt, sich bis zu dem Standpunkte des Kalkulators herabzulassen, der nun wünschen sollte, Tafeln für die Pallas oder irgendeinen anderen Planeten zu bilden. Die Nachträge, die sie zu verschiedenen Zeiten eingeschickt haben, sind weit entfernt, alle diese Schwierigkeiten zu heben. Da die Klasse aus diesen Nachträgen und aus den eingeschickten Noten der anonymen Verfasser ersehen hat, dass sie nicht Zeit hatten, sich in alle die notwendigen Entwicklungen einzulassen, und zugleich in Erwägung zieht, dass auch vielleicht andere Mathematiker, die die Fähigkeit und Geschicklichkeit besitzen, diesen schwierigen Gegenstand zu behandeln, aus derselben Ursache abgehalten worden sind, als Preisbewerber aufzutreten, so hat sie die Preisausteilung noch bis Januar 1817 ausgesetzt. — Der Preis ist doppelt, eine goldene Medaille, 6000 Francs wert.\quad\mbox{. . . . .\}}
\par

\par\SourceLeaf{434}\Needspace{7\baselineskip}\bigskip
\begin{center}
\pdfbookmark[2]{Gauss an Olbers, Göttingen, 24. Juli 1816}{de-pallas-brief-18160724}
\textsc{Gauss} an \textsc{Olbers}, Göttingen, 24. Juli 1816.
\end{center}
\noindent\hspace*{\parindent}. . . . .\quad Die heurige Pallasopposition [XI.] verträgt sich noch immer sehr gut mit meiner Theorie und bestätigt die Notwendigkeit einer Vergrößerung der Jupitermasse. Ich finde jetzt \(\frac{\text{\GaussActual{2609}{\ensuremath{\odot}}}}{\text{\GaussWasy{88}}}=1050\) und die wahrscheinliche Ungewissheit dieser Zahl sehr nahe \(=1\); \textsc{Laplace} findet aus der Saturnbewegung 1070 mit einer etwas größeren Ungewissheit; dieser Unterschied ist also ganz enorm; allein ich glaube nicht, dass man daraus berechtigt ist, auf eine verschiedene affinitas chemica zu schließen, da \textsc{Laplaces} Resultat sich auf \textls[180]{seine} Saturntheorie gründet, die nach einer Methode entwickelt ist, deren Zulänglichkeit bezweifelt werden kann. \textls[180]{Meine} Bestimmung der Jupitermasse wünsche ich übrigens noch nicht bekannt zu sehen. Jede neu hinzugekommene Pallasopposition wird die Genauigkeit vergrößern. Freilich ungeheure Arbeit, da die Rechnung in 14 Tagen für eine Opposition sich nicht machen lässt. Sehr neugierig bin ich darauf, was für Resultate Juno demnächst geben wird.\quad\mbox{ . . . . .}
\par

\par\Needspace{7\baselineskip}\bigskip
\begin{center}
\pdfbookmark[2]{Gauss an Olbers, Göttingen, 15. Februar 1817}{de-pallas-brief-18170215}
\textsc{Gauss} an \textsc{Olbers}, Göttingen, 15. Februar 1817.
\end{center}
\noindent\hspace*{\parindent}. . . . .\quad Auch habe ich angefangen, für die Pallasstörungen eine Hilfstafel zu berechnen, eine Arbeit von ca. \(\frac{1}{2}\) Million Ziffern, und die ich ohne die tätige Beihilfe einiger jungen Leute, besonders des Hrn. \textsc{Westphal}, gar nicht hätte unternehmen können. Mehr als die Hälfte ist schon fertig. Wenn die Tafel ganz vollendet ist, werde ich noch einmal alle Oppositionen auf das Sorgfältigste berechnen und dabei auch die Beobachtungen von 1802, die bisher gar nicht mit angewandt waren, zuziehen. Die Anwendung der Wahrscheinlichkeitstheorie gibt \textls[180]{meiner} Bestimmung der {\GaussWasy{88}}-Masse schon jetzt \textls[180]{dieselbe} Zuverlässigkeit, welche die \textsc{Bouvard}sche nach \textsc{Laplaces} Rechnung hat. Die letzte Opposition ist dabei noch nicht einmal zugezogen, sie wird den Wert nur sehr wenig ändern, aber die Zuverlässigkeit bedeutend vergrößern. Noch mehr wird die nächste {\GaussWasy{87}} leisten. Suchen Sie doch auch die {\GaussGlyph{26B4}{GaussPallas.pdf}} so bald wie möglich auf.\quad . . . . .
\par

\par\SourceLeaf{435}\Needspace{7\baselineskip}\bigskip
\begin{center}
\pdfbookmark[2]{Gauss an Olbers, Göttingen, 2. Dezember 1817}{de-pallas-brief-18171202}
\textsc{Gauss} an \textsc{Olbers}, Göttingen, 2. Dezember 1817.
\end{center}
\noindent\hspace*{\parindent}. . . . .\quad Ich glaube, Ihnen schon einige Male von der Tafel für die Erleichterung der Berechnung des jedesmaligen Betrags der Pallasstörungen geschrieben zu haben. Seitdem ich die Beihilfe des Hrn. \textsc{Westphal} dabei entbehrte, habe ich an dem noch fehlenden Teil derselben nur langsam arbeiten mögen, seit einiger Zeit ist sie jedoch vollendet. Ich habe es nun für nötig gehalten, die sämtlichen bisher beobachteten 12 Gegenscheine von neuem mit Hilfe dieser Tafel mit Normalelementen zu vergleichen, die daraus entspringenden 23 Bedingungsgleichungen (in einem Gegenschein taugt die Breite nichts, da bloß \textsc{David} sehr schlechte Deklinationen beobachtete, No. V. von 1808) zu entwickeln und die 7 Korrektionen (die der {\GaussWasy{88}}-Masse eingeschlossen) daraus zu bestimmen. Diese mühsame Arbeit habe ich jetzt vorläufig (mit Vorbehalt einer kleinen Nachfeilung) vollendet. Die Übereinstimmung ist in der Tat zu bewundern, umso mehr, da ich die Saturnstörungen nicht zugezogen habe, die Hr. \textsc{Nicolai} berechnet hat, und die die Übereinstimmung merklich \textls[180]{schlechter} machen würden. Die Korrektion der Jupitermasse \((+\frac{1}{46})\) bestätigt sich nun immer mehr, die Summe der Quadrate der 12 Längenunterschiede, welche ohne diese Verbesserung nicht unter \(4064''\) heruntergebracht werden könnte, wird mit derselben bis auf \(241''\) gebracht, und nach meiner Wahrscheinlichkeitstheorie ist jetzt die Bestimmung der Jupitermasse aus den Pallasstörungen etwa dreimal so genau, als aus den Saturnbeobachtungen, aus denen bekanntlich \textsc{Laplace} ein mit dem meinigen in Widerspruch stehendes Resultat abgeleitet hat. Die Zuziehung der \textsc{Nicolai}schen Störungen vom Saturn würde übrigens die Korrektion der Jupitermasse nicht abändern. Sehen Sie hier die übrig gebliebenen Differenzen:
\begin{center}
\begingroup\small\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}lr r r r r@{}}
&&\multicolumn{1}{c}{Heliozentr.}&\multicolumn{1}{c}{Geozentr.}&\multicolumn{2}{c}{Differenz nach \textsc{Carlinis}}\\
&&\multicolumn{1}{c}{Länge}&\multicolumn{1}{c}{Breite}&\multicolumn{2}{c}{Bestimmung der Oppositionen}\\[3pt]
I.&1803&\(+0''{,}8\)&\(-1''{,}2\)&\(-5''{,}2\)&\(-30''{,}2\)\\
II.&1804&\(+4{,}0\)&\(-11{,}8\)&\(+4{,}5\)&\(-9{,}8\)\\
III.&1805&\(-2{,}1\)&\(-3{,}8\)&\(-3{,}7\)&\(+3{,}9\)\\
IV.&1807&\(-4{,}6\)&\(-2{,}3\)&\(+1{,}1\)&\(-4{,}5\)\\
V.&1808&\(-5{,}0\)&\(-16{,}5\mathpunct{::}\)&&
\end{tabular}
\endgroup
\end{center}
\SourceLeaf{436}
\begin{center}
\begingroup\small\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}lr r r r r@{}}
&&\multicolumn{1}{c}{Heliozentr.}&\multicolumn{1}{c}{Geozentr.}&\multicolumn{2}{c}{Differenz nach \textsc{Carlinis}}\\
&&\multicolumn{1}{c}{Länge}&\multicolumn{1}{c}{Breite}&\multicolumn{2}{c}{Bestimmung der Oppositionen}\\[3pt]
VI.&1809&\(+0''{,}7\)&\(-5''{,}1\)&&\\
VII.&1811&\(+2{,}4\)&\(-6{,}6\)&\(+2{,}9\)&\(+6{,}0\)\\
VIII.&1812&\(+10{,}7\)&\(+4{,}8\)&&\\
IX.&1813&\(-0{,}7\mathpunct{\raisebox{1ex}{.}}\)&\(-0{,}8\)&&\\
X.&1814&\(+1{,}8\)&\(-1{,}1\)&&\\
XI.&1816&\(-2{,}7\)&\(-8{,}5\)&&\\
XII.&1817&\(-6{,}5\)&\(+5{,}0\)&&
\end{tabular}
\endgroup
\end{center}
\par Diese Unterschiede sind umso unbedeutender, da die Bestimmung mehrerer Oppositionen von anderen Astronomen, z. B. \textsc{Carlini}, öfters von der meinigen mehr abweicht, als die obigen Differenzen betragen, Da l’appétit vient en mangeant, so denke ich die Oppositionen II und VIII noch einmal aus den Beobachtungen mit Zuziehung meiner oskulierenden Elemente berechnen zu lassen. Auch die Beobachtungen von 1802 denke ich noch diskutieren zu lassen. Die Längen stimmen jetzt noch besser als die Breiten, was nicht zu verwundern ist, da jene heliozentrisch, diese geozentrisch sind.
\par

\par\Needspace{7\baselineskip}\bigskip
\begin{center}
\pdfbookmark[2]{Gauss an Encke, Göttingen, 25. März 1818}{de-pallas-brief-18180325}
\textsc{Gauss} an \textsc{Encke}, Göttingen, 25. März 1818.
\end{center}
\noindent\hspace*{\parindent}. . . . .\quad Ihre so oft erprobte Bereitwilligkeit, mir durch Ihre große Rechnungsfertigkeit Gefälligkeit zu erweisen, wage ich abermals in Anspruch zu nehmen, hoffend, dass der Gegenstand auch für Sie selbst nicht ohne Interesse sein werde. Meine Tafel für die Störungen der Pallas ist nunmehr ganz vollendet, ihre Bequemlichkeit lässt mir nichts zu wünschen übrig. Ich habe die sämtlichen bisher beobachteten 12 Oppositionen von 1803 . . . . 1817 von Neuem mit Hilfe der Tafel mit den Elementen verglichen, diese nachgefeilt und eine herrliche Übereinstimmung erreicht. Hierbei sind nun die so zahlreichen Beobachtungen von 1802, die aber erst nach der Opposition anfingen, gar nicht genutzt, und ich wäre sehr begierig zu wissen, welche Übereinstimmung meine Elemente in jenem Jahrgang geben; vielleicht wäre es doch tunlich, die Opposition daraus zu erhalten, da die Vergleichung mit Elementen geschehen kann, die der Wahrheit so nahe kommen müssen, dass \SourceLeaf{437}auch etwas entferntere Beobachtungen gebraucht werden dürften. Möchten Sie also nicht die Güte haben:
\begin{quote}\small
»die scharfe Vergleichung der sämmtlichen Meridianbeobachtungen\\
»der Pallas vom April und Mai 1802 mit den osculirenden Elementen\\
»zu übernehmen?«
\end{quote}
\par Die Elemente selbst sind zufolge meiner Tafeln folgende, wobei Knoten und Perihel sich auf das mittlere Äquinoktium von der Epoche beziehen und als siderisch ruhend zu betrachten sind:
\begin{center}
\begingroup\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lr@{}}
\multicolumn{2}{c}{1802 April 19,49214 Göttinger Zeit}\\[3pt]
Mittlere Länge . . . . . . . . . . . . . .&\(166^0\;44'\;30''{,}43\)\\
Sonnennähe . . . . . . . . . . . . . . . . .&\(121\;12\;17{,}28\)\\
Aufsteigender Knoten . . . . . . . .&\(172\;27\;35{,}19\)\\
Exzentrizitätswinkel . . . . . . . . . .&\(14\;13\;27{,}83\)\\
Neigung der Bahn . . . . . . . . . . .&\(34\;37\;47{,}88\)\\
Tägl. mittl. tropische Bew. . . . .&\(770''{,}47396\)\\
Logarithmus der halben Achse . . . .&\(0{,}442\,2173.\)
\end{tabular}
\endgroup
\end{center}
\noindent Die Epoche der Länge mögen Sie erst so korrigieren, dass\quad . . . . .
\par

\par\Needspace{7\baselineskip}\bigskip
\begin{center}
\pdfbookmark[2]{Gauss an Olbers, Göttingen, 31. März 1818}{de-pallas-brief-18180331}
\textsc{Gauss} an \textsc{Olbers}, Göttingen, 31. März 1818.
\end{center}
\noindent\hspace*{\parindent}. . . . .\quad Da meine Tafeln [der Störungen], welche Pallas abseiten des Jupiter erleidet, jetzt ganz vollendet und die Elemente allen 12 bisherigen Oppositionen möglichst genau angepasst sind, so habe ich Hrn. \textsc{Encke} ersucht, sämtliche Beobachtungen von 1802 nach diesen Elementen zu berechnen. Obgleich Sie den Planeten erst etwas nach der Opposition entdeckten, so wird sich jetzt, da die Elemente so scharf bestimmt sind, jene doch vielleicht noch aus den Beobachtungen ableiten lassen.\quad . . . . .
\par

\par\Needspace{7\baselineskip}\bigskip
\begin{center}
\pdfbookmark[2]{Gauss an Schumacher, Göttingen, 17. März 1822}{de-pallas-brief-18220317}
\textsc{Gauss} an \textsc{Schumacher}, Göttingen, 17. März 1822.
\end{center}
\noindent\hspace*{\parindent}. . . . .\quad Was die Pallastafeln betrifft und die letzten Elemente, so sind alle darauf Bezug habenden Papiere so vereinzelt, dass es mir jetzt platterdings unmöglich ist, mich gleich wieder so hineinzustudieren, dass ich zur \SourceLeaf{438}zuverlässigen Berechnung Anleitung geben könnte. Falls nicht noch etwas dazwischenkommt, was dieses Jahr die Fortsetzung meiner Messungen suspendiert oder verhindert, so müssen die Astronomen sich diesmal helfen so gut sie können.\quad . . . . .
\par

\par\Needspace{7\baselineskip}\bigskip
\begin{center}
\pdfbookmark[2]{Gauss an Gerling, Göttingen, 8. Februar 1834}{de-pallas-brief-18340208}
\textsc{Gauss} an \textsc{Gerling}, Göttingen, 8. Februar 1834.
\end{center}
\noindent\hspace*{\parindent}. . . . .\quad Ich habe dieser Tage (nach mehrjähriger Unterbrechung) die der Opposition nahe Pallas zu beobachten angefangen, wo \textsc{Encke}s Ephemeride etwa 5 Min. fehlt. Es ist mir dabei ein schmerzlicher Gedanke, dass meine vor mehr als 20 Jahren gemachte Arbeit über die Pallasstörungen ohne Fortsetzung, Entwicklung und Bekanntmachung bisher hat bleiben müssen, auch wahrscheinlich wie vieles andere einst mit mir untergehen wird. Sie glauben nicht, wie schwer es mir durch so vielfache Zersplitterung der Zeit sowie unter dem Druck so mancher Verhältnisse wird, eine wissenschaftliche Arbeit durchzuführen.\quad . . . . .
\par

\par\Needspace{7\baselineskip}\bigskip
\begin{center}
\pdfbookmark[2]{Encke an Gauss, Berlin, 4. Oktober 1834}{de-pallas-brief-18341004}
\textsc{Encke} an \textsc{Gauss}, Berlin, 4. Oktober 1834.
\end{center}
\noindent\hspace*{\parindent}\{. . . . .\quad Die Methode der partiellen Störungen, welche Sie mir im Jahr 1811 vorzutragen die Güte hatten, hatten Sie mir damals unter der Äußerung mitgeteilt, dass Sie sie nicht verbreitet zu sehen wünschten, da Sie selbst etwas darüber mitteilen wollten. Ich habe sie seitdem beständig angewandt und bin jetzt durch das Jahrbuch genötigt, sie auf die vier kleinen Planeten und außerdem noch auf den Kometen von kurzer Umlaufszeit fortwährend anzuwenden. \textsc{Heiligenstein}s Tod hat es auch für die Ceres notwendig gemacht, was in diesen Ferien geschehen ist. Indessen sehe ich voraus, dass es mir in Zukunft allein nicht mehr möglich sein wird, und dass, selbst wenn ein oder der andere Ihrer Schüler einen oder den anderen Planeten übernehmen wollte, mir damit nicht geholfen sein würde, weil ich höchst wahrscheinlich selbst die Arbeiten über den Kometen einem anderen zu übertragen genötigt sein werde. Ich möchte Sie deswegen ersuchen, mir zu erlauben, diese Mitteilung Ihrer Methoden jedem machen zu dürfen, dem ich eine solche Arbeit anvertraue, da ohne die freie Mitteilung eine Hilfe nicht möglich ist und noch mehr würden Sie mich beglücken, wenn Sie mir erlauben wollten, etwa in einem Anhang des Jahrbuchs die Methode ausführlich vorzutragen.\quad\mbox{. . . . .\}}
\par

\par\Needspace{7\baselineskip}\bigskip
\begin{center}
\SourceLeaf{439}
\pdfbookmark[2]{Gauss an Encke, Göttingen, 13. Oktober 1834}{de-pallas-brief-18341013}
\textsc{Gauss} an \textsc{Encke}, Göttingen, 13. Oktober 1834.
\end{center}
\noindent\hspace*{\parindent}. . . . .\quad Was endlich meine Methode der speziellen Perturbationsrechnung anlangt, so lasse ich mir gern gefallen, dass Sie solche öffentlich bekannt machen\HistoricalNoteEight{Vgl. die Aufsätze von \textsc{Encke} in den Berliner Astronomischen Jahrbüchern für 1837 und 1838, speziell die Anmerkung im ersteren, S. 251.]}, da ich vorerst noch nicht weiß, wann oder ob ich selbst dazu kommen könnte und durch jenes Expedienz jedenfalls der sonst vielleicht zu besorgende indiskrete Missbrauch der Privatmitteilung an andere von selbst wegfällt. Meine Zahlen für die früheren Pallasoppositionen werde ich Ihnen aufsuchen, sowie die Beträge der entsprechenden Elementstörungen: seit langer Zeit sind aber die darauf bezüglichen Papiere mir nicht durch die Hände gegangen.\quad\mbox{. . . . .}
\par

\par\Needspace{7\baselineskip}\bigskip
\begin{center}
\pdfbookmark[2]{Hansen an Gauss, Gotha, 7. Februar 1843}{de-pallas-brief-18430207}
\textsc{Hansen} an \textsc{Gauss}, Gotha, 7. Februar 1843.
\end{center}
\noindent\hspace*{\parindent}\{Es gereicht mir zu besonderem Vergnügen Ihnen mit der heutigen Post das Resümee einer Abhandlung übersenden zu können, worin ich ein Verfahren beschrieben habe, um die absoluten Störungen (d. h. die Störungen für die unbestimmte Zeit \(t\)) der Himmelskörper zu berechnen, die sich in Bahnen von beliebiger elliptischer Exzentrizität und Neigung bewegen. Bekanntlich ist dies eine bis jetzt ungelöste Aufgabe, und eine Aufgabe, von welcher man hie und da die Möglichkeit der Auflösung bezweifelt hat. Erstes Beispiel der Anwendung meines Verfahrens ist die Berechnung der Störungen, die der \textsc{Encke}sche Komet vom Saturn erleidet; andere Beispiele werde ich in der Abhandlung selbst, die zum Druck fertig ist, geben. Das Verfahren ist nicht bloß auf Bahnen von großer Exzentrizität anwendbar, sondern die Exzentrizität der Ellipse kann beliebig sein. Namentlich ist die Berechnung der Störungen, die die Pallas vom Jupiter erleidet, nach meinem Verfahren sehr leicht, und diese Störungen werden aus einer mäßig großen Anzahl von Gliedern bestehen, aus einer geringeren Anzahl wie die Mondstörungen. Ich habe also hiermit eine anwendbare Auflösung der Aufgabe gegeben, die die Pariser Akademie im Jahr 1811 mit doppeltem Preis aufstellte.
\par\SourceLeaf{440}Sie werden in dem Resümee bloß die Darlegung des Verfahrens für den Fall finden, wo der Radiusvektor des Kometen kleiner ist wie der des Planeten; der entgegengesetzte Fall ist darin nur kurz angedeutet, aber Sie werden sogleich sehen, wie ich in diesem Falle verfahre.
\par Ich habe schon vor einer Reihe von Jahren ein Verfahren gefunden um die Reihenentwicklung der Störungsfunktion durch Hilfe von elliptischen Transzendenten auszuführen. Ich brauche dazu außer einigen leicht zu findenden Theoremen, und denjenigen die Sie in Ihrer berühmten »Determinatio attractionis etc.« betitelten Abhandlung gegeben haben, das Integral
\[
\frac{1}{2\pi}\int\frac{\alpha+\alpha'\cos T+\alpha''\sin T}{\gamma+\gamma'\cos T+\gamma''\sin T}\frac{\mathrm{d}T}{\BareRoot{(mm\cos T^2+nn\sin T^2)}}\mathpunct{\raisebox{.45ex}{,}}
\]
welches in den Schriften über die elliptischen Transzendenten nicht vorkommt. (Die Bezeichnungen sind die Ihrer angeführten Abhandlung.) Für die Berechnung dieses Integrals habe ich folgende Vorschriften gefunden. Man mache
\[
\begin{gathered}
\alpha''\gamma''=p,\quad(\alpha'\gamma''+\alpha''\gamma')=q,\quad\alpha'\gamma'=r;\\
1+\gamma''\gamma''=p_1,\quad2\gamma'\gamma''=q_1,\quad1+\gamma'\gamma'=r_1,
\end{gathered}
\]
ferner
\[
\begin{aligned}
p'&=2m'm'(p_1r+pr_1)\\
q'&=m'q(mr_1-np_1)+m'q_1(mr-np)\\
r'&=(np+mr)(np_1+mr_1)-n'n'qq_1\\
p_1'&=4m'm'p_1r_1\\
q_1'&=2m'q_1(mr_1-np_1)\\
r_1'&=(np_1+mr_1)^2-n'n'q_1q_1.
\end{aligned}
\]
\par Sind hieraus \(p',\ q',\ r',\ p_1',\ q_1',\ r_1'\) gefunden, so berechne man durch dieselben 6 Ausdrücke mit Zugrundelegung dieser Größen, die Größen \(p'',\ q'',\ r'',\ p_1'',\ q_1'',\ r_1''\) und so fort. Diese Größen konvergieren aber sehr rasch nach den Grenzen
\[
p_1^{(\nu)}=r_1^{(\nu)},\quad q_1^{(\nu)}=0,\quad p^{(\nu)}=r^{(\nu)},\quad q^{(\nu)}=0
\]
und wenn diese Grenzen erreicht sind, ist der Wert des obigen Integrals
\[
=\frac{p^{(\nu)}}{p_1^{(\nu)}\mu}\mathpunct{\raisebox{.45ex}{,}}
\]
wo \(\mu\) das arithmetisch-geometrische Mittel aus \(m\) und \(n\) ist. In allen Fällen, \SourceLeaf{441}in welchen ich die vorstehenden Formeln bereits angewandt habe, ist die Konvergenz der obigen Größen zur gemeinschaftlichen Grenze ebenso stark, wie die der Größen \(m\) und \(n\) zu ihrer Grenze \(\mu\). Ich erlaube mir ein aus der Natur entlehntes Beispiel hier anzuführen. Es fand sich
\[
\begin{array}{r@{\,}c@{\,}l@{\quad}r@{\,}c@{\,}l@{\quad}r@{\,}c@{\,}l}
\log m&=&0{,}016\,3851&\log p&=&0{,}368\,2319_n&\log p_1&=&0{,}460\,6912\\
\log n&=&9{,}548\,7463&\log q&=&8{,}438\,7296&\log q_1&=&8{,}821\,2120_n\\
&&&\log r&=&6{,}374\,0322&\log r_1&=&0{,}000\,2522
\end{array}
\]
und hieraus ergab sich
\[
\begin{array}{r@{\,}c@{\,}l@{\quad}r@{\,}c@{\,}l@{\quad}r@{\,}c@{\,}l}
\log m'&=&9{,}842\,6840&\log p'&=&0{,}354\,7552_n&\log p_1'&=&0{,}748\,3714\\
\log n'&=&9{,}782\,5657&\log q'&=&8{,}57727_n&\log q_1'&=&7{,}19751_n\\
&&&\log r'&=&0{,}230\,7606_n&\log r_1'&=&0{,}627\,9994\\\cline{2-3}\cline{5-6}\cline{8-9}
\log m''&=&9{,}813\,6642&\log p''&=&1{,}210\,3355_n&\log p_1''&=&1{,}605\,7592\\
\log n''&=&9{,}812\,6249&\log q''&=&8{,}02648&\log q_1''&=&6{,}95555\\
&&&\log r''&=&1{,}210\,4711_n&\log r_1''&=&1{,}605\,7688\\\cline{2-3}\cline{5-6}\cline{8-9}
\log m'''&=&9{,}813\,1448&\log p'''&=&3{,}044\,5167_n&\log p_1'''&=&3{,}439\,8774\\
\log n'''&=&9{,}813\,1446&\log q'''&=&\text{—}&\log q_1'''&=&5{,}899\\
&&&\log r'''&=&3{,}044\,5171_n&\log r_1'''&=&3{,}439\,8776
\end{array}
\]
sodass man entschieden mit \(p'''\) ausreicht, und schon bei \(p''\) die Rechnung hätte schließen können, denn \(p'''\) und \(p_1'''\) gibt den Logarithmus des Integrals
\[
=9{,}791\,4947_n
\]
und \(p''\) und \(p_1''\) geben denselben \(=9{,}791\,4946_n\).
\par Diese Berechnung dieses Integrals, obgleich sicher, ist länger wie die Berechnung der beiden anderen von \(\mu\) und \(\nu\) (Determinatio attr. etc.) abhängigen Integrale, und dieser Umstand veranlasst mich Sie zu fragen, ob Sie ein einfaches Berechnungsverfahren des oben angeführten Integrals besitzen, sowie zur Bitte, in diesem Fall mir selbiges, mit der Erlaubnis zur angemessenen Bekanntmachung in meiner Abhandlung, gütigst mitteilen zu wollen.\quad\mbox{. . . . .\}}
\par

\par\Needspace{7\baselineskip}\bigskip
\begin{center}
\SourceLeaf{442}
\pdfbookmark[2]{Gauss an Hansen, Göttingen, 11. März 1843}{de-pallas-brief-18430311}
\textsc{Gauss} an \textsc{Hansen}, Göttingen, 11. März 1843.
\end{center}
\noindent\hspace*{\parindent}Von einer Woche zur anderen ist mein Dank für die gefällige Übersendung des Berliner Monatsberichts (der um dieselbe Zeit auch auf gewöhnlichem Wege mir zu Gesicht kam) verschoben, weil ich hoffte, einige Zeit zu gewinnen, in den Gegenstand etwas weiter in meiner Antwort eingehen zu können. Leider ist diese Hoffnung getäuscht, und selbst in den bevorstehenden Ferien, für welche sich schon im Voraus so viele Rückstände und neue Abhaltungen gesammelt haben, darf ich mir kaum Hoffnung für einige freie Muße machen.
\par Ich beschränke mich daher darauf, meine Freude darüber auszusprechen, dass Sie bei den Perturbationsrechnungen auf ähnliche Art verfahren, wie ich schon vor mehr als 30 Jahren bei meinen weitumfassenden Rechnungen über die Pallasstörungen zu Werke gegangen bin, insofern Sie den Gebrauch von Reihen nach den Exzentrizitäten und Neigungen ganz kassieren. Freilich haben Sie für die Kometenstörungen auch ganz besondere noch andere Untersuchungen nötig gehabt, zu denen für die Pallas keine Veranlassung sich fand, und überhaupt in vielen anderen Beziehungen abweichende Wege eingeschlagen. Bei den Störungen der Pallas durch Jupiter brauchte ich die Methode der variablen Elemente, und zwar mit Vorbedacht, denn obgleich man so 6 Elemente zu behandeln hat, während bei dem anderen Verfahren nur halb so viele sind, so habe ich doch für den praktischen Gebrauch jenes vorgezogen. Man braucht die Rechnung für jedes Jahr nur einmal (für Einen Tag) zu machen, wozu ich eine besondere Hilfstafel konstruierte, vermittelst welcher in vergleichsweise sehr kurzer Zeit die Rechnung absolviert werden kann, obgleich zusammen 801 Gleichungen (1602, wenn die Sinus- und Kosinusglieder desselben Arguments getrennt gezählt werden. Es sind vollständig alle, deren Koeffizient über \(0''{,}1\) geht) berücksichtigt worden\footnote{Es ist wohl unnötig zu bemerken, dass die Arbeit, von der ich jetzt spreche, \textls[180]{ganz} verschieden ist von der gleichfalls von mir für den ganzen Zeitraum von 1802 bis etwa 1818 oder 1820 fortgeführten Rechnung durch Quadratur. Diese nenne ich spezielle, jene generelle Rechnung und letztere hat in jener eine bei so ausgedehnten Rechnungen höchst notwendige Kontrolle gefunden.}. Durch sehr einfache Mittel kann man dann das Resultat für die ganze \SourceLeaf{443}Beobachtungssaison ausreichend machen, ohne der Schärfe etwas zu vergeben. Auch die Störung durch Saturn wurde berechnet und die durch Mars nach einer wesentlich verschiedenen Methode angefangen, aber nicht vollendet. Andere immer weiter sich verzweigende Geschäfte haben mir später gar nicht erlaubt, auf jene Arbeiten wieder zurückzukommen, und es steht dahin, ob in meinem Alter ich Muße und Lust haben werde, mich wieder in die Sachen hineinzuarbeiten, da noch so viele andere Dinge sind, die ich ebenso ungern untergehen lassen möchte. Sie sind sehr glücklich, dass Sie in einer äußeren Lage sind, wo Sie Ihre Zeit nicht zu versplittern brauchen, und es wird mir jedenfalls zur Beruhigung gereichen, dass dieser Zweig der Astronomie bei Ihnen in den besten Händen ist. Ob ich bei den Marsstörungen etwas mit Ihrer mir angezeigten Integrationsart Zusammenhängendes gebraucht habe, kann ich jetzt, wo mir die Sachen seit fast 25 Jahren entfremdet sind, nicht bestimmt ermitteln, möchte es aber fast bezweifeln.\quad\mbox{. . . . .}
\par

\par\Needspace{7\baselineskip}\bigskip
\begin{center}
\pdfbookmark[2]{Gauss an Bessel, Göttingen, 21. März 1843}{de-pallas-brief-18430321}
\textsc{Gauss} an \textsc{Bessel}, Göttingen, 21. März 1843.
\end{center}
\noindent\hspace*{\parindent}\mbox{. . . . .}\quad Die erste [\textsc{Bessel}sche] Abhandlung über die Jupitermasse hat bei mir eine Erinnerung geweckt, die mir immer schmerzhaft ist, nämlich an meine alte Arbeit über die Pallasstörungen. Sie ist seit fast einem Vierteljahrhundert mir so fremd geworden, dass es mir schwer wird, mich selbst in den vorhandenen Papieren zu orientieren. Die Notwendigkeit einer Vergrößerung der \textsc{Laplace}schen Jupitermasse wurde freilich sogleich erkannt, ich setzte sie anfangs auf \(\frac{48}{47}\), ohne dass ich in diesem Augenblick ausfinden kann, wann ich diese Bestimmung gemacht habe. Ich finde aber später, dass aus den ersten 10 Oppositionen, \(-2376\) Tage . . . . . \(+1759{,}5\) Tage (von Anfang 1810 als Epoche gerechnet), die Elemente von Grund aus verbessert sind, und darin u.\,a. auch jener Bruch auf \(\frac{43}{42}\) vergrößert ist. Es fand sich die Summe der Quadrate der übrig bleibenden Fehler (NB. ohne Berücksichtigung anderer Störungen, namentlich der durch Saturn):
\begin{center}
\GaussNewcommand{\arraystretch}{1.3}
\begin{tabular}{@{}lrr@{}}
\textsc{Laplaces} Masse \(\left[\frac{1}{1067{,}09}\right]\) & (Hel.) Länge \(3175{,}69\) & (Hel.) Breite \(348{,}54\) \\
vergrößert um \(\frac{1}{47}\) & \(963{,}78\) & \(318{,}47\) \\
vergrößert um \(\frac{1}{42}\) & \(918{,}46\) & \(322{,}66\).
\end{tabular}
\end{center}
\par\SourceLeaf{444}Dann findet sich noch eine neue Verbesserungsrechnung aller Elemente, gestützt auf die ersten 12 Oppositionen, allein in den Papieren, die ich jetzt auffinden kann, ist die Rechnung nicht ganz zu Ende geführt. Eben bei diesem Suchen fand ich aber noch einige ältere Papiere, worauf eine ähnliche Rechnung aus den ersten 9 Oppositionen steht\HistoricalNoteEight{S. 561 dieses Bandes.]}, ohne dass ich darum mit Gewissheit sagen kann, ob nicht noch früher die Korrektur der Masse gefunden ist. Zugleich aber sehe ich, dass, was oben aus dem Gedächtnis geschrieben war, falsch gewesen ist, nämlich die Störungen durch Saturn sind allerdings mit berücksichtigt. Es ist wohl überflüssig zu bemerken, dass allen diesen Rechnungen diejenige Störungstheorie zugrunde liegt, die ich die allgemeine nenne, indem danach ihr Betrag für jede beliebige Zeit gefunden wird. Es sind dabei zusammen über 800 Gleichungen (wenn man diejenigen, welche Sinus und Kosinus desselben Winkels enthalten, zusammenfasst, ohne diese Zusammenfassung also über 1600), und diese Theorie war mehr als einmal ganz durchgearbeitet, was nötig war, um erst die mittleren Elemente selbst zu erhalten. Neben dieser generellen Theorie war aber zugleich fortwährend die Rechnung durch Quadraturen fortgeführt, welche für jene eine ganz unentbehrliche Kontrolle lieferte. --- Das Letzte, was sich vorfindet, ist die Berechnung und Vergleichung der 14\textsuperscript{ten} Opposition vom 6. Januar 1820. Ob oder wann ich dazu kommen werde, in diese Arbeiten mich wieder hineinzustudieren und sie zu redigieren und zu publizieren, steht dahin. Ohne eine Abänderung meiner äußeren Lage, so dass ich völlig frei über meine Zeit schalten kann, wird es schwerlich geschehen, zumal da so viele andere Dinge noch sich präsentieren, die ich ebenso ungern untergehen lassen mag, oder richtiger, auf die ich selbst größeren Wert lege.
\par\bigskip\centerline{\rule{3cm}{.4pt}}\par

\clearpage
\SourceLeaf{445}
\fancyhead[L]{\small STÖRUNGEN DER PALLAS. NACHLASS.}
\pdfbookmark[1]{Nachlass. [II.] Darstellung einer neuen Methode}{de-pallas-II-exposition}
\begin{center}
{\Large NACHLASS.\par}
\bigskip
{\large [II.] DARSTELLUNG\par}
{\large EINER NEUEN METHODE\par}
ZUR BERECHNUNG DER PLANETENSTÖRUNGEN\par
MIT ANWENDUNG AUF DIE NUMERISCHE BERECHNUNG\par
DER STÖRUNGEN DER BEWEGUNG DER PALLAS.
\end{center}
\begin{flushright}
\begin{minipage}{.94\textwidth}
\small\raggedright
. . . . . their motions, periods and their laws\\
Give me to scan.\quad \textsc{Thomsons} Autumn 1346.
\par\medskip
See, how associate round their central sun,\\
Their faithful rings the circling planets run\\
Exactly tracing their appointed sphere.\\
\hspace*{1em}Boyle on deity: Elegant Extracts p. 126.
\end{minipage}
\end{flushright}
\noindent\hspace*{\parindent}Die Berechnung der Planetenstörungen lässt sich in zwei verschiedenen Formen durchführen. In der einen Form bezieht man die Bewegung eines Planeten auf konstante oder nur säkularen Änderungen unterworfene Elemente. Den unter dieser Annahme berechneten Radiusvektor, die Länge in der Bahn und die Breite korrigiert man durch periodische Gleichungen. In der anderen Form bezieht man die Bewegung auf eine veränderliche Ellipse, die die Bewegung zu jedem Zeitpunkt ohne weitere Korrektur genau darstellt. Es ist hinlänglich bekannt, mit welchem Erfolg man sich bisher für die Störungen der früher bekannten Planeten ausschließlich der ersten Form bedient hat. Man weiß jedoch, dass dieser Erfolg vor allem von mehreren günstigen Umständen abhängt, die bei einigen der neuen Planeten nicht mehr in gleicher Weise vorliegen. Die Bahn der Pallas ist gegen die Bahn des Jupiter um 34 Grad geneigt und hat eine \SourceLeaf{446}Exzentrizität, die fast gleich \(\frac{1}{4}\) ist. Die Bahn der Juno ist bei sehr beträchtlicher Neigung noch exzentrischer. In diesen Fällen erschienen die älteren Methoden undurchführbar.
\par Die neuen Methoden, die den Gegenstand dieser Abhandlung bilden, liefern die Störungen unmittelbar in der zweiten Form. Es wäre in der Tat leicht, die einmal gefundenen Störungen der Elemente in Störungen der drei Koordinaten umzurechnen, wenn man dies für zweckmäßig hielte. Wir sind jedoch der Ansicht, dass man sich diese Arbeit ersparen und bei den Störungen der Elemente bleiben kann. Zwar gibt es sechs solcher Elemente, und die Störungen der drei Koordinaten scheinen bei numerischen Anwendungen nur die Hälfte der Arbeit zu erfordern. Dieser Nachteil entfällt jedoch immer dann, wenn mehrere Orte des Planeten zu berechnen sind, die durch einen mäßigen Zeitraum getrennt sind. In diesem in der Praxis häufigsten Fall genügt ein einziger Satz von Elementen, während die andere Methode die Berechnung der Ungleichheiten der Koordinaten für mindestens zwei verschiedene Epochen erfordert. Bezieht man alle Ungleichheiten auf die Elemente selbst, so muss man auf den Vorteil einer Hilfstafel für die Mittelpunktsgleichung und den Radiusvektor in einer unveränderlichen Ellipse verzichten. Dieser Vorteil fällt bei einem Planeten, der so vielen Ungleichheiten unterliegt wie Pallas, ebenfalls kaum ins Gewicht und kann sogar durch andere Vereinfachungen der Rechnung ausgeglichen werden, die hier anzuführen überflüssig wäre.
\par\bigskip\centerline{\rule{3cm}{.4pt}}\par

\par\Needspace{18\baselineskip}\bigskip
\pdfbookmark[2]{Erster Abschnitt. Elliptische Bewegung.}{de-pallas-II-section1}
\begin{center}
{\large\bfseries Erster Abschnitt.\par}
\medskip\textit{Elliptische Bewegung.}
\end{center}
\begin{flushright}
\begin{minipage}{.94\textwidth}
\small\raggedright
. . . . . Ye other wandring fires that move\\
In mystic dance, not without song, resound\\
His praise, who out of darkness call’d up light.\\
\hspace*{2em}\textsc{Milton}, Paradise lost.
\end{minipage}
\end{flushright}
\pdfbookmark[3]{Darstellung, 1}{de-pallas-II-article1}
\begin{center}\textbf{1.}\end{center}
\noindent\hspace*{\parindent}Es seien \(x,y,z\) die Koordinaten eines Planeten in Bezug auf drei zueinander senkrechte Ebenen durch den Mittelpunkt der Sonne. Ferner sei \(t\) die Zeit, \(m\) die Summe der Massen der Sonne und des Planeten und \(r\) der Abstand des \SourceLeaf{447}Planeten von der Sonne. Sieht man von den Störungen ab, so erhält man
\[
\begin{array}{rl}
1)\quad&0=\dfrac{\mathrm{dd}x}{\mathrm{d}t^2}+\dfrac{mx}{r^3}\\[5pt]
2)\quad&0=\dfrac{\mathrm{dd}y}{\mathrm{d}t^2}+\dfrac{my}{r^3}\\[5pt]
3)\quad&0=\dfrac{\mathrm{dd}z}{\mathrm{d}t^2}+\dfrac{mz}{r^3}\mathpunct{\cdot}
\end{array}
\]
\par Setzt man folglich
\[
\begin{array}{rl}
4)\quad&\dfrac{y\mathrm{d}z-z\mathrm{d}y}{\mathrm{d}t}=A\\[5pt]
5)\quad&\dfrac{z\mathrm{d}x-x\mathrm{d}z}{\mathrm{d}t}=B\\[5pt]
6)\quad&\dfrac{x\mathrm{d}y-y\mathrm{d}x}{\mathrm{d}t}=C,
\end{array}
\]
so sind \(A,B,C\) konstante Größen, die daher vom Anfangszustand abhängen. Aus diesen Gleichungen erhält man
\[
\begin{array}{rl}7)\quad&Ax+By+Cz=0.\end{array}
\]
\par Die Bahn liegt also in einer Ebene, die durch den Mittelpunkt der Sonne geht. Ferner gilt
\[
\begin{gathered}
rr=xx+yy+zz\\
r\mathrm{d}r=x\mathrm{d}x+y\mathrm{d}y+z\mathrm{d}z\\
\begin{aligned}
r\mathrm{dd}r+\mathrm{d}r^2&=x\mathrm{dd}x+y\mathrm{dd}y+z\mathrm{dd}z+\mathrm{d}x^2+\mathrm{d}y^2+\mathrm{d}z^2\\
&=\mathrm{d}x^2+\mathrm{d}y^2+\mathrm{d}z^2-\frac{m\mathrm{d}t^2}{r}\mathpunct{\cdot}
\end{aligned}
\end{gathered}
\]
\par Nun liefern die Gleichungen 4, 5, 6
\[
\begin{aligned}
(AA+BB+CC)\mathrm{d}t^2
&=(xx+yy+zz)(\mathrm{d}x^2+\mathrm{d}y^2+\mathrm{d}z^2)\\
&\qquad{}-(x\mathrm{d}y+y\mathrm{d}y+z\mathrm{d}z)^2\\
&=rr(\mathrm{d}x^2+\mathrm{d}y^2+\mathrm{d}z^2)-rr\mathrm{d}r^2\\
&=r^3\mathrm{dd}r+mr\mathrm{d}t^2.
\end{aligned}
\]
\par Setzt man also
\[
\frac{AA+BB+CC}{m}=p,\qquad r-p=u,
\]
so erhält man \(0=\frac{\mathrm{dd}u}{\mathrm{d}t^2}+\frac{u}{r^3}\mathpunct{\raisebox{.45ex}{,}}\) eine Gleichung, die den ersten drei entspricht. Man sieht also, dass, wenn man
\[
\begin{array}{rl}
8)\quad&\dfrac{x\mathrm{d}u-u\mathrm{d}x}{\mathrm{d}t}=F\\[5pt]
9)\quad&\dfrac{y\mathrm{d}u-u\mathrm{d}y}{\mathrm{d}t}=G\\[5pt]
10)\quad&\dfrac{z\mathrm{d}u-u\mathrm{d}z}{\mathrm{d}t}=H,
\end{array}
\]
\SourceLeaf{448}setzt, \(F,G,H\) ebenfalls konstante Größen sind, die vom Anfangszustand abhängen. Verbindet man diese Formeln mit 4, 5, 6, so erhält man
\[
\begin{array}{rl}
11)\quad&Gz-Hy=A(r-p)\\
12)\quad&Hx-Fz=B(r-p)\\
13)\quad&Fy-Gx=C(r-p).
\end{array}
\]
\par Aus diesen Gleichungen folgt leicht, dass die Projektionen der Bahn und die Bahn selbst Kurven zweiter Ordnung sind, dass die Bahn den Halbparameter \(p\) hat und dass der Mittelpunkt der Sonne einen ihrer Brennpunkte einnimmt. Ferner liefern sie unmittelbar eine Bedingungsgleichung zwischen den sechs Konstanten \(A,B,C,F,G,H\)
\[
\begin{array}{rl}14)\quad&AF+BG+CH=0.\end{array}
\]
\par Ebenso erhält man aus den Gleichungen 8, 9, 10
\[
\begin{aligned}
&(FF+GG+HH)\mathrm{d}t^2\\
&=(xx+yy+zz)\mathrm{d}u^2-2(x\mathrm{d}x+y\mathrm{d}y+z\mathrm{d}z)u\mathrm{d}u\\
&\qquad{}+(\mathrm{d}x^2+\mathrm{d}y^2+\mathrm{d}z^2)uu\\
&=rr\mathrm{d}r^2-2r\mathrm{d}r\mathpunct{.}(r-p)\mathrm{d}r+(\mathrm{d}x^2+\mathrm{d}y^2+\mathrm{d}z^2)(r-p)^2\\
&=(AA+BB+CC)\left(1-\frac{2p}{r}\right)\mathrm{d}t^2+(\mathrm{d}x^2+\mathrm{d}y^2+\mathrm{d}z^2)pp.
\end{aligned}
\]
\par Setzt man also
\[
\begin{array}{rl}15)\quad&\dfrac{FF+GG+HH}{AA+BB+CC}=1-\dfrac{p}{a}\mathpunct{\raisebox{.45ex}{,}}\end{array}
\]
so erhält man
\[
\begin{array}{rl}16)\quad&0=\dfrac{\mathrm{d}x^2+\mathrm{d}y^2+\mathrm{d}z^2}{\mathrm{d}t^2}-\dfrac{2m}{r}+\dfrac{m}{a}\mathpunct{\cdot}\end{array}
\]
\par Man hätte dieselbe Gleichung erhalten können, indem man die Gleichungen 1, 2, 3 mit \(2\mathrm{d}x,\ 2\mathrm{d}y,\ 2\mathrm{d}z\) multipliziert und die Summe integriert. Die vorstehende Herleitung hat den Vorteil, den Zusammenhang zwischen der Konstanten, die diese Integration eingeführt hätte, und den schon gefundenen Konstanten zu zeigen.
\par

\par\Needspace{8\baselineskip}\bigskip
\pdfbookmark[3]{Darstellung, 2}{de-pallas-II-article2}
\begin{center}\textbf{2.}\end{center}
\noindent\hspace*{\parindent}Setzt man in Gleichung 16 \(\mathrm{d}x^2+\mathrm{d}y^2+\mathrm{d}z^2=\mathrm{d}r^2+\frac{pm\mathrm{d}t^2}{rr}\mathpunct{\raisebox{.45ex}{,}}\) so erhält man \(\frac{\mathrm{d}r^2}{\mathrm{d}t^2}=-\frac{m}{a}+\frac{2m}{r}-\frac{pm}{rr}\mathpunct{\raisebox{.45ex}{;}}\) an den Punkten der Bahn, an denen \(r\) ein Maximum \SourceLeaf{449}oder ein Minimum annimmt, muss daher \(\frac{m}{a}-\frac{2m}{r}+\frac{pm}{rr}=0\) gelten. Das ergibt für \(r\) zwei Werte, nämlich \(r=a+\BareRoot{(aa-ap)}\) und \(r=a-\BareRoot{(aa-ap)}\). Daraus ist ersichtlich, dass \(2a\) die große Achse ist und \(\frac{\BareRoot{(aa-ap)}}{a}\mathpunct{\raisebox{.45ex}{,}}\) wobei wir diese Größe \(=e\) setzen, die Exzentrizität ist. Also gilt
\[
\begin{gathered}
p=a(1-ee)\\[4pt]
\mathrm{d}t^2=\frac{arr\mathrm{d}r^2}{m(aaee-(a-r)^2)}\mathpunct{\cdot}
\end{gathered}
\]
\par Um diese Gleichung zu integrieren, setzen wir
\[
\begin{array}{rl}17)\quad&a-r=ae\cos E,\end{array}
\]
woraus folgt
\[
\mathrm{d}t^2=\frac{arr\mathrm{d}E^2}{m}\mathpunct{\raisebox{.45ex}{;}}
\]
Setzt man nun, was zulässig ist, voraus, dass \(E\) stets zunimmt, so gilt
\[
\mathrm{d}t=\BareRoot{\frac{a}{m}}\cdot r\mathrm{d}E=\BareRoot{\frac{a^3}{m}}\cdot(1-e\cos E)\mathrm{d}E.
\]
\par Setzen wir also
\[
\begin{array}{rl}
18)\quad&\BareRoot{\dfrac{m}{a^3}}=n\\[6pt]
19)\quad&E-e\sin E-nt=\varepsilon,
\end{array}
\]
so zeigt die Gleichung \(n\mathrm{d}t=(1-e\cos E)\mathrm{d}E\), dass \(\varepsilon\) eine Konstante ist. Man sieht, dass \(E\) das bezeichnet, was die Astronomen die exzentrische Anomalie nennen, \(nt+\varepsilon\) die mittlere Anomalie, \(n\) die mittlere Bewegung in der Zeiteinheit und \(\varepsilon\) die Epoche der mittleren Anomalie zur Zeit null. Außerdem ist klar, dass \(E\) in der Zeit eines Umlaufs um \(360^{0}\) oder um \(2\pi\) zunehmen muss, wobei \(2\pi\) der Umfang eines Kreises vom Radius \(1\) ist. Bezeichnet man diese Zeit also mit \(T\), so gilt
\[
nT=2\pi\qquad\text{oder}\qquad T=2\pi\BareRoot{\frac{a^3}{m}}\mathpunct{\raisebox{.45ex}{,}}
\]
was auf den Satz von \textsc{Kepler} hinausläuft.
\par Damit erhält man auch das Maß der Massen, sobald man die Einheiten der Zeit und des Raumes gewählt hat, nämlich
\[
m=\frac{4\pi\pi a^3}{TT}\mathpunct{\cdot}
\]
\par Wählt man also als die eine Einheit den mittleren Sonnentag und als die andere den \SourceLeaf{450}Wert von \(a\) in der Erdbahn und setzt außerdem \(T=365{,}2[563835]\) voraus, so erhält man
\begin{center}
\textit{Summe der Massen der Sonne und der Erde}\par\nobreak
\mbox{. . . . \(0{,}000295913[0424]\)}
\end{center}
oder, wenn man annimmt, dass die erstere \(354710\)-mal so groß ist wie die letztere
\begin{center}
\textit{Masse der Sonne} . . . . \(0{,}000295912[2082]\),
\end{center}
deren gewöhnlicher Logarithmus \(6{,}471\;1628\;828-10\) ist.

\par\Needspace{8\baselineskip}\bigskip
\pdfbookmark[3]{Darstellung, 3}{de-pallas-II-article3}
\begin{center}\textbf{3.}\end{center}
\noindent\hspace*{\parindent}Die Summe der Gleichungen 8, 9, 10, jeweils mit \(x,y,z\) multipliziert, liefert
\[
\begin{array}{rl}20)\quad&Fx+Gy+Hz=\dfrac{pr\mathrm{d}r}{\mathrm{d}t}\mathpunct{\cdot}\end{array}
\]
\par Multipliziert man diese Gleichung mit \(F\), Gleichung 12 mit \(H\) und Gleichung 13 mit \(-G\) und addiert, so ergibt sich
\[
(FF+GG+HH)x=(BH-CG)(r-p)+\frac{Fpr\mathrm{d}r}{\mathrm{d}t}\mathpunct{\raisebox{.45ex}{,}}
\]
oder, wegen \(FF+GG+HH=\left(1-\frac{p}{a}\right)mp=mpee\),
\[
\begin{array}{rl}21)\quad&x=\dfrac{BH-CG}{mpee}(r-p)+\dfrac{Fr\mathrm{d}r}{mee\mathrm{d}t}\mathpunct{\cdot}\end{array}
\]
\par Ebenso erhält man
\[
\begin{array}{rl}
22)\quad&y=\dfrac{CF-AH}{mpee}(r-p)+\dfrac{Gr\mathrm{d}r}{mee\mathrm{d}t}\\[6pt]
23)\quad&z=\dfrac{AG-BF}{mpee}(r-p)+\dfrac{Hr\mathrm{d}r}{mee\mathrm{d}t}\mathpunct{\cdot}
\end{array}
\]
\par Nun gilt
\[
\begin{gathered}
r-p=aee-ae\cos E\\[4pt]
r\mathrm{d}r=aer\sin E\mathbin{.}\mathrm{d}E=\BareRoot{am}\mathbin{.}e\sin E\mathbin{.}\mathrm{d}t;
\end{gathered}
\]
also erhält man
\[
\begin{array}{rl}
24)\quad&x=\dfrac{a(BH-CG)}{mp}-\dfrac{a(BH-CG)}{mpe}\cos E+\dfrac{\BareRoot{am}\mathbin{.}F}{me}\sin E\\[7pt]
25)\quad&y=\dfrac{a(CF-AH)}{mp}-\dfrac{a(CF-AH)}{mpe}\cos E+\dfrac{\BareRoot{am}\mathbin{.}G}{me}\sin E\\[7pt]
26)\quad&z=\dfrac{a(AG-BF)}{mp}-\dfrac{a(AG-BF)}{mpe}\cos E+\dfrac{\BareRoot{am}\mathbin{.}H}{me}\sin E.
\end{array}
\]
\par Die vier Gleichungen 19, 24, 25, 26 enthalten die vollständige Lösung der Gleichungen 1, 2, 3.

\SourceLeaf{451}
\par\Needspace{8\baselineskip}\bigskip
\pdfbookmark[3]{Darstellung, 4}{de-pallas-II-article4}
\begin{center}\textbf{4.}\end{center}
\noindent\hspace*{\parindent}Es bleibt noch, den Zusammenhang zwischen unseren Konstanten und den Elementen herzuleiten, die die Astronomen gewöhnlich verwenden. Zu diesem Zweck beziehen wir die folgenden neun Richtungen auf eine Kugeloberfläche von beliebigem Radius, deren Mittelpunkt mit dem Mittelpunkt der Sonne zusammenfällt. Es sind die drei Koordinatenachsen, die von der Sonne zum Planeten gezogene Gerade, eine in der Bahnebene auf ihr senkrechte Gerade, die auf dieser Ebene senkrechte Gerade, die zum Perihel gerichtete Apsidenlinie, die in der Bahnebene auf ihr senkrechte Gerade und der Schnitt der Ebene der \(x,y\) mit der Bahnebene. Wir bezeichnen die diesen Richtungen entsprechenden Punkte der Kugeloberfläche mit \(X,Y,Z,L,\Lambda,M,P,\Pi,N\). Somit sind \(X,Y,Z\) die Pole der Großkreise, die die drei Grundebenen darstellen. Wir nehmen an, dass diese Pole auf der Seite gewählt sind, auf der die Koordinaten als positiv gelten. Es sei \(L\) der heliozentrische Ort des Planeten, \(\Lambda\) der Punkt des Großkreises der Bahn, der \(L\) um \(90^{0}\) voraus ist, \(P\) das Perihel und \(\Pi\) der Punkt, in den \(\Lambda\) übergeht, wenn \(L\) in \(P\) übergeht. Es sei \(N\) der aufsteigende Knoten der Bahn auf dem Großkreis, dessen Pol \(Z\) ist. Schließlich sei \(M\) einer der Bahnpole. Um jede Mehrdeutigkeit auszuschließen, nehmen wir an, dass die Punkte \(P,\Pi,M\) auf der Kugel in derselben Reihenfolge angeordnet sind wie die Punkte \(X,Y,Z\). Dazu muss man \(M\) auf derselben Seite des Großkreises \(XY\) wie \(Z\) oder auf der gegenüberliegenden Seite wählen, je nachdem, ob die auf den Großkreis \(XY\) projizierte heliozentrische Bewegung des Planeten von \(X\) nach \(Y\) oder in der entgegengesetzten Richtung verläuft. Im ersten Fall heißt die Bewegung \textit{rechtläufig}, im zweiten \textit{rückläufig}. Um diese beiden Fälle analytisch zu unterscheiden, sei \(\beta\) der Abstand von \(L\) zum Großkreis \(XY\), oder genauer \(\beta=90^{0}-LZ\), und \(\lambda\) die Länge der Projektion von \(L\) auf diesen Großkreis, von \(X\) in der Richtung von \(X\) nach \(Y\) gezählt. Dann gilt
\[
\begin{aligned}
x&=r\cos\beta\cos\lambda\\
y&=r\cos\beta\sin\lambda\\
z&=r\sin\beta.
\end{aligned}
\]
\par Hieraus folgt \(x\mathrm{d}y-y\mathrm{d}x=rr\cos\beta^2\mathbin{.}\mathrm{d}\lambda\). Somit ist bei \SourceLeaf{452}rechtläufiger Bewegung \(C\) positiv, bei rückläufiger Bewegung negativ. Also haben \(C\) und \(\cos ZM\) stets dasselbe Vorzeichen. Nun gilt
\[
\begin{array}{rl}
27)\quad&x=r\cos XL\\[4pt]
28)\quad&y=r\cos YL\\[4pt]
29)\quad&z=r\cos ZL
\end{array}
\]
und nach einem bekannten Satz
\[
\begin{aligned}
&\cos XL\mathbin{.}\cos XM+\cos YL\mathbin{.}\cos YM+\cos ZL\mathbin{.}\cos ZM\\
&\qquad=\cos LM=0.
\end{aligned}
\]
\par Folglich gilt
\[
x\cos XM+y\cos YM+z\cos ZM=0
\]
und da diese Gleichung offenbar mit Gleichung 7 identisch sein muss, müssen die Größen \(A,B,C\) proportional zu \(\cos XM,\cos YM,\cos ZM\) sein. Nach einem anderen bekannten Satz gilt \(\cos XM^2+\cos YM^2+\cos ZM^2=1\). Wir haben soeben gezeigt, dass \(\cos ZM\) und \(C\) notwendig dasselbe Vorzeichen haben. Da außerdem \(AA+BB+CC=mp\) gilt, müssen wir schließen
\[
\begin{array}{rl}
30)\quad&A=\cos XM\mathbin{.}\BareRoot{mp}\\[4pt]
31)\quad&B=\cos YM\mathbin{.}\BareRoot{mp}\\[4pt]
32)\quad&C=\cos ZM\mathbin{.}\BareRoot{mp}.
\end{array}
\]

\par\Needspace{8\baselineskip}\bigskip
\pdfbookmark[3]{Darstellung, 5}{de-pallas-II-article5}
\begin{center}\textbf{5.}\end{center}
\noindent\hspace*{\parindent}Es ist angebracht, hier ein Lemma einzufügen, das wir nirgends formuliert gefunden haben und das sich oft mit Vorteil verwenden lässt.
\par\textit{Seien \(Q,R,Q',R'\) vier Punkte auf der Oberfläche einer Kugel und \(\theta\) der Winkel zwischen den Großkreisen \(QR,Q'R'\). Dabei betrachtet man die beiden Äste, die von ihrem Schnittpunkt aus in den Richtungen von \(Q\) nach \(R\) und von \(Q'\) nach \(R'\) verlaufen. Dann gilt}
\[
\begin{aligned}
&\cos QQ'\mathbin{.}\cos RR'-\cos QR'\mathbin{.}\cos RQ'\\
&\qquad=\cos\theta\mathbin{.}\sin QR\mathbin{.}\sin Q'R'.
\end{aligned}
\]
\par Man kann an die Stelle von \(\theta\) den Bogen \(SS'\) setzen, wobei \(S\) und \(S'\) die Pole der Großkreise \(QR,Q'R'\) bezeichnen und diese Pole in gleicher Weise zu den genannten \SourceLeaf{453}Großkreisen liegen. Das heißt, die Bewegung von \(Q\) nach \(R\) um \(S\) hat denselben Drehsinn wie die Bewegung von \(Q'\) nach \(R'\) um \(S'\).
\par Wenden wir diesen Satz auf die Formeln 27—32 an, so finden wir unmittelbar
\[
\begin{array}{rl}
33)\quad&Bz-Cy=\cos X\Lambda\mathbin{.}r\BareRoot{mp}\\[4pt]
34)\quad&Cx-Az=\cos Y\Lambda\mathbin{.}r\BareRoot{mp}\\[4pt]
35)\quad&Ay-Bx=\cos Z\Lambda\mathbin{.}r\BareRoot{mp}.
\end{array}
\]
\par Im Perihel gilt \(\mathrm{d}r=0\), \(r-p=-ae(1-e)\), \(x=r\cos XP=a(1-e)\cos XP\), \(y=a(1-e)\cos YP\), \(z=a(1-e)\cos ZP\). Die Formeln 21, 22, 23 lauten daher
\[
\begin{array}{rl}
36)\quad&CG-BH=mpe\cos XP\\[4pt]
37)\quad&AH-CF=mpe\cos YP\\[4pt]
38)\quad&BF-AG=mpe\cos ZP.
\end{array}
\]
\par Verbinden wir sie mit den Gleichungen 30, 31, 32, so liefert unser Lemma
\[
B(BF-AG)-C(AH-CF)=m^{\frac32}p^{\frac32}e\cos X\Pi.
\]
\par Nun ergibt sich für dieselbe Größe \(=F(AA+BB+CC)-A(AF+BG+CH)=mpF\). Somit haben wir
\[
\begin{array}{rl}39)\quad&F=e\BareRoot{mp}\mathbin{.}\cos X\Pi\end{array}
\]
und ebenso
\[
\begin{array}{rl}
40)\quad&G=e\BareRoot{mp}\mathbin{.}\cos Y\Pi\\[4pt]
41)\quad&H=e\BareRoot{mp}\mathbin{.}\cos Z\Pi.
\end{array}
\]

\par\Needspace{8\baselineskip}\bigskip
\pdfbookmark[3]{Darstellung, 6}{de-pallas-II-article6}
\begin{center}\textbf{6.}\end{center}
\noindent\hspace*{\parindent}Wir bezeichnen den Bogen \(XN\), von \(X\) nach \(Y\) gemessen, mit \(\AscendingNode\) und die Summe dieses Bogens und des Bogens \(NL\), von \(N\) in Bewegungsrichtung gemessen, mit \(v\). Diese Summe nennen die Astronomen die Länge in der Bahn. Es sei \(\tilde\omega\) der Wert, den \(v\) annimmt, wenn \(L\) in \(P\) übergeht, also die Länge des Perihels. Dann ist \(v-\tilde\omega\) der Bogen \(PL\) oder die wahre Anomalie. Die Neigung der Bahn gegen den Ast des Großkreises \(XY\), der von \(N\) in rechtläufiger Richtung ausgeht, ist gleich \(ZM\). Wir bezeichnen sie mit \(i\). Damit lassen sich die vorhergehenden 15 Formeln \SourceLeaf{454}in der folgenden Form darstellen.
\[

\]
\par Multiplizieren wir die Gleichungen 11, 12, 13 mit \(A,B,C\) und addieren sie, so finden wir
\[
x(BH-CG)+y(CF-AH)+z(AG-BF)=mp(r-p).
\]
\par Mithilfe der Gleichungen 27—29, 36—38 wird nun die linke Seite dieser Gleichung zu
\[
=-mper\cos PL=-mper\cos(v-\tilde\omega);
\]
also gilt
\[
%
\]
\par Ebenso ergibt Gleichung 20 mithilfe von 27—29, 39—41
\[
er\BareRoot{mp}\mathbin{.}\cos\Pi L=\dfrac{pr\mathrm{d}r}{\mathrm{d}t}
\]
oder wegen
\[
\Pi L=v-\tilde\omega-90^{0}:
\]
\[
%
\]
\par Differenziert man Gleichung 57, so erhält man \(\dfrac{p\mathrm{d}r}{rr\mathrm{d}t}=e\sin(v-\tilde\omega)\mathbin{.}\dfrac{\mathrm{d}v}{\mathrm{d}t}\). \SourceLeaf{455}Verbindet man dieses Ergebnis mit Gleichung 58, so erhält man
\[
%
\]
\par Man kann bemerken, dass \(\tfrac12rr\mathrm{d}v\) das Flächenelement ist, das während des Zeitelements um die Sonne überstrichen wird. Die Projektionen dieser Fläche auf die drei Grundebenen erhält man, indem man sie mit \(\cos XM\), \(\cos YM\), \(\cos ZM\) multipliziert. Also müssen \(\tfrac12A\mathrm{d}t\), \(\tfrac12B\mathrm{d}t\), \(\tfrac12C\mathrm{d}t\) diesen Projektionen gleich sein, was sich übrigens unmittelbar überprüfen lässt.
\par Schließlich bemerken wir, dass
\[
\begin{aligned}
r\sin(v-\tilde\omega)&=\BareRoot{\dfrac{p}{m}}\mathbin{.}\dfrac{r\mathrm{d}r}{e\mathrm{d}t}\\
&=\BareRoot{ap}\mathbin{.}\sin E=a\BareRoot{(1-ee)}\mathbin{.}\sin E
\end{aligned}
\]
\[
\begin{aligned}
r+r\cos(v-\tilde\omega)&=\dfrac{p-r(1-e)}{e}\\
&=\dfrac{p-a(1-e)(1-e\cos E)}{e}=a(1-e)(1+\cos E)
\end{aligned}
\]
\[
\begin{aligned}
r-r\cos(v-\tilde\omega)&=\dfrac{-p+r(1+e)}{e}\\
&=\dfrac{-p+a(1+e)(1-e\cos E)}{e}=a(1+e)(1-\cos E).
\end{aligned}
\]
\par Teilt man die erste dieser Gleichungen durch die zweite oder die dritte durch die erste, so erhält man
\[
\begin{array}{rl}60)\quad&\operatorname{tang}\tfrac12(v-\tilde\omega)=\BareRoot{\dfrac{1+e}{1-e}}\mathbin{.}\operatorname{tang}\tfrac12E.\end{array}
\]
\par\medskip\begin{center}\rule{.18\textwidth}{.3pt}\end{center}

\par\Needspace{12\baselineskip}\bigskip
\pdfbookmark[2]{Darstellung, Zweiter Abschnitt}{de-pallas-II-section2}
\begin{center}
{\large\bfseries Zweiter Abschnitt.\par}
\medskip
\textit{Momentane Änderungen der Elemente infolge der Störungen.}
\end{center}
\pdfbookmark[3]{Darstellung, 7}{de-pallas-II-article7}
\begin{center}\textbf{7.}\end{center}
\noindent\hspace*{\parindent}Die eben erläuterte elliptische Bewegung setzt voraus, dass die gegenseitigen Anziehungen der Sonne und des Planeten die einzigen wirkenden Kräfte sind. Kommen noch andere Kräfte in Betracht, so wird die Bewegung des Planeten um die Sonne verwickelter. Wie diese Bewegung aber auch beschaffen sei, man sieht, dass sich der Planet, wenn diese Kräfte auf einmal aufgehoben würden, von diesem Augenblick an auf einem Kegelschnitt bewegen würde. Dessen Elemente wären Funktionen der Größen, die für diesen Augenblick den Ort und die erlangte Geschwindigkeit des Planeten bestimmen, das heißt der sechs Größen \(x,y,z,\dfrac{\mathrm{d}x}{\mathrm{d}t}\mathpunct{\raisebox{.45ex}{,}}\dfrac{\mathrm{d}y}{\mathrm{d}t}\mathpunct{\raisebox{.45ex}{,}}\dfrac{\mathrm{d}z}{\mathrm{d}t}\mathpunct{\cdot}\) Wir beschränken uns auf den Fall, in dem dieser Kegelschnitt stets eine Ellipse ist, \SourceLeaf{456}und nennen sie die \textls[80]{oskulierende Ellipse}. Man sieht also, dass alle endlichen Gleichungen zwischen den Elementen und den Größen \(x,y,z,r,\dfrac{\mathrm{d}x}{\mathrm{d}t}\mathpunct{\raisebox{.45ex}{,}}\dfrac{\mathrm{d}y}{\mathrm{d}t}\mathpunct{\raisebox{.45ex}{,}}\dfrac{\mathrm{d}z}{\mathrm{d}t}\mathpunct{\raisebox{.45ex}{,}}\dfrac{\mathrm{d}r}{\mathrm{d}t}\mathpunct{\raisebox{.45ex}{,}}\) die wir für den Fall der rein elliptischen Bewegung entwickelt haben, oder genauer alle Gleichungen, die für diesen Fall gelten, auch für die oskulierende Ellipse gelten. Da die Störkräfte aber ununterbrochen wirken, ändert sich die oskulierende Ellipse von Augenblick zu Augenblick. Ihre Elemente sind veränderliche Größen. Gelingt es jedoch, für jeden Augenblick die Zahlenwerte aller Elemente der oskulierenden Ellipse anzugeben, so ist die Aufgabe, die Bewegung zu bestimmen, gelöst. Man berechnet dann mit denselben Formeln wie bei der ungestörten Bewegung den Ort des Planeten ebenso wie seine Geschwindigkeit und die Richtung seiner Bewegung. Diese Untersuchung führt auf zwei Aufgaben. Zunächst bestimmen wir die momentanen Änderungen, welche die einzelnen Elemente durch die Wirkung der Störkräfte erfahren. Danach sind diese Differenzialausdrücke zu integrieren, um für jeden Augenblick die Werte der veränderlichen Elemente zu erhalten.

\par\Needspace{8\baselineskip}\bigskip
\pdfbookmark[3]{Darstellung, 8}{de-pallas-II-article8}
\begin{center}\textbf{8.}\end{center}
\noindent\hspace*{\parindent}Bei dieser Untersuchung verwenden wir dieselben Zeichen, die wir im ersten Abschnitt eingeführt haben, sowohl für die eigentlichen Elemente als auch für die übrigen Hilfsgrößen. So bezeichnet etwa \(A\) den nun veränderlichen Wert von \(\dfrac{y\mathrm{d}z-z\mathrm{d}y}{\mathrm{d}t}\). Man sieht, dass alle endlichen Gleichungen zwischen diesen Größen \(A,B,C,F,G,H,v,E\) usw., den Elementen und den Koordinaten \(x,y,z,r\) samt ihren Differenzialen \(\dfrac{\mathrm{d}x}{\mathrm{d}t}\mathpunct{\raisebox{.45ex}{,}}\dfrac{\mathrm{d}y}{\mathrm{d}t}\mathpunct{\raisebox{.45ex}{,}}\dfrac{\mathrm{d}z}{\mathrm{d}t}\mathpunct{\raisebox{.45ex}{,}}\dfrac{\mathrm{d}r}{\mathrm{d}t}\) von dieser Veränderlichkeit unabhängig sind. Man darf daher jede endliche Gleichung zwischen den Koordinaten \(x,y,z,r\), den Elementen und den anderen Größen, die unter der elliptischen Voraussetzung konstant sind und ebenfalls unter der Bezeichnung Elemente zusammengefasst werden können, differenzieren und dabei nur die Differenziale der Koordinaten berücksichtigen. Zieht man dieses Ergebnis vom vollständigen Differenzial ab, so bleibt das Differenzial der gegebenen Gleichung übrig, bei dem allein die Elemente als veränderlich behandelt werden. Offenbar darf also auch auf diese Weise differenziert werden. Dieser bemerkenswerte Satz kann bisweilen dazu dienen, die Rechnungen abzukürzen. Man sieht jedoch, dass man stets auch ohne ihn auskommen kann.

\par\Needspace{8\baselineskip}\bigskip
\SourceLeaf{457}
\pdfbookmark[3]{Darstellung, 9}{de-pallas-II-article9}
\begin{center}\textbf{9.}\end{center}
\noindent\hspace*{\parindent}Nehmen wir an, dass die Störungen die Größen \(\xi,\eta,\zeta\) zu den Grundgleichungen hinzufügen, sodass wir erhalten
\[
\begin{aligned}
0&=\dfrac{\mathrm{dd}x}{\mathrm{d}t^2}+\dfrac{mx}{r^3}+\xi\\[5pt]
0&=\dfrac{\mathrm{dd}y}{\mathrm{d}t^2}+\dfrac{my}{r^3}+\eta\\[5pt]
0&=\dfrac{\mathrm{dd}z}{\mathrm{d}t^2}+\dfrac{mz}{r^3}+\zeta.
\end{aligned}
\]
\par Man sieht, dass \(\xi,\eta,\zeta\) die Kräfte sind, die sich ergeben, wenn man alle Kräfte, die die relative Bewegung des Planeten gegenüber der Sonne stören, nach den Richtungen zerlegt, die denen der drei Achsen entgegengesetzt sind. Man kann sich diese Kräfte auch zu einer einzigen Kraft vereinigt denken, deren Betrag \(=\chi\) ist und deren Richtung parallel zu einem Radius unserer Kugel verläuft, der vom Mittelpunkt zum Punkt \(Q\) auf der Oberfläche gezogen ist. Dann gilt
\[
\begin{aligned}
\xi&=-\chi\cos XQ\\
\eta&=-\chi\cos YQ\\
\zeta&=-\chi\cos ZQ.
\end{aligned}
\]
\par Es kann nützlich sein, statt der Kräfte \(\xi,\eta,\zeta\) diejenigen einzuführen, die sich bei der Zerlegung von \(\chi\) nach drei anderen, zueinander senkrechten Richtungen ergeben. Nehmen wir zunächst an, dass die erste senkrecht zur Ebene der oskulierenden Bahn wirkt, die zweite in Richtung des Radiusvektors und folglich die dritte in der Bahnebene senkrecht zum Radiusvektor. Genauer gesagt, nehmen wir an, dass diese drei Komponenten parallel zu den drei Kugelradien wirken, die zu den Punkten \(M,L,\Lambda\) gezogen sind. Damit ergeben sich
\[
\begin{aligned}
\chi\cos MQ&=-\xi\cos XM-\eta\cos YM-\zeta\cos ZM\\
\chi\cos LQ&=-\xi\cos XL-\eta\cos YL-\zeta\cos ZL\\
\chi\cos\Lambda Q&=-\xi\cos X\Lambda-\eta\cos Y\Lambda-\zeta\cos Z\Lambda.
\end{aligned}
\]
\par Die erste ist also
\[
=-\dfrac{A\xi+B\eta+C\zeta}{\BareRoot{mp}}\mathpunct{\raisebox{.45ex}{,}}
\]
\SourceLeaf{458}die zweite
\[
=-\dfrac{x\xi+y\eta+z\zeta}{r}\mathpunct{\raisebox{.45ex}{,}}
\]
die dritte
\[
=-\dfrac{(Bz-Cy)\xi+(Cx-Az)\eta+(Ay-Bx)\zeta}{r\BareRoot{mp}}\mathpunct{\cdot}
\]
Wir bezeichnen diese drei Kräfte mit \(mW,mT,mV\).

\par\Needspace{8\baselineskip}\bigskip
\pdfbookmark[3]{Darstellung, 10}{de-pallas-II-article10}
\begin{center}\textbf{10.}\end{center}
\noindent\hspace*{\parindent}Durch Differenzieren der Ausdrücke für \(A,B,C\) (4, 5, 6) erhält man
\[
\begin{aligned}
\mathrm{d}A&=(z\eta-y\zeta)\mathrm{d}t\\
\mathrm{d}B&=(x\zeta-z\xi)\mathrm{d}t\\
\mathrm{d}C&=(y\xi-x\eta)\mathrm{d}t.
\end{aligned}
\]
\par Aus den Gleichungen 45—47 folgt
\[
\begin{aligned}
-B\mathrm{d}A+A\mathrm{d}B&=mp\sin i^2\mathbin{.}\mathrm{d}\AscendingNode\\
AC\mathrm{d}A+BC\mathrm{d}B-(AA+BB)\mathrm{d}C&=(mp)^{\frac32}\sin i\mathbin{.}\mathrm{d}i\\
A\mathrm{d}A+B\mathrm{d}B+C\mathrm{d}C&=\tfrac12m\mathrm{d}p.
\end{aligned}
\]
\par Setzt man hier die soeben gefundenen Werte für \(\mathrm{d}A,\mathrm{d}B,\mathrm{d}C\) ein und beachtet, dass \(Ax+By+Cz=0\) ist, erhält man
\[
\begin{aligned}
-z(A\xi+B\eta+C\zeta)\mathrm{d}t&=mp\sin i^2\mathbin{.}\mathrm{d}\AscendingNode\\
(Bx-Ay)(A\xi+B\eta+C\zeta)\mathrm{d}t&=(mp)^{\frac32}\sin i\mathbin{.}\mathrm{d}i\\
\{(Cy-Bz)\xi+(Az-Cx)\eta+(Bx-Ay)\zeta\}\mathrm{d}t&=\tfrac12m\mathrm{d}p.
\end{aligned}
\]
\par Setzt man also für \(z\) und \(Bx-Ay\) ihre Werte (Gl. 44, 50) ein und führt die Kräfte \(W,V\) ein, so erhält man
\[
\begin{aligned}
\BareRoot m\mathbin{.}r\sin(v-\AscendingNode)\mathbin{.}W\mathrm{d}t&=\BareRoot p\mathbin{.}\sin i\mathbin{.}\mathrm{d}\AscendingNode\\
\BareRoot m\mathbin{.}r\cos(v-\AscendingNode)\mathbin{.}W\mathrm{d}t&=\BareRoot p\mathbin{.}\mathrm{d}i\\
2\BareRoot{mp}\mathbin{.}rV\mathrm{d}t&=\mathrm{d}p.
\end{aligned}
\]
\par Wir bezeichnen mit \(\varphi\) den Winkel, dessen Sinus gleich der Exzentrizität \(e\) ist, sodass \(\BareRoot p=\BareRoot a\mathbin{.}\cos\varphi\) gilt. Außerdem setzen wir für \(m\) seinen Wert \(nna^3\) ein. \SourceLeaf{459}Damit erhalten wir
\[
\begin{array}{rl}
61)\quad&\mathrm{d}\AscendingNode=\dfrac{arW\sin(v-\AscendingNode)}{\cos\varphi\mathbin{.}\sin i}n\mathrm{d}t\\[5pt]
62)\quad&\mathrm{d}i=\dfrac{arW\cos(v-\AscendingNode)}{\cos\varphi}n\mathrm{d}t\\[5pt]
63)\quad&\mathrm{d}p=2aar\cos\varphi\mathbin{.}Vn\mathrm{d}t.
\end{array}
\]
\par Differenziert man Gleichung 16, so erhält man
\[
\xi\mathrm{d}x+\eta\mathrm{d}y+\zeta\mathrm{d}z=-\dfrac{m\mathrm{d}a}{2aa}\mathpunct{\cdot}
\]
\par Die Gleichungen 4, 5, 6 liefern nun
\[
\begin{aligned}
(Cy-Bz)\mathrm{d}t&=xr\mathrm{d}r-rr\mathrm{d}x\\
(Az-Cx)\mathrm{d}t&=yr\mathrm{d}r-rr\mathrm{d}y\\
(Bx-Ay)\mathrm{d}t&=zr\mathrm{d}r-rr\mathrm{d}z
\end{aligned}
\]
oder
\[
\begin{aligned}
\mathrm{d}x&=\dfrac{x\mathrm{d}r}{r}+\dfrac{Bz-Cy}{rr}\mathrm{d}t\\[4pt]
\mathrm{d}y&=\dfrac{y\mathrm{d}r}{r}+\dfrac{Cx-Az}{rr}\mathrm{d}t\\[4pt]
\mathrm{d}z&=\dfrac{z\mathrm{d}r}{r}+\dfrac{Ay-Bx}{rr}\mathrm{d}t.
\end{aligned}
\]
\par Setzt man diese Werte ein, so ergibt sich
\[
\begin{aligned}
-\dfrac{m\mathrm{d}a}{2aa}&=(x\xi+y\eta+z\zeta)\dfrac{\mathrm{d}r}{r}\\
&\quad+\{(Bz-Cy)\xi+(Cx-Az)\eta+(Ay-Bx)\zeta\}\dfrac{\mathrm{d}t}{rr}\\[4pt]
&=-mT\mathrm{d}r-\dfrac{m^{\frac32}\BareRoot p}{r}V\mathrm{d}t\\[4pt]
&=-\dfrac{m^{\frac32}e\sin(v-\tilde\omega)}{\BareRoot p}T\mathrm{d}t-\dfrac{m^{\frac32}\BareRoot p}{r}V\mathrm{d}t.
\end{aligned}
\]
\par Damit erhalten wir
\[
\begin{array}{rl}
64)\quad&\begin{aligned}[t]\mathrm{d}a&=2a^3\operatorname{tang}\varphi\mathbin{.}\sin(v-\tilde\omega)\mathbin{.}Tn\mathrm{d}t\\&\quad+\dfrac{2a^4\cos\varphi}{r}Vn\mathrm{d}t.\end{aligned}
\end{array}
\]
Da \(n=\BareRoot m\mathbin{.}a^{-\frac32}\) gilt, erhält man \(\mathrm{d}n=-\tfrac32\dfrac{n}{a}\mathrm{d}a\) oder
\[
\begin{array}{rl}
65)\quad&\begin{aligned}[t]\mathrm{d}n&=-3naa\operatorname{tang}\varphi\mathbin{.}\sin(v-\tilde\omega)\mathbin{.}Tn\mathrm{d}t\\&\quad-\dfrac{3na^3\cos\varphi}{r}Vn\mathrm{d}t.\end{aligned}
\end{array}
\]
\par Außerdem liefert die Gleichung \(p=a\cos\varphi^2\) die Beziehung \(\mathrm{d}p=\cos\varphi^2\mathbin{.}\mathrm{d}a-2a\cos\varphi\mathbin{.}\sin\varphi\mathbin{.}\mathrm{d}\varphi\). Entnimmt man daher die Werte von \(\mathrm{d}p,\mathrm{d}a\) den Gleichungen 63, 64, so erhält man
\SourceLeaf{460}
\[
\begin{aligned}
\mathrm{d}\varphi&=aa\sin(v-\tilde\omega)\mathbin{.}Tn\mathrm{d}t\\
&\quad+\left(\dfrac{a^3\cos\varphi^2}{er}-\dfrac{ar}{e}\right)Vn\mathrm{d}t,
\end{aligned}
\]
oder wegen \(\dfrac{a\cos\varphi^2}{r}-\dfrac{r}{a}=e(\cos(v-\tilde\omega)+\cos E)\):
\[
\begin{array}{rl}
66)\quad&\begin{aligned}[t]\mathrm{d}\varphi&=aa\sin(v-\tilde\omega)\mathbin{.}Tn\mathrm{d}t\\&\quad+aa(\cos(v-\tilde\omega)+\cos E)Vn\mathrm{d}t.\end{aligned}
\end{array}
\]

\par\Needspace{8\baselineskip}\bigskip
\pdfbookmark[3]{Darstellung, 11}{de-pallas-II-article11}
\begin{center}\textbf{11.}\end{center}
\noindent\hspace*{\parindent}Aus den Gleichungen 42, 43 folgt die Gleichung
\[
\dfrac{x}{r}\cos\AscendingNode+\dfrac{y}{r}\sin\AscendingNode=\cos(v-\AscendingNode).
\]
Durch Differenzieren erhält man
\[
\begin{aligned}
&\left(\mathrm{d}x-\dfrac{x\mathrm{d}r}{r}\right)\dfrac{\cos\AscendingNode}{r}+\left(\mathrm{d}y-\dfrac{y\mathrm{d}r}{r}\right)\dfrac{\sin\AscendingNode}{r}\\
&\quad-\left(\dfrac{x}{r}\sin\AscendingNode-\dfrac{y}{r}\cos\AscendingNode+\sin(v-\AscendingNode)\right)\mathrm{d}\AscendingNode\\
&\quad+\sin(v-\AscendingNode)\mathbin{.}\mathrm{d}v=0
\end{aligned}
\]
oder nach den entsprechenden Ersetzungen
\[
\begin{aligned}
&(Bz-Cy)\dfrac{\cos\AscendingNode}{r^3}\mathrm{d}t+(Cx-Az)\dfrac{\sin\AscendingNode}{r^3}\mathrm{d}t\\
&\quad-(1-\cos i)\sin(v-\AscendingNode)\mathbin{.}\mathrm{d}\AscendingNode+\sin(v-\AscendingNode)\mathbin{.}\mathrm{d}v=0.
\end{aligned}
\]
\par Entnimmt man die Werte von \(Bx-Cy\), \(Cx-Az\) den Gleichungen 48, 49, so erhält man
\[
\begin{array}{rl}
67)\quad&\mathrm{d}v=\dfrac{\BareRoot{mp}}{rr}\mathrm{d}t+(1-\cos i)\mathrm{d}\AscendingNode.
\end{array}
\]
Differenziert man die Gleichung \(\dfrac{p}{r}=1+e\cos(v-\tilde\omega)\), so erhält man
\[
\begin{aligned}
\dfrac{\mathrm{d}p}{r}-\dfrac{p\mathrm{d}r}{rr}&=\cos\varphi\mathbin{.}\cos(v-\tilde\omega)\mathbin{.}\mathrm{d}\varphi\\
&\quad-e\sin(v-\tilde\omega)\mathbin{.}\mathrm{d}v+e\sin(v-\tilde\omega)\mathbin{.}\mathrm{d}\tilde\omega.
\end{aligned}
\]
\par Setzt man zunächst für \(\mathrm{d}r\), \(\mathrm{d}v\) ihre Werte aus den Gleichungen 58, 67 ein, so erhält man
\[
\begin{aligned}
\dfrac{\mathrm{d}p}{r}&=\cos\varphi\mathbin{.}\cos(v-\tilde\omega)\mathbin{.}\mathrm{d}\varphi\\
&\quad+e\sin(v-\tilde\omega)\mathbin{.}(\mathrm{d}\tilde\omega-(1-\cos i)\mathrm{d}\AscendingNode)
\end{aligned}
\]
Setzt man anschließend für \(\mathrm{d}p\), \(\mathrm{d}\varphi\) ihre Werte ein, so folgt:
\[
\begin{aligned}
&e\sin(v-\tilde\omega)\mathbin{.}(\mathrm{d}\tilde\omega-(1-\cos i)\mathrm{d}\AscendingNode)\\
&\quad=-aa\cos\varphi\mathbin{.}\cos(v-\tilde\omega)\mathbin{.}\sin(v-\tilde\omega)\mathbin{.}Tn\mathrm{d}t\\
&\qquad-aa\cos\varphi\mathbin{.}\cos(v-\tilde\omega)\mathbin{.}(\cos(v-\tilde\omega)+\cos E)Vn\mathrm{d}t\\
&\qquad+2aa\cos\varphi\mathbin{.}Vn\mathrm{d}t.
\end{aligned}
\]
\SourceLeaf{461}
\par Die beiden letzten Terme, die den Faktor \(Vn\mathrm{d}t\) enthalten, nehmen nach Einsetzen von \(\dfrac{\cos(v-\tilde\omega)+e}{1+e\cos(v-\tilde\omega)}\) anstelle von \(\cos E\) die Form an:
\[
\begin{aligned}
&=\dfrac{aa\cos\varphi\mathbin{.}\sin(v-\tilde\omega)^2\mathbin{.}(2+e\cos(v-\tilde\omega))}{1+e\cos(v-\tilde\omega)}Vn\mathrm{d}t\\[4pt]
&=\dfrac{ar\sin(v-\tilde\omega)^2\mathbin{.}(2+e\cos(v-\tilde\omega))}{\cos\varphi}Vn\mathrm{d}t.
\end{aligned}
\]
\par Damit gilt
\[
\begin{array}{rl}
68)\quad&\begin{aligned}[t]\mathrm{d}\tilde\omega&=(1-\cos i)\mathrm{d}\AscendingNode-aa\operatorname{cotang}\varphi\mathbin{.}\cos(v-\tilde\omega)\mathbin{.}Tn\mathrm{d}t\\
&\quad+\dfrac{ar\sin(v-\tilde\omega)\mathbin{.}(2+e\cos(v-\tilde\omega))}{e\cos\varphi}Vn\mathrm{d}t.\end{aligned}
\end{array}
\]

\par\Needspace{8\baselineskip}\bigskip
\pdfbookmark[3]{Darstellung, 12}{de-pallas-II-article12}
\begin{center}\textbf{12.}\end{center}
\noindent\hspace*{\parindent}Bezeichnen wir schließlich mit \(L\) die mittlere Länge zur Zeit \(t\), so ergibt die Gleichung \(L-\tilde\omega=E-e\sin E\)
\[
\mathrm{d}L=\mathrm{d}\tilde\omega+(1-e\cos E)\mathrm{d}E-\cos\varphi\mathbin{.}\sin E\mathbin{.}\mathrm{d}\varphi.
\]
\par Differenziert man die Gleichung \(\operatorname{tang}\tfrac12E=\BareRoot{\dfrac{1-e}{1+e}}\mathbin{.}\operatorname{tang}\tfrac12(v-\tilde\omega)\), so erhält man
\[
\dfrac{\mathrm{d}E}{\sin E}=\dfrac{\mathrm{d}v}{\sin(v-\tilde\omega)}-\dfrac{\mathrm{d}\tilde\omega}{\sin(v-\tilde\omega)}-\dfrac{\mathrm{d}\varphi}{\cos\varphi}\mathpunct{\cdot}
\]
Kombiniert man diese beiden Gleichungen, setzt für \(\mathrm{d}v\) seinen Wert (Gl. 67) ein und verwendet die Beziehungen \(1-e\cos E=\dfrac{r}{a}\mathpunct{\raisebox{.45ex}{,}}\) \(\sin E=\dfrac{r\sin(v-\tilde\omega)}{a\cos\varphi}\mathpunct{\raisebox{.45ex}{,}}\) so erhält man
\[
\begin{aligned}
\mathrm{d}L&=n\mathrm{d}t+(1-\cos i)\mathrm{d}\AscendingNode\\
&\quad+\left(1-\dfrac{rr}{aa\cos\varphi}\right)(\mathrm{d}\tilde\omega-(1-\cos i)\mathrm{d}\AscendingNode)\\
&\quad-\dfrac{rr\sin(v-\tilde\omega)}{aa\cos\varphi^2}\left(1+\dfrac{a\cos\varphi^2}{r}\right)\mathrm{d}\varphi.
\end{aligned}
\]
Setzen wir in diese Gleichung für \(\mathrm{d}\tilde\omega-(1-\cos i)\mathrm{d}\AscendingNode\) und für \(\mathrm{d}\varphi\) ihre Werte ein und \(2+e\cos(v-\tilde\omega)\) anstelle von \(1+\dfrac{a\cos\varphi^2}{r}\mathpunct{\cdot}\) So erhalten wir
\[
\begin{aligned}
\mathrm{d}L&=n\mathrm{d}t+(1-\cos i)\mathrm{d}\AscendingNode\\
&\quad-\left\{\begin{aligned}aa\operatorname{cotang}\varphi\mathbin{.}\cos(v-\tilde\omega)-\dfrac{rr\cos(v-\tilde\omega)}{e}\\
{}+\dfrac{rr\sin(v-\tilde\omega)^2}{\cos\varphi^2}(2+e\cos(v-\tilde\omega))\end{aligned}\right\}Tn\mathrm{d}t\\
&\quad+\dfrac{ar\sin(v-\tilde\omega)\mathbin{.}(2+e\cos(v-\tilde\omega))}{e\cos\varphi}(1-\cos\varphi)Vn\mathrm{d}t.
\end{aligned}
\]
\par Der Teil dieser Formel, der den Faktor \(Tn\mathrm{d}t\) enthält, lässt sich weiter vereinfachen. Denn es gilt
\SourceLeaf{462}
\[
\begin{aligned}
&-\dfrac{rr\cos(v-\tilde\omega)}{e}+\dfrac{rr\sin(v-\tilde\omega)^2}{\cos\varphi^2}(2+e\cos(v-\tilde\omega))\\[4pt]
&\quad=\dfrac{rr}{e\cos\varphi^2}\left(\begin{aligned}2e-(1-2ee)\cos(v-\tilde\omega)\\
{}-2e\cos(v-\tilde\omega)^2-ee\cos(v-\tilde\omega)^3\end{aligned}\right)\\[4pt]
&\quad=\dfrac{rr}{e\cos\varphi^2}(1+e\cos(v-\tilde\omega))\\
&\qquad\{2e-(1+e\cos(v-\tilde\omega))\cos(v-\tilde\omega)\}\\[4pt]
&\quad=\dfrac{rr}{e\cos\varphi^2}\dfrac{a\cos\varphi^2}{r}\left(2e-\dfrac{a\cos\varphi^2\mathbin{.}\cos(v-\tilde\omega)}{r}\right)\\[4pt]
&\quad=2ar-\dfrac{aa\cos\varphi^2\mathbin{.}\cos(v-\tilde\omega)}{e}\mathpunct{\cdot}
\end{aligned}
\]
\par Unsere Formel nimmt daher die folgende Form an
\[
\begin{array}{rl}
69)\quad&\begin{aligned}[t]\mathrm{d}L&=n\mathrm{d}t+(1-\cos i)\mathrm{d}\AscendingNode\\
&\quad-(2ar+aa\cos\varphi\mathbin{.}\operatorname{tang}\tfrac12\varphi\mathbin{.}\cos(v-\tilde\omega))Tn\mathrm{d}t\\
&\quad+\dfrac{ar\operatorname{tang}\tfrac12\varphi\mathbin{.}\sin(v-\tilde\omega)\mathbin{.}(2+e\cos(v-\tilde\omega))}{\cos\varphi}Vn\mathrm{d}t.\end{aligned}
\end{array}
\]

\par\Needspace{8\baselineskip}\bigskip
\pdfbookmark[3]{Darstellung, 13}{de-pallas-II-article13}
\begin{center}\textbf{13.}\end{center}
\noindent\hspace*{\parindent}Nach der üblichen Konvention ist die Epoche der mittleren Länge für die Zeit \(0\) gleich \(L-nt\). Nach dieser Konvention ergäbe sich also
\[
\begin{aligned}
&\mathrm{d}(\text{Epoche der mittl. Länge})=-t\mathrm{d}n+(1-\cos i)\mathrm{d}\AscendingNode\\
&\quad-(2ar+aa\cos\varphi\mathbin{.}\operatorname{tang}\tfrac12\varphi\mathbin{.}\cos(v-\tilde\omega))Tn\mathrm{d}t\\
&\quad+\dfrac{ar\operatorname{tang}\tfrac12\varphi\mathbin{.}\sin(v-\tilde\omega)\mathbin{.}(2+e\cos(v-\tilde\omega))}{\cos\varphi}Vn\mathrm{d}t,
\end{aligned}
\]
wobei man für\raisebox{-.45ex}{-} \(\mathrm{d}n\) den oben gefundenen Wert einsetzen könnte. So enthielte die momentane Änderung der Epoche jedoch einen Term, der wegen des Faktors \(t\) unbegrenzt wachsen könnte. Um diese Schwierigkeit zu vermeiden, definieren wir die Epoche der mittleren Länge durch \(L-\int n\mathrm{d}t\). Dies stimmt, wie man sieht, bei der elliptischen Bewegung mit der üblichen Konvention überein. Bezeichnen wir also die Epoche der mittleren Länge für die Zeit null mit \(\varepsilon\), so erhalten wir
\[
\begin{array}{rl}
70)\quad&\begin{aligned}[t]\mathrm{d}\varepsilon&=(1-\cos i)\mathrm{d}\AscendingNode\\
&\quad-(2ar+aa\cos\varphi\mathbin{.}\operatorname{tang}\tfrac12\varphi\mathbin{.}\cos(v-\tilde\omega))Tn\mathrm{d}t\\
&\quad+\dfrac{ar\operatorname{tang}\tfrac12\varphi\mathbin{.}\sin(v-\tilde\omega)\mathbin{.}(2+e\cos(v-\tilde\omega))}{\cos\varphi}Vn\mathrm{d}t,\end{aligned}
\end{array}
\]
und die mittlere Länge für die Zeit \(t\) ergibt sich aus der Formel
\[
\begin{array}{rl}
71)\quad&L=\varepsilon+\int n\mathrm{d}t.
\end{array}
\]

\SourceLeaf{463}
\par\Needspace{8\baselineskip}\bigskip
\pdfbookmark[3]{Darstellung, 14}{de-pallas-II-article14}
\begin{center}\textbf{14.}\end{center}
\noindent\hspace*{\parindent}Führen wir anstelle der beiden Kräfte \(mT\), \(mV\) zwei andere Kräfte \(mR\), \(mS\) ein, die ebenfalls in der Bahnebene wirken, die erste parallel und die zweite senkrecht zur Apsidenlinie (genauer gesagt sind die Kräfte parallel zu den vom Mittelpunkt der Kugel zu den Punkten \(P\), \(\Pi\) gezogenen Radien), so erhalten wir
\[
\begin{aligned}
mR&=\chi\cos PQ=-\xi\cos XP-\eta\cos YP-\zeta\cos ZP\\
mS&=\chi\cos\Pi Q=-\xi\cos X\Pi-\eta\cos Y\Pi-\zeta\cos Z\Pi,
\end{aligned}
\]
wobei man die durch die Gleichungen 36—41 gegebenen Kosinuswerte einsetzen kann. Außerdem gilt
\[
\begin{aligned}
T&=R\cos(v-\tilde\omega)+S\sin(v-\tilde\omega)\\
V&=-R\sin(v-\tilde\omega)+S\cos(v-\tilde\omega).
\end{aligned}
\]
\par Wir geben hier nur die Ergebnisse an, die sich durch Einsetzen dieser Werte in die verschiedenen Ausdrücke für die momentanen Änderungen der Elemente ergeben. Die Einzelheiten der Herleitung lassen wir weg und bringen alles in die Form, die uns für die numerische Rechnung am zweckmäßigsten erscheint.
\[
\begin{array}{rl}
72)\quad&\mathrm{d}a=-\dfrac{2a^3\sin(v-\tilde\omega)}{\cos\varphi}Rn\mathrm{d}t+\dfrac{2a^4\cos\varphi\mathbin{.}\cos E}{r}Sn\mathrm{d}t
\end{array}
\]
\[
\begin{array}{rl}
73)\quad&\mathrm{d}n=\dfrac{3aan\sin(v-\tilde\omega)}{\cos\varphi}Rn\mathrm{d}t-\dfrac{3a^3n\cos\varphi\mathbin{.}\cos E}{r}Sn\mathrm{d}t
\end{array}
\]
\[
\begin{array}{rl}
74)\quad&\begin{aligned}[t]\mathrm{d}\varphi&=-aa\cos E\mathbin{.}\sin(v-\tilde\omega)\mathbin{.}Rn\mathrm{d}t\\
&\quad+aa(1+\cos E\mathbin{.}\cos(v-\tilde\omega))Sn\mathrm{d}t\end{aligned}
\end{array}
\]
\[
\begin{array}{rl}
75)\quad&\begin{aligned}[t]\mathrm{d}\tilde\omega&=(1-\cos i)\mathrm{d}\AscendingNode\\
&\quad-aa\operatorname{cotang}\varphi\left(1+\dfrac{r\sin(v-\tilde\omega)^2}{p}\right)Rn\mathrm{d}t\\
&\quad+\dfrac{ar\sin2(v-\tilde\omega)}{\sin2\varphi}Sn\mathrm{d}t\\[4pt]
&=(1-\cos i)\mathrm{d}\AscendingNode-\dfrac{aa}{e}(\cos\varphi+\sin E\mathbin{.}\sin(v-\tilde\omega))Rn\mathrm{d}t\\
&\quad+\dfrac{aa}{e}\sin E\mathbin{.}\cos(v-\tilde\omega)\mathbin{.}Sn\mathrm{d}t\end{aligned}
\end{array}
\]
\[
\begin{array}{rl}
76)\quad&\begin{aligned}[t]\mathrm{d}\varepsilon&=(1-\cos i)\mathrm{d}\AscendingNode\\
&\quad-\left\{\begin{aligned}2ar\cos(v-\tilde\omega)\\
{}+aa\operatorname{tang}\tfrac12\varphi(\cos\varphi+\sin E\mathbin{.}\sin(v-\tilde\omega))\end{aligned}\right\}Rn\mathrm{d}t\\
&\quad-aa\sin E(2\cos\varphi-\operatorname{tang}\tfrac12\varphi\mathbin{.}\cos(v-\tilde\omega))Sn\mathrm{d}t\\[4pt]
&=(1-\cos i)\mathrm{d}\AscendingNode\\
&\quad-\left\{\begin{aligned}2aa\cos E\\
{}-aa\operatorname{tang}\tfrac12\varphi(2+\cos\varphi\mathbin{.}\cos E\mathbin{.}\cos(v-\tilde\omega))\end{aligned}\right\}Rn\mathrm{d}t\\
&\quad-aa\sin E(2\cos\varphi-\operatorname{tang}\tfrac12\varphi\mathbin{.}\cos(v-\tilde\omega))Sn\mathrm{d}t.\end{aligned}
\end{array}
\]

\SourceLeaf{464}
\par\Needspace{8\baselineskip}\bigskip
\pdfbookmark[3]{Darstellung, 15}{de-pallas-II-article15}
\begin{center}\textbf{15.}\end{center}
\noindent\hspace*{\parindent}Die bisherigen Untersuchungen sind von der Natur der störenden Kräfte unabhängig. Nehmen wir nun an, dass sie durch die Einwirkung eines anderen Körpers sowohl auf den Planeten als auch auf die Sonne entstehen. Es sei \(\mu m\) die Masse dieses Körpers, \(x',y',z'\) seine Koordinaten in Bezug auf die drei Fundamentalebenen, \(r'=\BareRoot{(x'x'+y'y'+z'z')}\) sein Abstand von der Sonne und \(\rho=\BareRoot{((x'-x)^2+(y-y')^2+(z-z')^2)}\) sein Abstand vom gestörten Planeten. Nach bekannten Grundsätzen gilt dann
\[
\begin{aligned}
\xi&=\dfrac{\mu mx'}{r'^3}-\dfrac{\mu m(x'-x)}{\rho^3}\\
\eta&=\dfrac{\mu my'}{r'^3}-\dfrac{\mu m(y'-y)}{\rho^3}\\
\zeta&=\dfrac{\mu mz'}{r'^3}-\dfrac{\mu m(z'-z)}{\rho^3}\mathpunct{\cdot}
\end{aligned}
\]
\par Bezeichnen wir den heliozentrischen Ort des störenden Planeten mit \(L'\), so gilt
\[
\begin{aligned}
x'&=r'\cos XL'\\
y'&=r'\cos YL'\\
z'&=r'\cos ZL';
\end{aligned}
\]
Die Formeln aus Artikel 9 ergeben also unter Berücksichtigung von \(\Lambda L=ML=90^0\)
\[
\begin{aligned}
T&=\mu\left(\dfrac{1}{\rho^3}-\dfrac{1}{r'^3}\right)r'\cos LL'-\dfrac{\mu r}{\rho^3}\\
V&=\mu\left(\dfrac{1}{\rho^3}-\dfrac{1}{r'^3}\right)r'\cos\Lambda L'\\
W&=\mu\left(\dfrac{1}{\rho^3}-\dfrac{1}{r'^3}\right)r'\cos ML'.
\end{aligned}
\]
Es sei \(\beta'\) die Neigung des Radiusvektors \(r'\) gegen die Ebene der oskulierenden Bahn des gestörten Planeten (mit dem Vorzeichen \(+\) auf der Seite des Pols \(M\)). Seine Projektion auf diese Ebene bilde mit der Linie des aufsteigenden Knotens derselben Ebene in der Koordinatenebene \(x,y\) den Winkel \(v'-\AscendingNode\), gemessen in Bewegungsrichtung des gestörten Planeten. Dann lassen sich \(\beta',v'\) als heliozentrische Breite und Länge des störenden Körpers in Bezug \SourceLeaf{465}auf die Ebene der oskulierenden Bahn des gestörten Planeten auffassen. Man sieht leicht, dass
\[
\begin{aligned}
\cos LL'&=\cos\beta'\cos(v'-v)\\
\cos\Lambda L'&=\cos\beta'\sin(v'-v)\\
\cos ML'&=\sin\beta'.
\end{aligned}
\]
\par Um schließlich alles für die Rechnung Erforderliche hier zusammenzustellen, setzen wir die Neigung der Ebene, in der sich der störende Körper bewegt, gegen die Koordinatenebene \(x,y\) gleich \(i'\). Ferner sei \(\AscendingNode'\) die von der \(x\)-Achse aus gemessene Länge des aufsteigenden Knotens. Es sei außerdem \(w'-\AscendingNode'\) der Abstand des heliozentrischen Ortes \(L'\) von diesem Knoten, sodass \(w'\) seine sogenannte wahre Länge in der Bahn ist. Die Größen \(N,\Delta,J\) bestimme man aus den folgenden Gleichungen.
\[
\begin{aligned}
\sin\tfrac12J\mathbin{.}\sin\tfrac12(\Delta+N)&=\sin\tfrac12(i'+i)\mathbin{.}\sin\tfrac12(\AscendingNode'-\AscendingNode)\\
\sin\tfrac12J\mathbin{.}\cos\tfrac12(\Delta+N)&=\sin\tfrac12(i'-i)\mathbin{.}\cos\tfrac12(\AscendingNode'-\AscendingNode)\\
\cos\tfrac12J\mathbin{.}\sin\tfrac12(\Delta-N)&=\cos\tfrac12(i'+i)\mathbin{.}\sin\tfrac12(\AscendingNode'-\AscendingNode)\\
\cos\tfrac12J\mathbin{.}\cos\tfrac12(\Delta-N)&=\cos\tfrac12(i'-i)\mathbin{.}\cos\tfrac12(\AscendingNode'-\AscendingNode).
\end{aligned}
\]
\par Damit erhält man
\[
\begin{aligned}
\operatorname{tang}(v'-\AscendingNode-\Delta)&=\cos J\mathbin{.}\operatorname{tang}(w'-\AscendingNode'-N)\\
\operatorname{tang}\beta'&=\operatorname{tang}J\mathbin{.}\sin(v'-\AscendingNode-\Delta)\\
\sin\beta'&=\sin J\mathbin{.}\sin(w'-\AscendingNode'-N)\\
\rho&=\BareRoot{(rr+r'r'-2rr'\cos\beta'\cos(v'-v))}.
\end{aligned}
\]

\par\Needspace{8\baselineskip}\bigskip
\pdfbookmark[3]{Darstellung, 16}{de-pallas-II-article16}
\begin{center}\textbf{16.}\end{center}
\noindent\hspace*{\parindent}Möchte man anstelle von \(T,V\) lieber \(R,S\) verwenden, so ist es für die Rechnung offenbar am zweckmäßigsten, die Orte des störenden wie des gestörten Planeten auf drei zueinander senkrechte Ebenen zu beziehen. Eine davon ist die Ebene der oskulierenden Bahn des gestörten Planeten, und eine der beiden anderen geht durch dessen Apsidenlinie. Es seien \(X',Y',Z'\) die Koordinaten des störenden Planeten und \(X,Y,0\) die des gestörten Planeten, und zwar
\SourceLeaf{466}
\[
\begin{aligned}
X'&=r'\cos PL',&\qquad X&=r\cos(v-\tilde\omega)\\
Y'&=r'\cos\Pi L',&Y&=r\sin(v-\tilde\omega)\\
Z'&=r'\cos ML',&&
\end{aligned}
\]
dann gilt
\[
\begin{gathered}
\rho=\BareRoot{((X'-X)^2+(Y'-Y)^2+Z'Z')}\\[4pt]
\begin{aligned}
\dfrac{R}{\mu}&=\dfrac{X'-X}{\rho^3}-\dfrac{X'}{r'^2}\\
\dfrac{S}{\mu}&=\dfrac{Y'-Y}{\rho^3}-\dfrac{Y'}{r'^3}\\
\dfrac{W}{\mu}&=\dfrac{Z'}{\rho^3}-\dfrac{Z'}{r'^3}\mathpunct{\cdot}
\end{aligned}
\end{gathered}
\]
\par Das zweckmäßigste Verfahren zur Berechnung dieser Koordinaten ist hinreichend bekannt, sodass wir hier darauf nicht näher eingehen müssen.
\par In allen vorangehenden Untersuchungen ist vorausgesetzt, dass die verschiedenen Bögen in Teilen des Radius ausgedrückt sind. In allen homogenen Formeln, in denen also die Bögen auf beiden Seiten dieselbe Dimension haben, kann man sie deshalb auch in Bogensekunden ausdrücken. In den inhomogenen Formeln muss man den Faktor 206265 auf der Seite einführen, auf der die Bögen eine Dimension weniger haben. Die Gleichungen 61, 62, 66, 68, 70, 74, 75, 76 bleiben daher unverändert. In den Gleichungen 63, 64, 65, 72, 73 muss man die rechte Seite durch 206265 teilen, wenn alle Bögen in Bogensekunden ausgedrückt werden. Nimmt man dagegen den Bogen \(n\) davon aus und drückt ihn weiterhin in Teilen des Radius aus, so ist die rechte Seite der Gleichungen 61, 62, 66 usw. mit 206265 zu multiplizieren, während die übrigen Gleichungen 63, 64, 65 usw. unverändert bleiben.
\par\medskip\begin{center}\rule{4em}{.4pt}\end{center}

\par\Needspace{12\baselineskip}\bigskip
\pdfbookmark[2]{Darstellung, Dritter Abschnitt}{de-pallas-II-section3}
\begin{center}
{\large\bfseries Dritter Abschnitt.\par}
\medskip
\textit{Methode zur Berechnung der endlichen Änderungen der Elemente während eines begrenzten Zeitraums.}
\end{center}
\pdfbookmark[3]{Darstellung, 17}{de-pallas-II-article17}
\begin{center}\textbf{17.}\end{center}
\noindent\hspace*{\parindent}Die Kleinheit der störenden Massen im Vergleich zur Masse der Sonne ist ein äußerst günstiger Umstand in der Theorie der Planetenstörungen. Genau genommen müsste man bei der Berechnung der \SourceLeaf{467}momentanen Änderungen jedes Elements die wahren Werte der Elemente verwenden, die in den Ausdruck für diese Änderungen eingehen. Angesichts der Kleinheit dieser Änderungen selbst wird das Ergebnis jedoch nur sehr wenig abweichen, wenn man lediglich Näherungswerte der Elemente verwendet. Zumindest erhält man auf diese Weise eine erste Näherung, die sich später verbessern lässt, wenn man es für nötig hält.
\par Zunächst bestimmt man also nach den bekannten Methoden rein elliptische Elemente, die mit den Beobachtungen möglichst gut übereinstimmen. Geht es nun nur um die Theorie der Bewegung des Planeten während eines begrenzten Zeitraums, so teilt man diesen zunächst in mehrere gleiche Intervalle, für die wir jeweils \(\theta\) Tage ansetzen. Zweckmäßig wählt man die erste Epoche dieser Intervalle, die wir mit \(T\) bezeichnen, etwas vor dem Zeitraum, für den man die Bewegung berechnen will, und setzt die Reihe \(T,\ T+\theta,\ T+2\theta,\ T+3\theta\) usw. noch etwas über diesen Zeitraum hinaus fort. Nach den oben entwickelten Formeln und anhand der Näherungswerte der Elemente berechnet man die Zahlenwerte der momentanen Änderungen der verschiedenen Elemente zu den Epochen \(T,\ T+\theta,\ T+2\theta\) usw., nämlich die Werte von \(\dfrac{\mathrm{d}i}{\mathrm{d}t},\ \dfrac{\mathrm{d}\AscendingNode}{\mathrm{d}t},\ \dfrac{\mathrm{d}n}{\mathrm{d}t},\ \dfrac{\mathrm{d}\varphi}{\mathrm{d}t},\ \dfrac{\mathrm{d}\tilde\omega}{\mathrm{d}t},\ \dfrac{\mathrm{d}\varepsilon}{\mathrm{d}t}\). Den Wert von \(\dfrac{\mathrm{d}a}{\mathrm{d}t}\) benötigt man nicht, da der Wert von \(a\) stets mit dem von \(n\) verknüpft ist. Es bleibt also, diese sechs Differentiale zu integrieren und durch eine zweite Integration die mittlere Bewegung \(\int n\mathrm{d}t\) zu bestimmen. Die folgende Methode erscheint uns hierfür am bequemsten.

\par\begingroup
\setlength{\lineskip}{4pt}\setlength{\lineskiplimit}{4pt}
\Needspace{8\baselineskip}\bigskip
\pdfbookmark[3]{Darstellung, 18}{de-pallas-II-article18}
\begin{center}\textbf{18.}\end{center}
\noindent\hspace*{\parindent}Es sei \(\mathrm{f}t\) eine Funktion von \(t\), deren Zahlenwerte für \(t=T,\ t=T+\theta,\ t=T+2\theta,\ t=T+3\theta\) usw. vorliegen. Wir bezeichnen mit \(\mathrm{f}'t\) die Differenz
\[
\mathrm{f}(t+\tfrac12\theta)-\mathrm{f}(t-\tfrac12\theta),
\]
und entsprechend
\[
\begin{aligned}
\text{mit }\mathrm{f}''t&\text{ die Differenz }\mathrm{f}'(t+\tfrac12\theta)-\mathrm{f}'(t-\tfrac12\theta)\\
\mathrm{f}'''t&\text{ die Differenz }\mathrm{f}''(t+\tfrac12\theta)-\mathrm{f}''(t-\tfrac12\theta)\\
\mathrm{f}^{\mathrm{IV}}t&\text{ die Differenz }\mathrm{f}'''(t+\tfrac12\theta)-\mathrm{f}'''(t-\tfrac12\theta)
\end{aligned}
\]
und so weiter.
\par Durch Bildung der Differenzenreihen erhalten wir die Werte von \SourceLeaf{468}\(\mathrm{f}'(T+\tfrac12\theta),\ \mathrm{f}'(T+\tfrac32\theta),\ \mathrm{f}'(T+\tfrac52\theta)\) usw., \(\mathrm{f}''(T+\theta),\ \mathrm{f}''(T+2\theta),\ \mathrm{f}''(T+3\theta)\) usw., \(\mathrm{f}'''(T+\tfrac32\theta),\ \mathrm{f}'''(T+\tfrac52\theta)\) usw. usw. Nehmen wir ferner an, dass
\[
\begin{gathered}
\begin{aligned}
\mathrm{f}t&=\mathrm{f}^{(-1)}(t+\tfrac12\theta)-\mathrm{f}^{(-1)}(t-\tfrac12\theta)\\
\mathrm{f}^{(-1)}t&=\mathrm{f}^{(-2)}(t+\tfrac12\theta)-\mathrm{f}^{(-2)}(t-\tfrac12\theta)
\end{aligned}\\
\text{usw.}
\end{gathered}
\]
Man kann \(\mathrm{f}^{(-1)}(T-\tfrac12\theta)\) einen beliebigen Wert zuweisen, und durch fortgesetzte Addition der Werte von \(\mathrm{f}t\) erhält man die Werte von \(\mathrm{f}^{(-1)}(T+\tfrac12\theta),\ \mathrm{f}^{(-1)}(T+\tfrac32\theta),\ \mathrm{f}^{(-1)}(T+\tfrac52\theta)\) usw. Ebenso weist man \(\mathrm{f}^{(-2)}(T-\theta)\) einen beliebigen Wert zu, und durch fortgesetzte Addition der Werte von \(\mathrm{f}^{(-1)}t\) erhält man die Werte von \(\mathrm{f}^{(-2)}T,\ \mathrm{f}^{(-2)}(T+\theta),\ \mathrm{f}^{(-2)}(T+2\theta)\) usw. und so weiter.
\par Unter diesen Voraussetzungen erhält man
\[
\begin{aligned}
\mathrm{I.}\quad&\int\mathrm{f}t.\,\mathrm{d}t=\alpha+\theta\bigl\{\mathrm{f}^{(-1)}t+\tfrac1{24}\mathrm{f}'t\\
&\qquad-\tfrac{17}{5760}\mathrm{f}'''t+\tfrac{367}{967680}\mathrm{f}^{\mathrm{V}}t\\
&\qquad-\tfrac{27859}{464486400}\mathrm{f}^{\mathrm{VII}}t+\tfrac{1295803}{122624409600}\mathrm{f}^{\mathrm{IX}}t-\text{usw.}\bigr\}
\end{aligned}
\]
\[
\begin{aligned}
\mathrm{II.}\quad&\int\!\int\mathrm{f}t.\,\mathrm{d}t^2=\alpha t+\beta+\theta\theta\bigl\{\mathrm{f}^{(-2)}t+\tfrac1{12}\mathrm{f}t\\
&\qquad-\tfrac1{240}\mathrm{f}''t+\tfrac{31}{60480}\mathrm{f}^{\mathrm{IV}}t\\
&\qquad-\tfrac{289}{3628800}\mathrm{f}^{\mathrm{VI}}t+\tfrac{317}{22809600}\mathrm{f}^{\mathrm{VIII}}t-\text{usw.}\bigr\},
\end{aligned}
\]
wobei \(\alpha\) und \(\beta\) konstante Größen sind.
\par Die Koeffizienten der ersten Reihe erhält man durch Division von Eins durch
\[
\begin{aligned}
&1-\tfrac1{24}xx+\tfrac3{640}x^4-\tfrac5{7168}x^6+\text{usw.}\\
&\quad=1-\tfrac18\cdot\tfrac13xx+\dfrac{1.3}{8.16}\cdot\tfrac15\cdot x^4\\
&\qquad\quad-\dfrac{1.3.5}{8.16.24}\cdot\tfrac17\cdot x^6+\dfrac{1.3.5.7}{8.16.24.32}\cdot\tfrac19\cdot x^8-\text{usw.}\\
&\quad=\dfrac{\log(\BareRoot{(1+\tfrac14xx)}+\tfrac12x)}{\tfrac12x}\mathpunct{\cdot}
\end{aligned}
\]
Quadriert man den Quotienten, so erhält man die Koeffizienten der zweiten Reihe. Höhere Potenzen des Quotienten würden ebenso die Koeffizienten analoger Reihen liefern, mit denen sich die Integrale \(\int^3\mathrm{f}t.\,\mathrm{d}t^3\) usw. ausdrücken lassen, die wir für unsere Untersuchung nicht benötigen.
\par Hier sind zwei weitere Reihen, die man verwenden kann:
\[
\begin{aligned}
\mathrm{III.}\quad&\int\mathrm{f}t.\,\mathrm{d}t=\alpha+\tfrac12\theta\bigl\{\\
&\quad(\mathrm{f}^{(-1)}(t-\tfrac12\theta)+\mathrm{f}^{(-1)}(t+\tfrac12\theta))\\
&\quad-\tfrac1{12}(\mathrm{f}'(t-\tfrac12\theta)+\mathrm{f}'(t+\tfrac12\theta))\\
&\quad+\tfrac{11}{720}(\mathrm{f}'''(t-\tfrac12\theta)+\mathrm{f}'''(t+\tfrac12\theta))\\
&\quad-\tfrac{191}{60480}(\mathrm{f}^{\mathrm{V}}(t-\tfrac12\theta)+\mathrm{f}^{\mathrm{V}}(t+\tfrac12\theta))+\text{usw.}\bigr\}
\end{aligned}
\]
\[
\begin{aligned}
\mathrm{IV.}\quad&\int\!\int\mathrm{f}t.\,\mathrm{d}t^2=\alpha t+\beta+\tfrac12\theta\theta\bigl\{\\
&\quad(\mathrm{f}^{(-2)}(t-\tfrac12\theta)+\mathrm{f}^{(-2)}(t+\tfrac12\theta))\\
&\quad-\tfrac1{24}(\mathrm{f}(t-\tfrac12\theta)+\mathrm{f}(t+\tfrac12\theta))\\
&\quad+\tfrac{17}{1920}(\mathrm{f}''(t-\tfrac12\theta)+\mathrm{f}''(t+\tfrac12\theta))\\
&\quad-\tfrac{367}{193536}(\mathrm{f}^{\mathrm{IV}}(t-\tfrac12\theta)+\mathrm{f}^{\mathrm{IV}}(t+\tfrac12\theta))+\text{usw.}\bigr\}.
\end{aligned}
\]
\SourceLeaf{469}Die Koeffizienten der dritten Reihe erhält man, indem man \(1-\tfrac18xx+\dfrac{1.3}{8.16}x^4-\dfrac{1.2.5}{8.16.24}x^6+\text{usw.}\) durch \(1-\tfrac18\cdot\tfrac13xx+\dfrac{1.3}{8.16}\cdot\tfrac15x^4-\dfrac{1.3.5}{8.16.24}\cdot\tfrac17x^6+\text{usw.}\) dividiert oder den folgenden Ausdruck in eine Reihe entwickelt
\[
\dfrac{\tfrac12x}{\BareRoot{(1+\tfrac14xx)}.\log(\BareRoot{(1+\tfrac14xx)}+\tfrac12x)}\mathpunct{\cdot}
\]
Ebenso ergeben sich die Koeffizienten der vierten Reihe aus der Entwicklung von
\[
\dfrac{\tfrac14xx}{\BareRoot{(1+\tfrac14xx)}.\{\log(\BareRoot{(1+\tfrac14xx)}+\tfrac12x)\}^2}\mathpunct{\cdot}
\]
Noch einfacher erhält man die Koeffizienten der vierten Reihe, indem man die der ersten mit \(1,\ -1,\ -3,\ -5,\ -7\) usw. multipliziert. Auch Integrale höherer Ordnung ließen sich auf ähnliche Weise ausdrücken.
\par Wir lassen hier die Beweise dieser Sätze weg, da sie sich leicht aus der Theorie der erzeugenden Funktionen ableiten lassen, die ein namhafter Geometer gerade dargelegt hat.
\par\endgroup

\par\Needspace{9\baselineskip}\bigskip
\pdfbookmark[3]{Darstellung, 19}{de-pallas-II-article19}
\begin{center}\textbf{19.}\end{center}
\begingroup
\setlength{\lineskip}{4pt}\setlength{\lineskiplimit}{4pt}
\noindent\hspace*{\parindent}Wendet man diese Integrationsmethoden auf die Änderungen unserer Elemente an, so erhält man, abgesehen von den bei der Integration hinzukommenden Konstanten, die Werte von \(i,\ \AscendingNode,\ \varphi,\ n,\ \tilde\omega,\ \varepsilon\) zu den Epochen, die zwischen jenen liegen, für die man die momentanen Änderungen berechnet hat, und den Wert von \(\int n\mathrm{d}t\) zu eben diesen ursprünglichen Epochen, wenn man die Formeln I, II verwendet, oder umgekehrt, wenn man die Formeln III, IV vorzieht. Man kann auch für die einfache Integration Formel III und für die doppelte Integration Formel II verwenden. Damit erhält man alle Elemente zu denselben Epochen. Im Übrigen ist die Wahl ziemlich gleichgültig, da diese Werte der Elemente nur dazu dienen, mittels der bekannten Interpolationsmethoden die Werte zu ermitteln, die sich auf die Epochen der verschiedenen Beobachtungen beziehen. Die Auswertung dieser Beobachtungen liefert nach bekannten Methoden die Werte der Konstanten. Es sind ihrer sieben, die sich aber auf sechs reduzieren, da die Konstante \(\alpha\), die sich aus \(\int\dfrac{\mathrm{d}\varepsilon}{\mathrm{d}t}\mathrm{d}t\) ergibt, und die Konstante \(\beta\), die aus \(\int n\mathrm{d}t\) oder \(\int\!\int\dfrac{\mathrm{d}n}{\mathrm{d}t}\mathrm{d}t^2\) hervorgeht, zu einer einzigen zusammenfallen.
\par\endgroup

\SourceLeaf{470}
\par\Needspace{9\baselineskip}\bigskip
\pdfbookmark[3]{Darstellung, 20}{de-pallas-II-article20}
\begin{center}\textbf{20.}\end{center}
\begingroup
\setlength{\lineskip}{4pt}\setlength{\lineskiplimit}{4pt}
\noindent\hspace*{\parindent}Die veränderlichen Werte der Elemente, die man mit dieser Methode erhält, sind bis auf Größen von der Ordnung des Quadrats der störenden Massen richtig. Wünscht man eine noch größere Genauigkeit, so braucht man dieselbe Rechnung nur mit den eben gefundenen veränderlichen Elementen zu wiederholen. So erhält man Ergebnisse, die bis auf Größen dritter Ordnung richtig sind. Es wäre überflüssig, die Rechnung noch einmal zu wiederholen. Bei der zweiten Rechnung darf man sogar annehmen. dass die Elemente eine Zeit lang konstant bleiben, das heißt, bei der Berechnung der momentanen Änderungen ein und dasselbe System von Elementen für mehrere Epochen vor oder nach derjenigen verwenden, der es entspricht. Im Allgemeinen wechselt man das System erst, wenn der Unterschied zwischen ihm und dem System, das an seine Stelle treten müsste, hinreichend merklich geworden ist. Je kleiner also die momentanen Änderungen der Elemente sind, desto größer ist die Zahl der Epochen, für die man dasselbe System von Elementen verwenden darf.
\par Für die Praxis ist es etwas bequemer, die Werte von \(\dfrac{\mathrm{d}i}{\mathrm{d}t},\ \dfrac{\mathrm{d}\AscendingNode}{\mathrm{d}t},\ \dfrac{\mathrm{d}\varphi}{\mathrm{d}t},\ \dfrac{\mathrm{d}\tilde\omega}{\mathrm{d}t},\ \dfrac{\mathrm{d}\varepsilon}{\mathrm{d}t}\) mit \(\theta\) und die Werte von \(\dfrac{\mathrm{d}n}{\mathrm{d}t}\) mit \(\theta\theta\) zu multiplizieren, bevor man die Differenzen- und Summenreihen bildet. Es ist überflüssig zu erwähnen, dass man diese Größen zunächst in Sekunden ausdrücken sollte. Die zweckmäßigste Länge des Intervalls \(\theta\) hängt teils von der Geschwindigkeit der Bewegung des störenden und des gestörten Planeten ab, teils vom angestrebten Grad der Genauigkeit. Als der Verfasser mit dieser Methode die durch Jupiter verursachten Störungen der Pallas in den Jahren \mbox{1803 . . . . 1816} berechnete, wählte er ein Intervall von 50 Tagen. Ein verständiger Rechner hat zu beurteilen, ob man dieses Intervall unter anderen Umständen verkürzen oder verlängern sollte. Wir müssen hier mehrere weitere praktische Bemerkungen übergehen, die sich jedem geübten Rechner bei ähnlichen Arbeiten von selbst ergeben werden.
\par\endgroup
\begin{center}\rule{0.18\textwidth}{0.35pt}\end{center}

\SourceLeaf{471}
\par\Needspace{12\baselineskip}\bigskip
\pdfbookmark[2]{Darstellung, Vierter Abschnitt, Erster Entwurf}{de-pallas-II-section4-first}
\begin{center}
{\large\bfseries Vierter Abschnitt.\quad [Erster Entwurf.]\par}
\medskip
\textit{Grundsätze zur Bestimmung der Bewegung für unbegrenzte Zeit.}
\end{center}
\pdfbookmark[3]{Darstellung, [21]}{de-pallas-II-article21}
\begin{center}[\textbf{21.}]\end{center}
\noindent\hspace*{\parindent}Die Integration der momentanen Änderungen der Elemente anhand ihrer Zahlenwerte liefert die Elemente nur für eine begrenzte Zeit. Um die unbestimmte Integration ausführen zu können, muss man diese Änderungen zunächst als integrierbare Funktionen der Zeit ausdrücken. Darin liegt die eigentliche Schwierigkeit der Aufgabe. Angesichts der Kleinheit der störenden Massen im Vergleich zur Masse der Sonne betrachten wir die Änderungen der Elemente oder allgemein die Größen, die den Faktor \(\mu\) enthalten, als sehr kleine Größen \textit{erster Ordnung}. Größen, die sein Quadrat oder das Produkt von \(\mu\) mit einer anderen störenden Masse enthalten, sind von zweiter Ordnung und so fort. Von nun an bezeichnen wir den wahren Wert der Länge des Knotens (auf der festen Ekliptik gezählt) für einen unbestimmten Zeitpunkt mit \(\AscendingNode+\delta\AscendingNode\). Dabei ist \(\AscendingNode\) eine konstante Größe und \(\delta\AscendingNode\) der veränderliche Teil erster Ordnung. Bei den anderen Elementen verfahren wir ebenso. Daraus ist ersichtlich, dass, wenn man die momentane Änderung eines Elements bestimmt, indem man alle in ihren Wert eingehenden Größen aus den konstanten Teilen der Elemente berechnet, diese Änderung bis zur zweiten Ordnung (ausschließlich) richtig ist. Allgemein liegt der Fehler der Änderungen der Elemente um eine Ordnung höher als die Ordnung der bei ihrer Berechnung verwendeten Werte der Elemente. Daraus ergibt sich die Methode der sukzessiven Näherungen. Man muss jedoch einräumen, dass die Ausführung dieser im Ansatz so einfachen Methode fast undurchführbar werden könnte, wenn man auch nur die zweite Näherung \textit{vollständig} berechnen müsste. Für die Bedürfnisse der Astronomie ist dies glücklicherweise keineswegs notwendig. Man beschränkt sich auf die erste Näherung und fügt einige Abänderungen hinzu, die sich aus einer begründeten Betrachtung der Glieder zweiter Ordnung ergeben.

\par\Needspace{9\baselineskip}\bigskip
\pdfbookmark[3]{Darstellung, [22]}{de-pallas-II-article22}
\begin{center}[\textbf{22.}]\end{center}
\begingroup
\setlength{\lineskip}{4pt}\setlength{\lineskiplimit}{4pt}
\noindent\hspace*{\parindent}Die momentanen Änderungen jedes Elements sind offenbar Produkte von \(\mathrm{d}t\) mit Funktionen der Zeit und der Elemente des \SourceLeaf{472}gestörten und des störenden Planeten. In der ersten Näherung werden alle diese Elemente als konstant angenommen. Die Zeit geht nur insofern ein, als sie in den Werten der mittleren Längen der beiden Planeten vorkommt, die sich ergeben zu
\[
\begin{aligned}
L&=N+nt\\
L'&=N'+n't,
\end{aligned}
\]
wobei wir alle auf den störenden Planeten bezogenen Größen durch Striche kennzeichnen. Auf diese Weise hat die momentane Änderung jedes Elements die Form \(\mathrm{d}t.(\text{Funktion von }L\text{ und }L')\). Es ist ferner ersichtlich, dass diese Funktion \textit{periodisch} von \(L\text{ und }L'\) abhängt, denn sie ändert ihren Wert [nicht], wenn man \(L\text{ und }L'\) um \(360^{0}\) oder um ein Vielfaches von \(360^{0}\) ändert. Funktionen dieser Art lassen sich bekanntlich durch eine Reihe von Gliedern der Form \(k\cos(iL+i'L')\) oder \(k\sin(iL+i'L')\) ausdrücken, wobei \(k\) ein konstanter Koeffizient ist, \(i\) alle positiven ganzen Zahlen (einschließlich null) und \(i'\) alle positiven oder negativen ganzen Zahlen durchläuft. Das Glied mit \(i=i'=0\) ergibt bei der Integration \(kt\), die säkulare Änderung des Elements. Die anderen Glieder ergeben periodische Teile der Form \(\dfrac{k}{in+i'n'}\sin(iL+i'L')\). Sollten sich Glieder mit \(in+i'n'=0\) finden, so wären sie auszunehmen und würden der säkularen Änderung \(kt\cos(iL+i'L')\) hinzufügen. Es ist jedoch ersichtlich, dass es solche Glieder nur geben kann, wenn die mittleren Bewegungen in einem rationalen Verhältnis stehen. Schließlich ist eine Konstante hinzuzufügen.
\par\endgroup

\par\Needspace{9\baselineskip}\bigskip
\pdfbookmark[3]{Darstellung, [23]}{de-pallas-II-article23}
\begin{center}[\textbf{23.}]\end{center}
\begingroup
\setlength{\lineskip}{4pt}\setlength{\lineskiplimit}{4pt}
\noindent\hspace*{\parindent}Mit dieser Methode bestimmt man die Elemente \(\AscendingNode+\delta\AscendingNode,\ i+\delta i,\ \varphi+\delta\varphi,\ \tilde\omega+\delta\tilde\omega,\ N+\delta N,\ n+\delta n\). In der Entwicklung der momentanen Änderung von \(n+\delta n\) zeigt sich, dass die Koeffizienten aller Glieder mit \(i=0\) gleich null werden. Daraus folgt, dass weder die mittlere Bewegung noch die große Achse eine eigentliche säkulare Änderung enthält, zumindest wenn man sich auf die erste Potenz der störenden Kraft beschränkt. Diese Elemente enthalten auch keine von \(L\) unabhängigen periodischen Glieder. Um dies unmittelbar zu beweisen, greifen wir die Formel \(m\mathrm{d}\dfrac{1}{a}\bigl(\text{oder vielmehr }m\mathrm{d}\dfrac{1}{a+\delta a}\bigr)=2(\xi\mathrm{d}x+\eta\mathrm{d}y+\zeta\mathrm{d}z)\) wieder auf. Man sieht leicht, dass, wenn man
\[
m\left\{\frac{xx'+yy'+zz'}{r'^{8}}-\frac{1}{\rho}\right\}=\Omega
\]
\SourceLeaf{473}setzt, die Kräfte \(\xi,\eta,\zeta\) durch die partiellen Differentiale ausgedrückt werden
\[
\xi=\mu\left(\frac{\mathrm{d}\Omega}{\mathrm{d}x}\right)\mathpunct{\raisebox{.45ex}{,}}\qquad
\eta=\mu\left(\frac{\mathrm{d}\Omega}{\mathrm{d}y}\right)\mathpunct{\raisebox{.45ex}{,}}\qquad
\zeta=\mu\left(\frac{\mathrm{d}\Omega}{\mathrm{d}z}\right)\mathpunct{\cdot}
\]
Somit ist \(\mathrm{d}\dfrac{2\mu}{a+\delta a}\) das Differential von \(m\Omega\), wenn man die auf den störenden Planeten bezogenen Größen als konstant betrachtet. Nun ist klar, dass \(\Omega\) eine \textit{periodische} Funktion von \(\boldsymbol{L}\) und \(\boldsymbol{L}'\) ist. Entwickelt man sie also in Glieder der Form \(k\cos(iL+i'L')\) und \(k\sin(iL+i'L')\), so enthält ihr Differential, bei konstant gehaltenem \(L'\) gebildet, kein von \(L\) unabhängiges Glied. Da außerdem gilt
\[
\begin{aligned}
n+\delta n&=\BareRoot{m}.(a+\delta a)^{-\frac{3}{2}}\\
\mathrm{d}(n+\delta n)&=-\tfrac{3}{2}\BareRoot{m}.(a+\delta a)^{-\frac{5}{2}}\mathrm{d}(a+\delta a)=\tfrac{3}{2}\BareRoot{\dfrac{m}{a+\delta a}}\cdot\mathrm{d}\frac{1}{a+\delta a}\mathpunct{\raisebox{.45ex}{,}}
\end{aligned}
\]
erhält man bei Berücksichtigung allein der Glieder erster Ordnung
\[
\mathrm{d}(n+\delta n)=3\frac{\mu}{\BareRoot{ma}}\cdot\mathrm{d}\Omega,
\]
wobei das Differential \(\mathrm{d}\Omega\) in Bezug auf \(L\) gebildet wird. Daraus folgt, dass die Änderung \(\mathrm{d}(n+\delta n)\) die oben angegebene Form hat.
\par
Ist \(\bar n\) die durch Integration von \(\mathrm{d}(n+\delta n)\) eingeführte Konstante, so ist klar, dass das der mittleren Bewegung Entsprechende, das heißt das Integral \(\int n\mathrm{d}t\), sich zusammensetzt
\begin{enumerate}\setlength{\itemsep}{0pt}\setlength{\parsep}{0pt}
\item[1)] aus periodischen Gliedern
\item[2)] aus einem zur\raisebox{.45ex}{-} Zeit proportionalen Glied, \(=\bar n t\)
\item[3)] aus einem konstanten Teil.
\end{enumerate}
\par
Verbindet man also diese mittlere Bewegung mit der veränderlichen Epoche, die sich ihrerseits zusammensetzt
\begin{enumerate}\setlength{\itemsep}{0pt}\setlength{\parsep}{0pt}
\item[1)] aus periodischen Gliedern
\item[2)] aus einer säkularen Änderung, die wir mit \(\bar\varepsilon t\) bezeichnen
\item[3)] aus einem konstanten Teil,
\end{enumerate}
\noindent so hat die mittlere Länge die Form \(\bar L+(\bar n+\bar\varepsilon)t+P\), wobei \(P\) die periodischen Teile bezeichnet.
\par
Auf diese Weise bleiben sechs konstante Glieder übrig, die wir die \textit{mittleren Werte der Elemente} nennen. Verbindet man sie mit den \SourceLeaf{474}periodischen Teilen und den säkularen Änderungen, so erhält man die vollständigen Werte der Elemente für jeden Zeitpunkt.
\par
Für die konstanten Teile der Elemente \(\AscendingNode,\ i,\ \varphi,\ \tilde\omega\), nach denen man die Störungen berechnet, wählt man zweckmäßigerweise die mittleren Werte selbst, also die durch Integration eingeführten Konstanten, und für [diejenigen von] \(L\) und \(n\) die Größen \(\bar L\) und \(\bar n+\bar\varepsilon\). Man sieht jedoch, dass dafür in der Praxis zwei Rechnungen unerlässlich sind. Nachdem man die erste Rechnung mit beliebigen Näherungswerten der Elemente [ausgeführt] hat, bestimmt man nach bekannten Methoden die Werte, die man den sechs Konstanten geben muss, um die beste Übereinstimmung mit den Beobachtungen zu erhalten, und wiederholt die Rechnung mit diesen Werten. Sofern die ersten Werte nicht zu weit von den wahren entfernt waren, wird man die Rechnung gewiss kein drittes Mal ausführen müssen.
\par\endgroup

\par\Needspace{9\baselineskip}\bigskip
\pdfbookmark[3]{Darstellung, [24]}{de-pallas-II-article24}
\begin{center}[\textbf{24}].\end{center}
\begingroup
\makeatletter
\def\@makefnmark{\hbox{\normalfont\@thefnmark}}
\makeatother
\noindent\hspace*{\parindent}Bei einem rationalen Verhältnis von \(n\text{ und }n'\) enthält der Wert von \(n+\delta n\) einen der Zeit proportionalen Teil oder eine säkulare Änderung, und die mittlere Bewegung \(\int n\mathrm{d}t\) enthält ein dem Quadrat der Zeit proportionales Glied. Für die gegenwärtigen Bedürfnisse der Astronomie kann man es dabei belassen. Wir werden jedoch sehen, dass die Betrachtung der von höheren Potenzen der Massen abhängigen Glieder dieser dem Anschein nach säkularen Gleichung eine \textit{periodische Form} zurückgibt. Dies ist umso bemerkenswerter, als uns die Theorie der Bewegung der Pallas diesen Fall tatsächlich liefern wird\HistoricalNoteEight{Siehe S. 557---559.] }.
\par\endgroup

\par\Needspace{9\baselineskip}\bigskip
\pdfbookmark[3]{Darstellung, [25]}{de-pallas-II-article25}
\begin{center}[\textbf{25.}]\end{center}
\begingroup
\noindent\hspace*{\parindent}Wir geben nun eine sehr einfache Methode an, die Störungen von der Ordnung des Quadrats der störenden Kraft vollständig zu berechnen. Es sei \(Q\mathrm{d}t\) die momentane Änderung eines Elements, zum Beispiel von \(\AscendingNode+\delta\AscendingNode\). Dann hängt \(Q\) von den Elementen des gestörten und des störenden Planeten ab. Setzt man die in erster Ordnung der Störungen richtigen Werte dieser Elemente ein, so ist klar, dass \(Q\) bis zur zweiten Ordnung (einschließlich) richtig ist. Es seien also \SourceLeaf{475}\(a,\ b,\ c,\ e,\ f,\ g\) die mittleren Werte der Elemente des gestörten Planeten und \(a+\Delta a,\ b+\Delta b,\ c+\Delta c,\ e+\Delta e,\ f+\Delta f,\ g+\Delta g\) die in erster Ordnung richtigen Werte. Ferner mögen \(a',\ b',\ c',\ e',\ f',\ g',\ a'+\Delta a'\) usw. dieselben Größen für den störenden Planeten bezeichnen. Man kann ansetzen
\[
\begin{alignedat}{2}
Q=Q^0&{}+\Delta a\cdot\left(\frac{\mathrm{d}Q^0}{\mathrm{d}a}\right)&&{}+\Delta a'\cdot\left(\frac{\mathrm{d}Q^0}{\mathrm{d}a'}\right)\\[3pt]
&{}+\Delta b\cdot\left(\frac{\mathrm{d}Q^0}{\mathrm{d}b}\right)&&{}+\Delta b'\cdot\left(\frac{\mathrm{d}Q^0}{\mathrm{d}b'}\right)\\[3pt]
&{}+\Delta c\cdot\left(\frac{\mathrm{d}Q^0}{\mathrm{d}c}\right)&&{}+\Delta c'\cdot\left(\frac{\mathrm{d}Q^0}{\mathrm{d}c'}\right)\\[3pt]
&\quad\text{usw.}&&\quad\text{usw.,}
\end{alignedat}
\]
\noindent wenn man sich auf die Größen zweiter Ordnung beschränkt. Die Größen \(\Delta a,\allowbreak\ \Delta b,\allowbreak\ \Delta c,\allowbreak\ \Delta e,\allowbreak\ \Delta f,\allowbreak\ \Delta g\) enthalten jeweils ein der Zeit proportionales Glied und periodische Funktionen von \(nt\) und \(n't\) oder .\ .\ .\ .\ .
\par\medskip\begin{center}\rule{.18\linewidth}{.3pt}\end{center}
\endgroup

\par\Needspace{12\baselineskip}\bigskip
\pdfbookmark[2]{Vierter Abschnitt. [Zweiter Entwurf.]}{de-pallas-II-fourth-second-draft}
\begin{center}{\large\bfseries Vierter Abschnitt. [Zweiter Entwurf.]\par}\medskip
\textit{Entwicklung periodischer Funktionen in Reihen.}\end{center}
\pdfbookmark[3]{Darstellung, Zweiter Entwurf, 21}{de-pallas-II-second-article21}
\begin{center}\textbf{21.}\end{center}
\begingroup
\noindent\hspace*{\parindent}Eine Funktion einer Variablen heißt periodisch, wenn sie sich nicht ändert, sobald man den Wert dieser Variablen um einen konstanten Betrag erhöht. Diesen Zuwachs der Variablen kann man ihre Periode nennen. Eine Funktion mehrerer Variablen kann in Bezug auf einige von ihnen periodisch und in Bezug auf andere nicht periodisch sein. Man kann annehmen, dass die Variablen, in Bezug auf die eine Funktion periodisch ist, Kreisbögen sind und dass die Periode jeder dieser Variablen gleich \(360^0\) oder \(2\pi\) ist. Ändert sich nämlich eine Funktion von \(x,y,z\) usw. nicht, wenn man \(x\) um \(a\), \(y\) um \(b\), \(z\) um \(c\) usw. erhöht, so braucht man anstelle der Variablen \(x,y,z\) usw. nur die Variablen \(x'=\frac{2\pi x}{a}\), \(y'=\frac{2\pi y}{b}\), \(z'=\frac{2\pi z}{c}\) usw. einzuführen.
\par
Betrachten wir zunächst die periodische Funktion \(\mathrm{X}\) einer einzigen Variablen \(x\) und nehmen wir an, dass
\[
\begin{aligned}
\mathrm{X}={}&a+a'\cos x+a''\cos2x+a'''\cos3x+\text{etc.}\\
&{}+\beta'\sin x+\beta''\sin2x+\beta'''\sin3x+\text{etc.}
\end{aligned}
\]
\noindent\SourceLeaf{476}Dann gilt \(a=\frac{\int\mathrm{X}\mathrm{d}x}{2\pi}\), wobei von \(x=0\) bis \(x=2\pi\) integriert wird. Denn die unbestimmte Integration ergibt
\[
\begin{aligned}
\int\mathrm{X}\mathrm{d}x={}&\text{Const.}+ax+a'\sin x+\tfrac12a''\sin2x+\tfrac13a'''\sin3x+\text{etc.}\\
&{}-\beta'\cos x-\tfrac12\beta''\cos2x-\tfrac13\beta'''\cos3x-\text{etc.}
\end{aligned}
\]
\noindent und da alle Terme außer \(ax\) für \(x=0\) denselben Wert haben wie für \(x=2\pi\), beträgt der Wert des Integrals zwischen diesen Grenzen \(2\pi a\). Auf dieselbe Weise erhält man
\[
\setlength{\arraycolsep}{4pt}
\begin{array}{lll}
a'=\dfrac{\int\mathrm{X}\cos x\mathrm{d}x}{\pi},&a''=\dfrac{\int\mathrm{X}\cos2x\mathrm{d}x}{\pi},&a'''=\dfrac{\int\mathrm{X}\cos3x\mathrm{d}x}{\pi}\quad\text{etc.}\\[4pt]
\beta'=\dfrac{\int\mathrm{X}\sin x\mathrm{d}x}{\pi},&\beta''=\dfrac{\int\mathrm{X}\sin2x\mathrm{d}x}{\pi},&\beta'''=\dfrac{\int\mathrm{X}\sin3x\mathrm{d}x}{\pi}\quad\text{etc.}
\end{array}
\]
\par\endgroup

\par\Needspace{9\baselineskip}\bigskip
\pdfbookmark[3]{Darstellung, Zweiter Entwurf, 22}{de-pallas-II-second-article22}
\begin{center}\textbf{22.}\end{center}
\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\setlength{\lineskip}{4pt}\setlength{\lineskiplimit}{4pt}
\noindent\hspace*{\parindent}Wir haben soeben bewiesen, dass \textit{im Fall der Existenz} einer Reihe
\[
\begin{aligned}
&a+a'\cos x+a''\cos2x+a'''\cos3x+\text{etc.}\\
&\quad{}+\beta'\sin x+\beta''\sin2x+\beta'''\sin3x+\text{etc.,}
\end{aligned}
\]
\noindent die der Funktion \(\mathrm{X}\) gleich ist, die Koeffizienten \(a\), \(a'\), \(\beta'\), \(a''\), \(\beta''\) usw. den angegebenen Formeln entsprechen. Da die allgemeine Möglichkeit einer solchen Entwicklung aber zweifelhaft erscheinen könnte, ist es angebracht, auch den umgekehrten Satz gesondert zu behandeln.
\par
Nehmen wir also an, dass \(\mathrm{f}x\) eine Funktion von \(x\) bezeichnet, die periodisch oder nicht periodisch sein kann, deren Wert aber stets \textit{endlich} bleibt, solange \(x\) zwischen \(0\) und \(2\pi\) liegt. Für die Integrale von \(x=0\) bis \(x=2\pi\) sei
\[
\begin{gathered}
\int\mathrm{f}x.\mathrm{d}x=2\pi a,\quad\int\mathrm{f}x.\cos x.\mathrm{d}x=\pi a',\\[3pt]
\int\mathrm{f}x.\cos2x.\mathrm{d}x=\pi a'',\quad\int\mathrm{f}x.\cos3x.\mathrm{d}x=\pi a'''\text{etc.}\\[3pt]
\int\mathrm{f}x.\sin x.\mathrm{d}x=\pi\beta',\quad\int\mathrm{f}x.\sin2x.\mathrm{d}x=\pi\beta'',\\[3pt]
\int\mathrm{f}x.\sin3x.\mathrm{d}x=\pi\beta'''\text{etc.}
\end{gathered}
\]
\noindent und wir wollen den Wert der Reihe bestimmen
\[
\tag*{(T)}\begin{aligned}
&a+a'\cos t+a''\cos2t+a'''\cos3t+\text{etc.}\\
&\quad{}+\beta'\sin t+\beta''\sin2t+\beta'''\sin3t+\text{etc.}
\end{aligned}
\]
\noindent Da sie offensichtlich eine periodische Funktion von \(t\) ist, dürfen wir \SourceLeaf{477}annehmen, dass \(t\) zwischen \(0\) und \(2\pi\) liegt. Wir werden im Folgenden sehen, dass der Fall, in dem \(t\) zwischen diesen Grenzen liegt, ohne sie einzuschließen, von dem Fall \(t=0\) oder \(=2\pi\) zu unterscheiden ist.
\par
Betrachten wir zunächst die allgemeinere Reihe
\[
\tag*{(U)}\begin{aligned}
&a+a'\tfrac{1-e}{1+e}\cos t+a''\left(\tfrac{1-e}{1+e}\right)^2\cos2t+a'''\left(\tfrac{1-e}{1+e}\right)^3\cos3t+\text{etc.}\\[3pt]
&\quad{}+\beta'\tfrac{1-e}{1+e}\sin t+\beta''\left(\tfrac{1-e}{1+e}\right)^2\sin2t+\beta'''\left(\tfrac{1-e}{1+e}\right)^3\sin3t+\text{etc.}
\end{aligned}
\]
\noindent Man beachte, dass sie gleich dem Integral ist
\[
\begin{aligned}
&\int\frac{1}{2\pi}\mathrm{f}x.\mathrm{d}x.\Bigl(1+2\frac{1-e}{1+e}\cos(x-t)\\[3pt]
&\qquad{}+2\left(\frac{1-e}{1+e}\right)^2\cos2(x-t)+2\left(\frac{1-e}{1+e}\right)^3\cos3(x-t)+\text{etc.}\Bigr),
\end{aligned}
\]
\noindent genommen von \(x=0\) bis \(x=2\pi\). Die Reihe in Klammern ist gleich
\[
\frac{1-\left(\frac{1-e}{1+e}\right)^2}{1+\left(\frac{1-e}{1+e}\right)^2-2\frac{1-e}{1+e}\cos(x-t)}
=\frac{e}{\sin\tfrac12(x-t)^2+ee\cos\tfrac12(x-t)^2},
\]
\noindent wie man leicht durch Ausmultiplizieren überprüfen kann. Damit gilt
\[
{}^{\mathrm{e}}_{\mathrm{e}}\!U=\frac{1}{2\pi}\int\frac{e\mathrm{f}x.\mathrm{d}x}{\sin\tfrac12(x-t)^2+ee\cos\tfrac12(x-t)^2},
\]
\noindent wobei das Integral von \(x=0\) bis \(x=2\pi\) genommen wird. Führen wir nun eine andere Variable \(y\) so ein, dass gilt
\[
\operatorname{tang}\tfrac12(x-t)=e\operatorname{tang}\tfrac12y,
\]
\noindent wobei wir annehmen können, dass \(\tfrac12y\) im selben Quadranten liegt wie \(\tfrac12(x-t)\) (vorausgesetzt, \(e\) ist positiv). Dann gilt
\[
U=\frac{1}{2\pi}\int\mathrm{f}x.\mathrm{d}y,
\]
\noindent wobei sich die Integration von dem Wert von \(y\), der \(x=0\) entspricht, bis zu dem Wert erstreckt, der \(x=2\pi\) entspricht, also von \(y=\theta-\pi\) bis \(y=\theta+\pi\), wenn man
\[
e\operatorname{cotang}\tfrac12t=\operatorname{tang}\tfrac12\theta
\]
\noindent setzt und \(\theta\) zwischen \(-90^0\) und \(+90^0\) wählt.
\par
Nun sieht man, dass \(T\) der Grenzwert von \(U\) ist, wenn \(e\) unbegrenzt abnimmt. Nehmen wir also an, \(e\) sei unendlich klein. Dann ist auch \(\theta\) unendlich klein, jedenfalls abgesehen vom Fall \(t=0\), den wir gesondert behandeln werden. Da also der Wert von \(\mathrm{f}x\) stets\SourceLeaf{478} endlich ist, ist der Wert des Integrals \(\int\mathrm{f}x.\mathrm{d}y\) zwischen \(y=-\pi\) und \(y=\theta-\pi\) unendlich klein, ebenso der Wert zwischen \(y=\pi\) und \(y=\theta+\pi\). Außerdem ist offensichtlich, dass für alle Werte von \(y\) zwischen \(-\pi\) und \(+\pi\), deren Abstand von diesen Grenzen endlich ist, \(x\) nur unendlich wenig von \(t\) abweicht und folglich auch \(\mathrm{f}x\) nur unendlich wenig von \(\mathrm{f}t\). Daher weicht das Integral \(\int\mathrm{f}x.\mathrm{d}y\) von \(y=\theta-\pi\) bis \(y=\theta+\pi\) nur unendlich wenig von demselben Integral zwischen \(y=-\pi\) und \(y=+\pi\) ab (der Unterschied ist allgemein und exakt null, wann immer \(\mathrm{f}\) eine periodische Funktion ist). Dieses wiederum weicht nur unendlich wenig vom Integral \(\int\mathrm{f}t.\mathrm{d}y\) zwischen denselben Grenzen ab, also von \(2\pi\mathrm{f}t\). Somit gilt \(T=\mathrm{f}t\).
\par
Im Fall \(t=0\) muss sich die Integration in der Formel \(U=\frac{1}{2\pi}\int\mathrm{f}x.\mathrm{d}y\) von \(y=0\) bis \(y=2\pi\) erstrecken. Für alle Werte von \(y\) zwischen \(0\) und \(\pi\), deren Abstand von diesen Grenzen endlich ist, ist \(x\) unendlich klein. Für alle Werte von \(y\) zwischen \(\pi\) und \(2\pi\), deren Abstand von diesen Grenzen endlich ist, weicht \(x\) dagegen nur unendlich wenig von \(2\pi\) ab. Somit weicht das Integral \(\int\mathrm{f}x.\mathrm{d}y\) von \(y=0\) bis \(y=\pi\) nur unendlich wenig vom Integral \(\int\mathrm{f}0.\mathrm{d}y\) ab, also von \(\pi\mathrm{f}0\). Nimmt man es dagegen von \(y=\pi\) bis \(y=2\pi\), so weicht es nur unendlich wenig von \(\int\mathrm{f}2\pi.\mathrm{d}y\) ab, also von \(\pi\mathrm{f}2\pi\), sodass \(T=\frac12(\mathrm{f}0+\mathrm{f}2\pi)\) gilt. Wenn \(\mathrm{f}\) eine periodische Funktion bezeichnet, ist dieses Ergebnis im Übrigen in der allgemeinen Formel \(T=\mathrm{f}t\) enthalten.
\par\medskip\begin{center}\rule{.24\linewidth}{.3pt}\end{center}
\endgroup

\clearpage
\SourceLeaf{479}
\pdfbookmark[1]{Nachlass III. Spezielle Störungen der Pallas durch Jupiter. Erste Rechnung.}{de-pallas-III}
\fancyhead[L]{\small NACHLASS. STÖRUNGEN DER PALLAS}
\begin{center}
{\Large NACHLASS.\par}
\bigskip
{\large [III. SPEZIELLE STÖRUNGEN DER PALLAS DURCH JUPITER. ERSTE RECHNUNG.]\par}
\medskip
[OKTOBER—DEZEMBER 1810.]
\end{center}
\par\Needspace{9\baselineskip}\bigskip
\pdfbookmark[2]{Erste Rechnung, [1]}{de-pallas-III-fragment1}
\begin{center}[1.]\end{center}
\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\setlength{\lineskip}{4pt}\setlength{\lineskiplimit}{4pt}
\noindent\hspace*{\parindent}[Die Rechnung bezieht sich auf die Störungen der Elemente und erstreckt sich über den 3000 Tage umfassenden Zeitraum von 1803 Juni 30 bis 1811 September 16, welcher in 60 Intervalle zu je 50 Tagen eingeteilt wurde, sodass die Rechnungen im Ganzen für 61 Zeitmomente auszuführen waren. Sie stützt sich im Wesentlichen auf Formeln, die mit unerheblichen Änderungen in der »Exposition d’une nouvelle méthode« etc. abgeleitet sind; vgl. Art. 20 dieser Abhandlung (Seite 464 dieses Bandes).
\par
Unter Annahme der Ebene der Pallasbahn als Grundebene wurden die folgenden Bezeichnungen benutzt:
\begin{center}
\begin{tabular}{@{}r@{\ }p{.86\linewidth}@{}}
\(r={}\)&Radiusvektor der Pallas\\
\(v={}\)&heliozentrische Länge der Pallas in ihrer Bahn\\
\(E={}\)&exzentrische Anomalie der Pallas\\
\(r'={}\)&Radiusvektor des Jupiter\\
\(w'={}\)&heliozentrische Länge des Jupiter in seiner Bahn\\
\(v'={}\)&Länge des Jupiter, projiziert auf die Ebene der Pallasbahn\\
\(\beta'={}\)&Breite des Jupiter über der Ebene der Pallasbahn\\
\(\rho={}\)&gegenseitige Entfernung von Pallas und Jupiter\\
\(\mu={}\)&Jupitermasse in Einheiten der Sonnenmasse\\
\(k={}\)&Konstante der Theoria motus
\end{tabular}
\end{center}
\[
\begin{gathered}
\left.
\begin{aligned}
\begin{gathered}a,\ e,\ \varphi,\ \tilde\omega,\ p=a(1-ee),\\ n,\ \varepsilon,\ i,\ \AscendingNode\end{gathered}&=\text{Elemente der Pallasbahn}\\
a',\ e'\ \text{etc.}&=\text{Elemente der Jupiterbahn}
\end{aligned}
\right\}\quad\\
\text{in ihrer gewöhnlichen Bedeutung.}
\end{gathered}
\]
\par
Wenn man zur Abkürzung setzt:
\[
\begin{aligned}
r'\cos\beta'\cos(v-v')&=\xi&\qquad\frac{1}{\rho^{3}}-\frac{1}{r'^{3}}&=\Delta\\
r'\cos\beta'\sin(v-v')&=\eta&&\\
r'\sin\beta'&=\zeta&\frac{\mu k\mathrm{d}t}{\BareRoot{p}}&=(1),
\end{aligned}
\tag*{1)}
\]
\SourceLeaf{480}womit auch \(rr+r'r'-2r\xi=\rho\rho\) wird, so berechnen sich die Größen \(T,V,W\), welche sich hier von den gleichbezeichneten Größen in der Exposition Art. 15 (Seite 458) durch die Faktoren \(-\dfrac{a}{\cos\varphi}\) resp. \(-\dfrac{ar}{\cos\varphi}\) resp. \(+\dfrac{ar}{\cos\varphi}\) unterscheiden, nach den Formeln:
\[
T=\frac{(1)r}{\rho^{3}}-(1)\Delta\xi,\qquad V=(1)r\Delta\eta,\qquad W=(1)r\Delta\zeta,
\tag*{2)}
\]
und hieraus finden sich die Beträge der momentanen Störungen während des Zeitraums \(\mathrm{d}t\):
\[
\begin{aligned}
\mathrm{d}i&=\cos(v-\AscendingNode).W\\
\mathrm{d}\AscendingNode&=(2)\sin(v-\AscendingNode).W\\
\mathrm{d}n&=(4)\sin(v-\tilde\omega).T+\frac{(5)}{rr}V\\
\mathrm{d}\varphi&=(6)\sin(v-\tilde\omega).T+\frac{(6)(\cos(v-\tilde\omega)+\cos E)}{r}V\\
\mathrm{d}\tilde\omega&=A+(7)\cos(v-\tilde\omega).T\\
&\qquad+(8)\sin(\dot v-\tilde\omega).\left(1+\frac{p}{r}\right)V\\
\mathrm{d}\varepsilon&=A+(9)rT+(10)\cos(v-\tilde\omega).T\\
&\qquad+(11)\sin(v-\tilde\omega).\left(1+\frac{p}{r}\right)V,
\end{aligned}
\tag*{3)}
\]
wo der Kürze halber bezeichnet ist
\[
A=(3)\sin(v-\AscendingNode).W
\]
\[
\begin{aligned}
(2)&=\frac{1}{\sin i}&\qquad(7)&=\frac{p}{e}\\[3pt]
(3)&=\operatorname{tang}\tfrac{1}{2}i&(8)&=-\frac{1}{e}\\[3pt]
(4)&=3aen&(9)&=2\cos\varphi\\[3pt]
(5)&=3apn&(10)&=a\cos\varphi^{2}\operatorname{tang}\tfrac{1}{2}\varphi\\[3pt]
(6)&=-a\cos\varphi&(11)&=-\operatorname{tang}\tfrac{1}{2}\varphi.]
\end{aligned}
\]
\par\endgroup

\par\Needspace{9\baselineskip}\bigskip
\pdfbookmark[2]{Erste Rechnung, [2]}{de-pallas-III-fragment2}
\begin{center}[2.]\end{center}
\begingroup
\GaussNewcommand{\IIILeaderPoint}{.\kern1.1pt}
\GaussNewcommand{\IIILeaderUpperLeft}{\rlap{\kern-.05em\raisebox{.5ex}{.}}\IIILeaderPoint}
\GaussNewcommand{\IIILeaderUpperRight}{\rlap{\kern.12em\raisebox{.5ex}{.}}\IIILeaderPoint}
\noindent\hspace*{\parindent}[Zur Berechnung der heliozentrischen Pallasörter, d. h. der Größen \(r\) und \(v\), wurde das Elementensystem zugrunde gelegt, welches die bisher beobachteten sechs Oppositionen möglichst gut darstellt und welches in der Disquisitio de elementis ellipticis Palladis art. 14 abgeleitet wurde (Band VI S. 24); reduziert auf das mittlere Aquinoctium 1803 Juni 30 (die Präzession in 181 Tagen ist gleich \(24'',\!83\)) ist dieses System das folgende:
\begin{center}
\fontsize{10}{12}\selectfont
\setlength{\tabcolsep}{3pt}

\end{center}
\par
\SourceLeaf{481}
Die heliozentrischen Jupiterörter, zur Berechnung der Größen \(r',\,v',\,\beta'\), kann man aus den \textsc{Bouvard}schen Tafeln entnehmen. Da indessen die Berechnung von 61 Örtern nach diesen Tafeln eine sehr große Mühe erfordern würde, und auch die allergrößte Schärfe in den Jupiterörtern nicht erfordert wird, so kann man sich des folgenden Kunstgriffs*)\HistoricalUnmarkedNote{[*) Vgl. \textsc{Gauss} n \textsc{Olbers} 26. Nov. 1810; S. 415 dieses Bandes.]} bedienen, der im Wesentlichen darin besteht, dass man sich für die erste und zweite Hälfte des in Betracht kommenden Zeitraums von 3000 Tagen je ein elliptisches Elementensystem verschafft, das die Bewegung Jupiters genau genug darstellt.
\par
Dazu entnimmt man aus den \textsc{Bouvard}schen Tafeln die heliozentrischen Örter des Jupiter für die Anfangsepoche 1803 Juni 30 (Paris) \(=1803+181^{d}\), für die Endepoche 1811 September 16 \(=1803+3181^{d}\) und für die in der Mitte liegende Epoche 1807 August 8 \(=1803+1681^{d}\), nämlich:
\begin{center}
\setlength{\tabcolsep}{6pt}
\begin{tabular}{r|c|c|r}
 & helioz. Länge & Breite & \(\log r'\)\\[3pt]
\(1803.\ 181^{d}\) & \(188^{0}\,32'\,23'',\!3\) & \(+1^{0}\,18'\,52'',\!6\) & \(0,7367964\)\\[3pt]
\(1681\) & \(307\quad56\quad19,2\) & \(-0\quad38\quad49,7\) & \(0,7061432\)\\[3pt]
\(3181\) & \(82\quad47\quad10,8\) & \(-0\quad21\quad19,8\) & \(0,7081999.\)
\end{tabular}
\end{center}
\par
Die Reduktion auf die Ekliptik beträgt für die drei Örter resp. \(+0'',\!2\), \(-23'',\!4\), \(+14'',\!1\). Es ergeben sich also die den drei Epochen entsprechenden Längen in der Bahn, reduziert auf das mittlere Äquinoktium 1803 Juni 30, wenn man die Präzession in \(3000^{d}\) zu \(411'',\!5\) annimmt, resp. gleich \(188^{0}\,32'\,23'',\!1\), \(307^{0}\,53'\,16'',\!8\), \(82^{0}\,40'\,5'',\!2\).
\par
Aus den beiden Örtern für \(1803.181^{d}\) und \(1803.1681^{d}\) kann nun das Elementensystem I bestimmt werden, das zur Berechnung der Jupiterörter für die erste Hälfte des Zeitraums dient, und aus den beiden letzteren Örtern findet sich das Elementensystem II für die zweite Hälfte unseres Zeitraums. Und zwar geben zunächst die heliozentrischen Längen und Breiten nach der in Art. 110 der Theoria motus dargelegten Methode
\[
\begin{array}{lll}
\text{System \rlap{\kern-.08em\raisebox{1.7ex}{.}}I.}&\AscendingNode'=98^{0}\,23'\,47''&i'=1\quad18\quad53\\[5pt]
\text{System II.}&\AscendingNode'=98^{0}\,22'\,16''&i'=1\quad18\quad49
\end{array}
\]
\par
Ferner ergeben die Längen in der Bahn und die Radiusvektoren nach der in der Theoria motus Artt. 88—96 beschriebenen Methode die übrigen Elemente:
\begin{center}
\fontsize{10}{12}\selectfont
\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}p{.39\linewidth}rr@{}}
 & System I & System II\\[3pt]
\raggedright Epoche der mittleren Länge 1807 August 8 \IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint & \(300^{0}\,45'\,35''\) & \(300^{0}\,38'\,14''\)\\[4pt]
\raggedright Mittlere tägliche siderische Bewegung \IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint & \(299'',\!1063\) & \(299'',\!1053\)\\[4pt]
\raggedright Länge des Perihels \IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint & \(12^{0}\,3'\,14''\) & \(12^{0}\,12'\,17''\)\\[4pt]
\raggedright Logarithmus der Exzentrizität \IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint & \(8,686027\) & \(8,687916\)\\[4pt]
 & \(e=\sin2^{0}\,46'\,54''\) & \(=\sin2^{0}\,47'\,38''\)\\[4pt]
\raggedright Logarithmus der großen Halbachse \IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderUpperLeft\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint\IIILeaderPoint & \(0,716256\) & \(0,716257.\)
\end{tabular}
\end{center}
\par
Offenbar muss der Jupiterort für \(1803.1681^{d}\), aus beiden Systemen berechnet, sich als ein und derselbe erweisen.]
\endgroup

\par\Needspace{9\baselineskip}\bigskip
\pdfbookmark[2]{Erste Rechnung, [3]}{de-pallas-III-fragment3}
\begin{center}[3.]\end{center}
\begingroup
\GaussNewcommand{\IIIthreeSum}[2][4.25pt]{\raisebox{-#1}[0pt][0pt]{\(#2\)}}
\GaussNewcommand{\IIIthreeStroke}{\text{\kern.2em\raisebox{1.1ex}{\rule{.3em}{.2pt}}}}
\GaussNewcommand{\IIIthreeLowPoint}{\text{\kern.02em\raisebox{-.5ex}{.}}}
\GaussNewcommand{\IIIthreeMarkedComma}{\mathord{\text{\rlap{\kern.17em\raisebox{1.1ex}{.}}\rlap{\kern.26em\raisebox{-.1ex}{.}},\kern.35em}}}
\noindent\hspace*{\parindent}[Die Rechnungsvorschriften gestalten sich nun folgendermaßen: nachdem man sich die eben erwähnten Elementensysteme für Pallas und Jupiter verschafft hat, ergeben sich die Pallaskoordinaten \(r\) und \(v\) ohne Weiteres nach den gewöhnlichen Formeln der elliptischen Bewegung; zur Berechnung der Jupiterkoordinaten \(r'\), \(v'\), \(\beta'\) muss, nachdem man nach den Formeln der elliptischen Bewegung \(r'\) und \(w'\) gefunden hat, noch erst das Elementensystem auf die Pallasebene transformiert werden, indem man nach den Formeln des Art. 15 der Exposition (Seite 459 dieses Bandes) die Größen \(I\), \(\Delta\), \(N\) berechnet. Da die Werte von \(i'\) und \(\AscendingNode'\) in beiden Systemen I und II sehr wenig verschieden sind, so kann man für beide Systeme dieselben Werte annehmen, die sich aus den Mittelwerten \(i' = 1^0\,18'\,51''\) und \(\AscendingNode' = 98^0\,23'\,1''\) ergeben, nämlich:
\par
\Needspace{7\baselineskip}
Aufsteigender Knoten der Jupiterbahn auf der Pallasbahn:
\begin{center}

\end{center}
\vspace{7pt}
\endgroup
\end{landscape}
\par
Nach den Formeln des Art. 15 der Exposition ergeben sich dann \(v'\) und \(\beta'\).
\par
Nach den Formeln 1 berechnet man nun die Größen \(\xi\), \(\eta\), \(\zeta\), \(\rho\), \(\Delta\), (1); der letztere Ausdruck wird in unserem Fall, wenn die Jupitermasse zu \(\dfrac{1}{1067{,}2865}\), also \(\log \mu = 6{,}9717190-10\), angenommen wird, gleich 2,0130038; \(\mathrm{d}t\) ist gleich 50 zu nehmen. Des Weiteren finden sich aus den Formeln 2 die Größen \(T\), \(V\), \(W\) und aus 3 die momentanen Störungsgrößen \(\mathrm{d}i\), \(\mathrm{d}\AscendingNode\) etc. für jeden Zeitmoment und zwar bereits mit dem Intervall 50 multipliziert. Die numerischen Werte von \(v\), \(r\), \(\rho\), \(T\), \(V\), \(W\), \(\mathrm{d}i\), \(\mathrm{d}\AscendingNode\) etc., wie sie die Rechnung ergeben hat, finden sich in folgender Tafel; dabei sind statt der Werte von \(\mathrm{d}n\) die von \(50\,\mathrm{d}n = \mathrm{d}n\,\mathrm{d}t\) gegeben, weil dieser Ausdruck zweimal integriert wird:
\begin{landscape}
\SourceLeaf{483}
\begingroup
\fontsize{9}{10}\selectfont
\setlength{\tabcolsep}{1.5pt}
\GaussNewcommand{\arraystretch}{.76}
\begin{center}

\end{center}
\vspace{7pt}
\endgroup
\end{landscape}
\par
Nach den Vorschriften der Art. 18--19 der Exposition (Seite 462) und zwar nach den Formeln I erhält man die Integrale \(\delta i = \int \mathrm{d}i\), \(\delta\AscendingNode = \int \mathrm{d}\AscendingNode\) etc. und nach der Formel II auch das Doppelintegral \(\int \delta n\,\mathrm{d}t = \int\!\int \mathrm{d}n\,\mathrm{d}t = \int\!\int 50\,\mathrm{d}n\). So ergeben sich die Störungen der Elemente für alle zwischen den Tafelwerten liegenden Zeitmomente, also für \(1803.206^{\mathrm d}\), \(1803.256^{\mathrm d}\) etc.; nur die Werte von \(\delta\int n\,\mathrm{d}t = \int \delta n\,\mathrm{d}t\) gelten für die Tafelwerte selbst. In der Tafel sind die Größen \(\Sigma\mathrm{d}i\), \(\Sigma\mathrm{d}\AscendingNode\) etc. gegeben, welche den ersten Gliedern der genannten Formeln \(\theta f^{(-1)}t\) resp. \(\theta\theta f^{(-2)}t\) entsprechen und bereits einen sehr genäherten Wert der Störungen geben.
\par
Man kann also die Störungswerte für jede beliebige Epoche interpolieren, und zwar erhält man für die Zeiten der sechs Oppositionen folgende Störungen der Elemente, wobei (genähert) die Elemente von \(1803+156^{\mathrm d}\) als Normalelemente betrachtet sind, indem die Konstanten \(\alpha\) und \(\beta\) in den Formeln I und II der Exposition gleich Null gesetzt sind:
\begin{landscape}
\begingroup
\fontsize{9}{11}\selectfont
\setlength{\tabcolsep}{4pt}
\begin{center}

\end{center}
\vspace{7pt}
\endgroup
\end{landscape}
\endgroup

\begin{landscape}
\pdfbookmark[2]{Erste Rechnung, [4]}{de-pallas-III-fragment4}
\begin{center}[4.]\end{center}
\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\setlength{\lineskip}{4pt}\setlength{\lineskiplimit}{4pt}
\setlength{\arraycolsep}{3pt}
\GaussNewcommand{\IIIfourDayComma}{\mathord{\rlap{\(^{\mathrm d}\)}{,}\kern.2em}}
\GaussNewcommand{\IIIfourVStroke}{\rlap{\kern.18em\raisebox{.6ex}{\rotatebox{25}{\rule{.25em}{.2pt}}}}}
\GaussNewcommand{\IIIfourPlusMark}{\mathord{+}\text{\rlap{\kern-.1em\raisebox{1.4ex}{\tiny .}}}}
\GaussNewcommand{\IIIfourLowComma}{\mathord{\text{\rlap{\kern.1em\raisebox{-.7ex}{.}},}}}
\GaussNewcommand{\IIIfourLowC}{\mathord{\underset{\smash{\raisebox{.5ex}{\tiny .}}}{c}}}
\noindent\hspace*{\parindent}[Es handelt sich nun darum, die Werte der Normalelemente zu bestimmen, welche in Verbindung mit diesen Störungen die Oppositionen am besten darstellen, und es soll zu diesem Zwecke im Großen und Ganzen der in den Art. 5--6 der Disquisitio de elementis ellipticis Palladis (vgl. auch dort das Beispiel in Art. 8) dargelegten Methode benutzt werden, wo (Band VI, Seite 4) die Beobachtungen der sechs Oppositionen, wie folgt, angegeben sind:
\begin{center}
\begingroup\setlength{\tabcolsep}{8pt}
\endgroup
\end{center}
\noindent und wobei folgende Bezeichnungen eingeführt wurden:
\begin{center}
\SourceLeaf{486}
%
\end{center}
\par
Als genäherte Werte für die vier Elemente \(i\), \(\AscendingNode\), \(\varphi\), \(\tilde\omega\) bezogen auf das Äquinoktium 1803,0 wurde vorausgesetzt:
\[\begin{aligned}
i&=34^0\,37'\,47''&\qquad\AscendingNode&=172^0\,28'\,32''\\
\varphi&=14\quad12\quad51&\tilde\omega&=121\quad7\quad54.
\end{aligned}\]
\par
Aus den sechs beobachteten heliozentrischen Längen, reduziert auf das eben genannte Äquinoktium:
\[%
\]
und unter Annahme der für die sechs Zeiten mit Berücksichtigung der Störungen folgenden Werte von \(i\) und \(\AscendingNode\), nämlich:
\[%
\]
wurden nach den Formeln:
\[ \operatorname{tang}\delta = \operatorname{tang} i \sin(\alpha-\AscendingNode) \]
\[ \operatorname{tang}(v-\AscendingNode) = \frac{\operatorname{tang}(\alpha-\AscendingNode)}{\cos i} \]
die heliozentrischen Breiten wie folgt, gefunden:
\[%
\]
sowie die Längen in der Bahn:
\[%
\]
\par
Indem man des Weiteren die Perihellänge und den Winkel \(\varphi\) nach den obigen Störungswerten, wie folgt, ansetzt:
\[%
\]
folgen die wahren und die mittleren Anomalien, sowie die mittleren Längen:
\[%
\]
\par
Bringt man an die letzteren Werte die Störungsgrößen \(\delta\int n\,\mathrm{d}t+\delta\varepsilon\) mit umgekehrtem Zeichen an, so erhält man die mittleren Längen von den Störungen befreit, wie folgt:
\[%
\]
und leitet man endlich aus diesen Werten die Epoche der mittleren Länge für \(1803.156^{\mathrm d}\) ab, indem man die mittlere Bewegung, angenommen zu \(770'',7332\) multipliziert mit der Zwischenzeit davon in Abzug bringt, so kommt
\[%
\]
\par
\SourceLeaf{487}Diese sechs Werte müssten einander gleich sein, wenn unsere Näherungswerte für die Normalelemente \(\tilde\omega\), \(\varphi\) und \(n\) die richtigen wären; aus ihren gegenseitigen Abweichungen können nun die Korrekturen für die Perihellänge, den Winkel \(\varphi\), die mittlere Bewegung und der wahre Wert für die Epoche der mittleren Länge abgeleitet werden. Sind \(\Delta\tilde\omega\) und \(\Delta\varphi\) die Korrekturen für die Größen \(\tilde\omega\) und \(\varphi\), so ist der korrigierte Wert für die mittlere Länge in jeder der Oppositionen gleich (vgl. Band VI Seite 7 oben)
\[ L_0 + (m+1)\Delta\tilde\omega + n\Delta\varphi, \]
wo die Koeffizienten \(m\) und \(n\) dieselbe Bedeutung haben, wie a. a. O. Ist ferner \(\Delta n\) die Korrektur für die mittlere Bewegung, so wird die korrigierte Epoche der mittleren Länge nach Abzug der Störungen
\[ \varepsilon_0 = (\varepsilon_0) + (m+1)\Delta\tilde\omega + n\Delta\varphi - t\Delta n \tag*{A)}\]
wo \(t\) die seit \(1803.156^{\mathrm d}\) verflossene Zeit und \((\varepsilon_0)\) die oben aus den Beobachtungen gerechneten Werte bedeutet.
\par
Aus diesen sechs Gleichungen kann man zunächst die Epoche eliminieren, indem man das Mittel aus ihnen nimmt, welches den korrigierten Wert der Epoche in der Form:
\[ \varepsilon_0 = \tfrac{1}{6}\Sigma(\varepsilon_0) + \tfrac{1}{6}\Sigma(m+1).\Delta\tilde\omega + \tfrac{1}{6}\Sigma n.\Delta\varphi - \tfrac{1}{6}\Sigma t.\Delta n \tag*{B)}\]
ergibt. Indem man dann jede der vorstehenden Gleichungen A) von diesem Mittel B) abzieht, erhält man sechs Gleichungen, welche nur die Unbekannten \(\Delta\tilde\omega\), \(\Delta\varphi\), \(\Delta n\) enthalten und welche man nach der Methode der kleinsten Quadrate auflöst. Im vorliegenden Falle ergibt die numerische Rechnung, dass \(\Delta\tilde\omega\) und \(\Delta\varphi\) äußerst klein sind, während
\[ \Delta n = +0'',0040 \]
folgt, womit die mittlere Bewegung wird:
\[ n = 770'',7372. \]
\par
Für die Epoche ergibt dann Gleichung B) den Wert:
\[ \varepsilon_0 = 254^{0}\,56'40'',14. \]
\par
Korrigiert man nun die oben gefundenen sechs Werte von \((\varepsilon_0)\) durch Anbringung der eben gefundenen Korrekturen nach den Gleichungen A), so werden diese jetzt:
\[\begin{array}{@{}r@{\;}r|r|r|r|r|r@{}}
\varepsilon_0={}&254^{0}\,56'41'',41 & 56'36'',35 & 56'44'',07 & 56'36'',88 & 56'43'',38 & 56'38'',74
\end{array}\]
sodass also nur die folgenden sehr geringfügigen Abweichungen der mittleren Längen übrig bleiben (vgl. Seite 418 dieses Bandes und Band VI Seite 320)
\[\begin{array}{@{}r@{\;}r|r|r|r|r|r@{}}
&+1'',27 & -3'',79 & +3'',93 & -3'',26 & +3'',24 & -1'',40.
\end{array}\]
\par
Zur Verbesserung der Werte von \(i\) und \(\AscendingNode\) verfährt man, wie folgt: aus den eben gefundenen Werten von \(n\) ergibt sich für die verschiedenen Oppositionen:
\[\begin{array}{@{}r@{\;}r|r|r|r|r|r@{}}
n={}&770'',7255 & 770'',3928 & 770'',1373 & 770'',5010 & 770'',1580 & 768''\IIIfourLowComma2969
\end{array}\]
hieraus
\[\begin{array}{@{}r@{\;}r|r|r|r|r|r@{}}
p={}&0{,}415\,0673 & 0{,}415\,2715 & 0{,}415\,4043 & 0{,}415\,3194 & 0{,}415\,5755 & 0{,}416\,6936
\end{array}\]
und
\[\begin{array}{@{}r@{\;}r|r|r|r|r|r@{}}
r={}&0{,}523\,2726 & 0{,}515\,5612 & 0{,}353\,3230 & 0{,}449\,2234 & 0{,}537\,0545 & 0{,}472\,2233
\end{array}\]
\SourceLeaf{488}
weiter nach der Formel \(\sin(\beta-\gamma) = \dfrac{R\sin\beta}{r}\):
\[\begin{array}{@{}r@{\;}r|r|r|r|r|r@{}}
\beta-\gamma={}&12^{0}\,45'32'',02 & 4^{0}\,34'41'',98 & 20^{0}\,50'28'',02 & 13^{0}\,56'26'',89 & 10^{0}\,23'37'',27 & 2^{0}\,29'4'',78
\\
\gamma={}&+33\ 41\ \ 3,98 & +10\ 27\ \ 7,82 & -33\ 40\ 26,88 & +28\ 14\ 58,71 & +27\ 20\ 16,43 & -4\ 53\ \ 5,32
\end{array}\]
und hiermit endlich die Differenz
\[\begin{array}{@{}r@{\;}r|r|r|r|r|r@{}}
\gamma-\delta={}&-2'',32 & +2'',10 & +6'',66 & +3'',83 & -17'',53 & -4'',84.
\end{array}\]
\par
Nach Art. 6 der Disquisitio erhält man dann für jede Opposition eine Gleichung der Form:
\[ \IIIfourLowC\Delta\AscendingNode + f\Delta i = \gamma-\delta \]
wo die Größen \(a\) und \(b\) fortgelassen sind und die \(c\) und \(f\) nahe dieselben numerischen Werte haben, wie a. a. O.; unsere Gleichungen liefern uns die Korrekturen, wenn wir die V. Opposition beiseite lassen, da sie schlecht beobachtet war:
\[ \Delta\AscendingNode = -2'',5 \quad\text{und}\quad \Delta i = -1'', \]
womit
\[ \AscendingNode = 172^{0}\,28'29'',5 \quad\text{und}\quad i = 34^{0}\,37'46'' \]
wird. Nach Anbringung der hieraus folgenden Korrekturen an die obigen Werte von \(\gamma\) bleiben folgende Unterschiede \(\gamma-\delta\) in den geozentrischen Breiten übrig (vgl. Seite 418 dieses Bandes und Band VI Seite 320):
\[\begin{array}{@{}r@{\;}r|r|r|r|r|r@{}}
&-1'',00 & +4'',11 & +5'',99 & +3'',98 & -15'',86 & -3'',34.
\end{array}\]
\par
Dass gefundene System der Normalelemente ist also das folgende:
\[\begin{aligned}
n&=770'',7372\\
\tilde\omega&=121^{0}\,7'54''\\
\varphi&=14\ 12\ 51\\
\log a&=0{,}442\,0669\\
\varepsilon&=254^{0}\,56'40'',14\\
i&=34\ 37\ 46\\
\AscendingNode&=172\ 28\ 29,5.]
\end{aligned}\]
\par\medskip\begin{center}\rule{.45\linewidth}{.3pt}\end{center}
\par\endgroup
\end{landscape}

\clearpage
\SourceLeaf{489}
\pdfbookmark[1]{Nachlass IV. Zweite Rechnung}{de-pallas-IV}
\begin{center}
{\Large NACHLASS.\par}
\bigskip
[IV. SPEZIELLE STÖRUNGEN DER PALLAS DURCH JUPITER. ZWEITE RECHNUNG.]\par
\medskip
[DEZEMBER 1810.]\par
\bigskip
[1.]
\end{center}
\begingroup
\GaussNewcommand{\IVoneSum}[2][3.1pt]{\raisebox{-#1}[0pt][0pt]{\(#2\)}}
\GaussNewcommand{\IVoneMarkedComma}{\mathord{\text{\rlap{\kern.15em\raisebox{1.15ex}{\rule{.18em}{.25pt}}},\kern.25em}}}
\GaussNewcommand{\IVoneAboveMinus}{\text{\rlap{\kern.02em\raisebox{.95ex}{\tikz[baseline=0pt,x=1em,y=1ex]{\draw[line width=.15pt](0,.15) .. controls (.07,-.08) and (.16,-.10) .. (.24,0);}}}}}
\GaussNewcommand{\IVoneTrailingStroke}{\text{\kern.02em\raisebox{.5ex}{\rule{.22em}{.25pt}}}}
\noindent\hspace*{\parindent}[Da die vorangegangene erste Rechnung bereits Näherungswerte für die Störungen und für die Normalelemente der Pallas ergeben hat, kann man die ganze Rechnung wiederholen, indem man den gesamten Zeitraum von 1803 bis 1811 in sieben oder acht Perioden teilt und der Rechnung für jede dieser Perioden die besonderen Elemente zugrunde legt, die sich aus der ersten Rechnung ergeben haben. Diese Perioden sollen anfangs je 500 Tage umfassen und in den Zeiten, in denen die Störungen beträchtlicher werden, entsprechend kürzer gewählt werden. Als Ruhepunkte in der Mitte dieser Perioden nehmen wir demnach die Zeitpunkte \(1803+156^{\rm d}\), \(706^{\rm d}\), \(1206^{\rm d}\), \(1706^{\rm d}\), \(2106^{\rm d}\), \(2406^{\rm d}\), \(2756^{\rm d}\), \(3206^{\rm d}\). Aus den Ergebnissen der ersten Rechnung ergeben sich dann die Störungsbeträge für unsere acht Ruhepunkte.
\begin{landscape}
\begingroup
\fontsize{9}{11}\selectfont
\setlength{\tabcolsep}{3pt}
\begin{center}

\end{center}
\endgroup
\end{landscape}
\begin{landscape}
\noindent und damit die Elemente der Pallas, die der Rechnung zugrunde zu legen sind
\begingroup
\fontsize{9}{11}\selectfont
\setlength{\tabcolsep}{3pt}
\begin{center}
%
\end{center}
\endgroup
\end{landscape}
\par
Mithilfe der für den ersten Ruhepunkt gefundenen Elemente berechnet man die Störungen bis \(1803.431^{\text{d}}\), mithilfe der für den zweiten gefundenen die von \(1803.481^{\text{d}}\) bis \(1803.931^{\text{d}}\), mithilfe der für den dritten geltenden die von \(1803.981^{\text{d}}\) bis \(1803.1431^{\text{d}}\) und\,so\,weiter. Im Übrigen erfolgt die Rechnung in     genau derselben Weise wie in der vorangegangenen ersten Rechnung. Die erhaltenen Zahlenwerte sind in der folgenden Tafel zusammengestellt.
\begin{landscape}
\SourceLeaf{490}
\begingroup
\fontsize{8}{9}\selectfont
\setlength{\tabcolsep}{1.3pt}
\GaussNewcommand{\arraystretch}{.65}
\begin{center}

\end{center}
\vspace{7pt}
\endgroup
\end{landscape}
\par
\begin{landscape}
Die siebte Opposition kann nun ebenfalls in unsere Rechnungen einbezogen werden, da die neueren Beobachtungen für sie das folgende Ergebnis liefern (vgl. Band VI, Seite 328).
\begingroup
\fontsize{9}{11}\selectfont
\setlength{\tabcolsep}{4pt}
\begin{center}
%
\end{center}
\endgroup
\end{landscape}
\endgroup

\begin{landscape}
\pdfbookmark[2]{Zweite Rechnung, [2]}{de-pallas-IV-fragment2}
\begin{center}[2.]\end{center}
\begingroup
\setlength{\lineskip}{4pt}\setlength{\lineskiplimit}{4pt}
\setlength{\arraycolsep}{3pt}
\GaussNewcommand{\IVtwoDayComma}{\mathord{\rlap{\(^{\mathrm d}\)}{,}\kern.2em}}
\GaussNewcommand{\IVtwoLowNode}{\mathord{\underset{\smash{\raisebox{.4ex}{\rule{.28em}{.3pt}}}}{\AscendingNode}}}
\GaussNewcommand{\IVtwoBeforeVon}{\makebox[0pt][r]{\raisebox{.05ex}{\tiny .}\kern.12em}}
\noindent\hspace*{\parindent}[Für die einzelnen Oppositionen ergeben sich aus unserer Tafel die folgenden Werte für die Störungen:
\begin{center}
\begingroup\setlength{\tabcolsep}{7pt}
\begin{tabular}{@{}l r|r|r|r|r|r|r|r@{}}
\multicolumn{2}{c|}{\rule[-2pt]{0pt}{10pt}Opposition} & \(\delta i\) & \(\delta\AscendingNode\) & \(50\delta n\) & \(\delta\!\int n\mathrm{d}t\) & \(\delta\varphi\) & \(\delta\tilde\omega\) & \(\delta\varepsilon\)\\
\hline
I. & \(181\IVtwoDayComma02\) & \(-0'',05\) & \(+0'',45\) & \(-0'',601\) & \(-0'',10\) & \(-3'',61\) & \(+0'',02\) & \(+4'',68\)\\
II. & \(608,21\) & \(-11,17\) & \(+17,88\) & \(-17,204\) & \(-71,39\) & \(-77,82\) & \(-75,37\) & \(+39,23\)\\
III. & \(1064,47\) & \(-34,58\) & \(+0,81\) & \(-29,977\) & \(-300,94\) & \(-112,39\) & \(-275,95\) & \(-4,82\)\\
IV. & \(1585,61\) & \(-21,83\) & \(-12,48\) & \(-11,825\) & \(-529,81\) & \(-160,90\) & \(-420,12\) & \(+0,99\)\\
V. & \(2034,89\) & \(-16,26\) & \(-43,55\) & \(-28,115\) & \(-659,68\) & \(-280,59\) & \(-499,69\) & \(+147,52\)\\
VI. & \(2457,68\) & \(-67,39\) & \(-46,12\) & \(-123,425\) & \(-1271,15\) & \(-674,35\) & \(-1325,85\) & \(+10,77\)\\
VII. & \(2974,81\) & \(-152,12\) & \(-163,89\) & \(-94,923\) & \(-2421,91\) & \(-834,09\) & \(-1163,53\) & \(-179,74\)
\end{tabular}\endgroup
\end{center}
\par
Wir nehmen nun die folgenden Näherungswerte für die Normalelemente an, die wiederum ungefähr für \(1803.156^{\mathrm d}\) gelten,
\[\begin{aligned}
i&=34^0\,37'\,46'',0&\qquad\varphi&=14^0\,12'\,47'',5\\
\AscendingNode&=172\quad28\quad29,5&\tilde\omega&=121\quad8\quad0
\end{aligned}\]
\[n=770'',7372\]
und berechnen zur Bestimmung ihrer Korrekturen aus den beobachteten heliozentrischen Längen, genau \hypertarget{de-native-493-cont}{}\label{de-native-493-cont}wie in der ersten Rechnung, die Werte der Epoche der mittleren Länge.
\begingroup\small
\[
\]
\endgroup
\par
Ferner ergeben sich die Werte
\[%
\]
\par
Daraus folgen die Korrekturen der Elemente.
\[\begin{aligned}
\Delta\tilde\omega&=-5'',8\\
\Delta\varphi&=-1,2\\
\Delta n&=-0,0012
\end{aligned}\]
Nach ihrer Anwendung ergeben sich die verbesserten Werte
\[\begin{aligned}
\tilde\omega&=121^0\,7'\,54'',2&\qquad n&=770'',7360\\
\varphi&=14\quad12\quad46,3&\varepsilon&=254^0\,56'\,38'',19.
\end{aligned}\]
\par
Für die einzelnen Oppositionen erhält man für die Epoche:
\[%
\]
\SourceLeaf{494}\noindent und es bleiben die folgenden Unterschiede in den mittleren Längen übrig (vgl. Bd. VI, S. 329).
\[%
\]
\par
Zur Bestimmung der Korrekturen \(\Delta i\) und \(\Delta\AscendingNode\) ergibt sich die folgende Rechnung.
\begingroup\small
\[%
\]
\endgroup
\par
Hieraus ergeben sich wieder sieben Gleichungen \IVtwoBeforeVon von der Form
\[c\Delta\AscendingNode+f\Delta i=\gamma-\delta,\]
die in unserem Fall lauten
\[\begin{aligned}
+0,9870\,\Delta i+0,1252\,\Delta\AscendingNode&=+1'',64\\
+0,3815\,\Delta i+0,6436\,\Delta\AscendingNode&=-4,04\\
-0,9869\,\Delta i+0,1251\,\Delta\AscendingNode&=-4,10\\
+0,8918\,\Delta i-0,3365\,\Delta\AscendingNode&=-3,78\\
+0,8725\,\Delta i+0,3610\,\Delta\IVtwoLowNode&=-16,87\\
-0,1846\,\Delta i+0,6914\,\Delta\AscendingNode&=+3,50\\
-0,4725\,\Delta i-0,6154\,\Delta\AscendingNode&=-18,14.
\end{aligned}\]
\par
Bei der Ausführung dieser Rechnung lagen die Beobachtungen der siebten Opposition noch nicht vor, und die Breite der fünften Opposition war schlecht beobachtet worden. Wir geben daher das Ergebnis nur unter Berücksichtigung der ersten vier und der sechsten Gleichung an.
\[\Delta i=-1'',7\qquad\Delta\AscendingNode=-8'',6,\]
Daraus ergeben sich die korrigierten Werte
\[i=34^0\,37'\,44'',3\qquad\AscendingNode=172^0\,28'\,20'',9\]
Nach Anwendung der gefundenen Korrekturen bleiben die folgenden Unterschiede in den geozentrischen Breiten übrig (vgl. Band VI, Seite 329).
\[\begin{array}{@{}r|r|r|r|r|r|r@{}}
-1'',08&-10'',20&-3'',52&-2'',39&(-21'',42)&-2'',11&-12'',08.]
\end{array}\]
\begin{center}\rule{.22\linewidth}{.3pt}\end{center}
\endgroup
\end{landscape}

\clearpage
\SourceLeaf{495}
\pdfbookmark[1]{Nachlass V. Allgemeine Störungen der Pallas durch Jupiter. Erste Rechnung.}{de-pallas-V}
\fancyhead[L]{\small NACHLASS. STÖRUNGEN DER PALLAS}
\begin{center}
{\Large NACHLASS.\par}
\bigskip
{\large [V. ALLGEMEINE STÖRUNGEN DER PALLAS DURCH JUPITER. ERSTE RECHNUNG.]\par}
\medskip
[BEGONNEN 1811 AUGUST.]\par
\end{center}
\par\Needspace{9\baselineskip}\bigskip
\pdfbookmark[2]{Allgemeine Störungen, Erste Rechnung, [1]}{de-pallas-V-fragment1}
\begin{center}[1.]\end{center}
\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\setlength{\lineskip}{4pt}\setlength{\lineskiplimit}{4pt}
\GaussNewcommand{\VonePallasMarks}{\makebox[.16em][l]{\raisebox{1.35ex}{\rule{.07em}{.07em}}}\kern-.16em\makebox[.16em][l]{\raisebox{-.5ex}{\rule{.14em}{.035em}}}}
\noindent\hspace*{\parindent}[Zur Entwicklung der allgemeinen Theorie der Störungen der Pallas durch Jupiter wurde im Großen und Ganzen, wie bei der Rechnung der speziellen Störungen, die in der »Exposition etc.« (Seiten 449 und 465 dieses Bandes) dargelegte Methode angewandt. Da indessen hier beabsichtigt wird, die allgemeine Theorie darzustellen und nicht nur die numerischen Werte der Störungen für einen bestimmten Zeitraum zu berechnen, müssen die Gleichungen für die Störungen hier in etwas anderer Form aufgestellt werden als dort. Diese sollen darum hier noch einmal zusammengestellt werden, wobei die Bezeichnungsweise dieselbe bleiben soll wie bei den früheren Rechnungen (Seite 473 dieses Bandes).
\par
Die Koordinaten von Pallas und Jupiter \(r,v,r',w'\) lassen sich aus den elliptischen Elementen nach bekannten Formeln berechnen. Zur Berechnung der gegenseitigen Lage der Bahnen dienen ferner die Formeln (vgl. Seite 459 dieses Bandes):
\[
\begin{aligned}
\sin\tfrac12\mathrm{J}.\sin\tfrac12(\Delta+N)&=\sin\tfrac12(i'+i).\sin\tfrac12(\AscendingNode'-\AscendingNode)\\
\sin\tfrac12\mathrm{J}.\cos\tfrac12(\Delta+N)&=\sin\tfrac12(i'-i).\cos\tfrac12(\AscendingNode'-\AscendingNode)\\
\cos\tfrac12\mathrm{J}.\sin\tfrac12(\Delta-N)&=\cos\tfrac12(i'+i).\sin\tfrac12(\AscendingNode'-\AscendingNode)\\
\cos\tfrac12\mathrm{J}.\cos\tfrac12(\Delta-N)&=\cos\tfrac12(i'-i).\cos\tfrac12(\AscendingNode'-\AscendingNode),
\end{aligned}
\tag*{1)}
\]
aus denen sich
\begin{center}
\begin{tabular}{@{}r@{\,}p{.82\linewidth}@{}}
\(\mathrm{J}={}\)&Neigung beider Bahnebenen,\\
\(\AscendingNode+\Delta={}\)&Länge des Knotens der Jupiterbahn auf der \VonePallasMarks Pallasbahn, gezählt auf der letzteren,\\
\(\AscendingNode'+N={}\)&»\quad »\quad »\quad »\quad »\quad »\quad »\quad »\quad »\quad »\quad »\quad ersteren
\end{tabular}
\end{center}
ergeben. Für die Berechnung von \(v'\) und \(\beta'\) hat man weiterhin die Gleichungen
\[
\begin{aligned}
\operatorname{tang}(v'-\AscendingNode-\Delta)&=\cos\mathrm{J}.\operatorname{tang}(w'-\AscendingNode'-N)\\
\operatorname{tang}\beta'&=\operatorname{tang}\mathrm{J}.\sin(v'-\AscendingNode-\Delta)\\
\sin\beta'&=\sin\mathrm{J}.\sin(w'-\AscendingNode'-N),
\end{aligned}
\tag*{2)}
\]
\SourceLeaf{496}von denen eine der beiden letzteren zur Kontrolle dienen kann. Ferner findet sich
\[
\begin{aligned}
\xi&=r'\cos\beta'\cos(v-v')&\quad\rho\rho&=r'r'+rr-2r\xi\\[.4em]
\eta&=r'\cos\beta'\sin(v-v')&\Delta&=\frac{1}{\rho^3}-\frac{1}{r'^3}\\[.4em]
\zeta&=r'\sin\beta'&&\\[.4em]
T&=\frac{\alpha r}{\rho^3}-\alpha\Delta\xi&&\\[.4em]
V&=\alpha r\Delta\eta&\alpha&=\frac{\mu a}{\cos\varphi}\mathpunct{\raisebox{.45ex}{.}}\\[.4em]
W&=\alpha r\Delta\zeta&&
\end{aligned}
\tag*{3)}
\]
Der Wert von \(\alpha\) ist noch mit der Zahl \(206265''\) zu multiplizieren, womit man alle Größen in Bogensekunden erhält.
\par
Nach den Gleichungen 3 auf Seite 474 gelten dann für die Störungen der Neigung und der Knotenlänge die Beziehungen:
\[
\begin{aligned}
\frac{\mathrm{d}i}{n\mathrm{d}t}&=\cos(v-\AscendingNode).W\\[.5em]
\frac{\mathrm{d}\AscendingNode}{n\mathrm{d}t}&=\frac{1}{\sin i}\sin(v-\AscendingNode).W.
\end{aligned}
\tag*{4)}
\]
\par
Für die Störungen des Perihels ergibt eine leichte Transformation der genannten Gleichungen:
\[
\begin{aligned}
\frac{\mathrm{d}\tilde\omega}{n\mathrm{d}t}
&=(1-\cos i)\frac{\mathrm{d}\AscendingNode}{n\mathrm{d}t}
+\frac{p}{e}\cos(v-\tilde\omega).T\\
&\qquad-\frac{1}{e}\{2+e\cos(v-\tilde\omega)\}\sin(v-\tilde\omega).V.
\end{aligned}
\tag*{5)}
\]
\par
Für den Halbparameter \(p\), der an die Stelle der Exzentrizität treten soll, ergibt Gleichung 63 der Exposition unter Berücksichtigung der veränderten Bedeutung von \(V\):
\[
\frac{\mathrm{d}p}{n\mathrm{d}t}=-2a\cos\varphi^2.V,
\]
also
\[
\frac{\mathrm{d}\log p}{n\mathrm{d}t}=-2V.
\tag*{6)}
\]
\par
Des Weiteren ergeben die Gleichungen 3 auf Seite 474
\[
\begin{aligned}
\frac{\mathrm{d}\log\operatorname{hyp} n}{n\mathrm{d}t}
&=3ae\sin(v-\tilde\omega).T+\frac{3aa\cos\varphi^2}{rr}V\\[.7em]
\frac{\mathrm{d}\varepsilon}{n\mathrm{d}t}
&=\operatorname{tang}\tfrac12 i\sin(v-\AscendingNode).W\\
&\quad+\{2r\cos\varphi+p\operatorname{tang}\tfrac12\varphi\cos(v-\tilde\omega)\}T\\
&\quad-\operatorname{tang}\tfrac12\varphi(2+e\cos(v-\tilde\omega))\sin(v-\tilde\omega).V\\[.5em]
&=(1-\cos\varphi)\left(\frac{\mathrm{d}\tilde\omega}{n\mathrm{d}t}
 -(1-\cos i)\frac{\mathrm{d}\AscendingNode}{n\mathrm{d}t}\right)\\
&\quad+(1-\cos i)\frac{\mathrm{d}\AscendingNode}{n\mathrm{d}t}
 +2r\cos\varphi.T.
\end{aligned}
\tag*{7)}
\]
\par
Legt man nun der ganzen Rechnung sowohl für Pallas als auch für Jupiter jeweils ein System elliptischer Elemente zugrunde, so sind die Größen \(T,V,W\) ebenso wie die Ableitungen der Elemente offenbar periodische Funktionen der mittleren Anomalien beider Planeten, also der Größen \(M\) und \(M'\), und lassen sich durch trigonometrische Reihen in Vielfachen dieser beiden Argumente darstellen. Man kann darum hier die in der Theoria interpolationis methodo nova tractata (Band III, Seite 265) angestellten Untersuchungen verwenden und die Koeffizienten dieser Reihen bestimmen, indem man die numerischen Werte von \(T,V,W\) für Wertreihen von \(M\) und \(M'\) berechnet, die jeweils eine ganze Periode umfassen.
\par
\SourceLeaf{497}Zu diesem Zweck sollen die in der genannten Abhandlung abgeleiteten Formeln in den folgenden Artikeln so umgeformt werden, dass sie für die Lösung der vorliegenden Aufgabe möglichst einfach sind.]
\par
\endgroup

\clearpage
\begin{landscape}
\begingroup
\fontsize{9.5}{12}\selectfont
\fancyhead[L]{\small NACHLASS. STÖRUNGEN DER PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\setlength{\lineskip}{4pt}\setlength{\lineskiplimit}{4pt}
\pdfbookmark[2]{Allgemeine Störungen, Erste Rechnung, [2]}{de-pallas-V-fragment2}
\begin{center}[2.]\end{center}
\GaussNewcommand{\VtwoLowPoint}{\makebox[0pt][l]{\kern-.05em\raisebox{-.4ex}{\rule{.065em}{.065em}}}}
\GaussNewcommand{\VtwoMarkedSin}{\mathop{\mathrm{sin}\text{\llap{\raisebox{-.6ex}{\rule{.06em}{.06em}}\kern.1em}}}}
\GaussNewcommand{\VtwoMarkedL}{\mathord{L\text{\rlap{\kern.06em\raisebox{1.2ex}{\rule{.06em}{.06em}}}}}}
\GaussNewcommand{\VtwoLeader}{\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}}
\par\noindent\hspace*{\parindent}[Sei \(X\) eine Funktion des Winkels \(x\) von der Form
\[
\begin{aligned} X &= \alpha_0 + \alpha_1\cos x + \alpha_2\cos 2x + \alpha_3\cos 3x + \cdots \\ &\quad + \beta_1\sin x + \beta_2\sin 2x + \beta_3\sin 3x + \cdots \end{aligned}
\]
und seien für \(\mu\) äquidistante Werte von \(x\), nämlich \(x=0, a, 2a, 3a, \ldots (\mu-1)a\), die entsprechenden Werte von \(X\), nämlich \(X = A_0, A_1, A_2, \ldots A_{\mu-1}\), gegeben. Ferner sei \(\mu a = 360^{0}\), sodass die \(\mu\) Werte von \(x\) den gesamten Kreisumfang in \(\mu\) gleiche Teile teilen. Nimmt man außerdem an, dass \(\mu\) eine gerade Zahl ist, so kann man \(\mu = 2m\) setzen und nach Art.\ 22 der Theoria interpolationis methodo nova tractata (Band III, Seite 298) die \(2m\) Koeffizienten \(\alpha_0, \alpha_1, \alpha_2 \ldots \alpha_m, \beta_1, \beta_2 \ldots \beta_{m-1}\) bestimmen. So erhält man eine angenäherte Darstellung der Funktion \(X\).
\par\noindent\hspace*{\parindent}Aus dem in der genannten Abhandlung (Band III, Seite 299) hergeleiteten und dort mit \(T\) bezeichneten Ausdruck erhält man die folgenden Gleichungen zur Bestimmung der Koeffizienten:
\[
\begin{aligned}
m\alpha_n &= A_0 + A_1\cos na + A_2\cos 2na + \cdots + A_{\mu-1}\cos(\mu-1)na\\
m\beta_n &= A_1\sin na + A_2\sin 2na + \cdots + A_{\mu-1}\sin(\mu-1)na,
\end{aligned}
\]
wobei der Index \(n\) die Werte \(1, 2 \ldots m-1\) annimmt, während
\[
\begin{aligned}
\mu\alpha_0 &= A_0 + A_1 + A_2 + A_3 + \cdots + A_{\mu-1}\\
\mu\alpha_m &= A_0 - A_1 + A_2 - A_3 + \cdots - A_{\mu-1}
\end{aligned}
\]
gelten.
\par\noindent\hspace*{\parindent}Diese Gleichungen lassen sich noch erheblich vereinfachen:
\par\noindent\hspace*{\parindent}Es gilt \(\cos(\mu-1)na = \cos na\) usw., \(\sin(\mu-1)na = -\sin na\) usw., sodass man schreiben kann:
\[
\begin{aligned}
m\alpha_n &= \tfrac12 B_0 + B_1\cos na + B_2\cos 2na + \cdots + B_{\frac{\mu}{2}-1}\cos\Big(\frac{\mu}{2}-1\Big)na + \tfrac12 B_{\frac{\mu}{2}}\cos\frac{\mu}{2}na\\
m\beta_n &= C_1\sin na + C_2\sin 2na + \cdots + C_{\frac{\mu}{2}-1}\sin\Big(\frac{\mu}{2}-1\Big)na,
\end{aligned}
\]
wo
\[
\begin{gathered}
B_0 = 2A_0,\quad B_1 = A_1+A_{\mu-1},\quad B_2 = A_2+A_{\mu-2},\quad \ldots\quad B_{\frac{\mu}{2}-1} = A_{\frac{\mu}{2}-1}+A_{\frac{\mu}{2}+1},\quad B_{\frac{\mu}{2}} = 2A_{\frac{\mu}{2}}\\[4pt]
C_1 = A_1-A_{\mu-1},\quad C_2 = A_2-A_{\mu-2},\quad \ldots\quad C_{\frac{\mu}{2}-1} = A_{\frac{\mu}{2}-1}-A_{\frac{\mu}{2}+1}.
\end{gathered}
\]
\par\noindent\hspace*{\parindent}Weiter gilt
\[
\begin{gathered}
\cos\Big(\frac{\mu}{2}-1\Big)na = \mp\cos na \quad \text{usw.}\\[4pt]
\sin\Big(\frac{\mu}{2}-1\Big)na = \pm\sin na \quad \text{usw.,}
\end{gathered}
\]
wobei das obere oder untere Vorzeichen gilt, je nachdem, ob \(n\) ungerade oder gerade ist.
\SourceLeaf{498}
\par\noindent\hspace*{\parindent}Sind also \textls[140]{sowohl \(n\) als auch \(\frac{\mu}{2}=m\) ungerade}, so erhält man
\[
\tag*{1)}
\begin{array}{l}
m\alpha_n = \tfrac{1}{2}D_0 + D_1\cos na + D_2\cos 2na + \cdots + D_{\frac{\mu}{4}-\frac{1}{2}}\cos\left(\frac{\mu}{4}-\frac{1}{2}\right)na \\[4pt]
m\beta_n = \phantom{{}={}} E_1\sin na + E_2\sin 2na + \cdots + E_{\frac{\mu}{4}-\frac{1}{2}}\sin\left(\frac{\mu}{4}-\frac{1}{2}\right)na,
\end{array}
\]
wo
\[
\begin{gathered}
D_0 = B_0 - B_{\frac{\mu}{2}}, \quad D_1 = B_1 - B_{\frac{\mu}{2}-1}, \quad D_2 = B_2 - B_{\frac{\mu}{2}-2}, \quad \ldots \quad D_{\frac{\mu}{4}-\frac{1}{2}} = B_{\frac{\mu}{4}-\frac{1}{2}} - B_{\frac{\mu}{4}+\frac{1}{2}}\\[4pt]
E_1 = C_1 + C_{\frac{\mu}{2}-1}, \quad E_2 = C_2 + C_{\frac{\mu}{2}-2}, \quad \ldots \quad E_{\frac{\mu}{4}-\frac{1}{2}} = C_{\frac{\mu}{4}-\frac{1}{2}} + C_{\frac{\mu}{4}+\frac{1}{2}}.
\end{gathered}
\]
\par\noindent\hspace*{\parindent}Ist \textls[140]{\(n\) ungerade und \(\frac{\mu}{2}=m\) gerade}, so erhält man:
\[
\tag*{2)}
\begin{array}{l}
m\alpha_n = \tfrac{1}{2}D_0 + D_1\cos na + D_2\cos 2na + \cdots + D_{\frac{\mu}{4}-1}\cos\left(\frac{\mu}{4}-1\right)na \\[4pt]
m\beta_n = \phantom{{}={}} E_1\sin na + E_2\sin 2na + \cdots + E_{\frac{\mu}{4}-1}\sin\left(\frac{\mu}{4}-1\right)na + \tfrac{1}{2}E_{\frac{\mu}{4}}\sin\frac{\mu}{4}na,
\end{array}
\]
wo wieder
\[
\begin{gathered}
D_0 = B_0 - B_{\frac{\mu}{2}}, \quad D_1 = B_1 - B_{\frac{\mu}{2}-1}, \quad \ldots \quad D_{\frac{\mu}{4}-1} = B_{\frac{\mu}{4}-1} - B_{\frac{\mu}{4}+1}\\[4pt]
E_1 = C_1 + C_{\frac{\mu}{2}-1}, \quad \ldots \quad E_{\frac{\mu}{4}-1} = C_{\frac{\mu}{4}-1} + C_{\frac{\mu}{4}+1}, \quad E_{\frac{\mu}{4}} = 2C_{\frac{\mu}{4}}.
\end{gathered}
\]
\par\noindent\hspace*{\parindent}Ist \textls[140]{\(n\) gerade und \(\frac{\mu}{2}=m\) ungerade}, so erhält man dagegen:
\[
\tag*{3)}
\begin{array}{l}
m\alpha_n = \tfrac{1}{2}F_0 + F_1\cos na + F_2\cos 2na + \cdots + F_{\frac{\mu}{4}-\frac{1}{2}}\cos\left(\frac{\mu}{4}-\frac{1}{2}\right)na \\[4pt]
m\beta_n = \phantom{{}={}} G_1\sin na + G_2\sin 2na + \cdots + G_{\frac{\mu}{4}-\frac{1}{2}}\sin\left(\frac{\mu}{4}-\frac{1}{2}\right)na,
\end{array}
\]
wo
\[
\begin{gathered}
F_0 = B_0 + B_{\frac{\mu}{2}}, \quad F_1 = B_1 + B_{\frac{\mu}{2}-1}, \quad F_2 = B_2 + B_{\frac{\mu}{2}-2}, \quad \ldots \quad F_{\frac{\mu}{4}-\frac{1}{2}} = B_{\frac{\mu}{4}-\frac{1}{2}} + B_{\frac{\mu}{4}+\frac{1}{2}}\\[4pt]
G_1 = C_1 - C_{\frac{\mu}{2}-1}, \quad G_2 = C_2 - C_{\frac{\mu}{2}-2}, \quad \ldots \quad G_{\frac{\mu}{4}-\frac{1}{2}} = C_{\frac{\mu}{4}-\frac{1}{2}} - C_{\frac{\mu}{4}+\frac{1}{2}}.
\end{gathered}
\]
\par\noindent\hspace*{\parindent}Sind \textls[140]{\(n\) und \(\frac{\mu}{2}=m\) beide gerade}, so gilt wiederum:
\[
\tag*{4)}
\begin{array}{l}
m\alpha = \tfrac{1}{2}F_0 + F_1\cos na + F_2\cos 2na + \cdots + F_{\frac{\mu}{4}-1}\cos\left(\frac{\mu}{4}-1\right)na + \tfrac{1}{2}F_{\frac{\mu}{4}}\cos\frac{\mu}{4}na \\[4pt]
m\beta_n = \phantom{{}={}} G_1\sin na + G_2\sin 2na + \cdots + G_{\frac{\mu}{4}-1}\sin\left(\frac{\mu}{4}-1\right)na,
\end{array}
\]
wo
\[
\begin{gathered}
F_0 = B_0 + B_{\frac{\mu}{2}}, \quad F_1 = B_1 + B_{\frac{\mu}{2}-1}, \quad \ldots \quad F_{\frac{\mu}{4}-1} = B_{\frac{\mu}{4}-1} + B_{\frac{\mu}{4}+1}, \quad F_{\frac{\mu}{4}} = 2B_{\frac{\mu}{4}}\\[4pt]
G_1 = C_1 - C_{\frac{\mu}{2}-1}, \quad \ldots \quad G_{\frac{\mu}{4}-1} = C_{\frac{\mu}{4}-1} - C_{\frac{\mu}{4}+1}.
\end{gathered}
\]
\par\noindent\hspace*{\parindent}Bei der Anwendung auf die Berechnung der Pallasstörungen wird \(\frac{\mu}{2}=m\) stets als gerade angenommen. Deshalb werden nur die beiden Formeln 2 und 4 weiterentwickelt:
\par\noindent\hspace*{\parindent}Betrachtet man zunächst den
\par\nobreak\smallskip\noindent\hfill\textls[140]{Fall, in dem \(n\) ungerade ist,}\hfill\mbox{}\par\nobreak\smallskip\noindent
also die Formel 2, und setzt man dort \(m-n\) anstelle von \(n\), so erhält man
\SourceLeaf{499}
\[
\begin{array}{l}
m\alpha_{m-n} = \tfrac{1}{2}D_0 + D_1\cos\left(\frac{\mu}{2}-n\right)a + D_2\cos 2\left(\frac{\mu}{2}-n\right)a + \cdots + D_{\frac{\mu}{4}-1}\cos\left(\frac{\mu}{4}-1\right)\left(\frac{\mu}{2}-n\right)a \\[4pt]
m\beta_{m-n} = \phantom{{}={}} E_1\sin\left(\frac{\mu}{2}-n\right)a + E_2\sin 2\left(\frac{\mu}{2}-n\right)a + \cdots + E_{\frac{\mu}{4}-1}\sin\left(\frac{\mu}{4}-1\right)\left(\frac{\mu}{2}-n\right)a \\[4pt]
\phantom{m\beta_{m-n} = {}} + \tfrac{1}{2}E_{\frac{\mu}{4}}\sin\frac{\mu}{4}\left(\frac{\mu}{2}-n\right)a.
\end{array}
\]
Da aber
\[
\begin{gathered}
\cos\left(\frac{\mu}{2}-n\right)a = -\cos na, \quad \cos 2\left(\frac{\mu}{2}-n\right)a = +\cos 2na, \quad \ldots \quad \cos\left(\frac{\mu}{4}-1\right)\left(\frac{\mu}{2}-n\right)a = \pm\cos\left(\frac{\mu}{4}-1\right)na\\[4pt]
\sin\left(\frac{\mu}{2}-n\right)a = +\sin na, \quad \sin 2\left(\frac{\mu}{2}-n\right)a = -\sin 2na, \quad \VtwoLeader\\[4pt]
\sin\left(\frac{\mu}{4}-1\right)\left(\frac{\mu}{2}-n\right)a = \mp\sin\left(\frac{\mu}{4}-1\right)na, \quad \sin\frac{\mu}{4}\left(\frac{\mu}{2}-n\right)a = \pm\sin\frac{\mu}{4}na,
\end{gathered}
\]
wobei das obere oder untere Vorzeichen gilt, je nachdem, ob \(\frac{\mu}{4}=\frac{m}{2}\) ungerade oder gerade ist, erhält man für ungerades \(\frac{\mu}{4}\):
\[
\tag*{5)}
\begin{array}{l}
\frac{m}{2}(\alpha_n+\alpha_{m-n}) = \tfrac{1}{2}D_0 + D_2\cos 2na + D_4\cos 4na + \cdots + D_{\frac{\mu}{4}-1}\cos\left(\frac{\mu}{4}-1\right)na \\[4pt]
\frac{m}{2}(\alpha_n-\alpha_{m-n}) = \phantom{{}={}} D_1\cos na + D_3\cos 3na + \cdots + D_{\frac{\mu}{4}-2}\cos\left(\frac{\mu}{4}-2\right)na \\[4pt]
\frac{m}{2}(\beta_n+\beta_{m-n}) = \phantom{{}={}} E_1\sin na + E_3\sin 3na + \cdots + E_{\frac{\mu}{4}-2}\sin\left(\frac{\mu}{4}-2\right)na + \tfrac{1}{2}E_{\frac{\mu}{4}}\sin\frac{\mu}{4}na \\[4pt]
\frac{m}{2}(\beta_n-\beta_{m-n}) = \phantom{{}={}} E_2\sin 2na + E_4\sin 4na + \cdots + E_{\frac{\mu}{4}-1}\sin\left(\frac{\mu}{4}-1\right)na,
\end{array}
\]
und für gerades \(\frac{\mu}{4}\):
\[
\tag*{6)}
\begin{array}{l}
\frac{m}{2}(\alpha_n+\alpha_{m-n}) = \tfrac{1}{2}D_0 + D_2\cos 2na + D_4\cos 4na + \cdots + D_{\frac{\mu}{4}-2}\cos\left(\frac{\mu}{4}-2\right)na \\[4pt]
\frac{m}{2}(\alpha_n-\alpha_{m-n}) = \phantom{{}={}} D_1\cos na + D_3\cos 3na + \cdots + D_{\frac{\mu}{4}-1}\cos\left(\frac{\mu}{4}-1\right)na \\[4pt]
\frac{m}{2}(\beta_n+\beta_{m-n}) = \phantom{{}={}} E_1\sin na + E_3\sin 3na + \cdots + E_{\frac{\mu}{4}-1}\sin\left(\frac{\mu}{4}-1\right)na \\[4pt]
\frac{m}{2}(\beta_n-\beta_{m-n}) = \phantom{{}={}} E_2\sin 2na + E_4\sin 4na + \cdots + E_{\frac{\mu}{4}-2}\sin\left(\frac{\mu}{4}-2\right)na + \tfrac{1}{2}E_{\frac{\mu}{4}}\sin\frac{\mu}{4}na.
\end{array}
\]
\par\nobreak\medskip\noindent\hfill\textls[140]{Für den Fall, dass \(n\) gerade ist,}\hfill\mbox{}\par\nobreak\smallskip\noindent
hat man in \VtwoLowPoint der Gleichung 4:
\[
\begin{gathered}
\cos\frac{\mu}{2}na = \mp 1, \quad \cos\left(\frac{\mu}{4}-1\right)na = \mp\cos na \quad \text{usw.}\\[4pt]
\sin\left(\frac{\mu}{4}-1\right)na = \pm\sin na \quad \text{usw.,}
\end{gathered}
\]
wobei das obere oder untere Vorzeichen gilt, je nachdem, ob \(\frac{n}{2}\) ungerade oder gerade ist. Die Gleichungen 4 gehen also in die folgenden über:
\par\noindent\hspace*{\parindent}Wenn sowohl \(\frac{n}{2}\) als auch \(\frac{\mu}{4}\) ungerade sind:
\SourceLeaf{500}
\[
\tag*{7)}

\]
wo
\[
\begin{gathered}
K_0 = F_0 + F_{\frac{\mu}{4}}, \quad K_1 = F_1 + F_{\frac{\mu}{4}-1}, \quad \ldots \quad K_{\frac{\mu}{8}-\frac{1}{2}} = F_{\frac{\mu}{8}-\frac{1}{2}} + F_{\frac{\mu}{8}+\frac{1}{2}}\\[4pt]
L_1 = G_1 - G_{\frac{\mu}{4}-1}, \quad \ldots \quad L_{\frac{\mu}{8}-\frac{1}{2}} = G_{\frac{\mu}{8}-\frac{1}{2}} - G_{\frac{\mu}{8}+\frac{1}{2}};
\end{gathered}
\]
wenn \(\frac{n}{2}\) und \(\frac{\mu}{4}\) beide gerade sind:
\[
\tag*{10)}
%
\]
wo
\[
\begin{gathered}
K_0 = F_0 + F_{\frac{\mu}{4}}, \quad K_1 = F_1 + F_{\frac{\mu}{4}-1}, \quad \ldots \quad K_{\frac{\mu}{8}-1} = F_{\frac{\mu}{8}-1} + F_{\frac{\mu}{8}+1}, \quad K_{\frac{\mu}{8}} = 2F_{\frac{\mu}{8}}\\[4pt]
L_1 = G_1 - G_{\frac{\mu}{4}-1}, \quad \ldots \quad L_{\frac{\mu}{8}-1} = G_{\frac{\mu}{8}-1} - G_{\frac{\mu}{8}+1}.
\end{gathered}
\]
\par\noindent\hspace*{\parindent}Die Formeln 7, 8, 9 lassen sich auf diese Weise nicht weiter zusammenfassen. Bei der Formel 10 ist das möglich, da dort \(\frac{n}{2}\) als gerade vorausgesetzt wurde.
\par\noindent\hspace*{\parindent}Es gilt
nämlich wieder:
\[
\begin{gathered}
\cos\frac{\mu}{8}na = \mp 1, \quad \cos\left(\frac{\mu}{8}-1\right)na = \mp\cos na \quad \text{usw.}\\[4pt]
\sin\left(\frac{\mu}{8}-1\right)na = \pm\sin na\mathord{.}\quad \text{usw.,}
\end{gathered}
\]
wobei das obere oder untere Vorzeichen gilt, je nachdem, ob \(\frac{n}{4}\) ungerade oder gerade ist. Damit
erhält man, wenn \(\frac{n}{4}\)
\SourceLeaf{501}
und \(\frac{\mu}{8}\) beide ungerade sind:
\[
\tag*{11)}

\]
wo
\[
\begin{gathered}
P_0 = K_0 + K_{\frac{\mu}{8}}, \quad P_1 = K_1 + K_{\frac{\mu}{8}-1}, \quad \ldots \quad P_{\frac{\mu}{16}-\frac{1}{2}} = K_{\frac{\mu}{16}-\frac{1}{2}} + K_{\frac{\mu}{16}+\frac{1}{2}}\\[4pt]
Q_1 = L_1 - L_{\frac{\mu}{8}-1}, \quad \ldots \quad Q_{\frac{\mu}{16}-\frac{1}{2}} = L_{\frac{\mu}{16}-\frac{1}{2}} - L_{\frac{\mu}{16}+\frac{1}{2}};
\end{gathered}
\]
wenn \(\frac{n}{4}\) und \(\frac{\mu}{8}\) beide gerade sind:
\[
\tag*{14)}
%
\]
wo
\[
\begin{gathered}
P_0 = K_0 + K_{\frac{\mu}{8}}, \quad P_1 = K_1 + K_{\frac{\mu}{8}-1}, \quad \ldots \quad P_{\frac{\mu}{16}-1} = K_{\frac{\mu}{16}-1} + K_{\frac{\mu}{16}+1}, \quad P_{\frac{\mu}{16}} = 2K_{\frac{\mu}{16}}\\[4pt]
Q_1 = L_1 - L_{\frac{\mu}{8}-1}, \quad \ldots \quad Q_{\frac{\mu}{16}-1} = L_{\frac{\mu}{16}-1} - L_{\frac{\mu}{16}+1}.
\end{gathered}
\]
\par\noindent\hspace*{\parindent}Man sieht leicht, dass sich auch Formel 14 weiter umformen lässt und das Verfahren je nach dem Wert von \(\mu\) beliebig weit fortgesetzt werden kann. Weitere Umformungen werden hier weggelassen, weil sie ohne Weiteres einleuchten und man für den vorliegenden Zweck nicht weitergehen muss.]
\par
\endgroup
\end{landscape}

\clearpage
\begin{landscape}
\begingroup
\fontsize{9.5}{12}\selectfont
\fancyhead[L]{\small NACHLASS. STÖRUNGEN DER PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\setlength{\lineskip}{4pt}\setlength{\lineskiplimit}{4pt}
\GaussNewcommand{\VthreeTerminalPair}{\mathord{\text{\makebox[.14em][l]{\raisebox{.75ex}{\rule{.055em}{.16ex}}\kern-.055em\raisebox{-.18ex}{,}}}}}
\GaussNewcommand{\VthreeRaisedPoint}{\mathord{\text{\raisebox{.5ex}{.}}}}
\GaussNewcommand{\VthreeLowDash}{\mathord{\text{\makebox[0pt][l]{\kern-.06em\raisebox{-.32ex}{\rule{.15em}{.045ex}}}}}}
\GaussNewcommand{\VthreeBrokenMark}{\mathord{\text{\makebox[.1em][l]{\raisebox{.8ex}{\rule{.055em}{.22ex}}\kern-.055em\raisebox{-.1ex}{\rule{.08em}{.5ex}}}}}}
\GaussNewcommand{\VthreeLowMark}{\mathord{\text{\makebox[0pt][l]{\kern-.1em\raisebox{-.65ex}{,}}}}}
\GaussNewcommand{\VthreeVerticalMark}{\mathord{\text{\makebox[.1em][l]{\raisebox{-.1ex}{\rule{.08em}{1.1ex}}}}}}
\SourceLeaf{502}
\pdfbookmark[2]{Allgemeine Störungen, Erste Rechnung, [3]}{de-pallas-V-fragment3}
\begin{center}[3.]\end{center}
\par\noindent\hspace*{\parindent}[Die im vorstehenden Artikel abgeleiteten Formeln sollen nun für die bei der Berechnung der Pallasstörungen angewandten Fälle spezialisiert werden, nämlich für \(\mu=12,24,48\), wobei fast überflüssig ist zu bemerken, dass man alle vorkommenden Winkel, welche größer als \(90^0\) sind, durch solche aus dem ersten Quadranten sofort ersetzt.
\par\noindent\hspace*{\parindent}Es soll zunächst die Spezialisierung für \(\mu=48\) ausgeführt werden. Hier wird das größte vorkommende Vielfache von \(a\) gleich \(11a=82^0 30'\) sein.
\par\noindent\hspace*{\parindent}Man erhält mit Hilfe der Formeln 12 des vorigen Artikels:
\[
\tag*{1)}
\begin{aligned}
24\alpha_4&=\tfrac12 M_0+M_1\cos4a+M_2\cos8a\\
24\beta_4&=N_1\sin4a+N_2\sin8a+\tfrac12 N_3\\[4pt]
24\alpha_{12}&=\tfrac12 M_0-M_2\\
24\beta_{12}&=N_1-\tfrac12 N_3\\[4pt]
24\alpha_{20}&=\tfrac12 M_0-M_1\cos4a+M_2\cos8a\\
24\beta_{20}&=N_1\sin4a-N_2\sin8a+\tfrac12 N_3.
\end{aligned}
\]
\par\noindent\hspace*{\parindent}Ferner aus den Formeln 14:
\[
\tag*{2)}
\begin{aligned}
24\alpha_8&=\tfrac12(P_0-P_3)+(P_1-P_2)\cos8a\\
24\beta_8&=(Q_1+Q_2)\sin8a\VthreeTerminalPair\\[4pt]
24\alpha_{16}&=\tfrac12(P_0+P_3)-(P_1+P_2)\cos8a\\
24\beta_{16}&=(Q_1-Q_2)\sin8a,
\end{aligned}
\]
denen man die beiden:
\[
\begin{aligned}
48\alpha_0&=\tfrac12(P_0+P_3)+(P_1+P_2)\\
48\alpha_{24}&=\tfrac12(P_0-P_3)-(P_1-P_2)]
\end{aligned}
\]
beifügen kann.
\par\noindent\hspace*{\parindent}Ferner ergibt sich aus 8:
\[
\tag*{3)}
\begin{aligned}
24\alpha_2&=\tfrac12 H_0+H_1\cos2a+H_2\cos4a+H_3\cos6a+H_4\cos8a+H_5\cos10a\\
24\beta_2&=\mathrm{J}_1\sin2a+\mathrm{J}_2\sin4a+\mathrm{J}_3\sin6a+\mathrm{J}_4\sin8a+\mathrm{J}_5\sin10a+\tfrac12\mathrm{J}_6\\[4pt]
24\alpha_6&=\tfrac12 H_0-H_4+(H_1-H_3-H_5)\cos6a\\
24\beta_6&=\mathrm{J}_2-\tfrac12\mathrm{J}_6+(\mathrm{J}_1+\mathrm{J}_3-\mathrm{J}_5)\sin6a\\[4pt]
24\alpha_{10}&=\tfrac12 H_0+H_1\cos10a-H_2\cos4a-H_3\cos6a+H_4\cos8a+H_5\cos2a\\
24\beta_{10}&=\mathrm{J}_1\sin10a+\mathrm{J}_2\sin4a-\mathrm{J}_3\sin6a-\mathrm{J}_4\sin8a+\mathrm{J}_5\sin2a+\tfrac12\mathrm{J}_6\\[4pt]
24\alpha_{14}&=\tfrac12 H_0-H_1\cos10a-H_2\cos4a+H_3\cos6a+H_4\cos8a-H_5\cos2a\\
24\beta_{14}&=\mathrm{J}_1\sin10a-\mathrm{J}_2\sin4a-\mathrm{J}_3\sin6a+\mathrm{J}_4\sin8a+\mathrm{J}_5\sin2a-\tfrac12\mathrm{J}_6\\[4pt]
24\alpha_{18}&=\tfrac12 H_0-H_4-(H_1-H_3-H_5)\cos6a\\
24\beta_{18}&=-\mathrm{J}_2+\tfrac12\mathrm{J}_6+(\mathrm{J}_1+\mathrm{J}_3-\mathrm{J}_5)\sin6a\\[4pt]
24\alpha_{22}&=\tfrac12 H_0-H_1\cos2a+H_2\cos4a-H_3\cos6a+H_4\cos8a-H_5\cos10a\\
24\beta_{22}&=\mathrm{J}_1\sin2a-\mathrm{J}_2\sin4a+\mathrm{J}_3\sin6a-\mathrm{J}_4\sin8a+\mathrm{J}_5\sin10a-\tfrac12\mathrm{J}_6.
\end{aligned}
\]
\clearpage\SourceLeaf{503}
\par\noindent\hspace*{\parindent}Endlich aus 6:
\[
\tag*{4)}
\begin{aligned}
12(\alpha_1+\alpha_{23})&=\tfrac12 D_0+D_2\cos2a+D_4\cos4a+D_6\cos6a+D_8\cos8a+D_{10}\cos10a\\
12(\beta_1-\beta_{23})&=E_2\sin2a+E_4\sin4a+E_6\sin6a+E_8\sin8a+E_{10}\sin10a+\tfrac12 E_{12}\\[4pt]
12(\alpha_3+\alpha_{21})&=\tfrac12 D_0-D_8+(D_2-D_6-D_{10})\cos6a\\
12(\beta_3-\beta_{21})&=E_4-\tfrac12 E_{12}+(E_2+E_6-E_{10})\sin6a\\[4pt]
12(\alpha_5+\alpha_{19})&=\tfrac12 D_0+D_2\cos10a-D_4\cos4a-D_6\cos6a+D_8\cos8a+D_{10}\cos2a\\
12(\beta_5-\beta_{19})&=E_2\sin10a+E_4\sin4a-E_6\sin6a-E_8\sin8a+E_{10}\sin2a+\tfrac12 E_{12}\\[4pt]
12(\alpha_7+\alpha_{17})&=\tfrac12 D_0-D_2\cos10a-D_4\cos4a+D_6\cos6a+D_8\cos8a-D_{10}\cos2a\\
12(\beta_7-\beta_{17})&=E_2\sin10a-E_4\sin4a-E_6\sin6a+E_8\sin8a+E_{10}\sin2a-\tfrac12 E_{12}\\[4pt]
12(\alpha_9+\alpha_{15})&=\tfrac12 D_0-D_8-(D_2-D_6-D_{10})\cos6a\VthreeTerminalPair\\
12(\beta_9-\beta_{15})&=-E_4+\tfrac12 E_{12}+(E_2+E_6-E_{10})\sin6a\\[4pt]
12(\alpha_{11}+\alpha_{13})&=\tfrac12 D_0-D_2\cos2a+D_4\cos4a-D_6\cos6a+D_8\cos8a-D_{10}\cos10a\\
12(\beta_{11}-\beta_{13})&=E_2\sin2a-E_4\sin4a+E_6\sin6a-E_8\sin8a+E_{10}\sin10a-\tfrac12 E_{12}
\end{aligned}
\]
und die übrigen, indem man teilweise nochmals ihre Summe resp. Differenz bildet:
\[
\tag*{5)}
\begin{aligned}
12(\alpha_1+\alpha_7-\alpha_{17}-\alpha_{23})&=\VthreeLowDash(D_1+D_7)(\cos a+\cos7a)+(D_5-D_{11})(\cos5a-\cos11a)\\
12(\beta_1-\beta_7-\beta_{17}+\beta_{23})&=(E_1-E_7)(\sin a-\sin7a)+(E_5+E_{11})(\sin5a+\sin11a)\\[4pt]
12(\alpha_1-\alpha_7+\alpha_{17}-\alpha_{23})&=(D_1-D_7)(\cos a-\cos7a)+(D_5+D_{11})(\cos5a+\cos11a)+2D_3\cos3a+2D_9\cos9a\\
12(\beta_1+\beta_7+\beta_{17}+\beta_{23})&=(E_1+E_7)(\sin a+\sin7a)+(E_5-E_{11})(\sin5a-\sin11a)+2E_3\sin3a+2E_9\sin9a\\[4pt]
12(\alpha_3-\alpha_{21})&=(D_1-D_7-D_9)\cos3a+(D_3-D_5-D_{11})\cos9a\\
\VthreeBrokenMark12(\beta_3+\beta_{21})\VthreeLowMark&=(E_1+E_7-E_9)\sin3a+(E_3+E_5-E_{11})\sin9a\\[4pt]
12(\alpha_5+\alpha_{11}-\alpha_{13}-\alpha_{19})&=(D_1-D_7)(\cos5a+\cos11a)-(D_5+D_{11})(\cos a-\cos7a)-2D_3\cos9a+2D_9\cos3a\\
12(\beta_5-\beta_{11}-\beta_{13}+\beta_{19})&=(E_1+E_7)(\sin5a-\sin11a)-(E_5-E_{11})(\sin a+\sin7a)+2E_3\sin9a-2E_9\sin3a\\[4pt]
12(\alpha_5-\alpha_{11}+\alpha_{13}-\alpha_{19})&=(D_1+D_7)(\cos5a-\cos11a)-(D_5-D_{11})(\cos a+\cos7a)\\
12(\beta_5+\beta_{11}+\beta_{13}+\beta_{19})&=(E_1-E_7)(\sin5a+\sin11a)-(E_5+E_{11})(\sin a-\sin7a)\\[4pt]
12(\alpha_9-\alpha_{15})&=-(D_3-D_5-D_{11})\cos3a+(D_1-D_7-D_9)\cos9a\\
\VthreeVerticalMark12(\beta_9+\beta_{15})&=-(E_3+E_5-E_{11})\sin3a+(E_1+E_7-E_9)\sin9a.
\end{aligned}
\]
\par\noindent\hspace*{\parindent}In allen diesen Gleichungen ist \(a=7^0 30'\), welcher Wert aber der größeren Übersichtlichkeit wegen nicht eingesetzt worden ist. Es lassen sich hiernach sämtliche Koeffizienten berechnen; die Gleichungen können aber zur numerischen Rechnung noch, wie folgt, vereinfacht werden; es ist nämlich \(\cos2a=\tfrac14(\BareRoot{6}+\BareRoot{2})\), \(\cos4a=\tfrac12\BareRoot{3}\), \(\cos6a=\tfrac12\BareRoot{2}\), \(\cos8a=\tfrac12\), \(\cos10a=\tfrac14(\BareRoot{6}-\BareRoot{2})\); setzt man diese Werte und die entsprechenden für die Sinus ein, so wird aus 1:
\[
\tag*{I.}
\begin{aligned}
\alpha_{12}&=\frac{M_0-2M_2}{48}&\qquad\beta_{12}&=\frac{2N_1-N_3}{48}\\[6pt]
\alpha_4&=\frac{M_0+M_2}{48}+\frac{M_1}{\BareRoot{768}}&\beta_4&=\frac{N_1+N_3}{48}+\frac{N_2}{\BareRoot{768}}\\[6pt]
\alpha_{20}&=\frac{M_0+M_2}{48}-\frac{M_1}{\BareRoot{768}}\VthreeRaisedPoint&\beta_{20}&=\frac{N_1+N_3}{48}-\frac{N_2}{\BareRoot{768}}\VthreeRaisedPoint
\end{aligned}
\]
\clearpage\SourceLeaf{504}
\par\noindent\hspace*{\parindent}Ferner aus 2:
\[
\tag*{II.}
\begin{aligned}
\alpha^0&=\frac{P_0+P_3}{96}+\frac{P_1+P_2}{48}&&\\[6pt]
\alpha_{16}&=\frac{P_0+P_3}{48}-\frac{P_1+P_2}{48}&\qquad\beta_{16}&=\frac{Q_1-Q_2}{\BareRoot{768}}\\[6pt]
\alpha_8&=\frac{P_0-P_3}{48}+\frac{P_1-P_2}{48}&\beta_8&=\frac{Q_1+Q_2}{\BareRoot{768}}\\[6pt]
\alpha_{24}&=\frac{P_0-P_3}{96}-\frac{P_1-P_2}{48}\VthreeRaisedPoint&&
\end{aligned}
\]
\par\noindent\hspace*{\parindent}Ferner aus 3:
\[
\tag*{III.}
\begin{aligned}
\alpha_6&=\frac{H_0-2H_4}{48}+\frac{H_1-H_3-H_5}{\BareRoot{1152}}&\qquad\beta_6&=\frac{2\mathrm{J}_2-\mathrm{J}_6}{48}+\frac{\mathrm{J}_1+\mathrm{J}_3-\mathrm{J}_5}{\BareRoot{1152}}\\[6pt]
\alpha_{18}&=\frac{H_0-2H_4}{48}-\frac{H_1-H_3-H_5}{\BareRoot{1152}}&\beta_{18}&=-\frac{2\mathrm{J}_2-\mathrm{J}_6}{48}+\frac{\mathrm{J}_1+\mathrm{J}_3-\mathrm{J}_5}{\BareRoot{1152}}\\[6pt]
\alpha_2&=\frac{H_0+H_4}{48}+\frac{H_2}{\BareRoot{768}}+\frac{H_1+H_5}{\BareRoot{1536}}+\frac{H_1-H_5+2H_3}{\BareRoot{4608}}&\beta_2&=\frac{\mathrm{J}_2+\mathrm{J}_6}{48}+\frac{\mathrm{J}_4}{\BareRoot{768}}+\frac{\mathrm{J}_1+\mathrm{J}_5}{\BareRoot{1536}}-\frac{\mathrm{J}_1-\mathrm{J}_5-2\mathrm{J}_3}{\BareRoot{4608}}\\[6pt]
\alpha_{10}&=\frac{H_0+H_4}{48}-\frac{H_2}{\BareRoot{768}}+\frac{H_1+H_5}{\BareRoot{1536}}-\frac{H_1-H_5+2H_3}{\BareRoot{4608}}&\beta_{10}&=\frac{\mathrm{J}_2+\mathrm{J}_6}{48}-\frac{\mathrm{J}_4}{\BareRoot{768}}+\frac{\mathrm{J}_1+\mathrm{J}_5}{\BareRoot{1536}}+\frac{\mathrm{J}_1-\mathrm{J}_5-2\mathrm{J}_3}{\BareRoot{4608}}\\[6pt]
\alpha_{14}&=\frac{H_0+H_4}{48}-\frac{H_2}{\BareRoot{768}}-\frac{H_1+H_5}{\BareRoot{1536}}+\frac{H_1-H_5+2H_3}{\BareRoot{4608}}&\beta_{14}&=-\frac{\mathrm{J}_2+\mathrm{J}_6}{48}+\frac{\mathrm{J}_4}{\BareRoot{768}}+\frac{\mathrm{J}_1+\mathrm{J}_5}{\BareRoot{1536}}+\frac{\mathrm{J}_1-\mathrm{J}_5-2\mathrm{J}_3}{\BareRoot{4608}}\\[6pt]
\alpha_{22}&=\frac{H_0+H_4}{48}+\frac{H_2}{\BareRoot{768}}-\frac{H_1+H_5}{\BareRoot{1536}}-\frac{H_1-H_5+2H_3}{\BareRoot{4608}}&\beta_{22}&=-\frac{\mathrm{J}_2+\mathrm{J}_6}{48}-\frac{\mathrm{J}_4}{\BareRoot{768}}+\frac{\mathrm{J}_1+\mathrm{J}_5}{\BareRoot{1536}}-\frac{\mathrm{J}_1-\mathrm{J}_5-2\mathrm{J}_3}{\BareRoot{4608}}\VthreeRaisedPoint
\end{aligned}
\]
\clearpage
\endgroup
\end{landscape}
\clearpage
\begin{landscape}
\begingroup
\fontsize{9.5}{12}\selectfont
\fancyhead[L]{\small NACHLASS. STÖRUNGEN DER PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\setlength{\lineskip}{4pt}\setlength{\lineskiplimit}{4pt}
\GaussNewcommand{\VthreeRaisedPoint}{\mathord{\text{\raisebox{.5ex}{.}}}}
\GaussNewcommand{\VthreeDZeroMark}{\mathord{\text{\makebox[0pt][l]{\kern-.2em\raisebox{1.25ex}{\rotatebox{10}{\rule{.04em}{.24ex}}}}}}}
\par\noindent\hspace*{\parindent}Weiter aus 4:
\[
\tag*{IV.}
\begin{aligned}
\tfrac12(\alpha_3+\alpha_{21})&=\frac{D_0-2D_8}{48}+\frac{D_2-D_6-D_{10}}{\BareRoot{1152}}&\;\tfrac12(\beta_3-\beta_{21})&=\frac{2E_4-E_{12}}{48}+\frac{E_2+E_6-E_{10}}{\BareRoot{1152}}\\[6pt]
\tfrac12(\alpha_9+\alpha_{15})&=\frac{D_0-2D_8}{48}-\frac{D_2-D_6-D_{10}}{\BareRoot{1152}}&\tfrac12(\beta_9-\beta_{15})&=-\frac{2E_4-E_{12}}{48}+\frac{E_2+E_6-E_{10}}{\BareRoot{1152}}\\[6pt]
\tfrac12(\alpha_1+\alpha_{23})&=\frac{D_0+D_8}{48}+\frac{D_4}{\BareRoot{768}}+\frac{D_2+D_{10}}{\BareRoot{1536}}+\frac{D_2-D_{10}+2D_6}{\BareRoot{4608}}&\tfrac12(\beta_1-\beta_{23})&=\frac{E_4+E_{12}}{48}+\frac{E_8}{\BareRoot{768}}+\frac{E_2+E_{10}}{\BareRoot{1536}}-\frac{E_2-E_{10}-2E_6}{\BareRoot{4608}}\\[6pt]
\tfrac12(\alpha_7+\alpha_{17})&=\frac{D_0+D_8}{48}-\frac{D_4}{\BareRoot{768}}-\frac{D_2+D_{10}}{\BareRoot{1536}}+\frac{D_2-D_{10}+2D_6}{\BareRoot{4608}}&\tfrac12(\beta_7-\beta_{17})&=-\frac{E_4+E_{12}}{48}+\frac{E_8}{\BareRoot{768}}+\frac{E_2+E_{10}}{\BareRoot{1536}}+\frac{E_2-E_{10}-2E_6}{\BareRoot{4608}}\\[6pt]
\tfrac12(\alpha_5+\alpha_{19})&=\frac{D_0+D_8}{48}-\frac{D_4}{\BareRoot{768}}+\frac{D_2+D_{10}}{\BareRoot{1536}}-\frac{D_2-D_{10}+2D_6}{\BareRoot{4608}}&\tfrac12(\beta_5-\beta_{19})&=\frac{E_4+E_{12}}{48}-\frac{E_8}{\BareRoot{768}}+\frac{E_2+E_{10}}{\BareRoot{1536}}+\frac{E_2-E_{10}-2E_6}{\BareRoot{4608}}\\[6pt]
\tfrac12(\alpha_{11}+\alpha_{13})&=\frac{D_0\VthreeDZeroMark+D_8}{48}+\frac{D_4}{\BareRoot{768}}-\frac{D_2+D_{10}}{\BareRoot{1536}}-\frac{D_2-D_{10}+2D_6}{\BareRoot{4608}}&\tfrac12(\beta_{11}-\beta_{13})&=-\frac{E_4+E_{12}}{48}-\frac{E_8}{\BareRoot{768}}+\frac{E_2+E_{10}}{\BareRoot{1536}}-\frac{E_2-E_{10}-2E_6}{\BareRoot{4608}}\VthreeRaisedPoint
\end{aligned}
\]
\clearpage
\endgroup
\end{landscape}
\clearpage
\begin{landscape}
\begingroup
\fontsize{9.5}{12}\selectfont
\fancyhead[L]{\small NACHLASS. STÖRUNGEN DER PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\setlength{\lineskip}{4pt}\setlength{\lineskiplimit}{4pt}
\GaussNewcommand{\VthreeRaisedPoint}{\mathord{\text{\raisebox{.5ex}{.}}}}
\GaussNewcommand{\VthreeUpperMark}{\mathord{\text{\makebox[.15em][l]{\kern.25em\raisebox{1.7ex}{\rule{.11em}{.055ex}}}}}}
\GaussNewcommand{\VthreeFractionLowPoint}{\mathord{\text{\makebox[0pt][l]{\kern-.25em\raisebox{-.1ex}{\rule{.07em}{.05ex}}}}}}
\par\noindent\hspace*{\parindent}Die Gleichungen 5 endlich lassen sich in folgender Weise auf eine für die numerische Rechnung geeignete Form bringen; es ist nämlich
\[
\begin{aligned}
\cos a+\cos7a&=\BareRoot{3}\mathord{.}\cos3a=\BareRoot{3}\mathord{.}\cos22^0 30'&\qquad\sin a+\sin7a&=\sin9a=\sin67^0 30'\\[4pt]
\cos a-\cos7a&=\cos9a=\cos67^0 30'&\sin a-\sin7a&=-\BareRoot{3}\mathord{.}\sin3a=-\BareRoot{3}\mathord{.}\sin22^0 30'\\[4pt]
\cos5a+\cos11a&=\sin9a=\sin67^0 30'&\sin5a+\sin11a&=\BareRoot{3}\mathord{.}\cos3a=\BareRoot{3}\mathord{.}\cos22^0 30'\\[4pt]
\cos5a-\cos11a&=\BareRoot{3}\mathord{.}\sin3a=\BareRoot{3}\mathord{.}\sin22^0 30'&\sin5a-\sin11a&=-\cos9a=-\cos67^0 30'.
\end{aligned}
\]
Setzt man also:
\SourceLeaf{505}
\[
\begin{aligned}
D_1+D_7&=a\cos A&\qquad-E_1+E_7&=a'\sin A'\\
D_5-D_{11}&=a\sin A&E_5+E_{11}&=a'\cos A'\\[6pt]
D_1-D_7-D_9&=b\cos B&E_1+E_7-E_9&=b'\sin B'\\
D_3-D_5-D_{11}&=b\sin B&E_3+E_5-E_{11}&=b'\cos B'\\[6pt]
D_1-D_7+2D_9&=c\cos C&E_1+E_7+2E_9&=c'\sin C'\\
2D_3+D_5+D_{11}&=c\sin C&2E_3-E_5+E_{11}&=c'\cos C',
\end{aligned}
\]
so überzeugt man sich leicht, dass die letztgenannten Formeln in die folgenden übergehen:
\[
\tag*{V.}
\begin{aligned}
24\mathord{.}\tfrac12(\alpha_3-\alpha_{21})&=b\cos(22^0 30'-B)&\qquad24\mathord{.}\tfrac12(\beta_3+\beta_{21})&=b'\cos(B'-22^0 30')\\[4pt]
24\mathord{.}\tfrac12(\alpha_9-\alpha_{15})&=b\sin(22^0 30'-B)&24\mathord{.}\tfrac12(\beta_9+\beta_{15})&=b'\sin(B'-22^0 30')\\[6pt]
\BareRoot{768}\mathord{.}\tfrac14(\alpha_1+\alpha_7-\alpha_{17}-\alpha_{23})&=a\cos(22^0 30'-A)&\BareRoot{768}\mathord{.}\tfrac14(\beta_1-\beta_7-\beta_{17}+\beta_{23})&=a'\cos(22^0 30'-A')\\[4pt]
\BareRoot{768}\mathord{.}\tfrac14(\alpha_5-\alpha_{11}+\alpha_{13}-\alpha_{19})&=a\sin(22^0 30'-A)&\BareRoot{768}\mathord{.}\tfrac14(\beta_5+\beta_{11}+\beta_{13}+\beta_{19})&=a'\sin(22^0 30'-A')\\[6pt]
48\mathord{.}\tfrac14(\alpha_1-\alpha_7+\alpha_{17}-\alpha_{23})&=c\cos(67^0 30'-C)&48\mathord{.}\tfrac14(\beta_1+\beta_7+\beta_{17}+\beta_{23})&=c'\cos(67^0 30'-C')\\[4pt]
48\mathord{.}\tfrac14(\alpha_5+\alpha_{11}-\alpha_{13}-\alpha_{19})&=c\sin(67^0 30'-C)&48\mathord{.}\tfrac14(\beta_5-\beta_{11}-\beta_{13}+\beta_{19})&=c'\sin(67^0 30'-C').
\end{aligned}
\]
\par\noindent\hspace*{\parindent}Für \(\mu=24\), also \(a=15^0\), lassen sich in ganz analoger Weise die folgenden Formeln ableiten:
\[
\begin{aligned}
\alpha_6&=\frac{H_0-2H_2}{24}&\qquad\beta_6&=\frac{2\mathrm{J}_1-\mathrm{J}_3}{24}\VthreeUpperMark\\[6pt]
\alpha_2&=\frac{H_0+H_2}{24}+\frac{H_1}{\BareRoot{192}}&\beta_2&=\frac{\mathrm{J}_1+\mathrm{J}_3}{24}+\frac{\mathrm{J}_2}{\BareRoot{192}}\\[6pt]
\alpha_{10}&=\frac{H_0+H_2}{24}-\frac{H_1}{\BareRoot{192}}&\beta_{10}&=\frac{\mathrm{J}_1+\mathrm{J}_3}{24}-\frac{\mathrm{J}_2}{\BareRoot{192}}\\[6pt]
\alpha_0&=\frac{P_0+2P_1}{48}&&\\[6pt]
\alpha_4&=\frac{M_0+M_1}{24}&\beta_4&=\frac{N_1}{\BareRoot{192}}\\[6pt]
\alpha_8&=\frac{P_0-P_1}{24}&\beta_8&=\frac{Q_1}{\BareRoot{192}}\\[6pt]
\alpha_{12}&=\frac{M_0-2M_1}{48}&&
\end{aligned}
\]
\clearpage
\[
\begin{aligned}
\tfrac12(\alpha_3+\alpha_9)&=\frac{D_0-2D_4}{24}&\tfrac12(\beta_3-\beta_9)&=\frac{2E_2-E_6}{24}\\[6pt]
\tfrac12(\alpha_3-\alpha_9)&=\frac{D_1-D_3-D_5}{\BareRoot{288}}&\tfrac12(\beta_3+\beta_9)&=\frac{E_1+E_3-E_5}{\BareRoot{288}}\\[10pt]
\tfrac12(\alpha_1+\alpha_{11})&=\frac{D_0+D_4}{24}+\frac{D_2}{\BareRoot{192}}&\tfrac12(\beta_1-\beta_{11})&=\frac{E_2+E_6}{24}+\frac{E_4}{\BareRoot{192}}\\[6pt]
\tfrac12(\alpha_5+\alpha_7)&=\frac{D_0+D_4}{24}-\frac{D_2}{\BareRoot{192}}&\tfrac12(\beta_5-\beta_7)&=\frac{E_2+E_6}{24}-\frac{E_4}{\BareRoot{192}}\\[6pt]
\tfrac12(\alpha_1-\alpha_{11})&=\frac{D_1+D_5}{\BareRoot{384}}+\frac{D_1-D_5+2D_3}{\BareRoot{1152}}&\tfrac12(\beta_1+\beta_{11})&=\frac{E_1+E_5}{\BareRoot{384}}-\frac{E_1-E_5-2E_3}{\BareRoot{1152}}\\[6pt]
\tfrac12(\alpha_5-\alpha_7)&=\frac{D_1+D_5}{\BareRoot{384}}-\frac{D_1-D_5+2D_3}{\BareRoot{1152}}&\tfrac12(\beta_5+\beta_7)&=\frac{E_1+E_5}{\BareRoot{384}}+\frac{E_1-E_5-2E_3}{\BareRoot{1152}}\VthreeRaisedPoint
\end{aligned}
\]
\clearpage\SourceLeaf{506}
\par\noindent\hspace*{\parindent}Für \(\mu=12\), also \(a=30^0\), endlich wird:
\[
\begin{aligned}
\alpha_2&=\frac{H_0+H_1}{12}&\qquad\beta_2&=\frac{\mathrm{J}_1}{\BareRoot{48}}\\[6pt]
\alpha_6&=\frac{H_0-2H_1}{24}&&\\[6pt]
\alpha_4&=\frac{K_0-K_1}{12}&\beta_4&=\frac{L_1}{\BareRoot{48}}\\[6pt]
\alpha_0&=\frac{K_0+2K_1}{24}&&\\[6pt]
\alpha_3&=\frac{D_0-2D_2}{12}&\beta_3&=\frac{2E_1-E_3}{12}\VthreeFractionLowPoint\\[6pt]
\tfrac12(\alpha_1+\alpha_5)&=\frac{D_0+D_2}{12}&\tfrac12(\beta_1+\beta_5)&=\frac{E_1+E_3}{12}\\[6pt]
\tfrac12(\alpha_1-\alpha_5)&=\frac{D_1}{\BareRoot{48}}&\tfrac12(\beta_1-\beta_5)&=\frac{E_2}{\BareRoot{48}}\VthreeRaisedPoint\Bigg]
\end{aligned}
\]
\clearpage
\endgroup
\end{landscape}

\clearpage
\begin{landscape}
\begingroup
\fontsize{9.5}{12}\selectfont
\fancyhead[L]{\small NACHLASS. STÖRUNGEN DER PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\setlength{\lineskip}{4pt}\setlength{\lineskiplimit}{4pt}
\setlength{\arraycolsep}{4pt}
\pdfbookmark[2]{Allgemeine Störungen, Erste Rechnung, [4]}{de-pallas-V-fragment4}
\begin{center}[4.]\end{center}
\par\noindent\hspace*{\parindent}[Die Rechnungsvorschriften des vorigen Artikels sollen durch ein Beispiel erläutert werden, wobei \(\mu=48\), und die Werte der \(A_0, A_1, A_2\ldots A_{\mu-1}\) vorgegeben seien.]
\begin{center}
\textit{Bestimmung der Koeffizienten einer periodischen Funktion aus 48 Werten derselben.}\par
\medskip
Die Funktion ist das \(T\) bei den Störungen der Pallas durch Jupiter\par
Mittlere Anomalie der Pallas \(=270^0\).
\end{center}
\[

\]
\GaussNewcommand{\VfourDots}[1]{\begingroup\count255=#1\relax\loop\mathord{.}\,\advance\count255 by -1\ifnum\count255>0\repeat\endgroup}
\clearpage\SourceLeaf{507}
\par\noindent\hspace*{\parindent}Die Kosinus 4 (8-fach):
\[
%
\]
\par\noindent\hspace*{\parindent}Die ungeraden Kosinus 4 (16-fach):
\[M_0=-181{,}062\qquad M_1=-158{,}089\qquad M_2=-92{,}140\]
\[
%
\]
\par\noindent\hspace*{\parindent}Die ungeraden Kosinus 2 (8-fach):
\[H_0=+217{,}934\quad H_1=+202{,}316\quad H_2=+159{,}137\quad H_3=+105{,}600\quad H_4=+59{,}885\quad H_5=+26{,}325\]
\[
%
\]
\par\noindent\hspace*{\parindent}Die ungeraden Kosinus selbst (4-fach):
\[D_0=+11{,}106\quad D_2=+9{,}888\quad D_4=+5{,}398\quad D_6=-6{,}020\quad D_8=-33{,}443\quad D_{10}=-66{,}957\]
\clearpage\SourceLeaf{508}
\[
%
\]
\par\noindent\hspace*{\parindent}Die übrigen hingegen auf folgende Art:
\[D_1=+10{,}833\quad D_3=+8{,}185\quad D_5=+0{,}986\quad D_7=-17{,}029\quad D_9=-53{,}863\quad D_{11}=-50{,}751\]
\[
%
\]
\par\noindent\hspace*{\parindent}Die ungeraden Sinus 4:
\[N_1=+67{,}371\qquad N_2=+102{,}894\qquad N_3=+111{,}072\]
\[
%
\]
\par\noindent\hspace*{\parindent}Die ungeraden Sinus 2:
\[\mathrm{J}_1=-52{,}750\quad\mathrm{J}_2=-71{,}097\quad\mathrm{J}_3=-60{,}578\quad\mathrm{J}_4=-43{,}565\quad\mathrm{J}_5=-31{,}911\quad\mathrm{J}_6=-28{,}024\]
\[
%
\]
\par\noindent\hspace*{\parindent}Die ungeraden Sinus selbst:
\par\noindent\hspace*{\parindent}Die 2. 4. 6. 8. 10. 12 wie die ungeraden Sinus 2:
\[E_2=+17{,}450\quad E_4=+30{,}136\quad E_6=+29{,}010\quad E_8=-6{,}937\quad E_{10}=-96{,}827\quad E_{12}=-153{,}132\]
\[
%
\]
\clearpage\SourceLeaf{510}
\par\noindent 1. 3. 5. 7. 9. 11 auf folgende Art:
\[E_1=+8{,}961\quad E_3=+24{,}785\quad E_5=+32{,}230\quad E_7=+17{,}353\quad E_9=-46{,}839\quad E_{11}=-138{,}091\]
\[
%
\]
\par\noindent Das ganze Resultat ist also:
\[
%
\]
\clearpage
\endgroup
\end{landscape}

\clearpage
\begin{landscape}
\begingroup
\fontsize{10}{13}\selectfont
\fancyhead[L]{\small NACHLASS. STÖRUNGEN DER PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\setlength{\lineskip}{4pt}\setlength{\lineskiplimit}{4pt}
\setlength{\arraycolsep}{4pt}
\makeatletter\tagsleft@true\makeatother
\GaussNewcommand{\VFivePair}{\mathord{\vcenter{\offinterlineskip\hbox{\rule{.12em}{.12em}}\kern.30em\hbox{\rule{.12em}{.12em}}}}}
\GaussNewcommand{\VFivePoint}{\mathord{.}\mkern5mu}
\GaussNewcommand{\VFiveTenPoints}{\VFivePoint\VFivePoint\VFivePoint\VFivePoint\VFivePoint\VFivePoint\VFivePoint\VFivePoint\VFivePoint\VFivePoint}
\pdfbookmark[2]{Allgemeine Störungen, Erste Rechnung, [5]}{de-pallas-V-fragment5}
\SourceLeaf{511}
\begin{center}[5.]\end{center}
\par\noindent\hspace*{\parindent}[Handelt es sich darum, eine Funktion zweier Argumente von der Form
\[
\begin{aligned}
T&=\gamma_{0,0}+\gamma_{1,0}\cos x+\gamma_{2,0}\cos2x+\cdots\\
 &\quad+\delta_{1,0}\sin x+\delta_{2,0}\sin2x+\cdots\\[4pt]
 &\quad+\gamma_{0,1}\cos y+\gamma_{1,1}\cos(x+y)+\gamma_{2,1}\cos(2x+y)+\cdots\\
 &\quad+\delta_{0,1}\sin y+\delta_{1,1}\sin(x+y)+\delta_{2,1}\sin(2x+y)+\cdots\\[4pt]
 &\qquad\qquad\VFivePair+\varepsilon_{1,1}\cos(x-y)+\varepsilon_{2,1}\cos(2x-y)+\cdots\\
 &\qquad\qquad+\zeta_{1,1}\sin(x-y)+\zeta_{2,1}\sin(2x-y)+\cdots\\[4pt]
 &\quad+\gamma_{0,2}\cos2y+\gamma_{1,2}\cos(x+2y)+\gamma_{2,2}\cos(2x+2y)+\cdots\\
 &\quad+\delta_{0,2}\sin2y+\delta_{1,2}\sin(x+2y)+\delta_{2,2}\sin(2x+2y)+\cdots\\[4pt]
 &\qquad\qquad+\varepsilon_{1,2}\cos(x-2y)+\varepsilon_{2,2}\cos(2x-2y)+\cdots\\
 &\qquad\qquad+\zeta_{1,2}\sin(x-2y)+\zeta_{2,2}\sin(2x-2y)+\cdots\\[4pt]
 &\quad+\VFiveTenPoints\VFiveTenPoints\VFiveTenPoints\VFiveTenPoints\VFivePoint\VFivePoint\VFivePoint\VFivePoint\VFivePoint\VFivePoint\VFivePoint
\end{aligned}\tag*{1)}
\]
zu entwickeln, so kann man ebenfalls das in den vorigen Artikeln auseinandergesetzte Verfahren anwenden. Man kann die Funktion \(T\) in folgender Form schreiben:
\[
\begin{aligned}
T&=\alpha_0+\alpha_1\cos x+\alpha_2\cos2x+\cdots\\
 &\quad+\beta_1\sin x+\beta_2\sin2x+\cdots
\end{aligned}\tag*{2)}
\]
wo die \(\alpha_0,\ \alpha_1,\ \alpha_2\ldots\beta_1,\ \beta_2\ldots\) Funktionen von \(y\) allein sind, welche sich wieder in der Form
\[
\begin{aligned}
\alpha_0&=p_{0,0}+p_{0,1}\cos y+p_{0,2}\cos2y+\cdots\\
 &\quad+q_{0,1}\sin y+q_{0,2}\sin2y+\cdots\\[4pt]
\alpha_1&=p_{1,0}+p_{1,1}\cos y+p_{1,2}\cos2y+\cdots\\
 &\quad+q_{1,1}\sin y+\VFivePair q_{1,2}\sin2y+\cdots\\
 &\text{usw.}\\[4pt]
\beta_1&=r_{1,0}+r_{1,1}\cos y+r_{1,2}\cos2y+\cdots\\
 &\quad+s_{1,1}\sin y+s_{1,2}\sin2y+\cdots\\
 &\text{usw.}
\end{aligned}\tag*{3)}
\]
darstellen lassen; die \(p_{0,0},\ p_{0,1},\ldots q_{0,1},\ q_{0,2},\ldots r_{1,0},\ r_{1,1},\ldots s_{1,1},\ s_{1,2},\ldots\) sind konstante Koeffizienten.

\par\noindent\hspace*{\parindent}Es seien nun für die Werte \(x=0,\ a,\ 2a,\ldots(\mu-1)a\) und \(y=0,\ a',\ 2a',\ldots(\nu-1)a'\) die zugehörigen Werte der Funktion \(T\) gegeben, und zwar sei \(T=A_{0,0}\) für \(x=0,\ y=0\); \(T=A_{1,0}\) für \(x=a,\ y=0\); \(T=A_{2,0}\) für \(x=2a,\ y=0\); \(\ldots T=A_{0,1}\) für \(x=0,\ y=a'\); \(\ldots T=A_{\mu-1,\nu-1}\) für \(x=(\mu-1)a,\ y=(\nu-1)a'\); es seien also im Ganzen \(\mu\nu\) Werte von \(T\) gegeben; den vorigen Artikeln entsprechend soll auch hier vorausgesetzt werden, dass \(\mu a=\nu a'=360^0\) ist, und dass sowohl \(\mu\) wie \(\nu\) eine gerade Zahl ist. Man bezeichne mit \(T_0\) den Wert, den \(T\) annimmt, wenn \(y=0\) ist, mit \(T_1\) den Wert von \(T\) für \(y=a'\), mit \(T_2\) den für \(y=2a'\), \(\ldots\) mit \(T_{\nu-1}\) den für \(y=(\nu-1)a'\), sodass also \(T_0,\ T_1\) usw. Funktionen von \(x\) allein sind, die sich auch wieder in der Form
\SourceLeaf{512}
\[
\begin{aligned}
T_0&=\alpha_{0,0}+\alpha_{1,0}\cos x+\alpha_{2,0}\cos2x+\cdots\\
 &\quad+\beta_{1,0}\sin x+\beta_{2,0}\sin2x+\cdots\\[4pt]
T_1&=\alpha_{0,1}+\alpha_{1,1}\cos x+\alpha_{2,1}\cos2x+\cdots\\
 &\quad+\beta_{1,1}\sin x+\beta_{2,1}\sin2x+\cdots\\[4pt]
 &\VFiveTenPoints\VFiveTenPoints\VFiveTenPoints\VFivePoint\VFivePoint\\[4pt]
T_{\nu-1}&=\alpha_{0,\nu-1}+\alpha_{1,\nu-1}\cos x+\alpha_{2,\nu-1}\cos2x+\cdots\\
 &\quad+\beta_{1,\nu-1}\sin x+\beta_{2,\nu-1}\sin2x+\cdots
\end{aligned}\tag*{4)}
\]
darstellen.

\par\noindent\hspace*{\parindent}Offenbar sind nun \(A_{0,0},\ A_{1,0},\ A_{2,0}\ldots A_{\mu-1,0}\) der Reihe nach die Werte, welche \(T_0\) annimmt für \(x=0,\ a,\ 2a,\ldots(\mu-1)a\); es lassen sich aus ihnen genau nach den Vorschriften der Artikel [2]---[4] die Koeffizienten \(\alpha_{0,0},\ \alpha_{1,0},\ldots\beta_{1,0},\ \beta_{2,0}\ldots\) bestimmen; z.~B. hat man:
\[
\begin{aligned}
\mu\alpha_{0,0}&=A_{0,0}+A_{1,0}+A_{2,0}+\cdots A_{\mu-1,0}\\[4pt]
\frac\mu2\alpha_{1,0}&=A_{0,0}+A_{1,0}\cos a+A_{2,0}\cos2a+\cdots+A_{\mu-1,0}\cos(\mu-1)a\\[4pt]
\frac\mu2\beta_{1,0}&=A_{0,0}+A_{1,0}\sin a+A_{2,0}\sin2a+\cdots+A_{\mu-1,0}\sin(\mu-1)a\\
 &\text{usw.}
\end{aligned}
\]

\par\noindent\hspace*{\parindent}Ebenso sind \(A_{0,1},\ A_{1,1},\ A_{2,1}\ldots A_{\mu-1,1}\) der Reihe nach die Werte von \(T_1\) für \(x=0,\ a,\ 2a,\ldots(\mu-1)a\), und aus ihnen lassen sich die Koeffizienten \(\alpha_{0,1},\ \alpha_{1,1},\ \alpha_{2,1}\ldots\beta_{1,1},\ \beta_{2,1}\ldots\) in derselben Weise bestimmen. Dasselbe Verfahren ist anzuwenden für \(T_2,\ T_3,\ldots T_{\nu-1}\).

\par\noindent\hspace*{\parindent}Nach Ausführung dieser Rechnungen hat man die Ausdrücke 4 für die Funktionen \(T_0,\ T_1,\ldots T_{\nu-1}\) vollkommen bestimmt.

\par\noindent\hspace*{\parindent}Des Weiteren sind nun aber die jetzt bekannten Koeffizienten \(\alpha_{0,0},\ \alpha_{0,1},\ \alpha_{0,2}\ldots\alpha_{0,\nu-1}\) der Reihe nach die Werte, welche \(\alpha_0\) annimmt für \(y=0,\ a',\ 2a'\ldots(\nu-1)a'\) und \(\alpha_{1,0},\ \alpha_{1,1},\ \alpha_{1,2},\ldots\alpha_{1,\nu-1}\) die Werte von \(\alpha_1\) für \(y=0,\ a',\ 2a'\ldots(\nu-1)a'\) usw.; ebenso \(\beta_{1,0},\ \beta_{1,1},\ \beta_{1,2},\ldots\beta_{1,\nu-1}\) die Werte von \(\beta_1\) für die genannten Werte von \(y\). Es lassen sich also wieder nach den vorigen Artikeln
\[
\begin{array}{@{}ll@{\quad}l@{\quad}l@{\quad}l@{}}
\text{die}&\text{Koeffizienten}&p_{0,0},\ p_{0,1},\ p_{0,2},\ldots q_{0,1},\ q_{0,2}\ldots&\text{aus}&\alpha_{0,0},\ \alpha_{0,1},\ \alpha_{0,2}\ldots\\[4pt]
\text{»}&\text{»}&p_{1,0},\ p_{1,1},\ p_{1,2},\ldots q_{1,1},\ q_{1,2},\ldots&\text{aus}&\alpha_{1,0},\ \alpha_{1,1},\ \alpha_{1,2}\ldots\\[4pt]
\multicolumn{5}{@{}c@{}}{\VFiveTenPoints\VFiveTenPoints\VFiveTenPoints\VFiveTenPoints\VFiveTenPoints\VFivePoint\VFivePoint\VFivePoint\VFivePoint\VFivePoint}\\[4pt]
\text{»}&\text{»}&r_{1\,0},\ r_{1,1},\ r_{1,2},\ldots s_{1,1},\ s_{1,2},\ldots&\text{aus}&\beta_{1,0},\ \beta_{1,1},\ \beta_{1,2}\ldots\\
\multicolumn{5}{c}{\text{usw.}}
\end{array}
\]
bestimmen.

\par\noindent\hspace*{\parindent}Hiermit sind auch die Entwicklungen 3 für die \(\alpha_0,\ \alpha_1,\ \alpha_2,\ldots\beta_1,\ \beta_2,\ldots\) vollkommen bekannt, und indem man diese Werte in die Reihe 2 für \(T\) einsetzt, erhält man die vollständige Entwicklung der Funktion \(T\) nach beiden Veränderlichen, wobei man die auftretenden Produkte trigonometrischer Funktionen in einfache Sinus und Kosinus der Summen und Differenzen umwandelt, um \(T\) in der Form 1 zu erhalten.

\par\noindent\hspace*{\parindent}Es mögen noch die Formeln zur Berechnung von \(\gamma_{0,0},\allowbreak\ \gamma_{1,0},\allowbreak\ \gamma_{2,0},\allowbreak\ldots\delta_{1,0},\allowbreak\ \delta_{2,0},\allowbreak\ldots\varepsilon_{1,1},\allowbreak\ \varepsilon_{2,1},\allowbreak\ldots\zeta_{1,1},\allowbreak\ \zeta_{2,1},\allowbreak\ldots\) aus \(p_{0,0},\allowbreak\ p_{0,1},\allowbreak\ldots q_{0,1},\allowbreak\ q_{0,2},\allowbreak\ldots r_{1,0},\allowbreak\ r_{1,1},\allowbreak\ldots s_{1,1},\allowbreak\ s_{1,2},\allowbreak\ldots\) angeführt werden, obwohl man die Rechnung ebenso bequem rein mechanisch ausführt:
\[
\begin{aligned}
\gamma_{0,0}&=p_{0,0},&\gamma_{0,1}&=p_{0,1},&\gamma_{0,2}&=p_{0,2}\quad\text{usw.}\\
&&\delta_{0,1}&=q_{0,1},&\delta_{0,2}&=q_{0,2}\quad\text{usw.}
\end{aligned}
\]
\SourceLeaf{513}
\[
\begin{aligned}
\gamma_{1,0}&=p_{1,0},&\gamma_{1,1}&=\tfrac12(p_{1,1}-s_{1,1}),&\gamma_{1,2}&=\tfrac12(p_{1,2}-s_{1,2})\quad\text{usw.}\\
\delta_{1,0}&=r_{1,0},&\delta_{1,1}&=\tfrac12(r_{1,1}+q_{1,1}),&\delta_{1,2}&=\tfrac12(r_{1,2}+q_{1,2})\quad\text{usw.}\\[8pt]
&&\varepsilon_{1,1}&=\tfrac12(p_{1,1}+s_{1,1}),&\varepsilon_{1,2}&=\tfrac12(p_{1,2}+s_{1,2})\quad\text{usw.}\\
&&\zeta_{1,1}&=\tfrac12(r_{1,1}-q_{1,1}),&\zeta_{1,2}&=\tfrac12(r_{1,2}-q_{1,2})\quad\text{usw.}\\[8pt]
\gamma_{2,0}&=p_{2,0},&\gamma_{2,1}&=\tfrac12(p_{2,1}-s_{2,1}),&\gamma_{2,2}&=\tfrac12(p_{2,2}-s_{2,2})\quad\text{usw.}\\
\delta_{2,0}&=r_{2,0},&\delta_{2,1}&=\tfrac12(r_{2,1}+q_{2\,1}),&\delta_{2,2}&=\tfrac12(r_{2,2}+q_{2,2})\quad\text{usw.}\\[8pt]
&&\varepsilon_{2,1}&=\tfrac12(p_{2,1}+s_{2,1}),&\varepsilon_{2,2}&=\tfrac12(p_{2,2}+s_{2,2})\quad\text{usw.}\\
&&\zeta_{2,1}&=\tfrac12(r_{2,1}-q_{2,1}),&\zeta_{2,2}&=\tfrac12(r_{2,2}-q_{2,2})\quad\text{usw.}
\end{aligned}
\]
\begin{center}u.~s.~w.\end{center}
\par\noindent\hspace*{\parindent}Man vergleiche zu diesem Artikel die Artikel 25---27 der Theoria interpolationis (Band III Seite 303).]
\clearpage
\endgroup
\end{landscape}

\clearpage
\begin{landscape}
\begingroup
\fontsize{10}{13}\selectfont
\fancyhead[L]{\small NACHLASS. STÖRUNGEN DER PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\GaussNewcommand{\VSixPoint}{\mathord{.}\mkern5mu}
\GaussNewcommand{\VSixTenPoints}{\VSixPoint\VSixPoint\VSixPoint\VSixPoint\VSixPoint\VSixPoint\VSixPoint\VSixPoint\VSixPoint\VSixPoint}
\pdfbookmark[2]{Allgemeine Störungen, Erste Rechnung, [6]}{de-pallas-V-fragment6}
\begin{center}[6.]\end{center}
\par\noindent\hspace*{\parindent}[Es sind nun zunächst die drei Größen \(T,V,W\) zu berechnen; sie sind, wie schon erwähnt, periodische Funktionen der beiden Argumente \(M\) und \(M'\) und können nach den Ausführungen der vorstehenden Artikel entwickelt werden. Man sieht aber, dass man diese Entwicklung in verschiedener Weise vornehmen kann; sind nämlich \(T,V,W\) periodische Funktionen von \(M\) und \(M'\), so sind sie es auch von \(M-M'\). Es ist nun aber sofort zu übersehen, dass \(T,V,W\) sich aus Größen zusammensetzen, welche aus drei verschiedenen Quellen entspringen, nämlich erstens aus den Koordinaten der Pallas, welche periodische Funktionen von \(M\), zweitens aus den Koordinaten des Jupiter, welche periodische Funktionen von \(M'\) sind; die ersteren schreiten ausschließlich nach Potenzen der Exzentrizität der Pallas, die letzteren ausschließlich nach solchen der Exzentrizität des Jupiter und des Quadrats der gegenseitigen Neigung fort. Drittens aber ist ersichtlich, dass durch die Größe \(\dfrac{1}{\rho^3}\) in den Gleichungen 3 des Art.\,[1] außerdem die Vielfachen von \(M-M'\) direkt eingeführt werden, wodurch außer den vorgenannten noch eine Entwicklung nach den Potenzen des Verhältnisses der großen Halbachsen beider Planetenbahnen \(\dfrac{a}{a'}\) bedingt wird.
\par\noindent\hspace*{\parindent}Die letztgenannte Größe \(\dfrac{a}{a'}\) nähert sich nun am meisten der Einheit, während die zu zweit genannten, Exzentrizität der Jupiterbahn und Quadrat der gegenseitigen Neigung, sehr klein sind. Die Abnahme der Koeffizienten wird also am wenigsten stark sein nach den Vielfachen von \(M-M'\), sie wird stärker vor sich gehen nach den Vielfachen von \(M\) und am stärksten nach den Vielfachen von \(M'\).
\par\noindent\hspace*{\parindent}Es ist daher klar, dass man gut tut, die Größen \(T,V,W\) als Funktionen der beiden Argumente \(M-M'\) und \(M\) zu entwickeln, um leicht die größten Glieder der Entwicklung zu erhalten, und ebenso wird es vorteilhaft sein, wenn man für das Argument \(M-M'\) den Kreisumfang in eine größere Anzahl Teile teilt und z.\,B.\ \(\mu=48\) nimmt, während für das Argument \(M\) eine Teilung in 12 Teile ausreichen dürfte. Es entspricht das im Großen und Ganzen der Berücksichtigung der 24.\ Potenzen des Verhältnisses \(\dfrac{a}{a'}\) und der 5.\ Potenzen der Exzentrizitäten und des Quadrats der gegenseitigen Neigung.
\par\noindent\hspace*{\parindent}Unsere nächste Aufgabe ist also, die Funktionen \(T,V,W\) nach den Formeln des Artikels [1] zu berechnen, und zwar für die 48 Werte \(M-M'=0,\;7^0 30',\;15^0,\;22^0 30',\;30^0\ldots\) und für die 12 Werte \(M=0,\;30^0,\;60^0\ldots\), im Ganzen also für \(12\times48=576\) Werte.
\par\noindent\edef\VSixSavedIndent{\the\parindent}\begin{minipage}{\linewidth}\setlength{\parindent}{\VSixSavedIndent}
\par\noindent\hspace*{\parindent}Nimmt man die Elemente der Jupiterbahn nach \textsc{Laplace} für 1805 wie folgt an:
\SourceLeaf{514}
\begin{center}

\end{center}
\end{minipage}\par
\noindent und nimmt man für Pallas das folgende Elementensystem, ebenfalls für 1805, an:
\begin{center}
%
\end{center}
\noindent welches bis auf den Wert von \(\tilde\omega\) das als X.\ bezeichnete Elementensystem (Band VI Seite 297) ist, so findet man zunächst
\[
\begin{aligned}
N&=255^0 53'44''\\
\Delta&=182\quad14\quad34\;,
\end{aligned}
\]
\noindent also:
\begin{center}
Aufsteigender Knoten der Jupiterbahn auf der Pallasbahn

%
\end{center}
\par\noindent\edef\VSixSavedIndent{\the\parindent}\begin{minipage}{\linewidth}\setlength{\parindent}{\VSixSavedIndent}
\noindent und:
\begin{center}
Neigung beider Bahnen \(\VSixPoint\VSixPoint\VSixPoint\VSixPoint\VSixPoint\VSixPoint\VSixPoint\VSixPoint\quad34\quad17\quad14\; .\)
\end{center}
\end{minipage}\par
\par\noindent\hspace*{\parindent}Auf die Einzelheiten der Rechnung einzugehen, wäre überflüssig; es sollen in den folgenden Tabellen nur die Werte der \(T,V,W\) gegeben werden, welche sich aus den angeführten Zahlen ergeben; es ist nur noch zu bemerken, dass die Jupitermasse \(\mu=\dfrac{1}{1067{,}09}\), also \(\log\mu=6{,}9717990-10\) angenommen wurde, womit \(\log\alpha=2{,}74198\) wird.
\clearpage
\endgroup
\end{landscape}
\clearpage
\begin{landscape}
\begingroup
\fontsize{8.5}{10.5}\selectfont
\fancyhead[L]{\small NACHLASS. STÖRUNGEN DER PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\SourceLeaf{515}
\begin{center}\(T\)\end{center}
\setlength{\tabcolsep}{2.5pt}
\GaussNewcommand{\arraystretch}{1.08}

\clearpage
\endgroup
\end{landscape}
\clearpage
\begin{landscape}
\begingroup
\fontsize{8.5}{10.5}\selectfont
\fancyhead[L]{\small NACHLASS. STÖRUNGEN DER PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\SourceLeaf{516}
\begin{center}\(V\)\end{center}
\setlength{\tabcolsep}{2.5pt}
\GaussNewcommand{\arraystretch}{1.08}
%
\clearpage
\endgroup
\end{landscape}
\clearpage
\begin{landscape}
\begingroup
\fontsize{8.5}{10.5}\selectfont
\fancyhead[L]{\small NACHLASS. STÖRUNGEN DER PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\SourceLeaf{517}
\begin{center}\(W\)\end{center}
\setlength{\tabcolsep}{2.5pt}
\GaussNewcommand{\arraystretch}{1.08}
%
\clearpage
\endgroup
\end{landscape}
\clearpage
\begin{landscape}
\begingroup
\fontsize{10}{13}\selectfont
\fancyhead[L]{\small NACHLASS. STÖRUNGEN DER PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\SourceLeaf{518}
Es folgt nun die Entwicklung dieser drei Größen nach Vielfachen von \(M'-M\), wobei unter
Anwendung der Auseinandersetzungen der vorigen Artikel für \(x\) das Argument \(M'-M\) und für \(y\)
das Argument \(M\) zu nehmen ist; für jeden der 12 Werte \(M=0\), \(30^0\), \(60^0\) \dots\ ist dann
aus den in den Vertikalspalten der vorstehenden Tafeln angegebenen Werten die Interpolation
auszuführen, d.\,h. die in Artikel [5] Gleichung 4 mit \(\alpha_{0,0}, \alpha_{1,0}, \alpha_{0,1},
\dots \beta_{1,0}, \beta_{1,1}, \dots\) bezeichneten Koeffizienten zu bestimmen. Das Resultat
ist auf der folgenden Tafel zusammengestellt, wobei die in der obersten Horizontalreihe
stehenden Werte die von \(\alpha_{0,0}, \alpha_{0,1}, \alpha_{0,2}, \dots \alpha_{0,\nu-1}\),
die in der zweiten stehenden die von \(\alpha_{1,0}, \alpha_{1,1}, \alpha_{1,2}, \dots
\alpha_{1,\nu-1}\), also die Koeffizienten von \(\cos(M'-M)\), die in der dritten die
Koeffizienten von \(\cos 2(M'-M)\) u.\,s.\,w. sind; die in der mit \(\sin(M'-M)\) multiplizierten
Horizontalreihe sind die Werte der \(\beta_{1,0}, \beta_{1,1}, \beta_{1,2}, \dots
\beta_{1,\nu-1}\) u.\,s.\,w. Die erste Vertikalspalte gibt die Reihe für resp. \(T_0, V_0, W_0\),
die zweite die für \(T_1, V_1, W_1\) u.\,s.\,w.

\fontsize{8.5}{10.5}\selectfont
\setlength{\tabcolsep}{2.5pt}
\GaussNewcommand{\arraystretch}{1.08}
\begin{center}\(T\)\end{center}

\fontsize{10}{13}\selectfont
Es würde sich nicht empfehlen, jetzt auch die Entwicklung von \(T, V, W\) nach Vielfachen von \(M\)
hier gleich anzuschließen: denn in den Gleichungen 4 des Artikels [1] zur Berechnung der
Differentialquotienten der Elemente sind diese drei Größen noch mit Faktoren multipliziert,
welche periodische Funktionen von \(M\) allein sind; man wird also die Entwicklung nach diesem
letzteren Argument nicht erst für \(T, V, W\) vornehmen, sondern gleich für diese
Differentialquotienten selbst; das Argument \(M'-M\) resp. \(M'\) kommt in den genannten Faktoren
nicht mehr vor, weshalb die Entwicklung nach diesem ein für alle Mal abgetan ist.]
\clearpage
\endgroup
\end{landscape}

\clearpage
\begin{landscape}
\begingroup
\fontsize{10}{13}\selectfont
\fancyhead[L]{\small NACHLASS. STÖRUNGEN DER PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\GaussNewcommand{\VSevenPoint}{\mathord{.}\mkern5mu}
\GaussNewcommand{\VSevenFivePoints}{\VSevenPoint\VSevenPoint\VSevenPoint\VSevenPoint\VSevenPoint}
\pdfbookmark[2]{Allgemeine Störungen, Erste Rechnung, [7]}{de-pallas-V-fragment7}
\begin{center}[7.]\end{center}
\par\noindent\hspace*{\parindent}[Nun sollen die Störungen der Neigung und der Länge der Knotenlinie (der am wenigsten mühsame Teil der Rechnung) bestimmt werden. Nach Artikel [1] gilt
\SourceLeaf{520}
\[
\begin{aligned}
\frac{\mathrm{d}i}{n\,\mathrm{d}t}&=W\cos(v-\tilde\omega)\mathord{.}\cos(\tilde\omega-\Omega)-W\sin(v-\tilde\omega)\mathord{.}\sin(\tilde\omega-\Omega)\\
\frac{\sin i\,\mathrm{d}\Omega}{n\,\mathrm{d}t}&=W\sin(v-\tilde\omega)\mathord{.}\cos(\tilde\omega-\Omega)+W\cos(v-\tilde\omega)\mathord{.}\sin(\tilde\omega-\Omega).
\end{aligned}
\]
\par\noindent\hspace*{\parindent}Da \(\tilde\omega-\Omega\) als konstant angenommen wird, sind die Größen \(W\cos(v-\tilde\omega)\) und \(W\sin(v-\tilde\omega)\) nach Vielfachen von \(M\) und \(M'\) zu entwickeln. Dazu berechnet man aus den Zahlenwerten von \(W\) auf der vorigen Seite die entsprechenden Werte dieser beiden Größen und erhält so zwei genau gleich aufgebaute Tafeln. Aus den Zahlenwerten jeder waagerechten Zeile dieser Tafeln bildet man nach den Vorschriften des Artikels [5] jeweils eine Reihe nach Vielfachen von \(M\). Das sind die Reihen 3 des Artikels [5].
\par\noindent\hspace*{\parindent}Die Rechnung sei am Beispiel der Koeffizienten von \(\cos(M'-M)\) in \(W\cos(v-\tilde\omega)\) erläutert. Nach der vorigen Seite hat dieser Koeffizient in \(W\) für \(M\) bzw.\ \(=0,\;30^0,\;60^0\) usw. folgende Werte:
\begin{center}
\begingroup\fontsize{8.5}{11}\selectfont\setlength{\tabcolsep}{3pt}

\endgroup
\end{center}
\noindent also die entsprechenden Koeffizienten von \(W\cos(v-\tilde\omega)\):
\begin{center}
\begingroup\fontsize{9}{12}\selectfont\setlength{\tabcolsep}{4pt}
%
\endgroup
\end{center}
\par\noindent\hspace*{\parindent}Damit ergibt sich die Interpolationsrechnung wie folgt, wenn wir diese Koeffizienten vorübergehend mit \(A_0,\;A_1,\;A_2\ldots A_{11}\) bezeichnen und im Übrigen die Bezeichnungen der Artikel [2]—[3] verwenden
\[
%
\]
\par\noindent\hspace*{\parindent}Der Koeffizient von \(\cos(M'-M)\) in der Entwicklung von \(W\cos(v-\tilde\omega)\), der der Größe \(\alpha_1\) in Artikel [5] entspricht, ergibt sich also wie folgt:
\SourceLeaf{521}
\[
\begin{aligned}
&-6''{,}699\\
&+10{,}680\cos M&&-4''{,}733\sin M\\
&-5{,}337\cos2M&&+3{,}656\sin2M\\
&+1{,}517\cos3M&&-0{,}279\sin3M\\
&-1{,}584\cos4M&&-1{,}481\sin4M\\
&-0{,}865\cos5M&&+0{,}261\sin5M\\
&+0{,}196\cos6M.
\end{aligned}
\]
\par\noindent Auf dieselbe Weise ergibt sich der Koeffizient von \(\sin(M'-M)\):
\[
\begin{aligned}
&+13''{,}541\\
&-16{,}187\cos M&&-1''{,}886\sin M\\
&+11{,}080\cos2M&&+3{,}829\sin2M\\
&+1{,}065\cos3M&&-7{,}255\sin3M\\
&-1{,}831\cos4M&&+1{,}502\sin4M\\
&+0{,}481\cos5M&&+1{,}153\sin5M\\
&+0{,}227\cos6M.
\end{aligned}
\]
\clearpage
\fontsize{9.5}{12}\selectfont
\setlength{\jot}{2pt}
\par\noindent\hspace*{\parindent}Es würde zu weit führen, hier die Werte aller Koeffizienten aufzuführen. Daher wird nur das Ergebnis angegeben, das sich beim Ausmultiplizieren der Reihen ergibt:
\[
W\cos(v-\tilde\omega)=\left\{
\right.
\]
\clearpage
\endgroup
\end{landscape}
\par\noindent\hspace*{\parindent}Die weitere Rechnung wurde folgendermaßen ausgeführt: Wählt man aus den vorstehenden Ausdrücken für \(W\cos(v-\tilde\omega)\) und \(W\sin(v-\tilde\omega)\) ein beliebiges Argument aus, wobei man sowohl das entsprechende Kosinus- als auch das Sinusglied berücksichtigt und dieses Argument der Kürze halber vorübergehend mit \(z\) bezeichnet, sodass also \(z\) jedenfalls die Form \(m'M'+mM\) (\(m'\) und \(m\) ganze positive oder negative Zahlen, die Null eingeschlossen) hat, so ist
\[
%
\]
\noindent wobei mit \(b,\;b',\;c,\;c'\) die numerischen Koeffizienten bezeichnet sind; offenbar ergibt sich daraus das
\[
\text{Glied in }\frac{\mathrm{d}i}{n\,\mathrm{d}t}=p\cos(z-P)
\]
\noindent und das entsprechende
\[
\text{Glied in }\frac{\sin i\,\mathrm{d}\Omega}{n\,\mathrm{d}t}=p'\cos(z-P'),
\]
\noindent wobei
\[
\begin{aligned}
p\cos P&=b\cos(\tilde\omega-\Omega)-c\sin(\tilde\omega-\Omega)\\
p\sin P&=b'\cos(\tilde\omega-\Omega)-c'\sin(\tilde\omega-\Omega)\\
p'\cos P'&=c\cos(\tilde\omega-\Omega)+b\sin(\tilde\omega-\Omega)\\
p'\sin P'&=c'\cos(\tilde\omega-\Omega)+b'\sin(\tilde\omega-\Omega)
\end{aligned}
\]
\SourceLeaf{523}
\noindent gesetzt ist; hieraus ergibt sich also
\[
\begin{array}{rcl}
\text{das Glied in }i&=&\dfrac{p}{m'\dfrac{n'}{n}+m}\sin(z-P)\\[8pt]
\text{»\quad »\quad »\quad }\Omega&=&\dfrac{p'}{\left(m'\dfrac{n'}{n}+m\right)\sin i}\sin(z-P').
\end{array}
\]
\noindent Zur leichteren Berechnung von \(p,\;p',\;P,\;P'\) kann man die Hilfsgrößen
\[
\begin{aligned}
q\cos Q&=b&\qquad q'\cos Q'&=b'\\
q\sin Q&=c& q'\sin Q'&=c'
\end{aligned}
\]
\noindent einführen, woraus
\[
\begin{aligned}
p\cos P&=q\cos(Q+\tilde\omega-\Omega)&\quad p'\cos P'&=q\sin(Q+\tilde\omega-\Omega)\\
p\sin P&=q'\cos(Q'+\tilde\omega-\Omega)&p'\sin P'&=q'\sin(Q'+\tilde\omega-\Omega)
\end{aligned}
\]
\noindent folgt.
\par\noindent\hspace*{\parindent}Das konstante Glied in \(W\cos(v-\tilde\omega)\) und \(W\sin(v-\tilde\omega)\) ergibt die säkularen Störungen; hier verschwinden die Größen \(z,\;b',\;c',\;q',\;P,\;P'\) und es ergibt sich
\[
\begin{aligned}
p&=q\cos(Q+\tilde\omega-\Omega)\\
p'&=q\sin(Q+\tilde\omega-\Omega),
\end{aligned}
\]
\noindent sowie die jährliche Zunahme
\[
\begin{aligned}
\text{der Neigung}&=pn\mathord{.}\,365{,}25\\
\text{der Länge des Knotens}&=\frac{p'}{\sin i}n\mathord{.}\,365{,}25.
\end{aligned}
\]
\par\noindent\hspace*{\parindent}Als Beispiel sei die Berechnung des vom Argument \(5M'-2M\) abhängenden Gliedes angegeben, das die große Gleichung in den Pallasstörungen darstellt; hierbei ist \(\log\sin i=9{,}75453\) und \(\log\dfrac{n'}{n}=9{,}589\,684\):
\begingroup
\GaussNewcommand{\VSevenLogPoint}{\mathord{.}\mkern3mu}
\GaussNewcommand{\VSevenLogFive}{\VSevenLogPoint\VSevenLogPoint\VSevenLogPoint\VSevenLogPoint\VSevenLogPoint}
\begin{center}
\fontsize{9}{12}\selectfont
\setlength{\tabcolsep}{2pt}

\end{center}
\endgroup
\noindent woraus das entsprechende Störungsglied folgt:
\SourceLeaf{524}
\[
\begin{aligned}
\text{in }i&=-105''{,}16\sin(5M'-2M-44^0\,15'\,31'')\\
\text{in }\Omega&=-73{,}14\sin(5M'-2M-214\;21\;9).
\end{aligned}
\]
\par\noindent\hspace*{\parindent}Auf diese Weise ergeben sich schließlich die Störungen der Neigung und der Länge des Knotens, wie folgt:
\begingroup
\GaussNewcommand{\arraystretch}{1.15}
%
\end{center}
\endgroup

\clearpage
\begin{landscape}
\begingroup
\fontsize{10}{13}\selectfont
\fancyhead[L]{\small NACHLASS. STÖRUNGEN DER PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\pdfbookmark[2]{Allgemeine Störungen, Erste Rechnung, [8]}{de-pallas-V-fragment8}
\begin{center}[8.]\end{center}
\par\noindent\hspace*{\parindent}[Zur Bestimmung der Störungen des Perihels wurde die Größe \(\frac{\mathrm{d}\tilde\omega}{n\,\mathrm{d}t}-(1-\cos i)\frac{\mathrm{d}\Omega}{n\,\mathrm{d}t}\) nach Gleichung 5, Artikel [1], berechnet. Nach der Integration dieser Größe lassen sich die Störungen des Perihels unmittelbar bestimmen, sobald die Störungen der Knotenlänge bekannt sind.
\par\noindent\hspace*{\parindent}Mithilfe der in der Tafel auf den Seiten 512--513 angegebenen Werte von \(T\) und \(V\) ergaben sich die Ausdrücke \(\frac{p}{e}\cos(v-\tilde\omega)\mathord{.}\,T\) und \(\frac{1}{e}\{2+e\cos(v-\tilde\omega)\}\sin(v-\tilde\omega)\mathord{.}\,V\). Ihre Summe wird dann nach der in den vorangehenden Artikeln verwendeten Methode nach Vielfachen von \(M\) entwickelt. Das Ergebnis des Ausmultiplizierens wird aus Platzgründen weggelassen.
\par\noindent\hspace*{\parindent}Dieser Ausdruck wurde wie folgt integriert. Sei \(b\cos z+b'\sin z\) eines seiner Glieder, wobei \(z\) wie im vorigen Artikel die Form \(m'M'+mM\) hat. Dann lässt sich dieses Glied zusammenfassen zu
\[
q\sin(z+Q),
\]
\noindent wobei
\[
\begin{aligned}
q\sin Q&=b\\
q\cos Q&=b'.
\end{aligned}
\]
\par\noindent\hspace*{\parindent}Das entsprechende Störungsglied wird dann
\[
-\frac{q}{m'\frac{n'}{n}+m}\cos(z+Q).
\]
\par\noindent\hspace*{\parindent}Für das konstante Glied (\(m'=m=0\)) verschwinden \(z\) und \(b'\), \(Q\) wird gleich \(90^0\), und die jährliche Änderung von \(\tilde\omega-(1-\cos i)\Omega\) beträgt demnach
\[
bn\mathord{.}\,365{,}25.
\]
\par\noindent\hspace*{\parindent}Als Beispiel dient wieder die Berechnung der großen Gleichung, die vom Argument \(5M'-2M\) abhängt.
\begingroup
\GaussNewcommand{\VEightPoint}{\mathord{.}\mkern5mu}
\GaussNewcommand{\VEightFive}{\VEightPoint\VEightPoint\VEightPoint\VEightPoint\VEightPoint}
\GaussNewcommand{\VEightComma}{\mathord{,}\mkern5mu}
\begin{center}

\end{center}
\endgroup
\par\noindent\hspace*{\parindent}Für die Störungen des Ausdrucks \(\tilde\omega-(1-\cos i)\Omega\) ergeben sich demnach die folgenden Werte.
\begingroup
\GaussNewcommand{\arraystretch}{1.15}
%
\end{center}
\endgroup
\clearpage
\endgroup
\end{landscape}

\clearpage
\begin{landscape}
\begingroup
\fontsize{10}{13}\selectfont
\fancyhead[L]{\small NACHLASS. STÖRUNGEN DER PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\pdfbookmark[2]{Allgemeine Störungen, Erste Rechnung, [9]}{de-pallas-V-fragment9}
\begin{center}[9.]\end{center}
\par\noindent\hspace*{\parindent}[Nun folgt die Berechnung der Störungen des Halbparameters \(p\). Dazu ist nur die Integration \(\int Vn\,\mathrm{d}t\) auszuführen. Auf dieselbe Weise wie bisher erhält man durch Interpolation \(V\) als Entwicklung nach Vielfachen von \(M\) und \(M'\). Diese Entwicklung ist in Bogensekunden ausgedrückt.
\par\noindent\hspace*{\parindent}Um die Störungen des Logarithmus des Halbparameters zu erhalten, muss der gefundene Ausdruck noch durch \(206265\) geteilt werden. Für den \textsc{Brigg}ischen Logarithmus des Halbparameters erhält man so in Einheiten der 7. Dezimalstelle
\[
\frac{\mathrm{d}\log p}{n\,\mathrm{d}t}=-\frac{10000000}{206265}\,2\lambda\mathord{.}\,V,
\]
\noindent wobei \(\lambda\) der Modul des \textsc{Brigg}ischen Logarithmensystems ist.
\par\noindent\hspace*{\parindent}Die Integration wird wie oben ausgeführt. Wieder dient das Argument \(5M'-2M\) als Beispiel.
\begingroup
\GaussNewcommand{\VNinePoint}{\mathord{.}\mkern5mu}
\GaussNewcommand{\VNineFive}{\VNinePoint\VNinePoint\VNinePoint\VNinePoint\VNinePoint}
\begin{center}

\end{center}
\endgroup
\par\noindent\hspace*{\parindent}Damit ergeben sich die folgenden Störungen des Logarithmus des Halbparameters in Einheiten der 7. Dezimalstelle.
\begingroup
\GaussNewcommand{\arraystretch}{1.15}
%
\end{center}
\endgroup
\par\noindent\hspace*{\parindent}Aus dem Wert des Halbparameters lässt sich auch die Exzentrizität bestimmen, sobald die große Halbachse bekannt ist, denn es gilt \(p=a\cos\varphi^2\). Die Säkularänderung von \(\varphi\) kann schon hier angegeben werden. Sie beträgt jährlich \(-11''{,}13\) und täglich \(-0''{,}03047\).]
\clearpage
\endgroup
\end{landscape}

\clearpage
\begin{landscape}
\begingroup
\fontsize{10}{13}\selectfont
\fancyhead[L]{\small NACHLASS. STÖRUNGEN DER PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\pdfbookmark[2]{Allgemeine Störungen, Erste Rechnung, [10]}{de-pallas-V-fragment10}
\begin{center}[10.]\end{center}
\par\noindent\hspace*{\parindent}[Zur Entwicklung der Störungen der großen Halbachse berechnet man die Ausdrücke \(3ae\sin(v-\tilde\omega)\mathord{.}\,T\) und \(\frac{3aa\cos\varphi^2}{rr}\,V\) aus den Tafeln auf den Seiten 512—513 und entwickelt ihre Summe nach Vielfachen von \(M\). Nach dem Ausmultiplizieren erhält man den Ausdruck für \(\frac{\mathrm{d}\log\operatorname{hyp}n}{n\,\mathrm{d}t}\).
\par\noindent\SourceLeaf{529}\hspace*{\parindent}Dann gilt in Einheiten der 7. Dezimalstelle
\[
\frac{\mathrm{d}\log a}{n\,\mathrm{d}t}=-\tfrac{2}{3}\lambda\frac{10000000}{206265}\frac{\mathrm{d}\log\operatorname{hyp}n}{n\,\mathrm{d}t}.
\]
\par\noindent\hspace*{\parindent}Die Integration erfolgt wie oben. Dazu ein Beispiel.
\begingroup
\GaussNewcommand{\VTenPoint}{\mathord{.}\mkern5mu}
\GaussNewcommand{\VTenFive}{\VTenPoint\VTenPoint\VTenPoint\VTenPoint\VTenPoint}
\begin{center}

\end{center}
\endgroup
\par\noindent\hspace*{\parindent}Damit ergeben sich die folgenden Störungen der großen Halbachse. Das säkulare Glied verschwindet ebenso wie alle anderen Glieder, die vom Argument \(M\) unabhängig sind.
\begingroup
\GaussNewcommand{\arraystretch}{1.15}
%
\endgroup

\clearpage
\endgroup
\end{landscape}

\clearpage
\begin{landscape}
\begingroup
\fontsize{10}{13}\selectfont
\fancyhead[L]{\small NACHLASS. STÖRUNGEN DER PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\pdfbookmark[2]{Allgemeine Störungen, Erste Rechnung, [11]}{de-pallas-V-fragment11}
\begin{center}[11.]\end{center}
\begingroup
\GaussNewcommand{\VElevenLongitude}{\mathord{\tikz[x=1ex,y=1ex,baseline=0.08ex,line width=.075ex,line cap=round,line join=round]{\draw (.30,1.05) .. controls (.24,.92) and (.02,.76) .. (.04,.62) .. controls (.07,.43) and (.52,.43) .. (.56,.62) .. controls (.58,.76) and (.37,.94) .. (.30,1.05);\draw (.30,.10)--(.30,.67);\draw (.04,.30)--(.56,.30);}}}
\par\noindent\hspace*{\parindent}[Da die mittlere Länge durch die Relation
\[
\VElevenLongitude=\int n\,\mathrm{d}t+\varepsilon
\]
definiert ist, zerfallen die Störungen der Epoche in zwei Teile. Der erste ergibt sich aus \(\int n\,\mathrm{d}t\), der zweite aus \(\varepsilon\) selbst. Den ersten erhält man aus dem vorigen Artikel, indem man die Störungen des Logarithmus der mittleren Bewegung
\[
\frac{\delta n}{n}=\delta\log\operatorname{hyp}n
\]
nochmals integriert. Für unser Beispiel entnehmen wir dem vorigen Artikel den zum Argument \(5M'-2M\) gehörenden Koeffizienten von \(-\delta\log\operatorname{hyp}n\), der dort mit \(*\) bezeichnet ist. Damit ergibt sich:
\endgroup
\begingroup
\GaussNewcommand{\VElevenPoint}{\mathord{.}\mkern5mu}
\GaussNewcommand{\VElevenFive}{\VElevenPoint\VElevenPoint\VElevenPoint\VElevenPoint\VElevenPoint}
\begin{center}

\end{center}
\endgroup
\par\noindent\hspace*{\parindent}Hieraus ergeben sich die folgenden Störungen des ersten Teils der Epoche. Die Koeffizienten der Argumente \(5M'-2M\), \(8M'-3M\), \(10M'-4M\) wurden später mit verbessertem Divisor neu berechnet:
\begingroup
\GaussNewcommand{\arraystretch}{1.15}
%
\endgroup
\clearpage
\endgroup
\end{landscape}

\clearpage
\begin{landscape}
\begingroup
\fontsize{10}{13}\selectfont
\fancyhead[L]{\small NACHLASS. STÖRUNGEN DER PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\pdfbookmark[2]{Allgemeine Störungen, Erste Rechnung, [12]}{de-pallas-V-fragment12}
\begin{center}[12.]\end{center}
\par\noindent\hspace*{\parindent}[Zur Berechnung der Störungen des zweiten Teils \(\varepsilon\) der Epoche muss man den Ausdruck \(2r\cos\varphi\mathord{.}\,T\) integrieren. Hat man diesen Ausdruck durch Interpolation bestimmt, so ergibt seine Integration den Wert von
\[
\begin{aligned}
&\varepsilon-(1-\cos i)\AscendingNode-(1-\cos\varphi)\{\tilde\omega-(1-\cos i)\AscendingNode\}\\
&\qquad=\varepsilon-(1-\cos\varphi)\tilde\omega-\cos\varphi(1-\cos i)\AscendingNode.
\end{aligned}
\]
\par\noindent Die Integration für unser Beispiel:
\begingroup
\GaussNewcommand{\VTwelvePoint}{\mathord{.}\mkern5mu}
\GaussNewcommand{\VTwelveFive}{\VTwelvePoint\VTwelvePoint\VTwelvePoint\VTwelvePoint\VTwelvePoint}
\begin{center}

\end{center}
\endgroup
\par\noindent\hspace*{\parindent}Die gesamten Störungen ergeben sich wie folgt:
\[
\delta\varepsilon-(1-\cos i)\delta\AscendingNode-(1-\cos\varphi)\{\delta\tilde\omega-(1-\cos i)\delta\AscendingNode\}=
\]
\begingroup
\GaussNewcommand{\arraystretch}{1.15}
%
\end{center}
\endgroup
aus welchem Ausdruck man \(\delta\varepsilon\) erhält, wenn man \((1-\cos\varphi)\delta\tilde\omega\) und \(\cos\varphi(1-\cos i)\delta\AscendingNode\) hinzufügt. Den säkularen Teil von \(\delta\varepsilon\) kann man beiseitelassen, wenn man \(n\) entsprechend ändert.]
\clearpage
\endgroup
\end{landscape}

\clearpage
\begin{landscape}
\begingroup
\fontsize{10}{13}\selectfont
\fancyhead[L]{\small NACHLASS. STÖRUNGEN DER PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\pdfbookmark[2]{Allgemeine Störungen, Erste Rechnung, [13]}{de-pallas-V-fragment13}
\begin{center}[13.]\end{center}
\par\noindent\hspace*{\parindent}[Es gilt nun, die mittleren Elemente zu bestimmen, die zusammen mit den zuvor berechneten Störungen die Bewegung der Pallas darstellen. Man erhält sie, indem man aus \SourceLeaf{533}den auf den Seiten 483---488 mithilfe der speziellen Störungen gewonnenen Ergebnissen die Elemente der Pallas für die sieben beobachteten Oppositionen herleitet. Auf diese Elemente wendet man dann die nach den vorstehenden Artikeln berechneten Störungen mit umgekehrten Vorzeichen an.
\par\noindent\hspace*{\parindent}Aus den auf Seite 486 angegebenen Störungswerten ergeben sich unter Verwendung der dort gültigen Normalelemente die folgenden oskulierenden Elemente für die sieben Oppositionen:
\begingroup
\small\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.18}
\begin{center}
\begin{tabular}{c|r|r|r|r|r|r}
Opposition&\(n\)&\(\varepsilon\)&\(\varphi\)&\(\tilde\omega\)&\(i\)&\(\AscendingNode\)\\
I&\(770''{,}7240\)&\(254^0\,56'\,42''{,}87\)&\(14^0\,12'\,42''{,}7\)&\(121^0\;7'\,54''{,}2\)&\(34^0\,37'\,44''{,}3\)&\(172^0\,28'\,21''{,}3\)\\
II&\(3919\)&\(57\;17{,}42\)&\(11\;28{,}5\)&\(6\;38{,}8\)&\(33{,}1\)&\(38{,}8\)\\
III&\(1365\)&\(56\;33{,}37\)&\(10\;53{,}9\)&\(3\;18{,}2\)&\(9{,}7\)&\(21{,}7\)\\
IV&\(4995\)&\(56\;39{,}18\)&\(10\;5{,}4\)&\(0\;54{,}1\)&\(22{,}5\)&\(8{,}4\)\\
V&\(1737\)&\(59\;5{,}71\)&\(8\;5{,}7\)&\(120\;59\;34{,}5\)&\(28{,}0\)&\(27\;37{,}3\)\\
VI&\(768{,}2675\)&\(56\;48{,}96\)&\(1\;31{,}9\)&\(45\;48{,}4\)&\(36\;36{,}9\)&\(27\;34{,}8\)\\
VII&\(8375\)&\(53\;38{,}45\)&\(13\;58\;52{,}2\)&\(48\;30{,}7\)&\(35\;12{,}2\)&\(25\;37{,}0\)
\end{tabular}
\end{center}
\endgroup
\par\noindent\hspace*{\parindent}Hier soll nur die Herleitung der großen Halbachse und der Exzentrizität als Beispiel gegeben werden.
\par\noindent\hspace*{\parindent}Legt man die folgenden Werte der mittleren Anomalien für die sieben Oppositionen zugrunde:
\begingroup
\small\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.18}
\begin{center}
\begin{tabular}{@{}lrrrrrrr@{}}
\(M'\)&\(177^0\;3'\,19''\)&\(212^0\,33'\;2''\)&\(250^0\,28'\,46''\)&\(293^0\,45'\,48''\)&\(331^0\;5'\,39''\)&\(6^0\,13'\,25''\)&\(49^0\,11'\,33''\)\\
\(M\)&\(139\;19\;46\)&\(230\;47\;3\)&\(328\;28\;13\)&\(80\;2\;26\)&\(176\;13\;39\)&\(266\;44\;47\)&\(17\;27\;34\)
\end{tabular}
\end{center}
\endgroup
\par\noindent so ergeben sich aus den Zahlenwerten des Artikels [10] die folgenden Störungen der Logarithmen der großen Halbachse:
\[
-5648\quad-4381\quad-3424\quad-4729\quad-3516\quad+3776\quad+1683.
\]
\par\noindent Nach den obigen Elementen ist nun
\[
\log a\quad 0{,}442\,0718\quad0{,}442\,1966\quad0{,}442\,2926\quad0{,}442\,1562\quad0{,}442\,2786\quad0{,}442\,9961\quad0{,}442\,7813
\]
\par\noindent also der mittlere Wert der großen Halbachse:
\[
0{,}442\,6366\quad0{,}442\,6347\quad0{,}442\,6350\quad0{,}442\,6291\quad0{,}442\,6302\quad0{,}442\,6185\quad0{,}442\,6130
\]
\par\noindent also das Mittel
\[
\log a=0{,}442\,6282
\]
\par\noindent und
\[
n=769''{,}2443.
\]
\par\noindent\hspace*{\parindent}Für den Logarithmus des Halbparameters ergeben sich die Störungen:
\[
-10935\quad-8902\quad-7593\quad-8433\quad-5895\quad+5550\quad+5160.
\]
\par\noindent Die obigen Elemente geben \(p=a\cos\varphi^2\):
\[
\log p\quad0{,}415\,0729\quad0{,}415\,2768\quad0{,}415\,4097\quad0{,}415\,3249\quad0{,}415\,5744\quad0{,}416\,7077\quad0{,}416\,6607
\]
\par\noindent woraus der mittlere Wert von \(\log p\) folgt:
\[
0{,}416\,1664\quad0{,}416\,1670\quad0{,}416\,1690\quad0{,}416\,1682\quad0{,}416\,1639\quad0{,}416\,1527\quad0{,}416\,1447
\]
\par\noindent also im Mittel
\[
\log p=0{,}416\,1617.
\]
\SourceLeaf{534}
\par\noindent Zur Bestimmung der Exzentrizität erhält man aus den gefundenen Werten von \(a\) und \(p\):
\begingroup
\small\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.18}
\begin{center}
\begin{tabular}{@{}lrrrrrrr@{}}
\(\log\cos\varphi^2\)&\(9{,}973\,5298\)&\(9{,}973\,5323\)&\(9{,}973\,5340\)&\(9{,}973\,5391\)&\(9{,}973\,5337\)&\(9{,}973\,5342\)&\(9{,}973\,5317\)\\
\(\varphi=\)&\(14^0\,4'\,24''{,}5\)&\(22''{,}2\)&\(20''{,}6\)&\(15''{,}7\)&\(20''{,}8\)&\(20''{,}4\)&\(22''{,}7\)
\end{tabular}
\end{center}
\endgroup
\par\noindent im Mittel wird:
\[
\varphi\;(1803)=14^0\,4'\,21''{,}0.
\]
\par\noindent Die jährliche Abnahme von \(\varphi\) beträgt \(11''{,}13\). Für das Jahr 1810 erhält man daher:
\[
\varphi=14^0\,3'\,3''{,}1.]
\]
\begin{center}\rule{.24\linewidth}{.4pt}\end{center}
\clearpage
\endgroup
\end{landscape}

\clearpage
\begin{landscape}
\begingroup
\fontsize{10}{13}\selectfont
\fancyhead[L]{\small NACHLASS. STÖRUNGEN DER PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\SourceLeaf{535}
\pdfbookmark[1]{Nachlass VI. Allgemeine Störungen der Pallas durch Jupiter. Zweite Rechnung.}{de-pallas-VI-title}
\begin{center}
{\Large NACHLASS.}\par\bigskip
{\large [VI. ALLGEMEINE STÖRUNGEN\\DER PALLAS DURCH JUPITER.\\ZWEITE RECHNUNG.]}\par\bigskip
[1.]
\end{center}
\par\noindent\hspace*{\parindent}[Aufgrund der Ergebnisse der vorigen Rechnung soll nun die gesamte Rechnung mit größerer Genauigkeit wiederholt werden. Für das Argument \(M-M'\) soll der Kreisumfang wie zuvor in 48 Teile unterteilt werden, für das Argument \(M\) nun in 24 Teile. Das wird der Berücksichtigung der 11. Potenzen der Exzentrizitäten (und des Quadrats der gegenseitigen Neigung) entsprechen. Der Rechnung liegt der folgende, auf den Beginn des Jahres 1810 bezogene Satz von Elementen zugrunde,
\begingroup
\small\setlength{\tabcolsep}{8pt}\GaussNewcommand{\arraystretch}{1.2}
\begin{center}
\begin{tabular}{@{}lcc@{}}
&\multicolumn{2}{c}{Elemente 1810, Meridian von Göttingen:}\\
&Pallas&Jupiter\\
Mittl. tägl. sider. Bewegung\enspace .\,.\,.\,.\,.&\(769''{,}16512\)&\(299''{,}12817\)\\
\hspace*{2em}---\hfill trop.\enspace .\,.&\(769{,}30229\)&\(299{,}26534\)\\
Perihel\enspace .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.&\(121^0\;8'\,54''{,}50\)&\(11^0\,17'\;5''{,}39\)\\
Exzentrizitätswinkel\enspace .\,.\,.\,.\,.\,.\,.\,.\,.&\(14\;3\;2{,}70\)&\(2\;45\;42{,}53\)\\
Log. der großen Halbachse\enspace .\,.\,.\,.\,.\,.\,.\,.\,.&\(0{,}442\,6423\)&\(0{,}716\,2305\)\\
Aufsteigender Knoten\enspace .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.&\(172^0\,31'\,51''{,}18\)&\(98^0\,30'\,42''{,}62\)\\
Neigung\enspace .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.&\(34\;36\;13{,}97\)&\(1\;18\;49{,}28.\)
\end{tabular}
\end{center}
\endgroup
\par\noindent Für die gegenseitige Lage der Bahnen ergibt sich daraus nach den Formeln unter 1 auf Seite 489:
\begin{center}
Neigung beider Bahnen \(34^0\,15'\,45''{,}30.\)
\end{center}
\noindent Aufsteigender Knoten der {\mdseries\GaussWasy{88}}-Bahn auf der Pallasbahn,\par\nobreak
\noindent\hfill auf der Jupiterbahn gemessen, \(\AscendingNode'+N=354^0\,22'\,53''{,}32\)\par\nobreak
\noindent\hfill auf der Pallasbahn gemessen, \(\AscendingNode+\Delta=354\;46\;28{,}25.\)
\par\noindent\hspace*{\parindent}Die aufeinanderfolgende Berechnung der Größen \(r,v;\ r',w';\ \beta',v';\ \xi,\eta,\zeta;\ T,V,W\) nach den Formeln 2 und 3 auf Seite 489---490 für 48 Werte des Arguments \(M-M'\) und für 24 Werte des Arguments \(M\), insgesamt also für 1152 Werte, ergab die Größen \(T,V,W\) in der folgenden Tabelle. Die Masse Jupiters wurde gleich \(\dfrac{1}{1067{,}09}\) gesetzt.
\par\noindent{\small VII.\hfill 67}
\clearpage
\clearpage
\begingroup
\fontsize{8.5}{10.5}\selectfont
\fancyhead[L]{\small NACHLASS. STÖRUNGEN DER PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\SourceLeaf{536}
\begin{center}\(T\)\end{center}
\setlength{\tabcolsep}{2pt}
\GaussNewcommand{\arraystretch}{1.08}

\clearpage
\endgroup
\clearpage
\begingroup
\fontsize{8.5}{10.5}\selectfont
\fancyhead[L]{\small NACHLASS. STÖRUNGEN DER PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\SourceLeaf{537}
\begin{center}\(T\)\end{center}
\setlength{\tabcolsep}{2pt}
\GaussNewcommand{\arraystretch}{1.08}
%
\begin{flushright}\small 67*\end{flushright}
\clearpage
\endgroup
\clearpage
\begingroup
\fontsize{8.5}{10.5}\selectfont
\fancyhead[L]{\small NACHLASS. STÖRUNGEN DER PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\SourceLeaf{538}
\begin{center}\(V\)\end{center}
\setlength{\tabcolsep}{2pt}
\GaussNewcommand{\arraystretch}{1.08}
%
\clearpage
\endgroup
\clearpage
\begingroup
\fontsize{8.5}{10.5}\selectfont
\fancyhead[L]{\small NACHLASS. STÖRUNGEN DER PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\SourceLeaf{539}
\begin{center}\(V\)\end{center}
\setlength{\tabcolsep}{2pt}
\GaussNewcommand{\arraystretch}{1.08}
%
\clearpage
\endgroup
\clearpage
\begingroup
\fontsize{8.5}{10.5}\selectfont
\fancyhead[L]{\small NACHLASS. STÖRUNGEN DER PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\SourceLeaf{540}
\begin{center}\(W\)\end{center}
\setlength{\tabcolsep}{2pt}
\GaussNewcommand{\arraystretch}{1.08}
%
\clearpage
\endgroup
\clearpage
\begingroup
\fontsize{8.5}{10.5}\selectfont
\fancyhead[L]{\small NACHLASS. STÖRUNGEN DER PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\SourceLeaf{541}
\begin{center}\(W\)\end{center}
\setlength{\tabcolsep}{2pt}
\GaussNewcommand{\arraystretch}{1.08}
%
\clearpage
\endgroup
\clearpage
\begingroup
\fontsize{8.5}{10.5}\selectfont
\fancyhead[L]{\small NACHLASS. STÖRUNGEN DER PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\SourceLeaf{542}
Wie bei der ersten Rechnung wird zunächst jede Spalte nach Vielfachen von \(M'-M\) entwickelt. Das Ergebnis dieser Interpolationsrechnung zeigt die folgende Tafel:

\begin{center}\(T\)\end{center}
\setlength{\tabcolsep}{2pt}
\GaussNewcommand{\arraystretch}{1.08}
%
\clearpage
\endgroup
\clearpage
\begingroup
\fontsize{8.5}{10.5}\selectfont
\fancyhead[L]{\small NACHLASS. STÖRUNGEN DER PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\SourceLeaf{543}
\begin{center}\(T\)\end{center}
\setlength{\tabcolsep}{2pt}
\GaussNewcommand{\arraystretch}{1.08}
%
\noindent VII.\hfill 68\par
\clearpage
\endgroup
\clearpage
\begingroup
\fontsize{8.5}{10.5}\selectfont
\fancyhead[L]{\small NACHLASS. STÖRUNGEN DER PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\SourceLeaf{544}
\begin{center}\(V\)\end{center}
\setlength{\tabcolsep}{2pt}
\GaussNewcommand{\arraystretch}{1.08}
%
\clearpage
\endgroup
\clearpage
\begingroup
\fontsize{8.5}{10.5}\selectfont
\fancyhead[L]{\small NACHLASS. STÖRUNGEN DER PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\SourceLeaf{545}
\begin{center}\(V\)\end{center}
\setlength{\tabcolsep}{2pt}
\GaussNewcommand{\arraystretch}{1.08}
%
\noindent\hfill68\textsuperscript{*}\par
\clearpage
\endgroup
\clearpage
\begingroup
\fontsize{8.5}{10.5}\selectfont
\fancyhead[L]{\small NACHLASS. STÖRUNGEN DER PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\SourceLeaf{546}
\begin{center}\(W\)\end{center}
\setlength{\tabcolsep}{2pt}
\GaussNewcommand{\arraystretch}{1.08}
%
\clearpage
\endgroup
\clearpage
\begingroup
\fontsize{8.5}{10.5}\selectfont
\fancyhead[L]{\small NACHLASS. STÖRUNGEN DER PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\SourceLeaf{547}
\begin{center}\(W\)\end{center}
\setlength{\tabcolsep}{2pt}
\GaussNewcommand{\arraystretch}{1.08}
%
\clearpage
\endgroup
\endgroup
\end{landscape}
\clearpage
\begingroup
\fontsize{10}{13}\selectfont
\fancyhead[L]{\small NACHLASS. STÖRUNGEN DER PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\SourceLeaf{548}
\par\noindent\hspace*{\parindent}Für die Bestimmung der Störungen selbst wurden die Formeln 4---7 (S. 490) der ersten Rechnung in der folgenden, etwas veränderten Gestalt verwendet, die sich leicht aus ihnen ableiten lässt:
\[
\frac{\mathrm{d}i}{n\,\mathrm{d}t}=W\cos(v-\AscendingNode)
\]
\[
\begin{aligned}
(1-\cos i)\frac{\mathrm{d}\AscendingNode}{n\,\mathrm{d}t}
&=\frac{1-\cos i}{\sin i}W\sin(v-\AscendingNode)\\
&=\operatorname{tang}\tfrac12 i\mathbin{.}W\sin(v-\AscendingNode)
\end{aligned}
\]
\[
\begin{aligned}
\frac{\mathrm{d}\tilde\omega}{n\,\mathrm{d}t}
&=(1-\cos i)\frac{\mathrm{d}\AscendingNode}{n\,\mathrm{d}t}
+\frac{a\cos\varphi^2}{\sin\varphi}\cos(v-\tilde\omega)\mathbin{.}T\\
&\qquad-\frac{\sin(v-\tilde\omega)}{\sin\varphi}\left(1+\frac{p}{r}\right)V
\end{aligned}
\]
\[
\begin{aligned}
\frac{\mathrm{d}\varphi}{n\,\mathrm{d}t}
&=-b\sin(v-\tilde\omega)\mathbin{.}T-\frac{b}{r}(\cos v+\cos E)\mathbin{.}V,\\
&\qquad b=a\cos\varphi
\end{aligned}
\]
\[
\frac{\mathrm{d}\log\mathrm{hyp}\,n}{n\,\mathrm{d}t}
=3ae\sin(v-\tilde\omega)\mathbin{.}T+\frac{3bb}{rr}V
\]
\[
\begin{aligned}
\frac{\mathrm{d}\varepsilon}{n\,\mathrm{d}t}
&=(1-\cos i)\frac{\mathrm{d}\AscendingNode}{n\,\mathrm{d}t}\\
&\qquad+\bigl(2r\cos\varphi+p\operatorname{tang}\tfrac12\varphi\mathbin{.}\cos(v-\tilde\omega)\bigr)T\\
&\qquad-\operatorname{tang}\tfrac12\varphi\mathbin{.}\sin(v-\tilde\omega)\mathbin{.}\left(1+\frac{p}{r}\right)V.\biggr]
\end{aligned}
\]
\clearpage
\endgroup

\begin{landscape}
\begingroup
\fontsize{10}{13}\selectfont
\fancyhead[L]{\small NACHLASS. STÖRUNGEN DER PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\par\medskip
\pdfbookmark[2]{Nachlass VI [2]}{de-pallas-VI-fragment2}
\begin{center}[2.]\end{center}
\par\noindent\hspace*{\parindent}[Zur Berechnung der Störungen der Neigung und der Länge des aufsteigenden Knotens lieferten die vorstehenden Formeln zunächst Ausdrücke für \(\dfrac{\mathrm{d}i}{n\,\mathrm{d}t}\) und \((1-\cos i)\dfrac{\mathrm{d}\AscendingNode}{n\,\mathrm{d}t}\), die denen in der Tafel auf den Seiten 536---541 für \(T,V,W\) ganz analog sind. Führt man die Interpolation auch für das Argument \(M\) aus, so erhält man diese Ausdrücke in integrierbarer Form.
\par\noindent\hspace*{\parindent}Die Integration wird hier auf dieselbe Weise wie auf Seite 519 ausgeführt und ergibt zum Beispiel für das Glied mit dem Argument \(5M'-2M\):
\par
\begingroup\small
\noindent\begin{minipage}[t]{.49\textwidth}
\centering in der Knotenlänge\par\smallskip
\begin{tabular}{@{}lr@{}}
\(b\)\enspace .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.&\(9{,}76072_n\)\\
\(b'\)\enspace .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.&\(9{,}45849_n\)\\
\multicolumn{2}{r}{\(Q=243^0\,29'\,54''\)}\\
\(\sin Q\)\enspace .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.&\(9{,}95178_n\)\\
\(q\)\enspace .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.&\(9{,}80894\)\\
\(2-5\dfrac{n'}{n}\)\enspace .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.&\(8{,}74430\)\\
\hline
&\(1{,}06464\)\\
\(\mathrm{C.}\log(1-\cos i)\)\enspace .\,.\,.\,.\,.\,.\,.\,.&\(0{,}75227\)\\
\hline
&\(1{,}81691\)
\end{tabular}
\par\smallskip\raggedright also das Störungsglied:
\[
+65\overset{\prime\prime}{,}60\cos(5M'-2M+243^0\,29'\,54'')
\]
\end{minipage}\hfill
\begin{minipage}[t]{.49\textwidth}
\centering in der Neigung\par\smallskip
\begin{tabular}{@{}lr@{}}
\(b\)\enspace .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.&\(0{,}61909\)\\
\(b'\)\enspace .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.&\(0{,}61784\)\\
\multicolumn{2}{r}{\(Q=45^0\,4'\,58''\)}\\
\(\sin Q\)\enspace .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.&\(9{,}85011\)\\
\(q\)\enspace .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.&\(0{,}76898\)\\
\(2-5\dfrac{n'}{n}\)\enspace .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.&\(8{,}74430\)\\
\hline
&\(2{,}02468\)
\end{tabular}
\par\smallskip\raggedright also das Störungsglied:
\[
+105\overset{\prime\prime}{,}85\cos(5M'-2M+45^0\,4'\,58'').
\]
\end{minipage}\par
\endgroup
\par\noindent\hspace*{\parindent}Die gefundenen Ausdrücke für die Störungsglieder lassen sich in eine etwas bequemere Form bringen, indem man anstelle der mittleren Anomalien \(M'\) und \(M\) die mittleren Längen \(\text{\mdseries\GaussWasy{88}}=M'+\tilde\omega'\) und \(\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}=M+\tilde\omega\) einführt und die Kosinusglieder so in Sinusglieder umwandelt, dass alle Koeffizienten ein positives Vorzeichen erhalten. Man setzt also (\(m'\) und \(m\) sind ganze Zahlen):
\[
\begin{aligned}
\cos(m'M'-mM+Q)&=+\sin(m'\text{\mdseries\GaussWasy{88}}-m\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}+Q-m'\tilde\omega'+m\tilde\omega+90^0)\\
\text{bzw.}&=-\sin(m'\text{\mdseries\GaussWasy{88}}-m\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}+Q-m'\tilde\omega'+m\tilde\omega-90^0),
\end{aligned}
\]
\noindent je nachdem, ob der bei der Integration erhaltene Koeffizient positiv oder negativ ist.
\clearpage
\endgroup
\end{landscape}
\begingroup
\fancyhead[L]{\small NACHLASS. STÖRUNGEN DER PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\SourceLeaf{549}
\par\noindent\hspace*{\parindent}Damit erhält man für die Störungen des aufsteigenden Knotens folgendes Ergebnis:
\begingroup\small
\end{center}
\par\noindent\hspace*{\parindent}Die Störungen der Neigung ergeben sich wie folgt:
\begingroup\small
%
\end{center}
\clearpage
\endgroup

\begin{landscape}
\begingroup
\fontsize{10}{13}\selectfont
\fancyhead[L]{\small NACHLASS. STÖRUNGEN DER PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\par\medskip
\pdfbookmark[2]{Nachlass VI [3]}{de-pallas-VI-fragment3}
\begin{center}[3.]\end{center}
\par\noindent\hspace*{\parindent}[Zur Berechnung der Störungen des Perihels sind aus den Werten von \(T\) und \(V\) (Seiten 536---539) die Größen \(\dfrac{a\cos\varphi^2}{\sin\varphi}\cos(v-\tilde\omega)\mathbin{.}T\) und \(\dfrac{\sin(v-\tilde\omega)}{\sin\varphi}\left(1+\dfrac{p}{r}\right)V\) zu berechnen. Damit erhält man den Ausdruck \(\dfrac{\mathrm{d}\tilde\omega}{n\,\mathrm{d}t}-(1-\cos i)\dfrac{\mathrm{d}\AscendingNode}{n\,\mathrm{d}t}\). Entwickelt man diesen wiederum mithilfe der Interpolation nach Vielfachen von \(M\), multipliziert die Produkte aus und addiert zum Ergebnis den im vorigen Artikel gefundenen Ausdruck für \((1-\cos i)\dfrac{\mathrm{d}\AscendingNode}{n\,\mathrm{d}t}\), so erhält man \(\dfrac{\mathrm{d}\tilde\omega}{n\,\mathrm{d}t}\) in integrierbarer Form.
\par\noindent\hspace*{\parindent}Die Integration für das Glied mit dem Argument \(5M'-2M\) ergibt sich wie folgt:
\par
\begingroup\small
\noindent\begin{minipage}[c]{.43\textwidth}

\end{minipage}\hfill
\begin{minipage}[c]{.55\textwidth}
also das Störungsglied:
\[
+653\overset{\prime\prime}{,}01\cos(5M'-2M+27^0\,33'\,56'').
\]
\end{minipage}\par
\endgroup
\noindent VII.\hfill 69\par
\clearpage
\endgroup
\end{landscape}
\begingroup
\fancyhead[L]{\small NACHLASS. STÖRUNGEN DER PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\SourceLeaf{552}
\par\noindent\hspace*{\parindent}Führt man wie im vorigen Artikel die mittleren Längen anstelle der mittleren Anomalien ein, so erhält man folgendes Ergebnis:
\begingroup\small
%
\par\noindent\hfill 69*
\clearpage
\endgroup

\begin{landscape}
\begingroup
\fontsize{10}{13}\selectfont
\fancyhead[L]{\small NACHLASS. STÖRUNGEN DER PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\SourceLeaf{554}
\par\medskip
\pdfbookmark[2]{Nachlass VI [4]}{de-pallas-VI-fragment4}
\begin{center}[4.]\end{center}
\par\noindent\hspace*{\parindent}[Für die Störungen der Exzentrizität verfährt man mit den Formeln auf Seite 542 auf genau dieselbe Weise. Nach der Interpolation für das Argument \(M\) und dem Ausmultiplizieren erhält man \(\dfrac{\mathrm{d}\varphi}{u\mathbin{.}\mathrm{d}t}\) in integrierbarer Form.
\par\noindent\hspace*{\parindent}Für unser Beispiel ergibt sich:
\par
\begingroup\small
\noindent\begin{minipage}[c]{.43\textwidth}

\end{minipage}\hfill
\begin{minipage}[c]{.55\textwidth}
also das Störungsglied:
\[
+213\overset{\prime\prime}{,}24\cos(5M'-2M+118^0\,30'\,12'').
\]
\end{minipage}\par
\endgroup
\clearpage
\endgroup
\end{landscape}
\begingroup
\fancyhead[L]{\small NACHLASS. STÖRUNGEN DER PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\par\noindent\hspace*{\parindent}Das Ergebnis lautet:
\begingroup\small
%
\clearpage
\endgroup

\begin{landscape}
\begingroup
\fontsize{10}{13}\selectfont
\fancyhead[L]{\small NACHLASS. STÖRUNGEN DER PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\par\medskip
\pdfbookmark[2]{Nachlass VI [5]}{de-pallas-VI-fragment5}
\begin{center}[5.]\end{center}
\par\noindent\hspace*{\parindent}[Die Störungen der großen Halbachse ergeben sich genau auf dieselbe Weise wie in der ersten Rechnung. Für unser Beispiel erhält man die folgende Rechnung, wenn man die Konstante \(=-\tfrac{2}{8}\lambda\dfrac{10000000}{206265}\) setzt, also die 7.\ Dezimalstelle als Einheit wählt:
\SourceLeaf{556}
\par
\begingroup\small
\noindent\begin{minipage}[c]{.43\textwidth}
\begin{tabular}{@{}lr@{}}
\(b\)\enspace .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.&\(0{,}95337\)\\
\(b'\)\enspace .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.&\(0{,}52101\)\\
\multicolumn{2}{r}{\(Q=69^0\,43'\,11''\)}\\
\(\sin Q\)\enspace .\,.\,.\,.\,.\,.\,.\,.\,.&\(9{,}97221\)\\
\(q\)\enspace .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.&\(0{,}98116\)\\
\(2-5\dfrac{n'}{n}\)\enspace .\,.\,.\,.\,.\,.&\(8{,}74430\)\\
\hline
\(*\)\enspace .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.&\(2{,}23686\)\\
Konstante\enspace .\,.\,.\,.\,.\,.\,.&\(1{,}14727_n\)\\
\hline
&\(3{,}38413_n\)
\end{tabular}
\end{minipage}\hfill
\begin{minipage}[c]{.55\textwidth}
also das Störungsglied
\[
-2422\cos(5M'-2M+69^0\,43'\,11'').
\]
\end{minipage}\par
\endgroup
\par\noindent\hspace*{\parindent}Das vollständige Ergebnis ist in der folgenden Notiz zusammen mit den Störungen des ersten Teils der Epoche angegeben, da die Argumente dort dieselben sind. Dabei ist stets der Sinus des betreffenden Arguments zu nehmen, sodass z.\ B. das eben berechnete Störungsglied lautet:
\[
+2422\sin(5\text{\mdseries\GaussWasy{88}}-2\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}+165^0\,35'\,33'').]
\]
\clearpage
\endgroup
\end{landscape}

\begin{landscape}
\begingroup
\fontsize{10}{13}\selectfont
\fancyhead[L]{\small NACHLASS. STÖRUNGEN DER PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\par\medskip
\pdfbookmark[2]{Nachlass VI [6]}{de-pallas-VI-fragment6}
\begin{center}[6.]\end{center}
\par\noindent\hspace*{\parindent}[Die mittlere Länge ist auch hier durch die Relation
\[
\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}=\int n\,\mathrm{d}t+\varepsilon
\]
definiert und der erste Teil \(\int\delta n\,\mathrm{d}t\) der Störungen der Epoche ergibt sich im Anschluss an den vorigen Artikel wie folgt:
\par
\begingroup\small
\noindent\begin{minipage}[c]{.43\textwidth}
\begin{tabular}{@{}lr@{}}
\(*\)\enspace .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.&\(2{,}23686\)\\
\(2-5\dfrac{n'}{n}\)\enspace .\,.\,.\,.\,.\,.&\(8{,}74430\)\\
\hline
&\(3{,}49256\)
\end{tabular}
\end{minipage}\hfill
\begin{minipage}[c]{.55\textwidth}
also das Störungsglied
\[
+3108\overset{\prime\prime}{,}57\sin(5M'-2M+69^0\,43'\,11'').
\]
\end{minipage}\par
\endgroup
\par\noindent\hspace*{\parindent}Es finden sich hiernach für diese Störungen die Werte der folgenden Tabelle, wo die unter der Überschrift \(\delta\int n\,\mathrm{d}t\) gegebenen Koeffizienten mit dem Kosinus der zugehörigen Argumente zu verbinden sind. Das obige Glied lautet also: \(-3108\overset{\prime\prime}{,}57\cos(5\text{\mdseries\GaussWasy{88}}-2\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}+165^0\,35'\,33'')\).
\begingroup\small

\endgroup
\clearpage
\endgroup
\end{landscape}

\begin{landscape}
\begingroup
\fontsize{10}{13}\selectfont
\fancyhead[L]{\small NACHLASS. STÖRUNGEN DER PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\par\medskip
\pdfbookmark[2]{Nachlass VI [7]}{de-pallas-VI-fragment7}
\begin{center}[7.]\end{center}
\par\noindent\hspace*{\parindent}[Zur Berechnung der Störungen des zweiten Teils \(\varepsilon\) der Epoche sind die mit \(T\) und \(V\) multiplizierten Ausdrücke in der Formel für \(\dfrac{\mathrm{d}\varepsilon}{n\,\mathrm{d}t}\) (Seite 542) zu berechnen, wobei bemerkt werden kann, dass der Faktor von \(V\) gleich dem entsprechenden Faktor von \(V\) in den Perihelstörungen ist, multipliziert mit \(\sin\varphi\mathbin{.}\operatorname{tang}\tfrac12\varphi\). Nach der Interpolation und dem Ausmultiplizieren ergibt sich die Größe \(\dfrac{\mathrm{d}\varepsilon}{n\,\mathrm{d}t}-(1-\cos i)\dfrac{\mathrm{d}\AscendingNode}{n\,\mathrm{d}t}\), und hieraus \(\dfrac{\mathrm{d}\varepsilon}{n\,\mathrm{d}t}\mathpunct{\cdot}\)
\par\noindent\hspace*{\parindent}Unser Beispiel wird:
\par
\begingroup\small
\noindent\begin{minipage}[c]{.43\textwidth}

\end{minipage}\hfill
\begin{minipage}[c]{.55\textwidth}
also das Störungsglied
\[
+242\overset{\prime\prime}{,}52\cos(5M'-2M+157^0\,22'\,30'').
\]
\end{minipage}\par
\endgroup
\clearpage
\endgroup
\end{landscape}
\begingroup
\fancyhead[L]{\small NACHLASS. STÖRUNGEN DER PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\par\noindent\hspace*{\parindent}Das Resultat ist das Folgende:
\SourceLeaf{559}
\begingroup\small
%
\endgroup
\clearpage
\endgroup

\begingroup
\fancyhead[L]{\small NACHLASS. STÖRUNGEN DER PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\par\medskip
\pdfbookmark[2]{Nachlass VI [8]}{de-pallas-VI-fragment8}
\begin{center}[8.]\end{center}
\par\noindent\hspace*{\parindent}[Die beiden Teile der Störungen der Epoche können in leicht ersichtlicher Weise vereinigt werden, indem man setzt
\[
a\sin(\psi+A)+a'\sin(\psi+A')=b\sin(\psi+B),
\]
wo \(b\), \(B\) aus den Relationen
\[
\begin{aligned}
a+a'\cos(A'-A)&=b\cos(B-A)\\
a'\sin(A'-A)&=b\sin(B-A)
\end{aligned}
\]
zu bestimmen sind. Es ergab sich:
\par
\SourceLeaf{561}
\begingroup\small

\endgroup
\clearpage
\endgroup

\begin{landscape}
\begingroup
\fontsize{10}{13}\selectfont
\fancyhead[L]{\small NACHLASS. STÖRUNGEN DER PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\par\medskip
\SourceLeaf{563}
\pdfbookmark[2]{Nachlass VI [9]}{de-pallas-VI-fragment9}
\begin{center}[9.]\end{center}
\makeatletter
\providecommand{\VInineHistoricalNote}[1]{\begingroup
\GaussNewcommand{\thefootnote}{*)}
\long\def\@makefntext##1{\noindent [*)\ ##1}
\footnote{#1}\endgroup}
\makeatother
\par\noindent\hspace*{\parindent}[In Artikel 19 der Exposition wurde bereits bemerkt, dass Pallas einen Fall bietet, in dem die mittleren Bewegungen \(n\) und \(n'\) in einem rationalen Verhältnis stehen. Die mittleren Bewegungen von Pallas und Jupiter verhalten sich nämlich genau wie \(18:7\), wobei sich dieses Verhältnis stets genau wiederherstellt\VInineHistoricalNote{Vgl. \textsc{Gauss} an \textsc{Bessel}, 5. Mai 1812, S. 421 dieses Bandes und Göttingische gelehrte Anzeigen vom 25. April 1812, Bd. VI, S. 349.]}. In diesem Artikel sollen die vom Argument \(18\text{\mdseries\GaussWasy{88}}-7\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}\) abhängigen Glieder für die praktische Rechnung in säkularer Form angegeben werden. Der nächste Artikel wird die exakte Integration behandeln, durch die die periodische Form wiederhergestellt wird.
\par\noindent\hspace*{\parindent}Aus den obigen numerischen Werten für \(T,V,W\) erhält man nach der Interpolation wie in den Artikeln 2—7 die vom genannten Argument abhängigen Glieder
\[
\begin{aligned}
\text{in }\frac{(1-\cos i)\mathrm{d}\AscendingNode}{n\mathrm{d}t}:&\quad
0\overset{\prime\prime}{,}000\cos(18M'-7M)\\
&\qquad+0\overset{\prime\prime}{,}001\sin(18M'-7M)\\[.7ex]
\text{in }\frac{\mathrm{d}\tilde\omega}{n\mathrm{d}t}-\frac{(1-\cos i)\mathrm{d}\AscendingNode}{n\mathrm{d}t}:&\quad
+0\overset{\prime\prime}{,}095\cos(18M'-7M)\\
&\qquad-0\overset{\prime\prime}{,}055\sin(18M'-7M)\\[.7ex]
\text{in }\frac{\mathrm{d}\log\mathrm{hyp}\,n}{n\mathrm{d}t}=-\tfrac32\frac{\mathrm{d}\log\mathrm{hyp}\,a}{n\mathrm{d}t}:&\quad
+0\overset{\prime\prime}{,}012\cos(18M'-7M)\\
&\qquad-0\overset{\prime\prime}{,}027\sin(18M'-7M)\\[.7ex]
\text{in }\frac{\mathrm{d}\varepsilon}{n\mathrm{d}t}-\frac{(1-\cos i)\mathrm{d}\AscendingNode}{n\mathrm{d}t}:&\quad
-0\overset{\prime\prime}{,}039\cos(18M'-7M)\\
&\qquad-0\overset{\prime\prime}{,}021\sin(18M'-7M).
\end{aligned}
\]
\par\noindent\hspace*{\parindent}Fasst man die beiden Glieder in \(\cos(18M'-7M)\) und \(\sin(18M'-7M)\) zu einem zusammen und führt die mittleren Längen über die Werte
\[
\begin{aligned}
M'&=\text{\mdseries\GaussWasy{88}}-11^0 17'\quad5\overset{\prime\prime}{,}39\\
M&=\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}-121\quad8\quad54{,}50,
\end{aligned}
\]
ein, so erhält man das Glied
\[
\begin{aligned}
\text{in }\tilde\omega:&\quad-0\overset{\prime\prime}{,}1093\int\cos(18\text{\mdseries\GaussWasy{88}}-7\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}+134^0 31'\,38'')\mathrm{d}\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}\\
\text{in }\log a:&\quad+0{,}415\int\cos(18\text{\mdseries\GaussWasy{88}}-7\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}+170^0 56'\,57'')\mathrm{d}\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}\\
&\qquad\text{(in Einheiten der 7. Dezimalstelle)}\\
\text{in }\int n\mathrm{d}t:&\quad-0\overset{\prime\prime}{,}02955\iint\cos(18\text{\mdseries\GaussWasy{88}}-7\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}+170^0 56'\,57'')\mathrm{d}\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}^{2}\\
\text{in }\varepsilon:&\quad-0\overset{\prime\prime}{,}0438\int\cos(18\text{\mdseries\GaussWasy{88}}-7\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}+257^0 45'\,45'')\mathrm{d}\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}};
\end{aligned}
\]
Die Integration ergibt, wenn man für \(18\text{\mdseries\GaussWasy{88}}-7\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}\) den konstanten Wert \(125^0 36'\,49''\) einsetzt:
\begin{center}
\begin{tabular}{@{}cccll@{}}
Säkularänderung&von&\(\tilde\omega\)&\(:+0\overset{\prime\prime}{,}0255\)&(jährlich)\\
»&»&\(\log a\)&\(:+0{,}25\)&»\\
&&\multicolumn{3}{l}{(in Einheiten der 7. Dezimalstelle)}\\
»&»&\(\varepsilon\)&\(:-0\overset{\prime\prime}{,}0548\)&»\\
\multicolumn{3}{r}{Faktor von \(tt\) in \(\int n\mathrm{d}t\)}&\(:-0\overset{\prime\prime}{,}0123\)&»
\end{tabular}
\end{center}
\par\noindent\hspace*{\parindent}Für die Neigung und die Länge des Knotens sind die entsprechenden Glieder sehr klein.]
\clearpage
\endgroup
\end{landscape}

\begin{landscape}
\begingroup
\fontsize{10}{13}\selectfont
\fancyhead[L]{\small NACHLASS. STÖRUNGEN DER PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\par\medskip
\pdfbookmark[2]{Nachlass VI [10]}{de-pallas-VI-fragment10}
\begin{center}[10.]\end{center}
\par\noindent\hspace*{\parindent}[Für die exakte Integration setze man
\[
u=18\text{\mdseries\GaussWasy{88}}-7\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}+A,\qquad
A=\text{konstant},\qquad
\int n\mathrm{d}t=\alpha\iint\sin u\,\mathrm{d}\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}^{2}.
\]
\SourceLeaf{564}
\par\noindent\hspace*{\parindent}Da nun
\[
\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}=\int n\mathrm{d}t+\varepsilon,\quad
\text{also}\quad\frac{\mathrm{d}\mathrm{d}\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}}{\mathrm{d}t^2}=\frac{\mathrm{d}n}{\mathrm{d}t},
\]
so erhält man für \(u\) die Gleichung
\[
\frac{\mathrm{d}\mathrm{d}u}{nn\mathrm{d}t^2}=-7\alpha\sin u,
\]
also
\[
\left(\frac{\mathrm{d}u}{n\mathrm{d}t}\right)^2=C+14\alpha\cos u.
\]
\par\noindent\hspace*{\parindent}Ist \(C\) positiv und dem Betrag nach größer als \(14\alpha\), so folgt daraus, dass \(\dfrac{\mathrm{d}u}{\mathrm{d}t}\) nicht verschwindet und \(u\) stetig zu- oder abnimmt. Ist dagegen \(C\) positiv und kleiner als der Betrag von \(14\alpha\) oder ist \(C\) negativ, dann ist \(u\) eine periodische Funktion und oszilliert um \(0\) oder \(180^0\), je nachdem, ob \(\alpha\) positiv oder negativ ist. In diesem Fall stehen die mittleren Bewegungen also in einem rationalen Verhältnis, und das Verhältnis \(\dfrac{n'}{n}=\tfrac{7}{18}\) stellt sich immer wieder her.
\par\noindent\hspace*{\parindent}Bezeichnet man den Wert von \(u\) zu einer beliebigen Anfangszeit mit \(U\) und den entsprechenden Wert von \(\dfrac{\mathrm{d}u}{\mathrm{d}\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}}=18\dfrac{n'}{n}-7\) mit \(\mu\), so erhält man
\[
C=\mu\mu-14\alpha\cos U
\]
und mit den numerischen Werten
\begin{center}
\begin{tabular}{@{}lll@{}}
\(\alpha=0\overset{\prime\prime}{,}02955\)&\(n'=299\overset{\prime\prime}{,}12817\)&\(18\text{\mdseries\GaussWasy{88}}-7\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}=125^0 36'\,49''\)\\
\(A=80^0 56'\,57''\)&\(n=769{,}16512\)&\(U=206\quad33\quad46\)
\end{tabular}
\end{center}
ergibt sich
\[
\begin{gathered}
\log14\alpha=4{,}30221-10\\
\log\mu=6{,}29314-10
\end{gathered}
\qquad\log C=4{,}26300-10.
\]
Damit liegt hier tatsächlich der Fall vor, dass die mittleren Bewegungen in einem rationalen Verhältnis stehen.
\par\noindent\hspace*{\parindent}Weiter wird
\[
\left(\frac{\mathrm{d}u}{n\mathrm{d}t}\right)^2=(C+14\alpha)\left\{1-\frac{28\alpha}{C+14\alpha}\sin\tfrac12u^2\right\},
\]
und durch die Substitution
\[
\BareRoot{\frac{28\alpha}{C+14\alpha}}\mathpunct{\cdot}\sin\tfrac12u=\sin\psi
\]
\[
\frac{\mathrm{d}u}{n\mathrm{d}t}=\BareRoot{(C+14\alpha)}\mathpunct{.}\cos\psi
\]
ergibt sich
\[
\frac{\mathrm{d}\psi}{n\mathrm{d}t}=\BareRoot{7\alpha}\mathpunct{.}\BareRoot{\left(1-\frac{C+14\alpha}{28\alpha}\sin\psi^2\right)}
\]
also
\[
n\mathrm{d}t=\frac{\mathrm{d}\psi}{\BareRoot{\left(7\alpha-\dfrac{C+14\alpha}{4}\sin\psi^2\right)}}\mathpunct{\cdot}
\]
\par\noindent\hspace*{\parindent}Das Maximum (bzw. Minimum) von \(\dfrac{\mathrm{d}u}{n\mathrm{d}t}\) ist
\[
=\BareRoot{(C+14\alpha)}=\BareRoot{\left(28\alpha\sin\frac{U^2}{2}+\mu\mu\right)}.
\]
\SourceLeaf{565}
\par\noindent\hspace*{\parindent}Demnach oszilliert die mittlere Bewegung der Pallas zwischen den Werten:
\[
\frac{18}{7}n'\pm0\overset{\prime\prime}{,}2153.
\]
\par\noindent\hspace*{\parindent}Das Verhältnis der Periode dieser Oszillation zu einem Umlauf von Pallas ergibt sich aus dem Integral, genommen von \(0\) bis \(\dfrac{\pi}{2}\):
\[
\begin{aligned}
\frac{2}{\pi}\int\frac{\mathrm{d}\psi}{\BareRoot{\left(7\alpha-\dfrac{C+14\alpha}{4}\sin\psi^2\right)}}
&=\frac{1}{M\left(\BareRoot{7\alpha},\BareRoot{\dfrac{14\alpha-C}{4}}\right)}\\[.8ex]
&=\frac{1}{M(\BareRoot{7\alpha},\BareRoot{(7\alpha\cos\tfrac12U^2-\tfrac14\mu\mu)})}\mathpunct{\raisebox{.35ex}{,}}
\end{aligned}
\]
das heißt, 1894 Umläufe von Pallas \(=\) 737 Umläufe von Jupiter.
\par\noindent\hspace*{\parindent}Für das Maximum und Minimum von \(u\) selbst ergibt sich:
\[
\pm156^0 1'.\text{]}
\]
\clearpage
\endgroup
\end{landscape}

\begin{landscape}
\begingroup
\fontsize{10}{13}\selectfont
\fancyhead[L]{\small NACHLASS. STÖRUNGEN DER PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\par\medskip
\begingroup\makeatletter\tagsleft@true\makeatother
\pdfbookmark[2]{Nachlass VI [11]}{de-pallas-VI-fragment11-first}
\begin{center}[11.]\end{center}
\makeatletter
\providecommand{\VIelevenFirstHistoricalNote}[1]{\begingroup
\GaussNewcommand{\thefootnote}{*)}
\long\def\@makefntext##1{\noindent [*)\ ##1}
\footnote{#1}\endgroup}
\makeatother
\par\noindent\hspace*{\parindent}[Zum Vergleich der Ergebnisse der zweiten Rechnung der allgemeinen Störungen mit den Oppositionen wurde im Allgemeinen ebenso verfahren wie bei den früheren Vergleichen. Die Argumente \(\text{\mdseries\GaussWasy{88}}\) und \(\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}\) für die Störungsgleichungen wurden aber genauer berechnet, nämlich unter Berücksichtigung der großen Gleichung für beide Planeten, nach den Formeln
\[
\begin{aligned}
\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}&=47^0 24'\,28\overset{\prime\prime}{,}37+769\overset{\prime\prime}{,}15194t+\text{Große Gleichung}\\
\text{\mdseries\GaussWasy{88}}&=25\quad24\quad44{,}12+299{,}12817t+\text{Große Gleichung,}
\end{aligned}
\tag*{1)}
\]
wobei die Zeit \(t\) ab 1810 Januar 0, mittlere Göttinger Zeit, gezählt wird. Die große Gleichung für Jupiter wurde den \textsc{Bouvard}schen Tafeln entnommen, diejenige für Pallas hingegen wie folgt ermittelt.
\par\noindent\hspace*{\parindent}Setzt man
\[
u=5\text{\mdseries\GaussWasy{88}}-2\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}},
\]
so ist der aus \(\displaystyle\int n\mathrm{d}t\) stammende Teil der großen Gleichung
\[
\begin{aligned}
\mathrm{f}(u)={}&(3{,}49256)\sin(u+75^0 35'\,33'')\\
&+(1{,}95199)\sin(2u+145\quad56\quad15\phantom{'})\\
&+(0{,}65379)\sin(3u+216\quad46\quad43\phantom{'})
\end{aligned}
\]
und der aus \(\varepsilon\) stammende
\[
\begin{aligned}
\mathrm{F}(u)={}&(2{,}38474)\sin(u+73^0 14'\,52'')\\
&+(1{,}14525)\sin(2u+143\quad9\quad51\phantom{'})\\
&+(0{,}01994)\sin(3u+214\quad17\quad10\phantom{'})
\end{aligned}
\]
oder, nach Addition beider Teile, die große Gleichung
\[
\begin{aligned}
\theta={}&(3{,}52516)\sin(u+75^0 25'\,22'')\\
&+(2{,}01491)\sin(2u+145\quad33\quad48\phantom{'})\\
&+(0{,}74446)\sin(3u+216\quad18\quad31\phantom{'}),
\end{aligned}
\tag*{2)}
\]
wo die Zahlen in Klammern Logarithmen sind.
\par\noindent\hspace*{\parindent}Bezeichnet man mit \(u_0\) den Wert, den \(u\) bei Vernachlässigung von \(\theta\) annimmt und den man also linear aus den mittleren Bewegungen erhält, so lässt sich \(\theta\) nach Vielfachen von \(u_0\) entwickeln. Diese Entwicklung wurde nach der oft angewandten Interpolationsmethode ausgeführt. In der \SourceLeaf{566}vorstehenden Gleichung wurde zunächst \(u_0\) für \(u\) eingesetzt und \(\theta\) für die 12 Werte \(0^0,30^0,60^0\,.\,.\,.\,.\,.\,330^0\) von \(u_0\) berechnet. Auf diese Weise ergaben sich Näherungswerte für \(u=u_0-2\theta\), mit denen die Berechnung von \(\theta\) wiederholt wurde. Die Interpolation ergab schließlich:
\[
\begin{aligned}
\theta={}&+3252\overset{\prime\prime}{,}56\cos u_0&&+846\overset{\prime\prime}{,}85\sin u_0\\
&+\phantom{32}51{,}64\cos2u_0&&-\phantom{8}72{,}93\sin2u_0\\
&-\phantom{325}2{,}16\cos3u_0&&-\phantom{84}3{,}15\sin3u_0\\
&+\phantom{325}0{,}16\cos4u_0&&-\phantom{84}0{,}06\sin4u_0.
\end{aligned}
\tag*{3)}
\]
Zur Erleichterung der Rechnung wurde eine Hilfstafel erstellt, die \(\theta\) für das Argument \(u_0\) von Grad zu Grad angibt.
\par\noindent\hspace*{\parindent}Die Werte der Argumente ergaben sich damit nach 1) wie folgt:
\begin{center}
\begingroup\fontsize{8}{10}\selectfont\setlength{\tabcolsep}{2pt}
\begin{tabular}{@{}lr|r|r|r|r|r|r|r@{}}
Opposition:&I&II&III&IV&V&VI&VII&VIII\\
\(\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}=\)&\(260^0 24'\,10''\)&\(351^0 43'\,15''\)&\(89^0 16'\,43''\)&\(200^0 40'\,50''\)&\(296^0 42'\,38''\)&\(27^0\ 4'\,15''\)&\(137^0 35'\,6''\)&\(238^0 55'\,53''\)\\
\(\text{\mdseries\GaussWasy{88}}=\)&\(188\ 19\ 23\)&\(223\ 49\ 6\)&\(261\ 43\ 46\)&\(305\ 1\ 55\)&\(342\ 21\ 44\)&\(17\ 29\ 31\)&\(60\ 27\ 39\)&\(99\ 52\ 19\)
\end{tabular}
\endgroup
\end{center}
und daraus die Beträge der allgemeinen Störungen:
\begin{center}
\begingroup\fontsize{8}{10}\selectfont\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}lr|r|r|r|r|r|r|r@{}}
\(\delta\AscendingNode=\)&\(+146\overset{\prime\prime}{,}94\)&\(+164\overset{\prime\prime}{,}75\)&\(+146\overset{\prime\prime}{,}61\)&\(+133\overset{\prime\prime}{,}55\)&\(+104\overset{\prime\prime}{,}15\)&\(+102\overset{\prime\prime}{,}96\)&\(-15\overset{\prime\prime}{,}12\)&\(-52\overset{\prime\prime}{,}83\)\\
\(\delta i=\)&\(+93{,}30\)&\(+81{,}59\)&\(+58{,}26\)&\(+72{,}06\)&\(+77{,}13\)&\(+24{,}20\)&\(-61{,}25\)&\(-76{,}94\)\\
\(\delta\varphi=\)&\(+583{,}52\)&\(+509{,}42\)&\(+474{,}89\)&\(+426{,}91\)&\(+308{,}92\)&\(-78{,}90\)&\(-238{,}71\)&\(-228{,}76\)\\
\(\delta\tilde\omega=\)&\(+344{,}59\)&\(+267{,}36\)&\(+61{,}89\)&\(-88{,}60\)&\(-173{,}50\)&\(-995{,}19\)&\(-844{,}85\)&\(-576{,}78.\)
\end{tabular}
\endgroup
\end{center}
\par\noindent\hspace*{\parindent}Die mittleren Elemente können nun mithilfe der Ergebnisse der speziellen Störungen bestimmt werden. Aus den Normalelementen (gültig für 1810)\VIelevenFirstHistoricalNote{Diese Werte hatte ein Vergleich der speziellen Störungen mit den ersten 8 Oppositionen ergeben, der nach dem Vorbild des auf S. 486—488 abgedruckten Vergleichs durchgeführt wurde.]}:
\[
\begin{aligned}
\AscendingNode&=172^0 34'\,12\overset{\prime\prime}{,}40&\qquad\varphi&=14^0 12'\,42\overset{\prime\prime}{,}21\\
i&=34\quad37\quad43{,}09&\tilde\omega&=121\quad13\quad27{,}33
\end{aligned}
\]
ergeben sich nach Anbringen der auf S. 486 angegebenen Störungen die oskulierenden Elemente:
\begin{center}
\begingroup\fontsize{8}{10}\selectfont\setlength{\tabcolsep}{2pt}

\endgroup
\end{center}
und daraus nach Abzug der obigen Störungen \(\delta\AscendingNode\), \(\delta i\) usw. die mittleren Elemente:
\begin{center}
\begingroup\fontsize{8}{10}\selectfont\setlength{\tabcolsep}{3pt}
%
\endgroup
\end{center}
Im Mittel also:
\begin{center}
%
\end{center}
\SourceLeaf{567}
Diese Werte zeigen, wie unerwartet genau die Ergebnisse der speziellen und der allgemeinen Störungen übereinstimmen.]
\endgroup
\clearpage
\endgroup
\end{landscape}

\begin{landscape}
\begingroup
\fontsize{10}{13}\selectfont
\fancyhead[L]{\small NACHLASS. STÖRUNGEN DER PALLAS}
\GaussNewcommand{\headrulewidth}{0pt}
\pdfbookmark[2]{Nachlass VI [11] (zweites)}{de-pallas-VI-fragment11-second}
\makeatletter
\providecommand{\VIelevenSecondHistoricalNote}[1]{\begingroup%
\GaussNewcommand{\thefootnote}{*)}%
\long\def\@makefntext##1{\noindent [*)\ ##1}%
\footnote{#1}\endgroup}
\makeatother
\par\medskip
\begin{center}[11.]\end{center}
\par\noindent\hspace*{\parindent}[Sobald weitere Oppositionen der Pallas beobachtet waren, wurden auch diese in den Kreis der Berechnungen gezogen, und nach Eintritt der IX. Opposition wurde der erste Versuch gemacht\VIelevenSecondHistoricalNote{Siehe den Briefwechsel auf S. 422---424, 438 dieses Bandes.]}, durch eine Verbesserung der Jupitermasse die Beobachtungen in noch bessere Übereinstimmung zu bringen. Es soll darum hier nur noch die »Berechnung der Pallaselemente aus den neun ersten Oppositionen (mit den \textls[100]{allgemeinen} Jupiterstörungen)« ausführlich wiedergegeben werden, wobei dieselbe Methode wie bei den früheren Berechnungen der Oppositionen angewandt wurde:
\begin{center}
\textls[100]{Daten der Rechnung} (bezogen auf 1810,0).\par\smallskip

\end{center}
\par\noindent\hspace*{\parindent}Vorausgesetzte Normalwerte:
\[
\begin{aligned}
\AscendingNode&=172^0\,31'\,42\overset{\prime\prime}{,}14 & \qquad\varphi&=\phantom{0}14^0\;\,2'\,52\overset{\prime\prime}{,}72\\
i&=\phantom{0}34\quad 36\quad\phantom{0}9{,}\,01 & \tilde\omega&=121\quad\phantom{0}7\quad 49{,}\,27
\end{aligned}
\qquad\quad n=769\overset{\prime\prime}{,}152
\]
\par\noindent\hspace*{\parindent}Mit den Bezeichnungen und nach den Formeln der Disquisitio de elementis ellipticis Palladis (Bd. VI, S. 1; vgl. auch S. 480 dieses Bandes) ergab sich
\SourceLeaf{568}
\begin{center}\begingroup\fontsize{8}{10}\selectfont\setlength{\tabcolsep}{1.5pt}%

\endgroup\end{center}
\par\noindent Daraus $L$, von den Störungen befreit:
\begin{center}
\begingroup\fontsize{8}{10}\selectfont\setlength{\tabcolsep}{1.5pt}%
%
\endgroup
\end{center}
\par\noindent womit sich für die mittlere Bewegung seit 1810 und für $\varepsilon_0$ ergibt:
\begin{center}
\begingroup\fontsize{8}{10}\selectfont\setlength{\tabcolsep}{1.5pt}%
%
\endgroup
\par\smallskip
Mittel $=47^0\,24'\,29\overset{\prime\prime}{,}42.$
\end{center}
\par\noindent\hspace*{\parindent}In der Länge bleiben demnach folgende Differenzen übrig
\begin{center}
%
\end{center}
\par\noindent Es ist nun
\begin{center}
%
\end{center}
\par\noindent\hspace*{\parindent}Aus diesen Daten können die Gleichungen zur Verbesserung von $n$, $\tilde{\omega}$ und $\varphi$ in der Form A) auf Seite 481 hingeschrieben werden; soll jedoch auch auf die Verbesserung der Jupitermasse Rücksicht genommen werden, so tritt noch ein Glied in $\Delta\mu$ hinzu, und sie haben die Form
\par\smallskip\noindent\hspace*{\parindent}A*)\hfill$\varepsilon_0=(\varepsilon_0)+(m+1)\Delta\tilde{\omega}+n\Delta\varphi-t\Delta n+k\Delta\mu,$\hfill\null\par\smallskip
\par\noindent wobei offenbar, wenn $\Delta\mu$ in Einheiten der 2. Dezimale gewählt wird,
\[100k=-\delta\int ndt-\delta\varepsilon+(m+1)\delta\tilde{\omega}+n\delta\varphi\]
\par\noindent ist. Die Werte von $k$ sind:
\begin{center}

\end{center}
\par\noindent Das Mittel aus den neun Gleichungen A* wird, wenn $\Delta n$ in Einheiten der 3. Dezimale der Sekunde genommen wird,
\[\varepsilon_0=47^0\,24'\,29\overset{\prime\prime}{,}42+0{,}530\,\Delta n-0{,}221\,\Delta\tilde{\omega}-0{,}016\,\Delta\varphi-36\overset{\prime\prime}{,}61\,\Delta\mu\]
\par\noindent und indem man dies zur Elimination von $\varepsilon_0$ von jeder der Gleichungen A* abzieht, erhält man die Gleichungen:
\SourceLeaf{569}
\[
%
\]
\noindent deren Lösung ergibt:
\[
%
\]
\noindent also
\[
\varphi=14^0 2'\,49\overset{\prime\prime}{,}99,\qquad\tilde{\omega}=121^0 8'\,5\overset{\prime\prime}{,}42,\qquad n=769\overset{\prime\prime}{,}15074.
\]
\noindent Die {\mdseries\GaussWasy{88}}-Masse war zu \(\dfrac{1}{1067{,}09}\) angenommen; ihr verbesserter Wert wäre also \(\dfrac{1}{1042{,}86}\). Für \(\varepsilon\) ergibt sich dann:
\[
\varepsilon_0=47^0 23'\,5\overset{\prime\prime}{,}22
\]
\noindent und für die einzelnen Oppositionen
\par\smallskip
\begin{center}\fontsize{9}{11}\selectfont $(\varepsilon_0)\quad 47^0 23'\,8\overset{\prime\prime}{,}74\mid 47^0 23'\,2\overset{\prime\prime}{,}11\mid 47^0 23'\,7\overset{\prime\prime}{,}51\mid 47^0 23'\,4\overset{\prime\prime}{,}72\mid 47^0 23'\,6\overset{\prime\prime}{,}48\mid 47^0 22'\,59\overset{\prime\prime}{,}36\mid 47^0 23'\,7\overset{\prime\prime}{,}14\mid 47^0 22'\,58\overset{\prime\prime}{,}13\mid 47^0 23'\,12\overset{\prime\prime}{,}76$\end{center}
\par\smallskip
\noindent also die übrig bleibenden Differenzen in den Längen:
\[
+3\overset{\prime\prime}{,}52\mid -3\overset{\prime\prime}{,}11\mid +2\overset{\prime\prime}{,}29\mid -0\overset{\prime\prime}{,}50\mid +1\overset{\prime\prime}{,}26\mid -5\overset{\prime\prime}{,}86\mid +1\overset{\prime\prime}{,}92\mid -7\overset{\prime\prime}{,}09\mid +7\overset{\prime\prime}{,}54.
\]
Zur Verbesserung der Elemente \(i\) und \AscendingNode{} gestaltet sich die Rechnung unter Berücksichtigung des Bisherigen folgendermaßen:
\par\medskip
\begin{center}\begingroup\fontsize{8}{10}\selectfont\setlength{\arraycolsep}{2pt}%
$
$
\endgroup\end{center}
\par\medskip
Daraus folgen die neun Gleichungen
\SourceLeaf{570}
\[
%
\]
\noindent Schließt man die V. Opposition aus, so wird
\[
%
\]
\begin{center}
\rule{.3\linewidth}{.4pt}
\end{center}
\endgroup
\clearpage
\end{landscape}

\begingroup
\fancyhead[L]{\small NACHLASS UND BRIEFWECHSEL}
\clearpage
\SourceLeaf{571}
\pdfbookmark[1]{Nachlass VII. Tafeln für die Störungen der Pallas durch Jupiter}{de-pallas-nachlass-VII}
\begin{center}
\large NACHLASS UND BRIEFWECHSEL.
\par\bigskip
\Large [VII. TAFELN FÜR DIE STÖRUNGEN\par DER PALLAS DURCH JUPITER.]
\par\medskip
\normalsize [AUGUST 1816---DEZEMBER 1817.]
\par\bigskip
[1.]
\par\medskip
\textsc{Gauss} an \textsc{Encke}, Göttingen, 5. August 1816.
\end{center}
\pdfbookmark[2]{[1] Gauss an Encke, 5. August 1816}{de-pallas-VII-letter1}
\par\noindent\hspace*{\parindent}.\ .\ .\ .\ .\quad Zugleich habe ich noch eine andere Bitte. Die gesamte Rechnung
aller Störungen der Pallas für eine einzige Opposition dauert immer
einen Monat, weil man die Rechnungen hin- und herschicken muss. Ich selbst
habe (zwar nicht ununterbrochen, aber man hat auch selten Lust dazu)
diesmal fast 14 Tage mit der einmaligen Rechnung zugebracht. Ich habe hin
und her überlegt, wie man die Arbeit durch Tafeln abkürzen könnte,
und gefunden, dass man sie mithilfe einer gewissen Tafel tatsächlich
vielleicht in 3 Stunden erledigen könnte. Die Berechnung der Tafel wird
aber ungeheure Arbeit machen. Vor allem müsste man abschätzen, wie
\textls[100]{viel} Arbeit es wäre, um beurteilen zu können, ob vielleicht 6 oder 8 Rechner
die Aufgabe ausführen könnten, wenn auch erst nach Jahren. Zu diesem Zweck
schicke ich Ihnen hier die Daten für eine Proberechnung. Mir liegt
weniger an den Ergebnissen (wenigstens vorerst) als daran, genau zu wissen,
wie viel Zeit Sie dafür etwa gebraucht haben werden. Diese Rechnung dürfte
etwa \(\tfrac{1}{100}\) der \textls[100]{gesamten} Arbeit ausmachen.
\par\noindent\hspace*{\parindent}Ich möchte die Werte haben
\SourceLeaf{572}
\[
\begin{aligned}
\text{1) von }P={}&+359\overset{\prime\prime}{,}834\\
&+54{,}481\cos x &{}+48\overset{\prime\prime}{,}391\sin x\\
&+14{,}295\cos2x &{}-36{,}951\sin2x\\
&+16{,}161\cos3x &{}-8{,}251\sin3x\\
&+6{,}273\cos4x &{}+2{,}923\sin4x\\
&+0{,}162\cos5x &{}+6{,}354\sin5x\\
&-0{,}674\cos6x &{}+3{,}129\sin6x\\
&+1{,}702\cos7x &{}+0{,}899\sin7x\\
&+0{,}922\cos8x &{}-0{,}065\sin8x\\
&+0{,}460\cos9x &{}-0{,}414\sin9x\\
&+0{,}181\cos10x &{}-0{,}326\sin10x\\
&+0{,}063\cos11x &{}-0{,}198\sin11x\\
&+0{,}023\cos12x &{}-0{,}101\sin12x
\end{aligned}
\]
\[
\begin{aligned}
\text{2) von }Q={}&-544\overset{\prime\prime}{,}924\\
&-98{,}084\cos x &{}-6\overset{\prime\prime}{,}178\sin x\\
&+27{,}589\cos2x &{}-10.928\sin2x\\
&+8{,}342\cos3x &{}+4{,}711\sin3x\\
&-0{,}875\cos4x &{}+1{,}294\sin4x\\
&-4{,}480\cos5x &{}-1{,}766\sin5x\\
&-1{,}813\cos6x &{}-1{,}284\sin6x\\
&-0{,}179\cos7x &{}+1{,}643\sin7x\\
&+0{,}434\cos8x &{}+1{,}020\sin8x\\
&+0{,}414\cos9x &{}+0{,}460\sin9x\\
&+0{,}326\cos10x &{}+0{,}181\sin10x\\
&+0{,}198\cos11x &{}+0{,}063\sin11x\\
&+0{,}101\cos12x &{}+0{,}023\sin12x
\end{aligned}
\]
\noindent\hspace*{\parindent}3) von \(\log N\) und \(\psi\), sodass
\[
P=N\cos\psi,\qquad Q=N\sin\psi.
\]
\noindent\(\psi\) wird am Ende auf \textls[100]{Bogensekunden}, \(\log N\) auf 5 Dezimalstellen verlangt. Wünschenswert
wäre diese Tafel zwar für \(x=0\), \(x=1^0\), \(x=2^0\), \(x=3^0\) usw. bis
\(x=360^0\), aber das wäre eine viel zu gewaltige Arbeit. Man
\SourceLeaf{573}
muss sich also stärker beschränken. Ich denke, dass man sich \textls[100]{allenfalls} damit begnügen kann,
die Werte von \(x\) von \(15^0\) zu \(15^0\) wachsen zu lassen, sodass
24 solche Rechnungen auszuführen sind. So möchte ich daher die Proberechnung ausgeführt haben.
Dabei kann man übrigens einige Vorteile in einzelnen Fällen nutzen,
die Sie leicht selbst finden werden und die von
\[
\left.\begin{aligned}
\sin15^0&=\BareRoot{\tfrac{3}{8}}-\BareRoot{\tfrac{1}{8}}\\
\sin45^0&=2\,\mathord{.}\,\BareRoot{\tfrac{1}{8}}
&\qquad\sin60^0&=\BareRoot{\tfrac{3}{4}}\\
\sin75^0&=\BareRoot{\tfrac{3}{8}}+\BareRoot{\tfrac{1}{8}}
\end{aligned}\right\}\ \text{abhängen.}
\]
\noindent\hspace*{\parindent}.\ .\ .\ .\ .
\clearpage
\endgroup

\begin{landscape}
\begingroup
\fontsize{10}{13}\selectfont
\fancyhead[L]{\small NACHLASS UND BRIEFWECHSEL}
\GaussNewcommand{\headrulewidth}{0pt}
\par\medskip
\pdfbookmark[2]{Nachlass VII [2]}{de-pallas-VII-fragment2}
\begin{center}[2.]\end{center}
\makeatletter
\providecommand{\VIItwoHistoricalNote}[1]{\begingroup
\GaussNewcommand{\thefootnote}{*)}
\long\def\@makefntext##1{\noindent [*)\ ##1}
\footnote{#1}\endgroup}
\makeatother
\par\noindent\hspace*{\parindent}[Um die Berechnung der Störungsbeträge für die einzelnen Oppositionen zu erleichtern, lassen sich
die Tafeln wie folgt aufstellen:
\par\noindent\hspace*{\parindent}Man fasst zunächst die Störungsgleichungen mit den Argumenten
\[
\begin{gathered}
2\text{\mdseries\GaussWasy{88}}-\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}},\quad
\text{\mdseries\GaussWasy{88}},\quad\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}},\quad
\text{\mdseries\GaussWasy{88}}-2\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}},\quad
2\text{\mdseries\GaussWasy{88}}-3\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}\ \text{etc.}\\
3\text{\mdseries\GaussWasy{88}}-2\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}},\quad
4\text{\mdseries\GaussWasy{88}}-3\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}\ \text{etc.,}
\end{gathered}
\]
\noindent zu einer Gruppe zusammen. Setzt man
\[
2\text{\mdseries\GaussWasy{88}}-\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}=A_1,\qquad
\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}-\text{\mdseries\GaussWasy{88}}=x
\]
\noindent so haben sie die Form
\[
A_1+nx+G^{(n)},
\]
\noindent wobei \(n\) die positiven und negativen ganzen Zahlen einschließlich der Null und \(G^{(n)}\) die zugehörige Konstante
bezeichnet. Man kann schreiben:
\begingroup\small
\[
\begin{aligned}
&g\sin(A_1+G)+g'\sin(A_1+x+G')+g''\sin(A_1+2x+G'')+\cdots\\
&\qquad+h'\sin(A_1-x+H')+h''\sin(A_1-2x+H'')+\cdots\\
{}={}&\sin A_1\,\mathord{.}\,(a+a'\cos x+a''\cos2x+\cdots+b'\sin x+b''\sin2x+\cdots)\\
&+\cos A_1\,\mathord{.}\,(c+c'\cos x+c''\cos2x+\cdots+d'\sin x+d''\sin2x+\cdots),
\end{aligned}
\]
\endgroup
\noindent wobei
\begingroup\scriptsize
\[
\begin{array}{l l l}
a=g\cos G,&a'=g'\cos G'+h'\cos H',&a''=g''\cos G''+h''\cos H'',\quad\text{etc.}\\
&b'=-g'\sin G'+h'\sin H',&b''=-g''\sin G''+h''\sin H'',\quad\text{etc.}\\
c=g\sin G,&c'=g'\sin G'+h'\sin H',&c''=g''\sin G''+h''\sin H'',\quad\text{etc.}\\
&d'=g'\cos G'-h'\cos H',&d''=g''\cos G''-h''\cos H'',\quad\text{etc.}
\end{array}
\]
\endgroup
\par\noindent\hspace*{\parindent}Bestimmt man nun \(r\) und \(\varphi\) aus den Gleichungen
\[
\begin{aligned}
\left.\begin{aligned}
a+a'\cos x+a''\cos2x+\cdots\\
{}+b'\sin x+b''\sin2x+\cdots
\end{aligned}\right\}&=P=r\cos\varphi\\[1ex]
\left.\begin{aligned}
c+c'\cos x+c''\cos2x+\cdots\\
{}+d'\sin x+d''\sin2x+\cdots
\end{aligned}\right\}&=Q=r\sin\varphi,
\end{aligned}
\]
\SourceLeaf{574}
\noindent so erhält man für die ganze Gruppe den Ausdruck
\begingroup\small
\[
\left.\begin{aligned}
g\sin(A_1+G)+g'\sin(A_1+x+G')+g''\sin(A_1+2x+G'')+\cdots\\
{}+h'\sin(A_1-x+H')+h''\sin(A_1-2x+H'')+\cdots
\end{aligned}\right\}=r\sin(A_1+\varphi).
\]
\endgroup
\par\noindent\hspace*{\parindent}Die \textls[100]{erste Operation}\VIItwoHistoricalNote{Vgl. den folgenden Brief.]} besteht nun in der Berechnung von \(a^{(n)}\), \(b^{(n)}\), \(c^{(n)}\), \(d^{(n)}\) aus \(g^{(n)}\), \(h^{(n)}\),
\(G^{(n)}\), \(H^{(n)}\). Die \textls[100]{zweite} besteht in der Berechnung von \(P\) und \(Q\) für die Werte \(x=0^0\), \(15^0\), \(30^0\), usw., und die
\textls[100]{dritte} in der Berechnung von \(r\) und \(\varphi\).
\par\noindent\hspace*{\parindent}Auf dieselbe Weise fasst man die übrigen Störungsgleichungen in Gruppen zusammen, indem man
stets
\[
x=\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}-\text{\mdseries\GaussWasy{88}},
\]
\noindent dagegen
\begingroup\footnotesize
\[
\begin{array}{l|l|l|l}
A_2=3\text{\mdseries\GaussWasy{88}}-\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}&
A_5=8\text{\mdseries\GaussWasy{88}}-3\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}&
A_8=13\text{\mdseries\GaussWasy{88}}-5\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}&
A_{11}=17\text{\mdseries\GaussWasy{88}}-6\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}\\
A_3=5\text{\mdseries\GaussWasy{88}}-2\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}&
A_6=10\text{\mdseries\GaussWasy{88}}-4\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}&
A_9=15\text{\mdseries\GaussWasy{88}}-6\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}&
A_{12}=20\text{\mdseries\GaussWasy{88}}-8\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}\\
A_4=6\text{\mdseries\GaussWasy{88}}-2\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}&
A_7=11\text{\mdseries\GaussWasy{88}}-4\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}&
A_{10}=16\text{\mdseries\GaussWasy{88}}-6\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}&
A_{13}=21\text{\mdseries\GaussWasy{88}}-8\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}
\end{array}
\]
\endgroup
\noindent setzt.
\par\noindent\hspace*{\parindent}Auf diese Weise wurde die als Notiz [4.] abgedruckte Tafel entworfen. Sie gibt für jedes \(A\) die Größen
\(r\) und \(\varphi\) für das Argument \(x\) in Intervallen von \(15^0\) an.
\par\noindent\hspace*{\parindent}Die Gruppe der Störungsgleichungen mit den Argumenten \(\text{\mdseries\GaussWasy{88}}-\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}\), \(2\text{\mdseries\GaussWasy{88}}-2\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}\), \(3\text{\mdseries\GaussWasy{88}}-3\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}\) usw. kann unmittelbar
für das Argument \(x\) berechnet werden. Ihre Werte sind am Anfang der Tafel unter der Überschrift \(A_0=0\)
angegeben.]
\clearpage
\endgroup
\end{landscape}

\begin{landscape}
\begingroup
\fontsize{10}{13}\selectfont
\fancyhead[L]{\small NACHLASS UND BRIEFWECHSEL}
\GaussNewcommand{\headrulewidth}{0pt}
\par\medskip
\pdfbookmark[2]{Nachlass VII [3]}{de-pallas-VII-letters3}
\begin{center}[3.]\par\medskip
\textsc{Gauss} an \textsc{Encke}, Göttingen, 7. November 1816.
\end{center}
\par\noindent\hspace*{\parindent}Ihrem freundlichen Angebot zufolge .\ .\ .\ .\ .\ übersende ich Ihnen hier
heute einige Rechnungen für die Pallasstörungen. Zur Erläuterung bemerke
ich zuerst, was noch zu tun ist. Es gibt drei Arten von Operationen:
\par\noindent\hspace*{\parindent}Die \textls[100]{erste Operation} ist bereits ganz abgeschlossen, sodass es sich erübrigt,
sie hier näher zu beschreiben.
\par\noindent\hspace*{\parindent}\textls[100]{Zweite Operation} nenne ich die Berechnung von 24 Werten einer
Funktion der Form
\[
\odot)\qquad
\begin{aligned}
&a+a'\cos x+a''\cos2x+a'''\cos3x+\text{etc.}+a^{\mathrm{XII}}\cos12x\\
&\quad+b'\sin x+b''\sin2x+b'''\sin3x+\text{etc.}+b^{\mathrm{XII}}\sin12x
\end{aligned}
\]
\noindent für \(x=0^0\), \(x=15^0\), \(x=30^0\) usw. bis \(x=345^0\). Diese Operation müsste
insgesamt 126-mal ausgeführt werden, davon stehen noch 62 aus.
\par\noindent\hspace*{\parindent}\textls[100]{Dritte Operation} nenne ich die 24-malige Bestimmung von \(\log r\) und \(\varphi\) aus
\[
\begin{aligned}
r\cos\varphi&=P\\
r\sin\varphi&=Q
\end{aligned}
\]
\SourceLeaf{575}
\noindent wobei \(P\) und \(Q\) gegebene (jeweils aus der Form \(\odot\) berechnete) Größen
sind. Diese Operation war insgesamt 60-mal auszuführen. Es fehlen jetzt noch 48.
\par\noindent\hspace*{\parindent}Heute schicke ich Ihnen auf 8 kleinen Blättern die Daten, um 8-mal die dritte
Operation auszuführen. Jedes \(P\) ergibt sich aus den unten stehenden Zahlen
der Seite, über der \(\sin A\) steht. Jedes \(Q\) ergibt sich aus den Zahlen der anderen Seite,
über der \(\cos A\) steht, und zwar auf folgende Weise. Jedes \(P\) besteht aus zwei Teilen
(die sich aus den Kosinus- beziehungsweise Sinusgliedern ergeben). Diese
zwei Teile finden Sie unmittelbar für 13 Werte in
dieser Reihenfolge angegeben
\providecommand{\VIIthreeStars}[1]{\begin{array}{@{}c@{}}\ast\\\ast\end{array}\;#1}
\begingroup\small
\[
\begin{aligned}
&\begin{array}{c|c|c|c|c|c|c}
\VIIthreeStars{0^0}&\VIIthreeStars{30^0}&\VIIthreeStars{60^0}&\VIIthreeStars{90^0}&\VIIthreeStars{120^0}&\VIIthreeStars{150^0}&\VIIthreeStars{180^0}
\end{array}\\[1ex]
&\begin{array}{c|c|c|c|c|c|}
\VIIthreeStars{15^0}&\VIIthreeStars{45^0}&\VIIthreeStars{75^0}&\VIIthreeStars{105^0}&\VIIthreeStars{135^0}&\VIIthreeStars{165^0}
\end{array}
\end{aligned}
\]
\endgroup
\par\noindent\hspace*{\parindent}Anschließend geht man in derselben Reihenfolge rückwärts, wobei man den zweiten
(Sinus-)Teil stets mit entgegengesetztem Vorzeichen nimmt. So ergibt sich also z. B.
auf dem ersten Blatt für
\[
\begin{array}{r|r|r}
x&P&Q\\
0^0&+39{,}5723&-24{,}3180\\
15^0&+18{,}4497&-17{,}9717\\
30^0&-1{,}5499&-18{,}3889\\
\vdots&\vdots&\vdots\\
180^0&-6{,}8889&-39{,}1004\\
195^0&-5{,}3849&-40{,}6708\\
210^0&-2{,}6665&-42{,}6184\\
\vdots&\vdots&\vdots
\end{array}
\]
\par\noindent Eine vollständige Rechnung der zweiten Operation führe ich auf einer einzigen Oktavseite
in dieser Form aus, und zwar für
\begingroup\GaussNewcommand{\arraystretch}{1.8}\setlength{\tabcolsep}{13pt}
\begin{center}
\begin{tabular}{|c|c|c|c|c|c|}
\hline
\(0^0\)&\(15^0\)&\(30^0\)&\(45^0\)&\(60^0\)&\(75^0\)\\\hline
\(90^0\)&\(105^0\)&usw.&&&\\\hline
\rule{0pt}{1.8em}&&&&&\\\hline
\rule{0pt}{1.8em}&&&&&\\\hline
\end{tabular}
\end{center}\endgroup
\SourceLeaf{576}
\par\noindent Das erste Quadrat sähe nach meiner Art zu rechnen so aus:
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm]
\draw (0,-.75)--(0,2.30)--(3.65,2.30);
\draw (2.65,-.75)--(2.65,2.27);
\draw (.05,.22)--(2.58,.22);
\node[anchor=west,inner sep=0pt] at (.17,1.98) {\(1{,}385\,9278_n\)};
\node[anchor=west,inner sep=0pt] at (.17,1.60) {\(1{,}597\,3913\)};
\node[anchor=west,inner sep=0pt] at (.17,1.22) {\(9{,}930\,4328\)};
\node[anchor=west,inner sep=0pt] at (.17,.84) {\(1{,}666\,9585\)};
\node[anchor=west,inner sep=0pt] at (.17,.46) {\(328.\ 25.\ 42{,}30\)};
\end{tikzpicture}
\end{center}
\par\noindent Ich lasse nämlich \(\log\operatorname{tang}\varphi\) weg. Falls es für Sie
so unpraktisch ist, schreiben Sie es dazu.
Dann bitte ich Sie um die vollständige Rechnung,
damit ich sie leichter vergleichen kann, falls sich irgendwo
Unterschiede zeigen sollten. Dagegen brauchen Sie
nicht mit übertriebener Sorgfalt zu rechnen. Die Ihnen jetzt aufgegebenen Rechnungen werden also 4 Oktavblätter füllen. Ich sehe es nämlich gern, wenn Sie beide Seiten des Papiers benutzen, damit ich nicht allzu viele
Papiere aufbewahren muss. — Ich habe übrigens alle Rechnungen mit 7 Dezimalstellen ausgeführt.
\par\noindent\hspace*{\parindent}Die 8 Blätter, die ich Ihnen hier sende, enthalten zugleich 16 vollständige Ausführungen der zweiten Operation in der Form, in der ich sie durchführe. Zur
Orientierung ist die sorgfältige Analyse eines solchen Formulars
besser als weitschweifige Vorschriften. Ich bemerke nur, dass stets die
obere Hälfte jedes Blattes die Rechnungen für die Kosinusteile enthält, die
untere die für die Sinusteile. Damit Sie das Formular leichter entziffern können,
mag die Seite .\ .\ .\ .\ .\ als Beispiel dienen. Die Formel \(\odot\) lautete
\[

\end{center}
\par\noindent Für die beiden Teile der Operation, die mit
\tikz[baseline=-.1em,x=1em,y=1em]{\draw (0,0) rectangle (.72,.72);}
\tikz[baseline=-.1em,x=1em,y=1em]{\draw (0,0) rectangle (.72,.72);\draw (.07,.07) rectangle (.65,.65);}
gekennzeichnet sind, habe ich
immer dieses Formular griffbereit:
\begin{center}
%
\end{center}
\par\noindent Das Übrige lernt man leicht auswendig.
\par\noindent\hspace*{\parindent}Wenn Sie alles herausgefunden haben, führen Sie doch einstweilen die folgenden
zwei Anwendungen aus: .\ .\ .\ .\ .
\par\medskip
\begin{center}\textsc{Gauss} an \textsc{Encke}, Göttingen, 3. März 1817.\end{center}
\par\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ Vier Elemente, die Länge des Perihels, der Exzentrizitätswinkel, die Neigung
der Bahn und die Länge des Knotens, sind nun vollständig bestimmt und eingetragen. Was beim 5. Element, der Epoche der Länge, noch zu tun
ist, habe ich mir selbst vorbehalten. Beim 6., dem Logarithmus
der halben Achse, erlaube ich mir aber, Ihre Hilfe nochmals in Anspruch zu nehmen.
\par\noindent .\ .\ .\ .\ .
\clearpage
\endgroup
\end{landscape}

\clearpage
\begingroup
\fancyhead[L]{\small NACHLASS UND BRIEFWECHSEL}
\GaussNewcommand{\headrulewidth}{0pt}
\par\medskip
\SourceLeaf{578}
\pdfbookmark[2]{Nachlass VII [4]}{de-pallas-VII-fragment4}
\begin{center}[4.]\end{center}
\[
A_0=0
\]
\begingroup\small
\setlength{\tabcolsep}{3pt}
\GaussNewcommand{\arraystretch}{1.12}
\begin{center}

\end{center}
\endgroup
\end{landscape}
\begin{landscape}
\SourceLeaf{583}
\begingroup
\fontsize{8}{10}\selectfont
\setlength{\tabcolsep}{2pt}
\GaussNewcommand{\arraystretch}{1.10}
\delimiterfactor=1000
\delimitershortfall=0pt
\def\GaussVIIcolumn#1{\begin{tabular}[c]{@{}r@{}}#1\end{tabular}}
\[
A_{10}=16\text{\mdseries\GaussWasy{88}}-6\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}
\]
\setbox0=\hbox{\GaussVIIcolumn{
\(0^0\) \\
\(15\) \\
\(30\) \\
\(45\) \\[3pt]
\(60\) \\
\(75\) \\
\(90\) \\
\(105\) \\[3pt]
\(120\) \\
\(135\) \\
\(150\) \\
\(165\) \\[3pt]
\(180\) \\
\(195\) \\
\(210\) \\
\(225\) \\[3pt]
\(240\) \\
\(255\) \\
\(270\) \\
\(285\) \\[3pt]
\(300\) \\
\(315\) \\
\(330\) \\
\(345\)
}}
\begin{center}

\par\medskip
\rule{8em}{0.3pt}
\end{center}
\endgroup
\end{landscape}
\clearpage
\endgroup

\clearpage
\begingroup
\fancyhead[L]{\small NACHLASS UND BRIEFWECHSEL}
\GaussNewcommand{\headrulewidth}{0pt}
\clearpage
\SourceLeaf{584}
\pdfbookmark[1]{Nachlass VIII. Störungen der Pallas durch Saturn}{de-pallas-nachlass-VIII}
\begin{center}
\large NACHLASS UND BRIEFWECHSEL.
\par\bigskip
\Large [VIII. STÖRUNGEN DER PALLAS\par DURCH SATURN.]
\par\bigskip
\normalsize [1.]
\end{center}
\pdfbookmark[2]{[1]}{de-pallas-VIII-fragment1}
\begingroup
\small
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\par\noindent\hspace*{\parindent}[Die Störungen durch Saturn wurden von \textsc{Nicolai} im Wesentlichen in derselben Weise
gerechnet, wie die durch Jupiter, indem die störenden Kräfte nach der interpolatorischen
Methode nach Reihen mit den Argumenten \(M\) und \(M'\) entwickelt wurden. Indessen wurden nicht
die drei Größen \(T,V,W\) als Komponenten der störenden Kräfte verwandt, sondern diese
wurden in drei rechtwinklige Komponenten \(X,Y,Z\) zerlegt, von denen die erste in die
Richtung der Apsidenlinie der Pallas fällt, die zweite senkrecht dazu in der Bahnebene der
Pallas liegt und die dritte senkrecht zu dieser Bahnebene steht. Sind \(x,y,z,x',y',z'\)
die rechtwinkligen Koordinaten beider Planeten in Bezug auf die eben genannten Achsen, so sind
diese Komponenten
\[
\tag*{1)}
\begin{aligned}
X&=\mu\left(\frac{x'}{r'^3}-\frac{x'-x}{\rho^3}\right)\\[.6em]
Y&=\mu\left(\frac{y'}{r'^3}-\frac{y'-y}{\rho^3}\right)\\[.6em]
Z&=\mu\left(\frac{z'}{r'^3}-\frac{z'-z}{\rho^3}\right)\qquad(z=0)
\end{aligned}
\]
und ihre Beziehungen zu den früher benutzten sind:
\[
\begin{aligned}
\frac{ar}{\cos\varphi}\bigl(Y\cos(v-\tilde\omega)-X\sin(v-\tilde\omega)\bigr)&=V\\[.6em]
\frac{a}{\cos\varphi}\bigl(Y\sin(v-\tilde\omega)+X\cos(v-\tilde\omega)\bigr)&=T\\[.6em]
-\frac{ar}{\cos\varphi}Z&=W.
\end{aligned}
\]
\par\noindent\hspace*{\parindent}Die Störungen der Elemente bestimmen sich dann aus den Gleichungen
\SourceLeaf{585}
\[
\tag*{2)}
\begin{aligned}
\frac{\mathrm{d}i}{\mathrm{d}M}
&=-\frac{ar\cos(v-\AscendingNode)}{\cos\varphi}Z\\[.6em]
\frac{\mathrm{d}\AscendingNode}{\mathrm{d}M}
&=-\frac{ar\sin(v-\AscendingNode)}{\cos\varphi\sin i}Z\\[.6em]
\frac{\mathrm{d}\varphi}{\mathrm{d}M}
&=aa\sin(v-\tilde\omega)\mathord{.}\cos E\mathord{.}X
 -aa\bigl(1+\cos(v-\tilde\omega)\mathord{.}\cos E\bigr)Y\\[.6em]
\frac{\mathrm{d}\tilde\omega}{\mathrm{d}M}
&=\frac{aa}{e}\bigl(\cos\varphi+\sin(v-\tilde\omega)\mathord{.}\sin E\bigr)X
 -\frac{aa\cos(v-\tilde\omega)\sin E}{e}Y+A\\[.6em]
\frac{\mathrm{d}n}{\mathrm{d}M}
&=\frac{3a^3n\cos\varphi\cos E}{r}Y-\frac{3a^3n\sin E}{r}X\\[.6em]
\frac{\mathrm{d}\varepsilon}{\mathrm{d}M}
&=\frac{\mathrm{d}\tilde\omega}{\mathrm{d}M}
 -\frac{rr\left(\dfrac{\mathrm{d}\tilde\omega}{\mathrm{d}M}-A\right)}{aa\cos\varphi}
 -\frac{\sin E(2-ee-e\cos E)}{\cos\varphi}\frac{\mathrm{d}\varphi}{\mathrm{d}M}\\[.6em]
A&=-\frac{ar\,\mathrm{tg}\,\tfrac{1}{2}i\sin(v-\AscendingNode)}{\cos\varphi}Z,
\end{aligned}
\]
welche sich leicht aus den Artikeln 8--12 der Exposition d'une nouvelle méthode, S. 450--455
dieses Bandes, ableiten lassen, und wo die Bezeichnungen die S. 473--474 dieses Bandes
erläuterte Bedeutung haben.]
\par\endgroup
\clearpage
\endgroup

\clearpage
\begingroup
\fancyhead[L]{\small NACHLASS UND BRIEFWECHSEL}
\GaussNewcommand{\headrulewidth}{0pt}
\par\medskip
\Needspace{8\baselineskip}
\pdfbookmark[2]{[2] Nicolai an Gauss, 19. März 1814}{de-pallas-VIII-letter2}
\begin{center}
[2.]\par\medskip
\textsc{Nicolai} an \textsc{Gauss}, Seeberg, 19. März 1814.
\end{center}
\par\noindent\hspace*{\parindent}\{.\ .\ .\ .\ .\quad Seit Kurzem habe ich nun auch wieder die Saturnstörungen der
Pallas vorgenommen, und ich mache mir das Vergnügen, Ihnen heute drei
vollendete Elemente mitzuteilen. Sie werden sich vielleicht wundern über
die ziemliche Anzahl der Gleichungen, worüber ich anfangs selbst erstaunte;
allein das meiste ist Quarkzeug, was die Resultate wohl wenig ändern wird.
Indes habe ich \textls[100]{keine einzige} Gleichung vernachlässigt, die bei \(\log a\) mehr
als eine Einheit, und bei den anderen Elementen mehr als \(0\overset{\prime\prime}{,}1\) beträgt, so wie
Sie es beim Jupiter gemacht haben. Auch kann ich die Richtigkeit einer
\textls[100]{jeden} Gleichung verbürgen, da ich sie alle zuerst mit großer Sorgfalt und
Emsigkeit berechnet, und dann noch einmal flüchtig nachgesehen habe. Ich
glaubte dies tun zu müssen, da man, die Interpolationen etwa ausgenommen,
bei der ganzen Rechnung keine Kontrolle hat.\quad .\ .\ .\ .\ .\quad Noch muss ich bemerken,
dass ich für die Saturnmasse diejenige angenommen habe, welche
\textsc{Laplace} nach neueren Untersuchungen in der neuesten 4\textsuperscript{ten} Ausgabe seiner
Exposition du Système du monde, welche vor ein paar Wochen hier ankam, gegeben
hat, nämlich \(\frac{1}{3512{,}08}\mathpunct{\raisebox{.45ex}{.}}\) --- Die Rechnung nach dieser anderen Methode
\SourceLeaf{586}
scheint mir übrigens bei weitem einfacher und bequemer, als die nach der
ersteren; auch ist man ohne Zweifel weit weniger Irrungen ausgesetzt; nur
vor dem zweiten Teil der Epoche habe ich etwas Furcht. --- Die Säkularänderungen
für Neigung und Knoten, sowie auch die größeren Gleichungen,
stimmen recht gut mit meiner ersten Rechnung. --- Ich sollte nicht denken,
dass des Perihels sowie auch des 2\textsuperscript{ten} Teils der Epoche wegen die angenommene
Anzahl von zwölf zugrunde gelegten Pallasorten zu klein sein
wird; aber wenn ich die Anzahl der Gleichungen für diese beiden Elemente
nach meiner früheren Rechnung mit der für die anderen Elemente nach derselben
Rechnung vergleiche, und nun die Menge der Gleichungen für die
letzteren erwäge, welche die neue Rechnung gegeben hat, so fürchte ich es
Deswegen wünschte ich jetzt, dass ich wenigstens 18 Pallasorte
zugrunde gelegt hätte. Die Folge der Rechnung wird dies alles weiter
ausweisen. Die numerische Berechnung aller Gleichungen für die 9 Oppositionen
wird übrigens auch noch ein kleines Stück Arbeit sein.\quad .\ .\ .\ .\ .
\par\medskip
\Needspace{28\baselineskip}
\begin{center}
\(\operatorname{Log}a\) und erster Teil der Epoche\HistoricalDisplayNoteMark.
\end{center}
\HistoricalDisplayNoteText{Der Ausdruck links gibt die Störungen von \(\log a\) in Einheiten der
7. Dezimale; die rechts stehenden Koeffizienten geben, mit dem
entsprechenden Cosinus verbunden, die Störungen \(\delta\int n\,\mathrm{d}t\).]}
\begingroup
\small
\GaussNewcommand{\VIIIpallas}{\text{\GaussGlyph{26B4}{GaussPallas.pdf}}}
\GaussNewcommand{\VIIIsaturn}{\text{\GaussWasy{89}}}
\setlength{\arraycolsep}{2pt}
\GaussNewcommand{\arraystretch}{1.25}
\[

\]
\Needspace{10\baselineskip}
\begin{center}
Neigung der Bahn.\par
Jährliche Änderung \(=+0\overset{\prime\prime}{,}16950\)
\end{center}
\[
%
\]
\Needspace{12\baselineskip}
\begin{center}
Länge des aufsteigenden Knotens.\par
Jährliche Änderung \(=-1\overset{\prime\prime}{,}47934\)
\end{center}
\[
%
\]
\endgroup
\clearpage
\endgroup

\clearpage
\begingroup
\fancyhead[L]{\small NACHLASS UND BRIEFWECHSEL}
\GaussNewcommand{\headrulewidth}{0pt}
\par\medskip
\Needspace{8\baselineskip}
\pdfbookmark[2]{[3] Nicolai an Gauss, am Karfreitag 1814}{de-pallas-VIII-letter3}
\begin{center}
[3.]\par\medskip
\textsc{Nicolai} an \textsc{Gauss}, Seeberg, am Karfreitag 1814.
\end{center}
\par\noindent\hspace*{\parindent}\{.\ .\ .\ .\ .\quad Heute kann ich Ihnen wieder zwei Elemente mitteilen, und in
nächster Woche denke ich die ganze Arbeit zu endigen. Meine Besorgnis
über die zu geringe Anzahl der zugrunde gelegten Pallasorte ist unge\SourceLeaf{588}gründet gewesen. Es können vielleicht die Gleichungen 14, 19, 20, 25\HistoricalNoteEight{Dies sind die Gleichungen mit den Argumenten:
\(4\text{\GaussGlyph{26B4}{GaussPallas.pdf}}-2\text{\GaussWasy{89}}\),
\(4\text{\GaussGlyph{26B4}{GaussPallas.pdf}}-3\text{\GaussWasy{89}}\),
\(5\text{\GaussGlyph{26B4}{GaussPallas.pdf}}-3\text{\GaussWasy{89}}\),
\(4\text{\GaussGlyph{26B4}{GaussPallas.pdf}}-4\text{\GaussWasy{89}}\).]}
beim Perihel von der durch jene zu geringe Anzahl entstehenden Unrichtigkeit
etwas affiziert sein; allein die Koeffizienten dieser Gleichungen sind
so klein, dass daraus im Allgemeinen keine wesentliche Unrichtigkeit entstehen
kann.\quad .\ .\ .\ .\ .
\par\medskip
\begingroup
\small
\GaussNewcommand{\VIIIpallas}{\text{\GaussGlyph{26B4}{GaussPallas.pdf}}}
\GaussNewcommand{\VIIIsaturn}{\text{\GaussWasy{89}}}
\setlength{\arraycolsep}{2pt}
\GaussNewcommand{\arraystretch}{1.25}
\Needspace{12\baselineskip}
\begin{center}
Exzentrizitätswinkel.\par
Jährliche Änderung \(=-0\overset{\prime\prime}{,}30592\)
\end{center}
\[

\]
\Needspace{18\baselineskip}
\begin{center}
Länge des Perihels.\par
Jährliche Änderung \(=+0\overset{\prime\prime}{,}01491\)
\end{center}
\[
%
\]
\endgroup
\clearpage
\endgroup

\clearpage
\begingroup
\fancyhead[L]{\small NACHLASS UND BRIEFWECHSEL}
\GaussNewcommand{\headrulewidth}{0pt}
\par\medskip
\SourceLeaf{589}
\Needspace{8\baselineskip}
\pdfbookmark[2]{[4] Nicolai an Gauss, 22. April 1814}{de-pallas-VIII-letter4}
\begin{center}
[4.]\par\medskip
\textsc{Nicolai} an \textsc{Gauss}, Seeberg, 22. April 1814.
\end{center}
\par\noindent\hspace*{\parindent}\{.\ .\ .\ .\ .\quad Meinen letzten Brief vom 8. April mit den Störungsformeln für
Exzentrizität und Perihel werden Sie bekommen haben; heute kann ich
Ihnen das Ende der Arbeit schicken, nämlich die Gleichungen für den 2\textsuperscript{ten}
Teil der Epoche.\quad .\ .\ .\ .\ .

\par\noindent\hspace*{\parindent}Bei dem analytischen Ausdruck für \(\mathrm{d}L\) habe ich eine kleine Transformation
in Anwendung gebracht, die ich Ihnen doch zur gütigen Ansicht mitteilen will.

\par\noindent\hspace*{\parindent}Setzt man nämlich die Größe \(1+\cos v\cos E=u\), so wird
\[
\begin{aligned}
\mathrm{d}\varphi&=-maa\sin v\cos E\mathord{.}\,X+maauY\\
\mathrm{d}\tilde\omega&=A-maa\operatorname{cotang}\varphi\mathord{.}\,(3-u)\mathord{.}\,X
  +\frac{maa}{e}\cos v\sin E\mathord{.}\,Y.
\end{aligned}
\]

\par\noindent\hspace*{\parindent}Wird nun letzteres, mit Ausschluss des \(A\), mit \(1-\dfrac{rr}{aa\cos\varphi}\), ersteres mit
\(-\left(\cos\varphi+\dfrac{r}{a\cos\varphi}\right)\sin E\) multipliziert, so folgt unmittelbar
\[
\begin{aligned}
\mathrm{d}L={}&A+\frac{m}{e}\bigl\{(rr-aa\cos\varphi)(3-u)+ae(p+r)(2-u)\cos E\bigr\}X\\
 &{}-\frac{m\sin E}{e\cos\varphi}\bigl\{(rr-aa\cos\varphi)\cos v+ae(p+r)u\bigr\}Y.
\end{aligned}
\]

\par\noindent\hspace*{\parindent}Ich habe es nicht versucht, die eingeklammerten Faktoren noch mehr zusammenzuziehen,
weil sie mir zur numerischen Berechnung, zumal mit Ihrer
Hilfstafel, bequem genug schienen. Diese Umwandlung und Einführung der
Größe \(u\) gründet sich übrigens auf eine Eigenschaft der Relation zwischen
der wahren und exzentrischen Anomalie, auf welche ich vor Kurzem zufällig
geriet. Denkt man sich nämlich die Komplemente von \(v\) und \(E\) zu \(90^0\)
(oder zu \(450^0\)) als die beiden Seiten eines sphärischen Dreiecks, welche den
Exzentrizitätswinkel \(\varphi\) einschließen, so ist die dritte, dem \(\varphi\) gegenüberstehende,
Seite dieses Dreiecks immer konstant und zwar ebenfalls \(=\varphi\). Auch die
beiden anderen Winkel dieses Dreiecks haben sonderbare Eigentümlichkeiten;
der der Seite \(\genfrac{}{}{0pt}{0}{90^0}{450^0}-v\) gegenüberstehende ist dieser Seite immer gleich, und
der andere, der Seite \(\genfrac{}{}{0pt}{0}{90^0}{450^0}-E\) entgegengesetzte, ist das Komplement von dieser
Seite zu \(180^0\) oder \(=90^0+E\).\quad .\ .\ .\ .\ .

\SourceLeaf{590}
\par\noindent\hspace*{\parindent}Sollten wir bei den Faktoren der störenden Kräfte nicht ganz genau
stimmen, so wird dies daher rühren, dass Sie wahrscheinlich die neuesten
mittleren Elemente zugrunde gelegt haben, ich hingegen diejenigen, welche
die ganz erste Manipelrechnung gegeben hat.
\par\medskip
\Needspace{13\baselineskip}
\begin{center}
Zweiter Teil der Epoche.\par
Jährliche Änderung \(=-1\overset{\prime\prime}{,}31973\)
\end{center}
\begingroup
\small
\GaussNewcommand{\VIIIpallas}{\text{\GaussGlyph{26B4}{GaussPallas.pdf}}}
\GaussNewcommand{\VIIIsaturn}{\text{\GaussWasy{89}}}
\setlength{\arraycolsep}{2pt}
\GaussNewcommand{\arraystretch}{1.25}
\[
\begin{array}{r@{\,}l@{\qquad}r@{\,}l}
0\overset{\prime\prime}{,}45&\sin(\VIIIpallas+180^0\ 35')&+0\overset{\prime\prime}{,}27&\sin(3\VIIIpallas-2\VIIIsaturn+65^0\ 10')\\
+0{,}29&\sin(2\VIIIpallas+181\ 47)&+0{,}30&\sin(3\VIIIsaturn+207\ 41)\\
+1{,}78&\sin(\VIIIsaturn+140\ 25)&+1{,}05&\sin(\VIIIpallas-3\VIIIsaturn+163\ 1)\\
+0{,}32&\sin(\VIIIpallas+\VIIIsaturn+181\ 12)&+0{,}45&\sin(2\VIIIpallas-3\VIIIsaturn+154\ 50)\\
+0{,}41&\sin(\VIIIpallas-\VIIIsaturn+178\ 5)&+0{,}42&\sin(3\VIIIpallas-3\VIIIsaturn+173\ 25)\\
+0{,}11&\sin(2\VIIIpallas-\VIIIsaturn+158\ 28)&+0{,}21&\sin(\VIIIpallas-4\VIIIsaturn+166\ 29)\\
+2{,}01&\sin(2\VIIIsaturn+221\ 24)&+0{,}15&\sin(2\VIIIpallas-4\VIIIsaturn+159\ 55)\\
+3{,}35&\sin(\VIIIpallas-2\VIIIsaturn+124\ 44)&+0{,}11&\sin(3\VIIIpallas-4\VIIIsaturn+156\ 39).\}\\
+2{,}04&\sin(2\VIIIpallas-2\VIIIsaturn+178\ 31)&&
\end{array}
\]
\endgroup
\clearpage
\endgroup

\clearpage
\begingroup
\fancyhead[L]{\small NACHLASS UND BRIEFWECHSEL}
\GaussNewcommand{\headrulewidth}{0pt}
\par\medskip
\Needspace{8\baselineskip}
\pdfbookmark[2]{[5] Nicolai an Gauss, 6. August 1814}{de-pallas-VIII-letter5}
\begin{center}
[5.]\par\medskip
\textsc{Nicolai} an \textsc{Gauss}, Seeberg, 6. August 1814.
\end{center}
\par\noindent\hspace*{\parindent}\{.\ .\ .\ .\ .\quad Was die Pallasstörungen durch Saturn anbetrifft, so habe ich
zwar noch keine Prüfung durch Berechnung einiger spezieller Störungen vorgenommen
(indem ich seit meinem Wiederhiersein mich fast gar nicht mit
numerischen Rechnungen, sondern dafür mit einigen theoretischen Sachen beschäftigt
habe), dagegen aber den ganzen Gang der Rechnung noch einmal
sorgfältig übersehen, allein ich habe keine Unrichtigkeiten darin bemerkt, wie
ich wohl bei der Sorgfalt, mit der ich bei der ganzen Rechnung verfahren
zu sein mir bewusst war, hätte vorher sagen wollen. Auch mit der Annahme
des Zeichens der Kräfte hat es seine völlige Richtigkeit; indem ich nachher,
ich weiß nicht mehr aus was für einem Grunde, ebenfalls von der Annahme
\(\dfrac{x'-x}{\rho^3}-\dfrac{x'}{r^{\prime3}}\) ausgegangen bin; und Sie werden hoffentlich bei allen Elementen
Ihre Koeffizienten mit den meinigen übereinstimmend finden. Noch einen
Beruhigungsgrund für die Richtigkeit meiner Gleichungen schöpfe ich daher,
dass die größeren von ihnen ziemlich gut mit meiner früheren Rechnung, die
\SourceLeaf{591}
doch nach einer ganz verschiedenen Methode geführt war, übereinstimmen.
Indes will ich nächstens ein paar spezielle Störungen von einer Opposition
zur anderen berechnen, und ich hoffe auch hier eine schöne Übereinstimmung
zu erhalten. Sollte diese nicht erfolgen, so wäre ich dennoch lieber geneigt,
die Schuld auf die numerische Berechnung der Gleichungen, als auf diese
selbst, überzutragen. Wer weiß, ob nicht auch die Marsstörungen die Übereinstimmung
der bisher beobachteten Pallasoppositionen, wenn auch nur etwas,
verschlimmern werden?\quad .\ .\ .\ .\ .\}

\par\medskip
\Needspace{8\baselineskip}
\pdfbookmark[2]{[6] Nicolai an Gauss, 18. März und 17. Juli 1815}{de-pallas-VIII-letters6}
\begin{center}
[6.]\par\medskip
\textsc{Nicolai} an \textsc{Gauss}, Seeberg, 18. März 1815.
\end{center}
\par\noindent\hspace*{\parindent}\{.\ .\ .\ .\ .\quad Ihren Auftrag, die beiden Teile der Epochenstörung für Pallas
zusammenzuschmelzen, werde ich nächstens in Erfüllung bringen und Ihnen
die Formeln zusenden. Für die Störung durch Jupiter muss dies eine ganz
artige Arbeit gewesen sein.\quad .\ .\ .\ .\ .\}

\par\medskip
\Needspace{6\baselineskip}
\begin{center}
\textsc{Nicolai} an \textsc{Gauss}, Seeberg, 17. Juli 1815.
\end{center}
\par\noindent\hspace*{\parindent}\{Gestern Nachmittag habe ich mich mit der Vereinigung der beiden
Teile der Störung der Epoche der Pallas durch Saturn beschäftigt, und ich
eile, Ihnen die gefundenen Gleichungen mitzuteilen. Diejenigen Gleichungen
im ersten Teil der Epoche, zu denen sich im zweiten keine korrespondierenden
fanden, waren sämtlich unter \(0\overset{\prime\prime}{,}1\), und ich habe sie also unter den
Endgleichungen für die Epoche nicht mit aufgeführt. Bei dieser neuen Form
der Epochenstörung wird nun aber manche kleine Gleichung \textls[100]{über} \(0\overset{\prime\prime}{,}1\) fehlen,
deren sekrete Teile gleichwohl \textls[100]{unter} \(0\overset{\prime\prime}{,}1\) sind. Besonders wird dies bei
Ihren Jupitersstörungen häufig der Fall sein. --- Im Laufe dieser Arbeit habe
ich bemerkt, dass, wenn man den ersten Teil der Epochenstörung durch
Addition von \(90^0\) zu dem konstanten Winkel ebenfalls wie den zweiten auf
die Form \(a\sin(\varphi+A)\) bringt, alsdann, besonders bei den größeren Gleichungen,
jene konstanten Winkel nicht sehr voneinander verschieden sind. Ist diese
Erscheinung bloßer Zufall, oder hat sie irgendeinen theoretischen Grund?
--- und findet etwas Ähnliches auch bei den Jupitersstörungen statt?\quad .\ .\ .\ .\ .

\SourceLeaf{592}
\par\medskip
\Needspace{13\baselineskip}
\begin{center}
Vollständige Störung der Epoche der Pallas durch Saturn.\par
Jährliche Änderung \(=-1\overset{\prime\prime}{,}31973\)
\end{center}
\begingroup
\small
\GaussNewcommand{\VIIIpallas}{\text{\GaussGlyph{26B4}{GaussPallas.pdf}}}
\GaussNewcommand{\VIIIsaturn}{\text{\GaussWasy{89}}}
\setlength{\arraycolsep}{2pt}
\GaussNewcommand{\arraystretch}{1.25}
\[
\begin{array}{r@{\,}l@{\qquad}r@{\,}l}
0\overset{\prime\prime}{,}83&\sin(\VIIIpallas+175^0\ 20')&+0\overset{\prime\prime}{,}50&\sin(3\VIIIpallas-2\VIIIsaturn+63^0\ 14')\\
+0{,}53&\sin(2\VIIIpallas+182\ 41)&+0{,}30&\sin(3\VIIIsaturn+207\ 41)\\
+1{,}78&\sin(\VIIIsaturn+140\ 25)&+2{,}41&\sin(\VIIIpallas-3\VIIIsaturn+169\ 38)\\
+0{,}47&\sin(\VIIIpallas+\VIIIsaturn+180\ 3)&+0{,}71&\sin(2\VIIIpallas-3\VIIIsaturn+162\ 17)\\
+0{,}61&\sin(\VIIIpallas-\VIIIsaturn+179\ 37)&+0{,}66&\sin(3\VIIIpallas-3\VIIIsaturn+172\ 34)\\
+0{,}18&\sin(2\VIIIpallas-\VIIIsaturn+161\ 42)&+0{,}46&\sin(\VIIIpallas-4\VIIIsaturn+187\ 14)\\
+2{,}01&\sin(2\VIIIsaturn+221\ 24)&+0{,}24&\sin(2\VIIIpallas-4\VIIIsaturn+164\ 16)\\
+7{,}26&\sin(\VIIIpallas-2\VIIIsaturn+124\ 36)&+0{,}15&\sin(3\VIIIpallas-4\VIIIsaturn+161\ 42).\}\\
+3{,}69&\sin(2\VIIIpallas-2\VIIIsaturn+178\ 30)&&
\end{array}
\]
\endgroup
\begin{center}
\rule{0.3\linewidth}{0.4pt}
\end{center}
\clearpage
\endgroup

\clearpage
\begingroup
\fancyhead[L]{\small NACHLASS UND BRIEFWECHSEL}
\GaussNewcommand{\headrulewidth}{0pt}
\clearpage
\SourceLeaf{593}
\pdfbookmark[1]{Nachlass IX. Störungen der Pallas durch Mars}{de-pallas-nachlass-IX}
\begin{center}
\large NACHLASS.
\par\bigskip
\Large [IX. STÖRUNGEN DER PALLAS\par DURCH MARS.]
\par\bigskip
\normalsize [1.]
\end{center}
\pdfbookmark[2]{[1]}{de-pallas-IX-fragment1}
\begingroup
\small
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\par\noindent\hspace*{\parindent}[Die Berechnung der Störungen durch Mars wurde im Jahr 1814 nach im Wesentlichen denselben Methoden
begonnen, die bereits bei den Störungen durch Jupiter und Saturn angewandt wurden. Die Störkräfte
wurden in rechtwinkligen Koordinaten dargestellt, wobei die \(xy\)-Ebene mit der Ebene der Pallasbahn zusammenfiel und die
\(x\)-Achse entlang ihrer Apsidenlinie lag. Die Kräfte wurden wie folgt angesetzt (mit dem entgegengesetzten Vorzeichen
gegenüber der Berechnung der Störungen durch Saturn).
\[
\tag*{1)}
\begin{aligned}
\frac{x'-x}{\rho^3}-\frac{x'}{r^{\prime3}}&=\xi,\\[.6em]
\frac{y'-y}{\rho^3}-\frac{y'}{r^{\prime3}}&=\eta,\\[.6em]
\frac{z'}{\rho^3}-\frac{z'}{r^{\prime3}}&=\zeta,
\end{aligned}
\]
Damit lauten zum\ Beispiel die Gleichungen für die Störungen des Logarithmus der mittleren Bewegung und des Exzentrizitätswinkels
(der einzigen berechneten Störungen) wie folgt.
\[
\tag*{2)}
\begin{aligned}
\frac{\mathrm{d}\log\mathrm{hyp}\,n}{\mathrm{d}M}
&=\frac{3\mu a^3\sin E}{r}\xi-\frac{3\mu a^3\cos\varphi\cos E}{r}\eta\\[.6em]
\frac{\mathrm{d}\varphi}{\mathrm{d}M}
&=-\mu aa\sin(v-\tilde\omega)\mathord{.}\cos E\mathord{.}\xi
  +\mu aa(1+\cos(v-\tilde\omega)\cos E)\eta.
\end{aligned}
\]
\par\noindent\hspace*{\parindent}Für beide Planeten wurden näherungsweise die folgenden Elementensysteme angenommen.
\begin{center}

\end{center}
\par\noindent\hspace*{\parindent}Daraus ergab sich die folgende gegenseitige Lage der Bahnen.
\begin{center}
\begingroup
\scriptsize\setlength{\tabcolsep}{1.1pt}
\GaussNewcommand{\IXmars}{\text{\raisebox{-0.2ex}{\GaussWasy{26}}}}
\GaussNewcommand{\IXpallas}{\text{\GaussGlyph{26B4}{GaussPallas.pdf}}}
%
\endgroup
\end{center}
\par\noindent\hfill74\textsuperscript{*}\par
\SourceLeaf{594}
\par\noindent\hspace*{\parindent}Nun wurden \(\xi,\eta,\zeta\) für \(M\) bzw.\ für \(M'=0^0,\ 15^0,\ .\ .\ .\ .\ 345^0\) berechnet, indem man für beide
Anomalien den Kreisumfang in 24 Teile unterteilte. So ergaben sich die Werte der folgenden Tafeln.]
\par\endgroup

\clearpage
\begin{landscape}
\begingroup
\scriptsize
\setlength{\tabcolsep}{2pt}
\GaussNewcommand{\arraystretch}{1.12}
\[\frac{x'-x}{\rho^3}\]
\begin{center}
%
\end{center}
\endgroup
\end{landscape}
\clearpage
\endgroup

\clearpage
\begingroup
\fancyhead[L]{\small NACHLASS UND BRIEFWECHSEL}
\GaussNewcommand{\headrulewidth}{0pt}
\clearpage
\SourceLeaf{597}
\pdfbookmark[2]{[2]}{de-pallas-IX-fragment2}
\begin{center}[2.]\end{center}
\begingroup
\small
\par\noindent\hspace*{\parindent}[Anschließend interpolierte man für jeden Wert von \(M\) nach \(M'\) und fügte den so
gewonnenen Entwicklungen der Größen \(\dfrac{x'-x}{\rho^3}\) usw. nach Vielfachen von \(M'\) die
folgenden, ebenfalls durch Interpolation gewonnenen Reihen hinzu.
\[
\begin{aligned}
\frac{x'}{r^{\prime3}}&=+0{,}0000010&&\\
&-0{,}33991\cos M' && +0{,}16616\sin M'\\
&-0{,}06321\cos 2M' && +0{,}03092\sin 2M'\\
&-0{,}00992\cos 3M' && +0{,}00486\sin 3M'\\
&-0{,}00146\cos 4M' && +0{,}00071\sin 4M'\\
&-0{,}00021\cos 5M' && +0{,}00010\sin 5M'\\
&-0{,}00003\cos 6M' && +0{,}00001\sin 6M'
\end{aligned}
\]
\[
\begin{aligned}
\frac{y'}{r^{\prime3}}&=+0{,}0000007&&\\
&-0{,}24476\cos M' && -0{,}31988\sin M'\\
&-0{,}04552\cos 2M' && -0{,}05953\sin 2M'\\
&-0{,}00714\cos 3M' && -0{,}00935\sin 3M'\\
&-0{,}00105\cos 4M' && -0{,}00137\sin 4M'\\
&-0{,}00015\cos 5M' && -0{,}00019\sin 5M'\\
&-0{,}00002\cos 6M' && -0{,}00003\sin 6M'
\end{aligned}
\]
\[
\begin{aligned}
\frac{z'}{r^{\prime3}}&=+0{,}0000003&&\\
&-0{,}09423\cos M' && +0{,}23149\sin M'\\
&-0{,}01752\cos 2M' && +0{,}04308\sin 2M'\\
&-0{,}00275\cos 3M' && +0{,}00676\sin 3M'\\
&-0{,}00040\cos 4M' && +0{,}00099\sin 4M'\\
&-0{,}00006\cos 5M' && +0{,}00014\sin 5M'\\
&-0{,}00001\cos 6M' && +0{,}00002\sin 6M'
\end{aligned}
\]
Daraus ergibt sich Folgendes.
\par
\endgroup

\clearpage
\begin{landscape}
\begingroup
\scriptsize
\setlength{\tabcolsep}{2pt}
\GaussNewcommand{\arraystretch}{1.2}
\SourceLeaf{598}
\[\frac{x'-x}{\rho^3}-\frac{x'}{r^{\prime3}}\]
\begin{center}

\end{center}
\par\noindent\hspace*{\parindent}Hier sind die Logarithmen der Koeffizienten angegeben.]
\endgroup
\end{landscape}
\clearpage
\endgroup

\clearpage
\begingroup
\fancyhead[L]{\small NACHLASS UND BRIEFWECHSEL}
\GaussNewcommand{\headrulewidth}{0pt}
\par\medskip
\Needspace{8\baselineskip}
\pdfbookmark[2]{[3]}{de-pallas-IX-fragment3}
\begin{center}[3.]\end{center}
\begingroup
\small
\GaussNewcommand{\IXmars}{\text{\raisebox{-0.2ex}{\GaussWasy{26}}}}
\GaussNewcommand{\IXpallas}{\text{\GaussGlyph{26B4}{GaussPallas.pdf}}}
\par\noindent\hspace*{\parindent}[Durch Multiplikation mit den Faktoren der Gleichungen 2) erhält man schließlich die Ausdrücke für
\(\frac{\mathrm{d}\log\mathrm{hyp}\,n}{n\,\mathrm{d}t}\) und \(\frac{\mathrm{d}\varphi}{n\,\mathrm{d}t}\). Der erste Ausdruck liefert bei einer Integration wie auf den Seiten 523---524
die Störungen des Logarithmus der großen Halbachse und des ersten Teils der Epoche. Der zweite Ausdruck liefert
die Störungen von \(\varphi\). Man erhielt Folgendes.
\[
\begin{alignedat}{2}
\delta\log a&=1\sin(\IXmars-3\IXpallas+10^0\ 27'\ 49'')
&\mspace{4mu}\delta\!\int n\,\mathrm{d}t&=0\overset{\prime\prime}{,}18\sin(\IXmars-3\IXpallas+280^0\ 27'\ 49'')\\
&\quad+1\sin(\IXmars-2\IXpallas+202\ 20\ 18)
&&\enspace+0{,}16\sin(\IXmars-2\IXpallas+292\ 20\ 18)\\
&\quad+6\sin(\IXmars-\IXpallas+90\ 54\ 56)
&&\enspace+0{,}28\sin(\IXmars-\IXpallas+180\ 54\ 56)\\
&\quad+11\sin(2\IXmars-5\IXpallas+124\ 17\ 38)
&&\enspace+8{,}14\sin(2\IXmars-5\IXpallas+34\ 17\ 38)\\
&\quad+2\sin(2\IXmars-4\IXpallas+162\ 24\ 56)
&&\enspace+0{,}12\sin(2\IXmars-4\IXpallas+252\ 24\ 56)\\
&\quad+2\sin(3\IXmars-7\IXpallas+76\ 26\ 28)
&&\enspace+0{,}38\sin(3\IXmars-7\IXpallas+166\ 26\ 28)\\
&\quad+2\sin(4\IXmars-10\IXpallas+171\ 18\ 55)
&&\enspace+0{,}79\sin(4\IXmars-10\IXpallas+81\ 18\ 55)\\
&\quad+1\sin(5\IXmars-12\IXpallas+120\ 44\ 45)
&&\enspace+0{,}28\sin(5\IXmars-12\IXpallas+210\ 44\ 45).
\end{alignedat}
\]
\[
\begin{aligned}
\delta\varphi&=0\overset{\prime\prime}{,}15\sin(\IXmars+335^0\ 22'\ 13'')\\
&\quad+0{,}49\sin(2\IXmars-5\IXpallas+106\ 33\ 27).
\end{aligned}
\]
\begin{center}
\begin{tabular}{@{}lrl@{}}
Säkularer Teil von \(\delta\varphi\): & täglich & \(-0\overset{\prime\prime}{,}000\,0059\)\\
& jährlich & \(-0\overset{\prime\prime}{,}00215\).\\
\end{tabular}
\end{center}
\par\noindent\hspace*{\parindent}\(\delta\log a\) ist in Einheiten der 7. Dezimalstelle angegeben. Berücksichtigt sind alle Gleichungen, deren Beträge
eine solche Einheit bzw.\ \(0\overset{\prime\prime}{,}10\) erreichen.]
\par\smallskip\noindent VII.\hfill 75\par
\par\endgroup

\par\medskip
\SourceLeaf{600}
\Needspace{8\baselineskip}
\pdfbookmark[2]{[4]}{de-pallas-IX-fragment4}
\begin{center}[4.]\end{center}
\begingroup
\small
\par\noindent\hspace*{\parindent}[Die Reihen, in die oben die Größen \(\frac{x'-x}{\rho^3}\), \(\frac{y'-y}{\rho^3}\), \(\frac{z'-z}{\rho^3}\) entwickelt wurden,
konvergieren so langsam, dass man trotz der kleinen Beträge der einzelnen Störungsgleichungen 24 Positionen des Mars
und ebenso viele Positionen der Pallas der Rechnung zugrunde legen musste. Man kann hier auch anders vorgehen.
Dazu multipliziert man die zu entwickelnden Größen mit einem Faktor \(\lambda\),
der so gewählt wird, dass die Entwicklungen der Produkte \(\frac{x'-x}{\rho^3}\lambda\) usw. möglichst gut konvergieren.
Die langsam konvergierende Entwicklung von \(\lambda^{-1}\) lässt sich mithilfe analytischer
Formeln leicht beliebig weit fortsetzen. Die Produkte \(\frac{x'-x}{\rho^3}\lambda\) usw. kann man dann leicht durch Interpolation entwickeln,
wobei nur wenige Marspositionen zugrunde gelegt werden. Die Entwicklung von \(\lambda^{-1}\) lässt sich mit
wenig Aufwand so weit fortführen, wie es nötig erscheint. Multipliziert man beide Entwicklungen, so erhält man
die gesuchte Entwicklung von \(\frac{x'-x}{\rho^3}\) usw. Diese Methode kann auch dazu dienen, die allein durch Interpolation
gewonnenen Entwicklungen zu überprüfen.
\par\noindent\hspace*{\parindent}Der Faktor \(\lambda\) wurde folgendermaßen bestimmt.]
\par\endgroup
\clearpage
\endgroup

\clearpage
\begingroup
\fancyhead[L]{\small NACHLASS UND BRIEFWECHSEL}
\GaussNewcommand{\headrulewidth}{0pt}
\par\medskip
\Needspace{8\baselineskip}
\pdfbookmark[2]{[5]}{de-pallas-IX-fragment5}
\begin{center}[5.]\end{center}
\begingroup
\small
\par\noindent\hspace*{\parindent}Für die Entfernung des Mars von der Pallas finden wir allgemein%
\HistoricalNoteEight{Die Zahlen in den Klammern \(\{\ \}\) sind Logarithmen.]}:
\[
\begin{aligned}
\rho\rho={}&rr+\{9{,}442\,6583-10\}r\sin(v+234^0\ 14'\ 37\overset{\prime\prime}{,}09)\\
&+2{,}321\,6384\\
&+\bigl(-0{,}432\,7895+\{0{,}473\,2062\}r\sin(v+54^0\ 14'\ 37\overset{\prime\prime}{,}09)\bigr)
  \mathord{.}\cos E'\\
&+\{0{,}407\,0481\}r\sin(v+332^0\ 32'\ 2\overset{\prime\prime}{,}60)
  \mathord{.}\sin E'\\
&+\{8{,}304\,6988-10\}\cos E^{\prime2}.
\end{aligned}
\]
\par\noindent\hspace*{\parindent}Dies ergibt für \(M=30^0\) [--- für diesen Wert der mittleren Anomalie der
Pallas soll die Entwicklung von \(\frac{x'-x}{\rho^3}\) usw. nach Vielfachen von \(M'\) als
Beispiel dienen. Sie entspricht den mit \(M=30^0\) überschriebenen Spalten
in den Tafeln auf den vorangehenden Seiten bis auf die dort hinzukommenden Größen
\(\frac{x'}{r^{\prime3}}\) und \(\frac{y'}{r^{\prime3}}\)]:
\[
\begin{aligned}
{[1]}\quad\rho\rho={}&\{8{,}304\,6988-10\}\bigl(335{,}1002\\
&-\{2{,}502\,7828\}\cos(E'-198^0\ 39'\ 45\overset{\prime\prime}{,}90)+\cos E^{\prime2}\bigr)\\
{[}={}&\{8{,}304\,6988-10\}(A-B\cos(E'-C)+\cos E^{\prime2}).
\end{aligned}
\]
\par\noindent\hspace*{\parindent}Man bestimme nun die Wurzeln \(E'\) der Gleichung \(\rho\rho=0\), die
\SourceLeaf{601}sämtlich komplex sind, und die zugehörigen Werte von \(M'\). Man bezeichne
mit \(\varphi'\) den reellen Teil desjenigen Werts von \(M'\), dessen imaginärer Teil am kleinsten ist.]
\par\noindent\hspace*{\parindent}Zur Zerlegung der Größe
\[
A-B\cos(E'-C)+\cos E^{\prime2}
\]
in die Faktoren
\[
[2]\quad(M-\cos(E'-\varphi))\mathord{.}(N-\cos(E'+\varphi))
\]
müssen die folgenden Gleichungen erfüllt sein
\[
\begin{aligned}
{[3]}\quad MN&=A+\sin\varphi^2,\\
M\sin2\varphi&=B\sin(\varphi-C),\\
N\sin2\varphi&=B\sin(\varphi+C).
\end{aligned}
\]
Im obigen Beispiel erhält man
\[
\begin{gathered}
\varphi=198^0\ 46'\ 43\overset{\prime\prime}{,}08,\\
\log M=0{,}023\,6709,\qquad
\log N=2{,}501\,6381.
\end{gathered}
\]
\par\noindent\hspace*{\parindent}Man setze nun ferner \(\frac1M=\sin\zeta\) [und man erhält für die gesuchte Wurzel]
\[
[4]\quad\cos(E'-\varphi)=\frac1{\sin\zeta},
\]
[woraus
\[
\sin(E'-\varphi)=i\operatorname{cotang}\zeta
\]
und]
\[
\begin{aligned}
E'-M'={}&[e'\sin E'=]e'\sin(E'-\varphi)\mathord{.}\cos\varphi\\
&+e'\cos(E'-\varphi)\mathord{.}\sin\varphi\\
={}&\frac{e'\sin\varphi}{\sin\zeta}
  +e'\cos\varphi\mathord{.}i\operatorname{cotang}\zeta.
\end{aligned}
\]
\par\noindent\hspace*{\parindent}[Also, indem man] \(\varphi-\frac{e'\sin\varphi}{\sin\zeta}=\varphi'\) [setzt,]
\[
[5]\quad M'-\varphi'=E'-\varphi-e'\cos\varphi\mathord{.}i\operatorname{cotang}\zeta.
\]
\par\noindent\hspace*{\parindent}[Die gesuchte Wurzel der Gleichung 4 hat offenbar
\begin{center}
\begin{tabular}{@{}ll@{}}
den reellen Teil & \(\varphi\),\\
den imaginären Teil & \(\operatorname{arc}\cos\frac1{\sin\zeta}\).\\
\end{tabular}
\end{center}
Der gesuchte reelle Teil von \(M'\) ist also nach Gleichung 5 gleich \(\varphi'\).
\par\noindent\hspace*{\parindent}Aus 5 erhält man]
\par\noindent\hfill75\textsuperscript{*}\par
\SourceLeaf{602}
\[
\begin{aligned}
\cos(M'-\varphi')\bigl[={}&\frac1{\sin\zeta}
 \cos(ie'\cos\varphi\operatorname{cotang}\zeta)\\
&+i\operatorname{cotang}\zeta\mathord{.}
 \sin(ie'\cos\varphi\operatorname{cotang}\zeta)\bigr]\\
={}&\tfrac12c^{e'\cos\varphi\operatorname{cotang}\zeta}\operatorname{tang}\tfrac12\zeta\\
&+\tfrac12c^{-e'\cos\varphi\operatorname{cotang}\zeta}\operatorname{cotang}\tfrac12\zeta,
\end{aligned}
\]
[wobei \(c\) die Basis der hyperbolischen Logarithmen ist.
\par\noindent\hspace*{\parindent}Setzt man]
\[
\operatorname{tang}\tfrac12\zeta\mathord{.}c^{e'\cos\varphi\operatorname{cotang}\zeta}
 =\operatorname{tang}\tfrac12\zeta',
\]
so ist
\[
[\cos(M'-\varphi')=\frac1{\sin\zeta'}
\]
und die Gleichung
\[
[6]\quad1-\sin\zeta'\cos(M'-\varphi')=0
\]
hat dieselbe hier gesuchte Wurzel wie die Gleichung \(\rho\rho=0\). Man wähle also]
\(1-\sin\zeta'\cos(M'-\varphi')\) [als] Faktor von \(\rho\rho\), nämlich
\[
\left(\frac1{\sin\zeta'}-\cos(M'-\varphi')\right)^{\frac32}=\lambda.
\]
\par\noindent\hspace*{\parindent}In unserem Beispiel
\begin{center}
\begingroup
\footnotesize
\setlength{\tabcolsep}{1.5pt}
\GaussNewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}l@{\quad}l@{\quad}l@{}}
\begin{tabular}[t]{@{}l@{\ }r@{}}
\(M\)\enspace .\,.\,.\,.\,.\,.\,.\,.\,.\,. & \(0{,}023\,6709\)\\
\(e'\)\enspace .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,. & \(4{,}283\,8772\)\\
\(\sin\varphi\)\enspace .\,.\,.\,.\,.\,.\,.\,. & \(9{,}507\,7380_n\)\\
\hline
\multicolumn{2}{@{}l@{}}{\(\log6535\overset{\prime\prime}{,}61=3{,}815\,2861_n\)}\\
\multicolumn{2}{@{}r@{}}{\(\varphi'=200^0\ 35'\ 38\overset{\prime\prime}{,}69\)}\\
\multicolumn{2}{@{}r@{}}{\(\zeta=71\ 15\ 15{,}57\)}\\
\end{tabular}
&
\begin{tabular}[t]{@{}l@{\ }r@{}}
\(\cos\varphi\)\enspace .\,.\,.\,.\,.\,.\,. & \(9{,}976\,2442_n\)\\
\(ke'\)\enspace .\,.\,.\,.\,.\,.\,.\,. & \(8{,}605\,0264\)\\
\(\operatorname{cotang}\zeta\)\enspace .\,.\,.\,. & \(9{,}530\,6736\)\\
\hline
& \(8{,}111\,9442_n\)\\
& \(-0{,}012\,9403\)\\
\(\operatorname{tang}\tfrac12\zeta\)\enspace .\,.\,.\,.\,. & \(9{,}855\,3053\)\\
\hline
\(\operatorname{tang}\tfrac12\zeta'\)\enspace .\,.\,.\,. & \(9{,}842\,3650\)\\
\multicolumn{2}{@{}r@{}}{\(\zeta'=69^0\ 38'\ 44\overset{\prime\prime}{,}22\)}\\
\end{tabular}
&
\begin{tabular}[t]{@{}l@{}}
\\
\\
\(\log\sin\zeta'=9{,}9719987\)\\
\(\displaystyle\frac1{\sin\zeta'}=1{,}0665993\)\\
\end{tabular}
\end{tabular}
\endgroup
\end{center}
\par\endgroup

\clearpage
\endgroup

\clearpage
\begingroup
\fancyhead[L]{\small NACHLASS UND BRIEFWECHSEL}
\GaussNewcommand{\headrulewidth}{0pt}
\par\medskip
\Needspace{8\baselineskip}
\pdfbookmark[2]{[6]}{de-pallas-IX-fragment6}
\begin{center}[6.]\end{center}
\begingroup
\small
\par\noindent\hspace*{\parindent}Entwickeln wir nun \(\left(\frac{1}{\sin\zeta'}-\cos\psi\right)^{-\frac32}\)
in die Reihe \(A^{(0)}+2A'\cos\psi+2A''\cos2\psi+2A'''\cos3\psi\) usw., so erhalten wir
\[
\begin{array}{@{}l@{\quad}l@{\quad}l@{}}
A^{(0)}\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}0{,}84080&A^{\mathrm{V}}\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}0{,}33519&A^{\mathrm{X}}\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}9{,}66361\\
A'\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}0{,}77891&A^{\mathrm{VI}}\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}0{,}20648&A^{\mathrm{XI}}\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}9{,}52324\\
A''\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}0{,}68575&A^{\mathrm{VII}}\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}0{,}07434&A^{\mathrm{XII}}\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}9{,}38162\\
A'''\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}0{,}57721&A^{\mathrm{VIII}}\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}9{,}93947&A^{\mathrm{XIII}}\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}9{,}23889\\
A^{\mathrm{IV}}\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}0{,}45934&A^{\mathrm{IX}}\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}9{,}80243&A^{\mathrm{XIV}}\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}\,\mathord{.}9{,}09521
\end{array}
\]
\SourceLeaf{603}
\par\noindent\hspace*{\parindent}Die Produkte von \(\frac{x'-x}{\rho^3}\), \(\frac{y'-y}{\rho^3}\),
\(\frac{z'-z}{\rho^3}\) mit jener Größe [\(\lambda\)] werden [mithilfe der
Interpolationsrechnung und wenn man] \(M'-200^0\ 35'\ 38\overset{\prime\prime}{,}69=\psi\)
einsetzt, wie folgt dargestellt
\[
\begin{aligned}
{\left[\frac{x'-x}{\rho^3}\lambda=\right]}&\quad(8{,}94640_n)\\
&+(8{,}92305)\cos(\psi-309^0\ 24'\ 15'')\\
&+(7{,}35278)\cos(2\psi-295\ 29\ 24)\\
&+(5{,}91082)\cos(3\psi-93\ 32\ 27)\\
&+(4{,}50000)\cos(4\psi-296\ 3\ 31)
\end{aligned}
\]
\[
\begin{aligned}
{\left[\frac{y'-y}{\rho^3}\lambda=\right]}&\quad(9{,}02925_n)\\
&+(8{,}96770)\cos(\psi-39^0\ 29'\ 23'')\\
&+(7{,}37447)\cos(2\psi-8\ 34\ 22)\\
&+(5{,}88737)\cos(3\psi-165\ 50\ 39)\\
&+(5{,}00000)\cos(4\psi-314\ 29\ 37)
\end{aligned}
\]
\[
\begin{aligned}
{\left[\frac{z'-z}{\rho^3}\lambda=\right]}&\quad(7{,}69425)\\
&+(8{,}79987)\cos(\psi-271^0\ 54'\ 33'')\\
&+(7{,}14295)\cos(2\psi-251\ 37\ 53)\\
&+(5{,}67590)\cos(3\psi-55\ 51\ 49)\\
&+(4{,}55697)\cos(4\psi-153\ 56\ 1)
\end{aligned}
\]
\noindent[wobei die Zahlen in Klammern Logarithmen sind, zu denen \(-10\) zu addieren ist].
\par\noindent\hspace*{\parindent}Nach Multiplikation [mit
\(\lambda^{-1}=\left(\frac1{\sin\zeta'}-\cos\psi\right)^{-\frac32}\)] und
anschließender Umrechnung auf \(M'\) und Ausmultiplizieren erhält man
\[
\begin{aligned}
{\left[\frac{x'-x}{\rho^3}=\right]}&\quad(9{,}45993_n)\\
&+(9{,}54466)\cos M'       &&+(9{,}44757)\sin M'\\
&+(9{,}16448_n)\cos2M'    &&+(9{,}51903_n)\sin2M'\\
&+(7{,}08889_n)\cos3M'    &&+(9{,}45197)\sin3M'\\
&+(8{,}92892)\cos4M'      &&+(9{,}30092_n)\sin4M'\\
&+(9{,}06522_n)\cos5M'    &&+(9{,}06415)\sin5M'\\
&+(9{,}05166)\cos6M'      &&+(8{,}68506_n)\sin6M'\\
&+(8{,}95782_n)\cos7M'    &&+(7{,}46949)\sin7M'\\
&+(8{,}79925)\cos8M'      &&+(8{,}34536)\sin8M'
\end{aligned}
\]
\SourceLeaf{604}
\[
\begin{aligned}
&+(8{,}56991_n)\cos9M'    &&+(8{,}50109_n)\sin9M'\\
&+(8{,}22969)\cos10M'     &&+(8{,}49485)\sin10M'\\
&+(7{,}53031_n)\cos11M'   &&+(8{,}40768_n)\sin11M'\\
&+(7{,}63370_n)\cos12M'   &&+(8{,}25866)\sin12M'
\end{aligned}
\]
\[
\begin{aligned}
{\left[\frac{y'-y}{\rho^3}=\right]}&\quad(9{,}47668_n)\\
&+(9{,}63967)\cos M'       &&+(8{,}50233)\sin M'\\
&+(9{,}51059_n)\cos2M'    &&+(9{,}02705_n)\sin2M'\\
&+(9{,}33294)\cos3M'      &&+(9{,}18213)\sin3M'\\
&+(9{,}07532_n)\cos4M'    &&+(9{,}20796_n)\sin4M'\\
&+(8{,}64959)\cos5M'      &&+(9{,}16074)\sin5M'\\
&+(7{,}62379)\cos6M'      &&+(9{,}04919_n)\sin6M'\\
&+(8{,}48920_n)\cos7M'    &&+(8{,}88525)\sin7M'\\
&+(8{,}60708)\cos8M'      &&+(8{,}65567_n)\sin8M'\\
&+(8{,}59196_n)\cos9M'    &&+(8{,}32031)\sin9M'\\
&+(8{,}50393)\cos10M'     &&+(7{,}65180_n)\sin10M'\\
&+(8{,}35819_n)\cos11M'   &&+(7{,}69297_n)\sin11M'\\
&+(8{,}15293)\cos12M'     &&+(7{,}95684)\sin12M'
\end{aligned}
\]
\[
\begin{aligned}
{\left[\frac{z'-z}{\rho^3}=\right]}&\quad(8{,}65205)\\
&+(9{,}08688_n)\cos M'    &&+(8{,}98816)\sin M'\\
&+(9{,}16022)\cos2M'      &&+(8{,}82869_n)\sin2M'\\
&+(9{,}13827_n)\cos3M'    &&+(8{,}22448)\sin3M'\\
&+(9{,}04085)\cos4M'      &&+(8{,}37898)\sin4M'\\
&+(8{,}87381_n)\cos5M'    &&+(8{,}67000_n)\sin5M'\\
&+(8{,}61892)\cos6M'      &&+(8{,}72664)\sin6M'\\
&+(8{,}19282_n)\cos7M'    &&+(8{,}68629_n)\sin7M'\\
&+(7{,}21494_n)\cos8M'    &&+(8{,}58000)\sin8M'\\
&+(8{,}03783)\cos9M'      &&+(8{,}41399_n)\sin9M'\\
&+(8{,}15116_n)\cos10M'   &&+(8{,}17837)\sin10M'\\
&+(8{,}13185)\cos11M'     &&+(7{,}82727_n)\sin11M'\\
&+(8{,}03916_n)\cos12M'   &&+(7{,}05565)\sin12M'.
\end{aligned}
\]
\endgroup

\clearpage
\endgroup

\clearpage
\begingroup
\fancyhead[L]{\small NACHLASS UND BRIEFWECHSEL}
\GaussNewcommand{\headrulewidth}{0pt}
\SourceLeaf{605}
\par\medskip
\Needspace{8\baselineskip}
\pdfbookmark[2]{[7]}{de-pallas-IX-fragment7}
\begin{center}[7.]\end{center}
\begingroup
\small
\par\noindent\hspace*{\parindent}[Die Größen \(M,N,\varphi\) müssen nach den Gleichungen 3 der
Notiz [5] näherungsweise berechnet werden. Die Wurzeln der
Gleichung \(\rho\rho=0\) kann man auch auf folgende Weise bestimmen.]
\par\noindent\hspace*{\parindent}Lösung der Gleichung
\[
a+b\cos2u=\cos(u+D)
\]
\noindent[wobei \(u\) für \(E'\) geschrieben ist und die Beziehungen der Konstanten \(a,b,D\)
zu denen der Gleichung 1 der Notiz [5] leicht ersichtlich sind]:
\par\noindent\hspace*{\parindent}Man setze
\[
u=x+y,
\]
\noindent also
\[
\begin{aligned}
a+b\cos2x\cos2y-\cos(D+x)\cos y&\\
{}+\sin y(\sin(D+x)-2b\sin2x\cos y)&=0.
\end{aligned}
\]
\par\noindent\hspace*{\parindent}Setzen wir also, was erlaubt ist,
\[
\text{1)}\qquad 2b\sin2x\cos y=\sin(D+x),
\]
\noindent so wird
\[
\text{2)}\qquad b\cos2x\cos2y-\cos(D+x)\cos y+a=0.
\]
\par\noindent\hspace*{\parindent}Setzt man den Wert von \(\cos y\) aus 1) in 2) ein, so ergibt sich
\[
4b\sin2x^2\mathord{.}(a-b\cos2x)=\cos2D-\cos2x,
\]
\noindent also, wenn man \(\cos2x=t\) setzt,
\[
\text{3)}\qquad 4b(1-t)(1+t)(a-bt)=\cos2D-t
\]
\noindent oder nach dem Ausmultiplizieren
\[
\text{4)}\qquad 4bbt^3-4abtt+(1-4bb)t+4ab-\cos2D=0.
\]
\par\noindent\hspace*{\parindent}Die Form 3) eignet sich am besten zur indirekten Lösung.
\par\noindent\hspace*{\parindent}Nachdem man also \(x\) gefunden hat, kann man \(y\) entweder aus 1) durch
die Formel
\[
\cos y=\frac{\sin(D+x)}{2b\sin2x}
\]
\SourceLeaf{606}
\noindent oder aus 2) durch die Formel
\[
\cos y=\frac{(-a+b\cos2x)\sin2x}{\sin(D-x)}
\]
\noindent bestimmen. Für \(x\) erhält man stets einen reellen Wert.
Ergibt sich für \(\cos y\) ein Wert größer als 1, so ist der imaginäre
Werth von \(y\):
\[
y=i\log\mathrm{hyp}\{\cos y+\BareRoot{(\cos y^2-1)}\}.
\]
\noindent Bedeutet \(u\) eine exzentrische Anomalie und \(e\) die Exzentrizität, so ist
die entsprechende mittlere Anomalie
\[
\begin{aligned}
x-e\sin x\cos y+i\{&\log\mathrm{hyp}(\cos y+\BareRoot{(\cos y^2-1)})\\
&-e\cos x\BareRoot{(\cos y^2-1)}\}.
\end{aligned}
\]
\par\noindent\hspace*{\parindent}Sind
\[
a\cos(nM+A),\qquad a'\cos((n+1)M+A')
\]
\noindent zwei aufeinanderfolgende Glieder einer Reihe, die eine Funktion darstellt,
die unendlich groß wird, wenn \(a+b\cos2u=\cos(u+D)\) gilt, so ist
\[
\begin{gathered}
\mathrm{Limes}\,(A-A')=x-e\sin x\cos y\\
\mathrm{Limes}\,\frac a{a'}=\frac{\cos y+\BareRoot{(\cos y^2-1)}}{e\cos x\BareRoot{(\cos y^2-1)}},
\end{gathered}
\]
\noindent wobei \(c\) die Basis der hyperbolischen Logarithmen bezeichnet. Um die
Rechnung zu erleichtern, kann man noch \(\cos y=\frac1{\sin\zeta}\) setzen, woraus
\[
\mathrm{Limes}\,\frac a{a'}=\frac{\mathrm{cotang}\,\frac12\zeta}{c^{e\cos x\,\mathrm{cotang}\,\zeta}}
\]
\noindent folgt.
\par\noindent\hspace*{\parindent}[Man wird also, in Übereinstimmung mit den vorangehenden Notizen, für den Faktor
\(\lambda=\left(\frac1{\sin\zeta'}-\cos(M'-\varphi')\right)^{\frac32}\) die Werte annehmen,
die der Wurzel der Gleichung \(\lambda=0\) entsprechen:
\[
\varphi'=x-\frac{e\sin x}{\sin\zeta}=\mathrm{Limes}\,(A-A')
\]
\[
\begin{gathered}
\frac1{\sin\zeta'}=\cos\left(i\log\mathrm{hyp}\,\mathrm{Limes}\,\frac a{a'}\right)\\
\text{oder}\qquad \mathrm{cotang}\,\tfrac12\zeta'=\mathrm{Limes}\,\frac a{a'}\mathpunct{\cdot}\Biggr]
\end{gathered}
\]
\par\medskip\begin{center}\rule{4em}{.4pt}\end{center}
\endgroup

\clearpage
\endgroup

\clearpage
\begingroup
\fancyhead[L]{\small BEMERKUNGEN}
\GaussNewcommand{\headrulewidth}{0pt}
\SourceLeaf{607}
\needspace{6\baselineskip}
\pdfbookmark[1]{Bemerkungen zu den Störungen der Pallas}{de-pallas-bemerkungen}
\begin{center}\large BEMERKUNGEN.\end{center}
\begingroup
\GaussNewcommand{\BIntroJ}{\text{\mdseries\GaussWasy{88}}}
\GaussNewcommand{\BIntroP}{\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}}

\par\noindent\hspace*{\parindent}Von \textsc{Gauss}’ Untersuchungen über die Störungen der Pallas finden sich im Nachlass fast ausschließlich
numerische Rechnungen ohne erklärenden Text. Sie stehen auf einer großen Menge einzelner Zettel,
die im Archiv fünf Kapseln füllen. Die Berechnung der Oppositionen und den Vergleich mit den
Beobachtungen hat \textsc{Gauss} jedoch auch vielfach in seinen Handbüchern ausgeführt. Die große Menge des
Materials erschwerte die Sichtung erheblich. Schließlich gelang es jedoch, insbesondere durch das gleichzeitige
Studium des Briefwechsels, das Ganze in eine zusammenhängende Form zu bringen.

\par\noindent\hspace*{\parindent}Vorangestellt sind die Stellen aus dem Briefwechsel (S.~413—438), die den
historischen Verlauf der \textsc{Gauss}schen Untersuchungen deutlich machen. Über ihren Zusammenhang mit dem später
abgedruckten Text sei Folgendes bemerkt:

\medskip
\par\noindent\hspace*{\parindent}\textsc{Gauss} hatte während der Berechnung der Ceresstörungen den Plan gefasst, eine Tafel herzustellen,
die die Entwicklung der Störungsfunktion für alle bis dahin entdeckten kleinen Planeten
erleichtern sollte. Er schreibt darüber an \textsc{Olbers} am 3.~September sowie am 7.~und 29.~Oktober 1805. Auch findet
sich im Handbuch B\,e eine Reihe von Aufzeichnungen zur Methode, die \textsc{Gauss} hier anwenden wollte.
Die Tafel, bei deren Berechnung \textsc{Bessel} half, wurde fertiggestellt und ist im Nachlass vorhanden.
Da \textsc{Gauss} dann aber bei der Berechnung der Pallasstörungen andere Methoden anwandte,
kam sie nie zur Anwendung. Deshalb wurde auf ihren Abdruck verzichtet.

\par\noindent\hspace*{\parindent}Die Briefe an \textsc{Olbers} von Januar 1806 bis Oktober 1810 beziehen sich auf Vorarbeiten zur Berechnung
der Störungen, und zwar teils auf Untersuchungen darüber, wie genau sich die Beobachtungen
mit der Methode der kleinsten Quadrate darstellen lassen, teils auf die analytischen
Grundlagen für die Entwicklung der Störungsfunktion. Ende Oktober 1810 begann \textsc{Gauss} dann die erste Rechnung
zu den speziellen Störungen der Pallas (abgedruckt S.~473), auf die sich die Briefe vom
November 1810 beziehen. Der Brief an \textsc{Olbers} vom 13.~Dezember 1810 betrifft die zweite Rechnung der
speziellen Störungen (S.~483). Die Briefe von August und Oktober 1811 betreffen die erste Rechnung der allgemeinen
Störungen (S.~489). Im April 1812 begann \textsc{Gauss} die zweite Rechnung der allgemeinen Störungen,
die im Juli 1813 abgeschlossen wurde. Aus der Zeit von März 1812 bis Januar 1813 konnten neben dem Brief an
\textsc{Bessel} vom 5.~Mai 1812 nur die Briefe von \textsc{Olbers} an \textsc{Gauss} abgedruckt werden, da die entsprechenden Briefe
von \textsc{Gauss} an \textsc{Olbers} verloren gegangen sind. Dazu gehört auch der Brief,
in dem \textsc{Gauss} wie im genannten Brief an \textsc{Bessel} seine Entdeckung des rationalen Verhältnisses
der Umlaufzeiten von Pallas und Jupiter mitteilt. \textsc{Gauss} machte diese Entdeckung also erstmals vor der
Ausführung der zweiten Rechnung der allgemeinen Störungen im März oder Anfang April 1812 gemacht,
als er noch gar nicht mit dem kleinen Divisor \(18\BIntroJ-7\BIntroP\) gerechnet hatte. Es bleibt unklar (vgl. aber die
Ausführungen weiter unten auf S.~604), wie er das rationale Verhältnis in diesem Fall gefunden hat. Die Notizen,
\par\smallskip\noindent VII.\hfill 76\par
\noindent\SourceLeaf{608}die sich darüber im Nachlass fanden und auf S.~558 abgedruckt sind, stammen aus späterer Zeit, jedenfalls
\textls[120]{nach} der Ausführung von mindestens einem großen Teil der zweiten Rechnung.

\par\noindent\hspace*{\parindent}Besondere Sorgfalt verwandte \textsc{Gauss} auf den Vergleich seiner Ergebnisse mit den Beobachtungen
bzw. auf die Bestimmung der Normalelemente, die in Verbindung mit den berechneten Störungen die
Beobachtungen möglichst gut darstellten. So lässt sich sehr gut erkennen,
wie genau die Beobachtungen mit der Theorie übereinstimmen. Die Abweichungen zwischen beiden
hat \textsc{Gauss} meist schon selbst veröffentlicht (s.~Band VI). Man findet sie außerdem bei den Vergleichen
mit den Oppositionen und in den oben abgedruckten Briefstellen. Zusätzlich zu den im Anschluss an die Bestimmung
der Störungen oben abgedruckten Vergleichen mit den Oppositionen findet sich im Nachlass
eine sehr große Menge solcher Vergleiche, auch für spätere Oppositionen, teils mit Berücksichtigung
der Saturnstörungen, teils ohne sie, teils mit dem alten, teils mit einem verbesserten Wert der Jupitermasse.
Am vollständigsten ist ein Vergleich mit den ersten 10 bzw. 12 Oppositionen (1802 bis 1817) im Handbuch
Bf erhalten. Er ist nicht abgedruckt, weil er methodisch nichts Neues bietet und seine
Ergebnisse aus dem auf S.~430 abgedruckten Brief an \textsc{Olbers} hervorgehen. Diese Vergleiche mit den Oppositionen
hat \textsc{Gauss} sowohl für seine speziellen Störungen durchgeführt, deren Berechnung er noch bis 1816
fortgesetzt zu haben scheint, als auch für die allgemeinen Störungen. Bei der Berechnung der Störungsbeträge aus
den Ausdrücken für die allgemeinen Störungen haben ihm \textsc{Westphal}, \textsc{Encke} und \textsc{Nicolai} wesentliche
Hilfe geleistet. Dazu wurden, solange die Tafeln (S.~572) noch nicht fertig waren, Gruppen von Störungsgleichungen
je nach ihrer Größe auf kleinen Zetteln zusammengefasst und »Manipel« genannt. Jeder Manipel
(mit Ausnahme des letzten) enthielt zehn Störungsglieder. So lauten z.~B. die ersten Manipel für die
Länge des Perihels wie folgt:

\needspace{19\baselineskip}
\begin{center}\textit{Länge des Perihels.}\end{center}
\begingroup\small
\setlength{\arraycolsep}{3pt}
\begin{center}\textit{Manipel 1.}\end{center}
\[

\]
\endgroup
\begin{center}\textit{usw.}\end{center}

\par\noindent Für jeden Manipel wurden die einzelnen Störungsglieder berechnet und dann die Beträge der
Manipel addiert, um die Gesamtstörungen jedes Elements zu bestimmen. Spezielle Störungen für spätere
Jahre hat auch \textsc{Encke} berechnet, s.~Berliner Astronomisches Jahrbuch für 1837—38.

\par\noindent\hspace*{\parindent}Die erste Untersuchung zur Jupitermasse ist auf S.~561 abgedruckt. Der Verlauf von \textsc{Gauss}’ Arbeiten
daran ergibt sich aus dem Briefwechsel auf S.~424—429. Auffallend ist, wie genau \textsc{Gauss} den Wert
dieser Größe zuletzt im Brief an \textsc{Olbers} vom 24.~Juli 1816 mit \(\frac{1}{1030}\) angibt.

\par\noindent\hspace*{\parindent}Die Briefe zu den auf S.~572 abgedruckten Tafeln der Störungen durch Jupiter stammen aus der Zeit von
\SourceLeaf{609}Februar 1817 bis März 1818. Der erste Plan für eine solche Tafel wird bereits im Brief an \textsc{Olbers} vom
8.~April 1813 erwähnt, in welchem \textsc{Gauss} auch die Absicht ausspricht, die Störungen durch Saturn und
Mars berechnen zu lassen.

\par\noindent\hspace*{\parindent}Hinweise auf die Ausarbeitung seiner Methode, als deren Beginn wir die »Exposition d’une nouvelle méthode
etc.« ansehen müssen, finden sich in den Briefen vom 12.~Dezember 1813 und vom 25.~September
1814. Dass sie in der Absicht begonnen wurde, sich um den von der französischen Akademie ausgesetzten
Preis zu bewerben, geht schon daraus hervor, dass sie auf Französisch abgefasst wurde. Wie sich
dann die Hoffnungen der astronomischen Welt, der Preis möchte \textsc{Gauss} zufallen, durch lange Jahre hinzogen
und schließlich doch enttäuscht wurden, zeigt der Briefwechsel deutlich genug.
\endgroup
\endgroup

\begingroup
\fancyhead[L]{\small BEMERKUNGEN}
\GaussNewcommand{\headrulewidth}{0pt}
\par\noindent\hspace*{\parindent}Im Einzelnen ist Folgendes zu bemerken:

\par\noindent\hspace*{\parindent}Zu [I.]: Die Briefstellen sind nach den Originalen abgedruckt,
mit Ausnahme des ersten Briefes an \textsc{Olbers} vom 3. Januar 1806,
dessen Original sich auf der Pulkowaer Sternwarte befindet und von dem das
Archiv durch Vermittlung von Herrn C. \textsc{Schilling}-Bremen eine Kopie besitzt.
Zum Brief von \textsc{Hansen} an \textsc{Gauss} vom 7. Februar 1843 ist zu bemerken,
dass nicht \(\dfrac{p''}{p_1''\mu}\), sondern das Mittel
\(\frac12\left(\dfrac{p''}{p_1''\mu}+\dfrac{r''}{r_1''\mu}\right)\)
die letzterwähnte Zahl \(9{,}791\,4946_n\) ergibt, also nicht
\(\dfrac{p''}{p_1''\mu}\) mit \(\dfrac{p'''}{p_1'''\mu}\) übereinstimmt,
sondern dieses Mittel. Ich verdanke diese Mitteilung Herrn J. \textsc{Kramer},
der das Beispiel nachgerechnet hat.

\par\noindent\hspace*{\parindent}Zu [II.]: Von der »Exposition d'une nouvelle méthode« etc.
befinden sich im Nachlass zwei unvollendete Entwürfe, von denen nur der erste
das mitabgedruckte Motto trägt. Die ersten drei »Sections« unterscheiden sich
nicht wesentlich in beiden Entwürfen und sind (Seite 439--464) nach dem zweiten
Entwurf abgedruckt. Die »Quatrième Section« dagegen ist in beiden Entwürfen
gänzlich verschieden und darum nach beiden abgedruckt. Im ersten Entwurf bricht
sie inmitten eines Satzes ab. Bei den Manuskripten fand sich auf einem Zettel
folgende »L[\textsc{isting}] 1855 Aug. 18« unterzeichnete Bemerkung:
»Diese offenbar ganz druckfertige Abhandlung, welche sich in dem \((3+4)\)ten Bande
von \textsc{Crelles} Journal vorfand, scheint in's Jahr 1806 (spätestens) gesetzt
werden [zu] müssen, insofern die in der »Quatrième Section« enthaltene
Entwickelungsmethode nach \textsc{Gauss}' mündlichen Äusserungen früher als die von
\textsc{Fourier} gegebene vom Dec. 1806 niedergeschrieben war«, mit dem späteren Zusatz:
»\textls[120]{Jedoch} stellt die Stelle Art. 20 »pendant les années 1803 \ldots{} 1816«
die Zeit der Abfassung nach dem letztgenannten Jahre. Noch wäre nicht ohne Interesse,
dem Ursprung der zu Ende Art. 3 angeführten Constanten nachzuspüren.«

\par\noindent\hspace*{\parindent}Aus dem Briefwechsel geht aber hervor, dass jedenfalls der erste
Entwurf etwa 1815 zu setzen ist, der zweite, der den von \textsc{Listing} erwähnten
Gegenstand behandelt, also noch später. \textsc{Gauss} mündliche Äußerungen können sich
nur darauf beziehen, dass er diese Untersuchungen überhaupt schon durchgeführt
eventuell an anderer Stelle aufgezeichnet hatte. Von befreundeter Seite erhielt
ich einige interessante Mitteilungen über den \textsc{Gauss}schen Konvergenzbeweis,
von denen ich hier nur erwähnen kann, dass \textsc{Poissons} analoger Beweis bereits
1815 im Bulletin der Société philomatique p. 90 im Auszug erschienen ist.
Es wäre nicht unmöglich, dass \textsc{Gauss} diesen Auszug bei der Abfassung des zweiten
Entwurfs gekannt hat und vielleicht gerade dadurch zum Niederschreiben des von ihm
früher gefundenen Beweises veranlasst wurde. \textsc{Gauss} scheint, wie schon erwähnt,
die Ausarbeitung der »Exposition« in der Absicht unternommen zu haben, sie für den
von der Pariser Akademie auf die Störungen der Pallas ausgesetzten Preis
einzusenden, dessen Verteilung schließlich bis zum Jahr 1816 hinausgeschoben
worden war (vgl. auch den Brief an \textsc{Olbers} vom 8. Januar 1816, S. 427).
\endgroup

\begingroup
\fancyhead[L]{\small BEMERKUNGEN}
\GaussNewcommand{\headrulewidth}{0pt}
\par\noindent\hspace*{\parindent}Zu [III.]--[IV.]: Die Rechnungen zu den speziellen Störungen finden sich
zum größten Teil auf Blättern, zum kleineren in Handbüchern. Der gesamte Text
und zum Teil auch die Zahlen haben ergänzt werden müssen. Den Originalen sind
entnommen: S. 473--474 die Formeln, die sich auf den zur zweiten
\par\smallskip\noindent\hfill 76\textsuperscript{*}\par
\noindent\SourceLeaf{610}Rechnung der speziellen Störungen gehörigen Blättern finden,
S. 475--482 mit wenigen Ausnahmen die Zahlen, die teils auf Blättern, teils in
zwei Handbüchern (B\,c und B\,d) verstreut stehen und teilweise ergänzt wurden.
Die Zahlen der zweiten Rechnung, Seite 483--488, finden sich ohne Text,
aber zusammenhängend, in einem Konvolut von Blättern.

\par\noindent\hspace*{\parindent}Zu [V.]: Die Notizen [1.]--[3.] und [5.] mussten vollständig frei bearbeitet
werden, da im Nachlass gar keine Angabe über die Rechnungsmethode vorhanden
ist, sondern nur die Blätter mit den Rechnungen, nach deren Entzifferung erst die
Methode klargelegt werden konnte. Der Herausgeber wurde hierbei unterstützt durch
einzelne Vorarbeiten von \textsc{Schering} und \textsc{Schur}, welche bereits einige Blätter
entziffert und die Bedeutung einiger Zahlen angegeben hatten. Aus einigen
Aufzeichnungen \textsc{Scherings} ließ sich auch erkennen, dass dieser sich vielleicht
den größten Teil der Rechnungen klargelegt hatte. Leider waren aber diese
Aufzeichnungen zu unvollständig, um bei der Bearbeitung benutzt werden zu können.
Das Rechnungsbeispiel [4.], das in einem Handbuch steht und mit nur unwesentlichen
Änderungen abgedruckt ist, diente als Anhaltspunkt. Die Bearbeitung ist so gehalten,
dass sie sich an die »Theoria interpolationis« Bd. III S. 265, anschließt, da
dieses wahrscheinlich der von \textsc{Gauss} zunächst eingeschlagene Weg ist.
Die interessante Untersuchung in der »Quatrième Section« der »Exposition«, S. 465
kommt also hier gar nicht zur Geltung. Ihr Zusammenhang mit der numerischen
Rechnung liegt aber auf der Hand, wenn die Integrationen zur Bestimmung der
Koeffizienten der Reihen durch mechanische Quadratur ausgeführt werden.

\par\noindent\hspace*{\parindent}Von den numerischen Werten der Notiz [6.] wurden die der Seiten 507--508
nach langem Suchen in einem Heftchen Schedae (A\,n) gefunden, die der Seiten 509--513
stehen auf einzelnen Blättern. Sie mussten mehrfach ergänzt werden. In den Tafeln
für \(T\), \(V\), \(W\), S. 509--511 fehlen einige Werte, auf deren Ergänzung verzichtet wurde.
Die Berechnung der Störungen selbst, Notiz [7.]--[12.], und der Vergleich mit
den Oppositionen, Notiz [13.], stehen auf einzelnen Blättern. Es wurde nur so viel
abgedruckt, wie nötig erschien, um eine lückenlose Darstellung zu erhalten.

\par\noindent\hspace*{\parindent}Auf einem der Blätter, welche die Integration der Störungen der Epoche
\(\varepsilon\) enthalten, findet sich folgende kleine Rechnung, wobei die erste der
angegebenen Zahlen die mittlere Bewegung der Pallas ist:
\begingroup
\GaussNewcommand{\BNoteJ}{\text{\mdseries\GaussWasy{88}}}
\GaussNewcommand{\BNoteP}{\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}}
\[
\begin{gathered}
\mathit{769\overset{\prime\prime}{,}202079}\\[3pt]
\textit{das 7-Fache}=\mathit{5384\overset{\prime\prime}{,}414553}\\[3pt]
\underline{\mathit{18}\ \textit{m.\,m.}\ \BNoteJ=\mathit{5384{,}392272}}\\[3pt]
\mathit{18}\BNoteJ-\mathit{7}\BNoteP=-\mathit{0{,}022281}\\[3pt]
\BNoteJ\ \textit{sider. an einem Tag}\ \mathit{299\overset{\prime\prime}{,}132904}.
\end{gathered}
\]
\endgroup
\par\noindent Es scheint dies das Einzige zu sein, was auf den ersten Schritt der
\textsc{Gauss}schen Entdeckung der Rationalität beider Umlaufzeiten hinweist. Daraus
lässt sich aber weiter nichts schließen, als dass er eben die Größe \(18n'-7n\)
als äußerst klein gefunden hatte.

\par\noindent\hspace*{\parindent}Die Werte der Pallaselemente, die zugrunde liegen, S. 508, hat
\textsc{Gauss} im Laufe der Rechnung zum Teil etwas verändert angenommen. So hat er
z. B. bei den Integrationen \(\tilde\omega-\AscendingNode=308^0\ 29'\ 23''\).
Einige kleinere Rechenfehler sind verbessert. Eine Kontrolle der Rechnung ist
aber wegen der ungeheuren damit verbundenen Arbeit nicht vorgenommen worden.
\textsc{Gauss} scheint diese erste Rechnung der allgemeinen Störungen mit geringerer
Sorgfalt ausgeführt zu haben.
\clearpage
\endgroup

\clearpage
\begingroup
\fancyhead[L]{\small BEMERKUNGEN}
\GaussNewcommand{\headrulewidth}{0pt}
\begingroup
\GaussNewcommand{\BJournalDay}[1]{{\upshape#1}}
\par\noindent\hspace*{\parindent}Zu [VI.]: Im April 1812 begann \textsc{Gauss} die zweite Rechnung der
allgemeinen Störungen; über den Umfang der einzelnen Rechnungen und die dazu
gebrauchte Zeit hat \textsc{Gauss} die folgenden tagebuchartigen Notizen auf einem
Zettel geführt, welche, ihres speziellen Interesses wegen, möglichst getreu nach
dem Original mit Fortlassung nur weniger Zahlen hier abgedruckt sind; die Zeichen
\BJournalDay{☾}, \BJournalDay{♂}, \BJournalDay{☿}, \BJournalDay{♃},
\BJournalDay{♀}, \BJournalDay{♄}, \BJournalDay{☉} be\SourceLeaf{611}deuten, wie üblich, die
Wochentage Montag, Dienstag etc.; durch sie war es möglich, das Jahr zweifellos
festzustellen; die Angaben »fertig Aug. 15« etc. geben nicht das Datum der
wirklichen Vollendung an, sondern den Zeitpunkt, bis zu welchem nach
Vorausberechnung jedes Mal der Abschluss der Entwicklung der Störungsfunktion
zu erwarten war.

\begin{center}\textit{Journal über die Rechnungen an den Pallasstörungen.}\end{center}
\begingroup\small\itshape
\noindent [1812]
\begin{center}
\begin{tabular}{@{}cll@{}}
\BJournalDay{☉}&April 5.&Präparation der Jupitersörter\\
\BJournalDay{☿}&April 8.&Präparation der Pallasörter\\
\BJournalDay{♃}&April 9.&Tableau für \(\mathit{240}^0\)\\
\multicolumn{3}{@{}l@{}}{\(\left.\begin{array}{cl}
\text{\BJournalDay{♄}}&\textit{April 11.}\\
\text{\BJournalDay{☉}}&\textit{April 12.}\\
\text{\BJournalDay{☾}}&\textit{April 13.}
\end{array}\right\}\ \textit{Interpolation für}\ T,\ V,\ W\)}\\
\BJournalDay{♂}&April 14.&Tableau für \(\mathit{255}^0\)\\
\multicolumn{3}{@{}l@{}}{\(\left.\begin{array}{cl}
\text{\BJournalDay{☿}}&\textit{April 15.}\\
\text{\BJournalDay{♃}}&\textit{April 16.}\\
\text{\BJournalDay{♀}}&\textit{April 17.}
\end{array}\right\}\ \textit{Interpolation für}\ T,\ V,\ W\)}\\
\BJournalDay{♄}&April 18.&\begin{tabular}[t]{@{}l@{}}Für die 22 übrigen Tableaus das\\\quad Netz gezogen.\end{tabular}\\
\BJournalDay{☉}&April 19.&\begin{tabular}[t]{@{}l@{}}Für dieselben die Winkelargumente.\\\quad 6336 Z[iffern].\end{tabular}
\end{tabular}
\end{center}
\noindent\BJournalDay{☾} April 20.—\BJournalDay{☉} April 26.\nobreak\hspace{.2em}\mbox{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}\hfill 12672 Z.\par
\noindent\BJournalDay{☾} April 27.\nobreak\hspace{.2em}\mbox{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}\hfill 1728 Z.\par
\noindent\BJournalDay{♂} April 28.\nobreak\hspace{.2em}\mbox{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}\hfill 2592 Zif.\par
\noindent\BJournalDay{☿} April 29.\nobreak\hspace{.2em}\mbox{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}\hfill 3168 Zif.\par
\noindent\BJournalDay{♃} April 30.\nobreak\hspace{.2em}\mbox{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}\hfill 2592\par
\[
\underbrace{
}_{\textstyle\textit{67536 [Ziffern] in 26 Tagen}}
\]
\begin{center}2598\qquad in 1 Tage\par\smallskip\rule{.25\linewidth}{.3pt}\end{center}
\noindent Das Ganze wird betragen:
\begin{center}
%
\end{center}
\noindent\hangindent=4em\hangafter=1 Jul. 20. Der Erste Anfang mit Störung des Logarithmen der halben grossen Axe.\par
\begin{center}
Diese vollendet Aug. 10. \BJournalDay{☾}\par
In 21 Tagen\qquad 51040 Ziffern\par\smallskip
\rule{.25\linewidth}{.3pt}\par\smallskip
Knoten, Neigung und Excentricität vollendet den\par
25. Novemb. \BJournalDay{☿}\par
107 Tage circa 140000 Ziffern.
\end{center}
\endgroup
\clearpage
\endgroup

\clearpage
\begingroup
\fancyhead[L]{\small BEMERKUNGEN}
\GaussNewcommand{\headrulewidth}{0pt}
\begingroup
\GaussNewcommand{\BVIJ}{\text{\mdseries\GaussWasy{88}}}
\GaussNewcommand{\BVIP}{\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}}
\GaussNewcommand{\BVIsin}{\mathop{\mathit{sin}}}
\par\noindent\hspace*{\parindent}Wirklich vollendet wurde die ganze Rechnung im Juli 1813; s. Brief an
\textsc{Olbers} S. 422.

\par\noindent\hspace*{\parindent}Die Seite 529 abgedruckten Elementensysteme, sowie die Berechnung der
Lage der Bahnen gegeneinander stehen im Handbuch Bc, ebenso wie die »Präparation
der Jupiters- und Pallasörter«, d. h. die ebenfalls S. 529 erwähnte Berechnung
der Koordinaten \(r\), \(v\); \(r'\), \(w'\), \(\beta'\), \(v'\).
Die weitere Rechnung ist vollständig auf einer großen Zahl einzelner Blätter
ausgeführt, denen die Zahlen der Tafeln Seite 530--541, sowie die der
Rechnungsbeispiele für das Argument \(5M'-2M\), Seite 542, 545, 548, 550, 552
entnommen sind. Die schließlichen Resultate für die Störungen, Seite 543--545,
546--547, 548--549, 550--552 (nur \(\delta\log a\)), 553--554, 555--556,
stehen wieder in dem erwähnten Handbuch; nur die Koeffizienten von
\(\delta\int n\,\mathrm{d}t\) haben aus Blättern entnommen werden müssen.
Bei dem Ausdruck für \(\delta\tilde\omega\), Seite 547, sind leider aus Versehen
einige Glieder vergessen worden, die darum hier noch angeführt werden sollen, nämlich:
\[

\]

\par\noindent\hspace*{\parindent}Die numerischen Werte von Notiz [9.], S. 557, stehen auf den einzelnen
Blättern zwischen den Integrationen für die übrigen Gleichungen; zum Teil
mussten sie ergänzt werden.

\par\noindent\hspace*{\parindent}Besonderes Interesse wird die Notiz [10.] beanspruchen; sie ist aus
einigen ganz kurzen Notizen auf zwei unscheinbaren Zettelchen zusammengestellt,
von denen der eine aus einem Konvolut von losen Zetteln
\SourceLeaf{614}stammt, die nach \textsc{Gauss}’ Tod sich in seinem Papierkorb vorgefunden haben sollen.
Wenn auch das Aussehen dieses Zettels eine derartige Herkunft wahrscheinlich
macht, so ist doch mit Rücksicht auf den Inhalt kaum anzunehmen, dass er kurz
vor \textsc{Gauss}’ Tod in den Papierkorb geworfen wurde; bei den wiederholten
Durchsichten des Nachlasses hat es sich naturgemäß nicht ganz vermeiden lassen,
dass die ursprüngliche Ordnung der einzelnen aufgefundenen Zettel verändert wurde.
Aus welcher Zeit die beiden Zettel stammen, dürfte kaum sicher festzustellen
sein; nach Ausweis des vorstehend abgedruckten »Journal über die Rechnungen an
den Pallasstörungen« konnte \textsc{Gauss} erst in der Zeit zwischen dem 20. Juli
und 10. August 1812 zur Kenntnis des numerischen Werts des Koeffizienten
\(\alpha\) (S. 558) gelangt sein, also nach Verfassung des Briefes an
\textsc{Bessel}, S. 422, aber vor Abfassung des Passus in der »Exposition«, S. 472.
Für die Annahme einer späteren Entstehungszeit beider Zettel spricht vielleicht
der Umstand, dass \textsc{Gauss} bei Entnahme der numerischen Werte aus seinen
früheren Rechnungen ein Versehen begangen hat, indem er die Konstante \(A\)
unrichtig ansetzte, nämlich
\[
A=198^0\,39'\,8'',
\]
\noindent womit er findet
\[
\begin{aligned}
U&=324^0\,15'\,57''\\
\log C&=4{,}26300
\end{aligned}
\]
\noindent und für die Periode
\[
1026{,}17\ \text{Pallasumläufe}=399{,}07\ \text{Jupitersumläufe}.
\]

\par\noindent\hspace*{\parindent}Die Grenzen, zwischen denen \(n\) und \(u\) oszillieren (S. 559), hat
\textsc{Gauss} nicht berechnet, mit dem obigen Wert von \(A\) würde folgen:
\[
\begin{array}{ccccc@{\ }l}
\text{für}&\text{die}&\text{Grenzen}&\text{von}&n:&\dfrac{18}{7}n'\pm0\overset{\prime\prime}{,}07219\\[3pt]
\text{»}&\text{»}&\text{»}&\text{»}&u:&\pm37^0\,35'.
\end{array}
\]
\noindent Beim Abdruck sind die verbesserten Werte eingesetzt worden. Der Unterschied
ist recht beträchtlich; man muss aber bedenken, dass das ganze Resultat sehr
prekär ist, weil der Wert von \(\mu\) und damit der von \(C\) sehr unsicher zu bestimmen ist.

\par\noindent\hspace*{\parindent}In den Originalen befinden sich nur die Gleichungen Seite 558, Zeile 4,
6, 14 von oben und 8, 6, 5, 4, 3 von unten, Seite 559, Zeile 5, sowie die numerischen
Werte von \(\alpha\), \(A\), \(18\BVIJ-7\BVIP\), \(U\), \(14\alpha\), \(\mu\)
und die Notiz »\textit{1026,17 Pallasumläufe, 399,07 Jupitersumläufe}«.

\par\noindent\hspace*{\parindent}Die Untersuchungen über die Berechnung der Argumente mit Berücksichtigung
der großen Gleichung, Notiz [11.], finden sich größtenteils auf Blättern,
sonst im Handbuch Bc; den Blättern sind jedoch nur die Ausdrücke \(\mathrm{f}(u)\)
und \(\mathrm{F}(u)\), Seite 559, und dem Handbuch die beiden Relationen 1) und 3)
entnommen. Die Bearbeitung musste auch hier sehr frei gehalten werden, da aus den
verschiedenen vorhandenen Rechnungen nicht ersichtlich ist, welche Methode
\textsc{Gauss} schließlich als zweckmäßigste angesehen haben mochte. Die ausführliche
Hilfstafel, die Seite 560 erwähnt ist, steht im Handbuch Bc; ihr Abdruck erschien
unnötig. Die numerischen Werte zur Vergleichung mit den Oppositionen Seite 560
stehen ebenfalls verstreut im Handbuch Bc; die Störungsbeträge sind hier nach den
oben erwähnten Manipeln berechnet, wobei \textsc{Gauss} von \textsc{Wachter} unterstützt
wurde. Es finden sich aber nur die Rechnungen für die vier S. 560 behandelten Elemente vor.

\par\noindent\hspace*{\parindent}Die Notiz [12.], Seite 561 infolge eines Versehens mit [11.] bezeichnet,
enthält die Vergleichung mit den ersten neun Oppositionen, die \textsc{Gauss} in
seinem Brief an \textsc{Bessel} vom 21. März 1843 (S. 438) erwähnt; auch sie ist auf
Blättern ausgeführt, denen nur die Zahlen entnommen werden konnten; auf diesen
Blättern hat \textsc{Gauss} später noch einige Zahlen hinzugefügt, die sich auf
die zehnte Opposition beziehen. Außer
\SourceLeaf{615}diesen hier abgedruckten finden sich, wie bereits eingangs dieser Bemerkungen
erwähnt, noch sehr viele weitere Vergleichungen, auch mit späteren Oppositionen.
\par
\endgroup
\clearpage
\endgroup

\clearpage
\begingroup
\fancyhead[L]{\small BEMERKUNGEN}
\GaussNewcommand{\headrulewidth}{0pt}
\par\noindent\hspace*{\parindent}Zu [VII.]: Die Briefstellen sind nach den Originalen abgedruckt.
Notiz [2.] stammt vollständig vom Bearbeiter. Die außerordentlich umfangreichen
Rechnungen zu diesen Tafeln (vgl. S. 429) und die fertige Tafel selbst bilden
ein Konvolut aus sorgfältig geordneten Blättern. Viele davon stammen
aus anderer Hand als der von \textsc{Gauss}, nämlich von \textsc{Encke} und \textsc{Westphal}.

\par\noindent\hspace*{\parindent}Zu [VIII.]: Über die Störungen der Pallas durch Saturn enthält der
Nachlass nichts von \textsc{Gauss}' Hand. Er enthält nur die Originalbriefe von
\textsc{Nicolai} an \textsc{Gauss} sowie einige Blätter von \textsc{Nicolai}s Hand.
Diesen Blättern entstammen die Gleichungen 1) und 2) der Notiz [1.]. Der
übrige Inhalt dieser Notiz wurde ergänzt. Die betreffenden Briefstellen
sind in den Notizen [2.]--[6.] abgedruckt. Die Ergebnisse der Störungsrechnung stehen auf
einzelnen Blättern, die ursprünglich den Briefen \textsc{Nicolai}s beilagen
und jetzt im Nachlass in die Kapseln mit den Pallasstörungen eingeordnet sind.
Diese Ergebnisse sind in etwas anderer Reihenfolge abgedruckt als
auf den Originalblättern. Dort sind sie in Manipel geordnet. Für den
Abdruck wurde ihre ursprüngliche natürliche Reihenfolge gewählt.

\par\noindent\hspace*{\parindent}Die ganze Rechnung dieser Störungen ist in \textsc{Nicolai}s Nachlass
an der Großherzoglichen Sternwarte in Heidelberg erhalten. Herr
\textsc{Valentiner} hat sie dem Unterzeichneten freundlicherweise zur
Einsicht überlassen. Sie trägt die Unterschrift »Geendigt den
20\textsuperscript{ten} April 1814.« Vielleicht dürfen wir auf ihre etwas ausführlichere
Veröffentlichung von anderer Seite hoffen. In \textsc{Gauss}' Werken wäre sie wohl kaum angebracht gewesen.
Übrigens hat \textsc{Nicolai} zwei Rechnungen der
Saturnstörungen ausgeführt. Die erste bezog sich nur auf die Hauptgleichungen.
Ihre Ergebnisse sind ebenfalls im Nachlass vorhanden. Die entsprechenden
Briefe von \textsc{Gauss} an \textsc{Nicolai} scheinen verloren zu sein. Jedenfalls
teilte mir Herr \textsc{Valentiner} mit, dass sich in \textsc{Nicolai}s Nachlass nur
eine Reihe von Briefen von \textsc{Gauss} aus späterer Zeit (von 1819 an) findet,
die Herr \textsc{Valentiner} herausgegeben hat (Briefe von C. F.
\textsc{Gauss} an B. \textsc{Nicolai}, Karlsruhe 1877). Die Briefe von \textsc{Nicolai}
an \textsc{Gauss} scheinen vollständig erhalten zu sein. Ihre Veröffentlichung
steht noch aus.

\par\noindent\hspace*{\parindent}Zu [IX.]: Die Formeln und Zahlen der Notiz [1.] finden sich teils im
Handbuch Bc, teils auf Blättern, teils in einem Heft mit dem Titel »Astronomische Rechnungen;
Angefangen im März 1814«, das sonst andere Gegenstände enthält
und daher im Nachlass unter »Beobachtungen und Rechnungen« eingeordnet ist.
Die Zahlen der Notizen [2.]--[3.] stammen aus Rechnungen, die \textsc{Gauss} auf einzelnen Blättern
führte und nicht abschloss. Die Notiz [4.]
stammt vom Bearbeiter. [5.]--[6.] stammen aus dem erwähnten Heft »Astronomische Rechnungen«,
einzelne Beziehungen der Notiz [5.] auch von einem losen Blatt. [7.] stammt schließlich
aus dem Handbuch Be, wo auf den abgedruckten Text noch ein Rechenbeispiel
(für \(M=165^0\)) folgt.

\par\noindent\hspace*{\parindent}Die Notizen [4.]--[7.] betreffen einen sehr interessanten
Kunstgriff zur Entwicklung der Störungsfunktion. \textsc{Gauss} hat ihn
schließlich aufgegeben, weil er offenbar keine wesentliche Einsparung
beim numerischen Rechnen bringt. Nach dieser
Methode hat \textsc{Gauss} außer den abgedruckten Werten für \(M=30^0\) nur noch
die für \(M=15^0\) und \(45^0\) berechnet.

\medskip
\par\noindent\hspace*{\parindent}Man sieht, dass \textsc{Gauss} das gewaltige Problem, die
Pallasstörungen innerhalb der Genauigkeitsgrenze der Beobachtungen zu berechnen, fast ganz
gelöst hat. Auch heute würde sich ein Astronom nur ungern daran wagen.
Es fehlen nur wenige Störungsgleichungen für den Mars.
Umso mehr war zu bedauern, dass diese Arbeit bis heute
unbekannt geblieben ist. Wie aus den letzten abgedruckten Briefstellen
hervorgeht, hat auch \textsc{Gauss} selbst dies lebhaft empfunden.

\par\noindent\hspace*{\parindent}Sehr auffällig ist, dass \textsc{Gauss} in seinem wissenschaftlichen
Tagebuch (oder Notizenjournal, wie er es selbst nennt), das von Herrn
F. \textsc{Klein} in der »Festschrift zur Feier des 150jährigen Bestehens der K. Ge%
\SourceLeaf{616}sellschaft der Wissenschaften zu Göttingen«, 1901 herausgegeben
worden ist, diese Untersuchung kein einziges Mal erwähnt.
Über die Jahre 1802--1804 steht im Tagebuch die Bemerkung: »\textit{Annis
insequentibus 1802, 1803, 1804 occupationes astronomicae maximam otii partem
abstulerunt, calculi imprimis circa planetarum novorum theoriam instituti.
Unde evenit, quod hisce annis catalogus hicce neglectus est} \mbox{.\ .\ .\ .\ .\ .\ .}«
In diese Jahre fallen \textsc{Gauss}' Arbeiten zum Zweikörperproblem
(zur Vorbereitung der Theoria motus) und zu den Störungen der Ceres. Merkwürdig
ist, dass \textsc{Gauss}' Beschäftigung mit astronomischen Rechnungen
stets dazu führte, dass er die Führung des Tagebuchs unterbrach. Denn auch
im Jahre 1810, als \textsc{Gauss} begann, sich mit der Pallas zu beschäftigen,
beginnt eine große Lücke. Am 29. Februar 1812 schreibt er dann: »\textit{Catalogum
praecedentem per fata iniqua iterum interruptum initio anni 1812 resumimus}
\mbox{.\ .\ .\ .\ .}« Er erwähnt dann, dass er den »zweiten« Beweis
des Fundamentalsatzes der Algebra wiedergefunden habe. Er hatte ihn im November 1811 gefunden,
dann aber zum Teil wieder vergessen, da er nichts
aufgezeichnet hatte. Zwischen dieser und der nächsten Notiz vom 26. September
1812, die sich auf die Anziehung eines Ellipsoids bezieht, liegt die
Entdeckung der Rationalität der mittleren Bewegungen von Pallas und Jupiter.
Auch über sie schweigt das Tagebuch vollständig.

\par\noindent\hspace*{\parindent}Dass die \textsc{Gauss}schen Untersuchungen über die Störungen der Pallas
noch heute wertvolles Material liefern, liegt auf der Hand. Die Reduktion
der Störungsausdrücke auf die heutige Epoche ist
sehr wünschenswert.
\par\nobreak\noindent\hfill\textsc{Brendel}.\par
\nobreak\vspace{3pt}\noindent\makebox[\linewidth]{\rule{.24\linewidth}{.4pt}}\par
\clearpage
\endgroup

\clearpage
\begingroup
\fancyhead[L]{\small THEORIE DER BEWEGUNG DES MONDES.}
\GaussNewcommand{\headrulewidth}{0pt}
\clearpage
\pdfbookmark[0]{Theorie der Bewegung des Mondes}{de-div-617-0}\hypertarget{de-div-617-0}{}\zlabel{de-div-617-0}\SourceLeaf{617}
\begin{center}
\vspace*{.15\textheight}
{\Large\bfseries THEORIE DER BEWEGUNG DES MONDES.\par}
\end{center}
\vspace{.28\textheight}
\par\noindent\hfill 77\textsuperscript{*}\par

\clearpage
\SourceLeaf{619}
\begin{center}
{\large NACHLASS.\par}
\bigskip
{\Large\bfseries THEORIE DER BEWEGUNG DES MONDES.\par}
\bigskip
ERSTER ABSCHNITT.
\medskip

\textit{Fundamentalgleichungen für die Bewegung des Mondes.}
\bigskip

{\large Vorerinnerung.\par}
\end{center}

\par\noindent\hspace*{\parindent}Von den Kräften, die auf die Bewegung des Mondes Einfluss haben, betrachten
wir hier nur die Anziehungskräfte der Erde, der Sonne und des Mondes, welche
wir als in den Schwerpunkten dieser Weltkörper vereinigt ansehen. In der
Tat sind die Wirkungen der übrigen Planeten so außerordentlich klein, dass
sie auch den allerfeinsten Beobachtungen gänzlich entgehen; die sphäroidische
Gestalt der Erde, wodurch die letztere Voraussetzung modifiziert wird, bringt
auch nur ein paar Gleichungen von wenigen Sekunden hervor. Zudem ist es
nicht schwer, auch von diesen Umständen Rechnung zu tragen, sobald die
Bewegung des Mondes einmal ohne dieselben erörtert ist.

\par\noindent\hspace*{\parindent}Wir werden ausserdem die Bewegung der Erde um die Sonne als elliptisch
annehmen, und die Störungen derselben, durch den Mond und die Planeten,
beiseitesetzen. Wir betrachten mithin auch die Bahn der Erde um die Sonne als
in einer unveränderlichen (d. i. sich selbst beständig parallel bleibenden)
Ebene, und vernachlässigen sowohl die allmähliche Verschiebung
\SourceLeaf{620}dieser Ebene selbst, welches die Einwirkung der Planeten hervorbringt,
als die periodischen Ausbeugungen der Erde von derselben, die eine Folge der
Perturbationen der Planeten und des Mondes zugleich sind. Denn alle diese
Umstände erzeugen in der Bewegung des Mondes um die Erde Modifikationen, die
für sich unmerklich sind, und ganz füglich einer eigenen Untersuchung
aufgespart werden können.

\par\noindent\hspace*{\parindent}Zur Aufsuchung der Fundamentalgleichungen beziehen wir zuvörderst die
Orte des Mondes, der Erde und der Sonne im Weltraum auf drei unveränderliche
Ebenen, die sich in einem ganz willkürlichen oder vielmehr unbestimmt
bleibenden Punkt des Weltraums unter rechten Winkeln schneiden. Die eine
dieser Ebenen legen wir der Ekliptik parallel und bezeichnen die Entfernungen
des Mondes, der Erde und der Sonne von derselben zu jeder Zeit \(t\) durch
\(z,z',z''\) resp.; diese Abstände betrachten wir als positiv auf der Seite, wo
der Nordpol der Ekliptik liegt, als negativ auf der entgegengesetzten. Die
zweite Ebene legen wir senkrecht auf die vorige, so, dass die
Durchschnittslinie durch den Punkt der Himmelskugel geht, wo der Frühlingspunkt
zu irgendeiner bestimmten Zeit \(T\) ist; die Abstände des Mondes, der Erde und
der Sonne von dieser Ebene, positiv auf der Seite genommen, wo der
Sommersonnenwendepunkt liegt, bezeichnen wir mit \(y,y',y''\). Endlich wird die
dritte Ebene senkrecht auf die beiden vorigen sein, und ihre Durchschnittslinie
mit der ersten durch den Sommersonnenwendepunkt gehen; die Abstände des
Mondes, der Erde und der Sonne von derselben sehen wir auf der Seite des
Frühlingsnachtgleichepunkts als positiv, auf der entgegengesetzten als negativ
an und heißen sie \(x,x',x''\).

\par\noindent\hspace*{\parindent}Nennen wir nunmehr die Abstände der Erde von der Sonne, des Mondes von der
Sonne, des Mondes von der Erde resp. \(R,R',R''\), und die Massen des Mondes, der
Erde und der Sonne resp. \(m,m',m''\), so geben die bekannten Grundsätze der
Dynamik folgende sechs Fundamentalgleichungen
\[
\begin{aligned}
0&=\frac{\mathrm{dd}x}{\mathrm{d}t^2}
  +\frac{m'(x-x')}{R''^3}+\frac{m''(x-x'')}{R'^3}\\[4pt]
0&=\frac{\mathrm{dd}y}{\mathrm{d}t^2}
  +\frac{m'(y-y')}{R''^3}+\frac{m''(x-x'')}{R'^3}\\[4pt]
0&=\frac{\mathrm{dd}z}{\mathrm{d}t^2}
  +\frac{m'(z-z')}{R''^3}+\frac{m''(z-z'')}{R'^3}
\end{aligned}
\]
\SourceLeaf{621}
\[
\begin{aligned}
0&=\frac{\mathrm{dd}x'}{\mathrm{d}t^2}
  +\frac{m(x'-x)}{R''^3}+\frac{m''(x'-x'')}{R^3}\\[4pt]
0&=\frac{\mathrm{dd}y'}{\mathrm{d}t^2}
  +\frac{m(y'-y)}{R''^3}+\frac{m''(y'-y'')}{R^3}\\[4pt]
0&=\frac{\mathrm{dd}z'}{\mathrm{d}t^2}
  +\frac{m(z'-z)}{R''^3}+\frac{m''(z'-z'')}{R^3}
  \mathpunct{\raisebox{.4ex}{.}}
\end{aligned}
\]
\clearpage
\endgroup

\clearpage
\begingroup
\fancyhead[L]{\small THEORIE DER BEWEGUNG DES MONDES.}
\GaussNewcommand{\headrulewidth}{0pt}
\par\noindent Hieraus folgt
\[
\begin{aligned}
0&=\frac{\mathrm{dd}(x-x')}{\mathrm{d}t^2}
  +\frac{(m+m')(x-x')}{R''^3}\\
 &\qquad+m''\left\{\frac{x-x'}{R'^3}
  -(x''-x')\left(\frac{1}{R'^3}-\frac{1}{R^3}\right)\right\}\\[5pt]
0&=\frac{\mathrm{dd}(y-y')}{\mathrm{d}t^2}
  +\frac{(m+m')(y-y')}{R''^3}\\
 &\qquad+m''\left\{\frac{y-y'}{R'^3}
  -(y''-y')\left(\frac{1}{R'^3}-\frac{1}{R^3}\right)\right\}\\[5pt]
0&=\frac{\mathrm{dd}(z-z')}{\mathrm{d}t^2}
  +\frac{(m+m')(z-z')}{R''^3}\\
 &\qquad+m''\left\{\frac{z-z'}{R'^3}
  -(z''-z')\left(\frac{1}{R'^3}-\frac{1}{R^3}\right)\right\}
  \mathpunct{\raisebox{.4ex}{.}}
\end{aligned}
\]

\par\noindent\hspace*{\parindent}Endlich bezeichnen wir Länge des Mondes und der Sonne, vom Mittelpunkt
der Erde gesehen und vom Frühlingsnachtgleichepunkt zur Zeit \(T\)
gezählt, durch \(v\), \(V\), Breite des Mondes durch \(\beta\), und setzen
\(\operatorname{tang}\beta=\theta\), \(R''\cos\beta=r\), \(\frac{1}{r}=p\). Aus
diesen Voraussetzungen folgt leicht
\[
\begin{array}{lll}
x-x'=r\cos v=\dfrac{\cos v}{p},&
y-y'=\dfrac{\sin v}{p},&z-z'=\dfrac{\theta}{p}\\[5pt]
x''-x'=R\cos V,&y''-y'=R\sin V,&
\end{array}
\]
\noindent\(z''-z'=0\) (weil wir die Breite der Sonne \(=0\) voraussetzen).

\par\noindent\hspace*{\parindent}Durch Substitution dieser Werte in obigen Gleichungen erhalten wir
folgende neue:
\[
\begin{aligned}
0&=-\frac{\cos v\, .\,\mathrm{dd}p}{pp\,\mathrm{d}t^2}
  +\frac{2\cos v\, .\,\mathrm{d}p^2}{p^3\mathrm{d}t^2}
  +\frac{2\sin v\, .\,\mathrm{d}p\mathrm{d}v}{pp\,\mathrm{d}t^2}\\
 &\qquad-\frac{\sin v\, .\,\mathrm{dd}v}{p\,\mathrm{d}t^2}
  -\frac{\cos v\, .\,\mathrm{d}v^2}{p\,\mathrm{d}t^2}
  +\frac{(m+m')pp\cos v}{(1+\theta\theta)^{\frac{3}{2}}}\\
 &\qquad+m''\left\{\frac{\cos v}{pR'^3}
  -R\cos V\left(\frac{1}{R'^3}-\frac{1}{R^3}\right)\right\}\\[6pt]
0&=-\frac{\sin v\, .\,\mathrm{dd}p}{pp\,\mathrm{d}t^2}
  +\frac{2\sin v\, .\,\mathrm{d}p^2}{p^3\mathrm{d}t^2}
  -\frac{2\cos v\, .\,\mathrm{d}p\mathrm{d}v}{pp\,\mathrm{d}t^2}\\
 &\qquad+\frac{\cos v\, .\,\mathrm{dd}v}{p\,\mathrm{d}t^2}
  -\frac{\sin v\, .\,\mathrm{d}v^2}{p\,\mathrm{d}t^2}
  +\frac{(m+m')pp\sin v}{(1+\theta\theta)^{\frac{3}{2}}}\\
 &\qquad+m''\left\{\frac{\sin v}{pR'^3}
  -R\sin V\left(\frac{1}{R'^3}-\frac{1}{R^3}\right)\right\}\\[6pt]
0&=-\frac{\theta\mathrm{dd}p}{pp\,\mathrm{d}t^2}
  +\frac{2\theta\mathrm{d}p^2}{p^3\mathrm{d}t^2}
  -\frac{2\mathrm{d}p\mathrm{d}\theta}{pp\,\mathrm{d}t^2}
  +\frac{\mathrm{dd}\theta}{p\,\mathrm{d}t^2}\\
 &\qquad+\frac{(m+m')pp\theta}{(1+\theta\theta)^{\frac{3}{2}}}
  +\frac{m''\theta}{pR'^3}\mathpunct{\raisebox{.4ex}{.}}
\end{aligned}
\]

\par\noindent\hspace*{\parindent}Die Kombination dieser Gleichungen gibt uns folgende:
\[
\begin{aligned}
0&=-\frac{\mathrm{dd}p}{\mathrm{d}t^2}
  +\frac{2\mathrm{d}p^2}{p\,\mathrm{d}t^2}
  -\frac{p\,\mathrm{d}v^2}{\mathrm{d}t^2}
  +\frac{(m+m')p^4}{(1+\theta\theta)^{\frac{3}{2}}}\\
 &\qquad+m''\left\{\frac{p}{R'^3}
  -Rpp\cos(v-V)\left(\frac{1}{R'^3}-\frac{1}{R^3}\right)\right\}
\end{aligned}
\]
\SourceLeaf{622}
\[
\begin{aligned}
0&=-\frac{2\mathrm{d}p\mathrm{d}v}{p\,\mathrm{d}t^2}
  +\frac{\mathrm{dd}v}{\mathrm{d}t^2}
  +m''Rp\sin(v-V)\left(\frac{1}{R'^3}-\frac{1}{R^3}\right)\\[5pt]
0&=\frac{\mathrm{dd}\theta}{\mathrm{d}t^2}
  +\frac{\theta\mathrm{d}v^2}{\mathrm{d}t^2}
  -\frac{2\mathrm{d}p\mathrm{d}\theta}{p\,\mathrm{d}t^2}\\
 &\qquad+m''\theta Rp\cos(v-V)\left(\frac{1}{R'^3}-\frac{1}{R^3}\right)
  \mathpunct{\raisebox{.4ex}{.}}
\end{aligned}
\]

\par\noindent Setzen wir hier wiederum
\(\dfrac{\mathrm{dd}p}{\mathrm{d}t^2}
 =\dfrac{\mathrm{d}v^2}{\mathrm{d}t^2}
 \left(\dfrac{\mathrm{dd}p}{\mathrm{d}v^2}
 -\dfrac{\mathrm{dd}t}{\mathrm{d}v^2}\dfrac{\mathrm{d}p}{\mathrm{d}t}\right)\),
\(\dfrac{\mathrm{dd}v}{\mathrm{d}t^2}
 =-\dfrac{\mathrm{d}v^3}{\mathrm{d}t^3}
 \dfrac{\mathrm{dd}t}{\mathrm{d}v^2}\),
\(\dfrac{\mathrm{dd}\theta}{\mathrm{d}t^2}
 =\dfrac{\mathrm{d}v^2}{\mathrm{d}t^2}
 \left(\dfrac{\mathrm{dd}\theta}{\mathrm{d}v^2}
 -\dfrac{\mathrm{dd}t}{\mathrm{d}v^2}\dfrac{\mathrm{d}\theta}{\mathrm{d}t}\right)\),
nach Gründen der Integralrechnung, und Kürze halber die mittlere Bewegung
des Mondes in der Länge \(=u\), und also
\(\dfrac{\mathrm{d}u}{\mathrm{d}t}=\mathit{Const.}\), [sowie]
\[
\begin{aligned}
m''\frac{\mathrm{d}t^2}{\mathrm{d}u^2}Rp
 \left(\frac{1}{R'^3}-\frac{1}{R^3}\right)\sin 2(v-V)&=\pi\\[5pt]
m''\frac{\mathrm{d}t^2}{\mathrm{d}u^2}Rp
 \left(\frac{1}{R'^3}-\frac{1}{R^3}\right)\cos 2(v-V)&=\omega\\[5pt]
\omega-m''\frac{\mathrm{d}t^2}{\mathrm{d}u^2}\frac{1}{R'^3}&=\psi,
\end{aligned}
\]
\noindent so werden unsere Gleichungen:
\[
\begin{aligned}
0&=\frac{\mathrm{dd}p}{\mathrm{d}v^2}
  -\frac{\mathrm{dd}u}{\mathrm{d}v^2}\frac{\mathrm{d}p}{\mathrm{d}u}
  -\frac{2\mathrm{d}p^2}{p\,\mathrm{d}v^2}+p\\
 &\qquad-\frac{p^4(m+m')}{(1+\theta\theta)^{\frac{3}{2}}}
  \frac{\mathrm{d}t^2}{\mathrm{d}u^2}\frac{\mathrm{d}u^2}{\mathrm{d}v^2}
  +p\psi\frac{\mathrm{d}u^2}{\mathrm{d}v^2}\\[5pt]
0&=\frac{2\mathrm{d}p}{p\,\mathrm{d}v}
  +\frac{\mathrm{dd}u}{\mathrm{d}v^2}\frac{\mathrm{d}v}{\mathrm{d}u}
  -\frac{\mathrm{d}u^2}{\mathrm{d}v^2}\pi\\[5pt]
0&=\frac{\mathrm{dd}\theta}{\mathrm{d}v^2}
  -\frac{\mathrm{dd}u}{\mathrm{d}v^2}\frac{\mathrm{d}\theta}{\mathrm{d}u}
  -\frac{2\mathrm{d}p\mathrm{d}\theta}{p\,\mathrm{d}v^2}
  +\theta+\theta\frac{\mathrm{d}u^2}{\mathrm{d}v^2}\omega.
\end{aligned}
\]

\par\noindent Schaffen wir endlich aus der ersten und dritten Gleichung, mit Hilfe der
zweiten, \(\dfrac{\mathrm{dd}u}{\mathrm{d}v^2}\) weg, so ergeben sich folgende drei
\textls[100]{Fundamentalgleichungen}:
\[
\begin{aligned}
\mathrm{I.}\qquad0&=\frac{\mathrm{dd}p}{\mathrm{d}v^2}+p
 -p^4\frac{\mathrm{d}u^2}{\mathrm{d}v^2}
 \left\{\frac{(m+m')}{(1+\theta\theta)^{\frac{3}{2}}}
 \frac{\mathrm{d}t^2}{\mathrm{d}u^2}\right.\\
 &\hspace{9em}\left.-\frac{\psi}{p^3}
 +\frac{\mathrm{d}p}{p^4\mathrm{d}v}\pi\right\}\\[6pt]
\mathrm{II.}\qquad0&=\frac{\mathrm{dd}u}{\mathrm{d}v^2}\frac{\mathrm{d}v}{\mathrm{d}u}
 +\frac{2\mathrm{d}p}{p\,\mathrm{d}v}
 -\frac{\mathrm{d}u^2}{\mathrm{d}v^2}\pi\\[6pt]
\mathrm{III.}\qquad0&=\frac{\mathrm{dd}\theta}{\mathrm{d}v^2}+\theta
 +\left(\theta\omega-\frac{\mathrm{d}\theta}{\mathrm{d}v}\pi\right)
 \frac{\mathrm{d}u^2}{\mathrm{d}v^2}\mathpunct{\raisebox{.4ex}{.}}
\end{aligned}
\]
\begin{center}\rule{.9in}{.35pt}\end{center}
\clearpage
\endgroup

\clearpage
\begingroup
\fancyhead[L]{\small THEORIE DER BEWEGUNG DES MONDES.}
\GaussNewcommand{\headrulewidth}{0pt}
\SourceLeaf{623}
\section*{ZWEITER ABSCHNITT.}
\begin{center}
\itshape Integration der Fundamentalgleichungen, mit Beiseitesetzung der
Störungskräfte der Sonne.
\end{center}

\par\noindent\hspace*{\parindent}\textls[120]{Lehrsatz aus der Integralrechnung:}

\par\noindent\hspace*{\parindent}Das Integral der Differentialgleichung des zweiten Grades
\[
0=\frac{\mathrm{dd}w}{\mathrm{d}v^2}+\alpha\alpha w+Z,
\]
\noindent wo \(Z\) eine Funktion von \(v\) und \(\alpha\alpha\) eine beständige
positive Größe bedeutet, ist
\[
\begin{aligned}
\alpha w&=\cos\alpha v\int\sin\alpha v\mathpunct{.}\,Z\mathrm{d}v
 -\sin\alpha v\int\cos\alpha v\mathpunct{.}\,Z\mathrm{d}v\\
 &\qquad+\mathit{Const.}\sin(\alpha v+\mathit{Const.}).
\end{aligned}
\]

\par\noindent\hspace*{\parindent}Ist also \(Z=a+b\sin\beta v+c\sin\gamma v+\mathrm{etc.}\), so wird
\[
\begin{aligned}
w&=-\frac{a}{\alpha\alpha}+\frac{b}{\beta\beta-\alpha\alpha}\sin\beta v
 +\frac{c}{\gamma\gamma-\alpha\alpha}\sin\gamma v\\
 &\qquad+\mathrm{etc.}+\mathit{Const.}\sin(\alpha v+C.).
\end{aligned}
\]

\par\noindent Oder ist \(Z=a+b\cos\beta v+c\cos\gamma v+\mathrm{etc.}\), so wird
\[
\begin{aligned}
w&=-\frac{a}{\alpha\alpha}+\frac{b}{\beta\beta-\alpha\alpha}\cos\beta v
 +\frac{c}{\gamma\gamma-\alpha\alpha}\cos\gamma v\\
 &\qquad+\mathrm{etc.}+\mathit{Const.}\cos(\alpha v+C.).
\end{aligned}
\]

\par\noindent\hspace*{\parindent}Enthielte hingegen \(Z\) einen Teil \(a\cos\alpha v\), so würde dafür in
\(w\) zu setzen sein: \(-\tfrac12\frac{av\sin\alpha v}{\alpha}
-\tfrac14\frac{a\cos\alpha v}{\alpha\alpha}\), oder für einen Teil
\(a\sin\alpha v\) in \(Z\), käme in \(w\):
\(\tfrac12\frac{av\cos\alpha v}{\alpha}
-\tfrac14\frac{a\sin\alpha v}{\alpha\alpha}\mathpunct{\raisebox{.4ex}{.}}\)
Weiß man also a priori, dass \(w\) keine Zirkelbogen enthalten kann, so darf
auch \(Z\) keinen Sinus oder Kosinus von \(\alpha v\) enthalten.

\par\noindent\hspace*{\parindent}Man bemerkt bei obigen Fundamentalgleichungen, dass jede aus zwei
Teilen besteht, wovon der eine die Größen \(\pi,\omega,\psi\) als Faktor
enthält, der andere von ihnen unabhängig ist. Würde die Bewegung des Mondes
nicht von der Sonne gestört, so würden jene ersten Teile wegfallen, und die
Inte\SourceLeaf{624}gration\marginpar{\scriptsize VII.\quad78} sodann keine Schwierigkeit haben. Auch sieht man nach obigem
Lehrsatz, dass selbst mit Beibehaltung jener ersten Glieder die Integration
vonstattengehen würde, wenn man dieselben durch Funktionen von \(v\)
darstellen könnte; allein dies geht nicht an, ohne die Bewegung des Mondes
schon zu kennen. Glücklicherweise aber sind die Wirkungen der Sonne nicht
sehr beträchtlich; die größte periodische Gleichung für die Länge des Mondes
beläuft sich nur auf \(1\tfrac13\) Grad, und das Apogäum des Mondes, welches
ohne die Einwirkung der Sonne unverrückt bleiben würde, erhält durch diese
nur eine langsame progressive Bewegung, die sich zur mittleren Bewegung des
Mondes wie 1 zu 118 verhält; die rücklaufende Bewegung des Knotens ist noch
unbeträchtlicher. Diese Umstände, ohne welche die Berechnung der Bewegung
des Mondes die Kräfte der Analyse überschreiten würde, machen es möglich,
sich der wahren Bewegung des Mondes stufenweise zu nähern, indem man
zuvörderst in den von \(\pi,\omega,\psi\) abhängigen Teilen die bloße
elliptische Bewegung des Mondes substituiert, und daraus eine erste genäherte
Bewegung ableitet; diese von Neuem in jenen Teilen anstatt der elliptischen
gebraucht, um eine genauere Bestimmung zu erhalten, und diese sukzessiven
Verbesserungen so lange wiederholt, als der Grad der Genauigkeit, den man
sich vorsetzt, erfordert.

\par\noindent\hspace*{\parindent}Nach diesen vorläufigen Bemerkungen nehmen wir also zuerst obige
Gleichungen mit Beiseitesetzung der Größen \(\pi,\omega,\psi\) vor, um die
elliptische Bewegung zu erhalten, wobei es auch erlaubt ist, solche Größen,
als von höheren Potenzen der Exzentrizität und Inklination abhängen, zu
vernachlässigen.

\par\noindent\hspace*{\parindent}Die dritte Gleichung wird hier
\[
\frac{\mathrm{dd}\theta}{\mathrm{d}v^2}+\theta=0,
\]
\noindent wovon das Integral (genau)
\[
\theta=g\sin\lambda,\quad\text{so dass}\quad\lambda=v+\mathit{Const.}
\]
\noindent Dieses zeigt, dass die Bahn des Mondes, vom Mittelpunkt der Erde
gesehen, ein größter Kreis [ist], dessen Neigung gegen die Ekliptik zur
Tangente \(g\) hat; die Länge des Knotens \(=-\mathit{Const.}\) oder \(\lambda\)
das Argument der Breite\HistoricalNoteEight{Aber nicht in der Bahn des Mondes,
sondern auf der Ekliptik gezählt.]}.

\SourceLeaf{625}
\par\noindent\hspace*{\parindent}Die zweite Gleichung wird
\[
0=\frac{\mathrm{dd}u}{\mathrm{d}v\mathrm{d}u}
 +\frac{2\mathrm{d}p}{p\mathrm{d}v},
\]
\noindent woraus
\[
\log\frac{pp\mathrm{d}u}{\mathrm{d}v}=\log\mathit{Const.},
\]
\noindent also
\[
\frac{pp\mathrm{d}u}{\mathrm{d}v}=\mathit{Const.}=A.
\]
\noindent Hiernach wird die erste Gleichung
\[
0=\frac{\mathrm{dd}p}{\mathrm{d}v^2}+p-AAk(1+\theta\theta)^{-\frac32},
\]
\noindent wenn man Kürze halber \(\frac{(m+m')\mathrm{d}t^2}{\mathrm{d}u^2}=k\)
setzt; folglich, obigen Wert von \(\theta\) substituiert, und die höheren
Potenzen von \(g\) vernachlässigt:
\[
0=\frac{\mathrm{dd}p}{\mathrm{d}v^2}+p
-AAk\left(1-\tfrac34gg+\tfrac34gg\cos2\lambda\right).
\]
\noindent Hieraus \(p=AAk(1-\tfrac34gg)(1-e\cos M-\tfrac14gg\cos2\lambda)\).
Also, den beständigen Teil von \(p\) oder \(AAk(1-\tfrac34gg)=h\) gesetzt,
\[
\begin{aligned}
p&=h(1-e\cos M-\tfrac14gg\cos2\lambda)\\[5pt]
\log p&=\log h-\tfrac14ee-e\cos M-\tfrac14ee\cos2M-\tfrac14gg\cos2\lambda\\[5pt]
\log pp\frac{\mathrm{d}u}{\mathrm{d}v}
 &=\log A=\tfrac12\log h-\tfrac12\log k+\tfrac38gg\\[5pt]
\log\frac{\mathrm{d}u}{\mathrm{d}v}
 &=-\tfrac32\log h-\tfrac12\log k+\tfrac12ee+\tfrac38gg\\
 &\qquad+2e\cos M+\tfrac12ee\cos2M+\tfrac12gg\cos2\lambda\\[5pt]
\frac{\mathrm{d}u}{\mathrm{d}v}
 &=h^{-\frac32}k^{-\frac12}(1+\tfrac32ee+\tfrac38gg)\\
 &\qquad(1+2e\cos M+\tfrac32ee\cos2M+\tfrac12gg\cos2\lambda),
\end{aligned}
\]
\noindent folglich
\[
1+ee+\tfrac14gg=hk^{\frac13}
\]
\noindent und
\[
u=v+2e\sin M+\tfrac34ee\sin2M+\tfrac14gg\sin2\lambda,
\]
\noindent wo man alle Größen vernachlässigt hat, die höhere Potenzen von
\(e\) und \(g\) enthalten. Übrigens ist hier offenbar \(e\) eine durch die
Beobachtungen zu bestimmende Konstante (die Exzentrizität), und \(M\) die
wahre Anomalie\HistoricalNoteEight{Aber nicht in der Bahn des Mondes,
sondern auf der Ekliptik gezählt.]} \(=v-\mathit{Const.}\), so dass
\(\mathit{Const.}\) die unveränderliche Länge der Erdferne [ist].

\par\medskip\noindent\hfill\rule{.19\textwidth}{.3pt}\hfill\mbox{}\par
\noindent\hfill 78\textsuperscript{*}\par
\clearpage
\endgroup

\clearpage
\begingroup
\fancyhead[L]{\small THEORIE DER BEWEGUNG DES MONDES.}
\GaussNewcommand{\headrulewidth}{0pt}
\SourceLeaf{626}
\section*{DRITTER ABSCHNITT.}
\begin{center}
\itshape Erste Annäherung.
\end{center}

\par\noindent\hspace*{\parindent}Zuerst ist hier \(m''\) zu bestimmen.
Aus der Theorie der elliptischen Bewegung ist bekannt, dass die folgende Gleichung gilt, wenn man die
Bewegung der Erde um die Sonne allein als Ergebnis der Anziehungskräfte dieser
beiden Himmelskörper betrachtet und die mittlere Bewegung der Sonne \(=nu\) sowie
[die] mittlere Entfernung der Erde von der Sonne \(=B\) setzt.
\[
m'+m''=nnB^3\frac{\mathrm{d}u^2}{\mathrm{d}t^2};
\]
\noindent Setzt man also \(\dfrac{m'}{m''}=\mu\), wobei dieses Verhältnis hinreichend genau
bekannt ist \(\left(=\dfrac{1}{365412}\right)\), so erhält man
\[
m''=nnB^3\frac{\mathrm{d}u^2}{\mathrm{d}t^2}\frac{1}{1+\mu}
\mathpunct{\raisebox{.4ex}{.}}
\]
\noindent Ferner ist
\[
R'=\BareRoot{\left(RR-\frac{2R}{p}\cos(v-V)+\frac{1+\theta\theta}{pp}\right)}
\]
\noindent oder, wenn man die höheren Potenzen von \(\dfrac{1}{R}\) und \(\theta\) weglässt,
\[
\begin{aligned}
\frac{1}{R'^3}&=\frac{1}{R^3}\left\{1+\frac{3\cos(v-V)}{Rp}\right.\\
&\qquad\left.+\frac{15}{4}\frac{1}{RRpp}(1+\cos2(v-V))
-\frac32\frac{1}{RRpp}\right\}\mathpunct{\raisebox{.4ex}{.}}
\end{aligned}
\]
\noindent Hieraus folgt
\[
\begin{aligned}
\pi&=\frac{nn}{1+\mu}\frac{B^3}{R^3}\left\{\frac32\sin2(v-V)\right.\\
&\qquad\left.+\frac{1}{Rp}\left(\frac38\sin(v-V)+\frac{15}{8}\sin3(v-V)\right)\right\}\\[5pt]
\omega&=\frac{nn}{1+\mu}\frac{B^3}{R^3}\left\{\frac32+\frac32\cos2(v-V)\right.\\
&\qquad\left.+\frac{1}{Rp}\left(\frac{33}{8}\cos(v-V)+\frac{15}{8}\cos3(v-V)\right)\right\}\\[5pt]
\psi&=\frac{nn}{1+\mu}\frac{B^3}{R^3}\left\{\frac12+\frac32\cos2(v-V)\right.\\
&\qquad\left.+\frac{1}{Rp}\left(\frac98\cos(v-V)+\frac{15}{8}\cos3(v-V)\right)\right\}
\mathpunct{\raisebox{.4ex}{.}}
\end{aligned}
\]
\SourceLeaf{627}
\noindent Setzt man schließlich die Sonnenexzentrizität \(=\varepsilon\) und die mittlere
Anomalie \(=a\), so erhält man
\[
\frac{R}{B}=1+\tfrac12\varepsilon\varepsilon+\varepsilon\cos a
-\tfrac12\varepsilon\varepsilon\cos2a,
\]
\noindent also
\[
\frac{B^3}{R^3}=1+\tfrac32\varepsilon\varepsilon-3\varepsilon\cos a
+\tfrac92\varepsilon\varepsilon\cos2a,
\]
\noindent und
\[
V=nu-2\varepsilon\sin a+\tfrac54\varepsilon\varepsilon\sin2a.
\]

\par\noindent\hspace*{\parindent}Bei der Einsetzung der elliptischen Bewegung
in den Termen \(\sin\lambda\) und \(\cos M\) müssen die Zeichen \(\lambda\), \(M\)
unbestimmt bleiben. Die Einsetzung von \(v-\mathit{Const.}\)
für diese Zeichen ist unzulässig. Die Störung durch die Sonne könnte
beim Knoten und beim Apogäum eine Bewegung mit einem nichtperiodischen Anteil hervorrufen,
sodass \(\lambda\) und \(M\) die Form \(\zeta v-\mathit{Const.}\) annähmen,
wobei sich \(\zeta\) nur wenig von der Einheit unterscheiden würde.
In diesem Fall wäre die Annahme der elliptischen Bewegung völlig falsch,
wenn man für \(\lambda\) von \(=\zeta v-\mathit{Const.}\) zu \(=v-\mathit{Const.}\) überginge,
weil sich diese Abweichung immer weiter summieren würde.
Wir lassen die Argumente \(\lambda\) und \(M\) daher unbestimmt. Genauer gesagt
setzen wir \(\lambda=\zeta v-\mathit{Const.}\), \(M=\eta v-\mathit{Const.}\),
wobei \(\zeta\), \(\eta\) Koeffizienten sind, deren Wert ohne die Störung
durch die Sonne \(=1\) wäre. Er bleibt unbestimmt,
bis die Rechnung ihn ergibt.

\par\noindent\hspace*{\parindent}Lassen wir bei dieser ersten Annäherung in der dritten Gleichung die
Terme weg, die \(\dfrac{nn}{R}\), \(nn\varepsilon\) und \(nne\) enthalten,
so ergibt sich
\[
\begin{aligned}
0&=\frac{\mathrm{dd}\theta}{\mathrm{d}v^2}+(1+\tfrac32nn)\theta\\
&\qquad+\tfrac32nn\left(\theta\cos2(v-V)
-\frac{\mathrm{d}\theta}{\mathrm{d}v}\sin2(v-V)\right);
\end{aligned}
\]
\noindent Für \(V\) dürfen wir hier \(nv[+\mathit{Const.}]\) einsetzen.
Schreiben wir folglich für \(v-nv[-\mathit{Const.}]\) das Zeichen \(E\) und für
\(\theta\) den Ausdruck \(g\sin\lambda\), so ergibt sich
\[
0=\frac{\mathrm{dd}\theta}{\mathrm{d}v^2}+(1+\tfrac32nn)\theta
-\tfrac32nng\sin(2E-\lambda).
\]

\par\noindent\hspace*{\parindent}Diese Gleichung zeigt unmittelbar, dass der Ansatz
\(\lambda=v-\mathit{Const.}\) durch
\(=v\BareRoot{(1+\tfrac32nn)}-\mathit{Const.}\) zu ersetzen ist.
Also ist \(\dfrac{\mathrm{d}\lambda}{\mathrm{d}v}=1+\tfrac34nn\). Der
Knoten hat damit eine rückläufige Bewegung, die sich zur mittleren Bewegung
des Mondes wie \(\tfrac34nn:1\) verhält. Daraus folgt der erste angenäherte
\SourceLeaf{628}Wert
\[
\theta=g\sin\lambda+(\tfrac38n+\tfrac{3}{32}nn)g\sin(2E-\lambda).
\]

\par\noindent\hspace*{\parindent}Um zu sehen, welche numerischen Koeffizienten diese erste
Annäherung ergibt, verwenden wir die folgenden Beobachtungswerte.
\[
\begin{array}{r@{\;}c@{\;}r}
\log n&=&8{,}873\,9096\\
\log nn&=&7{,}747\,8192\\
\log\tfrac34&=&9{,}875\,0613\\\cline{2-3}
&&7{,}622\,8805
\end{array}
\]
\noindent Somit ist \(\tfrac34nn=0{,}004\,1964\,35\), während die Beobachtungen ergeben
\(\dfrac{\mathrm{d}\lambda}{\mathrm{d}v}=1{,}004\,0218\,706\).

\par\noindent\hspace*{\parindent}Ferner ist \(g\) in Bogensekunden \(=18567\overset{\prime\prime}{,}933\).
\[
\begin{array}{r@{\;}c@{\;}r@{\qquad}r@{\;}c@{\;}r}
\log&=&4{,}268\,7636&&&4{,}268\,7636\\
\log\tfrac38n&=&8{,}447\,9409&\log\tfrac{3}{32}nn&=&6{,}719\,7905\\\cline{2-3}\cline{5-6}
&&2{,}716\,7045&&&0{,}988\,5541\\[3pt]
&&520\overset{\prime\prime}{,}840&&&+9\overset{\prime\prime}{,}740
\end{array}
\]
\noindent Der Koeffizient ist also \(=530\overset{\prime\prime}{,}580\) und stimmt nach einer
später zu erklärenden Reduktion genau mit den Beobachtungen überein.
\clearpage
\endgroup

\clearpage
\begingroup
\fancyhead[L]{\small THEORIE DER BEWEGUNG DES MONDES.}
\GaussNewcommand{\headrulewidth}{0pt}
\par\noindent\hspace*{\parindent}Die zweite Gleichung wird
\[
\begin{aligned}
0={}&\frac{\mathrm{dd}u}{\mathrm{d}v\,\mathrm{d}u}
+\frac{2\mathrm{d}p}{p\,\mathrm{d}v}
-\tfrac32nn\frac{B^3}{R^3}\frac{\mathrm{d}u^2}{\mathrm{d}v^2}\Bigl\{\sin2E\Bigl[+2\varepsilon\sin(2E+a)\\
&\qquad-2\varepsilon\sin(2E-a)\Bigr]\Bigr\}.
\end{aligned}
\]
\noindent Für \(\dfrac{B^3}{R^3}\) schreiben wir \(1-3\varepsilon\cos a\)
(dabei dürfen wir das Apogäum der Sonne als unbeweglich ansehen, also
\(a=nv-\mathit{Const.}\)). Für \(\dfrac{\mathrm{d}u^2}{\mathrm{d}v^2}\)
setzen wir \(1+4e\cos M\) ein. Damit folgt
\[
\begin{aligned}
0={}&\frac{\mathrm{dd}u}{\mathrm{d}v\,\mathrm{d}u}
+\frac{2\mathrm{d}p}{p\,\mathrm{d}v}-\tfrac32nn\Bigl\{\sin2E\\
&\qquad+2e\sin(2E+M)+2e\sin(2E-M)\\
&\qquad+\tfrac12\varepsilon\sin(2E+a)-\tfrac72\varepsilon\sin(2E-a)\Bigr\},
\end{aligned}
\]
\noindent folglich
\[
\begin{aligned}
\log\frac{pp\mathrm{d}u}{\mathrm{d}v}={}&\log A-(\tfrac34nn+\tfrac34n^3)\cos2E\\
&-nne\cos(2E+M)-(3nne+6n^3e)\cos(2E-M)\\
&\Bigl[-\tfrac38nn\varepsilon\cos(2E+a)
+\tfrac{21}{8}nn\varepsilon\cos(2E-a)\Bigr].
\end{aligned}
\]
\noindent Die Terme, die \(\varepsilon\) enthalten, lassen wir hier weg, weil diese
Koeffizienten auch nach der Integration nur von der 3\textsuperscript{ten} Ordnung sind.
Daraus folgt
\SourceLeaf{629}
\[
\begin{aligned}
\frac{pp\mathrm{d}u}{\mathrm{d}v}={}&A\Bigl\{1-\tfrac34nn\cos2E-3nne\cos(2E-M)\\
&-nne\cos(2E+M)\\
&\Bigl[\mathbin{\vcenter{\hbox{\rule{.33em}{.04em}\kern.025em\rule{.33em}{.04em}}}}
\tfrac38nn\varepsilon\cos(2E+a)
+\tfrac{21}{8}nn\varepsilon\cos(2E-a)\Bigr]\Bigr\}.
\end{aligned}
\]
\noindent Ferner wird
\[
\begin{aligned}
\psi={}&nn\Bigl(\tfrac12+\tfrac32\cos2E-\tfrac32\varepsilon\cos a\\
&\Bigl[+\tfrac34\varepsilon\cos(2E+a)-\tfrac{21}{4}\varepsilon\cos(2E-a)\Bigr]\Bigr)
\end{aligned}
\]
\noindent und wenn wir für \(p\) den Ausdruck \(h(1-e\cos M)\) einsetzen,
\[
\begin{aligned}
\frac{\psi}{p^3}={}&\frac{nn}{h^3}\Bigl\{\tfrac12+\tfrac32e\cos M+\tfrac32\cos2E
-\tfrac32\varepsilon\cos a\\
&+\tfrac94e\cos(2E+M)+\tfrac94\cos(2E-M)\\
&\Bigl[+\tfrac34\varepsilon\cos(2E+a)-\tfrac{21}{4}\varepsilon\cos(2E-a)\Bigr]\Bigr\};
\end{aligned}
\]
\noindent endlich
\[
\pi=\tfrac32nn\sin2E
\]
\[
\frac{\mathrm{d}p}{p^4\,\mathrm{d}v}\pi
=\frac{nn}{h^3}\Bigl\{\tfrac34e\cos(2E-M)-\tfrac34e\cos(2E+M)\Bigr\}.
\]
\noindent Daraus ergibt sich die erste Gleichung.
\[
\begin{aligned}
0={}&\frac{\mathrm{dd}p}{\mathrm{d}v^2}+p-AA\Bigl\{1-\tfrac32nn\cos2E\\
&-6nne\cos(2E-M)-2nne\cos(2E+M)\\
&\Bigl[-\tfrac34nn\varepsilon\cos(2E+a)+\tfrac{21}{4}nn\varepsilon\cos(2E-a)\Bigr]\Bigr\}\\
&\times\Bigl\{k(1-\tfrac34gg+\tfrac34gg\cos2\lambda)\\
&-\frac{nn}{h^3}\Bigl(\tfrac12+\tfrac32e\cos M+\tfrac32\cos2E
-\tfrac32\varepsilon\cos a\\
&+3e\cos(2E+M)+\tfrac32e\cos(2E-M)\\
&\Bigl[+\tfrac34\varepsilon\cos(2E+a)-\tfrac{21}{4}\varepsilon\cos(2E-a)\Bigr)\Bigr]\Bigr\}.
\end{aligned}
\]
\noindent Setzt man für \(\dfrac1{h^3}\) den oben gefundenen Wert
\(k(1-3ee-\tfrac34gg)\) ein und vernachlässigt die höheren Potenzen, so ergibt sich schließlich
\[
\begin{aligned}
0={}&\frac{\mathrm{dd}p}{\mathrm{d}v^2}+p-AAk(1-\tfrac12nn-\tfrac34gg)\\
&\Bigl\{1+\tfrac34gg\cos2\lambda-\tfrac32nne\cos M-3nn\cos2E\\
&+\tfrac32nn\varepsilon\cos a-\tfrac{15}{2}nne\cos(2E-M)-5nne\cos(2E+M)\\
&\Bigl[-\tfrac32nn\varepsilon\cos(2E+a)+\tfrac{21}{2}nn\varepsilon\cos(2E-a)\Bigr]\Bigr\}.
\end{aligned}
\]
\noindent Die Integration zeigt unmittelbar eine rechtläufige Bewegung des
Mondapogäums, da ohne sie \(\dfrac{\mathrm{dd}p}{\mathrm{d}v^2}+p\)
den Term \(\cos M\) nicht enthalten könnte. Setzt man nämlich
\(\dfrac{\mathrm{d}M}{\mathrm{d}v}=\eta\), so ergibt die Integration
\[
\begin{aligned}
p={}&AAk(1-\tfrac12nn-\tfrac34gg)\Bigl\{1-\tfrac14gg\cos2\lambda
+nn\cos2E+\tfrac32nn\varepsilon\cos a\\
&-\frac{15}{2}nne\frac{\cos(2E-M)}{1-(2-2n-\eta)^2}\\
&+\tfrac58nne\cos(2E+M)-\tfrac32nne\frac{\cos M}{1-\eta\eta}\\
&\Bigl[+\tfrac12nn\varepsilon\cos(2E+a)-\tfrac72nn\varepsilon\cos(2E-a)\Bigr]\Bigr\}\\
&+\mathit{Const.}\cos(v+\mathit{Const.}).
\end{aligned}
\]
\clearpage
\endgroup

\clearpage
\begingroup
\fancyhead[L]{\small THEORIE DER BEWEGUNG DES MONDES.}
\GaussNewcommand{\headrulewidth}{0pt}
\SourceLeaf{630}
\noindent Hier muss der Koeffizient von \(\cos M,\ =-e\) sein,
folglich \(\eta\eta=1-\tfrac32nn\) oder \(\eta=1-\tfrac34nn\).
Dieser Wert von \(\eta\) weicht noch beträchtlich
vom wahren Wert ab. Der Grund dafür wird im Folgenden deutlich werden. --- Übrigens
dürfen wir hier \(\mathit{Const.}\cos(v+\mathit{Const.})=0\) setzen,
da in dieser Integralgleichung bereits 2 frei wählbare Größen vorkommen
(\(e\) und \(M-\eta v\)), die sich selbstverständlich so bestimmen lassen,
dass der Anfangszustand genau dargestellt wird. Behielte man den Term
\(\mathit{Const.}\cos(v+\mathit{Const.})\) bei, so würden bei der zweiten
Verbesserung Kreisbögen in den Wert von \(p\) eingehen, bei der
3\textsuperscript{ten} sogar Quadrate von Kreisbögen und~so~fort. Bei
genauerer Untersuchung ergeben diese Kreisbögen wiederum nur periodische
Gleichungen, die mit dem Ansatz \(\mathit{Const.}=0\) übereinstimmen.
Die obige Bemerkung macht diese Entwicklung jedoch unnötig. ---
Wir haben also
\[
 h=AAk(1-\tfrac12nn-\tfrac34gg)
\]
\[
\begin{aligned}
 p={}&h\Bigl\{1-\tfrac14gg\cos2\lambda+nn\cos2E+\tfrac32nn\varepsilon\cos a\\
 &-\tfrac{15}{8}ne\cos(2E-M)+\tfrac58nne\cos(2E+M)-e\cos M\\
 &\qquad\Bigl[+\tfrac12nn\varepsilon\cos(2E+a)
                  -\tfrac72nn\varepsilon\cos(2E-a)\Bigr]\Bigr\}
\end{aligned}
\]
\[
\begin{aligned}
 \log p={}&\log h-\tfrac14ee-\tfrac14gg\cos2\lambda+nn\cos2E
                  +\tfrac32nn\varepsilon\cos a\\
 &-\tfrac{15}{8}ne\cos(2E-M)+\tfrac98nne\cos(2E+M)
                  -e\cos M-\tfrac14ee\cos2M\\
 &\qquad\Bigl[+\tfrac12nn\varepsilon\cos(2E+a)
                  -\tfrac72nn\varepsilon\cos(2E-a)\Bigr]
\end{aligned}
\]
\[
\begin{aligned}
 \log\frac{\mathrm{d}u}{\mathrm{d}v}
   ={}&-\tfrac32\log h-\tfrac12\log k+\tfrac14nn+\tfrac38gg+\tfrac12ee\\
 &-\tfrac{11}{4}nn\cos2E+\tfrac{15}{4}ne\cos(2E-M)
                   -\tfrac{13}{4}nne\cos(2E+M)\\
 &+\tfrac12gg\cos2\lambda+2e\cos M+\tfrac12ee\cos2M-3nn\varepsilon\cos a\\
 &\qquad\Bigl[-\tfrac{11}{8}nn\varepsilon\cos(2E+a)
                   +\tfrac{77}{8}nn\varepsilon\cos(2E-a)\Bigr]
\end{aligned}
\]
\[
\begin{aligned}
 &\frac{\mathrm{d}u}{\mathrm{d}v}h^{\frac32}k^{\frac12}=\\
 &(1+\tfrac14nn+\tfrac38gg+\tfrac32ee)
       \Bigl\{1-\tfrac{11}{4}nn\cos2E\\
 &\qquad+\tfrac{15}{4}ne\cos(2E-M)-6nne\cos(2E+M)\\
 &\qquad+\tfrac12gg\cos2\lambda+2e\cos M
                         +\tfrac32ee\cos2M-3nn\varepsilon\cos a\\
 &\qquad\Bigl[-\tfrac{11}{8}nn\varepsilon\cos(2E+a)
                         +\tfrac{77}{8}nn\varepsilon\cos(2E-a)\Bigr]\Bigr\}.
\end{aligned}
\]
\par\noindent\hspace*{\parindent}Folglich
\[
 h^3k=1+\tfrac12nn+\tfrac34gg+3ee
\]
\SourceLeaf{631}
\noindent und
\[
\begin{aligned}
 u={}&v-\tfrac{11}{8}nn\sin2E+\tfrac{15}{4}ne\sin(2E-M)-2nne\sin(2E+M)\\
 &+\tfrac14gg\sin2\lambda+2e\sin M+\tfrac34ee\sin2M-3n\varepsilon\sin a\\
 &\qquad\Bigl[-\tfrac{11}{16}nn\varepsilon\sin(2E+a)
                    +\tfrac{77}{16}nn\varepsilon\sin(2E-a)\Bigr].
\end{aligned}
\]
\par\noindent\hspace*{\parindent}Um die numerischen Werte dieser ersten
Annäherung mit den wahren Werten vergleichen zu können, führen wir die folgenden
Rechnungen an.
\[
\begin{array}{r@{\;}c@{\;}r@{\qquad}r@{\;}c@{\;}r}
 \log nn&=&7{,}747\,8192 &e&=&11340^{\prime\prime}\\
 \log1^{\prime\prime}&=&4{,}685\,5749 &\log e&=&4{,}054\,6131\\ \cline{2-3}
 &&3{,}062\,2443 &\log n&=&8{,}873\,9096\\ \cline{5-6}
 \log\frac{11}{8}&=&0{,}138\,3027 &&&2{,}928\,5227\\ \cline{2-3}
 &&3{,}200\,5470 &\log\frac{15}{4}&=&0{,}574\,0313\\ \cline{5-6}
 &&1586\overset{\prime\prime}{,}89 &&&3{,}502\,5540\\
 \multicolumn{2}{r}{\text{nach d. Beob.}}&1928^{\prime\prime}
                  &&&3180\overset{\prime\prime}{,}93\\
 &&&\multicolumn{2}{r}{\text{Beob.}}&4695^{\prime\prime}
\end{array}
\]
\[
\begin{array}{r@{\;}c@{\;}r@{\qquad}r@{\;}c@{\;}r}
 \log e&=&4{,}054\,6131 &\varepsilon&=&0{,}016\,802\\
 \log ee&=&8{,}109\,2262 &\log\varepsilon&=&8{,}225\,3610\\
 &&4{,}685\,5749 &\log n&=&8{,}873\,9096\\ \cline{2-3}\cline{5-6}
 &&2{,}794\,8011 &&&7{,}099\,2706\\
 \log\tfrac34&=&9{,}875\,0613 &\log3&=&0{,}477\,1213\\ \cline{2-3}\cline{5-6}
 &&2{,}669\,8624 &&&7{,}576\,3919\\
 &&467\overset{\prime\prime}{,}59 &&&4{,}685\,5749\\ \cline{5-6}
 &&&&&2{,}890\,8170\\
 &&&&&777\overset{\prime\prime}{,}71\\
 &&&\multicolumn{2}{r}{\text{Beob.}}&690^{\prime\prime}.
\end{array}
\]
\par\begin{center}\rule{.18\linewidth}{.4pt}\end{center}
\clearpage
\endgroup

\clearpage
\begingroup
\fancyhead[L]{\small THEORIE DER BEWEGUNG DES MONDES.}
\GaussNewcommand{\headrulewidth}{0pt}
\VIIInlineSourceHead{\SourceLeaf{632}}{626}{NACHLASS.}{}
\section*{VIERTER ABSCHNITT.}
\begin{center}
\itshape Zweite Annäherung zur Breite.
\end{center}

\par\noindent\hspace*{\parindent}Bei der Berechnung der \textls[120]{Breite} lassen wir in \(\omega\) und \(\pi\) die Teile, die
den Faktor \(\dfrac{1}{Rp}\) enthalten, weg und substituieren in dem die Störungskräfte
enthaltenden Teil der dritten Gleichung statt \(\theta\) seinen oben gefundenen
Wert \(g\sin\lambda+\tfrac38ng(1+\tfrac14n)\sin(2E-\lambda)\) und für
\(\dfrac{\mathrm{d}\lambda}{\mathrm{d}v}\), \(1+\tfrac34nn\). Hierdurch wird die Gleichung
\[
\begin{aligned}
0={}&\frac{\mathrm{dd}\theta}{\mathrm{d}v^2}
+\theta\left(1+\frac32\frac{nn}{1+\mu}\frac{B^3}{R^3}
\frac{\mathrm{d}u^2}{\mathrm{d}v^2}\right)\\
&+\frac32\frac{nn}{1+\mu}g\frac{B^3}{R^3}\frac{\mathrm{d}u^2}{\mathrm{d}v^2}\Bigl\{\\
&\quad -(1+\tfrac38nn)\sin(2(v-V)-\lambda)
-\tfrac38nn\sin(2(v-V)+\lambda)\\
&\quad -\tfrac38n(1-\tfrac34n)\sin(\lambda+2nv-2V)\\
&\quad +\tfrac38nn\sin(4v-2V-2nv-\lambda)\Bigr\}.
\end{aligned}
\]

\par\noindent\hspace*{\parindent}Nun ist
\[
\begin{aligned}
V&=nu-2\varepsilon\sin a+\tfrac54\varepsilon\varepsilon\sin2a\\
 &=nv-2\varepsilon\sin a+\tfrac54\varepsilon\varepsilon\sin2a+2ne\sin M,
\end{aligned}
\]
\noindent wo die Glieder vom 3\textsuperscript{ten} Grade übergangen sind;
\(a\) bedeutet übrigens \(nu-\mathrm{Apog.}\,\odot\), die mittlere Anomalie der Sonne;
wir werden es aber hier als \(nv-\mathrm{Apog.}\,\odot\) betrachten, da der daraus
entstehende Unterschied nur von dem Grade derjenigen Glieder ist, die wir
hier ohnehin vernachlässigen. Substituiert man diesen Wert von \(V\), so wird
\[
\begin{aligned}
2(v-V)-\lambda={}&2E-\lambda+4\varepsilon\sin a
-\tfrac52\varepsilon\varepsilon\sin2a-4ne\sin M
\end{aligned}
\]
\[
\begin{aligned}
\sin(2(v-V)-\lambda)={}&\sin(2E-\lambda)\mathbin{.}
(1-4\varepsilon\varepsilon+4\varepsilon\varepsilon\cos2a)\\
&+\cos(2E-\lambda)\mathbin{.}
(4\varepsilon\sin a-\tfrac52\varepsilon\varepsilon\sin2a-4ne\sin M)
\end{aligned}
\]
\noindent und hiernach unsere Gleichung
\VIIInlineSourceHead{\SourceLeaf{633}}{}{THEORIE DER BEWEGUNG DES MONDES.}{627}
\[
\begin{aligned}
0={}&\frac{\mathrm{dd}\theta}{\mathrm{d}v^2}
+\theta\left(1+\frac32\frac{nn}{1+\mu}\frac{B^3}{R^3}
\frac{\mathrm{d}u^2}{\mathrm{d}v^2}\right)\\
&+\frac32\frac{nn}{1+\mu}g\frac{B^3}{R^3}\frac{\mathrm{d}u^2}{\mathrm{d}v^2}\Bigl\{\\
&\quad -(1+\tfrac38nn-4\varepsilon\varepsilon)\sin(2E-\lambda)
-\tfrac38nn\sin(2E+\lambda)\\
&\quad -\tfrac38n(1-\tfrac34n)\sin\lambda+\tfrac38nn\sin(4E-\lambda)\\
&\quad +2ne\sin(2E+M-\lambda)-2ne\sin(2E-M-\lambda)\\
&\quad -\tfrac34n\varepsilon\sin(\lambda+a)+\tfrac34n\varepsilon\sin(\lambda-a)\\
&\quad -2\varepsilon\sin(2E-\lambda+a)+2\varepsilon\sin(2E-\lambda-a)\\
&\quad -\tfrac34\varepsilon\varepsilon\sin(2E-\lambda+2a)
-\tfrac{13}{4}\varepsilon\varepsilon\sin(2E-\lambda-2a)\Bigr\}.
\end{aligned}
\]
\noindent Ferner ist
\[
\frac{B^3}{R^3}=1+\tfrac32\varepsilon\varepsilon-3\varepsilon\cos a
+\tfrac92\varepsilon\varepsilon\cos2a
\]
\noindent und
\[
\begin{aligned}
\frac{\mathrm{d}u^2}{\mathrm{d}v^2}={}&1+2ee+4e\cos M+5ee\cos2M
-\tfrac{11}{2}nn\cos2E\\
&+\tfrac{15}{2}ne\cos(2E-M)+gg\cos2\lambda;
\end{aligned}
\]
\noindent folglich
\[
\begin{aligned}
\frac{B^3}{R^3}\frac{\mathrm{d}u^2}{\mathrm{d}v^2}
={}&1+2ee+\tfrac32\varepsilon\varepsilon+4e\cos M+5ee\cos2M
-\tfrac{11}{2}nn\cos2E\\
&+\tfrac{15}{2}ne\cos(2E-M)+gg\cos2\lambda
-3\varepsilon\cos a+\tfrac92\varepsilon\varepsilon\cos2a\\
&-6e\varepsilon\cos(M+a)-6e\varepsilon\cos(M-a);
\end{aligned}
\]
\noindent also die Gleichung
\[
\begin{aligned}
0={}&\frac{\mathrm{dd}\theta}{\mathrm{d}v^2}
+\theta\left\{1+\frac32\frac{nn}{1+\mu}(1+2ee+\tfrac32\varepsilon\varepsilon)\right\}\\
&+\frac32\frac{nn}{1+\mu}g(1+2ee+\tfrac32\varepsilon\varepsilon)\times
\end{aligned}
\]
\begingroup\small
\setlength{\arraycolsep}{3pt}\GaussNewcommand{\arraystretch}{1.5}
\[
\begin{array}{r|l@{\qquad}r|l}
\multicolumn{1}{c}{\sin}& &\multicolumn{1}{c}{\sin}&\\
2E-\lambda&-1+\tfrac{19}{8}nn+4\varepsilon\varepsilon
 &\lambda+a&-\tfrac32\varepsilon+\tfrac{3}{16}n\varepsilon\\
2E+\lambda&-\tfrac{25}{8}nn-\tfrac12gg
 &\lambda-a&-\tfrac32\varepsilon+\tfrac{21}{16}n\varepsilon\\
\lambda&-\tfrac38n-\tfrac{79}{32}nn-\tfrac12gg
 &\lambda+2a&+\tfrac94\varepsilon\varepsilon\\
4E-\lambda&+\tfrac{25}{8}nn
 &\lambda-2a&+\tfrac94\varepsilon\varepsilon\\
2E+M-\lambda&-2e+\tfrac{11}{4}ne
 &2E-\lambda+a&-\tfrac12\varepsilon-\tfrac{9}{16}n\varepsilon\\
2E-M-\lambda&-2e-5ne
 &2E-\lambda-a&+\tfrac72\varepsilon-\tfrac{9}{16}n\varepsilon\\
2E-M+\lambda&+\tfrac{15}{4}ne
 &2E-\lambda+2a&0
\end{array}
\]
\endgroup
\noindent\hfill79\textsuperscript{*}\par
\VIIInlineSourceHead{\SourceLeaf{634}}{628}{NACHLASS.}{}
\begingroup\small
\setlength{\arraycolsep}{3pt}\GaussNewcommand{\arraystretch}{1.5}
\[
\begin{array}{r|l@{\qquad}r|l}
\multicolumn{1}{c}{\sin}& &\multicolumn{1}{c}{\sin}&\\
2E-\lambda-2a&-\tfrac{17}{2}\varepsilon\varepsilon
 &4E-M-\lambda&-\tfrac{15}{4}ne\\
M+\lambda&+2e-\tfrac34ne
 &2E-3\lambda&-\tfrac12gg\\
M-\lambda&-2e-3ne
 &2M+\lambda&+\tfrac52ee\\
2E-\lambda+M+a&-e\varepsilon
 &2M-\lambda&-\tfrac52ee\\
2E-\lambda+M-a&+7e\varepsilon
 &3\lambda&+\tfrac12gg\\
2E-\lambda-M+a&-e\varepsilon
 &M+\lambda+a&-3e\varepsilon\\
2E-\lambda-M-a&+7e\varepsilon
 &M+\lambda-a&-3e\varepsilon\\
2E+2M-\lambda&-\tfrac52ee
 &M-\lambda+a&+3e\varepsilon\\
2E-2M-\lambda&-\tfrac52ee
 &M-\lambda-a&+3e\varepsilon.
\end{array}
\]
\endgroup
\noindent Da nach Integration dieser Gleichung das Glied \(\sin\lambda\) den Koeffizienten
\(g\) haben muss, so ergibt sich durch eine ähnliche Operation, wie oben beim
Apogäum
\[
\frac{\mathrm{d}\lambda}{\mathrm{d}v}
=\BareRoot{\left\{1+\tfrac32\frac{nn}{1+\mu}
(1+2ee+\tfrac32\varepsilon\varepsilon-\tfrac12gg-\tfrac38n-\tfrac{79}{32}nn)\right\}},
\]
\noindent folglich bis auf die Größen der 4\textsuperscript{ten} Ordnung
\[
\left[\frac{\mathrm{d}\lambda}{\mathrm{d}v}\right]
=1+\tfrac34\frac{nn}{1+\mu}
(1-\tfrac38n-\tfrac{91}{32}nn+2ee+\tfrac32\varepsilon\varepsilon-\tfrac12gg).
\]
\clearpage
\endgroup

\clearpage
\begingroup
\fancyhead[L]{\small THEORIE DER BEWEGUNG DES MONDES.}
\GaussNewcommand{\headrulewidth}{0pt}
\par\noindent\hspace*{\parindent}Wir wollen nun sehen, wie genau dieser Wert der Bewegung des
Knotens mit den Beobachtungen übereinstimmt. Wir bemerken daher, dass
\begingroup\small
\setlength{\arraycolsep}{2pt}
\GaussNewcommand{\arraystretch}{1.15}
\[

\]
\endgroup
\VIIInlineSourceHead{\SourceLeaf{635}}{}{THEORIE DER BEWEGUNG DES MONDES.}{629}
\begingroup\small
\setlength{\arraycolsep}{2pt}
\GaussNewcommand{\arraystretch}{1.15}
\[
%
\]
\endgroup
\noindent Also der Fehler nur \(\tfrac1{19000}\) des Ganzen.
\par\noindent\hspace*{\parindent}Die Bewegung des Knotens in einem siderischen Jahr findet man, wenn
man diese Größe mit \(\dfrac{360^\circ}{n}=\dfrac{1296000^{\prime\prime}}{n}\) multipliziert
\begingroup\small
\setlength{\arraycolsep}{2pt}
\GaussNewcommand{\arraystretch}{1.15}
\[
%
\]
\endgroup
\noindent also der Unterschied \(3\overset{\prime\prime}{,}7\); eine so genaue Übereinstimmung hätte man in der
Tat kaum erwarten dürfen.
\par\noindent\hspace*{\parindent}Die Integration der Gleichung gibt nun folgenden Wert von \(\theta\):
\[
\theta=g\times
\]
\begingroup\small
\setlength{\arraycolsep}{4pt}
\GaussNewcommand{\arraystretch}{1.3}
\[
%
\]
\endgroup
\clearpage
\endgroup

\clearpage
\begingroup
\fancyhead[L]{\small THEORIE DER BEWEGUNG DES MONDES.}
\GaussNewcommand{\headrulewidth}{0pt}
\par\noindent\hspace*{\parindent}Wir nennen die Größen \(n\), \(e\), \(\varepsilon\), \(g\), wenn sie mit bestimmten Zahlen
multipliziert sind, Größen von einer Dimension; Produkte aus zwei solchen
Größen, Größen von zwei Dimensionen; Produkte aus drei, Größen von
drei Dimensionen u.\,s.\,w. Bei der Formel für die Länge, Breite, \(p\) u.\,s.\,f.
nennen wir alle Größen von einer Dimension, von zwei, drei u.\,s.\,w.
Teile der ersten, zweiten, dritten Ordnung u.\,s.\,f. Hier ist sogleich klar,
dass, um die Differentialgleichung des 2\textsuperscript{ten} Grades für \(\theta\) bis auf die Größen
der 5\textsuperscript{ten} Ordnung inkl. genau zu haben, man die Werte von
\(\dfrac{B^3}{R^3}\), \(\dfrac{\mathrm{d}u^2}{\mathrm{d}v^2}\) bis
auf die zweite Ordnung, den Wert von \(\theta\) aber bis auf die 3\textsuperscript{te} genau haben
müsse. Wir haben aber nur die Teile, deren Argumente \(\lambda\) und \(2E-\lambda\) sind,
angewandt, die resp. von der ersten und zweiten Ordnung sind; es ist also
notwendig, um jene Differentialgleichung bis auf die 5\textsuperscript{te} Ordnung genau zu
haben, dass wir auch auf die 5 aus der Integration soeben entstandenen
Teile der 3\textsuperscript{ten} Ordnung Rücksicht nehmen. Auf diese Weise wird noch hinzugefügt
\begingroup\small
\setlength{\arraycolsep}{5pt}
\GaussNewcommand{\arraystretch}{1.2}
\[
\begin{array}{l@{\qquad}l}
\multicolumn{1}{c}{\text{vermöge des Teils}}&
\multicolumn{1}{c}{\text{[zur Differentialgleichung}}\\
\multicolumn{1}{c}{\text{[von }\theta\text{:]}}&
\multicolumn{1}{c}{\text{für }\theta\text{:]}}\\
&\multicolumn{1}{c}{\tfrac32nng\times}\\
+\tfrac58eeg\sin(2M-\lambda)&-\tfrac58ee\sin(2E-2M+\lambda)\\
-\tfrac98n\varepsilon g\sin(\lambda+a)&+\tfrac98n\varepsilon\sin(2E-\lambda-a)\\
+\tfrac98n\varepsilon g\sin(\lambda-a)&-\tfrac98n\varepsilon\sin(2E-\lambda+a)\\
+\tfrac38n\varepsilon g\sin(2E-\lambda+a)&-\tfrac38n\varepsilon\sin(\lambda-a)\\
-\tfrac78n\varepsilon g\sin(2E-\lambda-a)&+\tfrac78n\varepsilon\sin(\lambda+a).
\end{array}
\]
\endgroup
\noindent Folglich kommt zu dem Wert von \(\theta\) noch hinzu:
\[
+g\left\{\tfrac{15}{64}nee\sin(2E-2M+\lambda)\right\}
\]
\VIIInlineSourceHead{\SourceLeaf{637}}{}{THEORIE DER BEWEGUNG DES MONDES.}{631}
\noindent und es werden die Koeffizienten von
\[
\begin{array}{r|l}
\multicolumn{1}{c}{g\times\sin}&\\
\lambda+a&-\tfrac98n\varepsilon\left(1-\tfrac{23}{24}n\right)\\
\lambda-a&+\tfrac98n\varepsilon\left(1-\tfrac18n\right)\\
2E-\lambda+a&+\tfrac38n\varepsilon\left(1+\tfrac{19}{8}n\right)\\
2E-\lambda-a&-\tfrac78n\varepsilon\left(1+\tfrac{65}{56}n\right).
\end{array}
\]
\par\noindent\hspace*{\parindent}Um diese Formel mit den [\textsc{Mayer}schen] Tafeln vergleichen zu können,
sind erst noch verschiedene Reduktionen damit vorzunehmen. —

\par\noindent\hspace*{\parindent}I. Müssen wir darin statt \(E\), d.\,i. der Entfernung des Mondes von einer
fingierten mit einer mittleren Geschwindigkeit, die der des Mondes proportional
ist, laufenden Sonne, \(E^{\prime}\), die Entfernung des Mondes von der wahren Sonne
einführen.

\par\noindent\hspace*{\parindent}II. Anstatt \(\lambda\), der Entfernung des Mondes in der Ekliptik von einem
fingierten und mit einer der des Mondes proportionalen Geschwindigkeit
laufenden Knoten, haben wir \(\lambda^{\prime}\), die Entfernung des Mondes in der Bahn
von einem gleichförmig laufenden Knoten in Rechnung zu bringen.

\par\noindent\hspace*{\parindent}III. Gleichfalls statt \(M\) ist \(M^{\prime}\), Entfernung vom gleichförmig vorrückenden
Apogäum und

\par\noindent\hspace*{\parindent}IV. Statt \(a\) ist \(a^{\prime}\), die wirkliche mittlere Anomalie der Sonne zu setzen.

\par\noindent\hspace*{\parindent}Endlich V. ist aus \(\theta\), der Tangente der Breite, die Breite selbst, \(\beta\),
abzuleiten. Zu diesem Zweck haben wir folgende Gleichungen:
\[
\begin{aligned}
\text{I.}\quad E={}&E^{\prime}-2\varepsilon\sin a+\tfrac54\varepsilon\varepsilon\sin2a
 +2ne\sin M+\tfrac34nee\sin2M\\
&-\tfrac{11}{8}n^3\sin2E+\tfrac{15}{4}nne\sin(2E-M)
 +\tfrac14ngg\sin2\lambda-3nn\varepsilon\sin a
\end{aligned}
\]
\[
\begin{aligned}
\text{II.}\quad\lambda={}&\lambda^{\prime}
 -\left(\tfrac14gg-\tfrac18g^4\right)\sin2\lambda^{\prime}
 +\tfrac{1}{32}g^4\sin4\lambda\\
&-\zeta\bigl\{2e\sin M+\tfrac34ee\sin2M-\tfrac{11}{8}nn\sin2E\\
&\qquad+\tfrac{15}{4}ne\sin(2E-M)+\tfrac14gg\sin2\lambda-3n\varepsilon\sin a\bigr\}
\end{aligned}
\]
\[
\text{III.}\quad M=M^{\prime}+2e\eta\sin M
\]
\[
\text{IV.}\quad a=a^{\prime}+2ne\sin M
\]
\[
\text{V.}\quad\beta=\theta-\tfrac13\theta^3+\tfrac15\theta^5.
\]
\clearpage
\endgroup

\clearpage
\begingroup
\fancyhead[L]{\small THEORIE DER BEWEGUNG DES MONDES.}
\GaussNewcommand{\headrulewidth}{0pt}
\VIIInlineSourceHead{\SourceLeaf{638}}{632}{NACHLASS.}{}
\par\noindent\hspace*{\parindent}Da in dem Wert von \(\theta\) die Größe \(M\) in keinen Teilen einer höheren
Ordnung als der dritten vorkommt, so sieht man leicht, dass die Reduktion
III nur Glieder der sechsten Ordnung hinzufügen würde; daher schlechtweg
\(M=M^{\prime}\) zu schreiben ist. — Nachdem alle Reduktionen vorgenommen sind,
findet sich endlich, dass man, um \(\beta\) zu erhalten, in \(\theta\) statt \(E,\lambda,M,a\) resp.
\(E^{\prime},\lambda^{\prime},M^{\prime},a^{\prime}\) schreiben und noch folgende Teile hinzufügen müsse:
\begin{center}
\makebox[.75\linewidth][s]{.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.}\\[4pt]
\makebox[.75\linewidth][s]{.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.}
\end{center}
\par\noindent\hspace*{\parindent}Die \textsc{Mayer}schen Tafeln haben noch etwas Eigentümliches. Es wird
nämlich darin nicht die wahre Anomalie \(M^{\prime}\), sondern ein gleichsam Mittelding
zwischen wahrer und mittlerer Anomalie, \(M^{\prime\prime}\), gebraucht, und an den
Ort des mittleren Knotens wird eine Verbesserung angebracht, die von \(a\) abhängt
und dazu dient, die Teile, deren Argumente \(a+\lambda\) und \(2a+\lambda\) sind,
wegzuschaffen. Diesem zufolge hat man
\[
\begin{aligned}
M^{\prime}={}&M^{\prime\prime}-2e\sin M^{\prime\prime}
 +\tfrac54ee\sin2M^{\prime\prime}\\
&+\tfrac{11}{8}nn\sin2E^{\prime}-\tfrac14gg\sin2\lambda
\end{aligned}
\]
\[
\lambda^{\prime}=\lambda^{\prime\prime}
 +\left(\tfrac94n\varepsilon-\tfrac{207}{96}nn\varepsilon
 -\tfrac94n^3\varepsilon\right)\sin a
 -\tfrac{27}{32}n\varepsilon\varepsilon\sin2a,
\]
\noindent und sonach wären noch folgende Teile hinzuzufügen:
\begin{center}
\makebox[.75\linewidth][s]{.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.}\\[4pt]
\makebox[.75\linewidth][s]{.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.}
\end{center}
\par\noindent\hspace*{\parindent}Auf diese Weise findet sich mit Weglassung aller Glieder der 5\textsuperscript{ten}
Ordnung, wo sie entweder allein stehen oder wo man ohnehin nicht auf sie
rechnen kann:
\[
\beta=g\times
\]
\begin{landscape}
\begingroup\small
\setlength{\LTpre}{0pt}\setlength{\LTpost}{0pt}
\setlength{\tabcolsep}{3pt}
\GaussNewcommand{\arraystretch}{1.10}

\VIIInlineSourceHead{\SourceLeaf{639}}{}{THEORIE DER BEWEGUNG DES MONDES.}{633}
%
\endgroup
\par\vskip1pt\noindent\hspace*{\parindent}Diese Formel stimmt mit den Tafeln durchgängig so genau überein, als
man sich auf diese selbst verlassen kann.
\par\nobreak\kern2pt\nointerlineskip
\hbox to \linewidth{\hfil\rule{3cm}{.4pt}\hfil}
\end{landscape}
\endgroup

\clearpage
\begingroup
\fancyhead[L]{\small THEORIE DER BEWEGUNG DES MONDES.}
\GaussNewcommand{\headrulewidth}{0pt}
\VIIInlineSourceHead{\SourceLeaf{640}}{634}{NACHLASS.}{}
\begin{center}
\textbf{FÜNFTER ABSCHNITT.}\\[8pt]
\textit{Zweite Näherung für die Länge.}
\end{center}
\par\noindent\hspace*{\parindent}Wir nehmen zunächst die 2\textsuperscript{te} Fundamentalgleichung vor und entwickeln
\[
\begin{aligned}
\frac{\mathrm du^2}{\mathrm dv^2}\pi
={}&\tfrac32nn\frac{\mathrm du^2}{\mathrm dv^2}\frac{B^3}{R^3}
\Bigl\{\sin2(v-V)\\
&+\frac{1}{Rp}\bigl(\tfrac14\sin(v-V)+\tfrac54\sin3(v-V)\bigr)\Bigr\}.
\end{aligned}
\]
\noindent Setzen wir hier \(\dfrac{1}{Rp}\) als Konstante an und bezeichnen sie mit \(7\),
so lässt sich der zweite Faktor dieses Ausdrucks in [die Form bringen:]
\[
\begin{aligned}
&(1-4\varepsilon\varepsilon)\sin2E+\tfrac14\,7\sin E+\tfrac54\,7\sin3E\\
&\quad+2\varepsilon\sin(2E+a)-2\varepsilon\sin(2E-a)\\
&\quad+\tfrac34\varepsilon\varepsilon\sin(2E+2a)+\tfrac{13}{4}\varepsilon\varepsilon\sin(2E-2a)\\
&\quad-2ne\sin(2E+M)+2ne\sin(2E-M)\\
&\quad+\tfrac34nee\sin(2E-2M)+\tfrac14ngg\sin(2E-2\lambda)\\
&\quad\bigl[-\tfrac34nee\sin(2E+2M)-\tfrac14ngg\sin(2E+2\lambda)\bigr];
\end{aligned}
\]
\noindent folglich
\[
\left[\frac{\mathrm du^2}{\mathrm dv^2}\pi\right]
=\tfrac32nn(1+2ee+\tfrac32\varepsilon\varepsilon)\times
\]
\[

\]
\VIIInlineSourceHead{\SourceLeaf{641}}{}{THEORIE DER BEWEGUNG DES MONDES.}{635}
\[
%
\]
\noindent Folglich gibt die Integration
\[
\log pp\frac{\mathrm du}{\mathrm dv}=\log A+
\]
\[
%
\right]}
\end{array}
\]
\par\noindent\hspace*{\parindent}Daraus ergibt sich unmittelbar der Wert von \(p^4\dfrac{\mathrm du^2}{\mathrm dv^2}\), den wir in die erste
Gleichung einsetzen müssen. Er ist
\[
=A(1+\text{vorhergehende Gleichungen verdoppelt}+\tfrac{9}{16}n^4+\tfrac{9}{16}n^4\cos4E).
\]
\noindent Aus der oben gefundenen Formel für \(\theta\) ergibt sich außerdem leicht:\par
\nopagebreak
\vfill
\noindent\hfill80\textsuperscript{*}\par
\clearpage
\endgroup

\clearpage
\begingroup
\fancyhead[L]{\small THEORIE DER BEWEGUNG DES MONDES.}
\GaussNewcommand{\headrulewidth}{0pt}
\VIIInlineSourceHead{\SourceLeaf{642}}{636}{NACHLASS.}{}
\[
\begin{aligned}
(1+\theta\theta)^{-\frac32}
={}&1-\tfrac34gg-\tfrac{27}{256}nngg+\tfrac{45}{64}g^4\\
&+(\tfrac34gg-\tfrac{15}{16}g^4)\cos2\lambda
 +\tfrac{15}{64}g^4\cos4\lambda\\
&-\tfrac{9}{16}ngg(1+\tfrac14n)\cos(2E-2\lambda)\\
&-\tfrac{15}{16}ggee\cos(2M-2\lambda)
 -\tfrac{27}{16}ngg\varepsilon\cos(2\lambda+a)\\
&+\tfrac{27}{16}ngg\varepsilon\cos(2\lambda-a)\\
&-\tfrac{9}{16}ngg\varepsilon\cos(2E-2\lambda+a)
 +\tfrac{21}{16}ngg\varepsilon\cos(2E-2\lambda-a)\\
&+\tfrac{9}{16}ngg(1+\tfrac14n)\cos2E
 +\tfrac{15}{16}ggee\cos2M\\
&+\tfrac{9}{16}ngg\varepsilon\cos(2E+a)
 -\tfrac{21}{16}ngg\varepsilon\cos(2E-a)\\
&\bigl[-\tfrac{27}{256}nngg\cos(4E-2\lambda\bigr].
\end{aligned}
\]
\noindent Durch Multiplikation dieser Teile unter Einbeziehung des Faktors \(k\) erhält
man \(p^4\dfrac{\mathrm du^2}{\mathrm dv^2}\dfrac{k}{(1+\theta\theta)^{\frac32}}\).
\par\noindent\hspace*{\parindent}Es bleibt also noch zu entwickeln
\[
\begin{aligned}
&nn\frac{B^3}{R^3}\frac{\mathrm du^2}{\mathrm dv^2}
 \Bigl\{\Bigl(\tfrac12+\tfrac32\cos2(v-V)
 +7\bigl(\tfrac98\cos E+\tfrac{15}{8}\cos3E\bigr)\Bigr)p\\
&\qquad-\Bigl(\tfrac32\sin2(v-V)
 +7\bigl(\tfrac38\cos E+\tfrac{15}{8}\cos3E\bigr)\Bigr)
 \frac{\mathrm dp}{\mathrm dv}\Bigr\}\\
&=nnh\frac{B^3}{R^3}\frac{\mathrm du^2}{\mathrm dv^2}
 \Bigl\{\tfrac12\frac{p}{h}+\tfrac98\,7\cos E+\tfrac{15}{8}\,7\cos3E
 +\tfrac32\cos2(v-V)\\
&\qquad-\tfrac32e\cos(2(v-V)-M)-\tfrac{45}{16}ne\cos M
 +\tfrac94nn-\tfrac34nn\cos4E\\
&\qquad-\tfrac{9}{16}gg\cos(2E-2\lambda)
 +\tfrac{3}{16}gg\cos(2E+2\lambda)\Bigr\}.
\end{aligned}
\]
\noindent Die Entwicklung des letzten Faktors ergibt
\[
\begin{aligned}
\cos2(v-V)
={}&(1-4\varepsilon\varepsilon)\cos2E
 +2\varepsilon\cos(2E+a)-2\varepsilon\cos(2E-a)\\
&+\tfrac34\varepsilon\varepsilon\cos(2E+2a)
 +\tfrac{13}{4}\varepsilon\varepsilon\cos(2E-2a)\\
&-2ne\cos(2E+M)+2ne\cos(2E-M)\\
\cos(2(v-V)\mathord{.}-M)
={}&\cos(2E-M)+2\varepsilon\cos(2E-M+a)\\
&-2\varepsilon\cos(2E-M-a).
\end{aligned}
\]
\noindent Folglich
\[
\begin{aligned}
&\frac{\mathrm du^2}{\mathrm dv^2}
 \Bigl(\psi p-\pi\frac{\mathrm dp}{\mathrm dv}\Bigr)=\\
&nnh\frac{B^3}{R^3}\frac{\mathrm du^2}{\mathrm dv^2}
 \Bigl\{\tfrac12\frac{p}{h}+\tfrac94nn
 +\tfrac32(1-4\varepsilon\varepsilon)\cos2E-\tfrac34nn\cos4E\\
&\qquad+\tfrac98\,7\cos E+\tfrac{15}{8}\,7\cos3E\\
&\qquad-\tfrac{45}{16}ne\cos M-3ne\cos(2E+M)
 -\tfrac32e(1-2n)\cos(2E-M)\\
&\qquad+3\varepsilon\cos(2E+a)-3\varepsilon\cos(2E-a)
 +\tfrac98\varepsilon\varepsilon\cos(2E+2a)\\
&\qquad+\tfrac{39}{8}\varepsilon\varepsilon\cos(2E-2a)\\
&\qquad-3e\varepsilon\cos(2E-M+a)+3e\varepsilon\cos(2E-M-a)
 +\tfrac{3}{16}gg\cos(2E+2\lambda)\\
&\qquad-\tfrac{9}{16}gg\cos(2E-2\lambda\Bigr\}.
\end{aligned}
\]
\endgroup

\begingroup
\fancyhead[L]{\small THEORIE DER BEWEGUNG DES MONDES.}
\GaussNewcommand{\headrulewidth}{0pt}
\Needspace{29\baselineskip}\VIIInlineSourceHead{\SourceLeaf{643}}{}{THEORIE DER BEWEGUNG DES MONDES.}{637}
\par\noindent Da \(\dfrac{B^3}{R^3}\dfrac{\mathrm du^2}{\mathrm dv^2}\) bereits oben entwickelt wurde und
\[
h=AAk(1-\tfrac12nn-\tfrac34gg),
\]
\noindent ergibt sich schließlich die erste Gleichung:
\[
\begin{aligned}
0={}&\frac{\mathrm d\mathrm dp}{\mathrm dv^2}+p(1+\tfrac12nn)\\
&+AAk\Bigl\{-(1+\tfrac{9}{16}n^4-\tfrac34gg-\tfrac{27}{256}nngg+\tfrac{45}{64}g^4)\\
&\hspace{42mm}-\tfrac{15}{8}n^4+\tfrac34nn\varepsilon\varepsilon\Bigr\}\\
&+h\times
\end{aligned}
\]
\[

\]
\begingroup
\GaussNewcommand{\thefootnote}{}
\footnotetext{[*) Die links stehenden Glieder ergeben sich aus \(p^4\dfrac{\mathrm du^2}{\mathrm dv^2}\dfrac{k}{(1+\theta\theta)^{\frac32}}\), die rechts stehenden aus
\(\dfrac{\mathrm du^2}{\mathrm dv^2}\bigl(\pi\psi-\dfrac{\mathrm dp}{\mathrm dv}\pi\bigr)\).]}
\endgroup
\VIIInlineSourceHead{\SourceLeaf{644}}{638}{NACHLASS.}{}
\[
%
\]
\noindent Damit ergibt sich durch Integration
\[
p=h(1+
\]
\[
%
\]
\VIIInlineSourceHead{\SourceLeaf{645}}{}{THEORIE DER BEWEGUNG DES MONDES.}{639}
\[
%
\right]
\end{array}
\]
\begin{center}\rule{4cm}{0.4pt}\end{center}

\clearpage
\endgroup

\clearpage
\begingroup
\fancyhead[L]{}
\GaussNewcommand{\headrulewidth}{0pt}
\SourceLeaf{646}
\needspace{6\baselineskip}
\pdfbookmark[1]{Bemerkungen zur Theorie der Bewegung des Mondes}{de-moon-bemerkungen}
\begin{center}\large BEMERKUNGEN ZUR THEORIE DER BEWEGUNG DES MONDES.\end{center}

\par\noindent\hspace*{\parindent}Die vorstehend abgedruckte »Theorie der Bewegung des Mondes«, die auf einem Konvolut von
Blättern steht, ist unvollendet geblieben. Außer dem abgedruckten Manuskript befinden sich im Nachlass noch zwei
frühere, weniger ausgeführte Entwürfe. In \textsc{Gauss}’ wissenschaftlichem Tagebuch findet sich unter 1801
August die Notiz »\textit{Theoriam motus Lunae aggressi sumus}«. Die Entstehung des Manuskripts wird man
tatsächlich in diese Zeit setzen müssen. Neben der Handschrift und der Darstellungsweise spricht auch der
Umstand für diese frühe Entstehungsperiode, dass die Anomalien vom Apogäum statt vom Perigäum gezählt
sind. Vgl. dazu die Ceresstörungen.

\par\noindent\hspace*{\parindent}Das Interesse, das diese \textsc{Gauss}schen Untersuchungen gegenüber den Methoden anderer, auch späterer
Autoren, bieten, konzentriert sich auf die ihm eigene Behandlung der Differentialgleichungen der Mondbewegung.
Die Durchführung der Integration und die Ermittlung der Störungsglieder ist unvollständig
geblieben. Nur die Breitenstörungen sind vollständig, und offenbar hat \textsc{Gauss} diese Papiere später nie
wieder zur Hand genommen. Auch hat er sich sonst nirgends darüber geäußert, auch nicht in dem 1802
beginnenden Briefwechsel mit \textsc{Olbers}. Im Jahr 1802 erschien auch bereits der dritte Band von \textsc{Laplaces}
Mécanique céleste mit der Mondtheorie, wodurch die von \textsc{Gauss} begonnenen Entwicklungen überholt
wurden. Auch dieser Umstand sowie der direkte Anschluss an \textsc{Tobias Mayer} sprechen für die erwähnte
frühe Abfassungszeit.

\par\noindent\hspace*{\parindent}Die Form, in der sich schließlich bei \textsc{Gauss} die Störungen darstellen, ist dieselbe wie die \textsc{Plana}sche
(1832), da beide die Divisoren nach Potenzen der Größe \(n\) (Verhältnis der Umlaufzeiten von Mond und
Sonne) entwickeln.

\par\noindent\hspace*{\parindent}Einige kleine Zusätze und Verbesserungen sind gemacht worden, um die Resultate wenigstens in den
von \textsc{Gauss} zunächst angenommenen Grenzen vollständig und richtig zu geben. So sind bei der Integration
der zweiten Gleichung des dritten Abschnitts, S.~622, die Glieder in \(\varepsilon\sin(2E\pm a)\) hinzugefügt und in
den folgenden Gleichungen beibehalten worden, obwohl sie, wie \textsc{Gauss} bemerkt, dort fortgelassen werden
können, weil sie auch nach den Integrationen nur von der dritten Ordnung sind. Indessen ist ihre Berücksichtigung
für die zweite Annäherung erforderlich, um die Koeffizienten der analogen Glieder im Ausdruck
für \(\frac{\mathrm du^2}{\mathrm dv^2}\pi\), S.~634, richtig zu erhalten.

\par\noindent\hspace*{\parindent}Im vierten Abschnitt ist die Differentialgleichung für \(\theta\) bis zu den Gliedern 5.~Ordnung einschließlich
genau. Nach der Integration fehlen also naturgemäß die Glieder, welche durch den Divisor \(n\) in die
5.~Ordnung aufrücken, sowie das Glied in \(\sin(2E-\lambda+2a)\), das den Divisor \(nn\) erhält und dessen
Fehlen \textsc{Gauss} durch einen \(*\) andeutet. Es ergibt sich nach \textsc{Plana} zu \(-\frac{9}{32}n\varepsilon\varepsilon\sin(2E-\lambda+2a)\).
Bei der Transformation auf die \textsc{Mayer}sche Form, S.~631---633, sind die Verzeichnisse der hinzutretenden Glieder,
welche übrigens nicht vollständig sind, beim Abdruck fortgelassen worden. Auch ist die Gegenüberstellung
der \textsc{Gauss}schen und \textsc{Mayer}schen Resultate keiner Kontrollrechnung unterworfen worden.

\VIIInlineSourceHead{\SourceLeaf{647}}{}{BEMERKUNGEN.\quad THEORIE DER BEWEGUNG DES MONDES.}{641}
\par\noindent\hspace*{\parindent}Im fünften Abschnitt hat \textsc{Gauss} die Differentialgleichung für \(p\) nur bis zu den Gliedern vierter Ordnung
einschließlich aufgestellt. Bei der Entwicklung des Ausdrucks für \(\sin 2(v-V)\) sind indessen einige
Glieder dritter Ordnung mitgenommen, weil sie bei der Integration kleine Divisoren erhalten. Die beiden
Glieder in Klammern sind hier lediglich deswegen hinzugesetzt, weil \textsc{Gauss} bei Aufstellung des darauf
folgenden Ausdrucks sie berücksichtigt hat. Der schließliche Ausdruck von \(p\) enthält selbstverständlich
die Glieder unterhalb der 5.~Ordnung nicht, die bei der Integration aus Gliedern 5.~Ordnung entstehen.
Einzelne dieser Glieder hatte \textsc{Gauss} zwar schon in seinem Manuskript nachträglich hinzugefügt. Da
das aber nur ganz vereinzelt und flüchtig geschehen ist und auch vielfach noch nicht die richtigen Werte
gegeben waren, wurden sie nicht mitabgedruckt. Auch sonst fanden sich einige Unrichtigkeiten,
die verbessert worden sind. \textsc{Gauss} hat hier offenbar seine Untersuchungen ziemlich plötzlich abgebrochen,
ohne seine Rechnungen bereits geprüft zu haben.
\begin{flushright}\textsc{Brendel}.\end{flushright}
\par\begin{center}\rule{.24\linewidth}{.4pt}\end{center}
\clearpage
\endgroup

\clearpage
\begingroup
\fancyhead[L]{\small BERICHTIGUNGEN UND ZUSÄTZE.}
\GaussNewcommand{\headrulewidth}{0pt}
\SourceLeaf{648}
\needspace{8\baselineskip}
\pdfbookmark[1]{Berichtigungen und Zusätze}{de-vii-berichtigungen}
\begin{center}\large BERICHTIGUNGEN UND ZUSÄTZE.\end{center}
\begin{center}\rule{.09\linewidth}{.4pt}\end{center}

\par\noindent\hspace*{\parindent}Seite 39, Zeile 5 statt »imaginarium« lies »imaginariam«.

\par\noindent\hspace*{\parindent}Seite 302, Zeile 13 statt »Art. 117« lies »Art. 177«.

\par\noindent\hspace*{\parindent}Seite 547 sind am Schluss des Ausdrucks für \(\delta\tilde{\omega}\) die in den Bemerkungen auf Seite 607 angeführten
Glieder hinzuzufügen.

\par\noindent\hspace*{\parindent}Seite 547, Zeile 13 v. u. statt »\(142^{\circ}\,23^{\prime}\,38^{\prime\prime}\)« lies »\(42^{\circ}\,23^{\prime}\,38^{\prime\prime}\)«.

\par\noindent\hspace*{\parindent}Seite 561, Zeile 3 statt »[11.]« lies »[12.]«.
\par\begin{center}\rule{.24\linewidth}{.4pt}\end{center}
\clearpage
\endgroup

\clearpage
\begingroup
\fancyhead[L]{\small BEMERKUNGEN ZUM SIEBTEN BAND.}
\GaussNewcommand{\headrulewidth}{0pt}
\SourceLeaf{649}
\needspace{8\baselineskip}
\pdfbookmark[1]{Bemerkungen zum siebten Band}{de-vii-volume-note}
\begin{center}\large BEMERKUNGEN ZUM SIEBTEN BAND.\end{center}
\begin{center}\rule{.09\linewidth}{.4pt}\end{center}

\par\noindent\hspace*{\parindent}Der vorliegende siebte Band von \textsc{Gauss}’ Werken bringt zunächst den Neudruck der Theoria motus.
Dieselbe ist bekanntlich bereits durch \textsc{Schering} im Jahre 1871 im Verlag von F. A. Perthes in einer den
Bänden I--VI der Gesamtausgabe entsprechenden Ausstattung unter Hinzufügung einiger Notizen aus dem
Nachlass neu herausgegeben worden; es schien aber trotzdem geboten, einen solchen Abdruck auch in den
vorliegenden siebten Band der Gesamtausgabe aufzunehmen, wobei nach genauer Durchsicht noch einige
weitere Inkorrektheiten der ersten Ausgabe verbessert werden konnten; auch wurden die numerischen Beispiele
einer genauen Nachrechnung unterzogen und eine große Reihe hier neu aufgefundener Fehler verbessert
oder, wo dies nicht möglich war, wenigstens angegeben. Ferner wurde das Werk durch eine
große Anzahl darauf bezüglicher neuer Notizen aus dem Nachlass bereichert.

\par\noindent\hspace*{\parindent}Außerdem bringt der Band den bisher noch unveröffentlichten gesamten theoretisch-astronomischen
Nachlass von \textsc{Gauss}, vor allem \textsc{Gauss}’ Untersuchungen über die Störungen der Pallas, deren Bekanntmachung
von den Fachmännern seit Jahrzehnten mit Spannung erwartet wurde und die auch noch heute
großes Interesse bieten werden.

\par\noindent\hspace*{\parindent}Zwei kleinere Aufsätze, welche bereits in Band VI aufgenommen wurden, sind wieder mit abgedruckt
worden, weil es der Zusammenhang mit den Nachlassnotizen wünschenswert erscheinen ließ, nämlich die
Aufsätze über den Zodiakus der Himmelskörper, Seite 313, und über die Tafel zur parabolischen Bewegung,
Seite 371.

\par\noindent\hspace*{\parindent}Die Bearbeitung, wie die Redaktion, lag in den Händen von Herrn \textsc{Brendel} in Göttingen.

\par\noindent\hspace*{\parindent}Bei der Bearbeitung der Ceres- und der Pallasstörungen wurde eine weitgehende Ergänzung der
Nachlassnotizen durch den Bearbeiter notwendig; es sind deshalb die Notizen, für die aus dem Nachlass
meist nur einzelne Formeln und Zahlen entnommen werden konnten, in Petit gesetzt. Ebenso wurde des
Raumes wegen der Petitsatz für den Druck der größeren Zahlentabellen gewählt, auch wenn die Zahlen aus
dem Nachlass stammen.

\par\noindent\hspace*{\parindent}Sonst sind stets, wie in den übrigen Bänden, die Einschaltungen des Bearbeiters durch eckige
Klammern [\,], die Notizen aus dem Briefwechsel u. a., die nicht von \textsc{Gauss} herrühren, in geschweifte
Klammern \(\bigl\{\bigr\}\) gesetzt.

\par\noindent\hspace*{\parindent}Weitere den Abdruck der einzelnen Notizen betreffende Hinweise findet man in den Bemerkungen
des Bearbeiters hinter jeder einzelnen Abteilung.
\begin{flushright}\textsc{F. Klein}.\end{flushright}
\par\begin{center}\rule{.24\linewidth}{.4pt}\end{center}
\noindent\hfill81\textsuperscript{*}\par
\clearpage
\endgroup

\clearpage
\begingroup
\fancyhead[L]{\small INHALT.}
\GaussNewcommand{\headrulewidth}{0pt}
\begingroup
\GaussNewcommand{\ContentsEntry}[4]{\par\begingroup\leftskip=#1\relax\rightskip=0pt plus 1fil\parfillskip=0pt\hangindent=1.5em\hangafter=1\noindent#2\nobreak\hspace{.4em}\mbox{#4}\nobreak\hspace{.5em}\hfill\mbox{#3}\par\endgroup}
\GaussNewcommand{\ContentsPoint}{\hbox to .38em{\hfil.\hfil}}
\GaussNewcommand{\ContentsText}[2]{\par\begingroup\leftskip=#1\relax\hangindent=1.5em\hangafter=1\noindent#2\par\endgroup}
\GaussNewcommand{\ContentsHeading}[1]{\needspace{4\baselineskip}\begin{center}#1\end{center}}
\GaussNewcommand{\ContentsRule}{\begin{center}\rule{.14\linewidth}{.4pt}\end{center}}
\GaussNewcommand{\ContentsJupiter}{\text{\mdseries\GaussWasy{88}}}
\GaussNewcommand{\ContentsPallas}{\text{\mdseries\GaussGlyph{26B4}{GaussPallas.pdf}}}
\SourceLeaf{650}
\needspace{10\baselineskip}
\pdfbookmark[1]{Inhalt}{de-vii-historical-inhalt}
\ContentsHeading{{\Large INHALT.}}
\ContentsHeading{{\large GAUSS’ WERKE, BAND VII.}\\THEORETISCHE ASTRONOMIE.}
\ContentsRule
\ContentsHeading{THEORIA MOTUS CORPORUM COELESTIUM IN SECTIONIBUS\\CONICIS SOLEM AMBIENTIUM.}
\ContentsEntry{1.5em}{Vorwort}{Seite 3}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsText{1.5em}{Erstes Buch. Allgemeine Beziehungen zwischen den Größen, durch die die Bewegungen der Himmelskörper um die Sonne bestimmt werden.}
\ContentsEntry{3em}{Abschnitt I. Beziehungen für einen einzelnen Ort in der Bahn}{--- 13}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{3em}{Abschnitt II. Beziehungen für einen einzelnen Ort im Raum}{--- 59}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{3em}{Abschnitt III. Beziehungen zwischen mehreren Orten in der Bahn}{--- 100}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{3em}{Abschnitt IV. Beziehungen zwischen mehreren Orten im Raum}{--- 148}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsText{1.5em}{Zweites Buch. Untersuchung der Bahnen von Himmelskörpern aus geozentrischen Beobachtungen.}
\ContentsEntry{3em}{Abschnitt I. Bestimmung einer Bahn aus drei vollständigen Beobachtungen}{--- 155}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{3em}{Abschnitt II. Bestimmung einer Bahn aus vier Beobachtungen, von denen nur zwei vollständig sind}{--- 222}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{3em}{Abschnitt III. Bestimmung einer Bahn, die einer beliebigen Anzahl von Beobachtungen möglichst genau genügt}{--- 236}{}
\ContentsEntry{3em}{Abschnitt IV. Über die Bestimmung von Bahnen unter Berücksichtigung der Störungen}{--- 258}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Tafeln}{--- 263}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{0pt}{Bemerkungen}{--- 281}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsRule
\ContentsHeading{ZUSÄTZE ZUR THEORIA MOTUS CORPORUM COELESTIUM\\UND ANDERE NACHTRÄGE ZUR ELLIPTISCHEN BEWEGUNG.}
\ContentsText{0pt}{I. Zusätze zur Theoria motus.}
\ContentsText{1.5em}{\textit{Nachlass.}}
\ContentsEntry{1.5em}{Zu Art. 7. Genäherte Formeln für die größte Mittelpunktsgleichung}{--- 291}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Zu Art. 53. Projektion einer Planetenbahn auf die Ekliptik}{--- 291}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}

\SourceLeaf{651}
\needspace{4\baselineskip}
\noindent\hfill INHALT.\hfill 645\par
\ContentsEntry{1.5em}{Zu Art. 70. Zur Berechnung der Parallaxe}{Seite 295}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Zu Art. 76--77. Allgemeine Differentialformeln für die geozentrischen Orte der Planeten}{--- 296}{\ContentsPoint}
\ContentsEntry{1.5em}{Zu Art. 78. Direkte Auflösung der Gleichungen \(\sin(P-A)=k\sin(Q-B),\ \sin(P-A')=k'\sin(Q-B')\)}{--- 297}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Zu Art. 88--90. Näherungsformel, um aus \(\sin\frac14\varphi\) den Logarithmus von \(\dfrac{\varphi-\sin\varphi}{\frac43\sin\frac12\varphi^3}\) zu finden; Vorschriften, um den logarithmischen Sinus eines kleinen Bogens zu finden}{--- 299}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsText{1.5em}{\textit{Veröffentlichungen.}}
\ContentsEntry{1.5em}{Zu Art. 90 und 100. Zur Auflösung der Aufgabe, aus zwei Radiusvektoren und dem eingeschlossenen Winkel die elliptischen oder hyperbolischen Elemente zu bestimmen}{--- 300}{\ContentsPoint}
\ContentsEntry{1.5em}{Zu Art. 114 und 177. Druckfehler in Dr. \textsc{Gauss}’ Theoria motus etc. vom Senator Bar. \textsc{Oriani}; über das Integral \(\int\limits_0^\infty e^{-tt}\mathrm{d}t=\frac12\BareRoot{\pi}\)}{--- 301}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\kern.38em\ContentsPoint}
\ContentsText{1.5em}{\textit{Nachlass.}}
\ContentsEntry{1.5em}{Zu Art. 138. Kriterium für den Fall, dass der die geozentrische Bewegung tangierende Großkreis durch den Sonnenort geht}{--- 303}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Zu Art. 140. Ableitung einiger Gleichungen dieses Artikels}{--- 304}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsText{1.5em}{\textit{Veröffentlichung.}}
\ContentsEntry{1.5em}{Zu Art. 182--184. Berichtigungen}{--- 307}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsText{1.5em}{\textit{Nachlass.}}
\ContentsEntry{1.5em}{Zu Art. 183. Bestimmung der wahrscheinlichen Fehler der Resultate der Methode der kleinsten Quadrate}{--- 307}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Zusammenhang des Anfangszustands mit den Elementen einer Planetenbahn}{--- 309}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Über die Verbesserung der Elemente eines Planeten durch vier beobachtete Oppositionen}{--- 310}{\ContentsPoint}
\ContentsEntry{1.5em}{Differentialformeln bei Berechnung der Oppositionen}{--- 311}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsText{0pt}{II. Über die Zodiaken der Himmelskörper.}
\ContentsText{1.5em}{\textit{Veröffentlichung.}}
\ContentsEntry{1.5em}{Schreiben des Herrn Geheimen Hofrats \textsc{Gauss} an den Herausgeber der Astronomischen Nachrichten}{--- 313}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsText{1.5em}{\textit{Nachlass.}}
\ContentsEntry{1.5em}{Zodiakus auf der Himmelskugel}{--- 316}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Zodiakus}{--- 319}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{0pt}{Bemerkungen}{--- 322}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsRule
\ContentsHeading{ZUR PARABOLISCHEN BEWEGUNG.}
\ContentsText{0pt}{I. Zur Kometenbahnbestimmung.}
\ContentsText{1.5em}{\textit{Nachlass.}}
\ContentsEntry{1.5em}{Parabolische Bewegung. Zeit aus zwei Radiusvektoren und der Sehne}{--- 325}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Zur Berechnung der Sehne aus der Zeit und der Summe der beiden Radien}{--- 327}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Zur parabolischen Bewegung. Bestimmung der Elemente aus zwei Radiusvektoren und der Sehne}{--- 327}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Verhältnis von Dreieck und Sektor zwischen zwei Radiusvektoren in der parabolischen Bewegung}{--- 329}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}

\SourceLeaf{652}
\needspace{4\baselineskip}
\noindent 646\hfill INHALT.\hfill\mbox{}\par
\ContentsText{1.5em}{\textit{Briefwechsel.}}
\ContentsEntry{1.5em}{Annäherungsformel für die Zwischenzeit: \textsc{Gauss} an \textsc{Olbers} 1815 Januar 7}{Seite 332}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{13em}{\textsc{Gauss} an \textsc{Olbers} 1815 Januar 13}{--- 335}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsText{1.5em}{\textit{Nachlass.}}
\ContentsEntry{1.5em}{Allgemeine Theorie der Berechnung der Kometenbahnen, nebst Anwendung auf den zweiten Kometen des Jahres 1813}{--- 338}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsText{1.5em}{\textit{Briefwechsel.}}
\ContentsText{1.5em}{Supplement zur Theoria motus corporum coelestium:}
\ContentsEntry{10em}{\textsc{Gauss} an \textsc{Olbers} 1815 Mai 29}{--- 350}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{10em}{\textsc{Gauss} an \textsc{Olbers} 1815 Juni 24}{--- 350}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsText{0pt}{II. Zur Berechnung der wahren Anomalie in der parabolischen Bewegung.}
\ContentsText{1.5em}{\textit{Nachlass.}}
\ContentsEntry{1.5em}{Tabula nova motus parabolici}{--- 351}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsText{1.5em}{\textit{Briefwechsel.}}
\ContentsText{1.5em}{Zur Berechnung der Tafel für die parabolische Bewegung:}
\ContentsEntry{10em}{\textsc{Gauss} an \textsc{Encke} 1815}{--- 368}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{10em}{\textsc{Gauss} an \textsc{Olbers} 1816 Februar 16}{--- 370}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsText{1.5em}{\textit{Veröffentlichung.}}
\ContentsEntry{1.5em}{Schreiben des Herrn Hofrats \textsc{Gauss} an den Herausgeber der Astronomischen Nachrichten 1843 April}{--- 371}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{0pt}{Bemerkungen}{--- 373}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsRule
\ContentsHeading{STÖRUNGEN DER CERES.}
\ContentsText{0pt}{I. Erste Methode.}
\ContentsText{1.5em}{\textit{Briefwechsel:}}
\ContentsEntry{1.5em}{\textsc{Gauss} an \textsc{Olbers} 1802 Oktober 12}{--- 377}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Gauss} an \textsc{Olbers} 1802 Oktober 26}{--- 378}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Gauss} an \textsc{Gerling} 1815 Dezember 28}{--- 378}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsText{1.5em}{\textit{Nachlass.}}
\ContentsEntry{1.5em}{Die Störungen der Planeten}{--- 378}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsText{0pt}{II. Tafeln für die Störungen der Ceres.}
\ContentsText{1.5em}{\textit{Briefwechsel:}}
\ContentsEntry{1.5em}{\textsc{Gauss} an \textsc{Olbers} 1802 Dezember 3}{--- 396}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Gauss} an \textsc{Olbers} 1802 Dezember 21}{--- 396}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Gauss} an \textsc{Olbers} 1803 Januar 4}{--- 397}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Gauss} an \textsc{Olbers} 1803 März 1}{--- 399}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Gauss} an \textsc{Olbers} 1803 April 8}{--- 399}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Gauss} an \textsc{Olbers} 1805 Januar 25}{--- 400}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsText{0pt}{III. Zweite Methode.}
\ContentsEntry{1.5em}{\textit{Briefwechsel:} \textsc{Gauss} an \textsc{Olbers} 1805 Mai 10}{--- 401}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}

\SourceLeaf{653}
\needspace{4\baselineskip}
\noindent\hfill INHALT.\hfill 647\par
\ContentsEntry{1.5em}{\textit{Nachlass:} Ausführung der Rechnung}{Seite 402}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textit{Briefwechsel:} \textsc{Gauss} an \textsc{Olbers} 1805 Juli 2}{--- 407}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{0pt}{Bemerkungen}{--- 410}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsRule
\ContentsHeading{STÖRUNGEN DER PALLAS.}
\ContentsText{0pt}{I. \textit{Briefwechsel:}}
\ContentsEntry{1.5em}{\textsc{Gauss} an \textsc{Olbers} 1806 Januar 3}{--- 413}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Gauss} an \textsc{Olbers} 1810 August 6}{--- 413}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Gauss} an \textsc{Olbers} 1810 Oktober 24}{--- 414}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Gauss} an \textsc{Olbers} 1810 November 26}{--- 415}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Gauss} an \textsc{Olbers} 1810 November 30}{--- 417}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Gauss} an \textsc{Olbers} 1810 Dezember 13}{--- 418}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Olbers} an \textsc{Gauss} 1810 Dezember 19}{--- 419}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Gauss} an \textsc{Schumacher} 1811 Januar 6}{--- 419}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Olbers} an \textsc{Gauss} 1811 Januar 26}{--- 419}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Schumacher} an \textsc{Gauss} 1811 Juni 31}{--- 419}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Gauss} an \textsc{Olbers} 1811 August 12}{--- 420}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Olbers} an \textsc{Gauss} 1812 April 5}{--- 421}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Gauss} an \textsc{Bessel} 1812 Mai 5}{--- 421}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Olbers} an \textsc{Gauss} 1812 Mai 12}{--- 421}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Gauss} an \textsc{Olbers} 1813 April 8}{--- 422}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Gauss} an \textsc{Olbers} 1813 Juli 2}{--- 422}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Gauss} an \textsc{Olbers} 1814 April 23}{--- 422}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Gauss} an \textsc{Bessel} 1814 Mai 18}{--- 424}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Gauss} an \textsc{Olbers} 1814 Juni 15}{--- 424}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Gauss} an \textsc{Olbers} 1814 September 25}{--- 425}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Gauss} an \textsc{Olbers} 1814 Dezember 31}{--- 425}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Olbers} an \textsc{Gauss} 1815 Januar 25}{--- 426}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Gauss} an \textsc{Olbers} 1816 Januar 8}{--- 426}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Gauss} an \textsc{Olbers} 1816 Februar 16}{--- 426}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Olbers} an \textsc{Gauss} 1816 März 7}{--- 427}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Gauss} an \textsc{Olbers} 1816 Juli 24}{--- 428}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Gauss} an \textsc{Olbers} 1817 Februar 15}{--- 428}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Gauss} an \textsc{Olbers} 1817 Dezember 2}{--- 429}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Gauss} an \textsc{Encke} 1818 März 25}{--- 430}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Gauss} an \textsc{Olbers} 1818 März 31}{--- 431}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Gauss} an \textsc{Schumacher} 1822 März 17}{--- 431}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Gauss} an \textsc{Gerling} 1834 Februar 8}{--- 432}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Encke} an \textsc{Gauss} 1834 Oktober 4}{--- 432}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Gauss} an \textsc{Encke} 1834 Oktober 13}{--- 433}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Hansen} an \textsc{Gauss} 1843 Februar 7}{--- 433}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Gauss} an \textsc{Hansen} 1843 März 11}{--- 436}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textsc{Gauss} an \textsc{Bessel} 1843 März 21}{--- 437}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}

\SourceLeaf{654}
\needspace{4\baselineskip}
\noindent 648\hfill INHALT.\hfill\mbox{}\par
\ContentsText{0pt}{II. \textit{Nachlass.} Exposition d’une nouvelle méthode de calculer les perturbations planétaires avec l’application au calcul numérique des perturbations du mouvement de Pallas.}
\ContentsEntry{1.5em}{Vorwort}{Seite 439}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Abschnitt I. Elliptische Bewegung}{--- 440}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Abschnitt II. Momentane Änderungen der Elemente durch die Störungen}{--- 449}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Abschnitt III. Methode zur Berechnung der endlichen Änderungen der Elemente während eines begrenzten Zeitraums}{--- 460}{}
\ContentsEntry{1.5em}{Abschnitt IV. Erster Entwurf. Grundsätze zur Bestimmung der Bewegung für unbegrenzte Zeit}{--- 465}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Abschnitt IV. Zweiter Entwurf. Entwicklung der periodischen Funktionen in Reihen}{--- 469}{\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsText{0pt}{III. \textit{Nachlass.} Spezielle Störungen der Pallas durch Jupiter. Erste Rechnung.}
\ContentsEntry{1.5em}{Ableitung der Formeln}{--- 473}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Zugrunde gelegte Elementensysteme}{--- 474}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Berechnung der Störungen}{--- 475}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Bestimmung der Normalelemente}{--- 479}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsText{0pt}{IV. \textit{Nachlass.} Spezielle Störungen der Pallas durch Jupiter. Zweite Rechnung.}
\ContentsEntry{1.5em}{Berechnung der Störungen}{--- 483}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Bestimmung der Normalelemente}{--- 486}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsText{0pt}{V. \textit{Nachlass.} Allgemeine Störungen der Pallas durch Jupiter. Erste Rechnung.}
\ContentsEntry{1.5em}{Formeln für die Variation der Elemente}{--- 489}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Entwicklung einer periodischen Funktion in eine Reihe}{--- 491}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Praktische Anwendung des Vorigen}{--- 496}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Rechnungsbeispiel}{--- 500}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Entwicklung einer periodischen Funktion zweier Veränderlicher}{--- 505}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Berechnung und Entwicklung der störenden Kräfte}{--- 507}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Störungen der Neigung und der Länge des Knotens}{--- 513}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Störungen des Perihels}{--- 519}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Störungen des Logarithmus des halben Parameters}{--- 521}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Störungen des Logarithmus der großen Halbachse}{--- 522}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Störungen des ersten Teils der Epoche}{--- 524}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Störungen des zweiten Teils der Epoche}{--- 525}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Bestimmung der Normalelemente}{--- 526}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsText{0pt}{VI. \textit{Nachlass.} Allgemeine Störungen der Pallas durch Jupiter. Zweite Rechnung.}
\ContentsEntry{1.5em}{Berechnung und Entwicklung der störenden Kräfte; Formeln für die Variation der Elemente}{--- 529}{}
\ContentsEntry{1.5em}{Störungen der Neigung und der Länge des Knotens}{--- 542}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Störungen des Perihels}{--- 545}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Störungen des Exzentrizitätswinkels}{--- 548}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Störungen des Logarithmus der großen Halbachse}{--- 549}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Störungen des ersten Teils der Epoche}{--- 550}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Störungen des zweiten Teils der Epoche}{--- 552}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Vereinigung der Störungen der Epoche}{--- 554}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Praktische Integration der vom Argument \(18\ContentsJupiter-7\ContentsPallas\) abhängigen Gleichungen}{--- 557}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Rationales Verhältnis der Umlaufzeiten von Pallas und Jupiter}{--- 557}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}

\SourceLeaf{655}
\needspace{4\baselineskip}
\noindent\hfill INHALT.\hfill 649\par
\ContentsEntry{1.5em}{Bestimmung der Normalelemente}{Seite 559}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Verbesserung der Jupitermasse}{--- 561}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsText{0pt}{VII. Tafeln für die Störungen der Pallas durch Jupiter.}
\ContentsEntry{1.5em}{\textit{Briefwechsel:} Proberechnung: \textsc{Gauss} an \textsc{Encke} 1816 August 5}{--- 565}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Formeln zur Berechnung der Tafeln}{--- 567}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsText{1.5em}{\textit{Briefwechsel:} Schema für die Ausführung der Rechnungen:}
\ContentsEntry{7em}{\textsc{Gauss} an \textsc{Encke} 1816 November 7 und 1877 März 3}{--- 568}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{\textit{Nachlass:} Tafeln}{--- 572}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsText{0pt}{VIII. Störungen der Pallas durch Saturn, berechnet von \textsc{Nicolai}.}
\ContentsText{1.5em}{\textit{Nachlass.}}
\ContentsEntry{1.5em}{Formeln für die Variation der Elemente}{--- 578}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsText{1.5em}{\textit{Briefwechsel.}}
\ContentsText{1.5em}{Störungen des Logarithmus der großen Halbachse, des ersten Teils der Epoche, der Neigung und der Länge des Knotens:}
\ContentsEntry{10em}{\textsc{Nicolai} an \textsc{Gauss} 1814 März 19}{--- 579}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsText{1.5em}{Störungen des Exzentrizitätswinkels und der Länge des Perihels:}
\ContentsEntry{10em}{\textsc{Nicolai} an \textsc{Gauss} 1814 am Karfreitag}{--- 581}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Störungen des zweiten Teils der Epoche: \textsc{Nicolai} an \textsc{Gauss} 1814 April 22}{--- 583}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Kontrolle der Rechnungen: \textsc{Nicolai} an \textsc{Gauss} 1814 August 6}{--- 584}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Vereinigung beider Teile der Epoche: \textsc{Nicolai} an \textsc{Gauss} 1815 März 18 und Juli 17}{--- 585}{\ContentsPoint\ContentsPoint}
\ContentsText{0pt}{IX. \textit{Nachlass.} Störungen der Pallas durch Mars.}
\ContentsEntry{1.5em}{Formeln für die Variation der Elemente; Berechnung der störenden Kräfte}{--- 587}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Entwicklung der störenden Kräfte}{--- 591}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Störungen des Logarithmus der großen Halbachse, des ersten Teils der Epoche und des Exzentrizitätswinkels}{--- 593}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Über die Konvergenz der Reihen für die störenden Kräfte; andere Methode ihrer Entwicklung durch Einführung eines Faktors \(\lambda\)}{--- 594}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Bestimmung des Faktors \(\lambda\)}{--- 594}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Aufstellung der Reihen für die störenden Kräfte}{--- 596}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Andere Methode zur Bestimmung des Faktors \(\lambda\); Auflösung der Gleichung \(a+b\cos2u=\cos(u+D)\)}{--- 599}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{0pt}{Bemerkungen}{--- 601}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsRule
\ContentsHeading{THEORIE DER BEWEGUNG DES MONDES.}
\ContentsText{0pt}{\textit{Nachlass.}}
\ContentsEntry{1.5em}{Erster Abschnitt. Fundamentalgleichungen für die Bewegung des Mondes}{--- 613}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Zweiter Abschnitt. Integration der Fundamentalgleichungen mit Beiseitesetzung der Störungskräfte der Sonne}{--- 617}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\medskip\noindent VII.\hfill 82\par

\SourceLeaf{656}
\needspace{4\baselineskip}
\noindent 650\hfill INHALT.\hfill\mbox{}\par
\ContentsEntry{1.5em}{Dritter Abschnitt. Erste Annäherung}{Seite 620}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Vierter Abschnitt. Zweite Annäherung zur Breite}{--- 626}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{1.5em}{Fünfter Abschnitt. Zweite Annäherung zur Länge}{--- 634}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{0pt}{Bemerkungen}{--- 640}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsRule
\ContentsEntry{0pt}{Berichtigungen und Zusätze}{--- 642}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\ContentsEntry{0pt}{Bemerkungen zum siebten Band}{--- 643}{\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint\ContentsPoint}
\begin{center}\rule{.28\linewidth}{.4pt}\end{center}
\bigskip
\begin{center}\small Göttingen, Druck der Dieterichschen Univ.-Buchdruckerei (W. Fr. Kaestner).\end{center}
\endgroup

\clearpage
\endgroup

\clearpage
\SourceLeaf{657}
\thispagestyle{empty}
\null
\clearpage
\SourceLeaf{658}
\thispagestyle{empty}
\begingroup
\setlength{\fboxsep}{5pt}
\setlength{\fboxrule}{.8pt}
\noindent\fbox{\begingroup\setlength{\fboxrule}{.35pt}\fbox{%
\begin{minipage}{\dimexpr\linewidth-4\fboxsep-2.3pt\relax}
\footnotesize
\raggedright\hyphenpenalty=10000\relax
\GaussNewcommand{\CatalogueEntry}[2]{\par\noindent\hangindent=4em\hangafter=1\makebox[4em][r]{#1\quad}#2\par}
\begin{center}
{\Large C. F. GAUSS WERKE}\\[.8em]
HERAUSGEGEBEN VON DER KGL. GESELLSCHAFT DER WISSENSCHAFTEN\\
ZU GÖTTINGEN.\\[.6em]
IN KOMMISSION BEI B. G. TEUBNER IN LEIPZIG.\\[.6em]
\rule{.2\linewidth}{.3pt}
\end{center}
\begin{center}\large A. AUSGABE AUF DRUCKPAPIER.\end{center}
\CatalogueEntry{Band I.}{DISQUISITIONES ARITHMETICAE. Zweiter Abdruck. 1870. \mbox{Preis Mk.~20.---.}}
\CatalogueEntry{II.}{HÖHERE ARITHMETIK. Zweiter Abdruck. 1876. \mbox{Preis Mk.~20.---.}}
\CatalogueEntry{}{Nachträge zum ersten Abdruck des zweiten Bandes. 1876. \mbox{Preis Mk.~2.---.}}
\CatalogueEntry{III.}{ANALYSIS. Zweiter Abdruck. 1876. \mbox{Preis Mk.~20.---.}}
\CatalogueEntry{IV.}{WAHRSCHEINLICHKEITSRECHNUNG UND GEOMETRIE. Zweiter Abdruck. 1880. \mbox{Preis Mk.~25.---.}}
\CatalogueEntry{V.}{MATHEMATISCHE PHYSIK. Zweiter Abdruck. 1877. \mbox{Preis Mk.~25.---.}}
\CatalogueEntry{VI.}{ASTRONOMISCHE ABHANDLUNGEN UND AUFSÄTZE. 1874. \mbox{Preis Mk.~33.---.}}
\CatalogueEntry{VII.}{THEORIA MOTUS UND THEORETISCH-ASTRONOMISCHER NACHLASS. (Parabolische Bewegung, Störungen der Ceres und der Pallas, Theorie des Mondes.) 1906. \mbox{Preis Mk.~30.---.}}
\CatalogueEntry{VIII.}{ARITHMETIK, ANALYSIS, WAHRSCHEINLICHKEITSRECHNUNG, GEOMETRIE. (Nachträge zu den Bänden I---IV.) 1900. \mbox{Preis Mk.~24.---.}}
\CatalogueEntry{IX.}{GEODÄSIE. (Fortsetzung von Band IV.) 1903. \mbox{Preis Mk.~26.---.}}
\medskip
\noindent Band X ist zusammen mit einem Gesamtregister in Vorbereitung.\par
\begin{center}\large B. AUSGABE AUF SCHREIBPAPIER.\end{center}
\noindent Bände I---VI (nur als vollständiger Satz erhältlich). \mbox{Preis Mk.~180.---.}\par
\noindent Band VII. \mbox{Preis Mk.~37.---.}\par
\noindent Band VIII. \mbox{Preis Mk.~30.---.}\par
\noindent Band IX. \mbox{Preis Mk.~32.---.}\par
\begin{center}\rule{.2\linewidth}{.3pt}\end{center}
\par\noindent\hspace*{\parindent}Seit 1898 erscheinen jedes Jahr Berichte über den Stand der Herausgabe von \textsc{Gauss}’ Werken
in den \textit{Nachrichten der Kgl. Gesellschaft der Wissenschaften zu Göttingen
(geschäftliche Mittheilungen)}.
\begin{center}
\rule{.54\linewidth}{.4pt}\\[.8em]
{\large\addfontfeatures{LetterSpace=14}GÖTTINGEN}\\[.8em]
GEDRUCKT IN DER DIETERICHSCHEN UNIVERSITÄTS-BUCHDRUCKEREI\\[.6em]
W. FR. KAESTNER.\\[.8em]
\rule{.54\linewidth}{.4pt}
\end{center}
\end{minipage}}\endgroup}
\endgroup

\clearpage
\endgroup
\end{document}